\documentclass[11pt,oneside,openany]{book}
\usepackage[a4paper,margin=20mm,headheight=20pt]{geometry}
\usepackage[X2,LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[latin,ngerman,english]{babel}
\usepackage{textalpha}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{longtable}
\usepackage{pdflscape}
\usepackage{tikz}
\usepackage{graphicx}
\usepackage[protrusion=false,expansion=false]{microtype}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=-1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage]{zref}
\newcommand{\DepositEntry}[3]{\par\noindent\ifnum#1<0 \medskip\textbf{\hyperlink{#3}{#2}}\else\hspace*{1.6em}\hyperlink{#3}{#2}\fi\dotfill\zref[abspage]{#3}\par}
\hypersetup{pdftitle={Carl Friedrich Gauss, Collected Works (Werke), Volume IX (1903): Geodesy, Continuation of Volume IV, original German and Latin text with English and modern German AI translations},pdfauthor={Carl Friedrich Gauss}}
\newcommand{\EdPrefix}{}
\makeatletter\NewCommandCopy\Gauss@pdfbookmark*{\pdfbookmark}[3][0]{\begingroup\def\ {-}\def~{-}\let\protect\@empty\edef\x{\endgroup\noexpand\Gauss@pdfbookmark[#1]{\unexpanded{#2}}{#3}}\x}\makeatother
\makeatletter\newcommand{\GaussNewcommand}{\@ifstar{\Gauss@nc{*}}{\Gauss@nc{}}}\def\Gauss@nc#1#2{\let#2\@undefined\newcommand#1{#2}}\makeatother

\makeatletter\@ifpackageloaded{graphicx}{}{\usepackage{graphicx}}\@ifpackageloaded{microtype}{}{\usepackage{microtype}}\@ifpackageloaded{adjustbox}{}{\usepackage{adjustbox}}\makeatother
\providecommand{\addfontfeatures}[1]{\lsstyle}\providecommand{\addfontfeature}[1]{\lsstyle}
\begin{document}
\frontmatter
\pdfbookmark[-1]{About this deposit}{deposit-about}
\begin{titlepage}
\centering
\vspace*{2.2cm}
{\Large Carl Friedrich Gauss\par}
\vspace{1.2em}
{\Huge Collected Works\par}
\vspace{0.4em}
{\large (Werke)\par}
\vspace{1.4em}
{\LARGE Volume IX\par}
\vspace{0.6em}
{\large G\"ottingen, 1903\par}
\vspace{2em}
{\large Geodesy, continuation of Volume IV: the latitude difference\\ of G\"ottingen and Altona, the geodesic line and conformal mapping,\\ network adjustment, the Oldenburg and Hanover surveys, heights,\\ the heliotrope and errors of observation\par}
\vspace{2.5em}
{\large \hyperlink{part-orig}{Part I. Original text (Latin and German)}\par\medskip \hyperlink{part-en}{Part II. English translation}\par\medskip \hyperlink{part-de}{Part III. Modern German translation}\par}
\vfill
{\small \textbf{AI-transcribed original; AI-translated English and modern German, generated under the coordination of Floris Alderliefste.}\par\medskip
Original transcription and editable figures: GPT-6 Astra (6.0), OpenAI Codex, reasoning effort max. Translations: GPT-6.1 Sol, OpenAI Codex, reasoning effort max. This one-document form: Claude Opus 5.5 (Anthropic), effort max.\par\medskip
Gauss's text and the editors' matter are in the public domain. The transcription, the translations and the typesetting were produced by AI; see \emph{About this deposit}. Where any rights exist in them, they are dedicated to the public domain under CC0~1.0.\par}
\end{titlepage}

\chapter*{Contents}
\markboth{Contents}{Contents}
\noindent\emph{Page numbers here count the pages of this PDF; each part keeps its own page numbers inside.}\par\medskip
\DepositEntry{0}{About this deposit}{deposit-about}
\DepositEntry{-1}{Part I. Original text}{part-orig}
\DepositEntry{-1}{Part II. English translation}{part-en}
\DepositEntry{-1}{Part III. Modern German translation}{part-de}

\chapter*{About this deposit}\hypertarget{deposit-about}{}\zlabel{deposit-about}
\markboth{About this deposit}{About this deposit}

\section*{This volume}
Volume~IX of Gauss's collected works (\emph{Carl Friedrich Gauss Werke, Band~IX}, K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, 1903; prepared by L.~Kr\"uger with A.~B\"orsch's assistance, the general editorial work directed by M.~Brendel, the closing remarks signed by F.~Klein) continues the geodesy of Volume~IV: the determination of the latitude difference between the observatories of G\"ottingen and Altona; the geodesic line and conformal mapping; network adjustment; the Oldenburg and Hanover surveys with the Hanover map; height measurement; the heliotrope; and errors of observation. This deposit gives the volume three times, in this order:
\begin{itemize}
\item Part I, the original text, Latin and German, transcribed from the scan;
\item Part II, an English translation;
\item Part III, a modern German translation.
\end{itemize}
Each part keeps its own title pages and page numbers. The contents page links to each part and its sections, and the PDF opens with its bookmarks, which lead to the same places. Marks of the form \emph{native-NNN} in the source files record where a page of the scan begins.

\section*{Source}
The text follows the copy of the 1903 volume at the G\"ottinger Digitalisierungszentrum, PPN23601515X (\url{https://gdz.sub.uni-goettingen.de/id/PPN23601515X}).

\section*{Who made it}
The transcription, the translations, the corrections and the typesetting are AI-produced:
\begin{itemize}
\item the original-language transcription and its editable figures: OpenAI Codex, GPT-6 Astra (6.0) at reasoning effort max (October--November 2026);
\item the English and modern German translations: OpenAI Codex, GPT-6.1 Sol at reasoning effort max (October--November 2026);
\item this one-document form for Hexagon, which accepts pdfLaTeX sources only: Claude Opus~5.5 (Anthropic) at effort max, 7~December 2026. The three editions were typeset as separate books; here they are set with pdfLaTeX in Latin Modern, on the A4 page of its editions, with the editions' words unchanged. A few tables and columns of figures wider than the line are scaled down to its width, and dotted leaders are drawn to their set widths.
\end{itemize}

\section*{How the editions were made}
\emph{Transcription.} The Codex sessions worked in bounded, non-overlapping assignments. Their returns were spot-checked against the scan, each observed error was recorded, and the working instructions were revised and tested again on fresh pages. Historical wording, spellings, numerical irregularities and printed references keep the source's sequence; the historical errata stay separate from the passages they correct.

\emph{Translations.} They were made from Gauss's original-language text, which remains the mathematical source. Terminology and usage follow named human references (listed below). Passages that Gauss or his editors wrote in German appear in modern German in the German translation, with the historical originals in Part I; historical editorial contributions keep their authorship and signatures.

\section*{Check state}
The editions were spot-checked against the scan on 9--10 November 2026; there has been no complete second pass. Corrections are welcome.

\section*{Human work used}
The translations credit H.~Maser; James Caddall Morehead and Adam Miller Hiltebeitel; and Paul Taylor and Bernard Leak, with the other terminology references below, for their stated roles. Our translations are not attributed to them.

\section*{Rights}
Gauss's text and the editors' matter are in the public domain. The AI-produced transcription, translations, corrections and typesetting are dedicated to the public domain under CC0~1.0 (\url{https://creativecommons.org/publicdomain/zero/1.0/}).

\section*{The XeLaTeX editions}
The three editions as separate books with their PDFs, together with the other volumes, are at \url{https://github.com/KokunoYumeto/gauss-collected-works}.

{\raggedright

\selectlanguage{english}
\section*{Translation sources and terminology}
These English and German texts are translated from Gauss's original-language editions. Earlier translations are consulted to standardize mathematical terminology and usage; they are not reproduced as this edition's running text. The original mathematical formulations remain those of Gauss's source.
\begin{itemize}
\item H. Maser, German editor and translator, \emph{Carl Friedrich Gauss' Untersuchungen über höhere Arithmetik}, Berlin: Julius Springer, 1889. Reference for German arithmetical terminology and corresponding passages. \url{https://archive.org/details/carlfriedrichga00gausgoog}
\item James Caddall Morehead and Adam Miller Hiltebeitel, translators, \emph{General Investigations of Curved Surfaces of 1827 and 1825}, Princeton University Library, 1902; Project Gutenberg 36856. Reference for English mathematical terminology and usage. \url{https://www.gutenberg.org/ebooks/36856}
\item Paul Taylor with Bernard Leak, English translation of Gauss's second proof of the fundamental theorem of algebra, 1983. Reference for English mathematical terminology and usage. \url{https://www.paultaylor.eu/misc/gauss.html}
\item Ulrich Görtz, \emph{Algebra}, Wintersemester 2021/22, Section 3.1; \emph{Lineare Algebra II}, Sommersemester 2021, Section 18.4. References for contemporary German terminology. \url{https://math.ug/a-ws2122/sect0006.html} and \url{https://math.ug/la2-ss21/sec-quotient-ring.html}
\item Nikolay Moshchevitin, \emph{Eine Bemerkung über positiv definite quadratische Formen und rationale Punkte}, arXiv:1510.06214v3. Reference for German quadratic-form terminology. \url{https://arxiv.org/abs/1510.06214v3}
\end{itemize}
The geometrical and algebraic references are used for language in their respective subjects. They do not supply replacement text or proofs for these arithmetic papers.
\selectlanguage{ngerman}
\section*{Quellen und Terminologie der Übersetzungen}
Die englischen und deutschen Texte sind aus Gauss' originalsprachlichen Ausgaben übersetzt. Frühere Übersetzungen dienen dem Abgleich der mathematischen Terminologie und des Sprachgebrauchs; ihr Wortlaut wird nicht als fortlaufender Text dieser Ausgabe übernommen. Die mathematischen Formulierungen bleiben die der Originalvorlage. Die oben genannten Übersetzer und Autoren werden für diese terminologische Nutzung gewürdigt.

}

\clearpage
\markboth{}{}
\renewcommand{\EdPrefix}{orig-}
\pdfbookmark[-1]{Part I. Original text}{orig-edition}
\hypertarget{part-orig}{}\zlabel{part-orig}
\begingroup
\pdfglyphtounicode{tfm:lmex10/parenleftbig}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightbig}{0029}
\pdfglyphtounicode{tfm:lmex10/braceleftbig}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightbig}{007D}
\pdfglyphtounicode{tfm:lmex10/summationdisplay}{2211}
\pdfglyphtounicode{tfm:lmex10/bracketleftBig}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketleftbig}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightBig}{005D}
\pdfglyphtounicode{tfm:lmex10/parenleftBig}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightBig}{0029}
\pdfglyphtounicode{tfm:lmex10/parenleftbigg}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightbigg}{0029}
\pdfglyphtounicode{tfm:lmex10/parenleftBigg}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightBigg}{0029}
\pdfglyphtounicode{tfm:lmex10/bracketrightbig}{005D}
\pdfglyphtounicode{tfm:lmex10/bracketleftbigg}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightbigg}{005D}
\pdfglyphtounicode{tfm:lmex10/bracketleftBigg}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightBigg}{005D}
\pdfglyphtounicode{tfm:lmex10/braceleftBig}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightBig}{007D}
\pdfglyphtounicode{tfm:lmex10/braceleftbigg}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightbigg}{007D}
\pdfglyphtounicode{tfm:lmex10/braceleftBigg}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightBigg}{007D}
\newbox\GaussOldenburgBraceBody
\newbox\GaussOldenburgBraceMeasure
\GaussNewcommand{\GaussOldenburgMarkedBrace}[3]{%
  \pdfliteral direct{/Span << /ActualText <FEFF#1> >> BDC}%
  \hbox{$\nulldelimiterspace=0pt\relax
    \displaystyle\left#2\copy\GaussOldenburgBraceMeasure\right#3$}%
  \pdfliteral direct{EMC}%
}
\GaussNewcommand{\GaussOldenburgBraceAssembly}[2]{%
  \mathinner{\hbox{%
    \mathsurround=0pt\relax
    \setbox\GaussOldenburgBraceBody=\hbox{$\displaystyle#1$}%
    \setbox\GaussOldenburgBraceMeasure=\hbox{}%
    \ht\GaussOldenburgBraceMeasure=\ht\GaussOldenburgBraceBody
    \dp\GaussOldenburgBraceMeasure=\dp\GaussOldenburgBraceBody
    \GaussOldenburgMarkedBrace{007B}{\{}{.}%
    \copy\GaussOldenburgBraceBody
    #2%
  }}%
}
\GaussNewcommand{\GaussOldenburgBracePair}[1]{%
  \GaussOldenburgBraceAssembly{#1}{\GaussOldenburgMarkedBrace{007D}{.}{\}}}%
}
\GaussNewcommand{\GaussOldenburgLeftBrace}[1]{%
  \GaussOldenburgBraceAssembly{#1}{\kern\nulldelimiterspace}%
}
\GaussNewcommand{\EditionScope}{Historischer Umschlag, Vortitel und Titel; Bestimmung des Breitenunterschiedes: Titel, Inhalt und Einleitung, S.~1--7; Die beobachteten Sterne, S.~8--9; Die Beobachtungen, S.~10--28; Resultate, S.~29--51; Breitenbestimmung der Sternwarte Seeberg, S.~52--55; Zusatz, S.~56--58; Anzeige und Bemerkungen, S.~59--64; Erdellipsoid und geodätische Linie: Titel und Leerblatt, S.~65--66; Das Erdellipsoid: Nachlass und Bemerkungen, S.~67--71; Geodätische Linie: Nachlass und Bemerkungen, S.~72--98; Änderung der Polhöhe mit der Höhe: Brief und Bemerkungen, S.~99--102; Nachlass zur sphärischen Trigonometrie, S.~103--104; Conforme Doppelprojection des Sphäroids auf die Kugel und die Ebene: Titel und Leerblatt, S.~105--106; Das elliptische Sphäroid auf die Kugel übertragen, S.~107--116; Stereographische Projection der Kugel auf die Ebene, S.~117--122; Übertragung der Kugel auf die Ebene durch Mercators Projection, S.~123--132; Stereographische Darstellung des Sphäroids in der Ebene, S.~133--134; Conforme Übertragung des Sphäroids auf den Kegelmantel, S.~135--140; Conforme Abbildung des Sphäroids in der Ebene: Titel, Nachlass und Bemerkungen, S.~141--204, mit Leerblatt S.~142; Über die Formeln für die Hannoversche Landesvermessung: Briefwechsel und Bemerkungen, S.~205--218; Trigonometrische Punktbestimmung: Titel, Nachlass und Bemerkungen, S.~219--242; Ausgleichung einfacher Figuren: Titel, Nachlass, Briefwechsel und Bemerkungen, S.~243--260; Stationsausgleichungen: Titel, Nachlass, Briefwechsel und Bemerkungen, S.~261--293; Zur Netzausgleichung: Artikel [1]--[10] und Bemerkungen, S.~294--328; Dreieckskranz um Oldenburg, S.~329--342; Zur Hannoverschen Triangulation, S.~343--434 mit Faltkarte; Höhenmessungen, S.~435--458; Heliotrop, S.~459--484; Messungsfehler, S.~485--506; Reduction schiefer Winkel auf den Horizont und Repetitionsbeobachtungen, S.~507--520; Bemerkungen zum neunten Bande und Inhalt, S.~521--528; Verlagsanzeige}
\pagestyle{empty}
\setlength{\parindent}{1.5em}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\begingroup
\clearpage\thispagestyle{empty}
\noindent\begin{tikzpicture}
\draw[line width=.65pt] (0,0) rectangle (\textwidth,224mm);
\draw[line width=.3pt] (6mm,6mm) rectangle (\textwidth-6mm,218mm);
\node[anchor=north,inner sep=0pt,text width=\dimexpr\textwidth-16mm\relax,align=center] at (.5\textwidth,197mm) {%
{\Large\bfseries CARL FRIEDRICH GAUSS}\par\vspace{12mm}
{\Huge\bfseries WERKE}\par\vspace{16mm}
{\large\textls[200]{NEUNTER BAND}}\par\vspace{17mm}
{\footnotesize HERAUSGEGEBEN}\par\vspace{8mm}
{\scriptsize VON DER}\par\vspace{9mm}
{\normalsize\bfseries KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN}\par\vspace{7mm}
{\scriptsize ZU}\par\vspace{6mm}
{\large\textls[180]{GÖTTINGEN}}\par\vspace{28mm}
{\small IN COMMISSION BEI B. G. TEUBNER IN LEIPZIG}\par\vspace{3mm}
{\small 1903.}};
\end{tikzpicture}\par
\clearpage\null
\clearpage\thispagestyle{empty}
\vspace*{76mm}
\begin{center}
{\Large CARL FRIEDRICH GAUSS WERKE}\par\vspace{12mm}
{\large BAND IX.}
\end{center}
\clearpage\null
\clearpage\thispagestyle{empty}
\begin{center}
\vspace*{10mm}
{\Large CARL FRIEDRICH GAUSS}\par\vspace{10mm}
{\Huge\bfseries WERKE}\par\vspace{14mm}
{\large\textls[200]{NEUNTER BAND.}}\par\vspace{11mm}
\includegraphics[width=44mm]{orig_gauss_historical_portrait.png}\par\vspace{18mm}
{\footnotesize HERAUSGEGEBEN}\par\vspace{3mm}
{\scriptsize VON DER}\par\vspace{3mm}
{\small KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN}\par\vspace{3mm}
{\scriptsize ZU}\par\vspace{4mm}
{\large\textls[180]{GÖTTINGEN.}}\par\vspace{3mm}
{\small IN COMMISSION BEI B. G. TEUBNER IN LEIPZIG.}\par\vspace{3mm}
{\small 1903.}
\end{center}
\clearpage\null
\endgroup

\clearpage
\begin{center}
{\Large BESTIMMUNG}\par\vspace{8mm}
{\small DES}\par\vspace{8mm}
{\LARGE\textls[100]{BREITENUNTERSCHIEDES}}\par\vspace{8mm}
{\small ZWISCHEN DEN}\par\vspace{7mm}
{\large STERNWARTEN VON GÖTTINGEN UND ALTONA}\par\vspace{7mm}
{\small DURCH}\par\vspace{7mm}
{\normalsize BEOBACHTUNGEN AM RAMSDENSCHEN ZENITHSECTOR}\par\vspace{7mm}
{\small VON}\par\vspace{7mm}
{\large\textls[100]{CARL FRIEDRICH GAUSS,}}\par\smallskip
{\scriptsize
RITTER DES GUELPHEN- UND DANNEBROG-ORDENS; K. GROSSBR. HANNOVERSCHEM HOFRATH;\\
PROFESSOR DER ASTRONOMIE UND DIRECTOR DER STERNWARTE IN GÖTTINGEN;\\
MITGLIED DER AKADEMIEN UND SOCIETÄTEN VON BERLIN, COPENHAGEN, EDINBURG, GÖTTINGEN,\\
LONDON, MÜNCHEN, NEAPEL, PARIS, PETERSBURG, STOCKHOLM,\\
DER AMERIKANISCHEN, ITALIENISCHEN, KURLÄNDISCHEN, LONDONER ASTRONOMISCHEN U. A.
}\par\vspace{15mm}
\rule{.35\textwidth}{.4pt}\par\medskip
{\large\textls[170]{GÖTTINGEN,}}\par\medskip
BEI VANDENHOECK UND RUPRECHT.\par\medskip
1828.
\end{center}
\vfill\noindent IX.\hfill 1\par

\clearpage
\null

\clearpage
\begin{center}
{\LARGE\textls[170]{INHALT.}}\par\medskip
\rule{.09\textwidth}{.4pt}
\end{center}
\noindent Einleitung\dotfill S.\quad 5\par
\noindent\makebox[8mm][r]{I.}\quad Die beobachteten Sterne.\dotfill \quotedblbase\quad 8\par
\noindent\makebox[8mm][r]{II.}\quad Die Beobachtungen\dotfill \quotedblbase\quad 10\par
\noindent\makebox[8mm][r]{III.}\quad Resultate\dotfill \quotedblbase\quad 29\par
\noindent\hspace*{12mm}\begin{minipage}{\dimexpr\textwidth-24mm\relax}
Einfachste Combination der Beobachtungen zur Bestimmung des
Breitenunterschiedes, Art.\ 1. Genauigkeit der Beobachtungen,
Art.\ 2. Collimationsfehler, Art.\ 3. Absolut vortheilhafteste Combination
der Beobachtungen, Art.\ 4---7. Berücksichtigung der
unregelmässigen Theilungsfehler, Art.\ 8---11. Lage der Beobachtungsplätze,
Art.\ 12. Bestimmung der absoluten Polhöhe der
Göttinger Sternwarte aus Beobachtungen des Nordsterns am
\textsc{Reichenbach}schen Meridiankreise, Art.\ 13---17. Endresultat der
hannoverschen Gradmessung, Art.\ 18---20. Vergleichung der
Declinationen der beobachteten Zenithsterne mit \textsc{Bradleys} und
\textsc{Piazzis} Bestimmungen, Art.\ 21.
\end{minipage}\par
\noindent\makebox[8mm][r]{IV.}\quad Breitenbestimmung der Sternwarte Seeberg\dotfill \quotedblbase\quad 52\par
\noindent Zusatz zu [Art.\ 20] S.\ 48\dotfill \quotedblbase\quad 56\par
\begin{center}\rule{.23\textwidth}{.4pt}\end{center}
\vfill\begin{flushright}$1^{\ast}$\end{flushright}

\clearpage
\null

\clearpage
\vspace*{12mm}
\begin{center}
{\large BESTIMMUNG DES BREITENUNTERSCHIEDES}\par\medskip
{\small ZWISCHEN}\par\medskip
{\large DEN STERNWARTEN VON GÖTTINGEN UND ALTONA\\
DURCH BEOBACHTUNGEN\\
AM RAMSDENSCHEN ZENITHSECTOR.}\par\medskip
\rule{.12\textwidth}{.4pt}\par\bigskip
{\large EINLEITUNG.}
\end{center}

Durch die von mir in den Jahren 1821---1824 durch das Königreich Hannover
längs des Meridians von Göttingen geführte Dreieckskette sind die
Sternwarten von Göttingen und Altona auf das Genaueste trigonometrisch mit
einander verbunden. Diese Messungen werden in Zukunft ausführlich bekannt
gemacht werden: hier wird nur bemerkt, dass die absoluten Grössen
auf der von Herrn Prof.\ \textsc{Schumacher} in Holstein mit äusserster Schärfe gemessenen
Basis beruhen, mit welcher das Dreieckssystem durch die Seite
Hamburg-Hohenhorn zusammenhängt; die Orientirung gründet sich auf die
Beobachtungen am Göttinger Mittagsfernrohr, da die Sternwarte und das
nördliche Meridianzeichen selbst Dreieckspunkte sind. Die Sternwarten von
Göttingen und Altona liegen durch ein merkwürdiges Spiel des Zufalls auf
weniger als Eine Hausbreite in einerlei Meridian. Obgleich die absoluten
Polhöhen durch die Beobachtungen mit festen Meridianinstrumenten bestimmt
sind, so war es doch wichtig, den Unterschied der Breiten noch auf eine
andere Art mit einerlei Instrument zu bestimmen, und ich war so glücklich,

\clearpage
\noindent\makebox[10mm][l]{6}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES\,\quotedblbase\,BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\par
\noindent dazu den trefflichen \textsc{Ramsden}schen Zenithsector anwenden zu können, der bekanntlich
zu ähnlichem Zweck bei der englischen Gradmessung gedient hat.
Die damit im Frühjahr 1827 von mir angestellten Beobachtungen und ihre
Resultate sind der Hauptgegenstand dieser Schrift.

Da die Beobachtungen mit diesem Instrument, wenn viele Sterne in einer
Reihe zu beobachten sind, nicht wohl ohne den Beistand eines geübten Gehülfen
gemacht werden können, so hatte Hr.\ Prof.\ \textsc{Schumacher} die Güte,
den Hrn.\ Ingenieur-Lieutenant v.\ \textsc{Nehus}[\textsuperscript{*})], unter Genehmigung Sr.\ Majestät
des Königs von Dänemark, für die Beobachtungen an beiden Plätzen damit zu
beauftragen. Dieser sehr geschickte Beobachter hat fortwährend die Ablesung
der Mikrometerschraube und die Einstellung des Lothfadens besorgt, während
ich selbst die Antritte an die Meridianfäden beobachtete und den auf den
Meridian senkrechten Faden auf die Sterne einstellte: nur in den beiden
ersten Beobachtungsnächten in Altona war jenes Geschäft von einem andern
Gehülfen besorgt; allein diese Beobachtungen sind deshalb nicht mit aufgenommen,
zumal da die Erfahrung bestätigte, dass verschiedene Personen die
Bisection der Punkte durch den Lothfaden ungleich schätzten.

Das Instrument ist durch die ausführliche von \textsc{Mudge} gegebene Beschreibung
hinlänglich bekannt. In Göttingen konnte es in der Sternwarte selbst,
unter dem östlichen Meridianspalt, aufgestellt werden. In Altona war dies
nicht thunlich; es wurde daher in dem Garten des Hrn.\ Prof.\ \textsc{Schumacher},
in welchem die dortige Sternwarte selbst liegt, unter demselben Beobachtungszelte,
welches \textsc{Mudge} in England gebraucht hat, aufgestellt. Die Solidität
der Aufstellung, auf eingerammten Pfählen, liess nichts zu wünschen übrig:
das Nivellement der Verticalaxe wurde täglich nachgesehen, und gewöhnlich
fast nichts zu ändern gefunden; dasselbe gilt von der Horizontalaxe.

Um die Ebene des Limbus in den Meridian zu bringen, wurde in Göttingen
das südliche Meridianzeichen benutzt, welches zwar in dem Meridian
des westlichen Spaltes steht, dessen Azimuth am Platze des Sectors sich aber
mit grösster Schärfe berechnen liess. In Altona konnte ein ähnliches Mittel
nicht angewandt werden: der Limbus wurde zuerst, mit Hülfe der Kenntniss
der absoluten Zeit, vermittelst eines culminirenden Sterns sehr nahe in den

\vfill\noindent\rule{.24\textwidth}{.4pt}\par
{\footnotesize\noindent [\textsuperscript{*}) Handschriftliche Bemerkung:] \textsc{Nehus} starb an zurückgetretener Grippe 1844 Apr.\ 17.\par}

\clearpage
\noindent\mbox{}\hfill EINLEITUNG.\hfill 7\par
\noindent Meridian gebracht; die Beobachtung mehrerer Sterne in der ganzen Ausdehnung
des Limbus gab dann leicht die noch nöthige kleine Correction der
Aufstellung. Da, wie schon erwähnt ist, von den am Sector culminirenden
Sternen in jeder Nacht auch die Antritte an die Meridianfäden beobachtet
wurden, und die Rectascensionen der Sterne bekannt waren, so erhielt die
richtige Aufstellung im Meridian dadurch eine fortwährende sichere Controlle,
und nur einmal war eine unbedeutende Nachhülfe erforderlich. In der Regel
wurde von einer Nacht zur andern mit der Stellung des Limbus, östlich oder
westlich, abgewechselt, und nur gegen den Schluss der Beobachtungen wurde,
um die Anzahl der Beobachtungen auf beide Lagen ziemlich gleich zu vertheilen,
von dieser Regel zuweilen abgewichen, und der Sector in Einer Nacht
ein oder mehreremale umgewandt.

Der Stand des Barometers und des innern und äussern Thermometers
wurde in jeder Nacht wenigstens dreimal, zu Anfang, in der Mitte und am
Schluss der Beobachtungen aufgezeichnet. Eben so, nach dem Vorgang von
\textsc{Mudge}, der Unterschied der Temperatur oben und unten am Sector, da deshalb
der Limbus und der Radius in ungleichem Verhältnisse verändert werden.
Dass übrigens jede andere durch die Einrichtung des Instruments vorgeschriebene
Vorsicht sorgfältig beachtet ist, z.\,B.\ das Wassergefäss, in welches das
Loth hängt, gehörig angefüllt zu erhalten, von der Mikrometerschraube so
viel thunlich dieselben Gewinde spielen zu lassen u.\ dergl., ist wohl überflüssig
besonders zu bemerken. Die Einstellung des Lothfadens auf den
obern Punkt (das Centrum des Gradbogens) wurde bei der Beobachtung jedes
Sterns von neuem unabhängig von der vorhergegangenen gemacht, und die
Einstellung auf den nächsten Theilungspunkt (oder die beiden nächsten) wurde
in der Regel mehreremale wiederholt, und aus den verschiedenen Ablesungen
der Mikrometerschraube, die meistens auf wenige Decimaltheile der Secunde
übereinstimmten, das Mittel genommen.

\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{18mm}
\begin{center}
{\large I.}\par\medskip
{\Large DIE BEOBACHTETEN STERNE.}
\end{center}

Ich hatte zu Anfang 38 Sterne in schicklichen Lagen zur Beobachtung
ausgewählt, denen ich gegen den Schluss der Beobachtungen in Göttingen
noch fünf andere beifügte, weil ich besorgte, dass durch ungünstiges Wetter
der Schluss der Beobachtungen in Altona so weit verzögert werden könnte,
dass ein beträchtlicher Theil der ersten Sterne wegen der bei Tage eintretenden
Culmination nicht oft genug würde beobachtet werden können. Diese
Besorgniss bestätigte sich jedoch nur in geringem Grade, und nur ein einziger
Stern ist in Altona bloss einseitig beobachtet. Ich gebe hier die mittlere
Stellung dieser Sterne auf den Anfang des Jahrs 1827 reducirt: die Declinationen
sind die Resultate, welche die Beobachtungen am Zenithsector
selbst ergeben haben; die Rectascensionen, bei welchen für den gegenwärtigen
Zweck die allerschärfste Bestimmung unwesentlich ist, gründen sich meistens
nur auf eine einmalige Beobachtung am Meridiankreise, deren Reduction
Hr.\ \textsc{von Heiligenstein} gefälligst berechnet hat. Der Bequemlichkeit wegen
bezeichne ich die Sterne mit fortlaufenden Zahlen. Nro.\ 8, 13, 15 und 31
sind Doppelsterne; bei dem ersten ist immer der nachfolgende Stern, bei den
beiden folgenden die Mitte eingestellt; bei Nro.\ 31 ist der Nebenstern so
klein, dass er im Fernrohr des Sectors, selbst bei versuchsweise verdunkeltem
Felde, immer unsichtbar blieb, obgleich er von Hrn.\ Prof.\ \textsc{Schumacher} im
lichtstärkern Fernrohr des \textsc{Reichenbach}schen Meridiankreises sofort bemerkt
wurde, ohne dass uns damals bekannt war, dass schon andere Astronomen
diesen Doppelstern als solchen erkannt hatten.

\clearpage
\noindent\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDES ETC.\quad I.\quad DIE BEOBACHTETEN STERNE.}\makebox[10mm][r]{9}\par
\begin{center}
\begin{minipage}[t]{.49\textwidth}\centering
{\scriptsize\setlength{\tabcolsep}{1.2pt}\GaussNewcommand{\arraystretch}{1.2}\begin{tabular}{r|l|rrr|rrr|}
\multicolumn{2}{c|}{Bezeichnung}&\multicolumn{3}{c|}{G. Aufst. 1827}&\multicolumn{3}{c|}{Declin. 1827}\\\hline
1&24 Canum&$13^{\mathrm h}$&$27^{\mathrm m}$&$22^{\mathrm s}{,}39$&$49^\circ$&$54'$&$11''{,}62$\\
2&83 Ursae&&$34$&$9{,}77$&$55$&$33$&$34{,}98$\\
3&$\eta$ Ursae&&$40$&$42{,}86$&$50$&$10$&$46{,}20$\\
4&86 Ursae&&$47$&$28{,}48$&$54$&$34$&$55{,}55$\\
5&&&$50$&$45{,}55$&$55$&$25$&$59{,}22$\\
6&P. 13. 289&&$55$&$19{,}44$&$46$&$35$&$39{,}14$\\
7&13 Bootis&$14$&$1$&$49{,}02$&$50$&$16$&$43{,}44$\\
8&$\varkappa$ Bootis seq.&&$7$&$16{,}93$&$52$&$36$&$7{,}47$\\
9&P. 14. 56&&$12$&$5{,}39$&$56$&$13$&$36{,}51$\\
10&$\theta$ Bootis&&$19$&$18{,}40$&$52$&$39$&$12{,}05$\\
11&P. 14. 131&&$27$&$50{,}42$&$53$&$39$&$33{,}02$\\
12&P. 14. 164&&$35$&$24{,}18$&$52$&$58$&$55{,}66$\\
13&39 Bootis med.&&$43$&$48{,}37$&$49$&$26$&$9{,}46$\\
14&P. 14. 235&&$50$&$38{,}71$&$50$&$20$&$22{,}49$\\
15&44 Bootis med.&&$58$&$5{,}30$&$48$&$19$&$52{,}47$\\
16&&$15$&$7$&$8{,}12$&$49$&$13$&$46{,}68$\\
17&P. 15. 39&&$10$&$33{,}95$&$51$&$34$&$53{,}72$\\
18&&&$15$&$0{,}55$&$52$&$35$&$5{,}87$\\
19&&&$21$&$50{,}88$&$54$&$37$&$34{,}87$\\
20&&&$30$&$42{,}13$&$54$&$29$&$54{,}30$\\
21&&&$38$&$9{,}07$&$52$&$54$&$37{,}09$\\
22&&&$42$&$14{,}32$&$46$&$16$&$4{,}70$\\
\end{tabular}}\end{minipage}\hfill
\begin{minipage}[t]{.49\textwidth}\centering
{\scriptsize\setlength{\tabcolsep}{1.2pt}\GaussNewcommand{\arraystretch}{1.2}\begin{tabular}{r|l|rrr|rrr}
\multicolumn{2}{c|}{Bezeichnung}&\multicolumn{3}{c|}{G. Aufst. 1827}&\multicolumn{3}{c}{Declin. 1827}\\\hline
23&&$15^{\mathrm h}$&$48^{\mathrm m}$&$16^{\mathrm s}{,}24$&$56^\circ$&$20'$&$27''{,}00$\\
24&&&$54$&$10{,}23$&$50$&$22$&$39{,}41$\\
25&$\theta$ Draconis&&$58$&$39{,}70$&$59$&$1$&$47{,}14$\\
26&&$16$&$4$&$24{,}06$&$50$&$38$&$13{,}12$\\
27&P. 16. 33&&$7$&$24{,}92$&$46$&$20$&$17{,}04$\\
28&P. 16. 56&&$11$&$34{,}31$&$53$&$40$&$13{,}41$\\
29&&&$16$&$2{,}19$&$52$&$27$&$11{,}06$\\
30&&&$20$&$38{,}75$&$55$&$36$&$4{,}73$\\
31&&&$26$&$34{,}90$&$45$&$58$&$5{,}85$\\
32&16 Draconis&&$32$&$6{,}42$&$53$&$15$&$3{,}64$\\
33&&&$37$&$53{,}85$&$50$&$16$&$13{,}67$\\
34&&&$42$&$1{,}51$&$57$&$5$&$37{,}79$\\
35&&&$45$&$2{,}26$&$46$&$56$&$48{,}53$\\
36&P. 16. 253&&$49$&$21{,}51$&$46$&$49$&$22{,}01$\\
37&P. 16. 291&&$56$&$11{,}73$&$56$&$56$&$42{,}35$\\
38&P. 16. 310&$17$&$0$&$15{,}10$&$49$&$2$&$47{,}09$\\
39&P. 17. 20&&$4$&$23{,}12$&$58$&$29$&$49{,}33$\\
40&P. 17. 38&&$8$&$1{,}46$&$56$&$52$&$21{,}74$\\
41&74 Herculis&&$15$&$28{,}30$&$46$&$24$&$52{,}90$\\
42&P. 17. 120&&$20$&$53{,}56$&$57$&$10$&$13{,}11$\\
43&$\beta$ Draconis&&$26$&$31{,}90$&$52$&$25$&$57{,}91$\\
&&&&&&&\\
\end{tabular}}\end{minipage}
\end{center}
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{18mm}
\begin{center}
{\large II.}\par\medskip
{\Large DIE BEOBACHTUNGEN.}
\end{center}

Ein vollständiger Abdruck des Tagebuchs in seiner ursprünglichen Gestalt,
welcher die Stärke dieser Schrift mehr als verdoppelt haben würde, hat
mir überflüssig geschienen: ich gebe daher die Beobachtungen sogleich nach
den Sternen geordnet.

Die erste Columne enthält die Zenithdistanzen, wie das Instrument sie
gegeben hat, d.\,i.\ die blosse Reduction der Ablesung. Nördliche Zenithdistanzen
sind als positiv, südliche als negativ betrachtet.

Die zweite Columne gibt die Vereinigung der Refraction mit der Wirkung
der ungleichen Ausdehnung des Instruments wegen Ungleichheit der
obern und untern Temperatur: die äussersten vorgekommenen Unterschiede
waren $+1^\circ{,}2$ Réaum.\ (das obere Thermometer höher) und $-0^\circ{,}6$. Um ein
reines Resultat zur Beurtheilung der Übereinstimmung der Beobachtungen
unter sich zu erhalten, habe ich die Mühe nicht gescheut, den Betrag für
jede einzelne Beobachtung zu berechnen, wobei jedoch einige kleine sich
leicht darbietende Rechnungsvortheile benutzt sind.

Die dritte Columne enthält die Reduction auf den mittlern Ort für den
Anfang des Jahrs wegen Aberration, Nutation und Praecession, wozu bei
einigen Sternen noch die eigene Bewegung gesetzt ist: es ist nemlich die jährliche
eigene Bewegung in Declination angenommen
\begin{center}
\begin{tabular}{@{}lr@{\quad}c@{\quad}l@{}}
für&10&.\ .\ .\ .\ .\ .\ .&$-0''{,}42$\\
&25&.\ .\ .\ .\ .\ .\ .&$+0{,}33$\\
&37&.\ .\ .\ .\ .\ .\ .&$+0{,}38$.
\end{tabular}
\end{center}

\clearpage
\noindent\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDES ETC.\quad II.\quad DIE BEOBACHTUNGEN.}\makebox[10mm][r]{11}\par
\noindent Bei den beiden ersten Sternen ist die eigene Bewegung längst entschieden;
bei 37 zeigt sie sich durch Vergleichung mit \textsc{Piazzis} Bestimmung so, dass,
die Richtigkeit der letztern vorausgesetzt, sie nicht bezweifelt werden kann\textsuperscript{*}).
Der Berechnung der Aberration, Nutation und Praecession liegen \textsc{Bailys}
schätzbare Tafeln zum Grunde, nach denen für jeden Stern eine Ephemeride
von 10 zu 10 Tagen, unter Beihülfe der Hrn.\ v.\ \textsc{Nehus} und \textsc{Petersen}, berechnet,
und in diese mit Berücksichtigung der zweiten Differenzen interpolirt
wurde.

Die vierte Columne enthält endlich die Summe der drei ersten, also die
wahre nur noch mit dem Collimationsfehler behaftete Zenithdistanz für die
mittlere Stellung zu Anfang des Jahrs 1827, wie sie sich aus jeder einzelnen
Beobachtung ergibt.

\medskip\noindent\rule{.24\textwidth}{.4pt}\par
{\footnotesize
\noindent\textsuperscript{*}) Die Richtigkeit von \textsc{Piazzis} Bestimmung dieses Sterns, auf 8 Beobachtungen gegründet, erhält
durch die nahe Übereinstimmung mit der Angabe der ältern Ausgabe seines Verzeichnisses von 1803,
welche auf 6 Beobachtungen beruhte, eine Bestätigung; die genaue Grösse der eigenen Bewegung bleibt
aber deswegen noch etwas ungewiss, weil das Jahr unbekannt ist, welches dem Mittel der Beobachtungen
entspricht. Es ist merkwürdig, diese nicht unbeträchtliche eigene Bewegung bei einem Stern der 7.\ Grösse
zu finden. Auch Nro.\ 11 scheint in dieser Beziehung die Aufmerksamkeit der Astronomen zu verdienen.\par}
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\begingroup
\setlength{\arraycolsep}{2.2pt}
\setlength{\tabcolsep}{0pt}
\GaussNewcommand{\arraystretch}{1.00}
\def\ixStar#1{\par\noindent\hfill{\normalsize\textls[80]{#1}}\hfill\null\par\smallskip}
\footnotesize

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 12}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

\vspace*{.19\textheight}
\ixStar{1.\quad (24 Canum Venaticorum)}
\noindent
\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 5 & -1^\circ\,37'\,52''{,}62 & -1''{,}66 & +13''{,}34 & -1^\circ\,37'\,40''{,}94\\
17 & 47{,}75 & -1{,}62 & +10{,}12 & 39{,}25\\
28 & 46{,}01 & -1{,}61 & +7{,}15 & 40{,}47\\
29 & 44{,}57 & -1{,}61 & +6{,}88 & 39{,}30\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 4 Beobachtungen}} & -1\,37\,39{,}99
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 11 & -1^\circ\,37'\,43''{,}60 & -1''{,}59 & +11''{,}75 & -1^\circ\,37'\,33''{,}44\\
20 & 40{,}36 & -1{,}62 & +9{,}31 & 32{,}67\\
27 & 37{,}29 & -1{,}67 & +7{,}41 & 31{,}55\\
30 & 36{,}84 & -1{,}55 & +6{,}62 & 31{,}77\\
\text{Mai}\enspace 14 & 34{,}23 & -1{,}60 & +3{,}02 & 32{,}81\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & -1\,37\,32{,}45
\end{array}\)
\end{tabular}\par\medskip
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 4 & -3^\circ\,38'\,29''{,}77 & -3''{,}68 & -1''{,}53 & -3^\circ\,38'\,34''{,}98\\
10 & 26{,}44 & -3{,}58 & -2{,}57 & 32{,}59\\
11 & 28{,}52 & -3{,}56 & -2{,}73 & 34{,}81\\
13 & 29{,}85 & -3{,}53 & -3{,}03 & 36{,}41\\
15 & 26{,}74 & -3{,}44 & -3{,}33 & 33{,}51\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & -3\,38\,34{,}46
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 3 & -3^\circ\,38'\,25''{,}37 & -3''{,}69 & -1''{,}35 & -3^\circ\,38'\,30''{,}41\\
6 & 25{,}44 & -3{,}59 & -1{,}89 & 30{,}92\\
9 & 25{,}32 & -3{,}60 & -2{,}41 & 31{,}33\\
12 & 26{,}07 & -3{,}54 & -2{,}89 & 32{,}50\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 4 Beobachtungen}} & -3\,38\,31{,}29
\end{array}\)
\end{tabular}\par\medskip
\bigskip
\ixStar{2.\quad (83 Ursae maioris)}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 5 & +4^\circ\,1'\,26''{,}05 & +4''{,}10 & +12''{,}99 & +4^\circ\,1'\,43''{,}14\\
7 & 27{,}08 & +4{,}02 & +12{,}42 & 43{,}52\\
9 & 28{,}85 & +3{,}99 & +11{,}86 & 44{,}70\\
17 & 30{,}25 & +4{,}00 & +9{,}58 & 43{,}83\\
28 & 33{,}16 & +3{,}98 & +6{,}43 & 43{,}57\\
29 & 34{,}26 & +3{,}97 & +6{,}14 & 44{,}37\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & +4\,1\,43{,}86
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & +4^\circ\,1'\,34''{,}39 & +4''{,}07 & +12''{,}71 & +4^\circ\,1'\,51''{,}17\\
8 & 33{,}81 & +3{,}97 & +12{,}14 & 49{,}92\\
11 & 35{,}49 & +3{,}93 & +11{,}30 & 50{,}72\\
20 & 36{,}86 & +4{,}00 & +8{,}73 & 49{,}59\\
27 & 39{,}97 & +4{,}12 & +6{,}71 & 50{,}80\\
30 & 40{,}94 & +3{,}80 & +5{,}86 & 50{,}60\\
\text{Mai}\enspace 14 & 46{,}33 & +3{,}96 & +2{,}06 & 52{,}35\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 7 Beobachtungen}} & +4\,1\,50{,}74
\end{array}\)
\end{tabular}\par\medskip
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona:\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 4 & +2^\circ\,0'\,49''{,}03 & +2''{,}04 & -2''{,}72 & +2^\circ\,0'\,48''{,}35\\
7 & 51{,}21 & +2{,}01 & -3{,}28 & 49{,}94\\
10 & 49{,}21 & +1{,}98 & -3{,}80 & 47{,}39\\
11 & 50{,}31 & +1{,}97 & -3{,}97 & 48{,}31\\
13 & 52{,}49 & +1{,}95 & -4{,}29 & 50{,}15\\
15 & 52{,}79 & +1{,}90 & -4{,}59 & 50{,}10\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & +2\,0\,49{,}04
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 3 & +2^\circ\,0'\,51''{,}64 & +2''{,}05 & -2''{,}52 & +2^\circ\,0'\,51''{,}17\\
6 & 51{,}71 & +1{,}99 & -3{,}10 & 50{,}60\\
9 & 53{,}71 & +2{,}00 & -3{,}63 & 52{,}08\\
12 & 53{,}96 & +1{,}96 & -4{,}13 & 51{,}79\\
 & & & & \\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 4 Beobachtungen}} & +2\,0\,51{,}41
\end{array}\)
\end{tabular}\par\medskip

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{II.\quad DIE BEOBACHTUNGEN.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 13}\par\medskip

\ixStar{3.\quad (\(\eta\) Ursae maioris)}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 5 & -1^\circ\,21'\,18''{,}73 & -1''{,}38 & +13''{,}58 & -1^\circ\,21'\,6''{,}53\\
7 & 16{,}66 & -1{,}35 & +13{,}05 & 4{,}96\\
9 & 16{,}23 & -1{,}34 & +12{,}52 & 5{,}05\\
17 & 12{,}25 & -1{,}35 & +10{,}35 & 3{,}25\\
28 & 11{,}32 & -1{,}34 & +7{,}33 & 5{,}33\\
29 & 10{,}62 & -1{,}34 & +7{,}05 & 4{,}91\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -1\,21\,5{,}00
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & -1^\circ\,21'\,11''{,}05 & -1''{,}37 & +13''{,}32 & -1^\circ\,20'\,59''{,}10\\
8 & 9{,}52 & -1{,}34 & +12{,}78 & 58{,}08\\
11 & 7{,}31 & -1{,}32 & +11{,}99 & 56{,}64\\
20 & 7{,}01 & -1{,}35 & +9{,}53 & 58{,}83\\
27 & 3{,}44 & -1{,}39 & +7{,}60 & 57{,}23\\
30 & 2{,}98 & -1{,}29 & +6{,}78 & 57{,}49\\
\text{Mai}\enspace 14 & -1\,20\,57{,}75 & -1{,}33 & +3{,}08 & 56{,}00\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 7 Beobachtungen}} & -1\,20\,57{,}62
\end{array}\)
\end{tabular}\par\medskip
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 4 & -3^\circ\,21'\,55''{,}72 & -3''{,}40 & -1''{,}71 & -3^\circ\,21'\,60''{,}83\\
7 & 54{,}87 & -3{,}37 & -2{,}32 & 60{,}56\\
10 & 53{,}29 & -3{,}32 & -2{,}83 & 59{,}44\\
11 & 54{,}89 & -3{,}30 & -3{,}00 & 61{,}19\\
13 & 52{,}91 & -3{,}26 & -3{,}34 & 59{,}51\\
15 & 53{,}54 & -3{,}18 & -3{,}66 & 60{,}38\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -3\,22\,0{,}32
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 6 & -3^\circ\,21'\,52''{,}11 & -3''{,}32 & -2''{,}10 & -3^\circ\,21'\,57''{,}53\\
9 & 51{,}86 & -3{,}34 & -2{,}65 & 57{,}85\\
12 & 49{,}73 & -3{,}29 & -3{,}17 & 56{,}19\\
14 & 50{,}27 & -3{,}33 & -3{,}51 & 57{,}11\\
22 & 47{,}73 & -3{,}26 & -4{,}66 & 55{,}65\\
27 & 49{,}23 & -3{,}24 & -5{,}29 & 57{,}76\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -3\,21\,57{,}02
\end{array}\)
\end{tabular}\par\medskip
\ixStar{4.\quad (86 Ursae maioris)}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 5 & +3^\circ\,2'\,46''{,}67 & +3''{,}10 & +13''{,}40 & +3^\circ\,3'\,3''{,}17\\
7 & 46{,}47 & +3{,}05 & +12{,}84 & 2{,}36\\
9 & 48{,}07 & +3{,}02 & +12{,}29 & 3{,}38\\
17 & 51{,}65 & +3{,}04 & +10{,}02 & 4{,}71\\
28 & 53{,}35 & +3{,}02 & +6{,}85 & 3{,}22\\
29 & 54{,}69 & +3{,}01 & +6{,}56 & 4{,}26\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & +3\,3\,3{,}52
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & +3^\circ\,2'\,54''{,}56 & +3''{,}08 & +13''{,}12 & +3^\circ\,3'\,10''{,}76\\
8 & 54{,}79 & +3{,}01 & +12{,}56 & 10{,}36\\
11 & 54{,}86 & +2{,}98 & +11{,}73 & 9{,}57\\
20 & 58{,}61 & +3{,}04 & +9{,}16 & 10{,}81\\
27 & 63{,}17 & +3{,}12 & +7{,}13 & 13{,}42\\
30 & 62{,}11 & +2{,}92 & +6{,}27 & 11{,}30\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & +3\,3\,11{,}04
\end{array}\)
\end{tabular}\par\medskip
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 4 & +1^\circ\,2'\,10''{,}59 & +1''{,}05 & -2''{,}61 & +1^\circ\,2'\,9''{,}03\\
7 & 13{,}02 & +1{,}04 & -3{,}22 & 10{,}84\\
10 & 12{,}92 & +1{,}03 & -3{,}78 & 10{,}17\\
11 & 13{,}73 & +1{,}02 & -3{,}96 & 10{,}79\\
13 & 15{,}16 & +1{,}01 & -4{,}31 & 11{,}86\\
15 & 14{,}13 & +0{,}98 & -4{,}65 & 10{,}46\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & +1\,2\,10{,}52
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 6 & +1^\circ\,2'\,14''{,}23 & +1''{,}03 & -3''{,}02 & +1^\circ\,2'\,12''{,}24\\
9 & 15{,}43 & +1{,}03 & -3{,}60 & 12{,}86\\
12 & 15{,}05 & +1{,}01 & -4{,}14 & 11{,}92\\
 & & & & \\
 & & & & \\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 3 Beobachtungen}} & +1\,2\,12{,}34
\end{array}\)
\end{tabular}\par\medskip
\ixStar{5.}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 5 & +3^\circ\,53'\,49''{,}88 & +3''{,}97 & +13''{,}40 & +3^\circ\,54'\,7''{,}25\\
7 & 52{,}89 & +3{,}91 & +12{,}84 & 9{,}64\\
9 & 50{,}18 & +3{,}87 & +12{,}28 & 6{,}33\\
17 & 52{,}14 & +3{,}89 & +10{,}00 & 6{,}03\\
28 & 56{,}29 & +3{,}86 & +6{,}79 & 6{,}94\\
29 & 58{,}85 & +3{,}86 & +6{,}51 & 9{,}22\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & +3\,54\,7{,}57
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & +3^\circ\,53'\,57''{,}95 & +3''{,}94 & +13''{,}12 & +3^\circ\,54'\,15''{,}01\\
8 & 61{,}17 & +3{,}85 & +12{,}56 & 17{,}58\\
11 & 57{,}64 & +3{,}82 & +11{,}72 & 13{,}18\\
27 & 64{,}01 & +4{,}00 & +7{,}08 & 15{,}09\\
30 & 65{,}16 & +3{,}74 & +6{,}22 & 15{,}12\\
\text{Mai}\enspace 7 & 66{,}07 & +3{,}93 & +4{,}22 & 14{,}22\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & +3\,54\,15{,}03
\end{array}\)
\end{tabular}\par\medskip

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 14}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}l@{}}\text{Keine Beobachtungen.}\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 6 & +1^\circ\,53'\,17''{,}73 & +1''{,}87 & -3''{,}19 & +1^\circ\,53'\,16''{,}41\\
9 & 17{,}78 & +1{,}88 & -3{,}78 & 15{,}88\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 2 Beobachtungen}} & +1\,53\,16{,}15
\end{array}\)
\end{tabular}\par\medskip
\ixStar{6.\quad (Piazzi 13.289)}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 5 & -4^\circ\,56'\,21''{,}29 & -5''{,}03 & +14''{,}06 & -4^\circ\,56'\,12''{,}26\\
7 & 20{,}29 & -4{,}96 & +13{,}56 & 11{,}69\\
9 & 18{,}73 & -4{,}90 & +13{,}06 & 10{,}57\\
17 & 17{,}63 & -4{,}93 & +10{,}98 & 11{,}58\\
28 & 14{,}83 & -4{,}90 & +8{,}03 & 11{,}70\\
29 & 16{,}60 & -4{,}89 & +7{,}76 & 13{,}73\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -4\,56\,11{,}92
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & -4^\circ\,56'\,14''{,}63 & -4''{,}98 & +13''{,}81 & -4^\circ\,56'\,5''{,}80\\
8 & 13{,}87 & -4{,}88 & +13{,}30 & 5{,}45\\
11 & 11{,}57 & -4{,}84 & +12{,}55 & 3{,}86\\
20 & 11{,}92 & -4{,}92 & +10{,}18 & 6{,}66\\
27 & 7{,}06 & -5{,}06 & +8{,}30 & 3{,}82\\
30 & 7{,}11 & -4{,}74 & +7{,}50 & 4{,}35\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -4\,56\,4{,}99
\end{array}\)
\end{tabular}\par\medskip
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 11 & -6^\circ\,56'\,59''{,}93 & -6''{,}82 & -2''{,}49 & -6^\circ\,57'\,9''{,}24\\
13 & 58{,}43 & -6{,}76 & -2{,}83 & 8{,}02\\
 & & & & \\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 2 Beobachtungen}} & -6\,57\,8{,}63
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 3 & -6^\circ\,56'\,54''{,}66 & -6''{,}96 & -0''{,}89 & -6^\circ\,57'\,2''{,}51\\
6 & 57{,}35 & -6{,}87 & -1{,}35 & 5{,}57\\
9 & 54{,}22 & -6{,}91 & -2{,}11 & 3{,}24\\
12 & 54{,}89 & -6{,}78 & -2{,}67 & 4{,}34\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 4 Beobachtungen}} & -6\,57\,3{,}92
\end{array}\)
\end{tabular}\par\medskip
\ixStar{7.\quad (13 Bootis)}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 5 & -1^\circ\,15'\,21''{,}54 & -1''{,}28 & +13''{,}97 & -1^\circ\,15'\,8''{,}85\\
9 & 19{,}93 & -1{,}24 & +12{,}91 & 8{,}26\\
17 & 16{,}76 & -1{,}25 & +10{,}74 & 7{,}27\\
28 & 14{,}79 & -1{,}25 & +7{,}66 & 8{,}38\\
29 & 15{,}25 & -1{,}24 & +7{,}38 & 9{,}11\\
\text{Mai}\enspace 14 & 12{,}72 & -1{,}24 & +3{,}24 & 10{,}72\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -1\,15\,8{,}76
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & -1^\circ\,15'\,12''{,}87 & -1''{,}26 & +13''{,}70 & -1^\circ\,14'\,60''{,}43\\
8 & 14{,}52 & -1{,}24 & +13{,}17 & 62{,}59\\
11 & 10{,}42 & -1{,}23 & +12{,}38 & 59{,}27\\
20 & 9{,}95 & -1{,}25 & +9{,}91 & 61{,}29\\
27 & 7{,}41 & -1{,}29 & +7{,}94 & 60{,}76\\
30 & 4{,}94 & -1{,}21 & +7{,}10 & 59{,}05\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -1\,15\,0{,}56
\end{array}\)
\end{tabular}\par\medskip
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 4 & -3^\circ\,15'\,57''{,}95 & -3''{,}31 & -1''{,}90 & -3^\circ\,16'\,3''{,}16\\
7 & 56{,}56 & -3{,}28 & -2{,}54 & 2{,}38\\
10 & 55{,}39 & -3{,}24 & -3{,}14 & 1{,}77\\
11 & 56{,}17 & -3{,}21 & -3{,}33 & 2{,}71\\
13 & 55{,}69 & -3{,}17 & -3{,}71 & 2{,}57\\
15 & 54{,}97 & -3{,}10 & -4{,}07 & 2{,}14\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -3\,16\,2{,}46
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 6 & -3^\circ\,15'\,52''{,}94 & -3''{,}23 & -2''{,}33 & -3^\circ\,15'\,58''{,}50\\
9 & 51{,}56 & -3{,}26 & -2{,}94 & 57{,}76\\
12 & 53{,}15 & -3{,}19 & -3{,}52 & 59{,}86\\
14 & 52{,}84 & -3{,}23 & -3{,}89 & 59{,}96\\
22 & 50{,}89 & -3{,}19 & -5{,}22 & 59{,}30\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & -3\,15\,59{,}08
\end{array}\)
\end{tabular}\par\medskip
\ixStar{8.\quad (\(\kappa\) Bootis sequ.)}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 5 & +1^\circ\,4'\,1''{,}50 & +1''{,}09 & +13''{,}92 & +1^\circ\,4'\,16''{,}51\\
7 & 0{,}10 & +1{,}07 & +13{,}39 & 14{,}56\\
9 & 1{,}25 & +1{,}06 & +12{,}85 & 15{,}16\\
17 & 5{,}21 & +1{,}07 & +10{,}62 & 16{,}90\\
28 & 6{,}18 & +1{,}06 & +7{,}47 & 14{,}71\\
29 & 6{,}24 & +1{,}06 & +7{,}18 & 14{,}48\\
\text{Mai}\enspace 14 & 10{,}32 & +1{,}05 & +2{,}92 & 14{,}29\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 7 Beobachtungen}} & +1\,4\,15{,}23
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & +1^\circ\,4'\,7''{,}96 & +1''{,}09 & +13''{,}66 & +1^\circ\,4'\,22''{,}71\\
8 & 9{,}64 & +1{,}06 & +13{,}12 & 23{,}82\\
11 & 11{,}72 & +1{,}05 & +12{,}31 & 25{,}08\\
20 & 9{,}64 & +1{,}07 & +9{,}77 & 20{,}48\\
27 & 16{,}08 & +1{,}10 & +7{,}76 & 24{,}94\\
30 & 15{,}15 & +1{,}03 & +6{,}90 & 23{,}08\\
\text{Mai}\enspace 7 & 17{,}96 & +1{,}08 & +4{,}87 & 23{,}91\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 7 Beobachtungen}} & +1\,4\,23{,}43
\end{array}\)
\end{tabular}\par\medskip

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{II.\quad DIE BEOBACHTUNGEN.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 15}\par\medskip

\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun}\enspace 4 & -0^\circ\,56'\,35''{,}42 & -0''{,}95 & -2''{,}35 & -0^\circ\,56'\,38''{,}72\\
7 & 32{,}68 & -0{,}94 & -3{,}01 & 36{,}63\\
10 & 32{,}68 & -0{,}93 & -3{,}63 & 37{,}24\\
11 & 33{,}33 & -0{,}92 & -3{,}83 & 38{,}08\\
13 & 31{,}62 & -0{,}91 & -4{,}22 & 36{,}75\\
15 & 32{,}63 & -0{,}89 & -4{,}60 & 38{,}12\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -0\,56\,37{,}59
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 6 & -0^\circ\,56'\,32''{,}26 & -0''{,}93 & -2''{,}79 & -0^\circ\,56'\,35''{,}98\\
9 & 31{,}73 & -0{,}93 & -3{,}43 & 36{,}09\\
12 & 31{,}78 & -0{,}91 & -4{,}02 & 36{,}71\\
14 & 31{,}33 & -0{,}93 & -4{,}41 & 36{,}67\\
22 & 27{,}35 & -0{,}92 & -5{,}79 & 34{,}06\\
27 & 27{,}88 & -0{,}91 & -6{,}51 & 35{,}30\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -0\,56\,35{,}80
\end{array}\)
\end{tabular}\par\medskip
\ixStar{9.\quad (Piazzi 14.56)}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 5 & +4^\circ\,41'\,28''{,}15 & +4''{,}78 & +13''{,}81 & +4^\circ\,41'\,46''{,}74\\
7 & 27{,}90 & +4{,}73 & +13{,}25 & 45{,}88\\
9 & 29{,}35 & +4{,}66 & +12{,}69 & 46{,}70\\
17 & 27{,}85 & +4{,}70 & +10{,}39 & 42{,}94\\
28 & 32{,}94 & +4{,}67 & +7{,}14 & 44{,}75\\
29 & 32{,}09 & +4{,}66 & +6{,}84 & 43{,}59\\
\text{Mai}\enspace 14 & 35{,}71 & +4{,}63 & +2{,}46 & 42{,}80\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 7 Beobachtungen}} & +4\,41\,44{,}77
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & +4^\circ\,41'\,34''{,}56 & +4''{,}73 & +13''{,}53 & +4^\circ\,41'\,52''{,}82\\
8 & 33{,}28 & +4{,}65 & +12{,}97 & 50{,}90\\
11 & 34{,}13 & +4{,}61 & +12{,}13 & 50{,}87\\
20 & 38{,}22 & +4{,}70 & +9{,}51 & 52{,}43\\
27 & 40{,}87 & +4{,}82 & +7{,}43 & 53{,}12\\
30 & 42{,}34 & +4{,}54 & +6{,}55 & 53{,}43\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & +4\,41\,52{,}26
\end{array}\)
\end{tabular}\par\medskip
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 10 & +2^\circ\,40'\,51''{,}32 & +2''{,}67 & -4''{,}31 & +2^\circ\,40'\,49''{,}68\\
11 & 52{,}44 & +2{,}64 & -4{,}52 & 50{,}56\\
13 & 53{,}59 & +2{,}61 & -4{,}92 & 51{,}28\\
15 & 53{,}07 & +2{,}55 & -5{,}31 & 50{,}31\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 4 Beobachtungen}} & +2\,40\,50{,}46
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 6 & +2^\circ\,40'\,56''{,}57 & +2''{,}66 & -3''{,}45 & +2^\circ\,40'\,55''{,}78\\
9 & 54{,}52 & +2{,}67 & -4{,}10 & 53{,}09\\
 & & & & \\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 2 Beobachtungen}} & +2\,40\,54{,}44
\end{array}\)
\end{tabular}\par\medskip
\ixStar{10.\quad (\(\theta\) Bootis)}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 5 & +1^\circ\,7'\,5''{,}82 & +1''{,}14 & +14''{,}24 & +1^\circ\,7'\,21''{,}20\\
7 & 4{,}51 & +1{,}13 & +13{,}70 & 19{,}34\\
9 & 6{,}29 & +1{,}11 & +13{,}17 & 20{,}57\\
17 & 6{,}21 & +1{,}12 & +10{,}96 & 18{,}29\\
28 & 10{,}80 & +1{,}12 & +7{,}79 & 19{,}71\\
29 & 10{,}09 & +1{,}11 & +7{,}51 & 18{,}71\\
\text{Mai}\enspace 14 & 15{,}46 & +1{,}11 & +3{,}20 & 19{,}77\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 7 Beobachtungen}} & +1\,7\,19{,}66
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & +1^\circ\,7'\,11''{,}72 & +1''{,}13 & +13''{,}97 & +1^\circ\,7'\,26''{,}82\\
8 & 13{,}29 & +1{,}11 & +13{,}44 & 27{,}84\\
11 & 14{,}33 & +1{,}10 & +12{,}64 & 28{,}07\\
20 & 15{,}63 & +1{,}12 & +10{,}13 & 26{,}88\\
27 & 18{,}75 & +1{,}15 & +8{,}08 & 27{,}98\\
30 & 19{,}11 & +1{,}09 & +7{,}22 & 27{,}42\\
\text{Mai}\enspace 7 & 22{,}14 & +1{,}13 & +5{,}19 & 28{,}46\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 7 Beobachtungen}} & +1\,7\,27{,}64
\end{array}\)
\end{tabular}\par\medskip
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 4 & -0^\circ\,53'\,30''{,}95 & -0''{,}90 & -2''{,}24 & -0^\circ\,53'\,34''{,}09\\
7 & 28{,}57 & -0{,}90 & -2{,}94 & 32{,}41\\
10 & 28{,}67 & -0{,}89 & -3{,}58 & 33{,}14\\
11 & 28{,}37 & -0{,}88 & -3{,}79 & 33{,}04\\
13 & 27{,}74 & -0{,}87 & -4{,}20 & 32{,}81\\
15 & 27{,}44 & -0{,}85 & -4{,}61 & 32{,}90\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -0\,53\,33{,}07
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 6 & -0^\circ\,53'\,26''{,}07 & -0''{,}88 & -2''{,}71 & -0^\circ\,53'\,29''{,}66\\
9 & 27{,}24 & -0{,}89 & -3{,}37 & 31{,}50\\
12 & 24{,}97 & -0{,}88 & -4{,}00 & 29{,}85\\
14 & 24{,}82 & -0{,}88 & -4{,}40 & 30{,}10\\
22 & 25{,}39 & -0{,}87 & -5{,}87 & 32{,}13\\
27 & 22{,}54 & -0{,}87 & -6{,}66 & 30{,}07\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -0\,53\,30{,}55
\end{array}\)
\end{tabular}\par\medskip

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 16}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

\ixStar{11.\quad (Piazzi 14.131)}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 5 & +2^\circ\,7'\,24''{,}41 & +2''{,}17 & +14''{,}22 & +2^\circ\,7'\,40''{,}80\\
7 & 25{,}85 & +2{,}15 & +13{,}69 & 41{,}69\\
9 & 27{,}53 & +2{,}12 & +13{,}15 & 42{,}80\\
17 & 28{,}58 & +2{,}13 & +10{,}91 & 41{,}62\\
29 & 31{,}17 & +2{,}12 & +7{,}41 & 40{,}70\\
\text{Mai}\enspace 7 & 33{,}96 & +2{,}14 & +5{,}04 & 41{,}14\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & +2\,7\,41{,}46
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & +2^\circ\,7'\,31''{,}09 & +2''{,}13 & +13''{,}95 & +2^\circ\,7'\,47''{,}17\\
8 & 33{,}56 & +2{,}11 & +13{,}42 & 49{,}09\\
11 & 32{,}58 & +2{,}09 & +12{,}61 & 47{,}28\\
20 & 35{,}68 & +2{,}13 & +10{,}05 & 47{,}86\\
27 & 35{,}76 & +2{,}19 & +8{,}00 & 45{,}95\\
30 & 37{,}90 & +2{,}07 & +7{,}11 & 47{,}08\\
\text{Mai}\enspace 14 & 45{,}27 & +2{,}10 & +3{,}01 & 50{,}38\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 7 Beobachtungen}} & +2\,7\,47{,}83
\end{array}\)
\end{tabular}\par\medskip
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 7 & +0^\circ\,6'\,52''{,}61 & +0''{,}12 & -3''{,}34 & +0^\circ\,6'\,49''{,}39\\
10 & 51{,}96 & +0{,}11 & -4{,}02 & 48{,}05\\
11 & 51{,}19 & +0{,}11 & -4{,}24 & 47{,}06\\
13 & 51{,}91 & +0{,}11 & -4{,}67 & 47{,}35\\
15 & 52{,}72 & +0{,}11 & -5{,}09 & 47{,}74\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & +0\,6\,47{,}92
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 6 & +0^\circ\,6'\,53''{,}64 & +0''{,}11 & -3''{,}10 & +0^\circ\,6'\,50''{,}65\\
9 & 53{,}44 & +0{,}11 & -3{,}80 & 49{,}75\\
12 & 56{,}32 & +0{,}11 & -4{,}46 & 51{,}97\\
14 & 55{,}15 & +0{,}11 & -4{,}88 & 50{,}38\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 4 Beobachtungen}} & +0\,6\,50{,}69
\end{array}\)
\end{tabular}\par\medskip
\ixStar{12.\quad (Piazzi 14.164)}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 5 & +1^\circ\,26'\,48''{,}21 & +1''{,}48 & +14''{,}36 & +1^\circ\,27'\,4''{,}05\\
7 & 49{,}92 & +1{,}46 & +13{,}82 & 5{,}20\\
9 & 49{,}79 & +1{,}44 & +13{,}30 & 4{,}53\\
17 & 52{,}42 & +1{,}46 & +11{,}09 & 4{,}97\\
29 & 55{,}57 & +1{,}45 & +7{,}60 & 4{,}62\\
\text{Mai}\enspace 4 & 56{,}15 & +1{,}38 & +6{,}12 & 3{,}65\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & +1\,27\,4{,}50
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & +1^\circ\,26'\,54''{,}69 & +1''{,}45 & +14''{,}09 & +1^\circ\,27'\,10''{,}23\\
8 & 55{,}67 & +1{,}44 & +13{,}56 & 10{,}67\\
11 & 54{,}46 & +1{,}43 & +12{,}76 & 8{,}65\\
20 & 57{,}80 & +1{,}46 & +10{,}24 & 9{,}50\\
27 & 62{,}36 & +1{,}49 & +8{,}19 & 12{,}04\\
30 & 61{,}83 & +1{,}41 & +7{,}30 & 10{,}54\\
\text{Mai}\enspace 14 & 68{,}14 & +1{,}43 & +3{,}18 & 12{,}75\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 7 Beobachtungen}} & +1\,27\,10{,}63
\end{array}\)
\end{tabular}\par\medskip
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 7 & -0^\circ\,33'\,44''{,}07 & -0''{,}57 & -3''{,}27 & -0^\circ\,33'\,47''{,}91\\
10 & 44{,}67 & -0{,}56 & -3{,}97 & 49{,}20\\
11 & 45{,}64 & -0{,}56 & -4{,}20 & 50{,}40\\
13 & 43{,}97 & -0{,}55 & -4{,}63 & 49{,}15\\
15 & 44{,}52 & -0{,}54 & -5{,}07 & 50{,}13\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & -0\,33\,49{,}36
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 6 & -0^\circ\,33'\,44''{,}67 & -0''{,}56 & -3''{,}03 & -0^\circ\,33'\,48''{,}26\\
9 & 43{,}42 & -0{,}56 & -3{,}74 & 47{,}72\\
12 & 43{,}00 & -0{,}55 & -4{,}42 & 47{,}97\\
14 & 41{,}11 & -0{,}55 & -4{,}86 & 46{,}52\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 4 Beobachtungen}} & -0\,33\,47{,}62
\end{array}\)
\end{tabular}\par\medskip
\ixStar{13.\quad (39 Bootis med.)}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 7 & -2^\circ\,5'\,53''{,}64 & -2''{,}13 & +14''{,}03 & -2^\circ\,5'\,41''{,}74\\
9 & 52{,}09 & -2{,}09 & +13{,}53 & 40{,}65\\
20 & 49{,}88 & -2{,}11 & +10{,}59 & 41{,}40\\
28 & 48{,}95 & -2{,}10 & +8{,}32 & 42{,}73\\
29 & 47{,}04 & -2{,}09 & +8{,}03 & 41{,}10\\
\text{Mai}\enspace 4 & 45{,}08 & -2{,}00 & +6{,}59 & 40{,}49\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -2\,5\,41{,}35
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & -2^\circ\,5'\,47''{,}01 & -2''{,}10 & +14''{,}28 & -2^\circ\,5'\,34''{,}83\\
8 & 45{,}33 & -2{,}09 & +13{,}78 & 33{,}64\\
11 & 46{,}21 & -2{,}07 & +13{,}02 & 35{,}26\\
27 & 41{,}37 & -2{,}16 & +8{,}61 & 34{,}92\\
30 & 38{,}60 & -2{,}05 & +7{,}75 & 32{,}90\\
\text{Mai}\enspace 14 & 36{,}47 & -2{,}08 & +3{,}69 & 34{,}86\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -2\,5\,34{,}40
\end{array}\)
\end{tabular}\par\medskip

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{II.\quad DIE BEOBACHTUNGEN.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 17}\par\medskip

\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 7 & -4^\circ\,6'\,31''{,}92 & -4''{,}18 & -2''{,}76 & -4^\circ\,6'\,38''{,}86\\
10 & 29{,}88 & -4{,}12 & -3{,}47 & 37{,}47\\
11 & 30{,}57 & -4{,}07 & -3{,}70 & 38{,}34\\
13 & 28{,}00 & -4{,}06 & -4{,}15 & 36{,}21\\
15 & 29{,}10 & -3{,}95 & -4{,}60 & 37{,}65\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & -4\,6\,37{,}71
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 6 & -4^\circ\,6'\,28''{,}30 & -4''{,}09 & -2''{,}51 & -4^\circ\,6'\,34''{,}90\\
9 & 26{,}45 & -4{,}14 & -3{,}24 & 33{,}83\\
12 & 26{,}90 & -4{,}03 & -3{,}93 & 34{,}86\\
14 & 24{,}99 & -4{,}05 & -4{,}37 & 33{,}41\\
22 & 20{,}97 & -4{,}08 & -6{,}03 & 31{,}08\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & -4\,6\,33{,}62
\end{array}\)
\end{tabular}\par\medskip
\ixStar{14.\quad (Piazzi 14.235)}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 5 & -1^\circ\,11'\,43''{,}57 & -1''{,}22 & +14''{,}58 & -1^\circ\,11'\,30''{,}21\\
7 & 41{,}97 & -1{,}21 & +14{,}08 & 29{,}10\\
9 & 40{,}64 & -1{,}19 & +13{,}57 & 28{,}26\\
20 & 37{,}39 & -1{,}20 & +10{,}62 & 27{,}97\\
28 & 35{,}26 & -1{,}20 & +8{,}32 & 28{,}14\\
29 & 35{,}23 & -1{,}19 & +8{,}03 & 28{,}39\\
\text{Mai}\enspace 4 & 34{,}89 & -1{,}14 & +6{,}57 & 29{,}46\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 7 Beobachtungen}} & -1\,11\,28{,}79
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & -1^\circ\,11'\,35''{,}13 & -1''{,}20 & +14''{,}34 & -1^\circ\,11'\,21''{,}99\\
8 & 34{,}51 & -1{,}19 & +13{,}82 & 21{,}88\\
11 & 33{,}89 & -1{,}18 & +13{,}06 & 22{,}01\\
27 & 28{,}25 & -1{,}23 & +8{,}61 & 20{,}87\\
30 & 27{,}88 & -1{,}17 & +7{,}74 & 21{,}31\\
\text{Mai}\enspace 14 & 23{,}17 & -1{,}18 & +3{,}64 & 20{,}71\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -1\,11\,21{,}46
\end{array}\)
\end{tabular}\par\medskip
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 7 & -3^\circ\,12'\,16''{,}08 & -3''{,}26 & -2''{,}95 & -3^\circ\,12'\,22''{,}29\\
10 & 17{,}60 & -3{,}22 & -3{,}68 & 24{,}50\\
11 & 16{,}80 & -3{,}18 & -3{,}92 & 23{,}90\\
13 & 16{,}89 & -3{,}13 & -4{,}40 & 24{,}42\\
15 & 14{,}98 & -3{,}08 & -4{,}85 & 22{,}91\\
27 & 13{,}25 & -3{,}17 & -7{,}29 & 23{,}71\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -3\,12\,23{,}62
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 6 & -3^\circ\,12'\,16''{,}01 & -3''{,}19 & -2''{,}70 & -3^\circ\,12'\,21''{,}90\\
9 & 13{,}32 & -3{,}23 & -3{,}44 & 19{,}99\\
12 & 14{,}11 & -3{,}14 & -4{,}15 & 21{,}40\\
14 & 13{,}46 & -3{,}15 & -4{,}62 & 21{,}23\\
22 & 11{,}12 & -3{,}18 & -6{,}34 & 20{,}64\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & -3\,12\,21{,}03
\end{array}\)
\end{tabular}\par\medskip
\ixStar{15.\quad (44 Bootis med.)}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 5 & -3^\circ\,12'\,11''{,}92 & -3''{,}26 & +14''{,}64 & -3^\circ\,11'\,60''{,}54\\
7 & 10{,}79 & -3{,}25 & +14{,}16 & 59{,}88\\
9 & 8{,}02 & -3{,}20 & +13{,}68 & 57{,}54\\
20 & 6{,}46 & -3{,}23 & +10{,}80 & 58{,}89\\
28 & 4{,}86 & -3{,}22 & +8{,}55 & 59{,}53\\
29 & 4{,}16 & -3{,}21 & +8{,}26 & 59{,}11\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -3\,11\,59{,}25
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & -3^\circ\,11'\,63''{,}61 & -3''{,}22 & +14''{,}41 & -3^\circ\,11'\,52''{,}42\\
8 & 63{,}21 & -3{,}19 & +13{,}92 & 52{,}48\\
11 & 63{,}18 & -3{,}17 & +13{,}18 & 53{,}17\\
27 & 55{,}57 & -3{,}30 & +8{,}83 & 50{,}04\\
30 & 55{,}27 & -3{,}15 & +7{,}96 & 50{,}46\\
\text{Mai}\enspace 14 & 51{,}19 & -3{,}17 & +3{,}91 & 50{,}45\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -3\,11\,51{,}50
\end{array}\)
\end{tabular}\par\medskip
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 7 & -5^\circ\,12'\,43''{,}89 & -5''{,}32 & -2''{,}69 & -5^\circ\,12'\,51''{,}90\\
10 & 45{,}88 & -5{,}24 & -3{,}43 & 54{,}55\\
11 & 45{,}37 & -5{,}18 & -3{,}67 & 54{,}22\\
13 & 44{,}21 & -5{,}10 & -4{,}15 & 53{,}46\\
15 & 43{,}85 & -5{,}01 & -4{,}62 & 53{,}48\\
27 & 40{,}44 & -5{,}17 & -7{,}13 & 52{,}74\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -5\,12\,53{,}39
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 6 & -5^\circ\,12'\,41''{,}53 & -5''{,}20 & -2''{,}43 & -5^\circ\,12'\,49''{,}16\\
9 & 42{,}70 & -5{,}26 & -3{,}19 & 51{,}15\\
12 & 42{,}90 & -5{,}12 & -3{,}91 & 51{,}93\\
14 & 41{,}65 & -5{,}13 & -4{,}38 & 51{,}16\\
22 & 38{,}66 & -5{,}19 & -6{,}14 & 49{,}99\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & -5\,12\,50{,}68
\end{array}\)
\end{tabular}\par\medskip
\noindent\textbf{IX.}\hfill 3\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 18}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

\ixStar{16.}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 7 & -2^\circ\,18'\,17''{,}48 & -2''{,}34 & +14''{,}20 & -2^\circ\,18'\,5''{,}62\\
9 & 14{,}72 & -2{,}30 & +13{,}71 & 3{,}31\\
20 & 14{,}32 & -2{,}33 & +10{,}84 & 5{,}81\\
29 & 10{,}51 & -2{,}31 & +8{,}29 & 4{,}53\\
\text{Mai}\enspace 4 & 10{,}69 & -2{,}20 & +6{,}83 & 6{,}06\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & -2\,18\,5{,}07
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & -2^\circ\,18'\,11''{,}77 & -2''{,}33 & +14''{,}44 & -2^\circ\,17'\,59''{,}66\\
8 & 9{,}11 & -2{,}30 & +13{,}96 & 57{,}45\\
11 & 8{,}96 & -2{,}28 & +13{,}22 & 58{,}02\\
27 & 4{,}34 & -2{,}38 & +8{,}87 & 57{,}85\\
\text{Mai}\enspace 14 & -2\,17\,59{,}03 & -2{,}28 & +3{,}87 & 57{,}44\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & -2\,17\,58{,}08
\end{array}\)
\end{tabular}\par\medskip
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 7 & -4^\circ\,18'\,51''{,}74 & -4''{,}41 & -2''{,}89 & -4^\circ\,18'\,59''{,}04\\
10 & 50{,}98 & -4{,}35 & -3{,}65 & 58{,}98\\
11 & 51{,}78 & -4{,}29 & -3{,}90 & 59{,}97\\
13 & 50{,}70 & -4{,}22 & -4{,}39 & 59{,}31\\
15 & 49{,}65 & -4{,}12 & -4{,}87 & 58{,}64\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & -4\,18\,59{,}19
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 6 & -4^\circ\,18'\,49''{,}98 & -4''{,}31 & -2''{,}63 & -4^\circ\,18'\,56''{,}92\\
9 & 47{,}40 & -4{,}36 & -3{,}40 & 55{,}16\\
12 & 47{,}25 & -4{,}24 & -4{,}15 & 55{,}64\\
14 & 47{,}05 & -4{,}24 & -4{,}63 & 55{,}92\\
22 & 43{,}80 & -4{,}31 & -6{,}46 & 54{,}57\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & -4\,18\,55{,}64
\end{array}\)
\end{tabular}\par\medskip
\ixStar{17.\quad (Piazzi 15.39)}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 5 & +0^\circ\,2'\,45''{,}97 & +0''{,}05 & +14''{,}71 & +0^\circ\,2'\,60''{,}73\\
7 & 47{,}48 & +0{,}05 & +14{,}21 & 61{,}74\\
9 & 49{,}48 & +0{,}05 & +13{,}72 & 63{,}25\\
20 & 53{,}09 & +0{,}05 & +10{,}79 & 63{,}93\\
28 & 50{,}88 & +0{,}05 & +8{,}48 & 59{,}41\\
29 & 53{,}96 & +0{,}05 & +8{,}19 & 62{,}20\\
\text{Mai}\enspace 4 & 55{,}86 & +0{,}05 & +6{,}69 & 62{,}60\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 7 Beobachtungen}} & +0\,3\,1{,}98
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & +0^\circ\,2'\,54''{,}39 & +0''{,}05 & +14''{,}46 & +0^\circ\,3'\,8''{,}90\\
8 & 54{,}29 & +0{,}05 & +13{,}97 & 8{,}31\\
11 & 54{,}24{,} & +0{,}05 & +13{,}21 & 7{,}50\\
27 & 60{,}20 & +0{,}05 & +8{,}78 & 9{,}03\\
30 & 60{,}93 & +0{,}05 & +7{,}90 & 8{,}88\\
\text{Mai}\enspace 7 & 64{,}81 & +0{,}05 & +5{,}79 & 10{,}65\\
14 & 66{,}31 & +0{,}05 & +3{,}68 & 10{,}04\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 7 Beobachtungen}} & +0\,3\,9{,}04
\end{array}\)
\end{tabular}\par\medskip
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 7 & -1^\circ\,57'\,46''{,}22 & -2''{,}01 & -3''{,}21 & -1^\circ\,57'\,51''{,}44\\
10 & 44{,}24 & -1{,}98 & -4{,}00 & 50{,}22\\
11 & 45{,}52 & -1{,}95 & -4{,}25 & 51{,}72\\
13 & 44{,}67 & -1{,}92 & -4{,}76 & 51{,}35\\
15 & 43{,}54 & -1{,}89 & -5{,}26 & 50{,}69\\
27 & 41{,}50 & -1{,}95 & -7{,}95 & 51{,}40\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -1\,57\,51{,}14
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 6 & -1^\circ\,57'\,45''{,}15 & -1''{,}96 & -2''{,}94 & -1^\circ\,57'\,50''{,}05\\
9 & 44{,}07 & -1{,}99 & -3{,}74 & 49{,}80\\
12 & 43{,}00 & -1{,}93 & -4{,}51 & 49{,}44\\
14 & 42{,}67 & -1{,}93 & -5{,}01 & 49{,}61\\
22 & 40{,}60 & -1{,}96 & -6{,}89 & 49{,}45\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & -1\,57\,49{,}67
\end{array}\)
\end{tabular}\par\medskip
\ixStar{18.}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 5 & +1^\circ\,2'\,58''{,}79 & +1''{,}07 & +14''{,}73 & +1^\circ\,3'\,14''{,}59\\
7 & 60{,}02 & +1{,}07 & +14{,}23 & 15{,}32\\
9 & 60{,}00 & +1{,}05 & +13{,}74 & 14{,}79\\
28 & 63{,}20 & +1{,}06 & +8{,}47 & 12{,}73\\
29 & 62{,}63 & +1{,}06 & +8{,}17 & 11{,}86\\
\text{Mai}\enspace 4 & 66{,}81 & +1{,}01 & +6{,}68 & 14{,}50\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & +1\,3\,13{,}96
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & +1^\circ\,3'\,5''{,}61 & +1''{,}07 & +14''{,}49 & +1^\circ\,3'\,21''{,}17\\
8 & 5{,}04 & +1{,}05 & +13{,}99 & 20{,}08\\
11 & 5{,}91 & +1{,}04 & +13{,}23 & 20{,}18\\
27 & 12{,}27 & +1{,}09 & +8{,}76 & 22{,}12\\
30 & 11{,}69 & +1{,}04 & +7{,}88 & 20{,}61\\
\text{Mai}\enspace 7 & 15{,}22 & +1{,}06 & +5{,}75 & 22{,}03\\
14 & 17{,}70 & +1{,}04 & +3{,}63 & 22{,}37\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 7 Beobachtungen}} & +1\,3\,21{,}22
\end{array}\)
\end{tabular}\par\medskip

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{II.\quad DIE BEOBACHTUNGEN.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 19}\par\medskip

\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 7 & -0^\circ\,57'\,33''{,}13 & -0''{,}98 & -3''{,}37 & -0^\circ\,57'\,37''{,}48\\
10 & 33{,}12 & -0{,}97 & -4{,}17 & 38{,}26\\
11 & 33{,}27 & -0{,}95 & -4{,}43 & 38{,}65\\
13 & 33{,}37 & -0{,}94 & -4{,}94 & 39{,}25\\
15 & 32{,}00 & -0{,}93 & -5{,}45 & 38{,}38\\
27 & 32{,}02 & -0{,}96 & -8{,}18 & 41{,}16\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & -0\,57\,38{,}86
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 6 & -0^\circ\,57'\,32''{,}45 & -0''{,}96 & -3''{,}10 & -0^\circ\,57'\,36''{,}51\\
9 & 31{,}51 & -0{,}97 & -3{,}90 & 36{,}38\\
12 & 33{,}93 & -0{,}94 & -4{,}76 & 39{,}63\\
14 & 30{,}88 & -0{,}94 & -5{,}19 & 37{,}01\\
22 & 29{,}97 & -0{,}96 & -7{,}11 & 38{,}04\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & -0\,57\,37{,}51
\end{array}\)
\end{tabular}\par\medskip
\ixStar{19.}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 7 & +3^\circ\,5'\,26''{,}55 & +3''{,}15 & +14''{,}25 & +3^\circ\,5'\,43''{,}95\\
9 & 25{,}61 & +3{,}10 & +13{,}75 & 42{,}46\\
20 & 30{,}65 & +3{,}12 & +10{,}78 & 44{,}55\\
29 & 31{,}18 & +3{,}11 & +8{,}14 & 42{,}43\\
\text{Mai}\enspace 4 & 34{,}56 & +2{,}97 & +6{,}63 & 44{,}16\\
 & & & & \\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & +3\,5\,43{,}51
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & +3^\circ\,5'\,32''{,}96 & +3''{,}15 & +14''{,}50 & +3^\circ\,5'\,50''{,}61\\
8 & 33{,}49 & +3{,}07 & +14{,}00 & 50{,}56\\
11 & 35{,}36 & +3{,}07 & +13{,}24 & 51{,}67\\
27 & 36{,}33 & +3{,}20 & +8{,}74 & 48{,}27\\
30 & 40{,}74 & +3{,}07 & +7{,}84 & 51{,}65\\
\text{Mai}\enspace 7 & 39{,}77 & +3{,}12 & +5{,}68 & 48{,}57\\
14 & 44{,}55 & +3{,}07 & +3{,}51 & 51{,}13\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 7 Beobachtungen}} & +3\,5\,50{,}35
\end{array}\)
\end{tabular}\par\medskip
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 7 & +1^\circ\,4'\,52''{,}23 & +1''{,}11 & -3''{,}63 & +1^\circ\,4'\,49''{,}71\\
10 & 52{,}01 & +1{,}09 & -4{,}45 & 48{,}65\\
11 & 52{,}63 & +1{,}08 & -4{,}72 & 48{,}99\\
13 & 52{,}03 & +1{,}06 & -5{,}24 & 47{,}85\\
15 & 54{,}11 & +1{,}05 & -5{,}76 & 49{,}40\\
27 & 58{,}13 & +1{,}08 & -8{,}89 & 50{,}32\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & +1\,4\,49{,}15
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 6 & +1^\circ\,4'\,54''{,}72 & +1''{,}08 & -3''{,}43 & +1^\circ\,4'\,52''{,}37\\
9 & 55{,}92 & +1{,}10 & -4{,}18 & 52{,}84\\
12 & 55{,}35 & +1{,}06 & -4{,}98 & 51{,}43\\
14 & 54{,}59 & +1{,}06 & -5{,}50 & 50{,}15\\
22 & 59{,}14 & +1{,}09 & -7{,}46 & 52{,}77\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & +1\,4\,51{,}91
\end{array}\)
\end{tabular}\par\medskip
\ixStar{20.}
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Göttingen.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 7 & +2^\circ\,57'\,46''{,}25 & +3''{,}02 & +14''{,}31 & +2^\circ\,58'\,3''{,}58\\
9 & 46{,}25 & +2{,}97 & +13{,}82 & 3{,}04\\
20 & 48{,}31 & +2{,}99 & +10{,}89 & 2{,}19\\
29 & 50{,}61 & +2{,}99 & +8{,}25 & 1{,}85\\
\text{Mai}\enspace 4 & 52{,}55 & +2{,}85 & +6{,}73 & 2{,}13\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & +2\,58\,2{,}56
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Apr.}\enspace 6 & +2^\circ\,57'\,52''{,}50 & +3''{,}03 & +14''{,}56 & +2^\circ\,58'\,10''{,}09\\
8 & 50{,}98 & +2{,}94 & +14{,}07 & 7{,}99\\
11 & 53{,}74 & +2{,}95 & +13{,}32 & 10{,}01\\
27 & 57{,}91 & +3{,}07 & +8{,}84 & 9{,}82\\
30 & 59{,}80 & +2{,}94 & +7{,}95 & 10{,}69\\
\text{Mai}\enspace 14 & 64{,}08 & +2{,}94 & +3{,}63 & 10{,}65\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & +2\,58\,9{,}88
\end{array}\)
\end{tabular}\par\medskip
\noindent\begin{tabular}{@{}c@{\hspace{.4em}\vrule width .65pt\hspace{.4em}}c@{}}
\multicolumn{1}{@{}c@{\hspace{.8em}}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus Ost.}} &
\multicolumn{1}{@{}c@{}}{\makebox[.48\linewidth][c]{\normalsize Altona.\quad Limbus West.}} \\[.18ex]
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 7 & +0^\circ\,57'\,10''{,}00 & +0''{,}98 & -3''{,}62 & +0^\circ\,57'\,7''{,}36\\
10 & 13{,}72 & +0{,}97 & -4{,}46 & 10{,}23\\
11 & 12{,}80 & +0{,}95 & -4{,}73 & 9{,}02\\
13 & 13{,}92 & +0{,}94 & -5{,}28 & 9{,}58\\
15 & 12{,}85 & +0{,}92 & -5{,}81 & 7{,}96\\
27 & 18{,}48 & +0{,}95 & -8{,}74 & 10{,}69\\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 6 Beobachtungen}} & +0\,57\,9{,}14
\end{array}\)
&
\(\begin{array}[t]{@{}r|r|r|r|r@{}}
\text{Jun.}\enspace 6 & +0^\circ\,57'\,13''{,}53 & +0''{,}95 & -3''{,}41 & +0^\circ\,57'\,11''{,}07\\
9 & 13{,}97 & +0{,}97 & -4{,}18 & 10{,}76\\
12 & 13{,}29 & +0{,}94 & -5{,}01 & 9{,}22\\
14 & 15{,}40 & +0{,}94 & -5{,}54 & 10{,}80\\
22 & 18{,}88 & +0{,}96 & -7{,}58 & 12{,}26\\
 & & & & \\
\cline{5-5}
\multicolumn{4}{r}{\text{Mittel aus 5 Beobachtungen}} & +0\,57\,10{,}82
\end{array}\)
\end{tabular}\par\medskip
\noindent\hfill \(3^{*}\)\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 20}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

\ixStar{21.}
\noindent%
\par\medskip

\par
\endgroup

\clearpage
\noindent\makebox[10mm][l]{22}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\par
\begin{center}26.\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}
}\end{minipage}\hfill\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limbus West.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}\hfill\begin{minipage}[t]{.495\textwidth}\centering Altona. Limbus West.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}27.\quad (Piazzi 16.33)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}\hfill\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limbus West.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}\hfill\begin{minipage}[t]{.495\textwidth}\centering Altona. Limbus West.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}28.\quad (Piazzi 16.56)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}\hfill\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limbus West.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\clearpage
\noindent\mbox{}\hfill II.\quad DIE BEOBACHTUNGEN.\hfill 23\par

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}\hfill\begin{minipage}[t]{.495\textwidth}\centering Altona. Limbus West.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}29.\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}30.\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\clearpage
\noindent\makebox[10mm][l]{24}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\par
\begin{center}31.\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}32.\quad (16 Draconis)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}33.\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\clearpage
\noindent\mbox{}\hfill II.\quad DIE BEOBACHTUNGEN.\hfill 25\par

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\noindent IX.\hfill 4\par

\clearpage
\noindent\makebox[10mm][l]{26}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\par
\begin{center}36.\quad (Piazzi 16.253)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}37.\quad (Piazzi 16.291)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\clearpage
\noindent\mbox{}\hfill II.\quad DIE BEOBACHTUNGEN.\hfill 27\par

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}41.\quad (74 Herculis)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{flushright}$4^{\ast}$\end{flushright}

\clearpage
\noindent\makebox[10mm][l]{28}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDES ETC.\quad II. DIE BEOBACHTUNGEN.}\par

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}43.\quad ($\beta$ Draconis)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limbus Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}\rule{.23\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{18mm}
\begin{center}
{\large III.}\par\medskip
{\Large RESULTATE.}\par\medskip
\rule{.09\textwidth}{.4pt}\par\bigskip
1.
\end{center}

Die kunstloseste Combination der Beobachtungen zu einem Resultate für
den Breitenunterschied der Beobachtungsplätze besteht darin, jeden Stern für
sich zu betrachten. Ist, bei resp.\ östlicher und westlicher Lage des Limbus,
die beobachtete Zenithdistanz in Göttingen $a$ und $a'$, in Altona $b$ und $b'$, so
wird der Breitenunterschied $=\frac12(a+a')-\frac12(b+b')$. Man bekommt daher so
viele Resultate, als Sterne vollständig beobachtet sind; für unsere Beobachtungen
42, da nur Nro.\ 5, als in Altona einseitig beobachtet, ausfällt.

Wären die Beobachtungen, auf welchen die Bestimmungen $a$, $a'$, $b$, $b'$ beruhen,
für alle Sterne gleich zahlreich, so würden alle einzelnen Resultate
für den Breitenunterschied für gleich zuverlässig zu halten, und daher das
einfache arithmetische Mittel das wahrscheinlichste Endresultat sein. Bei
unsern Beobachtungen findet jene Voraussetzung nicht Statt, und es muss
daher den Resultaten nach Maassgabe der Anzahl der Beobachtungen ein ungleiches
Gewicht beigelegt werden.

Wenn man sich erlaubt, die Fehler aller einzelnen Beobachtungen als
unabhängig von einander zu betrachten, das Gewicht einer einzelnen Beobachtung
als Einheit annimmt, und die Anzahl der Beobachtungen, welche zu
den Bestimmungen $a$, $a'$, $b$, $b'$ concurrirt haben, durch $\alpha$, $\alpha'$, $\beta$, $\beta'$ bezeichnet, so
wird, nach bekannten Gründen, das Gewicht des Resultats $\frac12a+\frac12a'-\frac12b-\frac12b'$

\clearpage
\noindent\makebox[10mm][l]{30}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\par

\noindent durch
\[
\frac{4}{\dfrac1\alpha+\dfrac1{\alpha'}+\dfrac1\beta+\dfrac1{\beta'\mathord{\text{\raisebox{.3ex}{.}}}}}
\]
ausgedrückt werden. Unsere 42 Resultate mit ihren Gewichten sind hienach
folgende:

\begin{center}
{\small\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.05}
\begin{tabular}{r|c|c||r|c|c}
Stern& Breitenunterschied& Gewicht& Stern& Breitenunterschied& Gewicht\\
\cline{1-3}\cline{4-6}
$1$&$2^\circ0'56''{,}65$&$4{,}44$&$23$&$2^\circ0'56''{,}45$&$5{,}71$\\
$2$&$57{,}07$&$5{,}51$&$24$&$56{,}53$&$5{,}71$\\
$3$&$57{,}36$&$6{,}22$&$25$&$56{,}71$&$6{,}00$\\
$4$&$55{,}85$&$4{,}80$&$26$&$57{,}88$&$6{,}00$\\
$6$&$57{,}81$&$3{,}69$&$27$&$57{,}17$&$2{,}61$\\
$7$&$56{,}11$&$5{,}71$&$28$&$56{,}39$&$5{,}71$\\
$8$&$56{,}03$&$6{,}46$&$29$&$55{,}51$&$4{,}00$\\
$9$&$56{,}07$&$3{,}78$&$30$&$56{,}37$&$5{,}71$\\
$10$&$55{,}46$&$6{,}46$&$31$&$57{,}11$&$5{,}71$\\
$11$&$55{,}35$&$5{,}27$&$32$&$55{,}78$&$6{,}00$\\
$12$&$56{,}05$&$5{,}27$&$33$&$56{,}31$&$5{,}45$\\
$13$&$57{,}78$&$5{,}45$&$34$&$57{,}19$&$6{,}00$\\
$14$&$57{,}19$&$5{,}92$&$35$&$56{,}06$&$5{,}00$\\
$15$&$56{,}65$&$5{,}71$&$36$&$57{,}48$&$5{,}45$\\
$16$&$55{,}85$&$5{,}00$&$37$&$57{,}24$&$5{,}71$\\
$17$&$55{,}92$&$6{,}13$&$38$&$56{,}62$&$5{,}45$\\
$18$&$55{,}78$&$5{,}92$&$39$&$58{,}57$&$2{,}18$\\
$19$&$56{,}40$&$5{,}64$&$40$&$55{,}75$&$2{,}67$\\
$20$&$56{,}24$&$5{,}45$&$41$&$56{,}61$&$3{,}24$\\
$21$&$55{,}48$&$5{,}33$&$42$&$56{,}64$&$2{,}76$\\
$22$&$56{,}59$&$5{,}33$&$43$&$56{,}82$&$2{,}86$\\
\end{tabular}}
\end{center}

Das Mittel aus diesen 42 Bestimmungen, mit Rücksicht auf die Ungleichheit
der Gewichte, findet sich
\[
2^\circ0'56''{,}52
\]
und das Gewicht dieses Resultats $=213{,}42$.

\begin{center}2.\end{center}

Wenn $n$ verschiedene Bestimmungen einer Grösse die Werthe $A$, $A'$, $A''$
u.\,s.\,w.\ mit den Gewichten $p$, $p'$, $p''$ u.\,s.\,w.\ gegeben haben, $A^\ast$ den mit Rücksicht
auf die Gewichte genommenen Mittelwerth und $M$ die Summe
\[
p(A-A^\ast)^2+p'(A'-A^\ast)^2+p''(A''-A^\ast)^2+\text{u.\,s.\,w.}
\]
bedeuten, so wird in Folge des allgemeinern Lehrsatzes in der Theoria Combinationis
Observationum, Art.\ 38,

\clearpage
\noindent\mbox{}\hfill III.\quad RESULTATE.\hfill 31\par
\[
\sqrt{\frac{M}{n-1}}
\]
einen genäherten Werth des mittlern Fehlers einer Beobachtung derselben
Art, deren Gewicht $=1$ ist, geben. Die Anwendung dieser Vorschrift auf
unsern Fall gibt $M=103{,}4126$, und damit den mittlern Fehler einer Beobachtung
\[
\sqrt{\frac{103{,}41}{41}}=1''{,}5882.
\]

Den mittlern in unserm Resultat für den Breitenunterschied zu befürchtenden
Fehler erhält man, wenn man den mittlern Fehler einer Beobachtung
mit der Quadratwurzel aus dem Gewicht jenes Resultats dividirt; aus obigem
Werthe folgt er demnach $=0''{,}1087$.

\begin{center}3.\end{center}

Der Collimationsfehler des Instruments ergibt sich aus den Beobachtungen
eines jeden Sterns in Göttingen $=\frac12(a'-a)$ mit dem Gewicht $\dfrac{4\alpha\alpha'}{\alpha+\alpha'}$, und in
Altona $=\frac12(b'-b)$ mit dem Gewicht $\dfrac{4\beta\beta'}{\beta+\beta'}$. Folgende Tafel enthält diese
Werthe.

\begin{center}
{\small\setlength{\tabcolsep}{10pt}\GaussNewcommand{\arraystretch}{1.05}
\begin{tabular}{r||c|c||c|c}
Stern&\multicolumn{2}{c||}{\textls[120]{Göttingen.}}&\multicolumn{2}{c}{\textls[120]{Altona.}}\\
&Coll. F.&Gewicht&Coll. F.&Gewicht\\
\hline
$1$&$3''{,}77$&$8{,}89$&$1''{,}58$&$8{,}89$\\
$2$&$3{,}44$&$12{,}92$&$1{,}19$&$9{,}60$\\
$3$&$3{,}69$&$12{,}92$&$1{,}65$&$12{,}00$\\
$4$&$3{,}76$&$12{,}00$&$0{,}91$&$8{,}00$\\
$5$&$3{,}73$&$12{,}00$&\textemdash&\textemdash\\
$6$&$3{,}46$&$12{,}00$&$2{,}35$&$5{,}33$\\
$7$&$4{,}10$&$12{,}00$&$1{,}69$&$10{,}91$\\
$8$&$4{,}10$&$14{,}00$&$0{,}90$&$12{,}00$\\
$9$&$3{,}75$&$12{,}92$&$1{,}99$&$4{,}00$\\
$10$&$3{,}99$&$14{,}00$&$1{,}26$&$12{,}00$\\
$11$&$3{,}19$&$12{,}92$&$1{,}39$&$8{,}89$\\
$12$&$3{,}06$&$12{,}92$&$0{,}87$&$8{,}89$\\
$13$&$3{,}48$&$12{,}00$&$2{,}04$&$10{,}00$\\
$14$&$3{,}67$&$12{,}92$&$1{,}30$&$10{,}91$\\
$15$&$3{,}87$&$12{,}00$&$1{,}36$&$10{,}91$\\
$16$&$3{,}50$&$10{,}00$&$1{,}77$&$10{,}00$\\
$17$&$3{,}53$&$14{,}00$&$0{,}74$&$10{,}91$\\
$18$&$3{,}63$&$12{,}92$&$0{,}68$&$10{,}91$\\
$19$&$3{,}42$&$11{,}67$&$1{,}38$&$10{,}91$\\
$20$&$3{,}66$&$10{,}91$&$0{,}84$&$10{,}91$\\
$21$&$3{,}45$&$9{,}60$&$1{,}26$&$12{,}00$\\
$22$&$3{,}10$&$9{,}60$&$2{,}96$&$12{,}00$\\
$23$&$4{,}49$&$10{,}91$&$1{,}42$&$12{,}00$\\
\end{tabular}}
\end{center}

\begingroup
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\def\ixrad{\mathord{\vcenter{\hbox{\Large\(\surd\)}}}}
\def\ixangle#1#2#3{%
  \makebox[1.95em][r]{\(#1\)}%
  \makebox[1.45em][r]{\(#2\)}%
  \makebox[3.10em][r]{\(#3\)}}
\def\ixobsCount#1#2{\makebox[.8em][r]{#1}\enspace\makebox[2.6em][c]{#2}}
\def\ixobs#1#2#3#4#5#6#7#8#9{%
  #1 & \(\left\{\begin{array}{@{}l@{\enspace}l@{}}
  \text{Direct}&\ixangle{#2}{#3}{#4}\\
  \text{Reflectirt}&\ixangle{#5}{#6}{#7}
  \end{array}\right.\) &
  \begin{tabular}{@{}l@{}}#8\\#9\end{tabular}}

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 32}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

{\small
\setlength{\arraycolsep}{.85em}
\[
\begin{array}{r||r|r||r|r}
\smash{\raisebox{-.7ex}{Stern}}&
\multicolumn{2}{c||}{\text{\normalsize\textls[100]{Göttingen.}}}&
\multicolumn{2}{c}{\text{\normalsize\textls[100]{Altona.}}}\\
&\text{Coll. F.}&\text{Gewicht}&\text{Coll. F.}&\text{Gewicht}\\
\hline
24&3''{,}93&10{,}91&1''{,}21&12{,}00\\
25&3{,}88&12{,}00&0{,}83&12{,}00\\
26&3{,}54&12{,}00&0{,}76&12{,}00\\
27&4{,}44&4{,}00&1{,}97&7{,}50\\
28&3{,}27&10{,}91&0{,}95&12{,}00\\
29&3{,}89&6{,}00&1{,}15&12{,}00\\
30&4{,}54&10{,}91&1{,}70&12{,}00\\
31&4{,}52&10{,}91&1{,}73&12{,}00\\
32&3{,}26&12{,}00&1{,}13&12{,}00\\
33&3{,}49&10{,}91&1{,}11&10{,}91\\
34&4{,}58&12{,}00&1{,}66&12{,}00\\
35&3{,}61&10{,}00&1{,}37&10{,}00\\
36&4{,}33&12{,}00&1{,}34&10{,}00\\
37&3{,}97&12{,}00&1{,}91&10{,}91\\
38&3{,}52&12{,}00&1{,}56&10{,}00\\
39&4{,}16&3{,}00&1{,}45&8{,}00\\
40&5{,}04&4{,}80&1{,}02&6{,}00\\
41&3{,}46&4{,}80&1{,}75&10{,}00\\
42&3{,}84&4{,}00&2{,}45&8{,}89\\
43&4{,}40&4{,}00&1{,}01&10{,}00
\end{array}
\]
\par
}

Die Mittelwerthe sind folgende:
\begin{center}
\begin{tabular}{@{}l@{\qquad}r@{\enspace}l@{}}
Collimationsfehler in Göttingen & \(3''{,}75\) & mit dem Gewicht \(455{,}17\)\\
Collimationsfehler in Altona & \(1{,}40\) & mit dem Gewicht \(432{,}18\).
\end{tabular}
\end{center}

Die Realität der Veränderung des Collimationsfehlers ist offenbar, und
es leidet keinen Zweifel, dass dieselbe auf dem obwohl mit aller möglichen
Vorsicht geleiteten Transport eingetreten ist.

\begin{center}\textbf{4.}\end{center}

Obgleich man sich bei dem für den Breitenunterschied gefundenen
Resultate vollkommen beruhigen kann, so ist es doch wenigstens in theoretischer
Rücksicht nicht überflüssig zu bemerken, dass die im 1. Art. angewandte
Combination der Beobachtungen noch nicht die möglich vortheilhafteste ist,
insofern nicht an jedem Ort jeder Stern in der einen Lage des Sectors eben so
oft beobachtet ist, wie in der andern. In der That hat die Bestimmung der
wahren Zenithdistanz in Göttingen durch die Formel \(\tfrac12(a+a')\) das Gewicht
\(\dfrac{4\alpha\alpha'}{\alpha+\alpha'}\); wäre nun der Collimationsfehler in Göttingen genau
bekannt und \(=f\),
so würde die Bestimmung der wahren Zenithdistanz daselbst durch die Formel
\[
\frac{\alpha(a+f)+\alpha'(a'-f)}{\alpha+\alpha'}
\]

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{III.\quad RESULTATE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 33}\par\medskip

\noindent das Gewicht \(\alpha+\alpha'=\dfrac{4\alpha\alpha'}{\alpha+\alpha'}+
\dfrac{(\alpha-\alpha')^2}{\alpha+\alpha'}\) haben, d.\ i. ein grösseres als nach der
andern Methode, so oft \(\alpha\) und \(\alpha'\) ungleich sind. Eben so verhält es sich mit
der wahren Zenithdistanz in Altona, und auf diese Art würden selbst einseitige
Beobachtungen (wie die von Nro. 5) einen, wenn auch nur geringen,
Beitrag zur Vergrösserung der Genauigkeit geben. Nun sind zwar die Collimationsfehler
an beiden Plätzen nicht mit \textls[100]{absoluter} Schärfe bekannt: allein
man überzeugt sich leicht, dass die Anwendung der für dieselben gefundenen
Mittelwerthe das Gewicht nur ganz unbedeutend vermindert.

\begin{center}\textbf{5.}\end{center}

Will man jedoch ein reines, den Forderungen der strengen Theorie ganz
Genüge leistendes Resultat erhalten, so muss man die Bestimmung des
Breitenunterschiedes, der Collimationsfehler und der wahren Zenithdistanzen der
einzelnen Sterne an dem einen Ort als Ein Problem behandeln, wo diese
unbekannten Grössen (in unserm Fall 46 an der Zahl) aus den sämmtlichen
durch sie bestimmten beobachteten Grössen (171) durch eben so viele
Gleichungen abgeleitet werden müssen, indem diese nach den Vorschriften der
Wahrscheinlichkeitsrechnung combinirt werden. Setzt man die Collimationsfehler
in Göttingen und Altona \(=f\) und \(g\), den Breitenunterschied \(=h\), die
wahre Zenithdistanz eines Sterns in Göttingen \(=k\), so hat man aus den
Beobachtungen dieses Sterns die vier Gleichungen mit den Gewichten \(\alpha,\alpha',\beta,\beta'\):
\[
\begin{aligned}
a&=k-f\\
a'&=k+f\\
b&=k-g-h\\
b'&=k+g-h.
\end{aligned}
\]

Es ist kaum nöthig zu erinnern, dass es zur Erleichterung der Rechnung
vortheilhafter ist, anstatt jener unbekannten Grössen, die noch erforderlichen
Correctionen einzuführen, welche an die schon sehr nahe bestimmten Werthe
anzubringen sind; lassen wir die Zeichen \(f^0,g^0,h^0,k^0\) diese genäherten Werthe
bedeuten, so mag man annehmen
\[
k^0=\frac{\alpha(a+f^0)+\alpha'(a'-f^0)+\beta(b+g^0+h^0)+\beta'(b'-g^0+h^0)}
{\alpha+\alpha'+\beta+\beta'}.
\]

Bei Befolgung jener Vorschrift (welche man bei Anwendung der Methode
\par\smallskip
\noindent\textbf{IX.}\hfill 5\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 34}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

\noindent der kleinsten Quadrate auf nur etwas zusammengesetzte Fälle niemals aus
den Augen setzen sollte) und dem Gebrauch einer schicklichen \textls[100]{indirecten}
Auflösungsmethode verwandelt sich eine Arbeit, die ohne jene und bei
directer Elimination unerträglich weitläuftig ausfällt, in ein leichtes Spiel.

\begin{center}\textbf{6.}\end{center}

Der Erfolg dieser Rechnung, welche ausführlich herzusetzen unnöthig
wäre, ist, dass die frühern Bestimmungen gar keine merkliche Correction
erhalten. Es findet sich die Verbesserung des Breitenunterschiedes \(=-0''{,}014\),
die Verbesserung des Collimationsfehlers in Göttingen \(=+0''{,}012\), die
Verbesserung des Collimationsfehlers in Altona \(=-0''{,}014\); folglich die neuen
Bestimmungen
\begin{center}
\begin{tabular}{@{}l@{\quad}r@{\enspace}c@{\enspace}l@{}}
Breitenunterschied & \(2^\circ0'56''{,}51\), & Gewicht & \(=217{,}67\)\\
Collimationsfehler in Göttingen & \(3{,}76\) & » & \(\phantom{=}457{,}03\)\\
Collimationsfehler in Altona & \(1{,}39\) & » & \(\phantom{=}437{,}64\).
\end{tabular}
\end{center}

Die Veränderungen der nach der Vorschrift des vorhergehenden Artikels
zum Grunde gelegten wahren Zenithdistanzen der einzelnen Sterne in Göttingen
sind gleichfalls fast alle unter \(0''{,}01\). Die sich ergebenden Werthe hier
aufzuführen, wäre überflüssig, da es dieselben sind, aus welchen die oben
mitgetheilten Declinationen der Sterne unter Voraussetzung der Polhöhe des
Beobachtungsplatzes \(51^\circ31'47''{,}92\) abgeleitet sind. Dagegen setzen wir die
Unterschiede hier her, welche nach Substitution der gefundenen Werthe in den
171 Gleichungen übrig bleiben.

{\small
\[
\begin{array}{@{}c|c||c|c||c|c||c|c@{}}
\text{Stern}&\text{Unterschied}&\text{Stern}&\text{Unterschied}&
\text{Stern}&\text{Unterschied}&\text{Stern}&\text{Unterschied}\\[.8ex]
1&+0''{,}07&5&+0''{,}03&9&-0''{,}06&13&+0''{,}87\\
&+0{,}09&&-0{,}03&&-0{,}09&&+0{,}30\\
&-0{,}26&&\text{—}&&-0{,}23&&-1{,}35\\
&+0{,}13&&-0{,}03&&+0{,}97&&-0{,}04\\
2&+0{,}56&6&+0{,}62&10&-0{,}71&14&+0{,}40\\
&-0{,}08&&+0{,}03&&-0{,}25&&+0{,}21\\
&-0{,}12&&-1{,}95&&+0{,}70&&-0{,}29\\
&-0{,}53&&-0{,}02&&+0{,}44&&-0{,}48\\
3&+0{,}48&7&-0{,}52&11&+0{,}12&15&-0{,}04\\
&+0{,}34&&+0{,}16&&-1{,}03&&+0{,}19\\
&-0{,}70&&-0{,}08&&+0{,}72&&-0{,}04\\
&-0{,}18&&+0{,}52&&+0{,}71&&-0{,}11\\
4&-0{,}35&8&-0{,}56&12&+0{,}52&16&-0{,}07\\
&-0{,}35&&+0{,}12&&-0{,}87&&-0{,}60\\
&+0{,}79&&+0{,}76&&+0{,}80&&-0{,}05\\
&-0{,}17&&-0{,}23&&-0{,}24&&+0{,}72
\end{array}
\]
\par
}

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{III.\quad RESULTATE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 35}\par\medskip

{\small
\[
\begin{array}{@{}c|c||c|c||c|c||c|c@{}}
\text{Stern}&\text{Unterschied}&\text{Stern}&\text{Unterschied}&
\text{Stern}&\text{Unterschied}&\text{Stern}&\text{Unterschied}\\[.8ex]
17&-0''{,}06&24&-0''{,}17&31&-0''{,}41&38&+0''{,}30\\
&-0{,}52&&+0{,}18&&+1{,}11&&-0{,}19\\
&+0{,}96&&+0{,}16&&-0{,}59&&-0{,}24\\
&-0{,}35&&-0{,}20&&+0{,}09&&+0{,}11\\
18&-0{,}23&25&-0{,}03&32&+0{,}14&39&+0{,}90\\
&-0{,}49&&+0{,}22&&-0{,}87&&+1{,}71\\
&+1{,}09&&+0{,}46&&+0{,}63&&-0{,}82\\
&-0{,}34&&-0{,}67&&+0{,}11&&-0{,}69\\
19&+0{,}32&26&+0{,}90&33&+0{,}19&40&-1{,}81\\
&-0{,}36&&+0{,}46&&-0{,}35&&+0{,}75\\
&+0{,}10&&-0{,}06&&+0{,}41&&+0{,}60\\
&+0{,}08&&-1{,}32&&-0{,}16&&-0{,}14\\
20&-0{,}06&27&-0{,}14&34&-0{,}48&41&+0{,}39\\
&-0{,}26&&+1{,}22&&+1{,}17&&-0{,}21\\
&+0{,}66&&-0{,}71&&-0{,}62&&-0{,}38\\
&-0{,}44&&+0{,}46&&-0{,}07&&+0{,}35\\
21&-0{,}22&28&+0{,}46&35&-0{,}08&42&+0{,}09\\
&-0{,}85&&-0{,}53&&-0{,}37&&+0{,}25\\
&+0{,}63&&+0{,}52&&+0{,}25&&-1{,}02\\
&+0{,}37&&-0{,}36&&+0{,}21&&+1{,}11\\
22&+0{,}77&29&-0{,}80&36&-0{,}14&43&-0{,}42\\
&-0{,}55&&-0{,}53&&+1{,}02&&+0{,}86\\
&-1{,}55&&+0{,}58&&-0{,}47&&+0{,}29\\
&+1{,}60&&+0{,}10&&-0{,}58&&-0{,}47\\
23&-0{,}80&30&-0{,}83&37&+0{,}11&&\\
&+0{,}67&&+0{,}74&&+0{,}54&&\\
&-0{,}03&&-0{,}21&&-0{,}93&&\\
&+0{,}03&&+0{,}42&&+0{,}11&&
\end{array}
\]
\par
}

\begin{center}\textbf{7.}\end{center}

Die Summe der Producte aus den Quadraten dieser 171 Unterschiede in
die entsprechende Anzahl der Beobachtungen findet sich \(=292{,}8249\). Nach
dem bereits angeführten Lehrsatz (Theoria Comb. Observ. Art. 38) hat man
als genäherten Werth des mittlern Fehlers einer einfachen Beobachtung die
Quadratwurzel aus dem Bruch zu betrachten, dessen Zähler jene Summe, und
dessen Nenner der Überschuss der Anzahl der verglichenen Beobachtungsdata
über die Anzahl der nach der Methode der kleinsten Quadrate daraus
abgeleiteten unbekannten Grössen ist, in unserm Falle \(171-46=125\). Es findet
sich hieraus jener mittlere Fehler \(=1''{,}5308\), wenig von dem im 2. Art.
gefundenen verschieden. Der mittlere in dem Endresultate für den
Breitenunterschied zu befürchtende Fehler würde demnach sein
\[
=\frac{1''{,}5308}{\surd 217{,}67}=0''{,}1038.
\]
\par\vfill
\noindent\hfill \(5^{*}\)\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 36}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

\begin{center}\textbf{8.}\end{center}

Bei den bisherigen Rechnungen ist vorausgesetzt, dass alle den verschiedenen
Beobachtungen anhängenden Fehler als völlig unabhängig von einander
oder als rein zufällig betrachtet werden können. Diese Voraussetzung aber
ist offenbar nicht ganz richtig, indem alle \(\alpha\) Beobachtungen, welche zu der
Bestimmung eines \(a\) concurrirt haben, nach der Natur des Instruments sich
auf einen und denselben Theilungspunkt beziehen, und also ausser den
eigentlichen rein zufälligen Beobachtungsfehlern noch den Fehler der Theilung bei
diesem Punkte involviren. Dasselbe gilt von \(a'\), \(b\) und \(b'\). Die
Theilungsfehler sind ihrerseits unbekannte Grössen, die in Beziehung auf die einzelnen
171 Beobachtungsresultate auch als rein zufällig und von einander unabhängig
betrachtet werden mögen, da man die Fälle, wo verschiedene derselben sich
auf einerlei Theilungspunkt bezogen haben, ihrer geringen Anzahl wegen
ignoriren kann. Die Berücksichtigung dieses Umstandes macht nun eine
Modification obiger Rechnungen nothwendig, obwohl am Ende in praktischer
Rücksicht die Resultate gar nicht geändert werden.

Bezeichnet man den eigentlichen mittlern Beobachtungsfehler, der nur
von zufälligen Ursachen mit Ausschluss der Theilungsfehler herrührt, mit \(m\),
und den mittlern Theilungsfehler mit \(\mu\), so wird der vollständige mittlere
Beobachtungsfehler \(=\surd(mm+\mu\mu)\) zu setzen sein, und der mittlere Fehler eines
Mittels aus \(\alpha\) Beobachtungen, die sich auf einerlei Theilungspunkt beziehen,
\[
=\ixrad\left(\frac{mm}{\alpha}+\mu\mu\right),
\]
\noindent oder wenn wir \(\mu\mu=mm\theta\) setzen,
\[
=m\ixrad\left(\frac1\alpha+\theta\right).
\]

Insofern wir also das Gewicht einer Beobachtung, \textls[100]{ohne Theilungsfehler},
zur Einheit annehmen, wird das Gewicht von \(a\) nunmehro
\[
=\frac{\alpha}{1+\alpha\theta}
\]
\noindent sein, und eben so die Gewichte von \(a'\), \(b\), \(b'\) resp.
\[
=\frac{\alpha'}{1+\alpha'\theta},\qquad
\frac{\beta}{1+\beta\theta},\qquad
\frac{\beta'}{1+\beta'\theta}.
\]
Bei der erstern Combinationsmethode wird man daher das Gewicht des
\par

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{III.\quad RESULTATE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 37}\par\medskip

\noindent Resultats für den Breitenunterschied aus den Beobachtungen eines Sterns,
wenn man den vorigen Ausdruck
\[
\frac4{\dfrac1\alpha+\dfrac1{\alpha'}+\dfrac1\beta+\dfrac1{\beta'}}=p
\]
\noindent setzt, jetzt
\[
=\frac p{1+p\theta}
\]
\noindent zu setzen, und nach Maassgabe dieser Gewichte aus den 42 Bestimmungen
das Mittel zu nehmen haben. Bei der zweiten Combinationsmethode hingegen
hat man nur jeder der 171 Gleichungen ein Gewicht beizulegen, welches
durch eine der Formeln \(\dfrac{\alpha}{1+\alpha\theta}\) u.\ s.\ w. bestimmt wird.

Offenbar kann eine Veränderung des Endresultats selbst sowohl, als des
mittlern in demselben zu befürchtenden Fehlers nur dadurch eintreten, dass
die neuen Gewichte den frühern nicht proportional sind. Bei der vorigen
Methode waren nur die Resultate der zahlreichern Beobachtungsreihen etwas
zu viel bevorzugt; die Berücksichtigung der Theilungsfehler bringt ihre
Gewichte der Gleichheit näher, desto mehr, je grösser die Theilungsfehler
vorausgesetzt werden, so dass bei Beobachtungen mit einem Instrumente, wo die
Theilungsfehler die eigentlichen Beobachtungsfehler sehr weit überwögen, man
sich nur begnügen könnte, alle Bestimmungen als gleich zuverlässig zu
betrachten.

\begin{center}\textbf{9.}\end{center}

Die angezeigten Methoden haben also gar keine Schwierigkeit, sobald nur
der Coefficient \(\theta\) bekannt ist. Man kann zu einer genäherten Kenntniss desselben,
auf welche es hier begreiflich nur ankommt, auf einem indirecten
Wege gelangen.

Wir bemerken zuvörderst, dass die Beobachtungen selbst ein Mittel darbieten,
den eigentlichen mittlern Beobachtungsfehler \(m\) mit sehr grosser
Zuverlässigkeit zu bestimmen. In der That macht sich derselbe unabhängig von
dem Theilungsfehler in den Unterschieden der \textls[100]{einzelnen} Werthe, aus denen
jedes \(a\) (oder \(a'\), \(b\), \(b'\)) das Mittel ist, von einander oder von diesem Mittel,
bemerkbar, und wenn \(\alpha\) sehr gross wäre, so würde die Summe der Quadrate
dieser Unterschiede der einzelnen Werthe von \(a\) vom Mittel als eine ge-
\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 38}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

\noindent näherte Bestimmung von \((\alpha-1)mm\) anzusehen sein. Eine solche einzelne
Bestimmung kann nun zwar in unserm Fall, wo \(\alpha\) nie grösser als 7 ist, von
dem richtigen Werthe sehr abweichen; allein die Summe aller 171 partiellen
Summen (für alle \(a\), \(a'\), \(b\), \(b'\) und für alle Sterne) muss nach den Grundsätzen
der Wahrscheinlichkeitsrechnung von
\[
(\Sigma(\alpha-1)+\Sigma(\alpha'-1)+\Sigma(\beta-1)+\Sigma(\beta'-1))mm,
\]
\noindent in unserm Fall von \(728mm\), wenig verschieden sein. Wir haben jene Summe
der 171 partiellen Summen
\[
=844{,}50
\]
\noindent gefunden, woraus sich für \(m\) der sehr zuverlässige Werth
\[
=1''{,}0770
\]
\noindent ergibt, bedeutend kleiner als der im 2. und 7. Artikel gefundene. Es bestätigt
sich also die Einwirkung der Theilungsfehler vollkommen, um derenwillen
die früher herausgebrachten Zahlen kein reines Resultat geben konnten.

\begin{center}\textbf{10.}\end{center}

In Ermangelung einer directen Kenntniss des mittlern Theilungsfehlers
kann man nun \(\theta\) auf eine indirecte Art so bestimmen, dass beim Gebrauch
der ersten Methode, nach dem Verfahren des Art. 2, oder beim Gebrauch
der zweiten Methode nach dem Verfahren des Art. 7, der mittlere Fehler
einer Beobachtung, deren Gewicht als Einheit angenommen war, wiederum
dem gefundenen Werthe von \(m\) gleich wird.

Es hat indessen nicht belohnend genug geschienen, solche Versuche so
lange zu wiederholen, bis eine vollkommene Übereinstimmung erreicht wäre.
Vielmehr schien es hinreichend, nachdem durch anderweitige Betrachtungen
erkannt war, dass der letzte Werth von \(\theta\) nur wenig von \(0{,}2\) verschieden
ausfallen könnte, diesen Werth bloss der ersten Combinationsmethode unterzulegen,
woraus sich dann ergeben hat
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{}}
Breitenunterschied & \(=2^\circ0'56''{,}50\)\\
Gewicht dieser Bestimmung & \(=104{,}29\)\\
\multicolumn{2}{@{}l@{}}{Mittlerer Fehler einer Beobachtung, deren Gewicht die Einheit,}
\end{tabular}
\end{center}
\[
=1''{,}131
\]

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{III.\quad RESULTATE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 39}\par\medskip

\noindent und daher der mittlere in obigem Endresultate zu befürchtende Fehler
\[
=0''{,}1108.
\]

Die Anwendung der zweiten Combinationsmethode, mit demselben Werthe
von \(\theta\), würde vermuthlich eine noch nähere Übereinstimmung mit obigem
Werthe von \(m\) hervorgebracht, das Endresultat für den Breitenunterschied
vielleicht um \(0''{,}01\) vermindert, das Gewicht dieser Bestimmung gewiss etwas
weniges vergrössert haben; es wurde aber der Mühe nicht werth gehalten,
deshalb diese Rechnung von neuem durchzuführen. Man kann sich also an
den gefundenen Breitenunterschied \(2^\circ5'56''50\) halten, und dessen Fehler als
wahrscheinlich zwischen den Grenzen \(\pm0''{,}07\) enthalten ansehen.

\begin{center}\textbf{11.}\end{center}

Wenn wir den obigen Werth von \(\theta\) beibehalten, so ergibt sich der mittlere
Theilungsfehler \(=m\surd\theta=0''{,}48\), daher der sogenannte wahrscheinliche
Theilungsfehler der einzelnen Punkte \(=0''{,}32\) gesetzt werden mag. Offenbar
bezieht sich dies aber nur auf die unregelmässigen Theilungsfehler, oder auf
die Abweichungen der einzelnen Punkte von einer fingirten, sich diesen so
genau wie möglich anschliessenden gleichförmigen Theilung, deren
\textls[100]{absolute} Richtigkeit hiebei eigentlich gar nicht in Frage kommen konnte.
Oder mit andern Worten, das gefundene Resultat für den Breitenunterschied mit
der ihm beigelegten Genauigkeit bezieht sich, streng genommen, nur auf mittlere
Sectorgrade, und bleibt von der absoluten Richtigkeit derselben abhängig.
Dem Astronomen bietet das Instrument gar kein selbstständiges Mittel dar,
\textls[100]{diese} zu prüfen. Wenn man indessen erwägt, dass die Endpunkte des Bogens
von dem Künstler mit äusserster Sorgfalt niedergelegt sind, und dass hier nur
von einem kleinen Theile des ganzen Bogens die Rede ist, so wird man
zugeben müssen, dass die Unsicherheit des gefundenen Breitenunterschiedes aus
dieser Quelle nur um ein sehr Geringes vergrössert werden kann. Einige
Controlle für die absolute Richtigkeit der Theilung geben übrigens auch die
von mir am \textsc{Reichenbach}schen Meridiankreise beobachteten Zenithdistanzen
derselben 43 Sterne, deren Unterschiede von den am Sector beobachteten, bei
einer Anordnung nach den Declinationen, keine Spur von Regelmässigkeit
zeigen.

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 40}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

\begin{center}\textbf{12.}\end{center}

Der Platz des Mittelpunkts des Sectors in Göttingen war \(1{,}060\) Toisen
nördlich und \(7{,}595\) Toisen östlich vom Centrum der Axe des \textsc{Reichenbach}schen
Meridiankreises; in Altona hingegen war der Mittelpunkt des Sectors \(13{,}511\)
Toisen südlich und \(2{,}578\) westlich vom Mittelpunkt des dortigen
Meridiankreises. Die Reduction des Breitenunterschiedes der Sectorplätze auf den der
Meridiankreise ist daher für Göttingen \(0''{,}07\) und für Altona \(0''{,}85\), und folglich
der Breitenunterschied der Sternwarten von Göttingen und Altona in
Beziehung auf die Plätze der \textsc{Reichenbach}schen Meridiankreise
\[
=2^\circ0'57''{,}42.
\]

\begin{center}\textbf{13.}\end{center}

Die absolute Polhöhe, welche den oben gegebenen aus den Zenithdistanzen
abgeleiteten Declinationen der Sterne zum Grunde gelegt ist, beruht auf 89
Beobachtungen des Nordsterns, am \textsc{Reichenbach}schen Meridiankreise, in beiden
Culminationen, direct und von einer Wasserfläche reflectirt. Da die
Beobachtungen von 1824, welche den grössten Theil ausmachen, bisher noch nicht
bekannt gemacht sind, so stelle ich hier sämmtliche Beobachtungen zusammen,
und bemerke nur, dass meistens die directe Einstellung beim Antritt an den
zweiten, vierten (mittelsten) und sechsten Faden, die Einstellung des
reflectirten Bildes hingegen beim Antritt an den ersten, dritten, fünften und
siebenten Faden gemacht ist. Von diesen auf die Culminationszeit reducirten
Zenithdistanzen ist hier das Mittel angegeben, welches bloss von der
Refraction nach \textsc{Bessel}s Tafeln befreit ist, also Collimationsfehler und Wirkung
der Biegung des Fernrohrs noch einschliesst.

\begin{center}
\textls[100]{Zenithdistanzen des Nordsterns.}\par\smallskip
1820.\quad Kreis in Osten.\par\smallskip
\GaussNewcommand{\arraystretch}{1.12}%
\begin{tabular}{@{}r@{\enspace}l|l@{}}
\ixobs{Mai 13. Untere Culm.}{319^\circ}{50'}{20''{,}73}{220}{5}{3{,}94}{\ixobsCount{3}{Beob.}}{\ixobsCount{4}{»}}\\[.6ex]
\ixobs{13. Obere Culm.}{323}{8}{41{,}51}{216}{46}{44{,}31}{\ixobsCount{1}{»}}{\ixobsCount{1}{»}}
\end{tabular}
\end{center}

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{III.\quad RESULTATE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 41}\par\medskip

\begin{center}
1824.\quad Kreis in Osten.\par\smallskip
\GaussNewcommand{\arraystretch}{1.18}%
\begin{tabular}{@{}r@{\enspace}l|l@{}}
\ixobs{Apr, 20. Obere Culm.}{323^\circ}{7'}{52''{,}62}{216}{48}{54{,}93}{\ixobsCount{1}{Beob.}}{\ixobsCount{2}{»}}\\[.7ex]
\ixobs{21. Untere Culm.}{319}{52}{30{,}27}{220}{4}{19{,}32}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{21. Obere Culm.}{323}{7}{54{,}16}{216}{48}{54{,}21}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{25. Untere Culm.}{319}{52}{30{,}03}{220}{4}{21{,}10}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{27. Obere Culm.}{323}{7}{55{,}70}{216}{48}{52{,}93}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{28. Obere Culm.}{323}{7}{55{,}40}{216}{48}{52{,}22}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{29. Untere Culm.}{319}{52}{29{,}17}{220}{4}{21{,}34}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{Mai 1. Untere Culm.}{319}{52}{28{,}59}{220}{4}{22{,}62}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{1. Obere Culm.}{323}{7}{57{,}22}{216}{48}{51{,}66}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\
\multicolumn{2}{@{}c|}{\rule{0pt}{3.3ex}Kreis in Westen.}&\\[.5ex]
\ixobs{Mai 2. Untere Culm.}{40^\circ}{4'}{20''{,}00}{139}{52}{27{,}15}{\ixobsCount{3}{Beob.}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{8. Obere Culm.}{36}{48}{49{,}32}{143}{7}{57{,}63}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{9. Untere Culm.}{40}{4}{22{,}93}{139}{52}{25{,}68}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}
\end{tabular}
\end{center}

Die Änderungen der Declination des Nordsterns ergeben sich aus \textsc{Bessel}s
Tafeln wie folgt:
\par\smallskip
\noindent\textbf{IX.}\hfill 6\hspace{.12\textwidth}\par
\par
\endgroup

\clearpage
\noindent\makebox[10mm][l]{42}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\par
1820 von der untern Culmination des 13. Mai an gerechnet:
\begin{center}Mai 13.\quad Obere Culm.\ $-0''{,}10$;\end{center}
1824 von der obern Culmination des 20. April an gerechnet:
\[
\begin{array}{rl|r}
\text{Apr.}&21.\ \text{U. C.}&-0''{,}13\\
&21.\ \text{O. C.}&-0{,}26\\
&25.\ \text{U. C.}&-1{,}29\\
&27.\ \text{O. C.}&-2{,}04\\
&28.\ \text{O. C.}&-2{,}32\\
&29.\ \text{U. C.}&-2{,}45\\
\text{Mai}&1.\ \text{U. C.}&-2{,}93\\
&1.\ \text{O. C.}&-3{,}03\\
&2.\ \text{U. C.}&-3{,}14\\
&8.\ \text{O. C.}&-4{,}64\\
&9.\ \text{U. C.}&-4{,}77
\end{array}
\]
\begin{center}14.\end{center}
Bezeichnet man die Biegung des Fernrohrs, oder die Veränderung der Lage der auf die Ebene des getheilten Kreises projicirten optischen Axe gegen die Eintheilung, vermöge der Einwirkung der Schwere auf sämmtliche verbundene Bestandtheile des Instruments, bei horizontaler Lage der optischen Axe durch $f$, bei verticaler durch $g$, und setzt voraus, dass diese Biegung der Schwerkraft proportional ist (was bei der äusserst geringen Grösse der ganzen Wirkung unbedenklich scheint), so wird bei der Neigung der optischen Axe $z$ die Biegung durch $f\sin z+g\cos z$ ausgedrückt werden, so verstanden, dass wenn der Collimationsfehler $=e$ und die abgelesene Zenithdistanz $=z$ ist, die wahre Zenithdistanz
\[
=z-e+f\sin(z-e)+g\cos(z-e)
\]
sein wird. Wäre das Fernrohr vollkommen symmetrisch, so würde $g$ ganz wegfallen; allein da keine menschliche materielle Arbeit absolut vollkommen ist, und überdies die vollkommene Symmetrie schon durch die Balancirgewichte gewissermaassen gestört wird, so scheint es durchaus nicht ungereimt, die Möglichkeit eines ein oder ein Paar Zehntheile einer Secunde betragenden

\clearpage
\noindent\mbox{}\hfill III.\quad RESULTATE.\hfill 43\par
\noindent Werthes von $g$ zuzugeben, und wenn einmal die Rechnung auf einzelne Zehntheile oder gar Hunderttheile der Secunde genau geführt wird, so würde es inconsequent sein, die Berücksichtigung des zweiten Theils der Biegung, insofern sie möglich ist, zu unterlassen.
\begin{center}15.\end{center}
Das Complement des halben Unterschiedes der direct und durch Reflexion gemessenen Zenithdistanz zu $90^\circ$ gibt die Zenithdistanz vom Collimationsfehler und von dem ersten Theile der Biegung befreit, also bloss noch den zweiten Theil der Biegung enthaltend, und zwar mit entgegengesetztem Zeichen, [je] nachdem der Kreis in Osten oder Westen ist. Offenbar bezieht sich diese Zenithdistanz auf die Verticale an der Stelle, wo die optische Axe das Wassergefäss trifft, welche, für beide Culminationen des Nordsterns unmerklich verschieden, um $0''{,}05$ nördlicher ist als die Axe des Kreises. Diese Combination ist unserm Zweck auch insofern angemessener, als man der Voraussetzung der Unveränderlichkeit des Collimationsfehlers während der ganzen Dauer der Beobachtungen von 1824 ausweicht. Das Gewicht jener Bestimmung wird, wenn man die Anzahl der directen Beobachtungen $=\alpha$, die der Reflexionsbeobachtungen $=\beta$ setzt, $=\dfrac{4\alpha\beta}{\alpha+\beta}$, insofern man die Beobachtungsfehler als rein zufällig und von einander unabhängig betrachtet.
\begin{center}16.\end{center}
Bezeichnen wir nun mit
\begin{quote}
\begin{tabular}{@{}l@{\quad}p{.84\textwidth}@{}}
$\varphi$&die Polhöhe an dem Platz des Wassergefässes\\
$\delta$&die Declination des Nordsterns in der untern Culmination des 13. Mai 1820\\
$\delta'$&die Declination in der obern Culmination des 20. April 1824,
\end{tabular}
\end{quote}
so geben uns die Beobachtungen folgende Bestimmungen:
\begin{center}
\begin{tabular}{lllcll}
\multicolumn{6}{l}{für $\delta+\varphi-0{,}765g$}\\
\quad1820&Mai 13&$\ldots\,\ldotp$&$139^\circ52'38''{,}40$&Gewicht&$6{,}86$\\
\multicolumn{6}{l}{für $\delta-\varphi+0{,}800g$}\\
\quad1820&Mai 13&$\ldots\,\ldotp$&$36^\circ49'\phantom0 1''{,}50$&Gewicht&$2{,}00$
\end{tabular}
\end{center}
\noindent\hfill $6^*$\par

\clearpage
\noindent\makebox[10mm][l]{44}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\par
\begin{center}
\begin{tabular}{rrrc rr r c r}
\multicolumn{9}{l}{für $\delta'+\varphi-0{,}765g$}\\
1824&Apr.&21&$\ldots\,\ldotp$&$139^\circ$&$54'$&$5''{,}61$&Gewicht&$6{,}86$\\
&&25&$\ldots\,\ldotp$&139&54&$5{,}76$&»&$6{,}86$\\
&&29&$\ldots\,\ldotp$&139&54&$6{,}36$&»&$6{,}86$\\
&Mai&1&$\ldots\,\ldotp$&139&54&$5{,}91$&»&$6{,}86$\\
\multicolumn{9}{l}{für $\delta'-\varphi+0{,}800g$}\\
1824&Apr.&20&$\ldots\,\ldotp$&$36^\circ$&$50'$&$31''{,}15$&Gewicht&$2{,}67$\\
&&21&$\ldots\,\ldotp$&36&50&$30{,}29$&»&$6{,}86$\\
&&27&$\ldots\,\ldotp$&36&50&$30{,}65$&»&$6{,}86$\\
&&28&$\ldots\,\ldotp$&36&50&$30{,}73$&»&$6{,}86$\\
&Mai&1&$\ldots\,\ldotp$&36&50&$30{,}25$&»&$6{,}86$\\
\multicolumn{9}{l}{für $\delta'+\varphi+0{,}765g$}\\
1824&Mai&2&$\ldots\,\ldotp$&$139^\circ$&$54'$&$6''{,}71$&Gewicht&$6{,}86$\\
&&9&$\ldots\,\ldotp$&139&54&$6{,}15$&»&$6{,}86$\\
\multicolumn{9}{l}{für $\delta'-\varphi-0{,}800g$}\\
1824&Mai&8&$\ldots\,\ldotp$&$36^\circ$&$50'$&$30''{,}48$&Gewicht&$6{,}86$.
\end{tabular}
\end{center}
Wir erhalten demnach zur Bestimmung der vier unbekannten Grössen $\delta$, $\delta'$, $\varphi$, $g$ die sechs Gleichungen
\[
\begin{array}{rclrrrcr}
\delta+\varphi-0{,}765g&=&139^\circ&52'&38''{,}40&&\text{Gewicht}&6{,}86\\
\delta-\varphi+0{,}800g&=&36&49&1{,}50&&\text{»}&2{,}00\\
\delta'+\varphi-0{,}765g&=&139&54&5{,}91&&\text{»}&27{,}43\\
\delta'-\varphi+0{,}800g&=&36&50&30{,}54&&\text{»}&30{,}10\\
\delta'+\varphi+0{,}765g&=&139&54&6{,}43&&\text{»}&13{,}71\\
\delta'-\varphi-0{,}800g&=&36&50&30{,}48&&\text{»}&6{,}86.
\end{array}
\]
woraus sich durch die Methode der kleinsten Quadrate\textsuperscript{*)} folgende Werthe ergeben:
\[
\begin{array}{rcrrr}
\delta&=&88^\circ&20'&50''{,}33\\
\delta'&=&88&22&18{,}28\\
\varphi&=&51&31&47{,}90\\
g&=&\multicolumn{3}{r}{+\ 0{,}17.}
\end{array}
\]
Das Gewicht der Bestimmung von $\varphi$ wird hiebei $=60{,}8$.
\par\noindent\rule{.25\textwidth}{.4pt}\par
{\footnotesize *) Hier etwas bequemer nach dem Verfahren im Supplem.\ Theor.\ Comb.\ Observ.\par}

\clearpage
\noindent\mbox{}\hfill III.\quad RESULTATE.\hfill 45\par
Um für die Genauigkeit der Beobachtungen einigermaassen einen Maassstab zu haben, substituiren wir diese Werthe in den vierzehn Gleichungen, aus welchen die vorigen sechs zusammengezogen waren; es bleiben dann folgende Fehler übrig:
\begin{center}
\begin{tabular}{r|c}
Fehler&Gewicht der Gleichung\\\hline
$-0''{,}30$&$6{,}86$\\
$+1{,}07$&$2{,}00$\\
$+0{,}44$&$6{,}86$\\
$+0{,}29$&$6{,}86$\\
$-0{,}31$&$6{,}86$\\
$+0{,}14$&$6{,}86$\\
$-0{,}63$&$2{,}67$\\
$+0{,}23$&$6{,}86$\\
$-0{,}13$&$6{,}86$\\
$-0{,}21$&$6{,}86$\\
$+0{,}27$&$6{,}86$\\
$-0{,}40$&$6{,}86$\\
$+0{,}16$&$6{,}86$\\
$-0{,}24$&$6{,}86$
\end{tabular}
\end{center}
Die Summe der Producte der Quadrate dieser Fehler in die Gewichte wird $=9{,}6154$; also ein genäherter Werth für den mittlern Fehler einer Beobachtung
\[
=\sqrt{\frac{9{,}6154}{10}}=0''{,}981.
\]
Der mittlere in dem Endresultat für die Polhöhe zu befürchtende Fehler, so weit er von unregelmässig wirkenden Ursachen herrührt, ist demnach
\[
=\frac{0''{,}981}{\sqrt{60{,}8}}=0''{,}126.
\]
Etwas muss aber die Unsicherheit des Resultats allerdings grösser sein, da die Voraussetzung, dass sämmtliche Beobachtungsfehler ohne Ordnung von einander unabhängig sind, nicht ganz richtig ist. Bei gleichnamigen Beobach-

\clearpage
\noindent\makebox[10mm][l]{46}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\par
\noindent tungen zu einer Culmination, und bei den gleichnamigen Culminationen an mehrern Tagen liegt nemlich nahe dasselbe Ablesungsresultat zum Grunde, und obgleich, bei der Ablesung durch Verniers, fast immer andere Theilstriche sprechend werden, deren unregelmässige Theilungsfehler also bei unserm Verfahren in den mittlern Fehler einer Beobachtung $0''{,}981$ mit eingeschlossen sind, so ist doch natürlich, dass in den verschiedenen Gegenden des Limbus gewisse ungleiche Durchschnittsfehler vorherrschen müssen. Jedenfalls sind aber dieselben sehr klein. Im Jahre 1826 habe ich mit vier vortrefflichen Mikroskopen von \textsc{Repsold} 30 Theilstriche von 12 zu 12 Grad mit äusserster Sorgfalt geprüft, wobei jeder Theilstrich fast 200 mal, in abgeänderten Combinationen, eingestellt wurde. Das Resultat ist, dass das Mittel der Fehler von zwei diametral entgegengesetzten Theilstrichen, $A$ und $A+180^\circ$, so weit noch einige Regelmässigkeit zu erkennen ist, durch die Formel
\[
-1''{,}23\cos(2A-28^\circ28')-0''{,}22\cos(4A-47^\circ56')
\]
möglichst nahe dargestellt wird, dass die dann übrig bleibenden Fehler als regellos erscheinen, und die Quadratwurzel aus dem Mittel ihrer Quadrate $=0''{,}32$ wird. Ich hatte mir vorgesetzt, diese Prüfung auf die doppelte Anzahl der Theilstriche auszudehnen; allein bei der Geringfügigkeit der sich ergebenden Resultate scheint diese Untersuchung den grossen dazu erforderlichen Zeitaufwand nicht zu verdienen. Es bedarf keiner Erinnerung, dass der erste Theil des regelmässigen Fehlers $-1''{,}23\cos(2A-28^\circ28')$ von selbst wegfällt, wenn, wie bei obigen Beobachtungen immer geschehen ist, alle vier Verniers abgelesen werden. Er enthält hingegen eine reelle Verbesserung, falls man die Theilung nur an zwei gegenüberliegenden Stellen abliest, wie ich gegenwärtig immer thue, seitdem ich mich mit bedeutendem Gewinn für die Feinheit der Ablesung statt der Verniers zweier \textsc{Repsold}scher Mikroskope bediene.
\begin{center}17.\end{center}
Zieht man vor, $g=0$ vorauszusetzen, so fällt die Polhöhe um $0''{,}07$ kleiner aus, und das Gewicht dieser Bestimmung wird $=84{,}1$. Anderweitige, an einem andern Orte anzuführende Beobachtungen scheinen übrigens den obigen

\clearpage
\noindent\mbox{}\hfill III.\quad RESULTATE.\hfill 47\par
\noindent Werth von $g$, dem Zeichen und auch sehr nahe der Grösse nach, zu bestätigen, reichen aber noch nicht hin, über einen so delicaten Gegenstand zu entscheiden.

Den Coefficienten $f$ kann man aus vorliegenden Beobachtungen nicht bestimmen, ohne die Unveränderlichkeit des Collimationsfehlers während der Beobachtungen von 1824 vorauszusetzen. Erlaubt man sich diese Voraussetzung, so hat man 28 Gleichungen, deren gehörige Behandlung
\[
\begin{array}{rcll}
\varphi&=&51^\circ31'47''{,}89&\text{mit dem Gewicht }60{,}9\\
f&=&\phantom{51^\circ31'}+\ 0{,}76&\\
g&=&\phantom{51^\circ31'}+\ 0{,}23&
\end{array}
\]
gibt. Da man gegenwärtig, durch Einstellen des Fernrohrs auf den Nadirpunkt, den Collimationsfehler jede Stunde mit bewundernswürdiger Genauigkeit ohne Umlegen bestimmen kann\textsuperscript{*)}, so behalte ich mir weitere Prüfung dieses Gegenstandes vor.
\begin{center}18.\end{center}
Mit Vorbehalt der durch künftige weitere Untersuchungen noch auszumittelnden Correction, die wohl schwerlich eine halbe Secunde erreichen kann, setze ich daher die Polhöhe
\begin{center}
\begin{tabular}{p{.72\textwidth}r}
in Göttingen&\\
\quad für den Platz des Wassergefässes bei den Nordsternbeobachtungen&$51^\circ31'47''{,}90$\\
\quad für den Platz des \textsc{Reichenbach}schen Meridiankreises&$47{,}85$\\
\quad für den Platz des Zenithsectors&$47{,}92$\\
\multicolumn{2}{p{.94\textwidth}}{\quad\quad (welche letztere zur Reduction der Declinationen der Zenithalsterne zum Grunde gelegt ist)}\\
in Altona&\\
\quad für den Platz des Zenithsectors&$53^\circ32'44''{,}42$\\
\quad für den Platz des Meridiankreises&$45{,}27$.
\end{tabular}
\end{center}
\par\noindent\rule{.25\textwidth}{.4pt}\par
{\footnotesize *) Ich bediene mich dieses unschätzbaren Mittels, dessen Ausführbarkeit \textsc{Bohnenberger} zuerst gezeigt hat, seit zwei Jahren beständig.\par}

\clearpage
\noindent\makebox[10mm][l]{48}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\par
\begin{center}19.\end{center}
Nach der trigonometrischen Verbindung der Sternwarten von Göttingen und Altona liegt letztere
\[
\begin{array}{rl}
115163{,}725&\text{Toisen nördlich}\\
7{,}211&\text{Toisen westlich}
\end{array}
\]
von jener. Diese Zahlen beziehen sich auf die Plätze der Meridiankreise; sie gründen sich auf den Werth der Dreiecksseite Hamburg-Hohenhorn $13841{,}815$ Toisen, und diese auf die von Hrn.\ Prof.\ \textsc{Schumacher} in Holstein im Jahr 1820 gemessene Basis. Da jedoch die Vergleichung der dabei gebrauchten Messstangen mit der Normaltoise noch nicht \textls[150]{definitiv} vollendet ist, so wird obige Entfernung in Zukunft noch in demselben Verhältniss abzuändern sein, wie die Basis selbst, welche Veränderung aber jedenfalls nur sehr gering sein kann. Der mittlere Breitengrad zwischen beiden Sternwarten ergibt sich danach
\[
=57127{,}2\text{ Toisen},
\]
merklich grösser als man nach den mittlern Werthen der in Frankreich und England gemessenen Grade hätte erwarten sollen.
\begin{center}20.\end{center}
Die hannoversche Gradmessung liefert also einen neuen Beitrag zur Bestätigung der nicht mehr zu bezweifelnden Wahrheit, dass die Oberfläche der Erde keine ganz regelmässige Gestalt hat. Von dieser Unregelmässigkeit haben bereits die Anomalien bei den Theilen der französischen und der englischen Gradmessung Beweise gegeben, noch stärkere die Anomalien bei den Polhöhen mehrerer Örter in Italien. Bei der hannoverschen Gradmessung findet sich ausser der Anomalie zwischen Göttingen und Altona eine noch beträchtlich stärkere bei einem zwischenliegenden Dreieckspunkte, dem Brocken. Wenn man meine Dreiecke als auf der Oberfläche eines elliptischen Sphäroids liegend, dessen Dimensionen die von \textsc{Walbeck} aus der Gesammtheit der bisherigen Gradmessungen abgeleiteten sind, und welches nach unserer besten gegenwärtigen Kenntniss sich am vollkommensten an die wirkliche Gestalt

\clearpage
\noindent\mbox{}\hfill III.\quad RESULTATE.\hfill 49\par
\noindent\textls[150]{im Ganzen} anschliesst (Abplattung $\dfrac1{302{,}78}$, der dreihundertsechzigste Theil des Erdmeridians $=57009{,}758$ Toisen), berechnet, und dabei von der Polhöhe von Göttingen $=51^\circ31'47''{,}85$ ausgeht, so findet sich die Breite
\[
\begin{array}{lcrrr}
\text{des Brockens}&=&51^\circ&48'&1''{,}85\\
\text{von Altona}&=&53&32&50{,}79.
\end{array}
\]
Während nun die astronomischen Beobachtungen die Polhöhe von Altona $5''{,}52$ \textls[150]{kleiner} gegeben haben, geben die von Hrn.\ von \textsc{Zach} auf dem Brocken angestellten Beobachtungen die Polhöhe dieses Punktes $10\text{—}11''$ \textls[150]{grösser}\textsuperscript{*)}, ein Unterschied, von dem doch jedenfalls nur ein kleiner Theil dem Instrumente und den in der Rechnung gebrauchten Declinationen zur Last fallen kann. Die Vergleichung des Breitenunterschiedes zwischen Altona und dem Brocken mit der Krümmung, welche dem sich der Erde im Ganzen am besten anschliessenden Sphäroid entspricht, würde daher eine Abweichung von $16''$ geben.

Nach unserm Dafürhalten betrachtet man diesen Gegenstand aus einem falschen Gesichtspunkte, wenn man bei solchen Erscheinungen immer nur von Localablenkungen der Lothlinie spricht, und sie also gleichsam nur als einzelne Ausnahmen ansieht. Was wir im geometrischen Sinn Oberfläche der Erde nennen, ist nichts anderes als diejenige Fläche, welche überall die Richtung der Schwere senkrecht schneidet, und von der die Oberfläche des Weltmeers einen Theil ausmacht. Die Richtung der Schwere an jedem Punkte wird aber durch die Gestalt des festen Theils der Erde und seine ungleiche Dichtigkeit bestimmt, und an der äussern Rinde der Erde, von der allein wir etwas wissen, zeigt sich diese Gestalt und Dichtigkeit als höchst unregelmässig; die Unregelmässigkeit der Dichtigkeit mag sich leicht noch ziemlich tief unter die äussere Rinde erstrecken, und entzieht sich ganz unsern Berechnungen, zu welchen fast alle Data fehlen. Die geometrische Oberfläche ist das Product der Gesammtwirkung dieser ungleich vertheilten Elemente, und anstatt vorkommende unzweideutige Beweise der Unregelmässigkeit befremdend zu finden, scheint es eher zu bewundern, dass sie nicht noch grösser ist.
\par\noindent\rule{.25\textwidth}{.4pt}\par
{\footnotesize *) Monatl.\ Corresp.\ B.\ X.\ S.\ 203. An einem Platze, der etwa $0''{,}5$ südlicher liegt, als der Dreieckspunkt, fand dieser geschickte Beobachter aus 188 Beobachtungen von $\alpha$ Aquilae $51^\circ48'12''{,}12$. Aus Sonnenbeobachtungen fand er $51^\circ48'11''{,}17$.\par}
\noindent IX.\hfill 7\par

\clearpage
\noindent\makebox[10mm][l]{50}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\par
\noindent Wären die astronomischen Beobachtungen einer zehn- oder hundertmal grössern Genauigkeit fähig, als sie gegenwärtig haben, so würden sie diese Unregelmässigkeit ohne Zweifel überall nachweisen.

Bei dieser Lage der Sache hindert aber noch nichts, die Erde im Ganzen als ein elliptisches Revolutionssphäroid zu betrachten, von dem die wirkliche (geometrische) Oberfläche überall bald in stärkern, bald in schwächern, bald in kürzern, bald in längern Undulationen abweicht. Wäre es möglich, die ganze Erde mit Einem trigonometrischen Netze gleichsam zu umspinnen, und die gegenseitige Lage aller Punkte dadurch zu berechnen, so würde das idealische Revolutionssphäroid dasjenige sein, auf welchem berechnet die Richtungen der Verticalen die möglich beste Übereinstimmung mit den astronomischen Beobachtungen gäben. Wenn man gleich von diesem unerreichbaren Ideale immer weit entfernt bleiben wird, so leidet es doch keinen Zweifel, dass die künftigen Jahrhunderte die mathematische Kenntniss der Erdfigur sehr viel werden weiter bringen können. Die Vervielfältigung der Gradmessungen ist aber eigentlich nur der Anfang dazu, woraus nur einzelne Resultate für eine kleine Anzahl in isolirten Linien liegender Punkte hervorgehen: wie viel ergiebiger wird aber die Ausbeute sein, wenn diejenigen trigonometrischen Operationen, welche mit ausgesuchten Hülfsmitteln in verschiedenen Ländern ausgeführt sind, in Verknüpfung kommen und sich zu Einem grossen System abrunden. Vielleicht ist die Aussicht nicht chimärisch, dass einst alle Sternwarten von Europa trigonometrisch unter einander verbunden sein werden, da schon jetzt solche Verbindungen von Schottland bis zum adriatischen Meere und von Formentera bis Fünen vorhanden, wenn gleich bisher nur theilweise öffentlich bekannt gemacht sind. Möchte nur dieser letzte Umstand, mehr als bisher geschehen, beachtet, und kostbare Materialien, die der wissenschaftlichen Welt angehören sollten, dieser nicht entzogen, oder gar der Gefahr des Untergangs preisgegeben werden!
\begin{center}21.\end{center}
Ein nicht uninteressantes Resultat gibt noch die Vergleichung der aus den Sectorbeobachtungen hervorgegangenen Sterndeclinationen mit ältern Bestimmungen, wo solche vorhanden sind. Von unsern 43 Sternen finden sich

\clearpage
\noindent\mbox{}\hfill III.\quad RESULTATE.\hfill 51\par
\noindent 27 in \textsc{Piazzi}s und 13 in \textsc{Bessel}s \textsc{Bradley}schem Catalog. Hier folgt die Vergleichung unserer Bestimmungen (1827) mit \raisebox{.3ex}{.}den \textsc{Bradley}schen (1755) und \textsc{Piazzi}schen (1800), nach \textsc{Bessel}s neuer Bestimmung der Präcession reducirt; positive Zeichen bedeuten eine nördlichere Stellung aus unserer Bestimmung.
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|l|r|r||r|l|r|r}
\multicolumn{2}{c|}{Bezeichnung}&\textsc{Bradley}&\textsc{Piazzi}&\multicolumn{2}{c|}{Bezeichnung}&\textsc{Bradley}&\textsc{Piazzi}\\\cline{1-4}\cline{5-8}
1&24 Canum&$+0''{,}2$&$+1''{,}1$&17&P.\ 15.39&—&$-0''{,}7$\\
2&83 Ursae&$-1{,}5$&$-2{,}0$&25&$\theta$ Draconis&$+23''{,}5$&$+8{,}6$\\
3&$\eta$ Ursae&$-2{,}4$&$-2{,}3$&27&P.\ 16.33&—&$-2{,}6$\\
4&86 Ursae&$-5{,}4$&$-0{,}8$&28&P.\ 16.56&—&$-2{,}6$\\
6&P.\ 13.289&—&$-1{,}3$&32&16 Draconis&$+1{,}2$&$-3{,}7$\\
7&13 Bootis&$+1{,}4$&$+2{,}4$&36&P.\ 16.253&—&$-2{,}1$\\
8&$\varkappa$ Bootis sq.&$-2{,}9$&$-2{,}2$&37&P.\ 16.291&—&$+10{,}3$\\
9&P.\ 14.56&—&$-0{,}4$&38&P.\ 16.310&—&$-4{,}9$\\
10&$\theta$ Bootis&$-30{,}6$&$-10{,}8$&39&P.\ 17.20&—&$-3{,}0$\\
11&P.\ 14.131&—&$+7{,}4$&40&P.\ 17.38&—&$-2{,}9$\\
12&P.\ 14.164&—&$+0{,}1$&41&74 Herculis&$+1{,}7$&$+0{,}7$\\
13&39 Bootis med.&$+4{,}8$&$+2{,}7$&42&P.\ 17.120&—&$-2{,}1$\\
14&P.\ 14.235&—&$-5{,}0$&43&$\beta$ Draconis&$-0{,}5$&$-1{,}5$\\
15&44 Bootis med.&$+1{,}9$&$+1{,}1$&&&&
\end{tabular}}
\end{center}
\vspace{14mm}
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\noindent\hfill $7^*$\par

\begingroup
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}

\par\clearpage

\vspace*{.19\textheight}
\begin{center}
{\large IV.}\par\medskip
{\Large BREITENBESTIMMUNG\\DER STERNWARTE SEEBERG.}
\end{center}

Gleichzeitig mit meinen Beobachtungen in Göttingen und Altona wurden
dieselben Sterne auf meine Aufforderung auch von Hrn. \textsc{Hansen}, Director der
Sternwarte Seeberg bei Gotha, an dem dortigen \textsc{Ertel}schen zweifussigen
Meridiankreise beobachtet. Der sich daraus ergebende Breitenunterschied zwischen
dieser und der Göttinger Sternwarte erhält ein noch erhöhtes Interesse durch
den Umstand, dass erstere vermittelst einiger unter Leitung des Herrn
Generallieutenants \textsc{von Müffling} gemessener Dreiecke mit dem hannoverschen
Dreieckssystem verbunden ist.

Der Kreis wurde während der Beobachtungen einigemale umgelegt, allein
die Bestimmung des Collimationsfehlers wurde unabhängig davon jeden Tag,
und meistens jeden Tag zweimal, durch Einstellung auf den Nadirpunkt gemacht,
welches schon oben erwähnte Verfahren Hr. \textsc{Hansen} im Herbst 1826
auf hiesiger Sternwarte praktisch kennen gelernt hatte. Die Ablesung geschah
nicht mit Verniers, sondern mit Mikroskopen. Folgende Übersicht enthält
die Hauptresultate dieser Beobachtungen, indem die erste Columne die
Bezeichnung des Sterns, die zweite die Lage des Kreises, die dritte die Anzahl
der Beobachtungen, die vierte die von mir auf den Anfang des Jahrs 1827
reducirte Zenithdistanz (nördliche mit positivem Zeichen), die fünfte die Breite,
welche aus den oben S.~9 mitgetheilten Declinationen sich ergibt, darstellt.

\par\clearpage
\noindent\makebox[12mm][l]{}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDES ETC.\quad IV. BREITENBESTIMMUNG VON SEEBERG.}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 53}\par\medskip

{\small
\setlength{\arraycolsep}{3.2pt}
\GaussNewcommand{\arraystretch}{1.06}
\[
\begin{array}{@{}r|c|c|r@{\;}r@{\;}r|r||r|c|c|r@{\;}r@{\;}r|r@{}}
1&\text{Ost}&5&-1^\circ&1'&53''{,}14&50^\circ56'4''{,}76&
16&\text{Ost}&5&-1^\circ&42'&19''{,}87&50^\circ56'6''{,}55\\
&\text{West}&4&&&52{,}80&4{,}42&&\text{West}&5&&&17{,}05&3{,}73\\
2&\text{Ost}&5&+4&37&29{,}41&5{,}57&17&\text{Ost}&5&+0&38&48{,}22&5{,}50\\
&\text{West}&6&&&30{,}86&4{,}12&&\text{West}&5&&&48{,}79&4{,}93\\
3&\text{Ost}&5&-0&45&19{,}00&5{,}20&18&\text{Ost}&5&+1&38&59{,}63&6{,}24\\
&\text{West}&7&&&17{,}70&3{,}90&&\text{West}&6&&&61{,}51&4{,}36\\
4&\text{Ost}&6&+3&38&50{,}38&5{,}17&19&\text{West}&2&+3&41&30{,}38&4{,}49\\
&\text{West}&6&&&51{,}05&4{,}50&20&\text{Ost}&1&+3&33&50{,}19&4{,}11\\
5&\text{Ost}&6&+4&29&54{,}35&4{,}87&&\text{West}&1&&&47{,}87&6{,}43\\
&\text{West}&6&&&54{,}30&4{,}92&21&\text{Ost}&1&+1&58&31{,}74&5{,}35\\
6&\text{Ost}&6&-4&20&26{,}87&6{,}01&&\text{West}&1&&&32{,}90&4{,}19\\
&\text{West}&4&&&25{,}92&5{,}06&22&\text{Ost}&1&-4&39&61{,}37&6{,}07\\
7&\text{Ost}&6&-0&39&22{,}12&5{,}56&&\text{West}&1&&&58{,}90&3{,}60\\
&\text{West}&4&&&20{,}70&4{,}14&23&\text{Ost}&1&+5&24&21{,}09&5{,}91\\
8&\text{Ost}&5&+1&40&1{,}41&6{,}06&&\text{West}&1&&&22{,}88&4{,}12\\
&\text{West}&4&&&3{,}24&4{,}23&24&\text{West}&1&-0&33&26{,}54&5{,}95\\
9&\text{Ost}&5&+5&17&29{,}69&6{,}82&25&\text{West}&1&+8&5&40{,}64&6{,}50\\
&\text{West}&4&&&33{,}72&2{,}79&26&\text{West}&1&-0&17&51{,}91&5{,}03\\
10&\text{Ost}&5&+1&43&6{,}51&5{,}54&27&\text{West}&1&-4&35&46{,}53&3{,}57\\
&\text{West}&5&&&8{,}63&3{,}42&28&\text{West}&1&+2&44&9{,}48&3{,}93\\
11&\text{Ost}&5&+2&43&27{,}76&5{,}26&29&\text{West}&1&+1&31&5{,}78&5{,}28\\
&\text{West}&4&&&28{,}89&4{,}13&30&\text{West}&2&+4&40&0{,}22&4{,}51\\
12&\text{Ost}&5&+2&2&48{,}89&6{,}77&31&\text{West}&1&-4&57&58{,}28&4{,}13\\
&\text{West}&3&&&50{,}29&5{,}37&32&\text{West}&1&+2&18&59{,}76&3{,}88\\
13&\text{Ost}&5&-1&29&56{,}73&6{,}19&33&\text{West}&1&-0&39&51{,}61&5{,}28\\
&\text{West}&5&&&56{,}64&6{,}10&34&\text{West}&1&+6&9&34{,}85&2{,}94\\
14&\text{Ost}&5&-0&35&42{,}51&5{,}00&35&\text{West}&1&-3&59&15{,}56&4{,}09\\
&\text{West}&3&&&42{,}84&5{,}33&36&\text{West}&2&-4&6&42{,}83&4{,}84\\
15&\text{Ost}&5&-2&36&14{,}46&6{,}93&37&\text{West}&1&+6&0&36{,}97&5{,}38\\
&\text{West}&4&&&12{,}88&5{,}35&38&\text{West}&1&-1&53&16{,}75&3{,}84
\end{array}
\]
\par
}

Diese sechzig Resultate für die Breite haben nun freilich ungleiche
Zuverlässigkeit; allein um die ihnen beizulegenden Gewichte ohne Willkür
angeben zu können, müsste das Verhältniss des mittlern eigentlichen
Beobachtungsfehlers zum mittlern Theilungsfehler bekannt sein; ist dies Verhältniss
wie \(1\) zu \(\surd\theta\), so wird, wenn man die geringe den Declinationen noch
anhängende Unsicherheit nicht beachtet,
\[
\frac n{1+n\theta}
\]
\noindent das Gewicht einer auf \(n\) Beobachtungen, die sich auf einerlei Theilstrich
beziehen, beruhenden Bestimmung sein.

Nimmt man statt dieses Gewichts schlechthin \(n\) an, so wird das Mittel
aus den 206 Beobachtungen
\[
=50^\circ56'5''{,}16.
\]

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 54}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

Inzwischen lassen die Beobachtungen erkennen, dass die Theilungsfehler
vergleichungsweise beträchtlich grösser sein müssen, als an dem \textsc{Ramsden}schen
Zenithsector, während die eigentlichen Beobachtungsfehler eher noch etwas
kleiner sein mögen. Bei jenem Verfahren werden also die auf einer grössern
Anzahl von Beobachtungen beruhenden Bestimmungen vor denen, welchen nur
eine oder zwei zum Grunde liegen, viel zu sehr bevorzugt.

Sobald man aber den Einfluss der Theilungsfehler berücksichtigen will,
darf auch nicht unbeachtet bleiben, dass die jedesmalige Bestimmung des
Collimationsfehlers einen constanten, von den Fehlern der dabei sprechenden
Theilstriche abhängenden Fehler involvirt. Es ist aber klar, dass derselbe auf
die Polhöhe in entgegengesetztem Sinn wirkt, je nachdem der Kreis östlich
oder westlich sich befindet. Man wird daher die auf die verschiedenen Lagen
des Kreises sich beziehenden Beobachtungen von einander trennen, aus jeder
Reihe, mit Anwendung des Gewichts \(\dfrac n{1+n\theta}\) für jede Bestimmung, das Mittel
berechnen, und zuletzt aus diesen beiden Mitteln das einfache arithmetische
Mittel nehmen müssen.

In Ermangelung einer bestimmten Kenntniss von \(\theta\), ist diese Rechnung
in den drei Hypothesen \(\theta=0\), \(\theta=1\), \(\theta=\infty\) geführt, woraus sich für die
Polhöhe ergeben hat:
\begin{center}
\GaussNewcommand{\arraystretch}{1.18}%
\begin{tabular}{c|c|c|c}
&\(\theta=0\)&\(\theta=1\)&\(\theta=\infty\)\\
\hline
Kreis Ost & \(50^\circ56'5''{,}75\) & \(50^\circ56'5''{,}69\) & \(50^\circ56'5''{,}71\)\\
Kreis West & \hfill \(4{,}62\) & \hfill \(4{,}65\) & \hfill \(4{,}65\)\\
\hline
Polhöhe & \(50\enspace56\enspace5{,}18\) & \(50\enspace56\enspace5{,}17\) & \(50\enspace56\enspace5{,}18\)
\end{tabular}
\end{center}

Man sieht also, dass die Berücksichtigung der strengern Grundsätze das
erste Resultat gar nicht merklich ändert, und dass man sich an die Zahl
\(50^\circ56'5''{,}17\) halten kann.

Bei diesen Rechnungen ist auf die Biegung des Fernrohrs noch keine
Rücksicht genommen. Nach Hrn. \textsc{Hansen}s Angabe ist dieselbe im Horizont
\(=1''{,}00\), und zwar von der beobachteten Zenithdistanz abzuziehen, oder nach
unserer Bezeichnung \(f=-1''{,}00\). Man sieht, dass bei Berücksichtigung dieser
Biegung die Polhöhe aus den nördlich vom Zenith culminirenden Sternen
etwas grösser, aus den südlichen kleiner ausfallen, und, weil jene etwas über-
\par

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\textbf{IV.\quad BREITENBESTIMMUNG DER STERNWARTE SEEBERG.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 55}\par\medskip

\noindent wiegen, das Mittelresultat um \(0''{,}02\) vergrössert werden wird. Der zweite Theil
der Biegung, oder die Biegung bei verticaler Stellung, kann, da alle hier
vorkommenden Zenithdistanzen nur klein sind, als eine constante Veränderung
des Collimationsfehlers betrachtet werden, und wird also bei unserm Verfahren
gerade eben so, wie die Theilungsfehler der bei der Bestimmung von jenem
sprechenden Theilstriche, von selbst eliminirt.

Wir haben demnach als Definitivwerth für die Polhöhe aus diesen Beobachtungen
\[
50^\circ56'5''{,}19.
\]

Die erwähnte trigonometrische Verbindung der beiden Sternwarten, nach
den oben angeführten Dimensionen des Erdsphäroids berechnet, gibt den
Breitenunterschied
\[
35'41''{,}86,
\]
\noindent also mit der oben bestimmten Polhöhe von Göttingen die der Seeberger
Sternwarte
\[
=50^\circ56'5''{,}99.
\]

Diese bezieht sich auf den Dreieckspunkt, nemlich das Centrum der Axe
des Mittagsfernrohrs; das Centrum der Axe des Meridiankreises liegt \(1{,}168\)
Toisen, oder im Bogen \(0''{,}07\) südlicher; die Polhöhe des letztern Punktes ist
also, aus Göttingen durch die trigonometrische Verbindung abgeleitet,
\[
=50^\circ56'5''{,}92
\]
\noindent oder \(0''{,}73\) grösser, als aus den astronomischen Beobachtungen.

Für den Längenunterschied folgt übrigens aus der trigonometrischen
Verbindung \(47'9''{,}20\) im Bogen, oder \(3^{\mathrm m}8^{\mathrm s}{,}61\) in Zeit, sehr gut mit unserer
Kenntniss aus astronomischen Beobachtungen übereinstimmend. Endlich folgt aus
jenen Messungen das Azimuth der Dreiecksseite Seeberg---südliches
Meridianzeichen bei Schwabhausen \(4''{,}6\) westlich, welches gleichfalls bei der nicht
unbeträchtlichen Anzahl der Zwischenpunkte, den Verschiedenheiten, die in
den Angaben einiger Winkel der preussischen Messung vorkommen, und der
Ungewissheit, ob der Dreieckspunkt sich genau im Meridian befand, wie eine
gute Übereinstimmung betrachtet werden kann.

\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\par\clearpage

\vspace*{.055\textheight}
\begin{center}{\Large ZUSATZ ZU [ART. 20] S. 48.}\end{center}

\textsc{Walbeck}s Bestimmung der Dimensionen des Erdsphäroids befindet sich
in einer kleinen Abhandlung: \textit{De forma et magnitudine telluris, ex dimensis
arcubus meridiani, definiendis}, wovon aber nur die zwei ersten Bogen im Druck
erschienen sind (Åbo, 1819). \textsc{Walbeck} hat die peruanische, die beiden
ostindischen, die französische, englische und die neuere lappländische Gradmessung
dem Calcül unterworfen und ist meines Wissens bisher der einzige, der
dieses Geschäft nach richtigen willkürfreien Grundsätzen ausgeführt hat.
Inzwischen hat er bei jeder einzelnen Gradmessung nur den ganzen Bogen, oder
die an den Endpunkten beobachteten Polhöhen, in Betracht gezogen, ohne
die bei mehrern vorhandenen Zwischenpunkte zu berücksichtigen, und in der
Rechnung ist er bei der ersten Potenz der Abplattung stehen geblieben.

Ich habe deshalb den durch mehrere Arbeiten bereits vortheilhaft
bekannten Hrn. Dr. \textsc{Schmidt} unlängst zu einer neuen Berechnung dieser
sämmtlichen Gradmessungen veranlasst, welche er während des Abdrucks der letzten
Bogen gegenwärtiger Schrift vollendet hat. Er hat dabei sowohl die höhern
Potenzen der Abplattung, als die an allen Zwischenpunkten beobachteten
Polhöhen mit berücksichtigt, auch die hannoversche Gradmessung hinzugezogen,
und, nach dem oben S.~50 angedeuteten Princip, dasjenige Ellipsoid bestimmt,
auf welchem die astronomisch beobachteten Polhöhen, um mit den
geodätischen Messungen in vollkommene Übereinstimmung zu kommen, der
möglich geringsten Abänderung bedürfen, d.\ i. wo die Summe der Quadrate der
hiezu erforderlichen Abänderungen ein Minimum wird. Das Resultat dieser
Rechnung ist:
\par

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\textbf{BESTIMMUNG DES BREITENUNTERSCHIEDES ETC.\quad ZUSATZ.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 57}\par\medskip

\begin{center}
\begin{tabular}{@{}l@{\quad}l@{}}
\makebox[.62\linewidth][s]{Abplattung\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}
& \(\dfrac1{298{,}39}\)\\
\makebox[.62\linewidth][s]{Dreihundertsechzigster Theil des Erdmeridians\hfill .}
& \(57010{,}35\) Toisen.
\end{tabular}
\end{center}

Die beobachteten Polhöhen an den 25 Punkten der sieben Gradmessungen
und ihre kleinsten zur vollkommenen Übereinstimmung mit den gefundenen
Erddimensionen erforderlichen Abänderungen stellt folgende Übersicht dar:
\[
\GaussNewcommand{\arraystretch}{1.38}
\begin{array}{@{}l@{\quad}|r@{\enspace}r@{\enspace}r|l@{}}
\multicolumn{5}{c}{\textit{Peruanische Messung.}}\\[.3ex]
\text{Tarqui}&-3^\circ&4'&30''{,}83&+2''{,}05\\
\text{Cotchesqui}&+0&2&37{,}83&-2{,}05\\[.8ex]
\multicolumn{5}{c}{\textit{Erste ostindische Messung.}}\\[.3ex]
\text{Trivandeporum}&+11&44&52{,}59&-0{,}48\\
\text{Paudree}&13&19&49{,}02&+0{,}47\\[.8ex]
\multicolumn{5}{c}{\textit{Zweite ostindische Messung.}}\\[.3ex]
\text{Punnae}&8&9&38{,}39&-1{,}43\\
\text{Putchapolliam}&10&59&48{,}93&-1{,}18\\
\text{Dodagoontah}&12&59&59{,}91&+3{,}37\\
\text{Namthabad}&15&6&0{,}64&-0{,}77\\[.8ex]
\multicolumn{5}{c}{\textit{Französische Messung.}}\\[.3ex]
\text{Formentera}&38&39&56{,}11&+3{,}95\\
\text{Montjouy}&41&21&45{,}45&+2{,}81\\
\text{Barcelona}&41&22&47{,}16&+1{,}07\\
\text{Perpignan}&42&41&58{,}01&-3{,}67\\
\text{Carcassonne}&43&12&54{,}31&-0{,}96\\
\text{Evaux}&46&10&42{,}19&-6{,}14\\
\text{Pantheon}&48&50&48{,}94&-0{,}17\\
\text{Dünkirchen}&51&2&8{,}74&+3{,}12\\[.8ex]
\multicolumn{5}{c}{\textit{Englische Messung.}}\\[.3ex]
\text{Dunnose}&50&37&7{,}81&-1{,}73\\
\text{Greenwich}&51&28&39{,}60&+1{,}00\\
\text{Blenheim}&51&50&27{,}50&+3{,}02\\
\text{Arburyhill}&52&13&27{,}79&+1{,}80\\
\text{Clifton}&53&27&31{,}59&-4{,}07
\end{array}
\]
\noindent\textbf{IX.}\hfill 8\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 58}\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\textbf{BESTIMMUNG DES BREITENUNTERSCHIEDES ETC.\quad ZUSATZ.}}\makebox[12mm][r]{}\par\medskip

\[
\GaussNewcommand{\arraystretch}{1.38}
\begin{array}{@{}l@{\quad}|r@{\enspace}r@{\enspace}r|l@{}}
\multicolumn{5}{c}{\textit{Hannoversche Messung.}}\\[.3ex]
\text{Göttingen}&51^\circ&31'&47''{,}85&-2''{,}65\\
\text{Altona}&53&32&45{,}27&+2{,}66\\[.8ex]
\multicolumn{5}{c}{\textit{Schwedische Messung.}}\\[.3ex]
\text{Mallörn}&65&31&31{,}06&+1{,}40\\
\text{Pahtavara}&67&8&51{,}41&-1{,}40
\end{array}
\]

Die Zahlen der letzten Columne sind nun keinesweges wie Fehler der
astronomischen Beobachtungen zu betrachten, sondern sie sind die algebraische
Summe dieser Fehler und der Unregelmässigkeiten der Richtung der Verticale.
Wenn man diese Gesammtabweichungen nach denselben Regeln, wie die
zufälligen Fehler, behandelt, so findet sich die mittlere Abweichung \(3''{,}18\), und
damit der mittlere zu befürchtende Fehler
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{}}
\makebox[.64\linewidth][s]{in dem Nenner der Abplattung\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}
& \(12{,}5\) Einheiten\\
in dem Werthe des dreihundertsechzigsten Theils &\\
\makebox[.64\linewidth][r]{des Erdmeridians} & \(5{,}0\) Toisen.
\end{tabular}
\end{center}

Den sogenannten wahrscheinlichen Fehler mag man also auf 8 Einheiten
bei dem Nenner der Abplattung, und auf 3 Toisen bei dem mittlern
Breitengrade schätzen, und diese Fixirung unserer Begriffe über den Grad der
Genauigkeit, welchen man der Bestimmung der Dimensionen des Erdsphäroids
durch alle bisherigen Breitengradmessungen zuzuschreiben berechtigt ist, hat
man als ein wichtiges Resultat dieser verdienstlichen, an einem andern Orte
ausführlich bekannt zu machenden Arbeit des Hrn. Dr. \textsc{Schmidt} anzusehen.

\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\par\clearpage

\vspace*{.075\textheight}
\begin{center}{\LARGE A\,N\,Z\,E\,I\,G\,E.}\end{center}
\vspace{.045\textheight}
\begin{center}
\rule{.52\textwidth}{.4pt}\\[-.2ex]
{\small Göttingische gelehrte Anzeigen.\enspace 1828 Juni 16.}\\[-.2ex]
\rule{.52\textwidth}{.4pt}
\end{center}

Bei Vandenhoeck und Ruprecht: \textit{Bestimmung des Breitenunterschiedes
zwischen den Sternwarten von Göttingen und Altona durch Beobachtungen am}
\textsc{Ramsden}\textit{schen Zenithsector, von} \textsc{Carl Friedrich Gauss}.
1828. 84 Seiten in 4.

Die von dem Verf. dieser Schrift während der verflossenen Jahre im
Königreich Hannover ausgeführten Messungen hatten zunächst den Zweck, die
von dem Hrn. Prof. \textsc{Schumacher} in den dänischen Staaten unternommene
Gradmessung um zwei Grad weiter nach Süden auszudehnen. Eine Dreieckskette
von der südlichen Grenze des Königreichs Hannover bis Hamburg wurde
in den Jahren 1821---1823 vollendet und mit dem dänischen Dreieckssystem
verbunden. Um daraus ein selbstständiges Resultat als Gradmessung ziehen
zu können, war noch die astronomische Bestimmung der Krümmung des ganzen
Meridianbogens erforderlich, welche jedoch, wegen der in den folgenden
Jahren auf höhern Befehl unternommenen Erweiterung des Dreieckssystems
zum Anschluss an die \textsc{Krayenhoff}schen Dreiecke, bis zum Jahr 1827
ausgesetzt bleiben musste. Da die Bekanntmachung der trigonometrischen Arbeiten
aus mehrern hier nicht anzuführenden Gründen einem grössern Werke
vorbehalten bleibt, so hat der Hofr. \textsc{Gauss} Anlass genommen, jenen
astronomischen Theil der Gradmessung jetzt sogleich als ein für sich bestehendes
Werk herauszugeben, damit das Endresultat sofort den übrigen Gradmessungen
beigefügt und benutzt werden könne.

Vortheilhafter liegende Endpunkte, als diejenigen, welche sich hier von
selbst darboten, hätte man sich gar nicht wünschen können. Es sind die
\par\smallskip
\noindent\hfill \(8^{*}\)\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 60}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{ANZEIGE.}}\makebox[12mm][r]{}\par\medskip

\noindent Sternwarten von Göttingen und Altona, beide mit trefflichen Instrumenten
ausgerüstet, und beide, durch ein in seiner Art einziges Spiel des Zufalls, so
genau in einem und demselben Meridian liegend, dass man, um einen
Unterschied aufzustellen, bestimmte Plätze in den Sternwarten angeben muss: auf
die Mittelpunkte der Axen der \textsc{Reichenbach}schen Meridiankreise bezogen
liegt nemlich die Altonaer Sternwarte nur \(7\tfrac12\) Toisen westlicher.

Wenn gleich die Ausdehnung des Bogens, welcher dem Stück des
Erdmeridians zwischen diesen beiden Sternwarten am Himmel entspricht, schon
aus den absoluten Polhöhen derselben, zu deren Bestimmung die fortgesetzten
Beobachtungen fortwährend neue Beiträge liefern, sich ergibt, so war es doch
von grosser Wichtigkeit, die Bestimmung des Breitenunterschiedes noch auf
eine andere Art, mit einem und demselben Instrument vom ersten Range, zu
erhalten, und der Hofr. \textsc{Gauss} konnte dazu den trefflichen \textsc{Ramsden}schen
Zenithsector benutzen, welcher zu ähnlichen Operationen bei der englischen
Gradmessung angewandt und bekanntlich von \textsc{Mudge} ausführlich beschrieben ist.

Das Werk zerfällt in vier Abschnitte. Im ersten werden die beobachteten
Sterne nachgewiesen. Es ist der eigenthümliche Character der neuern
Beobachtungskunst, dass bei wichtigen Anlässen die Anzahl der Beobachtungen
sehr vervielfältigt wird, um den Einfluss der Unvollkommenheit der Sinne und
der Instrumente (denn absolut vollkommen \textls[100]{kann} keines sein), so wie der
unvermeidlichen von aussen störenden Ursachen, wenn auch nicht wegzuschaffen
(denn das ist unmöglich), aber doch auf einen sehr kleinen Theil seiner
sonstigen Grösse herabzubringen. Dieser Zweck kann aber nur dadurch erreicht
werden, dass man die einzelnen Fehlerquellen bei einer grossen Menge von
Beobachtungen auf vielfach verschiedene Art ins Spiel treten lässt. Daher
können namentlich die unregelmässigen Theilungsfehler eines nicht
wiederholenden Instruments nur durch Beobachtung einer bedeutenden Anzahl von
Sternen mit ungleichen Declinationen zur bestmöglichen Ausgleichung gebracht
werden, und der Vf. wählte deshalb 43 Sterne in schicklichen Lagen zur
Beobachtung aus, von denen manche noch in keinem Sternverzeichnisse vorkommen.

Der zweite Abschnitt hat die Beobachtungen selbst zum Gegenstande, die
in Göttingen vom Anfang Aprils bis zur Mitte des Mai, und nachher in
Altona während des Junius angestellt wurden, und deren Anzahl sich auf 900
\par

\par\clearpage
\noindent\makebox[12mm][l]{}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 61}\par\medskip

\noindent beläuft; sie sind alle einzeln aufgeführt, aber nicht in der ursprünglichen
Gestalt des Tagebuchs, was dem Vf. unnöthig schien und den Umfang des
Werks auf das Doppelte vergrössert haben würde, sondern sogleich nach den
Sternen geordnet, nebst ihren Reductionen auf die mittlere Stellung, für den
Anfang des Jahrs 1827.

Der dritte Abschnitt entwickelt die aus den Beobachtungen sich ergebenden
Resultate. Das Hauptresultat ist der Breitenunterschied zwischen den
beiden Sternwarten, welcher, in Beziehung auf die Plätze der
Meridiankreise, nach mehrfachen von verschiedenen Gesichtspunkten ausgehenden
Combinationen auf \(2^\circ0'57''{,}42\) festgesetzt wird, wobei nur eine wahrscheinliche
Unsicherheit von \(0''{,}07\) zurückbleibt. Merkwürdig ist die aus den Beobachtungen
auf das Evidenteste hervorgehende Veränderung des Collimationsfehlers, welcher
bei den Beobachtungen in Göttingen \(3''{,}76\), bei den Beobachtungen in Altona
\(1''{,}39\) betrug, und diese Veränderung auf dem obwohl auf das Vorsichtigste
geleiteten Transport erlitten haben muss. Diese Thatsache ist besonders
wichtig, um das der ältern lappländischen Gradmessung gebührende Zutrauen zu
würdigen, der man mit Recht die Unterlassung des Umwendens des
Zenithsectors an jedem Beobachtungsplatze zum Vorwurfe gemacht hat, und bei der
die Gleichheit des Collimationsfehlers durch das, was darüber neuerlich in
einer sonst sehr schätzbaren Abhandlung vorgebracht ist, keinesweges
befriedigend gerechtfertigt wird. Man findet hier ferner die Beobachtungen des Vfs.
aus den Jahren 1820 und 1824, welche zur Festsetzung der absoluten
Polhöhe der Göttinger Sternwarte dienen; die Vergleichung des aus der
hannoverschen Gradmessung folgenden Resultats für den Breitengrad mit den
Dimensionen des Erdsphäroids, welche \textsc{Walbeck} 1819 aus sämmtlichen zuverlässigen
frühern Gradmessungen abgeleitet hat; die Ansichten des Vfs. von den
Unregelmässigkeiten der Erdfigur überhaupt; endlich die Vergleichung der aus
gegenwärtigen Beobachtungen folgenden Declinationen der Zenithalsterne mit
den \textsc{Bradley}schen und \textsc{Piazzi}schen Bestimmungen. Merkwürdig ist bei einem
der kleinern Sterne (\textsc{Piazzi} 16. 291) eine Differenz von \(10''{,}3\) mit \textsc{Piazzi}s
Catalog, in welcher man nach den vom Vf. beigebrachten Gründen eine
eigene Bewegung nicht verkennen kann.

Der vierte Abschnitt enthält die Bestimmung der Breite der Sternwarte
Seeberg, aus den Beobachtungen, welche der Vorsteher dieser Sternwarte,
\par
\par
\endgroup

\clearpage
\noindent\makebox[2em][l]{62}\parbox{\dimexpr\linewidth-4em\relax}{\centering\small ANZEIGE.\quad BESTIMMUNG DES BREITENUNTERSCHIEDES ETC.}\hfill\mbox{}\par
\noindent Hr.\ \textsc{Hansen}, nach der mit dem Vf.\ genommenen Abrede gleichzeitig mit diesem an denselben Zenithalsternen mit dem \textsc{Ertel}schen Meridiankreise gemacht hat. Das auf 206 Beobachtungen gegründete Resultat erhält ein noch erhöhtes Interesse durch den Umstand, dass die Seeberger Sternwarte mit dem hannoverschen Dreieckssysteme durch die unter Leitung des Hrn.\ Generallieutenants von \textsc{Müffling} gemessenen Dreiecke in Verbindung ist.

Endlich wird am Schluss noch das Resultat einer auf Veranlassung des Vfs.\ von Hrn.\ Dr.\ \textsc{Schmidt} ausgeführten neuen Berechnung sämmtlicher bisherigen zuverlässigen Gradmessungen mitgetheilt, nach ähnlichen Principien zwar, wie der vorhin erwähnten Arbeit von \textsc{Walbeck} zum Grunde liegen, aber mit schärferer Rechnung, mit Berücksichtigung \textls[150]{sämmtlicher} in den einzelnen Gradmessungen vorkommenden astronomischen Punkte (nicht bloss der Endpunkte), und mit Zuziehung der in gegenwärtigem Werke enthaltenen Resultate der hannoverschen Gradmessung. Man kann diese Bestimmung der Dimensionen des Erdellipsoids als das Zuverlässigste ansehen, was wir bis jetzt aus sämmtlichen Breitengrad-Messungen schliessen können, und es ist interessant, dabei zugleich nach bestimmten Principien unsere Begriffe von dem Grade der Genauigkeit fixirt zu sehen, welcher dadurch bis jetzt erreicht werden kann.
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{14mm}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
{\small
In dem Originaldrucke des Breitenunterschiedes, der auch durch das noch erhaltene \textsc{Gauss}sche Manuscript controllirt werden konnte, fanden sich in den Zahlenangaben einige kleine Ungenauigkeiten, die nur zum Theil berichtigt wurden.

Geändert wurde in dem vorstehenden Abdrucke auf S.\ 9 die Angabe des Originals für
\begin{center}
\par\noindent\begin{tabular}{ccccccl}
die&Declination&des&Sternes&26:&$50^\circ28'13''{,}12$&in $50^\circ38'13''{,}12$\\
»&»&»&»&40:&$56\quad42\quad21{,}84$&» $56\quad52\quad21{,}74$,
\end{tabular}
\end{center}
da sonst die auf S.\ 22 und 27 mitgetheilten Beobachtungswerthe für diese Sterne mit den nach der Ausgleichung übrig bleibenden Fehlern auf S.\ 35 nicht in Übereinstimmung sind.

In dem II.\ Capitel, den Beobachtungen, sind einigemale kleine Änderungen von 1 bis 2 Hundertstel Secunden in den Endwerthen vorgenommen, um diese mit den Beobachtungswerthen und den Reductionen in Übereinstimmung zu bringen; Voraussetzung war dabei, dass die in die spätere Rechnung eingehenden mittlern Endwerthe hierdurch nicht geändert wurden. Unverbessert mussten die folgenden Stellen bleiben:
\par\noindent\begin{tabular}{@{}p{.065\linewidth}p{.91\linewidth}@{}}
S.\ 21&Bei Stern 25 ($\theta$ Draconis), Altona. Limbus West. Juni 16, folgt aus dem Beobachtungswerthe und den beiden Reductionen der Endwerth um $1''$ grösser, als angegeben ist.\\
S.\ 22&Bei Stern 26, Altona. Limbus Ost. Juni 27, ergibt sich aus dem Beobachtungswerthe und den Reductionen für den Endwerth $\ldots\ 34''{,}98$ anstatt $\ldots\ 34''{,}89$. Der letztere Werth ist jedoch bei der Mittelbildung benutzt worden.\\
S.\ 26&Bei Stern 36, Göttingen. Limbus West, ist das Mittel der Endwerthe $\ldots\ 21''{,}14$, für die Rechnung ist der angegebene Werth $\ldots\ 21''{,}13$ verwendet worden.\\
S.\ 27&Bei Stern 40, Altona. Limbus West. Juni 22, ist der Endwerth, aus dem Beobachtungswerthe und den Reductionen abgeleitet, um $0''{,}10$ grösser, als dort angegeben ist.
\end{tabular}

Beim III.\ Capitel, Resultate, ist geändert worden:
\par\noindent\begin{tabular}{@{}p{.065\linewidth}p{.91\linewidth}@{}}
S.\ 30&der Breitenunterschied aus den Beobachtungen des Sternes 39, für den im Original $2^\circ0'58''{,}51$ steht, in $\ldots\ 58''{,}57$, wie sich aus den Werthen von S.\ 27 ergibt. Der angegebene Werth des Mittels für den Breitenunterschied, S.\ 30, wird dadurch nicht beeinflusst. Das Gewicht des Resultats ist, wie angegeben, $213{,}42$, wofür sich im Original $213{,}41$ findet.\\
S.\ 34&im Art.\ 6, Z.\ 8 v.\ o., die Angabe des Originals für die Verbesserung des Collimationsfehlers in Göttingen: $-0''{,}012$ in $+0''{,}012$, entsprechend den Werthen $3''{,}75$ auf S.\ 32, Z.\ 2 v.\ o., und $3''{,}76$ auf S.\ 34, Z.\ 12 v.\ o. Die Nachrechnung hat die Richtigkeit des $+$ Zeichens bestätigt.
\end{tabular}\par
}

\clearpage
\noindent\makebox[2em][l]{64}\parbox{\dimexpr\linewidth-4em\relax}{\centering\small BEMERKUNGEN.\quad BESTIMMUNG DES BREITENUNTERSCHIEDES ETC.}\hfill\mbox{}\par
{\small
\par\noindent\begin{tabular}{@{}p{.065\linewidth}p{.91\linewidth}@{}}
S.\ 45&in der Tabelle in der Columne für die Fehler
\end{tabular}
\begin{center}
\par\noindent\begin{tabular}{llllll}
der erste&Werth&$-0''{,}31$&des Originals&in&$-0''{,}30$,\\
der letzte&»&$-0{,}23$&»\quad »&»&$-0{,}24$;
\end{tabular}
\end{center}
\begin{quote}
ferner die Summe der Producte der Quadrate der Fehler in die Gewichte, für die im Original zweimal $9{,}6184$ angegeben ist, in $9{,}6154$.
\end{quote}
Nicht geändert ist:
\par\noindent\begin{tabular}{@{}p{.065\linewidth}p{.91\linewidth}@{}}
S.\ 31&bei Stern 9, Altona, das Gewicht des Collimationsfehlers: $4{,}00$, das nach der Anzahl der Beobachtungen auf S.\ 15 gleich $5{,}33$ sein muss, weil mit dem Werthe $4{,}00$ das Endresultat auf S.\ 32 abgeleitet worden ist.
\end{tabular}

Ferner ist zu Art.\ 7, S.\ 35, folgendes zu bemerken. Da sich mit der hier angegebenen Summe der Producte aus den Quadraten der im Art.\ 6 aufgeführten Unterschiede in die entsprechende Anzahl der Beobachtungen: $292{,}8249$ nicht genau der daraus abgeleitete mittlere Fehler einer Beobachtung: $1''{,}5308$ ergab, so wurde eine Nachrechnung dieser Werthe vorgenommen. Diese lieferte an Stelle des ersten Werthes $291{,}8422$ und damit als mittlern Fehler einer Beobachtung $\pm1''{,}5280$ und als mittlern Fehler des Breitenunterschiedes $\pm0''{,}1036$ an Stelle von $\pm0''{,}1038$ des Originals.

Endlich ist im IV.\ Capitel in der Tabelle auf S.\ 53 bei Stern 31 der im Original angegebene Werth der Zenithdistanz: $+4^\circ48'58''{,}28$ in $+4^\circ57'58''{,}28$ umgeändert worden; der letzte Werth ergibt sich rückwärts aus der nebenstehenden Breite und aus der auf S.\ 9 aufgeführten Declination für den Stern.

Die von \textsc{Gauss} in der Anzeige der Bestimmung des Breitenunterschiedes etc., S.\ 61, erwähnte Abhandlung zur lappländischen Gradmessung ist wahrscheinlich die von O.\ A.\ \textsc{Rosenberger}: Über die, auf Veranstaltung der französischen Academie, während der Jahre 1736 und 1737 in Schweden vorgenommene Gradmessung. (Astr.\ Nachr.\ Sechster Band, 1828. S.\ 1--32).
\par\hfill\textsc{Krüger, Börsch.}\par
}
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{45mm}
\begin{center}
{\Huge ERDELLIPSOID}\par\vspace{10mm}
{\large UND}\par\vspace{10mm}
{\Huge GEODÄTISCHE LINIE.}
\end{center}
\clearpage
\null
\clearpage
\begin{center}
{\Large\textls[180]{NACHLASS.}}\par\vspace{12mm}
[1.]\par
Das [Erd]ellipsoid.
\end{center}
Es sei $a$ die halbe grosse, $b$ die halbe kleine Axe; eines Orts astronomische Polhöhe $\varphi$, die sogenannte verbesserte Polhöhe $\varphi'$ [und die reducirte Polhöhe $\psi$]; Abstand vom Mittelpunkt $r$, von der Erdaxe $x$, vom Äquator $y$.

Da sodann vermöge der Gleichung der Ellipse $\dfrac{xx}{aa}+\dfrac{yy}{bb}=1$ ist, so kann man
\[
x=r\cos\varphi'=a\cos\psi,\qquad y=r\sin\varphi'=b\sin\psi
\]
setzen. Nennt man ferner $s$ den elliptischen Bogen zwischen dem Orte und Äquator, so hat man
\[
-\sin\varphi\cdot\mathrm ds=\mathrm dx,\qquad\cos\varphi\cdot\mathrm ds=\mathrm dy,
\]
also
\[
\sin\varphi\cdot\mathrm ds=a\sin\psi\cdot\mathrm d\psi,\qquad\cos\varphi\cdot\mathrm ds=b\cos\psi\cdot\mathrm d\psi.
\]
Hieraus folgt
\[
\operatorname{tang}\psi=\frac ba\operatorname{tang}\varphi,\qquad\operatorname{tang}\varphi'=\frac{bb}{aa}\operatorname{tang}\varphi.
\]
Ferner
\[
\begin{aligned}
\cos\psi&=\frac{a\cos\varphi}{\sqrt{(aa\cos\varphi^2+bb\sin\varphi^2)}}=\sqrt{\frac{\cos\varphi\cos\varphi'}{\cos(\varphi-\varphi')}},\quad&\cos\varphi'&=\frac{aa\cos\varphi}{\sqrt{(a^4\cos\varphi^2+b^4\sin\varphi^2)}}\\
\sin\psi&=\frac{b\sin\varphi}{\sqrt{(aa\cos\varphi^2+bb\sin\varphi^2)}}=\sqrt{\frac{\sin\varphi\sin\varphi'}{\cos(\varphi-\varphi')}},&\sin\varphi'&=\frac{bb\sin\varphi}{\sqrt{(a^4\cos\varphi^2+b^4\sin\varphi^2)}}
\end{aligned}
\]
\[
r=\sqrt{\frac{a^4\cos\varphi^2+b^4\sin\varphi^2}{aa\cos\varphi^2+bb\sin\varphi^2}}=a\sqrt{\frac{\cos\varphi}{\cos\varphi'\cos(\varphi-\varphi')}}=b\sqrt{\frac{\sin\varphi}{\sin\varphi'\cos(\varphi-\varphi')}}
\]
\noindent\hfill $9^*$\par

\clearpage
\noindent 68\hfill NACHLASS.\hfill\mbox{}\par
\[
\frac{a\,\mathrm d\psi}{\cos\psi^2}=\frac{b\,\mathrm d\varphi}{\cos\varphi^2},\quad\text{also}\quad\frac{\mathrm ds}{\mathrm d\varphi}=\frac{bb\cos\psi^3}{a\cos\varphi^3}=\frac{aa\sin\psi^3}{b\sin\varphi^3}=\frac{aabb}{(aa\cos\varphi^2+bb\sin\varphi^2)^{\frac32}}
\]
\[
ee=1-\frac{bb}{aa}.
\]
Ist ein Quadrant des Erdmeridians $=Q$, so ist ein Quadrant des Äquators [vergl.\ Band IV, S.\ 330]
\[
\begin{aligned}
&=Q\cdot(1+\tfrac14ee+\tfrac7{64}e^4+\tfrac{15}{256}e^6+\tfrac{579}{16384}e^8+\tfrac{1515}{65536}e^{10}+\ldots)\\
&=Q:(1-\tfrac14ee-\tfrac3{64}e^4-\tfrac5{256}e^6-\tfrac{175}{16384}e^8-\tfrac{441}{65536}e^{10}-\ldots).
\end{aligned}
\]
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
Für die Abplattung $\tfrac1{310}$ ist $e=\dfrac{\sqrt{619}}{310}$, $\log e=8{,}9044836$
\[
\begin{array}{l@{\quad}l@{\quad}l}
ee\ldots\ 7{,}808\,9672&e^4\ldots\,\ldotp\ 5{,}617\,9344&e^6\ldots\,\ldotp\,\ldotp\ 3{,}426\,9016\\[4pt]
\tfrac14\ldots\,\ldotp\ 9{,}397\,9400&\tfrac7{64}\ldots\ 9{,}038\,9180&\tfrac{15}{256}\ldots\ 8{,}767\,8513
\end{array}
\]
Quadr.\ des Äqu.\ [wenn $Q=10\,000\,000$ Meter gesetzt wird:]
\[
\begin{array}{r@{\quad}c@{\quad}r}
10\,016\,103^{\mathrm m}{,}015&&\\
45{,}379&&\\
0{,}157&&\\\cline{1-1}
10\,016\,148^{\mathrm m}{,}551&\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&7{,}000\,7008\\
&\left[\dfrac\pi2\right]\ldots&0{,}196\,1199\\\cline{3-3}
&\log a=&6{,}804\,5809.
\end{array}
\]
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\[
\text{Abplattung}=\omega,\qquad b=a(1-\omega),\qquad ee=(2-\omega)\omega.
\]
\[
e=\sin E,\qquad\frac{1-\sqrt{(1-ee)}}{1+\sqrt{(1-ee)}}=\operatorname{tang}\tfrac12E^2.
\]
Für $\omega=\dfrac1{302{,}68}$ [ist]
\[
E=4^\circ39'31''{,}355,\qquad\operatorname{tang}\tfrac12E\ldots\ 8{,}609\,3534
\]
\[
\begin{array}{l@{\quad}l@{\quad}l}
ee\ldots\ 7{,}819\,3287&e^4\ldots\,\ldotp\ 5{,}638\,6574&e^6\ldots\,\ldotp\ 3{,}457\,9861\\[4pt]
\tfrac14\ldots\ 9{,}397\,9400&\tfrac7{64}\ldots\ 9{,}038\,9180&\tfrac{15}{256}\ldotp\,\ldotp\ 8{,}767\,8513
\end{array}
\]
[Für $Q=10000000$ Meter ist mithin der Quadrant des Äquators:]

\clearpage
\noindent\mbox{}\hfill DAS ERDELLIPSOID.\hfill 69\par
\[
\begin{array}{r@{\quad}c@{\quad}r}
10\,016\,491^{\mathrm m}{,}8250&&\\
47{,}5954&&\\
0{,}1682&&\\\cline{1-1}
10\,016\,539^{\mathrm m}{,}5886&\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&7{,}000\,7177\,118\\
&\left[\dfrac\pi2\right]\ldots&0{,}196\,1198\,770\\\cline{3-3}
\multicolumn{2}{r}{\log a\text{ (in Metern)}=}&6{,}804\,5978\,348
\end{array}
\]
[Da der] Meridianquadrant $=5130878{,}3$ Toisen [ist, so ist]
\[
\log a\text{ (in Toisen)}=6{,}514\,7893\,106.
\]
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
Zahlen, das Erdsphäroid betreffend.
\[
\text{Abplattung}=\frac1{302{,}78},\quad ee=\frac{604{,}56}{(302{,}78)^2},\quad\log ee=7{,}81918\,50399{\scriptstyle45}.
\]
[Der Umfang des Meridians ist $=$] Peripherie des Äquators mal
\[
\begin{aligned}
\bigg(1-\tfrac14ee&-\frac{1.3}{4.16}e^4-\frac{1.3.15}{4.16.36}e^6-\frac{1.3.15.35}{4.16.36.64}e^8-\frac{1.3.15.35.63}{4.16.36.64.100}e^{10}\\
&\bigg[-\frac{1.3.15.35.63.99}{4.16.36.64.100.144}e^{12}-\frac{1.3.15.35.63.99.143}{4.16.36.64.100.144.196}e^{14}\bigg]-\ldots\bigg).
\end{aligned}
\]
\[
\begin{array}{rcl}
\tfrac14ee&=&\multicolumn{1}{r}{0{,}00164\,86370\,23537\,4099}\\[3pt]
\tfrac3{64}e^4&=&\multicolumn{1}{r}{20385\,03026\,5312}\\[3pt]
\tfrac5{256}e^6&=&\multicolumn{1}{r}{56\,01252\,6094}\\[3pt]
\tfrac{175}{16384}e^8&=&\multicolumn{1}{r}{20200\,3209}\\[3pt]
\tfrac{441}{65536}e^{10}&=&\multicolumn{1}{r}{83\,9236}\\[3pt]
\tfrac{4851}{1048576}e^{12}&=&\multicolumn{1}{r}{3805}\\[3pt]
\left[\tfrac{693693}{205520896}e^{14}\right]&=&\multicolumn{1}{r}{18}\\\cline{3-3}
&&0{,}00165\,06811\,48101\,1773\\[3pt]
\text{Summe der Reihe}&=&0{,}99834\,93188\,51898\,8227
\end{array}
\]
\[
\begin{array}{rcl}
\text{Logarithm.}&\ldots&9{,}99928\,25259{\scriptstyle92}\\
\dfrac{20\,000\,000}{\pi}&\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&6{,}80388\,01229{\scriptstyle70}\\\cline{3-3}
\text{\raisebox{.5ex}{.}}\quad\log a&=&6{,}80459\,75969{\scriptstyle78}.
\end{array}
\]

\clearpage
\noindent 70\hfill NACHLASS.\hfill\mbox{}\par
\begin{center}[2.]\par
[Gleichung der Verticalebene des Rotationsellipsoids.]\end{center}
Für die Örter im Schnitt der Oberfläche des Ellipsoids mit einer Ebene, die bei der Länge $0$, Polhöhe $\varphi^0$ auf jener senkrecht ist und den nördlichen Theil des dortigen Meridians unter dem Winkel $\zeta^0$ schneidet, ist die Bedingungsgleichung diese:
\[
\frac{\cos\varphi\cos\lambda\sin\varphi^0}{\sqrt{(1-ee\sin\varphi^2)}}+\frac{\cos\varphi\sin\lambda\operatorname{cotang}\zeta^0}{\sqrt{(1-ee\sin\varphi^2)}}-\frac{(1-ee)\sin\varphi\cos\varphi^0}{\sqrt{(1-ee\sin\varphi^2)}}=\frac{ee\cos\varphi^0\sin\varphi^0}{\sqrt{(1-ee\sin\varphi^{0^2})}}
\]
oder einfacher
\[
\cos\varphi\cos\lambda\sin\varphi^0+\cos\varphi\sin\lambda\operatorname{cotang}\zeta^0-(1-ee)\sin\varphi\cos\varphi^0=ee\cos\varphi^0\sin\varphi^0\sqrt{\frac{1-ee\sin\varphi^2}{1-ee\sin\varphi^{0^2}}}.
\]
\begin{center}[3.]\end{center}
Gleichung des [Rotations]ellipsoids in Beziehung auf eine berührende Ebene:
\[
xx(1-ee\sin\varphi^2)+yy(1-ee)+xzee\sin2\varphi+zz(1-ee\cos\varphi^2)-\frac{2bbz}{a\sqrt{(1-ee\sin\varphi^2)}}=0.
\]
[Die $x$-Axe ist Tangente der Meridianellipse, positiv nach Süden; die $z$-Axe fällt mit der Richtung der Normalen zusammen und ist positiv nach dem Innern des Ellipsoids.]

[Man hat auch:]
\[
\left(\frac{x\sin\varphi-z\cos\varphi}{a}\right)^2+\left(\frac{x\cos\varphi+z\sin\varphi}{b}\right)^2+\frac{yy}{aa}=\frac{2z}{a\sqrt{(1-ee\sin\varphi^2)}}.
\]
[Setzt man]
\[
\begin{aligned}
x&=s\cos\delta\cos\theta\\
y&=s\cos\delta\sin\theta\\
z&=s\sin\delta,
\end{aligned}
\]
[wo $\delta$ der Depressionswinkel und $\theta$ das Azimuth ist, so wird]
\[
s\left(1+\frac{ee}{1-ee}(\cos\varphi\cos\theta\cos\delta+\sin\varphi\sin\delta)\right)^2\sqrt{(1-ee\sin\varphi^2)}=2a\sin\delta.
\]
[Angenähert ist]
\[
\sin\lambda=\frac{s\cos\delta\sin\theta\sqrt{(1-ee\sin\varphi^2)}}{a\cos\varphi}.
\]
\begin{center}\rule{.18\textwidth}{.4pt}\end{center}

\clearpage
\noindent\mbox{}\hfill DAS ERDELLIPSOID.\hfill 71\par
\vspace{12mm}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
{\small
Die Notiz [1] ist einem Handbuche entnommen; die dazu gehörigen Zahlenwerthe fanden sich in zwei andern Handbüchern; die Zahlen, das Ellipsoid betreffend, sind auf die letzte Seite des \textsc{Gauss}schen Exemplars der »Mathematischen Abhandlungen von Dr.\ H.\ F.\ \textsc{Scherk}. Berlin, 1825« eingetragen. Der Abplattungswerth $\tfrac1{310}$ war der vom General von \textsc{Müffling} bei den preussischen Vermessungen zu Grunde gelegte. Wie aus dem Briefe an \textsc{Olbers} vom 18. April 1822 hervorgeht, hat \textsc{Gauss} im Anfange seiner Gradmessungsarbeiten aus Versehen an Stelle des \textsc{Walbeck}schen Werthes die Abplattung $\dfrac1{302{,}68}$ benutzt. In der That finden sich verschiedene Tabellen und Rechnungen, die hierauf beruhen. \textsc{Gauss}, der anfangs diesen Werth beibehalten wollte, entschloss sich jedoch später (vergleiche den Brief von \textsc{Gauss} an \textsc{Olbers} vom 1. März 1827) zu \textsc{Walbeck}s Werth $\dfrac1{302{,}78}$ überzugehen. Dieser liegt also der Berechnung der \textsc{Gauss}schen Messungen zu Grunde. Die Länge des Meridianquadranten ist nach \textsc{Walbeck} $5130878{,}22$ Toisen (Dissertatio de forma et magnitudine telluris ex dimensis arcubus meridiani definiendis. Aboae, 1819).

[2] und der erste Theil von [3] gehören demselben Handbuche wie [1] an; der zweite Theil von [3] fand sich auf einem einzelnen Blatte.
\par\hfill\textsc{Krüger, Börsch.}\par
}
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}

\begingroup
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\def\ixrad{\mathord{\vcenter{\hbox{\Large\(\surd\)}}}}
\def\ixeq#1#2{%
  \par\noindent\hspace{.06\linewidth}%
  \makebox[.10\linewidth][l]{#1}%
  \makebox[.68\linewidth][c]{\(\displaystyle #2\)}\par\smallskip}
\def\ixmathdots#1{\mathinner{\ifcase#1\or.\or.\,.\or.\,.\,.\or.\,.\,.\,.\or.\,.\,.\,.\,.\fi}}
\def\ixpoints#1{\(\ixmathdots{#1}\)}

\par\clearpage

\vspace*{.10\textheight}
\begin{center}{\LARGE N\,A\,C\,H\,L\,A\,S\,S.}\end{center}
\vspace{.05\textheight}
\begin{center}
[1.]\\[.5ex]
Begründung meiner Theorie der geodätischen Linie.
\end{center}

[Es bezeichne]
\begin{quote}
\(\varphi\) Polhöhe, \(\lambda\) Länge, \(\zeta\) [nordöstliches] Azimuth, \(s\) Grösse
[einer geodätischen Linie; ferner sei \(a\) die halbe grosse Axe und \(e\) die
Excentricität der Meridianellipse].
\end{quote}

Aus bekannten Gründen hat man [wenn \(r\) der Radius des Parallelkreises ist]
\[
r\sin\zeta=\text{const.},
\]
\noindent also
\[
\frac{1-ee\sin\varphi^2}{\cos\varphi^2\sin\zeta^2}=\text{const.}
\]
Man setze
\[
\operatorname{cotang}\zeta=t,
\]
\noindent so ist
\[
\frac{(1-ee+ee\cos\varphi^2)(1+tt)}{\cos\varphi^2}
=\text{const.}=
\frac{(1-ee+ee\cos\varphi'{}^2)(1+t't')}{\cos\varphi'{}^2},
\]
\noindent oder wenn man \(ee\) subtrahirt:
\[
\frac{1-ee+(1-ee\sin\varphi^2)tt}{\cos\varphi^2}
=\frac{1-ee+(1-ee\sin\varphi'{}^2)t't'}{\cos\varphi'{}^2}.
\]
Macht man also
\[
\ixrad\frac{1-ee\sin\varphi^2}{1-ee}\,.\,\operatorname{cotang}\zeta
=\operatorname{cotang}R,
\]
\noindent so wird
\[
\cos\varphi\sin R=\cos\varphi'\sin R'=\text{const.}
\]

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{GEODÄTISCHE LINIE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 73}\par\medskip

Man schreibe
\[
\ixrad\frac{1-ee\sin\varphi^2}{1-ee}=A,
\]
\noindent so ist
\ixeq{1)}{\operatorname{tang}\zeta=A\operatorname{tang}R}
\ixeq{2)}{\sin H=\cos\varphi\sin R}
\ixeq{3)}{\cos R=\cos\zeta\ixrad\frac{1-ee\cos H^2}{1-ee}}
\ixeq{\(3^{*})\)}{\sin R=\sin\zeta\ixrad\frac{1-ee\cos H^2}{1-ee\sin\varphi^2}}
\noindent\hfill
\begin{tikzpicture}[x=.145mm,y=-.145mm,line width=.44pt]
\draw (0,95) .. controls (47,53) and (102,13) .. (159,0)
  .. controls (171,35) and (172,76) .. (167,110)
  .. controls (104,110) and (54,107) .. (0,95) -- cycle;
\node[font=\scriptsize,inner sep=1pt] at (79,21) {\(Q\)};
\node[font=\scriptsize,inner sep=1pt] at (146,15) {\(R\)};
\node[font=\scriptsize,inner sep=1pt] at (180,48) {\(\varphi\)};
\node[font=\scriptsize,inner sep=1pt] at (36,91) {\(90^\circ-H\)};
\node[font=\scriptsize,inner sep=1pt] at (152,102) {\(90^\circ\)};
\node[font=\scriptsize,inner sep=1pt] at (96,118) {\(P\)};
\end{tikzpicture}\hfill\null\par
\ixeq{4)}{\operatorname{tang}P=\sin\varphi\operatorname{tang}R}
\ixeq{5)}{\operatorname{tang}Q=\frac{\operatorname{tang}\varphi}{\cos R}}
\ixeq{6)}{\operatorname{tang}H=\frac{\sin P}{\operatorname{tang}\varphi}.}
[Nun ist
\[
\begin{aligned}
\mathrm ds\,.\,\cos\zeta
&=\mathrm ds\,.\,\cos R\ixrad\frac{1-ee}{1-ee\cos H^2}
=\frac{a(1-ee)}{(1-ee\sin\varphi^2)^{\frac32}}\mathrm d\varphi\\
\mathrm ds\,.\,\sin\zeta
&=\mathrm ds\,.\,\sin R\ixrad\frac{1-ee\sin\varphi^2}{1-ee\cos H^2}
=\frac{a\cos\varphi}{(1-ee\sin\varphi^2)^{\frac12}}\mathrm d\lambda.
\end{aligned}
\]
\noindent Da aber
\[
\begin{aligned}
\cos R\,.\,\mathrm dQ&=\mathrm d\varphi\\
\sin R\,.\,\mathrm dQ&=\cos\varphi\,.\,\mathrm dP
\end{aligned}
\]
\noindent ist, so wird]
\[
\begin{aligned}
\frac{\mathrm ds}{a\,\mathrm dQ}
&=\frac{\surd(1-ee)\surd(1-ee\cos H^2)}
{(1-ee\sin\varphi^2)^{\frac32}}\\
\frac{\mathrm ds}{a\,\mathrm dQ}
&=\frac{\surd(1-ee\cos H^2)}{1-ee\sin\varphi^2}\frac{\mathrm d\lambda}{\mathrm dP},
\end{aligned}
\]
\noindent [also]
\par\smallskip
\noindent\textbf{IX.}\hfill 10\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 74}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{NACHLASS.}}\makebox[12mm][r]{}\par\medskip

\[
[\mathrm d\lambda=\ixrad\frac{1-ee}{1-ee\sin\varphi^2}\,.\,\mathrm dP
=\ixrad\frac{1-ee}{1-ee\sin\varphi^2}\,.\,\frac{\sin H}{\cos\varphi^2}\mathrm dQ
\]
\noindent oder wegen \(\sin\varphi=\cos H\sin Q\)]
\[
\mathrm ds=\frac{a\surd(1-ee)\surd(1-ee\cos H^2)}
{(1-ee\cos H^2\sin Q^2)^{\frac32}}\mathrm dQ
\]
\[
\left[\mathrm d\lambda=\frac{\surd(1-ee)\,.\,\sin H}
{(1-\cos H^2\sin Q^2)\surd(1-ee\cos H^2\sin Q^2)}\mathrm dQ\right].
\]

\bigskip
\begin{center}
[2.]\\[.5ex]
Kürzeste Linie auf dem Sphäroid.
\end{center}

\(\zeta\) Azimuth, nordöstlich gezählt.

Es sei
\[
\frac{\cos\varphi\sin\zeta}{\surd(1-ee\sin\varphi^2)}=\cos I,
\]
\noindent welches constant ist,
\[
\frac{\operatorname{tang}I}{\surd(1-ee)}=\operatorname{tang}i
\]
\noindent [\(i\) hat hier dieselbe Bedeutung wie vorher \(90^\circ-H\)]
\[
\frac{\operatorname{tang}\varphi}{\operatorname{tang}i}=\sin P,\qquad
\left[\frac{\sin\varphi}{\sin i}=\sin Q\right],
\]
\noindent so ist:
\[
\begin{aligned}
\cos P\sin I&=\cos\zeta\\
\cos P\sin i&=\cos R\\
\cos R&=\frac{\cos\zeta\surd(1-ee\sin i^2)}{\surd(1-ee)}\\
\sin R&=\frac{\sin\zeta\surd(1-ee\sin i^2)}{\surd(1-ee\sin\varphi^2)}\\
\operatorname{tang}R&=\frac{\operatorname{tang}\zeta\surd(1-ee)}{\surd(1-ee\sin\varphi^2)},
\end{aligned}
\]
\[
\begin{aligned}
\mathrm d\lambda&=\mathrm dP\ixrad\frac{1-ee}{1-ee\sin\varphi^2}\\
\mathrm ds&=a\,\mathrm dQ\frac{1-ee}{(1-ee\cos I^2)^{\frac12}(1-ee\sin\varphi^2)^{\frac32}}\\
&=a\,\mathrm dQ\frac{\surd(1-ee)\surd(1-ee\sin i^2)}
{(1-ee\sin\varphi^2)^{\frac32}}.
\end{aligned}
\]

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{GEODÄTISCHE LINIE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 75}\par\medskip

\noindent [Da]
\[
\mathrm d\zeta=\mathrm ds\frac{\sin\zeta(1-ee\sin\varphi^2)^{\frac12}\operatorname{tang}\varphi}{a}
[=\mathrm d\lambda\,.\,\sin\varphi]
\]
\noindent [ist, so wird auch]
\[
\mathrm d\zeta=\mathrm dP\,.\,\sin\varphi\ixrad\frac{1-ee}{1-ee\sin\varphi^2}
\]
\noindent [oder wegen \(\mathrm dP\,.\,\sin\varphi=\mathrm dR\)]
\[
\mathrm d\zeta=\mathrm dR\ixrad\frac{1-ee}{1-ee\sin\varphi^2}.
\]
Man setze
\[
\ixrad\frac{1-ee\sin\varphi^2}{1-ee}=A
\]
\[
\frac{a\cos R}{\cos\zeta\surd(1-ee)}
=\frac a{\surd(1-ee)\surd(1-ee\cos I^2)}=\text{const.}=B,
\]
\noindent [so ist:]
\[
\begin{aligned}
\frac{\operatorname{tang}\zeta}{A}&=\operatorname{tang}R\\
\mathrm dQ&=\frac{A^3}{B}\mathrm ds\\
\mathrm d\lambda&=\frac{\mathrm dP}A\\
\mathrm d\zeta&=\frac{\mathrm dR}A.
\end{aligned}
\]

Zur indirecten Bestimmung von \(\varphi'-\varphi\), \(R'-R\), \(\Delta P\) sind folgende
Formeln sehr bequem, wo Kürze halber
\[
\varphi^{*}=\tfrac12(\varphi+\varphi'),\qquad R^{*}=\tfrac12(R+R')
\]
\noindent geschrieben ist.

\noindent\hfill
\begin{tikzpicture}[x=.129mm,y=-.129mm,line width=.45pt]
\draw (16,225) .. controls (1,166) and (15,59) .. (72,22)
  .. controls (95,5) and (115,0) .. (134,1)
  .. controls (96,31) and (85,98) .. (97,148);
\draw (0,226) .. controls (31,189) and (74,143) .. (119,115);
\node[font=\scriptsize,inner sep=1pt] at (99,19) {\(\Delta P\)};
\node[font=\scriptsize,inner sep=1pt] at (130,46) {\(90^\circ-\varphi'\)};
\node[font=\scriptsize,inner sep=1pt] at (7,93) {\(90^\circ-\varphi\)};
\node[font=\scriptsize,inner sep=1pt] at (110,112) {\(R'\)};
\node[font=\scriptsize,inner sep=1pt] at (21,185) {\(R\)};
\node[font=\scriptsize,inner sep=1pt] at (60,179) {\(\Delta Q\)};
\end{tikzpicture}\hfill\null\par
\[
\begin{aligned}
\varphi'-\varphi&=\alpha\,.\,\Delta Q\cos R^{*}\\
R'-R&=\beta\,.\,\Delta Q\sin R^{*}\operatorname{tang}\varphi^{*}\\
\Delta P&=\gamma\,.\,\frac{\Delta Q\sin R^{*}}{\cos\varphi^{*}}
\end{aligned}
\]
\noindent\hfill \(10^{*}\)\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 76}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{NACHLASS.}}\makebox[12mm][r]{}\par\medskip

\[
\begin{array}{@{}l@{\qquad}l@{}}
\begin{aligned}[t]
\log\alpha&=\frac{\mathrm{III}+2\mathrm{IV}}3\\[.4ex]
\log\beta&=\frac{\mathrm{III}+2\mathrm I}3\\[.4ex]
\log\gamma&=\frac{\mathrm{IV}-\mathrm I}3=\frac{\mathrm{III}-\mathrm{II}}3
\end{aligned}
&
\begin{array}[t]{@{}r@{\;}l@{}}
\mathrm{I}&=\log\sec\tfrac12\Delta Q\\
\mathrm{II}&=\log\sec\tfrac12(\varphi'-\varphi)\\
\mathrm{III}&=\log\sec\tfrac12(R'-R)\\
\mathrm{IV}&=\log\sec\tfrac12\Delta P\\
\multicolumn{2}{@{}l@{}}{\text{und zur Controlle: }\mathrm I+\mathrm{III}=\mathrm{II}+\mathrm{IV}.}
\end{array}
\end{array}
\]

\begin{center}Beispiel.\end{center}
[Gegeben sind \(\varphi\), \(\Delta s\) und \(\zeta\); die Azimuthe sind in diesem Beispiel
südöstlich gezählt. Die Rechnung bezieht sich auf ein Ellipsoid, dessen
Abplattung \(\frac1{302{,}68}\) ist.]

\[
\begin{array}{@{}l@{\quad}r@{\;}l@{\quad}r@{\;}l@{\quad}r@{\;}l@{}}
\text{Kirchhesepe}&\varphi=&52^\circ\,37'\,32''{,}228&
\zeta=&284^\circ\,54'\,46''{,}185&R=&284^\circ\,55'\,48''{,}901\\
\text{Queckenberg}&\varphi'=&52\quad32\quad23{,}593&
\zeta'=&285\quad19\quad35{,}649&R'=&285\quad20\quad40{,}189\\
\cline{2-3}\cline{6-7}
&\varphi^*=&52\quad34\quad57{,}910&&&R^*=&285\qquad8\quad14{,}545
\end{array}
\]

{\small
\[
\GaussNewcommand{\arraystretch}{1.16}
\begin{array}{@{}l@{\;}r@{\qquad}l@{\;}r@{\qquad}l@{\;}r@{}}
A\ \ldotp\,\ldotp\,\ldotp&0{,}000\,5306.81&
{[}\log a=&6{,}804\,5978&
\Delta Q\ \ldotp\,\ldotp\,\ldotp\,\ldotp&3{,}072\,5772\\
A'\ \ldotp\,\ldotp\,\ldotp&0{,}000\,5327.56&
\log\rho=&4{,}685\,5749]&
\cos R^*\ \ldotp\,\ldotp&9{,}416\,8638\\
\cline{6-6}
\operatorname{tang}\zeta\ \ldotp\,\ldotp&0{,}574\,5975_n&
\cos\zeta\ \ldotp\,\ldotp\,\ldotp&9{,}410\,5228&&2{,}489\,4410\\
1:A\ \ldotp\,\ldotp\,\ldotp&-5307&
\cos R\ \ldotp\,\ldotp\,\ldotp&9{,}411\,0183&
\alpha\ \ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&+40\\
\cline{2-2}\cline{4-4}
\operatorname{tang}R\ \ldotp\,\ldotp&0{,}574\,0668_n&&-4955&
\multicolumn{2}{r}{-(\varphi'-\varphi)=308''{,}635}\\
\cline{5-6}\noalign{\vskip .45pt}\cline{5-6}
&&\dfrac{\surd(1-ee)}{a\rho}\ \ldotp\,\ldotp&8{,}508\,3901&
\Delta Q\ \ldotp\,\ldotp\,\ldotp\,\ldotp&3{,}072\,5772\\
\cline{4-4}
\mathrm I=&0{,}000\,0018&
1:B\ \ldotp\,\ldotp\,\ldotp\,\ldotp&8{,}507\,8946&
\sin R^*\ \ldotp\,\ldotp&9{,}984\,6634_n\\
\cline{6-6}
\mathrm{II}=&1&
{A^{*}}^3\ \ldotp\,\ldotp\,\ldotp\,\ldotp&+15952&&3{,}057\,2406_n\\
\cline{4-4}
\mathrm{III}=&29&&8{,}509\,4898&
\operatorname{tang}\varphi^*\ \ldotp\,\ldotp&0{,}116\,3188\\
\mathrm{IV}=&45&
\Delta s\ \ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&4{,}563\,0874&
\cos\varphi^*\ \ldotp\,\ldotp&9{,}783\,6284\\
\cline{4-4}\cline{6-6}
&&\Delta Q\ \ldotp\,\ldotp\,\ldotp\,\ldotp&3{,}072\,5772&&3{,}173\,5594_n\\
&&&&\beta\ \ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&+22\\[1ex]
&&&&\multicolumn{2}{r}{R'-R=1491''{,}288}\\
\cline{5-6}\noalign{\vskip .45pt}\cline{5-6}
&&R'-R\ \ldotp\,\ldotp&3{,}173\,5616&&3{,}273\,6122\\
&&\Delta P\ \ldotp\,\ldotp\,\ldotp\,\ldotp&3{,}273\,6131&
\gamma\ \ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&+9\\
&&1:A^*\ \ldotp\,\ldotp\,\ldotp&-5317&
\multicolumn{2}{r}{\Delta P=1877''{,}643}\\
\cline{4-4}\cline{5-6}\noalign{\vskip .45pt}\cline{5-6}
&&\multicolumn{2}{r}{\zeta'-\zeta=1489''{,}464}&&\\
\cline{3-4}\noalign{\vskip .45pt}\cline{3-4}
&&\lambda=&1875''{,}346&&\\
&&=&31'\,15''{,}346&&\\
\cline{3-4}\noalign{\vskip .45pt}\cline{3-4}
\end{array}
\]
\par
}

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{GEODÄTISCHE LINIE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 77}\par\medskip

Alle diese Vorschriften lassen sich mit viel einfachern vertauschen,
wenn man die wahren Azimuthe beibehält und veränderte Polhöhen \(\psi\) einführt,
so dass \(\operatorname{tang}\psi=\surd(1-ee)\,.\,\operatorname{tang}\varphi\) wird.

\begin{center}
Hülfstafel für \(\mathrm C\,.\log\surd(1-ee\sin\varphi^2)\);
\(\mathrm C\,.\log\surd(1-ee)=14372.073\)\\
{[in Einheiten der 7. Decimalstelle].}
\end{center}

\noindent\hfill
{\small\setlength{\tabcolsep}{4.5pt}\GaussNewcommand{\arraystretch}{1.12}%
\begin{tabular}{@{}rr|r||rr|r||rr|r||rr|r@{}}
\hline
\(48^\circ\)&\(0'\)&7925.420&\(50^\circ\)&\(0'\)&8422.342&\(52^\circ\)&\(0'\)&8913.294&\(54^\circ\)&\(0'\)&9395.884\\
&4&42.053&&4&&&4&29.528&&4&\\
&8&58.683&&8&55.284&&8&45.753&&8&9427.701\\
&12&75.309&&12&71.745&&12&61.969&&12&\\
&16&7991.932&&16&8488.200&&16&78.175&&16&59.469\\
\hline
&20&8008.550&&20&8504.648&&20&8994.371&&20&\\
&24&25.163&&24&21.088&&24&9010.558&&24&9491.188\\
&28&41.772&&28&37.521&&28&26.735&&28&\\
&32&58.376&&32&53.947&&32&42.902&&32&9522.856\\
&36&74.976&&36&70.366&&36&59.059&&36&\\
\hline
&40&8091.571&&40&8586.777&&40&75.205&&40&54.474\\
&44&8108.162&&44&8603.180&&44&9091.341&&44&\\
&48&24.748&&48&19.576&&48&9107.467&&48&9586.042\\
&52&41.329&&52&35.964&&52&23.583&&52&9601.806\\
&56&57.904&&56&52.344&&56&39.688&&56&17.557\\
\hline
49&0&74.475&51&0&68.716&53&0&55.783&55&0&33.296\\
&4&8191.040&&4&8685.080&&4&71.868&&4&49.022\\
&8&8207.599&&8&8701.436&&8&9187.941&&8&64.734\\
&12&24.154&&12&17.784&&12&9204.004&&12&80.433\\
&16&40.703&&16&34.124&&16&20.056&&16&9696.119\\
\hline
&20&57.246&&20&50.455&&20&36.097&&20&9711.791\\
&24&73.783&&24&66.778&&24&52.127&&24&27.450\\
&28&8290.315&&28&83.092&&28&68.146&&28&9743.095\\
&32&8306.840&&32&8799.398&&32&9284.154&&&\\
&36&23.360&&36&8815.695&&36&9300.150&&&\\
\hline
&40&39.876&&40&31.984&&40&16.135&&&\\
&44&56.385&&44&48.264&&44&32.108&&&\\
&48&&&48&64.535&&48&&&&\\
&52&8389.374&&52&80.797&&52&64.019&&&\\
&56&&&56&8897.050&&56&&&&\\
\hline
50&0&8422.342&52&0&8913.294&54&0&9395.884&&&
\end{tabular}}\hfill\null\par

\begin{center}
[Dieser Tafel liegt die Abplattung \(\frac1{302{,}68}\) zum Grunde.]
\end{center}

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 78}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{NACHLASS.}}\makebox[12mm][r]{}\par\medskip

\begin{center}
[3.]\\[.5ex]
Geodätische Linie.
\end{center}
\begin{quote}
\noindent \(\varphi\) \ixpoints{4} Breite\\
{[}\(\psi\) \ixpoints{4} reducirte Breite]\\
\(\lambda\) \ixpoints{4} Länge\\
\(\left.
\begin{array}{@{}l@{}}
\zeta\ \text{\ixpoints{4} [südöstliches] Azimuth}\\
s\ \text{\ixpoints{4} Grösse}
\end{array}
\right\}\ \text{[der geodätischen Linie]}\)\\
{[}\(a\) \ixpoints{4} halbe grosse Axe\\
\(e\) \ixpoints{4} Excentricität].
\end{quote}
\[
\begin{aligned}
\surd(1-ee)\,.\,\operatorname{tang}\varphi&=\operatorname{tang}\psi\\
\frac{\cos\varphi}{\surd(1-ee\sin\varphi^2)}&=\cos\psi\\
\sin\varphi\ixrad\frac{1-ee}{1-ee\sin\varphi^2}&=\sin\psi\\
(1-ee\sin\varphi^2)(1-ee\cos\psi^2)&=1-ee\\
\frac{\mathrm d\varphi}{\sin\varphi\cos\varphi}
&=\frac{\mathrm d\psi}{\sin\psi\cos\psi}\\
\frac{\surd(1-ee)}{1-ee\sin\varphi^2}\mathrm d\varphi&=\mathrm d\psi.
\end{aligned}
\]
\noindent [Es ist]
\[
\begin{aligned}
\frac{\cos\varphi\sin\zeta}{\surd(1-ee\sin\varphi^2)}&=\cos I=\text{const.}\\
\mathrm d\lambda
\left[=\mathrm ds\,.\,\sin\zeta\frac{\surd(1-ee\sin\varphi^2)}{a\cos\varphi}\right]
&=\frac{\mathrm ds\,.\,\sin\zeta}{a\cos\psi}\\
-\mathrm d\varphi
&=\mathrm ds\,.\,\cos\zeta\frac{(1-ee\sin\varphi^2)^{\frac32}}{a(1-ee)}\\
-\mathrm d\psi&=\frac{\mathrm ds\,.\,\cos\zeta}{a\surd(1-ee\cos\psi^2)}.
\end{aligned}
\]
Es sei
\[
\mathrm d\sigma=\frac{\mathrm ds}{a\surd(1-ee\cos\psi^2)},\qquad
\mathrm dl=\frac{\mathrm d\lambda}{\surd(1-ee\cos\psi^2)},
\]
\noindent so wird
\[
\mathrm dl=\frac{\mathrm d\sigma\,.\,\sin\zeta}{\cos\psi},\qquad
-\mathrm d\psi=\mathrm d\sigma\,.\,\cos\zeta.
\]
\noindent [Da]
\ixeq{1)}{\cos\psi\sin\zeta=\cos I,}
\noindent [so ist]
\par

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{GEODÄTISCHE LINIE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 79}\par\medskip

\[
\begin{aligned}
\mathrm d\sigma
&=-\frac{\mathrm d\psi\,.\,\cos\psi}{\surd(\cos\psi^2-\cos I^2)}
=-\frac{\mathrm d\sin\psi}{\surd(\sin I^2-\sin\psi^2)}\\
\sigma&=\operatorname{arc\,cos}\frac{\sin\psi}{\sin I}+\text{const.}
\end{aligned}
\]
\noindent Setzt man die Constante \(=0\), so wird
\ixeq{2)}{\sin\psi=\cos\sigma\sin I}
\noindent [und daher]
\ixeq{3)}{\operatorname{cotang}I=\operatorname{tang}\zeta\sin\sigma.}
\noindent [Weiter ist]
\[
\begin{aligned}
\mathrm dl&=-\frac{\mathrm d\psi}{\cos\psi}\operatorname{tang}\zeta
=-\frac{\mathrm d\psi\,.\,\cos I}{\cos\psi\surd(\cos\psi^2-\cos I^2)}\\
&=-\frac{\operatorname{cotang}I\,.\,\mathrm d\operatorname{tang}\psi}
{\surd(1-\operatorname{cotang}I^2\operatorname{tang}\psi^2)}.\\
l&=\operatorname{arc\,cos}(\operatorname{cotang}I\operatorname{tang}\psi)+\text{const.}
\end{aligned}
\]
\noindent Also wenn man die Constante \(=0\) setzt:
\ixeq{4)}{\operatorname{tang}\psi=\operatorname{tang}I\cos l,}
\noindent [folglich]
\ixeq{5)}{\sin\sigma=\sin l\cos\psi}
\ixeq{6)}{\operatorname{tang}l=\frac{\operatorname{tang}\sigma}{\cos I}.}
\noindent [Mithin wird]
\ixeq{7)}{\mathrm dl=\frac{\cos I}{\cos\psi^2}\mathrm d\sigma
=\frac{\cos l^2}{\cos\sigma^2\cos I}\mathrm d\sigma.}

\noindent Das Integral \(\int\mathrm ds\) wird leicht durch 2 und das Integral \(\int\mathrm d\lambda\)
durch 2 und 7 gefunden, nemlich
\[
\begin{gathered}
{[}\mathrm d\lambda=(1-ee\cos\psi^2)^{\frac12}\mathrm dl
=(1-\tfrac12 ee\cos\psi^2-\tfrac18e^4\cos\psi^4-\ldots)\mathrm dl]\\
\mathrm d\lambda=\mathrm dl-\tfrac12ee\cos I\,.\,\mathrm d\sigma
\{1+\tfrac14 ee(1-\cos\sigma^2\sin I^2)+\text{etc.}\}\\
\left[\frac{\mathrm ds}a=\mathrm d\sigma-\tfrac12ee(1-\cos\sigma^2\sin I^2)\mathrm d\sigma
\{1+\tfrac14 ee(1-\cos\sigma^2\sin I^2)+\text{etc.}\}\right].
\end{gathered}
\]

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 80}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{NACHLASS.}}\makebox[12mm][r]{}\par\medskip

\bigskip
\begin{center}
[Geodätische Übertragung von Breite, Länge und Azimuth.]\\[.8ex]
{[4.]}
\end{center}
[Es bezeichne \(\rho\) die Grösse des Bogens von einer Secunde in Theilen des
Halbmessers, \(M\) den Modul des gewählten Logarithmensystems, ferner \(a\) die
halbe grosse Axe der Meridianellipse des Rotationsellipsoids und \(e\) deren
Excentricität. Weiter sei
\[
\begin{alignedat}{2}
\tfrac1{12}M\rho\rho&=\mu &\qquad \frac{\mu}{1-ee}&=E\\
\frac1{a\rho(1-ee)}&=A &\qquad \frac{M}{12aa(1-ee)}&=F\\
\frac1{a\rho}&=B &\qquad \frac{Mee}{12aa(1-ee)}&=G\\
\frac{\mu}{2(1-ee)}&=C &\qquad \tfrac32 ee\mu&=H\\
\frac{\mu(1-ee)}2&=D &\qquad \tfrac52 ee\mu&=I]
\end{alignedat}
\]
\[
\begin{aligned}
\frac1{1-ee\sin\varphi^2}&=QQ\\
\frac A{Q^3}&=A'\\
\frac BQ&=B'\\[.5ex]
C(1-3ee+2ee\sin\varphi^2)&=C'\\
DQ^4(1-8ee\sin\varphi^2)&=D'\\[.5ex]
\frac E{QQ}&=E'\\
\frac F{QQ}&=F'\\
\frac{G\sin\varphi^2}{QQ}&=G'\\[.5ex]
HQ^4(1-(2-4ee)\sin\varphi^2-3ee\sin\varphi^4)&=H'\\
IQ^4\left(1+\frac{2-12ee}{5}\sin\varphi^2+ee\sin\varphi^4\right)&=I'.
\end{aligned}
\]
\noindent [Sind \(\Delta\varphi\), \(\Delta\zeta\), \(\Delta\lambda\) die Breiten-, Azimuth- und Längendifferenz
des Anfangs- und Endpunktes der geodätischen Linie \(s\), ferner \(\varphi\) und \(\zeta\)
die arithmetischen Mittel der Breiten und Azimuthe in beiden Punkten, so ist:]
\par

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{GEODÄTISCHE LINIE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 81}\par\medskip

\[
\begin{alignedat}{2}
\Delta\varphi&=A'\,.\,s\cos\zeta
&\,.\,\text{Zahl}\log&(E'\Delta\lambda^2+C'\Delta\zeta^2-H'\Delta\varphi^2)\\
\Delta\zeta&=B'\,.\,s\sin\zeta\operatorname{tang}\varphi
&\,.\,\text{Zahl}\log&(F'ss+C'\Delta\zeta^2+I'\Delta\varphi^2)\\
\Delta\lambda&=B'\,.\,s\frac{\sin\zeta}{\cos\varphi}
&\,.\,\text{Zahl}\log&(G'ss+C'\Delta\zeta^2-D'\Delta\varphi^2).
\end{alignedat}
\]
\noindent [Die Coefficienten \(A'\), \(B'\), \(C'\), \(D'\) u.\ s.\ w.\ haben als Argument \(\varphi\).]

\begin{center}
[Beispiel.]\\[.5ex]
{[Übertragung der geographischen Coordinaten von Göttingen, Sternwarte, 1,
nach dem Hauptdreieckspunkte Hohehagen, 3. Die Azimuthe sind hier
südwestlich gezählt; die Länge ist positiv nach Westen.]}
\end{center}
\[
\begin{array}{@{}r@{\;}l@{\qquad}r@{\;}l@{}}
51^\circ\,31'\,48''{,}1782&=\varphi_1&64^\circ\phantom{0}\,1'\,17''{,}5880&=\zeta_1\\
51\quad28\quad31{,}3844&=\varphi_3&243\quad52\quad52{,}6744&=\zeta_3\\
\hline
51\quad30\qquad9{,}7813&=\varphi&63\quad57\qquad5{,}1312&=\zeta\\
-3\quad16{,}7938&=\Delta\varphi&-8\quad24{,}9136&=\Delta\zeta
\end{array}
\]

{\small
\[
\GaussNewcommand{\arraystretch}{1.1}
\begin{array}{@{}l@{\;}r@{\qquad}l@{\;}r@{\qquad}r@{}}
s\ \ixmathdots{5}&4{,}141\,3507&&&\\
A'\ \ixmathdots{5}&8{,}510\,0643&&&\\
B'\ \ixmathdots{5}&8{,}508\,9486&&&\\
\cline{2-2}
A's\ \ixmathdots{4}&2{,}651\,4150&B's\ \ixmathdots{5}&2{,}650\,2993&\\
\cos\zeta\ \ixmathdots{3}&9{,}642\,5960&\sin\zeta\ \ixmathdots{4}&9{,}953\,4804&\\
\cline{2-2}\cline{4-4}
&2{,}294\,0110&&2{,}603\,7797&\\
&+5&\operatorname{tang}\varphi\ \ixmathdots{3}&0{,}099\,4371&\\
\multicolumn{2}{r}{-\Delta\varphi=196''{,}7938}&
\cos\varphi\ \ixmathdots{4}&9{,}794\,1237&\\
\cline{1-2}\cline{4-4}\noalign{\vskip .45pt}\cline{1-2}
&&&2{,}703\,2168&2{,}809\,6560\\
&&&+3&+1\\
&&\multicolumn{2}{r}{-\Delta\zeta=504''{,}9136}&
\Delta\lambda=645''{,}1431\\
\cline{3-4}\cline{5-5}\noalign{\vskip .45pt}\cline{3-4}\cline{5-5}
\end{array}
\]
\[
\begin{array}{@{}l@{\quad}l@{\quad}l@{\quad}l@{}}
ss\ \ixmathdots{4}\ 8{,}28270&
\Delta\varphi^2\ \ixmathdots{3}\ 4{,}58802&
\Delta\zeta^2\ \ixmathdots{3}\ 5{,}40643&
\Delta\lambda^2\ \ixmathdots{3}\ 5{,}61931\\
\hline
F'\ \ixmathdots{4}\ 1{,}95052&
-D'\ \ixmathdots{3}\ 4{,}61510_n&
C'\ \ixmathdots{4}\ 4{,}62648&
E'\ \ixmathdots{4}\ 4{,}93087\\
G'\ \ixmathdots{4}\ 9{,}55683&
\phantom{-}I'\ \ixmathdots{3}\ 3{,}24304&&\\
&-H'\ \ixmathdots{3}\ 2{,}26361&&
\end{array}
\]
\[
\begin{alignedat}{3}
-H'\Delta\varphi^2&=0.000
&\qquad F'ss&=1.711
&\qquad G'ss&=\phantom{-}0.007\\
C'\Delta\zeta^2&=1.079
&\qquad I'\Delta\varphi^2&=0.007
&\qquad -D'\Delta\varphi^2&=-0.160\\
E'\Delta\lambda^2&=3.550
&\qquad C'\Delta\zeta^2&=1.079
&\qquad C'\Delta\zeta^2&=\phantom{-}1.079
\end{alignedat}
\]
\par
}
\noindent\textbf{IX.}\hfill 11\hspace{.12\textwidth}\par
\par
\endgroup

\begingroup
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\clearpage
\noindent\makebox[12mm][l]{82}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Nachlass.}}\makebox[12mm][r]{}\par\medskip
\begin{center}
\begingroup\fontsize{7.5}{9.0}\selectfont
\setlength{\tabcolsep}{1.8pt}\GaussNewcommand{\arraystretch}{1.03}
\begin{tabular}{r|r|r|r|r|r|r|r|r|r}\hline
\(51^\circ\)&\shortstack{\([\log A'\)\\\(8{,}510\ldotp\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log B'\)\\\(8{,}5089\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log10^7.F'\)\\\(1{,}9505.-10\)}&
\shortstack{\(\log10^7.G'\)\\\(9{,}5\ldotp\ldotp\ldotp\ldotp-20\)}&
\shortstack{\(\log10^7.D'\)\\\(4{,}61\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log10^7.I'\)\\\(3{,}24\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log(-10^7.H')\)\\\(2{,}2\ldotp\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log10^7.C'\)\\\(4{,}626\ldotp\ldotp-10\)}&
\shortstack{\(\log10^7.E'\)\\\(4{,}9308.-10]\)}\\\hline\hline
\(0'\) & \(8{,}510\,1012\) & \(8{,}508\,9610\) & \(1{,}95055\) & \(9{,}55074\) & \(4{,}61525\) & \(3{,}24181\) & \(2{,}22778\) & \(4{,}62643\) & \(4{,}93089\) \\
\(1\) & \(8{,}510\,1000\) & \(05\) &  & \(094\) & \(25\) & \(85\) & \(2{,}22902\) & \(4{,}62643\) &  \\
\(2\) & \(8{,}510\,0988\) & \(8{,}508\,9601\) &  & \(115\) & \(24\) & \(89\) & \(2{,}23025\) & \(4{,}62644\) &  \\
\(3\) & \(76\) & \(8{,}508\,9597\) & \(1{,}95055\) & \(135\) & \(24\) & \(93\) & \(148\) &  &  \\
\(4\) & \(63\) & \(93\) & \(1{,}95054\) & \(155\) & \(23\) & \(3{,}24197\) & \(271\) &  &  \\
\(5\) & \(8{,}510\,0951\) & \(8{,}508\,9589\) &  & \(9{,}55176\) & \(4{,}61523\) & \(3{,}24201\) & \(2{,}23394\) &  &  \\
\hline
\(6\) & \(8{,}510\,0939\) & \(8{,}508\,9585\) &  & \(9{,}55196\) & \(4{,}61522\) & \(3{,}24206\) & \(2{,}23516\) &  &  \\
\(7\) & \(27\) & \(81\) &  & \(216\) & \(22\) & \(10\) & \(637\) & \(4{,}62644\) &  \\
\(8\) & \(14\) & \(77\) &  & \(236\) & \(21\) & \(14\) & \(759\) & \(4{,}62645\) &  \\
\(9\) & \(8{,}510\,0902\) & \(73\) &  & \(257\) & \(21\) & \(18\) & \(2{,}23880\) &  & \(4{,}93089\) \\
\(10\) & \(8{,}510\,0890\) & \(8{,}508\,9569\) &  & \(9{,}55277\) & \(4{,}61520\) & \(3{,}24222\) & \(2{,}24000\) &  & \(4{,}93088\) \\
\hline
\(11\) & \(8{,}510\,0878\) & \(8{,}508\,9565\) &  & \(9{,}55297\) & \(4{,}61520\) & \(3{,}24226\) & \(2{,}24121\) &  &  \\
\(12\) & \(65\) & \(60\) &  & \(318\) & \(19\) & \(30\) & \(241\) &  &  \\
\(13\) & \(53\) & \(56\) &  & \(338\) & \(19\) & \(34\) & \(360\) & \(4{,}62645\) &  \\
\(14\) & \(41\) & \(52\) &  & \(358\) & \(18\) & \(38\) & \(480\) & \(4{,}62646\) &  \\
\(15\) & \(8{,}510\,0829\) & \(8{,}508\,9548\) &  & \(9{,}55378\) & \(4{,}61518\) & \(3{,}24242\) & \(2{,}24599\) &  &  \\
\hline
\(16\) & \(8{,}510\,0816\) & \(8{,}508\,9544\) & \(1{,}95054\) & \(9{,}55398\) & \(4{,}61517\) & \(3{,}24246\) & \(2{,}24717\) &  &  \\
\(17\) & \(8{,}510\,0804\) & \(40\) & \(1{,}95053\) & \(419\) & \(17\) & \(50\) & \(836\) &  &  \\
\(18\) & \(8{,}510\,0792\) & \(36\) &  & \(439\) & \(16\) & \(55\) & \(2{,}24953\) &  &  \\
\(19\) & \(80\) & \(32\) &  & \(459\) & \(16\) & \(59\) & \(2{,}25071\) & \(4{,}62646\) &  \\
\(20\) & \(8{,}510\,0767\) & \(8{,}508\,9528\) &  & \(9{,}55479\) & \(4{,}61515\) & \(3{,}24263\) & \(2{,}25188\) & \(4{,}62647\) &  \\
\hline
\(21\) & \(8{,}510\,0755\) & \(8{,}508\,9524\) &  & \(9{,}55499\) & \(4{,}61515\) & \(3{,}24267\) & \(2{,}25305\) &  &  \\
\(22\) & \(43\) & \(20\) &  & \(519\) & \(14\) & \(71\) & \(422\) &  & \(4{,}93088\) \\
\(23\) & \(31\) & \(16\) &  & \(539\) & \(14\) & \(75\) & \(538\) &  & \(4{,}93087\) \\
\(24\) & \(18\) & \(11\) &  & \(559\) & \(13\) & \(79\) & \(654\) &  &  \\
\(25\) & \(8{,}510\,0706\) & \(8{,}508\,9507\) &  & \(9{,}55580\) & \(4{,}61513\) & \(3{,}24283\) & \(2{,}25770\) & \(4{,}62647\) &  \\
\hline
\(26\) & \(8{,}510\,0694\) & \(8{,}508\,9503\) &  & \(9{,}55600\) & \(4{,}61512\) & \(3{,}24287\) & \(2{,}25885\) & \(4{,}62648\) &  \\
\(27\) & \(81\) & \(8{,}508\,9499\) &  & \(620\) & \(12\) & \(91\) & \(2{,}26000\) &  &  \\
\(28\) & \(69\) & \(95\) & \(1{,}95053\) & \(640\) & \(11\) & \(95\) & \(115\) &  &  \\
\(29\) & \(57\) & \(91\) & \(1{,}95052\) & \(660\) & \(11\) & \(3{,}24299\) & \(229\) &  &  \\
\(30\) & \(8{,}510\,0645\) & \(8{,}508\,9487\) &  & \(9{,}55680\) & \(4{,}61510\) & \(3{,}24303\) & \(2{,}26343\) &  &  \\
\hline
\(31\) & \(8{,}510\,0633\) & \(8{,}508\,9483\) &  & \(9{,}55700\) & \(4{,}61509\) & \(3{,}24307\) & \(2{,}26457\) & \(4{,}62648\) &  \\
\(32\) & \(21\) & \(79\) &  & \(720\) & \(09\) & \(11\) & \(570\) & \(4{,}62649\) &  \\
\(33\) & \(8{,}510\,0608\) & \(75\) &  & \(740\) & \(08\) & \(16\) & \(684\) &  &  \\
\(34\) & \(8{,}510\,0596\) & \(71\) &  & \(760\) & \(08\) & \(20\) & \(796\) &  & \(4{,}93087\) \\
\(35\) & \(8{,}510\,0584\) & \(8{,}508\,9467\) &  & \(9{,}55780\) & \(4{,}61507\) & \(3{,}24324\) & \(2{,}26909\) &  & \(4{,}93086\) \\
\hline
\(36\) & \(8{,}510\,0572\) & \(8{,}508\,9463\) &  & \(9{,}55800\) & \(4{,}61507\) & \(3{,}24328\) & \(2{,}27021\) &  &  \\
\(37\) & \(59\) & \(59\) &  & \(820\) & \(06\) & \(32\) & \(133\) & \(4{,}62649\) &  \\
\(38\) & \(47\) & \(54\) &  & \(839\) & \(06\) & \(36\) & \(245\) & \(4{,}62650\) &  \\
\(39\) & \(35\) & \(50\) &  & \(859\) & \(05\) & \(40\) & \(356\) &  &  \\
\(40\) & \(8{,}510\,0523\) & \(8{,}508\,9446\) & \(1{,}95052\) & \(9{,}55879\) & \(4{,}61505\) & \(3{,}24344\) & \(2{,}27467\) &  &  \\
\hline
\(41\) & \(8{,}510\,0511\) & \(8{,}508\,9442\) & \(1{,}95051\) & \(9{,}55899\) & \(4{,}61504\) & \(3{,}24348\) & \(2{,}27578\) &  &  \\
\(42\) & \(8{,}510\,0498\) & \(38\) &  & \(919\) & \(04\) & \(52\) & \(688\) &  &  \\
\(43\) & \(86\) & \(34\) &  & \(939\) & \(03\) & \(56\) & \(798\) & \(4{,}62650\) &  \\
\(44\) & \(74\) & \(30\) &  & \(959\) & \(03\) & \(60\) & \(2{,}27908\) & \(4{,}62651\) &  \\
\(45\) & \(8{,}510\,0462\) & \(8{,}508\,9426\) &  & \(9{,}55979\) & \(4{,}61502\) & \(3{,}24364\) & \(2{,}28018\) &  &  \\
\hline
\(46\) & \(8{,}510\,0450\) & \(8{,}508\,9422\) &  & \(9{,}55999\) & \(4{,}61502\) & \(3{,}24368\) & \(2{,}28127\) &  & \(4{,}93086\) \\
\(47\) & \(37\) & \(18\) &  & \(9{,}56018\) & \(01\) & \(72\) & \(236\) &  & \(4{,}93085\) \\
\(48\) & \(25\) & \(14\) &  & \(038\) & \(01\) & \(76\) & \(344\) &  &  \\
\(49\) & \(13\) & \(10\) &  & \(058\) & \(00\) & \(80\) & \(453\) & \(4{,}62651\) &  \\
\(50\) & \(8{,}510\,0401\) & \(8{,}508\,9406\) &  & \(9{,}56078\) & \(4{,}61500\) & \(3{,}24384\) & \(2{,}28561\) & \(4{,}62652\) &  \\
\hline
\(51\) & \(8{,}510\,0389\) & \(8{,}508\,9402\) &  & \(9{,}56098\) & \(4{,}61499\) & \(3{,}24388\) & \(2{,}28669\) &  &  \\
\(52\) & \(76\) & \(8{,}508\,9398\) &  & \(117\) & \(99\) & \(93\) & \(776\) &  &  \\
\(53\) & \(64\) & \(93\) & \(1{,}95051\) & \(137\) & \(98\) & \(3{,}24397\) & \(884\) &  &  \\
\(54\) & \(52\) & \(89\) & \(1{,}95050\) & \(157\) & \(98\) & \(3{,}24401\) & \(2{,}28990\) &  &  \\
\(55\) & \(8{,}510\,0340\) & \(8{,}508\,9385\) &  & \(9{,}56176\) & \(4{,}61497\) & \(3{,}24405\) & \(2{,}29097\) & \(4{,}62652\) &  \\
\hline
\(56\) & \(8{,}510\,0328\) & \(8{,}508\,9381\) &  & \(9{,}56196\) & \(4{,}61497\) & \(3{,}24409\) & \(2{,}29204\) & \(4{,}62653\) &  \\
\(57\) & \(15\) & \(77\) &  & \(216\) & \(96\) & \(13\) & \(310\) &  &  \\
\(58\) & \(8{,}510\,0303\) & \(73\) &  & \(236\) & \(96\) & \(17\) & \(416\) &  &  \\
\(59\) & \(8{,}510\,0291\) & \(69\) &  & \(255\) & \(95\) & \(21\) & \(521\) &  & \(4{,}93085\) \\
\(60\) & \(8{,}510\,0279\) & \(8{,}508\,9365\) & \(1{,}95050\) & \(9{,}56275\) & \(4{,}61495\) & \(3{,}24425\) & \(2{,}29627\) & \(4{,}62653\) & \(4{,}93084\) \\
\end{tabular}
\endgroup
\end{center}
\noindent[Bei der Berechnung dieser Tabelle ist der Abplattungswerth \(\frac1{302{,}78}\) benutzt worden.]

\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Geodätische Linie.}}\makebox[12mm][r]{83}\par\medskip
\begin{center}[5.]\end{center}
Das Resultat der neuen Methode für die kürzeste Linie auf dem Sphäroid
ist [wenn das Azimuth südwestlich und die Länge nach Osten positiv genommen wird]:
\begingroup\small
\[
\begin{array}{@{}lcl@{}}
\displaystyle A=\frac{206\,265(1-ee\sin\varphi^2)^{\frac32}}{a(1-ee)}
&\text{[Logarithmus:]}&8{,}512\,7017.130-10-\tfrac32\mathrm{C}.\log(1-ee\sin\varphi^2)\\[2ex]
\displaystyle B=\frac{206\,265(1-ee\sin\varphi^2)^{\frac12}}a
&\text{»}&8{,}509\,8272.984-10-\tfrac12\mathrm{C}.\log(1-ee\sin\varphi^2)\\[2ex]
\displaystyle\alpha=\frac{\mathrm{Mod}.10^7}{24.206\,265^2}
&\text{»}&4{,}628\,7228.053-10\\[2ex]
\displaystyle\beta=\alpha.\frac{1-ee\sin\varphi^2}{1-ee}
&\text{»}&4{,}631\,5972.199-10-\mathrm{C}.\log(1-ee\sin\varphi^2)\\[2ex]
\displaystyle\gamma=\frac\beta{aa}.206\,265^2
&\text{»}&1{,}651\,2518.167-10-\mathrm{C}.\log(1-ee\sin\varphi^2)\\[2ex]
\displaystyle\delta=\frac{\alpha(1-ee)}{(1-ee\sin\varphi^2)^2}
&\text{»}&4{,}625\,8483.907-10+2\mathrm{C}.\log(1-ee\sin\varphi^2).
\end{array}
\]
\endgroup
\noindent[\(\alpha,\beta,\gamma,\delta\) werden in Einheiten der 7. Decimalstelle erhalten.
\(A\) und \(B\) sind im vorigen Art. mit \(A'\) und \(B'\) bezeichnet worden.
Bei den Zahlenwerthen ist die Abplattung \(\frac1{302{,}68}\) und dem entsprechend
\[
\log(1-ee)=9{,}997\,1255.854
\]
\noindent benutzt worden.]
\[
\begin{aligned}
\log a&=6{,}804\,5978.348\\
\log206\,264{,}806\ldotp\ldotp&=5{,}314\,4251.332.
\end{aligned}
\]
\[
\begin{array}{rcl@{\qquad}l}
\mathrm I&=&\alpha.\delta\zeta^2&\log(1)=\mathrm I+2\mathrm{II}\\
\mathrm{II}&=&\beta.\delta\lambda^2&\log(2)=\mathrm I+2\mathrm{III}\\
\mathrm{III}&=&\gamma.ss&\log(3)=\mathrm{II}-\mathrm{III}=\mathrm I-\mathrm{IV}\\
\mathrm{IV}&=&\delta.\delta\varphi^2&\text{Proxime }\mathrm I+\mathrm{III}=\mathrm{II}+\mathrm{IV}.
\end{array}
\]
\[
\begin{aligned}
\Delta\varphi&=-(1)A.s\cos\zeta\\
\Delta\zeta&=-(2)B.s\sin\zeta\operatorname{tang}\varphi\\
\Delta\lambda&=-\frac{(3)B.s\sin\zeta}{\cos\varphi}.
\end{aligned}
\]
Bei diesen Rechnungen sind für \(\zeta\) und \(\varphi\) die Mittel der Werthe, die an
den beiden Punkten Statt finden, zum Grunde zu legen. [Die Coefficienten
\(A,B,\alpha,\beta,\gamma,\delta\) gehören zu diesem mittlern \(\varphi\). Die Grösse
\(\varepsilon=\rho.\frac{AB}{2}=\frac{206265(1-ee\sin\varphi^2)^2}{2aa(1-ee)}\)
der Tabelle auf S. 84 dient zur Berechnung des Excesses.]
\par\smallskip\noindent\hfill\(11^*\)\hspace{.12\textwidth}\par

\clearpage
\noindent\makebox[12mm][l]{84}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Nachlass.}}\makebox[12mm][r]{}\par\medskip
\begin{center}
\begingroup\fontsize{8}{9.3}\selectfont
\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.03}
\begin{tabular}{r||r|r|r|r|r|r}\hline
\(50^\circ\)&\shortstack{\([\log A\)\\\(8{,}5101\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log B\)\\\(8{,}5089\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log\beta\)\\\(4{,}629\ldotp\ldotp-10\)}&
\shortstack{\(\log\gamma\)\\\(1{,}6495.-10\)}&
\shortstack{\(\log\delta\)\\\(4{,}629\ldotp\ldotp-10\)}&
\shortstack{\(\log\varepsilon\)\\\(1{,}403\ldotp\ldotp-10]\)}\\\hline\hline
\(0'\) & \(8{,}510\,1751\) & \(8{,}508\,9856\) & \(4{,}62991\) & \(1{,}64957\) & \(4{,}62922\) & \(1{,}40371\) \\
\(1\) & \(39\) & \(52\) &  &  &  & \(1{,}40370\) \\
\(2\) & \(27\) & \(48\) &  & \(1{,}64957\) &  &  \\
\(3\) & \(14\) & \(43\) &  & \(1{,}64956\) &  &  \\
\(4\) & \(8{,}510\,1702\) & \(39\) &  &  & \(4{,}62922\) &  \\
\(5\) & \(8{,}510\,1690\) & \(8{,}508\,9835\) &  &  & \(4{,}62923\) &  \\
\hline
\(6\) & \(77\) & \(8{,}508\,9831\) &  &  &  & \(1{,}40370\) \\
\(7\) & \(65\) & \(27\) &  &  &  & \(1{,}40369\) \\
\(8\) & \(53\) & \(23\) & \(4{,}62991\) &  &  &  \\
\(9\) & \(40\) & \(19\) & \(4{,}62990\) &  &  &  \\
\(10\) & \(28\) & \(8{,}508\,9815\) &  &  & \(4{,}62923\) &  \\
\hline
\(11\) & \(15\) & \(8{,}508\,9811\) &  &  & \(4{,}62924\) &  \\
\(12\) & \(8{,}510\,1603\) & \(06\) &  &  &  & \(1{,}40369\) \\
\(13\) & \(8{,}510\,1591\) & \(8{,}508\,9802\) &  &  &  & \(1{,}40368\) \\
\(14\) & \(78\) & \(8{,}508\,9798\) &  &  &  &  \\
\(15\) & \(66\) & \(8{,}508\,9794\) &  & \(1{,}64956\) &  &  \\
\hline
\(16\) & \(54\) & \(8{,}508\,9790\) &  & \(1{,}64955\) & \(4{,}62924\) &  \\
\(17\) & \(41\) & \(86\) &  &  & \(4{,}62925\) &  \\
\(18\) & \(29\) & \(82\) &  & \raisebox{.6ex}{.} &  & \(1{,}40368\) \\
\(19\) & \(17\) & \(78\) &  &  &  & \(1{,}40367\) \\
\(20\) & \(8{,}510\,1504\) & \(8{,}508\,9774\) &  &  &  &  \\
\hline
\(21\) & \(8{,}510\,1492\) & \(8{,}508\,9769\) & \(4{,}62990\) &  &  &  \\
\(22\) & \(80\) & \(65\) & \(4{,}62989\) &  & \(4{,}62925\) &  \\
\(23\) & \(67\) & \(61\) &  &  & \(4{,}62926\) &  \\
\(24\) & \(55\) & \(57\) &  &  &  & \(1{,}40367\) \\
\(25\) & \(43\) & \(8{,}508\,9753\) &  &  &  & \(1{,}40366\) \\
\hline
\(26\) & \(31\) & \(8{,}508\,9749\) &  &  &  &  \\
\(27\) & \(18\) & \(45\) &  & \(1{,}64955\) &  &  \\
\(28\) & \(8{,}510\,1406\) & \(41\) &  & \(1{,}64954\) &  &  \\
\(29\) & \(8{,}510\,1394\) & \(37\) &  &  & \(4{,}62926\) &  \\
\(30\) & \(81\) & \(8{,}508\,9732\) &  &  & \(4{,}62927\) & \(1{,}40366\) \\
\hline
\(31\) & \(69\) & \(8{,}508\,9728\) &  &  &  & \(1{,}40365\) \\
\(32\) & \(57\) & \(24\) &  &  &  &  \\
\(33\) & \(44\) & \(20\) & \(4{,}62989\) &  &  &  \\
\(34\) & \(32\) & \(16\) & \(4{,}62988\) &  &  &  \\
\(35\) & \(20\) & \(8{,}508\,9712\) &  &  & \(4{,}62927\) &  \\
\hline
\(36\) & \(8{,}510\,1307\) & \(8{,}508\,9708\) &  &  & \(4{,}62928\) & \(1{,}40365\) \\
\(37\) & \(8{,}510\,1295\) & \(04\) &  &  &  & \(1{,}40364\) \\
\(38\) & \(83\) & \(8{,}508\,9700\) &  &  &  &  \\
\(39\) & \(70\) & \(8{,}508\,9696\) &  & \(1{,}64954\) &  &  \\
\(40\) & \(58\) & \(8{,}508\,9691\) &  & \(1{,}64953\) &  &  \\
\hline
\(41\) & \(46\) & \(8{,}508\,9687\) &  &  & \(4{,}62928\) &  \\
\(42\) & \(34\) & \(83\) &  &  & \(4{,}62929\) & \(1{,}40364\) \\
\(43\) & \(21\) & \(79\) &  &  &  & \(1{,}40363\) \\
\(44\) & \(8{,}510\,1209\) & \(75\) &  &  &  &  \\
\(45\) & \(8{,}510\,1197\) & \(8{,}508\,9671\) & \(4{,}62988\) &  &  &  \\
\hline
\(46\) & \(84\) & \(8{,}508\,9667\) & \(4{,}62987\) &  &  &  \\
\(47\) & \(72\) & \(63\) &  &  & \(4{,}62929\) &  \\
\(48\) & \(60\) & \(59\) &  &  & \(4{,}62930\) &  \\
\(49\) & \(48\) & \(55\) &  &  &  & \(1{,}40363\) \\
\(50\) & \(35\) & \(8{,}508\,9650\) &  &  &  & \(1{,}40362\) \\
\hline
\(51\) & \(23\) & \(8{,}508\,9646\) &  & \(1{,}64953\) &  &  \\
\(52\) & \(8{,}510\,1111\) & \(42\) &  & \(1{,}64952\) &  &  \\
\(53\) & \(8{,}510\,1098\) & \(38\) &  &  & \(4{,}62930\) &  \\
\(54\) & \(86\) & \(34\) &  &  & \(4{,}62931\) &  \\
\(55\) & \(74\) & \(8{,}508\,9630\) &  &  &  & \(1{,}40362\) \\
\hline
\(56\) & \(62\) & \(8{,}508\,9626\) &  &  &  & \(1{,}40361\) \\
\(57\) & \(49\) & \(22\) & \(4{,}62987\) &  &  &  \\
\(58\) & \(37\) & \(18\) & \(4{,}62986\) &  & \(4{,}62931\) &  \\
\(59\) & \(25\) & \(14\) &  &  & \(4{,}62932\) &  \\
\(60\) & \(8{,}510\,1012\) & \(8{,}508\,9610\) & \(4{,}62986\) & \(1{,}64952\) & \(4{,}62932\) & \(1{,}40361\) \\
\end{tabular}
\endgroup
\end{center}
\noindent[Bei der Berechnung dieser Tabelle ist der Abplattungswerth \(\frac1{302{,}78}\) benutzt worden.]

\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Geodätische Linie.}}\makebox[12mm][r]{85}\par\medskip
\begin{center}[6.]\end{center}
Vorstehendes [Art. 4 und 5] ist die indirecte Auflösung. Direct ist es so
zu machen:
\[
\begin{aligned}
\surd(1-ee).\operatorname{tang}\varphi&=\operatorname{tang}\psi\\
\surd(1-ee\sin\varphi^2)&=\frac{\cos\varphi}{\cos\psi}
=\sqrt{\frac{1-ee}{1-ee\cos\psi^2}}\\
S&=\frac sa\sqrt{\frac{1-ee\sin\varphi^2}{1-ee}}
\end{aligned}
\]
\noindent[wo \(s\) die lineare Länge der kürzesten Linie auf dem Ellipsoid ist].
(Eigentlich soll hier statt \(\varphi\) genommen werden \(\tfrac12(\varphi+\varphi')\)).
Man löse das sphärische Dreieck auf, dessen
\[
\begin{array}{c|c}
\text{Seiten}&\text{Winkel}\\\hline
90^\circ-\psi&\zeta'\\
90^\circ-\psi'&180^\circ-\zeta\\
S&L
\end{array}
\]
\noindent[Vergl. Band IV, S. 286 u. f.] Meine Formeln geben hier
\[
\begin{aligned}
\sin\tfrac12\zeta\sin(45^\circ-\tfrac12\psi-\tfrac12S)
&=\sin\tfrac12(\zeta'-L)\sin(45^\circ-\tfrac12\psi')\\
\cos\tfrac12\zeta\sin(45^\circ-\tfrac12\psi+\tfrac12S)
&=\cos\tfrac12(\zeta'-L)\sin(45^\circ+\tfrac12\psi')\\
\sin\tfrac12\zeta\cos(45^\circ-\tfrac12\psi-\tfrac12S)
&=\sin\tfrac12(\zeta'+L)\cos(45^\circ-\tfrac12\psi')\\
\cos\tfrac12\zeta\cos(45^\circ-\tfrac12\psi+\tfrac12S)
&=\cos\tfrac12(\zeta'+L)\cos(45^\circ+\tfrac12\psi'),
\end{aligned}
\]
\noindent und es ist dann
\[
\operatorname{tang}\varphi'=\frac{\operatorname{tang}\psi'}{\surd(1-ee)}
\qquad\text{[und angenähert]}\qquad
\begin{aligned}
\varphi-\varphi'&=(\psi-\psi')\frac{1-ee\sin\varphi^{*2}}{\surd(1-ee)}\\
&=(\psi-\psi')\frac{\surd(1-ee)}{1-ee\cos\psi^{*2}}
\end{aligned}
\]
\[
\lambda=L\surd(1-ee\cos\psi^{*2})
=L\sqrt{\frac{1-ee}{1-ee\sin\varphi^{*2}}}
\]
\[
[\varphi^*=\tfrac12(\varphi+\varphi'),\qquad
\psi^*=\tfrac12(\psi+\psi').
\]
\noindent\(\zeta\) ist südwestlich und \(\zeta'\) nordöstlich gezählt; \(\lambda\) und \(L\) sind nach Westen positiv].

Vortheilhafter sind jedoch hier folgende Formeln:
\[
\begin{aligned}
\sin\psi'&=\sin\psi\cos S-\cos\psi\sin S\cos\zeta\\
\cos\psi'\cos\zeta'&=\sin\psi\sin S+\cos\psi\cos S\cos\zeta\\
\cos\psi'\sin\zeta'&=\cos\psi\sin\zeta.
\end{aligned}
\]

\clearpage
\noindent\makebox[12mm][l]{86}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Nachlass.}}\makebox[12mm][r]{}\par\medskip
Also
\[
\operatorname{cotang}\zeta'=\cos S\operatorname{cotang}\zeta
+\frac{\surd(1-ee).\operatorname{tang}\varphi\sin S}{\sin\zeta}
\]
\noindent oder näherungsweise:
\[
\operatorname{cotang}\zeta'=\operatorname{cotang}\zeta
\left(1-\frac{ss}{2aa}.\frac{1-ee\sin\varphi^2}{1-ee}\right)
\left(1+\frac{\operatorname{tang}\varphi}{\cos\zeta}.\frac sa\surd(1-ee\sin\varphi^2)\right).
\]
\noindent Ferner
\[
\begin{aligned}
\cos\psi'\cos L&=\cos\psi\cos S+\sin\psi\sin S\cos\zeta\\
\cos\psi'\sin L&=\sin S\sin\zeta.
\end{aligned}
\]
\noindent Näherungsweise bis zur \(2^{\text{ten}}\) Ordnung
\[
L=\frac{S\sin\zeta}{\cos\varphi}
-\frac{SS\operatorname{tang}\psi}{\cos\psi}\cos\zeta\sin\zeta.
\]
Obiges Problem kann auch so aufgelöst werden:
\[
\begin{array}{r@{\qquad}l}
1)&\operatorname{tang}\psi=\surd(1-ee).\operatorname{tang}\varphi\\[1ex]
2)&\operatorname{tang}u=\operatorname{tang}S\cos\zeta\\[1ex]
3)&\displaystyle\operatorname{tang}L=\frac{\sin u\operatorname{tang}\zeta}{\cos(\psi-u)}
=\frac{\operatorname{tang}S\sin p}{\cos(\psi-u)}\\[1.5ex]
4)&\operatorname{tang}\psi'=\operatorname{tang}(\psi-u)\cos L\\[1ex]
5)&\displaystyle\operatorname{tang}\varphi'=\frac{\operatorname{tang}\psi'}{\surd(1-ee)}\\[1.5ex]
6)&\operatorname{tang}p=\operatorname{tang}\zeta\cos S\\[1ex]
7)&\operatorname{tang}q=\operatorname{tang}(\psi-u)\sin\zeta\sin S=\operatorname{tang}L\sin\psi'\\[1ex]
8)&p-q=\zeta'\\[1ex]
9)&\displaystyle\lambda=L\sqrt{\frac{1-ee}{1-ee\sin\varphi^2}}.
\end{array}
\]
Setzt man
\[
\operatorname{tang}(\psi-u)=\surd(1-ee).\operatorname{tang}(\varphi-w),
\]
\noindent so ist hinlänglich genau
\[
w=(4)A.s\cos\zeta,
\]
\begingroup\small
\[
\left[A=\frac{(1-ee\sin\varphi^2)^{\frac32}}{a(1-ee)}\quad\text{und}\right]
\quad\begin{aligned}
\log(4)&=\tfrac13\frac{ss}{aa}.\frac{1-ee\sin\varphi^2}{1-ee}
-\tfrac13ww\frac{1-ee}{(1-ee\sin\varphi^2)^2}\\
&=\mu-\nu.
\end{aligned}
\]
\endgroup

\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Geodätische Linie.}}\makebox[12mm][r]{87}\par\medskip
\noindent[Ferner ist angenähert]
\[
p=\zeta-\tfrac12(5).\frac{1-ee\sin\varphi^2}{1-ee}\frac{ss}{aa}\cos\zeta\sin\zeta
\]
\[\log(5)=\tfrac54\mu-\tfrac32\nu.\]
\begin{center}[7.]\\[.5ex]\textbf{Musterrechnung.}\end{center}
\noindent[Übertragung der geographischen Coordinaten von Mannheim nach Seeberg.]

[Hiebei ist der Abplattungswerth \(\frac1{302,68}\) benutzt worden.

1. Anwendung. der Formeln des Art. 5.]
\begingroup\small
\[
\begin{array}{lrlrl}
\text{Mannheim}&\varphi=&49^\circ29'12'',930&\zeta=224^\circ18'2'',100&\log s=5,358\,6482\\
\text{Seeberg}&\varphi'=&50\quad56\quad5,514&\zeta'=226\quad2\quad41,480&\Delta\lambda=2^\circ16'10'',868\\\cline{2-4}
&\varphi^*=&50\quad12\quad39,222&\zeta^*=225\quad10\quad21,790&
\end{array}
\]
\noindent\begin{minipage}[t]{.28\linewidth}\vspace{0pt}\centering
\begin{adjustbox}{max width=\linewidth}\(\begin{array}{l@{\;}r}
s\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&5,358\,6482\\
A\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&8,510\,1594\\
\cos\zeta^*\ldotp\,\ldotp\,\ldotp&9,848\,1718_n\\\cline{2-2}
&3,716\,9794_n\\
(1)\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&737
\end{array}\)\end{adjustbox}
\par\vspace{3.7ex}
\(\begin{aligned}
\Delta\varphi&=5212'',584\\
\Delta\zeta&=6279,380\\
\Delta\lambda&=8170,868
\end{aligned}\)
\end{minipage}\hfill
\begin{minipage}[t]{.29\linewidth}\vspace{0pt}\centering
\begin{adjustbox}{max width=\linewidth}\(\begin{array}{l@{\;}r}
s\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&5,358\,6482\\
B\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&8,508\,9799\\
\sin\zeta^*\ldotp\,\ldotp\,\ldotp\,\ldotp&9,850\,7902_n\\\cline{2-2}
&3,718\,4183_n\\
\operatorname{tang}\varphi^*\ldotp\,\ldotp&0,079\,4351\\
\cos\varphi^*\ldotp\,\ldotp\,\ldotp&9,806\,1553\\\cline{2-2}
&3,797\,8534_n\\
(2)\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&633\\
&3,912\,2630_n\\
(3)\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&52
\end{array}\)\end{adjustbox}
\end{minipage}\hfill
\begin{minipage}[t]{.39\linewidth}\vspace{0pt}\centering
\(\begin{array}{lr@{\quad}lr}
\alpha\ldotp\,\ldotp\,\ldotp\,\ldotp&4,62872&\beta\ldotp\,\ldotp\,\ldotp\,\ldotp&4,62990\\
\delta\zeta^2\ldotp\,\ldotp\,\ldotp&7,59571&\delta\lambda^2\ldotp\,\ldotp\,\ldotp&7,82453\\
\mathrm{I}=&167.66&\mathrm{II}=&284.73\\
2\mathrm{II}=&569.46&&\\
2\mathrm{III}=&465.46&&\\
\gamma\ldotp\,\ldotp\,\ldotp\,\ldotp&1,64955&\delta\ldotp\,\ldotp\,\ldotp\,\ldotp&4,62924\\
ss\ldotp\,\ldotp\,\ldotp&0,71730&\delta\varphi^2\ldotp\,\ldotp&7,43396\\
\mathrm{III}=&232.73&\mathrm{IV}=&115.66
\end{array}\)
\end{minipage}
\par\medskip
[2. Anwendung der Formeln des Art. 6.]\quad Directe Methode.
\par\medskip
\noindent\begin{minipage}[t]{.34\linewidth}\vspace{0pt}\centering
\(\begin{array}{lr}
\operatorname{tang}\varphi\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&0,068\,3004\\
\sqrt{1-ee}\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&-1\,4372\\\cline{2-2}
\operatorname{tang}\psi\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&0,066\,8632
\end{array}\)
\par\vspace{7ex}
\(\varphi-\psi=5'37'',206\)
\end{minipage}\hfill
\begin{minipage}[t]{.64\linewidth}\vspace{0pt}\centering
oder genauer: \(\displaystyle\frac{1-\sqrt{1-ee}}{1+\sqrt{1-ee}}\sin(\varphi+\psi)=\sin(\varphi-\psi)\)
\par\medskip
\(\begin{array}{lr}
\displaystyle\frac1\rho.\frac{1-\sqrt{1-ee}}{1+\sqrt{1-ee}}\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&2,533\,1319\\[1.3ex]
\sin(\varphi+\psi)\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&9,994\,7628\\
&+2\\\cline{2-2}
\varphi-\psi\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&2,527\,8949
\end{array}\)
\end{minipage}
\par\endgroup

\clearpage
\noindent\makebox[12mm][l]{88}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Nachlass.}}\makebox[12mm][r]{}\par\medskip
\begingroup\small
\noindent\begin{minipage}[t]{.52\linewidth}\vspace{0pt}\centering
\(\begin{array}{rcl}
\psi&=&49^\circ23'35'',724\\
90^\circ-\psi&=&40\quad36\quad24,276\\
45^\circ-\tfrac12\psi&=&20\quad18\quad12,138\\
\tfrac12S&=&1\quad1\quad38,582\\
45^\circ-\tfrac12\psi-\tfrac12S=\mathrm{I}&=&19^\circ16'33'',556\\
45^\circ-\tfrac12\psi+\tfrac12S=\mathrm{II}&=&21\quad19\quad50,720\\
\tfrac12\zeta&=&112\quad9\quad1,050
\end{array}\)
\end{minipage}\hfill
\begin{minipage}[t]{.46\linewidth}\vspace{0pt}\centering
\(\begin{array}{lr}
1:\sqrt{1-ee}\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&0,001\,4372.07\\
1:\sqrt{1-ee\sin\varphi^{*2}}\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&8474.43\\\cline{2-2}
&0,000\,5897.64\\
a\rho\ldotp\,\ldotp\,\ldotp\,\ldotp&1,490\,1727.02\\
&1,489\,5829\\
s\ldotp\,\ldotp\,\ldotp\,\ldotp&5,358\,6482\\\cline{2-2}
S\ldotp\,\ldotp\,\ldotp\,\ldotp&3,869\,0653\\
\multicolumn2c{S=7397'',164}
\end{array}\)
\end{minipage}
\par\medskip
\noindent\begin{minipage}[t]{.65\linewidth}\vspace{0pt}\centering
\(\begin{array}{lr@{\quad}lr}
\sin\mathrm{I}\ldotp\,\ldotp&9,518\,6703&\sin\mathrm{II}\ldotp\,\ldotp&9,560\,8046\\
\sin\tfrac12\zeta\ldotp\,\ldotp&9,966\,7039&\cos\tfrac12\zeta\ldotp\,\ldotp&9,576\,3844_n\\
\cos\mathrm{I}\ldotp\,\ldotp&9,974\,9441&\cos\mathrm{II}\ldotp\,\ldotp&9,969\,1810\\\hline
\sin\tfrac12\zeta\sin\mathrm{I}\ldotp\,\ldotp&9,485\,3742&\sin\tfrac12\zeta\cos\mathrm{I}\ldotp\,\ldotp&9,941\,6480\\
\cos\tfrac12\zeta\sin\mathrm{II}\ldotp\,\ldotp&9,137\,1890_n&\cos\tfrac12\zeta\cos\mathrm{II}\ldotp\,\ldotp&9,545\,5654_n\\
\sin\tfrac12(\zeta'-L)\ldotp\,\ldotp&9,960\,1922&\sin\tfrac12(\zeta'+L)\ldotp\,\ldotp&9,967\,5138
\end{array}\)
\par\vspace{2.7ex}
\(\begin{array}{lr@{\quad}lr}
\sin(45^\circ-\tfrac12\psi')\ldotp\,\ldotp&9,525\,1820&\cos(45^\circ-\tfrac12\psi')\ldotp\,\ldotp&9,974\,1342
\end{array}\)
\par\smallskip
\(\psi'=50^\circ50'31'',424\)
\par\smallskip
\noindent\begin{minipage}[t]{.45\linewidth}\vspace{0pt}\centering
\(\begin{array}{lr}
\operatorname{tang}\psi'\ldotp\,\ldotp\,\ldotp&0,089\,1844\\
\sqrt{1-ee}\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&+1\,4372\\\cline{2-2}
&0,090\,6216
\end{array}\)
\par\vspace{3ex}
\(\underline{\underline{\varphi'=50^\circ56'5'',536}}\)
\end{minipage}\hfill
\begin{minipage}[t]{.53\linewidth}\vspace{0pt}\centering
\(\begin{array}{lr}
\displaystyle\frac1\rho.\frac{1-\sqrt{1-ee}}{1+\sqrt{1-ee}}\ldotp\,\ldotp&2,533\,1319\\[1.2ex]
\sin(\varphi'+\psi')\ldotp\,\ldotp\,\ldotp&9,990\,7603\\
&+2\\\cline{2-2}
&2,523\,8924
\end{array}\)
\par\smallskip
\(\varphi'-\psi'=334'',112\)
\end{minipage}
\end{minipage}\hfill
\begin{minipage}[t]{.33\linewidth}\vspace{0pt}\centering
\(\begin{array}{rcl}
\tfrac12(\zeta'-L)&=&114^\circ9'31'',723\\
\tfrac12(\zeta'+L)&=&111\quad53\quad9,737\\\cline{3-3}
\mathord{\raisebox{-.2ex}{.}}\,\zeta'&=&226\quad2\quad41,460\\\cline{1-3}\noalign{\vskip .45pt}\cline{1-3}
-L&=&2\quad16\quad21,986\\
&=&8181'',986
\end{array}\)
\par\smallskip
\(\begin{array}{lr}
L\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&3,912\,8588_n\\[1.3ex]
\displaystyle\sqrt{\frac{1-ee}{1-ee\sin\varphi^{*2}}}\ldotp\,\ldotp\,\ldotp&-5898\\\cline{2-2}
\lambda\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&3,912\,2690_n
\end{array}\)
\par\smallskip
\(\underline{\underline{-\lambda=8170'',883}}\)
\end{minipage}
\par\medskip
Also Differenzen von den Resultaten der vorigen Methode
\[
\begin{array}{lr}
\text{beim Azimuth}&-0'',020\\
\text{bei der Länge}&+0,015\\
\text{bei der Polhöhe}&+0,022.
\end{array}
\]
\endgroup
\begin{center}[8.]\\[.5ex][Geodätische Übertragung auf der Kugel.]\end{center}
[Für die Kugel ist angenähert, wenn \(R\) den Bogen des grössten Kreises,
dividirt durch den Radius, bezeichnet]

\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Geodätische Linie.}}\makebox[12mm][r]{89}\par\medskip
\[
\begin{aligned}
\Delta\varphi&=R\cos\zeta\frac{\sin\tfrac12R}{\tfrac12R}.
\frac{\tfrac12\Delta\varphi}{\sin\tfrac12\Delta\varphi}\sec\tfrac12\Delta\lambda\\[1ex]
\Delta\zeta&=R\sin\zeta\operatorname{tang}\varphi\frac{\tfrac12\Delta\zeta}{\sin\tfrac12\Delta\zeta}.
\frac{\operatorname{tang}\tfrac12R}{\tfrac12R}\\[1ex]
\Delta\lambda&=R\frac{\sin\zeta}{\cos\varphi}.\frac{\sin\tfrac12R}{\tfrac12R}.
\frac{\tfrac12\Delta\lambda}{\sin\tfrac12\Delta\lambda}
\end{aligned}
\]
\noindent[wobei wieder \(\zeta\) und \(\varphi\) die Mittel der Azimuthe und Breiten des grössten
Kreises in den Endpunkten bedeuten].
\begin{center}[9.]\\[1ex]
[Berechnung der linearen Länge der geodätischen Linie und ihrer Azimuthe\\
aus den geographischen Coordinaten.]
\end{center}
[Es sei
\begin{center}
\begin{tabular}{r@{\quad}p{.87\linewidth}}
\(r\)&die lineare Länge der geodätischen Linie einer Rotationsfläche\\
\(\varphi_1\)&die geographische Breite des Anfangspunktes\\
\(\varphi_1+t\)&die geographische Breite des Endpunktes\\
\(N\)&das südwestliche Azimuth des Endpunktes im Anfangspunkt\\
\(M\)&das nordöstliche Azimuth des Anfangspunktes im Endpunkt\\
\(\lambda\)&der Längenunterschied.
\end{tabular}
\end{center}
\noindent\(\lambda\) wird als positiv angesehen, wenn der Endpunkt westlich vom Anfangspunkt liegt.]
\[
\begin{aligned}
dr&=\surd(ppdt^2+\pi\pi d\lambda^2)\\
p&=a+bt+\tfrac12ctt+\tfrac16dt^3+\ldots\\
\pi&=\alpha+\beta t+\tfrac12\gamma tt+\tfrac16\delta t^3+\ldots.
\end{aligned}
\]
\noindent[Nach den Disqu. gen. c. superf. curv., art. 22, Band IV, S. 249, ist:]
\[
\begin{aligned}
\frac{\partial r}{\partial t}&=-p\cos M&
m\frac{\partial N}{\partial\lambda}&=\pi\cos M\\
\frac{\partial r}{\partial\lambda}&=\pi\sin M=\alpha\sin N&
m\frac{\partial N}{\partial t}&=p\sin M.
\end{aligned}
\]
[Aus der Gleichung
\[
\left(\frac1p\frac{\partial rr}{\partial t}\right)^2+
\left(\frac1\pi\frac{\partial rr}{\partial\lambda}\right)^2=4rr
\]
\noindent folgt:]
\par\vfill\noindent IX.\hfill12

\clearpage
\noindent\makebox[12mm][l]{90}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Nachlass.}}\makebox[12mm][r]{}\par\medskip
\begingroup\small
\[
\begin{aligned}
rr={}&aatt+\alpha\alpha\lambda\lambda+abt^3+\alpha\beta t\lambda\lambda\\
&+(\tfrac13ac+\tfrac14bb)t^4+
\left(\tfrac16\frac{b\alpha\beta}{a}+\tfrac13\alpha\gamma\right)tt\lambda\lambda
-\tfrac1{12}\frac{\alpha\alpha\beta\beta}{aa}\lambda^4\ldots
\end{aligned}
\]
\noindent[und hiemit, da
\[
-r\cos M=\frac1{2p}\frac{\partial rr}{\partial t}\quad\text{und}\quad
r\sin M=\frac1{2\pi}\frac{\partial rr}{\partial\lambda}
\]
\noindent ist:]
\[
\begin{aligned}
-r\cos M&=at+\tfrac12btt+\tfrac12\frac{\alpha\beta}{a}\lambda\lambda+\tfrac16ct^3
+\left(\tfrac13\frac{\alpha\gamma}{a}-\tfrac13\frac{b\alpha\beta}{aa}\right)t\lambda\lambda\ldots\\[1ex]
r\sin M&=\alpha\lambda\qquad\ast\qquad
+\left(\tfrac16\frac{b\beta}{a}-\tfrac16\gamma\right)tt\lambda
-\tfrac16\frac{\alpha\beta\beta}{aa}\lambda^3\ldots.
\end{aligned}
\]
\noindent[Aus den Gleichungen
\[
\begin{aligned}
r\cos N&=-\frac1p r\cos M\frac{\partial(r\cos N)}{\partial t}
+\frac1\pi r\sin M\frac{\partial(r\cos N)}{\partial\lambda}\\[1ex]
r\sin N&=-\frac1p r\cos M\frac{\partial(r\sin N)}{\partial t}
+\frac1\pi r\sin M\frac{\partial(r\sin N)}{\partial\lambda}\\
&=\frac{r\pi}{\alpha}\sin M
\end{aligned}
\]
\noindent ergibt sich weiter:]
\[
\begin{aligned}
-r\cos N&=at+\tfrac12btt-\tfrac12\frac{\alpha\beta}{a}\lambda\lambda+\tfrac16ct^3
+\left(\tfrac16\frac{b\alpha\beta}{aa}-\tfrac16\frac{\alpha\gamma}{a}-\tfrac12\frac{\beta\beta}{a}\right)t\lambda\lambda\ldots\\[1ex]
r\sin N&=\alpha\lambda\qquad+\beta t\lambda\qquad
+\left(\tfrac16\frac{b\beta}{a}+\tfrac13\gamma\right)tt\lambda
-\tfrac16\frac{\alpha\beta\beta}{aa}\lambda^3\ldots
\end{aligned}
\]
[Ferner ist:]
\[
\begin{aligned}
-\cos M\frac{\partial p}{\partial\lambda}+p\sin M\frac{\partial M}{\partial\lambda}
&=\sin M\frac{\partial\pi}{\partial t}+\pi\cos M\frac{\partial M}{\partial t}\\[1ex]
p\sin M\frac{\partial N}{\partial\lambda}&=\pi\cos M\frac{\partial N}{\partial t},
\end{aligned}
\]
\noindent[folglich, da hier \(\frac{\partial p}{\partial\lambda}=0\) ist, und wenn
\[N-M=\Delta\]
\noindent gesetzt wird:]
\[
\pi r\cos M\frac{\partial\Delta}{\partial t}
-pr\sin M\frac{\partial\Delta}{\partial\lambda}=r\sin M\frac{\partial\pi}{\partial t}
\]
\noindent[oder]
\begingroup\footnotesize
\[
\begin{aligned}
&(\alpha+\beta t+\tfrac12\gamma tt\ldots)
\left(at+\tfrac12btt+\tfrac12\frac{\alpha\beta}{a}\lambda\lambda+\tfrac16ct^3+
\left(\tfrac13\frac{\alpha\gamma}{a}-\tfrac13\frac{b\alpha\beta}{aa}\right)t\lambda\lambda\ldots\right)\frac{\partial\Delta}{\partial t}\\[1ex]
&+(a+bt+\tfrac12ctt\ldots)
\left(\alpha\lambda\qquad\ast\qquad+
\left(\tfrac16\frac{b\beta}{a}-\tfrac16\gamma\right)tt\lambda-\tfrac16\frac{\alpha\beta\beta}{aa}\lambda^3\ldots\right)\frac{\partial\Delta}{\partial\lambda}\\[1ex]
&=-(\beta+\gamma t+\tfrac12\delta tt\ldots)
\left(\alpha\lambda\qquad\ast\qquad+
\left(\tfrac16\frac{b\beta}{a}-\tfrac16\gamma\right)tt\lambda-\tfrac16\frac{\alpha\beta\beta}{aa}\lambda^3\ldots\right)
\end{aligned}
\]
\endgroup\endgroup

\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Geodätische Linie.}}\makebox[12mm][r]{91}\par\medskip
\begingroup\small
\noindent[oder]
\begingroup\footnotesize
\[
\begin{aligned}
&\left\{1+\frac\beta\alpha t+\left(\tfrac23\frac\gamma\alpha-\tfrac16\frac{b\beta}{a\alpha}\right)tt
+\tfrac16\frac{\beta\beta}{aa}\lambda\lambda\ldots\right\}\\[1ex]
&\quad\left\{at+\tfrac12btt+\tfrac12\frac{\alpha\beta}{a}\lambda\lambda+\tfrac16ct^3+
\left(\tfrac13\frac{\alpha\gamma}{a}-\tfrac13\frac{b\alpha\beta}{aa}\right)t\lambda\lambda\ldots\right\}\frac{\partial\Delta}{\partial t}
+(a+bt+\tfrac12ctt\ldots)\lambda\frac{\partial\Delta}{\partial\lambda}\\[1ex]
&\hfill=-(\beta+\gamma t+\tfrac12\delta tt\ldots)\lambda,
\end{aligned}
\]
\endgroup
\noindent[woraus folgt:]
\[
\begin{aligned}
-\Delta={}&\frac\beta a\lambda+\frac{a\gamma-b\beta}{2aa}t\lambda+
\left(\tfrac16\frac\delta a-\tfrac14\frac{b\gamma}{aa}-\tfrac16\frac{c\beta}{aa}
-\tfrac16\frac{\beta\gamma}{a\alpha}+\tfrac14\frac{bb\beta}{a^3}+\tfrac16\frac{b\beta\beta}{aa\alpha}\right)tt\lambda\\[1ex]
&\hfill-\frac{\alpha\beta(a\gamma-b\beta)}{12a^4}\lambda^3\ldots.
\end{aligned}
\]
\noindent[Setzt man
\[\frac{M+N}{2}=A,\]
\noindent also \(M=A-\tfrac12\Delta\) und \(N=A+\tfrac12\Delta\), so wird zunächst:]
\[
\begin{aligned}
r\cos A\sin\tfrac12\Delta&=\tfrac12\beta t\lambda+\tfrac14\gamma tt\lambda\ldots\\[1ex]
-r\sin A\sin\tfrac12\Delta&=\tfrac12\frac{\alpha\beta}{a}\lambda\lambda+
\left(\tfrac14\frac{\alpha\gamma}{a}+\tfrac14\frac{\beta\beta}{a}-\tfrac14\frac{b\alpha\beta}{aa}\right)t\lambda\lambda\ldotp\ldotp:\\[1ex]
-r\cos A\cos\tfrac12\Delta&=at+\tfrac12btt+\tfrac16ct^3+
\left(\tfrac1{12}\frac{\alpha\gamma}{a}-\tfrac14\frac{\beta\beta}{a}-\tfrac1{12}\frac{b\alpha\beta}{aa}\right)t\lambda\lambda\ldots\\[1ex]
r\sin A\cos\tfrac12\Delta&=\alpha\lambda+\tfrac12\beta t\lambda+
\left(\tfrac16\frac{b\beta}{a}+\tfrac1{12}\gamma\right)tt\lambda-\tfrac16\frac{\alpha\beta\beta}{aa}\lambda^3\ldots,
\end{aligned}
\]
\noindent[mithin]
\[
\begin{aligned}
-r\cos A&=at+\tfrac12btt+\tfrac16ct^3+
\left(\tfrac1{12}\frac{\alpha\gamma}{a}-\tfrac18\frac{\beta\beta}{a}-\tfrac1{12}\frac{b\alpha\beta}{aa}\right)t\lambda\lambda\ldots\\[1ex]
r\sin A&=\alpha\lambda+\tfrac12\beta t\lambda+
\left(\tfrac16\frac{b\beta}{a}+\tfrac1{12}\gamma\right)tt\lambda-\tfrac1{24}\frac{\alpha\beta\beta}{aa}\lambda^3\ldots.
\end{aligned}
\]
[Reducirt man die Coefficienten \(a,b,c\ldots,\ \alpha,\beta,\gamma\ldots,\) die zum Argument
\(\varphi_1\) gehören, auf diejenigen Werthe \(a',b',c'\ldots,\ \alpha',\beta',\gamma'\ldots,\) die sich auf das
Argument \(\varphi_1+\tfrac12t\) beziehen, setzt man also
\(a=a'-\tfrac12b't+\tfrac18c'tt-\tfrac1{48}d't^3\ldots\)
u. s. w., so ergibt sich:]
\[
\begin{aligned}
-r\cos A&=a't+\tfrac1{24}c't^3+
\left(\tfrac1{12}\frac{\alpha'\gamma'}{a'}-\tfrac18\frac{\beta'\beta'}{a'}-\tfrac1{12}\frac{b'\alpha'\beta'}{a'a'}\right)t\lambda\lambda\ldots\\[1ex]
r\sin A&=\alpha'\lambda+
\left(\tfrac16\frac{b'\beta'}{a'}-\tfrac1{24}\gamma'\right)tt\lambda
-\tfrac1{24}\frac{\alpha'\beta'\beta'}{a'a'}\lambda^3\ldots\\[1ex]
-\Delta&=\frac{\beta'}{a'}\lambda+
\left(\tfrac1{24}\frac{\delta'}{a'}-\tfrac1{24}\frac{c'\beta'}{a'a'}-\tfrac16\frac{\beta'\gamma'}{a'\alpha'}
+\tfrac16\frac{b'\beta'\beta'}{a'a'\alpha'}\right)tt\lambda
-\frac{\alpha'\beta'(a'\gamma'-b'\beta')}{12{a'}^4}\lambda^3\ldots.
\end{aligned}
\]
[Für das abgeplattete Rotationsellipsoid ist, wenn zur Abkürzung
\par\vfill\hfill12*\par
\endgroup
\endgroup

\clearpage
\noindent 92\hfill NACHLASS.\hfill\mbox{}\par
\[
\begin{aligned}
\varphi_1+\tfrac12t&=\varphi\\
\sqrt{(1-ee\sin\varphi^2)}&=k
\end{aligned}
\]
gesetzt wird, und $a_0$ die halbe grosse Axe bezeichnet:
\[
\begin{aligned}
a'&=\frac{a_0(1-ee)}{k^3}\\
b'&=a'\cdot\frac{3ee\sin\varphi\cos\varphi}{kk}\\
c'&=a'\cdot\frac{3ee}{k^4}(1-(2-4ee)\sin\varphi^2-3ee\sin\varphi^4)
\end{aligned}
\]
und
\[
\begin{aligned}
\alpha'&=\frac{a_0\cos\varphi}{k}\quad\bigg]\\
-\beta'&=a'\sin\varphi\\
-\gamma'&=a'\cos\varphi+b'\sin\varphi\\
-\delta'&=-a'\sin\varphi+2b'\cos\varphi+c'\sin\varphi.
\end{aligned}
\]
[Damit ergibt sich:
\[
\begin{aligned}
-r\cos A&=a't\{1+\tfrac1{24}\tfrac{c'}{a'}tt-(\tfrac1{12}\tfrac{a'}{\alpha'}\cos\varphi+\tfrac18\sin\varphi^2)\lambda\lambda\}\\
r\sin A&=\alpha'\lambda\{1+(\tfrac1{24}\tfrac{a'}{\alpha'}\cos\varphi-\tfrac18\tfrac{b'}{\alpha'}\sin\varphi)tt-\tfrac1{24}\sin\varphi^2\cdot\lambda\lambda\}\\
\Delta&=\lambda\sin\varphi\{1+(-\tfrac1{24}+\tfrac16\tfrac{a'}{\alpha'}\cos\varphi+\tfrac1{12}\tfrac{b'}{a'}\operatorname{cotang}\varphi)tt+\tfrac1{12}\tfrac{\alpha'}{a'}\cos\varphi\cdot\lambda\lambda\}
\end{aligned}
\]
oder
\[
\begin{aligned}
-r\cos A&=\frac{a_0(1-ee)}{k^3}t\bigg\{1+\frac{ee}{8k^4}(1-(2-4ee)\sin\varphi^2-3ee\sin\varphi^4)tt\\
&\hspace{20mm}-\frac{1}{24(1-ee)}(2+(1-5ee)\sin\varphi^2+2ee\sin\varphi^4)\lambda\lambda\bigg\}\\
r\sin A&=\frac{a_0\cos\varphi}{k}\lambda\{1+\frac{1}{24k^4}(1-ee)(1-10ee\sin\varphi^2)tt-\tfrac1{24}\sin\varphi^2\cdot\lambda\lambda\}\\
\Delta&=\lambda\sin\varphi\{1+\frac{1}{24kk}(3+2ee-5ee\sin\varphi^2)tt+\frac{kk}{12(1-ee)}\cos\varphi^2\cdot\lambda\lambda\}.]
\end{aligned}
\]
\begin{center}[10.]\end{center}
Vollkommen genaue Formeln für ein Dreieck auf dem elliptischen Sphäroid.
\begin{quote}
$\varphi,\varphi'$ Polhöhen; $L,L+\lambda$ Längen zweier Örter $P,P'$\\
$a$ Radius des Erdäquators; $e$ Excentricität
\end{quote}

\clearpage
\noindent\mbox{}\hfill GEODÄTISCHE LINIE.\hfill 93\par
\begin{quote}
$A,A'$ [nordöstliche] Azimuthe [der Verticalschnitte] der Örter $P'$ bezw.\ $P$ in $P$ bezw.\ $P'$\\
$h,h'$ Höhen derselben Örter über dem Niveau\\
$K$ Chorde zwischen den beiden auf das Niveau projicirten Örtern
\end{quote}
\[
\rho=(1-ee\sin\varphi^2)^{-\frac12},\quad\rho'=(1-ee\sin\varphi^{\prime2})^{-\frac12}.
\]
[Man bilde ein] sphärisches Dreieck [dessen]
\begin{center}
\begin{tabular}{cc}
Seiten&Winkel\\
$90^\circ-\varphi$&$360^\circ-B'$\\
$90^\circ-\varphi'$&$B$\\
$\Delta$&$\lambda$
\end{tabular}
\end{center}
[Dann ist]
\[
\begin{aligned}
\operatorname{cotang}B&=\operatorname{cotang}A+\frac{\cos\varphi}{\cos\varphi'\sin\lambda}\cdot\frac{ee(\rho'\sin\varphi'-\rho\sin\varphi)}{\rho'+\dfrac{h'}a}\\
\operatorname{cotang}B'&=\operatorname{cotang}A'+\frac{\cos\varphi'}{\cos\varphi\sin\lambda}\cdot\frac{ee(\rho'\sin\varphi'-\rho\sin\varphi)}{\rho+\dfrac ha}.
\end{aligned}
\]
[Ferner ist]
\[
K=a\sqrt{\{2-2\rho\rho'(\cos\varphi\cos\varphi'\cos\lambda+(1-ee)\sin\varphi\sin\varphi)-ee(1-ee)(\rho'\sin\varphi'-\rho\sin\varphi)^2\}}.
\]
\begin{center}[11.]\end{center}
\begin{center}[Übertragung der geographischen Lage vermittelst der Sehne und des Azimuths des Verticalschnittes.]\end{center}
\begin{quote}
$\varphi$ Polhöhe eines Orts $p$; $x=\cos\varphi$, $y=\sin\varphi$, $\rho=\dfrac1{\sqrt{(1-ee\sin\varphi^2)}}$\\
Dasselbe für den Beobachtungsort $P$: $\Phi,X,Y,\mathrm P$\\
$\lambda$ Längenunterschied der Örter $p$ und $P$, positiv, wenn $P$ westlich [von $p$ liegt]\\
$K$ Chorde\\
$\delta$ Depression von $P$ in $p$\\
$A$ [südwestliches] Azimuth [der Verticalebene in $p$ nach $P$].
\end{quote}
\[
\begin{aligned}
\mathrm PX\cos\lambda-\rho x&=\frac Ka y\mathop{\dot{\mathrm c}\mathrm{os}}\delta\cos A-\frac Ka x\sin\delta\\
\mathrm PX\sin\lambda&=\frac Ka\cos\delta\sin A\\
(1-ee)(\mathrm PY-\rho y)&=-\frac Ka x\cos\delta\cos A-\frac Ka y\sin\delta.
\end{aligned}
\]

\clearpage
\noindent 94\hfill NACHLASS.\hfill\mbox{}\par
\begin{center}[12.]\end{center}
\begin{center}[Der Unterschied zwischen dem geodätischen und dem beobachteten Azimuth.]\end{center}
Ist $V=0$ die Gleichung einer Fläche, deren Punkte die Coordinaten $x,y,z$ haben, wo $V$ eine gegebene Funktion von $x,y,z$ ist, ferner $\mathrm ds=\sqrt{(\mathrm dx^2+\mathrm dy^2+\mathrm dz^2)}$, so ist, $\mathrm ds$ als constant betrachtet, für die kürzeste Linie auf dieser Fläche
\[
\frac{\mathrm ddx}{\dfrac{\mathrm dV}{\mathrm dx}}=\frac{\mathrm ddy}{\dfrac{\mathrm dV}{\mathrm dy}}=\frac{\mathrm ddz}{\dfrac{\mathrm dV}{\mathrm dz}}.
\]
Ich nehme an, dass im Anfangspunkt der Coordinaten die Ebene der $x,y$ zugleich berührende Ebene der Fläche sei, und dass die kürzeste Linie von diesem Punkt ausgehe.

Man hat dann, den Halbmesser der Krümmung in der Ebene der $x,z$ gleich $R$, den\textperiodcentered\ Halbmesser der Krümmung in der Ebene der $y,z$ gleich $R'$ gesetzt und angenommen, dass dies resp.\ die äussersten Krümmungshalbmesser sind,
\[
V=z+\frac{xx}{2R}+\frac{yy}{2R'}+\ldots\ [=0],
\]
[und wenn] ferner das Azimuth der kürzesten Linie im Anfangspunkt der Coordinaten gleich $\zeta$ gesetzt wird:
\[
\begin{array}{rclcl}
x=&s\cos\zeta&*&-s^3\dfrac{\cos\zeta}{6R}\left(\dfrac{\cos\zeta^2}{R}+\dfrac{\sin\zeta^2}{R'}\right)\ldots\\[4pt]
y=&s\sin\zeta&*&-s^3\dfrac{\sin\zeta}{6R'}\left(\dfrac{\cos\zeta^2}{R}+\dfrac{\sin\zeta^2}{R'}\right)\ldots\\[4pt]
z=&*&\multicolumn{2}{l}{-ss\left(\dfrac{\cos\zeta^2}{2R}+\dfrac{\sin\zeta^2}{2R'}\right)-\ldots\ .}
\end{array}
\]
Beim Ellipsoid setzen wir
\[
\begin{aligned}
\frac1R&=\sqrt{(aa\cos\varphi^2+bb\sin\varphi^2)}\cdot\left(\frac{\cos\varphi^2}{bb}+\frac{\sin\varphi^2}{aa}\right)=\frac{(1-ee\sin\varphi^2)^{\frac32}}{a(1-ee)}\\
\frac1{R'}&=\sqrt{(aa\cos\varphi^2+bb\sin\varphi^2)}\cdot\left(\frac{\cos\varphi^2}{aa}+\frac{\sin\varphi^2}{aa}\right)=\frac{(1-ee\sin\varphi^2)^{\frac12}}a\\
\frac1\rho&=\frac1a\left(1+\frac{ee}{1-ee}\cos\varphi^2\cos\zeta^2\right)\sqrt{(1-ee\sin\varphi^2)}.
\end{aligned}
\]
[Auf dem Rotationsellipsoid ist, wenn das] beobachtete Azimuth $=\mathfrak Z$,

\clearpage
\noindent\mbox{}\hfill GEODÄTISCHE LINIE.\hfill 95\par
\[
\zeta=\mathfrak Z-\tfrac1{12}\frac{ss}{aa}\sin2\zeta\frac{ee\cos\varphi^2(1-ee\sin\varphi^2)}{1-ee}\left(1+\frac{ee\cos\varphi^2}{1-ee}\cos\zeta^2\right).
\]
Allgemein [wird], wenn
\[
z=axx+2bxy+cyy+ex^3+3fxxy+3gxyy+hy^3+\ldots
\]
[und $\theta$ der Winkel ist, den die geodätische Linie mit der $x$-Axe bildet,]
\[
\begin{array}{rcll}
x=&s\cos\theta&*&-\tfrac23s^3(a\cos\theta+b\sin\theta)(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2)\ldots\\
y=&s\sin\theta&*&-\tfrac23s^3(b\cos\theta+c\sin\theta)(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2)\ldots\\
z=&*&\multicolumn{2}{l}{ss(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2)}\\
&&&+s^3(e\cos\theta^3+3f\cos\theta^2\sin\theta+3g\cos\theta\sin\theta^2+h\sin\theta^3)\ldots\ .
\end{array}
\]
[Hieraus folgt für das Bogenelement $\sigma$ der einer beliebigen Curve auf der Fläche
\[
\mathrm d\sigma^2=\mathrm ds^2+mm\,\mathrm d\theta^2]
\]
\[
m=s+\tfrac23s^3(bb-ac)\ldots\ .
\]
\begin{center}[13.]\end{center}
\begin{center}[Reduction des astronomischen Azimuthes auf das geodätische.]\end{center}
Die Correction des beobachteten Azimuthes $\theta$ wegen der Höhe $h$ des Objects wird [angenähert]
\[
\begin{aligned}
P&=\frac h{2a\rho}\frac{ee}{1-ee}\sin2\theta\cos\varphi^2\sqrt{(1-ee\sin\varphi^2)}\\
&=\tfrac12B\frac{ee}{1-ee}h\cos\varphi^2\sin2\theta
\end{aligned}
\]
[$\log B$ ist aus der Tabelle auf S.\ 84 zu entnehmen].

Correction [des beobachteten Azimuthes auf das Azimuth] der kürzesten Linie:
\[
-\tfrac1{12}\frac{ss}{aa\rho}\sin2\theta\frac{ee\cos\varphi^2(1-ee\sin\varphi^2)}{1-ee}=-Q
\]
\[
\left[\rho=\frac1{206\,264{,}8\ldots}\right].
\]
[Also ist angenähert]
\[
Q=\tfrac16\frac{ss}{ha}P.
\]
\begin{center}\rule{.18\textwidth}{.4pt}\end{center}

\clearpage
\noindent 96\hfill BEMERKUNGEN.\hfill\mbox{}\par
\vspace{12mm}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
{\small
Die Notizen [1] und [3] fanden sich auf einzelnen Blättern; sie sind wahrscheinlich, ebenso wie auch [2], am Ende des zweiten Jahrzehnts im vergangenen Jahrhundert entstanden. [2] ist einem Handbuche entnommen; die in dem Beispiele erwähnten Punkte Kirchhesepe und Queckenberg gehören der hannoverschen Landesvermessung an. Im Beispiele selbst sind einige Rechnungsungenauigkeiten richtig gestellt worden, wodurch die Position von Queckenberg von dem durch \textsc{Gauss} erhaltenen Werthe etwas abweicht.

Die Formeln zur indirecten Bestimmung von $\varphi'-\varphi$, $R'-R$ und $\Delta P$ unter [2] erhält man leicht aus den \textsc{Gauss}schen Gleichungen:
\[
\begin{aligned}
\cos R^*\sin\tfrac12\Delta Q&=\sin\tfrac12(\varphi'-\varphi)\cos\tfrac12\Delta P\\
\cos\tfrac12(R'-R)\cos\tfrac12\Delta Q&=\cos\tfrac12(\varphi'-\varphi)\cos\tfrac12\Delta P\\
\sin R^*\sin\tfrac12\Delta Q&=\cos\varphi^*\sin\tfrac12\Delta P\\
\sin\tfrac12(R'-R)\cos\tfrac12\Delta Q&=\sin\varphi^*\sin\tfrac12\Delta P,
\end{aligned}
\]
wenn man berücksichtigt, dass für kleine Winkel angenähert
\[
\sin x=x\cos x^{\frac13},\qquad\operatorname{tang}x=x\sec x^{\frac13}
\]
ist. Aus der ersten Gleichung folgt
\[
\varphi'-\varphi=\frac{\cos R^*}{\cos\tfrac12\Delta P}\left(\frac{\cos\tfrac12\Delta Q}{\cos\tfrac12(\varphi'-\varphi)}\right)^{\frac13}\Delta Q,
\]
und daher mit Hülfe der zweiten Gleichung:
\[
\varphi'-\varphi=\cos R^*\cdot\Delta Q(\sec\tfrac12(R'-R)\sec\tfrac12\Delta P^2)^{\frac13}.
\]
$R'-R$ ergibt sich aus der 4. und 3. Gleichung:
\[
\begin{aligned}
\sin\tfrac12(R'-R)&=\operatorname{tang}\varphi^*\sin R^*\operatorname{tang}\tfrac12\Delta Q\\
R'-R&=\operatorname{tang}\varphi^*\sin R^*\cdot\Delta Q(\sec\tfrac12(R'-R)\sec\tfrac12\Delta Q^2)^{\frac13}.
\end{aligned}
\]
Die angegebenen Werthe für $\Delta P$ findet man aus der 3. Gleichung und aus der 3. und 2. Gleichung.

Die Schlussformel für $\mathrm d\lambda$ in der Notiz [3] lautet im Original
\[
\mathrm d\lambda=\mathrm dl-\tfrac12\frac{ee}{\cos I}\cdot\mathrm d\sigma\{1-\tfrac12ee(1-\cos\sigma^2\sin I^2)+etc.\}.
\]
Die Formeln unter [4] waren von \textsc{Gauss} auf die letzte Seite seines Exemplars der »Mathematischen Abhandlungen von Dr.\ H.\ F.\ \textsc{Scherk}, Berlin, 1825«, eingetragen; die dazu gehörige Tabelle, die sich von $47^\circ$--$55^\circ$ erstreckt, und von der S.\ 82 eine Probe gibt, befand sich auf losen Blättern. Für $\log(-H)$ ist noch eine auf 7 Stellen berechnete Tabelle für dasselbe Intervall vorhanden. Wahrscheinlich sind diese Formeln zur geodätischen Übertragung, die vielleicht durch ein besonderes Verfahren erhalten wurden, vor den etwas einfacheren der »Untersuchungen über Gegenstände der höhern Geodäsie«, Art.\ 23--25 oder Art.\ 30--33,
\par}

\clearpage
\noindent\mbox{}\hfill GEODÄTISCHE LINIE.\hfill 97\par
{\small
\noindent entstanden. Man erhält aus ihnen die letztern, wenn man berücksichtigt, dass für die Glieder in den Klammern
\[
\begin{aligned}
(1-ee\sin\varphi^2)\frac{ss}{aa}+\Delta\zeta^2&=\left(\frac{1-ee}{1-ee\sin\varphi^2}\right)^2\Delta\varphi^2+\Delta\lambda^2\\
\Delta\zeta^2&=\Delta\lambda^2\sin\varphi^2,
\end{aligned}
\]
also
\[
\frac{1-3ee+2ee\sin\varphi^2}{24(1-ee)}\Delta\zeta^2=\tfrac1{24}\Delta\zeta^2-\frac{ee\sin\varphi^2(1-ee\sin\varphi^2)ss}{12(1-ee)aa}+\frac{ee(1-ee)\sin\varphi^2}{12(1-ee\sin\varphi^2)^2}\Delta\varphi^2
\]
und
\[
\frac{1-ee\sin\varphi^2}{12(1-ee)}\Delta\lambda^2=\tfrac1{12}\Delta\zeta^2+\frac{1-ee\sin\varphi^2}{12(1-ee)}\frac{ss}{aa}-\frac{1-ee}{12(1-ee\sin\varphi^2)^2}\Delta\varphi^2
\]
ist. Hierbei ist zu $\Delta\varphi$, $\Delta\lambda$, $\Delta\zeta$ der Factor $\rho=\dfrac1{206\,265}$ zuzufügen.

Die Formeln [4] sind von \textsc{Gauss} zur Berechnung der geodätischen Positionen seiner Hauptdreieckspunkte benutzt worden; Breite, Länge und Azimuth wurden von Göttingen, Sternwarte, aus von Punkt zu Punkt übertragen. Das den Formeln beigefügte Beispiel ist diesen Rechnungen entnommen, die sich auf den letzten Seiten eines Beobachtungs- und Rechnungsheftes für die Gradmessung aus dem Jahre 1825 befinden. Die Bezeichnungen sind in dem Beispiel zugesetzt worden.

Die unter [5] mitgetheilten Formeln, die einem Handbuche entstammen, sind Annäherungen an die Formeln [4]. Zu ihnen gehört eine von $50^\circ$ bis $54^\circ$ sich erstreckende, auf dem Abplattungswerthe $\dfrac1{302{,}78}$ beruhende Tabelle, die in einem besondern Heftchen enthalten ist. Die Tabelle auf S.\ 84 gibt eine Probe davon.

Bei der Notiz [6] hat \textsc{Gauss} in der Formel für $\log\operatorname{hyp}(4)$ als zweites Glied $\tfrac12ww\dfrac{(1-ee\sin\varphi^2)^2}{1-ee}$, während es heissen muss, wie angegeben ist: $\tfrac12ww\dfrac{1-ee}{(1-ee\sin\varphi^2)^2}$; ferner heisst die Formel für $\log\operatorname{hyp}(5)$ bei ihm: $\log(5)=\tfrac12\mu-\tfrac34\nu$.

In den Beispielen [7], die sich in demselben Handbuche wie [5] und [6] befinden, sind die Bezeichnungen für die Zahlenwerthe zugefügt und ausserdem einige kleine Rechenfehler berichtigt worden.

[8] ist einem einzelnen Blatte entnommen.

Die Notiz [9] fand sich auf einem abgerissenen Zettel; theilweise waren die Formeln durcheinander geschrieben. In den Schlussformeln mit mittlern Argumenten sind den Constanten die Accente zugefügt worden. Der Schrift nach zu urtheilen, gehört diese Entwickelung einer spätern Zeit an, als die vorherigen Notizen.

Bei den Formeln unter [10], zur Berechnung der Sehne und der Azimuthe der beiden Verticalschnitte aus den geographischen Positionen zweier Punkte, hat \textsc{Gauss} in der Formel für $K$ das Glied
\[
-ee(1-ee)(\rho'\sin\varphi'-\rho\sin\varphi)^2
\]
nicht. In den Formeln unter [11] steht im Original, einem Handbuche, das auch die vorhergehende Notiz enthält, immer $K$ an Stelle von $\dfrac Ka$, und in der letzten Formel $-Kx\cos\delta$ an Stelle von $-\dfrac Ka x\cos\delta\cos A$.

Die Entwickelung von $x,y,z$ nach Potenzen von $s$ in dem allgemeinern Falle bei der einem andern Handbuche entlehnten Notiz [12] geschieht mit Hülfe der Differentialgleichungen der kürzesten Linie. Wegen
\[
z=axx+2bxy+cyy+\ldots
\]
lauten dieselben
\[
\begin{aligned}
-\frac{\mathrm ddx}{\mathrm ds^2}&=(2ax+2by+3exx+\ldots)\frac{\mathrm ddz}{\mathrm ds^2}\\
-\frac{\mathrm ddy}{\mathrm ds^2}&=(2bx+2cy+3fxx+\ldots)\frac{\mathrm ddz}{\mathrm ds^2}.
\end{aligned}
\]
\par}
\noindent IX.\hfill 13\par

\clearpage
\noindent 98\hfill BEMERKUNGEN.\quad GEODÄTISCHE LINIE.\hfill\mbox{}\par
{\small
\noindent Also ist für den Anfangspunkt
\[
\left(\frac{\mathrm ddx}{\mathrm ds^2}\right)_1=0,\qquad\left(\frac{\mathrm ddy}{\mathrm ds^2}\right)_1=0;
\]
da ausserdem für diesen
\[
\left(\frac{\mathrm dx}{\mathrm ds}\right)_1=\cos\theta,\quad\text{\raisebox{1.2ex}{,}}\quad\left(\frac{\mathrm dy}{\mathrm ds}\right)_1=\sin\theta
\]
ist, so wird mithin zunächst
\[
x=s\cos\theta+\tfrac16s^3(\ldots),\qquad y=s\sin\theta+\tfrac16s^3(\ldots),
\]
und daher
\[
z=ss(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2)+s^3(e\cos\theta^3+3f\cos\theta^2\sin\theta+3g\cos\theta\sin\theta^2+h\sin\theta^3)+\ldots\ .
\]
Aus den Differentialgleichungen folgt jetzt weiter für den Anfangspunkt
\[
\begin{aligned}
\left(\frac{\mathrm d^3x}{\mathrm ds^3}\right)_1&=-4(a\cos\theta+b\sin\theta)(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2)\\
\left(\frac{\mathrm d^3y}{\mathrm ds^3}\right)_1&=-4(b\cos\theta+c\sin\theta)(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2),
\end{aligned}
\]
womit die angegebenen Reihen für $x$ und $y$ erhalten werden. Die Differenz des geodätischen und des beobachteten Azimuthes ergibt sich aus der Gleichung:
\[
\text{\raisebox{-.6ex}{.}}\quad\operatorname{tang}(\theta-Z)=\frac{x\sin\theta-y\cos\theta}{x\cos\theta+y\sin\theta}
\]
oder
\[
\theta-Z=\tfrac23ss(\tfrac12(c-a)\sin2\theta+b\cos2\theta)(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2)+s^4(\ldots),
\]
aus der für
\[
\theta=\zeta,\quad Z=\mathfrak Z\quad\text{und}\quad a=\frac1{2R},\quad b=0,\quad c=\frac1{2R'},\quad\frac{\cos\zeta^2}{R}+\frac{\sin\zeta^2}{R'}=\frac1\rho
\]
und mit den Werthen von $R,R',\rho$ für das Rotationsellipsoid, S.\ 94, die auf S.\ 95 gegebene Formel hervorgeht. Auch die Notiz [12] dürfte aus der Zeit um 1820 stammen.

Über die Notiz [13], die sich auf einem einzelnen Blatte befindet, ist der Brief an \textsc{Olbers} vom 14. Mai 1826 zu vergleichen. Die Schlussformel heisst bei \textsc{Gauss} $Q=\tfrac16\dfrac{ss}{h\rho}P$, weil \textsc{Gauss} in der Formel \textsuperscript{.}für $-Q$, aus Versehen, $\dfrac{ss}{a\rho}$ an Stelle von $\dfrac{ss}{aa\rho}$ geschrieben und in der Formel für $P$ den Factor $\dfrac1\rho$ weg-\linebreak
\textsuperscript{.}gelassen hatte.\hfill\textsc{Krüger, Börsch.}\par
}
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\clearpage
\begin{center}
{\Large BRIEFWECHSEL.}\par\vspace{10mm}
{\large [Änderung der Polhöhe mit der Höhe.]}\par\vspace{8mm}
\textsc{Gauss} an \textsc{J. J. Baeyer}.\quad Göttingen, 22. Junius 1853.
\end{center}
Ich habe Ihnen noch meinen verbindlichsten Dank abzustatten für Ihr gütiges Schreiben vom 19. Mai und für die interessanten Mittheilungen, die Verbindung der verschiedenen Dreieckssysteme betreffend. Dass dieser Dank etwas verspätet ist, muss ich damit entschuldigen, dass ich auf die in Ihrem Briefe aufgestellte Frage nicht gleich eine angemessene Antwort geben konnte. Erinnerlich war mir nicht, sie irgend wo berührt gefunden zu haben, und an einigen Plätzen, wo man ein Eingehen darauf wohl hätte erwarten mögen, fand sich nichts. Es blieb mir also nichts übrig, als erst selbst eine Untersuchung darüber anzustellen, wobei ich bald zu der Überzeugung kam, dass hier mit blossen Aperçüs nichts auszurichten ist, sondern eine tiefer eindringende Untersuchung unerlässlich ist.

Was ich in dieser Hinsicht zunächst zu bemerken habe, erläutere ich durch beistehende Figur, die in der Meridianebene des Punktes $A$ gedacht werden muss. Es ist dabei $DAE$ ein Theil der Erdoberfläche (d.\ i.\ ihres Schnittes mit der Meridianebene), $AB$ stellt (nach beliebigem Maassstabe) die Gravitation in $A$ vor (d.\ i.\ die Anziehung gegen den Erdkörper), $BC$ parallel mit dem Erdäquator nach demselben Maassstabe die Centrifugalkraft, also $AC$ die Schwere.

In der Fortsetzung der Geraden $CA$ nach oben sei ein zweiter Punkt $a$, daselbst (immer in dem vorigen Maassstabe) $ab$ die Richtung und Grösse der
\par\noindent\hfill $13^{*}$\par

\clearpage
\noindent 100\hfill BRIEFWECHSEL.\hfill\mbox{}\par
\noindent Gravitation, $bc$ parallel mit $BC$ die Centrifugalkraft, also $ac$ die Schwere in $a$. Sie bemerken sehr richtig, dass $ab<AB$, hingegen $bc>BC$.
\begin{center}
\begin{tikzpicture}[x=.007cm,y=-.007cm,line width=.45pt]
\coordinate (a) at (398,80);
\coordinate (b) at (320,248);
\coordinate (c) at (426,197);
\coordinate (A) at (395,563);
\coordinate (B) at (293,716);
\coordinate (C) at (395,669);
\draw (a)--(A)--(C);
\draw (a)--(b)--(c)--cycle;
\draw (A)--(B)--(C);
\draw (143,614) .. controls (216,583) and (318,563) .. (A)
 .. controls (478,563) and (578,586) .. (637,614);
\node[anchor=south west,inner sep=1pt] at (a) {$a$};
\node[anchor=east,inner sep=3pt] at (b) {$b$};
\node[anchor=west,inner sep=3pt] at (c) {$c$};
\node[anchor=south west,inner sep=2pt] at (A) {$A$};
\node[anchor=east,inner sep=3pt] at (B) {$B$};
\node[anchor=west,inner sep=3pt] at (C) {$C$};
\node[anchor=south,inner sep=3pt] at (143,614) {$D$};
\node[anchor=south,inner sep=3pt] at (637,614) {$E$};
\end{tikzpicture}
\end{center}
Allein dies ist \textls[150]{nicht ausreichend}, um über die Verschiedenheit der in $A$ und $a$ beobachteten Richtung der Schwere (Lothlinie) gegen den Äquator zu urtheilen, da man nicht berechtigt ist anzunehmen, dass $ab$ mit $AB$ parallel sei; in der That ist die Ungleichheit der Richtungen von $ab$ und $AB$ von derselben Ordnung, wie die aus den zwei von Ihnen angeführten Ursachen entspringende Ungleichheit der Winkel $BAC$ und $bac$. Nach einem blossen Aperçu würde man geneigt sein, zu vermuthen, dass die beiden Geraden $AB$ und $ab$, auf beiden Seiten indefinite fortgesetzt, sich nicht oben, sondern unten schneiden müssten, in welchem Falle dann diese dritte Ursache in demselben Sinne wirken würde, nemlich die Polhöhe in $a$ grösser zu machen als in $A$. Allein eine tiefer eindringende Untersuchung zeigt, dass diese Präsumption falsch ist, und dass $ab$ mit $aAC$ einen grössern und nicht einen kleinern Winkel macht als $AB$ mit $AC$, daher also diese dritte Ursache den beiden ersten \textls[150]{entgegen} wirkt und es auf das Quantitative ankommt, um sicher zu werden, ob nicht gar die Polhöhe in $a$ kleiner wird als in $A$.

Zu einer solchen Untersuchung fehlte mir nun damals die Zeit, auch abgesehen von einem nicht günstigen Gesundheitszustande. Jedoch habe ich, sobald ich es möglich machen konnte, die Untersuchung für den Fall, wo die Erde wie homogen betrachtet wird, durchgeführt. Das Resultat war, dass die Polhöhe in $a$ um
\[
206\,265''\cdot\frac s{a_0}\sin2\varphi\cdot K
\]
grösser ist als in $A$, wo $a_0$ den Halbmesser des Äquators, $s$ die Höhe $Aa$

\clearpage
\noindent\mbox{}\hfill ÄNDERUNG DER POLHÖHE MIT DER HÖHE.\hfill 101\par
\noindent in obiger Figur, $\varphi$ die Polhöhe in $A$, und $K$ einen Coefficienten bedeutet, der aber in der Voraussetzung der Homogeneität schlechthin der Abplattung gleich wird $=\theta$, übrigens aber eben nur auf die erste Ordnung der Abplattung genau ist, was jedenfalls hier vollkommen zureicht. Ich bemerke noch, dass dies $K$ wie aus drei Theilen zusammengesetzt betrachtet werden kann: $+\tfrac25\theta$ in Folge des Umstandes, dass $bc>BC$; $+\tfrac45\theta$ in Folge des Umstandes, dass $ab<AB$ und $-\tfrac15\theta$ in Folge des Nichtparallelismus von $ab$ und $AB$. Ich wollte Ihnen jedoch dies Resultat nicht gleich mittheilen, weil ich wünschte, die Untersuchung von der Voraussetzung der Homogeneität der Erde unabhängig zu machen. Ganz unabhängig von aller Voraussetzung ist es natürlich nicht möglich, ein Resultat zu erhalten. Meiner weitern Untersuchung sollte aber weiter keine Voraussetzung zum Grunde liegen, als diejenige, der (in einer oder andern Form) der berühmte \textsc{Clairaut}sche Lehrsatz
\[
\tfrac52\frac hg=\theta+\frac{g'-g}g
\]
zum Grunde liegt, wo $g$ und $g'$ die Schwere am Äquator und Pol und $h$ die Centrifugalkraft am Äquator bedeuten. Die Gültigkeit dieses Lehrsatzes ist nemlich abhängig davon, dass man entweder den Erdkörper aus ähnlichen Schichten zusammengesetzt sich vorstellt (Dichtigkeit in allen Punkten Einer Schicht dieselbe, aber in verschiedenen Schichten beliebig ungleich) oder auch bloss annimmt, die Erde sei ein elliptisches Sphäroid, oder drittens auch nur, dass der Zuwachs der Pendellänge vom Äquator zum Pol dem Quadrate des Sinus der Polhöhe proportional sei. Alles übrigens, indem man Grössen der zweiten Ordnung der Abplattung ignorirt.

Diese weitere Untersuchung habe ich jetzt auch ausgeführt, freilich nicht gerade in der Form einer Zusammensetzung des Resultats aus den gedachten drei Theilen, die sich aber doch darin wiederfinden lassen. Diese drei Theile verhalten sich hier aber nicht mehr wie die Zahlen $+2$, $+4$, $-1$, sondern die dritte wird einem complicirtern Ausdruck entsprechen. Das Endresultat wird aber merkwürdigerweise sehr einfach, nemlich
\[
K=\frac{g'-g}g,
\]
welches also das vorhergehende specielle unter sich begreift, da bekanntlich bei homogener Zusammensetzung des Erdkörpers

\begingroup
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 102}\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\textbf{BRIEFWECHSEL.\quad ÄNDERUNG DER POLHÖHE MIT DER HÖHE.}}\makebox[12mm][r]{}\par\medskip

\[
\theta=\frac{g'-g}{g}=\tfrac54\frac hg
\]
\noindent wird (die \textsc{Newton}sche Abplattung).

Bei dieser neuen umfassenden Form wird, wenn ich mit \textsc{Sabine}
\[
\frac{g'-g}{g}=\frac1{192{,}7}
\]
\noindent setze, die Polhöhe in \(a\)
\[
=\varphi+1070''\,.\,\frac{s}{a_0}\sin 2\varphi.
\]

Also für die höchsten Berge in Schlesien nur etwa \(\tfrac14\) Secunde. Ich muss
Ihnen indessen offenherzig gestehen, dass ich die ganze Untersuchung nur wie
eine theoretische Curiosität betrachten kann, der durchaus alle praktische Bedeutung
abgeht. Sie hätte eine solche nur dann, wenn auf der glatten Erdoberfläche
\(DAE\) eine dünne hohe Säule \(Aa\) errichtet wäre, auf deren Gipfel
wie am Fuss man die Polhöhe beobachten könnte. In der Wirklichkeit, wo
\(a\) etwa auf einem hohen Berge liegt, kann man erstlich dem Punkt \(A\) gar
nicht beikommen, und wenn man es auch könnte, und die Ungleichheit der
Richtung der Lothlinie in \(A\) und \(a\) durch Messungen scharf bestimmen
könnte, so hätte man doch gar kein Recht, obige Formel wie diesen Unterschied
darstellend zu betrachten, da die Anziehungen der oberhalb des
Niveaus von \(A\) liegenden Bestandtheile des Erdkörpers viel grössere und
einem Calcül gar nicht zu unterwerfende Ungleichheiten in den Endresultaten
für die Schwere in \(A\) und \(a\) hervorbringen werden.

Ich habe mich über diesen Gegenstand im Allgemeinen in meiner Schrift
von 1828 über den Breitenunterschied von Göttingen und Altona, p.~73 [vergl.\
diesen Band, S.~49], bereits so ausgesprochen, dass ich jetzt nichts Besseres
darüber zu sagen weiss.

\begin{center}\rule{.18\textwidth}{.4pt}\end{center}
{\small
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
Der vorstehende Brief, von dem eine Abschrift im Gauss-Archiv vorhanden ist, ist abgedruckt in den
»Protocollen der Verhandlungen der permanenten Commission der europäischen Gradmessung vom 23. bis
29. September 1869 in Florenz«. (Als Manuscript gedruckt.) S.~30---32.
\par\hfill\textsc{Krüger, Börsch.}\hspace{.06\textwidth}\par
}
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\par\clearpage

\vspace*{.09\textheight}
\begin{center}{\LARGE N\,A\,C\,H\,L\,A\,S\,S.}\end{center}
\vspace{.05\textheight}
\begin{center}
[1.]\\[.5ex]
Reduction der sphärischen Dreieckswinkel \(A,B,C\) auf die Chordenwinkel\\
\(\mathfrak{A},\mathfrak{B},\mathfrak{C}\).
\end{center}

\noindent\begin{minipage}[t]{.65\textwidth}
\setlength{\parindent}{1.5em}
\indent Man beschreibe um das Dreieck einen Kreis.\\
Also die 3 Vierecke das Maass [der Correctionen].

Man mache
\[
\frac{a}{\sin A}=\frac{b}{\sin B}=\frac{c}{\sin C}=\nu
\]
\[
\nu a\cos A=\alpha,\quad \nu b\cos B=\beta,\quad \nu c\cos C=\gamma.
\]
\noindent Dann sind die Reductionen
\[
\frac{\beta+\gamma}{8},\quad
\frac{\alpha+\gamma}{8},\quad
\frac{\alpha+\beta}{8}.
\]
\end{minipage}\hfill
\begin{minipage}[t]{.33\textwidth}
\vspace{0pt}\centering
\begin{tikzpicture}[x=1.55cm,y=1.55cm,line width=.45pt]
\coordinate (A) at (-.01,1.39);
\coordinate (B) at (-1.298,-.50);
\coordinate (C) at (1.298,-.50);
\coordinate (O) at (.005,0);
\path (A)--(B) coordinate[pos=.52] (AB);
\path (A)--(C) coordinate[pos=.514] (AC);
\path (B)--(C) coordinate[pos=.502] (BC);
\draw (0,0) circle[radius=1.39];
\draw (A)--(B)--(C)--cycle;
\draw (AB)--(O)--(AC) (O)--(BC);
\node[above,inner sep=1pt] at (A) {\(A\)};
\node[left,inner sep=1.5pt] at (B) {\(B\)};
\node[right,inner sep=1.5pt] at (C) {\(C\)};
\node[font=\scriptsize,inner sep=0pt] at (-.035,.32) {\(180^\circ-\mathfrak A\)};
\node[font=\scriptsize,inner sep=0pt] at (-.46,-.11) {\(180^\circ-\mathfrak B\)};
\node[font=\scriptsize,inner sep=0pt] at (.45,-.11) {\(180^\circ-\mathfrak C\)};
\end{tikzpicture}
\end{minipage}
\par\bigskip

\begin{center}
[2.]\\[.5ex]
{[Bedingung dafür, dass 3 Punkte auf der Oberfläche einer Kugel}\\
auf einem grössten Kreise liegen.]
\end{center}

Dass drei Punkte auf der Oberfläche einer Kugel, deren Längen und
Breiten resp.
\[
\begin{array}{l}
L,\ B\\
L',\ B'\\
L'',\ B''
\end{array}
\]
\noindent sind, in einem grössten Kreise liegen, davon ist die Bedingungsgleichung:
\[
\operatorname{tang}B\sin(L'-L'')+\operatorname{tang}B'\sin(L''-L)+
\operatorname{tang}B''\sin(L-L')=0.
\]

\begin{center}\rule{.18\textwidth}{.4pt}\end{center}

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 104}\makebox[\dimexpr\linewidth-24mm\relax][c]{\scriptsize\textbf{BEMERKUNGEN.\quad REDUCTION DER SPHÄRISCHEN DREIECKSWINKEL ETC.}}\makebox[12mm][r]{}\par\medskip

\vspace*{.11\textheight}
{\small
\begin{center}\textbf{BEMERKUNGEN.}\end{center}

Die Notiz [1] ist in ein Rechnungsheft für die hannoversche Gradmessung eingetragen. \textsc{Gauss} hat
hier als Werthe der Correctionen \(\frac{\beta+\gamma}{4}\), \(\frac{\alpha+\gamma}{4}\), \(\frac{\alpha+\beta}{4}\) angegeben. Die Reduction von \(A\) auf \(\mathfrak A\) kann man
aus der Gleichung
\[
\cos\mathfrak A=\sin\frac b{2r}\sin\frac c{2r}
+\cos\frac b{2r}\cos\frac c{2r}\cos A,\quad (r=\text{Radius der Kugel})
\]
\noindent erhalten, die entwickelt zunächst
\[
A-\mathfrak A=\frac1{4rr}\,.\,\frac{bc}{\sin A}
-\frac1{8rr}(bb+cc)\operatorname{cotang}A\ldots
\]
\noindent liefert. Beschränkt man sich auf die Glieder zweiter Ordnung, so kann man
\[
bb+cc=aa+2bc\cos A
\]
\noindent setzen. Damit ergibt sich
\[
A-\mathfrak A=\frac1{8rr}(2bc\sin A-aa\operatorname{cotang}A)
=\frac1{8rr}(bb\operatorname{cotang}B+cc\operatorname{cotang}C).
\]
\noindent Zu demselben Ergebniss gelangt man, wenn man bedenkt, dass \(A-\mathfrak A\) gleich dem Excesse des sphärischen
Vierecks ist, dessen Eckpunkte der Pol des Dreiecks, die Fusspunkte der Lothe von diesem auf die Seiten
\(b\) und \(c\) und der Punkt \(A\) sind.

Die Notiz [2] befindet sich auf dem letzten Blatte des \textsc{Gauss}schen Exemplars der »Analytischen
Trigonometrie von G. S. \textsc{Klügel}. Braunschweig 1770«. Nach einer von \textsc{Gauss} gehaltenen Vorlesung:
»Anleitung zur höhern Geodäsie«, von der eine Nachschrift vorliegt, gründet sich die Ableitung der in [2]
gegebenen Bedingungsgleichung darauf, dass, wenn
\[
\begin{aligned}
m&=n\sin(\varphi-\Phi)\\
m'&=n\sin(\varphi'-\Phi)\\
m''&=n\sin(\varphi''-\Phi)
\end{aligned}
\]
\noindent ist, alsdann
\[
m\sin(\varphi'-\varphi'')+m'\sin(\varphi''-\varphi)+m''\sin(\varphi-\varphi')=0
\]
\noindent wird. Bedeutet nun \(i\) den Neigungswinkel der Ebene des grössten Kreises gegen die Äquatorebene, und
werden die Längen \(L-L_0\), \(L'-L_0\), \(L''-L_0\) von dem durch den Durchschnitt beider gehenden Meridian
an gezählt, so ist aber
\[
\begin{aligned}
\operatorname{tang}B&=\operatorname{tang}i\sin(L-L_0)\\
\operatorname{tang}B'&=\operatorname{tang}i\sin(L'-L_0)\\
\operatorname{tang}B''&=\operatorname{tang}i\sin(L''-L_0).
\end{aligned}
\]
\par\hfill\textsc{Krüger, Börsch.}\hspace{.06\textwidth}\par
}
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\par\clearpage

\thispagestyle{empty}
\vspace*{\fill}
\begin{center}
\LARGE
CONFORME DOPPELPROJECTION\\[.5ex]
DES SPHÄROIDS AUF DIE KUGEL\\[.5ex]
UND DIE EBENE.
\end{center}
\vspace*{\fill}

\par\clearpage

\thispagestyle{empty}
\null

\par\clearpage

\vspace*{.11\textheight}
\begin{center}{\LARGE N\,A\,C\,H\,L\,A\,S\,S.}\end{center}
\vspace{.05\textheight}
\begin{center}
[I.]\par\bigskip
{\Large DAS ELLIPTISCHE SPHÄROID\\
{[AUF DIE KUGEL ÜBERTRAGEN].}}\par\bigskip
\rule{.09\textwidth}{.4pt}\par\bigskip
[1.]
\end{center}

Die erste Aufgabe ist die Übertragung der Oberfläche des Ellipsoids auf
die Kugelfläche.

[Es sei]
\[
\begin{array}{l@{\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;}l}
\varphi & \text{Polhöhe auf dem Sphäroid}\\
\psi & \text{correspondirende Polhöhe auf der Kugel}\\
e & \text{Excentricität}\\
a & \text{Halbmesser des Äquators.}
\end{array}
\]
\noindent [Dann ist, vergl.\ Band IV, Art.~13, S.~207 u.\ f.]
\[
\frac{\mathrm d\psi}{\cos\psi}
=\frac{(1-ee)\,\mathrm d\varphi}{\cos\varphi(1-ee\sin\varphi^2)}
\]
\noindent oder
\[
\operatorname{tang}(45^\circ+\tfrac12\psi)
=\operatorname{tang}(45^\circ+\tfrac12\varphi)
\left(\frac{1-e\sin\varphi}{1+e\sin\varphi}\right)^{\frac12 e}\,.\,\text{Const.}
\]

\noindent Jede unendlich kleine Figur auf der Kugel wird so der correspondirenden
auf dem Sphäroid ähnlich, und gleich, wenn man den Halbmesser der Kugel
\(r=\frac{a\cos\varphi}{\cos\psi\surd(1-ee\sin\varphi^2)}\) setzt. Soll \(r\) für \(\varphi=P\)
ein Maximum werden, so setzt man den constanten Multiplicator
\(=\bigl(\frac{1+e\sin P}{1-e\sin P}\bigr)^{\frac12 e}\), wodurch auf jenem Parallel
auch \(\psi=P\) wird. Man hat dann eben daselbst die vollkommenste Gleich-
\par\smallskip
\noindent\hfill \(14^{*}\)\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 108}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{NACHLASS.}}\makebox[12mm][r]{}\par\medskip

\noindent heit der Figuren, wenn man den Halbmesser der Kugel
\(=\frac a{\surd(1-ee\sin P^2)}\) setzt. Für andere Parallele sind dann die Lineargrössen
auf dem Sphäroid zu denen auf der Kugel wie
\[
\frac{\cos\varphi\surd(1-ee\sin P^2)}{\cos\psi\surd(1-ee\sin\varphi^2)}:1=1:n.
\]

\noindent [Hieraus folgt
\[
\frac{\mathrm d\log n}{\mathrm d\psi}=\Big]
\frac{\mathrm dn}{n\,\mathrm d\psi}=\frac{\sin\varphi-\sin\psi}{\cos\psi}.
\]

\noindent Die Darstellung eines Stückes der geodätischen Linie auf der Kugel wird
hier ein kleiner Kreis; setzt man dessen Radius \(=R\), so ist
\[
\operatorname{cotang} R=\frac{\sin\varphi-\sin\psi}{\cos\psi}\sin\zeta
\left[=\frac{\mathrm d\log n}{\mathrm d\psi}\sin\zeta\right],
\]
\noindent [wo] \(\zeta\) [das] Azimuth [der geodätischen Linie bedeutet].

[Die Darstellung ist] concav nach Süden, wenn \(\sin\varphi>\sin\psi\) ist.

\bigskip
\begin{center}[2.]\end{center}
Es sei
\[
\begin{aligned}
\sin\varphi&=s\\
\sin\psi&=\sigma,
\end{aligned}
\]
\noindent [also]
\[
\begin{aligned}
\frac{\mathrm ds}{\mathrm d\sigma}
&=\frac{(1-eess)(1-ss)}{(1-ee)(1-\sigma\sigma)}
=\frac{1-(1+ee)ss+ees^4}{(1-ee)(1-\sigma\sigma)}\\
\frac{\mathrm{dd}s}{\mathrm d\sigma^2}
&=\frac{(1-eess)(1-ss)}{(1-ee)^2(1-\sigma\sigma)^2}
\{(2-2ee)\sigma-(2+2ee)s+4ees^3\}
\end{aligned}
\]
\noindent\hfill u.\ s.\ w.\hfill\null\par

\noindent Für [\(\varphi=\)] \(\psi=P\) werden diese Werthe:
\[
\begin{aligned}
\frac{\mathrm ds}{\mathrm d\sigma}
&=\frac{1-ee\sin P^2}{1-ee}\\
\frac{\mathrm{dd}s}{\mathrm d\sigma^2}
&=-\frac{4ee}{(1-ee)^2}(1-ee\sin P^2)\sin P\\
\mathopen{\Big[}\frac{\mathrm d^3s}{\mathrm d\sigma^3}
&=-2ee\frac{1-ee\sin P^2}{(1-ee)^3\cos P^2}
\{3-ee-(3+13ee)\sin P^2+14ee\sin P^4\}\Big].
\end{aligned}
\]
\noindent Folglich
\[
\sin\varphi=\sin P+\frac{1-ee\sin P^2}{1-ee}(\sin\psi-\sin P)
-\frac{2ee}{(1-ee)^2}(1-ee\sin P^2)\sin P(\sin\psi-\sin P)^2-\ldots
\]

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\textbf{CONFORME PROJECTION DES SPHÄROIDS AUF DIE KUGEL.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 109}\par\medskip

\noindent [oder]
\[
\begin{gathered}
\sin\varphi-\sin\psi=\frac{ee\cos P^2}{1-ee}(\sin\psi-\sin P)
-\frac{2ee}{(1-ee)^2}(1-ee\sin P^2)\sin P(\sin\psi-\sin P)^2\\
-\left[\frac{ee}{3(1-ee)^3}\,.\,\frac{1-ee\sin P^2}{\cos P^2}
\{3-ee-(3+13ee)\sin P^2+14ee\sin P^4\}(\sin\psi-\sin P)^3\right]\ldots.
\end{gathered}
\]
\noindent Ferner ist
\[
\cos\psi^2=\cos P^2-2\sin P(\sin\psi-\sin P)-[(\sin\psi-\sin P)^2].
\]
\noindent Also
\[
\begin{aligned}
&\frac{\mathrm d\log n}{\mathrm d\sin\psi}
\left[=\frac{\sin\varphi-\sin\psi}{\cos\psi^2}\right]\\
&=\frac{ee}{1-ee}(\sin\psi-\sin P)-\frac{2e^4\sin P}{(1-ee)^2}(\sin\psi-\sin P)^2
-\frac{e^4(5-ee(3+14\sin P^2))}{3(1-ee)^3}(\sin\psi-\sin P)^3\ldots
\end{aligned}
\]
\noindent und
\[
\begin{aligned}
\log n
&=\frac{ee}{2(1-ee)}(\sin\psi-\sin P)^2
-\frac{2e^4\sin P}{3(1-ee)^2}(\sin\psi-\sin P)^3\ldots\\
&=\alpha(\sin\psi-\sin P)^2-\beta(\sin\psi-\sin P)^3\ldots.
\end{aligned}
\]
\noindent [Für den Abplattungswerth \(\frac1{303{,}45..}\) und \(P=51^\circ31'48''{,}70\) ist]
\[
\begin{array}{@{}r@{\quad}l@{}}
\makebox[25mm][s]{\(\displaystyle\frac{ee}{1-ee}\)\hfill .\hfill .\hfill .\hfill .\hfill .}
&7{,}821\,0885\\[.7ex]
\makebox[25mm][s]{\(\displaystyle\frac{\mathrm{Mod.}}2\)\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}
&9{,}336\,7543\\[.7ex]\hline
\log\alpha=&7{,}157\,8428\\[.5ex]
\makebox[25mm][s]{\(\displaystyle\frac{ee}{1-ee}\)\hfill .\hfill .\hfill .\hfill .\hfill .}
&7{,}821\,0885\\[.7ex]
\makebox[25mm][s]{\(\tfrac43\)\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}
&0{,}124\,9387\\
\makebox[25mm][s]{\(\sin P\)\hfill .\hfill .\hfill .\hfill .\hfill .}
&9{,}893\,7263\\\hline
\log\beta=&4{,}997\,5963
\end{array}
\]
\noindent [also für briggische Logarithmen]
\[
\log n=0{,}001\,4382.78(\sin\psi-\sin P)^2-0{,}000\,0099.45(\sin\psi-\sin P)^3\ldots.
\]

\begin{center}[3.]\end{center}
Ferner ist
\[
\begin{aligned}
\frac{\mathrm ds}{\mathrm d\psi}
&=\frac{1-(1+ee)ss+ees^4}{(1-ee)\surd(1-\sigma\sigma)},\\
\frac{\mathrm{dd}s}{\mathrm d\psi^2}
&=\frac{(1-ss)(1-eess)}{(1-ee)^2(1-\sigma\sigma)}
\{(1-ee)\sigma-2(1+ee)s+4ees^3\}
\end{aligned}
\]
\noindent\hfill u.\ s.\ w.\hfill\null\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 110}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{NACHLASS.}}\makebox[12mm][r]{}\par\medskip

\noindent Also für [\(\varphi=\)] \(\psi=P\):
\[
\begin{aligned}
\frac{\mathrm ds}{\mathrm d\psi}
&=\frac{(1-ee\sin P^2)\cos P}{1-ee}\\
\frac{\mathrm{dd}s}{\mathrm d\psi^2}
&=-\frac{(1-ee\sin P^2)\sin P}{(1-ee)^2}(1+3ee-4ee\sin P^2)\\
\mathopen{\Big[}\frac{\mathrm d^3s}{\mathrm d\psi^3}
&=-\frac{(1-ee\sin P^2)\cos P}{(1-ee)^3}
\{1+4ee-e^4-(18ee+14e^4)\sin P^2+28e^4\sin P^4\},
\end{aligned}
\]
\noindent folglich]
\[
\begin{gathered}
\sin\varphi=\sin P+\frac{(1-ee\sin P^2)\cos P}{1-ee}(\psi-P)
-\frac{(1-ee\sin P^2)\sin P}{2(1-ee)^2}(1+3ee-4ee\sin P^2)(\psi-P)^2\\
-\left[\frac{(1-ee\sin P^2)\cos P}{6(1-ee)^3}
\{1+4ee-e^4-(18ee+14e^4)\sin P^2+28e^4\sin P^4\}(\psi-P)^3\right]\ldots.
\end{gathered}
\]
\noindent [Da]
\[
\sin\psi=\sin P+\cos P\,.\,(\psi-P)-\tfrac12\sin P\,.\,(\psi-P)^2
-[\tfrac16\cos P\,.\,(\psi-P)^3]\ldots
\]
\noindent [ist, so wird]
\[
\begin{aligned}
\sin\varphi-\sin\psi&=\frac{ee\cos P^3}{1-ee}(\psi-P)\\
&\quad-\frac{ee}{2(1-ee)^2}\sin P\{5-ee-(5+3ee)\sin P^2+4ee\sin P^4\}(\psi-P)^2\\
&\quad-\Big[\frac{ee}{6(1-ee)^3}\cos P\{7-4ee+e^4-(19+18ee-e^4)\sin P^2\\
&\qquad\qquad\qquad+(46ee+14e^4)\sin P^4-28e^4\sin P^6\}(\psi-P)^3\Big]\ldots.
\end{aligned}
\]
\noindent [Mit]
\[
\cos\psi=\cos P-\sin P\,.\,(\psi-P)-[\tfrac12\cos P\,.\,(\psi-P)^2]\ldots
\]
\noindent [folgt daher]
\[
\begin{aligned}
&\frac{\mathrm d\log n}{\mathrm d\psi}
\left[=\frac{\sin\varphi-\sin\psi}{\cos\psi}\right]\\
&\quad=\frac{ee}{1-ee}\cos P^2\,.\,(\psi-P)
-\tfrac12\frac{ee}{1-ee}\sin P\cos P
\left(3+4\frac{ee}{1-ee}\cos P^2\right)(\psi-P)^2\\
&\qquad-\Big\{\frac{ee}{1-ee}(\tfrac23\cos P^2-\tfrac12\sin P^2)
-\left(\frac{ee}{1-ee}\right)^2(4\sin P^2-\tfrac53\cos P^2)\cos P^2\\
&\qquad\qquad\qquad-\left(\frac{ee}{1-ee}\right)^3
(4\sin P^2-\tfrac23\cos P^2)\cos P^4\Big\}(\psi-P)^3\ldots.
\end{aligned}
\]

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\textbf{CONFORME PROJECTION DES SPHÄROIDS AUF DIE KUGEL.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 111}\par\medskip

\begin{center}[4.]\end{center}
[Man setze
\[
\psi-P=\frac{x\surd(1-ee\sin P^2)}a
\]
\noindent und]
\[
\frac{ee}{1-ee}=h;
\]
\noindent \(x\) [sei] nach Süden positiv.\quad [Dann wird]
\[
\begin{aligned}
\log n&=\tfrac12h\cos P^2\,\frac{xx(1-ee\sin P^2)}{aa}\\
&\quad+\tfrac12h\sin P\cos P(1+\tfrac43h\cos P^2)
\frac{x^3(1-ee\sin P^2)^{\frac32}}{a^3}\\
&\quad-\{h(\tfrac16\cos P^2-\tfrac18\sin P^2)
-hh(\sin P^2-\tfrac5{12}\cos P^2)\cos P^2\\
&\qquad\qquad-h^3(\sin P^2-\tfrac16\cos P^2)\cos P^4\}
\frac{x^4(1-ee\sin P^2)^2}{a^4}
\end{aligned}
\]
\noindent\hfill etc.\hfill\null\par

\bigskip
\begin{center}[5.]\end{center}
[Ist \(\xi\) der dem \(x\) entsprechende Werth auf dem Sphäroid, so ist
\[
\frac{\mathrm d\xi}{\mathrm dx}=\frac1n=1-\log n+\tfrac12(\log n)^2\ldots,
\]
\noindent also, wenn noch]
\[
r=\frac a{\surd(1-ee\sin P^2)}
\]
\noindent [gesetzt wird:]
\[
\xi=x-\alpha x^3-\beta x^4+\gamma x^5\ldots;
\]
\[
\begin{aligned}
\alpha&=\frac{h\cos P^2}{6rr}\\
\beta&=\frac{h\sin P\cos P}{8r^3}(1+\tfrac43h\cos P^2)\\
\gamma&=\frac1{r^4}\{h(\tfrac1{30}\cos P^2-\tfrac1{40}\sin P^2)
-hh(\tfrac15\sin P^2-\tfrac{13}{120}\cos P^2)\cos P^2\\
&\qquad\qquad-h^3(\tfrac15\sin P^2-\tfrac1{30}\cos P^2)\cos P^4\}.
\end{aligned}
\]
\par
\endgroup

\begingroup
\clearpage
\noindent112\hfill\textsc{Nachlass.}\hfill\mbox{}\par\bigskip
\begin{center}[6.]\end{center}
Zur Berechnung [von $\psi$ oder $\varphi$] kann auch dienen, wenn
\[
\varphi=P+\delta
\]
gesetzt wird:
\[
\begin{aligned}
\psi&=P+\frac{1-ee}{1-ee\sin P^2}\delta+\tfrac34\frac{ee(1-ee)\sin2P}{(1-ee\sin P^2)^2}\delta\delta+\text{ etc.}\\[5pt]
&=\varphi-\frac{ee\cos P^2}{1-ee\sin P^2}\delta+\tfrac34\frac{ee(1-ee)\sin2P}{(1-ee\sin P^2)^2}\delta\delta+\text{ etc.};
\end{aligned}
\]
[wenn]
\[
\psi=P+\varepsilon
\]
gesetzt wird:
\[
\varphi=\psi+\frac{ee\cos P^2}{1-ee\sin P^2}\varepsilon-\tfrac34\frac{ee(1-ee\sin P^2)\sin2P}{(1-ee)^2}\varepsilon\varepsilon-\text{ etc.}
\]
\bigskip
\begin{center}[7.]\end{center}
[Setzt man]
\[
\begin{aligned}
e\sin\varphi&=\sin u\\
e\sin P&=\sin U,
\end{aligned}
\]
[so ist auch]
\[
\psi=\varphi-\cos\tfrac12(\varphi+\psi).Ae\log\frac{\operatorname{tang}(45^\circ+\frac12u)}{\operatorname{tang}(45^\circ+\frac12U)}\ldots,
\]
wo
\[
A=\frac{206\,265}{\mathrm{Mod.}}.
\]
[Für den Abplattungswerth $\dfrac1{302{,}68}$ ist] $\log Ae=4{,}586\,3052$.

Sehr nahe [ist]
\[
\varphi=\psi+\frac{ee}{1-ee}(\psi-P)\cos(\tfrac14P+\tfrac34\psi)^2,
\]
genauer
\[
\varphi=\psi+\frac{ee}{1-ee}(\psi-P)\cos(\tfrac14P+\tfrac34\varphi)^2,
\]
noch genauer
\[
\varphi=\psi+\frac{ee(\varphi-P)\sqrt[3]{(\cos\frac12(\varphi-P))}.\cos\frac12(\varphi+P)\cos\frac12(\varphi+\psi)}{1-ee\sin\frac12(P+\varphi)^2},
\]
oder noch genauer, wenn der Nenner $=1-ee\sin P\sin\varphi$ [gesetzt wird].
\clearpage
\noindent\mbox{}\hfill{\small\textsc{Conforme Projection des Sphäroids auf die Kugel.}}\hfill113\par\bigskip
\begin{center}[8.]\end{center}
Wenn
\[
\begin{aligned}
\operatorname{tang}(45^\circ+\tfrac12\psi)&=\operatorname{tang}(45^\circ+\tfrac12\varphi)\left(\frac{1-e\sin\varphi}{1+e\sin\varphi}\right)^{\frac12e}.\left(\frac{1+e\sin P}{1-e\sin P}\right)^{\frac12e}\\
&=\operatorname{tang}(45^\circ+\tfrac12\varphi).e^u
\end{aligned}
\]
gesetzt wird, so ist
\begingroup\footnotesize
\[
\frac{\mathrm d\psi}{\mathrm du}=\left[\cos\psi=\frac{2\operatorname{tang}(45^\circ+\frac12\psi)}{1+\operatorname{tang}(45^\circ+\frac12\psi)^2}=\right]
\frac{\cos\varphi}{1+\sin\varphi.u+\frac12uu+\frac16\sin\varphi.u^3+\frac1{24}u^4+\frac1{120}\sin\varphi.u^5+\cdots}
\]
\par\endgroup
und hienach
\[
\psi=\varphi+\cos\varphi.u-\tfrac12\cos\varphi\sin\varphi.uu-\tfrac16\cos\varphi\cos2\varphi.u^3\ldots.
\]
[Ferner folgt aus
\[
\mathrm du=-\frac{ee\cos\varphi}{1-ee\sin\varphi^2}\mathrm d\varphi=-ee(1+ee\sin\varphi^2+e^4\sin\varphi^4+\cdots)\mathrm d\sin\varphi:\,]
\]
\[
-u=ee(\sin\varphi-\sin P)+\tfrac13e^4(\sin\varphi^3-\sin P^3)+\tfrac15e^6(\sin\varphi^5-\sin P^5)+\cdots
\]
oder, $\sin\varphi=\sin P+x=\sigma$ gesetzt,
\begingroup\small
\[
\begin{aligned}
u&=-eex-\tfrac13e^4(3x\sigma\sigma-3xx\sigma+x^3)-\tfrac15e^6(5x\sigma^4-10xx\sigma^3+10x^3\sigma\sigma-5x^4\sigma+x^5)\ldots\\
&=-\frac{eex}{1-ee\sigma\sigma}-\ldots.
\end{aligned}
\]
\par\endgroup
[Es ist]
\begingroup\small
\[
\begin{aligned}
\frac{\cos\varphi}{\cos\psi}\bigg[&=\frac{1+\operatorname{tang}(45^\circ+\frac12\psi)^2}{.\,2\operatorname{tang}(45^\circ+\frac12\psi)}\cos\varphi=\cos iu+\sin\varphi\frac{\sin iu}{i}\bigg]\\
&=1+\sin\varphi.u+\tfrac12uu+\tfrac16\sin\varphi.u^3+\tfrac1{24}u^4+\tfrac1{120}\sin\varphi.u^5+\cdots,
\end{aligned}
\]
\[
\log\frac{\cos\varphi}{\cos\psi}=\sin\varphi.u+\tfrac12\cos\varphi^2.uu-\tfrac13\cos\varphi^2\sin\varphi.u^3-\cdots
\]
\par\endgroup
[und]
\begingroup\footnotesize
\[
\sin\psi=\left[\frac{\operatorname{tang}(45^\circ+\frac12\psi)^2-1}{\operatorname{tang}(45^\circ+\frac12\psi)^2+1}=\frac{\sin\varphi\cos iu+\dfrac{\sin iu}{i}}{\cos iu+\sin\varphi\dfrac{\sin iu}{i}}=\right]
\frac{\sin\varphi+u+\frac12\sin\varphi.uu+\frac16u^3+\cdots}{1+\sin\varphi.u+\frac12uu+\frac16\sin\varphi.u^3+\cdots},
\]
\[
\sin\varphi-\sin\psi=\left[-\frac{\cos\varphi^2\dfrac{\sin iu}{i}}{\cos iu+\sin\varphi\dfrac{\sin iu}{i}}=\right]-\cos\varphi^2.
\frac{u+\frac16u^3+\frac1{120}u^5+\cdots}{1+\sin\varphi.u+\frac12uu+\frac16\sin\varphi.u^3+\cdots},
\]
\[
\frac{\sin\varphi-\sin\psi}{\cos\psi}=\left[-\cos\varphi\frac{\sin iu}{i}=\right]-\cos\varphi.(u+\tfrac16u^3+\tfrac1{120}u^5+\cdots)\left[=\frac{\mathrm d\log n}{\mathrm d\psi}\right].
\]
\par\endgroup
\vfill\noindent{\footnotesize IX.}\hfill15\hspace*{2cm}\par
\clearpage
\noindent114\hfill\textsc{Nachlass.}\hfill\mbox{}\par\bigskip
\begin{center}[9.]\end{center}
[Für $P$ (Göttingen) $=51^\circ31'48''{,}70$ und mit dem Abplattungswerth $\dfrac1{302{,}68}$ wird:]
\begin{center}
\begingroup\GaussNewcommand{\arraystretch}{1.45}\setlength{\tabcolsep}{12pt}
\begin{tabular}[t]{|r|r|r|}
\hline
$\varphi$&$\psi-\varphi$&\\\hline\hline
$48^\circ\ 0'$&$+36''{,}365$&\raisebox{-.7\baselineskip}{\small$1{,}888$}\\
$10$&$34{,}477$&\raisebox{-.7\baselineskip}{\small$1{,}870$}\\
$20$&$32{,}607$&\raisebox{-.7\baselineskip}{\small$1{,}854$}\\
$30$&$30{,}753$&\raisebox{-.7\baselineskip}{\small$1{,}837$}\\
$40$&$28{,}916$&\raisebox{-.7\baselineskip}{\small$1{,}820$}\\
$50$&$27{,}096$&\raisebox{-.7\baselineskip}{\small$1{,}803$}\\
$49\quad0$&$25{,}293$&\raisebox{-.7\baselineskip}{\small$1{,}786$}\\
$10$&$23{,}507$&\raisebox{-.7\baselineskip}{\small$1{,}770$}\\
$20$&$21{,}737$&\raisebox{-.7\baselineskip}{\small$1{,}752$}\\
$30$&$19{,}985$&\raisebox{-.7\baselineskip}{\small$1{,}736$}\\
$40$&$18{,}249$&\raisebox{-.7\baselineskip}{\small$1{,}718$}\\
$50$&$16{,}531$&\raisebox{-.7\baselineskip}{\small$1{,}702$}\\
$50\quad0$&$14{,}829$&\raisebox{-.7\baselineskip}{\small$1{,}684$}\\
$10$&$13{,}145$&\raisebox{-.7\baselineskip}{\small$1{,}668$}\\
$20$&$11{,}477$&\raisebox{-.7\baselineskip}{\small$1{,}650$}\\
$30$&$9{,}827$&\raisebox{-.7\baselineskip}{\small$1{,}634$}\\
$40$&$8{,}193$&\raisebox{-.7\baselineskip}{\small$1{,}616$}\\
$50$&$6{,}577$&\raisebox{-.7\baselineskip}{\small$1{,}600$}\\
$51\quad0$&$4{,}977$&\raisebox{-.7\baselineskip}{\small$1{,}583$}\\
$10$&$3{,}394$&\raisebox{-.7\baselineskip}{\small$1{,}566$}\\
$20$&$1{,}828$&\raisebox{-.7\baselineskip}{\small$1{,}549$}\\
$30$&$+0{,}279$&\raisebox{-.7\baselineskip}{\small$1{,}532$}\\
$40$&$-1{,}253$&\raisebox{-.7\baselineskip}{\small$1{,}516$}\\
$50$&$2{,}769$&\raisebox{-.7\baselineskip}{\small$1{,}499$}\\
$52\quad0$&$4{,}268$&
\end{tabular}\qquad
\begin{tabular}[t]{|r|r|r|}
\hline
$\varphi$&$\psi-\varphi$&\\\hline\hline
$52^\circ\ 0'$&$-4''{,}268$&\raisebox{-.7\baselineskip}{\small$1{,}482$}\\
$10$&$5{,}750$&\raisebox{-.7\baselineskip}{\small$1{,}465$}\\
$20$&$7{,}215$&\raisebox{-.7\baselineskip}{\small$1{,}449$}\\
$30$&$8{,}664$&\raisebox{-.7\baselineskip}{\small$1{,}432$}\\
$40$&$10{,}096$&\raisebox{-.7\baselineskip}{\small$1{,}415$}\\
$50$&$11{,}511$&\raisebox{-.7\baselineskip}{\small$1{,}399$}\\
$53\quad0$&$12{,}910$&\raisebox{-.7\baselineskip}{\small$1{,}382$}\\
$10$&$14{,}292$&\raisebox{-.7\baselineskip}{\small$1{,}364$}\\
$20$&$15{,}656$&\raisebox{-.7\baselineskip}{\small$1{,}348$}\\
$30$&$17{,}004$&\raisebox{-.7\baselineskip}{\small$1{,}331$}\\
$40$&$18{,}335$&\raisebox{-.7\baselineskip}{\small$1{,}315$}\\
$50$&$19{,}650$&\raisebox{-.7\baselineskip}{\small$1{,}298$}\\
$54\quad0$&$20{,}948$&\raisebox{-.7\baselineskip}{\small$1{,}282$}\\
$10$&$22{,}230$&\raisebox{-.7\baselineskip}{\small$1{,}265$}\\
$20$&$23{,}495$&\raisebox{-.7\baselineskip}{\small$1{,}248$}\\
$30$&$24{,}743$&\raisebox{-.7\baselineskip}{\small$1{,}232$}\\
$40$&$25{,}975$&\raisebox{-.7\baselineskip}{\small$1{,}215$}\\
$50$&$27{,}190$&\raisebox{-.7\baselineskip}{\small$1{,}198$}\\
$55\quad0$&$-28{,}388$&
\end{tabular}
\par\endgroup
\end{center}
\clearpage
\noindent\mbox{}\hfill{\small\textsc{Conforme Projection des Sphäroids auf die Kugel.}}\hfill115\par\bigskip
\begin{center}[10.]\end{center}
Die Correctionen der berechneten Azimuthe [auf der Kugel] wegen Ellipticität sind, [wenn]
\[
\begin{array}{rccl}
\text{beim ersten Punkt:}&(\varphi-\psi)\sin\zeta&=&a\\
\text{in der Mitte:}&\text{»}&=&b\\
\text{beim zweiten Punkt:}&\text{»}&=&c
\end{array}
\]
[und]
\[
s=\text{ganzer Bogen [sowie $\zeta$ dessen südwestliches Azimuth ist],}
\]
\[
\begin{array}{rl}
\text{am ersten Punkt:}&(\tfrac13b+\tfrac16a)s\\
\text{»\quad zweiten\quad »\quad :}&-(\tfrac13b+\tfrac16c)s.
\end{array}
\]
Zum \textls[120]{observirten} [Azimuth] kommt [also] hinzu
\[
\begin{array}{rl}
\text{[am ersten Punkt:]}&-(\tfrac13b+\tfrac16a)s\\
\text{[ »\quad zweiten\quad »\quad :]}&+(\tfrac13b+\tfrac16c)s.
\end{array}
\]
\begin{center}\rule{.18\textwidth}{.4pt}\par\vspace{12mm}\textsc{Bemerkungen.}\end{center}
\begingroup\small
Die vorstehenden Formeln für die conforme Übertragung des Erdellipsoids auf die Kugel und auch im Wesentlichen die unter [II] und [III] folgenden Übertragungsformeln von der Kugel auf die Ebene sind in derselben Zeit entstanden wie die Formeln zur conformen Darstellung des Ellipsoids in der Ebene, die dann bei der hannoverschen Gradmessung und Landesvermessung Verwendung fanden. Ihre Entstehungszeit dürfte demnach in das Ende des zweiten Jahrzehnts des vorigen Jahrhunderts zu setzen sein. Die Übertragung des Umdrehungsellipsoids auf die Kugel, wie sie hier gegeben ist, und die sich auf Art.~13 der »Allgemeinen Auflösung der Aufgabe, die Theile einer gegebenen Fläche auf einer andern gegebenen Fläche so abzubilden etc.« gründet, ist später durch die in den »Untersuchungen über Gegenstände der höhern Geodäsie, 1844« mitgetheilte zweite Darstellung, die --- wie \textsc{Gauss} selbst sagt (Band IV, S.~262) --- für geodätische Anwendungen noch viel mehr geeignet ist, überholt worden.

Die Aufzeichnungen [1], [6], [10], sowie [1], S.~117, bei der stereographischen Projection und [1], S.~123, bei der Mercatorprojection folgen in demselben Handbuche unmittelbar auf einander.

Die Notizen [2], [3], [7], [8] und [9] finden sich zerstreut zwischen Formeln zur conformen Darstellung des Erdellipsoids in der Ebene in einem andern Handbuche; [4] und [5] stehen auf einzelnen Blättern zwischen Zahlenrechnungen.
\par\endgroup
\vfill\hfill$15^*$\hspace*{2cm}\par
\clearpage
\noindent116\hfill{\footnotesize\textsc{Bemerkungen.\quad Conforme Projection des Sphäroids auf die Kugel.}}\par\medskip
\begingroup\small
Bei [3] ist im Original in der Formel für $\dfrac{\mathrm d\log n}{\mathrm d\psi}$ in dem mit $(\psi-P)^3$ multiplicirten Gliede: $\tfrac23\cos P^2+\tfrac12\sin P^2$ an Stelle von: $\tfrac23\cos P^2-\tfrac12\sin P^2$ angegeben; dem entsprechend steht auch in der Formel für $\log n$ unter [4] im letzten Gliede: $\tfrac16\cos P^2+\tfrac18\sin P^2$ an Stelle von: $\tfrac16\cos P^2-\tfrac18\sin P^2$ und in dem Ausdruck für $\gamma$ unter [5]: $\tfrac1{30}\cos P^2+\tfrac1{40}\sin P^2$ an Stelle von: $\tfrac1{30}\cos P^2-\tfrac1{40}\sin P^2$.

In den Formeln für $\psi$ und $\varphi$ unter [6] hat \textsc{Gauss} in den letzten Gliedern an Stelle des Faktors $\tfrac34$ den Faktor $\tfrac14$; bei der Formel $\psi=\varphi-(1)\delta+(2)\delta\delta$ des Beispiels auf S.~119 ist daher (und auch wegen eines kleinen Rechenfehlers): $\log(2)=1{,}86733-10$, wie das Original angibt, durch: $\log(2)=2{,}35885-10$ ersetzt worden.

Die Unterschiede $\psi_1$ und $\psi_2$ zwischen den Azimuthen des Bildes der geodätischen Linie des Sphäroids und den Azimuthen des grössten Kreises auf der Kugel, Art.~[10], ergeben sich nach Band IV, S.~278 u.~f., aus den Gleichungen:
\[
\begin{aligned}
\psi_1&=\tfrac12l_1s+\tfrac16\lambda ss\ldots\\
\psi_2&=-\tfrac12l_1s-\tfrac13\lambda ss\ldots\\
&=-\tfrac12l_2s+\tfrac16\lambda ss\ldots;
\end{aligned}
\]
$l_1$ und $l_2$ sind die Werthe von $l=\dfrac{\mathrm dn}{n\,\mathrm d\psi}\sin\zeta$ im Anfangs- und Endpunkt der geodätischen Linie. Ist $l_m$ der Werth von $l$ in der Mitte, so ist
\[
l_m=l_1+\lambda\frac s2\ldots=l_2-\lambda\frac s2\ldots.
\]
Also wird
\[
\psi_1=(\tfrac16l_1+\tfrac13l_m)s\ldots,\qquad\psi_2=-(\tfrac16l_2+\tfrac13l_m)s\ldots.
\]
Nach [1], S.~108, ist $l=\dfrac{\sin\varphi-\sin\psi}{\cos\psi}\sin\zeta=(\varphi-\psi)\sin\zeta-\ldots.$\par
\noindent\hfill\textsc{Krüger, Börsch.}\par
\par\endgroup
\vfill\begin{center}\rule{.24\textwidth}{.4pt}\end{center}
\clearpage
\begin{center}
[II.]\par\bigskip
{\large [STEREOGRAPHISCHE PROJECTION DER KUGEL\\AUF DIE EBENE.]}\par\bigskip
\rule{.1\textwidth}{.4pt}\par\bigskip
[1.]
\end{center}
Wird nun ferner die Kugel durch die \textls[110]{stereographische} Projection auf die Ebene gebracht, so ist die Lage des Orts, dessen Abscisse und Ordinate $x$, $y$ [sind], folgende. Man mache
\[
\begin{aligned}
2r\operatorname{tang}(45^\circ-\tfrac12P)+x&=A\cos\alpha&\qquad y&=A\sin\alpha\\
2r\operatorname{tang}(45^\circ+\tfrac12P)-x&=B\cos\beta&y&=B\sin\beta.
\end{aligned}
\]
[$x$ ist nach Süden positiv. $P$ ist die geographische Breite des Centralpunktes. Sind $n$ und $s$ die Projectionen der beiden Pole und ist $q$ die Projection eines beliebigen Punktes, dessen Breite $\psi$ und dessen Länge $\lambda$ ist, so wird also $nq=A$ und $sq=B$; $\alpha$ und $\beta$ sind die Winkel, die $A$ und $B$ mit der $x$-Axe bilden.] Sodann ist die Länge des Orts $=\alpha+\beta$ [und zwar wächst die Länge mit $y$]; und die Breite findet sich aus
\[
\operatorname{tang}(45^\circ+\tfrac12\psi)=\frac BA\operatorname{tang}(45^\circ-\tfrac12P).
\]
[Ferner ist]
\[
x+y\operatorname{tang}\tfrac12(\alpha-\beta)=2r\operatorname{tang}\tfrac12(P-\psi).
\]
[Die] Neigung des Meridians des Orts gegen die Abscissenaxe [ist] $\alpha-\beta$.
\begin{center}Beispiel.\end{center}
Es sei $P$ [Marseille] $=43^\circ17'50''{,}1$; [die Coordinaten der] Insel Planier [sind]:
\[
x=+5628{,}56\ \text{Tois.}\qquad y=+5679{,}67\ \text{Tois.}
\]
\clearpage
\noindent118\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
[Für die Berechnung von $r$ ist der Abplattungswerth $\tfrac1{310}$, vergl. S.~68, benutzt worden.]
\begin{center}
\begingroup\fontsize{8}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.4}
\begin{tabular}{@{}r@{ }r@{\quad}r@{ }r@{\quad}l@{}}
$a\ \text{(in Toisen)} .\,.\,.\,.\,.\,.$&$6{,}514\,7609$&$y.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$3{,}754\,3231$&\\
$\sqrt{(1-ee\sin P^2)}.\,.\,.\,.$&$\underline{9{,}999\,3412}$&$A\cos\alpha.\,.\,.\,.\,.\,.$&$6{,}452\,5266$&$\alpha=6'53''{,}258$\\
$r.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$6{,}515\,4197$&$B\cos\beta.\,.\,.\,.\,.\,.$&$7{,}181\,0749$&$\underline{\beta=1\ 17{,}210}$\\\cline{3-4}
$2r.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$6{,}816\,4497$&$\dfrac BA.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$0{,}728\,5474$&$\lambda=8'10''{,}468$\\
$\operatorname{tang}(45^\circ+\tfrac12P).\,.\,.\,.$&$0{,}364\,7863$&$\operatorname{tang}(45^\circ+\tfrac12P).\,.\,.$&$\underline{0{,}364\,7863}$&\\
$2r\operatorname{tang}(45^\circ-\tfrac12P)=$&$2\,829\,199$&$\operatorname{tang}(45^\circ+\tfrac12\psi).\,.\,.$&$0{,}363\,7611$&\\
$2r\operatorname{tang}(45^\circ+\tfrac12P)=$&$15\,178\,749$&$45^\circ+\tfrac12\psi=$&$66^\circ35'57''{,}71$&\\
$x=$&$5628{,}56$&$\psi=$&$43\ 11\ 55{,}42.$&
\end{tabular}\par\endgroup
\end{center}
Für die umgekehrte Aufgabe dient die Formel
\[
x+iy=2r\frac{\cos\frac12\lambda\sin\frac12(P-\psi)-i\sin\frac12\lambda\cos\frac12(P+\psi)}{\cos\frac12\lambda\cos\frac12(P-\psi)+i\sin\frac12\lambda\sin\frac12(P+\psi)}.
\]
[Hiebei ist $\lambda$ positiv nach Osten, und wie vorher $x$ nach Süden, $y$ dagegen nach Westen positiv. Ist das nordöstliche Azimuth des durch den Anfangspunkt und den Ort $(\psi,\lambda)$ gehenden grössten Kreises im Anfangspunkt $=T$, und im Ort $=T'$, so ist
\[
\begin{aligned}
\cos\tfrac12(T'+T)\sin\tfrac12\Delta&=\sin\tfrac12(\psi-P)\cos\tfrac12\lambda\\
\sin\tfrac12(T'+T)\sin\tfrac12\Delta&=\cos\tfrac12(\psi+P)\sin\tfrac12\lambda\\
\cos\tfrac12(T'-T)\cos\tfrac12\Delta&=\cos\tfrac12(\psi-P)\cos\tfrac12\lambda\\
\sin\tfrac12(T'-T)\cos\tfrac12\Delta&=\sin\tfrac12(\psi+P)\sin\tfrac12\lambda.
\end{aligned}
\]
Damit wird
\[
x+iy=-2re^{iT}\operatorname{tang}\tfrac12\Delta,
\]
also
\[
x=-2r\operatorname{tang}\frac\Delta2\cos T\qquad y=-2r\operatorname{tang}\frac\Delta2\sin T.\,]
\]
\begin{center}[Beispiel.]\end{center}
\[
\begin{array}{rcl@{\qquad}rl}
\text{Göttingen:}&P=&51^\circ31'55''&\text{Länge}=&27^\circ35'45''\\
\text{Brocken:}&\varphi=&51\ 48\ 12&&\underline{28\ 17\ 1}\\
&&&\lambda=&+41'16''
\end{array}
\]
[Zunächst hat man nach [7], S.~112, und für den Abplattungswerth $\tfrac1{310}$]
\clearpage
\noindent\mbox{}\hfill{\small\textsc{Stereographische Projection der Kugel auf die Ebene.}}\hfill119\par\medskip
\begin{center}
\begingroup\fontsize{8}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.4}
\begin{tabular}{@{}r@{ }r@{\quad}r@{ }r@{\quad}l@{}}
$\sin P.\,.\,.$&$9{,}893\,7368$&$\sin\varphi.\,.\,.$&$9{,}895\,3633$&[Man hat auch:]\\
$e.\,.\,.\,.\,.\,.$&$8{,}904\,4836$&$e.\,.\,.\,.\,.\,.$&$8{,}904\,4836$&$\varphi=P+\delta$\\
$U=$&$3^\circ36'9''{,}755$&$u=$&$3^\circ36'58''{,}484$&$\psi=\varphi-(1)\delta+(2)\delta\delta$\\
$\operatorname{tang}(45^\circ+\tfrac12U).\,.\,.$&$0{,}027\,3261$&&&$(1).\,.\,. 7{,}39837-10$\\
$\operatorname{tang}(45^\circ+\tfrac12u).\,.\,.\,.$&$\underline{0{,}027\,4289}$&&&$(2).\,.\,. 2{,}35885-10$\\
&$0{,}000\,1028$&$1028.\,.\,.\,.\,.\,.\,.\,.$&$3{,}01199$&\\
&&$e.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$8{,}90448$&$[\delta=977''$\\
&&$\dfrac{206\,265}{\mathrm{Mod.}\,10^7}\cos\varphi.\,.\,.$&$\underline{8{,}46788}$&$\psi=\varphi-2''{,}42]$\\
&&$\varphi-\psi.\,.\,.\,.\,.\,.\,.\,.$&$0{,}38435$&\\
&&\multicolumn{2}{c}{$\varphi-\psi=2''{,}42$}&$\psi=51^\circ48'9''{,}58$
\end{tabular}\par\endgroup
\end{center}
\begin{center}
\begingroup\fontsize{8}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.4}
\begin{tabular}{@{}r@{ }r@{\quad}r@{ }r@{\quad}l@{}}
$\sin\tfrac12(\psi-P).\,.\,.\,.$&$7{,}37336$&$\cos\tfrac12(\psi+P).\,.\,.\,.$&$9{,}79255$&$\tfrac12(T'+T)=57^\circ36'\ 0''$\\
$\cos\tfrac12\lambda.\,.\,.\,.\,.\,.\,.\,.$&$9{,}99999$&$\sin\tfrac12\lambda.\,.\,.\,.\,.\,.\,.\,.\,.$&$7{,}77829$&$\tfrac12(T'-T)=\phantom{5}0\ 16\ 11$\\
$\cos\tfrac12(\psi-P).\,.\,.$&$0{,}00000$&$\sin\tfrac12(\psi+P).\,.\,.\,.$&$9{,}89455$&$T=57\ 19\ 49$\\\cline{1-2}\cline{3-4}
$\sin\tfrac12\lambda\cos\tfrac12(\psi+P).\,.$&$7{,}57084$&$\sin\tfrac12\lambda\sin\tfrac12(\psi+P).\,.$&$7{,}67284$&\\
$\cos\tfrac12\lambda\sin\tfrac12(\psi-P).\,.$&$\underline{7{,}37335}$&$\cos\mathord{|}\tfrac12\lambda\cos\tfrac12(\psi-P).\,.$&$\underline{9{,}99999}$&\\
$[\operatorname{tang}\tfrac12(T'+T).\,.\,.\,.$&$0{,}19749$&$\operatorname{tang}\tfrac12(T'-T).\,.\,.\,.\,.$&$7{,}67285]$&\\
$\sin\tfrac12(T'+T).\,.\,.\,.\,.\,.$&$9{,}92651$&$\cos\tfrac12(T'-T).\,.\,.\,.\,.$&$0{,}00000$&\\
$\sin\tfrac12\Delta.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$7{,}64433$&$\cos\tfrac12\Delta.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$9{,}99999$&
\end{tabular}\par\endgroup
\end{center}
\begin{center}
\begingroup\small\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{r@{ }r@{\qquad}l}
$2a.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$7{,}105\,6109$&\\
$\cos U.\,.\,.\,.\,.\,.\,.$&$\underline{9{,}999\,1408}$&\\
$2r.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$7{,}106\,4701$&\\
$\operatorname{tang}\tfrac12\Delta.\,.\,.\,.\,.$&$\underline{7{,}64434}$&\\
$2r\operatorname{tang}\tfrac12\Delta.\,.\,.$&$4{,}75081$&$56339\ \mathrm m=\sqrt{(xx+yy)}$\\
$\cos T.\,.\,.\,.\,.\,.\,.$&$9{,}73223$&$-30411\ \text{»}=x$\\
$\sin T.\,.\,.\,.\,.\,.\,.\,.$&$9{,}92521$&$-47427\ \text{»}=y.$
\end{tabular}\par\endgroup
\end{center}
Der Hülfswinkel des Nenners [nemlich $\tfrac12(T'-T)$], doppelt genommen, gibt die Convergenz der Meridiane oder den obigen Winkel $\alpha-\beta$, hier $32'22''$.

Endlich findet sich die Correction des Azimuths des Orts $x'$, $y'$ vom Orte $x$, $y$ aus gesehen und geradlinigt berechnet durch die Formel:
\[
\operatorname{tang}\mathrm{Corr.}=\frac{x'y-xy'}{4rr+xx'+yy'}\quad\text{genau}\quad=\frac{\dfrac{2rd}{\operatorname{tang}\frac12\delta}\sin\mathrm{Corr.}}{\dfrac{2rd}{\operatorname{tang}\frac12\delta}\cos\mathrm{Corr.}},
\]
\clearpage
\noindent120\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
wenn
\[
\begin{array}{rcccl}
d&\text{die}&\text{Distanz}&\text{in plano}&\\
\delta&\text{»}&\text{»}&\text{auf der Kugel}&\text{[ist].}
\end{array}
\]
\bigskip
\begin{center}
[2.]\par\medskip
Die stereographische Projection auf den Horizont eines Ortes,\\dessen Polhöhe $B$ [und dessen] Länge $0$ [ist].
\end{center}
Des zu entwerfenden Ortes Polhöhe [sei] $\beta$, [seine] Länge $\lambda$. [Dann ist]
\[
\begin{aligned}
\text{seine Projection, nördlich:}\quad&\frac{\sin\beta\cos B-\cos\beta\sin B\cos\lambda}{1+\sin B\sin\beta+\cos B\cos\beta\cos\lambda}=y\\[6pt]
\text{östlich:}\quad&\frac{\cos\beta\sin\lambda}{1+\sin B\sin\beta+\cos B\cos\beta\cos\lambda}=x
\end{aligned}
\]
[wenn der Durchmesser der Kugel $=1$ angenommen wird].

Oder
\[
x=\frac{\cos\beta\sin\lambda}{1+\cos\frac12\lambda^2\cos(\beta-B)-\sin\frac12\lambda^2\cos(\beta+B)}
\]
\[
\begin{aligned}
y&=\frac{\cos\frac12\lambda^2\sin(\beta-B)+\sin\frac12\lambda^2\sin(\beta+B)}{1+\cos\frac12\lambda^2\cos(\beta-B)-\sin\frac12\lambda^2\cos(\beta+B)}\\[6pt]
&=\frac{\dfrac1{\cos B}(\sin B+\sin\beta)}{\mathrm{Denomin.}}-\operatorname{tang}B.
\end{aligned}
\]
Der gemeinschaftliche Nenner [wird auch]
\[
=2\cos\tfrac12\lambda^2\cos\tfrac12(\beta-B)^2+2\sin\tfrac12\lambda^2\sin\tfrac12(\beta+B)^2.
\]
1) Die Meridiane werden Kreise mit dem Radius $\dfrac1{\sin\lambda\cos B}$ aus dem Mittelpunkt:
\[
\begin{aligned}
y&=-\operatorname{tang}B\\
x&=\frac1{\cos B\operatorname{tang}\lambda}.
\end{aligned}
\]
\bigskip
2) Die Parallelkreise werden Kreise mit dem Radius
\[
\tfrac12\operatorname{cotang}\tfrac12(\beta+B)-\tfrac12\operatorname{tang}\tfrac12(\beta-B)
\]
aus dem Mittelpunkt:
\[
\begin{aligned}
y&=\tfrac12\operatorname{cotang}\tfrac12(\beta+B)+\tfrac12\operatorname{tang}\tfrac12(\beta-B)\\
x&=0.
\end{aligned}
\]
\clearpage
\noindent\mbox{}\hfill{\small\textsc{Stereographische Projection der Kugel auf die Ebene.}}\hfill121\par\bigskip
\begin{center}[3.]\end{center}
[Es sei]
\[
\begin{gathered}
\left.\begin{array}{ll}
2p\, .\, .\, .\, .&\text{Polardistanz}\\
\lambda\, .\, .\, .\, .\, .&\text{Länge}
\end{array}\right\}\ \text{[eines beliebigen Punktes auf der Kugel]}\\[5pt]
2q\, .\, .\, .\, .\ \text{Polardistanz des Centralpunkts;}
\end{gathered}
\]
[ferner sei in der Ebene die $x$-Axe das Bild des Anfangsmeridians, ihre positive Richtung gehe nach Süden. Die Ordinate $y$ hat dasselbe Vorzeichen wie $\lambda$.

Wenn der Durchmesser der Kugel $=1$ ist, so wird]
\[
x+iy=\frac{\operatorname{tang}p(\cos\lambda+i\sin\lambda)-\operatorname{tang}q}{1+\operatorname{tang}q\operatorname{tang}p(\cos\lambda+i\sin\lambda)}.
\]
[Man setze]
\[
\begin{aligned}
\cos\lambda\operatorname{tang}p-\operatorname{tang}q&=a\cos A\\
\sin\lambda\operatorname{tang}p&=a\sin A\\
1+\operatorname{tang}q\operatorname{tang}p\cos\lambda&=b\cos B\\
\operatorname{tang}q\operatorname{tang}p\sin\lambda&=b\sin B.
\end{aligned}
\]
[Dann wird]
\[
x+iy=\frac ab\{\cos(A-B)+i\sin(A-B)\}.
\]
Noch einfacher
\[
x+iy=\frac{\sin(p-q)\cos\frac12\lambda+i\sin(p+q)\sin\frac12\lambda}{\cos(p-q)\cos\frac12\lambda-i\cos(p+q)\sin\frac12\lambda}.
\]
\begin{center}\rule{.18\textwidth}{.4pt}\par\vspace{10mm}\textsc{Bemerkungen.}\end{center}
\begingroup\small
Wie schon auf S.~115 erwähnt, ist die Notiz [1] in einem Handbuche enthalten; in den Zahlenbeispielen sind die Bezeichnungen zugefügt und einige kleine Rechnungsungenauigkeiten beseitigt worden. Die Azimuthreduction am Schlusse dieser Notiz kann man wie folgt erhalten. Es sei $x$ nach Süden positiv und $y$ habe dasselbe Vorzeichen wie $\lambda$. Alsdann ist
\[
x=-2r\operatorname{tang}\frac\Delta2\cos T=-\rho\cos T,\qquad y=2r\operatorname{tang}\frac\Delta2\sin T=\rho\sin T,
\]
wo also $\Delta$ der grösste Kreisbogen ist, der den abzubildenden Punkt mit dem Centralpunkt verbindet, und
\par\endgroup
\vfill\noindent{\footnotesize IX.}\hfill16\hspace*{2cm}\par
\endgroup

\begingroup
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 122}\hfill{\fontsize{8}{10}\selectfont\textbf{BEMERKUNGEN.\quad STEREOGRAPHISCHE PROJECTION DER KUGEL AUF DIE EBENE.}}\hfill\null\par\medskip

{\small
\noindent \(T\) das Azimuth von \(\Delta\) bedeutet. Ist nun \(\zeta_1\) der Winkel zwischen
\(\Delta_1\) und dem grössten Kreisbogen \(\delta\), der \((\Delta_1,T_1)\) und
\((\Delta_2,T_2)\) verbindet, ferner \(z_1\) der Winkel zwischen \(\rho_1\) und \(d\),
so ist \(-(\zeta_1-z_1)\) die Reduction des sphärischen auf das ebene Azimuth.
Dem Übergange von der positiven \(x\)-Axe zur positiven \(y\)-Axe entsprechen hiebei
wachsende Azimuthe. Setzt man nun z.\ B.\ in die Gleichung
\[
\sin(\zeta_1-z_1)=\sin z_1(\sin\zeta_1\operatorname{cotang}z_1-\cos\zeta_1):
\]
\[
\begin{alignedat}{2}
\sin z_1&=\frac1{2r\operatorname{tang}\dfrac{\Delta_1}2\,.\,d}(x_1y_2-x_2y_1),
&\qquad\operatorname{cotang}z_1&=\frac{\rho_1-\rho_2\cos(T_2-T_1)}{\rho_2\sin(T_2-T_1)}\\
\sin\zeta_1&=\frac{\sin(T_2-T_1)\sin\Delta_2}{\sin\delta},
&\cos\zeta_1&=\frac{\cos\Delta_2-\cos\delta\cos\Delta_1}{\sin\delta\sin T_1},
\end{alignedat}
\]
\noindent so erhält man, indem man noch
\(\sin\Delta_1\sin\Delta_2\cos(T_2-T_1)=\cos\delta-\cos\Delta_1\cos\Delta_2\) setzt:
\[
-\sin(\zeta_1-z_1)=\frac1{2rd}\operatorname{tang}\frac{\delta}2\,.\,(x_2y_1-x_1y_2).
\]
Die Notiz [2] ist von \textsc{Gauss} auf das letzte Blatt seines Exemplars des
»Lehrbegriffs der gesammten Mathematik. Aufgesetzt von \textsc{Wencesl.\ Joh.\ Gust.\
Karsten} etc. Der siebente Theil: Die Optik und Perspectiv. Greifswald, 1775«
eingetragen; sie ist von \textsc{Gauss} mit der Überschrift »ad pag.\ 718« versehen worden.
\par\noindent [3] findet sich auf dem letzten Blatte des \textsc{Gauss}schen Exemplars
der »Beyträge zum Gebrauche der Mathematik etc. von \textsc{J.\ H.\ Lambert.}
Dritter Theil. Berlin, 1772.«
\par
\noindent\hfill\textsc{Krüger, Börsch.}\hspace*{.06\linewidth}\par}
\vspace{2\baselineskip}
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}

\par\clearpage

\thispagestyle{empty}
\vspace*{4\baselineskip}
\begin{center}
{\large [III.]}\par\bigskip
{\Large [ÜBERTRAGUNG DER KUGEL AUF DIE EBENE\\
DURCH MERCATORS PROJECTION.]}\par\bigskip
\rule{.09\linewidth}{.4pt}\par\bigskip
[1.]
\end{center}
Erstreckt sich die Messung hauptsächlich längs des Meridians bei geringer
Ausdehnung gegen Ost und West, so ist \textsc{Mercators} Projection, den Meridian
als Hauptkreis betrachtet, zweckmässiger.

Die Hauptaufgaben sind hier folgende.

[Es sei
\begin{quote}
\setlength{\tabcolsep}{0pt}
\begin{tabular}{@{}lp{.82\linewidth}@{}}
\(r\)\enspace.\,.\,.\,.\,.\,. & Radius der Kugel\\
\(P\)\enspace.\,.\,.\,.\,. & geographische Breite des Anfangspunktes auf dem Hauptmeridian\\
\(\psi,\lambda\)\,.\,.\,.\,. & geographische Breite und Länge eines beliebigen Punktes der
Kugeloberfläche, dessen rechtwinklige sphärische Coordinaten \(X,Y\) sind\\
\(x,y\)\enspace.\,.\,. & rechtwinklige Coordinaten des entsprechenden Punktes in der Ebene.
\(x\) ist positiv nach Süden, \(y\) wächst mit dem Längenunterschied \(\lambda\).
\quad \(X=\frac xr,\ \operatorname{tang}(45^\circ+\tfrac12Y)=e^{\frac yr}\).]
\end{tabular}
\end{quote}
I.\quad Verbesserung der Richtungslinie, wie sie berechnet ist:
\[
\frac{(x'-x)(y'+2y)}{6rr}.
\]
\noindent\hfill \(16^{*}\)\hspace*{.14\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 124}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

II.\quad Wahre Distanz:
\[
\surd\left\{\left((x'-x)^2+(y'-y)^2\right)
 \left(1-\tfrac16\frac{yy+yy'+y'y'}{rr}\right)\right\}.
\]
III.\quad Geographische Lage:
\[
\begin{aligned}
\operatorname{tang}\lambda&=\frac{y\left(1+\dfrac{yy}{6rr}\right)}{r\cos\left(P-\dfrac xr\right)}\\
\operatorname{tang}\text{Converg.\ Merid.}
 &=\frac yr\left(1-\frac{yy}{3rr}\right)\operatorname{tang}\left(P-\frac xr\right)\\
\sin\text{Converg.\ Merid.}&=\sin\lambda\sin\left(P-\frac xr\right)\\
\operatorname{tang}\tfrac12\left(P-\frac xr-\psi\right)
 &=\tfrac12\frac yr\left(1-\frac{yy}{12rr}\right)\operatorname{tang}\tfrac12
 \text{Converg.\ Merid.}
\end{aligned}
\]
IV.\quad Die umgekehrte Aufgabe:
\[
\begin{aligned}
y&=r\sin\lambda\cos\psi\,.\,\left(1+\frac{yy}{3rr}\right)\\
\sin\text{Converg.\ Merid.}&=\frac yr\left(1+\frac{yy}{6rr}\right)\operatorname{tang}\psi\\
 &=\sin\lambda\sin\psi\,.\,\left(1+\frac{yy}{2rr}\right)\\
\operatorname{tang}\text{Converg.\ Merid.}&=\operatorname{tang}\lambda\sin\psi.
\end{aligned}
\]

\begin{center}[2.]\end{center}
Convergenz der Meridiane \(=c\).
\[
\begin{aligned}
\operatorname{tang}Y&=\frac yr+\tfrac16\left(\frac yr\right)^3+
 \tfrac1{120}\left(\frac yr\right)^5\ldots\\
\sec Y&=1+\tfrac12\frac{yy}{rr}+\tfrac1{24}\left(\frac yr\right)^4\ldots\\
\sin Y&=\frac yr-\tfrac13\left(\frac yr\right)^3+
 \left[\tfrac2{15}\left(\frac yr\right)^5\right]\ldots\\
\operatorname{tang}\lambda&=
 \frac{\dfrac yr+\tfrac16\left(\dfrac yr\right)^3+\tfrac1{120}\left(\dfrac yr\right)^5\ldots}
 {\cos\left(P-\dfrac xr\right)}\\
\operatorname{tang}c&=\operatorname{tang}\left(P-\frac xr\right)\,.\,
 \left(\frac yr-\tfrac13\left(\frac yr\right)^3+\tfrac2{15}\left(\frac yr\right)^5\ldots\right)\\
\sin c&=\sin\lambda\sin\left(P-\frac xr\right).
\end{aligned}
\]
\noindent [Setzt man]
\[
P-\frac xr-\psi=R,
\]

\par\clearpage
\noindent\null\hfill{\fontsize{8}{10}\selectfont\textbf{ÜBERTRAGUNG DER KUGEL AUF DIE EBENE DURCH MERCATORS PROJECTION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 125}\par\medskip

\noindent [so wird]
\[
\begin{aligned}
\sin\tfrac12R
 &=\frac{\sin\tfrac12 c}{\cos\tfrac12\lambda}\,.\,\tfrac12\frac yr
 \left(1-\tfrac5{24}\frac{yy}{rr}+\tfrac{121}{1920}\left(\frac yr\right)^4\ldots\right)\\
\cos\tfrac12R
 &=\frac{\cos\tfrac12 c}{\cos\tfrac12\lambda}
 \left(1-\tfrac18\frac{yy}{rr}+\tfrac{17}{384}\left(\frac yr\right)^4\ldots\right)\\
\operatorname{tang}\tfrac12R
 &=\operatorname{tang}\tfrac12c\,.\,\tfrac12\frac yr
 \left(1-\tfrac1{12}\frac{yy}{rr}+\tfrac1{120}\left(\frac yr\right)^4\ldots\right)\\
 &=\operatorname{tang}\tfrac12Y^2\operatorname{tang}\left(P-\frac xr-\tfrac12R\right)\\
\sin R&=\frac{\sin c}{\cos\tfrac12\lambda^2}\,.\,\tfrac12\frac yr
 \left(1-\tfrac13\frac{yy}{rr}+\tfrac2{15}\left(\frac yr\right)^4\ldots\right)\\
 &=\tfrac12\frac{\sin c\operatorname{tang}c}{\cos\tfrac12\lambda^2}
 \operatorname{cotang}\left(P-\frac xr\right)\\
 &=\operatorname{tang}\tfrac12\lambda\operatorname{tang}c\cos\left(P-\frac xr\right)\\
 &=\frac{\sin\tfrac12\lambda^2\sin2\left(P-\dfrac xr\right)}{\cos c}\\
 &=\tfrac12\left(\frac{yy}{rr}\ldots\right)\operatorname{tang}\left(P-\frac xr\right)
\end{aligned}
\]
\[
R=\tfrac12\frac{yy}{rr}\operatorname{tang}\left(P-\frac xr\right)
 -\left(\frac yr\right)^4\left(\tfrac18\operatorname{tang}\left(P-\frac xr\right)^2+\tfrac5{24}\right)\ldots;
\]
\noindent [für \(r=1\) ist]
\[
\frac{\partial R}{\partial y}=
\frac{\sin(P-x)\,.\,(y-\tfrac13y^3+\tfrac2{15}y^5\ldots)}
{\surd(\cos(P-x)^2+yy+\tfrac13y^4+\tfrac2{45}y^6\ldots)}.
\]

\begin{center}
[3.]\par\medskip
Hülfstafel für \(\log\sec Y\).
\end{center}
Für \(r=1\) wird [der Logarithmus des Vergrösserungsverhältnisses]
\[
\log\sec Y=\tfrac12 yy-\tfrac1{12}y^4+\tfrac1{45}y^6-\tfrac{17}{2520}y^8\ldots.
\]
Bei dem Werthe von \(r\) für Göttingen [mit \(P=51^\circ31^{\prime}48^{\prime\prime}{,}70\)
und der Abplattung \(\frac1{302{,}68}\) ergibt sich aus
\(r=\frac a{\surd(1-ee\sin P^2)}\): \(\log r=6{,}805\,4777\)] und für
7 Decimalen sind die [briggischen] Log.\ der Coeff.:
\[
2{,}725\,7989-10\qquad 8{,}336\,6923-30\qquad
4{,}151\,7056-40\qquad 0{,}023\,0111-50.
\]
[Damit ist die umstehende Tabelle berechnet worden.]

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 126}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\vspace{2.4\baselineskip}
{\small
\setlength{\tabcolsep}{6pt}
\GaussNewcommand{\arraystretch}{1.12}
\noindent\makebox[\linewidth][c]{%
\begin{tabular}{|r|r|r||r|r|r||r|r|r|}
\hline
\multicolumn{1}{|c|}{\llap{[\hspace{1.15em}}\(y\)} & \shortstack{\(\log\sec Y\)\\in Einh.\\d. 7. Dec.} &
\multicolumn{1}{c||}{diff.} &
\multicolumn{1}{c|}{\(y\)} & \shortstack{\(\log\sec Y\)\\in Einh.\\d. 7. Dec.} &
\multicolumn{1}{c||}{diff.} &
\multicolumn{1}{c|}{\(y\)} & \shortstack{\(\log\sec Y\)\\in Einh.\\d. 7. Dec.} &
\multicolumn{1}{c|}{diff.\rlap{\hspace{.85em}]}} \\
\hline
\rule{0pt}{.5em}&&&&&&&&\\[-.6ex]
\multicolumn{1}{|c|}{0} & \multicolumn{1}{c|}{0} & \raisebox{-6.7pt}[0pt][0pt]{5.32} & 250\,000 & 3323.29 & \raisebox{-6.7pt}[0pt][0pt]{271.10} & 500\,000 & 13283.00 & \raisebox{-6.7pt}[0pt][0pt]{536.06} \\
10\,000 & 5.32 & \raisebox{-6.7pt}[0pt][0pt]{15.95} & 260\,000 & 3594.39 & \raisebox{-6.7pt}[0pt][0pt]{281.73} & 510\,000 & 13819.06 & \raisebox{-6.7pt}[0pt][0pt]{546.64} \\
20\,000 & 21.27 & \raisebox{-6.7pt}[0pt][0pt]{26.60} & 270\,000 & 3876.12 & \raisebox{-6.7pt}[0pt][0pt]{292.34} & 520\,000 & 14365.70 & \raisebox{-6.7pt}[0pt][0pt]{557.20} \\
30\,000 & 47.87 & \raisebox{-6.7pt}[0pt][0pt]{37.23} & 280\,000 & 4168.46 & \raisebox{-6.7pt}[0pt][0pt]{302.96} & 530\,000 & 14922.90 & \raisebox{-6.7pt}[0pt][0pt]{567.77} \\
40\,000 & 85.10 & \raisebox{-6.7pt}[0pt][0pt]{47.86} & 290\,000 & 4471.42 & \raisebox{-6.7pt}[0pt][0pt]{313.58} & 540\,000 & 15490.67 & \raisebox{-6.7pt}[0pt][0pt]{578.33} \\
50\,000 & 132.96 & \raisebox{-6.7pt}[0pt][0pt]{58.51} & 300\,000 & 4785.00 & \raisebox{-6.7pt}[0pt][0pt]{324.19} & 550\,000 & 16069.00 & \raisebox{-6.7pt}[0pt][0pt]{588.88} \\
\cline{1-2}\cline{4-5}\cline{7-8}
60\,000 & 191.47 & \raisebox{-6.7pt}[0pt][0pt]{69.14} & 310\,000 & 5109.19 & \raisebox{-6.7pt}[0pt][0pt]{334.80} & 560\,000 & 16657.88 & \raisebox{-6.7pt}[0pt][0pt]{599.44} \\
70\,000 & 260.61 & \raisebox{-6.7pt}[0pt][0pt]{79.77} & 320\,000 & 5443.99 & \raisebox{-6.7pt}[0pt][0pt]{345.41} & 570\,000 & 17257.32 & \raisebox{-6.7pt}[0pt][0pt]{610.00} \\
80\,000 & 340.38 & \raisebox{-6.7pt}[0pt][0pt]{90.41} & 330\,000 & 5789.40 & \raisebox{-6.7pt}[0pt][0pt]{356.02} & 580\,000 & 17867.32 & \raisebox{-6.7pt}[0pt][0pt]{620.55} \\
90\,000 & 430.79 & \raisebox{-6.7pt}[0pt][0pt]{101.05} & 340\,000 & 6145.42 & \raisebox{-6.7pt}[0pt][0pt]{366.63} & 590\,000 & 18487.87 & \raisebox{-6.7pt}[0pt][0pt]{631.09} \\
100\,000 & 531.84 & \raisebox{-6.7pt}[0pt][0pt]{111.69} & 350\,000 & 6512.05 & \raisebox{-6.7pt}[0pt][0pt]{377.24} & 600\,000 & 19118.96 & \raisebox{-6.7pt}[0pt][0pt]{641.63} \\
\cline{1-2}\cline{4-5}\cline{7-8}
110\,000 & 643.53 & \raisebox{-6.7pt}[0pt][0pt]{122.31} & 360\,000 & 6889.29 & \raisebox{-6.7pt}[0pt][0pt]{387.83} & 610\,000 & 19760.59 & \raisebox{-6.7pt}[0pt][0pt]{652.18} \\
120\,000 & 765.84 & \raisebox{-6.7pt}[0pt][0pt]{132.95} & 370\,000 & 7277.12 & \raisebox{-6.7pt}[0pt][0pt]{398.45} & 620\,000 & 20412.77 & \raisebox{-6.7pt}[0pt][0pt]{662.71} \\
130\,000 & 898.79 & \raisebox{-6.7pt}[0pt][0pt]{143.58} & 380\,000 & 7675.57 & \raisebox{-6.7pt}[0pt][0pt]{409.04} & 630\,000 & 21075.48 & \raisebox{-6.7pt}[0pt][0pt]{673.25} \\
140\,000 & 1042.37 & \raisebox{-6.7pt}[0pt][0pt]{154.21} & 390\,000 & 8084.61 & \raisebox{-6.7pt}[0pt][0pt]{419.63} & 640\,000 & 21748.73 & \raisebox{-6.7pt}[0pt][0pt]{683.78} \\
150\,000 & 1196.58 & \raisebox{-6.7pt}[0pt][0pt]{164.84} & 400\,000 & 8504.24 & \raisebox{-6.7pt}[0pt][0pt]{430.23} & 650\,000 & 22432.51 & \raisebox{-6.7pt}[0pt][0pt]{694.31} \\
\cline{1-2}\cline{4-5}\cline{7-8}
160\,000 & 1361.42 & \raisebox{-6.7pt}[0pt][0pt]{175.48} & 410\,000 & 8934.47 & \raisebox{-6.7pt}[0pt][0pt]{440.83} & 660\,000 & 23126.82 & \raisebox{-6.7pt}[0pt][0pt]{704.83} \\
170\,000 & 1536.90 & \raisebox{-6.7pt}[0pt][0pt]{186.10} & 420\,000 & 9375.30 & \raisebox{-6.7pt}[0pt][0pt]{451.42} & 670\,000 & 23831.65 & \raisebox{-6.7pt}[0pt][0pt]{715.36} \\
180\,000 & 1723.00 & \raisebox{-6.7pt}[0pt][0pt]{196.74} & 430\,000 & 9826.72 & \raisebox{-6.7pt}[0pt][0pt]{462.00} & 680\,000 & 24547.01 & \raisebox{-6.7pt}[0pt][0pt]{725.88} \\
190\,000 & 1919.74 & \raisebox{-6.7pt}[0pt][0pt]{207.36} & 440\,000 & 10288.72 & \raisebox{-6.7pt}[0pt][0pt]{472.59} & 690\,000 & 25272.89 & \raisebox{-6.7pt}[0pt][0pt]{736.38} \\
200\,000 & 2127.10 & \raisebox{-6.7pt}[0pt][0pt]{217.99} & 450\,000 & 10761.31 & \raisebox{-6.7pt}[0pt][0pt]{483.18} & 700\,000 & 26009.27 & \raisebox{-6.7pt}[0pt][0pt]{746.90} \\
\cline{1-2}\cline{4-5}\cline{7-8}
210\,000 & 2345.09\llap{\raisebox{-.85ex}[0pt][0pt]{.}} & \raisebox{-6.7pt}[0pt][0pt]{228.61} & 460\,000 & 11244.49 & \raisebox{-6.7pt}[0pt][0pt]{493.76} & 710\,000 & 26756.17 & \raisebox{-6.7pt}[0pt][0pt]{757.40} \\
220\,000 & 2573.70 & \raisebox{-6.7pt}[0pt][0pt]{239.24} & 470\,000 & 11738.25 & \raisebox{-6.7pt}[0pt][0pt]{504.34} & 720\,000 & 27513.57 & \raisebox{-6.7pt}[0pt][0pt]{767.91} \\
230\,000 & 2812.94 & \raisebox{-6.7pt}[0pt][0pt]{249.86} & 480\,000 & 12242.59 & \raisebox{-6.7pt}[0pt][0pt]{514.92} & 730\,000 & 28281.48 & \raisebox{-6.7pt}[0pt][0pt]{778.41} \\
240\,000 & 3062.80 & \raisebox{-6.7pt}[0pt][0pt]{260.49} & 490\,000 & 12757.51 & \raisebox{-6.7pt}[0pt][0pt]{525.49} & 740\,000 & 29059.89 & \raisebox{-6.7pt}[0pt][0pt]{788.90} \\
250\,000 & 3323.29 &  & 500\,000 & 13283.00 &  & 750\,000 & 29848.79 &  \\
\end{tabular}%
}\par}
\par\clearpage
\noindent\null\hfill{\fontsize{8}{10}\selectfont\textbf{ÜBERTRAGUNG DER KUGEL AUF DIE EBENE DURCH MERCATORS PROJECTION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 127}\par\medskip

\begin{center}[4.]\end{center}
[Ist der] Halbmesser [der Kugel] \(=1\), [so ist]
\[
\begin{aligned}
y&=\log\operatorname{tang}(45^\circ+\tfrac12Y)\\
\operatorname{tang}\tfrac12iy&=i\operatorname{tang}\tfrac12Y\\
\cos\tfrac12iy&=\frac{\cos\tfrac12Y}{\surd\cos Y}=\cos\tfrac12Y\surd\cos iy\\
\sin iy&=i\operatorname{tang}Y\\
\operatorname{tang}iy&=i\sin Y\\
\cos iy&=\frac1{\cos Y}=\text{Vergrösserungsverhältniss.}
\end{aligned}
\]

\begin{center}[5.]\end{center}
[Es sei \(Q\) die Polhöhe eines beliebigen Punktes auf der Kugeloberfläche,
dessen Ordinate \(Y\) ist, und \(Q^{*}\) die Polhöhe des Fusspunktes von \(Y\);
ferner sei \(c\) die Meridianconvergenz. Dann ist:]
\[
\begin{aligned}
\operatorname{tang}\lambda&=\frac{\sin iy}{i\cos Q^{*}}=\frac{\operatorname{tang}c}{\sin Q}\\
\sin\lambda&=\frac{\operatorname{tang}iy}{i\cos Q}=\frac{\sin c}{\sin Q^{*}}\\
\operatorname{tang}c&=\frac{\operatorname{tang}iy}{i}\operatorname{tang} Q^{*}\\
\sin c&=\sin\lambda\sin Q^{*}\\
\cos c&=\cos\lambda\cos iy\\
\operatorname{tang}\tfrac12(Q^{*}-Q)&=\operatorname{tang}\tfrac12c
 \frac{\operatorname{tang}\tfrac12iy}{i}.
\end{aligned}
\]

\begin{center}[6.]\end{center}
Um aus
\[
\operatorname{tang}iy\,[=i\sin Y]
\]
\noindent \(y\) zu finden, setze man
\[
\sin Y=\operatorname{tang}(Y-\delta);
\]
\noindent dann ist [angenähert]
\[
y=\frac{\sin Y}{\cos(Y-\tfrac1{15}\delta)^{\frac23}}.
\]

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 128}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

[Denn setzt man \(\sin Y=s\), so ist:]
\[
\begin{aligned}
Y&=s+\tfrac16s^3+\tfrac3{40}s^5+\tfrac5{112}s^7\ldots\\
Y-\delta&=s-\tfrac13s^3+\tfrac15s^5-\tfrac17s^7\ldots,
\end{aligned}
\]
\noindent also
\[
\begin{aligned}
Y-\tfrac1{15}\delta&=s+\tfrac2{15}s^3+\tfrac1{12}s^5+\tfrac9{280}s^7\ldots\\
\cos(Y-\tfrac1{15}\delta)&=1-\tfrac12ss-\tfrac{11}{120}s^4-\tfrac{257}{3600}s^6\ldots\\
\cos(Y-\tfrac1{15}\delta)^{-\frac23}&=1+\tfrac13ss+\tfrac15s^4+\tfrac{649}{4050}s^6\ldots,
\end{aligned}
\]
\noindent [mithin
\[
\frac{\sin Y}{\cos(Y-\tfrac1{15}\delta)^{\frac23}}
=\sin Y+\tfrac13\sin Y^3+\tfrac15\sin Y^5+\tfrac{649}{4050}\sin Y^7\ldots.
\]
\noindent Genau ist
\[
y=\sin Y+\tfrac13\sin Y^3+\tfrac15\sin Y^5+\tfrac17\sin Y^7\ldots\mathclose{]}.
\]
\medskip
Um \(\log y\) aus \(\log\sin Y\) abzuleiten [hat man aus der letzten Gleichung]
\[
\log y=\log\sin Y+\tfrac13\sin Y^2+\tfrac{13}{90}\sin Y^4+
 \tfrac{251}{2835}\sin Y^6\ldots.
\]

\begin{center}
[7.]\par\medskip
\textsc{Mercators} Projection.
\end{center}
\begin{quote}
\setlength{\tabcolsep}{0pt}
\begin{tabular}{@{}lp{.83\linewidth}@{}}
\(x,x'\)\,.\,.\,.\,.\,. &
\makebox[5.6em][l]{Abscissen}\raisebox{-.5\baselineskip}[0pt][0pt]{\(\left.\vphantom{\begin{matrix}x\\x\end{matrix}}\right\}\)}
\raisebox{-.5\baselineskip}[0pt][0pt]{\enspace[zweier Punkte in plano]}\\
\(y,y'\)\,.\,.\,.\,.\,. & \makebox[5.6em][l]{Ordinaten}\\
\(Y,Y'\)\,.\,.\,.\,. & den Ordinaten entsprechende Bögen [auf der Kugel]\\
\(D\)\,.\,.\,.\,.\,.\,.\,. & Entfernung der beiden Punkte [auf der Kugel]\\
{[}\(d\)\,.\,.\,.\,.\,.\,.\,.\,. & Entfernung der beiden Punkte in der Ebene]\\
\(A,A'\)\,.\,.\,.\,. & Neigungswinkel von \(D\) oder von den Tangenten an den beiden
Endpunkten gegen die Abscissenlinie
\end{tabular}

Halbmesser [der Kugel] \(=1\).
\end{quote}
Bei der Darstellung der Kugeloberfläche in der Ebene nach \textsc{Mercators}
Projection finden folgende Verhältnisse statt:
\[
\begin{aligned}
\sin\tfrac12(A+A')\sin\tfrac12D&=\cos\tfrac12(x'-x)\sin\tfrac12(Y'-Y)\\
\cos\tfrac12(A+A')\sin\tfrac12D&=\sin\tfrac12(x'-x)\cos\tfrac12(Y'+Y)\\
\sin\tfrac12(A-A')\cos\tfrac12D&=\sin\tfrac12(x'-x)\sin\tfrac12(Y'+Y)\\
\cos\tfrac12(A-A')\cos\tfrac12D&=\cos\tfrac12(x'-x)\cos\tfrac12(Y'-Y)
\end{aligned}
\]

\par\clearpage
\noindent\null\hfill{\fontsize{8}{10}\selectfont\textbf{ÜBERTRAGUNG DER KUGEL AUF DIE EBENE DURCH MERCATORS PROJECTION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 129}\par\medskip

\noindent [oder, da
\[
\sin\tfrac12Y=\frac1i\frac{\sin\frac{iy}2}{\surd\cos iy},\qquad
\cos\tfrac12Y=\frac{\cos\frac{iy}2}{\surd\cos iy}\quad\text{ist,]}
\]
\[
\begin{aligned}
i\sin\tfrac12(A+A')\sin\tfrac12D\,.\,\surd(\cos iy'\cos iy)
 &=\cos\tfrac12(x'-x)\sin\tfrac12 i(y'-y)\\
\cos\tfrac12(A+A')\sin\tfrac12D\,.\,\surd(\cos iy'\cos iy)
 &=\sin\tfrac12(x'-x)\cos\tfrac12 i(y'-y)\\
i\sin\tfrac12(A-A')\cos\tfrac12D\,.\,\surd(\cos iy'\cos iy)
 &=\sin\tfrac12(x'-x)\sin\tfrac12 i(y'+y)\\
\cos\tfrac12(A-A')\cos\tfrac12D\,.\,\surd(\cos iy'\cos iy)
 &=\cos\tfrac12(x'-x)\cos\tfrac12 i(y'+y);
\end{aligned}
\]
\noindent [und hieraus]
\[
\begin{aligned}
\operatorname{tang}\tfrac12(A+A')&=
\frac{\operatorname{tang}\tfrac12 i(y'-y)}{i\operatorname{tang}\tfrac12(x'-x)}\\
\operatorname{tang}\tfrac12(A-A')&=\frac1i\operatorname{tang}\tfrac12(x'-x)
 \operatorname{tang}\tfrac12 i(y'+y).
\end{aligned}
\]
\noindent [Da]
\[
\log\operatorname{tang}u=\log u+\tfrac13uu+\tfrac7{90}u^4+\tfrac{62}{2835}u^6\ldots
\]
\noindent [ist, so wird zunächst
\[
\log\operatorname{tang}\tfrac12(A+A')=\log\operatorname{tang}\alpha
 -\tfrac1{12}dd-\tfrac7{1440}d^4\cos2\alpha
 -\tfrac{31}{725760}(5+3\cos4\alpha)\ldots,
\]
\noindent wo]
\[
\begin{aligned}
x'-x&=d\cos\alpha\\
y'-y&=d\sin\alpha
\end{aligned}
\]
\noindent [gesetzt ist].

Wenn nun
\[
\log\operatorname{tang}(t+G)=\log\operatorname{tang}t+g
\]
\noindent [ist], so wird
\[
\begin{aligned}
\frac{\mathrm dG}{\mathrm dg}&=\tfrac12\sin2(t+G)\\
\frac{\mathrm d\mathrm dG}{\mathrm dg^2}&=\tfrac14\sin4(t+G)\\
\frac{\mathrm d^3G}{\mathrm dg^3}&=\tfrac14\sin6(t+G)-\tfrac14\sin2(t+G)
\end{aligned}
\]
\centerline{etc.,}
\medskip
\noindent [folglich]
\[
\begin{aligned}
G&=\tfrac12g\sin2t+\tfrac18gg\sin4t+\tfrac1{24}g^3(\sin6t-\sin2t)\ldots\\
 &=\tfrac12g\sin2t(1+\tfrac12g\cos2t+\tfrac16gg\cos4t\ldots).
\end{aligned}
\]
\noindent\textsc{ix.}\hfill 17\hspace*{.13\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 130}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

Hienach wird [wenn
\[
G=\tfrac12(A+A')-\alpha,\qquad t=\alpha,\qquad
g=-\tfrac1{12}dd-\tfrac7{1440}d^4\cos2\alpha-\ldots
\]
\noindent gesetzt wird:]
\[
\begin{aligned}
\tfrac12(A+A')&=\alpha-\tfrac1{24}dd\sin2\alpha-\tfrac1{2880}d^4\sin4\alpha
 -\tfrac1{181440}d^6\sin6\alpha\ldots\\
 &=\alpha-\tfrac1{12}(x'-x)(y'-y)
 -\tfrac1{720}(x'-x)(y'-y)((x'-x)^2-(y'-y)^2)\ldots.
\end{aligned}
\]
Aus
\[
\operatorname{tang}u=\operatorname{tang}v\frac{\operatorname{tang}iw}{i}
\]
\noindent folgt
\[
u=vw\{1+\tfrac13(vv-ww)+\tfrac2{45}(3vv-ww)(vv-3ww)\ldots\},
\]
\noindent [mithin wird für \(u=\tfrac12(A-A')\), \(v=\tfrac12(x'-x)\),
\(w=\tfrac12(y'+y)\):]
\[
\tfrac12(A-A')=\tfrac14(x'-x)(y'+y)
 +\tfrac1{48}(x'-x)(y'+y)((x'-x)^2-(y'+y)^2)\ldots.
\]
\noindent [Wird]
\[
\begin{aligned}
x'-x&=a\\
y'-y&=b\\
y'+y&=c
\end{aligned}
\]
\noindent [gesetzt, so ist auch]
\[
\begin{aligned}
\tfrac12(A+A')&=\alpha-\tfrac1{12}ab-\tfrac1{720}ab(aa-bb)\ldots\\
\tfrac12(A-A')&=\tfrac14ac-\tfrac1{48}ac(cc-aa)\ldots\\
A&=\alpha+\frac{2y+y'}6a-\tfrac1{720}a(15c^3-b^3)+\tfrac1{720}a^3(15c-b)\ldots\\
\mathopen{[}A'&=\alpha-\frac{y+2y'}6a+\tfrac1{720}a(15c^3+b^3)
 -\tfrac1{720}a^3(15c+b)\ldots\mathclose{]}.
\end{aligned}
\]

\begin{center}
[8.]\par\medskip
Reduction der künstlichen Kugel auf die Ebene.
\end{center}
[Setzt man
\[
e^{\frac12i(x'-x)}=\xi,
\]
\noindent so folgt aus den zuerst aufgeführten Gleichungen des Art.\ 7, S.\ 128 unten:]
\[
\sin\tfrac12D\,.\,e^{\frac12i(A+A')}
 =\frac{\xi\xi-1}{2i\xi}\cos\tfrac12(Y'+Y)
 +\frac{i(\xi\xi+1)}{2\xi}\sin\tfrac12(Y'-Y)
\]

\par\clearpage
\noindent\null\hfill{\fontsize{8}{10}\selectfont\textbf{ÜBERTRAGUNG DER KUGEL AUF DIE EBENE DURCH MERCATORS PROJECTION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 131}\par\medskip

\noindent [oder, wenn
\[
Y'=90^\circ-p',\qquad Y=90^\circ-p
\]
\noindent gesetzt wird,]
\[
\begin{aligned}
\sin\tfrac12D\,.\,e^{\frac12i(A+A')}
 &=-\tfrac12i\xi\{\sin\tfrac12(p+p')-\sin\tfrac12(p-p')\}\\
 &\quad+\tfrac12i\xi^{-1}\{\sin\tfrac12(p+p')+\sin\tfrac12(p-p')\}\\
 &=-i\xi\cos\tfrac12p\sin\tfrac12p'+i\xi^{-1}\sin\tfrac12p\cos\tfrac12p'
\end{aligned}
\]
\noindent [oder, wegen]
\[
e^y=\operatorname{cotang}\tfrac12p,
\]
\[
\begin{aligned}
\sin\tfrac12D\,.\,e^{\frac12i(A+A')}
 &=\frac{-i\xi}{\surd\{(1+e^{2y'})(1+e^{-2y})\}}
 +\frac{i\xi^{-1}}{\surd\{(1+e^{-2y'})(1+e^{2y})\}}\\
 &=\frac{-i\xi\,.\,e^{\frac12(y-y')}+i\xi^{-1}\,.\,e^{\frac12(y'-y)}}
 {\surd\{(e^y+e^{-y})(e^{y'}+e^{-y'})\}}\\
 &=\frac{-ie^{\frac12(y-y')+\frac12i(x'-x)}
 +ie^{-\{\frac12(y-y')+\frac12i(x'-x)\}}}{\surd\{(e^y+e^{-y})(e^{y'}+e^{-y'})\}}\\
 &=\frac{2\sin\{\tfrac12(x'-x)+\tfrac12i(y'-y)\}}
 {\surd\{(e^y+e^{-y})(e^{y'}+e^{-y'})\}}.
\end{aligned}
\]
\noindent [Ebenso ist]
\[
\begin{aligned}
\cos\tfrac12D\,.\,e^{\frac12i(A-A')}
 &=\frac{\xi\xi+1}{2\xi}\cos\tfrac12(Y'-Y)
 +\frac{\xi\xi-1}{2\xi}\sin\tfrac12(Y'+Y)\\
 &=\frac{\xi\xi+1}{2\xi}\cos\tfrac12(p-p')
 +\frac{\xi\xi-1}{2\xi}\cos\tfrac12(p+p')\\
 &=\xi\cos\tfrac12p\cos\tfrac12p'
 +\xi^{-1}\sin\tfrac12p\sin\tfrac12p'\\
 &=\frac{\xi}{\surd\{(1+e^{-2y})(1+e^{-2y'})\}}
 +\frac{\xi^{-1}}{\surd\{(1+e^{2y})(1+e^{2y'})\}}\\
 &=\frac{\xi e^{\frac12(y+y')}+\xi^{-1}e^{-\frac12(y+y')}}
 {\surd\{(e^y+e^{-y})(e^{y'}+e^{-y'})\}}\\
 &=\frac{e^{\frac12(y+y')+\frac12i(x'-x)}
 +e^{-\{\frac12(y+y')+\frac12i(x'-x)\}}}{\surd\{(e^y+e^{-y})(e^{y'}+e^{-y'})\}}\\
 &=\frac{2\cos i\{\tfrac12(y+y')+\tfrac12i(x'-x)\}}
 {\surd\{(e^y+e^{-y})(e^{y'}+e^{-y'})\}}.
\end{aligned}
\]
\noindent [Man setze einmal]
\[
\begin{aligned}
x'-x&=\delta\cos\alpha\\
y'-y&=\delta\sin\alpha,
\end{aligned}
\]
\noindent\hfill \(17^{*}\)\hspace*{.13\linewidth}\par
\endgroup

\begingroup
\clearpage
\noindent132\hfill{\small\textsc{Nachlass.\quad Übertragung der Kugel auf die Ebene etc.}}\hfill\mbox{}\par\medskip
\begingroup\small
[das andere Mal]
\[
\begin{aligned}
x'-x&=\varepsilon\sin\beta\\
y'+y&=\varepsilon\cos\beta,
\end{aligned}
\]
[dann wird, da $\tfrac12(e^y+e^{-y})=\cos iy=\sec Y$ ist:]
\[
\begin{aligned}
\sin\tfrac12D.e^{\frac12i(A+A')}&=\frac{\sin\{\frac12\delta(\cos\alpha+i\sin\alpha)\}}{\sqrt{(\sec Y\sec Y')}}\\[5pt]
\cos\tfrac12D.e^{\frac12i(A-A')}&=\frac{\cos\{\frac12i\varepsilon(\cos\beta+i\sin\beta)\}}{\sqrt{(\sec Y\sec Y')}}.
\end{aligned}
\]
[Nun ist]
\[
\begin{aligned}
\log\sin u&=\log u-\tfrac16uu-\tfrac1{180}u^4-\tfrac1{2835}u^6\ldots\\
\log\cos u&=\phantom{\log u}-\tfrac12uu-\tfrac1{12}u^4-\tfrac1{45}u^6\ldots,
\end{aligned}
\]
[mithin wird für $u=\tfrac12\delta e^{i\alpha}$ beziehungsweise $\tfrac12i\varepsilon e^{i\beta}$:]
\[
\begin{aligned}
\tfrac12(A+A')&=\alpha-\tfrac1{24}\delta\delta\sin2\alpha-\tfrac1{2880}\delta^4\sin4\alpha-\tfrac1{181440}\delta^6\sin6\alpha\ldots\\
\tfrac12(A-A')&=\phantom{\alpha-}\tfrac18\varepsilon\varepsilon\sin2\beta-\tfrac1{192}\varepsilon^4\sin4\beta+\tfrac1{2880}\varepsilon^6\sin6\beta\ldots,
\end{aligned}
\]
\[
\begin{aligned}
\log\sin\tfrac12D&=\log\tfrac12\delta-\tfrac1{24}\delta\delta\cos2\alpha-\tfrac1{2880}\delta^4\cos4\alpha-[\tfrac1{181440}\delta^6\cos6\alpha]\ldots\\
&\hspace{6em}-\tfrac12\log(\sec Y\sec Y')\\
\log\cos\tfrac12D&=\hspace{4em}\tfrac18\varepsilon\varepsilon\cos2\beta-\tfrac1{192}\varepsilon^4\cos4\beta+[\tfrac1{2880}\varepsilon^6\cos6\beta]\ldots\\
&\hspace{6em}-\tfrac12\log(\sec Y\sec Y').
\end{aligned}
\]
\begin{center}\rule{.18\textwidth}{.4pt}\par\medskip\textsc{Bemerkungen.}\end{center}
\begingroup\footnotesize
[1] ist, wie bereits auf S.~115 erwähnt, einem Handbuche entnommen. Die Notiz [2] gehört einem andern Handbuche an; bei ihr sind die Formeln für $R$ und $\dfrac{\partial R}{\partial y}$ berichtigt worden, die bei \textsc{Gauss} lauten:
\[
R=\tfrac12yy\operatorname{tang}\left(P-\frac xr\right)-\left(\tfrac14\operatorname{tang}\left(P-\frac xr\right)^2+\tfrac5{24}\right)y^4-\text{etc.}
\]
\[
\frac{\partial R}{\partial y}=\frac{\sin(P-x).(y+\tfrac16y^3+\tfrac1{120}y^5\ldots)}{\sqrt{(\cos(P-x)^2+2yy+\tfrac23y^4+\tfrac4{45}y^6\ldots)}}.
\]
Die Tafel [3] und die Notizen [4], [5], [6] und [8] sind verschiedenen einzelnen Blättern entnommen, auf denen sie zwischen Zahlenrechnungen aus dem Anfang der zwanziger Jahre des letzten Jahrhunderts stehen. Die Notiz [7] ist nach Aufzeichnungen zweier Handbücher und eines einzelnen Zettels zusammengestellt worden; die beiden Formeln für $\tfrac12(A+A')$, S.~130 oben, sind bei ihr geändert worden, im Original heissen sie:
\[
\begin{aligned}
\tfrac12(A+A')&=\alpha-\tfrac1{24}dd\sin2\alpha-\tfrac1{1440}d^4\sin4\alpha-\tfrac1{45360}.\tfrac1{64}d^6(2387\sin2\alpha+1039\sin6\alpha)\\
&=\alpha-\tfrac1{12}(x'-x)(y'-y)-\tfrac1{360}(x'-x)(y'-y)((x'-x)^2-(y'-y)^2).
\end{aligned}
\]
\hfill\textsc{Krüger, Börsch.}\par
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}
\par\endgroup\par\endgroup
\clearpage
\begin{center}
{\large STEREOGRAPHISCHE DARSTELLUNG DES SPHÄROIDS\\{}[IN DER EBENE].}
\end{center}
\vspace{12mm}
\begin{center}
\begin{tabular}{@{}l@{ }l@{}}
$a\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .$&Grosse Halbaxe\\[3pt]
$\varepsilon\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .$&Excentricität\\[3pt]
$90^\circ-W\, .\, .\, .\, .\, .$&Polhöhe des ersten Centralorts\\[3pt]
$90^\circ-w\, .\, .\, .\, .\, .$&Polhöhe eines unbestimmten Orts\\[3pt]
$\lambda\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .$&dessen westliche Länge\\[3pt]
$x+iy=t\, .\, .\, .$&[ebene] Coordinaten jenes Orts
\end{tabular}
\end{center}
\[
\left(\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w}\right)^{\frac12\varepsilon}=\mathrm f(w),\qquad
\frac{2a}{\sqrt{(1-\varepsilon\varepsilon\cos w^2)}}=\mathrm F(w).
\]
\[
\begin{aligned}
\operatorname{tang}\tfrac12w&=b\\
\operatorname{tang}\tfrac12W&=B\\
\frac{e^{i\lambda}\mathrm f(w)}{\mathrm f(W)}&=h
\end{aligned}
\]
\[
\begin{array}{r@{\qquad}l}
1)&\displaystyle t=\frac{bh-B}{1+bhB}.\mathrm F(W).
\end{array}
\]
$x'+iy'=t'$ Coordinaten desselben Orts in Beziehung auf den zweiten Centralort;

$b^0$, $h^0$ Bedeutung wie vorher, aber jetzt in Beziehung auf den zweiten Centralort $[(90^\circ-w^0,\lambda^0)$; also $b^0=\operatorname{tang}\tfrac12w^0$, $h^0=\dfrac{e^{i\lambda^0}\mathrm f(w^0)}{\mathrm f(W)}]$.
\[
\begin{array}{r@{\quad}l}
2)&\displaystyle t'=\left[\mathrm F(w^0)\frac{\dfrac{bh}{h^0}-b^0}{1+\dfrac{bhb^0}{h^0}}=\right]
\mathrm F(w^0)\frac{1+b^0Bh^0}{b^0-Bh^0}.
\frac{t-\dfrac{b^0h^0-B}{1+b^0Bh^0}\mathrm F(W)}{t+\dfrac{h^0+b^0B}{b^0-Bh^0}\mathrm F(W)}.
\end{array}
\]
Vergrösserungsverhältniss:
\[
\sqrt{\frac{1-\varepsilon\varepsilon\cos w^2}{1-\varepsilon\varepsilon\cos W^2}}.
\frac{1+\dfrac{xx+yy}{(\mathrm F(W))^2}}{\cos\tfrac12w^2.\dfrac{\mathrm F(W)}{\mathrm f(w)}+\sin\tfrac12w^2.\dfrac{\mathrm F(w)}{\mathrm f(W)}}.
\]
\clearpage
\noindent134\hfill{\footnotesize\textsc{Nachlass.\quad Stereographische Darstellung des Sphäroids in der Ebene.}}\par\medskip
NB. Es ist nicht nöthig hiebei, d.~i. wenn man doch endlich stereographisch in plano darstellen will, die Übertragung des Sphäroids auf die Kugel nach p.~22 zu machen, wo man
\[
x=A\operatorname{tang}\tfrac12(W-U)
\]
hat; man hat dann nemlich die Unbequemlichkeit, keine allgemeine Tafel für $U$ anwenden zu können, sondern es reicht zu, sie nach pag.~21 zu machen, wo dann $x$ die Form erhält
\[
x=A'+B'\operatorname{tang}\tfrac12(W^*-U).
\]
Hier kann dann die allgemeine Tafel für $U$ gebraucht werden.
\begin{center}\rule{.18\textwidth}{.4pt}\par\bigskip\textsc{Bemerkungen.}\end{center}
\begingroup\small
Die oben angeführten Seitenzahlen (21 und 22) beziehen sich auf die, 1825 im Heft 3 der von H.~C.~\textsc{Schumacher} herausgegebenen »Astronomischen Abhandlungen« erschienene »Allgemeine Auflösung der Aufgabe: Die Theile einer gegebenen Fläche etc.« Gemeint ist der Art.~13 derselben, Bd.~IV, S.~207 u.~f. Die obige Notiz selbst, die einem einzelnen Blatte entnommen ist, schliesst sich an den Art.~12, Bd.~IV, S.~206, an. Nach dieser wird die conforme Darstellung der Oberfläche des Sphäroids in der Ebene durch die Gleichung
\[
x+iy=\mathrm f\left(\lambda+i\log\left\{\operatorname{cotang}\tfrac12w\left(\frac{1-\varepsilon\cos w}{1+\varepsilon\cos w}\right)^{\frac12\varepsilon}\right\}\right)=\mathrm f(v)
\]
vermittelt. Für die stereographische Projection ist aber
\[
\mathrm f(v)=k\operatorname{tang}(\operatorname{arc\,tang}e^{iv}-\tfrac12W)=k\frac{e^{iv}-\operatorname{tang}\tfrac12W}{1+e^{iv}\operatorname{tang}\tfrac12W}
\]
zu setzen, wo $90^\circ-W$ die Breite des dem Augenpunkte diametral gegenüber liegenden Punktes, also des Anfangspunktes der Coordinaten, bedeutet. Für die Kugel ist, vergl. Notiz [3] auf S.~121, wenn $2q$ und $2p$ die Complemente der Breiten des Centralorts und eines beliebigen Punktes sind,
\[
x+iy=k\frac{e^{iv}-\operatorname{tang}q}{1+e^{iv}\operatorname{tang}q},\qquad e^{iv}=e^{i\lambda}\operatorname{tang}p.
\]
\hfill\textsc{Krüger, Börsch.}\par
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}
\par\endgroup
\clearpage
\null\vfill
\begin{center}
{\LARGE CONFORME ÜBERTRAGUNG\\[8pt]DES SPHÄROIDS\\[8pt]AUF DEN KEGELMANTEL.}
\end{center}
\vfill\null
\clearpage
\null
\clearpage
\begin{center}
{\LARGE\textls[180]{NACHLASS.}}\par\vspace{13mm}
{\large [CONFORME ÜBERTRAGUNG DES SPHÄROIDS\\AUF DEN KEGELMANTEL.]}
\end{center}
Zur zweiten Darstellungsart des Sphäroids, auf einen Parallelkreis bezogen.
\begin{center}
\begin{tabular}{@{}l@{ }p{.72\textwidth}@{}}
$P\, .\, .\, .\, .$&Breite des Hauptparallelkreises\\[3pt]
$m\, .\, .\, .\, .$&Vergrösserungsverhältniss\\[3pt]
$\lambda\, .\, .\, .\, .\, .$&Länge irgend eines Punktes\\[3pt]
$\varphi\, .\, .\, .\, .$&dessen Breite\\[3pt]
$x,y\, .\, .$&Coordinaten seiner Darstellung in plano [nach der Abwickelung des Kegelmantels auf die Ebene]\\
&\hspace{3em}$x=r\cos\Theta$, $y=r\sin\Theta$\\[3pt]
$R\, .\, .\, .\, .$&Werth von $r$ für $\varphi=P$
\end{tabular}
\end{center}
\[
\begin{aligned}
\mu&=\sin P\\
e\sin\varphi&=\sin u\\
e\sin P&=\sin U.
\end{aligned}
\]
\[
\begin{aligned}
\Theta&=\mu\lambda\\[4pt]
R&=\frac{a\cos P}{\mu\sqrt{(1-ee\sin P^2)}}=\frac{a\cos P}{\mu\cos U}=\frac{a}{\cos U\operatorname{tang}P}\\[5pt]
\frac rm&=\frac{a\cos\varphi}{\mu\sqrt{(1-ee\sin\varphi^2)}}=\frac{a\cos\varphi}{\mu\cos u}\\[5pt]
\frac{\mathrm dr}{r}&=-\frac{\mu(1-ee)\mathrm d\varphi}{(1-ee\sin\varphi^2)\cos\varphi}\\[5pt]
\frac{\mathrm dm}{m}&=\frac{\sin\varphi-\mu}{\cos\varphi}.\frac{1-ee}{1-ee\sin\varphi^2}\mathrm d\varphi=\frac{\mathrm dr}{r}\left(1-\frac{\sin\varphi}{\mu}\right)\\[5pt]
k&=\frac{a\operatorname{tang}(45^\circ+\frac12P)^\mu}{\cos U\operatorname{tang}(45^\circ+\frac12U)^{\mu e}\operatorname{tang}P}
\end{aligned}
\]
\vfill\noindent{\footnotesize IX.}\hfill18\hspace*{2cm}\par
\clearpage
\noindent138\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\[
\begin{aligned}
r&=k\operatorname{tang}(45^\circ-\tfrac12\varphi)^\mu.\left(\frac{1+e\sin\varphi}{1-e\sin\varphi}\right)^{\frac12\mu e}\\
&=k\operatorname{tang}(45^\circ-\tfrac12\varphi)^\mu.\operatorname{tang}(45^\circ+\tfrac12u)^{\mu e}.
\end{aligned}
\]
Ist $\zeta$ das Azimuth eines Elements einer geodätischen Linie gegen den ersten Meridian, so wird
\[
\mathrm d\zeta=\left(1-\frac{\sin\varphi}{\mu}\right)\mathrm d\Theta=6q\,\mathrm d\Theta.
\]
Sind $q^0$, $q'$ die Werthe von $q$ an den Endpunkten einer geraden Linie in plano, deren Azimuth $=Z$ ist, und $\zeta^0$ und $\zeta'$ die Azimuthe der geodätischen Linie an denselben Endpunkten, [ferner] $\Theta^0$, $\Theta'$ die [zu diesen gehörigen] Werthe von $\Theta$, so wird
\[
Z=\zeta^0+(2q^0+q')(\Theta'-\Theta^0)=180^\circ+\zeta'+(q^0+2q')(\Theta^0-\Theta').
\]
Für $6q$ hat man die Reihen,
\[
\log\operatorname{hyp}\frac rR=\rho\quad\text{und}\quad r=R(1+\delta)
\]
gesetzt:
\begingroup\footnotesize
\[
\begin{aligned}
{[}6q={]}&\frac{(1-ee\mu\mu)(1-\mu\mu)}{(1-ee)\mu\mu}\rho+\frac{(1+ee-2ee\mu\mu)(1-ee\mu\mu)(1-\mu\mu)}{(1-ee)^2\mu\mu}\rho\rho\\
&-\frac{(1+ee-3(1+4ee+e^4)\mu\mu+15ee(1+ee)\mu^4-14e^4\mu^6)(1-ee\mu\mu)(1-\mu\mu)}{3(1-ee)^3\mu^4}\rho^3\ldots\\[5pt]
=&\frac{(1-ee\mu\mu)(1-\mu\mu)}{(1-ee)\mu\mu}\delta+\frac{(1+3ee-4ee\mu\mu)(1-ee\mu\mu)(1-\mu\mu)}{2(1-ee)^2\mu\mu}\delta\delta\qquad\qquad .\\
&-\frac{(1+ee-(1+10ee+7e^4)\mu\mu+(9ee+21e^4)\mu^4-14e^4\mu^6)(1-ee\mu\mu)(1-\mu\mu)}{3(1-ee)^3\mu^4}\delta^3\ldots.
\end{aligned}
\]
\par\endgroup
Am bequemsten setzt man $q=\alpha(r-R)\sqrt r$ (wohl eben so bequem $q=\alpha'r\log\frac rR$) und $\log m=\dfrac{\beta(r-R)^2}{\sqrt[3]r}$ und gibt die Logarithmen von $\alpha$ [und $\beta$] in einer Tafel.

Für die Abplattung $=\dfrac1{302{,}78}$, d.~i. das Verhältniss der Axen $=\dfrac{301{,}78}{302{,}78}$, wird [vergl. S.~69]
\[
\begin{aligned}
\log ee&=7{,}819\,1850\,399\\
\log\sqrt{(1-ee)}&=9{,}998\,5632\,696\\
\log a&=6{,}804\,5975\,970.
\end{aligned}
\]
[Mit diesen Werthen und für $P$ (Göttingen) $=51^\circ31'48''{,}7$ sind die beiden folgenden Tabellen berechnet worden.]
\clearpage
\noindent\mbox{}\hfill{\small\textsc{Conforme Übertragung des Sphäroids auf den Kegelmantel.}}\hfill139\par\bigskip
\begin{center}
\begingroup\fontsize{6.7}{8.4}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{|r|r|r|r|r|r|r|r|}
\hline
$\varphi$&\shortstack{$\log m$\\(Ein-\\heiten d.\\7. Decim.)}&$\log r$&\shortstack{$\log\dfrac1{\sqrt{(1-ee\sin\varphi^2)}}$\\(Einheiten d.\\7. Decimale)}&\shortstack{$r$\\\\(Meter)}&$6q=1-\dfrac{\sin\varphi}{\sin P}$&$\log\alpha$&$\log\beta$\\\hline\hline
&&&&&&$-20$&$-20$\\[-3pt]
$47^\circ58'20''$&$8149.362$&$6{,}738\,2224.191$&$7915.864$&$547\,2961{,}838$&$0{,}051\,2376.087$&$8{,}964\,7419$&$7{,}962\,0287$\\
$48\ 25\ 0$&$6258.626$&$6{,}734\,2772.859$&$8026.658$&$542\,3470{,}546$&$0{,}044\,6331.717$&$8{,}964\,7802$&$7{,}962\,0627$\\
$48\ 51\ 40$&$4612.904$&$6{,}730\,2973.085$&$8137.252$&$537\,3993{,}625$&$0{,}038\,0862.194$&$8{,}964\,8096$&$7{,}962\,0902$\\
$49\ 18\ 20$&$3214.161$&$6{,}726\,2816.265$&$8247.620$&$532\,4534{,}268$&$0{,}031\,5971.467$&$8{,}964\,8304$&$7{,}962\,1111$\\
$49\ 45\ 0$&$2064.452$&$6{,}722\,2293.517$&$8357.734$&$527\,5083{,}660$&$0{,}025\,1663.435$&$8{,}964\,8430$&$7{,}962\,1257$\\
$50\ 11\ 40$&$1165.907$&$6{,}718\,1395.670$&$8467.569$&$522\,5640{,}957$&$0{,}018\,7941.974$&$8{,}964\,8476$&$7{,}962\,1336$\\
$50\ 38\ 20$&$520.757$&$6{,}714\,0113.250$&$8577.096$&$517\,6203{,}297$&$0{,}012\,4810.908$&$8{,}964\,8441$&$7{,}962\,1351$\\
$51\ 5\ 0$&$131.317$&$6{,}709\,8436\ 473$&$8686.291$&$512\,6767{,}793$&$0{,}006\,2274.051$&$8{,}964\,8333$&$7{,}962\,1302$\\
$51\ 31\ 40$&$0.004$&$6{,}705\,6355.223$&$8795.127$&$507\,7331{,}533$&$\underline{0{,}000\,0335.151}$&$8{,}964\,8152$&$7{,}962\,1188$\\
$51\ 58\ 20$&$129.337$&$6{,}701\,3859.037$&$8903.578$&$502\,7891{,}575$&$0{,}006\,1002.053$&$8{,}964\,7900$&$7{,}962\,1007$\\
$52\ 25\ 0$&$521.942$&$6{,}697\,0937.094$&$9011.617$&$497\,8444{,}952$&$0{,}012\,1733.878$&$8{,}964\,7581$&$7{,}962\,0761$\\
$52\ 51\ 40$&$1180\ 553$&$6{,}692\,7578.194$&$9119.218$&$492\,8988{,}664$&$0{,}018\,1856.670$&$8{,}964\,7202$&$7{,}962\,0460$\\
$53\ 18\ 20$&$2108.021$&$6{,}688\,3770.740$&$9226.356$&$487\,9519{,}681$&$0{,}024\,1366.806$&$8{,}964\,6761$&$7{,}962\,0107$\\
$53\ 45\ 0$&$3307.317$&$6{,}683\,9502.712$&$9333.004$&$483\,0034{,}926$&$0{,}030\,0260.713$&$8{,}964\,6263$&$7{,}961\,9676$\\
$54\ 11\ 40$&$4781.541$&$6{,}679\,4761.666$&$9439.136$&$478\,0531{,}307$&$0{,}035\,8534.839$&$8{,}964\,5713$&$7{,}961\,9186$\\
$54\ 38\ 20$&$6533.927$&$6{,}674\,9534.689$&$9544.727$&$473\,1005{,}674$&$0{,}041\,6155.684$&$8{,}964\,5115$&$7{,}961\,8636$\\
$55\ 5\ 0$&$8567.844$&$6{,}670\,3808.390$&$9649.754$&$468\,1454{,}848$&$0{,}047\,3209.773$&$8{,}964\,4470$&$7{,}961\,8019$\\[8pt]
$51\ 31\ 48{,}7$&$0$&$6{,}705\,6125.281$&$8795.718$&$507\,7062{,}715$&$0$&$8{,}964\,8150$&$7{,}962\,1184$\\
\end{tabular}\par\endgroup
\end{center}
\noindent\makebox[0pt][r]{.\hspace{2.5em}}[In der Columne für $6q$ sind von dem Striche ab die Werthe negativ.]
\vspace{12mm}
\begin{center}
\begingroup\fontsize{6.7}{8.4}\selectfont\setlength{\tabcolsep}{1.6pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{|r|r|r||r|r|r||r|r|r||r|r|r|}
\hline
$\log r$&$\log\alpha$&$\log\beta$&$\log r$&$\log\alpha$&$\log\beta$&$\log r$&$\log\alpha$&$\log\beta$&$\log r$&$\log\alpha$&$\log\beta$\\\hline\hline
&$-20$&$-20$&&$-20$&$-20$&&$-20$&$-20$&&$-20$&$-20$\\[-3pt]
$6{,}670$&$8{,}964\,4414$&$7{,}961\,7965$&$6{,}687$&$8{,}964\,6612$&$7{,}961\,9980$&$6{,}704$&$8{,}964\,8063$&$7{,}962\,1126$&$6{,}721$&$8{,}964\,8449$&$7{,}962\,1288$\\
$6{,}671$&$559$&$7{,}961\,8106$&$6{,}688$&$721$&$7{,}962\,0073$&$6{,}705$&$119$&$165$&$6{,}722$&$434$&$263$\\
$6{,}672$&$702$&$244$&$6{,}689$&$827$&$161$&$6{,}706$&$170$&$200$&$6{,}723$&$413$&$235$\\
$6{,}673$&$844$&$381$&$6{,}690$&$8{,}964\,6930$&$245$&$6{,}707$&$219$&$232$&$6{,}724$&$386$&$201$\\
$6{,}674$&$8{,}964\,4984$&$514$&$6{,}691$&$8{,}964\,7031$&$326$&$6{,}708$&$263$&$260$&$6{,}725$&$354$&$164$\\
$6{,}675$&$8{,}964\,5121$&$642$&$6{,}692$&$130$&$404$&$6{,}709$&$303$&$284$&$6{,}726$&$316$&$123$\\
$6{,}676$&$257$&$769$&$6{,}693$&$225$&$478$&$6{,}710$&$338$&$305$&$6{,}727$&$273$&$079$\\
$6{,}677$&$391$&$7{,}961\,8892$&$6{,}694$&$316$&$552$&$6{,}711$&$370$&$321$&$6{,}728$&$226$&$7{,}962\,1030$\\
$6{,}678$&$522$&$7{,}961\,9012$&$6{,}695$&$405$&$622$&$6{,}712$&$399$&$336$&$6{,}729$&$173$&$7{,}962\,0977$\\
$6{,}679$&$652$&$131$&$6{,}696$&$491$&$690$&$6{,}713$&$423$&$345$&$6{,}730$&$114$&$920$\\
$6{,}680$&$780$&$246$&$6{,}697$&$573$&$755$&$6{,}714$&$441$&$351$&$6{,}731$&$8{,}964\,8051$&$\raisebox{-.3ex}{.}\;860$\\
$6{,}681$&$8{,}964\,5905$&$359$&$6{,}698$&$653$&$818$&$6{,}715$&$454$&$353$&$6{,}732$&$8{,}964\,7981$&$795$\\
$6{,}682$&$8{,}964\,6028$&$469$&$6{,}699$&$729$&$877$&$6{,}716$&$463$&$351$&$6{,}733$&$906$&$725$\\
$6{,}683$&$150$&$576$&$6{,}700$&$803$&$934$&$6{,}717$&$465$&$346$&$6{,}734$&$826$&$649$\\
$6{,}684$&$269$&$681$&$6{,}701$&$874$&$7{,}962\,0987$&$6{,}718$&$466$&$337$&$6{,}735$&$739$&$567$\\
$6{,}685$&$386$&$784$&$6{,}702$&$8{,}964\,7941$&$7{,}962\,1037$&$6{,}719$&$464$&$325$&$6{,}736$&$647$&$478$\\
$6{,}686$&$500$&$884$&$6{,}703$&$8{,}964\,8004$&$083$&$6{,}720$&$458$&$309$&$6{,}737$&$547$&$382$\\
$6{,}687$&$8{,}964\,6612$&$7{,}961\,9980$&$6{,}704$&$8{,}964\,8063$&$7{,}962\,1126$&$6{,}721$&$8{,}964\,8449$&$7{,}962\,1288$&$6{,}738$&$8{,}964\,7442$&$7{,}962\,0280$\\
\end{tabular}\par\endgroup
\end{center}
\vfill\hfill$18^*$\hspace*{2cm}\par
\clearpage
\noindent140\hfill{\footnotesize\textsc{Bemerkungen.\quad Conforme Übertragung des Sphäroids auf den Kegelmantel.}}\par\bigskip
\begin{center}\textsc{Bemerkungen.}\end{center}
\begingroup\small
Die vorstehende Aufzeichnung, die nebst den beiden Tabellen einem Handbuche entnommen ist, dürfte aus den Jahren 1823 oder 1824 stammen.

In den beiden Formeln für $6q$ sind die Ausdrücke für die Glieder 3.~Ordnung geändert worden; bei \textsc{Gauss} lauten sie
\begingroup\footnotesize
\[
-\frac{(1+ee-3(1+4ee+e^4)\mu\mu+15(1+ee)(1+ee)\mu^4-14e^4\mu^6)(1-ee\mu\mu)(1-\mu\mu)}{3(1-ee)^3\mu^4}\rho^3\qquad .
\]
\par\endgroup
und
\begingroup\footnotesize
\[
-\frac{(1+ee-(1+6ee+7e^4)\mu\mu+(9ee+21e^4)\mu^4-14e^4\mu^6)(1-ee\mu\mu)(1-\mu\mu)}{3(1-ee)^3\mu^4}\delta^3.
\]
\par\endgroup
In der ersten Tabelle wurden die Bezeichnungen der einzelnen Columnen zugefügt.

Für die geodätische Linie ist
\[
\frac{\cos\varphi\sin A}{\sqrt{(1-ee\sin\varphi^2)}}=\text{const};\qquad(A=\text{Azimuth})
\]
also ist auch, wegen
\[
\frac rm=\frac{a\cos\varphi}{\mu\sqrt{(1-ee\sin\varphi^2)}},
\]
\[
\frac rm\sin A=\text{const.}
\]
Differentiirt man diese Gleichung, so ergibt sich:
\[
\operatorname{cotang}A.\mathrm dA=\frac{\mathrm dm}{m}-\frac{\mathrm dr}{r}=-\frac{\sin\varphi}{\mu}.\frac{\mathrm dr}{r}
\]
oder, da $\operatorname{cotang}A=\dfrac{\mathrm dr}{r\,\mathrm d\Theta}$ und $A=\zeta-\Theta$ ist:
\[
\mathrm d\zeta=\left(1-\frac{\sin\varphi}{\mu}\right)\mathrm d\Theta.
\]
Die Azimuthreduction $\zeta^0-Z$ erhält man nach Band IV, S.~278, aus der Gleichung
\[
\zeta^0-Z=(\tfrac13l^0+\tfrac16l')s\ldots,
\]
wobei hier $l^0$ und $l'$ die Werthe von $l=-\dfrac{\mathrm dm}{m\,\mathrm dr}\sin\zeta=-\dfrac{6q}{r}\sin\zeta$ für die Endpunkte sind. Nimmt man für $\dfrac{\sin\zeta}{r}$ einen mittlern Werth $=\dfrac{\Theta'-\Theta^0}{s}$, so wird:
\[
\zeta^0-Z=-(2q^0+q')(\Theta'-\Theta^0).
\]
\hfill\textsc{Krüger, Börsch.}\par
\par\endgroup
\vfill\begin{center}\rule{.24\textwidth}{.4pt}\end{center}
\clearpage
\null\vfill
\begin{center}
{\LARGE CONFORME ABBILDUNG\\[8pt]DES SPHÄROIDS IN DER EBENE.}\par\bigskip
{\Large (PROJECTIONSMETHODE\\DER HANNOVERSCHEN LANDESVERMESSUNG.)}
\end{center}
\vfill\null
\endgroup

\par\clearpage\null\thispagestyle{empty}\clearpage
\begin{center}
{\Large\textbf{NACHLASS.}}\par\medskip
{\large\textbf{[CONFORME ABBILDUNG DES SPHÄROIDS\\IN DER EBENE.]}}\par\smallskip
\rule{18mm}{.4pt}\par\medskip
[1.]\par\smallskip
[Berechnung der geographischen Breite und Länge aus den ebenen rechtwinkligen Coordinaten.]
\end{center}
[Bei der conformen Übertragung der Sphäroidfläche auf die Ebene wird ein Meridian, der Hauptmeridian, durch eine Gerade, die \(x\)-Axe, dargestellt. Jeder Abschnitt auf der Abscissenaxe ist dem Theile des Hauptmeridians gleich, dessen Bild er ist.

Es sei \(a\) die halbe grosse Axe und \(e\) die Excentricität der Meridianellipse. Einem Punkte auf der Ellipsoidfläche, dessen Breite \(\Phi\) und dessen Länge \(\lambda\) ist, sollen in der Ebene die rechtwinkligen Coordinaten \(x,y\) entsprechen. Zu dem Durchschnitt des Parallelkreises von der Breite \(\Phi\) mit dem Hauptmeridian gehöre die Abscisse \(\xi\), und zu dem Endpunkt der Abscisse \(x\) die Breite \(\varphi\). \(\xi\) und \(x\) sind also gleichzeitig auch die entsprechenden Meridianbögen vom Äquator an.]

Es sei ein Linearelement
\[=\sqrt{\{\mathrm d\Phi^2+(\Theta(\Phi))^2\mathrm d\lambda^2\}};\]
\noindent man mache
\[\int\frac{\mathrm d\Phi}{\Theta(\Phi)}=\mathrm f(\xi),\]

\par\clearpage
\noindent144\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\noindent so wird
\[\mathrm f(x+iy)=\mathrm f(\xi)+i\lambda=\mathrm F(\Phi)+i\lambda.\]
[Für das Sphäroid ist
\[
\begin{aligned}
\mathrm ds^2&=\frac{aa(1-ee)^2}{(1-ee\sin\Phi^2)^3}\mathrm d\Phi^2+\frac{aa\cos\Phi^2}{1-ee\sin\Phi^2}\mathrm d\lambda^2\\
&=\frac{aa(1-ee)^2}{(1-ee\sin\Phi^2)^3}\left\{\mathrm d\Phi^2+\left(\frac{(1-ee\sin\Phi^2)\cos\Phi}{1-ee}\right)^2\mathrm d\lambda^2\right\}.
\end{aligned}
\]
Entwickelt man \(\mathrm f(x+iy)\) nach Potenzen von \(iy\), so ergibt sich:
\[
\begin{aligned}
\mathrm f(\xi)=\mathrm F(\Phi)&=\mathrm f(x)-\tfrac12yy\mathrm f''(x)+\tfrac1{24}y^4\mathrm f^{\mathrm{IV}}(x)-\ldots\\
\lambda&=y\mathrm f'(x)-\tfrac16y^3\mathrm f'''(x)+\tfrac1{120}y^5\mathrm f^{\mathrm V}(x)-\ldots.
\end{aligned}
\]
Für \(y=0\) ist \(\Phi=\varphi\), also]
\[\mathrm F(\varphi)=\mathrm f(x).\]
[Da \(\dfrac1{\Theta(\varphi)}=\mathrm F'(\varphi)\), so ist]
\[\mathrm F'(\varphi)=\frac{1-ee}{(1-ee\sin\varphi^2)\cos\varphi}.\]
[\(x\) wächst mit \(\varphi\), also]
\[\mathrm dx=\frac{a(1-ee)\mathrm d\varphi}{(1-ee\sin\varphi^2)^{\frac32}},\]
\noindent[mithin wird]
\[\mathrm f'(x)=\frac{(1-ee\sin\varphi^2)^{\frac12}}{a\cos\varphi},\]
\noindent[und weiter]
\[
\begin{aligned}
\mathrm f''(x)&=\frac{(1-ee\sin\varphi^2)\sin\varphi}{aa\cos\varphi^2}\\
\mathrm f'''(x)&=\frac{(1-ee\sin\varphi^2)^{\frac32}}{a^3(1-ee)\cos\varphi^3}\{1+(1-3ee)\sin\varphi^2+ee\sin\varphi^4\}\\
&\left[=\frac{(1-ee\sin\varphi^2)^{\frac32}}{a^3(1-ee)\cos\varphi^3}\{(1-ee)(2-\cos\varphi^2)+ee\cos\varphi^4\}\right]\\
\mathrm f^{\mathrm{IV}}(x)&=\frac{(1-ee\sin\varphi^2)^2\sin\varphi}{a^4(1-ee)^2\cos\varphi^4}\{5-9ee+(1-4ee+15e^4)\sin\varphi^2\\
&\hspace{32mm}+(ee-13e^4)\sin\varphi^4+4e^4\sin\varphi^6\}\\
&\left[=\frac{(1-ee\sin\varphi^2)^2\sin\varphi}{a^4(1-ee)^2\cos\varphi^4}\{(1-ee)^2(6-\cos\varphi^2)+ee(1-ee)\cos\varphi^4-4e^4\cos\varphi^6\}\right]
\end{aligned}
\]
{\centering u. s. w.\par}
[Das Gesetz der Differentiation ist das folgende.]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill145\par\medskip
Man setze
\[\frac{\sqrt{(1-ee\sin\varphi^2)}}{a\cos\varphi}=t,\qquad[\sin\varphi=s]\]
\noindent und
\[\mathrm f^n(x)=t^nu,\]
\noindent so ist
\[\mathrm f^{n+1}(x)=t^{n+1}\left\{nus+\frac{\partial u}{\partial s}.\frac{(1-ss)(1-eess)}{1-ee}\right\}\]
\noindent oder, wenn man die Potenzen von \(ee\) vernachlässigt,
\[\mathrm f^{n+1}(x)=t^{n+1}\left\{nus+\frac{\partial u}{\partial s}(1-ss)(1+ee(1-ss))\right\}.\]
So findet man für
\[
\begin{array}{c|c}
n&u\\\hline
1&1\\2&s\\3&1+ss+ee(1-ss)^2\\4&5s+s^3+ee(1-ss)^2s
\end{array}
\]
[Die Substitution der Werthe von \(\mathrm f'(x)\) und \(\mathrm f'''(x)\) in der Gleichung für \(\lambda\) gibt:]
\[
\lambda=\frac{(1-ee\sin\varphi^2)^{\frac12}}{a\cos\varphi}y-\frac{(1-ee\sin\varphi^2)^{\frac32}}{6a^3(1-ee)\cos\varphi^3}(2(1-ee)-(1-ee)\cos\varphi^2+ee\cos\varphi^4)y^3\ldots
\]
[Setzt man]
\[\mathrm F(\Phi)=\mathrm F(\varphi)+\omega,\]
\noindent[wo also
\[\omega=-\tfrac12yy\mathrm f''(x)+\tfrac1{24}y^4\mathrm f^{\mathrm{IV}}(x)\ldots\]
\noindent ist, so wird]
\[\begin{aligned}\Phi&=\mathrm G\{\mathrm F(\varphi)+\omega\}\\&=\varphi+A\omega+B\omega\omega+C\omega^3+\ldots,\end{aligned}\]
\noindent[wobei]
\[A=\left[\frac{\mathrm d\varphi}{\mathrm dF}=\right]\frac{(1-ee\sin\varphi^2)\cos\varphi}{1-ee}.\]
[Wenn
\[-\mathrm F'(\varphi)=\frac{\partial\omega}{\partial\varphi}\]
\noindent gesetzt wird, so ist aber]
\[
\begin{aligned}
&1+\frac{\partial A}{\partial\varphi}.\omega+\frac{\partial B}{\partial\varphi}.\omega\omega+\frac{\partial C}{\partial\varphi}.\omega^3\ldots\\
&=A\mathrm F'+2B\mathrm F'.\omega+[3C\mathrm F'.\omega\omega+4D\mathrm F'.\omega^3+]\ldots;
\end{aligned}
\]
\noindent{\small IX.\hfill19}\par

\par\clearpage
\noindent146\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\noindent[daraus folgt:]
\[
\begin{array}{cc}
A\mathrm F'=1&2B=AA'\\2B\mathrm F'=A'&3C=AB'\\3C\mathrm F'=B'&4D=AC'\\\text{etc.}&\text{etc.}
\end{array}
\]
\[
\begin{aligned}
A'&=-\frac{\sin\varphi}{1-ee}(1+2ee-3ee\sin\varphi^2)\\
B&=-\frac{1-ee\sin\varphi^2}{2(1-ee)^2}\sin\varphi\cos\varphi(1+2ee-3ee\sin\varphi^2).
\end{aligned}
\]
[Wird in der Gleichung \(\Phi=\varphi+A\omega+B\omega\omega+\ldots\) für \(\omega\) der Werth eingesetzt, so ist zunächst
\[\Phi=\varphi-\tfrac12A\mathrm f''(x).yy+\left(\tfrac1{24}A\mathrm f^{\mathrm{IV}}(x)+\tfrac14B(\mathrm f''(x))^2\right)y^4\ldots;\]
\noindent mit den obigen Werthen für \(A\) und \(B\) und den Werthen von \(\mathrm f''(x)\) und \(\mathrm f^{\mathrm{IV}}(x)\), S.~144, erhält man daher:]
\[
\begin{aligned}
\Phi={}&\varphi-\frac{(1-ee\sin\varphi^2)^2\operatorname{tang}\varphi}{2aa(1-ee)}yy\\
&+\frac{(1-ee\sin\varphi^2)^3\sin\varphi}{24a^4(1-ee)^3\cos\varphi^3}\{5-9ee-(2+7ee-21e^4)\sin\varphi^2\\
&\hspace{45mm}+(10ee-22e^4)\sin\varphi^4+4e^4\sin\varphi^6\}y^4\ldots
\end{aligned}
\]
\noindent[oder]
\[
\begin{aligned}
\Phi={}&\varphi-\frac{(1-ee\sin\varphi^2)^2\operatorname{tang}\varphi}{2aa(1-ee)}yy\\
&+\frac{(1-ee\sin\varphi^2)^3\sin\varphi}{24a^4(1-ee)^3\cos\varphi^3}\{3(1-ee)^2+(2-11ee)(1-ee)\cos\varphi^2\\
&\hspace{45mm}+10ee(1-ee)\cos\varphi^4-4e^4\cos\varphi^6\}y^4\ldots
\end{aligned}
\]
[Wenn \(\Phi=\varphi-z\) gesetzt wird, so ist
\[\log\operatorname{hyp}\sin\Phi=\log\operatorname{hyp}\sin\varphi-\frac1{\operatorname{tang}\varphi}z-\tfrac12\frac1{\sin\varphi^2}zz\ldots;\]
\noindent mithin:]
\[
\begin{aligned}
\log\operatorname{hyp}\sin\Phi={}&\log\operatorname{hyp}\sin\varphi-\frac{(1-ee\sin\varphi^2)^2}{2aa(1-ee)}yy\\
&+\frac{(1-ee\sin\varphi^2)^3}{12a^4(1-ee)^2}\left\{1-7ee+5ee\cos\varphi^2-\frac{2e^4}{1-ee}\cos\varphi^4\right\}y^4\ldots.
\end{aligned}
\]
{\centering [2.]\par
[Berechnung der Meridianconvergenz aus den ebenen rechtwinkligen Coordinaten.]\par}
[Die Meridianconvergenz \(c\) ist der Winkel, den das Bild des Meridians mit der Parallelen zur \(x\)-Axe bildet. \(x\) sei nach Norden positiv, dann ist:
\[\operatorname{tang}c=-\frac{\mathrm dy}{\mathrm dx}.\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill147\par\medskip
Aus der Gleichung, die in der Ebene den Meridian von der Länge \(\lambda\) darstellt:
\[\lambda=\operatorname{const.}=y\mathrm f'(x)-\tfrac16y^3\mathrm f'''(x)\ldots,\]
\noindent folgt aber
\[\frac{\mathrm dy}{\mathrm dx}=-\frac{y\mathrm f''(x)-\tfrac16y^3\mathrm f^{\mathrm{IV}}(x)\ldots}{\mathrm f'(x)-\tfrac12yy\mathrm f'''(x)\ldots},\]
\noindent also ist:]
\[
\begin{aligned}
\operatorname{tang}c&=\frac{y\mathrm f''(x)-\tfrac16y^3\mathrm f^{\mathrm{IV}}(x)\ldots}{\mathrm f'(x)-\tfrac12yy\mathrm f'''(x)\ldots}\\
&\left[=y\frac{\mathrm f''(x)}{\mathrm f'(x)}\left\{1-yy\left(\tfrac16\frac{\mathrm f^{\mathrm{IV}}(x)}{\mathrm f''(x)}-\tfrac12\frac{\mathrm f'''(x)}{\mathrm f'(x)}\right)\ldots\right\}. \right.
\end{aligned}
\]
Daher wird nach S.~144]
\[\operatorname{tang}c=D.\frac{\sqrt{(1-ee\sin\varphi^2)}}a y\operatorname{tang}\varphi,\]
\noindent wo
\[
\begin{aligned}
\log\operatorname{hyp}D&=\left(-\tfrac16\frac{\mathrm f^{\mathrm{IV}}(x)}{\mathrm f''(x)}+\tfrac12\frac{\mathrm f'''(x)}{\mathrm f'(x)}\right)yy\ldots\\
&=-\tfrac13yy\frac{(1-ee\sin\varphi^2)^2}{aa(1-ee)^2}(1-3ee+2ee\sin\varphi^2)\ldots
\end{aligned}
\]
\noindent[oder genähert]
\[=-\tfrac13\frac{yy}{aa}(1-ee).\]
[Ferner hat man:]
\[c=y\frac{\mathrm f''(x)}{\mathrm f'(x)}-\tfrac16y^3\left\{\frac{\mathrm f^{\mathrm{IV}}(x)}{\mathrm f'(x)}-\frac{3\mathrm f''(x)\mathrm f'''(x)}{(\mathrm f'(x))^2}+2\left(\frac{\mathrm f''(x)}{\mathrm f'(x)}\right)^3\right\}\ldots\]
\noindent[oder, wenn
\[\frac{\mathrm f''(x)}{\mathrm f'(x)}=\mathrm h(x)\]
\noindent gesetzt wird,
\[c=y\mathrm h(x)-\tfrac16y^3\mathrm h''(x)\ldots].\]
\[
\begin{aligned}
\mathrm h(x)&=\frac{(1-ee\sin\varphi^2)^{\frac12}\sin\varphi}{a\cos\varphi}\\
\mathrm h'(x)&=\frac{1-ee\sin\varphi^2}{aa(1-ee)\cos\varphi^2}\{1-2ee\sin\varphi^2+ee\sin\varphi^4\}\\
{[}\mathrm h''(x)&=\frac{2(1-ee\sin\varphi^2)^{\frac32}\sin\varphi}{a^3(1-ee)^2\cos\varphi^3}\{1-3ee+(2ee+4e^4)\sin\varphi^2\\
&\hspace{37mm}-(ee+5e^4)\sin\varphi^4+2e^4\sin\varphi^6\}\\
&=\frac{2(1-ee\sin\varphi^2)^{\frac32}\sin\varphi}{a^3(1-ee)^2\cos\varphi^3}\{(1-ee)^2-ee(1-ee)\cos\varphi^4-2e^4\cos\varphi^6\}].
\end{aligned}
\]
\noindent\hfill{\small19*}\par

\par\clearpage
\noindent148\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
Also ist:
\[
\begin{aligned}
c={}&\frac{\sqrt{(1-ee\sin\varphi^2)}}a\operatorname{tang}\varphi.y\\
&-\tfrac13\frac{(1-ee\sin\varphi^2)^{\frac32}\sin\varphi}{a^3(1-ee)^2\cos\varphi^3}\{1-3ee+(2ee+4e^4)\sin\varphi^2\\
&\hspace{44mm}-(ee+5e^4)\sin\varphi^4+2e^4\sin\varphi^6\}y^3\ldots
\end{aligned}
\]
\noindent[oder]
\[
\begin{aligned}
c={}&\frac{\sqrt{(1-ee\sin\varphi^2)}}a\operatorname{tang}\varphi.y\\
&-\tfrac13\frac{(1-ee\sin\varphi^2)^{\frac32}\sin\varphi}{a^3(1-ee)^2\cos\varphi^3}\{(1-ee)^2\quad *\quad-ee(1-ee)\cos\varphi^4-2e^4\cos\varphi^6\}y^3\ldots.
\end{aligned}
\]
[Man hat auch, wenn man \(\lambda\) einführt:]
\[c=\lambda\sin\varphi-\frac{(1-ee\sin\varphi^2)^{\frac32}\operatorname{tang}\varphi}{6a^3(1-ee)^2}\{(1-ee)^2-3ee(1-ee)\cos\varphi^2-4e^4\cos\varphi^4\}y^3\ldots.\]
\medskip
{\centering [3.]\par}
Zur numerischen Berechnung sind folgende Formeln am bequemsten. Es sei
\[
\begin{aligned}
L&=\frac{(1-ee\sin\varphi^2)^{\frac12}y}{a\rho\cos\varphi}\\
M&=\frac{(1-ee\sin\varphi^2)^2\operatorname{tang}\varphi.yy}{2aa(1-ee)\rho}\\
N&=\frac{(1-ee\sin\varphi^2)^{\frac12}}{a\rho}\operatorname{tang}\varphi.y.
\end{aligned}
\]
Dann ist
\[
\begin{aligned}
\log\lambda&=\log L-A.LL\\
\log(\varphi-\Phi)&=\log M-B.LL\\
\log c&=\log N-C.LL,
\end{aligned}
\]
\noindent wo die Logarithmen von \(A,B,C\) am bequemsten aus einer besondern Tafel mit dem Argument \(\varphi\) genommen werden.

Zur Berechnung dieser Tafel dienen die Formeln:
\[
\begin{aligned}
A&=H\left\{0{,}75-\tfrac14\cos2\varphi+\frac{ee}{2(1-ee)}\cos\varphi^4\right\}\\
B&=H\left\{0{,}75+\frac{2-11ee}{4(1-ee)}\cos\varphi^2+\frac{5ee}{2(1-ee)}\cos\varphi^4-\frac{e^4}{(1-ee)^2}\cos\varphi^6\right\}\\
C&=H\left\{1-\frac{ee}{1-ee}\cos\varphi^4-\frac{2e^4}{(1-ee)^2}\cos\varphi^6\right\},
\end{aligned}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill149\par\medskip
\noindent wo
\[H=\tfrac13k\rho\rho.10^7,\qquad\log H=5{,}531\,8128-10\]
[\(k=\) Modul der briggischen Logarithmen; \(\rho=\dfrac1{206264{,}8\ldots}\)

Die Correctionen \(A.LL,B.LL,C.LL\) werden in Einheiten der 7.~Decimalstelle erhalten. \(\lambda,\varphi-\Phi\) und \(c\) erhält man in Secunden.

Der nachfolgenden Tabelle für die Logarithmen von \(A,B,C\) liegt der Abplattungswerth \(\frac1{302{,}68}\) zum Grunde].
\begin{center}
\begingroup\scriptsize\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}[t]{|r|r|r|r|}\hline
\(\varphi\)&\(\log A\)&\(\log B\)&\(\log C\)\\\hline\hline
&\(-10\)&\(-10\)&\(-10\)\\
\(50^\circ\;0'\)&\(5{,}431\,6218\)&\(5{,}510\,4149\)&\(5{,}531\,3175\)\\
\(3\)&\(8555\)&\(2206\)&\(95\)\\
\(6\)&\(5{,}432\,0889\)&\(0263\)&\(5{,}531\,3216\)\\
\(9\)&\(3222\)&\(5{,}509\,8319\)&\(36\)\\
\(12\)&\(5552\)&\(6376\)&\(57\)\\
\(15\)&\(7881\)&\(4432\)&\(77\)\\
\hline
\(18\)&\(5{,}433\,0208\)&\(2488\)&\(97\)\\
\(21\)&\(2532\)&\(0544\)&\(5{,}531\,3318\)\\
\(24\)&\(4854\)&\(5{,}508\,8600\)&\(38\)\\
\(27\)&\(7174\)&\(6656\)&\(59\)\\
\(30\)&\(9494\)&\(4712\)&\(79\)\\
\hline
\(33\)&\(5{,}434\,1810\)&\(2768\)&\(99\)\\
\(36\)&\(4124\)&\(0823\)&\(5{,}531\,3419\)\\
\(39\)&\(6438\)&\(5{,}507\,8878\)&\(39\)\\
\(42\)&\(8748\)&\(6934\)&\(59\)\\
\(45\)&\(5{,}435\,1057\)&\(4989\)&\(79\)\\
\hline
\(48\)&\(3364\)&\(3044\)&\(99\)\\
\(51\)&\(5668\)&\(1100\)&\(5{,}531\,3519\)\\
\(54\)&\(7971\)&\(5{,}506\,9155\)&\(38\)\\
\(57\)&\(5{,}436\,0271\)&\(7210\)&\(58\)\\
\(51\quad0\)&\(2570\)&\(5265\)&\(78\)\\
\hline
\(3\)&\(4867\)&\(3320\)&\(98\)\\
\(6\)&\(7161\)&\(1375\)&\(5{,}531\,3617\)\\
\(9\)&\(9454\)&\(5{,}505\,9430\)&\(37\)\\
\(12\)&\(5{,}437\,1745\)&\(7485\)&\(56\)\\
\(15\)&\(4033\)&\(5540\)&\(76\)\\
\hline
\(18\)&\(6319\)&\(3595\)&\(95\)\\
\(21\)&\(8604\)&\(1650\)&\(5{,}531\,3714\)\\
\(24\)&\(5{,}438\,0886\)&\(5{,}504\,9704\)&\(34\)\\
\(27\)&\(3166\)&\(7759\)&\(53\)\\
\(30\)&\(5444\)&\(5814\)&\(72\)\\
\hline
\(33\)&\(7720\)&\(3869\)&\(91\)\\
\(36\)&\(9994\)&\(1924\)&\(5{,}531\,3810\)\\
\(39\)&\(5{,}439\,2266\)&\(5{,}503\,9979\)&\(30\)\\
\(42\)&\(4535\)&\(8034\)&\(49\)\\
\(45\)&\(6803\)&\(6089\)&\(68\)\\
\hline\end{tabular}
\hfill
\begin{tabular}[t]{|r|r|r|r|}\hline
\(\varphi\)&\(\log A\)&\(\log B\)&\(\log C\)\\\hline\hline
&\(-10\)&\(-10\)&\(-10\)\\
\(51^\circ45'\)&\(5{,}439\,6803\)&\(5{,}503\,6089\)&\(5{,}531\,3868\)\\
\(48\)&\(9068\)&\(4144\)&\(87\)\\
\(51\)&\(5{,}440\,1332\)&\(2199\)&\(5{,}531\,3906\)\\
\(54\)&\(3593\)&\(0254\)&\(24\)\\
\(57\)&\(5852\)&\(5{,}502\,8310\)&\(43\)\\
\(52\quad0\)&\(8109\)&\(6365\)&\(62\)\\
\hline
\(3\)&\(5{,}441\,0364\)&\(4420\)&\(81\)\\
\(6\)&\(2616\)&\(2476\)&\(99\)\\
\(9\)&\(4867\)&\(0531\)&\(5{,}531\,4018\)\\
\(12\)&\(7115\)&\(5{,}501\,8587\)&\(36\)\\
\(15\)&\(9361\)&\(6643\)&\(55\)\\
\hline
\(18\)&\(5{,}442\,1605\)&\(4699\)&\(73\)\\
\(21\)&\(3847\)&\(2755\)&\(91\)\\
\(24\)&\(6087\)&\(0812\)&\(5{,}531\,4110\)\\
\(27\)&\(8325\)&\(5{,}500\,8868\)&\(28\)\\
\(30\)&\(5{,}443\,0560\)&\(6925\)&\(46\)\\
\hline
\(33\)&\(2793\)&\(4982\)&\(64\)\\
\(36\)&\(5024\)&\(3039\)&\(82\)\\
\(39\)&\(7254\)&\(1096\)&\(5{,}531\,4200\)\\
\(42\)&\(9480\)&\(5{,}499\,9153\)&\(18\)\\
\(45\)&\(5{,}444\,1705\)&\(7211\)&\(36\)\\
\hline
\(48\)&\(3927\)&\(5269\)&\(54\)\\
\(51\)&\(6148\)&\(3327\)&\(72\)\\
\(54\)&\(8366\)&\(1384\)&\(89\)\\
\(57\)&\(5{,}445\,0581\)&\(5{,}498\,9443\)&\(5{,}531\,4307\)\\
\(53\quad0\)&\(2795\)&\(7501\)&\(25\)\\
\hline
\(3\)&\(5006\)&\(5560\)&\(43\)\\
\(6\)&\(7215\)&\(3618\)&\(60\)\\
\(9\)&\(9422\)&\(1677\)&\(78\)\\
\(12\)&\(5{,}446\,1627\)&\(5{,}497\,9737\)&\(95\)\\
\(15\)&\(3829\)&\(7796\)&\(5{,}531\,4413\)\\
\hline
\(18\)&\(6029\)&\(5856\)&\(30\)\\
\(21\)&\(8227\)&\(3916\)&\(48\)\\
\(24\)&\(5{,}447\,0423\)&\(1976\)&\(65\)\\
\(27\)&\(2617\)&\(0036\)&\(83\)\\
\(30\)&\(4808\)&\(5{,}496\,8097\)&\(5{,}531\,4500\)\\
\hline\end{tabular}
\hfill
\begin{tabular}[t]{|r|r|r|r|}\hline
\(\varphi\)&\(\log A\)&\(\log B\)&\(\log C\)\\\hline\hline
&\(-10\)&\(-10\)&\(-10\)\\
\(53^\circ30'\)&\(5{,}447\,4808\)&\(5{,}496\,8097\)&\(5{,}531\,4500\)\\
\(33\)&\(6997\)&\(6158\)&\(17\)\\
\(36\)&\(9184\)&\(4219\)&\(34\)\\
\(39\)&\(5{,}448\,1369\)&\(2281\)&\(51\)\\
\(42\)&\(3551\)&\(0343\)&\(68\)\\
\(45\)&\(5731\)&\(5{,}495\,8405\)&\(85\)\\
\hline
\(48\)&\(7909\)&\(6468\)&\(5{,}531\,4602\)\\
\(51\)&\(5{,}449\,0084\)&\(4530\)&\(19\)\\
\(54\)&\(2258\)&\(2594\)&\(35\)\\
\(57\)&\(4428\)&\(0657\)&\(52\)\\
\(54\quad0\)&\(6597\)&\(5{,}494\,8721\)&\(5{,}531\,4669\)\\
\hline
\(3\)&\(8763\)&\(6785\)&\(86\)\\
\(6\)&\(5{,}450\,0927\)&\(4850\)&\(5{,}531\,4702\)\\
\(9\)&\(3089\)&\(2915\)&\(19\)\\
\(12\)&\(5248\)&\(0980\)&\(35\)\\
\(15\)&\(7405\)&\(5{,}493\,9046\)&\(52\)\\
\hline
\(18\)&\(9560\)&\(7112\)&\(68\)\\
\(21\)&\(5{,}451\,1712\)&\(5179\)&\(84\)\\
\(24\)&\(3863\)&\(3245\)&\(5{,}531\,4801\)\\
\(27\)&\(6010\)&\(1313\)&\(17\)\\
\(30\)&\(8156\)&\(5{,}492\,9380\)&\(33\)\\
\hline
\(33\)&\(5{,}452\,0299\)&\(7448\)&\(49\)\\
\(36\)&\(2440\)&\(5516\)&\(65\)\\
\(39\)&\(4579\)&\(3585\)&\(81\)\\
\(42\)&\(6715\)&\(1654\)&\(97\)\\
\(45\)&\(8849\)&\(5{,}491\,9724\)&\(5{,}531\,4913\)\\
\hline
\(48\)&\(5{,}453\,0981\)&\(7794\)&\(29\)\\
\(51\)&\(3110\)&\(5865\)&\(45\)\\
\(54\)&\(5237\)&\(3936\)&\(60\)\\
\(57\)&\(7362\)&\(2007\)&\(76\)\\
\(55\quad0\)&\(9484\)&\(0079\)&\(92\)\\
\hline\end{tabular}
\endgroup
\end{center}

\par\clearpage
\noindent150\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
{\centering [4.]\par}
[Es ist auch]
\[\lambda=A'\frac{\sqrt{(1-ee\sin\varphi^2)}}a.\frac y{\cos\varphi},\]
\noindent wo
\[\log\operatorname{hyp}A'=-\tfrac13cc-\tfrac16\frac{(1-ee\sin\varphi^2)^2}{aa(1-ee)}yy\ldots\]
\noindent oder
\[=-\tfrac13\lambda\lambda+\frac{1-ee}{6aa}\left(1-\frac{e^4}{(1-ee)^2}\cos\varphi^4\right)yy\ldots\]
\noindent[und angenähert]
\[=-\tfrac13\lambda\lambda+\frac{1-ee}{6aa}yy.\]
[Ferner ist]
\[\Phi=\varphi-B'\frac{(1-ee\sin\varphi^2)^2}{2aa(1-ee)}\operatorname{tang}\varphi.yy,\]
\noindent wo [angenähert]
\[
\begin{aligned}
\log\operatorname{hyp}B'&=-\tfrac14\lambda\lambda-\tfrac16\frac{yy}{aa}\\
&=-\tfrac5{12}\lambda\lambda+\tfrac16cc\\
&=-\tfrac14cc-\tfrac5{12}\frac{yy}{aa}.
\end{aligned}
\]
Auch kann man setzen
\[c=C'\frac{\sqrt{(1-ee\sin\varphi^2)}}a\operatorname{tang}\varphi.y,\]
\noindent wo
\[
\log\operatorname{hyp}C'=-\tfrac13cc-\tfrac13\left\{\frac{1-ee\sin\varphi^2}{aa}-\frac{ee(1-ee\sin\varphi^2)\cos\varphi^2(1-ee+2ee\cos\varphi^2)}{aa(1-ee)^2}\right\}yy\ldots
\]
\noindent[oder angenähert
\[=-\tfrac13cc-\tfrac13\frac{1-ee}{aa}yy].\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill151\par\medskip
{\centering [5.]\par}
Wenn die Lage der Punkte durch Coordinaten \(x,y\), erstere im Meridian gleichförmig wachsend, dargestellt wird, findet man des Orts Polhöhe \(\Phi\), Convergenz seines Meridians \(c\) und Länge \(\lambda\) auf folgende Art.

Es sei \(\varphi\) die zur Abscisse \(x\) im Meridian gehörige Polhöhe,
\[
\begin{aligned}
q&=\operatorname{Compl.}\log\sqrt{(1-ee\sin\varphi^2)}\\
E&=\frac{1-ee}{6aa}.k.10^7\\
H&=\frac{k.10^7}{3.206265^2}.
\end{aligned}
\]
[\(k\) Modul der briggischen Logarithmen
\[
\begin{aligned}
\log B&=\log\frac{206264{,}8\ldotp\ldotp}a-q,\qquad\log A=\log\frac{206264{,}8\ldotp\ldotp}{a(1-ee)}-3q\\
\log C&=\log\frac{206264{,}8\ldotp\ldotp}{2aa(1-ee)}-4q.
\end{aligned}
\]
Für den Abplattungswerth \(\frac1{302{,}68}\) ist:]
\[
\begin{aligned}
\log E&=2{,}24756\,29768-10,\qquad\log H=5{,}53181\,27903-10\\
\log B&=8{,}50982\,72984-10-q\\
\log C&=\log\frac{AB}{2.206264{,}8\ldotp\ldotp}=1{,}40707\,38825-10-4q.
\end{aligned}
\]
[Zur Berechnung von \(A\) und \(B\) lässt sich direct die Tabelle von S.~84 benutzen, oder man kann \(q\) aus der Tabelle von S.~77 entnehmen.]
\[
\begin{aligned}
c&=(1)By\operatorname{tang}\varphi&\log(1)&=-2Eyy-Hcc\\
\lambda&=(2)B\frac y{\cos\varphi}&\log(2)&=+Eyy-H\lambda\lambda\\
\Phi&=\varphi-(3)Cyy\operatorname{tang}\varphi&\log(3)&=-\tfrac34H\lambda\lambda-Eyy\\
&&&=-\tfrac54H\lambda\lambda+\tfrac12Hcc\\
&&&=-\tfrac34Hcc-\tfrac52Eyy.
\end{aligned}
\]
[\(\log(1),\log(2),\log(3)\) werden in Einheiten der 7.~Decimalstelle erhalten; \(c,\lambda,\Phi-\varphi\) ergeben sich in Secunden.]

\begingroup
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 152}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\begin{center}
[Berechnung des Vergrösserungsverhältnisses \(n\).]\par\medskip
[6.]
\end{center}
[\(n\) ist das Verhältniss eines Linearelements in der Ebene zu dem entsprechenden
Element auf dem Ellipsoid.]

Es sei
\[
\begin{aligned}
f'(x)&=a\\
f''(x)&=b\\
f'''(x)&=c\\
f^{\mathrm{IV}}(x)&=d
\end{aligned}
\]
\centerline{etc.}
\medskip
[Man setze
\[
\xi=x-w,
\]
\noindent dann folgt aus
\[
f(x+iy)=f(x-w)+i\lambda:\mathclose{]}
\]
\[
f(x)-\tfrac12byy+\tfrac1{24}dy^4-\tfrac1{720}fy^6\ldots
=f(x)-aw+\tfrac12bww-\tfrac16cw^3\ldots.
\]
[Setzt man]
\[
at=\tfrac12byy-\tfrac1{24}dy^4+\tfrac1{720}fy^6\ldots,
\]
\noindent [so ist]
\[
t=w-\frac b{2a}ww+\frac c{6a}w^3\ldots
\]
\noindent [oder umgekehrt]
\[
w=t+\frac b{2a}tt+\left(\frac{bb}{2aa}-\frac c{6a}\right)t^3\ldots;
\]
\noindent [mithin wird]
\[
w=\frac b{2a}yy+\left(\frac{b^3}{8a^3}-\frac d{24a}\right)y^4
+\left(\frac{b^5}{16a^5}-\frac{b^3c}{48a^4}-\frac{bbd}{48a^3}+\frac f{720a}\right)y^6\ldots
\]
\noindent [und]
\[
\xi=x-\frac b{2a}yy+\frac{aad-3b^3}{24a^3}y^4
-\frac{a^4f-15aabbd-15ab^3c+45b^5}{720a^5}y^6\ldots.
\]
[Da
\[
\begin{aligned}
f'(\xi)&=f'(x)-wf''(x)+\tfrac12wwf'''(x)-\tfrac16w^3f^{\mathrm{IV}}(x)+\ldots\\
&=a-bw+\tfrac12cww-\tfrac16dw^3+\ldots
\end{aligned}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 153}\par\medskip

\noindent ist, so wird]
\[
\begin{aligned}
f'(\xi)=a\biggl\{1-\tfrac12\frac{bb}{aa}yy
 &+\left(\tfrac1{24}\frac{bd}{aa}+\tfrac18\frac{bbc}{a^3}-\tfrac18\frac{b^4}{a^4}\right)y^4\\
 &-\left(\tfrac1{720}\frac{bf}{aa}+\tfrac1{48}\frac{bcd}{a^3}
 -\tfrac1{12}\frac{b^4c}{a^5}+\tfrac1{16}\frac{b^6}{a^6}\right)y^6\ldots\biggr\}.
\end{aligned}
\]
[Nach S.\ 144 ist
\[
\begin{aligned}
f(\xi)&=f(x)-\tfrac12byy+\tfrac1{24}dy^4\ldots\\
\lambda&=ay-\tfrac16cy^3+\tfrac1{120}ey^5\ldots;
\end{aligned}
\]
\noindent setzt man
\[
\begin{aligned}
\frac{\partial f(\xi)}{\partial x}={]}&\ a\left(1-\tfrac12\frac ca yy+\tfrac1{24}\frac ea y^4\ldots\right)=u\\
\left[\frac{\partial\lambda}{\partial x}={}\right]&\ a\left(\frac ba y-\tfrac16\frac da y^3+\tfrac1{120}\frac fa y^5\ldots\right)=v,
\end{aligned}
\]
\noindent [so ist]
\[
\begin{aligned}
\frac{u}{f'(\xi)}&=\frac{\cos c}{n}=1+\left(-\tfrac12\frac ca+\tfrac12\frac{bb}{aa}\right)yy\\
 &\quad+\left(\tfrac1{24}\frac ea-\tfrac1{24}\frac{bd}{aa}-\tfrac38\frac{bbc}{a^3}
 +\tfrac38\frac{b^4}{a^4}\right)y^4\ldots\\
\frac{v}{f'(\xi)}&=\frac{\sin c}{n}=\frac ba y
-\left(\tfrac16\frac da-\tfrac12\frac{b^3}{a^3}\right)y^3\ldots,
\end{aligned}
\]
\noindent [wo wieder \(c\) die Meridianconvergenz bedeutet; folglich ergibt sich:]
\[
\frac1{nn}=1+\left(-\frac ca+2\frac{bb}{aa}\right)yy
+\left(\tfrac1{12}\frac ea-\tfrac5{12}\frac{bd}{aa}+\tfrac14\frac{cc}{aa}
-\tfrac54\frac{bbc}{a^3}+2\frac{b^4}{a^4}\right)y^4\ldots
\]
\noindent [und]
\[
2\log n=\left(\frac ca-2\frac{bb}{aa}\right)yy
+\left(-\tfrac1{12}\frac ea+\tfrac5{12}\frac{bd}{aa}+\tfrac14\frac{cc}{aa}
-\tfrac34\frac{bbc}{a^3}\right)y^4\ldots.
\]
\noindent [Der Logarithmus ist hier, wie in den nächsten Artikeln, der hyperbolische.]

\begin{center}[7.]\end{center}
[Es ist auch]
\[
\log n-ic=\log f'(\xi)-\log f'(x+iy),
\]
\noindent [mithin]
\[
\log n=\log f'(\xi)-\text{Pars Real. }\log f'(x+iy).
\]
[Nun ist]
\[
\log f'(\xi)=\log a-\frac{bb}{2aa}yy+\frac{aabd+3abbc-6b^4}{24a^4}y^4\ldots,
\]
\[
[f'(x+iy)=a\left(1+i\frac ba y-\tfrac12\frac ca yy-\tfrac16i\frac da y^3
+\tfrac1{24}\frac ea y^4\ldots\right)
\]
\noindent\textsc{ix.}\hfill 20\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 154}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\[
\begin{aligned}
\log f'(x+iy)=\log a
 &+\tfrac12\left(\frac{bb}{aa}-\frac ca\right)yy
 +\left(\frac{ae-4bd+3cc}{24aa}-\frac{(bb-ac)^2}{4a^4}\right)y^4\ldots\\
 &+i\left(\frac ba y-\left(\tfrac16\frac da-\tfrac12\frac{bc}{aa}
 +\tfrac13\frac{b^3}{a^3}\right)y^3\ldots\right)\mathclose{]}
\end{aligned}
\]
\[
\text{Pars Real. }\log f'(x+iy)=\log a+\frac{bb-ac}{2aa}yy
+\frac{a^3e-4aabd-3aacc+12abbc-6b^4}{24a^4}y^4\ldots.
\]
\noindent Also:
\[
\begin{aligned}
\log n&=\frac{ac-2bb}{2aa}yy-\frac{aae-5abd-3acc+9bbc}{24a^3}y^4\ldots
 \quad\text{[vergl. S.\ 153;}\\
c&=\frac ba y-\frac{aad-3abc+2b^3}{6a^3}y^3\ldots,
 \quad\text{vergl. S.\ 147.}
\end{aligned}
\]
\noindent Werden in der ersten Gleichung für \(a=f'(x)\), \(b=f''(x)\), u.\ s.\ w.\
die Werthe von S.\ 144 eingesetzt, so erhält man:]
\[
\begin{aligned}
\log n={}&\frac{(1-ee\sin\varphi^2)^2}{2aa(1-ee)}yy\\
 &-\frac{(1-ee\sin\varphi^2)^3}{12a^4(1-ee)^3}
 \{1-3ee+(ee+15e^4)\sin\varphi^2-14e^4\sin\varphi^4\}y^4\ldots
\end{aligned}
\]
\noindent [worin nun wieder \(a\) die halbe grosse Axe und \(e\) die Excentricität bedeutet].

\begin{center}[8.]\end{center}
Oder setzt man:
\[
\begin{aligned}
\frac1{f'(x)}&=\theta(x)=\alpha=\frac1a\\
\theta'(x)&=\beta=-\frac b{aa}=-\sin\varphi\\
\theta''(x)&=\gamma=\frac{2bb-ac}{a^3}\\
\theta'''(x)&=\delta=\frac{-6b^3+6abc-aad}{a^4}\\
\theta^{\mathrm{IV}}(x)&=\varepsilon
=\frac{24b^4-36abbc+6aacc+8aabd-a^3e}{a^5}\qquad\text{u.\ s.\ w.,}
\end{aligned}
\]
\noindent [so wird]
\[
\begin{aligned}
\log n&=-\frac{\gamma}{2\alpha}yy+
 \frac{\alpha\alpha\varepsilon-3\alpha\beta\delta-3\alpha\gamma\gamma+3\beta\beta\gamma}{24\alpha^3}
 y^4\ldots,\\
n&=1-\frac{\gamma}{2\alpha}yy+
 \frac{\alpha\alpha\varepsilon-3\alpha\beta\delta+3\beta\beta\gamma}{24\alpha^3}
 y^4\ldots.
\end{aligned}
\]

\begin{center}[9.]\end{center}
Man hat auch [wenn man \(\dfrac{1}{f'(\xi)}=\theta(\xi)\) setzt]
\[
\frac{\partial\partial\log n}{\partial x^2}+\frac{\partial\partial\log n}{\partial y^2}
=-\frac{\theta''(\xi)}{nn\theta(\xi)}.
\]
Ist nun
\[
\frac{\theta''(\xi)}{\theta(\xi)}=-A-Byy-Cy^4-\ldots,
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 155}\par\medskip

\noindent so ist \(\left[\dfrac{\partial A}{\partial x}=A',
\dfrac{\partial A'}{\partial x}=A'',\ \text{u.\ s.\ w.\ gesetzt}\right]\)
\[
\begin{aligned}
\log n={}&\tfrac12Ayy+\tfrac1{12}(B-AA-\tfrac12 A'')y^4\\
 &+\bigl(\tfrac1{30}C-\tfrac1{360}B''-\tfrac7{180}AB+\tfrac1{45}A^3
 +\tfrac1{180}A'A'+\tfrac1{120}AA''+\tfrac1{720}A^{\mathrm{IV}}\bigr)y^6\ldots.
\end{aligned}
\]

\begin{center}[10.]\end{center}
[Es ist]
\[
\begin{gathered}
\log n=N\\
\frac{\partial\partial N}{\partial x^2}+\frac{\partial\partial N}{\partial y^2}
=\frac{(1-ee\sin\Phi^2)^2}{aann(1-ee)}
\end{gathered}
\]
\noindent oder
\[
\frac{n\partial\partial n}{\partial x^2}+\frac{n\partial\partial n}{\partial y^2}
-\left(\frac{\partial n}{\partial x}\right)^2-\left(\frac{\partial n}{\partial y}\right)^2
=\frac{(1-ee\sin\Phi^2)^2}{aa(1-ee)}.
\]

\begin{center}
[Beziehungen zwischen \(x,y\) und \(\xi,\lambda\).]\par\medskip
[11.]
\end{center}
[Die Umkehrung der Reihen für \(\xi\) und \(\lambda\) in Art.\ 6 ergibt, da nach Art.\ 8
\[
a=\frac1\alpha,\quad b=-\frac{\beta}{\alpha\alpha},\quad
c=-\frac{\gamma}{\alpha\alpha}+\frac{2\beta\beta}{\alpha^3},\quad
d=-\frac{\delta}{\alpha\alpha}+\frac{6\beta\gamma}{\alpha^3}
-\frac{6\beta^3}{\alpha^4},\quad\text{u.\ s.\ w.\ ist,]}
\]
\[
\begin{aligned}
x&=\xi-\tfrac12\alpha\beta\lambda\lambda
+\tfrac1{24}(\alpha^3\delta-2\alpha\alpha\beta\gamma-5\alpha\beta^3)\lambda^4\ldots\\
y&=\alpha\lambda-\tfrac16(\alpha\alpha\gamma-2\alpha\beta\beta)\lambda^3\ldots.
\end{aligned}
\]

\begin{center}[12.]\end{center}
Setzt man
\[
\int\mathrm e^{-\vartheta(t)}\,\mathrm dt=f(t),\qquad
\text{[also nach Art.\ 8: }\theta(t)=\mathrm e^{\vartheta(t)}\text{]}
\]
\noindent und
\[
\begin{array}{l@{\quad}l@{\quad}l}
\vartheta'(x)=\alpha_1&\text{[so wird]:}&f''(x)=(-\alpha_1)f'(x)\\
\vartheta''(x)=\beta_1&&f'''(x)=(\alpha_1\alpha_1-\beta_1)f'(x)\\
\vartheta'''(x)=\gamma_1&&
 f^{\mathrm{IV}}(x)=(-\alpha_1^3+3\alpha_1\beta_1-\gamma_1)f'(x)\\
\vartheta^{\mathrm{IV}}(x)=\delta_1&&
 f^{\mathrm V}(x)=(\alpha_1^4-6\alpha_1\alpha_1\beta_1+4\alpha_1\gamma_1
 +3\beta_1\beta_1-\delta_1)f'(x)\\
\mathopen{[}\vartheta^{\mathrm V}(x)=\varepsilon_1&&
 f^{\mathrm{VI}}(x)=(-\alpha_1^5+10\alpha_1^3\beta_1-10\alpha_1\alpha_1\gamma_1
 -15\alpha_1\beta_1\beta_1+5\alpha_1\delta_1\\
&&\multicolumn{1}{r}{{}+10\beta_1\gamma_1-\varepsilon_1)f'(x)]}\\
\qquad\text{etc.}&&\multicolumn{1}{c}{\text{etc.,}}
\end{array}
\]
\noindent\hfill \(20^{*}\)\hspace*{.17\linewidth}\par
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 156}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\noindent [und die Reihen für \(\xi\) und \(\lambda\) des Art.\ 6 gehen über in:]
\[
\begin{aligned}
\xi&=x+\tfrac12\alpha_1yy+
  (\tfrac1{12}\alpha_1^3+\tfrac18\alpha_1\beta_1-\tfrac1{24}\gamma_1)y^4\\
 &\quad+(\tfrac1{45}\alpha_1^5+\tfrac5{72}\alpha_1^3\beta_1
 -\tfrac1{144}\alpha_1\alpha_1\gamma_1+\tfrac1{48}\alpha_1\beta_1\beta_1
 -\tfrac1{144}\alpha_1\delta_1-\tfrac1{72}\beta_1\gamma_1
 +\tfrac1{720}\varepsilon_1)y^6\ldots\\
\lambda&=yf'(x)\{1-\tfrac16(\alpha_1\alpha_1-\beta_1)yy+
  \tfrac1{120}(\alpha_1^4-6\alpha_1\alpha_1\beta_1+4\alpha_1\gamma_1
  +3\beta_1\beta_1-\delta_1)y^4\ldots\}.
\end{aligned}
\]

\begin{center}
[13.]\par\medskip
[Berechnung der ebenen rechtwinkligen Coordinaten aus der geographischen Breite und Länge.]
\end{center}
Bei der umgekehrten Aufgabe [die Coordinaten \(x,y\) aus der Breite \(\Phi\) und
der Länge \(\lambda\) zu berechnen] bezeichnen wir durch \(\mathrm g\) die inverse Function
von \(f\), so dass \(\mathrm g(f(x))=x\) ist, und setzen \(\mathrm F(\Phi)=\mathrm F\).

Man hat dann
\[
\begin{aligned}
\mathopen{[}x+iy&=\mathrm g(\mathrm F+i\lambda)\\
x&=\mathrm g(\mathrm F)-\frac{\lambda\lambda}{2}\mathrm g''(\mathrm F)
 +\frac{\lambda^4}{24}\mathrm g^{\mathrm{IV}}(\mathrm F)\ldots\\
y&=\lambda\mathrm g'(\mathrm F)-\frac{\lambda^3}{6}\mathrm g'''(\mathrm F)
 +\frac{\lambda^5}{120}\mathrm g^{\mathrm V}(\mathrm F)\ldots]\\
\mathrm g(\mathrm F)&=\mathrm X,
\end{aligned}
\]
\noindent [wenn jetzt \(\mathrm X\) die Abscisse bezeichnet, die zum Durchschnitt des
Parallelkreises \(\Phi\) mit dem Hauptmeridian gehört; nach Art.\ 1 ist daher
\(f(\mathrm X)=\mathrm F(\Phi)\), also
\(\dfrac{\mathrm d\mathrm X}{\mathrm d\mathrm F}=\dfrac1{f'(\mathrm X)}\). Damit wird:]
\[
\begin{gathered}
\mathrm g'(\mathrm F)=\frac1{f'(\mathrm X)}=\frac{ac}{p}=h,\\
c=\cos\Phi,\qquad s=\sin\Phi,\qquad p=\surd(1-ee\sin\Phi^2)
\end{gathered}
\]
[\(a\) halbe grosse Axe und \(e\) Excentricität].

Zur weitern Differentiation [ist nach S.\ 144]
\[
\frac{\mathrm d\Phi}{\mathrm d\mathrm F}=\frac{ppc}{1-ee}
 \left[=c+\delta c^3;\qquad\frac{ee}{1-ee}=\delta\right]
\]
\noindent oder wenn man die höhern Potenzen von \(ee\) vernachlässigt:
\(\dfrac{\mathrm d\Phi}{\mathrm d\mathrm F}=c+eec^3\); mithin

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 157}\par\medskip

\[
\begin{aligned}
\frac{\mathrm ds}{\mathrm d\mathrm F}
 &=\frac{pp(1-ss)}{1-ee}\left[=cc+\delta c^4,\qquad
 \frac{\mathrm dc}{\mathrm d\mathrm F}=-\frac{ppsc}{1-ee}=-s(c+\delta c^3)\right];\\
\frac{\mathrm dh}{\mathrm d\mathrm F}&=-sh.
\end{aligned}
\]
Ist also ein \(\mathrm g^n(\mathrm F)=hu\), wo \(u\) rationale Function von \(c\) ist, so wird
\[
\left[\mathrm g^{n+1}(\mathrm F)=-sh\left\{u+\frac{\mathrm du}{\mathrm dc}(c+\delta c^3)\right\}\right.
\]
\noindent und, wenn man die höhern Potenzen von \(ee\) vernachlässigt,]
\[
\mathrm g^{n+1}(\mathrm F)=-sh\left\{u+\frac{\mathrm du}{\mathrm dc}(c+eec^3)\right\};
\]
\noindent ist aber
\[
\mathrm g^n\mathrm F=shu,
\]
\noindent wo \(u\) rationale Function von \(c\) ist, so wird
\[
\left[\mathrm g^{n+1}(\mathrm F)=-h\left\{u(1-2cc-\delta c^4)
 +\frac{\mathrm du}{\mathrm dc}(1-cc)(c+\delta c^3)\right\}\right.
\]
\noindent und, wenn man die höhern Potenzen von \(ee\) vernachlässigt,]
\[
\mathrm g^{n+1}(\mathrm F)=-h\left\{u(1-2cc-eec^4)
 +\frac{\mathrm du}{\mathrm dc}(1-cc)(c+eec^3)\right\}.
\]
Bezeichnet man [also] der Kürze halber
\(\dfrac{ee}{1-ee}=\dfrac{2\omega-1}{(\omega-1)^2}\) mit \(\delta\),
[wo \(\omega\) die Abplattung ist,] so werden die successiven Differentialquotienten:
\[
\begin{aligned}
\mathopen{[}\mathrm g'(\mathrm F)&=\phantom{+}h\\
\mathrm g''(\mathrm F)&=-hs\\
\mathrm g'''(\mathrm F)&=+h(1-2cc-\delta c^4)\\
\mathrm g^{\mathrm{IV}}(\mathrm F)&=-hs(1-6cc-9\delta c^4-4\delta\delta c^6)\\
\mathrm g^{\mathrm V}(\mathrm F)&={]}+h(1-20cc+(24-58\delta)c^4+(72\delta-64\delta\delta)c^6
 +(77\delta\delta-24\delta^3)c^8+28\delta^3c^{10})
\end{aligned}
\]
\centerline{etc.}
\medskip

Folglich [wenn jetzt \(x\) wie auch \(\mathrm X\), von einem bestimmten Anfangspunkt
an, nach Süden positiv genommen werden und \(y\) dasselbe Vorzeichen wie \(\lambda\) hat]
\[
\begin{aligned}
x&=\mathrm X-\frac{asc}{2\surd(1-eess)}\lambda\lambda
 +\frac{asc}{24\surd(1-eess)}(1-6cc-9\delta c^4-4\delta\delta c^6)\lambda^4\ldots\\
y&=\frac{ac}{\surd(1-eess)}\lambda
 -\frac{ac}{6\surd(1-eess)}(1-2cc-\delta c^4)\lambda^3\\
 &\quad+\frac{ac}{120\surd(1-eess)}(1-20cc+(24-58\delta)c^4\ldots)\lambda^5\ldots
\end{aligned}
\]

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 158}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\noindent [oder auch]
\[
\begin{aligned}
x&=\mathrm X-\frac{asc}{2p}\lambda\lambda-\frac{asc}{24p(1-ee)^2}
 (5-ee-(6+6ee)ss+(9ee+3e^4)s^4-4e^4s^6)\lambda^4\ldots\\
y&=\frac{ac}{p}\lambda+\frac{ac}{6p(1-ee)}(1-2ss+ees^4)\lambda^3\ldots
\end{aligned}
\]
\noindent [oder]
\[
y=\frac{ac}{p}\sin\lambda+\frac{ac^3}{3p(1-ee)}
 (1-\tfrac12ee-\tfrac12eess)\sin\lambda^3\ldots,
\]
\noindent wofür auch gesetzt werden kann [wenn die höhern Potenzen von \(ee\) vernachlässigt werden]
\[
y=\frac{ac}{p}\sin\lambda+\frac{ac^3}{3\surd(1-ee)}\sin\lambda^3.
\]
[Mit derselben Vernachlässigung ist:]
\[
\begin{aligned}
x&=\mathrm X-\frac{2asc}{p}\sin\tfrac12\lambda^2
 \left(1+cc(2+3eecc)\sin\tfrac12\lambda^2\right)\\
 &=\mathrm X-\frac{2asc}{p}\sin\tfrac12\lambda^2
 \left(1+2cc\frac{p^3}{(1-ee)^{\frac32}}\sin\tfrac12\lambda^2\right).
\end{aligned}
\]

\begin{center}
[14.]\par\medskip
Berechnung der Meridianconvergenz aus den geographischen Coordinaten.
\end{center}
[Die Meridianconvergenz \(c\) ist auch gleich dem Winkel, den im Punkte \(\Phi,\lambda\)
der Meridian mit der Curve bildet, deren Darstellung in der Ebene eine Parallele
zur \(x\)-Axe ist. Alsdann ist
\[
\begin{aligned}
\operatorname{tang}c&=\frac{-\lambda\mathrm g''(\mathrm F)+\tfrac16\lambda^3\mathrm g^{\mathrm{IV}}(\mathrm F)\ldots}
 {\mathrm g'(\mathrm F)-\tfrac12\lambda\lambda\mathrm g'''(\mathrm F)\ldots}\\
 &=-\lambda\frac{\mathrm g''(\mathrm F)}{\mathrm g'(\mathrm F)}
 +\tfrac16\lambda^3\left(\frac{\mathrm g^{\mathrm{IV}}(\mathrm F)}{\mathrm g'(\mathrm F)}
 -3\frac{\mathrm g''(\mathrm F)\mathrm g'''(\mathrm F)}{(\mathrm g'(\mathrm F))^2}\right)\ldots\mathclose{]}\\
\operatorname{tang}c&=\lambda\sin\Phi+\tfrac13\lambda^3\sin\Phi
 (1+3\delta\cos\Phi^4+2\delta\delta\cos\Phi^6)\ldots
\end{aligned}
\]
\noindent [oder]
\[
\begin{aligned}
\operatorname{tang}c&=\operatorname{tang}\lambda\sin\Phi
 \left\{1+\tfrac13\operatorname{tang}\lambda^2\cos\Phi^4\,.\,ee
 \frac{3-ee-2ee\sin\Phi^2}{(1-ee)^2}\ldots\right\}\\
 &=\operatorname{tang}\lambda\sin\Phi
 \left\{1+\tfrac13\operatorname{tang}\lambda^2\cos\Phi^4\,.\,ee
 \frac{3(1-ee)+2ee\cos\Phi^2}{(1-ee)^2}\ldots\right\}
\end{aligned}
\]
\noindent [oder auch]
\[
c=\lambda\sin\Phi+\tfrac13\lambda^3\sin\Phi\cos\Phi^2
 (1+3\delta\cos\Phi^2+2\delta\delta\cos\Phi^4)\ldots.
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 159}\par\medskip

\begin{center}
[15.]\par\medskip
[Die Reduction des Azimuths auf dem Sphäroid auf das Azimuth in plano.]
\end{center}
Die Correction der beobachteten Azimuthe ist
\[
-\alpha(x'-x)\eta+\beta(x'-x)\eta^3+\gamma(y'-y)\eta\eta,
\]
\noindent wo \(\eta=\tfrac13(y'+2y)\).

[\(x,y\) sind die ebenen Coordinaten des Beobachtungspunktes, \(x'y'\) die
Coordinaten des Punktes, nach dem hin das Azimuth bestimmt ist. Die \(x\)-Axe ist
hiebei nach Süden, die \(y\)-Axe nach Westen positiv.]
\[
\begin{aligned}
\alpha&=\frac1{2aa(1-ee)qq}\\
\beta&=\frac{1-3ee+(ee+15e^4)\sin\varphi^2-14e^4\sin\varphi^4}{6a^4(1-ee)^3q^3}\\
\gamma&=\frac{ee\sin2\Phi}{2a^3(1-ee)^2q^{\frac52}}\\
\mathopen{[}q&=\frac1{1-ee\sin\varphi^2},
\end{aligned}
\]
\noindent oder in Secunden und für briggische Logarithmen:]
\[
\alpha=\frac{\mathfrak A}{qq},\qquad
\beta=\frac{\mathfrak B}{q^3}\{1+\mathfrak C\sin\varphi^2-\mathfrak D\sin\varphi^4\},\qquad
\gamma=\frac{\mathfrak E\sin2\Phi}{q^{\frac52}}
\]
\[
\begin{alignedat}{2}
{[}\mathfrak A&=\frac1{2aa(1-ee)\rho}
 &\qquad \log\mathfrak A&=1{,}407\,0739-10\\
\mathfrak B&=\frac{1-3ee}{6a^4(1-ee)^3\rho}
 &\log\mathfrak B&=7{,}317\,8248-30\\
\mathfrak C&=\frac{ee+15e^4}{1-3ee}
 &\log\mathfrak C&=7{,}868\,9880-10\\
\mathfrak D&=\frac{14e^4}{1-3ee}
 &\log\mathfrak D&=6{,}793\,4664-10\\
\mathfrak E&=\frac{ee}{2a^3(1-ee)\rho}
 &\log\mathfrak E&=2{,}424\,6792-20\\
\rho&=\frac1{206264{,}8..}\mathclose{]},
\end{alignedat}
\]
\noindent [wobei der Abplattungswerth \(\dfrac1{302{,}68}\) benutzt worden ist.
\(\alpha,\beta,\gamma\) gehören zum Argument
\(\tfrac13(x'+2x)=x+\tfrac13(x'-x)\)].

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 160}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\begin{center}
\(\left[\text{Tabelle für }\log\frac{1}{1-ee\sin\varphi^2}=\log q.\right]\)
\end{center}
{\footnotesize
\setlength{\tabcolsep}{4pt}
\GaussNewcommand{\arraystretch}{1.03}
\noindent\makebox[\linewidth][c]{%
\begin{tabular}{|l|r|r|r@{\hspace{1em}}||@{\hspace{1em}}l|r|r|r|}
\hline
\multicolumn{1}{|c|}{\shortstack{\(x\)\\(Meter)}} & \(\log\dfrac{10^7}{1-ee\sin\varphi^2}\) & \multicolumn{2}{c@{\hspace{1em}}||}{diff.}
 & \multicolumn{1}{@{\hspace{1em}}c|}{\shortstack{\(x\)\\(Meter)}} & \(\log\dfrac{10^7}{1-ee\sin\varphi^2}\) & \multicolumn{2}{c|}{diff.} \\[.5ex]
\cline{1-4}\cline{5-8}
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{800}\,000 & 14014,096 & \raisebox{-5pt}[0pt][0pt]{90,289} &  & \makebox[1.15em][r]{}\makebox[1.65em][r]{0} & 17597,264 & \raisebox{-5pt}[0pt][0pt]{87,869} & 129 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{78} & 104,385 & \raisebox{-5pt}[0pt][0pt]{90,298} & 9 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{2} & 685,133 & \raisebox{-5pt}[0pt][0pt]{87,737} & 132 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{76} & 194,683 & \raisebox{-5pt}[0pt][0pt]{90,303} & 5 & \makebox[1.15em][r]{}\makebox[1.65em][r]{4} & 772,870 & \raisebox{-5pt}[0pt][0pt]{87,601} & 136 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{74} & 284,986 & \raisebox{-5pt}[0pt][0pt]{90,304} & 1 & \makebox[1.15em][r]{}\makebox[1.65em][r]{6} & 860,471 & \raisebox{-5pt}[0pt][0pt]{87,461} & 140 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{72} & 375,290 & \raisebox{-5pt}[0pt][0pt]{90,302} & 2 & \makebox[1.15em][r]{}\makebox[1.65em][r]{8} & 17947,932 & \raisebox{-5pt}[0pt][0pt]{87,319} & 142 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{700}\,000 & 465,592 & \raisebox{-5pt}[0pt][0pt]{90,296} & 6 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{100}\,000 & 18035,251 & \raisebox{-5pt}[0pt][0pt]{87,173} & 146 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{68} & 555,888 & \raisebox{-5pt}[0pt][0pt]{90,287} & 9 & \makebox[1.15em][r]{}\makebox[1.65em][r]{12} & 122,424 & \raisebox{-5pt}[0pt][0pt]{87,023} & 150 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{66} & 646,175 & \raisebox{-5pt}[0pt][0pt]{90,273} & 14 & \makebox[1.15em][r]{}\makebox[1.65em][r]{14} & 209,447 & \raisebox{-5pt}[0pt][0pt]{86,870} & 153 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{64} & 736,448 & \raisebox{-5pt}[0pt][0pt]{90,257} & 16 & \makebox[1.15em][r]{}\makebox[1.65em][r]{16} & 296,317 & \raisebox{-5pt}[0pt][0pt]{86,713} & 157 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{62} & 826,705 & \raisebox{-5pt}[0pt][0pt]{90,237} & 20 & \makebox[1.15em][r]{}\makebox[1.65em][r]{18} & 383,030 & \raisebox{-5pt}[0pt][0pt]{86,554} & 159 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{600}\,000 & 14916,942 & \raisebox{-5pt}[0pt][0pt]{90,214} & 23 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{200}\,000 & 469,584 & \raisebox{-5pt}[0pt][0pt]{86,391} & 163 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{58} & 15007,156 & \raisebox{-5pt}[0pt][0pt]{90,187} & 27 & \makebox[1.15em][r]{}\makebox[1.65em][r]{22} & 555,975 & \raisebox{-5pt}[0pt][0pt]{86,224} & 167 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{56} & 097,343 & \raisebox{-5pt}[0pt][0pt]{90,156} & 31 & \makebox[1.15em][r]{}\makebox[1.65em][r]{24} & 642,199 & \raisebox{-5pt}[0pt][0pt]{86,054} & 170 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{54} & 187,499 & \raisebox{-5pt}[0pt][0pt]{90,122} & 34 & \makebox[1.15em][r]{}\makebox[1.65em][r]{26} & 728,253 & \raisebox{-5pt}[0pt][0pt]{85,881} & 173 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{52} & 277,621 & \raisebox{-5pt}[0pt][0pt]{90,085} & 37 & \makebox[1.15em][r]{}\makebox[1.65em][r]{28} & 814,134 & \raisebox{-5pt}[0pt][0pt]{85,704} & 177 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{500}\,000 & 367,706 & \raisebox{-5pt}[0pt][0pt]{90,043} & 42 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{300}\,000 & 899,838 & \raisebox{-5pt}[0pt][0pt]{85,525} & 179 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{48} & 457,749 & \raisebox{-5pt}[0pt][0pt]{89,999} & 44 & \makebox[1.15em][r]{}\makebox[1.65em][r]{32} & 18985,363 & \raisebox{-5pt}[0pt][0pt]{85,341} & 184 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{46} & 547,748 & \raisebox{-5pt}[0pt][0pt]{89,950} & 49 & \makebox[1.15em][r]{}\makebox[1.65em][r]{34} & 19070,704 & \raisebox{-5pt}[0pt][0pt]{85,155} & 186 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{44} & 637,698 & \raisebox{-5pt}[0pt][0pt]{89,898} & 52 & \makebox[1.15em][r]{}\makebox[1.65em][r]{36} & 155,859 & \raisebox{-5pt}[0pt][0pt]{84,964} & 191 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{42} & 727,596 & \raisebox{-5pt}[0pt][0pt]{89,843} & 55 & \makebox[1.15em][r]{}\makebox[1.65em][r]{38} & 240,823 & \raisebox{-5pt}[0pt][0pt]{84,771} & 193 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{400}\,000 & 817,439 & \raisebox{-5pt}[0pt][0pt]{89,784} & 59 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{400}\,000 & 325,594 & \raisebox{-5pt}[0pt][0pt]{84,574} & 197 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{38} & 907,223 & \raisebox{-5pt}[0pt][0pt]{89,722} & 62 & \makebox[1.15em][r]{}\makebox[1.65em][r]{42} & 410,168 & \raisebox{-5pt}[0pt][0pt]{84,374} & 200 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{36} & 15996,945 & \raisebox{-5pt}[0pt][0pt]{89,656} & 66 & \makebox[1.15em][r]{}\makebox[1.65em][r]{44} & 494,542 & \raisebox{-5pt}[0pt][0pt]{84,171} & 203 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{34} & 16086,601 & \raisebox{-5pt}[0pt][0pt]{89,587} & 69 & \makebox[1.15em][r]{}\makebox[1.65em][r]{46} & 578,713 & \raisebox{-5pt}[0pt][0pt]{83,964} & 207 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{32} & 176,188 & \raisebox{-5pt}[0pt][0pt]{89,514} & 73 & \makebox[1.15em][r]{}\makebox[1.65em][r]{48} & 662,677 & \raisebox{-5pt}[0pt][0pt]{83,754} & 210 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{300}\,000 & 265,702 & \raisebox{-5pt}[0pt][0pt]{89,437\rlap{.}} & 77 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{500}\,000 & 746,431 & \raisebox{-5pt}[0pt][0pt]{83,540} & 214 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{28} & 355,139 & \raisebox{-5pt}[0pt][0pt]{89,357} & 80 & \makebox[1.15em][r]{}\makebox[1.65em][r]{52} & 829,971 & \raisebox{-5pt}[0pt][0pt]{83,324} & 216 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{26} & 444,496 & \raisebox{-5pt}[0pt][0pt]{89,274} & 83 & \makebox[1.15em][r]{}\makebox[1.65em][r]{54} & 913,295 & \raisebox{-5pt}[0pt][0pt]{83,104} & 220 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{24} & 533,770 & \raisebox{-5pt}[0pt][0pt]{89,187} & 87 & \makebox[1.15em][r]{}\makebox[1.65em][r]{56} & 19996,399 & \raisebox{-5pt}[0pt][0pt]{82,881} & 223 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{22} & 622,957 & \raisebox{-5pt}[0pt][0pt]{89,096} & 91 & \makebox[1.15em][r]{}\makebox[1.65em][r]{58} & 20079,280 & \raisebox{-5pt}[0pt][0pt]{82,655} & 226 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{200}\,000 & 712,053 & \raisebox{-5pt}[0pt][0pt]{89,002} & 94 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{600}\,000 & 161,935 & \raisebox{-5pt}[0pt][0pt]{82,425} & 230 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{18} & 801,055 & \raisebox{-5pt}[0pt][0pt]{88,905} & 97 & \makebox[1.15em][r]{}\makebox[1.65em][r]{62} & 244,360 & \raisebox{-5pt}[0pt][0pt]{82,193} & 232 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{16} & 889,960 & \raisebox{-5pt}[0pt][0pt]{88,803} & 102 & \makebox[1.15em][r]{}\makebox[1.65em][r]{64} & 326,553 & \raisebox{-5pt}[0pt][0pt]{81,957} & 236 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{14} & 16978,763 & \raisebox{-5pt}[0pt][0pt]{88,699} & 104 & \makebox[1.15em][r]{}\makebox[1.65em][r]{66} & 408,510 & \raisebox{-5pt}[0pt][0pt]{81,717} & 240 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{12} & 17067,462 & \raisebox{-5pt}[0pt][0pt]{88,591} & 108 & \makebox[1.15em][r]{}\makebox[1.65em][r]{68} & 490,227 & \raisebox{-5pt}[0pt][0pt]{81,474} & 243 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{100}\,000 & 156,053 & \raisebox{-5pt}[0pt][0pt]{88,479} & 112 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{700}\,000 & 571,701 & \raisebox{-5pt}[0pt][0pt]{81,230} & 244 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{8} & 244,532 & \raisebox{-5pt}[0pt][0pt]{88,364} & 115 & \makebox[1.15em][r]{}\makebox[1.65em][r]{72} & 652,931 & \raisebox{-5pt}[0pt][0pt]{80,980} & 250 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{6} & 332,896 & \raisebox{-5pt}[0pt][0pt]{88,246} & 118 & \makebox[1.15em][r]{}\makebox[1.65em][r]{74} & 733,911 & \raisebox{-5pt}[0pt][0pt]{80,728} & 252 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{4} & 421,142 & \raisebox{-5pt}[0pt][0pt]{88,124} & 122 & \makebox[1.15em][r]{}\makebox[1.65em][r]{76} & 814,639 & \raisebox{-5pt}[0pt][0pt]{80,473} & 255 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{2} & 509,266 & \raisebox{-5pt}[0pt][0pt]{87,998} & 126 & \makebox[1.15em][r]{}\makebox[1.65em][r]{78} & 895,112 & \raisebox{-5pt}[0pt][0pt]{80,214} & 259 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{0} & 17597,264 &  & 129 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{800}\,000 & 20975,326 &  &  \\
\end{tabular}%
}\par}
\begin{center}
[Die Tabelle ist mit dem Abplattungswerth \(\frac1{302{,}68}\) berechnet; der
Ausgangspunkt für die \(x\) hat die Breite
\(\varphi=51^\circ31^{\prime}48^{\prime\prime}{,}70\).]
\end{center}
\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 161}\par\medskip

\begin{center}
[Tabelle zur Berechnung der Azimuthcorrection.]
\end{center}
{\scriptsize
\setlength{\tabcolsep}{1.6pt}
\GaussNewcommand{\arraystretch}{1.08}
\noindent\makebox[\linewidth][c]{%
\begin{tabular}{|r|r|r|r|r@{\hspace{.75em}}||@{\hspace{.75em}}r|r|r|r|r|}
\hline
\multicolumn{1}{|c|}{\shortstack{\(x\)\\(Meter)}} & \multicolumn{1}{c|}{\(\varphi\)} & \multicolumn{1}{c|}{\shortstack{\(\log\alpha\)\\\( 1{,}\ldots.-10\)}} & \multicolumn{1}{c|}{\shortstack{\(\log\beta\)\\\( 7{,}\ldots.-30\)}} & \multicolumn{1}{c@{\hspace{.75em}}||}{\shortstack{\(\log\gamma\)\\\( 2{,}\ldots.-20\)}} &
\multicolumn{1}{@{\hspace{.75em}}c|}{\shortstack{\(x\)\\(Meter)}} & \multicolumn{1}{c|}{\(\varphi\)} & \multicolumn{1}{c|}{\shortstack{\(\log\alpha\)\\\( 1{,}\ldots.-10\)}} & \multicolumn{1}{c|}{\shortstack{\(\log\beta\)\\\( 7{,}\ldots.-30\)}} & \multicolumn{1}{c|}{\shortstack{\(\log\gamma\)\\\( 2{,}\ldots.-20\)}} \\[.65ex]
\cline{1-5}\cline{6-10}
\rule{0pt}{1.5em}&&&&&&&&&\\
$+800\,000$ & \makebox[1.8em][r]{$44^\circ$}\makebox[1.5em][r]{$20^{\prime}$}\makebox[3.3em][r]{$1^{\prime\prime}{,}546$} & 1,404\,2711 & 7,31511 & 2,42106 & $+300\,000$ & \makebox[1.8em][r]{$48^\circ$}\makebox[1.5em][r]{$49^{\prime}$}\makebox[3.3em][r]{$57^{\prime\prime}{,}275$} & 1,403\,8208 & 7,31467 & 2,41671 \\
$790\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$25$}\makebox[3.3em][r]{$25{,}585$} & 621 & 10 & 108 & $290\,000$ & \makebox[1.8em][r]{$48$}\makebox[1.5em][r]{$55$}\makebox[3.3em][r]{$21{,}061$} & 118 & 66 & 652 \\
$780\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$30$}\makebox[3.3em][r]{$49{,}618$} & 530 & 09 & \makebox[0pt][r]{\(\mathord{{}^{\prime}_{.}}\)\,}109 & $280\,000$ & \makebox[1.8em][r]{$49$}\makebox[1.5em][r]{$0$}\makebox[3.3em][r]{$44{,}843$} & 1,403\,8029 & 65 & 633 \\
$770\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$36$}\makebox[3.3em][r]{$13{,}646$} & 440 & 09 & 110 & $270\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$6$}\makebox[3.3em][r]{$8{,}619$} & 1,403\,7939 & 64 & 611 \\
$760\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$41$}\makebox[3.3em][r]{$37{,}669$} & 350 & 08 & 111 & $260\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$11$}\makebox[3.3em][r]{$32{,}390$} & 850 & 63 & 590 \\
\cline{1-5}\cline{6-10}
$+750\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$47$}\makebox[3.3em][r]{$1{,}687$} & 259 & 07 & 111 & $+250\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$16$}\makebox[3.3em][r]{$56{,}157$} & 761 & 62 & 569 \\
$740\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$52$}\makebox[3.3em][r]{$25{,}700$} & 169 & 06 & 110 & $240\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$22$}\makebox[3.3em][r]{$19{,}918$} & 671 & 61 & 547 \\
$730\,000$ & \makebox[1.8em][r]{$44$}\makebox[1.5em][r]{$57$}\makebox[3.3em][r]{$49{,}708$} & 1,404\,2079 & 05 & 110 & $230\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$27$}\makebox[3.3em][r]{$43{,}674$} & 582 & 60 & 525 \\
$720\,000$ & \makebox[1.8em][r]{$45$}\makebox[1.5em][r]{$3$}\makebox[3.3em][r]{$13{,}710$} & 1,404\,1988 & 04 & 108 & $220\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$33$}\makebox[3.3em][r]{$7{,}426$} & 493 & 59 & 502 \\
$710\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$8$}\makebox[3.3em][r]{$37{,}708$} & 898 & 03 & 107 & $210\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$38$}\makebox[3.3em][r]{$31{,}172$} & 404 & 58 & 479 \\
\cline{1-5}\cline{6-10}
$+700\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$14$}\makebox[3.3em][r]{$1{,}701$} & 808 & 02 & 105 & $+200\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$43$}\makebox[3.3em][r]{$54{,}914$} & 315 & 58 & 455 \\
$690\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$19$}\makebox[3.3em][r]{$25{,}689$} & 718 & 01 & 102 & $190\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$49$}\makebox[3.3em][r]{$18{,}650$} & 226 & 57 & 431 \\
$680\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$24$}\makebox[3.3em][r]{$49{,}671$} & 627 & 00 & 099 & $180\,000$ & \makebox[1.8em][r]{$49$}\makebox[1.5em][r]{$54$}\makebox[3.3em][r]{$42{,}381$} & 137 & 56 & 406 \\
$670\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$30$}\makebox[3.3em][r]{$13{,}649$} & 537 & 7,31500 & 096 & $170\,000$ & \makebox[1.8em][r]{$50$}\makebox[1.5em][r]{$0$}\makebox[3.3em][r]{$6{,}108$} & 1,403\,7048 & 55 & 381 \\
$660\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$35$}\makebox[3.3em][r]{$37{,}621$} & 447 & 7,31499 & 092 & $160\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$5$}\makebox[3.3em][r]{$29{,}829$} & 1,403\,6959 & 54 & 356 \\
\cline{1-5}\cline{6-10}
$+650\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$41$}\makebox[3.3em][r]{$1{,}589$} & 356 & 98 & 088 & $+150\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$10$}\makebox[3.3em][r]{$53{,}546$} & 870 & 53 & 330 \\
$640\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$46$}\makebox[3.3em][r]{$25{,}551$} & 266 & 97 & 084 & $140\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$16$}\makebox[3.3em][r]{$17{,}258$} & 781 & 52 & 304 \\
$630\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$51$}\makebox[3.3em][r]{$49{,}509$} & 176 & 96 & 079 & $130\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$21$}\makebox[3.3em][r]{$40{,}964$} & 693 & 51 & 277 \\
$620\,000$ & \makebox[1.8em][r]{$45$}\makebox[1.5em][r]{$57$}\makebox[3.3em][r]{$13{,}461$} & 1,404\,1086 & 95 & 073 & $120\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$27$}\makebox[3.3em][r]{$4{,}666$} & 604 & 51 & 250 \\
$610\,000$ & \makebox[1.8em][r]{$46$}\makebox[1.5em][r]{$2$}\makebox[3.3em][r]{$37{,}408$} & 1,404\,0995 & 94 & 067 & $110\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$32$}\makebox[3.3em][r]{$28{,}362$} & 515 & 50 & 223 \\
\cline{1-5}\cline{6-10}
$+600\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$8$}\makebox[3.3em][r]{$1{,}350$} & 905 & 93 & 061 & $+100\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$37$}\makebox[3.3em][r]{$52{,}054$} & 427 & 49 & 195 \\
$590\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$13$}\makebox[3.3em][r]{$25{,}288$} & 815 & 92 & 054 & $90\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$43$}\makebox[3.3em][r]{$15{,}741$} & 338 & 48 & 166 \\
$580\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$18$}\makebox[3.3em][r]{$49{,}220$} & 725 & 92 & 047 & $80\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$48$}\makebox[3.3em][r]{$39{,}423$} & 250 & 47 & 137 \\
$570\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$24$}\makebox[3.3em][r]{$13{,}147$} & 634 & 91 & 039 & $70\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$54$}\makebox[3.3em][r]{$3{,}100$} & 162 & 46 & 108 \\
$560\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$29$}\makebox[3.3em][r]{$37{,}069$} & 544 & 90 & 031 & $60\,000$ & \makebox[1.8em][r]{$50$}\makebox[1.5em][r]{$59$}\makebox[3.3em][r]{$26{,}772$} & 1,403\,6073 & 45 & 078 \\
\cline{1-5}\cline{6-10}
$+550\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$35$}\makebox[3.3em][r]{$0{,}986$} & 454 & 89 & 023 & $+50\,000$ & \makebox[1.8em][r]{$51$}\makebox[1.5em][r]{$4$}\makebox[3.3em][r]{$50{,}439$} & 1,403\,5985 & 44 & 048 \\
$540\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$40$}\makebox[3.3em][r]{$24{,}898$} & 364 & 88 & 014 & $40\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$10$}\makebox[3.3em][r]{$14{,}101$} & 897 & 43 & 2,41017 \\
$530\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$45$}\makebox[3.3em][r]{$48{,}805$} & 274 & 87 & 2,42005 & $30\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$15$}\makebox[3.3em][r]{$37{,}758$} & 809 & 43 & 2,40986 \\
$520\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$51$}\makebox[3.3em][r]{$12{,}707$} & 184 & 86 & 2,41995 & $20\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$21$}\makebox[3.3em][r]{$1{,}410$} & 720 & 42 & 954 \\
$510\,000$ & \makebox[1.8em][r]{$46$}\makebox[1.5em][r]{$56$}\makebox[3.3em][r]{$36{,}603$} & 094 & 85 & 985 & $+10\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$26$}\makebox[3.3em][r]{$25{,}058$} & 632 & 41 & 922 \\
\cline{1-5}\cline{6-10}
$+500\,000$ & \makebox[1.8em][r]{$47$}\makebox[1.5em][r]{$2$}\makebox[3.3em][r]{$0{,}495$} & 1,404\,0004 & 84 & 974 & $0$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$31$}\makebox[3.3em][r]{$48{,}700$} & 544 & 40 & 890 \\
$490\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$7$}\makebox[3.3em][r]{$24{,}382$} & 1,403\,9914 & 83 & 963 & $-10\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$37$}\makebox[3.3em][r]{$12{,}337$} & 457 & 39 & 857 \\
$480\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$12$}\makebox[3.3em][r]{$48{,}264$} & 824 & 83 & 952 & $20\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$42$}\makebox[3.3em][r]{$35{,}970$} & 369 & 38 & 823 \\
$470\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$18$}\makebox[3.3em][r]{$12{,}140$} & 733 & 82 & 940 & $30\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$47$}\makebox[3.3em][r]{$59{,}598$} & 281 & 37 & 790 \\
$460\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$23$}\makebox[3.3em][r]{$36{,}012$} & 644 & 81 & 927 & $40\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$53$}\makebox[3.3em][r]{$23{,}221$} & 193 & 36 & 755 \\
\cline{1-5}\cline{6-10}
$+450\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$28$}\makebox[3.3em][r]{$59{,}879$} & 554 & 80 & 915 & $-50\,000$ & \makebox[1.8em][r]{$51$}\makebox[1.5em][r]{$58$}\makebox[3.3em][r]{$46{,}838$} & 106 & 36 & 721 \\
$440\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$34$}\makebox[3.3em][r]{$23{,}740$} & 464 & 79 & 902 & $60\,000$ & \makebox[1.8em][r]{$52$}\makebox[1.5em][r]{$4$}\makebox[3.3em][r]{$10{,}451$} & 1,403\,5018 & 35 & 685 \\
$430\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$39$}\makebox[3.3em][r]{$47{,}597$} & 374 & 78 & 888 & $70\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$9$}\makebox[3.3em][r]{$34{,}059$} & 1,403\,4931 & 34 & 650 \\
$420\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$45$}\makebox[3.3em][r]{$11{,}448$} & 284 & 77 & 874 & $80\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$14$}\makebox[3.3em][r]{$57{,}663$} & 843 & 33 & 614 \\
$410\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$50$}\makebox[3.3em][r]{$35{,}295$} & 194 & 76 & 859 & $90\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$20$}\makebox[3.3em][r]{$21{,}261$} & 756 & 32 & 577 \\
\cline{1-5}\cline{6-10}
$+400\,000$ & \makebox[1.8em][r]{$47$}\makebox[1.5em][r]{$55$}\makebox[3.3em][r]{$59{,}136$} & 104 & 75 & 844 & $-100\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$25$}\makebox[3.3em][r]{$44{,}855$} & 668 & 31 & 540 \\
$390\,000$ & \makebox[1.8em][r]{$48$}\makebox[1.5em][r]{$1$}\makebox[3.3em][r]{$22{,}973$} & 1,403\,9014 & 75 & 829 & $110\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$31$}\makebox[3.3em][r]{$8{,}443$} & 581 & 30 & 503 \\
$380\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$6$}\makebox[3.3em][r]{$46{,}804$} & 1,403\,8925 & 74 & 813 & $120\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$36$}\makebox[3.3em][r]{$32{,}027$} & 494 & 29 & 465 \\
$370\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$12$}\makebox[3.3em][r]{$10{,}631$} & 835 & 73 & 797 & $130\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$41$}\makebox[3.3em][r]{$55{,}606$} & 407 & 29 & 426 \\
$360\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$17$}\makebox[3.3em][r]{$34{,}452$} & 745 & 72 & 780 & $140\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$47$}\makebox[3.3em][r]{$19{,}180$} & 320 & 28 & 387 \\
\cline{1-5}\cline{6-10}
$+350\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$22$}\makebox[3.3em][r]{$58{,}268$} & 655 & 71 & 763 & $-150\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$52$}\makebox[3.3em][r]{$42{,}749$} & 233 & 27 & 348 \\
$340\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$28$}\makebox[3.3em][r]{$22{,}080$} & 566 & 70 & 746 & $160\,000$ & \makebox[1.8em][r]{$52$}\makebox[1.5em][r]{$58$}\makebox[3.3em][r]{$6{,}313$} & 146 & 26 & 308 \\
$330\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$33$}\makebox[3.3em][r]{$45{,}886$} & 476 & 69 & 728 & $170\,000$ & \makebox[1.8em][r]{$53$}\makebox[1.5em][r]{$3$}\makebox[3.3em][r]{$29{,}872$} & 1,403\,4060 & 25 & 268 \\
$320\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$39$}\makebox[3.3em][r]{$9{,}687$} & 387 & 68 & 710 & $180\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$8$}\makebox[3.3em][r]{$53{,}427$} & 1,403\,3973 & 24 & 227 \\
$310\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$44$}\makebox[3.3em][r]{$33{,}484$} & 297 & 67 & 693 & $190\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$14$}\makebox[3.3em][r]{$16{,}977$} & 886 & 23 & 186 \\
\cline{1-5}\cline{6-10}
$+300\,000$ & \makebox[1.8em][r]{$48$}\makebox[1.5em][r]{$49$}\makebox[3.3em][r]{$57{,}275$} & 1,403\,8208 & 7,31467 & 2,41671 & $-200\,000$ & \makebox[1.8em][r]{$53$}\makebox[1.5em][r]{$19$}\makebox[3.3em][r]{$40{,}521$} & 1,403\,3800 & 7,31422 & 2,40145 \\
\end{tabular}%
}\par}
\medskip
\noindent\textsc{ix.}\hfill 21\hspace*{.12\linewidth}\par
\endgroup

\begingroup
\clearpage
\noindent162\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\begin{center}
\begingroup\fontsize{7.6}{9}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.07}
\begin{tabular}{|r|r|r|r|r||r|r|r|r|r|}
\hline
\shortstack{$x$\\(Meter)}&$\varphi$&\shortstack{$\log\alpha$\\$1{,}....-10$}&\shortstack{$\log\beta$\\$7{,}....-30$}&\shortstack{$\log\gamma$\\$2{,}....-20$}&\shortstack{$x$\\(Meter)}&$\varphi$&\shortstack{$\log\alpha$\\$1{,}....-10$}&\shortstack{$\log\beta$\\$7{,}....-30$}&\shortstack{$\log\gamma$\\$2{,}....-20$}\\\hline
$-200\,000$&$53^\circ19'40''{,}521$&$1{,}4033800$&$7{,}31422$&$2{,}40145$&$-500\,000$&$56^\circ1'24''{,}643$&$1{,}4031246$&$7{,}31397$&$2{,}38676$\\
$210\,000$&$25\ 4{,}061$&$713$&$22$&$103$&$510\,000$&$6\ 48{,}041$&$163$&$96$&$620$\\
$220\,000$&$30\ 27{,}597$&$627$&$21$&$060$&$520\,000$&$12\ 11{,}434$&$1{,}4031079$&$95$&$563$\\
$230\,000$&$35\ 51{,}127$&$541$&$20$&$2{,}40017$&$530\,000$&$17\ 34{,}822$&$1{,}4030996$&$94$&$506$\\
$240\,000$&$41\ 14{,}653$&$455$&$19$&$2{,}39974$&$540\,000$&$22\ 58{,}205$&$912$&$93$&$448$\\
\hline
$-250\,000$&$46\ 38{,}173$&$369$&$18$&$930$&$-550\,000$&$28\ 21{,}584$&$829$&$92$&$389$\\
$260\,000$&$52\ 1{,}689$&$282$&$17$&$885$&$560\,000$&$33\ 44{,}958$&$746$&$92$&$330$\\
$270\,000$&$53\ 57\ 25{,}200$&$197$&$16$&$840$&$570\,000$&$39\ 8{,}329$&$663$&$91$&$271$\\
$280\,000$&$54\ 2\ 48{,}707$&$111$&$15$&$795$&$580\,000$&$44\ 31{,}693$&$580$&$90$&$211$\\
$290\,000$&$8\ 12{,}208$&$1{,}4033025$&$15$&$749$&$590\,000$&$49\ 55{,}053$&$498$&$\raisebox{.6ex}{\tiny\textquoteleft}89$&$150$\\
\hline
$-300\,000$&$13\ 35{,}705$&$1{,}4032939$&$14$&$703$&$-600\,000$&$56\ 55\ 18{,}409$&$415$&$88$&$089$\\
$310\,000$&$18\ 59{,}197$&$854$&$13$&$656$&$610\,000$&$57\ 0\ 41{,}760$&$333$&$87$&$2{,}38028$\\
$320\,000$&$24\ 22{,}684$&$768$&$12$&$609$&$620\,000$&$6\ 5{,}106$&$250$&$87$&$2{,}37966$\\
$330\,000$&$29\ 46{,}167$&$683$&$11$&$561$&$630\,000$&$11\ 28{,}448$&$168$&$86$&$904$\\
$340\,000$&$35\ 9{,}644$&$598$&$10$&$513$&$640\,000$&$16\ 51{,}785$&$086$&$85$&$841$\\
\hline
$-350\,000$&$40\ 33{,}117$&$512$&$09$&$464$&$-650\,000$&$22\ 15{,}118$&$1{,}4030004$&$84$&$777$\\
$360\,000$&$45\ 56{,}585$&$427$&$09$&$415$&$660\,000$&$27\ 38{,}446$&$1{,}4029922$&$83$&$713$\\
$370\,000$&$51\ 20{,}049$&$342$&$08$&$366$&$670\,000$&$33\ 1{,}770$&$840$&$83$&$648$\\
$380\,000$&$54\ 56\ 43{,}508$&$257$&$07$&$316$&$680\,000$&$38\ 25{,}089$&$759$&$82$&$583$\\
$390\,000$&$55\ 2\ 6{,}961$&$173$&$06$&$265$&$690\,000$&$43\ 48{,}403$&$677$&$81$&$518$\\
\hline
$-400\,000$&$7\ 30{,}411$&$088$&$05$&$214$&$-700\,000$&$49\ 11{,}713$&$596$&$80$&$452$\\
$410\,000$&$12\ 53{,}855$&$1{,}4032003$&$04$&$162$&$710\,000$&$54\ 35{,}018$&$514$&$79$&$385$\\
$420\,000$&$18\ 17{,}295$&$1{,}4031919$&$03$&$110$&$720\,000$&$57\ 59\ 58{,}319$&$433$&$78$&$318$\\
$430\,000$&$23\ 40{,}730$&$834$&$03$&$058$&$730\,000$&$58\ 5\ 21{,}615$&$352$&$78$&$250$\\
$440\,000$&$29\ 4{,}160$&$750$&$02$&$2{,}39005$&$740\,000$&$10\ 44{,}907$&$271$&$77$&$182$\\
\hline
$-450\,000$&$34\ 27{,}586$&$666$&$01$&$2{,}38951$&$-750\,000$&$16\ 8{,}194$&$190$&$76$&$113$\\
$460\,000$&$39\ 51{,}007$&$582$&$7{,}31400$&$897$&$760\,000$&$21\ 31{,}476$&$110$&$75$&$2{,}37044$\\
$470\,000$&$45\ 14{,}423$&$498$&$7{,}31399$&$843$&$770\,000$&$26\ 54{,}755$&$1{,}4029029$&$74$&$2{,}36974$\\
$480\,000$&$50\ 37{,}834$&$414$&$98$&$788$&$780\,000$&$32\ 18{,}028$&$1{,}4028949$&$73$&$904$\\
$490\,000$&$55\ 56\ 1{,}241$&$330$&$98$&$732$&$790\,000$&$37\ 41{,}297$&$869$&$73$&$833$\\
\hline
$-500\,000$&$56\ 1\ 24{,}643$&$1{,}4031246$&$7{,}31397$&$2{,}38676$&$-800\,000$&$58\ 43\ 4{,}562$&$1{,}4028788$&$7{,}31372$&$2{,}36762$\\
\end{tabular}\par\endgroup
\end{center}
[Dieser Tabelle liegt der Abplattungswerth $\frac1{302{,}68}$ zum Grunde. Die $x$ sind um $-26{,}264\,\mathrm m$ zu corrigiren, wenn für Göttingen $\varphi=51^\circ31'47''{,}85$ anstatt $51^\circ31'48''{,}70$ angenommen wird.]
\bigskip
\begin{center}
[Der Unterschied zwischen der Projection der geodätischen Linie\\und der ihre Endpunkte verbindenden Geraden bei der conformen Darstellung\\einer krummen Fläche in der Ebene.]\par\medskip
[16.]
\end{center}
Ein sehr fruchtbares Princip für die allgemeine Theorie der krummen Flächen ist folgendes.

Es werden die einzelnen Punkte der krummen Fläche durch zwei veränderliche Grössen $p$, $q$ auf welche Art man wolle [dargestellt]. Alle Punkte,
\clearpage
\noindent\mbox{}\hfill\textsc{Conforme Abbildung des Sphäroids in der Ebene.}\hfill163\par\medskip
\noindent für welche $q$ constant ist, bilden also auf der Fläche eine Linie, deren Element $\mathrm du=t\,\mathrm dp$ sei, wo $t$ Function von $p$ und $q$ sein wird.

Es werde nun indefinite nach dem Punkte der krummen Fläche, der durch $p$, $q$ bestimmt wird, eine kürzeste Linie, entweder von einem bestimmten Punkte aus oder senkrecht auf eine gegebene Linie gezogen, deren Länge $r$ also selbst Function von $p$ und $q$ sein wird. Ist nun $\varphi$ der Winkel, welchen das Element von $r$ mit dem Element $\mathrm du$ macht, so wird
\[
\frac{\partial r}{\partial p}=t\cos\varphi.
\]
Es werde nun eine kürzeste Linie in der krummen Fläche, bei der elementähnlichen Darstellung in der Ebene, durch die krumme Linie vorgestellt, deren Punkte durch $R$, Distanz vom Anfangspunkte, [und] $\theta$, Richtung, bestimmt werden. Das [reciproke] Vergrösserungsverhältniss sei $n^*$, d.~i. correspondirende Elemente in der Ebene und Fläche verhalten sich wie $1$ zu $n^*$.

Es sei ferner
\[
\begin{aligned}
n^*&=N+aR+bRR+cR^3+\ldots\\
\rlap{\hspace{-1.4em}\raisebox{.7ex}{.}}\log n^*&=\log N+\alpha R+\beta RR+\gamma R^3+\ldots,
\end{aligned}
\]
wo $a$, $b$, $c$, $\ldots$; $\alpha$, $\beta$, $\gamma$, $\ldots$ Functionen von $\theta$ bedeuten.

Man hat dann [$\mathrm dn^*=n^*\mathrm d\log n^*$ oder]
\[
(a+2bR+3cRR\ldots)=(N+aR+bRR\ldots)(\alpha+2\beta R+3\gamma RR\ldots)
\]
[und hieraus]
\[
\begin{aligned}
a&=N\alpha\\
2b&=2N\beta+a\alpha\\
3c&=3N\gamma+2a\beta+b\alpha
\end{aligned}
\]
\begin{center}etc.\end{center}
[oder]
\[
\begin{aligned}
a&=N\alpha\\
b&=N\beta+\tfrac12N\alpha\alpha\\
c&=N\gamma+N\alpha\beta+\tfrac16N\alpha^3
\end{aligned}
\]
\begin{center}etc.\end{center}
\vfill\hfill$21^*$\hspace*{2cm}\par
\clearpage
\noindent164\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\begingroup\small
Man hat nun nach obigem
\[
\begin{gathered}
\frac{\partial r}{\partial R}=n^*\cos\varphi\\
\frac{\partial r}{R\partial\theta}=-n^*\sin\varphi,\\
\left(\frac{\partial r}{\partial R}\right)^2+\left(\frac{\partial r}{R\partial\theta}\right)^2={n^*}^2;
\end{gathered}
\]
[ferner ist
\[
m\frac{\partial(\theta+\psi)}{\partial R}=n^*\sin\varphi,\qquad m\frac{\partial(\theta+\psi)}{R\partial\theta}=n^*\cos\varphi,
\]
wo $m\,\mathrm d(\theta+\psi)$ das Element der Curve constanter $r$ bedeutet; hieraus folgt
\[
\frac{\partial(\theta+\psi)}{\partial R}\cos\varphi-\frac{\partial(\theta+\psi)}{R\partial\theta}\sin\varphi=0
\]
oder]
\[
\frac{\partial(\theta+\psi)}{\partial R}.\frac{\partial r}{\partial R}+\frac{\partial(\theta+\psi)}{R\partial\theta}.\frac{\partial r}{R\partial\theta}=0.
\]
[$\psi$ und $\varphi$ bezeichnen die Winkel, die die Darstellung der geodätischen Linie in der Ebene mit $R$ im Anfangs- und im Endpunkte bildet.]

Man findet hieraus, wenn man
\[
\frac{\partial a}{\partial\theta}=a',\qquad\frac{\partial b}{\partial\theta}=b',\ \text{u. s. w.;}\qquad
\frac{\partial a'}{\partial\theta}=a'',\qquad\frac{\partial b'}{\partial\theta}=b'',\ \text{u. s. w.}
\]
setzt und bemerkt, dass $a''=-a$ [ist, weil $a$ die Form $C_1\cos\theta+C_2\sin\theta$ hat]:
\[
\begin{aligned}
r&=NR+\tfrac12aRR+\left(\tfrac13b-\frac{a'a'}{24N}\right)R^3+\left(\tfrac14c-\frac{a'b'}{24N}+\frac{aa'a'}{48NN}\right)R^4\ldots;\\
n^*\cos\varphi&=N+aR+\left(b-\frac{a'a'}{8N}\right)RR+\left(c-\frac{a'b'}{6N}+\frac{aa'a'}{12NN}\right)R^3\ldots\\
-n^*\sin\varphi&=\tfrac12a'R+\left(\tfrac13b'+\frac{aa'}{12N}\right)RR
+\left(\tfrac14c'+\frac{ab'}{24N}-\frac{a'b''}{24N}+\frac{{a'}^3}{48NN}-\frac{aaa'}{24NN}\right)R^3\ldots.
\end{aligned}
\]
Also
\[
\begin{aligned}
-\sin\varphi&=\frac{a'}{2N}R+\left(\frac{b'}{3N}-\frac{5aa'}{12NN}\right)RR\ldots\\
-\varphi&=\frac{a'}{2N}R+\left(\frac{b'}{3N}-\frac{5aa'}{12NN}\right)RR\ldots\\
&=\tfrac12\alpha'R+\left(\tfrac13\beta'-\tfrac1{12}\alpha\alpha'\right)RR\ldots.
\end{aligned}
\]
Es findet sich ferner aus obiger partieller Differentialgleichung
\[
\begin{aligned}
-\psi&=\frac{a'}{2N}R+\left(\frac{b'}{6N}-\frac{aa'}{12NN}\right)RR\ldots\\
&=\tfrac12\alpha'R+\left(\tfrac16\beta'+\tfrac1{12}\alpha\alpha'\right)RR\ldots.
\end{aligned}
\]
Es sei, wenn die Lage der Punkte in der Ebene durch $x$, $y$ ausgedrückt wird, wo $x=R\cos\theta$, $y=R\sin\theta$:
\par\endgroup
\clearpage
\noindent\mbox{}\hfill\textsc{Conforme Abbildung des Sphäroids in der Ebene.}\hfill165\par\medskip
\begingroup\small
\[
\log n^*=\log N-Ax-By-\tfrac12Cxx-Dxy-\tfrac12Eyy\ldots,
\]
so wird hienach:
\[
\begin{array}{rl@{\qquad}rl}
\alpha R&=-Ax-By&\alpha'R&=Ay-Bx\\
\beta RR&=-\tfrac12Cxx-Dxy-\tfrac12Eyy&\beta'RR&=(C-E)xy-D(xx-yy)\\
&\text{etc.}&&\text{etc.}
\end{array}
\]
\[
\begin{aligned}
\varphi&=+\tfrac12Bx+(\tfrac13D+\tfrac1{12}AB)(xx-yy)\\
&\qquad-\tfrac12Ay+(-\tfrac13C+\tfrac13E-\tfrac1{12}AA+\tfrac1{12}BB)xy\ldots\\
\psi&=+\tfrac12Bx+(\tfrac16D-\tfrac1{12}AB)(xx-yy)\\
&\qquad-\tfrac12Ay+(-\tfrac16C+\tfrac16E+\tfrac1{12}AA-\tfrac1{12}BB)xy\ldots;\\[5pt]
r&=N\left(R+\tfrac12\alpha RR+(\tfrac13\beta+\tfrac16\alpha\alpha-\tfrac1{24}\alpha'\alpha')R^3\ldots\right)\\
\log r&=\log NR+\tfrac12\alpha R+\left(\tfrac13\beta+\tfrac1{24}(\alpha\alpha-\alpha'\alpha')\right)RR\ldots\\
&=\log N^0R+\left(\tfrac1{12}\beta+\tfrac1{24}(\alpha\alpha-\alpha'\alpha')\right)RR\ldots\\
&=\log N^0R-\tfrac1{24}(C+BB-AA)xx\\
&\qquad\qquad-\tfrac1{12}(D-2AB)xy\\
&\qquad\qquad-\tfrac1{24}(E+AA-BB)yy
\end{aligned}
\]
\begin{center}etc.,\end{center}
wenn $N^0$ der Werth von $n^*$ für den Punkt in der Mitte der geraden Linie [also $\log N^0=\log N+\tfrac12\alpha R+\tfrac14\beta RR+\ldots$ ist].

Es sei nun
\[
\begin{aligned}
\mathopen{[}\log n=]\log\frac1{n^*}&=(e+e'x+e''xx+\ldots)(Y+y)^2\\
&\quad+(f+f'x+f''xx+\ldots)(Y+y)^4\\
&\quad+(g+g'x+g''xx+\ldots)(Y+y)^6
\end{aligned}
\]
\begin{center}etc.,\end{center}
indem die zweite Coordinate [im Anfangspunkt] $=Y$ [ist], so ist
\[
\begin{aligned}
-\log N&=eYY+fY^4+gY^6\ldots\\
A&=e'YY+f'Y^4+g'Y^6\ldots\\
B&=2eY+4fY^3+6gY^5\ldots\\
\tfrac12C&=e''YY+f''Y^4+g''Y^6\ldots\\
D&=2e'Y+4f'Y^3+6g'Y^5\ldots\\
\tfrac12E&=e+6fYY+15gY^4\ldots
\end{aligned}
\]
\begin{center}etc.\end{center}
\par\endgroup
\clearpage
\noindent166\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
Bei der Darstellung der Kugelfläche vom Halbmesser $h$ ist $n^*$ von $x$ unabhängig und
\[
\begin{aligned}
\frac1{n^*}&=1+\tfrac12\frac{(Y+y)^2}{hh}+\tfrac1{24}\frac{(Y+y)^4}{h^4}\ldots\\
\log\frac1{n^*}&=\tfrac12\frac{(Y+y)^2}{hh}-\tfrac1{12}\frac{(Y+y)^4}{h^4}\ldots.
\end{aligned}
\]
Also [ist]
\[
A=C=D=0
\]
[und]
\[
B=\frac{Y}{hh}-\tfrac13\frac{Y^3}{h^4}\ldots.
\]
Das Glied $\tfrac1{12}BBxy$ [in $\varphi$ und $\psi$] kann also nicht grösser als $\tfrac1{24}\frac{YY}{h^4}RR$ werden, also für $R=\lambda.100000\,\mathrm m$, $Y=\mu.400000\,\mathrm m$ [nicht grösser als] $\lambda\lambda.\mu\mu.0''{,}008$.

Die Glieder von $\varphi$ und $\psi$ werden [auch beim Sphäroid im Wesentlichen] durch die Formel $\tfrac12Bx-\tfrac12Ay$ erledigt, wenn man die Werthe von $B$ und $A$ resp. für die Punkte der geraden Linie nimmt, die um $\frac23$ und $\frac13$ ihrer Länge vom Anfangspunkt abstehen. Diese sind oben [Art.~15] mit hinlänglicher Genauigkeit angegeben.

[Sind $A_{\frac23}$, $B_{\frac23}$ und $A_{\frac13}$, $B_{\frac13}$ die eben bezeichneten Werthe von $A$ und $B$, so wird
\[
\begin{aligned}
\varphi&=\tfrac12B_{\frac23}.x-\tfrac12A_{\frac23}.y+\tfrac13(Dx-Cy)x+\tfrac1{12}(Ax+By)(Bx-Ay)\ldots\\
\psi&=\tfrac12B_{\frac13}.x-\tfrac12A_{\frac13}.y+\tfrac16(Dx-Cy)x+\tfrac1{12}(Ax+By)(-Bx+Ay)\ldots.]
\end{aligned}
\]
\begin{center}[17.]\end{center}
Die Generalisirung obiger Grundsätze führt auf folgende Behandlung.

Es seien $p$, $q$ zwei veränderliche Grössen, die die verschiedenen Punkte der krummen Fläche bestimmen. Die Länge der kürzesten Linie heisse $r$, die Richtung im Anfange werde durch $\psi$ bezeichnet; endlich sei $\int\rho\,\mathrm d\psi$ die Länge der Linie constanter $r$ und $\mathrm ds$ [das] Element einer Linie auf der krummen Fläche, welches allgemein durch $\sqrt{(A\,\mathrm dp^2+2B\,\mathrm dp\mathrm dq+C\,\mathrm dq^2)}$ ausgedrückt werde.

Man setze
\[
\begin{aligned}
\mathrm dr&=g\,\mathrm dp+h\,\mathrm dq\\
\rho\,\mathrm d\psi&=G\,\mathrm dp+H\,\mathrm dq.
\end{aligned}
\]
\clearpage
\noindent\mbox{}\hfill\textsc{Conforme Abbildung des Sphäroids in der Ebene.}\hfill167\par\medskip
Hieraus [folgt]:
\[
\begin{aligned}
gg+GG&=A\\
gh+GH&=B\\
hh+HH&=C,
\end{aligned}
\]
also [wird]
\[
(A-gg)(C-hh)=(B-gh)^2
\]
[oder]
\[
\begin{array}{r@{\quad}l}
\mathrm I.&\begin{aligned}[t]
AC-BB&=Ahh-2Bgh+Cgg\\
&\left[=A\left(\frac{\partial r}{\partial q}\right)^2-2B\frac{\partial r}{\partial p}\frac{\partial r}{\partial q}+C\left(\frac{\partial r}{\partial p}\right)^2.\right.
\end{aligned}
\end{array}
\]
Ferner ist]
\[
\begin{aligned}
Ah-Bg&=G(Gh-Hg)\\
Bh-Cg&=H(Gh-Hg),
\end{aligned}
\]
also
\[
\frac G\rho(Cg-Bh)+\frac H\rho(Ah-Bg)=0,
\]
d.~i.
\[
\begin{array}{r@{\qquad}l}
\mathrm{II}.&\displaystyle\frac{\partial\psi}{\partial p}(Cg-Bh)+\frac{\partial\psi}{\partial q}(Ah-Bg)=0.
\end{array}
\]
Sind die Winkel, welche die Linien constanter $p$ oder $q$ mit den Linien constanter $\psi$ machen, respective $\mathrm M$, $\mathrm N$, so ist
\[
\begin{array}{rl@{\qquad}rl}
g&=\cos\mathrm N\sqrt A&[G&=\sin\mathrm N\sqrt A\\
h&=\cos\mathrm M\sqrt C&H&=\sin\mathrm M\sqrt C;
\end{array}
\]
\rlap{\hspace{1.2em}\raisebox{-1.1ex}{.}}mithin]
\[
B=\cos(\mathrm M-\mathrm N)\sqrt{AC}.
\]
Wenn z.~B.
\[
\begin{array}{rl@{\qquad}rl}
p&=R&x&=R\cos\theta\\
q&=\theta&y&=R\sin\theta\\
&&z&=1+tRR+uR^3\ldots
\end{array}
\]
ist, wo $t$, $u$ Functionen von $\theta$ sind, [so wird]
\[
\mathrm ds=\sqrt{\{\mathrm dR^2+RR\,\mathrm d\theta^2+\mathrm dz^2\}},
\]
und
\[
A=1+\left(\frac{\partial z}{\partial R}\right)^2,\qquad
B=\frac{\partial z}{\partial R}.\frac{\partial z}{\partial\theta},\qquad
C=RR+\left(\frac{\partial z}{\partial\theta}\right)^2.
\]
[Nach Gleichung I wird alsdann, wenn $t'$, $u'$, $\ldots$ die Ableitungen von $t$, $u$, $\ldots$ nach $\theta$ sind:
\clearpage
\noindent168\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\begingroup\small
\[
\begin{aligned}
&(1+t't'RR+2t'u'R^3\ldots)\left(\frac{\partial r}{\partial R}\right)^2
+(1+4ttRR+12tuR^3\ldots)\left(\frac{\partial r}{R\partial\theta}\right)^2\\
&\qquad-2(2tt'RR+(2tu'+3ut')R^3\ldots)\frac{\partial r}{\partial R}.\frac{\partial r}{R\partial\theta}\\
&\quad=1+(4tt+t't')RR+(12tu+2t'u')R^3\ldots,
\end{aligned}
\]
woraus sich ergibt:]
\[
r=R\qquad\ast\qquad+\tfrac23ttR^3+\tfrac32tuR^4\ldots.
\]
[Die Gleichung II gibt hiemit:
\[
\begin{aligned}
&(1+(2tt+t't')RR+(6tu+2t'u')R^3\ldots)\frac{\partial\psi}{\partial R}\\
&+(-\tfrac23tt'RR-(\tfrac12tu'+\tfrac32ut')R^3\ldots)\frac{\partial\psi}{R\partial\theta}=0,
\end{aligned}
\]
folglich wird:
\[
\psi=\theta+\tfrac13tt'RR+(\tfrac12ut'+\tfrac16tu')R^3\ldots.]
\]
\bigskip
\begin{center}
Zur Transformation der Coordinaten.\par\medskip
[18.]
\end{center}
Die Grundgleichung ist
\[
\mathrm f(x+iy+\omega)-\tfrac12\mathrm f(x+iy)+\tfrac12\mathrm f(x-iy)=\mathrm f(x+\Omega).
\]
Wir schreiben
\[
\begin{aligned}
\mathrm f'(x)&=a\\
\mathrm f''(x)&=b\\
\mathrm f'''(x)&=c\\
\mathrm f^{\mathrm{IV}}(x)&=d
\end{aligned}
\]
\begin{center}etc.\end{center}
[Dann wird]
\[
\begin{aligned}
&\mathrm f(x)+a\omega+\tfrac12b(\omega\omega+2iy\omega-yy)+\tfrac16c(\omega^3+3iy\omega\omega-3yy\omega)\\
&\qquad+\tfrac1{24}d(\omega^4+4iy\omega^3-6yy\omega\omega-4iy^3\omega+y^4)\ldots\\
&\quad=\mathrm f(x)+a\Omega+\tfrac12b\Omega\Omega+\tfrac16c\Omega^3+\tfrac1{24}d\Omega^4\ldots
\end{aligned}
\]
[und hieraus]
\par\endgroup
\clearpage
\noindent\mbox{}\hfill\textsc{Conforme Abbildung des Sphäroids in der Ebene.}\hfill169\par\medskip
\begingroup\small
\[
\begin{aligned}
x+\Omega&=x-\frac b{2a}yy+\left(\frac d{24a}\mathbin{\overset{\scriptscriptstyle .}{-}}\frac{b^3}{8a^3}\right)y^4\ldots\\
&\quad+\omega\left\{1+\frac ba.iy-\left(\frac c{2a}-\frac{bb}{2aa}\right)yy-\left(\frac d{6a}-\frac{b^3}{2a^3}\right)iy^3\ldots\right\}\\
&\quad+\omega\omega\left\{\left(\frac c{2a}-\frac{bb}{aa}\right)iy-\left(\frac d{4a}-\frac{3bc}{4aa}\right)yy\ldots\right\}\\
&\quad+\omega^3\left\{\left(\frac d{6a}-\frac{bc}{aa}+\frac{b^3}{a^3}\right)iy\ldots\right\}
\end{aligned}
\]
\begin{center}etc.\end{center}
\bigskip
\begin{center}[19.]\end{center}
Die Entwickelung beruht auf folgender Aufgabe.

Wenn
\[
u-Auu-Bu^3-Cu^4-Du^5-\ldots=p+Aq+Br+Cs+Dt+\ldots,
\]
[wo $p$ von derselben Ordnung wie $u$, $q$ von der Ordnung $uu$, u.~s.~w. ist,] so wird:
\[
\begin{aligned}
u&=p+A(pp+q)+AA(2p^3+2pq)+A^3(5p^4+6ppq+qq)\\
&\qquad\qquad+B(\ p^3+r)\qquad+AB(5p^4+3ppq+2pr)\\
&\qquad\qquad\qquad\qquad\qquad+C(\ p^4+s)\\
&\quad+\phantom{AA}A^4(14p^5+20p^3q+6pqq)\\
&\quad+AAB(21p^5+20p^3q+6ppr+3pqq+2qr)\\
&\quad+\phantom{A}AC(\ 6p^5+\ 4p^3q+2ps)\\
&\quad+\phantom{A}BB(\ 3p^5+3ppr)\\
&\quad+\phantom{AA}D(\ p^5+t)
\end{aligned}
\]
\begin{center}etc.\end{center}
Allgemein
\[
u=\sum A^\alpha B^\beta C^\gamma\ldots p^\pi q^\chi r^\rho s^\sigma\ldots.
\frac{\Pi(\alpha+\beta+\gamma+\ldots+\pi+\chi+\rho+\sigma+\ldots-1)}{\Pi(\alpha-\chi).\Pi(\beta-\rho).\Pi(\gamma-\sigma)\ldots\Pi\pi.\Pi\chi.\Pi\rho.\Pi\sigma\ldots},
\]
wo
\[
\alpha,\ \beta,\ \gamma,\ \ldots,\ \pi,\ \chi,\ \rho,\ \sigma,\ \ldots,\ \alpha-\chi,\ \beta-\rho,\ \gamma-\sigma,\ \ldots
\]
ganze nicht negative Zahlen sein müssen und
\[
1+\alpha+2\beta+3\gamma+\ldots=\pi+2\chi+3\rho+4\sigma+\ldots
\]
[ist].
\par\endgroup
\vfill\noindent{\footnotesize IX.}\hfill22\hspace*{2cm}\par
\clearpage
\noindent170\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
Man hat nun
\[
u=\Omega
\]
[und]
\[
\begin{aligned}
\rlap{\hspace{-1.3em}.}p&=-z+(\omega+z)=\omega\\
q&=\phantom{z^3}-(\omega+z)^2\\
r&=z^3-(\omega+z)^3\\
s&=\phantom{z^3}-(\omega+z)^4\\
t&=z^5-(\omega+z)^5
\end{aligned}
\]
\begin{center}etc.\end{center}
\llap{\raisebox{-.4ex}{.}\,}[zu setzen]. Also
\begingroup\small
\[
\begin{aligned}
\Omega&=\omega-A(2\omega z+zz)-AA(4\omega\omega z+2\omega zz)\\
&\qquad\qquad\qquad\qquad-B(3\omega\omega z+3\omega zz)\\[5pt]
&\quad-A^3(\ 8\omega^3z\qquad\ast\qquad-4\omega z^3-z^4)\\
&\quad-AB(12\omega^3z+9\omega\omega zz\qquad\ast\qquad\ast\ )\\
&\quad-C(\ 4\omega^3z+6\omega\omega zz+4\omega z^3+z^4)\\[5pt]
&\qquad\qquad-A^4(16\omega^4z-16\omega^3zz-24\omega\omega z^3-6\omega z^4)\\
&\qquad\qquad-AAB(36\omega^4z\qquad\ast\qquad-30\omega\omega z^3-9\omega z^4)\\
&\qquad\qquad-AC(16\omega^4z+16\omega^3zz+8\omega\omega z^3+2\omega z^4)\\
&\qquad\qquad-BB(\ 9\omega^4z+9\omega^3zz\qquad\ast\qquad\ast\ )\\
&\qquad\qquad-D(\ 5\omega^4z+10\omega^3zz+10\omega\omega z^3+5\omega z^4)
\end{aligned}
\]
\begin{center}etc.\end{center}
\par\endgroup
Zur Übertragung in die vorigen Zeichen [Art.~18] braucht nun nur noch gesetzt zu werden:
\[
\begin{aligned}
z&=iy\\[5pt]
A&=-\frac b{2a}\\[5pt]
B&=-\frac c{6a}\\[5pt]
C&=-\frac d{24a}\\[5pt]
D&=-\frac e{120a}
\end{aligned}
\]
\begin{center}etc.\end{center}
\clearpage
\noindent\mbox{}\hfill\textsc{Conforme Abbildung des Sphäroids in der Ebene.}\hfill171\par\medskip
\begin{center}[20.]\end{center}
Auf der Kugel [vom Radius $1$ ist nach S.~144, wenn $x$ von einem beliebigen Anfangspunkte an nach Süden positiv gezählt wird,
\[
\frac{\mathrm d\varphi}{\mathrm dx}=-1,\qquad\mathrm f'(x)=-\frac1{\cos\varphi};
\]
setzt man
\[
\sin\varphi=s,\qquad\cos\varphi=c,]\qquad\operatorname{tang}\varphi=t,
\]
[so wird mithin
\begingroup\small
\[
\begin{array}{ll@{\quad}l}
\displaystyle\rlap{\hspace{-.3em}\raisebox{1.2ex}{.}}\mathrm f''(x)=+\frac{s}{cc}&\text{und daher}&A=+\tfrac12t\\[6pt]
\displaystyle\mathrm f'''(x)=-\frac{1+ss}{c^3}&&B=-\tfrac16(1+2tt)\\[6pt]
\displaystyle\mathrm f^{\mathrm{IV}}(x)=+\frac{5s+s^3}{c^4}&&C=+\tfrac1{24}(5t+6t^3)\\[6pt]
\displaystyle\mathrm f^{\mathrm V}(x)=-\frac{5+18ss+s^4}{c^5}&&D=-\tfrac1{120}(5+28tt+24t^4)\\[6pt]
\displaystyle\mathrm f^{\mathrm{VI}}(x)=+\frac{61s+58s^3+s^5}{c^6}&&E=+\tfrac1{720}(61t+180t^3+120t^5)\\[6pt]
\displaystyle\mathrm f^{\mathrm{VII}}(x)=-\frac{61+479ss+179s^4+s^6}{c^7}\Big]&&F=-\tfrac1{5040}(61+662tt+1320t^4+720t^6)
\end{array}
\]
\begin{center}etc.;\end{center}
\par\endgroup
[folglich nach Art.~19 oder 20:]
\begingroup\footnotesize
\[
\begin{aligned}
x+\Omega&=x+\tfrac12tyy-(\tfrac5{24}t+\tfrac18t^3)y^4\ldots\\
&\quad+\omega\left\{1-\tfrac12(1+tt)yy+(\tfrac5{24}+\tfrac7{12}tt+\tfrac38t^4)y^4\ldots-i\left(ty-(\tfrac56t+\tfrac12t^3)y^3\ldots\right)\right\}\\
&\quad+\omega\omega\left\{\tfrac12tyy\ldots+i\left(\tfrac12y-(\tfrac5{12}+\tfrac14tt)y^3\ldots\right)\right\}\\
&\quad+\omega^3\left\{-(\tfrac16-\tfrac13tt)yy\ldots+i(\tfrac16ty\ldots)\right\}\\
&\quad+\omega^4\left\{\ldots-i(\tfrac1{24}y\ldots)\right\}
\end{aligned}
\]
\begin{center}etc.\end{center}
\par\endgroup
\bigskip
\begin{center}
[Reihen zwischen $\varphi$, $\psi$ und $\omega$.]\par\medskip
[21.]
\end{center}
[Zur numerischen Berechnung von $\varphi$ aus $x$, Art.~1, oder $X$ aus $\Phi$, Art.~13, dienen die nachfolgenden Gleichungen zwischen $\varphi$ und $\psi$.

Die Länge des elliptischen Meridianbogens, dessen halbe grosse Axe $a$ und dessen Excentricität $e$ ist, vom Äquator bis zur Breite $\varphi$ sei $x$, dann ist:]
\vfill\hfill$22^*$\hspace*{2cm}\par
\endgroup

\par\clearpage
\noindent172\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\[
\begin{aligned}
\frac{x}{a}={}&\varphi\left\{1-\frac1{2.2}ee-\frac{1.3}{2.2.4.4}e^4-\frac{1.3.3.5}{2.2.4.4.6.6}e^6-\ldots\right\}\\
&-\frac{1.3}{2.4}.ee\sin2\varphi\left\{1+\frac{1.3}{2.6}ee+\frac{1.3.3.5}{2.4.6.8}e^4+\frac{1.3.5.3.5.7}{2.4.6.6.8.10}e^6+\ldots\right\}\\
&+\frac{1.3.3.5}{2.4.6.8}.\tfrac12e^4\sin4\varphi\left\{1+\frac{3.5}{2.10}ee+\frac{3.3.5.5.7}{2.4.10.12}e^4+\frac{3.5.7.5.7.9}{2.4.6.10.12.14}e^6+\ldots\right\}\\
&-\frac{1.3.3.5.5.7}{2.4.6.8.10.12}.\tfrac13e^6\sin6\varphi\left\{1+\frac{5.7}{2.14}ee+\frac{5.7.7.9}{2.4.14.16}e^4+\frac{5.7.9.7.9.11}{2.4.6.14.16.18}e^6+\ldots\right\}
\end{aligned}
\]
{\centering etc.\par}
[oder]
\[
\begin{aligned}
&\frac{x}{a}\left\{1+\tfrac14ee+\tfrac7{64}e^4+\tfrac{15}{256}e^6+\tfrac{579}{16384}e^8+\ldots\right\}\\
&\qquad=\varphi-ee\sin2\varphi\left\{\tfrac38+\tfrac3{16}ee+\tfrac{111}{1024}e^4+[\tfrac{141}{2048}e^6+]\ldots\right\}\\
&\qquad\quad+e^4\sin4\varphi\left\{\tfrac{15}{256}+\tfrac{15}{256}ee+[\tfrac{405}{8192}e^4+]\ldots\right\}\\
&\qquad\quad-e^6\sin6\varphi\left\{\tfrac{35}{3072}+[\tfrac{35}{2048}ee+]\ldots\right\}\\
&\qquad\quad[+e^8\sin8\varphi\left\{\tfrac{315}{131072}+\ldots\right\}
\end{aligned}
\]
{\centering etc.]\par}
[Es sei nun \(\psi\) die Breite auf einer Kugel, deren Meridianquadrant dieselbe Länge wie der Meridianquadrant des Sphäroids hat, nämlich \(10\,000\,000\) Meter. Die Meridianbögen zwischen dem Äquator und den Breiten \(\varphi\) und \(\psi\) auf dem Sphäroid und auf der Kugel sollen ferner von gleicher Länge sein. Alsdann ist
\[
\psi=\frac{x\pi}{20\,000\,000}=\frac{x}{a}\left(1+\tfrac14ee+\tfrac7{64}e^4+\tfrac{15}{256}e^6+\ldots\right).
\]
Mit dem Abplattungswerth \(\frac1{302{,}68}\), \(\log ee=7{,}819\,3287\), ergibt sich daher:]
\[
\begin{array}{@{}r@{\;}r@{\;}l@{\quad}l@{\;}r@{}}
\psi=\varphi-&511''{,}94191&\sin2\varphi&\log\,.\,.\,.\,.&2{,}709\,2207\\
+&0{,}52942&\sin4\varphi&&9{,}723\,80\\
-&0{,}00068&\sin6\varphi&&6{,}833\,33
\end{array}
\]
{\centering etc.\par}
Für \(\varphi\) [Göttingen] \(=51^\circ\,31'\,48''{,}7\) wird [hienach] \(\psi=51^\circ\,23'\,29''{,}768\,245\).
[Benutzt man den Abplattungswerth \(\frac1{302{,}78}\), \(\log ee=7{,}819\,1850\), so erhält man:]
\[
\begin{array}{@{}r@{\;}r@{\;}l@{\quad}l@{\;}r@{}}
\psi=\varphi-&511''{,}772\,0192&\sin2\varphi&\log\,.\,.\,.\,.&2{,}70907\,65375\\
+&0{,}529\,0745&\sin4\varphi&&9{,}72351\,68\\
-&0{,}000\,6807&\sin6\varphi&&6{,}83295\\
+&0{,}000\,0009&\sin8\varphi&&3{,}97197
\end{array}
\]
{\centering etc.\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill173\par\medskip
{\centering [22.]\par}
Wenn
\[\alpha=\beta-A\sin2\beta-B\sin4\beta-C\sin6\beta-D\sin8\beta\ldots\]
\noindent ist [worin \(A\) von der Ordnung \(ee\), \(B\) von der Ordnung \(e^4\), \(C\) von der Ordnung \(e^6\), \(D\) von der Ordnung \(e^8\), so ist bis einschliesslich der achten Ordnung:]
\[
\begin{aligned}
\beta={}&\alpha+\sin2\alpha(A-AB-\tfrac12A^3)\\
&+\sin4\alpha(B+AA-2AC-4AAB-\tfrac43A^4)\\
&+\sin6\alpha(C+3AB+\tfrac32A^3)\\
&+\sin8\alpha(D+2BB+4AC+8AAB+\tfrac83A^4).
\end{aligned}
\]
[Die Umkehrung der Reihe]
\[
\begin{aligned}
\psi={}&\varphi-\sin2\varphi(\tfrac38ee+\tfrac3{16}e^4+\tfrac{111}{1024}e^6+\tfrac{141}{2048}e^8\ldots)\\
&+\sin4\varphi(\tfrac{15}{256}e^4+\tfrac{15}{256}e^6+\tfrac{405}{8192}e^8\ldots)\\
&-\sin6\varphi(\tfrac{35}{3072}e^6+\tfrac{35}{2048}e^8\ldots)\\
&+\sin8\varphi(\tfrac{315}{131072}e^8\ldots)-\text{etc.}
\end{aligned}
\]
[ist hienach]
\[
\begin{aligned}
\varphi={}&\psi+\sin2\psi(\tfrac38ee+\tfrac3{16}e^4+\tfrac{213}{2048}e^6+\tfrac{255}{4096}e^8\ldots)\\
&+\sin4\psi(\tfrac{21}{256}e^4+\tfrac{21}{256}e^6+\tfrac{533}{8192}e^8\ldots)\\
&+\sin6\psi(\tfrac{151}{6144}e^6+\tfrac{151}{4096}e^8\ldots)\\
&+\sin8\psi(\tfrac{1097}{131072}e^8\ldots)+\text{etc.}
\end{aligned}
\]
[Da der Meridianquadrant \(=10\,000\,000\) Meter sein soll, so ist \(1\) Meter des Kugelmeridians \(=\frac{60.60.90}{10\,000\,000}\) Secunden \(=0''{,}0324\). Entspricht \(\psi_0\) dem Anfangspunkt der Coordinaten, so entspricht mithin der Abscisse \(x\), wenn \(x\) nach Süden positiv ist, die geographische Breite
\[\psi=\psi_0-0''{,}0324\,x.\]
Für die Abplattung \(\frac1{302{,}68}\) ist:]
\[
\begin{array}{@{}r@{\;}r@{\;}l@{\quad}l@{\;}r@{}}
\varphi=\psi+&511''{,}94157&\sin2\psi&\log\,.\,.\,.&2{,}709\,2204\\
+&0{,}74092&\sin4\psi&&9{,}869\,77\\
+&0{,}00147&\sin6\psi&&7{,}167\,21
\end{array}
\]
{\centering etc.\par}

\par\clearpage
\noindent174\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
{\centering [23.]\par}
Es finde zwischen der wahren Polhöhe \(\varphi\) und der fingirten \(\omega\) folgende Relation statt
\[
\frac{\mathrm d\omega}{\cos\omega}=\frac{\mathrm d\varphi}{\cos\varphi}.\frac{1-ee}{1-ee\sin\varphi^2},
\]
\noindent woraus,
\[\sin\varphi=x,\qquad\sin\omega=y\]
\noindent gesetzt, folgt:
\[
\frac{\mathrm dy}{(1-ee)(1-yy)}=\frac{\mathrm dx}{(1-eexx)(1-xx)},
\]
\noindent also, wenn \(x\) und \(y\) zugleich verschwinden sollen,
\[
\begin{aligned}
&y+\tfrac13y^3+\tfrac15y^5+\tfrac17y^7+\tfrac19y^9\ldots\\
&\qquad=(1-ee)x+\tfrac13(1-e^4)x^3+\tfrac15(1-e^6)x^5+\tfrac17(1-e^8)x^7+\tfrac19(1-e^{10})x^9\ldots\\
&\qquad=z.
\end{aligned}
\]
Hieraus [ergibt sich] durch Umkehrung
\[
\begin{aligned}
x={}&\frac{z}{1-ee}-\frac{1+ee}{3}\left(\frac{z}{1-ee}\right)^3+\frac{2+7ee+2e^4}{15}\left(\frac{z}{1-ee}\right)^5\\
&-\frac{17+129ee+129e^4+17e^6}{315}\left(\frac{z}{1-ee}\right)^7\\
&+\frac{62+824ee+1776e^4+824e^6+62e^8}{2835}\left(\frac{z}{1-ee}\right)^9
\end{aligned}
\]
{\centering etc.\par}
Durch Substitution des Werthes von \(z\) folgt hieraus
\[
\begin{aligned}
x={}&\frac{y}{1-ee}-\frac{(3-ee)ee}{3}\left(\frac{y}{1-ee}\right)^3+\frac{(25-17ee+3e^4)e^4}{15}\left(\frac{y}{1-ee}\right)^5\\
&-\frac{(1008-1039ee+368e^4-45e^6)e^6}{315}\left(\frac{y}{1-ee}\right)^7\\
&+\frac{(18621-25758ee+13708e^4-3338e^6+315e^8)e^8}{2835}\left(\frac{y}{1-ee}\right)^9
\end{aligned}
\]
{\centering etc.\par}
Setzt man
\[\frac{ee}{1-ee}=\delta,\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill175\par\medskip
\noindent so verwandelt sich dieser Ausdruck in folgenden:
\[
\begin{aligned}
x=(1+\delta)\biggl\{y&-\frac{3\delta+2\delta\delta}{3}y^3+\frac{25\delta\delta+33\delta^3+11\delta^4}{15}y^5\\
&-\frac{1008\delta^3+1985\delta^4+1314\delta^5+292\delta^6}{315}y^7\\
&+\frac{18621\delta^4+48726\delta^5+48160\delta^6+21288\delta^7+3548\delta^8}{2835}y^9\text{ etc.}\biggr\}.
\end{aligned}
\]
Hieraus folgt ferner
\[
\begin{aligned}
xx=(1+\delta)^2\biggl\{yy&-\frac{6\delta+4\delta\delta}{3}y^4+\frac{195\delta\delta+258\delta^3+86\delta^4}{45}y^6\\
&-\frac{3066\delta^3+6056\delta^4+4014\delta^5+892\delta^6}{315}y^8\\
&+\frac{316305\delta^4+830340\delta^5+822217\delta^6+363738\delta^7+60623\delta^8}{14175}y^{10}\text{ etc.}\biggr\}
\end{aligned}
\]
[und, indem man den daraus sich ergebenden Ausdruck für \(1-xx\) noch mit \((1-yy)(1+yy+y^4+y^6+\ldots)\) multiplicirt,]
\[
\begin{aligned}
1-xx=(1-yy)\biggl\{1&-(2\delta+\delta\delta)yy+\frac{13\delta\delta+14\delta^3+4\delta^4}{3}y^4\\
&-\frac{438\delta^3+737\delta^4+430\delta^5+86\delta^6}{45}y^6\\
&+\frac{7029\delta^4+16182\delta^5+14374\delta^6+5798\delta^7+892\delta^8}{315}y^8\text{ etc.}\biggr\}.
\end{aligned}
\]
Hieraus ferner
\[
\begin{aligned}
\sqrt{\frac{1-xx}{1-yy}}=\frac{\cos\varphi}{\cos\omega}={}&1-\frac{2\delta+\delta\delta}{2}yy+\frac{40\delta\delta+44\delta^3+13\delta^4}{24}y^4\\
&-\frac{2304\delta^3+3976\delta^4+2390\delta^5+493\delta^6}{720}y^6
\end{aligned}
\]
{\centering etc.\par}
Da nun
\[
\begin{aligned}
\frac{1-ee\sin\varphi^2}{1-ee}=1+\delta\cos\varphi^2=[(1+\delta)-\delta xx={}]\,(1+\delta)\biggl\{1&-(\delta+\delta\delta)yy+\frac{6\delta\delta+10\delta^3+4\delta^4}{3}y^4\\
&-\frac{195\delta^3+453\delta^4+344\delta^5+86\delta^6}{45}y^6\text{ etc.}\biggr\},
\end{aligned}
\]
\noindent so wird
\[
\begin{aligned}
\frac{\mathrm d\varphi}{\mathrm d\omega}=(1+\delta)\biggl\{1&-\frac{4\delta+3\delta\delta}{2}yy+\frac{112\delta\delta+160\delta^3+57\delta^4}{24}y^4\\
&-\frac{8064\delta^3+16864\delta^4+11764\delta^5+2739\delta^6}{720}y^6\text{ etc.}\biggr\}.
\end{aligned}
\]
Hienach gibt die Integration
\[ [\varphi=\omega+c_1\sin\omega\cos\omega+c_2\sin\omega^3\cos\omega+c_3\sin\omega^5\cos\omega\ldots,\]

\par\clearpage
\noindent176\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\noindent also wird,] da
\[
\begin{gathered}
\mathrm d(\sin\omega\cos\omega)=(1-2yy)\mathrm d\omega,\qquad
\mathrm d(\sin\omega^3\cos\omega)=(3yy-4y^4)\mathrm d\omega,\\
\mathrm d(\sin\omega^5\cos\omega)=(5y^4-6y^6)\mathrm d\omega,\text{ etc.}
\end{gathered}
\]
\noindent ist,
\[
[\frac{\mathrm d\varphi}{\mathrm d\omega}=1+c_1+(-2c_1+3c_2)yy+(-4c_2+5c_3)y^3+(-6c_3+7c_4)y^4\ldots.
\]
Die Vergleichung mit dem vorigen Ausdruck für \(\frac{\mathrm d\varphi}{\mathrm d\omega}\) liefert die Werthe der Coefficienten \(c_1,c_2,c_3,\ldots\) und damit]
\[
\begin{aligned}
\varphi={}&\omega+\delta\sin\omega\cos\omega-\frac{7\delta\delta+3\delta^3}{6}\sin\omega^3\cos\omega\\
&+\frac{224\delta^3+217\delta^4+57\delta^5}{120}\sin\omega^5\cos\omega\\
&-\frac{17116\delta^4+26576\delta^5+14503\delta^6+2739\delta^7}{5040}\sin\omega^7\cos\omega
\end{aligned}
\]
{\centering etc.\par}
\bigskip
{\centering [24.]\par}
Leichter ist die umgekehrte Aufgabe, [\(\omega\) aus der Gleichung
\[
\frac{\mathrm d\omega}{\mathrm d\varphi}=\sqrt{\frac{1-yy}{1-xx}}.\frac{1-ee}{1-eexx}
\]
\noindent abzuleiten,] wo das Resultat folgendes ist:
\[
\begin{aligned}
\omega={}&\varphi-ee\sin\varphi\cos\varphi-\frac{5e^4-e^6}{6}\sin\varphi^3\cos\varphi\\
&-\frac{104e^6-45e^8+5e^{10}}{120}\sin\varphi^5\cos\varphi
-\frac{4948e^8[-3360e^{10}+777e^{12}-61e^{14}]}{5040}\sin\varphi^7\cos\varphi
\end{aligned}
\]
{\centering etc.\par}
Ferner wird, wenn \(\psi\) dem Bogen proportional ist, dieser \(=K\psi\), [wo]
\[K=a(1-\tfrac14ee-\tfrac3{64}e^4-\tfrac5{256}e^6-\tfrac{175}{16384}e^8\ldots),\]
[und nach Art.~22]
\[
\begin{aligned}
\psi={}&\varphi-\sin\varphi\cos\varphi(\tfrac34ee+\tfrac9{64}e^4+\tfrac{13}{256}e^6+\tfrac{381}{16384}e^8\ldots)\\
&-\sin\varphi^3\cos\varphi(\tfrac{15}{32}e^4+\tfrac5{48}e^6+\tfrac{335}{8192}e^8\ldots)\\
&-\sin\varphi^5\cos\varphi(\tfrac{35}{96}e^6+\tfrac{175}{2048}e^8\ldots)\\
&-\sin\varphi^7\cos\varphi(\tfrac{315}{1024}e^8\ldots)
\end{aligned}
\]
{\centering etc.;\par}
[folglich hat man zunächst:]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill177\par\medskip
\[
\begin{aligned}
\psi={}&\omega+\sin\varphi\cos\varphi(\tfrac14ee-\tfrac9{64}e^4-\tfrac{15}{256}e^6-\tfrac{381}{16384}e^8\ldots)\\
&+\sin\varphi^3\cos\varphi(\tfrac{35}{96}e^4-\tfrac{13}{48}e^6-\tfrac{335}{8192}e^8\ldots)\\
&+\sin\varphi^5\cos\varphi(\tfrac{211}{480}e^6-\tfrac{913}{2048}e^8\ldots)\\
&+\sin\varphi^7\cos\varphi(\tfrac{217447}{322560}e^8\ldots)
\end{aligned}
\]
{\centering etc.\par}
Hier ist zureichend, [nach S.~174 und 175] zu setzen:
\[
\begin{aligned}
\mathopen{[}x={}]\sin\varphi={}&\sin\omega\left\{(1+ee+e^4+e^6)-\frac{3ee+8e^4+15e^6}{3}yy+\frac{25e^4+108e^6}{15}y^4-\frac{16e^6}{5}y^6\right\}\\
\cos\varphi={}&\cos\omega\left\{1-\frac{2ee+3e^4+4e^6}{2}yy+\frac{10e^4+31e^6}{6}y^4-\frac{16e^6}{5}y^6\right\},
\end{aligned}
\]
[also]
\[
\begin{aligned}
\sin\varphi\cos\varphi=\sin\omega\cos\omega\biggl\{1+ee+e^4+e^6&-\frac{12ee+31e^4+57e^6}{6}yy\\
&+\frac{65e^4+273e^6}{15}y^4-\frac{146}{15}e^6y^6\biggr\}
\end{aligned}
\]
\[
\begin{aligned}
\sin\varphi^3\cos\varphi&=\sin\omega^3\cos\omega\biggl\{1+3ee+6e^4-\biggl[\frac{8ee+37e^4}{2}yy+\frac{38}{3}e^4y^4\biggr\}\\
\sin\varphi^5\cos\varphi&=\sin\omega^5\cos\omega\{1+5ee-6eeyy\}\\
\sin\varphi^7\cos\varphi&=\sin\omega^7\cos\omega.
\end{aligned}
\]
Damit wird:
\[
\begin{aligned}
\psi={}&\omega+\sin\omega\cos\omega(\tfrac14ee+\tfrac7{64}e^4+\tfrac{15}{256}e^6+\tfrac{579}{16384}e^8\ldots)\\
&-\sin\omega^3\cos\omega(\tfrac{13}{96}e^4+\tfrac3{16}e^6+\tfrac{1743}{8192}e^8\ldots)\\
&+\sin\omega^5\cos\omega(\tfrac{61}{480}e^6+\tfrac{10111}{30720}e^8\ldots)\\
&-\sin\omega^7\cos\omega(\tfrac{49561}{322560}e^8\ldots)
\end{aligned}
\]
{\centering etc.\par}
oder]
\[
\begin{aligned}
\psi={}&\omega+\sin2\omega(\tfrac18ee+\tfrac1{48}e^4+\tfrac7{3072}e^6-\tfrac{83}{92160}e^8\ldots)\\
&+\sin4\omega(\tfrac{13}{768}e^4+\tfrac{29}{3840}e^6+\tfrac{833}{368640}e^8\ldots)\\
&+\sin6\omega(\tfrac{61}{15360}e^6+\tfrac{221}{71680}e^8\ldots)\\
&+\sin8\omega(\tfrac{49561}{41287680}e^8\ldots)
\end{aligned}
\]
{\centering etc.\par}
[Aus der Schlussformel des Art.~23 erhält man]
\par\noindent{\small IX.}\hfill{\small23}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent178\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\[
\begin{aligned}
\varphi={}&\omega+\sin2\omega(\tfrac12\delta-\tfrac7{24}\delta\delta+\tfrac16\delta^3-\tfrac4{45}\delta^4\ldots)\\
&+\sin4\omega(\tfrac7{48}\delta\delta-\tfrac{41}{240}\delta^3+\tfrac{335}{2304}\delta^4\ldots)\\
&+\sin6\omega(\tfrac7{120}\delta^3-\tfrac{23}{224}\delta^4\ldots)\\
&+\sin8\omega(\tfrac{4279}{161280}\delta^4\ldots)
\end{aligned}
\]
{\centering etc.\par}
\[\delta=\frac{ee}{1-ee}\]
[und aus der ersten Formel dieses Art.:]
\[
\begin{aligned}
\omega={}&\varphi-\sin2\varphi(\tfrac12ee+\tfrac5{24}e^4+\tfrac3{32}e^6+\tfrac{281}{5760}e^8\ldots)\\
&+\sin4\varphi(\tfrac5{48}e^4+\tfrac7{80}e^6+\tfrac{697}{11520}e^8\ldots)\\
&-\sin6\varphi(\tfrac{13}{480}e^6+\tfrac{461}{13440}e^8\ldots)\\
&+\sin8\varphi(\tfrac{1237}{161280}e^8\ldots)
\end{aligned}
\]
{\centering etc.\par}
\bigskip
{\centering [25.]\par}
[Setzt man
\[\tfrac14e=f,\]
\noindent also
\[f=\frac{\sqrt{2n-1}}{4n},\]
\noindent wobei \(\frac1n\) die Abplattung bedeutet, so wird [nach den Art.~22 und 24]:]
\[
\begin{aligned}
\psi={}&\varphi-(6ff+48f^4+444f^6+4512f^8\ldots)\sin2\varphi\\
&+(15f^4+240f^6+3240f^8\ldots)\sin4\varphi\\
&-(\tfrac{140}{3}f^6+1120f^8\ldots)\sin6\varphi\\
&+(\tfrac{315}{2}f^8\ldots)\sin8\varphi
\end{aligned}
\]
{\centering etc.\par}
[Nach S.~172 oder 176 ist \(a(1-\tfrac14ee-\tfrac3{64}e^4\ldots)\mathrm d\psi=\mathrm dx\), daher wird]
\[
\frac{\mathrm d\psi}{\mathrm d\varphi}(1-4ff-12f^4-80f^6-700f^8\ldots)=\frac{1-16ff}{(1-16ff\sin\varphi^2)^{\frac32}},
\]
[Weiter ist]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill179\par\medskip
\[
\begin{aligned}
\varphi={}&\psi+(6ff+48f^4+426f^6+4080f^8\ldots)\sin2\psi\\
&+(21f^4+336f^6+4264f^8\ldots)\sin4\psi\\
&+(\tfrac{302}{3}f^6+2416f^8\ldots)\sin6\psi\\
&+(\tfrac{1097}{2}f^8\ldots)\sin8\psi
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
\varphi={}&\omega+(8ff+\tfrac{160}{3}f^4+\tfrac{1024}{3}f^6+\tfrac{106496}{45}f^8\ldots)\sin2\omega\\
&+(\tfrac{112}{3}f^4+\tfrac{7424}{15}f^6+\tfrac{207616}{45}f^8\ldots)\sin4\omega\\
&+(\tfrac{3584}{15}f^6+\tfrac{165888}{35}f^8\ldots)\sin6\omega\\
&+(\tfrac{547712}{315}f^8\ldots)\sin8\omega
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
\omega={}&\varphi-(8ff+\tfrac{160}{3}f^4+384f^6+\tfrac{143872}{45}f^8\ldots)\sin2\varphi\\
&+(\tfrac{80}{3}f^4+\tfrac{1792}{5}f^6+\tfrac{178432}{45}f^8\ldots)\sin4\varphi\\
&-(\tfrac{1664}{15}f^6+\tfrac{236032}{105}f^8\ldots)\sin6\varphi\\
&+(\tfrac{158336}{315}f^8\ldots)\sin8\varphi
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
\psi={}&\omega+(2ff+\tfrac{16}{3}f^4+\tfrac{28}{3}f^6-\tfrac{2656}{45}f^8\ldots)\sin2\omega\\
&+(\tfrac{13}{3}f^4+\tfrac{464}{15}f^6+\tfrac{6664}{45}f^8\ldots)\sin4\omega\\
&+(\tfrac{244}{15}f^6+\tfrac{7072}{35}f^8\ldots)\sin6\omega\\
&+(\tfrac{49561}{630}f^8\ldots)\sin8\omega
\end{aligned}
\]
{\centering etc.\par}
[und hieraus, indem man die Formel von S.~173, oben, benutzt:]
\[
\begin{aligned}
\omega={}&\psi-(2ff+\tfrac{16}{3}f^4+14f^6-\tfrac{272}{45}f^8\ldots)\sin2\psi\\
&-(\tfrac13f^4+\tfrac{48}{5}f^6+\tfrac{4472}{45}f^8\ldots)\sin4\psi\\
&-(\tfrac{34}{15}f^6+\tfrac{4528}{105}f^8\ldots)\sin6\psi\\
&-(\tfrac{4397}{630}f^8\ldots)\sin8\psi
\end{aligned}
\]
{\centering etc.\par}
\par\noindent\null\hfill{\small23*}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent180\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
{\centering [26.]\par\medskip Zur Berechnung von \(\log\cos\varphi\).\par}
Ist
\[p=q+h\sin q,\]
\noindent so wird
\[\log\sin p=\log\sin q+h\cos q-\tfrac12hh+\tfrac13h^3\cos q-\tfrac1{12}h^4(1+2\cos q^2)\ldots.\]
[Die Logarithmen sind hier wie auch im Art.~27 die hyperbolischen.]

Also,
\[h=a\cos q+b\cos3q+c\cos5q+d\cos7q\ldots\]
\noindent gesetzt,
\[
\begin{aligned}
\log\sin p={}&\log\sin q\\
&+(\tfrac12a-\tfrac14aa+\tfrac18a^3-\tfrac1{12}a^4+\tfrac18aab-\tfrac14bb\ldots)\\
&+\cos2q(\tfrac12a-\tfrac14aa+\tfrac12b-\tfrac12ab+\tfrac16a^3-\tfrac{23}{192}a^4+\tfrac38aab\ldots)\\
&+\cos4q(\tfrac12b-\tfrac12ab+\tfrac12c+\tfrac1{24}a^3-\tfrac1{24}a^4+\tfrac38aab-\tfrac12ac\ldots)\\
&+\cos6q(\tfrac12c-\tfrac1{192}a^4+\tfrac18aab-\tfrac12ac-\tfrac14bb+\tfrac12d\ldots)\\
&+\cos8q(\tfrac12d\ldots)
\end{aligned}
\]
{\centering etc.\par}
In unserm Fall ist [\(p=90^\circ-\varphi\) und \(q=90^\circ-\psi\) zu setzen. Alsdann wird, wenn man von der zweiten Reihe zwischen \(\varphi\) und \(\psi\) im Art.~25 ausgeht:]
\[
\begin{aligned}
a&=-12ff-54f^4-\frac{1144}{3}f^6-3367f^8\ldots\\
b&=\phantom{-12ff-}+42f^4+\frac{1412}{3}f^6+4793f^8\ldots\\
c&=\phantom{-12ff-54f^4}-\frac{604}{3}f^6-3735f^8\ldots\\
d&=\phantom{-12ff-54f^4-\frac{1144}{3}f^6}+1097f^8\ldots
\end{aligned}
\]
{\centering etc.\par}
Also:
\[
\begin{aligned}
\log\cos\varphi={}&\log\cos\psi-6ff-63f^4-\tfrac{2192}{3}f^6-\tfrac{18059}{2}f^8\ldots\\
&+(6ff+42f^4+\tfrac{946}{3}f^6+2450f^8\ldots)\cos2\psi\\
&+(21f^4+\tfrac{944}{3}f^6+3711f^8\ldots)\cos4\psi\\
&+(\tfrac{302}{3}f^6+2320f^8\ldots)\cos6\psi\\
&+(\tfrac{1097}{2}f^8\ldots)\cos8\psi
\end{aligned}
\]
{\centering etc.\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill181\par\medskip
{\centering [27.]\par\medskip
\(\left[\text{Berechnung von }\log(1-ee\sin\varphi^2),\quad
\log\frac{(1-ee\sin\varphi^2)^2}{aa(1-ee)}\text{ und }\frac{a\cos\varphi}{\sqrt{1-ee\sin\varphi^2}}.\right]\)\par}
Man hat ferner [wenn man berücksichtigt, dass
\[
\begin{aligned}
\sin\varphi={}&(1+3ff+15f^4+87f^6+528f^8\ldots)\sin\psi\\
&+(3ff+30f^4+264f^6+2235f^8\ldots)\sin3\psi\\
&+(15f^4+\tfrac{790}{3}f^6+3360f^8\ldots)\sin5\psi\\
&+(\tfrac{259}{3}f^6+2184f^8\ldots)\sin7\psi\\
&+(531f^8\ldots)\sin9\psi
\end{aligned}
\]
{\centering etc.\par}
\noindent wird:]
\[
\begin{aligned}
\log(1-ee\sin\varphi^2)={}&-8ff-96f^4-\tfrac{3584}{3}f^6-15424f^8\ldots\\
&+(8ff+64f^4+520f^6+4288f^8\ldots)\cos2\psi\\
&+(32f^4+512f^6+\tfrac{18944}{3}f^8\ldots)\cos4\psi\\
&+(\tfrac{488}{3}f^6+3904f^8\ldots)\cos6\psi\\
&+(\tfrac{2752}{3}f^8\ldots)\cos8\psi
\end{aligned}
\]
{\centering etc.\par}
\noindent und für den Logarithmen des Krümmungsmaasses:
\[
\begin{aligned}
-2\log a\qquad\ast\quad&-64f^4-1024f^6-14464f^8\ldots\\
&+(16ff+128f^4+1040f^6+8576f^8\ldots)\cos2\psi\\
&+(64f^4+1024f^6+\tfrac{37888}{3}f^8\ldots)\cos4\psi\\
&+(\tfrac{976}{3}f^6+7808f^8\ldots)\cos6\psi\\
&+(\tfrac{5504}{3}f^8\ldots)\cos8\psi
\end{aligned}
\]
{\centering etc.\par}
[Für das Krümmungsmaass selbst ergibt sich:]
\[
\begin{aligned}
\frac1{aa}.\frac{(1-16ff\sin\varphi^2)^2}{1-16ff}=\frac1{aa}\biggl\{1&+(16ff+128f^4+1040f^6+8576f^8\ldots)\cos2\psi\\
&+(128f^4+2048f^6+\tfrac{74752}{3}f^8\ldots)\cos4\psi\\
&+(1008f^6+24192f^8\ldots)\cos6\psi\\
&+(\tfrac{23552}{3}f^8\ldots)\cos8\psi\text{ etc.}\biggr\}
\end{aligned}
\]

\par\clearpage
\noindent182\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
Es bleibt noch zu entwickeln \(\frac{a\cos\varphi}{\sqrt{1-ee\sin\varphi^2}}\), welches durch die Formel \(-\int\mathrm{d}\psi.\sin\varphi\) [multiplicirt mit dem Factor \(K=a(1-4ff-12f^4-80f^6-700f^8\ldots)\)] erhalten wird.

Wir haben daraus folgenden Werth gefunden:
\[
\begin{aligned}
\left[\frac{a\cos\varphi}{K\sqrt{1-ee\sin\varphi^2}}={}\right]
&\,(1+3ff+15f^4+87f^6+528f^8\ldots)\cos\psi\\
&+(ff+10f^4+88f^6+745f^8\ldots)\cos3\psi\\
&+\left(3f^4+\frac{158}{3}f^6+672f^8\ldots\right)\cos5\psi\\
&+\left(\frac{37}{3}f^6+312f^8\ldots\right)\cos7\psi\\
&+(59f^8\ldots)\cos9\psi
\end{aligned}
\]
{\centering etc.\par}
\bigskip
{\centering [28.]\par}
[Für \(n=302{,}78\) ist]
\[
\log ff=6{,}615\,0650.573
\]
\[
\begin{array}{@{}r@{\;}c@{\;}l@{\qquad}r@{\;}c@{\;}r@{}}
[\text{oder }\log ff\dfrac{2.10^7}{\pi}&=&3{,}418\,9451.803;&[\dfrac{2.10^7}{\pi}ff&=&2623{,}887\,3172\\[3pt]
\log f^4\quad\text{»}&=&0{,}034\,0102.376;&\text{»}\quad f^4&=&1{,}081\,4594\\
\log f^6\quad\text{»}&=&6{,}649\,0752.949-10;&\text{»}\quad f^6&=&0{,}000\,4457\\
\log f^8\quad\text{»}&=]&3{,}264\,1403.522-10;&\text{»}\quad f^8&=]&0{,}000\,0002.
\end{array}
\]
[Bei der nachfolgenden Tabelle ist jedoch angenommen worden]
\[
\log\frac{2.10^7}{\pi}ff=3{,}418\,9411.803;\qquad
\frac{2.10^7}{\pi}ff=2623{,}863\,1498,
\]
\noindent [dem \(n=302{,}7827\ldots\) entsprechen würde. Auf Grund dieses Werthes von \(ff\) ergeben sich zwischen \(\psi,\varphi\) und \(\omega\) die folgenden Beziehungen, wenn diese Grössen in Metern, also in \(10\,000\,000.\) Theilen des Quadranten gemessen werden:]
\[
\begin{aligned}
\varphi-\psi={}&15795^{\mathrm{m}}{,}278\,6227\sin2\psi\\
&+22{,}860\,7756\sin4\psi\\
&+0{,}045\,3131\sin6\psi\\
&+0{,}000\,1008\sin8\psi
\end{aligned}
\]
{\centering etc.\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill183\par\medskip
\[
\begin{aligned}
\omega-\psi={}&-5253^{\mathrm{m}}{,}500\,2000\sin2\psi\\
&-0{,}364\,7702\sin4\psi\\
&-0{,}001\,0182\sin6\psi\\
&-0{,}000\,0013\sin8\psi
\end{aligned}
\]
{\centering etc.\par}
[Mittelst dieser beiden Gleichungen ist die Tabelle auf S.~184 berechnet worden. Die andern Beziehungen zwischen \(\psi,\varphi\) und \(\omega\) sind:]
\[
\begin{aligned}
\psi-\omega={}&+5253^{\mathrm{m}}{,}498\,1263\sin2\omega\\
&+4{,}700\,0528\sin4\omega\\
&+0{,}007\,2875\sin6\omega\\
&+0{,}000\,0145\sin8\omega
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
\omega-\varphi={}&-21048^{\mathrm{m}}{,}753\,7173\sin2\varphi\\
&+28{,}998\,8622\sin4\varphi\\
&-0{,}049\,9078\sin6\varphi\\
&+0{,}000\,0923\sin8\varphi
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
\varphi-\omega={}&+21048^{\mathrm{m}}{,}734\,5472\sin2\omega\\
&+40{,}595\,1921\sin4\omega\\
&+0{,}107\,3684\sin6\omega\\
&+0{,}000\,3194\sin8\omega
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
\psi-\varphi={}&-15795^{\mathrm{m}}{,}286\,7250\sin2\varphi\\
&+16{,}329\,1611\sin4\varphi\\
&-0{,}021\,0061\sin6\varphi\\
&+0{,}000\,0289\sin8\varphi
\end{aligned}
\]
{\centering etc.\par}
Der Radius des Äquators [ist hiebei, wenn \(ff,f^4,\ldots\) bereits in Metern ausgedrückt sind,]
\[
\frac{20\,000\,000}{\pi}+4ff+28f^4+240f^6+2316f^8+24240f^{10}+\ldots
=637\,6723{,}563\,9821\,\mathrm{m}.
\]

\par\clearpage
\noindent184\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
{\small\GaussNewcommand{\arraystretch}{.82}
\[\begin{array}{|r|r|r|r|r|r|r|}\hline
\psi&\varphi&\multicolumn{2}{c|}{\text{diff.}}&\omega&\multicolumn{2}{c|}{\text{diff.}}\\
\text{(Meter)}&\text{(Meter)}&\multicolumn{2}{c|}{}&\text{(Meter)}&\multicolumn{2}{c|}{}\\\hline\hline
578\,0000&579\,5312{,}62571&&&577\,4903{,}61218&&\\
&&9987{,}75983&&&10004{,}03110&\\
579\,0000&580\,5300{,}38554&&15068&578\,4907{,}64328&&5026\\
\cline{1-2}\cline{5-5}
&&60915&&&08136&\\
580\,0000&581\,5287{,}99469&&56&579\,4911{,}72464&&21\\
&&45859&&&13157&\\
581\,0000&582\,5275{,}45328&&42&580\,4915{,}85621&&17\\
&&30817&&&18174&\\
582\,0000&583\,5262{,}76145&&31&581\,4920{,}03795&&13\\
&&15786&&&23187&\\
583\,0000&584\,5249{,}91931&&17&582\,4924{,}26982&&10\\
&&9987{,}00769&&&28197&\\
584\,0000&585\,5236{,}92700&&15004&583\,4928{,}55179&&04\\
\cline{1-2}\cline{5-5}
&&9986{,}85765&&&33201&\\
585\,0000&586\,5223{,}78465&&14990&584\,4932{,}88380&&5001\\
&&70775&&&38202&\\
586\,0000&587\,5210{,}49240&&78&585\,4937{,}26582&&4996\\
&&55797&&&43198&\\
587\,0000&588\,5197{,}05037&&63&586\,4941{,}69780&&91\\
&&40834&&&48189&\\
588\,0000&589\,5183{,}45871&&50&587\,4946{,}17969&&88\\
&&25884&&&53177&\\
589\,0000&590\,5169{,}71755&&35&588\,4950{,}71146&&83\\
\cline{1-2}\cline{5-5}
&&9986{,}10949&&&58160&\\
590\,0000&591\,5155{,}82704&&22&589\,4955{,}29306&&78\\
&&9985{,}96027&&&63138&\\
591\,0000&592\,5141{,}78731&&14908&590\,4959{,}92444&&74\\
&&81119&&&68112&\\
592\,0000&593\,5127{,}59850&&14893&591\,4964{,}60556&&69\\
&&66226&&&73081&\\
593\,0000&594\,5113{,}26076&&78&592\,4969{,}33637&&64\\
&&51348&&&78045&\\
594\,0000&595\,5098{,}77424&&64&593\,4974{,}11682&&60\\
\cline{1-2}\cline{5-5}
&&36484&&&83005&\\
595\,0000&596\,5084{,}13908&&50&594\,4978{,}94687&&55\\
&&21634&&&87960&\\
596\,0000&597\,5069{,}35542&&33&595\,4983{,}82647&&50\\
&&9985{,}06801&&&92910&\\
597\,0000&598\,5054{,}42343&&20&596\,4988{,}75557&&46\\
&&9984{,}91981&&&10004{,}97856&\\
598\,0000&599\,5039{,}34324&&14804&597\,4993{,}73413&&40\\
&&77177&&&10005{,}02796&\\
599\,0000&600\,5024{,}11501&&14788&598\,4998{,}76209&&4935\\
\cline{1-2}\cline{5-5}
&&9984{,}62389&&&10005{,}07731&\\
600\,0000&601\,5008{,}73890&&&599\,5003{,}83940&&\\
\end{array}\]
}
\begin{center}[Der Tabelle liegt der Abplattungswerth \(\frac1{302{,}7827\ldots}\) zum Grunde.]\end{center}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill185\par\medskip
{\centering [29.]\par\medskip
Berechnung der [ebenen rechtwinkligen] Coordinaten [aus den geographischen\\
Coordinaten mit Hülfe der Reihen zwischen \(\varphi,\psi\) und \(\omega\)].\par\smallskip
Proberechnung für Varel.\par}
\[
\left.\begin{aligned}
\lambda&=1^\circ\,48'\,24''{,}7109\\
\Phi&=53^\circ\,23'\,57''{,}0322
\end{aligned}\right\}\quad
\begin{gathered}
\text{[Coordinaten von Varel; für Göttingen ist}\\
\lambda=0\text{ angenommen.]}
\end{gathered}
\]
\[
\left[=\frac{53{,}399\,175\,611}{90}.10^7\right]=5933241{,}735\,\mathrm{m}.
\]
Daraus [indem man mit dem Werthe von \(\Phi\) in die Columne für \(\varphi\) der vorhergehenden Tabelle eingeht und das zugehörige \(\omega\) entnimmt:]
\[
\Omega=5913075{,}164\,\mathrm{m}=53^\circ\,13'\,3''{,}6353.
\]
[Man kann \(\Omega\) auch aus der Reihe für \(\omega-\varphi\), S.~183, berechnen.

Es seien nun \(x',y'\) die rechtwinkligen Coordinaten des Punktes in der Ebene, der dem Punkte \(\Omega,\lambda\) auf der Kugel, die den gleichen Meridianumfang wie das Sphäroid hat, entspricht, wenn die Kugel conform auf die Ebene übertragen wird, derart jedoch, dass der Meridian \(\lambda=0\) Hauptmeridian wird. Hiebei ist also \(\mathrm{f}(x'+iy')=\int\frac{\mathrm{d}\Omega}{\cos\Omega}+i\lambda=\log\operatorname{hyp}\operatorname{tang}(45^\circ+\frac12\Omega)+i\lambda\). Zur Berechnung von \(x',y'\) kann man sich der Formeln für \textsc{Mercators} Projection bedienen:
\[
\begin{gathered}
\operatorname{tang}c=\operatorname{tang}\lambda\sin\Omega\\
\sin Q=\sin\lambda\cos\Omega\\
\operatorname{tang}Q=\frac{\sin c}{\operatorname{tang}\Omega}\,]\\
\operatorname{tang}\tfrac12(x'-\Omega)=\operatorname{tang}\tfrac12c\operatorname{tang}\tfrac12Q\\
{[}x'-\Omega=\tfrac12(Q+y')\operatorname{tang}\tfrac12c\ldots\\
y'=Q+\frac{Q^3}{6rr}+\frac{Q^5}{24r^4}+\ldots,
\end{gathered}
\]
\noindent wo \(r=\frac{20\,000\,000}{\pi}\) ist].
\[
\begin{array}{@{}l@{\;}r@{\quad}l@{\;}r@{\quad}l@{\;}r@{}}
\sin\Omega\,.\,.\,.\,.&9{,}903\,5870&\cos\Omega\,.\,.\,.\,.&9{,}777\,2648&\sin c\,.\,.\,.\,.\,.&8{,}402\,3953\\
\operatorname{tang}\lambda\,.\,.\,.&8{,}498\,9469&\sin\lambda\,.\,.\,.\,.&8{,}498\,7309&\operatorname{tang}\Omega\,.\,.&0{,}126\,3223\\\cline{2-2}\cline{4-4}\cline{6-6}
\operatorname{tang}c\,.\,.\,.&8{,}402\,5339&\sin Q\,.\,.\,.\,.&8{,}275\,9957&\operatorname{tang}Q\,.\,.&8{,}276\,0730
\end{array}
\]
\[
\begin{aligned}
c&=1^\circ\,26'\,50''{,}3465\qquad
Q\,[&=1^\circ\,4'\,54''{,}4540\,]\\
&&=120199{,}197\,\mathrm{m}.
\end{aligned}
\]
\noindent{\small IX.}\hfill{\small24}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent186\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\[
\begin{array}{@{}l@{\;}r@{\qquad}l@{\;}r@{}}
[Q^3\,.\,.\,.\,.&15{,}239\,705&Q^5\,.\,.\,.\,.&25{,}3995\\
6rr\,.\,.\,.\,.&14{,}385\,912&24r^4\,.\,.&28{,}5957\\\cline{2-2}\cline{4-4}
&0{,}853\,793&&6{,}8038\\
&7{,}1416&&0{,}0006
\end{array}
\]
\[y'-Q=7{,}142\,\mathrm{m}.\]
Um \(y'\) aus \(Q\) zu erhalten, kann man auch die folgende Tabelle, Art.~30, benutzen. Man geht bei derselben mit dem Werthe für \(Q\) in die Columne für \(x\) ein und entnimmt das zugehörige \(y\).]
\[y'=120206{,}339\,\mathrm{m}.\]
[Weiter ist]
\[
\begin{array}{@{}r@{\;}r@{\quad}l@{}}
\operatorname{tang}\tfrac12c\,.\,.\,.&8{,}101\,4346&\\
\tfrac12(Q+y')\,.\,.&5{,}079\,9145&\\\cline{2-2}
&3{,}181\,3491\,.\,.\,.\,.\,.\,.\,.\,.&1518{,}270\,\mathrm{m}\\
&&\Omega=5913075{,}164\\\cline{3-3}
&&x'=5914593{,}434\,\mathrm{m}\,[=53^\circ\,13'\,52''{,}8273].
\end{array}
\]
[Wenn nun \(x,y\) die ebenen Coordinaten sind, die dem Sphäroidpunkte \(\Phi,\lambda\) entsprechen, so ist
\[
\mathrm{f}(x+iy)=\int\frac{(1-ee)\mathrm{d}\Phi}{(1-ee\sin\Phi^2)\cos\Phi}+i\lambda
=\mathrm{f}(\psi)+i\lambda,\quad\text{oder}\quad x+iy=\mathrm{g}(\mathrm{f}(\psi)+i\lambda),
\]
\noindent wo \(\psi\) die Länge des Meridianbogens vom Äquator bis zur Breite \(\Phi\) bedeutet; für \(\lambda=0\) ist \(y=0\) und \(x=\psi\). Es bezeichne ferner \(\omega\) die Länge des Meridianbogens vom Äquator bis zur Breite \(\Omega\) auf der Kugel; für \(\lambda=0\) ist \(y'=0\) und \(x'=\omega\). Da nun aber
\[
\mathrm{g}(\mathrm{f}(\psi))=\psi=\omega+A\sin2\omega+B\sin4\omega+C\sin6\omega+\ldots
\]
\noindent ist, worin nach S.~179
\[
A=2ff+\frac{16}{3}f^4+\frac{28}{3}f^6-\ldots,\quad
B=\frac{13}{3}f^4+\frac{464}{15}f^6+\ldots,\quad
C=\frac{244}{15}f^6+\ldots,\text{ u. s. w.,}
\]
\noindent so wird mithin allgemein:
\[
\mathrm{g}(\mathrm{f}(\psi)+i\lambda)=x+iy=x'+iy'+A\sin2(x'+iy')+B\sin4(x'+iy')+C\sin6(x'+iy')\ldots
\]
Setzt man
\[\mathfrak{x}=x'+A\sin2x'+B\sin4x'+C\sin6x'+\ldots,\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill187\par\medskip
\noindent wo \(\mathfrak{x}\) sich aus der vorhergehenden Tabelle, S.~184, ergibt (zu dem Werthe von \(x'\) in der Columne für \(\omega\) sucht man das dazu gehörige \(\mathfrak{x}\) in der Columne für \(\psi\)), so wird
\[
\begin{aligned}
x-\mathfrak{x}+i(y-y')={}&-2A\sin2x'\sin iy^{\prime 2}+iA\cos2x'\frac{\sin2iy'}{i}\\
&-2B\sin4x'\sin2iy^{\prime 2}+iB\cos4x'\frac{\sin4iy'}{i}\\
&-2C\sin6x'\sin3iy^{\prime 2}+iC\cos6x'\frac{\sin6iy'}{i}
\end{aligned}
\]
{\centering etc.\par}
Man kann \(y'\) auch durch \(Q\) ersetzen; es ist
\[\operatorname{tang}Q=\frac{\sin iy'}{i}.]\]
Setzt man \(\operatorname{tang}Q=t\), so wird
\[
\begin{aligned}
x={}&\mathfrak{x}+2A\sin2x'.tt\\
&+8B\sin4x'.(tt+t^4)
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
y={}&y'+2A\cos2x'.t\sqrt{1+tt}\\
&+4B\cos4x'.(t+2t^3)\sqrt{1+tt}
\end{aligned}
\]
{\centering etc.\par}
[Nach S.~183 ist für den Abplattungswerth \(\frac1{302{,}7827\ldots}\): \(A=5253{,}498\,1263\,\mathrm{m}\), \(B=4{,}700\,0528\,\mathrm{m}\), \(C=0{,}007\,2875\,\mathrm{m}\).

Die Berechnung von \(x,y\) soll nun vermittelst der zuerst gegebenen Formel erfolgen. Dabei ist
\[
\log\frac{\sin i.ny'}{i}=\log ny'+\frac{k}{6}(ny')^2-\frac{k}{180}(ny')^4\ldots,\quad n=1,2,3,\ldots,
\]
\noindent wo \(y'\) bereits durch den Kugelradius \(r\) dividirt ist; \(k\) bezeichnet den Modul der briggischen Logarithmen. Die Berechnung von \(\log\frac{\sin i.ny'}{i}\) kann auch nach der Vorschrift des Art.~30 erfolgen.]
\[
\begin{array}{@{}l@{\;}r@{\qquad}l@{\;}r@{}}
A\,.\,.\,.\,.\,.\,.\,.&3{,}720\,4486&&\\
\sin2x'\,.\,.\,.&9{,}981\,8206&&\\
\cos2x'\,.\,.\,.&9{,}452\,3858_n&&\\\cline{2-2}
A\sin2x'\,.\,.\,.&3{,}702\,2692&A\cos2x'\,.\,.\,.&3{,}172\,8344_n\\
\sin iy^{\prime 2}\,.\,.\,.\,.&6{,}552\,1460_n&\dfrac{\sin2iy'}{i}\,.\,.\,.\,.&8{,}577\,1804\\\cline{4-4}
2\,.\,.\,.\,.\,.\,.\,.\,.&0{,}301\,0300&&1{,}750\,0148_n\\\cline{2-2}
&0{,}555\,4452&&
\end{array}
\]
\noindent\null\hfill{\small24*}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent188\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\[
\begin{array}{@{}l@{\;}r@{\qquad}l@{\;}r@{}}
B\,.\,.\,.\,.\,.\,.\,.&0{,}672\,1028&&\\
\sin4x'\,.\,.\,.&9{,}735\,2364_n&&\\
\cos4x'\,.\,.\,.&9{,}923\,9583_n&&\\\cline{2-2}
B\sin4x'\,.\,.\,.&0{,}407\,3392_n&B\cos4x'\,.\,.\,.&0{,}596\,0611_n\\
\sin2iy^{\prime 2}\,.\,.\,.&7{,}154\,3608_n&\dfrac{\sin4iy'}{i}\,.\,.\,.\,.&8{,}878\,5200\\\cline{4-4}
2\,.\,.\,.\,.\,.\,.\,.\,.&0{,}301\,0300&&9{,}474\,5811_n\\\cline{2-2}
&7{,}862\,7300&&\\[3pt]
C\,.\,.\,.\,.\,.\,.\,.&7{,}86258&&\\
\sin6x'\,.\,.\,.&9{,}81354_n&&\\
\cos6x'\,.\,.\,.&9{,}88032&&\\\cline{2-2}
C\sin6x'\,.\,.\,.&7{,}67612_n&C\cos6x'\,.\,.\,.&7{,}74290\\
\sin3iy^{\prime 2}\,.\,.\,.&7{,}50680_n&\dfrac{\sin6iy'}{i}\,.\,.\,.\,.&9{,}05513\\\cline{4-4}
2\,.\,.\,.\,.\,.\,.\,.\,.&0{,}30103&&6{,}79803\\\cline{2-2}
&5{,}48395&&
\end{array}
\]
[Das zu]
\[x'=5914593{,}434\,\mathrm{m}\]
\noindent [gehörige \(\mathfrak{x}\) ergibt sich, wie bereits erwähnt, aus der Tabelle auf S.~184 oder indem man die Reihe für \(\psi-\omega\) des Art.~28 benutzt.]
\[
\begin{array}{@{}r@{\;}r@{\qquad}r@{\;}r@{}}
\mathfrak{x}=&5919629{,}003\,\mathrm{m}&y'=&120206{,}339\,\mathrm{m}\\
+&3{,}593&-&56{,}236\\
-&0{,}007&-&0{,}298\\
-&0{,}000&+&0{,}001\\\cline{2-2}\cline{4-4}
x=&5919632{,}589\,\mathrm{m}&y=&120149{,}806\,\mathrm{m}\\
\text{Göttingen }[51^\circ\,31'\,48''{,}00]={}&5710161{,}658&&\\\cline{2-2}
\text{Varel}={}&209470{,}931\,\mathrm{m}.&&
\end{array}
\]
\bigskip
{\centering [30.]\par}
Die [folgende] Tafel dient zur Berechnung der hyperbolischen Functionen; bezeichnet man die Glieder der beiden Columnen mit \(x,y\), so ist
\[i\operatorname{tang}x=\sin iy\]
\[
\log\operatorname{tang}\tfrac12(90^\circ+x)=\tfrac12k\pi y:10^7
\quad[k=\text{Modul der briggischen Logarithmen}]
\]
\[\log\tfrac12k\pi:10^7=2{,}833\,9042-10.\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill189\par\medskip
Für grössere \(y\), ausserhalb der Tafel, kann man setzen:
\[\log\sec\psi=\tfrac12k\pi y:10^7\]
\[\frac{\sin iy}{i}=\frac{\sin\psi^2}{2\cos\psi}=\tfrac12\operatorname{tang}\psi\sin\psi,\]
\noindent oder man sucht in meiner Logarithmentafel
\[
\begin{array}{@{}r@{\quad}|@{\quad}l@{}}
\begin{aligned}
k\pi y:10^7&=C\\[3pt]
\log\frac{\sin iy}{i}&=\tfrac12C-B-\log2\\
&=A-\tfrac12C-\log2\\
&=\tfrac12(A-B)-\log2
\end{aligned}
&\begin{aligned}
\mathopen{[}k\pi y:10^7={}]&\,B\\[3pt]
[\log\frac{\sin iy}{i}&=-A-\tfrac12B-\log2\\
&=\tfrac12B-C-\log2\\
&=]-\tfrac12(A+C)-\log2
\end{aligned}
\end{array}
\]
Man hat
\[
\begin{aligned}
y&=x+\tfrac16x^3+\tfrac1{24}x^5+\tfrac{61}{5040}x^7\ldots\\
x&=y-\tfrac16y^3+\tfrac1{24}y^5-\tfrac{61}{5040}y^7\ldots
\end{aligned}
\]
[Für die Berechnung der nachstehenden Tabelle sind in diesen beiden Reihen \(x\) und \(y\) durch \(\frac{x}{r}\) und \(\frac{y}{r}\) mit \(r=\frac{20\,000\,000}{\pi}\) zu ersetzen.]
{\small\GaussNewcommand{\arraystretch}{.60}
\[\begin{array}{|r|r|r|r|r|}\hline
x&y&\multicolumn{3}{c|}{\text{diff.}}\\
\text{(Meter)}&\text{(Meter)}&\multicolumn{3}{c|}{}\\\hline\hline
0&0&&0&\\
&&10000{,}00411&&2468\\
10\,000&10000{,}00411&&2468&\\
&&02879&&2466\\
20\,000&20000{,}03290&&4934&\\
&&07813&&2469\\
30\,000&30000{,}11103&&7403&\\
&&15216&&2467\\
40\,000&40000{,}26319&&9870&\\
&&25086&&2467\\
50\,000&50000{,}51405&&12337&\\
&&37423&&2469\\
60\,000&60000{,}88828&&14806&\\
&&52229&&2468\\
70\,000&70001{,}41057&&17274&\\
&&69503&&2467\\
80\,000&80002{,}10560&&19741&\\
&&10000{,}89244&&2470\\
90\,000&90002{,}99804&&22211&\\
&&10001{,}11455&&2467\\
100\,000&100004{,}11259&&24678&\\
\cline{1-2}
&&1{,}36133&&2471\\
110\,000&110005{,}47392&&27149&\\
&&1{,}63282&&2469\\
120\,000&120007{,}10674&&29618&\\
&&1{,}92900&&2469\\
130\,000&130009{,}03574&&32087&\\
&&2{,}24987&&2470\\
140\,000&140011{,}28561&&34557&\\
&&2{,}59544&&2472\\
150\,000&150013{,}88105&&37029&\\
&&2{,}96573&&2470\\
160\,000&160016{,}84678&&39499&\\
&&3{,}36072&&2472\\
170\,000&170020{,}20750&&41971&\\
&&3{,}78043&&2472\\
180\,000&180023{,}98793&&44443&\\
&&4{,}22486&&2472\\
190\,000&190028{,}21279&&46915&\\
&&10004{,}69401&&2474\\
200\,000&200032{,}90680&&49389&\\
\end{array}\]
}

\par\clearpage
\noindent190\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
{\footnotesize\GaussNewcommand{\arraystretch}{.63}
\[\begin{array}{|r|r|r|r|r|}\hline
\rule{0pt}{2ex}x&y&\multicolumn{3}{c|}{\text{diff.}}\\
\text{(Meter)}&\text{(Meter)}&\multicolumn{3}{c|}{}\\\hline\hline
&&10004{,}69401&&2474\\
200\,000&200032{,}90680&&49389&\\
\cline{1-2}
&&5{,}18790&&2473\\
210\,000&210038{,}09470&&51862&\\
&&5{,}70652&&2475\\
220\,000&220043{,}80122&&54337&\\
&&6{,}24989&&2476\\
230\,000&230050{,}05111&&56813&\\
&&6{,}81802&&2474\\
240\,000&240056{,}86913&&59287&\\
&&7{,}41089&&2478\\
250\,000&250064{,}28002&&61765&\\
&&8{,}02854&&2477\\
260\,000&260072{,}30856&&64242&\\
&&8{,}67096&&2477\\
270\,000&270080{,}97952&&66719&\\
&&10009{,}33815&&2480\\
280\,000&280090{,}31767&&69199&\\
&&10010{,}03014&&2480\\
290\,000&290100{,}34781&&71679&\\
&&10{,}74693&&2480\\
300\,000&300111{,}09474&&74159&\\
\cline{1-2}
&&11{,}48852&&2481\\
310\,000&310122{,}58326&&76640&\\
&&12{,}25492&&2484\\
320\,000&320134{,}83818&&79124&\\
&&13{,}04616&&2484\\
330\,000&330147{,}88434&&81608&\\
&&13{,}86224&&2483\\
340\,000&340161{,}74658&&84091&\\
&&14{,}70315&&2485\\
350\,000&350176{,}44973&&86576&\\
&&15{,}56891&&2488\\
360\,000&360192{,}01864&&89064&\\
&&16{,}45955&&2488\\
370\,000&370208{,}47819&&91552&\\
&&17{,}37507&&2488\\
380\,000&380225{,}85326&&94040&\\
&&18{,}31547&&2491\\
390\,000&390244{,}16873&&96531&\\
&&19{,}28078&&2490\\
400\,000&400263{,}44951&&99021&\\
\cline{1-2}
&&20{,}27099&&2493\\
410\,000&410283{,}72050&&101514&\\
&&21{,}28613&&2494\\
420\,000&420305{,}00663&&104008&\\
&&22{,}32621&&2495\\
430\,000&430327{,}33284&&106503&\\
&&23{,}39124&&2496\\
440\,000&440350{,}72408&&108999&\\
&&24{,}48123&&2498\\
450\,000&450375{,}20531&&111497&\\
&&25{,}59620&&2499\\
460\,000&460400{,}80151&&113996&\\
&&26{,}73616&&2501\\
470\,000&470427{,}53767&&116497&\\
&&27{,}90113&&2501\\
480\,000&480455{,}43880&&118998&\\
&&29{,}09111&&2504\\
490\,000&490484{,}52991&&121502&\\
&&30{,}30613&&2504\\
500\,000&500514{,}83604&&124006&\\
\cline{1-2}
&&31{,}54619&&2508\\
510\,000&510546{,}38223&&126514&\\
&&32{,}81133&&2507\\
520\,000&520579{,}19356&&129021&\\
&&34{,}10154&&2510\\
530\,000&530613{,}29510&&131531&\\
&&35{,}41685&&2511\\
540\,000&540648{,}71195&&134042&\\
&&36{,}75727&&2513\\
550\,000&550685{,}46922&&136555&\\
&&38{,}12282&&2515\\
560\,000&560723{,}59204&&139070&\\
&&39{,}51352&&2516\\
570\,000&570763{,}10556&&141586&\\
&&40{,}92938&&2518\\
580\,000&580804{,}03494&&144104&\\
&&42{,}37042&&2521\\
590\,000&590846{,}40536&&146625&\\
&&10043{,}83667&&2521\\
600\,000&600890{,}24203&&149146&\\
\end{array}\]
}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill191\par\medskip
{\small\GaussNewcommand{\arraystretch}{.85}
\[\begin{array}{|r|r|r|r|r|}\hline
x&y&\multicolumn{3}{c|}{\text{diff.}}\\
\text{(Meter)}&\text{(Meter)}&\multicolumn{3}{c|}{}\\\hline\hline
&&10043{,}83667&&2521\\
600\,000&600890{,}24203&&149146&\\
\cline{1-2}
&&45{,}32813&&2524\\
610\,000&610935{,}57016&&151670&\\
&&46{,}84483&&2525\\
620\,000&620982{,}41499&&154195&\\
&&48{,}38678&&2528\\
630\,000&631030{,}80177&&156723&\\
&&10049{,}95401&&\\
640\,000&641080{,}75578&&&\\
\end{array}\]
}

\bigskip
{\centering [31.]\par\medskip
[Berechnung der Länge und Breite aus den ebenen Coordinaten.]\par}
Ist
\[p=q-h\sin q,\]
\noindent so wird [für hyperbolische Logarithmen]
\[
\begin{aligned}
\log\operatorname{tang}\tfrac12p={}&\log\operatorname{tang}\tfrac12q-h-\tfrac12hh\cos q\\
&-\tfrac16h^3(2-\sin q^2)-\tfrac1{24}h^4\cos q(6-\sin q^2)\ldots.
\end{aligned}
\]
Ist
\[h=a\cos q+b\cos3q+c\cos5q+d\cos7q+\ldots,\]
\noindent so wird
\[
\begin{aligned}
\log\operatorname{tang}\tfrac12p={}&\log\operatorname{tang}\tfrac12q\\
&-\cos q\left(a+\tfrac38aa+\tfrac14ab+\tfrac14bb+\tfrac{11}{48}a^3+\tfrac9{32}aab+\tfrac{235}{1536}a^4\ldots\right)\\
&-\cos3q\left(b+\tfrac18aa+\tfrac12ab+\tfrac14ac+\tfrac3{32}a^3+\tfrac7{16}aab+\tfrac{121}{1536}a^4\ldots\right)\\
&-\cos5q\left(c+\tfrac14ab+\tfrac18bb+\tfrac12ac+\tfrac1{96}a^3+\tfrac14aab+\tfrac9{512}a^4\ldots\right)\\
&-\cos7q\left(d+\tfrac18bb+\tfrac14ac+\tfrac1{32}aab+\tfrac1{1536}a^4\ldots\right)
\end{aligned}
\]
{\centering etc.\par}
[Man setze \(p=90^\circ+\omega\) und \(q=90^\circ+\psi\). Zunächst erhält man, wenn man von der letzten Reihe zwischen \(\omega\) und \(\psi\) im Art.~25 ausgeht:]
\[
\begin{aligned}
a&=-4ff-10f^4-\frac{40}{3}f^6+\frac{1247}{9}f^8\ldots\\
b&=\phantom{-4ff-}\frac23f^4+\frac{44}{3}f^6+\frac{1897}{15}f^8\ldots\\
c&=\phantom{-4ff-10f^4}-\frac{68}{15}f^6-\frac{3253}{45}f^8\ldots\\
d&=\phantom{-4ff-10f^4-\frac{40}{3}f^6}+\frac{4397}{315}f^8\ldots
\end{aligned}
\]
{\centering etc.\par}

\begingroup
\csname tagsleft@true\endcsname
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 192}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

Daraus wird zuletzt abgeleitet (in unsern Zeichen)
\[
\begin{aligned}
\log\operatorname{tang}(45^\circ+\tfrac12\omega)&=\log\operatorname{tang}(45^\circ+\tfrac12\psi)\\
&\phantom{={}}-\left(4ff+4f^4-\frac43f^6-132f^8\ldots\right)\sin\psi\\
&\phantom{={}}-\left(\frac83f^4+\frac{52}3f^6+104f^8\ldots\right)\sin3\psi\\
&\phantom{={}}-\left(\frac{88}{15}f^6+\frac{232}3f^8\ldots\right)\sin5\psi\\
&\phantom{={}}-\left(\frac{400}{21}f^8\ldots\right)\sin7\psi.
\end{aligned}
\]
[Nun ist für den Abplattungswerth \(\frac{1}{302{,}7827\ldots}\) nach S.\ 183:]
{\small\setlength{\arraycolsep}{1.5pt}
\[
\begin{array}{rr@{\quad}rr@{\quad}rr@{\quad}rr}
4ff={}&10495{,}452\,5992\,\mathrm m\\
4f^4={}&4{,}325\,7581\phantom{\,\mathrm m}
 & \dfrac83 f^4={}&2{,}883\,8387\,\mathrm m\\
-\dfrac43 f^6={}&-0{,}000\,5943\phantom{\,\mathrm m}
 & \dfrac{52}3 f^6={}&0{,}007\,7258\phantom{\,\mathrm m}
 & \dfrac{88}{15}f^6={}&0{,}002\,6149\,\mathrm m\\
-132f^8={}&-0{,}000\,0242\phantom{\,\mathrm m}
 & 104f^8={}&0{,}000\,0191\phantom{\,\mathrm m}
 & \dfrac{232}3 f^8={}&0{,}000\,0142\phantom{\,\mathrm m}
 & \dfrac{400}{21}f^8={}&0{,}000\,0035\,\mathrm m\\
 &\overline{10499{,}777\,7388}\,\mathrm m
 & &\overline{2{,}891\,5836}\,\mathrm m
 & &\overline{0{,}002\,6291}\,\mathrm m
 & &\overline{0{,}000\,0035}\,\mathrm m\\[.6ex]
\multicolumn{8}{@{}l}{\text{[oder] in Secunden [(}1\,\mathrm m=0^{\prime\prime}{,}0324\text{)]}}\\[.6ex]
 &340^{\prime\prime}{,}192\,7987\phantom{\,\mathrm m}
 & &0^{\prime\prime}{,}093\,6873\phantom{\,\mathrm m}
 & &0^{\prime\prime}{,}000\,0852\phantom{\,\mathrm m}
 & &0^{\prime\prime}{,}000\,0001.\phantom{\mathrm m}
\end{array}
\]
\par}
[Da] man hat
\[
[\operatorname{tang}(45^\circ+\tfrac12(x+iy))=
\frac{\cos x+\sin iy}{\cos iy-\sin x}=
\frac{\cos iy+\sin x}{\cos x-\sin iy},
\]
\noindent so wird]
\[
\log\operatorname{tang}(45^\circ+\tfrac12(x+iy))
=\log\surd\frac{\cos iy+\sin x}{\cos iy-\sin x}
+i\operatorname{arc}\operatorname{tang}\frac{\sin iy}{i\cos x}.
\]
Entspricht \(\Omega\) also der Polhöhe des Orts, dessen Coordinaten \(x,y\) sind,
und ist \(\lambda\) dessen Länge, so hat man
\[
\begin{aligned}
\mathopen{[}\log\operatorname{tang}(45^\circ+\tfrac12\Omega)+i\lambda
  &=\log\operatorname{tang}(45^\circ+\tfrac12(x+iy))\\
  &\quad-D\sin(x+iy)-E\sin3(x+iy)-F\sin5(x+iy)\ldots,
\end{aligned}
\]
\noindent wo \(D,E,F,\ldots\) die Coefficienten der Reihe für
\(\log\operatorname{tang}(45^\circ+\tfrac12\omega)\) sind. Sind \(D,E,F,\ldots\)
in Secunden gegeben, so ist mithin, \(\rho=\tfrac{1}{206265}\) gesetzt, und für
briggische Logarithmen, deren Modul \(k\) sei:
\[
\begin{aligned}
\lambda&=\frac1\rho\operatorname{arc}\operatorname{tang}\frac{\sin iy}{i\cos x}
-D\cos x\frac{\sin iy}{i}-E\cos3x\frac{\sin3iy}{i}-\ldots\\
\log\operatorname{tang}(45^\circ+\tfrac12\Omega)
&=\log\surd\frac{\cos iy+\sin x}{\cos iy-\sin x}
-k\rho(D\sin x\cos iy+E\sin3x\cos3iy+\ldots).
\end{aligned}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 193}\par\medskip

Mit den angegebenen Werthen für \(D,E,F,\ldots\) erhält man daher:]
\[
\begin{aligned}
\lambda=\frac1\rho\operatorname{arc}\operatorname{tang}\frac{\sin iy}{i\cos x}
&-340^{\prime\prime}{,}192\,7987\cos x\frac{\sin iy}{i}\\
&-\phantom{34}0^{\prime\prime}{,}093\,6873\cos3x\frac{\sin3iy}{i}\\
&-\phantom{34}0^{\prime\prime}{,}000\,0852\cos5x\frac{\sin5iy}{i}\\
&-\phantom{34}0^{\prime\prime}{,}000\,0001\cos7x\frac{\sin7iy}{i}\\
&\quad\text{etc.}
\end{aligned}
\]
\[
\begin{aligned}
\log\operatorname{tang}(45^\circ+\tfrac12\Omega)
&=\log\surd\frac{\cos iy+\sin x}{\cos iy-\sin x}\\
&\phantom{={}}-0{,}000\,716\,2824\sin x\cos iy\\
&\phantom{={}}-0{,}000\,000\,1973\sin3x\cos3iy\\
&\phantom{={}}-0{,}000\,000\,0002\sin5x\cos5iy\\
&\qquad\qquad\text{etc.}
\end{aligned}
\]
[Vermittelst der Tabelle auf S.\ 184 ergibt sich dann zu \(\Omega\) das zugehörige \(\Phi\).]

\begin{center}[32.]\end{center}

[Die Darstellung der Oberfläche des Sphäroids in der Ebene wird] durch folgende zwei Formeln ausgedrückt:
\begin{equation*}
\operatorname{cotang}\tfrac12 p\left(\frac{1-e\cos p}{1+e\cos p}\right)^{\frac12 e}
\cdot(\cos\lambda+i\sin\lambda)
=\operatorname{cotang}\tfrac12 P\left(\frac{1-e\cos P}{1+e\cos P}\right)^{\frac12 e}
\tag*{1)}
\end{equation*}
\begin{equation*}
x+iy=\int\frac{a(1-ee)\,\mathrm dP}{(1-ee\cos P^2)^{\frac32}},
\tag*{2)}
\end{equation*}
\noindent wo \(a\) und \(a\surd(1-ee)\) die beiden Halbaxen des Ellipsoids sind
[und \(p=90^\circ-\Phi\) gesetzt ist.

Setzt man
\[
\operatorname{cotang}\tfrac12 p\left(\frac{1-e\cos p}{1+e\cos p}\right)^{\frac12 e}
=\operatorname{cotang}\tfrac12 q
\]
\noindent und]
\[
\operatorname{cotang}\tfrac12 q(\cos\lambda+i\sin\lambda)=\operatorname{cotang}\tfrac12 Q,
\]
\noindent [sowie]
\[
Q=R+iS,
\]
\noindent\textsc{ix.}\hfill 25\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 194}\hfill{\small\textbf{NACHLASS.\quad CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\null\par\medskip

\noindent [so wird]
\[
\begin{aligned}
\operatorname{tang}\tfrac12 q(\cos\lambda-i\sin\lambda)&=\operatorname{tang}\tfrac12(R+iS)\\
\operatorname{tang}\tfrac12 q(\cos\lambda+i\sin\lambda)&=\operatorname{tang}\tfrac12(R-iS).
\end{aligned}
\]
[Hieraus folgt:
\[
\begin{alignedat}{2}
2\operatorname{tang}\tfrac12 q\cos\lambda&=\frac{\sin R}{\tfrac12(\cos R+\cos iS)},\qquad&
-2i\operatorname{tang}\tfrac12 q\sin\lambda&=\frac{\sin iS}{\tfrac12(\cos R+\cos iS)},\\
1-\operatorname{tang}\tfrac12 q^2&=\frac{\cos R}{\tfrac12(\cos R+\cos iS)},&
1+\operatorname{tang}\tfrac12 q^2&=\frac{\cos iS}{\tfrac12(\cos R+\cos iS)};
\end{alignedat}
\]
\noindent mithin]
\[
\begin{aligned}
\operatorname{tang} R&=\frac{2\cos\lambda\operatorname{tang}\tfrac12 q}{1-\operatorname{tang}\tfrac12 q^2}
=\cos\lambda\operatorname{tang} q\\
\operatorname{tang} iS&=-\frac{2i\sin\lambda\operatorname{tang}\tfrac12 q}{1+\operatorname{tang}\tfrac12 q^2}
=-i\sin\lambda\sin q
\end{aligned}
\]
\noindent [oder]
\[
S=\tfrac12\log\frac{1-\sin\lambda\sin q}{1+\sin\lambda\sin q}.
\]
\begin{center}\rule{.18\linewidth}{.4pt}\end{center}
\small
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{3pt}

\par\clearpage

\thispagestyle{empty}
\vspace*{1.6\baselineskip}
\begin{center}\large\textbf{BEMERKUNGEN.}\end{center}
{\small
Eine zusammenhängende Darstellung der conformen Abbildung des Sphäroids in der Ebene,
die als Projectionsmethode der hannoverschen Gradmessung und Landesvermessung diente,
hat sich im Nachlass nicht gefunden. Die vorstehenden Entwickelungen sind mit Hülfe der
Aufzeichnungen in zwei Handbüchern und einer Reihe einzelner Blätter, die vielleicht von
\textsc{Gauss} als Rechenpapiere bei der Ableitung seiner Formeln benutzt wurden,
zusammengestellt worden.

Das Handbuch: »Den astronomischen Wissenschaften gewidmet« enthält die Formeln zur
Berechnung der geographischen Coordinaten, der Meridianconvergenz und des
Vergrösserungsverhältnisses aus den ebenen rechtwinkligen Coordinaten. Direct entnommen
sind ihm die Artikel [4], [9], [10], [11], ferner die Artikel über die Azimuthreduction [15]
mit der Tabelle für \(\log q\), [16], [17] und die über die Transformation der Coordinaten
[18], [19], [20]. Aus verschiedenen Stellen dieses Handbuches sind die Artikel [7], [13]
und [14] zusammengesetzt.

Ein zweites Handbuch mit dem Titel: »Kleine Aufsätze aus verschiedenen Theilen der
Mathematik« lieferte die Artikel [5], [26], [27] und [31]; für [27] wurde ausserdem noch
ein einzelnes Blatt benutzt.

Die Artikel [1], [2], [6], [8], [21] und [22] sind nach Aufzeichnungen des ersten
Handbuches und denen einzelner Blätter zusammengestellt worden.

Einzelnen Blättern entnommen sind [3] mit der dazu gehörigen Tabelle, [12], [23], [29]
und [32], sowie die zweite Tabelle zu [15], die hier vollständig mitgetheilt ist, weil keine
andere, auf einem andern Abplattungswerth als \(1:302{,}68\) beruhende, dafür vorhanden ist.
Diese Tabelle befindet sich in einem besondern Heftchen. Die Bezeichnungen der einzelnen
Columnen sind hier, wie auch bei der ersten Tabelle zu [15], zugefügt worden,
\textsc{Gauss} hatte über die erste Columne geschrieben: Corrige \(-26{,}264\), was,
wie bereits erwähnt ist, einer Verkleinerung der Ausgangsbreite um \(0^{\prime\prime}{,}85\)
entspricht. Die Tabelle zu [28], von der vorstehend nur ein Auszug gegeben ist --- sie
erstreckt sich im Original von \(\psi=5000000\,\mathrm m\) bis \(\psi=6500000\,\mathrm m\) ---
und die Tabelle unter [30] befinden sich auf demselben Blatte.

Die Artikel [24], [25] und [28] endlich sind nach Aufzeichnungen auf verschiedenen
Blättern zusammengesetzt.

\medskip
In den einzelnen Artikeln ist eine Anzahl von Änderungen vorgenommen worden.

\medskip
\noindent Bei [2]:\quad An Stelle der letzten Formel für \(c\) hat \textsc{Gauss} auf einem einzelnen Blatte
\[
c=\lambda\sin\varphi-
\frac{(1-ee\sin\varphi^2)^{\frac32}\operatorname{tang}\varphi}{6a^3(1-ee)^2}
\left\{1-ee+ee(3+ee)\cos\varphi^2+4e^4\cos\varphi^4\right\}y^3.
\]
\noindent »\quad [4]:\quad Bei der Formel für \(c\) fehlt bei ihm im Ausdruck für \(\log\operatorname{hyp} C'\) das Glied
\[
-\tfrac18\frac{1-ee\sin\varphi^2}{aa}yy.
\]
\noindent »\quad [7]:\quad An Stelle der ersten Formel steht im Original
\[
N+i\log\mathrm{Conv.}=\log f'(\xi)-\log f'(x+iy),\qquad N=\log n,
\]
\noindent\hspace*{3.5em}was aber wohl nur ein Schreibfehler ist.
\par}
\noindent\hfill \(25^{*}\)\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 196}\hfill{\small\textbf{BEMERKUNGEN.}}\hfill\null\par\medskip

{\small
\noindent Bei [8]:\quad Die letzte Formel, die sich auf einem einzelnen Blatte befindet, heisst dort
\[
n=1-\frac{\gamma}{2\alpha}yy+
\frac{\alpha\alpha\varepsilon-6\alpha\beta\delta+6\beta\beta\gamma}{24\alpha^3}y^4.
\]
\noindent »\quad [9]:\quad In der Formel für \(\log n\) fehlt bei \textsc{Gauss} im Coefficienten von \(y^6\) das Glied \(\tfrac1{720}A^{\mathrm{IV}}\).

\noindent »\quad [11]:\quad Im Original steht an Stelle der angegebenen Formeln für \(x\) und \(y\):
\[
\begin{aligned}
x&=\xi-\tfrac12\alpha\beta\lambda\lambda
+\tfrac1{24}(\alpha\beta^3+4\alpha\alpha\beta\gamma+\alpha^3\delta)\lambda^4\\
y&=\alpha\lambda-\tfrac16(\alpha\alpha\gamma+\alpha\beta\beta)\lambda^3.
\end{aligned}
\]
\noindent »\quad [12]:\quad Der Factor von \(y^6\) in der Formel für \(\xi\) lautet auf einem Zettel, der mit andern bei \textsc{Gauss} Tode auf seinem Schreibtische lag,
\[
\tfrac1{45}\alpha_1^5+\tfrac5{144}\alpha_1^3\beta_1
-\tfrac1{144}\alpha_1\alpha_1\gamma_1+\tfrac1{48}\alpha_1\beta_1\beta_1
+\tfrac1{72}\beta_1\gamma_1-\tfrac1{144}\alpha_1\delta_1+\tfrac1{720}\varepsilon_1.
\]
\noindent »\quad [13]:\quad In dem Ausdrucke für \(\mathrm g^{\mathrm V}(\mathrm F)\)
und entsprechend in der ersten Formel für \(y\) bei dem Factor von \(\lambda^5\),
S.\ 157, lautet der Werth in der Klammer im Original:
\[
(1-20cc+(24-57\delta)c^4+\ldots),
\]
\noindent während es heissen muss, wie vorn angegeben ist:
\[
(1-20cc+(24-58\delta)c^4+\ldots).
\]
\noindent »\quad [15]:\quad An Stelle von \(\log\mathfrak{B}=7{,}317\,8248-30\) hat
\textsc{Gauss}: \(\log\mathfrak{B}=7{,}317\,8148-30\); infolge dessen sind in der
zweiten Tabelle des Art.\ [15], S.\ 161 und 162, die Werthe für \(\log\beta\) um
eine Einheit der letzten Stelle zu erhöhen.

\noindent »\quad [16]:\quad Der Coefficient von \(R^3\) in der Formel für \(-n^*\sin\varphi\),
S.\ 164, lautet im Original
\[
\tfrac14c'+\frac{ab'}{24N}-\frac{a'b''}{24N}
+\frac{a^{\prime3}}{48NN}+\frac{aaa'}{24NN}.
\]
\noindent \textsc{Gauss} schreibt in der Formel für \(\log n^*\), S.\ 165 oben,
die Glieder zweiter Dimension
\[
-Cxx-2Dxy-Eyy;
\]
\noindent dazu passt aber die folgende Entwickelung nicht.

\noindent »\quad [17]:\quad Für \(r\), S.\ 168, ist im Original angegeben
\[
r=R+\tfrac23ttR^3+(\tfrac32tu-\tfrac12t^4)R^4\ldots;
\]
\noindent dem zufolge lautet weiter die Differentialgleichung für \(\psi\)
\[
\begin{aligned}
&\left(1+(2tt+t't')RR+(6tu-2t^4+2t'u')R^3\ldots\right)
 \frac{\partial\psi}{\partial R}\\
&\qquad+\left(-\tfrac23tt'R-(\tfrac12tu'+\tfrac32t'u+2t't^3)RR\ldots\right)
 \frac{\partial\psi}{\partial\theta}=0,
\end{aligned}
\]
\noindent woraus sich dann ergibt:
\[
\psi=\theta+\tfrac13tt'RR+\left((\tfrac12u+\tfrac23t^3)t'+\tfrac16tu'\right)R^3\ldots.
\]
\noindent »\quad [20]:\quad \textsc{Gauss} hat in der Formel für \(x+\Omega\) im Factor von \(\omega\)
\[
1-\tfrac12(1+tt)yy+(\tfrac5{24}-\tfrac{13}{24}tt-\tfrac{15}8t^4)y^4\ldots.
\]
\noindent »\quad [23]:\quad Im Original heisst der Coefficient von \(y^9\) in der Formel für \(x\), S.\ 175,
\[
\frac{18621\delta^4+48826\delta^5+48160\delta^6+21288\delta^7+3548\delta^8}{2835},
\]
\noindent und dem entsprechend der Coefficient von \(y^{10}\) in der Formel für \(xx\):
\[
\frac{316305\delta^4+831340\delta^5+822217\delta^6+363738\delta^7+60623\delta^8}{14175};
\]
\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 197}\par\medskip

{\small
\noindent In der darauf folgenden Formel für \(1-xx\) hat das Original als Coefficienten von \(y^8\):
\[
\frac{7029\delta^4+16182\delta^5+21574\delta^6+5798\delta^7+892\delta^8}{315}.
\]
\noindent Bei [24]:\quad Der Factor von \(\sin\varphi^5\cos\varphi\) in der zweiten Formel
für \(\psi\), S.\ 177 oben, heisst im Original:
\[
\tfrac{241}{480}e^6-\tfrac{3777}{30420}e^8.
\]
\noindent Als Ausdruck für \(\sin\varphi\cos\varphi\), S.\ 177, gibt \textsc{Gauss} an:
\[
\sin\omega\cos\omega\left(1+ee+e^4+e^6-\frac{12ee+25e^4+39e^6}{6}yy
+\frac{65e^4+258e^6}{15}y^4-\frac{146}{15}e^6y^6\right).
\]
\noindent Die Formel für \(\psi\), durch \(\omega\) ausgedrückt, S.\ 177 unten, lautet im Original:
\[
\begin{aligned}
\psi=\omega&+\sin2\omega\left(\frac18ee-\frac{13}{192}e^4+\frac{173}{1024}e^6
+\frac{29029}{368640}e^8\ldots\right)\\
&-\sin4\omega\left(\frac{47}{768}e^4-\frac{293}{3840}e^6+\frac{1220619}{884736}e^8\ldots\right)\\
&+\sin6\omega\left(\frac{979}{15360}e^6-\frac{4124089}{10321920}e^8\ldots\right)\\
&-\sin8\omega\left(\frac{12895751}{123863040}e^8\ldots\right).
\end{aligned}
\]
\noindent Bei \textsc{Gauss} heisst der Factor von \(-\sin2\varphi\) in der letzten Formel,
die \(\omega\) als Function von \(\varphi\) liefert, S.\ 178,
\[
\tfrac12ee+\tfrac5{24}e^4+\tfrac3{32}e^6+\tfrac{281}{11520}e^8.
\]
\noindent »\quad [26]:\quad Im Original steht an Stelle der ersten beiden Zeilen im Ausdruck
für \(\log\cos\varphi\):
\[
\begin{aligned}
\log\cos\varphi&=\log\cos\psi-6ff-63f^4-\frac{2192}3f^6-\frac{17559}2f^8\ldots\\
&\qquad+\left(6ff+42f^4+\frac{946}3f^6+2200f^8\ldots\right)\cos2\psi.
\end{aligned}
\]
\noindent »\quad [28]:\quad \textsc{Gauss} hat in der Formel, die \(\psi\) als Function
von \(\omega\) darstellt, S.\ 183,
\[
4{,}800\,0528\sin4\omega
\]
\[
\text{an Stelle von }4{,}700\,0528\sin4\omega,
\]
\noindent und dem entsprechend in der Rechnung bei [29], S.\ 188,
\(\log B=0{,}681\,2460\) an Stelle von \(\log B=0{,}672\,1028\). Dadurch wird bei ihm
der Werth von \(y\), S.\ 188, um \(0{,}007\,\mathrm m\) kleiner als vorn angegeben ist.

\noindent Der bei den Entwickelungen unter [28] benutzte Werth
\[
\log\frac{2\,.\,10^7}{\pi}ff=3{,}418\,9411.803.
\]
\noindent der auch der Tabelle, S.\ 184, die den Übergang von \(\psi\) zu \(\varphi\)
und \(\omega\) vermittelt, zu Grunde liegt, ist wahrscheinlich durch einen Schreibfehler
bei \textsc{Gauss} entstanden. Auf einem einzelnen Blatte ist nemlich dem eben
angegebenen Werthe von \(\log\frac{2\,.\,10^7}{\pi}ff\) beigefügt: \(n=302{,}78\).
Das trifft aber nicht zu, sondern zu diesem Werthe der Abplattung gehört
\[
\log\frac{2\,.\,10^7}{\pi}ff=3{,}418\,9451.803.
\]
\par}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 198}\hfill{\small\textbf{BEMERKUNGEN.}}\hfill\null\par\medskip

{\small
\noindent Bei [31]:\quad In der zweiten Formel für \(\log\operatorname{tang}\tfrac12 p\), S.\ 191, steht im Original:
\[
\begin{array}{cccc@{\quad}ccc@{\quad}rcl}
\text{im}&\text{Coefficienten}&\text{von}&-\cos q&
 \text{an}&\text{Stelle}&\text{von}&\tfrac{11}{48}a^3&:&\tfrac{11}{24}a^3\\
\text{»}&\text{»}&\text{»}&-\cos3q&
 \text{»}&\text{»}&\text{»}&\tfrac3{32}a^3&:&\tfrac3{16}a^3\\
\text{»}&\text{»}&\text{»}&-\cos5q&
 \text{»}&\text{»}&\text{»}&\tfrac1{96}a^3&:&\tfrac1{48}a^3.
\end{array}
\]
\noindent Infolge dessen heisst es bei \textsc{Gauss}:
\[
\begin{aligned}
\log\operatorname{tang}(45^\circ+\tfrac12\omega)
 &=\log\operatorname{tang}(45^\circ+\tfrac12\psi)
 -\left(4ff+4f^4+\frac{40}3f^6-22f^8\ldots\right)\sin\psi\\
 &\quad-\left(\frac83f^4+\frac{34}3f^6+59f^8\ldots\right)\sin3\psi
 -\left(\frac{98}{15}f^6+\frac{247}3f^8\ldots\right)\sin5\psi\\
 &\quad-\left(\frac{400}{21}f^8\ldots\right)\sin7\psi.
\end{aligned}
\]
\noindent Als numerische Werthe der Coefficienten dieser Reihe gibt \textsc{Gauss} an:
\[
\begin{array}{r@{\quad}l@{\quad}l@{\quad}l}
10494{,}784\,2962\,\mathrm m;&2{,}888\,891\,3195\,\mathrm m;&
0{,}002\,927\,170\,360\,\mathrm m;&0{,}000\,003\,499\,170\,05\,\mathrm m;\\
340^{\prime\prime}{,}031\,0112;&0^{\prime\prime}{,}093\,600\,078\,75;&
0^{\prime\prime}{,}000\,094\,840\,32;&0^{\prime\prime}{,}000\,000\,113\,373\,11;
\end{array}
\]
\noindent und als Schlussformeln:
\[
\begin{aligned}
\lambda={}&\operatorname{arc}\operatorname{tang}\frac{\sin iy}{i\cos x}\\
&-340^{\prime\prime}{,}031\,0112\cos x\frac{\sin iy}{i}
 -0^{\prime\prime}{,}093\,6001\cos3x\frac{\sin3iy}{i}\\
&-0^{\prime\prime}{,}000\,0948\cos5x\frac{\sin5iy}{i}
 -0^{\prime\prime}{,}000\,0001\cos7x\frac{\sin7iy}{i},
\end{aligned}
\]
\[
\begin{aligned}
\log\operatorname{tang}(45^\circ+\tfrac12\Omega)
={}&\log\surd\frac{\cos iy+\sin x}{\cos iy-\sin x}\\
&-0{,}000\,715\,9403\sin x\cos iy
 -0{,}000\,000\,1971\sin3x\cos3iy\\
&-0{,}000\,000\,0002\sin5x\cos5iy.
\end{aligned}
\]
\noindent Bei [32]:\quad Im Ausdruck für \(S\), S.\ 194, fehlt im Original der Factor \(\tfrac12\).
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}

Zu den Formeln selbst möge noch folgendes bemerkt werden.

Die Grundformeln der \textsc{Gauss}schen Entwickelung, Art.\ [1], erhält man, indem man
die Ebene conform auf das Sphäroid überträgt. Die Aufgabe ist also die Umkehrung der im
Art.\ 12 der »Allgemeinen Auflösung der Aufgabe: Die Theile einer gegebnen Fläche auf einer
andern gegebnen Fläche so abzubilden, dass die Abbildung dem Abgebildeten in den kleinsten
Theilen ähnlich wird«, Bd.\ IV, S.\ 205 u.\ f., behandelten Übertragung. Es tritt aber hier
die Bedingung hinzu, dass die Strecken auf der Abscissenaxe in der Ebene den entsprechenden
Bögen eines bestimmten Meridians, des Hauptmeridians, gleich sein sollen.
Sind \(x,y\) die rechtwinkligen Coordinaten eines Punktes in der Ebene, \(\Phi,\lambda\) die
geographischen Coordinaten des entsprechenden Punktes auf dem Sphäroid, so ist im Anschluss
an Art.\ 12:
\[
\omega=\mathrm dx^2+\mathrm dy^2,
\]
\noindent und die Differentialgleichung \(\omega=0\) gibt \(x\pm iy=\mathrm{const.}\)

Ferner ist
\[
\begin{aligned}
\Omega&=\frac{aa(1-ee)^2}{(1-ee\sin\Phi^2)^3}\,\mathrm d\Phi^2
 +\frac{aa\cos\Phi^2}{1-ee\sin\Phi^2}\,\mathrm d\lambda^2\\
&=\frac{aa\cos\Phi^2}{1-ee\sin\Phi^2}
\left\{\left(\frac{1-ee}{(1-ee\sin\Phi^2)\cos\Phi}\right)^2
 \mathrm d\Phi^2+\mathrm d\lambda^2\right\};
\end{aligned}
\]
\noindent die Differentialgleichung \(\Omega=0\) ergibt mithin
\[
\frac{1-ee}{(1-ee\sin\Phi^2)\cos\Phi}\,\mathrm d\Phi\pm i\,\mathrm d\lambda=0,
\]
\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 199}\par\medskip

{\small
\noindent oder wenn
\begin{equation*}
\frac{(1-ee\sin\Phi^2)\cos\Phi}{1-ee}=\Theta(\Phi)
\tag*{1)}
\end{equation*}
\noindent gesetzt wird,
\[
\frac{\mathrm d\Phi}{\Theta(\Phi)}\pm i\,\mathrm d\lambda=0,
\]
\noindent deren Integral
\[
\int\frac{\mathrm d\Phi}{\Theta(\Phi)}\pm i\lambda=\mathrm{const.},
\]
\noindent oder
\begin{equation*}
\mathrm F(\Phi)=\int\frac{\mathrm d\Phi}{\Theta(\Phi)}
=\log\operatorname{hyp}\operatorname{tang}(45^\circ+\tfrac12\Phi)
+\tfrac12 e\log\operatorname{hyp}\frac{1-e\sin\Phi}{1+e\sin\Phi}
\tag*{2)}
\end{equation*}
\noindent gesetzt:
\[
\mathrm F(\Phi)\pm i\lambda=\mathrm{const.}
\]
\noindent ist.

Zu der Breite \(\Phi\) soll der Meridianbogen \(\xi\) gehören, vom Äquator ab gerechnet,
so dass also auch
\begin{equation*}
\mathrm F(\Phi)=f(\xi)=\int\frac{\mathrm d\Phi}{\Theta(\Phi)}
\tag*{3)}
\end{equation*}
\noindent ist.

Bedeutet \(\mathfrak F\) eine willkürliche Function, so wird mithin die Ebene conform
auf das Ellipsoid übertragen durch die Gleichung
\[
f(\xi)+i\lambda=\mathfrak F(x+iy).
\]
Nun soll aber jede Strecke auf der Abscissenaxe gleich dem entsprechenden Meridianbogen
sein. Für \(\lambda=0\) muss also \(\xi=x\) und \(y=0\) sein; folglich wird
\[
f(x)=\mathfrak F(x).
\]
\noindent Mithin lautet die Übertragungsgleichung:
\begin{equation*}
f(\xi)+i\lambda=\mathrm F(\Phi)+i\lambda=f(x+iy).
\tag*{4)}
\end{equation*}
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}

Die Ableitung der Formeln für das Vergrösserungsverhältniss, Art.\ [6] bis [10],
kann wie folgt geschehen.

Da
\[
\begin{gathered}
\mathrm df(\xi)=\frac{\mathrm d\Phi}{\Theta(\Phi)}
=\frac{(1-ee)\,\mathrm d\Phi}{\cos\Phi(1-ee\sin\Phi^2)}\\
f'(\xi)=\frac{1-ee}{\cos\Phi(1-ee\sin\Phi^2)}
\,.\,\frac{(1-ee\sin\Phi^2)^{\frac32}}{a(1-ee)}
=\frac{\surd(1-ee\sin\Phi^2)}{a\cos\Phi},
\end{gathered}
\]
\noindent wobei \(\xi\) mit \(\Phi\) wächst, also nach Norden positiv angenommen ist, so wird
\[
\begin{aligned}
\frac1{nn}=\frac{\Omega}{\omega}
 &=\left(\frac1{f'(\xi)}\right)^2
 \frac{(\mathrm df(\xi))^2+\mathrm d\lambda^2}{\mathrm dx^2+\mathrm dy^2}
 =\left(\frac1{f'(\xi)}\right)^2
 \frac{\mathrm d(f(\xi)+i\lambda)}{\mathrm d(x+iy)}
 \,.\,\frac{\mathrm d(f(\xi)-i\lambda)}{\mathrm d(x-iy)}\\
 &=\left(\frac1{f'(\xi)}\right)^2
 \left\{\left(\frac{\partial\lambda}{\partial x}\right)^2+
 \left(\frac{\partial\lambda}{\partial y}\right)^2\right\}.
\end{aligned}
\]
Führt man die Meridianconvergenz \(c\) ein, so ist zunächst
\(\operatorname{tang}c=-\dfrac{\mathrm dy}{\mathrm dx}\), wo
\(\dfrac{\mathrm dy}{\mathrm dx}\) aus der Gleichung
\(\lambda=\mathrm{const.}\) erhalten wird; mithin ist
\par}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 200}\hfill{\small\textbf{BEMERKUNGEN.}}\hfill\null\par\medskip

{\small
\[
\frac1{\cos c^2}=\frac{\left(\dfrac{\partial\lambda}{\partial x}\right)^2
 +\left(\dfrac{\partial\lambda}{\partial y}\right)^2}
 {\left(\dfrac{\partial\lambda}{\partial y}\right)^2},\qquad
\frac1{\sin c^2}=\frac{\left(\dfrac{\partial\lambda}{\partial x}\right)^2
 +\left(\dfrac{\partial\lambda}{\partial y}\right)^2}
 {\left(\dfrac{\partial\lambda}{\partial x}\right)^2},
\]
\noindent und daher
\begin{equation*}
\left\{\begin{aligned}
\frac{\partial\lambda}{\partial y}
 &=\phantom{-}\frac{\partial f(\xi)}{\partial x}=\frac1n f'(\xi)\cos c=u\\
\frac{\partial\lambda}{\partial x}
 &=-\frac{\partial f(\xi)}{\partial y}=\frac1n f'(\xi)\sin c=v.
\end{aligned}\right.
\tag*{1)}
\end{equation*}
Einfacher ergeben sich diese Formeln, wenn man bedenkt, dass in der Ebene (vorausgesetzt
dass \(x\) nach Norden positiv ist und \(y\) mit \(\lambda\) wächst) für das Bild eines
Elements des Parallelkreises:
\begin{equation*}
\frac{n\,.\,a\cos\Phi}{\surd(1-ee\sin\Phi^2)}\,\mathrm d\lambda
=\frac n{f'(\xi)}\,\mathrm d\lambda=\mathrm dx\sin c+\mathrm dy\cos c
\tag*{2)}
\end{equation*}
\noindent ist.

Aus 1) erhält man:
\begin{equation*}
\frac1{nn}=\left(\frac u{f'(\xi)}\right)^2+\left(\frac v{f'(\xi)}\right)^2.
\tag*{3)}
\end{equation*}
Vermittelst dieser Formel hat \textsc{Gauss} in [6] das Vergrösserungsverhältniss berechnet.

Man hätte dasselbe noch etwas leichter durch die aus 3) sich ergebende Formel
\begin{equation*}
\frac1{nn}=\left(\frac{\partial\xi}{\partial x}\right)^2+
\left(\frac{\partial\xi}{\partial y}\right)^2
\tag*{4)}
\end{equation*}
\noindent erhalten. Direct findet man diese Formel, indem man für das Bild eines Elements
des Meridians ansetzt:
\[
\frac{n\,.\,a(1-ee)}{\surd(1-ee\sin\Phi^2)^3}\,\mathrm d\Phi
=n\,\mathrm d\xi=\mathrm dx\cos c-\mathrm dy\sin c,
\]
\noindent woraus folgt
\[
\frac{\partial\xi}{\partial x}=\frac1n\cos c,\qquad
\frac{\partial\xi}{\partial y}=-\frac1n\sin c.
\]
Nach 1) ist ferner
\[
\frac1{f'(\xi)}\left\{\frac{\partial f(\xi)}{\partial x}
+i\frac{\partial\lambda}{\partial x}\right\}
=\frac1n(\cos c+i\sin c)
\]
\noindent oder
\[
\frac{f'(x+iy)}{f'(\xi)}=\frac1n e^{ic},
\]
\noindent oder wenn
\[
\log n=N
\]
\noindent gesetzt wird,
\begin{equation*}
N-ic=\log f'(\xi)-\log f'(x+iy).
\tag*{5)}
\end{equation*}
Den hieraus folgenden Werth
\[
N=\log f'(\xi)-\text{Pars Real. }\log f'(x+iy)
\]
\noindent erhält man auch sofort aus der zuerst angegebenen Formel auf der vorigen Seite.
Nach dieser wird
\[
n=\frac{f'(\xi)}{\surd\{f'(x+iy)f'(x-iy)\}}.
\]
Wird die Gleichung 5) zweimal nach \(x\) und \(y\) differentiirt, so findet man wegen 4),
wenn man
\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 201}\par\medskip

{\small
\noindent ausserdem berücksichtigt, dass
\[
\frac{\partial\partial f(\xi)}{\partial x^2}
+\frac{\partial\partial f(\xi)}{\partial y^2}=0
\]
\noindent ist:
\begin{equation*}
\frac{\partial\partial c}{\partial x^2}
+\frac{\partial\partial c}{\partial y^2}=0
\tag*{6)}
\end{equation*}
\noindent und
\begin{equation*}
\frac{\partial\partial N}{\partial x^2}
+\frac{\partial\partial N}{\partial y^2}
=\frac1{nn}\frac{f'''(\xi)f'(\xi)-2(f''(\xi))^2}{(f'(\xi))^2}
=-\frac1{nn}\frac{\theta''(\xi)}{\theta(\xi)},
\tag*{7)}
\end{equation*}
\noindent wo
\[
\theta(\xi)=\frac1{f'(\xi)}=\frac{a\cos\Phi}{\surd(1-ee\sin\Phi^2)}
\]
\noindent ist.

Da hienach \(\theta'(\xi)=-\sin\Phi\) und
\(\theta''(\xi)=-\cos\Phi\dfrac{(1-ee\sin\Phi^2)^{\frac32}}{a(1-ee)}\) ist, da ferner
\[
r=\frac{a(1-ee)}{\surd(1-ee\sin\Phi^2)^3},\qquad
r'=\frac{a}{\surd(1-ee\sin\Phi^2)},
\]
\noindent so wird
\begin{equation*}
\frac{\partial\partial N}{\partial x^2}
+\frac{\partial\partial N}{\partial y^2}=\frac1{rr'nn}.
\tag*{8)}
\end{equation*}
\noindent Vergl.\ Band VIII, S.\ 385.
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}

Zu der in den Art.\ [15] und [16] gegebenen Azimuthreduction ist noch folgendes zu
bemerken (vergl.\ den Brief an \textsc{Schumacher} vom 25.\ Junius 1831).
\textsc{Gauss} versteht unter dem Azimuth in plano des Punktes \(x_2,y_2\) im Punkte
\(x_1,y_1\) den Winkel, welchen die beide Punkte verbindende gerade Linie mit der durch
\(x_1,y_1\) gezogenen Parallelen zur \(x\)-Axe bildet. Das Azimuth auf dem Sphäroid ist
dagegen der Winkel, den die geodätische Linie in dem Punkte, der \(x_1,y_1\) entspricht,
mit derjenigen Curve bildet, deren Darstellung in der Ebene eine Parallele zur
Abscissenaxe ist. Ist \(x\) nach Süden positiv, und bezeichnet im Punkte \((x_1y_1)\):
\(T\) das astronomische Azimuth, \(t\) das Azimuth auf dem Sphäroid, \(\theta\) das
Azimuth in plano, \(c\) die Meridianconvergenz, und \(\psi\) den Winkel, den das Bild
der geodätischen Linie mit der Geraden durch \((x_1y_1)\) und \((x_2y_2)\) bildet, so ist
\[
T=t-c,\qquad \theta=t-\psi.
\]
Die unter [15] aufgeführten Formeln zur Reduction des Azimuthes auf dem Sphäroid auf
das Azimuth in plano ergeben sich aus der im Art.\ [16], S.\ 166, abgeleiteten
Gleichung für \(\psi\), wenn darin die Glieder zweiter Ordnung vernachlässigt werden.
Alsdann ist
\[
\psi=\tfrac12 B_{\frac13}\,.\,(x_2-x_1)-\tfrac12 A_{\frac13}\,.\,(y_2-y_1).
\]
Die Coordinaten \(x_1,y_1\) entsprechen dem Anfangspunkte und die Coordinaten \(x_2,y_2\)
dem Endpunkte der geodätischen Linie. Um die Coefficienten \(A_{\frac13}\) und
\(B_{\frac13}\) zu erhalten, ist \(\log n\) als Function der Coordinaten darzustellen.
Es sei \(x,y\) ein beliebiger Punkt, dem auf dem Ellipsoid ein Punkt mit der Breite
\(\varphi\) entspreche. Setzt man dann
\begin{equation*}
\tfrac12\frac{(1-ee\sin\varphi^2)^2}{aa(1-ee)}=\alpha
\tag*{1)}
\end{equation*}
\par}
\noindent\textsc{ix.}\hfill 26\hspace*{.12\linewidth}\par
\endgroup

\begingroup
\clearpage
\noindent202\hfill\textsc{Bemerkungen.}\hfill\mbox{}\par\medskip
\begingroup\footnotesize
\[
\begin{array}{r@{\qquad}l}
2)&\displaystyle \tfrac1{12}\frac{(1-ee\sin\varphi^2)^3}{a^4(1-ee)^3}
\{1-3ee+(ee+15e^4)\sin\varphi^2-14e^4\sin\varphi^4\}=\beta,
\end{array}
\]
so ist nach Art.~[7], S.~154:
\[
\log n=\alpha yy-\beta y^4+\cdots.
\]
Es sei $x$ nach Süden positiv, so dass
\[
\begin{array}{r@{\qquad}l}
3)&\displaystyle\frac{\partial\alpha}{\partial x}
=\frac{\partial\alpha}{\partial\varphi}.\frac{\mathrm d\varphi}{\mathrm dx}
=+\frac{ee\sin2\varphi(1-ee\sin\varphi^2)^{\frac52}}{a^3(1-ee)^2}=\gamma
\end{array}
\]
wird. Für einen Punkt $x+x'$, $y+y'$ ist mithin:
\[
\begin{aligned}
\log n&=(\alpha+\gamma x'+\cdots)(yy+2yy'+y'y')-(\beta+\cdots)(y^4+4y^3y'+\cdots)+\cdots\\
&=\alpha yy-\beta y^4+\cdots+(\gamma yy-\cdots)x'+(2\alpha y-4\beta y^3+\cdots)y'\cdots.
\end{aligned}
\]
Also ist nach [16], S.~165, mit der angegebenen Vernachlässigung:
\[
A=\gamma yy,\qquad B=2\alpha y-4\beta y^3.
\]
Folglich wird für den Punkt, dessen Coordinaten
\[
\begin{gathered}
x_1+\tfrac13(x_2-x_1)=\xi\\
y_1+\tfrac13(y_2-y_1)=\eta
\end{gathered}
\]
sind:
\[
A_{\frac13}=\gamma\eta\eta,\qquad B_{\frac13}=2\alpha\eta-4\beta\eta^3,
\]
wobei jetzt $\alpha$, $\beta$, $\gamma$ zur Abscisse $\xi$ gehören.

Damit ergibt sich aber für $\psi$:
\[
\psi=(\alpha\eta-2\beta\eta^3)(x_2-x_1)-\tfrac12\gamma\eta\eta(y_2-y_1)
\]
oder
\[
\begin{array}{r@{\qquad}l}
4)&-\psi=-\alpha\eta(x_2-x_1)+2\beta\eta^3(x_2-x_1)+\tfrac12\gamma\eta\eta(y_2-y_1).
\end{array}
\]
$\alpha$, $2\beta$, $\tfrac12\gamma$ sind dieselben Grössen wie $\alpha$, $\beta$, $\gamma$ auf S.~159.
\begin{center}\rule{4cm}{.4pt}\end{center}
\bigskip
An Stelle der Formeln für die \textsc{Mercator}sche Projection bei der Übertragung der Kugelfläche in der Ebene, Art.~[29], S.~185, kann man sich auch der Formeln des Art.~[13] bedienen, wenn man in ihnen $\delta=0$ setzt. Gehört zu dem Punkte $x'$, $y'$ in der Ebene der Punkt $\Omega$, $\lambda$ auf der Kugel, so ist der Gleichung
\[
x'+iy'=\mathrm g(\mathrm F(\Omega)+i\lambda),\qquad
\mathrm F(\Omega)=\int\frac{\mathrm d\Omega}{\cos\Omega}
=\log\operatorname{hyp}\operatorname{tang}(45^\circ+\tfrac12\Omega),
\]
entsprechend, wenn jetzt $x'$ nach Norden positiv genommen wird, und wenn unter $\omega$ der Meridianbogen vom Äquator bis zur Breite $\Omega$ verstanden wird $\left(\omega=10000000.\frac{\Omega^\circ}{90^\circ}\right)$:
\[
\begin{aligned}
x'&=\omega+\frac r4\sin2\Omega.\lambda\lambda+\frac r{48}\sin2\Omega(6\cos\Omega^2-1)\lambda^4\cdots\\
y'&=r\cos\Omega.\lambda+\frac r6\cos\Omega\cos2\Omega.\lambda^3
+\frac r{120}\cos\Omega(1-20\cos\Omega^2+24\cos\Omega^4)\lambda^5\cdots;
\end{aligned}
\]
\[
r=\frac{20000000}{\pi}.
\]
\par\endgroup
\clearpage
\noindent\mbox{}\hfill\textsc{Conforme Abbildung des Sphäroids in der Ebene.}\hfill203\par\medskip
\begingroup\footnotesize
Für
\[
\begin{array}{rcl@{\qquad}rcl}
\Omega&=&53^\circ13'3''{,}6353&\lambda&=&1^\circ48'24''{,}7109=6504''{,}7109\\
2\Omega&=&106\quad26\quad7{,}2706&&&
\end{array}
\]
ist
\begin{center}
\begin{tikzpicture}[x=.007cm,y=-.007cm,every node/.style={anchor=base west,inner sep=0pt,font=\fontsize{7.5}{9}\selectfont},line width=.3pt]
\node at (0,0) {$\lambda$};
\node at (72,0) {$.$};
\node at (96,0) {$.$};
\node at (120,0) {$.$};
\node at (144,0) {$.$};
\node at (168,0) {$.$};
\node at (192,0) {$.$};
\node at (216,0) {$.$};
\node at (240,0) {$.$};
\node at (264,0) {$.$};
\node at (288,0) {$.$};
\node at (312,0) {$.$};
\node at (336,0) {$.$};
\node at (360,0) {$3{,}813\,2279\,992$};
\node at (0,70) {$1:206264{,}8$};
\node at (288,70) {$.$};
\node at (312,70) {$.$};
\node at (336,70) {$.$};
\node at (360,70) {$4{,}685\,5748\,668$};
\draw (360,82)--(650,82);
\node at (360,140) {$8{,}498\,8028\,660$};
\node at (780,0) {$r$};
\node at (837,0) {$.$};
\node at (861,0) {$.$};
\node at (885,0) {$.$};
\node at (909,0) {$.$};
\node at (933,0) {$.$};
\node at (957,0) {$.$};
\node at (981,0) {$.$};
\node at (1005,0) {$6{,}803\,8801$};
\node at (780,70) {$\lambda\lambda$};
\node at (861,70) {$.$};
\node at (885,70) {$.$};
\node at (909,70) {$.$};
\node at (933,70) {$.$};
\node at (957,70) {$.$};
\node at (981,70) {$.$};
\node at (1005,70) {$6{,}997\,6057$};
\node at (780,140) {$\frac14$};
\node at (837,140) {$.$};
\node at (861,140) {$.$};
\node at (885,140) {$.$};
\node at (909,140) {$.$};
\node at (933,140) {$.$};
\node at (957,140) {$.$};
\node at (981,140) {$.$};
\node at (1005,140) {$9{,}397\,9400$};
\node at (780,210) {$\sin2\Omega$};
\node at (933,210) {$.$};
\node at (957,210) {$.$};
\node at (981,210) {$.$};
\node at (1005,210) {$9{,}981\,8818$};
\draw (1005,224)--(1215,224);
\node at (1005,280) {$3{,}181\,3076$};
\node at (1340,0) {$r$};
\node at (1387,0) {$.$};
\node at (1411,0) {$.$};
\node at (1435,0) {$.$};
\node at (1459,0) {$.$};
\node at (1483,0) {$.$};
\node at (1507,0) {$.$};
\node at (1531,0) {$.$};
\node at (1555,0) {$6{,}80388$};
\node at (1340,70) {$\lambda^4$};
\node at (1387,70) {$.$};
\node at (1411,70) {$.$};
\node at (1435,70) {$.$};
\node at (1459,70) {$.$};
\node at (1483,70) {$.$};
\node at (1507,70) {$.$};
\node at (1531,70) {$.$};
\node at (1555,70) {$3{,}99521$};
\node at (1340,140) {$\frac1{48}$};
\node at (1411,140) {$.$};
\node at (1435,140) {$.$};
\node at (1459,140) {$.$};
\node at (1483,140) {$.$};
\node at (1507,140) {$.$};
\node at (1531,140) {$.$};
\node at (1555,140) {$8{,}31876$};
\node at (1340,210) {$\sin2\Omega$};
\node at (1483,210) {$.$};
\node at (1507,210) {$.$};
\node at (1531,210) {$.$};
\node at (1555,210) {$9{,}98188$};
\node at (1555,280) {$0{,}06115$};
\draw (1555,295)--(1720,295);
\node at (1555,350) {$9{,}16088$};
\node at (1840,0) {$6$};
\node at (1882,0) {$.$};
\node at (1906,0) {$.$};
\node at (1930,0) {$.$};
\node at (1954,0) {$.$};
\node at (1978,0) {$.$};
\node at (2002,0) {$.$};
\node at (2026,0) {$.$};
\node at (2050,0) {$0{,}77815$};
\node at (1840,70) {$\cos\Omega^2$};
\node at (1978,70) {$.$};
\node at (2002,70) {$.$};
\node at (2026,70) {$.$};
\node at (2050,70) {$9{,}55453$};
\draw (2050,84)--(2210,84);
\node at (2050,140) {$0{,}33268$};
\node at (2050,210) {$2{,}1512$};
\node at (2050,280) {$1{,}1512$};
\node at (1735.00,280) {$.$};
\node at (1757.69,280) {$.$};
\node at (1780.38,280) {$.$};
\node at (1803.08,280) {$.$};
\node at (1825.77,280) {$.$};
\node at (1848.46,280) {$.$};
\node at (1871.15,280) {$.$};
\node at (1893.85,280) {$.$};
\node at (1916.54,280) {$.$};
\node at (1939.23,280) {$.$};
\node at (1961.92,280) {$.$};
\node at (1984.62,280) {$.$};
\node at (2007.31,280) {$.$};
\node at (2030.00,280) {$.$};
\node at (1005,350) {$.$};
\node at (2070,445) {$.$};
\node at (1080,430) {$+1518{,}1250$};
\node at (1080,500) {$+\phantom{1518}0{,}1448$};
\draw (1080,518)--(1360,518);
\node at (260,570) {$\omega=5913075{,}164\ \mathrm m$};
\node at (820,570) {$x'-\omega=+1518{,}270\ \mathrm m$};
\node at (1510,570) {$x'=5914593{,}434\ \mathrm m.$};

\node at (90,660) {$r$};
\node at (136,660) {$.$};
\node at (160,660) {$.$};
\node at (184,660) {$.$};
\node at (208,660) {$.$};
\node at (232,660) {$.$};
\node at (256,660) {$.$};
\node at (280,660) {$6{,}803\,8801\,230$};
\node at (90,730) {$\lambda$};
\node at (136,730) {$.$};
\node at (160,730) {$.$};
\node at (184,730) {$.$};
\node at (208,730) {$.$};
\node at (232,730) {$.$};
\node at (256,730) {$.$};
\node at (280,730) {$8{,}498\,8028\,660$};
\node at (90,800) {$\cos\Omega$};
\node at (208,800) {$.$};
\node at (232,800) {$.$};
\node at (256,800) {$.$};
\node at (280,800) {$9{,}777\,2647\,719$};
\draw (280,818)--(580,818);
\node at (280,870) {$5{,}079\,9477\,609$};
\node at (340,940) {$120211{,}982$};
\node at (400,1010) {$-5{,}637$};
\node at (400,1080) {$-0{,}005$};
\draw (280,1098)--(580,1098);
\node at (130,1160) {$y'=+120206{,}340\ \mathrm m.$};
\node at (700,660) {$\frac16$};
\node at (752,660) {$.$};
\node at (776,660) {$.$};
\node at (800,660) {$.$};
\node at (824,660) {$.$};
\node at (848,660) {$.$};
\node at (872,660) {$.$};
\node at (896,660) {$.$};
\node at (920,660) {$9{,}22185$};
\node at (700,730) {$r$};
\node at (752,730) {$.$};
\node at (776,730) {$.$};
\node at (800,730) {$.$};
\node at (824,730) {$.$};
\node at (848,730) {$.$};
\node at (872,730) {$.$};
\node at (896,730) {$.$};
\node at (920,730) {$6{,}80388$};
\node at (700,800) {$\lambda^3$};
\node at (752,800) {$.$};
\node at (776,800) {$.$};
\node at (800,800) {$.$};
\node at (824,800) {$.$};
\node at (848,800) {$.$};
\node at (872,800) {$.$};
\node at (896,800) {$.$};
\node at (920,800) {$5{,}49641$};
\node at (700,870) {$\cos\Omega$};
\node at (824,870) {$.$};
\node at (848,870) {$.$};
\node at (872,870) {$.$};
\node at (896,870) {$.$};
\node at (920,870) {$9{,}77726$};
\node at (700,940) {$\cos2\Omega$};
\node at (848,940) {$.$};
\node at (872,940) {$.$};
\node at (896,940) {$.$};
\node at (920,940) {$9{,}45168_n$};
\draw (920,955)--(1080,955);
\node at (920,1010) {$0{,}75108_n$};
\node at (1220,660) {$20$};
\node at (1272,660) {$.$};
\node at (1296,660) {$.$};
\node at (1320,660) {$.$};
\node at (1344,660) {$.$};
\node at (1368,660) {$.$};
\node at (1392,660) {$.$};
\node at (1416,660) {$.$};
\node at (1440,660) {$1{,}30103$};
\node at (1220,730) {$\cos\Omega^2$};
\node at (1344,730) {$.$};
\node at (1368,730) {$.$};
\node at (1392,730) {$.$};
\node at (1416,730) {$.$};
\node at (1440,730) {$9{,}55453$};
\draw (1440,748)--(1600,748);
\node at (1440,800) {$0{,}85556$};
\node at (1400,870) {$+1$};
\node at (1400,940) {$-7{,}1707$};
\node at (1400,1010) {$+3{,}0851$};
\draw (1460,1025)--(1610,1025);
\node at (1400,1080) {$-3{,}0856$};
\node at (1740,660) {$24$};
\node at (1802,660) {$.$};
\node at (1826,660) {$.$};
\node at (1850,660) {$.$};
\node at (1874,660) {$.$};
\node at (1898,660) {$.$};
\node at (1922,660) {$.$};
\node at (1946,660) {$.$};
\node at (1970,660) {$1{,}38021$};
\node at (1740,730) {$\cos\Omega^4$};
\node at (1874,730) {$.$};
\node at (1898,730) {$.$};
\node at (1922,730) {$.$};
\node at (1946,730) {$.$};
\node at (1970,730) {$9{,}10906$};
\draw (1970,748)--(2130,748);
\node at (1970,800) {$0{,}48927$};
\node at (1740,870) {$1:120$};
\node at (1874,870) {$.$};
\node at (1898,870) {$.$};
\node at (1922,870) {$.$};
\node at (1946,870) {$.$};
\node at (1970,870) {$7{,}92082$};
\node at (1740,940) {$r$};
\node at (1778,940) {$.$};
\node at (1802,940) {$.$};
\node at (1826,940) {$.$};
\node at (1850,940) {$.$};
\node at (1874,940) {$.$};
\node at (1898,940) {$.$};
\node at (1922,940) {$.$};
\node at (1946,940) {$.$};
\node at (1970,940) {$6{,}80388$};
\node at (1740,1010) {$\lambda^5$};
\node at (1802,1010) {$.$};
\node at (1826,1010) {$.$};
\node at (1850,1010) {$.$};
\node at (1874,1010) {$.$};
\node at (1898,1010) {$.$};
\node at (1922,1010) {$.$};
\node at (1946,1010) {$.$};
\node at (1970,1010) {$2{,}49401$};
\node at (1970,1080) {$0{,}48934_n$};
\draw (1970,1098)--(2130,1098);
\node at (1970,1160) {$7{,}70805_n$};
\node at (1620.00,1080) {$.$};
\node at (1643.21,1080) {$.$};
\node at (1666.43,1080) {$.$};
\node at (1689.64,1080) {$.$};
\node at (1712.86,1080) {$.$};
\node at (1736.07,1080) {$.$};
\node at (1759.29,1080) {$.$};
\node at (1782.50,1080) {$.$};
\node at (1805.71,1080) {$.$};
\node at (1828.93,1080) {$.$};
\node at (1852.14,1080) {$.$};
\node at (1875.36,1080) {$.$};
\node at (1898.57,1080) {$.$};
\node at (1921.79,1080) {$.$};
\node at (1945.00,1080) {$.$};
\end{tikzpicture}
\end{center}
\begin{center}\rule{4cm}{.4pt}\end{center}
Zu Art.~[30] sei bemerkt: Die \textsc{Gauss}sche Logarithmentafel (v.~\textsc{Zachs} Monatliche Correspondenz. XXVI.~Band. Gotha 1812, S.~498---528) gibt
\[
\mathrm A=\log n,\qquad\mathrm B=\log\left(1+\frac1n\right),\qquad
\mathrm C=\log(1+n),
\]
wo $n$ eine positive Zahl bedeutet. $\mathrm A+\mathrm B=\mathrm C$.

Setzt man $\mathrm C=2\log\sec\psi=\frac{k\pi y}{10^7}$, so wird $\mathrm A=2\log\operatorname{tang}\psi$, $\mathrm B=-2\log\sin\psi$; und setzt man $\mathrm B=2\log\sec\psi=\frac{k\pi y}{10^7}$, so wird $\mathrm A=-2\log\operatorname{tang}\psi$, $\mathrm C=-2\log\sin\psi$. Damit findet man die angegebenen Werthe für $\log\frac{\sin iy}{i}=\log\frac{\sin\psi^2}{2\cos\psi}$.
\begin{center}\rule{4cm}{.4pt}\end{center}
\bigskip
Die beiden Formeln unter [32] erhält man wie folgt.

Setzt man $\Phi=90^\circ-p$, so ist nach 2) und 3), S.~199, wenn der Anfangspunkt der Coordinaten einem bestimmten Punkte des Hauptmeridians entspricht:
\[
\begin{array}{r@{\qquad}l}
1)&\displaystyle\mathrm f(\xi)=\log\operatorname{hyp}
\left(\operatorname{cotang}\frac p2.\left(\frac{1-e\cos p}{1+e\cos p}\right)^{\frac12e}\right)-K,
\end{array}
\]
\par\endgroup
\vfill\noindent\hfill26\textsuperscript{$\ast$}\hspace*{2cm}
\clearpage
\noindent204\hfill\textsc{Bemerkungen. Conforme Abbildung des Sphäroids in der Ebene.}\par\medskip
\begingroup\footnotesize
wo $K$ der Werth des Logarithmus für den Anfangspunkt ist; also wird
\[
\mathrm f(\xi)+i\lambda=\log\operatorname{hyp}\left\{\operatorname{cotang}\frac p2.\left(\frac{1-e\cos p}{1+e\cos p}\right)^{\frac12e}.(\cos\lambda+i\sin\lambda)\right\}-K.
\]
Dabei ist $\xi$ auch die Länge des Meridianbogens vom Anfangspunkte bis zur Breite $90^\circ-p$, der ebenso wie die Abscissen, nach Süden positiv gezählt werden soll; mithin
\[
\begin{array}{r@{\qquad}l}
2)&\displaystyle\xi=\int\frac{a(1-ee)\,\mathrm dp}{\sqrt{(1-ee\cos p^2)^3}}.
\end{array}
\]
Setzt man nun
\[
\begin{array}{r@{\quad}l}
3)&\displaystyle\operatorname{cotang}\frac P2.\left(\frac{1-e\cos P}{1+e\cos P}\right)^{\frac12e}
=\operatorname{cotang}\frac p2.\left(\frac{1-e\cos p}{1+e\cos p}\right)^{\frac12e}.(\cos\lambda+i\sin\lambda),
\end{array}
\]
wobei für $\lambda=0$: $P=p$, sowie $y=0$ und $x=\xi$ ist, so wird wegen $\mathrm f(\xi)+i\lambda=\mathrm f(x+iy)$:
\[
\begin{array}{r@{\qquad}l}
4)&\displaystyle\mathrm f(x+iy)=\log\operatorname{hyp}\left(\operatorname{cotang}\frac P2.\left(\frac{1-e\cos P}{1+e\cos P}\right)^{\frac12e}\right)-K;
\end{array}
\]
folglich muss der Gleichung 2) entsprechend:
\[
\begin{array}{r@{\qquad}l}
5)&\displaystyle x+iy=\int\frac{a(1-ee)\,\mathrm dP}{\sqrt{(1-ee\cos P)^3}}
\end{array}
\]
sein.
\begin{center}\rule{4cm}{.4pt}\end{center}
\bigskip
Die Entwickelungen zu den Artikeln [1]--[15], [21] und [22] sind wahrscheinlich in der Zeit zwischen 1816 und 1820 entstanden, während die übrigen Artikel aus den Jahren 1825--1827 zu stammen scheinen.
\begin{flushright}\textsc{Krüger.}\end{flushright}
\begin{center}\rule{7cm}{.5pt}\end{center}
\par\endgroup
\clearpage
\vspace*{1.3cm}
\begin{center}
{\Large\bfseries BRIEFWECHSEL.}\par
\vspace{1.7cm}
{\large\bfseries [Über die Formeln für die hannoversche Landesvermessung.]}\par
\bigskip
\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 18.~April 1830.
\end{center}
\medskip
.\ .\ .\ .\ .\ .\ Es scheint mir bei Ihren Messungen, insofern Sie sich auf Eine der beiden in meinem frühern Briefe erörterten Methoden beschränken wollen, am angemessensten, wenn Sie Ihre Resultate für die Lage der einzelnen Punkte in der Coordinaten-Form berechnen, aus welchen Sie nachher für alle Punkte, für welche Sie es nöthig finden, die Längen und Breiten berechnen können. Bei diesem Gange bedarf es nur weniger und compendieuser Hülfstafeln: in der That können alle dann nöthigen Hülfstafeln auf Einer Octav-Seite Platz finden. Auch ist das Characteristische dann sehr leicht zu lernen. Es wird unter zwei Capitel kommen.

I. Modificationen, welche die Berechnung der Coordinaten deshalb erhalten muss, weil die Oberfläche der Erde kein Planum ist. Dies erfordert eine kleine Abhandlung, und die Ausführung eine kleine Hülfstafel.

II. Methode, um aus den gegebenen Coordinaten eines Punkts zu berechnen: 1) dessen Länge, 2) dessen Breite, 3) die Richtung seines Meridians im Coordinatensystem.

Dies wird eine zweite Abhandlung und mehrere kleine Hülfstafeln erfordern. Heute will ich mit diesem Capitel den Anfang machen.

Abstand eines Punktes vom Äquator, nicht in Toisen oder anderm ähnlichen Maass, sondern durch $\frac1{90}$, $\frac1{90.60}$, $\frac1{90.60.60}$ des ganzen Erdquadranten gemessen, bezeichne ich durch $\psi$; desselben Punkts Breite durch $\varphi$. Eine Aufgabe ist nun, $\varphi$ aus $\psi$ zu finden.
\clearpage
\noindent206\hfill\textsc{Briefwechsel.}\hfill\mbox{}\par\medskip
Ich verrichte dies durch eine Tafel, die mit dem Argument $\psi$ sogleich $\varphi-\psi$ gibt. Ich habe diese Tafel mit \textsc{Schmidts} neuester Abplattung $\frac1{297{,}732}$ von $51^\circ$ bis $56^\circ$ berechnet und theile Ihnen solche hier mit.
\begin{center}
\GaussNewcommand{\arraystretch}{1.07}
\begin{tabular}[t]{|r@{\;}r|r@{\;}r|}
\hline
\multicolumn{2}{|c|}{$\psi$}&\multicolumn{2}{c|}{$\varphi-\psi$}\\\hline\hline
$51^\circ$&$0'$&$8'$&$28''{,}78$\\\hline
&$10$&&$28{,}14$\\
&$20$&&$27{,}47$\\
&$30$&&$26{,}79$\\
&$40$&&$26{,}10$\\
&$50$&&$25{,}38$\\
$52$&$0$&$8$&$24{,}65$\\\hline
&$10$&&$23{,}90$\\
&$20$&&$23{,}13$\\
&$30$&&$22{,}35$\\
&$40$&&$21{,}55$\\
&$50$&&$20{,}73$\\
$53$&$0$&$8$&$19{,}90$\\\hline
&$10$&&$19{,}05$\\
&$20$&&$18{,}18$\\
&$30$&&$17{,}30$\\
&$40$&&$16{,}40$\\
&$50$&&$15{,}48$\\
$54$&$0$&$8$&$14{,}54$
\end{tabular}
\hspace{2cm}
\begin{tabular}[t]{|r@{\;}r|r@{\;}r|}
\hline
\multicolumn{2}{|c|}{$\psi$}&\multicolumn{2}{c|}{$\varphi-\psi$}\\\hline\hline
$54^\circ$&$0'$&$8'$&$14''{,}54$\\\hline
&$10$&&$13{,}59$\\
&$20$&&$12{,}63$\\
&$30$&&$11{,}64$\\
&$40$&&$10{,}64$\\
&$50$&&$9{,}62$\\
$55$&$0$&$8$&$8{,}59$\\\hline
&$10$&&$7{,}54$\\
&$20$&&$6{,}47$\\
&$30$&&$5{,}39$\\
&$40$&&$4{,}29$\\
&$50$&&$3{,}17$\\
$56$&$0$&$8$&$2{,}04$
\end{tabular}
\end{center}
Wollen Sie diese Tafel weiter ausdehnen, oder auf mehr Decimalstellen berechnen, so dient dazu folgende Formel:
\[
\begin{aligned}
\varphi=\psi&+520''{,}4633364\sin2\psi\\
&+0{,}7660757\sin4\psi\\
&+0{,}0015444\sin6\psi\\
&+0{,}0000035\sin8\psi.
\end{aligned}
\]
Wie man das $\psi$ für irgend einen Punkt im Hauptmeridian aus dessen $x$ und dem Werthe von $\psi$, welcher dem Anfangspunkte entspricht, $\psi^\circ$, findet, bedarf keiner Anleitung, da dies auf einer einfachen Regel de tri beruht.
\clearpage
\noindent{\small\textsc{Über die Formeln für die hannoversche Landesvermessung.}}\hfill207\par\medskip
Natürlich ist diese vorgängige Rechnung nach der Wahl der Lineareinheit mehr oder weniger expeditiv. Ich habe daher (und aus andern Gründen) zu meiner Lineareinheit den 10000000.~Theil des Erdquadranten gewählt, den ich Kürze halber Meter nenne, der aber von dem Mètre légal verschieden ist. Mein Meter beträgt nach \textsc{Schmidts} Dimensionen $443^{\mathrm{lin}}{,}29849$. Ich brauche daher nur
\[
\psi=\psi^\circ-0''{,}0324.x\ [=\psi^\circ-0'{,}00054.x]
\]
zu setzen. Wenn Sie Toisen wählen, so müssen Sie
\[
\psi=\psi^\circ-1^\circ.\frac{x}{57008{,}551}
\]
schreiben.

Das $\psi^\circ$ können Sie, wenn $\varphi^\circ$ gegeben ist, auch vermittelst obiger Hülfstafel leicht indirect finden. Für Göttingen setze ich
\[
\psi^\circ=51^\circ23'20''{,}6082,
\]
welchem $\varphi^\circ=51^\circ31'47''{,}85$ entspricht.

Ist also z.~B. $x=-115163{,}725$ Toisen, so wird
\[
\begin{array}{r@{\quad}r@{\;}r@{\;}r}
\psi=&51^\circ&23'&20''{,}6082\\
+&2&1&12{,}4074\\\cline{2-4}
=&53&24&33{,}02
\end{array}
\]
Aus der Tafel findet man hiemit:
\[
\varphi=53^\circ32'50''{,}80.
\]
Dies ist die Breite Ihres Meridiankreises, wenn sie aus der Breite des meinigen mit \textsc{Schmidts} Erddimensionen abgeleitet wird.

Dies weicht von meiner astronomischen Bestimmung um $5''{,}53$ ab, welche $5''{,}53$ die Summe der Unregelmässigkeiten der Erdfigur in Göttingen und Altona (eigentlich richtiger die algebraische Differenz) sind. Der Breite $53^\circ32'45''{,}27$ würde entsprechen $\psi=53^\circ24'27''{,}48$, und wenn man daher jenen Unterschied gleich vertheilen wollte, so könnte man auch setzen:
\[
\begin{array}{r@{\quad}r@{\;}r@{\;}r}
\text{für Göttingen: }\psi=&51^\circ&23'&17''{,}84\\
\text{für Altona: }\psi=&53&24&30{,}25.
\end{array}
\]
\clearpage
\noindent208\hfill\textsc{Briefwechsel.}\hfill\mbox{}\par\medskip
Was nun die Hauptaufgabe betrifft, so bezeichne ich die gegebenen Coordinaten [mit] $x$, $y$; die (nach obiger Vorschrift berechnete) Breite desjenigen Punkts, dessen Coordinaten $x$ und $0$ sind, mit $\varphi$; die gesuchte Länge mit $\lambda$ (vom Hauptmeridian gerechnet); die gesuchte Breite mit $\Phi$; den Winkel, welchen der Meridian des Orts mit der Linie gleicher $y$ macht (die Convergenz der Meridiane), mit $c$.

Es\raisebox{.65ex}{.} lassen sich dann diese drei Grössen durch Reihen von folgender Form ausdrücken:
\[
\begin{aligned}
\llap{\text{\raisebox{.45ex}{.}\hspace{1em}}}\lambda&=\alpha y-\beta y^3+\gamma y^5-\text{etc.}\\
\Phi&=\varphi-\alpha'yy+\beta'y^4-\gamma'y^6+\text{etc.}\\
c&=\alpha''y-\beta''y^3+\gamma''y^5-\text{etc.},
\end{aligned}
\]
wo die Coefficienten $\alpha$, $\alpha'$, $\alpha''$, $\beta$, etc. von $\varphi$ abhängig sind. Man hat jedoch nie nöthig über $y^4$ hinauszugehen in den Fällen, auf welche ich den Gebrauch der Coordinatenmethode beschränke, und in dieser Voraussetzung finde ich es vortheilhafter, die Form der Reihen etwas abzuändern. Ich setze nemlich $\alpha y=l$, und mache dann:
\[
\begin{aligned}
\lambda&=\frac lA\\
\Phi&=\varphi-\frac{\alpha'yy}{B}\\
c&=\frac{\alpha''y}{C},
\end{aligned}
\]
wo $A$, $B$, $C$ nur sehr wenig grösser sein werden als $1$. Die briggischen Logarithmen werden nun schlechthin zu setzen sein:
\[
\begin{aligned}
\log A&=Dll\\
\log B&=Ell\\
\log C&=Fll,
\end{aligned}
\]
wo $D$, $E$, $F$ Functionen von $\varphi$ sind, z.~B. $D=\frac{\beta k}{\alpha^3}$, wenn $k$ der Modulus der briggischen Logarithmen ist, oder wenn man $\log A$ gleich in Einheiten der siebenten Decimale ausgedrückt verlangt, $D=\frac{10^7.\beta k}{\alpha^3}$ (so ist's in meiner unten copirten Tafel zu verstehen).

Man bedarf also nur noch einer zweiten Hülfstafel, die man so einrichten könnte, dass sie mit dem Argument $\varphi$ angäbe die Logarithmen von $\alpha$, $\alpha'$, $\alpha''$, $D$, $E$ und $F$. Es ist aber vortheilhafter, auch hier eine kleine Ab-\par
\clearpage
\noindent{\small\textsc{Über die Formeln für die hannoversche Landesvermessung.}}\hfill209\par\medskip
\noindent änderung zu treffen. Es ist nemlich, die Excentricität $=e$, den Halbmesser des Erdäquators $=a$ gesetzt,
\[
\begin{aligned}
\alpha&=\frac{\sqrt{(1-ee\sin\varphi^2)}}{a\cos\varphi}.206265\\
\alpha'&=\frac{(1-ee\sin\varphi^2)^2.\operatorname{tang}\varphi}{2aa(1-ee)}.206265\\
\alpha''&=\frac{\sqrt{(1-ee\sin\varphi^2)}}a.\operatorname{tang}\varphi.206265.
\end{aligned}
\]
Ich schreibe daher:
\[
\begin{aligned}
\frac{206265.\sqrt{(1-ee\sin\varphi^2)}}a&=G\\
\frac{206265.(1-ee\sin\varphi^2)^2}{2aa(1-ee)}&=H,
\end{aligned}
\]
und nehme in meine Tafel statt der Logarithmen von $\alpha$, $\alpha'$, $\alpha''$ diejenigen von $G$ und $H$ auf; auf diese Weise erspare ich theils Eine Columne, theils erhalte ich den Vortheil, dass die Werthe dieser Logarithmen sich sehr langsam ändern, und ich daher in der Tafel das Argument $\varphi$ nur von $10$ zu $10$ Minuten wachsen zu lassen brauche, während eine Tafel für $\log\alpha$, etc. selbst einen unerträglich grossen Umfang haben müsste, wenn sie bequem sein sollte. Die ganze Rechnung beruht daher auf den Formeln[*)]
\[
\begin{array}{r@{\qquad}l}
1)&\displaystyle l=\frac{Gy}{\cos\varphi},\\[3pt]
2)&\log A=Dll\\[3pt]
3)&\log B=Ell\\[3pt]
4)&\log C=Fll;\\[3pt]
5)&\displaystyle\lambda=\frac lA\\[3pt]
6)&\displaystyle\Phi=\varphi\mathbin{\overset{\raisebox{.15ex}{\scriptsize.}}{-}}\frac{Hyy\operatorname{tang}\varphi}{B}\\[3pt]
7)&\displaystyle c=\frac{Gy\operatorname{tang}\varphi}{C}.
\end{array}
\]
Diese Tafel habe ich von $\varphi=51^\circ$ bis $\varphi=55^\circ$ berechnet und theile Ihnen solche mit, wobei jedoch zu bemerken ist, dass, wenn Sie eine andere Lineareinheit wählen, z.~B. Toisen, Ihr $\log G$ um den Logarithmen des Verhältnisses $\left(\text{um }\log\frac{864}{443{,}29849}\right)$ grösser sein muss als der meinige, und Ihr $\log H$ um das doppelte grösser. Wollen Sie etwa künftig die Tafel auch weiter
\par\medskip\noindent\rule{4cm}{.4pt}\par
{\footnotesize [*) Vergl. Art.~3, S.~148.]\par}
\vfill\noindent{\footnotesize IX.}\hfill27\hfill\mbox{}\par
\clearpage
\noindent210\hfill\textsc{Briefwechsel.}\hfill\mbox{}\par\medskip
\noindent ausdehnen, so werde ich Ihnen gern die Formeln für $D$, $E$ und $F$ mittheilen (für $G$ und $H$ sind sie schon oben angegeben).

Zur Erläuterung setze ich die Berechnung eines Beispiels her, und zwar doppelt, einmal in \textsc{Delambres}cher Breite, das andere Mal in der Gestalt, wie ich selbst die Rechnung zu schreiben pflege, wobei alles überflüssige weggelassen wird.\ .\ .\ .\ .\ .\ .\ .\ .\ .
\begin{center}
Zweite Hülfstafel.\par\medskip
\begingroup\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.08}
\begin{tabular}{|r@{\;}r|r|r|r|r|r|}
\hline
\multicolumn{2}{|c|}{$\varphi$}&$\log G$&$\log H$&$\log D$&$\log E$&$\log F$\\\hline\hline
&&$-10$&$-10$&$-10$&$-10$&$-10$\\
$51^\circ$&$0'$&$8{,}508\,9341$&$1{,}403\,5727$&$5{,}43626$&$5{,}50708$&$5{,}53135$\\
&$10$&$299$&$561$&$703$&$643$&$36$\\
&$20$&$258$&$395$&$779$&$578$&$36$\\
&$30$&$216$&$229$&$855$&$513$&$37$\\
&$40$&$175$&$1{,}403\,5063$&$5{,}43931$&$448$&$38$\\
&$50$&$133$&$1{,}403\,4898$&$5{,}44006$&$383$&$38$\\\hline
$52$&$0$&$8{,}508\,9092$&$1{,}403\,4733$&$5{,}44082$&$5{,}50317$&$5{,}53139$\\
&$10$&$051$&$568$&$157$&$252$&$40$\\
&$20$&$8{,}508\,9010$&$403$&$231$&$187$&$40$\\
&$30$&$8{,}508\,8969$&$239$&$306$&$122$&$41$\\
&$40$&$928$&$1{,}403\,4074$&$380$&$5{,}50057$&$41$\\
&$50$&$887$&$1{,}403\,3910$&$454$&$5{,}49992$&$42$\\\hline
$53$&$0$&$8{,}508\,8846$&$1{,}403\,3747$&$5{,}44528$&$5{,}49927$&$5{,}53143$\\
&$10$&$805$&$583$&$602$&$862$&$43$\\
&$20$&$764$&$420$&$675$&$797$&$44$\\
&$30$&$723$&$257$&$748$&$732$&$44$\\
&$40$&$683$&$1{,}403\,3095$&$821$&$667$&$45$\\
&$50$&$642$&$1{,}403\,2932$&$894$&$602$&$46$\\\hline
$54$&$0$&$8{,}508\,8602$&$1{,}403\,2770$&$5{,}44966$&$5{,}49537$&$5{,}53146$\\
&$10$&$561$&$609$&$5{,}45038$&$472$&$47$\\
&$20$&$521$&$447$&$110$&$407$&$47$\\
&$30$&$481$&$286$&$182$&$342$&$48$\\
&$40$&$440$&$1{,}403\,2125$&$253$&$278$&$48$\\
&$50$&$400$&$1{,}403\,1965$&$324$&$213$&$49$\\\hline
$55$&$0$&$8{,}508\,8360$&$1{,}403\,1805$&$5{,}45395$&$5{,}49148$&$5{,}53149$\\
\end{tabular}\par\endgroup
\end{center}
\underline{Anmerkung}. Bei früher von mir mitgetheilten Coordinaten ist die Einheit $\frac1{10000000}$ des Erdquadranten nach \textsc{Walbecks} Dimensionen; um jene also in solche zu verwandeln, bei denen die Einheit $\frac1{10000000}$ des Erdquadranten nach \textsc{Schmidts} neuesten zum Grunde liegt, müssen jene erst mit $\frac{57009738}{57008551}$ oder mit $1+\frac1{47282}$ multiplicirt werden.
\clearpage
\noindent{\small\textsc{Über die Formeln für die hannoversche Landesvermessung.}}\hfill211\par\medskip
\begin{center}
Breite Musterrechnung für\\Neuwerk.\par\medskip
\begin{tikzpicture}[x=.006cm,y=-.006cm,every node/.style={anchor=base west,inner sep=0pt,font=\fontsize{8.8}{10}\selectfont},line width=.35pt]
\node at (280,60) {$x=-266575{,}038$};
\node at (940,60) {$y=+95076{,}254$};
\node at (50,330) {$\frac{54}{100000}x=-$};
\node at (460,375) {$\left\{\begin{array}{r}133{,}287\,519\\[5pt]10{,}663\,002\end{array}\right.$};
\draw (480,455) -- (825,455);
\node at (320,520) {$=-143'{,}950\,521$};
\node at (-20,610) {$-0{,}00054x=$};
\node at (490,610) {$2^\circ23'57''{,}03$};
\node at (255,695) {$\psi^\circ=$};
\node at (465,695) {$51\ \ 23\ \ 20{,}61$};
\draw (480,735) -- (825,735);
\node at (265,790) {$\psi=$};
\node at (465,790) {$53\ \ 47\ \ 17{,}64$};
\node at (165,880) {$\varphi-\psi=$};
\node at (600,880) {$8\ \ 15{,}73$};
\draw (480,915) -- (748,915);
\draw (758,915) -- (825,915);
\node at (265,970) {$\varphi=$};
\node at (465,970) {$53\ \ 55\ \ 33{,}37$};
\node at (5,1080) {$-\frac{Hyy\operatorname{tang}\varphi}{B}=$};
\node (PhiCorrection) at (465,1080) {$-\qquad31{,}40$};
\draw (480,1105) -- (825,1105);
\node at (270,1170) {$\Phi=$};
\node at (465,1170) {$53^\circ55'\ \ 1''{,}97$};
\node at (940,330) {$y$};
\node at (996,330) {$.$};
\node at (1030,330) {$.$};
\node at (1064,330) {$.$};
\node at (1098,330) {$.$};
\node at (1132,330) {$.$};
\node at (1166,330) {$.$};
\node at (1200,330) {$.$};
\node at (1240,330) {$4{,}978\,0721$};
\node at (940,420) {$G$};
\node at (1030,420) {$.$};
\node at (1064,420) {$.$};
\node at (1098,420) {$.$};
\node at (1132,420) {$.$};
\node at (1166,420) {$.$};
\node at (1200,420) {$.$};
\node at (1240,420) {$8{,}508\,8620-10$};
\node at (940,605) {$Gy$};
\node at (1064,605) {$.$};
\node at (1098,605) {$.$};
\node at (1132,605) {$.$};
\node at (1166,605) {$.$};
\node at (1200,605) {$.$};
\node at (1240,605) {$3{,}486\,9341$};
\node at (940,695) {$\cos\varphi$};
\node at (1098,695) {$.$};
\node at (1132,695) {$.$};
\node at (1166,695) {$.$};
\node at (1200,695) {$.$};
\node at (1240,695) {$9{,}769\,9904-10$};
\node at (940,880) {$A$};
\node at (996,880) {$.$};
\node at (1030,880) {$.$};
\node at (1064,880) {$.$};
\node at (1098,880) {$.$};
\node at (1132,880) {$.$};
\node at (1166,880) {$.$};
\node at (1200,880) {$.$};
\node (Aval) at (1240,880) {$0{,}000\,0764$};
\node at (940,1030) {$\lambda$};
\node at (996,1030) {$.$};
\node at (1030,1030) {$.$};
\node at (1064,1030) {$.$};
\node at (1098,1030) {$.$};
\node at (1132,1030) {$.$};
\node at (1166,1030) {$.$};
\node at (1200,1030) {$.$};
\node at (1240,1030) {$3{,}716\,8673$};
\node at (940,1325) {$yy$};
\node at (1030,1325) {$.$};
\node at (1064,1325) {$.$};
\node at (1098,1325) {$.$};
\node at (1132,1325) {$.$};
\node at (1166,1325) {$.$};
\node at (1200,1325) {$.$};
\node at (1240,1325) {$9{,}956\,1442$};
\node at (940,1415) {$\operatorname{tang}\varphi$};
\node at (1132,1415) {$.$};
\node at (1166,1415) {$.$};
\node at (1200,1415) {$.$};
\node at (1240,1415) {$0{,}137\,5588$};
\node at (940,1505) {$H$};
\node at (1030,1505) {$.$};
\node at (1064,1505) {$.$};
\node at (1098,1505) {$.$};
\node at (1132,1505) {$.$};
\node at (1166,1505) {$.$};
\node at (1200,1505) {$.$};
\node at (1240,1505) {$1{,}403\,2842-10$};
\node at (940,1690) {$B$};
\node at (996,1690) {$.$};
\node at (1030,1690) {$.$};
\node at (1064,1690) {$.$};
\node at (1098,1690) {$.$};
\node at (1132,1690) {$.$};
\node at (1166,1690) {$.$};
\node at (1200,1690) {$.$};
\node (Bval) at (1240,1690) {$0{,}000\,0850$};
\node at (940,1965) {$Gy$};
\node at (1064,1965) {$.$};
\node at (1098,1965) {$.$};
\node at (1132,1965) {$.$};
\node at (1166,1965) {$.$};
\node at (1200,1965) {$.$};
\node at (1240,1965) {$3{,}486\,9341$};
\node at (940,2055) {$\operatorname{tang}\varphi$};
\node at (1132,2055) {$.$};
\node at (1166,2055) {$.$};
\node at (1200,2055) {$.$};
\node at (1240,2055) {$0{,}137\,5588$};
\node at (940,2240) {$C$};
\node at (996,2240) {$.$};
\node at (1030,2240) {$.$};
\node at (1064,2240) {$.$};
\node at (1098,2240) {$.$};
\node at (1132,2240) {$.$};
\node at (1166,2240) {$.$};
\node at (1200,2240) {$.$};
\node (Cval) at (1240,2240) {$0{,}000\,0923$};
\node at (940,2345) {$c$};
\node at (996,2345) {$.$};
\node at (1030,2345) {$.$};
\node at (1064,2345) {$.$};
\node at (1098,2345) {$.$};
\node at (1132,2345) {$.$};
\node at (1166,2345) {$.$};
\node at (1200,2345) {$.$};
\node at (1240,2345) {$3{,}624\,4006$};
\node at (1240,790) {$3{,}716\,9437$};
\node at (1240,1595) {$1{,}496\,9872$};
\node at (1240,1785) {$1{,}496\,9022$};
\node at (1240,2145) {$3{,}624\,4929$};
\draw (1240,455) -- (1690,455);
\draw (1240,735) -- (1690,735);
\draw (1240,915) -- (1690,915);
\draw (1060,1275) -- (1550,1275);
\draw (1240,1545) -- (1690,1545);
\draw (1240,1725) -- (1550,1725);
\draw (1240,1905) -- (1550,1905);
\draw (1240,2095) -- (1550,2095);
\draw (1240,2290) -- (1550,2290);
\node at (940,1165) {$\lambda=5210''{,}355$};
\node at (995,1255) {$=1^\circ26'50''{,}355$};
\node (Zahl) at (940,1875) {$\text{Zahl}\quad=31{,}398$};
\node at (940,2440) {$c=4211''{,}149$};
\node at (995,2530) {$=1^\circ10'11''{,}15$};
\node at (1800,60) {$ll$};
\node at (1860,60) {$.$};
\node at (1894,60) {$.$};
\node at (1928,60) {$.$};
\node at (1962,60) {$.$};
\node at (1996,60) {$.$};
\node at (2030,60) {$7{,}43389$};
\node at (1800,150) {$D$};
\node at (1860,150) {$.$};
\node at (1894,150) {$.$};
\node at (1928,150) {$.$};
\node at (1962,150) {$.$};
\node at (1996,150) {$.$};
\node at (2030,150) {$5{,}44934-10$};
\node at (1800,605) {$ll$};
\node at (1860,605) {$.$};
\node at (1894,605) {$.$};
\node at (1928,605) {$.$};
\node at (1962,605) {$.$};
\node at (1996,605) {$.$};
\node at (2030,605) {$7{,}43389$};
\node at (1800,695) {$E$};
\node at (1860,695) {$.$};
\node at (1894,695) {$.$};
\node at (1928,695) {$.$};
\node at (1962,695) {$.$};
\node at (1996,695) {$.$};
\node at (2030,695) {$5{,}49566-10$};
\node at (1800,1060) {$ll$};
\node at (1860,1060) {$.$};
\node at (1894,1060) {$.$};
\node at (1928,1060) {$.$};
\node at (1962,1060) {$.$};
\node at (1996,1060) {$.$};
\node at (2030,1060) {$7{,}43389$};
\node at (1800,1150) {$F$};
\node at (1860,1150) {$.$};
\node at (1894,1150) {$.$};
\node at (1928,1150) {$.$};
\node at (1962,1150) {$.$};
\node at (1996,1150) {$.$};
\node at (2030,1150) {$5{,}53146-10$};
\node at (2030,240) {$2{,}88323$};
\node at (2030,790) {$2{,}92955$};
\node at (2030,1240) {$2{,}96535$};
\node (Dll) at (1800,420) {$Dll=764$};
\node (Ell) at (1800,880) {$Ell=850$};
\node (Fll) at (1800,1325) {$Fll=923$};
\draw (2030,195) -- (2335,195);
\draw (1800,455) -- (2350,455);
\draw (2030,735) -- (2390,735);
\draw (1800,915) -- (2350,915);
\draw (2030,1195) -- (2390,1195);
\draw ([xshift=-.5pt]Dll.base west) -- (1740,420) -- (1740,880) -- ([xshift=.5pt]Aval.base east);
\draw ([xshift=-1pt,yshift=-2pt]Ell.base west) -- (1680,990);
\draw (1680,1000) -- (1680,1690) -- ([xshift=.5pt]Bval.base east);
\draw ([xshift=-.5pt]Fll.base west) -- (1740,1325) -- (1740,2240) -- ([xshift=.5pt]Cval.base east);
\draw ([xshift=.5pt]PhiCorrection.base east) -- (880,1080) -- (880,1868);
\draw (880,1875) -- ([xshift=-.5pt]Zahl.base west);
\draw (1700,590) -- (1700,670);
\draw (1691,654) -- (1700,670) -- (1709,654);
\draw (1692,590) -- (1700,598) -- (1708,590);
\draw (1692,600) -- (1700,608) -- (1708,600);
\draw (1692,610) -- (1700,618) -- (1708,610);
\draw (1640,1230) -- (1640,1310);
\draw (1631,1294) -- (1640,1310) -- (1649,1294);
\draw (1632,1230) -- (1640,1238) -- (1648,1230);
\draw (1632,1240) -- (1640,1248) -- (1648,1240);
\draw (1632,1250) -- (1640,1258) -- (1648,1250);
\draw (1700,1710) -- (1700,1790);
\draw (1691,1774) -- (1700,1790) -- (1709,1774);
\draw (1692,1710) -- (1700,1718) -- (1708,1710);
\draw (1692,1720) -- (1700,1728) -- (1708,1720);
\draw (1692,1730) -- (1700,1738) -- (1708,1730);
\draw (845,1545) -- (845,1465);
\draw (836,1481) -- (845,1465) -- (854,1481);
\draw (837,1545) -- (845,1537) -- (853,1545);
\draw (837,1535) -- (845,1527) -- (853,1535);
\draw (837,1525) -- (845,1517) -- (853,1525);
\end{tikzpicture}
\end{center}
\vfill\hfill$27^*$\hspace*{2cm}\par
\endgroup

\par\clearpage
\noindent212\hfill\textsc{Briefwechsel.}\hfill\mbox{}\par\medskip
\begin{center}Concise Musterrechnung.\\Neuwerk.\end{center}
\[
\begin{array}{r@{\qquad}r@{\qquad}r}
-266575{,}038&+95076{,}254&\\[8pt]
\begin{array}[t]{r}
133{,}287\,519\\10{,}663\,002\\\hline
143{,}950\,521\\2^\circ\,23'\,57''{,}03\\51\quad23\quad20{,}61\\\hline
53\quad47\quad17{,}64\\8\quad15{,}73\\\hline
53\quad55\quad33{,}37\\-31{,}40\\\hline
53^\circ\,55'\quad1''{,}97\\\hline
\end{array}&
\begin{array}[t]{r}
4{,}978\,0721\\8{,}508\,8620\\\hline
3{,}486\,9341\\9{,}769\,9904\\0{,}137\,5588\\9{,}956\,1442\\1{,}403\,2842\\\hline
3{,}716\,9437\\-764\\\hline
1{,}496\,9872\\-850\\\hline
3{,}624\,4929\\-923
\end{array}&
\begin{array}[t]{r}
7{,}43389\\\hline5{,}44934\\5{,}49566\\5{,}53146\\[8pt]
5210''{,}355\\1^\circ\,26'\,50''{,}355\\\hline
4211''{,}149\\1^\circ\,10'\,11''{,}15\\\hline
\end{array}
\end{array}
\]
\bigskip
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 30. April 1830.\end{center}
. . . . . . Ich fahre jetzt fort mit dem, was die Hülfstafeln betrifft; heute nur die Formeln für die übrigen drei Columnen, die bei Berechnung der Länge, Breite und Convergenz gebraucht werden, ich weiss aber nicht, ob ich sie in meinem vorigen Briefe mit \(D,E\) und \(F\) bezeichnet habe.

Zahlen, deren Logarithmen angesetzt werden:
\[
\begin{array}{@{}l@{\;}l@{}}
\text{Länge . . . . }[D=]&h\left(\frac34-\frac14\cos2\varphi+\frac{ee}{2(1-ee)}\cos\varphi^4\right)\\[6pt]
\text{Breite . . . . }[E=]&h\left(\frac34+\frac{2-11ee}{4(1-ee)}\cos\varphi^2+\frac{5ee}{2(1-ee)}\cos\varphi^4-\frac{e^4}{(1-ee)^2}\cos\varphi^6\right)\\[6pt]
\text{Convergenz }[F=]&h\left(1-\frac{ee}{1-ee}\cos\varphi^4-\frac{2e^4}{(1-ee)^2}\cos\varphi^6\right).
\end{array}
\]
\[
\text{Hier ist }h=\frac{k\,.\,10^7}{3\,.\,(206265)^2};\qquad
\begin{array}{l}
k=\text{Modulus}=0{,}434\rlap{\raisebox{-.5ex}{\tiny.}}^{\prime}2945\\
\log h=5{,}531\,8128-10.
\end{array}
\]

\par\clearpage
\noindent\mbox{}\hfill{\small\textsc{Über die Formeln für die Hannoversche Landesvermessung.}}\hfill213\par\medskip
Es ist zu bemerken, dass diese Formeln vollständig sind, d. i. es sind keine unendliche Reihen, sondern nur diese Glieder. . . . . . .

Um Ihr Vertrauen zu \textsc{Schmidts} Rechnung zu vergrössern, bemerke ich, dass er die zwei Hauptelemente der Erddimensionen viermal berechnet hat, aber nur Einmal hat er wegen Rechnungsfehlers von neuem gerechnet. Nemlich
\begin{list}{}{\setlength{\leftmargin}{2em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item[1)] Zahlen in meiner Breitenbestimmung etc.

Diese hatten einen Rechnungsfehler enthalten, den er später verbesserte; daher
\item[2)] die Zahlen in seiner Geographie und in Ihren A. N.

Erst später machte ich ihn aufmerksam auf die Correction der in Ostindien gebrauchten Maassstäbe; daher die
\item[3)] Rechnung, deren Resultat in der Vorrede des Buchs.

Endlich hat er seitdem eine vierte Rechnung gemacht, nicht wegen eines Rechnungsfehlers, sondern um die ihm erst nachher bekannt gewordenen Resultate von \textsc{Struves} Gradmessung mit unter die Data aufzunehmen. Das Resultat
\item[4)] ist mir von ihm handschriftlich mitgetheilt und dasselbe, was meinen neuen Hülfstafeln zum Grunde liegt, nemlich
\end{list}
\[
\text{Abplattung}=\frac1{297{,}732};\qquad
\frac{\text{Erdquadrant}}{90}=57008{,}551.
\]
. . . . . .
\bigskip
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 17. Mai 1831.\end{center}
. . . . . . Es gibt \textls[120]{mehrere} Wege, um aus den Breiten und Längen die Coordinaten zu berechnen, die jeder an seiner Stelle ihre eigenthümlichen Vorzüge haben; für den Fall, wozu Sie solcher Rechnungen bedürfen, ist es am bequemsten, sich der Reihen zu bedienen, die dann so schnell convergiren, dass sehr wenige Glieder hinreichen.

Entsprechen die Coordinaten \(x,y\) der Breite \(\varphi\) und Länge \(\lambda\), so ist die Form diese\textsuperscript{[*)]}:
\[
\begin{array}{l}
x=A-A'\lambda\lambda-A''\lambda^4-\text{etc.}\\
y=B\lambda+B'\lambda^3+\text{etc.},
\end{array}
\]
\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) Vergl. Art. 13, S. 158.]\par}

\par\clearpage
\noindent214\hfill\textsc{Briefwechsel.}\hfill\mbox{}\par\medskip
\noindent wo \(A,A',A''\), etc.; \(B,B'\), etc. Functionen von \(\varphi\) sind, deren numerische Werthe man für diejenigen runden Grade (oder halben Grade etc.) zu berechnen hat, welche innerhalb der Karte vorkommen.

Zur Berechnung von \(A\) bedürfen Sie meiner Anleitung nicht, da sie lediglich von der Rectification eines elliptischen Bogens abhängt. Ist nemlich \(\varphi^\circ\) die Polhöhe desjenigen Orts, von wo an man die Coordinaten \(x\) südlich zählt; \(u^\circ\) dessen wirkliche Distanz vom Äquator und \(u\) indefinite die Äquatordistanz des Parallelkreises \(\varphi\) (beide, \(u,u^\circ\), in derjenigen Einheit ausgedrückt, die man für die Coordinaten gewählt hat), so ist \(A=u^\circ-u\). Sie können dazu auch eine Ihnen schon früher mitgetheilte Hülfstafel benutzen\textsuperscript{[*)]}. Die Werthe der andern Coefficienten können Sie nach folgenden Formeln berechnen, die \textls[120]{absolut} genau sind.
\[
\begin{aligned}
A'&=\frac{asc}{2p}\\[4pt]
A''&=\frac{asc}{24(1-ee)^2p}\bigl(5-ee-(6+6ee)ss+(9ee+3e^4)s^4-4e^4s^6\bigr)\\[4pt]
B&=\frac{ac}{p}\\[4pt]
B'&=\frac{ac}{6(1-ee)p}(1-2ss+ees^4).
\end{aligned}
\]
Wobei folgendes zu bemerken ist.

Es bedeuten:
\begin{quote}
\(a\) den Halbmesser des Äquators, \(e\) die Excentricität;
\[
\left.\begin{array}{l}
c=\cos\varphi\\s=\sin\varphi\\p=\surd(1-eess)
\end{array}\right\}\ \text{Kürze halber;}
\]
\end{quote}
\noindent ferner ist für \(\lambda\) der Bogen \(57^\circ17'45''\) als Einheit angenommen: will man also etwa zuletzt die Coordinaten von Grad zu Grad für \(\lambda\) berechnen, so wird man wohl thun, gleich anfangs dem Coefficienten \(B\) den Factor \(\frac1{57{,}296}=\frac{3600}{206265}=\frac\pi{180}\) beizufügen und ebenso die Coefficienten \(A',B',A''\) sogleich mit der zweiten, dritten, vierten Potenz von \(\frac\pi{180}\) zu multipliciren.

Die Formeln fallen etwas einfacher aus, wenn man \(\frac{ee}{1-ee}=m\) setzt und jene danach umschmelzt. In dieser Form habe ich sie selbst zu meinen
\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) Seite 206.]\par}

\par\clearpage
\noindent\mbox{}\hfill{\small\textsc{Über die Formeln für die Hannoversche Landesvermessung.}}\hfill215\par\medskip
\noindent Rechnungen angewandt, allein nicht aufgehoben\textsuperscript{[*)]}; ich überlasse also die sehr kleine Arbeit jener Umformung Ihnen selbst. Indem ich \(\varphi^\circ=51^\circ31'47''{,}85\) annehme, für die Abplattung Herrn \textsc{Schmidts} letzte Bestimmung zum Grunde lege und zur Lineareinheit den \(10\,000\,000.\) Theil des Erdquadranten in dieser Gestalt wähle, finde ich, \(\lambda=n\) Grad gesetzt:
\[
\begin{array}{c@{\quad}l@{\qquad}l}
\varphi&x=&y=\\
51^\circ&+58947{,}1-475{,}95nn-0{,}0167n^4&70180{,}0n-0{,}737n^3\\
52^\circ&-52287{,}0-472{,}16nn-0{,}0154n^4&68660{,}7n-0{,}840n^3\\
53^\circ&-163539{,}8-467{,}79nn-0{,}0140n^4&67120{,}2n-0{,}936n^3\\
54^\circ&-274811{,}2-462{,}85nn-0{,}0127n^4&65559{,}1n-1{,}026n^3\\
55^\circ&-386100{,}9-457{,}34nn-0{,}0114n^4&63977{,}8n-1{,}109n^3.
\end{array}
\]
. . . . . .
\bigskip
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 25. Junius 1831.\end{center}
. . . . . . Was die Berechnung der Coordinaten betrifft, so kommt es auf zwei Aufgaben an, nemlich:

1) Aus der wirklichen Länge \(R\) einer kürzesten Linie auf dem Sphäroid, deren Endpunkte in der Darstellung resp. die Coordinaten \(x,y;\ x',y'\) haben, die Entfernung [in] der Darstellung, d. i. die Grösse \(r=\surd((x'-x)^2+(y'-y)^2)\) zu finden. Hier ist die Auflösung der umgekehrten Aufgabe. Es ist für alle Ihre Fälle mit hinreichender Genauigkeit
\[
\log R=\log r-k\,.\,\frac{(1-ee\sin\varphi^2)^2}{2aa(1-ee)}\,.\,\frac{yy+yy'+y'y'}3.
\]
Da man dabei \(y\) und \(y'\) nicht sehr genau zu kennen braucht, so ist dazu die vorläufige Berechnung der Coordinaten, die man so macht, als ob alles in plano wäre, zureichend, und so dient die Formel auch für die Aufgabe, \(r\) aus \(R\) zu finden. \(k\) ist der Modulus der briggischen Logarithmen.

Zur wirklichen Berechnung setzte ich die Formel in folgende Gestalt:
\[
\log r=\log R+\{\alpha(y+y')^2+\beta(y-y')^2\}q,
\]
\noindent wo
\[
\alpha=\frac{k}{4\,.\,206265},\quad\beta=\frac{k}{12\,.\,206265},\quad q=206265\,.\,\frac{(1-ee\sin\varphi^2)^2}{2aa(1-ee)};
\]
\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) Diese Formeln findet man im Art. 13, S. 157 unten.]\par}

\par\clearpage
\noindent216\hfill\textsc{Briefwechsel.}\hfill\mbox{}\par\medskip
\noindent hier ist
\[
\begin{array}{l}
\log\alpha=3{,}72130-10\\
\log\beta=3{,}24418-10.
\end{array}
\]
Für \(q\) habe ich eine Hülfstafel, die bloss von \(x\) abzuhängen braucht, und die, wie ich glaube, ich Ihnen schon einmal mitgetheilt habe\textsuperscript{[*)]}. Offenbar sind \(\alpha,\beta\) von der Maasseinheit unabhängig, aber nicht \(q\), wofür eine Hülfstafel nicht bloss von der Maasseinheit, sondern auch von dem Anfang der \(x\) abhängig ist. Die meinige müssten Sie also, wenn Sie eine andere Einheit und einen andern Anfangspunkt brauchen, erst transformiren.

Übrigens erhalten Sie so \(\log r-\log R\) als Decimalbruch; wollen Sie den Werth gleich in Einheiten der 7. Decimale haben, so brauchen Sie nur \(\log\alpha=0{,}72130,\ \log\beta=0{,}24418\) anzuwenden.

2) Aus einem im Punkte \(P\) gemessenen Winkel zwischen \(PP'\) und \(PP''\) den Winkel zu finden, welcher ihm in der Darstellung correspondirt. Auch hier tritt wieder die umgekehrte Aufgabe an die Stelle.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\normalsize]
\node at (1.8,2) {Sphäroid};\node at (9,2) {Zeichnung in plano};
\draw (0,.7) circle(.035);\node[above left] at (0,.7) {$P''$};
\draw (2.1,1.2) circle(.035);\node[above right] at (2.1,1.2) {$P$};
\draw (2.85,.25) circle(.035);\node[above right] at (2.85,.25) {$P'$};
\draw (7.1,.7) circle(.035);\node[above left] at (7.1,.7) {$p''$};
\draw (9.3,1.2) circle(.035);\node[above right] at (9.3,1.2) {$p$};
\draw (10.05,.25) circle(.035);\node[above right] at (10.05,.25) {$p'$};
\end{tikzpicture}
\end{center}
Es seien die Coordinaten von \(p,p',p''\) respective
\[
\begin{array}{ccc}x,&x',&x'',\\y,&y',&y'',\end{array}
\]
\noindent dann ist:
\[
\begin{aligned}
P'PP''={}&p'pp''-q^*(x'-x)\left(\frac{2y+y'}3\right)\\
&+q^{**}(x''-x)\left(\frac{2y+y''}3\right).
\end{aligned}
\quad\text{(gibt das Gesuchte in Secunden)}
\]
Sie können für \(q^*,q^{**}\) den Werth von \(q\) anwenden, welcher dem Argument \(x\) correspondirt; wollen Sie genauer gehen, so ist für \(q^*\) das Argument \(\frac{2x+x'}3=x+\frac13(x'-x)\) und für \(q^{**}\) das Argument \(\frac{2x+x''}3=x+\frac13(x''-x)\). Ich selbst setze immer \(\frac{2y+y'}3\) in die Form \(y+\frac13(y'-y)\), etc. Sie sehen, dass dann das ganze Verfahren darauf hinausläuft, erst jedem gemessenen Azimuth (von
\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) Seite 210, wo \(H=q\) ist.]\par}

\par\clearpage
\noindent\mbox{}\hfill{\small\textsc{Über die Formeln für die Hannoversche Landesvermessung.}}\hfill217\par\medskip
\noindent \(P\) nach \(P'\)) die Correction \(-q(x'-x)(y+\frac13(y'-y))\) beizufügen, woraus das entsteht, was ich Azimuth in plano nenne. Unter Azimuth auf dem Sphäroid verstehe ich hier aber nicht das astronomische Azimuth, d. i. nicht den Winkel mit dem wirklichen Meridian, sondern mit einer Linie, die dem Fundamentalmeridian parallel ist, oder strenger, mit einer Linie auf dem Sphäroid, die in der Darstellung in plano eine Parallele mit der Abscissenlinie gibt.

Azimuth in plano ist also immer \(\operatorname{arc\,tang}\frac{y'-y}{x'-x}\).

Nachdem jene Correctionen angewandt sind, so hat man mit allen Winkeln so zu rechnen, als ob alles in plano wäre, und wie dann die Coordinaten zu berechnen sind, darüber bedürfen Sie keiner Vorschriften. Offenbar ist auch für diese Rechnung eine genäherte Kenntniss von \(x,y,x'\), etc. hinreichend, wie man sie erhält, wenn man anfangs ohne Correction rechnet; will man alles in den \(0''{,}001\) harmonisch haben, so kann man allenfalls die Rechnung, nachdem \(x,y\), etc. schärfer bekannt sind, retouchiren.

Übrigens sehen Sie leicht, dass die obige Rechnung 1), d. i. Übergang von \(R\) auf \(r\), nur bei Einer Linie zu machen ist (der Basis), nachher hat die Kenntniss der einzelnen Linien auf dem Sphäroid, allgemein zu reden, kein Interesse, es sei denn, dass man wieder zu einer neuen Basis gelangt, wo da der verkehrte Weg (von \(r\) nach \(R\)) anzuwenden ist. Ohnehin ist in allen Ihren Fällen \(R\) und \(r\) immer sehr nahe gleich, jedenfalls hat der Unterschied auf das Centriren der Winkel keinen merklichen Einfluss; in dem westlichsten Theile von Westphalen habe ich zwar Rücksicht darauf genommen, aber bloss zur Ehre der Rechnung, denn wirklich bringt es auch da nichts.
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 9. December 1838.\end{center}
Die verlangte Formel ist folgende\textsuperscript{[*)]}:
\[
\begin{aligned}
\varphi={}&\psi+(6ff+48f^4+426f^6+4080f^8\ldots)\sin2\psi\\
&\quad+(21f^4+336f^6+4264f^8\ldots)\sin4\psi\\
&\qquad+\left(\frac{302}3f^6+2416f^8\ldots\right)\sin6\psi\\
&\qquad\quad+\left(\frac{1097}2f^8\ldots\right)\sin8\psi\\
&\qquad\qquad\text{etc.}
\end{aligned}
\]
\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) Vergl. Art. 25, S. 179.]\par}
\noindent{\small IX.}\hfill28\hspace*{.12\linewidth}\par

\par\clearpage
\noindent218\hfill{\footnotesize\textsc{Briefwechsel.\quad Über die Formeln für die Hannoversche Landesvermessung.}}\par\medskip
Es hat mich, da ich mich seit ziemlich vielen Jahren mit diesen Dingen nicht beschäftigt habe, erst viel Suchens gekostet, bis ich die Formel wieder aufgefunden habe, und nachher neuen Suchens oder vielmehr Rechnens, um die Bedeutung des \(f\) zu ermitteln, die dem Blatt nicht beigeschrieben war. Es ist aber \(f=\frac14e\), wo \(e\) die Excentricität der erzeugenden Ellipse bedeutet; oder, wenn die Abplattung \(\frac1n\) ist, d. i. \(\frac{\text{Erdaxe}}{\text{Durchm. d. Äquators}}=\frac{n-1}n\), so ist \(f=\frac{\surd(2n-1)}{4n}\). Ich habe dieses \(f\) deswegen gebraucht, weil, wenn ich \(e\) gebraucht hätte, sämmtliche Coefficienten Brüche geworden wären, da sie hier grösstentheils ganze Zahlen sind. Die numerische Rechnung hatte ich durchgehends mit Logarithmen auf 10 Decimalen geführt.
\begin{center}\rule{3cm}{.4pt}\end{center}
\bigskip
\begin{center}\textsc{Bemerkungen.}\end{center}
\begingroup\footnotesize
Die ersten beiden und der letzte der vorstehenden Briefe sind nach den im \textsc{Gauss}-Archiv befindlichen Originalen abgedruckt, während für die Briefe vom 17. Mai und 25. Juni 1831 nach den Originalen angefertigte Copien benutzt wurden. Im Abdruck sind einige Schreib- und kleinere Rechenfehler berichtigt worden. Der Brief vom 9. December 1838 ist die Antwort auf eine Bitte \textsc{Schumachers}, ihm die Ableitung der im Briefe vom 18. April 1830 gegebenen numerischen Formel für \(\varphi-\psi\) mitzutheilen. Die \textsc{Gauss}sche Angabe
\[
\varphi=\psi+520''{,}469\,3364\sin2\psi\ \text{etc.}
\]
\noindent enthält jedoch einen Rechenfehler, wie auch das noch vorhandene Blatt zeigt, das \textsc{Gauss} zur Rechnung benutzt hatte; es muss heissen, wie S. 206 angegeben ist:
\[
\varphi=\psi+520''{,}463\,3364\sin2\psi\ \text{etc.}
\]
\noindent Dadurch wird auch die letzte Stelle in der dort gegebenen Tabelle für \(\varphi-\psi\) unsicher; ferner erhält man für Göttingen \(\psi^\circ=51^\circ23'20''{,}6082\), S. 207, an Stelle von \(\ldots20''{,}6024\), wie es im Original heisst.
\par\noindent\hfill\textsc{Krüger, Börsch.}\par
\endgroup
\vspace{1.8cm}\begin{center}\rule{4cm}{.4pt}\end{center}

\par\clearpage\thispagestyle{empty}
\null\vspace*{.23\textheight}
\begin{center}{\Large TRIGONOMETRISCHE PUNKTBESTIMMUNG.}\end{center}
\vfill\noindent\hfill28\textsuperscript{*}\hspace*{.15\linewidth}\par\vspace*{.14\textheight}

\par\clearpage\null\thispagestyle{empty}

\par\clearpage\thispagestyle{empty}
\vspace*{2.8\baselineskip}
\begin{center}{\Large\textls[160]{NACHLASS.}}\end{center}
\vspace{2\baselineskip}
\begin{center}[1.]\\[5pt]Endresultat für den Ort eines Punktes in einer Ebene, der von drei bekannten\\aus angeschnitten ist.\end{center}
Es bedeuten \(10,20,30\) die drei beobachteten Richtungen [nach \(P\)] und \(\alpha,\beta,\gamma\) die entsprechenden Entfernungen.

Die drei einzelnen Resultate aus den Combinationen \(2-3,\ 1-3,\ 1-2\) seien \(A,B,C\), zugleich die Winkel des durch jene gebildeten Dreiecks; die ihnen gegenüber stehenden Seiten \(a,b,c\).
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line width=.6pt,font=\normalsize]
\coordinate (one) at (0,1.4);\coordinate (two) at (9.4,6.045);\coordinate (three) at (10.5,-.06);
\coordinate (B) at (4,2.8);\coordinate (C) at (7,3.85);\coordinate (A) at (5.25,2.25);\coordinate (P) at (5.44,2.86);
\draw (one)--(B)--(C);\draw (A)--(C)--(two);\draw (B)--(A)--(three);
\draw[line width=.4pt] (5.30155,3.25555)--(P)--(5.6573,2.62236) (P)--(5.1843,2.2789);
\foreach \p in {one,two,three,P}{\fill[white] (\p) circle(.045);\draw (\p) circle(.045);}
\node[above] at (one) {$1$};\node[right] at (two) {$2$};\node[right] at (three) {$3$};
\node[below] at (A) {$A$};\node[above left] at (B) {$B$};\node[right] at (C) {$C$};\node[above right] at (P) {$P$};
\node at (5.48,3.54) {$a$};\node at (6.46,2.92) {$b$};\node at (4.62,2.31) {$c$};
\node at (5.18,3.05) {$x$};\node at (5.53,2.55) {$y$};\node at (5.10,2.65) {$z$};
\end{tikzpicture}
\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 222}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

Perpendikel von dem gesuchten Orte auf \(a,b,c\) seien \(x,y,z\). \(S\) doppelter Flächeninhalt des Dreiecks.

Es sind dann
\[
 \frac{x}{\alpha},\qquad \frac{y}{\beta},\qquad \frac{z}{\gamma}
\]
\noindent die übrig bleibenden Fehler, also
\[
 \frac{xx}{\alpha\alpha}+\frac{yy}{\beta\beta}+\frac{zz}{\gamma\gamma}
 \quad\text{Minimum}
\]
\noindent und
\[
 ax+by+cz=S.
\]

Also werden \(x,y,z\) proportional den Grössen \(\alpha\alpha a,\beta\beta b,\gamma\gamma c\);
\[
 x=\frac{\alpha\alpha aS}{\alpha\alpha aa+\beta\beta bb+\gamma\gamma cc},
\]
{\centering etc.\par}

\bigskip
[Bezeichnet \((ABC)\) die Fläche des Dreiecks \(ABC\), u. s. f., so ist
\[
\begin{aligned}
 S=2(ABC)&=(\alpha\alpha aa+\beta\beta bb+\gamma\gamma cc)k\\
 2(BPC)&=\alpha\alpha aak\\
 2(APC)&=\beta\beta bbk\\
 2(APB)&=\gamma\gamma cck,
\end{aligned}
\]
\noindent wo \(k\) die Correlate der Bedingungsgleichung ist. \(P\) ist der durch die Perpendikel \(x,y,z\) bestimmte Punkt.

Folglich wird, wenn \(A,B,C,P\) die complexen Grössen bedeuten, denen die Eckpunkte des Dreiecks \(ABC\) und der Punkt \(P\) entsprechen:
\[
 (\alpha\alpha aa+\beta\beta bb+\gamma\gamma cc)P
 =\alpha\alpha aaA+\beta\beta bbB+\gamma\gamma ccC.]
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{TRIGONOMETRISCHE PUNKTBESTIMMUNG.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 223}\par\medskip

Es folgt hieraus, dass das Endresultat*)
\[
 \frac{\alpha\alpha aaA+\beta\beta bbB+\gamma\gamma ccC}
      {\alpha\alpha aa+\beta\beta bb+\gamma\gamma cc}
\]
\noindent also ein Mittel aus den drei partiellen Resultaten \(A,B,C\) ist, indem man diesen die Gewichte
\[
 \alpha\alpha aa,\qquad \beta\beta bb,\qquad \gamma\gamma cc
\]
\noindent beilegt, oder
\[
 \alpha\alpha\sin A^2,\qquad
 \beta\beta\sin B^2,\qquad
 \gamma\gamma\sin C^2.
\]
Offenbar ist hier \(A\) zugleich der Winkel zwischen \(20\) und \(30\), u. s. f.

\bigskip
{\centering
[2.]\par\smallskip
Bestimmung der Lage eines Punktes \(P^0\) aus der Lage dreier anderer:\\
\(P,P',P''\), wo jener beobachtet.\par}
\smallskip
\noindent
\(A,A',A''\) \makebox[6.8em]{\dotfill} beobachtete Azimuthe\\
\([\,\delta A,\delta A',\delta A''\) \makebox[5.2em]{\dotfill} ihre Verbesserungen]

\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize
\setlength{\abovedisplayskip}{3pt}
\setlength{\belowdisplayskip}{3pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{2pt}
\noindent\hspace*{\parindent}*) Es ist nemlich leicht nachzuweisen, dass allgemein
\[
 P(ABC)=A(BPC)+B(APC)+C(APB)
\]
\noindent ist.
\par\smallskip
{\centering
\begin{tikzpicture}[x=.72cm,y=.72cm,line width=.45pt,font=\footnotesize]
 \coordinate (A) at (0,0);
 \coordinate (B) at (1.70,1.73);
 \coordinate (C) at (3.20,.56);
 \coordinate (P) at (1.67,.85);
 \coordinate (Q) at (0.966324,0.983377);
 \coordinate (AC) at (1.650872,0.288903);
 \coordinate (BC) at (2.370863,1.206727);
 \draw (A)--(B)--(C)--cycle;
 \draw (A)--(P) (B)--(P) (P)--(C);
 \draw[dash pattern=on 2.1pt off .9pt] (Q)--(P) (P)--(BC) (P)--(AC);
 \node[inner sep=0pt] at (-.17,-.02) {\(A\)};
 \node[inner sep=0pt] at (1.87,1.96) {\(B\)};
 \node[inner sep=0pt] at (3.38,.60) {\(C\)};
 \node[inner sep=0pt] at (1.79,1.15) {\(P\)};
 \node[inner sep=0pt] at (.78,1.08) {\(Q\)};
\end{tikzpicture}\par}
Weil
\[
 Q(AB)=A(BQ)+B(AQ)
\]
\noindent [ist, wo \((AB)\) die Strecke \(AB\), u. s. w. bedeutet, so wird]
\[
 Q(ABC)=A(BQC)+B(AQC)
\]
\noindent [und
\[
 Q(ABP)=A(BQP)+B(AQP);
\]
\noindent mithin
\[
 Q(APBC)=A(BPC)+B(APC).
\]
Da ferner]
\[
 P(CQ)=Q(PC)+C(PQ)
\]
\noindent [ist, so hat man auch
\[
 P(ABC)=Q(APBC)+C(APB),
\]
\noindent woraus sich die zuerst angegebene Beziehung ergibt].\par
}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 224}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\noindent
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}l@{\enspace}p{.66\linewidth}@{}}
 \(g,g',g''\) \makebox[11em]{\dotfill}&Gewichte [der Verbesserungen]\\
 \(A+\alpha,A'+\alpha',A''+\alpha''\) . . .&berechnete Azimuthe aus einer genäherten Lage\\
 \(r,r',r''\) \makebox[11.5em]{\dotfill}&Entfernungen [nach der genäherten Lage für den Punkt \(P^0\)].
\end{tabular}\end{adjustbox}

Man setze
\[
 r\sin(A''-A')=l,\qquad
 r'\sin(A-A'')=l',\qquad
 r''\sin(A'-A)=l'';
\]
\[
 \frac{l\alpha+l'\alpha'+l''\alpha''}
 {\frac{ll}{g}+\frac{l'l'}{g'}+\frac{l''l''}{g''}}=k.
\]

Dann sind die verbesserten Azimuthe:
\[
\begin{aligned}
 {[}A+\delta A={}]&\,A+\frac{lk}{g}\\
 {[}A'+\delta A'={}]&\,A'+\frac{l'k}{g'}\\
 {[}A''+\delta A''={}]&\,A''+\frac{l''k}{g''}.
\end{aligned}
\]

\medskip
{\centering
[3.]\par\smallskip
Ausgleichung dreier Schnitte.\par}
\[
\begin{array}{@{}l@{\;}l@{}}
 a+ib,a'+ib',a''+ib''&\text{die Beobachtungsplätze}\\
 t,t',t''\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\text{die drei gemessenen Azimuthe}\\
 \mathrm{d}t,\mathrm{d}t',\mathrm{d}t''\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\text{ihre Correctionen}\\
 \theta,\theta',\theta''\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\text{ihre Tangenten}\\
 x+iy\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\text{der zu bestimmende Ort}\\
 X\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\text{genäherter Werth von }x\\
 &x=X+\xi.
\end{array}
\]
{\centering Formeln.\par}
\[
\begin{array}{@{}l@{\qquad}c@{}}
 1)&
 \left\{\begin{aligned}
 Y&=b+\theta(X-a)\\
 Y'&=b'+\theta'(X-a')\\
 Y''&=b''+\theta''(X-a'')
 \end{aligned}\right.\\[3pt]
 2)&r=\dfrac{X-a}{\cos t},\qquad r'=\dfrac{X-a'}{\cos t'},\qquad r''=\dfrac{X-a''}{\cos t''}\\[3pt]
 3)&l=r\sin(t''-t'),\qquad l'=r'\sin(t-t''),\qquad l''=r''\sin(t'-t)
\end{array}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{TRIGONOMETRISCHE PUNKTBESTIMMUNG.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 225}\par\medskip

\[
\begin{array}{@{}l@{\qquad}c@{}}
 4)&
 \lambda=\dfrac{mlr}{\cos t},\qquad
 \lambda'=\dfrac{ml'r'}{\cos t'},\qquad
 \lambda''=\dfrac{ml''r''}{\cos t''}.
\end{array}
\]

\(m\) ist eine nach Belieben angenommene Grösse, die man am schicklichsten so wählt, dass die kleinste der drei Zahlen \(\lambda,\lambda',\lambda''\) gleich \(1\) wird.
\[
\begin{array}{@{}l@{\qquad}c@{}}
 5)&
 \left\{\begin{aligned}
 y&=Y+\theta\xi+\lambda\varphi\\
 y&=Y'+\theta'\xi+\lambda'\varphi\\
 y&=Y''+\theta''\xi+\lambda''\varphi
 \end{aligned}\right.
\end{array}
\]
\noindent [sind] die Gleichungen, aus deren Combination \(y,\xi,\varphi\) bestimmt werden.
\[
\begin{array}{@{}l@{\qquad}c@{}}
 6)&\mu=206265m\varphi\\
 7)&\mathrm{d}t=\mu l,\qquad
 \mathrm{d}t'=\mu l',\qquad
 \mathrm{d}t''=\mu l''.
\end{array}
\]

\noindent [Die Gewichte der Beobachtungen sind hiebei einander gleich angenommen.]

Man kann dieselben Formeln gebrauchen,\kern.45mm\raisebox{.08ex}{\rule{.70mm}{.18mm}} wenn man von einem genäherten Werthe von \(y\) ausgeht. Es treten dann nur (ausser den sich von selbst verstehenden Vertauschungen von \(a\) mit \(b\) und von \(X\) mit \(Y\), [\(\xi\) mit \(\eta\),] \(x\) mit \(y\)) an die Stelle der Tangenten und Cosinus von \(t,t',t''\) ihre Cotangenten und Sinus, und \(\mu\) muss \(=-206265m\varphi\) gesetzt werden.

\medskip
{\centering Beispiel zu Fall 2.\quad (Red. aufs Planum schon angebracht)\par}
\[
\begin{array}{@{}l@{\quad}r@{\quad}r@{\quad}r@{\;}r@{\;}l@{}}
 &\multicolumn{1}{c}{[\,a}&\multicolumn{1}{c}{b}
 &\multicolumn{3}{c@{}}{t\,]}\\
 \text{Hamburg}&-224765{,}616\,\mathrm{m}&-2368{,}668\,\mathrm{m}&84^\circ&44'&59''{,}228\\
 \text{Horneburg}&-220411{,}663&+23705{,}056&248&7&57{,}643\\
 \text{Stade}&-230811{,}734&+30884{,}678&300&11&46{,}416\\[3pt]
 \text{York}&&Y=+17377{,}200&&&
\end{array}
\]
\[
\resizebox{\linewidth}{!}{\(\begin{array}{@{}l@{\;}l@{\quad}r@{\;}l@{\quad}r@{\;}l@{}}
 \theta[=\operatorname{cotang}t]\,.&8{,}963\,2724&&9{,}603\,5071&&9{,}764\,8676_{n}\\
 Y-b\,.\,.\,.\,.\,.\,.&4{,}295\,4762&&3{,}801\,2566_{n}&&4{,}130\,5743_{n}\\
 \sin t\,.\,.\,.\,.\,.\,.\,.\,.&9{,}998\,1741&&9{,}967\,5708_{n}&&9{,}936\,6685_{n}\\
 r\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&4{,}297\,3021&&3{,}833\,6858&&4{,}193\,9058\\
 \sin(t''-t')\,.\,.\,.&9{,}896\,91&\sin(t-t'')\,.\,.\,.&9{,}763\,38&\sin(t'-t)\,.\,.\,.&9{,}456\,33\\
 r:\sin t\,.\,.\,.\,.\,.\,.&4{,}299\,1280&&3{,}866\,1150_{n}&&4{,}257\,2373_{n}\\
 l\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&4{,}194\,21&&3{,}597\,07&&3{,}650\,24\\
 lr:\sin t\,.\,.\,.\,.\,.&8{,}493\,34&&7{,}463\,18_{n}&&7{,}907\,48_{n}\\
 m\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&2{,}536\,82_{n}&&2{,}536\,82_{n}&&2{,}536\,82_{n}
\end{array}\)}
\]
\noindent{\small IX.}\hfill{\small 29}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 226}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\[
\begin{array}{@{}r@{\;}r@{\quad}r@{\quad}r@{}}
 a=&-224765{,}616&-220411{,}663&-230811{,}734\\
 {[}\theta(Y-b)]=&+1814{,}465&-2539{,}591&+7860{,}351\\
 \hline
 X=&-222951{,}151&-222951{,}254&-222951{,}383\\
 \theta\eta=&+0{,}09189\eta&+0{,}40134\eta&-0{,}58193\eta\\
 \lambda\varphi=&-10{,}7192\varphi&+1{,}00000\varphi&+2{,}7816\varphi.
\end{array}
\]

[Die Auflösung der Gleichungen
\[
\begin{aligned}
 x&=X+\theta\eta+\lambda\varphi\\
 x&=X'+\theta'\eta+\lambda'\varphi\\
 x&=X''+\theta''\eta+\lambda''\varphi
\end{aligned}
\]
\noindent gibt:]
\[
\begin{array}{@{}r@{\quad}l@{\quad}r@{}}
 \eta=-0{,}110,&\varphi=+0{,}01169,&x=-222951{,}286\,\mathrm{m},\\
 &\varphi\,.\,.\,.\quad 8{,}06795&y=Y+\eta=+17377{,}090\quad .\\
 \multicolumn{2}{c}{-206265m\,.\,.\,.\quad 7{,}85125}&
\end{array}
\]
\[
 \mathrm{d}t=+1''{,}298,\qquad
 \mathrm{d}t'=+0''{,}328,\qquad
 \mathrm{d}t''=+0''{,}371.
\]

Man kann die obige Methode auch dahin abändern, dass man
\[
 l=\frac{r}{\cos t}(\theta''-\theta'),\qquad
 l'=\frac{r'}{\cos t'}(\theta-\theta''),\qquad
 l''=\frac{r''}{\cos t''}(\theta'-\theta)
\]
\noindent setzt, wodurch noch wenigstens ein Logarithm erspart wird.

\bigskip
{\centering
[4.]\par\smallskip
[Zur Ausgleichung dreier Schnitte.]\par}
Allgemein [seien die Fehlergleichungen]
\[
\begin{aligned}
 ax+by+m&=e\\
 a'x+b'y+m'&=e'\\
 a''x+b''y+m''&=e''.
\end{aligned}
\]
\noindent \(a,b,m,a'\), u. s. w. gegeben; \(x,y\) gesucht, so dass
\[
 ee+e'e'+e''e''=\Sigma
\]
\noindent ein Minimum werde.

Man setze

\par\clearpage
\noindent\null\hfill{\small\textbf{TRIGONOMETRISCHE PUNKTBESTIMMUNG.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 227}\par\medskip

\[
\begin{array}{@{}r@{\;=\;}l@{\qquad}r@{\;=\;}l@{}}
 a&b\theta&m&bn\\
 a'&b'\theta'&m'&b'n'\\
 a''&b''\theta''&m''&b''n'';
\end{array}
\]
\[
 (n-N)(\theta''-\theta')+(n'-N)(\theta-\theta'')+
 (n''-N)(\theta'-\theta)=h,
\]
{\centering \(N\) eine willkürliche Grösse;\par}
\[
 \frac{\theta''-\theta'}{b}=f,\qquad
 \frac{\theta-\theta''}{b'}=f',\qquad
 \frac{\theta'-\theta}{b''}=f'',
\]
\noindent [so folgt aus den Fehlergleichungen die Bedingungsgleichung:
\[
 fe+f'e'+f''e''=h].
\]

Dann ist [wenn mit Rücksicht hierauf \(\Sigma\) zum Minimum gemacht wird:]
\[
\begin{array}{@{}l@{\qquad}c@{}}
 1)&\begin{gathered}
 e=fg,\qquad e'=f'g,\qquad e''=f''g\\
 g=\frac{h}{ff+f'f'+f''f''}
 \end{gathered}
\end{array}
\]
\noindent und
\[
 \Sigma=gh;
\]
\noindent [ferner erhält man aus den Fehlergleichungen:]
\[
\begin{array}{@{}l@{\qquad}c@{}}
 2)&\begin{aligned}
 (\theta''-\theta')x+(n''-n')&=\left(\frac{f''}{b''}-\frac{f'}{b'}\right)g\\
 (\theta-\theta'')x+(n-n'')&=\left(\frac{f}{b}-\frac{f''}{b''}\right)g\\
 (\theta'-\theta)x+(n'-n)&=\left(\frac{f'}{b'}-\frac{f}{b}\right)g.
 \end{aligned}
\end{array}
\]

Aus einer dieser Gleichungen wird \(x\) bestimmt.\\
\hspace*{\parindent}Endlich \(y\) aus einer der folgenden:
\[
\begin{array}{@{}l@{\qquad}c@{}}
 3)&\begin{aligned}
 \theta x+y+n&=\frac{e}{b}=\frac{f}{b}g\\
 \theta'x+y+n'&=\frac{e'}{b'}=\frac{f'}{b'}g\\
 \theta''x+y+n''&=\frac{e''}{b''}=\frac{f''}{b''}g.
 \end{aligned}
\end{array}
\]

\medskip
Die Vorschriften für die Ausgleichung [dreier Schnitte] können [daher] auch so dargestellt werden, [da hiebei, wie aus \(y-b=(x-a)\operatorname{tang}(t+\mathrm{d}t)\) folgt, die Fehlergleichungen die Form haben
\[
 Y+\eta-b=(X+\xi-a)\left(\operatorname{tang}t+\frac{\mathrm{d}t}{206265\cos t^2}\right),
\]
\noindent\hfill{\small 29\textsuperscript{*}}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 228}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\noindent oder \(\operatorname{tang}t=\theta\) gesetzt,
\[
 \frac{\mathrm{d}t}{206265}=\frac{\cos t^2}{X-a}
 \{-\theta\xi+y-(b+\theta(X-a))\} :]
\]
\[
\begin{array}{@{}c@{\qquad}r@{\qquad}l@{}}
 \ast&1)&Y=b+\theta(X-a)\\[2pt]
 \ast&2)&\rho=\dfrac{X-a}{\cos t^2}\\[4pt]
 \ast&3)&f=\rho(\theta''-\theta')\\[2pt]
 \ast&4)&\nu=\rho f\\[2pt]
 &5)&-h=(\theta''-\theta')(Y-N)+(\theta-\theta'')(Y'-N)+(\theta'-\theta)(Y''-N)\\[2pt]
 &6)&g=\dfrac{h}{ff+f'f'+f''f''}\\[4pt]
 \ast&7)&\mathfrak{Y}=Y+\nu g\\[2pt]
 &8)&y=\mathfrak{Y}+\theta\xi=\mathfrak{Y}'+\theta'\xi=\mathfrak{Y}''+\theta''\xi\\[2pt]
 \ast&9)&\mathrm{d}t=206265fg\\[2pt]
 &10)&\mathrm{d}t^2+\mathrm{d}t^{\prime 2}+\mathrm{d}t^{\prime\prime 2}=206265^2gh.
\end{array}
\]

Die mit \(\ast\) bezeichneten Formeln 1), 2), 3), 4), 7), 9) gelten jede für drei. In Formel 5) ist \(N\) willkürlich; man nimmt dafür eine der Grössen \(Y,Y',Y''\) an.

Aus zweien der Formeln 8) werden \(\xi\) und \(y\) bestimmt.

\bigskip
{\centering
[5.]\par\smallskip
[Bestimmung eines Nebenpunktes (Schessel) aus den Beobachtungen auf Hauptdreieckspunkten (Litberg, Wilsede, Bottel, Bullerberg und Brüttendorf).]\par}
\medskip
[Es seien \(x,y\) genäherte Werthe der Coordinaten des zu bestimmenden Punktes, ferner \(a_i,b_i\) die Coordinaten der festen Punkte und \(T_i\) die auf die Ebene reducirten Azimuthe in diesen Punkten. Setzt man
\[
 x-a_i=r_i\cos t_i,\qquad y-b_i=r_i\sin t_i
\]
\noindent und
\[
 -206265\,.\,\frac{y-b_i}{r_ir_i}=\alpha_i,\qquad
 206265\,.\,\frac{x-a_i}{r_ir_i}=\beta_i
\]
\[
 t_i-T_i=n_i,
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{TRIGONOMETRISCHE PUNKTBESTIMMUNG.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 229}\par\medskip

\noindent so haben die Fehlergleichungen, wenn \(\mathrm{d}x,\mathrm{d}y\) die Verbesserungen der Näherungswerthe \(x,y\) sind, die Form:
\[
 v_i=n_i+\alpha_i\mathrm{d}x+\beta_i\mathrm{d}y.
\]
Ist \(p_i\) das dazu gehörige Gewicht, so lauten mithin die Normalgleichungen:
\[
\begin{aligned}
 {[}p\alpha\alpha]\mathrm{d}x+[p\alpha\beta]\mathrm{d}y+[p\alpha n]&=0\\
 {[}p\alpha\beta]\mathrm{d}x+[p\beta\beta]\mathrm{d}y+[p\beta n]&=0.]
\end{aligned}
\]
\[
\resizebox{\linewidth}{!}{\(\begin{array}{@{}r@{\;}l@{\quad}r@{\quad}r@{\quad}c@{\quad}c@{\quad}l@{}}
 [\,i&&\multicolumn{1}{c}{a_i}&\multicolumn{1}{c}{b_i}&
 \substack{\text{Beobachtete}\\\text{Azimuthe}}&
 \substack{\text{Reduction}\\\text{auf d. Ebene}}&T_i\,]\\
 1&\text{Litberg}&-206866{,}630\,\mathrm{m}&+21895{,}743\,\mathrm{m}
 &20^\circ\,14'\,5''{,}596&-1''{,}522&[\,4''{,}074\\
 2&\text{Wilsede}&-182381{,}889&+210{,}307&90\quad34\quad52{,}1&+0{,}008&\phantom{[\,}52{,}108\\
 3&\text{Bottel}&-168158{,}341&+44014{,}670&222\quad15\quad49{,}801&+1{,}457&\phantom{[\,}51{,}258\\
 4&\text{Bullerberg}&-181819{,}664&+35400{,}829&259\quad15\quad12{,}587&+0{,}075&\phantom{[\,}12{,}662\\
 5&\text{Brüttendorf}&-193340{,}040&+45266{,}609&306\quad22\quad9{,}726&-1{,}090&\phantom{[\,}8{,}636]\\
 \cline{2-4}
 \multicolumn{2}{@{}l}{\text{Schessel:}}&x=-182691{,}501&y=+30807{,}073&&&
\end{array}\)}
\]
\[
\resizebox{\linewidth}{!}{\(\begin{array}{@{}l@{\;}l@{\quad}l@{\quad}l@{\quad}l@{\quad}l@{}}
 &\multicolumn{1}{c}{\text{Litberg}}
 &\multicolumn{1}{c}{\text{Wilsede}}
 &\multicolumn{1}{c}{\text{Bottel}}
 &\multicolumn{1}{c}{\text{Bullerberg}}
 &\multicolumn{1}{c@{}}{\text{Brüttendorf}}\\
 {[}y-b_i\,.\,.\,.\,.\,.\,.&3{,}949\,9425&4{,}485\,6742&4{,}120\,8238_{n}&3{,}662\,1679_{n}&4{,}160\,1544_{n}\\
 x-a_i\,.\,.\,.\,.\,.\,.&4{,}383\,3688&2{,}490\,8178_{n}&4{,}162\,3601_{n}&2{,}940\,4353_{n}&4{,}027\,2900\\
 \cos t_i\,.\,.\,.\,.\,.\,.\,.&9{,}972\,3342&&9{,}869\,2616_{n}&&\\
 \sin t_i\,.\,.\,.\,.\,.\,.\,.&&9{,}999\,9778&&9{,}992\,3161_{n}&9{,}905\,9100_{n}\\
 r_i\,.\,.\,.\,.\,.\,.\,.\,.\,.&4{,}411\,0346&4{,}485\,6964&4{,}293\,0985&3{,}669\,8518&4{,}254\,2444\\
 r_ir_i\,.\,.\,.\,.\,.\,.\,.\,.&8{,}822\,0692&8{,}971\,3928&8{,}586\,1970&7{,}339\,7036&8{,}508\,4888\\
 1:206265\,.\,.&4{,}685\,5749&4{,}685\,5749&4{,}685\,5749&4{,}685\,5749&4{,}685\,5749\\
 r_ir_i:206265\,.&3{,}507\,6441&3{,}656\,9677&3{,}271\,7719&2{,}025\,2785&3{,}194\,0637\\
 \alpha_i\,.\,.\,.\,.\,.\,.\,.\,.\,.&0{,}442\,30_{n}&0{,}828\,71_{n}&0{,}849\,05&1{,}636\,89&0{,}966\,09\\
 \beta_i\,.\,.\,.\,.\,.\,.\,.\,.]&0{,}875\,72&8{,}833\,85_{n}&0{,}890\,59_{n}&0{,}915\,16_{n}&0{,}833\,23
\\[2pt]
 \multicolumn{6}{@{}l@{}}{t_i=20^\circ\,14'\,4''{,}823,\quad
 90^\circ\,34'\,47''{,}151,\quad222^\circ\,15'\,51''{,}324,\quad
 259^\circ\,15'\,13''{,}643,\quad306^\circ\,22'\,9''{,}500}\\
 \hline
 [\,n_i=&+0{,}749&-4{,}957&+0{,}066&+0{,}981&+0{,}864\\
 \alpha_i\mathrm{d}x=&-2{,}769\,\mathrm{d}x&-6{,}741\,\mathrm{d}x&+7{,}064\,\mathrm{d}x&+43{,}340\,\mathrm{d}x&+9{,}249\,\mathrm{d}x\\
 \beta_i\mathrm{d}y=]&+7{,}511\,\mathrm{d}y&-0{,}068\,\mathrm{d}y&-7{,}773\,\mathrm{d}y&-8{,}225\,\mathrm{d}y&+6{,}811\,\mathrm{d}y.
\end{array}\)}
\]

[Die Fehlergleichung für Wilsede hat das Gewicht \(p_2=\tfrac1{25}\) erhalten, den übrigen Fehlergleichungen ist gleiches Gewicht, \(p_i=1\), gegeben worden.]

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 230}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\[
\resizebox{\linewidth}{!}{\(\begin{array}{@{}r@{\;}r@{\;}r@{\quad}r@{\;}r@{\;}r@{\quad}l@{\quad}l@{}}
 p\alpha\alpha&p\alpha\beta&p\alpha n&p\beta\beta&p\beta n&pnn&&\\[1pt]
 7{,}666&-20{,}798&-2{,}074&56{,}421&+5{,}626&0{,}5610&
 \Bigl[[p\alpha\alpha]\,.\,.\,.\,.\,.\,.\,3{,}30606&\\[5pt]
 1{,}818&+0{,}018&+1{,}337&0{,}000&+0{,}014&0{,}9829&
 [p\alpha\beta]\,.\,.\,.\,.\,.\,.\,2{,}56724_{n}&
 \Biggl[\dfrac{[p\alpha\beta]}{\surd[p\alpha\alpha]}\,.\,.\,.\,.\,.\,.\,0{,}91421_{n}\\[5pt]
 49{,}900&-54{,}909&+0{,}466&60{,}420&-0{,}513&0{,}0044&
 [p\alpha n]\,.\,.\,.\,.\,.\,.\,\underline{1{,}70102}&
 \phantom{\Biggl[}\dfrac{[p\alpha n]}{\surd[p\alpha\alpha]}\,.\,.\,.\,.\,.\Biggr]\,0{,}04799\\[5pt]
 1878{,}360&-356{,}492&+42{,}517&67{,}658&-8{,}069&0{,}9624&
 \surd[p\alpha\alpha]\,.\,.\,.\,.\,1{,}65303&\\[7pt]
 85{,}542&+62{,}997&+7{,}991&46{,}394&+5{,}884&0{,}7465&
 [p\beta\beta.1]\,.\,.\,.\,.\,2{,}21360&\\[4pt]
 \cline{1-6}
 2023{,}286&-369{,}184&+50{,}237&230{,}893&+2{,}942&3{,}2572&&\\[4pt]
 &&&67{,}363&-9{,}166&1{,}2473&
 [p\beta n.1]\,.\,.\,.\,.\,\underline{1{,}08307}&
 \left[\dfrac{[p\beta n.1]}{\surd[p\beta\beta.1]}\,.\,.\,.\right]9{,}97627\\[5pt]
 \cline{4-6}
 &&&163{,}530&+12{,}108&2{,}0099&
 \surd[p\beta\beta.1]\,.\,.\,.\,1{,}10680&\\[4pt]
 \multicolumn{6}{r}{\left[\dfrac{[p\beta n.1]^2}{[p\beta\beta.1]}=\right]\underline{0{,}8965}}&
 \mathrm{d}y\,.\,.\,.\,.\,.\,.\,.\,.\,8{,}86947_{n}&\\[5pt]
 \multicolumn{6}{r}{\bigl[[pvv]=\bigr]1{,}1134}&
 \dfrac{[p\alpha\beta]}{[p\alpha\alpha]}\,.\,.\,.\,.\,.\Biggr]\,\underline{9{,}26118_{n}}&
\end{array}\)}
\]

\noindent
\begin{minipage}[t]{.55\linewidth}
 [Die Coordinaten von \textls[120]{Schessel}\\
 sind mithin:
 \[
 \begin{aligned}
  x&=-182691{,}539\,\mathrm{m}\\
  y&=+\phantom{1}30806{,}999\quad .]
 \end{aligned}
 \]
\end{minipage}\hfill
\begin{minipage}[t]{.43\linewidth}
 \[
 \begin{array}{@{}r@{\;}r@{}}
  \Biggl[\dfrac{[p\alpha\beta]}{[p\alpha\alpha]}\mathrm{d}y=&+0{,}01351\\[5pt]
  \dfrac{[p\alpha n]}{[p\alpha\alpha]}=\Biggr]&+0{,}02483\\
  \cline{2-2}
  \mathrm{d}x=&-0{,}038\\
  \mathrm{d}y=&-0{,}074.
 \end{array}
 \]
\end{minipage}\par

[Die nach der Ausgleichung übrig bleibenden Fehler sind:]
\[
\begin{array}{@{}r@{\;}r|r|r|r|r@{}}
 [t_i-T_i=&+0{,}749&-4{,}957&+0{,}066&+0{,}981&+0{,}864\\
 \alpha_i\mathrm{d}x=&+0{,}1052&+0{,}2562&-0{,}2684&-1{,}6469&-0{,}3515\\
 \beta_i\mathrm{d}y=&-0{,}5558&+0{,}0050&+0{,}5752&+0{,}6087&-0{,}5040\\
 \hline
 v_i=]&+0{,}298&-4{,}696&+0{,}373&-0{,}057&+0{,}009.
\end{array}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{TRIGONOMETRISCHE PUNKTBESTIMMUNG.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 231}\par\medskip

\vspace*{3.6\baselineskip}
{\centering
[6.]\par\medskip
{\footnotesize
\begin{tabular}{c}
\hline
Astronomische Nachrichten. Band I. Nr. 6, S. 81—86. 1823.\\
\hline
\end{tabular}\par}
\medskip
Anwendung der Wahrscheinlichkeitsrechnung auf eine Aufgabe\\
der praktischen Geometrie.\par}
\medskip

Ihrem Wunsche zufolge schicke ich Ihnen die Vorschriften zur Anwendung der Methode der kleinsten Quadrate auf die Aufgabe der praktischen Geometrie: Die Lage eines Punktes aus den an demselben gemessenen horizontalen Winkeln zwischen andern Punkten von genau bekannter Lage zu finden. Der Gegenstand ist zwar ganz elementarisch, und jeder, der den Geist der Methode der kleinsten Quadrate kennt, kann sich die Vorschriften leicht selbst entwickeln: inzwischen wird jene Aufgabe, als eine der nützlichsten in der praktischen Geometrie, auch wohl oft von solchen Personen benutzt werden können, die nicht ganz in jenem Falle sind, und denen daher die Mittheilung der Formeln nicht unlieb ist.

Die Coordinaten eines der bekannten Punkte seien \(a,b\), jene von Norden nach Süden, diese von Osten nach Westen positiv gezählt — ob die Abscissenlinie wahrer Meridian ist oder nicht, ist hier gleichgültig; ebenso \(x,y\) genäherte Coordinaten des zu bestimmenden Punkts, und \(\mathrm{d}x,\mathrm{d}y\) deren noch unbekannte Verbesserungen. Man bestimme \(\varphi\) und \(r\) nach den Formeln
\[
 \operatorname{tang}\varphi=\frac{b-y}{a-x},\qquad
 r=\frac{a-x}{\cos\varphi}=\frac{b-y}{\sin\varphi},
\]
\noindent indem man \(\varphi\) in demjenigen Quadranten wählt, der \(r\) positiv macht, und setze noch
\[
 \alpha=\frac{206265\,.\,(b-y)}{rr},\qquad
 \beta=-\frac{206265\,.\,(a-x)}{rr}.
\]

Dann ist das Azimuth des ersten Punkts, vom zweiten aus gesehen (die Richtung der Abscissenlinie als \(0\) betrachtet),
\[
 =\varphi+\alpha\mathrm{d}x+\beta\mathrm{d}y,
\]
\noindent wo die beiden letzten Theile in Secunden ausgedrückt sind.

\begingroup
\clearpage
\noindent232\hfill\textsc{Trigonometrische Punktbestimmung.}\hfill\mbox{}\par\medskip
In Beziehung auf einen zweiten Punkt von bekannter Lage sollen $\varphi'$, $\alpha'$, $\beta'$, in Beziehung auf einen dritten $\varphi''$, $\alpha''$, $\beta''$, u.\,s.\,w. dasselbe bedeuten, was $\varphi$, $\alpha$, $\beta$ in Beziehung auf den ersten sind.

Sind die Winkelmessungen an dem zu bestimmenden Orte auf Einmal mit einem Theodolithen ohne Repetition gemacht, indem bei unverrücktem Instrument das Fernrohr nach der Reihe auf die verschiedenen bekannten Punkte geführt ist, so sollten, wenn $h$, $h'$, $h''$, u.\,s.\,w. die dabei abgelesenen Winkel bedeuten, die Ausdrücke
\[
\begin{gathered}
\varphi-h+\alpha\,\mathrm dx+\beta\,\mathrm dy\\
\varphi'-h'+\alpha'\mathrm dx+\beta'\mathrm dy\\
\varphi''-h''+\alpha''\mathrm dx+\beta''\mathrm dy\\
\text{u.\,s.\,w.}
\end{gathered}
\]
durch die Substitution der wahren Werthe von $\mathrm dx$ und $\mathrm dy$ alle einerlei Werth bekommen, wenn die Beobachtungen absolut genau wären; und wenn man also drei derselben unter sich gleich setzte, würde man durch Elimination die Werthe von $\mathrm dx$ und $\mathrm dy$ erhalten. Sind überhaupt nur drei bekannte Punkte beobachtet, so lässt sich auch nichts weiter thun; ist aber ihre Anzahl grösser, so werden die Fehler der Winkelmessungen am vollkommensten ausgeglichen, indem man alle obigen Ausdrücke addirt, die Summe mit der Anzahl dividirt, die Differenz zwischen diesem Quotienten und jedem einzelnen Ausdruck $=0$ setzt, und diese Gleichungen nach der bekannten Vorschrift der Methode der kleinsten Quadrate behandelt.

Sind hingegen die Winkelmessungen unabhängig von einander gemacht, so gibt jede derselben sofort eine Gleichung zwischen den unbekannten Grössen $\mathrm dx$ und $\mathrm dy$, und alle diese Gleichungen sind dann nach der Methode der kleinsten Quadrate zu combiniren, wobei man, wenn man will, auch noch auf die etwa ungleiche Zuverlässigkeit der Winkel Rücksicht nehmen kann. Wäre also z.\,B. der Winkel zwischen dem ersten und zweiten Punkte $=i$, zwischen dem zweiten und dritten $=i'$, u.\,s.\,w. gefunden, immer von der Linken zur Rechten gerechnet, so hätte man die Gleichungen
\[
\begin{gathered}
\varphi'-\varphi-i+(\alpha'-\alpha)\mathrm dx+(\beta'-\beta)\mathrm dy=0\\
\varphi''-\varphi'-i'+(\alpha''-\alpha')\mathrm dx+(\beta''-\beta')\mathrm dy=0\\
\text{u.\,s.\,w.}
\end{gathered}
\]

\clearpage
\noindent\mbox{}\hfill\textsc{Trigonometrische Punktbestimmung.}\hfill233\par\medskip
Haben diese Winkelmessungen gleiche Zuverlässigkeit, so bildet man aus diesen Gleichungen zwei Normalgleichungen, die erste, indem man jene der Ordnung nach mit den respectiven Coefficienten von $\mathrm dx$, d.\,i. die erste mit $\alpha'-\alpha$, die zweite mit $\alpha''-\alpha'$, u.\,s.\,w., multiplicirt und alles addirt; die andere, indem man dasselbe durch Multiplication mit den Coefficienten von $\mathrm dy$ ausführt und gleichfalls addirt. Ist hingegen die Winkelmessung von ungleicher Genauigkeit, und z.\,B. die erste auf $\mu$, die andere auf $\mu'$, u.\,s.\,w. Repetitionen gegründet, so müssen die Gleichungen beide Male vor der Addition auch erst noch mit diesen Zahlen $\mu$, $\mu'$, u.\,s.\,w. respective multiplicirt werden. Aus den so gefundenen beiden Normalgleichungen werden dann $\mathrm dx$ und $\mathrm dy$ durch Elimination gefunden. (Diese Vorschriften sind nur um derer willen beigefügt, denen die Methode der kleinsten Quadrate noch unbekannt ist, und für die vielleicht auch die Erinnerung noch nöthig sein könnte, dass bei jenen Multiplicationen die algebraischen Zeichen von $\alpha'-\alpha$, u.\,s.\,w. sorgfältig beachtet werden müssen.) Endlich bemerke ich noch, dass hiebei \textls[100]{nur} die Fehler der Winkelmessungen ausgeglichen werden sollen, indem die Coordinaten der bekannten Punkte als \textls[100]{genau} angesehen werden.

Ich erläutere diese Vorschriften für den zweiten Fall noch an den mir von Ihnen mitgetheilten Winkelmessungen auf der Holkensbastion bei Copenhagen, obwohl, wie es scheint; die zuletzt angezeigte Voraussetzung dabei nicht genau genug stattfindet; bei so kleinen Entfernungen haben kleine Unrichtigkeiten von einigen Zehntheilen eines Fusses in den gegebenen Coordinaten einen sehr viel grössern Einfluss, als die Fehler in den Winkelmessungen, und man darf sich daher nicht wundern, dass nach möglichster Ausgleichung der Winkel Differenzen zurückbleiben, die viel grösser sind, als bei den Beobachtungen der Winkel als möglich angenommen werden kann. Für den gegenwärtigen Zweck, wo nur ein Rechnungsbeispiel gegeben werden soll, kann dies jedoch gleichgültig sein.
\begin{center}
Winkel auf Holkensbastion\textsuperscript{*)}.
\end{center}
\begin{center}
\begin{tabular}{lrrr}
Friedrichsberg---Petri&$73^\circ$&$35'$&$22''{,}8$\\
Petri---Erlösersthurm&104&57&$33{,}0$
\end{tabular}
\end{center}
\vfill
\noindent\rule{4cm}{.4pt}\par
{\footnotesize *) Die Coordinaten der Punkte und die Winkel auf Holkensbastion beruhen beide auf Herrn Capit. v.~\textsc{Carocs} Messungen.\quad $S$\textit{[chumacher].}\par}
\medskip\noindent{\small IX.}\hfill30\hspace*{2cm}

\clearpage
\noindent234\hfill\textsc{Trigonometrische Punktbestimmung.}\hfill\mbox{}\par\medskip
\begin{center}
\begin{tabular}{lrrr}
Erlösersthurm---Friedrichsberg&$181^\circ$&$27'$&$5''{,}0$\\
Friedrichsberg---Frauenthurm&80&37&$10{,}8$\\
Frauenthurm---Friedrichsthurm&101&11&$50{,}8$\\
Friedrichsthurm---Friedrichsberg&178&11&$1{,}5$.
\end{tabular}
\end{center}
\begin{center}
Coordinaten, von der Copenhagener Sternwarte gerechnet, in Pariser Fuss.
\end{center}
\begin{center}
\begin{tabular}{lrr}
Petri&$+487{,}7$&$+1007{,}7$\\
Frauenthurm&$+710{,}0$&$+684{,}2$\\
Friedrichsberg&$+2430{,}6$&$+8335{,}0$\\
Erlösersthurm&$+2940{,}0$&$-3536{,}0$\\
Friedrichsthurm&$+3059{,}3$&$-2231{,}2$.
\end{tabular}
\end{center}
Als genäherte Coordinaten des Beobachtungsplatzes wurden angenommen:
\[
x=+2836{,}44,\qquad y=+444{,}33.
\]
Und damit fanden sich die Azimuthe:
\[
\begin{array}{lrrr@{\;}l}
\text{Petri}&166^\circ&30'&42''{,}56&+19{,}92\mathrm dx+83{,}04\mathrm dy\\
\text{Frauenthurm}&173&33&50{,}54&+10{,}80\mathrm dx+95{,}78\mathrm dy\\
\text{Friedrichsberg}&92&56&39{,}46&+26{,}07\mathrm dx+\phantom01{,}34\mathrm dy\\
\text{Erlösersthurm}&271&29&25{,}38&-51{,}79\mathrm dx-\phantom01{,}35\mathrm dy\\
\text{Friedrichsthurm}&274&45&41{,}39&-76{,}56\mathrm dx-\phantom06{,}38\mathrm dy.
\end{array}
\]
Der berechnete Winkel Friedrichsberg---Petri ist daher
\[
73^\circ34'3''{,}10-6{,}15\mathrm dx+81{,}70\mathrm dy,
\]
welches, mit dem beobachteten verglichen, die Gleichung
\[
-79{,}70-\phantom06{,}15\mathrm dx+\phantom081{,}70\mathrm dy=0
\]
gibt. Ebenso erhält man die fünf andern Gleichungen
\[
\begin{array}{r@{\;}r@{\;}r@{\;}l}
+69{,}82&-71{,}71\mathrm dx&-84{,}39\mathrm dy&=0\\
+9{,}08&+77{,}86\mathrm dx&+2{,}69\mathrm dy&=0\\
+0{,}28&-15{,}27\mathrm dx&+94{,}44\mathrm dy&=0\\
+0{,}05&-87{,}36\mathrm dx&-102{,}16\mathrm dy&=0\\
-3{,}43&+102{,}63\mathrm dx&+7{,}72\mathrm dy&=0.
\end{array}
\]
\clearpage
\noindent\mbox{}\hfill\textsc{Trigonometrische Punktbestimmung.}\hfill235\par\medskip
Aus der Verbindung dieser sechs Gleichungen erhält man, indem man den Beobachtungen gleiche Zuverlässigkeit beilegt, die beiden Normalgleichungen
\[
\begin{aligned}
+29640\mathrm dx+14033\mathrm dy&=+\phantom04170\\
+14033\mathrm dx+33219\mathrm dy&=+12384,
\end{aligned}
\]
und hieraus die Werthe
\[
\mathrm dx=-0{,}04,\qquad\mathrm dy=+0{,}39,
\]
oder die verbesserten Coordinaten der Holkensbastion
\[
+2836{,}40\quad\text{und}\quad+444{,}72.
\]
Die nach Substitution dieser Werthe von $\mathrm dx$ und $\mathrm dy$ zwischen den berechneten und beobachteten Winkeln zurückbleibenden Unterschiede sind noch viel zu gross, um den Messungen zugeschrieben werden zu können, und beweisen, was oben bemerkt ist, dass die Coordinaten der bekannten Punkte nicht auf Zehntheile des Fusses zuverlässig waren, weshalb denn freilich auch die gefundene Verbesserung selbst diesmal etwas zweifelhaft bleibt.

Die bei dieser Rechnung zum Grunde gelegten genäherten Coordinaten der Holkensbastion waren durch die \textls[100]{directe} Methode aus dem vierten und fünften der obigen Winkel berechnet. Obgleich diese directe Methode als ein ziemlich erschöpfter Gegenstand zu betrachten ist, so setze ich sie doch der Vollständigkeit wegen hier auch noch her, in derjenigen Gestalt, in welcher ich sie anzuwenden pflege.

Es seien $a$, $b$ die Coordinaten des ersten bekannten Punkts (man wählt denselben aus den drei bekannten nach Gefallen); die des zweiten seien in die Form
\[
a+R\cos E,\qquad b+R\sin E
\]
gebracht, und die des dritten in dieselbe:
\[
a+R'\cos E',\qquad b+R'\sin E'.
\]
Die gesuchten Coordinaten des Beobachtungspunkts bezeichne man durch
\[
a+\rho\cos\varepsilon,\qquad b+\rho\sin\varepsilon.
\]
Ferner sei der hier beobachtete Winkel zwischen dem ersten und zweiten
\vfill\noindent\hfill30\textsuperscript{$\ast$}\hspace*{2cm}

\clearpage
\noindent236\hfill\textsc{Trigonometrische Punktbestimmung.}\hfill\mbox{}\par\medskip
\noindent Punkte $=M$, der zwischen dem ersten und dritten $=M'$; ich setze voraus, dass diese Winkel von der Linken zur Rechten genommen, und dass sie, falls sie so über $180^\circ$ betragen haben, erst um $180^\circ$ vermindert sind, oder was dasselbe ist, dass, wenn ein Winkel in der verkehrten Ordnung unter $180^\circ$ betrug, statt seiner das Complement zu $180^\circ$ genommen ist\textsuperscript{*)}. Ich mache ferner
\[
\begin{array}{rcl@{\qquad}rcl}
\frac R{\sin M}&=&n,&\frac{R'}{\sin M'}&=&n'\\[5pt]
E-M&=&N,&E'-M'&=&N'
\end{array}
\]
(wo nöthigenfalls vorher $360^\circ$ addirt wird).

Dies vorausgesetzt, hat man die beiden Gleichungen
\[
\rho=n\sin(\varepsilon-N),\qquad\rho=n'\sin(\varepsilon-N'),
\]
welche, wenn sie so geschrieben werden:
\[
\frac1n=\frac1\rho\sin(\varepsilon-N),\qquad\frac1{n'}=\frac1\rho\sin(\varepsilon-N'),
\]
unter die Aufgabe Theor. Mot. C. C. p.~82 [**)] gehören. Die eine der dort gegebenen Auflösungen führt zu folgender Regel:

Ich nehme an, dass $n'$ grösser, wenigstens nicht kleiner, als $n$ ist, welches erlaubt ist, da es willkürlich ist, welchen Punkt man als den zweiten oder dritten betrachten will. Es sei
\[
\begin{gathered}
\frac n{n'}=\operatorname{tang}\zeta\\[5pt]
\frac{\operatorname{tang}\frac12(N'-N)}{\operatorname{tang}(45^\circ-\zeta)}=\operatorname{tang}\psi.
\end{gathered}
\]
Sodann wird
\[
\varepsilon=\tfrac12(N+N')+\psi,
\]
und nachdem $\varepsilon$ gefunden ist, wird $\rho$ durch eine der obigen Formeln, oder besser durch beide, berechnet.

In unserm Beispiele haben wir, den Frauenthurm als den ersten, Friedrichsberg vorläufig als den zweiten und den Friedrichsthurm als den dritten Punkt betrachtet:
\vfill
\noindent\rule{4cm}{.4pt}\par
{\footnotesize
*) Die Absicht davon ist, die folgenden Grössen $n$, $n'$ immer positiv zu machen, und dadurch weniger Aufmerksamkeit auf die algebraischen Zeichen nöthig zu haben.\par
[**) Band VII, Seite 100.]\par}

\clearpage
\noindent\mbox{}\hfill\textsc{Trigonometrische Punktbestimmung.}\hfill237\par\medskip
\[
\begin{array}{rcl@{\qquad}rcl}
a&=&+710{,}0&b&=&+684{,}2\\
E&=&77^\circ19'31''{,}91&E'&=&308^\circ51'45''{,}78\\
\log R&=&3{,}894\,4206&\log R'&=&3{,}573\,3549\\
M&=&99^\circ22'49''{,}20&M'&=&101^\circ11'50''{,}80\\
\multicolumn{3}{c}{\text{(zufolge obiger Anm.)}}&&&\\
N&=&337^\circ56'42''{,}71&N'&=&207^\circ39'54''{,}98\\
\log n&=&3{,}900\,2671&\log n'&=&3{,}581\,7019.
\end{array}
\]
Da hier $n>n'$, so vertauschen wir die Ordnung und setzen
\[
\begin{array}{rcl@{\qquad}rcl}
N&=&207^\circ39'54''{,}98&N'&=&337^\circ56'42''{,}71\\
\log n&=&3{,}581\,7019&\log n'&=&3{,}900\,2671.
\end{array}
\]
Hienächst findet sich ferner
\[
\zeta=25^\circ39'3''{,}49,\qquad
\psi=80^\circ45'31''{,}50,\qquad
\varepsilon=353^\circ33'50''{,}34
\]
und $\log\rho=3{,}330\,3996$, und die Coordinaten der Holkensbastion: $+2836{,}444$ und $+444{,}327$.
\vspace{1cm}
\begin{center}\rule{4cm}{.4pt}\end{center}

\clearpage
\noindent238\hfill\textsc{Nachlass.}\hfill\mbox{}\par
\vspace{1.5cm}
\begin{center}{\Large\textls[150]{NACHLASS.}}\end{center}
\bigskip
\begin{center}[7.]\\[5pt]
[Bestimmung der Lage des Punktes X durch Beobachtung der Winkel $\alpha$ und $\beta$ zwischen 3 gegebenen Punkten $A$, $B$, $C$.]
\end{center}
[Aus
\[
\frac{BA}{BX}.\frac{BX}{BC}.\frac{BC}{BA}=1
\]
folgt
\[
\frac{\sin XCB}{\sin BAX}=\frac{\sin C}{\sin A}=\frac{c\sin\beta}{a\sin\alpha}\,\bigg]
\]
\begin{center}
\begin{tikzpicture}[x=.75cm,y=.75cm,line width=.5pt]
\coordinate (X) at (0,0);
\coordinate (A) at (3.85,2.57);
\coordinate (B) at (7.25,.67);
\coordinate (C) at (4.68,-1.43);
\draw (X)--(A)--(B)--(C)--cycle;
\draw (X)--(B) (A)--(C);
\node[above,inner sep=2pt] at (A) {$A$};
\node[right,inner sep=2pt] at (B) {$B$};
\node[below right,inner sep=1pt] at (C) {$C$};
\node[left,inner sep=1pt] at (X) {$X$};
\node at (1.22,.40) {$\alpha$};
\node at (1.78,-.19) {$\beta$};
\node at (3.65,1.00) {$b$};
\node at (5.75,1.84) {$c$};
\node at (5.95,1.00) {$\omega$};
\node at (6.12,-.66) {$a$};
\end{tikzpicture}
\end{center}
[Setzt man
\[
\begin{gathered}
180^\circ-A=]\ \alpha+\omega=\lambda,\qquad [C=360^\circ-(A+\varepsilon),]\\
\alpha+\beta+B=\varepsilon\\[5pt]
\operatorname{tang}\varphi=\sqrt{\frac{c\sin\beta}{a\sin\alpha\cos\varepsilon}},
\end{gathered}
\]
dann ist
\[
\begin{gathered}
\operatorname{tang}\lambda=\operatorname{tang}\varepsilon\cos\varphi^2,\\
BX=\frac{c\sin\lambda}{\sin\alpha}.
\end{gathered}
\]
\clearpage
\noindent\mbox{}\hfill\textsc{Trigonometrische Punktbestimmung.}\hfill239\par\medskip
\begin{center}[8.]\\[5pt]Orientirung des Messtisches.\rlap{\hspace{.12em}\raisebox{1.15ex}{\scriptsize,}}\end{center}
Drei Örter $A$, $B$, $C$ sind auf dem M[ess]t[isch] durch $a$, $b$, $c$ vorgestellt; die geraden Linien $Aa$, $Bb$, $Cc$ schneiden einander in den Punkten $\alpha$, $\beta$, $\gamma$.

In $b$ auf $ab$ und in $\gamma$ auf $a\gamma$ errichtete Senkrechte schneiden einander in $e$; in $c$ auf $ac$ und in $\beta$ auf $a\beta$ Senkrechte schneiden einander in $f$; man verbinde $e$ und $f$ und fälle darauf aus $a$ das Perpendikel $aM$. So ist $M$ auf dem Messtisch der Standpunkt.
\bigskip
\begin{center}[9.]\\[5pt]Aufgabe der praktischen Geometrie.\end{center}
$A$, $B$, $C$, $D$ sind vier Punkte in einer horizontalen Ebene; $B$, $C$, $D$ liegen in gerader Linie und
\[
BC=CD.
\]
Es seien die Azimuthe der Linien
\[
\begin{array}{l@{\;}l}
DB\ .\ .\ .\ .&f\\
AB\ .\ .\ .\ .&f+g-\delta\\
AC\ .\ .\ .\ .&f+g-x\\
AD\ .\ .\ .\ .&f+g+\delta.
\end{array}
\]
\begin{center}
\begin{tikzpicture}[x=.65cm,y=.65cm,line width=.5pt]
\coordinate (B) at (0,0);
\coordinate (D) at (5.35,4.25);
\coordinate (C) at (2.675,2.125);
\coordinate (A) at (8.75,-1.05);
\draw (B)--(D)--(A)--cycle;
\draw (C)--(A);
\draw[->,>=stealth] (5.35,5.15)--(5.35,-4.65);
\draw[->,>=stealth] (8.75,-.42)--(8.75,-4.7);
\node[left,inner sep=2pt] at (B) {$B$};
\node[above left,inner sep=1pt] at (C) {$C$};
\node[above right,inner sep=2pt] at (D) {$D$};
\node[right,inner sep=2pt] at (A) {$A$};
\node at (1.15,.42) {$g-\delta$};
\node at (4.92,3.55) {$f$};
\node at (7.04,.28) {$\delta+x$};
\node at (6.55,-.44) {$\delta-x$};
\node at (7.52,-1.83) {$f+g-\delta$};
\end{tikzpicture}
\end{center}

\clearpage
\noindent240\hfill\textsc{Bemerkungen.}\hfill\mbox{}\par\medskip
\[
\bigg[\frac{AC}{BC}=\frac{AC}{CD}\quad\text{oder}\quad
\frac{\sin(g-\delta)}{\sin(\delta-x)}=\frac{\sin(g+\delta)}{\sin(\delta+x)}.\bigg]
\]
Sodann ist
\[
\begin{gathered}
\operatorname{tang}x=\frac{\operatorname{tang}\delta^2}{\operatorname{tang}g},\\[6pt]
\sin x=\frac{\sin\delta^2\cos(g-x)}{\sin g},
\end{gathered}
\]
oder proxime
\[
x=206265''\sin\delta^2\operatorname{cotang}g.
\]
\bigskip
\begin{center}\rule{3cm}{.4pt}\\[6pt]\textsc{Bemerkungen.}\end{center}
\begingroup\footnotesize
Die Notizen [1] und [9], [3] und [4], sowie [8] wurden 3 verschiedenen Handbüchern entnommen; [2] und [7] sind auf die letzten Seiten von Logarithmentafeln eingetragen; [5] entstammt einem Rechnungsblatte zur hannoverschen Gradmessung.

Die Formeln des Art.~[2], die auch bei Art.~[3] benutzt sind, lassen sich wie folgt ableiten. Es seien $x$, $y$ die Coordinaten des zu bestimmenden Punktes; $x_0$, $y_0$ die Coordinaten für eine genäherte Lage desselben; $a$, $b$, $a'$, $b'$, $a''$, $b''$ die Coordinaten der Beobachtungsplätze; $r$, $r'$, $r''$ die Entfernungen dieser Plätze vom Punkte $(x_0,y_0)$. Dann erhält man durch Differentiation der Gleichung
\[
\operatorname{tang}(A+\alpha)=\frac{y_0-b}{x_0-a},
\]
indem man $\mathrm dx_0=x-x_0$, $\mathrm dy_0=y-y_0$, $A+\alpha+\mathrm d(A+\alpha)=A+\delta A$ setzt, die Fehlergleichung:
\[
\delta A-\alpha=-\sin A.\frac{x-x_0}{r}+\cos A.\frac{y-y_0}{r}.
\]
Ebenso ergibt sich
\[
\delta A'-\alpha'=-\sin A'.\frac{x-x_0}{r'}+\cos A'.\frac{y-y_0}{r'}
\]
und
\[
\delta A''-\alpha''=-\sin A''.\frac{x-x_0}{r''}+\cos A''.\frac{y-y_0}{r''}.
\]
Eliminirt man $x-x_0$, $y-y_0$, so entsteht die Bedingungsgleichung:
\[
r\sin(A'-A'').(\delta A-\alpha)+r'\sin(A''-A).(\delta A'-\alpha')+r''\sin(A-A').(\delta A''-\alpha'')=0
\]
oder
\[
l.\delta A+l'.\delta A'+l''.\delta A''=l\alpha+l'\alpha'+l''\alpha''.
\]
Macht man nun mit Rücksicht hierauf
\[
g.\delta A^2+g'.\delta A'^2+g''.\delta A''^2\quad\text{zum Minimum},
\]
so wird
\par\endgroup

\clearpage
\noindent\mbox{}\hfill\textsc{Trigonometrische Punktbestimmung.}\hfill241\par\medskip
\begingroup\footnotesize
\[
\delta A=\frac{lk}{g},\qquad\delta A'=\frac{l'k}{g'},\qquad\delta A''=\frac{l''k}{g''};
\]
\[
k=\frac{l\alpha+l'\alpha'+l''\alpha''}{\dfrac{ll}{g}+\dfrac{l'l'}{g'}+\dfrac{l''l''}{g''}}.
\]
Hienach ist
\[
y-b=(x-a)\operatorname{tang}(A+\delta A)=(x-a)\operatorname{tang}A+\frac{r.\delta A}{\cos A}
=(x-a)\operatorname{tang}A+\frac{rlk}{g\cos A}.
\]
In dem Zahlenbeispiel unter [3] sind einige kleine Fehler berichtigt worden, wodurch hier die Werthe der Coordinaten für York etwas abweichend von den im Coordinatenverzeichnisse, Band IV, S.~436, angegebenen Werthen erhalten wurden.

Ebenso ist in dem unter [5] aufgeführten Beispiele für Vorwärtseinschneiden ein kleines Versehen richtig gestellt worden. Die beobachteten Azimuthe auf den festen Punkten und die Coordinaten sind auch in den »Abrissen u.\,s.\,w.«, Band IV, S.~454, 456 und 457, angegeben.

Zur Bestimmung von Nebenpunkten wurde von \textsc{Gauss} sowie von den ihm beigegebenen Officieren gewöhnlich das Verfahren des Art.~[5] angewandt. Die Rechnungen dafür sind aber fast ganz allein von \textsc{Gauss}, und zwar in der angegebenen Weise, ausgeführt worden. In dem Arbeitsbericht für 1830 an das hannoversche Ministerium heisst es: »Bei der hiesigen trigonometrischen Vermessung habe ich bisher diesen Theil des Geschäfts [Verarbeitung der Messungen zu Resultaten] ganz allein auf mich genommen. Meine Berichte über die Arbeiten von 1828 und 1829 geben eine Uebersicht über den Umfang des in diesen Jahren geleisteten. Ohne hier in umständliche Details einzugehen, darf ich doch nicht unbemerkt lassen, dass mir die Verarbeitung nur dadurch möglich geworden ist, dass ich ihr meine \textls[100]{ganze} mir von meinen unmittelbaren Dienstgeschäften gebliebene Zeit gewidmet habe.« Und in dem am 8.~Februar 1838 erstatteten Bericht an das Ministerium sagt \textsc{Gauss}: »Zu einer trigonometrischen Messung sind zweierlei ganz verschiedenartige Arbeiten erforderlich, die Ausführung der Messungen an den betreffenden Plätzen im Felde, und ihre Verarbeitung zu Resultaten durch Combination und Calcül im Zimmer. Den zweiten Theil des Geschäfts habe ich bisher ganz auf mich selbst genommen.« Nur zwei Monate des Winters 1830/31 hat ihn sein Sohn, der Lieutenant J.~\textsc{Gauss}, dabei unterstützt; in den letzten Jahren der hannoverschen Landesvermessung scheint auch Professor \textsc{Goldschmidt} geholfen zu haben. Einem von diesem ausgearbeiteten »geodätischen Calcül nach \textsc{Gauss}« aus dem Jahre 1835, der eine »kurze Darstellung nach von \textsc{Gauss} gegebenen Privatmittheilungen« bieten will, sind die nachstehenden Ausführungen entnommen:

»Bei der Festsetzung der Nebenpunkte fangen wir damit an, diejenigen zu bestimmen, welche sich aus den Hauptdreieckspunkten allein \textls[100]{scharf} bestimmen lassen, so dass 1) die Richtungen sich nicht unter zu spitzen Winkeln schneiden und 2) man gewiss ist, dass die angeführten Azimuthe sich wirklich auf den Punkt quaestionis beziehen, indem es bei ausgedehnten Operationen leider nur zu häufig vorkommt, dass eine Namensverwechselung stattfindet. Hat man indessen den Punkt aus mehr als 2 Hauptpunkten bestimmt, oder auf dem Punkte selbst gemessen, so kann eine solche Verwechselung nicht wohl stattfinden. So setzt man nun diese Nebenpunkte fest, indem man, wenn man scharfe Resultate haben will, nicht nur alle Hauptdreieckspunkte, sondern auch die nach und von andern schon bestimmten Nebenpunkten gemachten Schnitte mit hinzuzieht. Es entstehen dabei 3 unbekannte Grössen, die Coordinaten des Punktes und die daselbst stattfindende Orientirung. Man berechnet nun auch diese Elemente für die übrigen Nebenpunkte. Sollte vielleicht es nachher noch für gut gefunden werden, neue Nebenpunkte einzuführen, indem es vielleicht bei der anfänglichen Disposition übersehen wurde, dass dieses Einführen rathsam wäre, so hat man doch nicht nöthig, sich auf diejenigen Stationen zu begeben, von denen ab die neuen
\par\endgroup
\vfill\noindent{\small IX.}\hfill31\hspace*{2cm}
\endgroup

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 242}\hfill{\small\textbf{BEMERKUNGEN.\quad TRIGONOMETRISCHE PUNKTBESTIMMUNG.}}\hfill\null\par\medskip

{\small
\noindent Punkte geschnitten werden könnten; es genügt, von diesen Punkten andere, die schon festgesetzt sind, einzuschneiden, doch muss die Anzahl derselben wenigstens 3 sein. Hat man 4 geschnitten, so ist eine Controlle da; harmoniren indessen diese 4 nicht, was ebenfalls nicht selten ist, indem eine Verwechselung gar leicht vorfallen kann, so weiss man nicht, wo der Fehler liegt; und deshalb ist es besser, 5 oder noch mehr einzuschneiden. . . . . Überhaupt ist es nicht genug zu empfehlen, jeden Punkt, so oft es nur irgend angeht, einzuschneiden, selbst wenn man nicht Willens ist, die Schnitte nach der Methode der kleinsten Quadrate zu vereinigen, indem man auf diese Art sicher vor Fehlern ist, und ein Punkt, auch wenn er weder Haupt- noch Nebenpunkt ist, sobald er scharf bestimmt ist, häufig dazu dienen kann, die Identität eines andern Punktes zu bestimmen. Hat man nun auch für die Nebenpunkte die Coordinaten berechnet, so geht es an die Bestimmung der übrigen eingeschnittenen Punkte. \textsc{Gauss} führt darüber, nachdem alle\\
\makebox[0pt][r]{.\enspace}Rechnungen abgemacht sind, folgendes Protocoll.
\[
 \overbrace{\text{\textls[120]{Krückeberg}}}^{A}
 \quad\overbrace{-71364{,}939\qquad+45842{,}386}^{B}
\]
\[
\begin{array}{@{}l@{\qquad}r@{\qquad}r@{\qquad}r@{\;}r@{\;}r@{\qquad}r@{}}
 \multicolumn{1}{c}{a}&\multicolumn{1}{c}{b}&\multicolumn{1}{c}{c}&
 \multicolumn{3}{c}{d}&\multicolumn{1}{c@{}}{e}\\
 \text{Süntel}&-70637{,}258&+37481{,}447&94^\circ&58'&27''{,}964&-0{,}885\\
 \text{Klütberg}&-63179{,}059&+41387{,}660&151&26&44{,}009&-1{,}553\\
 \text{Wittekindstein}&-80356{,}285&+71875{,}835&289&3&13{,}703&-0{,}329\\
 \text{Pagenburg}&-75427{,}470&+50454{,}707&311&22&31{,}882&+0{,}448\\
 \hline
 \multicolumn{7}{c@{}}{\text{\textls[120]{Sachsenhagen, Schloss}}\;-96486{,}713\qquad+46075{,}741}\\
 \text{Wittekindstein}&-80356{,}285&+71875{,}835&237&59&11{,}516&\\
 \text{Bergkirchen}&-99061{,}252&+47440{,}144&332&4&3{,}954.&\\
 \hline
\end{array}
\]

\(A\) ist der Ort, dessen Coordinaten bestimmt werden; diese Coordinaten sind sub \(B\) angegeben. \(a\) gibt die Namen der Örter, aus welchen \(A\) bestimmt ist; \(b,c\) ihre Coordinaten; \(d\) das beobachtete Azimuth; \(e\) die Differenz des aus den Coordinaten berechneten und des beobachteten Azimuths, eine Columne, die also wegfällt, sobald wir \textls[120]{nicht mehr} Data haben, als zur Bestimmung des Punkts quaestionis nöthig sind. Geordnet werden die einzelnen in diesem Protocoll aufgenommenen Punkte nicht, doch thut man wohl, etwas Raum überzulassen, um Bemerkungen, die sich später ergeben, und Schnitte, die erst nach dem Berechnen und Eintragen aufgefunden wurden, nachzutragen. Übrigens trägt man die Punkte in dieses Protocoll in der Reihenfolge ein, in welcher sie berechnet sind. In den Tableaux streicht man die Schnitte, die schon zur Berechnung gedient haben, an, um besser übersehen zu können, welche Schnitte noch unerledigt sind.«

Im Nachlass ist noch eine grosse Anzahl solcher Protocolle vorhanden. In dem Arbeitsberichte für 1844 sagt \textsc{Gauss}: »Die Resultate [Coordinaten] sind jedes Jahr nach Verarbeitung der Messungen in Verzeichnisse gebracht, und solcher partiellen Verzeichnisse sind sechzehn vorhanden, welche zusammen etwas über 3000 Bestimmungen enthalten, so jedoch, dass die Anzahl der Punkte selbst etwa um den 7. Theil kleiner sein mag, indem viele Punkte, die in einem spätern Jahre nach dem Hinzukommen neuer Data schärfer oder zuverlässiger bestimmt werden konnten, in mehr als einem Verzeichnisse auftreten. . . . . Zu grösserer Sicherheit und bequemerm Gebrauch habe ich jetzt angefangen, die partiellen Verzeichnisse in Eines zu verschmelzen, welches demnach etwa 2600 Punkte enthalten wird.« (Band IV, S. 413).

In dem Abdruck der aus den Astr. Nachr. entnommenen Abhandlung, Art. 6, sind mehrere Druck- und Rechenfehler berichtigt worden.\hfill\textsc{Krüger.}\par
\begin{center}\rule{4cm}{.4pt}\end{center}
}

\par\clearpage

\thispagestyle{empty}
\vspace*{.23\textheight}
{\centering
{\LARGE AUSGLEICHUNG\par}
\medskip
{\LARGE\bfseries EINFACHER FIGUREN.\par}
}
\vfill
\noindent\hfill31\textsuperscript{*}\hspace*{.15\linewidth}\par
\vspace*{.14\textheight}

\par\clearpage

\null\thispagestyle{empty}

\par\clearpage

\thispagestyle{empty}
\vspace*{3\baselineskip}
{\centering\Large\bfseries NACHLASS UND BRIEFWECHSEL.\par}
\vspace{3\baselineskip}
{\centering
[1.]\par\smallskip
Ausgleichung eines Vierecks.\par}
\begin{flushleft}
\hspace*{1.8em}\(0,1,2,3\) . . . die vier Punkte\\
\hspace*{1.8em}\(01\) . . . . . . . . sowohl Länge als Richtung der Linie \(01\)\\
\hspace*{1.8em}\(C^{01}\), u. s. w. Ausgleichungen, wodurch alles verträglich wird,
\end{flushleft}
\[
 C^{01}=\left[\tfrac12(C^{01}+C^{10})+\tfrac12(C^{01}-C^{10})=\right]S^{01}+D^{01},
\]
\noindent wo
\[
 S^{01}=S^{10},\qquad D^{01}=-D^{10};
\]
{\centering u. s. w.\par}

[Man setze]
\[
 \log\operatorname{hyp}
 \frac{\sin(30-31)\sin(10-12)\sin(20-23)}
      {\sin(32-30)\sin(13-10)\sin(21-20)}
 =\lambda^0
\]
\[
\begin{array}{@{}r@{\;=\;}l@{}}
 12\,.\,13\,.\sin(12-13)&T^0\\
 02\,.\,03\,.\sin(03-02)&T'\\
 03\,.\,13\,.\sin(30-31)&T''\\
 02\,.\,12\,.\sin(21-20)&T'''.
\end{array}
\]

Es bedeuten hier \(T^0,T',T'',T'''\) die vier doppelten Dreiecke; man bemerke, dass allemal zwei Permutationen zugleich gemacht werden müssen: so entsteht \(T'\) aus \(T^0\), wenn \(0\) mit \(1\) und \(2\) mit \(3\) vertauscht wird. Es ist [da \(T^0\) und \(T''\) das entgegengesetzte Vorzeichen von \(T'\) und \(T'''\) haben]
\[
 0=T^0+T'+T''+T'''.
\]
Ebenso entstehen \(\lambda',\lambda'',\lambda'''\) aus \(\lambda^0\).

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 246}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

Man hat dann
\[
\resizebox{\linewidth}{!}{\(\begin{aligned}
 {[}0={}&\lambda^0+\frac{\sin(13-12)}{\sin(10-12)\sin(13-10)}C^{10}
 -\operatorname{cotang}(10-12)\,.\,C^{12}
 -\operatorname{cotang}(13-10)\,.\,C^{13}\\
 &+\frac{\sin(21-23)}{\sin(20-23)\sin(21-20)}C^{20}
 -\operatorname{cotang}(21-20)\,.\,C^{21}
 -\operatorname{cotang}(20-23)\,.\,C^{23}\\
 &+\frac{\sin(32-31)}{\sin(30-31)\sin(32-30)}C^{30}
 -\operatorname{cotang}(30-31)\,.\,C^{31}
 -\operatorname{cotang}(32-30)\,.\,C^{32}
\end{aligned}\)}
\]
\noindent oder
\[
\begin{aligned}
 0={}&\lambda^0-\frac{01^2\,.\,T^0}{T''T'''}C^{10}
 -\tfrac12\frac{01^2+12^2-02^2}{T'''}C^{12}
 -\tfrac12\frac{01^2+13^2-03^2}{T''}C^{13}\\
 &-\frac{02^2\,.\,T^0}{T'T'''}C^{20}
 -\tfrac12\frac{02^2+12^2-01^2}{T'''}C^{21}
 -\tfrac12\frac{02^2+23^2-03^2}{T'}C^{23}\\
 &-\frac{03^2\,.\,T^0}{T'T''}C^{30}
 -\tfrac12\frac{03^2+13^2-01^2}{T''}C^{31}
 -\tfrac12\frac{03^2+23^2-02^2}{T'}C^{32}
\end{aligned}
\]
\noindent oder]
\[
\begin{array}{@{}r@{\;}r@{\;}l@{}}
 -T'T''T'''\lambda^0={}&-T^0T'\,.\,01^2\,.\,S^{01}&+T^0T'\,.\,01^2\,.\,D^{01}\\
 &-T^0T''\,.\,02^2\,.\,S^{02}&+T^0T''\,.\,02^2\,.\,D^{02}\\
 &-T^0T'''\,.\,03^2\,.\,S^{03}&+T^0T'''\,.\,03^2\,.\,D^{03}\\
 &-T'T'''\,.\,13^2\,.\,S^{13}&+T'T'''\,.\,(03^2-01^2)D^{13}\\
 &-T'T''\,.\,12^2\,.\,S^{21}&+T'T''\,.\,(01^2-02^2)D^{21}\\
 &-T''T'''\,.\,23^2\,.\,S^{32}&+T''T'''\,.\,(02^2-03^2)D^{32}\\
 =&\Sigma^0&+\qquad\Delta^0.
\end{array}
\]

\(\Sigma',\Sigma'',\Sigma'''\) werden identisch gleich \(\Sigma^0\). \(\lambda^0,\lambda',\lambda'',\lambda'''\) sind den \(T^0,T',T'',T'''\) proportional, wenn die Winkelsummen schon ausgeglichen sind. Hingegen werden \(\Delta',\Delta'',\Delta'''\) numerisch dem \(\Delta^0\) gleich werden müssen, wenn die letztere Ausgleichung conservirt wird. Symmetrisch hat man diesen Werth
\[
\begin{aligned}
 \tfrac14(\Delta^0+\Delta'+\Delta''+\Delta''')=\tfrac14\bigl\{&
 T^0T'D^{01}(12^2+13^2-02^2-03^2)\\
 &+T^0T''D^{02}(12^2+23^2-01^2-03^2)\\
 &+T^0T'''D^{03}(13^2+23^2-01^2-02^2)\\
 &+T'T'''D^{13}(03^2+23^2-01^2-12^2)\\
 &+T'T''D^{21}(01^2+13^2-02^2-23^2)\\
 &+T''T'''D^{32}(02^2+12^2-03^2-13^2)\bigr\}.
\end{aligned}
\]

Jedes \(\Delta=H^{01}D^{01}+H^{02}D^{02}+\cdots\) gesetzt, wird in die Form gebracht, wo die Summe der Quadrate der Coefficienten ein Minimum wird, indem man

\par\clearpage
\noindent\null\hfill{\small\textbf{AUSGLEICHUNG EINFACHER FIGUREN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 247}\par\medskip

\noindent schreibt
\[
\begin{array}{@{}l@{\;}l@{\;}l@{}}
 \text{anstatt}&
 H^{01}\,.\,.\,.\,.\,.\,.\,.\,.&
 \tfrac14(2H^{01}-H^{20}-H^{30}+H^{21}+H^{31})\\
 \text{\quad»}&
 H^{02}\,.\,.\,.\,.\,.\,.\,.\,.&
 \tfrac14(2H^{02}-H^{10}-H^{30}+H^{12}+H^{32})\\
 \multicolumn{3}{c@{}}{\text{u. s. w.,}}
\end{array}
\]
\noindent wo \(H^{\alpha\beta}=-H^{\beta\alpha}\).

[Addirt man nemlich zu dem Ausdrucke für \(\Delta^0\) die 3 Winkelgleichungen, welche \(T',T'',T'''\) entsprechen und die bereits ausgeglichen sein sollen, nachdem man sie mit den Factoren \(\tfrac12\mu_1,\tfrac12\mu_2,\tfrac12\mu_3\) multiplicirt hat, so wird \(\Delta^0\) nicht geändert. (Die Constante \(\lambda^0\) muss natürlich jetzt auch mit den Werthen berechnet sein, die die Ausgleichung der Winkelgleichungen ergeben hat). Es ist also auch, da hienach die Winkelgleichungen lauten
\[
 \resizebox{\linewidth}{!}{\(0=-C^{02}+C^{03}-C^{23}+C^{20}-C^{30}+C^{32}
 =2(-D^{02}+D^{03}+D^{32}),\ \text{u. s. w.:}\)}
\]
\[
\begin{aligned}
 \Delta^0={}&H^{01}D^{01}+H^{02}D^{02}+H^{03}D^{03}
             +H^{13}D^{13}+H^{21}D^{21}+H^{32}D^{32}\\
 &+\mu_1(-D^{02}+D^{03}+D^{32})+\mu_2(-D^{01}+D^{03}-D^{13})\\
 &\hspace{3.3em}+\mu_3(-D^{01}+D^{02}+D^{21}).
\end{aligned}
\]

Bestimmt man nun \(\mu_1,\mu_2,\mu_3\) in der Weise, dass die Summe der Quadrate der Coefficienten von \(D^{01},D^{02}\), u. s. w. ein Minimum wird, so wird
\[
\begin{array}{@{}r@{\;}r@{\;}r@{\;=\;}l@{}}
 3\mu_1&+\mu_2&-\mu_3&H^{02}-H^{03}-H^{32}\\
 \mu_1&+3\mu_2&+\mu_3&H^{01}-H^{03}+H^{13}\\
 -\mu_1&+\mu_2&+3\mu_3&H^{01}-H^{02}-H^{21},
\end{array}
\]
\noindent also
\[
\begin{array}{@{}r@{\;=\;}l@{}}
 \mu_1&\tfrac14(H^{02}-H^{03}-H^{13}-H^{21}-2H^{32})\\
 \mu_2&\tfrac14(H^{01}-H^{03}+2H^{13}+H^{21}+H^{32})\\
 \mu_3&\tfrac14(H^{01}-H^{02}-H^{13}-2H^{21}-H^{32});
\end{array}
\]
\noindent damit ergibt sich:
\[
\begin{array}{@{}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}l@{}}
 4\Delta^0=&(\,2H^{01}&+H^{02}&+H^{03}&-H^{13}&+H^{21}&\ast&\,)D^{01}\\
 +(&H^{01}&+2H^{02}&+H^{03}&\ast&-H^{21}&+H^{32}&)D^{02}\\
 +(&H^{01}&+H^{02}&+2H^{03}&+H^{13}&\ast&-H^{32}&)D^{03}\\
 +(&-H^{01}&\ast&+H^{03}&+2H^{13}&-H^{21}&-H^{32}&)D^{13}\\
 +(&H^{01}&-H^{02}&\ast&-H^{13}&+2H^{21}&-H^{32}&)D^{21}\\
 +(&\ast&+H^{02}&-H^{03}&-H^{13}&-H^{21}&+2H^{32}&)D^{32}.
\end{array}
\]

Dieser Ausdruck lässt sich in den folgenden umwandeln:

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 248}\hfill{\small\textbf{NACHLASS UND BRIEFWECHSEL.}}\hfill\null\par\medskip

\[
\resizebox{\linewidth}{!}{\(\begin{array}{@{}r@{}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}r@{}l@{}}
 4\Delta^0=&\{&\ast&+02^2\,.\,T^0T''&+03^2\,.\,T^0T'''&-12^2\,.\,T'T''&-13^2\,.\,T'T'''&\ast&\}D^{01}\\
 +&\{&+01^2\,.\,T^0T'&\ast&+03^2\,.\,T^0T'''&-12^2\,.\,T'T''&\ast&-23^2\,.\,T''T'''&\}D^{02}\\
 +&\{&+01^2\,.\,T^0T'&+02^2\,.\,T^0T''&\ast&\ast&-13^2\,.\,T'T'''&-23^2\,.\,T''T'''&\}D^{03}\\
 +&\{&-01^2\,.\,T^0T'&+02^2\,.\,T^0T''&\ast&\ast&-13^2\,.\,T'T'''&+23^2\,.\,T''T'''&\}D^{21}\\
 +&\{&+01^2\,.\,T^0T'&\ast&-03^2\,.\,T^0T'''&+12^2\,.\,T'T''&\ast&-23^2\,.\,T''T'''&\}D^{13}\\
 +&\{&\ast&-02^2\,.\,T^0T''&+03^2\,.\,T^0T'''&-12^2\,.\,T'T''&+13^2\,.\,T'T'''&\ast&\}D^{32}.
\end{array}\)}
\]

Zu dem gleichen Werthe gelangt man, wenn man die entsprechenden Entwickelungen für \(\Delta',\Delta'',\Delta'''\) macht; man erkennt dies auch daraus, dass für die Vertauschungen, die \(\Delta^0\) in \(\Delta',\Delta'',\Delta'''\) überführen, die rechten Seiten der obigen und der vorhergehenden Gleichung ungeändert bleiben, wenn man berücksichtigt, dass \(D^{ik}=-D^{ki}\) ist. \(\Delta^0\) geht z. B. in \(\Delta'\) über, wenn man \(0\) mit \(1\), \(2\) mit \(3\) und ebenso \({}^0\) mit \({}'\) und \({}''\) mit \({}'''\) vertauscht. Es ist mithin, vorausgesetzt, dass die Winkelgleichungen des Dreiecks vor Aufstellung der Seitengleichungen bereits ausgeglichen waren:
\[
 T'T''T'''\lambda^0=T^0T''T'''\lambda'=T^0T'T'''\lambda''=T^0T'T''\lambda'''
\]
\noindent oder
\[
 \frac{\lambda^0}{T^0}=\frac{\lambda'}{T'}=\frac{\lambda''}{T''}=\frac{\lambda'''}{T'''}.\biggr]
\]

\medskip
{\centering
[2.]\par\smallskip
Gleichung zwischen den Seiten und Diagonalen eines Vierecks.\par}
Zwischen den Seiten und \(T',T'',T'''\) gibt es die Gleichungen
\[
\begin{aligned}
 0={}&2\,.\,01^2\,.\,T'+(01^2+02^2-12^2)T''+(01^2+03^2-13^2)T'''\\
 0={}&(01^2+02^2-12^2)T'+2\,.\,02^2\,.\,T''+(02^2+03^2-23^2)T'''\\
 0={}&(01^2+03^2-13^2)T'+(02^2+03^2-23^2)T''+2\,.\,03^2\,.\,T'''.
\end{aligned}
\]
Schreibt man dafür
\[
\begin{aligned}
 0&=AT'+cT''+bT'''\\
 0&=cT'+BT''+aT'''\\
 0&=bT'+aT''+CT''',
\end{aligned}
\]
\noindent so wird
\[
 ABC+2abc=aaA+bbB+ccC,
\]
\noindent welches die zwischen den sechs Seiten stattfindende Bedingungsgleichung ist.

\par\clearpage
\noindent\null\hfill{\small\textbf{AUSGLEICHUNG EINFACHER FIGUREN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 249}\par\medskip

Entwickelt gibt dies:
\[
\begin{aligned}
 &01^2\,.\,23^2\{02^2+03^2+12^2+13^2\}-01^4\,.\,23^2-01^2\,.\,23^4\\
 +{}&02^2\,.\,13^2\{01^2+03^2+12^2+23^2\}-02^4\,.\,13^2-02^2\,.\,13^4\\
 +{}&03^2\,.\,12^2\{01^2+02^2+13^2+23^2\}-03^4\,.\,12^2-03^2\,.\,12^4\\
 ={}&01^2\,.\,02^2\,.\,12^2+01^2\,.\,03^2\,.\,13^2+02^2\,.\,03^2\,.\,23^2+12^2\,.\,13^2\,.\,23^2.
\end{aligned}
\]

\medskip
{\centering
[3.]\par\smallskip
[Über die Wahl der Bedingungsgleichung aus den Seitenverhältnissen.]\par\smallskip
\textsc{Gauss} an \textsc{Gerling}. \quad Göttingen, 11. Februar 1824.\par}

. . . . . . \textit{Zur} Prüfung des Vierecks haben Sie eine Bedingungsgleichung mit acht Factoren; es ist aber nur eine mit \textls[120]{sechs} nöthig, die auf 4 verschiedene Arten eingekleidet werden kann:

\begin{center}
\begin{tikzpicture}[x=.72cm,y=.72cm,line width=.6pt,font=\footnotesize\sffamily]
 \coordinate (A) at (.416,2.599);
 \coordinate (B) at (0,0);
 \coordinate (C) at (6,.01);
 \coordinate (D) at (4.934,3.117);
 \draw (A)--(B)--(C)--(D)--cycle;
 \draw (A)--(C) (B)--(D);
 \node at (-.041,2.843) {A};
 \node at (-.467,.091) {B};
 \node at (6.447,.081) {C};
 \node at (5.279,3.401) {D};
 \node at (.619,2.132) {1};
 \node at (.355,.609) {2};
 \node at (1.035,.233) {3};
 \node at (4.66,.253) {4};
 \node at (5.54,.61) {5};
 \node at (4.75,2.63) {6};
 \node at (3.71,2.64) {7};
 \node at (1.40,2.44) {8};
\end{tikzpicture}
\end{center}
\[
\left.\begin{array}{@{}l@{\;=\;}l@{}}
 \sin1\,.\sin3\,.\sin(6+7)&\sin(2+3)\,.\sin6\,.\sin8\\
 \sin3\,.\sin5\,.\sin(8+1)&\sin(4+5)\,.\sin8\,.\sin2\\
 \sin5\,.\sin7\,.\sin(2+3)&\sin(6+7)\,.\sin2\,.\sin4\\
 \sin7\,.\sin1\,.\sin(4+5)&\sin(8+1)\,.\sin4\,.\sin6.
\end{array}\right\}\quad\text{\tikz[baseline=-.55ex,x=1mm,y=1mm,line width=.4pt]{\draw (0,1.2)--(-1.25,-.6)--(1.25,-.6)--cycle;\draw (0,-1.2)--(-1.25,.6)--(1.25,.6)--cycle;}}
\]

Am vortheilhaftesten ist es, die \(1^{\mathrm{te}},2^{\mathrm{te}},3^{\mathrm{te}}\) oder \(4^{\mathrm{te}}\) Form anzuwenden, je nachdem das Dreieck \(ABD,ABC,BCD,ACD\) am grössten ist.

Es ist mir nicht recht deutlich, wie Sie sich die Art, \raisebox{.8ex}{.}\,eine gemessene Diagonalrichtung zu benutzen, gedacht haben\textsuperscript{[*)]}. Es folgt ja daraus, dass, wenn sechs Grössen \(A,B,C,D,E,F\) gemessen wären, zwischen deren Correctionen eine Bedingungsgleichung
\[
 \partial A-\partial B+\partial C-\partial D+\partial E-\partial F=\text{Quant. data}
\]

\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) \textsc{Gerling} glaubte, noch zwei Winkelgleichungen, je mit dem Absolutgliede Null, ansetzen zu müssen, wenn in einem Viereck die eine Diagonale nur einseitig beobachtet ist.]\par}
\noindent{\small IX.}\hfill{\small 32}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 250}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip

\noindent stattfinden würde, nunmehro, weil die sechste, \(F\), \textls[120]{nicht} gemessen ist, die Bedingungsgleichung
\[
 \partial A-\partial B+\partial C-\partial D+\partial E=0
\]
\noindent stattfinden müsse. Vielmehr ist eine solche Bedingungsgleichung durchaus unzulässig, und die beiden, die Sie anführen, addirt, würden sogar etwas in directem Widerspruch mit dem Übrigen stehendes geben.

Alle Diagonal-Einschnitte können lediglich durch \textls[120]{diejenigen} Bedingungsgleichungen mit benutzt werden, die solche Gleichungen, wie die oben mit \mbox{\tikz[baseline=-.55ex,x=1mm,y=1mm,line width=.4pt]{\draw (0,1.2)--(-1.25,-.6)--(1.25,-.6)--cycle;\draw (0,-1.2)--(-1.25,.6)--(1.25,.6)--cycle;}} bezeichneten, an die Hand geben. Es macht dabei gar keinen Unterschied, ob der Einschnitt auch reciprok stattgefunden hat oder nicht; es kommt bloss im ersten Fall noch diejenige Bedingungsgleichung hinzu, die aus der Winkelsumme des Einen Dreiecks entsteht (die aus dem andern [Dreiecke] ist dann implicite schon in den übrigen enthalten), welche im andern [Falle] wegfällt.

Übrigens wiederhole ich, dass alles viel einfacher in derjenigen Behandlungsmethode ausfällt, die ich vorzugsweise für meine Messungen gewählt habe. Übrigens kommt in meinem eigenen Hauptdreieckssystem gar keine solche Diagonale vor, die nicht auch reciprok gemessen wäre; die wenigen der Art, die an den Grenzen vorkommen, als Hohehagen—Meisner, etc., verschiedene neue Dreieckspunkte, Syk und Hohenhorn, habe ich gar nicht ins System aufgenommen, sondern bisher alle Ausgleichung nur auf die vollständige Messung gegründet, die andern Punkte aber gleichsam als Nebenpunkte betrachtet, in Beziehung auf welche die Lage meiner Hauptpunkte als absolut genau betrachtet ist. . . . . . .

\bigskip
{\centering
\textsc{Gauss} an \textsc{Gerling}. \quad Göttingen, 19. Januar 1840.\par}
\medskip

. . . . . . Das Durchlesen Ihrer schönen Schrift über Ihre \(\Delta\Delta\) hat mich veranlasst, mich etwas wieder in die Sache hineinzudenken, und einige Bemerkungen werden vermuthlich für Sie nicht ohne Interesse sein. Obgleich ich Ihnen vorausgesagt hatte, dass, bei der Zickzack-Behandlung der Bedingungsgleichungen nach zwei Gruppen, Sie nur eine langsame Convergenz haben würden, so war ich doch etwas verwundert, dass Sie nach einem Ihrer Briefe

\par\clearpage
\noindent\null\hfill{\small\textbf{AUSGLEICHUNG EINFACHER FIGUREN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 251}\par\medskip

\noindent 15-mal alles durchgemacht haben (nach dem Buche 13-mal; ich weiss nicht, wie diese Discordanz zu erklären ist). Bei meinem eigenen Gradmessungssystem hatte ich gegen 50 Bedingungsgleichungen der zweiten und 12 von der dritten Art; aber hier war die Convergenz sehr schnell, so dass schon die dritte [Rechnung] in der \(\frac{1}{1000}''\) stehende Resultate gab. Aber freilich wäre dies nicht möglich gewesen ohne einen besondern Kunstgriff, den Sie, wie mir scheint, \textls[120]{nicht} benutzt haben. Ob ich ihn Ihnen vor 15 Jahren angezeigt habe (in einem Ihrer Briefe beziehen Sie sich auf damals gemachte Mittheilungen), weiss ich nicht, ich bin aber auch ungewiss, ob ich damals ihn schon selbst ausgeübt hatte; meine grossen Ausgleichungsrechnungen sind, glaube ich, Anfang 1826 gemacht, ich habe aber nirgends eine Zeit notirt. Ich will versuchen, Ihnen eine Idee davon zu geben, obwohl eine ausführliche Entwickelung eine ziemlich starke Abhandlung geben könnte.

Ich nehme also an, die Ausgleichung auf die von den Winkelsummen abhängigen Bedingungsgleichungen sei schon einmal gemacht, und man wolle nun auf die Bedingungsgleichungen durch Seitenverhältnisse übergehen. Ich betrachte Kürze halber bloss ein Vierpunktsystem \(0\,.\,1\,.\,2\,.\,3\). Ist von den vier \(\Delta\Delta\) \(123\) das grösste, so benutzen Sie die Formel \(\frac{01}{02}\,.\,\frac{02}{03}\,.\,\frac{03}{01}=1\) (hier sind \(01\), u. s. w. Seiten: von jetzt an bezeichne ich aber mit \(01\) den \textls[120]{Winkel}, welchen diese Seite mit der Zerolinie in \(0\) macht). Jene Gleichung gibt Ihnen \textls[120]{unmittelbar} eine Bedingungsgleichung zwischen \(9\) Correctionen; es erscheinen nemlich nicht mit: \(\mathrm{d}01,\mathrm{d}02,\mathrm{d}03\). Hätten Sie die Formel \(\frac{10}{12}\,.\,\frac{12}{13}\,.\,\frac{13}{10}=1\) gebraucht, so hätten Sie eine Bedingungsgleichung zwischen \textls[120]{9 andern} Correctionen erhalten; es würden nemlich \(\mathrm{d}10,\mathrm{d}12,\mathrm{d}13\) gefehlt haben. Diese beiden Bedingungsgleichungen sind also nicht identisch, aber man kann die eine aus der andern ableiten, wenn man diejenigen Bedingungsgleichungen der zweiten Art, welche dem Viereck angehören, mit zuzieht. Hier tritt nun ein Fall ein, der oft vorkommt, und wo ein nicht genug zu preisender Rath seine Anwendung findet. Nemlich wenn bei einer Untersuchung die Bestandtheile symmetrisch vorliegen, und man kann auf mehr als Eine Weise zum Ziel kommen, wovon die eine so gut scheint wie die andere, und wo man also sich im Fall von Buridans Esel befindet, so soll man \textls[120]{keinen dieser Wege wählen}, sondern einen andern suchen, wo allen Bestandtheilen gleiches Recht wiederfährt. Darüber lassen sich freilich keine allgemeinen Regeln geben,
\par\smallskip
\noindent\hfill{\small 32\textsuperscript{*}}\hspace*{.12\linewidth}\par

\begingroup
\clearpage
\noindent252\hfill\textsc{Briefwechsel.}\hfill\mbox{}\par\medskip
\noindent wie das zu machen ist. Im gegenwärtigen Fall muss man darauf ausgehen, die Bedingungsgleichung
\[
\alpha\mathrm d10+\beta\mathrm d12+\gamma\mathrm d13+\delta\mathrm d20+\varepsilon\mathrm d21+\zeta\mathrm d23+\eta\mathrm d30+\theta\mathrm d31+\varkappa\mathrm d32=\lambda
\]
so abzuändern, dass alle Correctionen darin sind; das ist nun sehr leicht gethan, man braucht nur
\[
\begin{aligned}
x(\mathrm d01-\mathrm d10+\mathrm d12-\mathrm d21+\mathrm d20-\mathrm d02)&=0\\
y(\mathrm d01-\mathrm d10+\mathrm d13-\mathrm d31+\mathrm d30-\mathrm d03)&=0\\
z(\mathrm d12-\mathrm d21+\mathrm d23-\mathrm d32+\mathrm d31-\mathrm d13)&=0
\end{aligned}
\]
hinzu zu addiren, indem man $x$, $y$, $z$ nach Gefallen wählt. Aber so sind wir noch um nichts gebessert, wenn wir nicht wissen, wie wir wählen sollen. Ich sage: wählt $x$, $y$, $z$ so, dass die Summe der 12 Quadrate von den Coefficienten in der entstehenden Gleichung ein Minimum bildet, also
\[
(x+y)^2+x^2+y^2+(\alpha-x-y)^2+(\beta+x+z)^2+\text{etc.}=\text{Minimum},
\]
woraus Sie $x$, $y$, $z$ mit leichter Mühe bestimmen.

Es lässt sich beweisen (freilich wird etwas künstliche Rechnung für diesen Beweis erfordert):

I. Dass man, wenn man dieses Geschäft viermal ausführte, nemlich zweitens ausgehend von $\frac{10}{12}.\frac{12}{13}.\frac{13}{10}=1$, dann von $\frac{20}{21}.\frac{21}{23}.\frac{23}{20}=1$ und viertens von $\frac{30}{31}.\frac{31}{32}.\frac{32}{30}=1$, man 4 Endgleichungen erhält, die, genau besehen, identisch unter einander sind, d.\,i. die sämmtlichen 13 Theile (den absoluten mit gezählt) sind in allen proportional. Der Rath, die erste Entwickelung, auf das grösste Dreieck gegründet [zu nehmen], hat bloss zum Zweck, alles in den grössten Zahlen zu erhalten, die wirklich resp. den Flächen der $\Delta\Delta$ $123$, $023$, $013$, $012$ proportional sind. Ich pflege übrigens der Sicherheit wegen alle 4 zu entwickeln.

Bei der Form \tikz[baseline=-.4ex,x=.027cm,y=.027cm]{\coordinate (a) at (0,0);\coordinate (b) at (1,10);\coordinate (c) at (13,11);\coordinate (d) at (16,0);\draw[line width=.8pt] (a)--(b)--(c)--(d)--cycle;\draw[line width=.3pt] (a)--(c) (b)--(d);} geben zwei zu einander addirt dieselbe Summe wie die beiden andern; bei der Form \tikz[baseline=-.4ex,x=.027cm,y=.027cm]{\coordinate (a) at (0,0);\coordinate (b) at (8,11);\coordinate (c) at (20,0);\coordinate (o) at (8,5);\coordinate (t) at (8,8.2);\draw[line width=.8pt] (a)--(b)--(c)--cycle;\draw[line width=.3pt] (a)--(o)--(t) (o)--(c);} ist Eine die Summe der drei andern. Ich addire alle 4, natürlich so gefasst, dass \textls[100]{absolute} Addition stattfindet.

So erhellt, dass der Symmetrie ihr volles Recht wiederfahren ist. Übrigens gibt es hiebei noch Abkürzung der Arbeit, die ich übergehe, da die Arbeit, gegen das ganze Geschäft gehalten, jedenfalls ganz unbedeutend ist.

\clearpage
\noindent\mbox{}\hfill\textsc{Ausgleichung einfacher Figuren.}\hfill253\par\medskip
II. Aber es ist nicht bloss wegen der Symmetrie. Existirte bloss Ein solches Viereck, so würde hier der grosse Vortheil gewonnen, dass die Ausgleichung in dieser Form die Ausgleichung der 4 (unabhängig von einander bloss 3) Bedingungsgleichungen [der 2. Art], welche dies Viereck darbietet, gar nicht stört. Gibt es mehrere solche Vierecke, die von einander getrennt sind (keine Seite gemein haben), wie in meinem System mehrfach der Fall war, so bleibt derselbe Vortheil für alle diese; es werden dann immer nur die Winkelsummen in den \textls[100]{angrenzenden} $\Delta\Delta$ gestört. Aber ich bin überzeugt, dass, selbst bei einem so verschränkten System wie das Ihrige, auf diesem Wege eine \textls[100]{sehr bedeutend schnellere} Ausgleichung gewonnen sein würde.

Ich glaube, es wird Ihnen Vergnügen machen, dieses Verfahren einmal auch nur auf Eines Ihrer Vierecke anzuwenden. Bei 5-Ecken, 6-Ecken, etc. ist es übrigens ganz analog.

Mir war wirklich dies Verfahren beinahe aus dem Gedächtniss gekommen, so dass ich es erst bei der Inspection alter Rechnungen von 1826 wieder fand. Denn bei den spätern $\Delta\Delta$, wie auch dieses Jahr bei den Messungen im Bremischen, gehe ich etwas anders zu Werke, da sie den grossen Zeitaufwand nicht verdienen. Ich gleiche erst bloss die Winkelsummen scharf aus, worin ich eine solche Fertigkeit habe, dass ich z.\,B. für die sehr verschränkte Bremer Messung nur Eine Stunde dazu brauche. Dann gehe ich zu den Bedingungsgleichungen der 3. Art (Seitenverhältnisse), die ich so behandle, dass, während ihnen genau Genüge geleistet wird, jene Winkelsummen durchaus gar \textls[100]{nicht} wieder gestört werden. Dies gibt zwar nicht das \textls[100]{absolute Minimum} der Quadratsumme, bleibt aber jedenfalls nicht viel davon zurück und bringt alles in vollkommene Übereinstimmung. Bei den westphälischen Messungen habe ich das Verfahren wohl so modificirt, dass ich das Geschäft mehrere Male durchmachte, was sich so einrichten lässt, dass man der absoluten kleinsten Quadratsumme immer näher kommt, je öfter man wiederholt. Indessen ist es ganz unmöglich, dies Verfahren in der Kürze zu beschreiben.

\clearpage
\noindent254\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\begin{center}[4.]\\[5pt]Zur Ausgleichung der Winkel im Viereck.\end{center}
Es seien die 4 Punkte $a$, $b$, $c$, $d$;
\[
\begin{array}{rlllll}
A&\text{doppelter}&\text{Inhalt}&\text{des}&\text{Dreiecks}&bcd\\
{[}B&\text{»}&\text{»}&\text{»}&\text{»}&cda\\
C&\text{»}&\text{»}&\text{»}&\text{»}&dab\\
D&\text{»}&\text{»}&\text{»}&\text{»}&abc].
\end{array}
\]
Der Winkel $bcd$ werde mit $Ac$ bezeichnet, und so die übrigen.

Man setze
\[
\begin{aligned}
\log\tfrac{\sin Bc.\sin Cd.\sin Db}{\sin Bd.\sin Cb.\sin Dc}&=\alpha\\[4pt]
\log\tfrac{\sin Cd.\sin Da.\sin Ac}{\sin Ca.\sin Dc.\sin Ad}&=\beta\\[4pt]
\log\tfrac{\sin Da.\sin Ab.\sin Bd}{\sin Db.\sin Ad.\sin Ba}&=\gamma\\[4pt]
\llap{\raisebox{-.5ex}{\text{\tiny.}}\hspace{3.5cm}}\log\tfrac{\sin Ab.\sin Bc.\sin Ca}{\sin Ac.\sin Ba.\sin Cb}&=\delta.
\end{aligned}
\]
Man hat dann [wenn die Winkelsummen in den Dreiecken bereits ausgeglichen sind:]
\[
\frac\alpha A=\frac\beta B=\frac\gamma C=\frac\delta D=\mu,
\]
\noindent[und angenähert nach Art. 1, indem man die Richtungsverbesserungen $C^{01}$ und $C^{10}$, u.\,s.\,w., die jetzt mit $\partial ab$ und $\partial ba$, u.\,s.\,w. bezeichnet werden, einander gleich setzt und gleichzeitig $A$ für $-T^0$, $B$ für $T'$, $C$ für $-T''$ und $D$ für $T'''$ schreibt,]
\[
M\mu=\frac{ab^2}{CD}.\partial ab-\frac{ac^2}{BD}.\partial ac+\frac{ad^2}{BC}.\partial ad+\frac{bc^2}{AD}.\partial bc-\frac{bd^2}{AC}.\partial bd+\frac{cd^2}{AB}.\partial cd;
\]
\[
M=\frac{206265}{k},\qquad k=\text{Modulus der briggischen Logarithmen}
\]
\noindent\hspace*{.7cm}$\log M=5{,}676\,6408$.
\begin{center}Beispiel.\end{center}
\begin{center}
\begin{tabular}{rcccc}
Viereck:&Deister,&Lichtenberg,&Garssen,&Falkenberg.\\
&$d$&$c$&$b$&$a$
\end{tabular}
\end{center}
[Die Ausgleichung der Winkelsummen der 4 Dreiecke des Vierecks in der Ebene hatte die nachstehenden Werthe ergeben.]

\clearpage
\noindent\mbox{}\hfill\textsc{Ausgleichung einfacher Figuren.}\hfill255\par\medskip
\[
\scriptsize\setlength{\arraycolsep}{2pt}
\begin{array}{l|rrr|l|rrr|l|rrr|l|rrr}
[Ab&47^\circ&18'&46''{,}567&[Ba&34^\circ&33'&59''{,}066&[Ca&57^\circ&33'&17''{,}328&[Da&22^\circ&59'&18''{,}262\\
Ac&66&1&16{,}315&Bc&55&34&13{,}347&Cb&99&14&52{,}202&Db&146&33&38{,}770\\
Ad]&66&39&57{,}118&Bd]&89&51&47{,}587&Cd]&23&11&50{,}470&Dc]&10&27&2{,}968\\ \hline
&180&0&0{,}000&&180&0&0{,}000&&180&0&0{,}000&&180&0&0{,}000
\end{array}
\]
[Die angenäherten Werthe der Logarithmen der Seiten sind:
\[
\begin{array}{l@{\;}r@{\qquad}l@{\;}r}
ab\ .\ .\ .&4{,}44961&bc\ .\ .\ .&4{,}78266\\
ac\ .\ .\ .&4{,}93218&bd\ .\ .\ .&4{,}78052\\
ad\ .\ .\ .&4{,}84854&cd\ .\ .\ .&4{,}68605.
\end{array}
\]
Damit ergibt sich:]
\[
\begin{array}{l@{\;}r@{\qquad}l@{\;}r@{\qquad}l@{\;}r}
\log A=&9{,}42951&\sin Cd\ .\ .\ .&9{,}595\,3854&\sin Ca\ .\ .\ .&9{,}926\,2936\\
\log B=&9{,}53459&\sin Da\ .\ .\ .&9{,}591\,6709&\sin Dc\ .\ .\ .&9{,}258\,6170\\
\log C=&9{,}22445&\sin Ac\ .\ .\ .&9{,}960\,8017&\sin Ad\ .\ .\ .&9{,}962\,9423\\ \cline{4-4}\cline{6-6}
\log D=&8{,}97346&&9{,}147\,8580&&9{,}147\,8529
\end{array}
\]
\begin{flushright}$[\beta=0{,}000\,0051]$\hspace*{3.5cm}\end{flushright}
\[
\small\setlength{\arraycolsep}{3pt}
\begin{array}{l@{}r|@{\quad}l@{}r@{\quad}l@{}r@{\quad}l@{}r}
[\beta.\ .\ .\ .\ .\ &4{,}70757&[ab^2\ .\ .\ .\ &8{,}89922&[ac^2\ .\ .\ .\ .\ &\rlap{\raisebox{1.5ex}{\text{\tiny.}}}9{,}86436&[ad^2\ .\ .\ .\ .\ &9{,}69708\\
B\ .\ .\ .\ .\ &9{,}53459&CD\ .\ .\ .\ &8{,}19791&BD\ .\ .\ .\ &8{,}50805&BC\ .\ .\ .\ .\ &8{,}75904\\ \cline{2-2}\cline{4-4}\cline{6-6}\cline{8-8}
\mu\ .\ .\ .\ .\ &5{,}17298&&0{,}70131&&1{,}35631&&0{,}93804\\[5pt]
M\ .\ .\ .\ .\ &5{,}67664&bc^2.\ .\ .\ .\ &9{,}56532&bd^2\ .\ .\ .\ .\ &9{,}56104&cd^2\ .\ .\ .\ .\ &9{,}37210\\ \cline{2-2}
M\mu.\ .\ ]&0{,}84962&AD\ .\ .\ ]&8{,}40297&AC\ .\ .\ ]&8{,}65396&AB\ .\ .\ .\ ]&8{,}96410\\ \cline{4-4}\cline{6-6}\cline{8-8}
&&&1{,}16235&&0{,}90708&&0{,}40800
\end{array}
\]
\[
\begin{aligned}
7''{,}073={}&5{,}027\partial ab-22{,}715\partial ac+8{,}670\partial ad+14{,}533\partial bc\\
&\hspace{5.5cm}-8{,}074\partial bd+2{,}559\partial cd.
\end{aligned}
\]
[Hieraus erhält man für die Verbesserungen
\[
\partial ab=5{,}027\varkappa,\qquad\partial ac=-22{,}715\varkappa,\quad\text{u.\,s.\,w.,}
\]
\noindent wo
\[
899{,}35\varkappa=7{,}073,
\]
\noindent also
\[
\log\varkappa=7{,}89567-10
\]
\noindent ist.]

\clearpage
\noindent256\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\[
\begin{array}{r@{\;}c@{\;}r}
\partial ab&=&+0''{,}0395\\
\partial ac&=&-0{,}1786\\
\partial ad&=&+0{,}0682.\\
\partial bc&=&+0{,}1143\\
\partial bd&=&-0{,}0635\\
\partial cd&=&+0{,}0201.
\end{array}
\]
[Die Winkelverbesserungen sind daher
\[
\begin{aligned}
\partial Ab&=-\partial bc+\partial bd=-0''{,}178\\
\partial Ac&=-\partial cd+\partial bc=+0{,}094\\
\partial Ad&=-\partial bd+\partial cd=+0{,}084
\end{aligned}
\]
\begin{center}u.\,s.\,w.\end{center}
Mit dem gegebenen Werthe der Seite $cd$ (Lichtenberg---Deister) als Ausgangswerth für die Seitenberechnung ergibt sich mithin die folgende Zusammenstellung:]
\begin{center}
\GaussNewcommand{\arraystretch}{1.08}
\begin{tabular}{|l|r@{\quad}r@{\quad}r|r|r|}
\hline
\multicolumn{1}{|c|}{[ Station}&\multicolumn{3}{c|}{Winkel}&\multicolumn{1}{c|}{$\log\sin$}&\begin{tabular}{c}Log.\\der Seiten\end{tabular} ]\\ \hline\hline
Garssen&$47^\circ$&$18'$&$46''{,}389$&$9{,}866\,3270$&$4{,}686\,0451$\\
Lichtenberg&66&1&$16{,}409$&$9{,}960\,8018$&$4{,}780\,5199$\\
Deister&66&39&$57{,}202$&$9{,}962\,9424$&$4{,}782\,6605$\\[9pt]
Falkenberg&34&33&$59{,}313$&$9{,}753\,8603$&$4{,}686\,0451$\\
Lichtenberg&55&34&$13{,}148$&$9{,}916\,3595$&$4{,}848\,5443$\\
Deister&89&51&$47{,}539$&$9{,}999\,9988$&$4{,}932\,1836$\\[9pt]
Falkenberg&57&33&$17{,}357$&$9{,}926\,2937$&$4{,}780\,5199$\\
Garssen&99&14&$52{,}305$&$9{,}994\,3182$&$4{,}848\,5444$\\
Deister&23&11&$50{,}338$&$9{,}595\,3848$&$4{,}449\,6110$\\[9pt]
Falkenberg&22&59&$18{,}044$&$9{,}591\,6698$&$4{,}782\,6605$\\
Garssen&146&33&$38{,}695$&$9{,}741\,1930$&$4{,}932\,1837$\\
Lichtenberg&10&27&$3{,}261$&$9{,}258\,6204$&$4{,}449\,6111$\\[5pt]
\end{tabular}
\end{center}

\clearpage
\noindent\mbox{}\hfill\textsc{Ausgleichung einfacher Figuren.}\hfill257\rlap{\hspace{.4em}\raisebox{1.3ex}{\tiny.}}\par\medskip
\begin{center}[5.]\hspace{.5em}.\\[5pt]Viereck zwischen 4 Punkten 1. 2. 3. 4.\end{center}
Bedingungsgleichung wird so formirt: Product der Perpendikel auf die Seite $12$ aus den Punkten $3$ und $4$ sei $p'p'$, etc.; dann ist, Richtung der Seite $12$ mit $a$ [ihre Verbesserung mit $\mathrm da=\mathrm d12$] bezeichnet und $p'p'=A$ gesetzt, und so mit den übrigen:
\[
0=\frac{\mathrm da}A+\frac{\mathrm db}B+\cdots
\]
\noindent[oder]
\[
\begin{aligned}
0={}&\mathrm d12-\tfrac{\sin142\sin321}{\sin314\sin132}\,\mathrm d13+\tfrac{\sin213\sin421}{\sin314\sin142}\,\mathrm d14\\
&+\tfrac{\sin213\sin421}{\sin324\sin132}\,\mathrm d23-\tfrac{\sin214\sin321}{\sin324\sin142}\,\mathrm d24
+\left\{\begin{array}{cl}
&\tfrac{\sin214\sin321}{\sin143\sin432}\,\mathrm d34\\[5pt]
\text{oder}&\tfrac{\sin213\sin421}{\sin431\sin243}\,\mathrm d34.
\end{array}\right.
\end{aligned}
\]
\bigskip
\begin{center}[6.]\\[5pt][Ausgleichung eines Polygons.]\end{center}
Schliesst eine Anzahl von $n$ Dreiecken um Einen Punkt zusammen und ist
\[
\begin{array}{rlllllll}
A&\text{Correction}&\text{der Summe}&\text{der Winkel}&a,a',a''&\text{im}&\text{ersten}&\text{Dreieck}\\
B&\text{»}&\text{»}&\text{»}&b,b',b''&\text{»}&\text{zweiten}&\text{»}\\
C&\text{»}&\text{»}&\text{»}&c,c',c''&\text{»}&\text{dritten}&\text{»}
\end{array}
\]
\begin{center}u.\,s.\,w.,\end{center}
und $S$ die Correction der Summe der Winkel $a+b+c+\text{etc.}$ [die um den Punkt herum liegen], so corrigirt man
\[
\begin{array}{r@{\quad}l@{\;}l}
a&\text{um}&\tfrac{n-1}{3n}A-\tfrac1{3n}B-\tfrac1{3n}C-\cdots+\tfrac1nS\\[6pt]
\left.\begin{array}{r}a'\\a''\end{array}\right\}&\text{jeden um}&\tfrac{2n+1}{6n}A+\tfrac1{6n}B+\tfrac1{6n}C+\cdots-\tfrac1{2n}S
\end{array}
\]
\begin{center}u.\,s.\,w.\end{center}
[Vorausgesetzt ist hiebei, dass man nur die Winkelgleichungen, nicht
\vfill\noindent{\small IX.}\hfill33

\clearpage
\noindent258\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\noindent aber die Seitengleichung, in Rücksicht zieht, und dass alle Winkelbeobachtungen gleiches Gewicht, 1, haben.]

Diese Vorschrift kann auch auf folgende Art eingekleidet werden.

1) Man verbessere zuerst jeden Winkel im ersten Dreieck um $\frac13A$, im zweiten um $\frac13B$, u.\,s.\,w.

2) Sodann nochmals die um den Einen Punkt herum liegenden, so dass sie schliessen.

3) Dann bringe man noch die Hälfte dieser andern Correction mit entgegengesetztem Zeichen auf jeden der übrigen Winkel.

Der mittlere noch zu befürchtende Fehler [eines jeden $a$, $b$, $c$, $\ldots$ ist gleich]
\[
m\sqrt{\frac{2n-2}{3n}}
\]
\noindent[und eines jeden $a'$, $b'$, $a''$, $b''$, $\ldots$ gleich]
\[
m\sqrt{\frac{4n-1}{6n}}.
\]
[$m$ ist der mittlere Fehler der Gewichtseinheit.]
\bigskip
\begin{center}[7.]\\[5pt]Gewicht von Höhenbestimmungen.\end{center}
Mit einem Anfangspunkt $P$ ist eine Reihe anderer [Punkte] $p$, $p'$, $p''$, $p'''$, $\ldots$ $p^{(n)}$, u.\,s.\,f. so verbunden, dass die Höhenunterschiede $Pp$, $Pp'$, $pp'$, $pp''$, $p'p''$, $p'p'''$, $p''p'''$, $p''p^{\mathrm{IV}}$, u.\,s.\,f., also die Unterschiede jeder Höhe von den Höhen der beiden vorhergehenden und der beiden folgenden, mit gleicher Zuverlässigkeit beobachtet sind. Dann ist das Gewicht der Bestimmung des Höhenunterschiedes zwischen $P$ und $p^{(n)}$ nach der Methode der kleinsten Quadrate
\[
\setlength{\arraycolsep}{7pt}
\begin{array}{r@{\;}cccccccccc}
n=&0&1&2&3&4&5&6&7&8&9\\[4pt]
\text{Gewicht:}&\frac11&\frac32&\frac88&\frac{21}{24}&\frac{55}{75}&\frac{144}{224}&\frac{377}{663}&\frac{987}{1932}&\frac{2584}{5576}&\frac{6765}{15950}.
\end{array}
\]
Die Zähler sind die Coefficienten der Reihe aus der Entwickelung des Bruchs
\[
\frac1{1-3x+xx}
\]

\clearpage
\noindent\mbox{}\hfill\textsc{Ausgleichung einfacher Figuren.}\hfill259\par\medskip
\noindent und folglich in der Formel
\[
\tfrac15(3r^{n+1}-2r^n-2r^{-n}+3r^{-n-1})
\]
\noindent begriffen, wo
\[
\begin{gathered}
2r=3+\sqrt5\quad\text{oder}\quad r=2{,}618\,0340\\
\log r=0{,}417\,9752
\end{gathered}
\]
\noindent ist; ebenso entstehen die Nenner aus der Entwickelung des Bruchs
\[
\tfrac{(1-x)^2}{(1+x)(1-3x+xx)^2}
\]
\noindent und werden also dargestellt durch die Formel
\[
\tfrac1{25}\{(3n+7)r^{n+1}-(2n+2)r^n-(2n+2)r^{-n}+(3n+7)r^{-n-1}+(-1)^n8\}.
\]
Der Grenzausdruck für das Gewicht wird
\[
\frac{25}{5n+5+4\sqrt5}.
\]
\begin{center}\rule{3cm}{.4pt}\end{center}
\bigskip
\begin{center}\textsc{Bemerkungen.}\end{center}
\begingroup\footnotesize
Die Notiz [1] und der grösste Theil von [2], sowie die Notiz [7] befinden sich in demselben Handbuche. [6] gehört einem andern Handbuche an. Das Schlussergebniss von [2] steht auf der letzten Seite des \textsc{Gauss}schen Exemplars von \textsc{Carnot}s Geometrie der Stellung, übersetzt von \textsc{Schumacher}. Erster Theil, 1810.

Wenn in einem Viereck mit Hülfe von 3 Winkelgleichungen, in der Weise wie unter [3] im Briefe an \textsc{Gerling} vom 19. Januar 1840 angegeben ist, die Seitengleichung umgeformt wird, so lässt sich leicht zeigen (vergl. II, S. 253), dass die durch die Ausgleichung des Vierecks sich ergebenden Verbesserungen sich zusammensetzen aus den Verbesserungen, welche die Ausgleichung mit Rücksicht auf 3 Winkelgleichungen allein, und den Verbesserungen, welche die Ausgleichung der umgeformten Seitengleichung allein erfordert. Denn bildet man aus den Winkelgleichungen und der umgeformten Seitengleichung die Ausdrücke für die Correlaten und mit diesen die Normalgleichungen, so hängen die den Winkelgleichungen entsprechenden Normalgleichungen mit der Normalgleichung, die aus der umgeformten Seitengleichung entsteht, \textls[100]{nicht} zusammen. Vorausgesetzt ist dabei, dass die Factoren, mit denen die Winkelgleichungen multiplicirt sind, bevor sie zur ursprünglichen Seitengleichung addirt wurden, so bestimmt werden, dass die Summe der Quadrate der Coefficienten in der neu entstandenen Seitengleichung ein Minimum wird. Es ist hiebei nicht nöthig, dass die constanten Glieder der Winkelgleichungen, die zur Umformung der Seitengleichung benutzt werden, vorher durch Ausgleichung auf Null gebracht sind. Ist aber das letztere der
\par\endgroup
\vfill\noindent\hfill33\textsuperscript{$\ast$}\hspace*{2cm}

\clearpage
\noindent260\hfill\textsc{Bemerkungen.\quad Ausgleichung einfacher Figuren.}\hfill\mbox{}\par\medskip
\begingroup\footnotesize
\noindent Fall, so muss die Constante der Seitengleichung natürlich mit den Werthen berechnet werden, die die Ausgleichung der Winkelgleichungen geliefert hat.

Die Aufzeichnung unter [4] ist einem zur hannoverschen Gradmessung gehörigen Rechnungshefte entnommen. Die Seitengleichungen in der angegebenen Form sind dort bei einer Ausgleichung der aus den Jahren 1821 bis 1823 stammenden Dreiecke bis zur Seite Hamburg-Timpenberg angesetzt worden. Nachdem zuerst die Winkelsummen der Dreiecke ausgeglichen sind, erfolgt die Ausgleichung der von den Seitenverhältnissen herrührenden abgekürzten Bedingungsgleichungen. Die Winkelsummen der Dreiecke werden durch diese Ausgleichung nicht geändert. Auf dieses Verfahren bezieht sich wohl der Schluss des unter [3] mitgetheilten Briefes an \textsc{Gerling} vom 19. Januar 1840. Für numerische Rechnungen erhält man diese Seitengleichung ebenso bequem, wenn man die Coefficienten ihrer Verbesserungen in gewöhnlicher Weise entweder mittelst logarithmischer Differenzen oder mittelst der Cotangenten der zugehörigen Winkel bildet, und alsdann die Verbesserung der Richtung $hi$ gleich der Verbesserung der Richtung $ih$ setzt.

Die erste Formel des Art. [5] befindet sich in demselben Rechnungshefte wie [4], während die zweite Formel auf das Vorsatzblatt einer Logarithmentafel eingetragen ist. Wenn das Product der Perpendikel von den Punkten $3$ und $4$ auf die Seite $12$ durch $P_{12}$, das Product der Perpendikel aus $2$ und $4$ auf $13$ durch $P_{13}$, u.\,s.\,w. bezeichnet wird, ferner $\mathrm d12$, $\mathrm d13$, u.\,s.\,w. die Richtungsänderungen von $12$, $13$, u.\,s.\,w. bedeuten, so lautet, wenn das Viereck ausgeglichen ist, nach Art. [4] die Seitengleichung in der angenäherten Form:
\[
\frac{\mathrm d12}{P_{12}}-\frac{\mathrm d13}{P_{13}}+\frac{\mathrm d14}{P_{14}}+\frac{\mathrm d23}{P_{23}}-\frac{\mathrm d24}{P_{24}}+\frac{\mathrm d34}{P_{34}}=0.
\]
Hieraus ergibt sich sofort die zweite Formel des Art. [5]. Im Original hat das Glied mit $\mathrm d14$ der letztern das Minusvorzeichen, während die übrigen Glieder sämmtlich positiv sind; es ist jedoch dieser Formel von \textsc{Gauss} zugefügt: »Vorbehaltlich der Vorzeichen.«

Zu der Notiz [7] sei noch folgendes bemerkt. Ist
\[
\llap{\raisebox{1ex}{\text{\tiny.}}\hspace{4cm}}-N_{i-1}+3N_i-N_{i+1}=0,
\]
\noindent wobei $N_0=0$ und $N_1=1$ ist, so wird das reciproke Gewicht des Höhenunterschiedes durch die Formel
\[
\frac{(5n+17)N_{n+1}-8N_n+(-1)^n8}{25N_{n+1}}
\]
\noindent erhalten, aus der, wegen $\displaystyle\lim_{n=\infty}\frac{N_n}{N_{n+1}}=\frac{3-\sqrt5}{2}$, als Grenzausdruck
\[
\frac{5n+5+4\sqrt5}{25}
\]
\noindent folgt.\hfill\textsc{Krüger.}\par
\endgroup
\vspace{1.6cm}
\begin{center}\rule{4cm}{.4pt}\end{center}

\clearpage
\null\vspace*{\stretch{4}}
\begin{center}{\LARGE STATIONSAUSGLEICHUNGEN.}\end{center}
\vspace*{\stretch{6}}
\endgroup

\par\clearpage
\null\thispagestyle{empty}

\par\clearpage
\thispagestyle{empty}
\vspace*{2.8\baselineskip}
{\centering\Large\bfseries NACHLASS UND BRIEFWECHSEL.\par}
\vspace{3.3\baselineskip}
{\centering
[1.]\par\smallskip
[Stationsausgleichung für] Zeven aus sämmtlichen Messungen\\
von 1824 und 1825 (ohne die vom 4. und 5. August).\par\smallskip
[Annahme für die Azimuthe.]\par}
\[
\begin{array}{@{}r|l|r@{\;}r@{\;}r@{}l@{}}
 1&\text{Steinberg}&1^\circ&17'&45''{,}262&+a\\
 &\text{Brüttendorf, Centr.}&17&21&48{,}275&\\
 2&\text{\hbox to 8.5em{\quad—\hfil Strich}}&17&21&58{,}264&+f\\
 &\text{Bremen, Centr.}&53&26&10{,}871&\\
 3&\text{\hbox to 8.5em{\quad—\hfil Heliotrop}}&53&26&13{,}375&+b\\
 4&\text{Brillit}&124&13&47{,}128&+c\\
 5&\text{Selsingen}&152&47&56{,}646&+d\\
 6&\text{Litberg}&246&0&49{,}110&+e\\
 7&\text{Wilsede}&288&22&42{,}653&+f
\end{array}
\]
{\small
\[
\begin{array}{@{}c@{\quad}r@{\;}c@{\;}r@{\;}c@{\;}r@{\quad}r@{\;}r@{\;}r@{}}
 \Bigl[\,\substack{\text{Beobachtete}\\\text{Winkel}}&
 \multicolumn{5}{c}{\text{Anzahl der Repetitionen}}&
 \multicolumn{3}{c@{}}{\text{Beobachtungswerthe}\,\Bigr]}\\[-2pt]
 &&&\multicolumn{3}{c}{\text{Kreis}}&&&\\[-3pt]
 &&&\mathit{l.}&&\mathit{r.}&&&\\
 1.3&57&=&35&+&22&52^\circ&8'&27''{,}798\\
 1.4&68&&40&&28&122&56&1{,}603\\
 1.5&9&&2&&7&151&30&11{,}417\\
 3.4&132&&70&&62&70&47&33{,}506\\
 3.5&16&&2&&14&99&21&44{,}047.\\
 4.5&12&&\ast&&12&28&34&8{,}541\\
 4.7&48&&30&&18&164&8&54{,}719\\
 6.7&45&&15&&30&42&21&53{,}578\\
 6.1&53&&29&&24&115&16&56{,}075
\end{array}
\]
}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 264}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
{\small
\[
\begin{array}{@{}c@{\quad}r@{\;}c@{\;}r@{\;}c@{\;}r@{\quad}r@{\;}r@{\;}r@{}}
 \Bigl[\,\substack{\text{Beobachtete}\\\text{Winkel}}&
 \multicolumn{5}{c}{\text{Anzahl der Repetitionen}}&
 \multicolumn{3}{c@{}}{\text{Beobachtungswerthe}\,\Bigr]}\\[-2pt]
 &&&\multicolumn{3}{c}{\text{Kreis}}&&&\\[-3pt]
 &&&\mathit{l.}&&\mathit{r.}&&&\\
 6.3&2&=&2&+&\ast&167^\circ&25'&25''{,}500\\
 7.1&27&&5&&22&72&55&1{,}408\\
 7.2&20&&10&&10&88&59&15{,}611\\
 7.3&3\mathord{\cdot}&&3&&\ast&125&3&29{,}167\\
 3.4+3.1&\frac12&&\mathord{\raisebox{.4ex}{.}}\ast&&\frac12&18&39&5{,}500.
\end{array}
\]
}

{\centering [Die Ausdrücke für die Fehler der Beobachtungswerthe sind alsdann:]\par}
\[
\begin{array}{@{}r@{\;}l@{}}
 +0''{,}315&-a+b\\
 +0{,}263&-a+c\\
 -0{,}033&-a+d\\
 +0{,}247&-b+c\\
 -0{,}776&-b+d\\
 +0{,}977&-c+d\\
 +0{,}806&-c+f\\
 -0{,}035&-e+f\\
 +0{,}077&+a-e\\
 -1{,}235&+b-e\\
 +1{,}201&+a-f\\
 \makebox[2.4em][c]{\(\ast\)}&\quad\ast\\
 +1{,}555&+b-f\\
 +0{,}140&+a-2b+c.
\end{array}
\]

[Wenn diesen Ausdrücken die Repetitionszahlen für die zugehörigen Winkel als Gewichte beigelegt werden, so ergeben sich die nachstehenden Normalgleichungen:]
\[
\begin{array}{@{}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}c@{\;}c@{}}
 [0=\phantom{]}&+1{,}036&+214{,}5a&-58b&-67{,}5c&-9d&-53e&-27f\\
 0=\phantom{]}&-0{,}178&-58a&+212b&-133c&-16d&-2e&-3f\\
 0=\phantom{]}&+0{,}146&-67{,}5a&-133b&+260{,}5c&-12d&\ast&-48f\\
 0=\phantom{]}&-0{,}989&-9a&-16b&-12c&+37d&\ast&\ast\\
 0=\phantom{]}&-0{,}036&-53a&-2b&\ast&\ast&+100e&-45f\\
 0=]&+0{,}021&-27a&-3b&-48c&\ast&-45e&+123f.
\end{array}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{STATIONSAUSGLEICHUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 265}\par\medskip

[Zu ihrer Auflösung hat man das folgende Tableau, bei dem die Werthe der Constanten und der Unbekannten in Einheiten der 3. Decimalstelle der Secunde zu verstehen sind.]
\[
\begin{array}{c|c|c|c|c|c}
 d=+27&a=-4&b=+2&e=-2&f=-2&e=-1\\
 \hline
 +793&-65&-181&-75&-21&+32\\
 -610&-378&+46&+50&+56&+58\\
 -178&+92&-174&-174&-78&-78\\
 +10&+46&+14&+14&+14&+14\\
 -36&+176&+172&-28&+62&-38\\
 +21&+129&+123&+213&-33&+12.
\end{array}
\]
\[
\begin{array}{r|r}
 a&-4\\
 b&+2\\
 c&0\\
 d&+27\\
 e&-3\\
 f&-2.
\end{array}
\]

\medskip
{\centering
[2.]\par\smallskip
[Stationsausgleichung für] Brillit.\par\smallskip
[Annahme für die Azimuthe.]\par}
\[
\begin{array}{@{}r|r@{\;}r@{\;}r@{}l@{\quad}l@{}}
 1&19^\circ&41'&57''{,}982&+a&\text{Bremen, Heliotrop}\\
 2&49&19&52{,}539&+b&\text{Garlste}\\
 3&124&0&37{,}967&+c&\text{Bremerlehe, Heliotrop}\\
 4&304&13&51{,}679&+d&\text{Zeven, Heliotrop.}
\end{array}
\]
{\centering[Beobachtungstableau.]\par}
{\small
\[
\begin{array}{c|c|rr|rr}
 \Bigl[\,\substack{\text{Gemessene}\\\text{Winkel}}&
 \substack{\text{Anzahl der}\\\text{Repetitionen}}\,\Bigr]&
 \multicolumn{2}{c|}{\substack{\text{[Kreis]}\\\mathit{l.}\qquad\mathit{r.}}}&
 \text{dir.}&\text{suppl.}\\
 \hline
 1.2&42&22&20&21&21\\
 2.3&48&24&24&24&24\\
 4.1&44&23&21&23&21\\
 4.2&40&20&20&20&20\\
 4.3&24&7&17&13&11.
\end{array}
\]
}
\noindent{\small IX.}\hfill{\small 34}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 266}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

Mit Rücksicht auf die constante Verbesserung der Winkel \(=x'\), steht das Tableau so:
\[
\begin{array}{@{}c@{\quad}c@{\quad}r@{\;}r@{\;}r@{}r@{}l@{}}
 \bigl[\,\text{Winkel}&\text{Repetitionszahl}&
 \multicolumn{4}{c@{}}{\text{Beobachtungswerth}\,\bigr]}&\\
 1.2&21&29^\circ&37'&53''{,}381&+x'&\\
 &21&&&55{,}845&-x'&\\
 2.3&24&74&40&44{,}844&+x'&\\
 &24&&&46{,}021&-x'&\\
 4.1&21&75&28&5{,}631&+x'&\\
 &20&&&7{,}050&-x'&\\
 &3&&&6{,}333&+\frac13x'&\text{[*)]}\\
 4.2&15&105&6&0{,}317&+x'&\\
 &15&&&1{,}533&-x'&\\
 &10&&&0{,}450&\ast&\text{[**)]}\\
 4.3&13&179&46&45{,}962&+x'&\\
 &11&&&46{,}522&-x'.&
\end{array}
\]

[Wird] \(x'=+0''{,}723+x\) [gesetzt, so lauten die Ausdrücke für die Beobachtungsfehler der Winkel:]
\[
\begin{array}{@{}r@{\;}l@{\;}r@{}}
 +0''{,}453&-a+b&-x\\
 -0{,}565&-a+b&+x\\
 -0{,}139&-b+c&-x\\
 +0{,}130&-b+c&+x\\
 -0{,}051&+a-d&-x\\
 -0{,}024&+a-d&+x\\
 -0{,}271&+a-d&-\frac13x\\
 -0{,}180&+b-d&-x\\
 +0{,}050&+b-d&+x\\
 +0{,}410&+b-d&\ast\\
 -0{,}397&+c-d&-x\\
 +0{,}489&+c-d&+x,
\end{array}
\]
\noindent [aus denen, wenn die zugehörigen Repetitionszahlen als Gewichte angenommen

\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize
\noindent\hspace*{\parindent}[*) Im Beobachtungsbuche ist dieser Messung zugefügt:] »1. und 3. [Repetition] direct, 2. Supplement.«\par
\noindent\hspace*{\parindent}[**) Zu dieser Messung ist im Beobachtungsbuche bemerkt:] »abwechselnd dir. und Suppl.; 1. 3. 5. 7. 9. direct, 2. 4. 6. 8. 10. Supplement.«\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{STATIONSAUSGLEICHUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 267}\par\medskip

\noindent werden, sich die nachstehenden Normalgleichungen ergeben:]
\[
\begin{array}{@{}r@{\;}r@{\;}r@{\;}c@{\;}c@{\;}c@{\;}c@{}}
 [0=\phantom{]}&-0{,}070&+185\frac13x&-2a&\ast&-2c&+4d\\
 0=\phantom{]}&-0{,}012&-2x&+86a&-42b&\ast&-44d\\
 0=\phantom{]}&+0{,}014&\ast&-42a&+130b&-48c&-40d\\
 0=\phantom{]}&+0{,}002&-2x&\ast&-48b&+72c&-24d\\
 0=]&-0{,}004&+4x&-44a&-40b&-24c&+108d.
\end{array}
\]

[Ihre Auflösung beeinflusst die dritte Decimalstelle der Secunde in den angenommenen Werthen nicht mehr; mithin sind diese auch zugleich die Ausgleichungswerthe.]

Summe der [mit den zugehörigen Repetitionszahlen multiplicirten] Quadrate [der Fehler]: \(19{,}052630.\)
\[
\begin{array}{@{}r@{\quad}r@{\;=\;}l@{}}
 \text{[Mittleres Fehlerquadrat:]}&
 \frac18\,.\,19{,}052630&2{,}381579.\\
 \text{[Mittlerer Fehler der Gewichtseinheit:]}&
 \surd 2{,}381579&\pm1''{,}543236.
\end{array}
\]

[Nach der Ausgleichung ist das] Gewicht von \(x'=+0''{,}723+x\) gleich \(185{,}1624\); [daher]
\[
\begin{array}{@{}l@{\;}l@{\;=\;}l@{}}
 \text{E.\ m.}&\left[=\frac{1{,}543}{\surd 185{,}16}\right]&\pm0''{,}113\\
 \text{E.\ pr.}&[=\pm0{,}113\,.\,0{,}674\ldots]&\pm0{,}076.
\end{array}
\]

Bei den neuen Messungen in Zeven ist
\[
\begin{gathered}
 \left.\begin{array}{@{}l@{\;}r@{\;}c@{\;}l@{\;}r@{}}
 \text{Bremen—Brillit}&25&\text{[Rep.]}&\text{direct}&70^\circ\,47'\,32''{,}810\\
 &25&\text{»}&\text{Supplement}&34{,}510
 \end{array}\right\}\;50\text{ [Rep.]}\,.\,.\;70^\circ\,47'\,33''{,}660\\[3pt]
 x=0''{,}850.
\end{gathered}
\]

\medskip
{\centering
[3.]\par\smallskip
Wilsede\par\smallskip
aus sämmtlichen Messungen von 1822 und 1824.\par\smallskip
[Annahme.]\par}
\[
\begin{array}{@{}r|l|r@{\;}r@{\;}r@{}l@{}}
 1&\text{Falkenberg}&7^\circ&51'&9''{,}430&+a\\
 2&\text{Elmhorst}&46&31&36{,}382&+b\\
 3&\text{Steinberg}&67&11&27{,}430&+c\\
 4&\text{Bottel}&72&0&39{,}776&+d\\
 5&\text{Bullerberg}&89&5&3{,}816&+e
\end{array}
\]
\noindent\hfill{\small 34\textsuperscript{*}}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 268}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\[
\begin{array}{@{}r|l|r@{\;}r@{\;}r@{}l@{}}
 6&\text{Brüttendorf}&103^\circ&40'&9''{,}194&+f\\
 7&\text{Zeven}&108&22&39{,}286&+g\\
 8&\text{Litberg}&138&28&9{,}283&+h\\
 9&\text{Hamburg}&183&29&1{,}167&+i\\
 10&\text{Syk}&204&28&34{,}438&+k\\
 11&\text{Hohenhorn}&219&29&33{,}893&+l\\
 12&\text{Lüneburg}&253&20&5{,}387&+m\\
 13&\text{Nindorf}&275&29&13{,}209&+n\\
 14&\text{Timpenberg}&283&5&9{,}299&+o\\
 15&\text{Wulfsode}&298&29&57{,}926&+p\\
 16&\text{Breithorn}&330&3&15{,}798&+q\\
 17&\text{Hauselberg}&334&25&35{,}152&+r.
\end{array}
\]

\[
\begin{array}{@{}c|c|r@{\;}r@{\;}r|l@{}}
 \Bigl[\,\substack{\text{Beobachtete}\\\text{Winkel}}&
 \text{Gewichte}&\multicolumn{3}{c|}{\text{Beobachtungswerthe}}&
 \multicolumn{1}{c@{}}{\text{Fehlerausdrücke}\,\Bigr]}\\
 \hline
 1.5&7&81^\circ&13'&53''{,}429&+0''{,}957-a+e\\
 1.6&20&95&49&0{,}287&-0{,}523-a+f\\
 2.3&40&20&39&50{,}369&+0{,}679-b+c\\
 2.6&8&57&8&33{,}469&-0{,}657-b+f\\
 2.7&29&61&51&3{,}103&\mathord{\raisebox{.55ex}{.}}-0{,}199-b+g\\
 2.8&68&91&56&33{,}140&-0{,}239-b+h\\
 2.9&3&136&57&24{,}167&+0{,}618-b+i\\
 3.6&10&36&28&41{,}225&+0{,}539-c+f\\
 3.7&11&41&11&10{,}773&+1{,}083-c+g\\
 3.8&11&71&16&42{,}455&-0{,}602-c+h\\
 3.9&12&116&17&32{,}417&+1{,}320-c+i\\
 4.5&15&17&4&23{,}800&+0{,}240-d+e\\
 4.6&20&31&39&29{,}687&-0{,}269-d+f\\
 4.7&5&36&21&59{,}300&+0{,}210-d+g\\
 5.6&20&14&35&4{,}863&+0{,}515-e+f\\
 6.7&18&4&42&30{,}458&-0{,}366-f+g\\
 6.8&50&34&48&0{,}125&-0{,}036-f+h\\
 7.8&41&30&5&30{,}067&-0{,}070-g+h\\
 8.9&30&45&0&52{,}592&-0{,}708-h+i
\end{array}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{STATIONSAUSGLEICHUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 269}\par\medskip

\[
\begin{array}{@{}c|c|r@{\;}r@{\;}r|l@{}}
 \Bigl[\,\substack{\text{Beobachtete}\\\text{Winkel}}&
 \text{Gewichte}&\multicolumn{3}{c|}{\text{Beobachtungswerthe}}&
 \multicolumn{1}{c@{}}{\text{Fehlerausdrücke}\,\Bigr]}\\
 \hline
 8.12&10&114^\circ&51'&56''{,}275&-0''{,}171-h+m\\
 9.10&30&\mathord{\raisebox{.55ex}{.}}20&59&33{,}575&-0{,}304-i+k\\
 9.11&50&36&0&32{,}745&-0{,}019-i+l\\
 9.12&58&69&51&3{,}840&+0{,}380-i+m\\
 9.17&20&150&56&34{,}762&-0{,}777-i+r\\
 10.11&20&15&0&59{,}912&-0{,}457-k+l\\
 11.17&21&114&56&1{,}738&-0{,}479-l+r\\
 12.13&30&22&9&7{,}983&-0{,}161-m+n\\
 12.14&15&29&45&3{,}917&-0{,}005-m+o\\
 12.15&2&45&9&52{,}875&-0{,}336-m+p\\
 12.17&27&81&5&29{,}213&+0{,}552-m+r\\
 12.1&20&114&31&3{,}413&+0{,}630-m+a\\
 12.4&12&178&40&34{,}521&-0{,}132-m+d\\
 13.14&4&7&35&56{,}812&-0{,}722-n+o\\
 13.16&20&54&34&2{,}687&-0{,}098-n+q\\
 14.15&72&15&24&48{,}837&-0{,}210-o+p\\
 14.16&52&46&58&6{,}423&+0{,}076-o+q\\
 14.17&21&51&20&25{,}464&+0{,}389-o+r\\
 15.16&54&31&33&17{,}733&+0{,}139-p+q\\
 15.17&52&35&55&37{,}356&-0{,}130-p+r\\
 15.1&38&69&21&11{,}941&-0{,}437-p+a\\
 16.17&10&4&22&18{,}400&+0{,}954-q+r\\
 17.1&55&33&25&34{,}273&+0{,}005-r+a\\
 (2.3)+(2.7)&\frac12&82&30&55{,}250&-1{,}298-2b+c+g\\
 (2.7)+(6.7)&\frac12&66&33&34{,}000&-1{,}004-b-f+2g\\
 (6.8)+9(7.8)&\frac{1}{10}&305&37&28{,}000&+2{,}062-f-9g+10h\\
 (6.4)+3(6.8)&\frac14&72&44&27{,}500&+3{,}349+d-4f+3h.
\end{array}
\]

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 270}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\noindent\hfil
\rotatebox{-90}{%
\begin{minipage}{.88\textheight}
[Den Fehlerausdrücken entsprechen mit Rücksicht auf die zugehörigen Gewichte die folgenden Normalgleichungen:]
\begin{center}
\resizebox{\linewidth}{!}{%
\(\begin{array}{@{}rr*{17}{@{\;}r}@{}}
 [0=\phantom{]}&+0{,}030&+140a&\ast&\ast&\ast&-7e&-20f&\ast&\ast&\ast&\ast&\ast&-20m&\ast&\ast&-38p&\ast&-55r\\
 0=\phantom{]}&+0{,}065&\ast&+150{,}5b&-41c&\ast&\ast&-7{,}5f&-31g&-68h&-3i&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}010&\ast&-41b&+84{,}5c&\ast&\ast&-10f&-10{,}5g&-11h&-12i&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}016.75&\ast&\ast&\ast&+52{,}25d&-15e&-21f&-5g&+0{,}75h&\ast&\ast&\ast&-12m&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}001&-7a&\ast&\ast&-15d&+42e&-20f&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}071.2&-20a&-7{,}5b&-10c&-21d&-20e&+150{,}6f&-18{,}1g&-54h&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}034.8&\ast&-31b&-10{,}5c&-5d&\ast&-18{,}1f&+114{,}6g&-50h&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}020.25&\ast&-68b&-11c&+0{,}75d&\ast&-54f&-50g&+222{,}25h&-30i&\ast&\ast&-10m&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&+0{,}024&\ast&-3b&-12c&\ast&\ast&\ast&\ast&-30h&+203i&-30k&-50l&-58m&\ast&\ast&\ast&\ast&-20r\\
 0=\phantom{]}&+0{,}020&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-30i&+50k&-20l&\ast&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}031&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-50i&-20k&+91l&\ast&\ast&\ast&\ast&\ast&-21r\\
 0=\phantom{]}&-0{,}013&-20a&\ast&\ast&-12d&\ast&\ast&\ast&-10h&-58i&\ast&\ast&+174m&-30n&-15o&-2p&\ast&-27r\\
 0=\phantom{]}&+0{,}018&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-30m&+54n&-4o&\ast&-20q&\ast\\
 0=\phantom{]}&+0{,}036&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-15m&-4n&+164o&-72p&-52q&-21r\\
 0=\phantom{]}&+0{,}068&-38a&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-2m&\ast&-72o&+218p&-54q&-52r\\
 0=\phantom{]}&-0{,}042&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-20n&-52o&-54p&+136q&-10r\\
 0=]&-0{,}021&-55a&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-20i&\ast&-21l&-27m&\ast&-21o&-52p&-10q&+206r.
\end{array}\)%
}
\end{center}
[Durch die Auflösung dieser Normalgleichungen wird die Tausendstel Secunde in den angenommenen Werthen für die Azimuthe nicht mehr beeinflusst.\\
Mittlerer Fehler eines einmal gemessenen Winkels \(=\)] \(\pm2''{,}5106.\)
\end{minipage}%
}\hfil\par

\par\clearpage
\noindent\null\hfill{\small\textbf{STATIONSAUSGLEICHUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 271}\par\medskip

\vspace*{2.8\baselineskip}
{\centering
[4.]\par\medskip
\{Ausgleichung der auf dem \textls[120]{Windberge} gemessenen Winkel\\
{[}vom Art.-Lieut. F. \textsc{Hartmann}].\par}
\[
\begin{array}{@{}r@{\enspace}l@{\;}r@{\;}r@{\;}r@{}l@{}}
 &\text{Zielpunkte}&\multicolumn{4}{c@{}}{\text{[Annahme]}}\\
 1&\text{\hbox to 12em{Kirchhesepe\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&37^\circ&1'&38''{,}0&\\
 2&\text{\hbox to 12em{Kloster ter Apel\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&91&23&46{,}2&+a\\
 3&\text{\hbox to 12em{Onstwedde\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&119&22&52{,}6&+b\\
 4&\text{\hbox to 12em{Leer\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&174&5&30{,}3&+c\\
 5&\text{\hbox to 12em{Bassel\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&205&42&28{,}0&+d\\
 6&\text{\hbox to 12em{Molbergen\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&276&35&42{,}5&+e\\
 7&\text{\hbox to 12em{Queckenberg, Signal\hfil.\hfil.\hfil.\hfil.}}&339&44&55{,}9&+f.
\end{array}
\]
\[
\begin{array}{@{}c@{\quad}r@{\;}r@{\;}r@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\quad}r@{\;}r@{\;}r@{}}
 [\text{Winkel}&\multicolumn{3}{c}{\text{Annahme}}&&&&&&&&
 \multicolumn{3}{c@{}}{\text{Beobachtung}] }\\
 1.2&54^\circ&22'&8''{,}2&+a&&&&&&=&54^\circ&22'&7''{,}575\\
 1.3&82&21&14{,}6&\ast&+b&&&&&=&82&21&13{,}925\\
 1.4&137&3&52{,}3&\ast&\ast&+c&&&&=&137&3&52{,}650\\
 1.5&168&40&50{,}0&\ast&\ast&\ast&+d&&&=&168&40&49{,}575\\
 6.1&120&25&55{,}5&\ast&\ast&\ast&\ast&-e&&=&120&25&55{,}400\\
 7.1&57&16&42{,}1&\ast&\ast&\ast&\ast&\ast&-f&=&57&16&41{,}900\\[5pt]
 2.3&27&59&6{,}4&-a&+b&&&&&=&27&59&6{,}237\\
 2.4&82&41&44{,}1&-a&\ast&+c&&&&=&82&41&45{,}100\\
 2.5&114&18&41{,}8&-a&\ast&\ast&+d&&&=&114&18&41{,}465\\
 2.6&185&11&56{,}3&-a&\ast&\ast&\ast&+e&&=&185&11&55{,}500\\
 7.2&111&38&50{,}3&+a&\ast&\ast&\ast&\ast&-f&=&111&38&51{,}240\\[5pt]
 3.4&54&42&37{,}7&\ast&-b&+c&&&&=&54&42&37{,}625\\
 3.5&86&19&35{,}4&\ast&-b&\ast&+d&&&=&86&19&36{,}900\\
 3.6&157&12&49{,}9&\ast&-b&\ast&\ast&+e&&=&157&12&50{,}350\\
 7.3&139&37&56{,}7&\ast&+b&\ast&\ast&\ast&-f&=&139&37&58{,}450
\end{array}
\]

\begingroup
\clearpage
\noindent272\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{c@{\quad}rrr@{\quad}rrrrrr@{\;}c@{\;}rrr}
4\,.\,5&31^\circ&36'&57''{,}7&\ast&\ast&-c&+d&&&=&31^\circ&36'&56''{,}275\\
4\,.\,6&102&30&12{,}2&\ast&\ast&-c&\ast&+e&&=&102&30&13{,}050\\
4\,.\,7&165&39&25{,}6&\ast&\ast&-c&\ast&\ast&+f&=&165&39&26{,}450\\[7pt]
5\,.\,6&70&53&14{,}5&\ast&\ast&\ast&-d&+e&&=&70&53&14{,}900\\
5\,.\,7&134&2&27{,}9&\ast&\ast&\ast&-d&\ast&+f&=&134&2&29{,}475\\[7pt]
6\,.\,7&63&9&13{,}4&\ast&\ast&\ast&\ast&-e&+f&=&63&9&13{,}255.
\end{array}
\]
\begin{center}[Fehlerausdrücke für die beobachteten Winkel:]\end{center}
\[
\GaussNewcommand{\arraystretch}{1.15}
\begin{array}{rrrrrrr}
+0''{,}625&+a&&&&&\\
+0{,}675&\ast&+b&&&&\\
-0{,}350&\ast&\ast&+c&&&\\
+0{,}425&\ast&\ast&\ast&+d&&\\
+0{,}100&\ast&\ast&\ast&\ast&-e&\\
+0{,}200&\ast&\ast&\ast&\ast&\ast&-f\\[7pt]
+0{,}163&-a&+b&&&&\\
-1{,}000&-a&\ast&+c&&&\\
+0{,}335&-a&\ast&\ast&+d&&\\
\llap{\raisebox{-.6ex}{\text{\tiny.}}\hspace{1.3cm}}+0{,}800&-a&\ast&\ast&\ast&+e&\\
-0{,}940&+a&\ast&\ast&\ast&\ast&-f\\[7pt]
+0{,}075&\ast&-b&+c&&&\\
-1{,}500&\ast&-b&\ast&+d&&\\
-0{,}450&\ast&-b&\ast&\ast&+e&\\
-1{,}750&\ast&+b&\ast&\ast&\ast&-f\\[7pt]
+1{,}425&\ast&\ast&-c&+d&&\\
-0{,}850&\ast&\ast&-c&\ast&+e&\\
-0{,}850&\ast&\ast&-c&\ast&\ast&+f\\[7pt]
-0{,}400&\ast&\ast&\ast&-d&+e&\\
-1{,}575&\ast&\ast&\ast&-d&\ast&+f\\[7pt]
+0{,}145&\ast&\ast&\ast&\ast&-e&+f.
\end{array}
\]

\clearpage
\noindent\mbox{}\hfill\textsc{Stationsausgleichungen.}\hfill273\par\medskip
\begin{center}Normalgleichungen.\end{center}
\[
\begin{array}{r@{\;}c@{\;}rrrrrrr}
0&=&-0{,}613&+6a&-b&-c&-d&-e&-f\\
0\mathord{\cdot}&=&+0{,}963&-a&+6b&-c&-d&-e&-f\\
0&=&-1{,}000&-a&-b&+6c&-d&-e&-f\\
0&=&+2{,}660&-a&-b&-c&+6d&-e&-f\\
0&=&-1{,}145&-a&-b&-c&-d&+6e&-f\\
0&=&+0{,}210&-a&-b&-c&-d&-e&+6f
\end{array}
\]
[woraus folgt, da $0=+1{,}075+a+b+c+d+e+f$ wird:
\[
\begin{array}{r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r}
a&=&-0''{,}066&c&=&-0''{,}011&e&=&+0''{,}010\\
b&=&-0{,}291&d&=&-0{,}534&f&=&-0{,}183,
\end{array}
\]
und hiemit als mittlerer Winkelfehler: $\pm0''{,}96$].

Bemerkung. Die Winkel sind mit dem 8-zölligen alten \textsc{Reichenbach}schen Theodolithen gemessen worden, ich pointirte indessen mit meinem eigenen Fernrohr von 40-maliger Vergrösserung; jeder einzelne Winkel wurde 20-mal repetirt, Ablesungen von 5 zu 5, und zwar wurden erst 5 vorwärts, dann 5 rückwärts gemessen. Die Hemmung des Nonienkreises und das Einstellen des Fernrohrs geschah mit der rechten Hand (Klemme des Nonienkreises rechts). Die Beweglichkeit des Armes mit dem Versicherungsfernrohr wurde durch das Anziehen der Schrauben, welche durch das Band gehen, ganz aufgehoben; die Kugel und Mutter von der Micrometerschraube an der Klemme des eingetheilten Kreises wurden so fest gepresst, dass wenigstens kein Spielraum übrig blieb; die Kugel und Mutter von der Micrometerschraube des Nonienkreises wurden nicht ganz so stark, aber hinlänglich fest geklemmt. Die Hemmung des Nonienkreises geschah mit vieler Vorsicht, und es wurde nur so fest geklemmt, dass sich durch den Schwung bei dem Herumführen des ganzen Instruments der Nonienkreis nicht verstellen konnte. Der verticale Faden und die optische Axe wurden fast jeden Tag berichtigt; das Nivellement erhielt sich fast durchaus unveränderlich, die Aufstellung war sehr fest.\}
\vfill
\noindent{\small IX.}\hfill35

\clearpage
\noindent\llap{\raisebox{.2ex}{\tiny.}}274\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\begin{center}
[5.]\\[3pt]
[Beobachtungen auf] Breithorn [1822].\\[4pt]
Sept. 13. Nachmittags.\\[4pt]
Z[enith-]D[istanz] der Oberfläche des Hauselberg-Steines.
\end{center}
\noindent[Rep. Ables. an 4 Nonien]
\[
\setlength{\arraycolsep}{3pt}
\left.\begin{array}{r|rrlcrrr}
0&101^\circ&41'&22''.22''.22''.24''&=&101^\circ&41'&22''{,}50\\
20&102&17&22.23.20.22&=&102&17&21{,}75
\end{array}\right\}\quad90^\circ\ 1'\ 47''{,}9625.
\]
\begin{center}Z.-D. der Oberfläche des Escheder Steines[\textsuperscript{*})].\end{center}
\[
\setlength{\arraycolsep}{3pt}
\left.\begin{array}{r|rrlcrrr}
0&102&17&22.\ \text{etc.}&=&102&17&21{,}75\\
20&105&49&28.30.30.29&=&105&49&29{,}25
\end{array}\right\}\quad90\ 10\ 36{,}375.
\]
\begin{center}
Theodolith. Kreis links.\\[4pt]
Eschede, Stein --- Hauselberg, Stein.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\left.\begin{array}{r|rrlcrrr}
0&283&13&63.59.70.65&=&283&14&4{,}25\\
10&62&35&21.24.29.19&=&62&35&23{,}25
\end{array}\right\}\quad121\ 56\ 7{,}900.
\]
\begin{center}
Eschede, Stein --- Falkenberg, Stein (schwer von naher Baumspitze zu unterscheiden).
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\left.\begin{array}{r|rrlcrrr}
0&62&35&21.\ \text{etc.}&=&62&35&23{,}25\\
10&278&59&39.38.47.43&=&278&59&41{,}75
\end{array}\right\}\quad93\ 38\ 25{,}850.
\]
\begin{center}Eschede, Stein --- Hauselberg, Stein.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&278&59&39.\ \text{etc.}&=&278&59&41{,}75\\
10&58&21&15.19.20.14&=&58&21&17{,}00\\
20&197&42&39.37.39.46&=&197&42&40{,}25
\end{array}
\quad
\left.\begin{array}{rrr}
121&56&9{,}525\\&&8{,}325
\end{array}\right\}\quad121^\circ56'\,8''{,}925.
\]
\begin{center}Wilseder Signalbaum --- Hauselberg, Stein.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\left.\begin{array}{r|rrlcrrr}
0&197&42&39.\ \text{etc.}&=&197&42&40{,}25\\
2&142&46&40.38.37.38&=&142&46&38{,}25
\end{array}\right\}\quad27\ 28\ 1{,}000.
\]
\vfill\noindent\rule{\textwidth}{.4pt}\par
{\footnotesize [\textsuperscript{*}) Der Punkt Eschede ist später Scharnhorst genannt.]}

\clearpage
\noindent\mbox{}\hfill\textsc{Stationsausgleichungen.}\hfill275\par\bigskip
\begin{center}
Sept. 14. Vormittags $11^{\mathrm h}$. Sehr stark undulirende Luft.\\[4pt]
Z.-D. des Wilseder Heliotrops.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&108^\circ&47'&14''.11''.17''.17''&=&108^\circ&47'&14''{,}75\\
2&289&2&45.50.49.47&=&289&2&47{,}75\\
4&109&17&29.35.33.31&=&109&17&32{,}00\\
6&289&33&29.38.35.31&=&289&33&33{,}25
\end{array}
\quad
\left.\begin{array}{rrr}
90^\circ&7'&46''{,}500\\&7&22{,}125\\&8&0{,}625
\end{array}\right\}\quad90^\circ\ 7'\ 43''{,}083.
\]
\begin{center}Z.-D. des Escheder Heliotrops.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&289&33&29.\ \text{etc.}&=&289&33&33{,}25\\
4&290&18&29.38.33.30&=&290&18&32{,}50\\
8&291&4&5.\ 9.\ 6.\ 6&=&291&4&6{,}50\\
12&291&48&23.30.24.24&=&291&48&25{,}25
\end{array}
\quad
\left.\begin{array}{rrr}
90&11&14{,}812\\&11&23{,}500\\&11&4{,}687
\end{array}\right\}\quad90\ 11\ 14{,}333.
\]
\begin{center}
Z.-D. des Wilseder Heliotrops (von $2^{\mathrm h}$ an). Luft etwas besser.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&291&48&23.\ \text{etc.}&=&291&48&25{,}25\\
8&292&42&19.23.18.17&=&292&42&19{,}25\\
20&293&58&30.33.34.31&=&293&58&32{,}00
\end{array}
\quad
\left.\begin{array}{rrr}
90&6&44{,}250\\&6&21{,}062
\end{array}\right\}\quad90\ 6\ 30{,}337.
\]
\begin{center}
Theodolith. Kreis rechts.\\[4pt]
Wilsede [Heliotrop] --- Hauselberg, Stein.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\left.\begin{array}{r|rrlcrrr}
0&322&46&31.32.34.35&=&322&46&33{,}00\\
5&185&30&26.22.17.23&=&185&30&22{,}00
\end{array}\right\}\quad27\ 27\ 14{,}200.
\]
\begin{center}Wilsede, Heliotrop --- Eschede, Stein.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\left.\begin{array}{r|rrlcrrr}
0&185&30&26.\ \text{etc.}&=&185&30&22{,}00\\
4&307&57&4.\ 6.10.\ 9&=&307&57&7{,}25
\end{array}\right\}\quad149\ 23\ 18{,}6875.
\]
\begin{center}Wilsede, Heliotrop --- Hauselberg, Stein.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\left.\begin{array}{r|rrlcrrr}
0&307&57&4.\ \text{etc.}&=&307&57&7{,}25\\
5&170&41&6.\ 9.\ 1.\ 7&=&170&41&5{,}75
\end{array}\right\}\quad27\ 27\ 12{,}300.
\]
\vfill\noindent\hfill35\textsuperscript{$\ast$}\hspace*{2cm}

\clearpage
\noindent276\rlap{\hspace{.12em}\raisebox{.8ex}{\tiny.}}\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\begin{center}Wilsede [Heliotrop] --- Eschede, Heliotrop.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&170^\circ&41'&6''.\ \text{etc.}&=&170^\circ&41'&5''{,}75\\
2&231&54&30.24.26.30&=&231&54&27{,}50\\
12&178&0&68.63.59.67&=&178&1&4{,}25\\
19&212&17&58.53.54.59&=&212&17&56{,}00\\
26&246&34&37.30.35.33&=&246&34&33{,}75\\
33&280&50&59.57.59.58&=&280&50&58{,}25\\
35&342&4&14.20.17.18&=&342&4&17{,}25\\
38&253\rlap{\hspace{.13em}\raisebox{.9ex}{\text{\tiny.}}}&54&20.14.19.14&=&253&54&16{,}75\\
39&104&30&60.56.51.49&=&104&30&54{,}00
\end{array}
\quad
\left.\begin{array}{rrr}
149^\circ&23'&19''{,}125\\&&20{,}325\\&&18{,}321\\&&20{,}321\\
&&22{,}214\\&&20{,}500\\&&20{,}167\\&&22{,}750
\end{array}\right\}\quad149^\circ23'\,20''{,}300.
\]
\noindent\rule{\textwidth}{.4pt}
\begin{center}
Sept. 15. Theodolith. Kreis links.\\[4pt]
Wilsede [Heliotrop] --- Eschede, Stein. Papier-Streifen $0{,}0475\,\mathrm m$ westl. vom Centr., beträgt $0''{,}873$.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\left.\begin{array}{r|rrlcrrr}
0&284&30&48.51.61.54&=&284&30&53{,}50\\
10&230&37&58.52.59.59&=&230&37&57{,}00
\end{array}\right\}\quad149\ 23\ 17{,}650.
\]
\begin{center}Eschede (wie oben) --- Falkenberg, Stein.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\left.\begin{array}{r|rrlcrrr}
0&230&37&58.\ \text{etc.}&=&230&37&57{,}00\\
8&259&45&13.13.22.17&=&259&45&16{,}25
\end{array}\right\}\quad93\ 38\ 24{,}906.
\]
\begin{center}Eschede (wie oben) --- Hauselberg, Stein.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\left.\begin{array}{r|rrlcrrr}
0&259&45&13.\ \text{etc.}&=&259&45&16{,}25\\
5&149&25&49.51.47.50&=&149&25&49{,}25
\end{array}\right\}\quad121\ 56\ 6{,}600.
\]
\noindent\rule{\textwidth}{.4pt}
\begin{center}
Sept. 16.\\[4pt]
Z.-D. des Falkenberg-Heliotrops. Die ersten 20 [Rep.] Vorm. von $9\frac34$---$10\frac34{}^{\mathrm h}$, an den übrigen Nachm. $2^{\mathrm h}40^{\mathrm m}$ fortgefahren.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&293&58&29.36.34.29&=&293&58&32{,}00\\
2&114&3&49.54.50.51&=&114&3&51{,}00\\
4&294&9&19.23.19.18&=&294&9&19{,}75\\
6&114&14&50.50.48.48&=&114&14&49{,}00\\
8&294&20&26.33.27.25&=&294&20&27{,}75\\
10&114&25&54.58.58.57&=&114&25&56{,}75\\
12&294&31&35.35.35.36&=&294&31&35{,}25\\
20&294&53&50.58.55.51&=&294&53&53{,}50\\
22&114&59&14.18.14.14&=&114&59&15{,}00\\
30&115&20&41.50.42.43&=&115&20&44{,}00
\end{array}
\quad
\left.\begin{array}{rrr}
90&2&39{,}500\\&&44{,}375\\&&44{,}625\\&&49{,}375\\&&44{,}500\\
&&49{,}250\\&&47{,}281\\&&40{,}750\\&&41{,}125
\end{array}\right\}\quad90\ 2\ 44{,}400.
\]

\clearpage
\noindent\mbox{}\hfill\textsc{Stationsausgleichungen.}\hfill277\par\medskip
\begin{center}
Theodolith. Kreis rechts.\\[4pt]
Falkenberg, Heliotrop --- Wilsede, Heliotrop.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&329^\circ&25'&48''.49''.50''.49''&=&329^\circ&25'&49''{,}00\\
1&25&10&39.46.38.40&=&25&10&40{,}75\\
2&80&55&40.35.33.29&=&80&55&34{,}25\\
5&248&10&21.10.16.16&=&248&10&15{,}75\\
9&111&9&58.53.47.46&=&111&9&51{,}00\\
19&308&38&48.47.52.52&=&308&38&49{,}75\\
27&34&38&7.\ 7.\ 4.\ 1&=&34&38&4{,}75\\
35&120&37&33.25.22.23&=&120&37&25{,}75\\
49&181&6&19.15.10.19&=&181&6&15{,}75\\
52&348&20&57.59.53.59&=&348&20&57{,}00
\end{array}
\quad
\left.\begin{array}{rrr}
55^\circ&44'&51''{,}750\\&&53{,}500\\&&53{,}833\\&&53{,}812\\&&53{,}875\\
&&54{,}375\\&&55{,}125\\&&55{,}000\\&&53{,}750
\end{array}\right\}\quad55^\circ44'\,54''{,}385.
\]
\begin{center}Falkenberg, Heliotrop --- Hauselberg, Stein.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\left.\begin{array}{r|rrlcrrr}
0&348&20&57.\ \text{etc.}&=&348&20&57{,}00\\
11&299&35&41.41.41.45&=&299&35&42{,}00
\end{array}\right\}\quad28\ 17\ 42{,}275.
\]
\begin{center}Wilsede [Heliotrop] --- Hauselberg, Stein.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\left.\begin{array}{r|rrlcrrr}
0&299&35&41.\ \text{etc.}&=&299&35&42{,}00\\
6&134&52&30.29.21.25&=&134&52&26{,}25
\end{array}\right\}\quad27\ 27\ 12{,}625.
\]
\medskip
\noindent\begin{minipage}[t]{.43\textwidth}
\begin{center}Einfache Winkel.\end{center}
\[
\begin{array}{rrrlr}
122^\circ&36'&6''&\text{Hauselberg, Stein}&\\
121&26&22&\text{Tempelbäume}&1\\
121&25&47&\text{---}&2\\
121&25&26&\text{---}&3\\
121&23&37&\text{---}&4\\
121&22&49&\text{---}&5\\
121&22&17&\text{---}&6\\
121&20&54&\text{---}&7
\end{array}
\]
\end{minipage}\hfill
\begin{minipage}[t]{.54\textwidth}
\vspace{2.7\baselineskip}
Mehrere wurden nicht geschnitten; theils weil es schon zu spät geworden war (die Sonne längst unter dem Horizont), theils weil die Tempelbäume nicht genug von den Wichelbäumen zu unterscheiden waren, zu welchen letztern vielleicht schon einer oder der andere der geschnittenen gehören mag.
\end{minipage}

\clearpage
\noindent278\hfill\textsc{Briefwechsel.}\hfill\mbox{}\par\bigskip
\begin{center}
[6.]\\[7pt]
[Über Stationsausgleichungen.]\\[14pt]
\textsc{Gauss} an \textsc{Gerling}. Göttingen, 26. December 1823.
\end{center}
Mein Brief ist zu spät zur Post gekommen und mir zurückgebracht. Ich erbreche ihn daher wieder, um noch die praktische Anweisung zur Elimination beizufügen. Freilich gibt es dabei vielfache kleine Localvortheile, die sich nur ex usu lernen lassen.

Ich nehme Ihre Messungen auf \textls[120]{Orber-Reisig} zum Beispiel[\textsuperscript{*})].

Ich mache zuerst
\[
\begin{array}{r@{\quad}r@{\;}c@{\;}l}
\text{[Richtung nach]}&1&=&0,
\end{array}
\]
\noindent nachher aus $1\,.\,3$
\[
3=77^\circ57'\,53''{,}107
\]
\begin{center}(ich ziehe dies vor, weil $1\,.\,3$ mehr Gewicht hat als $1\,.\,2$);\end{center}
\noindent dann aus
\[
\left.\begin{array}{r|c|r@{\;}c@{\;}rrr}
13&1\,.\,2&2&=&26^\circ&44'&7''{,}423\\
50&2\,.\,3&2&=&&&6{,}507
\end{array}\right\}\quad2=26^\circ44'\,6''{,}696;
\]
\noindent endlich aus
\[
\left.\begin{array}{r|c|r@{\;}c@{\;}rrr}
26&1\,.\,4&4&=&136^\circ&21'&13''{,}481\\
6&2\,.\,4&4&=&&&8{,}529\\
78&3\,.\,4&4&=&&&11{,}268
\end{array}\right\}\quad4=136^\circ21'\,11''{,}641.
\]
Ich suche, um die Annäherung erst noch zu vergrössern, aus

\vfill\noindent\rule{4cm}{.4pt}\par\smallskip
{\footnotesize
[\textsuperscript{*}) Die von \textsc{Gerling} mitgetheilten Winkelmessungen waren (nach einem in \textsc{Gauss}' Nachlass befindlichen Blatte), wenn 1 \textls[100]{Berger Warte}, 2 \textls[100]{Johannisberg}, 3 \textls[100]{Taufstein} und 4 \textls[100]{Milseburg} bezeichnet:
\[
\begin{array}{r@{\qquad}c@{\;}c@{\;}rrr}
\text{Rep.}&\multicolumn{5}{c}{\text{Winkel}}\\
13&1\,.\,2&=&26^\circ&44'&7''{,}423\\
28&1\,.\,3&=&77&57&53{,}107\\
26&1\,.\,4&=&136&21&13{,}481\\
50&2\,.\,3&=&51&13&46{,}600\\
6&2\,.\,4&=&109&37&1{,}833\\
78\rlap{\hspace{.8em}\raisebox{.7ex}{\tiny.}}&3\,.\,4&=&58&23&18{,}161.\text{]}
\end{array}
\]
}

\clearpage
\noindent\mbox{}\hfill\textsc{Stationsausgleichungen.}\hfill279\par\medskip
\[
\left.\begin{array}{r|c|r@{\;}c@{\;}r}
13&1\,.\,2&1&=&-0''{,}727\\
28&1\,.\,3&1&=&0\\
26&1\,.\,4&1&=&-1{,}840
\end{array}\right\}\quad1=-0''{,}855.
\]
Da jede gemeinschaftliche Änderung aller Richtungen erlaubt ist, so lange es nur die relative Lage gilt, so ändere ich alle vier um $+0''{,}855$ und setze
\[
\begin{array}{r@{\;}c@{\;}rrr@{\;}l}
1&=&0^\circ&0'&0''{,}000&+a\\
2&=&26&44&7{,}551&+b\\
3&=&77&57&53{,}962&+c\\
4&=&136&21&12{,}496&+d.
\end{array}
\]
Es ist beim indirecten Verfahren sehr vortheilhaft, \textls[120]{jeder} Richtung eine Veränderung beizulegen. Sie können sich davon leicht überzeugen, wenn Sie dasselbe Beispiel ohne diesen Kunstgriff durchrechnen, wo Sie überdies die grosse Bequemlichkeit, an der Summe der absoluten Glieder $=0$ immer eine Controle zu haben, verlieren. Jetzt formire ich die vier Bedingungsgleichungen und zwar nach diesem Schema (bei eigener Anwendung und wenn die Glieder zahlreicher sind, trenne ich wohl die positiven und negativen Glieder), [wobei die Constanten in Einheiten der dritten Decimalstelle angesetzt sind:]
\[
\begin{array}{rr@{\quad}rr@{\quad}rr@{\quad}rr}
ab&-1664&ba&+1664&ca&+23940&da&-25610\\
ac&-23940&bc&+9450&cb&-9450&db&+18672\\
ad&+25610&bd&-18672&cd&-29094&dc&+29094.
\end{array}
\]
Die Bedingungsgleichungen sind also:
\[
\begin{array}{r@{\;}c@{\;}rrrrr}
0&=&+6&+67a&-13b&-28c&-26d\\
0&=&-7558&-13a&+69b&-50c&-6d\\
0&=&-14604&-28a&-50b&+156c&-78d\\
0&=&+22156&-26a&-6b&-78c&+110d;
\end{array}
\]
\begin{center}Summe $=0$.\end{center}
Um nun indirect zu eliminiren, bemerke ich, dass, wenn 3 der Grössen $a$, $b$, $c$, $d$ gleich 0 gesetzt werden, die vierte den grössten Werth bekommt, wenn $d$ dafür gewählt wird. Natürlich muss jede Grösse aus ihrer eigenen Gleichung, also $d$ aus der vierten, bestimmt werden. Ich setze also $d=-201$

\clearpage
\noindent280\hfill\textsc{Briefwechsel.}\hfill\mbox{}\par\medskip
\noindent und substituire diesen Werth. Die absoluten Theile werden dann: $+5232$, $-6352$, $+1074$, $+46$; das Übrige bleibt dasselbe.

Jetzt lasse ich $b$ an die Reihe kommen, finde $b=+92$, substituire und finde die absoluten Theile: $+4036$, $-4$, $-3526$, $-506$. So fahre ich fort, bis nichts mehr zu corrigiren ist. Von dieser ganzen Rechnung schreibe ich aber in der Wirklichkeit bloss folgendes Schema:
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|r|r|r|r|r|r|r}
&d=-201&b=+92&a=-60&c=+12&a=+5&b=-2&a=-1\\ \hline
+6&+5232&+4036&+16&-320&+15&+41&-26\\
-7558&-6352&-4&+776&+176&+111&-27&-14\\
-14604&+1074&-3526&-1846&+26&-114&-14&+14\\
+22156&+46&-506&+1054&+118&-12&0&+26.
\end{array}
\]
Insofern ich die Rechnung nur auf das nächste $2000^{\mathrm{tel}}$ [der] Secunde führe, sehe ich, dass jetzt nichts mehr zu corrigiren ist. Ich sammle daher
\[
\begin{array}{r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r}
a&=&-60&b&=&+92&c&=&+12&d&=&-201\\
&&+5&&&-2&&&&&&\\
&&-1&&&&&&&&&\\ \cline{3-3}\cline{6-6}\cline{9-9}\cline{12-12}
&&-56&&&+90&&&+12&&&-201
\end{array}
\]
und füge die Correctio communis $+56$ bei, wodurch wird:
\[
a=0\qquad b=+146\qquad c=+68\qquad d=-145,
\]
also die Werthe [der Richtungen]
\[
\begin{array}{r|rrr}
1&0^\circ&0'&0''{,}000\\
2&26&44&7{,}697\\
3&77&57&54{,}030\\
4&136&21&12{,}351.
\end{array}
\]
Fast jeden Abend mache ich eine neue Auflage des Tableaus, wo immer leicht nachzuhelfen ist. Bei der Einförmigkeit des Messungsgeschäfts gibt dies immer eine angenehme Unterhaltung; man sieht dann auch immer gleich, ob etwas zweifelhaftes eingeschlichen ist, was noch wünschenswerth bleibt, etc. Ich empfehle Ihnen diesen Modus zur Nachahmung. Schwerlich werden Sie je wieder direct eliminiren, wenigstens nicht, wenn Sie mehr als 2 Unbekannte

\clearpage
\noindent\mbox{}\hfill\textsc{Stationsausgleichungen.}\hfill281\par\medskip
\noindent haben. Das indirecte Verfahren lässt sich halb im Schlafe ausführen, oder man kann während desselben an andere Dinge denken.

\noindent\hspace*{1.5em}.\ .\ .\ .\ .\ .

\vspace{2cm}
\begin{center}
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 22. December 1827.
\end{center}
Die Einheit in meinem Coordinatenverzeichnisse ist $443{,}307885$ [Pariser] Linien; der Logarithm zur Reduction auf Toisen
\[
\llap{\raisebox{1.2ex}{\text{\tiny.}}\hspace{4cm}}=9{,}710\,1917.
\]
Inzwischen gründet sich das absolute nur auf Ihre Basis, oder vielmehr auf die von \textsc{Caroc} mir angegebene Entfernung zwischen Hamburg und Hohenhorn, $\log=4{,}141\,1930$, wofür ich also genommen habe: $4{,}431\,0013$. Sollte nach der Definitivbestimmung Ihrer Stangen Ihre Basis, und damit die obige Angabe der Entfernung Hamburg-Hohenhorn, eine Veränderung erleiden, so werden in demselben Verhältnisse auch alle meine Coordinaten zu verändern sein.

In der Form der Behandlung ist ein wichtiges Moment, dass von jedem Beobachtungsplatz ein Tableau aufgestellt wird, worin alle Azimuthe (in meinem Sinn) geordnet enthalten sind. Man hat so zum bequemsten Gebrauch fertig alles, was man von den Beobachtungen nöthig hat, so dass man nur ausnahmsweise, um diesen oder jenen Zweifel zu lösen, zu den Originalprotocollen recurrirt. \ .\ .\ .\ .\ Ist der Standpunkt von dem Zielpunkt verschieden, so reducire ich keinesweges die Beobachtungen auf letztern (Centrirung), da sie ohne diese Reduction ebenso bequem gebraucht werden können (insofern nemlich von vielen Schnitten untergeordneter Punkte die Rede ist, die nicht wieder Standpunkte sind).

\noindent\hfill\raisebox{.3ex}{\textbullet}\hspace*{1.2cm}\par
Die Bildung eines solchen Tableaus beruht nun wieder auf mehrern Momenten, wozu eine Anweisung nur auf mehrere Briefe vertheilt werden kann, daher Sie vielleicht wohl thun, dieses Tableau erst selbst gleichsam zu studiren und mit den Beobachtungen zusammenzuhalten, damit Sie mir beson-
\vfill
\noindent{\small IX.}\hfill36
\endgroup

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 282}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip

\noindent ders angeben können, worüber Sie Erläuterung wünschen. Diesmal bemerke ich nur, dass zu jener Bildung zwei Hauptstücke vorkommen, nemlich:

I.\quad Bildung eines Tableaus, welches sich \textls[120]{bloss} aus den Messungen an dem Platze ergibt, und welches also noch nicht orientirt ist.

II.\quad Orientirung des Tableaus durch Hinzufügung einer Constanten. Dabei bemerke ich, dass ich das erste Tableau der Bequemlichkeit wegen gern so einrichte, dass es wenigstens sehr nahe orientirt ist.

In das erste Tableau braucht man nicht alle Richtungen einzutragen, sondern kann sich begnügen, nur diejenigen aufzunehmen, die auf solchen Winkelmessungen beruhen, die einander auf irgend eine Art controlliren, und von den übrigen eben nur solche, die nöthig sein können, um die absolute Orientirung zu erhalten. Im gegenwärtigen Fall bestehen erstere aus [den Richtungen]
\[
\left.
\begin{array}{@{}r@{\enspace}l@{}}
 1&\text{Neuenfelde}\\
 2&\text{Altenwerder}\\
 3&\text{Altona, Heliotrop}\\
 4&\text{Hamburg}\\
 5&\text{Wilhelmsburg}
\end{array}
\right\}\quad\odot
\]
letztere aus [den Richtungen nach] dem Pfahl, dem Meridianpfahl und etwa nach Rönneberg. Ich würde unter letztere auch Harburg aufgenommen haben, wenn es mit Repetition geschnitten wäre.

Die sämmtlichen auf die Punkte \(\odot\) sich beziehenden Messungen sind*)
\[
\left.
\begin{array}{@{}r@{\quad}r@{\qquad}r@{\;}r@{\;}r@{}}
 1.2&5&41^\circ&4'&39''{,}700\\
 1.3&4&45&11&31{,}400\\
 1.4&4&54&45&31{,}562\\
 1.5&5&85&36&40{,}200\\
 2.3&1&4&6&50{,}750\\
 2.5&10&44&32&2{,}275\\
 3.4&28&9&34&1{,}973\\
 3.5&2&40&25&10{,}000\\
 4.5&20&30&51&9{,}255
\end{array}
\right\}\quad\mathrm{A}
\]

\par\smallskip\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}*) Ich habe die Mittel zum Theil etwas anders genommen als Herr \textsc{Peters}.\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{STATIONSAUSGLEICHUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 283}\par\medskip

Um das Tableau I für die Punkte \(\odot\) zu erhalten, muss erst noch ein anderes genähertes vorausgehen, wo die Messungen A \textls[120]{noch nicht} ausgeglichen sind. Damit es wenigstens ungefähr orientirt werde, bemerke ich, dass mein früheres Tableau für Altona folgendes enthält:
\[
\begin{array}{@{}l@{\;}r@{\;}r@{\;}l@{}}
 \text{\hbox to 8.7em{Harburg\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&344^\circ&52'&54''{,}294\\
 \text{\hbox to 8.7em{Meridianpfahl\hfil.\hfil.\hfil.\hfil.}}&359&59&56{,}741.
\end{array}
\]

Es ist also Vahrendorf
\[
\begin{array}{@{}l@{\quad}r@{\quad}l@{}}
 \text{aus Harburg}&
 \left\{\begin{array}{@{}r@{\;}r@{\;}r@{}}344^\circ&52'&54''{,}294\\28&41&26{,}413\end{array}\right.&\\[-2pt]
 \cline{2-2}
 &13\quad34\quad20{,}707&
 \begin{array}[t]{@{}c@{}}\text{15 Beob., denen ich nur halben}\\\text{Werth beilege.}\end{array}\\[5pt]
 \text{aus Meridianpfahl}&
 \left\{\begin{array}{@{}r@{\;}r@{\;}r@{}}359&59&56{,}741\\13&34&23{,}400\end{array}\right.&\\[-2pt]
 \cline{2-2}
 &13\quad34\quad20{,}141&\text{43 Beob.}\\
 \cline{2-2}
 &13^\circ\;34'\;20''{,}225&\text{Mittel.}
\end{array}
\]

Es würde also vom Vahrendorfer \textls[120]{Pfahl} aus das Azimuth von Altona \(193^\circ\,34'\,20''{,}225\) sein, wenn die Erde ein Plan wäre; wegen der Krümmung ist aber eine kleine Reduction nöthig, die aber erst berechnet werden kann, wenn die Lage von Vahrendorf bekannt ist; dazu noch die Centrirung auf den Beobachtungsplatz, die gleichfalls noch nicht berechnet werden kann, aber negativ ist.

(Durch Versehen hatte ich hier unrecht [positiv] geschrieben und danach die Wahl der ersten Zahl gesetzt. Dies ist aber im Tableau I ganz gleichgültig, da dies bloss die relative Lage enthielt. Man fängt gern gleich nahe an, um mit kleinen Zahlen nachher zu thun zu haben.)

Man mag also damit anfangen, Altona \(=193^\circ\,34'\,30''{,}000\) zu setzen. Um nun erst genäherte Werthe für die übrigen Richtungen zu erhalten, verhalte ich mich so:
\[
\begin{array}{@{}r@{\;=\;}r@{\;}r@{\;}l@{}}
 3&193^\circ&34'&30''{,}000\\
 1.3&45&11&31{,}400\\
 \hline
 1&148^\circ&22'&58''{,}600.
\end{array}
\]
\par\noindent\makebox[.86\linewidth][r]{36\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 284}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip

Dann ferner
\[
\begin{array}{@{}r@{\enspace}c@{\enspace}r@{\;}c@{\;}r@{\;}r@{\;}r@{\quad}r@{\enspace}l@{}}
 4&\text{aus}&3+3.4&=&203^\circ&8'&31''{,}973&28&\text{Mess.}\\
 &\text{»}&1+1.4&=& &&30{,}162&4&\\
 \cline{4-7}
 \multicolumn{3}{r@{\;}}{\text{Mittel: }4}&=&203^\circ&8'&31''{,}747.& &
\end{array}
\]
\indent Dann
\[
\begin{array}{@{}r@{\enspace}c@{\enspace}r@{\;}c@{\;}r@{\;}r@{\;}r@{\quad}r@{}}
 5&\text{aus}&3+3.5&=&233^\circ&59'&40''{,}000&2\\
 &\text{»}&1+1.5&=& &&38{,}800&5\\
 &\text{»}&4+4.5&=& &&41{,}002&20\\
 \cline{4-7}
 \multicolumn{3}{r@{\;}}{\text{Mittel: }5}&=&233^\circ&59'&40''{,}520.&
\end{array}
\]
\indent Endlich
\[
\begin{array}{@{}r@{\enspace}c@{\enspace}r@{\;}c@{\;}r@{\;}r@{\;}r@{\quad}r@{}}
 2&\text{aus}&1+1.2&=&189^\circ&27'&38''{,}300&5\\
 &\text{»}&3-2.3&=& &&39{,}250&1\\
 &\text{»}&5-2.5&=& &&38{,}245&10\\
 \cline{4-7}
 \multicolumn{3}{r@{\;}}{\text{[Mittel: }2]}&=&189^\circ&27'&38''{,}325.&
\end{array}
\]

Diese Bestimmungen müssen nun aber zu \textls[120]{sämmtlichen} A nach der Methode der kleinsten Quadrate erst strenge ausgeglichen werden, wobei Eine der fünf Grössen als unveränderlich betrachtet werden kann. Es ist am vortheilhaftesten, den Ort dazu zu wählen, der am öftesten geschnitten ist, also diesmal 4. Die vier übrigen bedürfen noch Correctionen, die ich mit \(a,b,c,d\) bezeichne, also schreibe
\[
\begin{array}{@{}r@{\;=\;}r@{\;}r@{\;}r@{\;}l@{}}
 1&148^\circ&22'&58''{,}600&+a\\
 2&189&27&38{,}325&+b\\
 3&193&34&30{,}000&+c\\
 4&203&8&31{,}747&\phantom{+}*\\
 5&233&59&40{,}520&+d.
\end{array}
\]

Die 9 Messungen A geben nun folgende Bedingungsgleichungen:
\[
\begin{array}{@{}lr|r@{\;=\;}r@{\;}l||lr|r@{\;=\;}r@{\;}l@{}}
 \text{Gewicht}&5&0&+0''{,}025&-a+b&
 \text{Gewicht}&10&0&-0''{,}080&-b+d\\
 &4&0&0&-a+c&&28&0&-0{,}226&-c\\
 &4&0&+1{,}585&-a&&2&0&+0{,}520&-c+d\\
 &5&0&+1{,}720&-a+d&&20&0&-0{,}482&+d,\\
 &1&0&+0{,}925&-b+c&&&&&
\end{array}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{STATIONSAUSGLEICHUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 285}\par\medskip

\noindent die nach der Methode der kleinsten Quadrate aufgelöst werden müssen. Es gibt aber dabei mancherlei Kunstgriffe, die sich nicht ohne viele Weitläufigkeit schriftlich werden mittheilen lassen, die aber von sehr grosser Wichtigkeit sind. Das Weitere muss ich mir auf einen andern Brief versparen. Auch ist heute die Zeit zu kurz, das definitive Tableau noch abzuschreiben.

.\enspace.\enspace.\enspace.\enspace.\enspace.

\vspace{1.4cm}
\begin{center}
 \textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 7. Januar 1828.
\end{center}

Ich fahre heute fort, Ihnen die weitere Behandlung der Vahrendorfer Messungen mitzutheilen.

Die Elimination aus den 4 Normalgleichungen gibt folgende Resultate:
\[
\begin{aligned}
 a&=+1''{,}061\\
 b&=+0{,}520\\
 c&=-0{,}024\\
 d&=+0{,}304
\end{aligned}
\]
und damit ein neues Tableau der Azimuthe, in welches ich auch noch den Pfahl, den Meridianpfahl und Rönneberg, Signal, mit aufnehme, da die beiden letztern Richtungen auch mit Repetition gemessen sind.
\[
\begin{array}{@{}l|r@{\;}r@{\;}l@{}}
 \text{\hbox to 11em{Pfahl\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&63^\circ&57'&32''\\
 \text{\hbox to 11em{Neuenfelde\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&148&22&59{,}661\\
 \text{\hbox to 11em{Altenwerder\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&189&27&38{,}845\\
 \text{\hbox to 11em{Altona, Heliotrop\hfil.\hfil.}}&193&34&29{,}976\\
 \text{\hbox to 11em{Hamburg\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&203&8&31{,}747\\
 \text{\hbox to 11em{Wilhelmsburg\hfil.\hfil.\hfil.\hfil.\hfil.}}&233&59&40{,}824\\
 \text{\hbox to 11em{Meridianpfahl\hfil.\hfil.\hfil.\hfil.\hfil.}}&261&12&32{,}414\\
 \text{\hbox to 11em{Rönneberg\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&278&15&23{,}322.
\end{array}
\]

Dieses Tableau ist nun aber noch nicht orientirt, obwohl schon nahe. Die genaue Orientirung wird in gegenwärtigem Fall am besten durch Altona erhalten. Allein es ist dazu nöthig:

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 286}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip

\noindent
\begin{minipage}[t]{.26\linewidth}
 \vspace{0pt}
 \centering
 \begin{tikzpicture}[x=1mm,y=1mm,line width=.8pt,line cap=round]
  \coordinate (Pfahl) at (0,0);
  \coordinate (Altona) at (11.1,29.4);
  \coordinate (Standpunkt) at (11.0,1.6);
  \draw (Pfahl) -- (5.9,14.1) -- (Altona) -- (11.0,14.0) -- (Standpunkt);
  \draw (Pfahl) -- (4.7,.9) -- (10.45,1.6);
  \node[font=\footnotesize,anchor=east,inner sep=1pt] at (Pfahl) {Pfahl};
  \node[font=\footnotesize,anchor=west,inner sep=2pt] at (Altona) {Altona};
  \node[font=\footnotesize,anchor=west,inner sep=2pt] at (Standpunkt) {Standpunkt};
 \end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.71\linewidth}
 \vspace{0pt}
 \setlength{\parindent}{1.5em}
 \indent I,\quad Der Winkel in Altona zwischen den Richtungen nach dem Pfahl und Standpunkt;

 II.\quad eine kleine Correction wegen der Krümmung der Erde, welche bewirkt, dass der Unterschied der Richtung Altona-Standpunkt und Standpunkt-Altona nicht genau \(180^\circ\) ist. Beide Berichtigungen können
\end{minipage}\par
\noindent aber erst berechnet werden, wenn die Lage des Standpunkts schon näherungsweise wenigstens bekannt ist. Man mag diese also erst suchen, indem man jene beiden einstweilig ignorirt. Dazu bedarf es nun keiner Anleitung; Sie mögen nach Gefallen das \(\Delta\) Altona, Standpunkt, Hamburg oder Altona, Standpunkt, Rönneberg, etc. dazu anwenden. Ich bemerke nur, dass um I. zu berechnen, bloss die Entfernung Altona-Standpunkt nöthig ist; in obigem Dreieck sind dann 2 Seiten und ein Winkel bekannt. Ich finde nun
\[
\raisebox{\baselineskip}{\(\displaystyle
\left.
\begin{array}{@{}l@{\;=\;}l@{}}
 \log(\text{Altona-Standpunkt})&4{,}09915\\
 \log(\text{Standpunkt-Pfahl})&0{,}16643\\
 \text{Winkel [im] Standpunkt}&129^\circ36'58''
\end{array}\right\}
\)}
\begin{array}{@{}l@{\;}c@{\;}r@{}}
 \text{Der Winkel in Altona}&=&18''{,}551\\
 \text{und also, da in Altona}&&\\
 \text{Azimuth des Pfahls}&=&13^\circ\,34'\,20''{,}225,\\
 \cline{2-3}
 \text{ebendaselbst}&&\\
 \text{Azimuth des Standpunkts}&=&13^\circ\,34'\,1''{,}674.
\end{array}
\]

Ad II. bemerke ich, dass zu dieser Correction die genäherten Coordinaten vom Standpunkt erforderlich sind.

Sind die von Altona \(a,b\),\par
vom Standpunkt \(x,y\),\par
so ist die Correction \(=-A(x-a)(y+b)\),\par
\noindent wo \(A\) eine Grösse ist, die eigentlich Function von \(x\) ist, genauer von \(\frac12(x+a)\), aber sich sehr langsam ändert[*)].
\[
\begin{array}{@{}c@{\quad}l@{\quad}c@{\enspace}c@{\;=\;}l@{}}
 \text{Für}&\text{Altona}&\text{ist}&\log A&1{,}40336-10\\
 \text{»}&\text{Lysabbel}&\text{»}&\text{»}&1{,}40323-10.
\end{array}
\]
\indent Die Rechnung steht also so:
\[
\begin{array}{@{}r@{\;=\;}r@{\qquad}r@{\;=\;}r@{\enspace}l@{}}
 a&-224495{,}3&b&+16{,}4&\\
 x&-212281{,}4&y&+2963{,}7&\text{(sind übrigens schon gute Coordinaten)}
\end{array}
\]

\par\smallskip\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) Vergl. S.~216/217, wo \(q\) für \(A\) geschrieben ist. Die Correction ist, wenn \(A\) für beide Punkte gleich angenommen wird: \(-A(x-a)\dfrac{2b+y}{3}+A(a-x)\dfrac{2y+b}{3}\).]\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{STATIONSAUSGLEICHUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 287}\par\medskip

\[
\begin{array}{@{}r@{\;=\;}r@{\qquad}l@{\enspace}l@{}}
 x-a&+12213{,}9&\log.\,.\,.\,.\,.\,.&4{,}08686\\
 y+b&+2980{,}1&\log.\,.\,.\,.\,.\,.&3{,}47423\\
 \multicolumn{2}{c}{}&\log(-A).\, .&1{,}40336_n-10\\
 \cline{3-4}
 \multicolumn{2}{c}{}&&8{,}96445_n-10.
\end{array}
\]
\[
\begin{array}{@{}r@{\quad}c@{\;}l@{}}
 \text{Zahl}&=&\qquad-0''{,}092.\\[3pt]
 \text{Azimuth \textls[120]{in} Altona}&=&13^\circ\,34'\,1''{,}674\\
 &&180\\
 \cline{3-3}
 \text{Azimuth \textls[120]{von} Altona}&=&193^\circ\,34'\,1''{,}582.
\end{array}
\]
\indent Obiges Tableau bedarf also, um orientirt zu sein, einer Correction von \(-28''{,}394\) und steht also so:
\[
\begin{array}{@{}l@{\enspace}r@{\;}r@{\;}l@{}}
 \text{\hbox to 8.7em{Pfahl\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&63^\circ&57'&4''\\
 \text{\hbox to 8.7em{Neuenfelde\hfil.\hfil.\hfil.\hfil.}}&148&22&31{,}267\\
 \text{\hbox to 8.7em{Altenwerder\hfil.\hfil.\hfil.}}&189&27&10{,}451\\
 \multicolumn{4}{c}{\text{etc.}}
\end{array}
\]

\begin{center}\rule{3cm}{.4pt}\end{center}
\vspace{.8cm}
\begingroup\small
\begin{center}
 BEMERKUNGEN.
\end{center}

Eine Zusammenstellung der endgültigen Ausgleichungen von Stationsbeobachtungen, deren Ergebnisse in die Netzausgleichung eingeführt sind, ist nicht vorhanden. Die Resultate der Stationsausgleichungen selbst sind mitgetheilt, Band IV, S.~449 u.~f., in den »Abrissen der auf den verschiedenen Stationen der Gradmessung, 1821, 1822, 1823, und deren Fortsetzung bis Jever, 1824, 1825, festgelegten Richtungen.« Doch zeigen die Richtungswerthe, welche \textsc{Gauss} für die Netzausgleichung benutzt hat (wie aus der Dreieckszusammenstellung der beobachteten Winkel im folgenden Abschnitt hervorgeht) noch kleine Abweichungen von jenen, die von den Reductionen wegen der Höhe des anvisirten Objects und wegen der Abweichung der geodätischen Linie vom Verticalschnitt herrühren (vergl. dazu den später folgenden Brief an \textsc{Olbers} vom 14. Mai 1826), bei manchen Richtungen aber auch noch in Centrirungsbeträgen ihren Grund haben müssen.

Die mitgetheilten Stationsausgleichungen für Zeven und Brillit, [1] und [2], die nicht die endgültigen sind, wurden einem Handbuche entnommen, in welches \textsc{Gauss} im Ganzen 8 Ausgleichungen von Stationsbeobachtungen eingetragen hatte. An Stelle der angegebenen Constanten in der dritten und vierten Normalgleichung für Zeven hatte \textsc{Gauss} irrthümlich \(+0{,}346\) und \(-1{,}189\); infolge dessen weicht sein Auflösungstableau von dem vorstehend gegebenen ab. Je nach dem Stande der Beobachtungen sind die Ausgleichungen von \textsc{Gauss} mehrmals wiederholt (vergl. S.~280, unten); so ist die hier mitgetheilte Ausgleichung für die Station Wilsede, Notiz [3], die vierte, die sich in einem Beobachtungs- und Rechnungshefte für die hannoversche Gradmessung befand. Ihr Ergebniss stimmt mit der Angabe unter den »Abrissen

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 288}\hfill{\small\textbf{BEMERKUNGEN.}}\hfill\null\par\medskip

\noindent etc.«, Band IV, S.~454, überein, wenn man hier die Orientirung um \(-0''{,}665\) verändert. Berechnet man nach Art.~13, S.~95, für Wilsede die Correctionen der beobachteten Richtungen wegen der Meereshöhe des eingestellten Objects und wegen der Abweichung der geodätischen Linie vom Verticalschnitt, so erhält man für die Richtung nach Falkenberg (150,8 m): \(+0''{,}001\), nach Elmhorst (90,0 m): \(+0''{,}003\), für die Richtungen nach Steinberg (72,3 m), Bottel (52,4 m), Bullerberg (53,3 m), Brüttendorf (49,6 m) und Zeven (44,8 m) je \(0''{,}000\), für die Richtung nach Litberg (65,5 m): \(-0''{,}001\), nach Hamburg (144,9 m): \(0''{,}000\), nach Lüneburg (99,1 m): \(+0''{,}002\), nach Nindorf (116,7 m): \(-0''{,}001\), nach Timpenberg (117,1 m): \(-0''{,}002\), nach Wulfsode (104,5 m): \(-0''{,}003\), nach Breithorn (120,5 m): \(-0''{,}002\) und nach Hauselberg (120,4 m): \(-0''{,}002\). Die eingeklammerten Werthe der Meereshöhen sind einem \textsc{Gauss}schen Handbuche entnommen. Werden diese Correctionen an die Ausgleichungsergebnisse angebracht, so folgen die für Wilsede in die Netzausgleichung eingeführten Werthe.

Sämmtliche noch vorhandenen Stationsausgleichungen finden sich theils in kleinen Beobachtungs- und Rechnungsheften zur Gradmessung, theils auf losen Blättern zerstreut. Die Form der Ausgleichung ist bei allen Hauptdreieckspunkten so, wie bei Zeven oder Wilsede, in wenigen Fällen wie bei Brillit (vergl. die Briefe an \textsc{Olbers} vom Juli 1825, an \textsc{Schumacher} vom 14. August 1825 und an \textsc{Bessel} vom 29. October 1843).

Eine symmetrische Anordnung der Messungen hat auf keinem Hauptdreieckspunkte stattgefunden. Nur auf einigen Nebenpunkten scheinen alle Winkel-Combinationen beobachtet zu sein. Die Beobachtungen auf dem Windberge, Notiz [4], von dem Artillerie-Lieutenant F.~\textsc{Hartmann}, einem der Gehülfen \textsc{Gauss}' bei der Triangulation, geben ein Beispiel dafür. (Auf dem Original, einem einzelnen Blatte, ist von \textsc{Hartmann} noch hinzugefügt: »Wegen Abgang der Post nicht vollständig. Den Winkel \(7.3\) will ich noch einmal messen, vielleicht hat diese Wiederholung auch auf den Winkel \(3.5\) einen günstigen Einfluss«. Sie ist aber nach dem Beobachtungsbuche nicht erfolgt.) Die Messungen auf dem Windberge haben im Juni 1830 stattgefunden.

In welcher Weise \textsc{Gauss} beobachtet hat, zeigt der Auszug aus einem Beobachtungshefte für den Gradmessungspunkt Breithorn, Notiz [5].

Über das bei der hannoverschen Triangulation angewandte Verfahren gibt auch der nachfolgende Auszug aus dem bereits erwähnten Heftchen mit dem Titel: »Geodätischer Calcül nach \textsc{Gauss}« von Prof. \textsc{Goldschmidt} Auskunft. \textsc{Goldschmidt} hat \textsc{Gauss} wahrscheinlich, wie schon früher mitgetheilt ist, in den letzten Jahren der Landesvermessung bei den Rechnungen unterstützt; 1834 hat er bei dem Lieutenant \textsc{Gauss} an den Messungen für die Detailaufnahme Theil genommen.

»Bei der Triangulirung selbst wird zuerst eine mässige Anzahl von Punkten, die den aufzunehmenden Raum so bedecken, dass sie eine weite Aussicht haben, ausgewählt. Von diesen \textls[120]{Hauptpunkten} nimmt man nur so viele, als gerade nöthig sind, um die sogenannten Punkte zweiter Ordnung, von denen wir sogleich reden werden, zu bestimmen; ihre Entfernung wird übrigens so gross genommen, als das Terrain und die Stärke der anzuwendenden Fernrohre es nur irgend gestatten. Auf \textls[120]{jedem} der ausgewählten Hauptdreieckspunkte schneidet man nun alle überhaupt sichtbaren Objecte, deren Bestimmung mit im Plane liegt, ein, misst aber hauptsächlich die Winkel unter den übrigen hier sichtbaren Hauptpunkten mit vielfacher Repetition, ebenso misst man die Winkel zwischen den ausgewählten Nebenpunkten und den Hauptpunkten.

Die Hauptdreieckspunkte dienen dazu, dem ganzen Systeme eine feste Haltung zu geben, und deshalb wählt man nur wenige derselben, und nimmt lieber ihre Entfernung so gross als möglich, um weniger Zwischenstationen zu haben, bei denen sich die begangenen Fehler immer mehr und mehr anhäufen könnten.

Die geringe Menge der ausgewählten Hauptdreieckspunkte würde es uns aber unmöglich machen, alle von ihnen umschlossenen Punkte mit Genauigkeit zu bestimmen, selbst wenn das Terrain es verstattete,

\par\clearpage
\noindent\null\hfill{\small\textbf{STATIONSAUSGLEICHUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 289}\par\medskip

\noindent nach allen festzusetzenden Punkten zu visiren, denn es würde hiebei nicht zu vermeiden sein, dass viele Punkte durch sehr spitze Dreiecke bestimmt werden müssten, in denen bekanntlich ein sehr kleiner beim Messen der Winkel begangener Fehler die Lage des Punktes ungemein abändern würde. Dies ist der Grund, warum man noch eine grössere Anzahl von \textls[120]{Nebenpunkten} auswählt.

Diese wählt man so, dass sie 1) zur Bestimmung \textls[120]{aller} überhaupt festzusetzenden Punkte genügen, 2) dass sie \textls[120]{wo möglich} aus den Hauptdreieckspunkten sich mit \textls[120]{Schärfe} bestimmen lassen, wobei man indessen nicht zu ängstlich zu sein braucht, denn wenn ein solcher Punkt sich nicht aus Hauptdreieckspunkten bestimmen lässt, so kann man ihn durch Nebenpunkte bestimmen; doch ist es, der Orientirung halber, immer gut, wenigstens einen Hauptdreieckspunkt einzuschneiden. Übrigens schneidet man auch von den Nebenpunkten \textls[120]{alle überhaupt sichtbaren} Objecte, die mit bestimmt werden sollen, ein, die Haupt- und Nebenpunkte mit mehrfacher Repetition und Ablesung, die übrigen Punkte, welche keine Standpunkte sind, allenfalls nur einmal.

Dies ist die allgemeine Übersicht der Triangulation; jetzt einige ins Einzelne gehende Bemerkungen.\par
\noindent Durch Drehung des Alhidadenkreises wird immer eine, wenn auch geringe Drehung des eingetheilten Kreises herbeigeführt, und hiedurch können constante Fehler entstehen, dergestalt, dass man, beim Messen von der Linken zur Rechten, den Alhidadenkreis immer auf dem kürzesten Wege nach dem Object hin bewegend, die Winkel immer zu klein finden würde. (Bei der Discutirung der Messungen, die Lieutenant \textsc{Gauss} 1833 in Westphalen vorgenommen, habe ich den mittlern hieraus sich ergebenden Fehler etwa \(1''{,}5\), bei den Messungen vom Hauptmann \textsc{Müller} \(3''\) gefunden.) Um dies zu compensiren, führt \textsc{Gauss} den Alhidadenkreis ebenso oft auf dem kürzesten als auf dem längsten Wege in die Richtung des zweiten Objects.

\begin{center}
 \textls[120]{Messungen der Winkel von einem Standpunkte aus.}
\end{center}

Wir wählen zuerst einige Punkte aus, die eine für ein scharfes Pointiren geeignete Gestalt haben. Die Anzahl derselben darf, wenn man scharfe Resultate haben will, wohl nicht unter 4 und, wenn unnöthige Weitläufigkeit vermieden werden soll, nicht über 6 sein. Am gerathensten ist es, wenn dieselben Hauptpunkte des Systems sind und zu gleicher Zeit den Horizont in gleiche Theile theilen. Doch braucht man nicht zu ängstlich rücksichtlich dieser Bedingungen zu sein. Man misst nun die Winkel zwischen je zweien dieser Objecte, indem man alle möglichen Combinationen macht. Nachher gleicht man die gefundenen Werthe nach der Methode der kleinsten Quadrate aus. Jeden andern festzusetzenden Punkt vergleichen wir nun mit einer der so bestimmten Richtungen; wenn er schärfer bestimmt werden soll, durch mehrmalige Repetition, vielleicht auch vergleichen wir ihn mit zweien; geben diese nicht dasselbe Resultat, so wendet man auch hier die Methode der kleinsten Quadrate an. Wie dies geschieht, wollen wir sogleich angeben.

Die Anwendung der Methode der kleinsten Quadrate wollen wir an einem Beispiele zeigen. Vom Standpunkt \textls[120]{Hoheegge} wurden \textls[120]{Enegerloh} (1), \textls[120]{Dörenberg} (2), \textls[120]{Nonnenstein} (3), \textls[120]{Hünenburg} (4) als Vergleichungspunkte ausgewählt und folgende Winkel, jeder mit 20-maliger Repetition, gemessen:
\[
\begin{array}{@{}r@{\;=\;}r@{\;}r@{\;}l@{}}
 1.2&77^\circ&42'&38''{,}313\\
 1.3&162&40&2{,}500\\
 2.3&84&57&24{,}750\\
 3.4&107&59&41{,}375\\
 4.1&89&20&16{,}438\\
 4.2&167&2&53{,}025.
\end{array}
\]

Man nehme jetzt die Azimuthe der 4 Punkte 1, 2, 3, 4, d.~h. man beziehe alle auf eine und dieselbe Fundamentalrichtung; ob diese wirklich der Meridian ist, ist hiebei ganz gleichgültig, doch thut man wohl,
\par\smallskip\noindent\makebox[0pt][l]{\small IX.}\makebox[.86\linewidth][r]{37}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 290}\hfill{\small\textbf{BEMERKUNGEN.}}\hfill\null\par\medskip

\noindent diese Richtung nicht allzuweit vom Meridian zu entfernen, um nachher keine zu grosse Correction wegen der Orientirung anbringen zu müssen. Näherungsweise kann man sich ja immer die Richtung des Meridians allenfalls mit der Boussole verschaffen (wie \textsc{Hartmann} dieses auf dem Harze da that, wo er kein Azimuth kannte). Ein genäherter Werth des Azimuths von 1 ist \(41^\circ25'0''{,}0\); wären alle Winkel, von denen 1 ein Schenkel ist, richtig gemessen, so wären die Azimuthe von
\[
\begin{array}{@{}r@{\;=\;}r@{\;}r@{\;}l@{}}
 2&119^\circ&7'&38''{,}313\\
 3&204&5&2{,}500\\
 4&312&4&43{,}562.
\end{array}
\]

Berechnet man z.~B. 3 nicht aus 1 und \(1.3\), sondern aus 2 und \(2.3\), so findet man \(3=2+2.3=204^\circ5'3''{,}063\), also von dem oben angegebenen Werthe verschieden; wir müssen also bei 2, 3, 4 noch Correctionen anbringen. 2, 3, 4 sind nur genähert, und wir lassen der leichtern Rechnung halber die Decimaltheile der Secunde weg, indem wir diese mit in der Correction enthalten sein lassen; dann ist
\[
\begin{array}{@{}r@{\;=\;}r@{\;}r@{\;}r@{\;}l@{}}
 1&41^\circ&25'&0''{,}0&\\
 2&119&7&38{,}0&+x\\
 3&204&5&2{,}0&+y\\
 4&312&4&43{,}0&+z.
\end{array}
\]

Berechnet man hieraus die Winkel, so ist:
\[
\begin{array}{@{}r@{\;=\;}r@{\;}r@{\;}r@{\;}l|r|r@{\;}l@{\;=\;}l@{}}
 \multicolumn{5}{c}{\text{Calc.}}&
 \multicolumn{1}{c}{\text{Obs.}}&
 \multicolumn{3}{c}{\text{Obs.-Calc.}}\\
 1.2&77^\circ&42'&38''{,}0&+x&38''{,}313&-0''{,}313&+x&\varepsilon'\\
 1.3&162&40&2{,}0&+y&2{,}500&-0{,}500&+y&\varepsilon''\\
 2.3&84&57&24{,}0&-x+y&24{,}750&-0{,}750&-x+y&\varepsilon'''\\
 3.4&107&59&41{,}0&-y+z&41{,}375&-0{,}375&-y+z&\varepsilon^{\mathrm{IV}}\\
 4.1&89&20&17{,}0&-z&16{,}438&+0{,}562&-z&\varepsilon^{\mathrm{V}}\\
 4.2&167&2&55{,}0&+x-z&53{,}025&+1{,}975&+x-z&\varepsilon^{\mathrm{VI}}
\end{array}
\raisebox{-.5\baselineskip}{%
 \(\left.\vphantom{\begin{array}{c}0\\0\\0\\0\\0\\0\end{array}}\right\}\)%
 \enspace\rotatebox[origin=c]{-90}{Fehlergleichungen.}%
}
\]

Bildet man hieraus nach der Methode der kleinsten Quadrate die Fundamentalgleichungen, so ist
\[
\begin{array}{@{}r@{\;}r@{\;}r@{\;}r@{\;=\;}l@{}}
 +2{,}412&+3x&-y&-z&0\\
 -0{,}875&-x&+3y&-z&0\\
 -2{,}912&-x&-y&+3z&0.
\end{array}
\]

Gleichungen dieser Form lassen sich am besten auf folgende Art lösen; addirt man sie, so ist
\[
 -1{,}375+x+y+z=0,
\]
und addirt man diese zu jeder einzelnen Fundamentalgleichung, so kommt:
\[
\begin{array}{@{}r@{\;}l@{\;=\;}r@{\qquad}c@{\;=\;}l@{}}
 +1{,}037&+4x&0&x&-0{,}259\\
 -2{,}250&+4y&0&y&+0{,}563\\
 -4{,}287&+4z&0&z&+1{,}072.
\end{array}
\]

Diese leichte Eliminationsmethode lässt sich bei den symmetrischen Fundamentalgleichungen, auf welche diese Aufgabe jedesmal führt, wenn alle Combinationen unter den Richtungen und zwar alle mit gleicher Repetition gemessen sind, jedesmal anwenden. Wir finden also die verbesserten Azimuthe:

\par\clearpage
\noindent\null\hfill{\small\textbf{STATIONSAUSGLEICHUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 291}\par\medskip

\[
\begin{array}{@{}l@{\quad}r@{\;}r@{\;}r@{\quad}l@{\quad}r@{\quad}r@{\;}r@{\;}r|l@{}}
 \multicolumn{6}{c}{}&\multicolumn{3}{c}{\text{Calc.}}&\multicolumn{1}{c}{\text{Calc.-Obs.}}\\
 1.&41^\circ&25'&0''{,}000&&1.2&77^\circ&42'&37''{,}741&-0''{,}572\\
 2.&119&7&37{,}741&&1.3&162&40&2{,}563&+0{,}063\\
 3.&204&5&2{,}563&&2.3&84&57&24{,}822&+0{,}072\\
 4.&312&4&44{,}072&\text{und hieraus}&3.4&107&59&41{,}509&+0{,}134\\
 &&&&&4.1&89&20&15{,}928&-0{,}510\\
 &&&&&4.2&167&2&53{,}669&+0{,}644.
\end{array}
\]

Sind die Winkel nicht alle mit einer gleichen Anzahl Repetitionen gemessen, so dass sie also verschiedene Gewichte haben, so muss man jeden Beitrag der Fehlergleichungen für \(\varepsilon',\varepsilon'',\varepsilon''',\ldots\) zu den Fundamentalgleichungen mit dem Gewicht, d.~h. mit der Zahl, welche der Anzahl der Repetitionen proportional ist, multipliciren. Um auch hierüber ein Beispiel anzuführen, nehmen wir die von [Lieutenant] \textsc{Gauss} in \textls[120]{Neuenkirchen} gemessenen Winkel.

\begin{center}
 1. Dörenberg\qquad 2. Quekenberg\qquad 3. Quackenbrück\qquad 4. Mordkuhlenberg.
\end{center}

Er fand
\[
\begin{array}{@{}r@{\quad}r@{\;}r@{\;}r@{\quad}c@{\qquad}l@{\quad}r@{\;}r@{\;}r@{\;}l@{}}
 \multicolumn{4}{c}{}&\text{Pond.}&
 \multicolumn{5}{c}{\text{Azimuthe}}\\
 1.2&93^\circ&9'&2''{,}875&5&1.&6^\circ&25'&58''{,}000&\quad\text{[*)]}\\
 1.3&147&10&10{,}938&1&2.&99&35&0{,}875&+b\\
 2.3&54&1&4{,}125&5&3.&153&36&5{,}656&+c\\
 3.4&86&21&14{,}875&5&4.&239&57&22{,}453&+d\\
 4.1&126&28&33{,}625&5&&&&&\\[3pt]
 &\multicolumn{3}{c}{\text{Calc.-Obs.}}&\text{Pond.}&&&&&\\
 1.2&&&0''{,}000+b&5&&&&&\\
 1.3&&&-3{,}282+c&1&&&&&\\
 2.3&&&+0{,}656-b+c&5&&&&&\\
 3.4&&&+1{,}922-c+d&5&&&&&\\
 4.1&&&+1{,}922-d&5.&&&&&
\end{array}
\]

Bildet man die Fundamentalgleichungen, indem man die Beiträge der obigen Fehlergleichungen mit ihren resp. Gewichten multiplicirt, so findet man
\[
\begin{array}{@{}r@{\;}c@{\;}r@{\;}c@{\;=\;}l@{}}
 -3{,}280&+10b&-5c&*&0\\
 -9{,}612&-5b&+11c&-5d&0\\
 \multicolumn{1}{c@{\;}}{0}&*&-5c&+10d&0,
\end{array}
\]
und jetzt werden nach bekannten Regeln \(b,c,d\) gefunden, und damit die obigen Werthe der Azimuthe verbessert.

Hat man auf diese Art die zwischen den Hauptrichtungen gemessenen Winkel ausgeglichen, so bestimmt man mit ihnen die übrigen, die, wie schon gesagt, beim Einschneiden mit einer der angenommenen Hauptrichtungen verbunden werden. Ist z.~B. ein Punkt \(A\) mit der Hauptrichtung 1, deren Azimuth wir 1 nennen, verbunden, indem der Winkel \(1.A\) gemessen ist, so haben wir das Azimuth von \(A=1+1.A\);

\par\smallskip\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) In einem Vorlesungsheft über höhere Geodäsie, das dieses Beispiel auch enthält, ist der Richtung nach 1 gleichfalls eine Verbesserung gegeben, so dass die Summe der Normalgleichungen gleich Null wird.]\par}
\par\smallskip\noindent\makebox[.86\linewidth][r]{37\textsuperscript{*}}\par
\endgroup

\begingroup
\GaussNewcommand{\IXarc}[1]{\overset{\frown}{#1}}
\clearpage
\noindent 292\hfill\textsc{Bemerkungen.}\hfill\mbox{}\par\medskip
\noindent wäre dagegen $A.1$ gemessen, so würde das Azimuth $1-A.1$ sein. Ist der Punkt $A$ auch noch mit einer andern Hauptrichtung verbunden, z.\,B. mit 2, so haben wir
\[
\begin{aligned}
A'&=1+1.A\\
A''&=2+2.A.
\end{aligned}
\]
Geben beide Bestimmungen denselben Werth für $A$, so ist natürlich weiter keine Rechnung nöthig; ist dies nicht der Fall, so nimmt man aus beiden mit Berücksichtigung des verschiedenen Gewichts das Mittel. Wäre nemlich $1.A$ $p'$-mal, $2.A$ dagegen $p''$-mal repetirt, so ist der wahrscheinlichste Werth von $A=\dfrac{A'p'+A''p''}{p'+p''}$.

Die Messungen eines jeden Tages müssen ohne Ausnahme noch denselben Tag mit Tinte eingetragen werden, wobei indessen \textsc{Gauss} nicht die einzelnen Nonien, sondern sogleich das Mittel aus allen angibt. Das Protocoll hat nach ihm folgende Gestalt:
\begin{center}
(1833) den 21. Sept. \textls[100]{Wittekindstein.}\\
Die Luft heiter und rein.\\
Hünenburg --- Nonnenstein

\smallskip
{\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{c|c|c|c}
\multicolumn{1}{c}{(Rep.)}&
\multicolumn{1}{c}{(abgelesen)}&
\multicolumn{1}{c}{(5-facher Winkel)}&
\multicolumn{1}{c}{(aus allen sich ergebender einfacher Winkel)}\\
0 &$113^\circ\ 5'\ 19''{,}250$&&\\
5 &$341\ 18\ 40{,}725$&$228^\circ13'\,21''{,}475$&\\
10&$209\ 32\ \phantom{0}0{,}050$&$19{,}325$&\\
15&$\phantom{0}77\ 45\ 18{,}125$&$18{,}075$&\\
20&$305\ 58\ 43{,}750$&$25{,}625$&$45^\circ38'\,40''{,}225$\\
\multicolumn{4}{c}{etc.}
\end{tabular}}
\end{center}
\textsc{Gauss} hat auf den Stationen auch gleich die Ausgleichung der Winkel und die Aufstellung des ersten Tableaus vorgenommen. Diese Aufstellung geschieht folgendermaassen. Nachdem eine vorläufige Orientirung festgesetzt und die Ausgleichung der Hauptrichtungen vorgenommen, werden nach der oben angegebenen Methode die Azimuthe sämmtlicher eingeschnittener Objecte berechnet und nach ihrer Grösse geordnet; dieses Tableau hat also folgende Gestalt:
\begin{center}
\textls[120]{Wittekindstein}\\[3pt]
\begin{tabular}{l@{\quad}r@{\;}r@{\;}r}
\multicolumn{4}{c}{\makebox[8.4cm]{.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}}\\
\textit{Deister}&270&29&$32{,}770$\\
Hattendorf&273&3&$53{,}768$\\
\textit{Pagenburg}&282&57&$28{,}391$\\
Schaumburg (kleine rothe Spitze)&283&43&$54{,}766$\\
Schaumburg (höhere Spitze)&283&55&$39{,}766$\\
\multicolumn{1}{c}{etc.}&\multicolumn{3}{c}{etc.}
\end{tabular}
\end{center}
\noindent\hbox to0pt{\raisebox{.3ex}{\scriptsize--}\hss}%
\par
Die cursiv geschriebenen Punkte geben die Hauptrichtungen an.

Bei Hauptdreieckspunkten wie bei Nebenpunkten wird häufig der Fall vorkommen, dass der Punkt, auf welchen man von andern Stationen ab pointirt hat, nicht zum Standpunkt genommen werden kann, weil die Localität die Aufstellung des Instruments auf diesem Platze nicht gestattet. In einem solchen Falle muss ein in der Nähe liegender schicklicher Punkt für die Aufstellung des Instruments gewählt und dann eine Centrirung vorgenommen werden, um die von den übrigen Standpunkten nach dem Punkt quaestionis genommenen Richtungen mit den hier gemessenen Winkeln vergleichen zu können. Diese Centrirung kann auf doppelte Art angebracht werden, entweder indem man die Azimuthe \textls[150]{nach dem Orte hin} so corri-

\clearpage
\noindent\mbox{}\hfill\textsc{Stationsausgleichungen.}\hfill293\par\medskip
\noindent girt, dass sie sich auf den Standpunkt beziehen, oder dass man die vom Standpunkte ab gemessenen Winkel auf den Zielpunkt reducirt. Übrigens ist es am einfachsten, nicht die gemessenen Winkel, sondern die aus ihnen sich ergebenden Azimuthe zu centriren. Um die Centrirung wirklich vornehmen zu können, wird die Kenntniss der sogenannten Centrirungselemente erfordert, d.\,h. die Entfernung des Zielpunkts vom Standpunkt und das Azimuth dieser Richtung. Ist 1 der Zielpunkt, 2 der Standpunkt und $P$ der entferntere Punkt, auf den man pointirt hat, so ist, wenn wir die Azimuthe durch ein darüber gesetztes $\frown$, die Entfernungen durch --- bezeichnen:
\[
\begin{aligned}
\IXarc{2P}&=\IXarc{1P}+\frac{206265''\cdot\overline{21}}{\overline{2P}}\sin(\IXarc{1P}-\IXarc{12})
=\IXarc{1P}+\frac{206265''\cdot\overline{21}}{\overline{2P}}\sin(\IXarc{21}-\IXarc{1P})\\[4pt]
&=\IXarc{1P}+\frac{206265''\cdot\overline{21}}{\overline{1P}}\sin(\IXarc{2P}-\IXarc{12})
=\IXarc{1P}+\frac{206265''\cdot\overline{21}}{\overline{1P}}\sin(\IXarc{21}-\IXarc{2P}),
\end{aligned}
\]
wobei es sich von selbst versteht, dass die Längen $\overline{21}$, $\overline{1P}$ oder $\overline{21}$, $\overline{2P}$ mit demselben Maasse gemessen sein müssen. Bei dieser Reduction ist also die Kenntniss der Länge $\overline{1P}$ oder $\overline{2P}$ erforderlich, und da diese erst durch Messungen an beiden Stationen definitiv ausgemittelt wird, so scheint es, dass man sich hier in einem Cirkel bewegte; da indessen die Correction $\dfrac{206265''\cdot\overline{21}}{\overline{2P}}\sin(\IXarc{1P}-\IXarc{12})$ immer nur sehr gering sein wird, indem das Verhältniss $\dfrac{\overline{21}}{\overline{2P}}$ sehr klein ist, so reicht eine oberflächliche Kenntniss von $\overline{1P}$, die man sich jedesmal auch ohne Kenntniss der Messungen in 2 verschaffen kann, zur Bestimmung der Correction hin. ---

Die Berechnung der Correction der Centrirung macht also durchaus keine Schwierigkeit, sobald man die Centrirungselemente kennt; die Bestimmung von diesen kann in manchen Fällen mit Schwierigkeiten verknüpft sein, und es lässt sich im Allgemeinen nichts darüber sagen. Der Beobachter wird in jedem vorkommenden Falle die zweckmässigste Methode selbst auffinden müssen. Wir wollen hier nur den Fall vornehmen, wo man von 1 nach 2 wirklich messen kann; dann bestimmt \textsc{Gauss} das Azimuth, indem er über die Mitte des Theodolithen einen feinen Gegenstand, etwa eine Stecknadel, bringt, dann das Auge in das Alignement dieser Stecknadel und des Punktes 2 bringt, und nun sich den Punkt des Horizonts merkt, welcher dieser Richtung entspricht, und wenn hier kein passendes Object sein sollte, durch den Gehülfen eine Stange hinsetzen lässt; dann misst er den Winkel zwischen irgend einem von 1 sichtbaren Hauptpunkte und dieser Stange und erhält hierdurch das Azimuth von 2; übrigens ist eine Kenntniss desselben bis auf 2--4 Minuten fast in allen Fällen hinreichend. Lässt sich dies Verfahren nicht anwenden, vielleicht weil 2 in 1 nicht sichtbar ist, so wählt man zwei Punkte $s$, $s'$, von denen 1 und 2 gesehen werden können, und pointirt aus diesen Punkten 1 und 2; man kann die Orientirung für die beiden gewählten Punkte durch Einschneiden derselben aus 1 finden, und indem man nun die Entfernung $ss'$ misst, erhält man durch eine leichte Rechnung die Lage von 1 und 2 in Bezug auf $s$, $s'$, und hieraus sowohl $\overline{12}$ als $\IXarc{12}$.«

\medskip
In den Briefen an \textsc{Schumacher} unter [6] sind einige Schreibfehler verbessert worden.

\hfill\textsc{Krüger.}
\vfill
\begin{center}\rule{4cm}{.4pt}\end{center}

\clearpage\null
\clearpage
\vspace*{\fill}
\begin{center}{\LARGE ZUR NETZAUSGLEICHUNG.}\end{center}
\vfill
\clearpage\null
\clearpage
\begin{center}
{\Large NACHLASS UND BRIEFWECHSEL.}\\[2cm]
[1.]\\[3pt]
[Anzahl der Bedingungsgleichungen in einem Dreieckssystem.]
\end{center}
Ein System von $p$ Punkten durch $l$ Linien verbunden, gibt
\[
\begin{aligned}
l-p+1\quad&\text{Bedingungsgleichungen aus Winkelverhältnissen,}\\
l-2p+3\quad&\text{aus Seitenverhältnissen; zusammen also}\\
2l-3p+4.&
\end{aligned}
\]
\noindent\llap{.\hspace{1em}}\indent Bei den Messungen von 1824 ist $p=13$, $l=29$, also respective 17 und 6 Bedingungsgleichungen.

Für das ganze System ist $p=33$, $l=75$; wir haben also
\begin{quote}
43 Bedingungsgleichungen der ersten,\\
12 Bedingungsgleichungen der zweiten Art.
\end{quote}
\begin{center}
[2.]\\[3pt]
Die 33 Hauptdreieckspunkte und ihre Verbindungen.
\end{center}
\noindent

\end{center}
\noindent\hfill38\textsuperscript{$\ast$}\hspace*{2.3cm}
\clearpage
\noindent300\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\begin{center}
[3.]\\[4pt]
[Zusammenstellung der beobachteten Dreiecke und ihrer Widersprüche.]
\end{center}
\begin{center}
\begingroup
\fontsize{7.6}{9.2}\selectfont
\setlength{\tabcolsep}{2.1pt}
\GaussNewcommand{\arraystretch}{1.04}
%
\endgroup
\end{center}

[Zwischen den Widersprüchen in den folgenden Dreiecken (ebenso zwischen den dazu gehörigen Normalgleichungen des Art.~4) bestehen die Beziehungen:
\[
%
\]
\endgroup

\clearpage
\noindent302\hfill\textbf{NACHLASS.}
\begin{center}[4.]\\[4pt]
[Normalgleichungen, die den Winkelgleichungen entsprechen.]\end{center}

[Bezeichnen $(1.2)$, $(1.3)$, $(2.3)$, u. s. w. die Verbesserungen der Richtungsbeobachtungen
$1.2$, $1.3$, $2.3$, u. s. w., so ergeben sich für die 51 Dreiecke
die folgenden Bedingungsgleichungen:
\[
\begin{aligned}
+(1.2)-(2.1)+(2.3)-(3.2)+(3.1)-(1.3)-1{,}436&=0\\
+(2.4)-(4.2)+(4.3)-(3.4)+(3.2)-(2.3)+1{,}294&=0
\end{aligned}
\]
\begin{center}u. s. w.\end{center}

Unter diesen sind aber nur 43 von einander unabhängig. Die Correlaten
der Bedingungsgleichungen seien, den Dreiecksnummern entsprechend: $(1)$, $(2)$,
$(3)$, u. s. w. Dann ist, gleiche Gewichte für die Richtungen vorausgesetzt, und
wenn die Bedingungsgleichungen, die aus den Seitenverhältnissen entstehen,
unberücksichtigt bleiben:
\[
\begin{aligned}
(1.2)&=-(2.1)=+(1)\\
(1.3)&=-(3.1)=-(1)\\
(2.3)&=-(3.2)=+(1)-(2)\\
(2.4)&=-(4.2)=+(2)\\
(3.4)&=-(4.3)=-(2)-(3)
\end{aligned}
\]
\begin{center}u. s. w.\end{center}

Nur die Richtung $24.26$ (Bottel---Steinberg) hat das Gewicht $\frac14$ erhalten;
ihre Verbesserung ist demnach
\[
(24.26)=4(36)-4(44).
\]

Substituirt man diese Werthe in den Bedingungsgleichungen, so erhält
man die Normalgleichungen:
\[
\begin{aligned}
6(1)-2(2)\qquad-1{,}436&=0\\
-2(1)+6(2)+2(3)+1{,}294&=0
\end{aligned}
\]
\begin{center}u. s. w.\end{center}

Da es sich hier nur um die Berechnung der Correlaten handelt, so
können diese Gleichungen sämmtlich durch 2 dividirt werden. Es ergeben
sich somit die nachstehenden Gleichungen zur Bestimmung der Correlaten.]

\newpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill303
\begingroup
\GaussNewcommand{\arraystretch}{1.16}
\begin{longtable}{@{}r@{\quad}l@{}}
1.&$0=-0{,}718+3(1)-(2)$\\
2.&$0=+0{,}647-(1)+3(2)+(3)$\\
3.&$0=+0{,}931+(2)+3(3)-(4)-(5)$\\
4.&$0=-0{,}340-(3)+3(4)$\\
5.&$0=-0{,}331-(3)+3(5)-(6)$\\
6.&$0=-0{,}032-(5)+3(6)-(7)-(8)$\\
(7.&$0=+0{,}233.5-(6)+3(7)+(8)+(9)-(10))$\\
8.&$0=+0{,}510.5-(6)+(7)+3(8)-(9)+(10)$\\
9.&$0=-0{,}442+(7)-(8)+3(9)+(10)-(11)$\\
10.&$0=-0{,}164.5-(7)+(8)+(9)+3(10)-(11)$\\
11.&$0=+0{,}600-(9)-(10)+3(11)-(12)$\\
12.&$0=-0{,}164-(11)+3(12)-(13)-(14)$\\
(13.&$0=-0{,}684-(12)+3(13)+(14)-(15)-(16)-(19))$\\
14.&$0=-0{,}569.5-(12)+(13)+3(14)+(16)+(17)-(18)+(19)$\\
(15.&$0=+0{,}886.5-(13)+3(15)+(16)-(17)+(20))$\\
16.&$0=+0{,}521-(13)+(14)+(15)+3(16)+(17)-(18)-(19)-(20)$\\
17.&$0=-0{,}740.5+(14)-(15)+(16)+3(17)-(18)+(20)-(21)$\\
18.&$0=-0{,}918.5-(14)-(16)-(17)+3(18)-(27)-(28)$\\
19.&$0=-0{,}406.5-(13)+(14)-(16)+3(19)+(20)$\\
20.&$0=-0{,}375+(15)-(16)+(17)+(19)+3(20)-(21)$\\
21.&$0=-0{,}672-(17)-(20)+3(21)-(22)-(23)$\\
22.&$0=+0{,}752.5-(21)+3(22)+(23)-(24)-(25)+(38)$\\
23.&$0=-0{,}228-(21)+(22)+3(23)+(25)+(26)-(29)-(38)$\\
24.&$0=+0{,}660-(22)+3(24)+(25)-(26)+(39)$\\
25.&$0=+0{,}108-(22)+(23)+(24)+3(25)+(26)-(29)+(38)-(39)$\\
26.&$0=-0{,}688.5+(23)-(24)+(25)+3(26)-(29)+(39)$\\
27.&$0=-1{,}577.5-(18)+3(27)+(28)-(29)+(30)+(31)$\\
28.&$0=-0{,}914-(18)+(27)+3(28)-(32)+(33)$\\
29.&$0=-0{,}600.5-(23)-(25)-(26)-(27)+3(29)-(30)-(31)$\\
30.&$0=-0{,}378+(27)-(29)+3(30)+(31)-(32)-(34)+(35)-(40)$\\
31.&$0=-0{,}900+(27)-(29)+(30)+3(31)-(35)-(37)+(40)$\\
32.&$0=+0{,}290-(28)-(30)+3(32)-(33)+(34)-(35)-(41)$\\
33.&$0=+0{,}061.5+(28)-(32)+3(33)+(34)-(36)-(41)$\\
(34.&$0=-0{,}179-(30)+(32)+(33)+3(34)-(35)-(36)+(41)-(42))$\\
\end{longtable}
\endgroup
\newpage
\noindent304\hfill\textbf{NACHLASS.}
\begingroup
\GaussNewcommand{\arraystretch}{1.16}
\begin{longtable}{@{}r@{\quad}l@{}}
(35.&$0=-0{,}270.5+(30)-(31)-(32)-(34)+3(35)+(37)+(40)-(43))$\\
36.&$0=-0{,}533.5-(33)-(34)+\frac92(36)+(37)-\frac52(44)$\\
37.&$0=-0{,}891-(31)+(35)+(36)+3(37)-(45)$\\
(38.&$0=+1{,}088+(22)-(23)+(25)+3(38)-(39))$\\
(39.&$0=-0{,}136+(24)-(25)+(26)-(38)+3(39))$\\
40.&$0=-0{,}792.5-(30)+(31)+(35)+3(40)-(43)$\\
41.&$0=-0{,}530.5-(32)-(33)+(34)+3(41)-(42)$\\
42.&$0=+0{,}684.5-(34)-(41)+3(42)-(43)-(44)$\\
43.&$0=+1{,}421-(35)-(40)-(42)+3(43)+(45)-(46)$\\
(44.&$0=-1{,}819-\frac52(36)-(42)+\frac92(44)+(45))$\\
45.&$0=+0{,}194.5-(37)+(43)+(44)+3(45)-(46)$\\
46.&$0=-1{,}470.5-(43)-(45)+3(46)-(47)$\\
47.&$0=-0{,}137.5-(46)+3(47)-(48)$\\
48.&$0=-0{,}649.5-(47)+3(48)-(49)$\\
49.&$0=-2{,}460-(48)+3(49)-(50)$\\
50.&$0=-0{,}774.5-(49)+3(50)-(51)$\\
51.&$0=+0{,}020-(50)+3(51).$\\
\end{longtable}
\endgroup

[Die eingeklammerten Normalgleichungen entsprechen den 8 abhängigen
Bedingungsgleichungen; bei der Auflösung sind die Correlaten $(7)$, $(13)$, $(15)$,
$(34)$, $(35)$, $(38)$, $(39)$, $(44)$ gleich Null zu setzen.]

\par\bigskip
\begin{center}
[5.]\\[4pt]
Bedingungsgleichungen der zweiten Art.
\end{center}

[Nachdem die Dreieckswidersprüche ausgeglichen sind, werden die
Bedingungsgleichungen aufgestellt, die von den Seitenverhältnissen herrühren.

Für das Viereck $7.\ 8.\ 10.\,.\,.\,.\,.\,.\ 9$ ist, wenn 9 als Centralpunkt gewählt wird:
\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}r r@{: }r r r l@{}}
\shortstack{im\\Dreieck}&\multicolumn{2}{c}{ausgegl. Winkel}&$\frac13$ Excess&$\log\sin$&Verbesserung\quad]\\
7 auf&$7$&$66^\circ\ 1'\ 19''{,}151$&$-2''{,}269$&$9{,}960\,8021.983$&$+9.36\{(7.9)-(7.8)\}$\\
&$8$&$66\ \ 39\ \ 58{,}666$&$-2{,}269$&$9{,}962\,9416.342$&$+9.08\{(8.7)-(8.9)\}$\\[4pt]
$9$&$10$&$22\ \ 59\ \ 17{,}428$&$-0{,}794$&$9{,}591\,6628.409$&$+49.63\{(10.7)-(10.9)\}$\\
&$7$&$10\ \ 27\ \ 3{,}217$&$-0{,}794$&$9{,}258\,6108.427$&$+114.15\{(7.9)-(7.10)\}$\\
\end{tabular}
\end{center}
\newpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill305
\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}r r@{: }r r r l@{}}
$\bigl[$\shortstack{im\\Dreieck}&\multicolumn{2}{c}{ausgegl. Winkel}&$\frac13$ Excess&$\log\sin$&Verbesserung\quad]\\
10 auf&$8$&$23^\circ\ 11'\ 52''{,}167$&$-1''{,}415$&$9{,}595\,3867.516$&$+49.13\{(8.9)-(8.10)\}$\\
&$10$&$57\ \ 33\ \ 19{,}333$&$-1{,}415$&$9{,}926\,2943.910$&$+13.39\{(10.8)-(10.9)\}$\\
\multicolumn{3}{@{}r}{}&&$9{,}997\,8605.641$&\\
\multicolumn{3}{@{}r}{}&&$0{,}333\,0519.982$&\\
\multicolumn{3}{@{}r}{}&&$9{,}669\,0923.606$&\\
\cline{5-5}
\multicolumn{3}{@{}r}{}&&$+49.229$&\\
\multicolumn{3}{@{}r}{}&&\textnormal{(vorher $+57$) [*)]}&\\
\end{tabular}
\end{center}

[mithin lautet die Seitengleichung für $7.\ 8.\ 10.\,.\,.\,.\,.\,.\ 9$:]
\[
\begin{aligned}
0={}&+49{,}229-9{,}36(7.8)-104{,}79(7.9)+114{,}15(7.10)\\
&-9{,}08(8.7)+58{,}21(8.9)-49{,}13(8.10)\\
&+49{,}63(10.7)-13{,}39(10.8)-36{,}24(10.9).
\end{aligned}
\]

[Diese Gleichung wird umgeformt: Wenn nemlich bei der Ausgleichung
einer Figur ausser einer Anzahl von Winkelgleichungen, deren absolute Glieder
Null sind, nur eine Seitengleichung zu erfüllen ist, so kann man dies durch
Ausgleichung \textls[120]{einer einzigen} Gleichung erreichen. Und zwar wird diese
Gleichung dadurch erhalten, dass man die Winkelgleichungen, nachdem man
sie mit gewissen Factoren multiplicirt hat, zur Seitengleichung addirt. Diese
Factoren sind so zu bestimmen, dass die Summe der Quadrate der
Coefficienten in der umgeformten Seitengleichung ein Minimum wird. Addirt man
also die bereits ausgeglichenen Winkelgleichungen der Dreiecke 7, 9, 10:
\[
\begin{aligned}
+(7.9)-(9.7)+(9.8)-(8.9)+(8.7)-(7.8)&=0\\
+(7.9)-(9.7)+(9.10)-(10.9)+(10.7)-(7.10)&=0\\
+(8.9)-(9.8)+(9.10)-(10.9)+(10.8)-(8.10)&=0,
\end{aligned}
\]
nachdem man sie mit $x,y,z$ multiplicirt hat, zur obigen Seitengleichung, so
ergibt sich zunächst:
\[
\begin{aligned}
0={}&+49{,}229-(9{,}36+x)(7.8)-(104{,}79-x-y)(7.9)+(114{,}15-y)(7.10)\\
&-(9{,}08-x)(8.7)+(58{,}21-x+z)(8.9)-(49{,}13+z)(8.10)\\
&-(x+y)(9.7)+(x-z)(9.8)+(y+z)(9.10)\\
&+(49{,}63+y)(10.7)-(13{,}39-z)(10.8)-(36{,}24+y+z)(10.9),
\end{aligned}
\]
\par\smallskip
\noindent\rule{0.25\textwidth}{0.4pt}\par
{\footnotesize
[*) Der eingeklammerte Werth, $+57$, wird erhalten, wenn die Seitengleichung mit den beobachteten
Winkelwerthen des Art. 3 berechnet wird.]\par}
\vfill
\noindent\textsc{IX.}\hfill39
\newpage
\noindent306\hfill\textbf{NACHLASS.}\par\medskip
\noindent und macht man jetzt die Summe der Quadrate der Coefficienten der
Verbesserungen zum Minimum, so muss
\[
\begin{aligned}
6x+2y-2z&=+162{,}7\\
2x+6y+2z&=+133{,}1\\
-2x+2y+6z&=-130{,}2
\end{aligned}
\]
sein.] Es findet sich
\[
\begin{aligned}
x&=+7{,}76\\
y&=+29{,}21\\
z&=-28{,}85,
\end{aligned}
\]
und die hienach verbesserte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{I.}\quad 0={}&+49{,}229-17{,}12(7.8)-67{,}82(7.9)+84{,}94(7.10)\\
&-1{,}32(8.7)+21{,}60(8.9)-20{,}28(8.10)\\
&-36{,}97(9.7)+36{,}61(9.8)+0{,}36(9.10)\\
&+78{,}84(10.7)-42{,}24(10.8)-36{,}60(10.9).
\end{aligned}
\]

[Im Folgenden werden nur die ursprünglichen und die umgeformten
Seitengleichungen mitgetheilt. Die Überschrift gibt immer die Figur an, zu
welcher die betreffende Seitengleichung gehört, und die Dreiecke, deren
Winkelgleichungen zu ihrer Umformung herangezogen werden. Für die Factoren
$x,y,z$ werden die Dreiecksnummern geschrieben.]

\par\bigskip
\begin{center}
$10.\ 12.\ 15\ .\,.\,.\,.\,.\ 13;$ Dreiecke 13, 16, 19.
\end{center}
\[
\begin{aligned}
0={}&-52{,}512+149{,}57(10.12)-153{,}88(10.13)+4{,}31(10.15)\\
\text{\scriptsize(vorher $+25$)}\quad&+39{,}11(12.10)-79{,}64(12.13)+40{,}53(12.15)\\
&+31{,}90(15.10)+275{,}39(15.12)-307{,}29(15.13).
\end{aligned}
\]
Es findet sich
\[
13=-10{,}99,\qquad16=-10{,}52,\qquad19=+69{,}91,
\]
und die hienach ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{II.}\quad 0={}&-52{,}512+138{,}58(10.12)-153{,}41(10.13)+14{,}83(10.15)\\
&+50{,}10(12.10)-160{,}54(12.13)+110{,}44(12.15)\\
&-0{,}47(13.10)+80{,}90(13.12)-80{,}43(13.15)\\
&+21{,}38(15.10)+205{,}48(15.12)-226{,}86(15.13).
\end{aligned}
\]

\newpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill307
\begin{center}
$10.\ 14.\ 15\ .\,.\,.\,.\,.\ 13;$ Dreiecke 15, 16, 20.
\end{center}
\[
\begin{aligned}
0={}&-24{,}795+19{,}85(10.13)-24{,}16(10.14)+4{,}31(10.15)\\
\text{\scriptsize(vorher $-3$)}\quad&-28{,}59(14.10)+36{,}11(14.13)-7{,}52(14.15)\\
&+31{,}90(15.10)-60{,}96(15.13)+29{,}06(15.14).
\end{aligned}
\]
Es findet sich
\[
15=+2{,}02,\qquad16=-12{,}98,\qquad20=+17{,}28,
\]
und die hienach ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{III.}\quad0={}&-24{,}795+8{,}89(10.13)-26{,}18(10.14)+17{,}29(10.15)\\
&+10{,}96(13.10)+19{,}30(13.14)-30{,}26(13.15)\\
&-26{,}57(14.10)+16{,}81(14.13)+9{,}76(14.15)\\
&+18{,}92(15.10)-30{,}70(15.13)+11{,}78(15.14).
\end{aligned}
\]

\par\bigskip
\begin{center}
$15.\ 17.\ 21\ .\,.\,.\,.\,.\ 16;$ Dreiecke 22, 23, 38.
\end{center}
\[
\begin{aligned}
0={}&+244{,}621+161{,}39(15.16)-157{,}83(15.17)-3{,}56(15.21)\\
\text{\scriptsize(vorher $-136$)}\quad&-5{,}33(17.15)+26{,}82(17.16)-21{,}49(17.21)\\
&+43{,}59(21.15)-543{,}19(21.16)+499{,}60(21.17).
\end{aligned}
\]
Es findet sich
\[
22=-114{,}19,\qquad23=-15{,}66,\qquad38=+214{,}69,
\]
und die hienach ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{IV.}\quad0={}&+244{,}621+31{,}54(15.16)-43{,}64(15.17)+12{,}10(15.21)\\
&+129{,}85(16.15)+100{,}50(16.17)-230{,}35(16.21)\\
&-119{,}52(17.15)-73{,}68(17.16)+193{,}20(17.21)\\
&+27{,}93(21.15)-312{,}84(21.16)+284{,}91(21.17).
\end{aligned}
\]

\par\bigskip
\begin{center}
$15.\ 18.\ 21\ .\,.\,.\,.\,.\ 17;$ Dreiecke 24, 25, 39.
\end{center}
\[
\begin{aligned}
0={}&-153{,}010+52{,}46(15.17)-51{,}72(15.18)-0{,}74(15.21)\\
\text{\scriptsize(vorher $-114$)}\quad&-25{,}59(18.15)+31{,}52(18.17)-5{,}93(18.21)\\
&+39{,}28(21.15)-114{,}35(21.17)+75{,}07(21.18).
\end{aligned}
\]
Es findet sich
\[
24=-14{,}27,\qquad25=-17{,}47,\qquad39=+36{,}75,
\]
\par\smallskip\noindent\hfill$39^\ast$
\newpage
\noindent308\hfill\textbf{NACHLASS.}\par\medskip
\noindent und die hienach ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{V.}\quad0={}&-153{,}010+20{,}72(15.17)-37{,}45(15.18)+16{,}73(15.21)\\
&+31{,}74(17.15)+22{,}48(17.18)-54{,}22(17.21)\\
&-39{,}86(18.15)+9{,}04(18.17)+30{,}82(18.21)\\
&+21{,}81(21.15)-60{,}13(21.17)+38{,}32(21.18).
\end{aligned}
\]

\par\bigskip
\begin{center}
$10.\ 14.\ 16.\ 21.\ 20.\ 19\ .\,.\,.\,.\,.\ 15;$ Dreiecke 17, 21, 23, 29, 27, 18.
\end{center}
\[
\begin{aligned}
0={}&+51{,}578+27{,}57(10.14)-44{,}56(10.15)+16{,}99(10.19)\\
\text{\scriptsize(vorher $+52$)}\quad&+6{,}33(14.10)-9{,}97(14.15)+3{,}64(14.16)\\
&+2{,}06(16.14)-17{,}01(16.15)+14{,}95(16.21)\\
&-0{,}09(19.10)-18{,}72(19.15)+18{,}81(19.20)\\
&-27{,}13(20.15)+25{,}24(20.19)+1{,}89(20.21)\\
&-61{,}19(21.15)+43{,}59(21.16)+17{,}60(21.20).
\end{aligned}
\]
Es findet sich
\[
\begin{gathered}
17=-7{,}40,\quad21=+2{,}09,\quad23=+10{,}93,\\
29=-5{,}71,\quad27=-3{,}16,\quad18=+3{,}63,
\end{gathered}
\]
und die hienach ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{VI.}\quad0={}&+51{,}578+20{,}17(10.14)-33{,}53(10.15)+13{,}36(10.19)\\
&+13{,}73(14.10)-19{,}46(14.15)+5{,}73(14.16)\\
&-11{,}03(15.10)+9{,}49(15.14)+8{,}84(15.16)\\
&\qquad\quad+6{,}79(15.19)+2{,}55(15.20)-16{,}64(15.21)\\
&-0{,}03(16.14)-25{,}85(16.15)+25{,}88(16.21)\\
&+3{,}54(19.10)-25{,}51(19.15)+21{,}97(19.20)\\
&-29{,}68(20.15)+22{,}08(20.19)+7{,}60(20.21)\\
&-44{,}55(21.15)+32{,}66(21.16)+11{,}89(21.20).
\end{aligned}
\]

\par\bigskip
\begin{center}
$15.\ 20.\ 23\ .\,.\,.\,.\,.\ 25;$ Dreiecke 31, 35, 40.
\end{center}
\[
\begin{aligned}
0={}&-76{,}113+36{,}33(15.20)+255{,}65(15.23)-291{,}98(15.25)\\
\text{\scriptsize(vorher $-185$)}\quad&-6{,}66(20.15)-197{,}84(20.23)+204{,}50(20.25)\\
&+1{,}36(23.15)-22{,}92(23.20)+21{,}56(23.25).
\end{aligned}
\]
Es findet sich
\[
31=-19{,}16,\qquad35=+119{,}26,\qquad40=-93{,}01,
\]
\newpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill309\par\medskip
\noindent und die hienach ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{VII.}\quad0={}&-76{,}113+17{,}17(15.20)+136{,}39(15.23)-153{,}56(15.25)\\
&+12{,}50(20.15)-104{,}83(20.23)+92{,}33(20.25)\\
&+120{,}62(23.15)-115{,}93(23.20)-4{,}69(23.25)\\
&-138{,}42(25.15)+112{,}17(25.20)+26{,}25(25.23).
\end{aligned}
\]

\par\bigskip
\begin{center}
$15.\ 23.\ 24\ .\,.\,.\,.\,.\ 22;$ Dreiecke 32, 33, 41.
\end{center}
\[
\begin{aligned}
0={}&+63{,}032-149{,}58(15.22)+80{,}92(15.23)+68{,}66(15.24)\\
\text{\scriptsize(vorher $+98$)}\quad&+29{,}24(23.15)-56{,}45(23.22)+27{,}21(23.24)\\
&+25{,}29(24.15)-55{,}27(24.22)+29{,}98(24.23).
\end{aligned}
\]
Es findet sich
\[
32=-18{,}79,\qquad33=+16{,}52,\qquad41=-0{,}49,
\]
und die hienach ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{VIII.}\quad0={}&+63{,}032-114{,}27(15.22)+62{,}13(15.23)+52{,}14(15.24)\\
&-35{,}31(22.15)+18{,}30(22.23)+17{,}01(22.24)\\
&+48{,}03(23.15)-74{,}75(23.22)+26{,}72(23.24)\\
&+41{,}81(24.15)-72{,}28(24.22)+30{,}47(24.23).
\end{aligned}
\]

\par\bigskip
\begin{center}
$19.\ 20.\ 23.\ 22\ .\,.\,.\,.\,.\ 15;$ Dreiecke 27, 30, 32, 28.
\end{center}
\[
\begin{aligned}
0={}&-25{,}870+16{,}89(19.15)-18{,}81(19.20)+1{,}92(19.22)\\
\text{\scriptsize(vorher $-17$)}\quad&+29{,}51(20.15)-25{,}24(20.19)-4{,}27(20.23)\\
&+1{,}39(22.15)+16{,}07(22.19)-17{,}46(22.23)\\
&-51{,}25(23.15)+22{,}01(23.20)+29{,}24(23.22).
\end{aligned}
\]
Es findet sich
\[
27=+3{,}33,\quad30=+11{,}16,\quad32=-16{,}71,\quad28=-11{,}62,
\]
und die hienach ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{IX.}\quad0={}&-25{,}870+8{,}29(15.19)+14{,}49(15.20)+5{,}09(15.22)\\
&\qquad\quad-27{,}87(15.23)\\
&+8{,}60(19.15)-22{,}14(19.20)+13{,}54(19.22)\\
&+15{,}02(20.15)-21{,}91(20.19)+6{,}89(20.23)\\
&-3{,}70(22.15)+4{,}45(22.19)-0{,}75(22.23)\\
&-23{,}38(23.15)+10{,}85(23.20)+12{,}53(23.22).
\end{aligned}
\]

\newpage
\noindent310\hfill\textbf{NACHLASS.}
\begin{center}
$15.\ 25.\ 27.\ 24\ .\,.\,.\,.\,.\ 23;$ Dreiecke 35, 43, 42, 34.
\end{center}
\[
\begin{aligned}
0={}&+332{,}394-289{,}80(15.23)+255{,}65(15.25)+34{,}15(15.24)\\
\text{\scriptsize(vorher $+36$)}\quad&+5{,}70(24.15)-9{,}98(24.23)+4{,}28(24.27)\\
&+0{,}37(25.15)-29{,}27(25.23)+28{,}90(25.27)\\
&-371{,}54(27.23)+347{,}95(27.25)+23{,}59(27.24).
\end{aligned}
\]
Es findet sich
\[
35=-48{,}79,\quad43=+85{,}19,\quad42=-26{,}30,\quad34=+26{,}35,
\]
und die hienach ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{X.}\quad0={}&+332{,}394-214{,}66(15.23)+7{,}80(15.24)+206{,}86(15.25)\\
&-75{,}14(23.15)+52{,}65(23.24)+133{,}98(23.25)\\
&\qquad\quad-111{,}49(23.27)\\
&+32{,}05(24.15)-62{,}63(24.23)+30{,}58(24.27)\\
&+49{,}16(25.15)-163{,}25(25.23)+114{,}09(25.27)\\
&-260{,}05(27.23)-2{,}71(27.24)+262{,}76(27.25).
\end{aligned}
\]

\par\bigskip
\begin{center}
$15.\ 23.\ 27.\ 26\ .\,.\,.\,.\,.\ 24;$ Dreiecke 34, 42, 44, 36.
\end{center}
\[
\begin{aligned}
0={}&-305{,}978+34{,}15(15.23)-283{,}83(15.24)+249{,}68(15.26)\\
\text{\scriptsize(vorher $-268$)}\quad&+6{,}24(23.15)-18{,}52(23.24)+12{,}28(23.27)\\
&+13{,}99(26.15)-16{,}19(26.24)+2{,}20(26.27)\\
&+23{,}59(27.23)-171{,}12(27.24)+147{,}53(27.26).
\end{aligned}
\]
Es findet sich, [wenn man beachtet, dass die in XI wie auch in der
folgenden Bedingungsgleichung XII vorkommende Verbesserung \((24.26)\) das
Gewicht \(\frac{1}{2}\) hat]
\[
34=-26{,}82,\quad42=+17{,}56,\quad44=-2{,}46,\quad36=+48{,}60,
\]
und die hienach ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{XI.}\quad0={}&-305{,}978+7{,}33(15.23)-208{,}41(15.24)+201{,}08(15.26)\\
&+33{,}06(23.15)-62{,}90(23.24)+29{,}84(23.27)\\
&-75{,}42(24.15)+44{,}38(24.23)+102{,}12\frac{(24.26)}{2}\\
&\qquad\quad-20{,}02(24.27)\\
&+62{,}59(26.15)-67{,}25(26.24)+4{,}66(26.27)\\
&+6{,}03(27.23)-151{,}10(27.24)+145{,}07(27.26).
\end{aligned}
\]

\newpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill311
\begin{center}
$23.\ 24.\ 26.\ 25\ .\,.\,.\,.\,.\ 27;$ Dreiecke 42, 44, 45, 43.
\end{center}
\[
\begin{aligned}
0={}&+10{,}719-12{,}28(23.24)+25{,}51(23.25)-13{,}23(23.27)\\
\text{\scriptsize(vorher $+39$)}\quad&-4{,}28(24.23)-0{,}79(24.26)+5{,}07(24.27)\\
&-28{,}90(25.23)+16{,}37(25.26)+12{,}53(25.27)\\
&-2{,}20(26.24)+5{,}83(26.25)-3{,}63(26.27).
\end{aligned}
\]
Es findet sich
\[
42=-5{,}14,\quad44=-3{,}53,\quad45=+5{,}92,\quad43=-17{,}05,
\]
und die hienach ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{XII.}\quad0={}&+10{,}719-7{,}14(23.24)+8{,}46(23.25)-1{,}32(23.27)\\
&-9{,}42(24.23)+5{,}48\frac{(24.26)}{2}+6{,}68(24.27)\\
&-11{,}85(25.23)+10{,}45(25.26)+1{,}40(25.27)\\
&-5{,}73(26.24)+11{,}75(26.25)-6{,}02(26.27)\\
&-11{,}91(27.23)-1{,}61(27.24)+11{,}13(27.25)\\
&\qquad\quad+2{,}39(27.26).
\end{aligned}
\]

\clearpage
\begin{center}
\textbf{[6.]}\par\medskip
[Normalgleichungen, die den Seitengleichungen entsprechen.]
\end{center}

[Die Bedingungsgleichungen des vorhergehenden Artikels hängen durch
gemeinschaftliche Verbesserungen wie folgt zusammen:
\begin{center}
\begin{tabular}{rcl}
I    & mit & keiner\\
II   & \guillemotright & III, VI\\
III  & \guillemotright & II, VI\\
IV   & \guillemotright & V, VI\\
V    & \guillemotright & IV, VI\\
VI   & \guillemotright & II, III, IV, V, VII, IX\\
VII  & \guillemotright & VI, VIII, IX, X, XI, XII\\
VIII & \guillemotright & VII, IX, X, XI, XII\\
IX   & \guillemotright & VI, VII, VIII, X, XI\\
X    & \guillemotright & VII, VIII, IX, XI, XII\\
XI   & \guillemotright & VII, VIII, IX, X, XII\\
XII  & \guillemotright & VII, VIII, X, XI.
\end{tabular}
\end{center}

\medskip
\noindent312\hfill\textbf{NACHLASS.}\par\medskip
Aus den 12 Bedingungsgleichungen aus den Seitenverhältnissen ergeben
sich für die Verbesserungen die folgenden Ausdrücke, wenn $A$, $B$,
$\ldots$, $M$ die Correlaten der Gleichungen I, II, $\ldots$, XII bedeuten:
\[
\begin{array}[t]{r@{\,=\,}r}
(7\mathpunct{.}8) & -17{,}12\,A\\
(7\mathpunct{.}9) & -67{,}82\,A\\
(7\mathpunct{.}10) & +84{,}94\,A\\
(8\mathpunct{.}7) & -1{,}32\,A\\
\multicolumn{2}{c}{\text{u. s. w.}}
\end{array}
\qquad
\begin{array}[t]{r@{\,=\,}r@{\;}r@{\;}r}
(10\mathpunct{.}12) & +138{,}58\,B & &\\
(10\mathpunct{.}13) & -153{,}41\,B & +8{,}89\,C &\\
(10\mathpunct{.}14) & \multicolumn{1}{c}{\ast} & -26{,}18\,C & +20{,}17\,F\\
(10\mathpunct{.}15) & +14{,}83\,B & +17{,}29\,C & -33{,}53\,F\\
(10\mathpunct{.}19) & \multicolumn{1}{c}{\ast} & \multicolumn{1}{c}{\ast} & +13{,}36\,F\\
\multicolumn{4}{c}{\text{u. s. w.}}
\end{array}
\]

Werden diese Werthe der Verbesserungen in die Bedingungsgleichungen
eingesetzt, so erhält man die Normalgleichungen:]

\begin{landscape}
\begingroup
\setlength{\arraycolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.45}
\[
\begin{array}{r@{\;}r*{7}{r}}
0={} & +49{,}229 & +25034{,}2\,A & & & & & &\\[1em]
0={} & -52{,}512 & +190599\,B & +8690{,}5\,C & \multicolumn{1}{c}{\ast} & \multicolumn{1}{c}{\ast} & -733{,}0\,F & &\\
0={} & -24{,}795 & +8690{,}5\,B & +4994{,}7\,C & \multicolumn{1}{c}{\ast} & \multicolumn{1}{c}{\ast} & -1759{,}42\,F & &\\
0={} & +244{,}621 & \multicolumn{1}{c}{\ast} & \multicolumn{1}{c}{\ast} & +319933\,D & -31493\,E & -20702{,}3\,F & &\\
0={} & -153{,}010 & \multicolumn{1}{c}{\ast} & \multicolumn{1}{c}{\ast} & -31493\,D & +14744{,}5\,E & -1250{,}04\,F & &\\
0={} & +51{,}578 & -733{,}0\,B & -1759{,}42\,C & -20702{,}3\,D & -1250{,}04\,E & +10026{,}51\,F & -327{,}22\,G & -1542{,}13\,I
\\[1.5em]
0={} & -76{,}113 & -327{,}22\,F & +122589\,G & +14267{,}2\,H & -8163{,}9\,I & -81824\,K & +4987{,}3\,L & -350{,}74\,M\\
0={} & +63{,}032 & \multicolumn{1}{c}{\ast} & +14267{,}2\,G & +38017\,H & -4255{,}8\,I & -15700\,K & -12305{,}1\,L & -477{,}81\,M\\
0={} & -25{,}870 & -1542{,}13\,F & -8163{,}9\,G & -4255{,}8\,H & +3438{,}56\,I & +7739{,}4\,K & -977{,}22\,L & \multicolumn{1}{c}{\ast}\\
0={} & +332{,}394 & \multicolumn{1}{c}{\ast} & -81824\,G & -15700\,H & +7739{,}4\,I & +312374\,K & -19289{,}1\,L & +9819{,}25\,M\\
0={} & -305{,}978 & \multicolumn{1}{c}{\ast} & +4987{,}3\,G & -12305{,}1\,H & -977{,}22\,I & -19289{,}1\,K & +160725\,L & +1292{,}98\,M\\
0={} & +10{,}719 & \multicolumn{1}{c}{\ast} & -350{,}74\,G & -477{,}81\,H & \multicolumn{1}{c}{\ast} & +9819{,}25\,K & +1292{,}98\,L & +1020{,}37\,M.
\end{array}
\]
\endgroup
\end{landscape}

\clearpage
\begin{center}
\textbf{[7.]}\par\medskip
[Die Verbesserungen.]
\end{center}

[Die 4-malige alternirende Ausgleichung in 2 Gruppen, indem zuerst
die Winkelgleichungen allein, dann die hiedurch geänderten Seitengleichungen
allein, darauf von neuem die verbesserten Winkelgleichungen u.\ s.\ f.\ im Betracht
gezogen wurden, hat die folgenden Verbesserungen geliefert:]

\medskip
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill313\par
\begin{center}
\small
\setlength{\arraycolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.04}
$\begin{array}[t]{r@{\,=\,}r}
(1\mathpunct{.}3)&-0^{\prime\prime}{,}225\\
(1\mathpunct{.}2)&+0{,}225\\[.55em]
(2\mathpunct{.}1)&-0{,}225\\
(2\mathpunct{.}3)&+0{,}267\\
(2\mathpunct{.}4)&-0{,}042\\[.55em]
(3\mathpunct{.}4)&+0{,}337\\
(3\mathpunct{.}2)&-0{,}267\\
(3\mathpunct{.}5)&-0{,}310\\
(3\mathpunct{.}1)&+0{,}225\\
(3\mathpunct{.}6)&+0{,}015\\[.55em]
(4\mathpunct{.}3)&-0{,}337\\
(4\mathpunct{.}8)&+0{,}073\\
(4\mathpunct{.}7)&-0{,}061\\
(4\mathpunct{.}5)&+0{,}283\\
(4\mathpunct{.}2)&+0{,}042\\[.55em]
(5\mathpunct{.}6)&-0{,}015\\
(5\mathpunct{.}3)&+0{,}310\\
(5\mathpunct{.}4)&-0{,}283\\
(5\mathpunct{.}7)&-0{,}012\\[.55em]
(6\mathpunct{.}3)&-0{,}015\\
(6\mathpunct{.}5)&+0{,}015\\[.55em]
(7\mathpunct{.}4)&+0{,}061\\
(7\mathpunct{.}8)&+0{,}183\\
(7\mathpunct{.}10)&-0{,}395\\
(7\mathpunct{.}9)&+0{,}139\\
(7\mathpunct{.}5)&+0{,}012\\[.55em]
(8\mathpunct{.}10)&+0{,}176\\
(8\mathpunct{.}9)&+0{,}044\\
(8\mathpunct{.}7)&-0{,}146\\
(8\mathpunct{.}4)&-0{,}073\\[.55em]
(9\mathpunct{.}8)&-0{,}160\\
(9\mathpunct{.}10)&+0{,}212\\
(9\mathpunct{.}11)&-0{,}122\\
(9\mathpunct{.}7)&+0{,}070
\end{array}\quad
\begin{array}[t]{r@{\,=\,}r}
(10\mathpunct{.}8)&-0^{\prime\prime}{,}051\\
(10\mathpunct{.}19)&-1{,}046\\
(10\mathpunct{.}15)&+0{,}214\\
(10\mathpunct{.}14)&+0{,}542\\
(10\mathpunct{.}13)&-0{,}210\\
(10\mathpunct{.}12)&+0{,}321\\
(10\mathpunct{.}11)&+0{,}301\\
(10\mathpunct{.}9)&-0{,}140\\
(10\mathpunct{.}7)&+0{,}069\\[.55em]
(11\mathpunct{.}9)&+0{,}122\\
(11\mathpunct{.}10)&-0{,}301\\
(11\mathpunct{.}12)&+0{,}179\\[.55em]
(12\mathpunct{.}11)&-0{,}179\\
(12\mathpunct{.}10)&-0{,}312\\
(12\mathpunct{.}13)&+0{,}113\\
(12\mathpunct{.}15)&+0{,}378\\[.55em]
(13\mathpunct{.}10)&+0{,}295\\
(13\mathpunct{.}15)&-0{,}304\\
(13\mathpunct{.}14)&+0{,}125\\
(13\mathpunct{.}12)&-0{,}117\\[.55em]
(14\mathpunct{.}13)&+0{,}046\\
(14\mathpunct{.}10)&-0{,}806\\
(14\mathpunct{.}15)&+0{,}237\\
(14\mathpunct{.}16)&+0{,}525\\[.55em]
(15\mathpunct{.}10)&-0{,}020\\
(15\mathpunct{.}19)&-0{,}136\\
(15\mathpunct{.}26)&-0{,}401\\
(15\mathpunct{.}24)&-0{,}180\\
(15\mathpunct{.}22)&+0{,}399\\
(15\mathpunct{.}23)&+0{,}093\\
(15\mathpunct{.}25)&-0{,}320\\
(15\mathpunct{.}20)&+0{,}625\\
(15\mathpunct{.}21)&+0{,}318\\
(15\mathpunct{.}18)&+0{,}108\\
(15\mathpunct{.}17)&+0{,}304\\
(15\mathpunct{.}16)&-0{,}301\\
(15\mathpunct{.}14)&-0{,}131
\end{array}\quad
\begin{array}[t]{r@{\,=\,}r}
(15\mathpunct{.}12)&-0^{\prime\prime}{,}361\\
(15\mathpunct{.}13)&+0{,}001\\[.55em]
(16\mathpunct{.}14)&-0{,}528\\
(16\mathpunct{.}15)&+0{,}359\\
(16\mathpunct{.}21)&+0{,}548\\
(16\mathpunct{.}17)&-0{,}379\\[.55em]
(17\mathpunct{.}16)&+0{,}386\\
(17\mathpunct{.}15)&+0{,}225\\
(17\mathpunct{.}21)&-0{,}620\\
(17\mathpunct{.}18)&+0{,}008\\[.55em]
(18\mathpunct{.}17)&+0{,}338\\
(18\mathpunct{.}15)&-0{,}958\\
(18\mathpunct{.}21)&+0{,}620\\[.55em]
(19\mathpunct{.}22)&-0{,}207\\
(19\mathpunct{.}20)&-1{,}176\\
(19\mathpunct{.}15)&+0{,}346\\
(19\mathpunct{.}10)&+1{,}037\\[.55em]
(20\mathpunct{.}23)&+0{,}118\\
(20\mathpunct{.}25)&+0{,}448\\
(20\mathpunct{.}21)&-0{,}954\\
(20\mathpunct{.}15)&-0{,}242\\
(20\mathpunct{.}19)&+0{,}630\\[.55em]
(21\mathpunct{.}15)&+0{,}148\\
(21\mathpunct{.}20)&+0{,}946\\
(21\mathpunct{.}18)&+0{,}140\\
(21\mathpunct{.}17)&-0{,}496\\
(21\mathpunct{.}16)&-0{,}738\\[.55em]
(22\mathpunct{.}24)&-0{,}256\\
(22\mathpunct{.}23)&+0{,}152\\
(22\mathpunct{.}15)&-0{,}317\\
(22\mathpunct{.}19)&+0{,}421\\[.55em]
(23\mathpunct{.}27)&+0{,}479\\
(23\mathpunct{.}25)&-0{,}462\\
(23\mathpunct{.}20)&-0{,}048
\end{array}\quad
\begin{array}[t]{r@{\,=\,}r}
(23\mathpunct{.}15)&-0^{\prime\prime}{,}182\\
(23\mathpunct{.}22)&+0{,}013\\
(23\mathpunct{.}24)&+0{,}201\\[.55em]
(24\mathpunct{.}26)&-0{,}472\\
(24\mathpunct{.}27)&+0{,}500\\
(24\mathpunct{.}23)&-0{,}183\\
(24\mathpunct{.}22)&+0{,}282\\
(24\mathpunct{.}15)&-0{,}482\\[.55em]
(25\mathpunct{.}26)&+0{,}260\\
(25\mathpunct{.}23)&+0{,}523\\
(25\mathpunct{.}27)&-0{,}960\\
(25\mathpunct{.}28)&+0{,}648\\
(25\mathpunct{.}20)&-0{,}318\\
(25\mathpunct{.}15)&-0{,}153\\[.55em]
(26\mathpunct{.}27)&-0{,}676\\
(26\mathpunct{.}25)&-0{,}353\\
(26\mathpunct{.}24)&+0{,}097\\
(26\mathpunct{.}15)&+0{,}934\\[.55em]
(27\mathpunct{.}29)&-0{,}547\\
(27\mathpunct{.}28)&-0{,}100\\
(27\mathpunct{.}25)&+0{,}484\\
(27\mathpunct{.}23)&+0{,}068\\
(27\mathpunct{.}24)&-0{,}898\\
(27\mathpunct{.}26)&+0{,}993\\[.55em]
(28\mathpunct{.}27)&+0{,}101\\
(28\mathpunct{.}29)&-0{,}310\\
(28\mathpunct{.}30)&+0{,}857\\
(28\mathpunct{.}25)&-0{,}648\\[.55em]
(29\mathpunct{.}31)&-1{,}373\\
(29\mathpunct{.}30)&+0{,}516\\
(29\mathpunct{.}28)&+0{,}310\\
(29\mathpunct{.}27)&+0{,}547\\[.55em]
(30\mathpunct{.}31)&+0{,}570\\
(30\mathpunct{.}32)&+0{,}803\\
(30\mathpunct{.}28)&-0{,}857
\end{array}$
\end{center}
\noindent\footnotesize IX.\hfill40\normalsize

\newpage
\noindent314\hfill\textbf{NACHLASS.}\par\medskip
\begin{center}
\small
\setlength{\arraycolsep}{1.5pt}
$\begin{array}[t]{r@{\,=\,}r}
(30\mathpunct{.}29)&-0^{\prime\prime}{,}516
\end{array}\quad
\begin{array}[t]{r@{\,=\,}r}
(31\mathpunct{.}33)&-0^{\prime\prime}{,}261\\
(31\mathpunct{.}32)&-0{,}542\\
(31\mathpunct{.}30)&-0{,}570\\
(31\mathpunct{.}29)&+1{,}373
\end{array}\quad
\begin{array}[t]{r@{\,=\,}r}
(32\mathpunct{.}31)&+0^{\prime\prime}{,}542\\
(32\mathpunct{.}33)&+0{,}261\\
(32\mathpunct{.}30)&-0{,}803
\end{array}\quad
\begin{array}[t]{r@{\,=\,}r}
(33\mathpunct{.}32)&-0^{\prime\prime}{,}261\\
(33\mathpunct{.}31)&+0{,}261.
\end{array}$
\end{center}

[Für jede Station ist die Summe der Verbesserungen Null; bei der Station
24 ist jedoch zu beachten, dass die Richtungsverbesserung $(24\mathpunct{.}26)$
das Gewicht $\frac{1}{4}$ hat.

Der mittlere Fehler einer Richtung wird hienach]
\[
\mathop{\vcenter{\hbox{\Large$\surd$}}}\nolimits\frac{31{,}332385}{55}
=\pm0^{\prime\prime}{,}7548.
\]

[Bildet man aus den Richtungsverbesserungen die Winkelverbesserungen,
und corrigirt mit diesen die beobachteten Winkelwerthe des Art.\ 3, so erhält
man die in der folgenden Tabelle zusammengestellten ausgeglichenen Dreieckswinkel.]

\clearpage
\begin{center}\textbf{[8.]}\par\medskip
\textbf{Ausgleichungswerthe.}\end{center}
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.02}
\end{center}

[Der Anschluss an die Seite 21 (Hamburg)---Hohenhorn, deren Logarithmus
$4{,}431\,0013$ ist, wird durch die folgenden Dreiecke hergestellt.]

\begin{center}\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.04}
%
\end{center}

\clearpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill317
\begin{center}\textbf{[9.]}\par\medskip
\textbf{[Die Azimuthe der Seiten des sphäroidischen und des ebenen Dreieckssystems.]}\end{center}
\begin{center}\footnotesize\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.05}
%
\end{center}
\clearpage
\noindent318\hfill\textbf{NACHLASS UND BRIEFWECHSEL.}
\begin{center}\footnotesize\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.05}
%
\end{center}

[Zur Orientirung des Dreiecksnetzes diente das Azimuth der Seite Göttingen,
Sternwarte (Theodolithplatz von 1823)---Nördliches Meridianzeichen.]
\begin{center}\rule{.23\linewidth}{.35pt}\end{center}

\clearpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill319
\begin{center}\textbf{[10.]}\par\medskip
\textbf{[Briefwechsel zur Netzausgleichung.]}\end{center}

\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 2. November 1823.\end{center}

.\ .\ .\ .\ .\ .\ Ich habe nunmehro die mühsame Ausgleichung meiner sämmtlichen
Messungen von 1821---1823, so weit sie die Hauptdreiecke betrifft,
vollendet, so dass nun nicht nur die Summen der Winkel der einzelnen Dreiecke,
sondern auch die Verhältnisse der Seiten in den gekreuzten Vierecken
und Fünfecken genau zu einander passen, und zwar nach den strengen Principien
der Wahrscheinlichkeitsrechnung sine ira et studio, und ohne alle
Willkürlichkeit. Es scheint nicht, dass man das letztere von den Messungen
anderer Geodäten sagen könne. Im ganzen Systeme sind 76 Richtungen, d.\ i.\
38 jede hinwärts und herwärts. Bei \textls[120]{keiner} von ihnen hat die Ausgleichung
$1^{\prime\prime}$ betragen; die grösste ist $0^{\prime\prime}{,}813$ bei der Richtung von Nindorf nach Hamburg,
wo das Pointiren auf den Michaelisthurm bei der heerrauchartigen Atmosphäre
und der Phasenstörung immer sehr schwierig war; die nächst grösste
ist $0^{\prime\prime}{,}788$ bei der Richtung von Lüneburg nach Wilsede, wo zwar der Zielpunkt
Heliotroplicht, aber die Aufstellung auf einem hölzernen Stativ in der
Laterne des Thurmes gewiss nicht von der Solidität war, wie auf Steinpostamenten,
und das Gewicht des Beobachters nach seiner verschiedenen
Stellung Einfluss auf das Instrument gehabt haben mag. Der \textls[120]{mittlere}
Fehler aller Richtungen, so verstanden wie in meiner Theoria Combinationis,
ist $0^{\prime\prime}{,}486$.

Es bilden sich in dem ganzen System 26 Dreiecke, in denen ich alle
Winkel gemessen habe. Der grösste Fehler der Summe der Winkel ist jetzt
$2^{\prime\prime}{,}175$ bei dem Dreieck Nindorf-Hamburg-Timpenberg, wo die Richtung von
Nindorf nach Hamburg vorzüglich Schuld haben mag. Der nächst grösste Fehler
ist, wie schon oben erwähnt, bei dem Dreiecke Brocken-Hohehagen-Hils; er
beträgt $1^{\prime\prime}{,}806$, und die Richtung vom Hils zum Brocken wird nun noch vorzüglich
Schuld sein.
\par\medskip
.\ .\ .\ .\ .\ .

\clearpage
\noindent320\hfill\textbf{BRIEFWECHSEL.}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Zeven, 6. Julius 1824.\end{center}

\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont\textsuperscript{*})}}
\makeatother
.\ .\ .\ .\ .\ .\ Die neuen Messungen vom Jahr 1823 [haben] einige obwohl
sehr kleine Modificationen in dem ganzen System hervorgebracht\footnote{Auch ist in meiner jetzigen Rechnung \textsc{Walbecks} Abplattung \textls[120]{genau} zum Grunde gelegt, während bei der vorigen, wie Sie wissen, durch Versehen eine obwohl äusserst kleine Differenz statthatte.}.
\par\medskip
.\ .\ .\ .\ .\ .
\endgroup

\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 14. Mai 1826.\end{center}

.\ .\ .\ .\ .\ .\ Ich bin eine beträchtliche Zeit mit der Ausgleichung meines
Winkelsystems beschäftigt gewesen, eine, weil ich alle Willkür ausschliessen
wollte, sehr beschwerliche Arbeit, da dabei alles unter einander zusammenhängt,
und gewissermaassen die Messungen in Jever auf die in Göttingen
reagiren. Es hat vielleicht noch niemals jemand eine so complicirte Elimination
ausgeführt, wo 55 Gleichungen ebenso viele unbekannte Grössen involvirten.
Heute bin ich damit fertig geworden, so dass nun alle 150 Richtungen,
die das System enthält, so ausgeglichen sind, mit den möglich kleinsten
Änderungen, dass sie genau mit einander harmoniren. Es sind unter den
150 fünf, die über $1^{\prime\prime}$ haben geändert werden müssen (die grössten $1^{\prime\prime}{,}373$,
nemlich Garlste-Varel und Varel-Garlste), und der sogenannte mittlere Richtungsfehler
wird $0^{\prime\prime}{,}755$, viel grösser, als nach der schönen Übereinstimmung
der Messungen auf jeder Station unter sich, zulässig ist, so dass ich das
Dasein der Lateral-Refraction in den flachen Gegenden gar nicht bezweifeln
kann; in den höhern Gegenden sind die Ausgleichungen immer viel kleiner. ---

Es war eine langweilige Arbeit, alle Messungen erst genau vorzubereiten,
da ich nichts vernachlässigen wollte, und die kleinen Reductionen der Consequenz
wegen doch überall zugezogen werden sollten. \textsc{Bessel} hat, so viel ich
weiss, zuerst öffentlich von derjenigen gesprochen, die daher rührt, dass der
Winkel der kürzesten Linie von dem Winkel der Verticalebene differirt; allein
er hat dabei bloss die Punkte als auf der Oberfläche des Sphäroids betrachtet:
\clearpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill321\par\medskip
\noindent meistens beträgt diese Reduction nur ein Paar Tausendtheile einer Secunde;
wollte ich sie aber einmal zuziehen, so durfte ich eine andere nicht übergehen,
die gewöhnlich viel grösser (obgleich auch noch unbedeutend) ist, und
daher rührt, dass die Punkte, die in Einer Verticallinie liegen, nicht in Einer
Verticalebene erscheinen, so dass eine von der Höhe abhängige Reduction
hervorgeht. Diese hat immer das entgegengesetzte Zeichen von \textsc{Bessels} Correction
und ist schon bei mässigen Höhen immer grösser, oft 4-mal, 8-mal
so gross, so dass jene immer destruirt und weit überflügelt wird. Der grösste
Betrag in meinem System ist von Lichtenberg zum Brocken, wo er $-0^{\prime\prime}{,}041$
ausmacht. --- Die genaue Berechnung der 51 Dreiecke selbst wird jetzt ein
leichtes Spiel sein.
\par\medskip
.\ .\ .\ .\ .\ .

Ich habe mich heute noch etwas in dem System der \textsc{Krayenhoff}schen
Dreiecke im Innern von Holland umgesehen. Ich sehe immer mehr, wie
wenig ich Ursache habe, mich über meinen grössten Richtungsfehler von $1^{\prime\prime}{,}4$
zu beunruhigen. Wenn man \textsc{Krayenhoffs} Messungen oberflächlich prüft, d.\ i.\
die Summen der 3 Dreieckswinkel und den Gyrus horizontis, so findet man
überall so schöne Übereinstimmung, dass man verleitet wird, diesen Messungen
eine Genauigkeit beizulegen, von der sie doch \textls[120]{sehr} weit entfernt sind. Nichts
ist dazu zweckmässiger als die Verbindungen von mehr als 3 Punkten, die
verknüpfte Dreiecke geben. Hier findet man häufig viel grössere Differenzen.
\begin{center}
\begin{tikzpicture}[x=1.3cm,y=1.3cm,line width=.45pt,font=\small\itshape]
\coordinate (H) at (0,1.30);
\coordinate (B) at (1.97,2.91);
\coordinate (D) at (3.33,2.27);
\coordinate (R) at (3.73,.33);
\coordinate (S) at (1.48,0);
\coordinate (L) at (2.24,1.28);
\draw (H)--(B)--(D)--(R)--(S)--cycle;
\draw (L)--(H) (L)--(B) (L)--(D) (L)--(R) (L)--(S);
\foreach \p in {H,B,D,R,S,L}{\draw[fill=white] (\p) circle[radius=1.6pt];}
\node[above=2pt] at (B) {Ballum};
\node[right=2pt] at (D) {Dockum};
\node[right=2pt] at (R) {Drachten};
\node[below left=1pt] at (S) {Sneek};
\node[below left=1pt] at (H) {Harlingen};
\node[anchor=east,xshift=-.18cm,yshift=.25cm] at (L) {Leeuwarden};
\end{tikzpicture}
\end{center}
\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont[\textsuperscript{*})]}}
\GaussNewcommand{\@makefntext}[1]{\parindent1em\noindent\hbox to1.8em{\hss[\textsuperscript{*})\ }#1]}
\makeatother
\noindent Z.\ B.\ das System von 6 Punkten\footnote{Vergl. Band IV, S.\ 82/87.} gibt den Gyrus horizontis von Leeuwarden
vortrefflich, auf $2^{\prime\prime}{,}197$ genau; die Summen der Winkel in den 5 Dreiecken
fehlen resp.
\[
\begin{array}{r}
1^{\prime\prime}{,}432\\
0{,}714\\
0{,}759\\
2{,}842\\
2{,}590,
\end{array}
\]
\endgroup
\makeatletter
\def\ps@gaussIXfortyone{\def\@oddhead{}\def\@evenhead{}\def\@oddfoot{\small IX.\hfil41}\let\@evenfoot\@oddfoot}
\makeatother
\thispagestyle{gaussIXfortyone}
\clearpage
\noindent322\hfill\textbf{BRIEFWECHSEL.}\par\medskip
\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont\textsuperscript{*})}}
\makeatother
\noindent also auch erträglich. Aber wenn man die Seitenverhältnisse prüft, so findet
man, dass die Messungen sich nicht vereinigen lassen, ohne an den 10 Winkeln
in der Peripherie viel grössere Änderungen zu machen; nach der Methode
der kleinsten Quadrate müsste man sie um $3^{\prime\prime}{,}8$, $3^{\prime\prime}{,}6$, $3^{\prime\prime}{,}6$, $3^{\prime\prime}{,}3$, $3^{\prime\prime}{,}0$, $2^{\prime\prime}{,}7$, $2^{\prime\prime}{,}7$,
$1^{\prime\prime}{,}9$, $1^{\prime\prime}{,}1$, $0^{\prime\prime}{,}8$ ändern; wollte man die Änderungen so klein wie möglich haben,
so müsste man sie alle 10 gleich und jede $=3^{\prime\prime}$ setzen\footnote{\textsc{Krayenhoffs} eigene Ausgleichung, die aber nicht klar aufgestellt ist, sondern erst herausgesucht werden muss, enthält hier zum Theil noch viel grössere Änderungen z.\ B.\ von $6^{\prime\prime}{,}253$ an dem einen Winkel in Drachten, $5^{\prime\prime}{,}530$ an einem Winkel in Dockum, etc.}. Man sieht also,
dass bei solchen Messungen die Summe der 3 Dreieckswinkel oft über $10^{\prime\prime}$
fehlen müsste. Davon sind die aufgestellten Zahlen aber weit entfernt, und
also [ist] gewiss, dass wenigstens immer nur so \textls[120]{ausgesucht} ist, dass \textls[120]{diese}
Prüfung harmonirt, wodurch aber offenbar oft geschehen muss, dass die
Winkel eher verdorben als verbessert werden, und ein ganz falscher Maassstab
für ihre Genauigkeit hervorgeht. Um die Genauigkeit von Messungen
gehörig würdigen zu können, darf nichts willkürlich ausgeschlossen werden.
Die leichten Prüfungen durch die Summen der 3 Dreieckswinkel und den
Gyrus horizontis sind wohl gar zu verführerisch, wenn auch nicht gerade zu
verfälschen, doch zum Wählen und Ausschliessen, was nicht viel besser ist.
Leider bieten andere Messungen, wie die von \textsc{Delambre}, sonst fast gar keine
Prüfungen dar, als die erwähnten, sonst möchte man wohl oft ähnliche
Discordanzen finden.

Bei meinem System habe ich die Satisfaction gehabt, dass die Prüfungen
der einen und der andern Art Differenzen geben, die ganz von einerlei Ordnung
sind. Dass die Seitenrefractionen so grosse Wirkungen geben, wie die
Disharmonien, die sich bei \textsc{Krayenhoffs} Dreiecken zeigen, ist mir doch bedenklich,
da seine Seiten immer so klein sind, seine Stationen hoch in der
Luft, und Holland auch wohl viel weniger von Holz coupirt, wie mein nördliches
Terrain, so dass bei ihm das Licht wohl selten oder nie so knapp an
Hindernissen wegstrich, wie so sehr oft in dem letztern. Ich möchte also die
Anomalien eher den Messungen selbst zuschreiben.
\endgroup

\clearpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill323
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 2. Mai 1837.\end{center}

.\ .\ .\ .\ .\ .\ Was die Berechnung der geodätischen Messungen betrifft, so
habe ich zwar die Elimination bei meinen eigenen Hauptdreiecken von Göttingen
bis Jever, gegen 40 Dreiecke zwischen 33 Punkten, ganz vollständig und
nach aller Strenge ausgeführt. Es blieb dies aber damals eine sehr beschwerliche
langwierige Arbeit trotz der Kunstgriffe, die ich dabei freilich angewandt
habe. Allein diese Ihnen genügend zu erklären, würde ein kleines Buch, und
um dieses auszuarbeiten, erst ein Wiederhineinstudiren von meiner Seite nöthig
sein, woran ich jetzt gar nicht denken kann.

\begingroup
\def\letterfourstars{*}
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont[\textsuperscript{\letterfourstars})]}}
\GaussNewcommand{\@makefntext}[1]{\parindent1em\noindent\hbox to2em{\hss[\textsuperscript{\letterfourstars})\ }#1]}
\makeatother
Bei den später von meinem Sohn, \textsc{Hartmann} und \textsc{Müller} ausgeführten
Dreiecken, in Westphalen, Lüneburgschen, Harz und Wesergegend, sowie
den vorjährigen, habe ich von der äussersten Strenge etwas nachgelassen, und
es so gemacht, dass ich
\begin{list}{}{\setlength{\leftmargin}{2.4em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{.3em}\setlength{\topsep}{.3em}}
\item[1)] die Winkelbedingungen \textls[120]{allein} in Betracht zog und danach scharf ausglich. Dann
\item[2)] zu diesen ausgeglichenen Zahlen die neue Ausgleichung suchte, welche
die Seitenverhältnisse erfordern\footnote{Vergl. S.\ 253.}.
\end{list}
\def\letterfourstars{**}
\par\noindent\hspace*{\parindent}Will man sich die Mühe geben, dies Verfahren alternirend wiederholt
anzuwenden, bis man zu stehenden Resultaten kommt, was ich bereits im
Supplementum etc.\ p.\ 28\footnote{Band IV, S.\ 77/79.} anempfohlen habe, so gelangt man, wie dort
bewiesen ist, \textls[120]{genau} zu denselben Resultaten, als wenn man alle Bedingungen
auf Einmal berücksichtigte.
\par\medskip
.\ .\ .\ .\ .\ .
\endgroup

\bigskip
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 5. Junius 1838.\end{center}

Nach einem Theorem, wovon ich nicht bestimmt weiss, ob ich es Ihnen
früher schon mitgetheilt habe, muss man, wenn in einem Dreieckssystem $p$
Punkte durch $l$ Linien verbunden sind, gleichviel ob die Richtungen der letztern
bloss einseitig oder hin und zurück festgelegt sind, ausser den Bedin-\par
\makeatletter
\def\ps@gaussIXfortyonestar{\def\@oddhead{}\def\@evenhead{}\def\@oddfoot{\hfil41\textsuperscript{*}\hspace{2em}}\let\@evenfoot\@oddfoot}
\makeatother
\thispagestyle{gaussIXfortyonestar}
\clearpage
\noindent324\hfill\textbf{BRIEFWECHSEL.}\par\medskip
\noindent gungsgleichungen der (ersten und) zweiten Klasse [den Horizontabschlüssen
und den Winkelgleichungen] noch $l-2p+3$ von einander unabhängige Bedingungsgleichungen
erhalten. \textls[120]{Weder mehr noch weniger.} Es kann sich
zwar fügen, dass diese nicht alle in die Form der dritten Klasse [der Seitengleichungen]
gebracht werden können, z.\ B.\ bei einem Dreieckskranze.
\begin{center}
\begin{tikzpicture}[x=.58cm,y=.58cm,line width=.65pt,line cap=round,line join=round]
\coordinate (A) at (1.05,5.3);
\coordinate (B) at (5.45,5.25);
\coordinate (C) at (5.35,0.1);
\coordinate (D) at (0,0.45);
\coordinate (E) at (1.68,3.85);
\coordinate (F) at (4.25,4.02);
\coordinate (G) at (4.75,1.45);
\coordinate (H) at (1.55,1.52);
\draw (A)--(B)--(C)--(D)--cycle;
\draw (E)--(F)--(G)--(H)--cycle;
\draw (A)--(E) (A)--(F) (B)--(F) (B)--(G)
      (C)--(G) (C)--(H) (D)--(H) (D)--(E);
\end{tikzpicture}
\end{center}

Allein ich nehme auf diese Ausnahme keine Rücksicht, da sie bei Ihrem
System unnöthig ist.

Ich zähle nun
\[
\begin{aligned}
p&=24\ \text{Punkte}\\
l&=66,\ \text{nemlich }\begin{aligned}[t]22\ &\text{einseitige Richtungen,}\\44\ &\text{conjugirte Richtungen,}\end{aligned}
\end{aligned}
\]
so dass 21 Bedingungsgleichungen quaestionis da sein müssen, und so viele
haben Sie wirklich. Die Unabhängigkeit kann man prüfen, wenn man die $p$
schicklich ordnet, wobei ich von der Ordnung Ihrer Zahlen 1 .\ .\ .\ .\ 112 zum
Theil habe abgehen müssen, und das nemliche Theorem wiederholt anwendet,
indem man $p$ successive vollständig werden lässt. Auch diese Prüfung haben
Ihre 21 Gleichungen bestanden. In \textls[120]{Ihren} Zahlen ist einige Confusion; 24
und 61 fehlen, so dass zusammen (wie oben $22+2\mathbin{.}44)=110$ Richtungen herauskommen,
und 112 steht am unrechten Platze.

Nach dieser Prüfung zweifle ich nicht, dass Sie Ihre 21 Gleichungen
dreist serviren können.

Habe ich übrigens recht gezählt, so müssen Sie 24 Bedingungsgleichungen
der $2^{\mathrm{ten}}$ Klasse haben.

Nur auf einen Umstand bei der Ausführung muss ich Sie noch aufmerksam
machen. Habe ich es vielleicht schon früher gethan, so entschuldigen
Sie meine Vergessenheit mit der guten Absicht.

Sie weichen in der Aufstellung Ihrer Tableaus darin von meiner Form
ab, dass Sie alle Richtungen von \textls[120]{einer derselben} an zählen, während ich
von einer gewissermaassen willkürlichen, richtiger von einer dem System\par
\clearpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill325\par\medskip
\noindent fremden, an zähle. Sie dürfen daher bei der Ausführung nicht vergessen,
dass sämmtliche Richtungen gleich zuverlässig, oder richtiger, gleich unzuverlässig
sind, und dass Sie also Ihr jedesmaliges 0 mit unter die Correctionsbedürftigen
setzen müssen. Der Erfolg wird übrigens immer der sein, dass
die Summe aller Correctionen an Einem Standpunkt $=0$ wird.

\begingroup
\def\letterfivestars{*}
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont[\textsuperscript{\letterfivestars})]}}
\GaussNewcommand{\@makefntext}[1]{\parindent1em\noindent\hbox to2.4em{\hss[\textsuperscript{\letterfivestars})\ }#1]}
\makeatother
Ich bewundere aber Ihre Intrepidität, eine so grosse Eliminationsarbeit
zu übernehmen. Ich würde einen gleichen Muth nicht gehabt haben. Bei
meinen 33 Punkten war die Anzahl der Bedingungsgleichungen $3^{\mathrm{ter}}$ Klasse
[der Seitengleichungen] viel kleiner (ich glaube 7)\footnote{Es sind deren 12.}; das Eliminiren, indem
man zuerst nur die der $2^{\mathrm{ten}}$ Klasse [der Winkelgleichungen] berücksichtigt, war
trotz der grossen Zahl auf indirectem Wege leicht und Fehler der Rechnung
unmöglich, und der Umstand, dass sämmtliche Richtungen hin und zurück
gemessen waren, verstattete sehr erleichternde Modificationen und ein schnelles
Hingelangen zu stehenden Resultaten. Ich fürchte, dass letzteres bei Ihnen in
viel geringerm Grade stattfinden wird\def\letterfivestars{**}\footnote{Vergl. S.\ 250/251.}. Wollen Sie aber einmal den Zweck,
so gibt es kein Mittel als Aufmerksamkeit und Geduld.

Hätte ich selbst diese Rechnungen zu führen gehabt, so würde ich die
drei Plätze, wo nicht gemessen ist, gar nicht in das System aufgenommen
haben, nicht weil ich es missbillige, sondern weil ich die grosse Arbeit gescheut
haben würde. Würden alle nur einseitig beobachteten Richtungen ausgeschlossen,
so würde die Compensation des Systems sehr leicht sein, aber
freilich gewinnt bei Ihrer Unternehmung die Sicherheit durch vollständige
Berücksichtigung sehr bedeutend. .\ .\ .\ .\ .\ .

Das Arrangement bei den Vierecken ist übrigens an sich willkürlich,
und nur um die Willkür abzuschneiden, befolge ich die von Ihnen citirte
Regel\def\letterfivestars{***}\footnote{Vergl. den Brief an \textsc{Gerling} vom 11. Februar 1824, S.\ 249. \textsc{Gerling} hatte in Bezug darauf
(am 2. Juni 1838) geschrieben: »Ich habe mir von dem Grunde der Regel bis jetzt keine andere Rechenschaft
geben können, als dass auf diese Weise verhältnissmässig die grössten Coefficienten zum Vorschein
kommen.«}, die weiter keinen Vorzug hat, als den von Ihnen richtig errathenen.
\endgroup

\clearpage
\noindent326\hfill\textbf{BRIEFWECHSEL.\quad ZUR NETZAUSGLEICHUNG.}
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 14. November 1838.\end{center}

.\ .\ .\ .\ .\ .\ Rücksichtlich der Formeln für die Anzahl der Bedingungsgleichungen
habe ich gar nichts gegen die Bekanntmachung. Allein es ist mir
\textls[120]{jetzt} unmöglich, die Ausnahmsfälle auf eine präcise und erschöpfende Art
zu bezeichnen, und ich weiss auch nicht, ob dies überhaupt \textls[120]{möglich} sein
wird, ohne tiefer eingreifende Entwickelungen damit zu verbinden. S[ine] m[editatione]
dürfte es zureichen zu sagen, dass wenn in einem System von $p$
Punkten, zwischen denen es $l$ Verbindungslinien gibt, die Richtung jeder Verbindungslinie
an \textls[120]{beiden} Endpunkten gemessen, d.\ i.\ an eine andere Richtungslinie
des Systems geknüpft ist, es

$l-p+1$ von einander unabhängige Bedingungsgleichungen aus blossen
Winkelsummen und ausserdem noch

$l-2p+3$ \textls[120]{andere} Bedingungsgleichungen geben muss, die in den
\textls[120]{gewöhnlichsten} Fällen sämmtlich unter die Kategorie der in dem Supplem.
Theor.\ p.\ 31 unter III[\textsuperscript{*})] angeführten fallen.
\par\medskip
\noindent\rule{.24\textwidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{1.5em}[\textsuperscript{*}) Band IV, S.\ 81.]\par}
\vspace{2em}
\begin{center}\rule{.18\textwidth}{.4pt}\end{center}

\clearpage
\noindent\textbf{BEMERKUNGEN. ZUR NETZAUSGLEICHUNG.}\hfill327

\begin{center}\textbf{BEMERKUNGEN.}\end{center}

\par\noindent\hspace*{\parindent}Von der Netzausgleichung ist nur eine Anzahl loser, nicht numerirter Blätter vorhanden.
Eine vollständige in alle Einzelheiten gehende Wiederherstellung an der Hand derselben
--- wenn sie überhaupt möglich ist --- würde mit umständlichen Rechnungen verknüpft sein.

\par\noindent\hspace*{\parindent}Direct entnommen sind diesen Blättern Art.~[2], die Normalgleichungen des Art.~[4],
die Seitengleichungen im Art.~[5] und die Tabelle unter [9], der nur die Bezeichnungen
der Columnen zugefügt sind; nach ihnen zusammengestellt sind Art.~[3], die Tabellen
der Art.~[7] und [8], sowie die Normalgleichungen des Art.~[6]. Die Notiz [1] ist
einem Beobachtungs- und Rechnungsheft zur hannoverschen Gradmessung aus dem Jahre 1825 entnommen.

\par\noindent\hspace*{\parindent}Der Gang des \textsc{Gauss}schen Ausgleichungsverfahrens ist folgender.
Nachdem aus den Winkelgleichungen, der Methode der kleinsten Quadrate entsprechend,
die Normalgleichungen, S.~303 und 304, hergestellt waren, hat \textsc{Gauss} diese
(auf indirectem Wege, vergl.~S.~325) aufgelöst und daraus die Verbesserungen berechnet,
die die Dreieckswinkelgleichungen \textls[120]{allein} erfüllen.
Mit den erstmalig verbesserten Winkelwerthen wurden die 12 Seitengleichungen
in der \textsc{Gauss} eigenthümlichen Weise aufgestellt, S.~304---311.
Durch die modificirte Seitengleichung erreicht \textsc{Gauss}, dass, wenn sie nicht
mit einer andern zusammen hängt, immer nur die Winkelsummen der angrenzenden,
nicht aber die der innern Dreiecke der Figur, auf die sich die Seitengleichung bezieht,
durch die Ausgleichung beeinflusst werden; vergl.~den Brief an \textsc{Gerling}
vom 19.~Januar 1840, S.~253. Aus den umgeformten Seitengleichungen wurden die
12 Normalgleichungen, S.~312, hergeleitet, durch deren Auflösung neue Werthe
der Verbesserungen der Richtungen erhalten werden, welche die Seitengleichungen
\textls[120]{allein} erfüllen. Nach dieser ersten Ausgleichung werden wieder
die neu entstandenen Widersprüche der Dreiecke ausgeglichen, mit den gefundenen
Verbesserungen von neuem die Seitengleichungen und die zugehörigen Normalgleichungen
aufgestellt, die sich jetzt von den vorigen nur in den constanten Gliedern unterscheiden.
Durch ihre Auflösung ergeben sich wieder neue Werthe der Richtungsverbesserungen.
In dieser Weise hat \textsc{Gauss} die Ausgleichung noch zweimal wiederholt.
Dies Verfahren führt, wie im Supplementum theor.~comb.~observ.~Art.~19 gezeigt ist,
zu denselben Werthen, wie die Ausgleichung sämmtlicher Winkel- und Seitengleichungen
in einem Gusse. Dass die Rechnung so bald stehende Resultate ergeben hat,
liegt nach \textsc{Gauss} an der von ihm gewählten Form der Seitengleichungen, vergl.~S.~251.

\par\noindent\hspace*{\parindent}Substituirte man die Verbesserungen des Art.~[7] in allen 51 Winkelgleichungen,
so würde, wie man aus der Zusammenstellung des Art.~[8] ersieht, bei 11 Gleichungen
der Fehler $0$, bei 18 Gleichungen der Fehler $0^{\prime\prime}{,}001$,
bei 18 Gleichungen der Fehler $0^{\prime\prime}{,}002$ und bei 4 Gleichungen
der Fehler $0^{\prime\prime}{,}003$ sein.

\par\noindent\hspace*{\parindent}Die von den Punkten 28 bis 33 ausgehenden Richtungen haben von \textsc{Gauss}
nochmals Correctionen erhalten, deren Herkunft nicht ersichtlich ist.
Wahrscheinlich rühren sie von einer nachträglichen Änderung der beiden beobachteten
Winkel in Langwarden um $0^{\prime\prime}{,}128$ und $0^{\prime\prime}{,}015$ her.
Jedenfalls sind die unter [7] mitgetheilten Verbesserungen, die zur Ableitung
der folgenden Tabellen benutzt wurden, diejenigen, welche sich aus seiner Ausgleichung ergeben haben.

\par\noindent\hspace*{\parindent}Aus den 51 Dreieckswidersprüchen $w_i$ erhält man für den mittlern
Richtungsfehler $m$ nach der Näherungsformel
$\displaystyle m^2=\frac{1}{6\mathbin{.}51}\sum_{1}^{51}w_i^2$:
\[
m=\pm\,0^{\prime\prime}{,}643.
\]

\clearpage
\noindent328\hfill\textbf{BEMERKUNGEN. ZUR NETZAUSGLEICHUNG.}
\par\medskip

\par\noindent\hspace*{\parindent}Bei dem Anschluss des Punktes Hohenhorn an das Dreiecksnetz, S.~316,
vermittelst der Figur Hohenhorn.~21.~15.~17.~18 sind die Seitenverhältnisse
und die Winkel der Gradmessung festgehalten worden. Die Dreiecksseite Hamburg--Hohenhorn
diente der hannoverschen Grad- und Landesvermessung als Basis; vergl.~Bestimmung
des Breitenunterschiedes etc., S.~48, sowie den Brief an \textsc{Schumacher}
vom 22.~December 1827, S.~281.

\par\noindent\hspace*{\parindent}Zu der Tabelle, Art.~[9], ist folgendes zu bemerken.
Die Darstellung einer Dreiecksseite $i.k$ in der Ebene bilde mit der Geraden
durch ihren Anfangs- und Endpunkt die Winkel $\psi_{i.k}$ und $\psi_{k.i}$.
Bezeichnet dann $T$ das astronomische Azimuth, $t$ das Azimuth auf dem Sphäroid,
$\Theta$ das Azimuth in plano und $\mathrm{c}$ die Meridianconvergenz,
so ist (vergl.~S.~201):
\[
\begin{array}{r@{\qquad}c}
1)&t_{i.k}=T_{i.k}+c_i\\[4pt]
2)&\Theta_{i.k}=t_{i.k}-\psi_{i.k},\qquad
\Theta_{k.i}=\Theta_{i.k}\pm180^\circ,\qquad
t_{k.i}=\Theta_{k.i}+\psi_{k.i}.
\end{array}
\]

\par\noindent\hspace*{\parindent}Die Berechnung von $\psi$ erfolgt nach der Formel des Art.~15, S.~159;
vergl.~auch S.~216/217. Diese Formel, wie die zur Reduction der sphäroidischen
Dreiecksseite auf die ebene, verlangt die Kenntniss angenäherter Coordinaten der
Dreieckspunkte, die man sich durch eine vorläufige Berechnung von geringer Schärfe verschaffen muss.

\par\noindent\hspace*{\parindent}Ist also in dem sphäroidischen Dreiecksnetz das astronomische Azimuth
\textls[120]{einer} Dreiecksseite bekannt, so kann man durch successive Anwendung
der Gleichungen (2) und mit Hülfe der Winkel des Netzes $t$ und $\Theta$
für alle Seiten berechnen. Nun ist aber für alle Punkte des Hauptmeridians
$\mathrm{c}=0$. Geht daher die Dreiecksseite $1\,.\,2$, deren Azimuth beobachtet ist,
von einem Punkte desselben aus, so ist
\[
\begin{array}{r@{\qquad}c}
3)&t_{1.2}=T_{1.2}.
\end{array}
\]

\par\noindent\hspace*{\parindent}Zur Orientirung des hannoverschen Dreieckssystems dient die Seite Göttingen,
Theodolithplatz 1823---Nördliches Meridianzeichen; ihr Azimuth ist nach Art.~[9]:
$T_{1.2}=t_{1.2}=5^{\prime\prime}{,}473$.
In einem Briefe an \textsc{Gerling} vom 26.~December 1823
(vergl.~auch \textsc{Gerling}, Beiträge zur Geographie Kurhessens etc., S.~69)
gibt \textsc{Gauss} dafür $5^{\prime\prime}{,}471$ an.
Aus den Coordinaten des Theodolithplatzes von 1823 auf der Göttinger Sternwarte:
$x=-5{,}507\,\mathrm{m}$, $y=0$, und des nördlichen Meridianzeichens:
$x=-5019{,}756\,\mathrm{m}$, $y=-0{,}133\,\mathrm{m}$, Band~IV,
S.~416/417, folgt ebenfalls das Azimuth $=5^{\prime\prime}{,}471$.

\par\noindent\hspace*{\parindent}Sind nun die ebenen Azimuthe berechnet, wie es in der Tabelle unter [9]
geschehen ist, so kann man aus ihnen die Winkel der ebenen Dreiecke zusammenstellen
und alsdann, wenn die lineare Länge einer Dreiecksseite bekannt ist,
die Längen aller übrigen Dreiecksseiten berechnen. Man hat demnach nur
\textls[120]{einmal} nöthig, von einer sphäroidischen Dreiecksseite auf eine ebene
zu reduciren. Diese Übertragung geschieht nach der auf S.~215 gegebenen Formel;
wendet man sie auf alle sphäroidischen Dreiecksseiten an, so gelangt man
gleichfalls zu den ebenen Dreiecksseiten.

\par\noindent\hspace*{\parindent}Wenn aber die Seiten der ebenen Dreiecke und ihre Azimuthe bekannt sind,
so lassen sich aus ihnen leicht successive die ebenen rechtwinkligen Coordinaten
der Dreieckspunkte berechnen.

\par\noindent\hspace*{\parindent}Die auf S.~299 gegebene Karte des der Ausgleichung unterworfenen Dreiecksnetzes
ist die Copie einer von \textsc{Gauss} dem hannoverschen Cabinetsministerium
eingereichten Zeichnung. Aus Versehen sind im Original die Richtungen
Wilsede-Brüttendorf und Timpenberg-Hamburg fortgelassen; dagegen enthält dasselbe
noch den Anschluss der Punkte Hohenhorn und Lauenburg, sowie den der Punkte Wangeroog und Neuwerk.

\par\noindent\hspace*{\parindent}Über die Ausgleichung der in den ersten Jahren der Gradmessung beobachteten
Dreiecke sind die später folgenden Briefe an \textsc{Bessel} vom 5.~November 1823
und an \textsc{Bohnenberger} vom 16.~November 1823 zu vergleichen.
\hfill\textsc{Krüger.}

\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{40mm}
\begin{center}
\Large\bfseries DREIECKSKRANZ UM OLDENBURG.
\end{center}
\vfill
\noindent IX.\hfill42
\clearpage\null\clearpage
\begin{landscape}
\begin{center}
\Large\bfseries NACHLASS.
\end{center}
\begin{center}
\bfseries Zur Ausgleichung des Dreieckskranzes, der das Oldenburgsche umgibt.
\end{center}
\par\noindent\hspace*{\parindent}Das ursprüngliche Tableau, angeschlossen an die Seite Zeven-Steinberg,
[deren] vorausgesetztes Azimuth in plano: \(1^{0}\,17'\,40''{,}568\), logDist: \(4{,}523\,5878\),
steht so, alle Azimuthe aufs Planum reducirt:
\par\medskip
\begingroup
\small
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.05}
\noindent
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tabular}{r|rrr|r||}
&\multicolumn{3}{c|}{\shortstack{[Ebener\\Beobachtungsw.]}}&[1. Ausgl.]\\[4pt]
&\multicolumn{3}{c|}{\textbf{1. Zeven}}&\\[3pt]
2&\(1^{0}\)&\(17'\)&\(39''{,}871\)&\(40''{,}568\)\\
21&53&26&5,943&5,235.5\\
20&124&13&47,140&47,150.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{2. Steinberg}}&\\[3pt]
3&36&16&55,159&57,067\\
21&106&46&4,198&2,987\\
1&181&17&41,266&40,569\\[6pt]
&\multicolumn{3}{c|}{\textbf{3. Asendorf}}&\\[3pt]
5&25&49&22,245&24,092\\
4&98&13&54,829&55,023\\
21&159&2&46,795&46,682\\
2&216&16&58,976&57,068\\[6pt]
&\multicolumn{3}{c|}{\textbf{4. Twistringen}}&\\[3pt]
6&47&24&55,642&56,367.5\\
21&200&32&28,288&27,951\\
3&278&13&55,217&55,023\\
5&330&2&34,130&33,935.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{5. Knickberg}}&\\[3pt]
7&37&16&32,547&33,219.5\\
6&87&27&23,007&23,987\\
4&150&2&33,742&33,936.5\\
3&205&49&25,941&24,094
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tabular}{r|rrr|r||}
&\multicolumn{3}{c|}{\shortstack{[Ebener\\Beobachtungsw.]}}&[1. Ausgl.]\\[4pt]
&\multicolumn{3}{c|}{\textbf{\shortstack{6. Mordkuhlen-\\berg}}}&\\[3pt]
8&\(16^{0}\)&\(10'\)&\(32''{,}113\)&\(32''{,}784\)\\
9&88&47&59,913&61,059.5\\
10&160&48&58,348&59,114.5\\
4&227&24&57,094&56,368.5\\
5&267&27&24,968&23,988\\
7&332&14&35,728&34,849.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{7. Nonnenstein}}&\\[3pt]
8&73&3&40,746&40,540\\
6&152&14&33,970&34,848.5\\
5&217&16&33,892&33,219.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{8. Dörenberg}}&\\[3pt]
9&155&5&19,362&19,827\\
6&196&10&33,455&32,784\\
7&253&3&40,334&40,540\\[6pt]
&\multicolumn{3}{c|}{\textbf{9. Quekenberg}}&\\[3pt]
11&159&44&54,268&55,012.5\\
10&210&48&6,055&6,922\\
6&268&48&2,206&1,059.5\\
8&335&5&20,293&19,828
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tabular}{r|rrr|r}
&\multicolumn{3}{c|}{\shortstack{[Ebener\\Beobachtungsw.]}}&[1. Ausgl.]\\[4pt]
&\multicolumn{3}{c|}{\textbf{10. Krapendorf}}&\\[3pt]
9&\(30^{0}\)&\(48'\)&\(7''{,}788\)&\(6''{,}921\)\\
11&98&33&4,402&4,679\\
12&172&39&16,470&17,826.5\\
6&340&48&59,881&59,114.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{11. Windberg}}&\\[3pt]
13&174&6&1,682&2,017.5\\
12&214&9&23,903&24,589\\
10&278&33&4,956&4,679\\
9&339&44&55,757&55,012.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{12. Westerstede}}&\\[3pt]
11&34&9&25,276&24,590\\
13&86&4&31,500&31,113\\
14&130&8&55,475&55,597.5\\
15&178&53&40,498&41,124\\
16&223&18&2,675&4,356\\
10&352&39&19,183&17,826.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{13. Leer}}&\\[3pt]
14&186&16&22,030&21,978.5\\
12&266&4&30,726&31,113\\
11&354&6&2,354&2,018.5
\end{tabular}
\end{minipage}
\par\endgroup
\vfill\hfill\(42^{*}\)
\clearpage
\noindent332\hfill\textbf{NACHLASS.}
\par\bigskip
\begingroup
\small
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.1}
\noindent
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tabular}{r|rrr|r||}
&\multicolumn{3}{c|}{\shortstack{[Ebener\\Beobachtungsw.]}}&[1. Ausgl.]\\[4pt]
&\multicolumn{3}{c|}{\textbf{14. Aurich}}&\\[3pt]
13&\(6^{0}\)&\(16'\)&\(21''{,}927\)&\(21''{,}978.5\)\\
15&249&39&8,645&8,716\\
12&310&8&55,720&55,597.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{15. Jever}}&\\[3pt]
14&69&39&8,787&8,716\\
17&263&59&50,022&50,186.5\\
16&322&58&6,388&6,920.5\\
12&358&53&41,751&41,125\\[6pt]
&\multicolumn{3}{c|}{\textbf{16. Varel}}&\\[3pt]
12&43&18&6,038&4,357\\
15&142&58&7,453&6,920.5\\
17&207&44&1,620&1,240\\
18&239&21&2,220&2,335.5\\
19&292&10&0,264&2,742
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tabular}{r|rrr|r||}
&\multicolumn{3}{c|}{\shortstack{[Ebener\\Beobachtungsw.]}}&[1. Ausgl.]\\[4pt]
&\multicolumn{3}{c|}{\textbf{17. Langwarden}}&\\[3pt]
16&\(27^{0}\)&\(44'\)&\(0''{,}860\)&\(1''{,}240\)\\
15&83&59&50,352&50,187.5\\
18&283&31&20,848&20,632.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{18. Bremerlehe}}&\\[3pt]
16&59&21&2,451&2,335.5\\
17&103&31&20,418&20,633.5\\
20&304&0&38,544&38,541.5\\
19&347&18&42,192&42,094.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{19. Garlste}}&\\[3pt]
16&112&10&5,220&2,742\\
18&167&18&41,997&42,094.5\\
20&229&19&45,572&46,317\\
21&345&11&48,789&50,424.5
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tabular}{r|rrr|r}
&\multicolumn{3}{c|}{\shortstack{[Ebener\\Beobachtungsw.]}}&[1. Ausgl.]\\[4pt]
&\multicolumn{3}{c|}{\textbf{20. Brillit}}&\\[3pt]
21&\(19^{0}\)&\(41'\)&\(48''{,}938\)&\(49''{,}691\)\\
19&49&19&47,063&46,318\\
18&124&0&38,541&38,543.5\\
1&304&13&47,159&47,148.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{21. Bremen}}&\\[3pt]
4&20&32&27,614&27,951\\
19&165&11&52,061&50,425.5\\
20&199&41&50,445&49,692\\
1&233&26&4,528&5,235.5\\
2&286&46&1,776&2,987\\
3&339&2&46,529&46,682
\end{tabular}
\end{minipage}
\par\endgroup
\end{landscape}
\clearpage
\begin{center}
\begin{tikzpicture}[x=.0115cm,y=-.0115cm,line width=.5pt]
\coordinate (O1) at (1283,419);
\coordinate (O2) at (1286,751);
\coordinate (O3) at (1117,1005);
\coordinate (O4) at (864,992);
\coordinate (O5) at (1020,1230);
\coordinate (O6) at (582,1266);
\coordinate (O7) at (768,1582);
\coordinate (O8) at (479,1688);
\coordinate (O9) at (271,1292);
\coordinate (O10) at (454,943);
\coordinate (O11) at (108,905);
\coordinate (O12) at (381,484);
\coordinate (O13) at (55,525);
\coordinate (O14) at (70,250);
\coordinate (O15) at (351,129);
\coordinate (O16) at (512,328);
\coordinate (O17) at (622,92);
\coordinate (O18) at (814,127);
\coordinate (O19) at (903,464);
\coordinate (O20) at (1088,292);
\coordinate (O21) at (973,668);
\draw (O1)--(O2)--(O3)--(O5)--(O7)--(O8)--(O9)--(O11)--(O13)--(O14)--(O15)--(O17)--(O18)--(O20)--cycle;
\draw (O4)--(O6)--(O10)--(O12)--(O16)--(O19)--(O21)--cycle;
\draw (O21)--(O1) (O21)--(O2) (O21)--(O3) (O4)--(O3) (O4)--(O5);
\draw (O6)--(O5) (O6)--(O7) (O6)--(O8) (O6)--(O9);
\draw (O10)--(O9) (O10)--(O11) (O12)--(O11) (O12)--(O13) (O12)--(O14) (O12)--(O15);
\draw (O16)--(O15) (O16)--(O17) (O16)--(O18) (O19)--(O18) (O19)--(O20) (O21)--(O20);
\foreach \n in {1,...,21}{\draw[fill=white] (O\n) circle[radius=1.2pt];}
\node[right,font=\small\itshape] at (O1) {1};
\node[right,font=\small\itshape] at (O2) {2};
\node[right,font=\small\itshape] at (O3) {3};
\node[left,font=\small\itshape] at (O4) {4};
\node[right,font=\small\itshape] at (O5) {5};
\node[above,font=\small\itshape] at (O6) {6};
\node[below,font=\small\itshape] at (O7) {7};
\node[below,font=\small\itshape] at (O8) {8};
\node[left,font=\small\itshape] at (O9) {9};
\node[right,font=\small\itshape] at (O10) {10};
\node[left,font=\small\itshape] at (O11) {11};
\node[right,font=\small\itshape] at (O12) {12};
\node[left,font=\small\itshape] at (O13) {13};
\node[above left,font=\small\itshape] at (O14) {14};
\node[above,font=\small\itshape] at (O15) {15};
\node[below,font=\small\itshape] at (O16) {16};
\node[above,font=\small\itshape] at (O17) {17};
\node[above right,font=\small\itshape] at (O18) {18};
\node[below left,font=\small\itshape] at (O19) {19};
\node[above right,font=\small\itshape] at (O20) {20};
\node[left,font=\small\itshape] at (O21) {21};
\foreach \lab/\x/\y in {a/1174/601,b/1120/801,c/977/876,d/997/1070,e/835/1137,f/791/1370,g/610/1484,h/452/1415,i/438/1142,k/284/1057,l/313/752,m/167/632,n/168/414,o/267/291,p/418/309,q/489/194,r/629/188,s/735/299,t/943/295,u/981/472,v/1116/451}{\node[font=\large] at (\x,\y) {$\lab$};}
\node[font=\footnotesize] at (1025,649) {$a^{0}$};
\node[font=\footnotesize] at (1256,466) {$a'$};
\node[font=\footnotesize] at (1255,717) {$a''$};
\node[font=\footnotesize] at (1019,710) {$b^{0}$};
\node[font=\footnotesize] at (1247,768) {$b'$};
\node[font=\footnotesize] at (1129,948) {$b''$};
\node[font=\footnotesize] at (1081,971) {$c^{0}$};
\node[font=\footnotesize] at (967,737) {$c'$};
\node[font=\footnotesize] at (895,962) {$c''$};
\node[font=\footnotesize] at (912,1019) {$d^{0}$};
\node[font=\footnotesize] at (1081,1031) {$d'$};
\node[font=\footnotesize] at (1016,1172) {$d''$};
\node[font=\footnotesize] at (1043,353) {$u^{0}$};
\node[font=\footnotesize] at (929,463) {$u'$};
\node[font=\footnotesize] at (966,588) {$u''$};
\node[font=\footnotesize] at (1016,609) {$v^{0}$};
\node[font=\footnotesize] at (1100,333) {$v'$};
\node[font=\footnotesize] at (1236,423) {$v''$};
\end{tikzpicture}
\end{center}

\clearpage
\noindent\textbf{DREIECKSKRANZ UM OLDENBURG.}\hfill333

\par\noindent\hspace*{\parindent}Die 21 Dreiecke und das Siebeneck haben folgende Fehler der Winkelsummen.
\begin{center}
\begin{minipage}[t]{.48\linewidth}\centering
\begin{tabular}{lrl}
Dreieck&\(21.\ 1.\ 2,\)&\(a:+0''{,}388\)\\
\guillemotright&\(21.\ 2.\ 3,\)&\(b:+5{,}973\)\\
\guillemotright&\(21.\ 3.\ 4,\)&\(c:-0{,}020\)\\
\guillemotright&\(3.\ 5.\ 4,\)&\(d:+3{,}696\)\\
\guillemotright&\(4.\ 5.\ 6,\)&\(e:+0{,}121\)\\
\guillemotright&\(5.\ 7.\ 6,\)&\(f:+1{,}142\)\\
\guillemotright&\(6.\ 7.\ 8,\)&\(g:-3{,}512\)\\
\guillemotright&\(6.\ 8.\ 9,\)&\(h:-0{,}020\)\\
\guillemotright&\(6.\ 9.\ 10,\)&\(i:+2{,}493\)\\
\guillemotright&\(9.\ 11.\ 10,\)&\(k:-0{,}798\)\\
\guillemotright&\(10.\ 11.\ 12,\)&\(l:-0{,}786\)\\
\guillemotright&\(11.\ 13.\ 12,\)&\(m:+0{,}073\)
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.50\linewidth}\centering
\begin{tabular}{lrl}
Dreieck&\(12.\ 13.\ 14,\)&\(n:-1''{,}122\)\\
\guillemotright&\(12.\ 14.\ 15,\)&\(o:-0{,}866\)\\
\guillemotright&\(12.\ 15.\ 16,\)&\(p:-1{,}045\)\\
\guillemotright&\(15.\ 17.\ 16,\)&\(q:+0{,}025\)\\
\guillemotright&\(16.\ 17.\ 18,\)&\(r:-1{,}421\)\\
\guillemotright&\(16.\ 18.\ 19,\)&\(s:-4{,}920\)\\
\guillemotright&\(18.\ 20.\ 19,\)&\(t:-1{,}299\)\\
\guillemotright&\(19.\ 20.\ 21,\)&\(u:-0{,}274\)\\
\guillemotright&\(20.\ 1.\ 21,\)&\(v:-2{,}941\)\\[4pt]
\multicolumn{3}{l}{Siebeneck}\\[4pt]
\multicolumn{3}{l}{\(4.\ 6.\ 10.\ 12.\ 16.\ 19.\ 21,\quad w:+17''{,}963.\)}
\end{tabular}
\end{minipage}
\end{center}

\par\noindent\hspace*{\parindent}Die Bedingungsgleichungen sind hienach folgende:
\[
21\, .\,1+1\, .\,2+2\, .\,21=+0{,}388
\]
\begin{center}u.\ s.\ w.\end{center}
\[
4\, .\,6+6\, .\,10+10\, .\,12+12\, .\,16+16\, .\,19+19\, .\,21+21\, .\,4=+17{,}963.
\]
\par\noindent\hspace*{\parindent}Hier bedeutet \(21\, .\,1\) die an [die Richtungsbeobachtung] \(21\, .\,1\)
anzubringende Correction minus die an \(1\, .\,21\) anzubringende, u.\ s.\ w.

\par\noindent\hspace*{\parindent}Indem die Correlaten der Bedingungsgleichungen mit den correspondirenden
grossen Buchstaben \(A,B,C\), u.\ s.\ w.\ bezeichnet werden, hat man für jene die
22 Gleichungen:
\[
\begin{aligned}
-V+3A-B&=+0{,}388 & -G+3H-I&=-0{,}020\\
-A+3B-C&=+5{,}973 & -H+3I-K-W&=+2{,}493\\
-B+3C-D-W&=-0{,}020 & -I+3K-L&=-0{,}798\\
-C+3D-E&=+3{,}696 & -K+3L-M-W&=-0{,}786\\
-D+3E-F-W&=+0{,}121 & -L+3M-N&=+0{,}073\\
-E+3F-G&=+1{,}142 & -M+3N-O&=-1{,}122\\
-F+3G-H&=-3{,}512 & -N+3O-P&=-0{,}866
\end{aligned}
\]
\clearpage
\noindent334\hfill\textbf{NACHLASS.}
\[
\begin{aligned}
-O+3P-Q-W&=-1{,}045 & -T+3U-V-W&=-0{,}274\\
-P+3Q-R&=+0{,}025 & -U+3V-A&=-2{,}941\\
-Q+3R-S&=-1{,}421\\
-R+3S-T-W&=-4{,}920\\
-S+3T-U&=-1{,}299
\end{aligned}
\]
\[
-C-E-I-L-P-S-U+7W=+17{,}963,
\]
\noindent woraus sich folgende Werthe ergeben:
\[
W=+4{,}756
\]
\[
\begin{array}{l@{\qquad}l@{\qquad}l@{\qquad}l@{\qquad}l}
A=+1{,}394&E=+3{,}305&I=+3{,}223&N=-0{,}103&R=-0{,}431\\
B=+3{,}816&F=+1{,}345&K=+1{,}489&O=+0{,}142&S=-0{,}200\\
C=+4{,}082&G=-0{,}412&L=+2{,}043&P=+1{,}394&T=-0{,}005\\
D=+3{,}694&H=+0{,}930&M=+0{,}671&Q=+0{,}329&U=+1{,}485\\
&&&&V=-0{,}021.
\end{array}
\]
\par\noindent\hspace*{\parindent}Die Correctionsdifferenzen hängen damit folgendermaassen zusammen:

\par\noindent\hspace*{\parindent}Für eine Aussenseite \(1\, .\,2=A\); für eine Innenseite \(21\, .\,4=W-C\); für
eine Zwischenseite \(21\, .\,1=A-V\). [Bezeichnet \((1\, .\,2)\) die Verbesserung der
Richtung von 1 nach 2 u.\ s.\ w., so ist \(+(1\, .\,2)=-(2\, .\,1)=\frac12\times1\, .\,2=\frac12A\),
\((21\, .\,4)=-(4\, .\,21)=\frac12W-\frac12C\), u.\ s.\ w.]

\par\noindent\hspace*{\parindent}Übrigens sind diese Werthe bereits zum Grunde gelegt, um das vorstehende
Tableau [S.\ 331/332, 1.\ Columne], so gut mit 3 Decimalen angeht,
auf absolute Orientirung zu bringen.

\par\noindent\hspace*{\parindent}Rein angewandt, geben jene Correlaten ein einmal compensirtes neues Tableau,
[das in der ersten Zusammenstellung in der Spalte: \guillemotright1. Ausgleichung\guillemotleft{}
enthalten ist. Vermittelst desselben ergibt sich folgende Dreiecksübersicht:]

\clearpage
\begin{center}
\begin{tabular}{|c|r|r@{\ }r@{\ }l|l|}
\hline
[Dreieck&\shortstack{Eck-\\punkt}&\multicolumn{3}{c|}{Winkel}&\(\log\mathrm{s}\quad]\)\\
\hline
&\({}^{*}21\)&\(53^{0}\)&\(19'\)&\(57''{,}751.5\)&\(4{,}523\,5878\)\\
\(a\)&1&52&8&\(24{,}667.5\)&\(4{,}516\,7105\)\\
&2&74&31&\(37{,}582\)&\(4{,}603\,3177\)\\[6pt]
&\({}^{*}21\)&52&16&\(43{,}695\)&\(4{,}490\,1366\)\\
\(b\)&2&70&29&\(5{,}920\)&\(4{,}566\,2678\)\\
&3&57&14&\(10{,}386\)&\(4{,}516\,7105\)\\[6pt]
&21&41&29&\(41{,}269\)&\(4{,}397\,5879\)\\
\(c\)&\({}^{*}3\)&60&48&\(51{,}659\)&\(4{,}517\,4043\)\\
&4&77&41&\(27{,}072\)&\(4{,}566\,2678\)\\
\end{tabular}

\medskip
\begin{tabular}{|c|r|r@{\ }r@{\ }l|l|}
\hline
[Dreieck&\shortstack{Eck-\\punkt}&\multicolumn{3}{c|}{Winkel}&\(\log\mathrm{s}\quad]\)\\
\hline
&3&\(72^{0}\)&\(24'\)&\(30''{,}931\)&\(4{,}459\,3405\)\\
\(d\)&5&55&46&\(50{,}157.5\)&\(4{,}397\,5879\)\\
&\({}^{*}4\)&51&48&\(38{,}912.5\)&\(4{,}375\,5480\)\\[6pt]
&4&77&22&\(22{,}432\)&\(4{,}640\,2697\)\\
\(e\)&\({}^{*}5\)&62&35&\(9{,}949.5\)&\(4{,}599\,1709\)\\
&6&40&2&\(27{,}619.5\)&\(4{,}459\,3405\)\\[6pt]
&5&50&10&\(50{,}767.5\)&\(4{,}568\,2778\)\\
\(f\)&7&65&1&\(58{,}371\)&\(4{,}640\,2697\)\\
&\({}^{*}6\)&64&47&\(10{,}861.5\)&\(4{,}639\,3947\)\\
\end{tabular}
\end{center}

\clearpage
\noindent\textbf{DREIECKSKRANZ UM OLDENBURG.}\hfill335
\begin{center}
\begin{tabular}{|c|r|r@{\ }r@{\ }l|l|}
\hline
[Dreieck&\shortstack{Eck-\\punkt}&\multicolumn{3}{c|}{Winkel}&\(\log\mathrm{s}\quad]\)\\
\hline
&\({}^{*}6\)&\(43^{0}\)&\(55'\)&\(57''{,}934.5\)&\(4{,}486\,4942\)\\
\(g\)&7&79&10&\(54{,}308.5\)&\(4{,}637\,4634\)\\
&8&56&53&\(7{,}756\)&\(4{,}568\,2778\)\\[6pt]
&\({}^{*}6\)&72&37&\(28{,}275.5\)&\(4{,}655\,4820\)\\
\(h\)&8&41&5&\(12{,}957\)&\(4{,}493\,4658\)\\
&9&66&17&\(18{,}768.5\)&\(4{,}637\,4634\)\\[6pt]
&6&72&0&\(58{,}055\)&\(4{,}587\,5500\)\\
\(i\)&\({}^{*}9\)&57&59&\(54{,}137.5\)&\(4{,}537\,7168\)\\
&10&49&59&\(7{,}806.5\)&\(4{,}493\,4658\)\\[6pt]
&9&51&3&\(11{,}909.5\)&\(4{,}535\,7345\)\\
\(k\)&11&61&11&\(50{,}333.5\)&\(4{,}587\,5500\)\\
&\({}^{*}10\)&67&44&\(57{,}758\)&\(4{,}611\,2986\)\\[6pt]
&10&74&6&\(13{,}147.5\)&\(4{,}697\,5200\)\\
\(l\)&\({}^{*}11\)&64&23&\(40{,}090\)&\(4{,}669\,5596\)\\
&12&41&30&\(6{,}763.5\)&\(4{,}535\,7345\)\\[6pt]
&11&40&3&\(22{,}571.5\)&\(4{,}506\,3533\)\\
\(m\)&13&88&1&\(30{,}905.5\)&\(4{,}697\,5200\)\\
&\({}^{*}12\)&51&55&\(6{,}523\)&\(4{,}593\,8266\)\\[6pt]
&\({}^{*}12\)&44&4&\(24{,}484.5\)&\(4{,}429\,4936\)\\
\(n\)&13&79&48&\(9{,}134.5\)&\(4{,}580\,2315\)\\
&14&56&7&\(26{,}381\)&\(4{,}506\,3533\)\\[6pt]
&\({}^{*}12\)&48&44&\(45{,}527.5\)&\(4{,}481\,2969\)\\
\(o\)&14&60&29&\(46{,}881.5\)&\(4{,}544\,8795\)\\
&15&70&45&\(27{,}591\)&\(4{,}580\,2315\)\\
\end{tabular}
\end{center}

\clearpage
\begin{center}
\begin{tabular}{|c|r|r@{\ }r@{\ }l|l|}
\hline
[Dreieck&\shortstack{Eck-\\punkt}&\multicolumn{3}{c|}{Winkel}&\(\log\mathrm{s}\quad]\)\\
\hline
&12&\(44^{0}\)&\(24'\)&\(23''{,}232\)&\(4{,}396\,0301\)\\
\(p\)&\({}^{*}15\)&35&55&\(34{,}204.5\)&\(4{,}319\,5384\)\\
&16&99&40&\(2{,}563.5\)&\(4{,}544\,8795\)\\[6pt]
&15&58&58&\(16{,}734\)&\(4{,}409\,0498\)\\
\(q\)&17&56&15&\(48{,}947.5\)&\(4{,}396\,0301\)\\
&\({}^{*}16\)&64&45&\(54{,}319.5\)&\(4{,}432\,5558\)\\[6pt]
&\({}^{*}16\)&31&37&\(1{,}095.5\)&\(4{,}285\,4630\)\\
\(r\)&17&104&12&\(40{,}607.5\)&\(4{,}552\,4361\)\\
&18&44&10&\(18{,}298\)&\(4{,}409\,0498\)\\[6pt]
&16&52&49&\(0{,}406.5\)&\(4{,}539\,6066\)\\
\(s\)&\({}^{*}18\)&72&2&\(20{,}241\)&\(4{,}616\,6102\)\\
&19&55&8&\(39{,}352.5\)&\(4{,}552\,4361\)\\[6pt]
&18&43&18&\(3{,}553\)&\(4{,}391\,5346\)\\
\(t\)&20&74&40&\(52{,}225.5\)&\(4{,}539\,6066\)\\
&\({}^{*}19\)&62&1&\(4{,}222.5\)&\(4{,}501\,3244\)\\[6pt]
&19&115&52&\(4{,}107.5\)&\(4{,}592\,5563\)\\
\(u\)&\({}^{*}20\)&29&37&\(56{,}627\)&\(4{,}332\,5166\)\\
&21&34&29&\(59{,}266.5\)&\(4{,}391\,5346\)\\[6pt]
&20&75&28&\(2{,}542.5\)&\(4{,}603\,3021\)\\
\(v\)&1&70&47&\(41{,}915\)&\(4{,}592\,5563\)\\
&\({}^{*}21\)&33&44&\(15{,}543.5\)&\(4{,}362\,0234\)\\
\end{tabular}
\end{center}

\clearpage
[Indem man von den Punkten 1 oder 2 ausgeht (Band IV, S.~458), kann
man jetzt mit Hülfe der Formeln
\[
x_\nu-x_\mu=\mathrm{s}_{\mu.\nu}\cos\tau_{\mu.\nu}
\qquad
y_\nu-y_\mu=\mathrm{s}_{\mu.\nu}\sin\tau_{\mu.\nu},
\]
in denen \(\tau_{\mu.\nu}\) das Azimuth der Seite \(\mathrm{s}_{\mu.\nu}\) bezeichnet, die ebenen Coordinaten der
Punkte des Kranzsystems berechnen. Man erhält:]
\begin{center}
\begin{tabular}{|c|r|r|}
\hline
\(\Bigl[\)\shortstack{Dreiecks-\\punkt}&\multicolumn{1}{c|}{\shortstack{\(x\)\\(Meter)}}&\multicolumn{1}{c|}{\shortstack{\(y\quad\Bigr]\)\\(Meter)}}\\
\hline
21&\(-173074{,}708\)&\(+76350{,}926\)\\
1&\(-196973{,}309\)&\(+44130{,}578\)\\
2&\(-163594{,}034\)&\(+44884{,}912\)\\
3&\(-138675{,}054\)&\(+63178{,}019\)\\
\end{tabular}
\end{center}

\clearpage
\noindent336\hfill\textbf{NACHLASS.}
\begin{center}
\begin{tabular}{|c|r|r|}
\hline
\(\Bigl[\)\shortstack{Dreiecks-\\punkt}&\multicolumn{1}{c|}{\shortstack{\(x\)\\(Meter)}}&\multicolumn{1}{c|}{\shortstack{\(y\quad\Bigr]\)\\(Meter)}}\\
\hline
4&\(-142251{,}677\)&\(+87900{,}386\)\\
5&\(-117302{,}389\)&\(+73520{,}724\)\\
6&\(-115364{,}146\)&\(+117156{,}400\)\\
7&\(-82615{,}970\)&\(+99921{,}647\)\\
8&\(-73684{,}811\)&\(+129246{,}257\)\\
9&\(-114711{,}937\)&\(+148300{,}127\)\\
10&\(-147940{,}705\)&\(+128490{,}294\)\\
11&\(-153046{,}113\)&\(+162443{,}404\)\\
12&\(-194283{,}391\)&\(+134463{,}972\)\\
13&\(-192087{,}067\)&\(+166477{,}506\)\\
14&\(-218810{,}103\)&\(+163540{,}108\)\\
15&\(-229342{,}324\)&\(+135140{,}342\)\\
16&\(-209472{,}265\)&\(+120150{,}094\)\\
17&\(-232173{,}634\)&\(+108214{,}579\)\\
18&\(-227661{,}782\)&\(+89453{,}677\)\\
19&\(-193865{,}475\)&\(+81844{,}596\)\\
20&\(-209919{,}630\)&\(+63160{,}451\)\\
21&\(-173075{,}289\)&\(+76350{,}558\)\\
1&\(-196973{,}026\)&\(+44131{,}372\)\\[6pt]
&\multicolumn{2}{c|}{Unterschiede}\\[3pt]
21&\(-0{,}581\)&\(-0{,}368\)\\
1&\(+0{,}283\)&\(+0{,}794\)\\
\end{tabular}
\end{center}

\clearpage
\par Behuf der zweiten Ausgleichung werden folgende Bezeichnungen gebraucht.

\(m',m'',m^0\) die drei Winkel des Dreiecks \(m\); nemlich \(m'',m'\) resp. den Übergangsseiten gegenüberstehend, \(m^0\) zwischenliegend, in obigem Tableau mit Stern bezeichnet.

Durch die Zahlen sind Kürze halber die complexen Plätze bezeichnet [also ist z.~B. \(21=x_{21}+\mathrm{i}y_{21}\), wo \(\mathrm{i}=\surd-1\)].

Man hat
\[
\begin{aligned}
1)\quad-\frac{\delta(1-21)}{1-21}
&=\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''\\
&\quad+\operatorname{cotang}b'\,.\,\delta b'-\operatorname{cotang}b''\,.\,\delta b''\\
&\quad+\operatorname{cotang}c'\,.\,\delta c'-\operatorname{cotang}c''\,.\,\delta c''+\ .\ .\ .\\
&\quad+\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''\\
&=\mu.
\end{aligned}
\]
\clearpage
\noindent\makebox[12mm][l]{}%
\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{DREIECKSKRANZ UM OLDENBURG.}}%
\makebox[12mm][r]{337}\par\nobreak\medskip
\[
\begin{aligned}
2)\quad-\delta1={}&(1-21)\GaussOldenburgBracePair{\begin{aligned}
&\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''\\
&+\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''\\
&+\operatorname{cotang}b'\,.\,\delta b'-\operatorname{cotang}b''\,.\,\delta b''\\
&+\mathrm{i}(\delta v^0+\delta a^0+\delta b^0)
\end{aligned}}\\[5pt]
&+(1-3)\{\operatorname{cotang}c'\,.\,\delta c'-\operatorname{cotang}c''\,.\,\delta c''-\mathrm{i}\,.\,\delta c^0\}\\[5pt]
&+(1-4)\{\operatorname{cotang}d'\,.\,\delta d'-\operatorname{cotang}d''\,.\,\delta d''+\mathrm{i}\,.\,\delta d^0\}\\[5pt]
&+(1-5)\{\operatorname{cotang}e'\,.\,\delta e'-\operatorname{cotang}e''\,.\,\delta e''-\mathrm{i}\,.\,\delta e^0\}\\[5pt]
&+(1-6)\GaussOldenburgBracePair{\begin{aligned}
&\operatorname{cotang}f'\,.\,\delta f'-\operatorname{cotang}f''\,.\,\delta f''\\
&+\operatorname{cotang}g'\,.\,\delta g'-\operatorname{cotang}g''\,.\,\delta g''\\
&+\operatorname{cotang}h'\,.\,\delta h'-\operatorname{cotang}h''\,.\,\delta h''\\
&+\mathrm{i}(\delta f^0+\delta g^0+\delta h^0)
\end{aligned}}\\[5pt]
&+(1-9)\{\operatorname{cotang}i'\,.\,\delta i'-\operatorname{cotang}i''\,.\,\delta i''-\mathrm{i}\,.\,\delta i^0\}\\[5pt]
&+(1-10)\{\operatorname{cotang}k'\,.\,\delta k'-\operatorname{cotang}k''\,.\,\delta k''+\mathrm{i}\,.\,\delta k^0\}\\[5pt]
&+\ .\ .\ .\ .\ .\ .\\[5pt]
&+(1-20)\{\operatorname{cotang}u'\,.\,\delta u'-\operatorname{cotang}u''\,.\,\delta u''-\mathrm{i}\,.\,\delta u^0\}.
\end{aligned}
\]
\par Hier ist
\[
\begin{aligned}
\delta v'&=(20\,.\,21)-(20\,.\,1)\\
\delta v''&=(1\,.\,20)-(1\,.\,21)\\
\delta v^0&=(21\,.\,1)-(21\,.\,20)\\
\delta a'&=(1\,.\,21)-(1\,.\,2)\\
\delta a''&=(2\,.\,1)-(2\,.\,21)\\
\delta a^0&=(21\,.\,2)-(21\,.\,1)
\end{aligned}
\]
\begin{center}u. s. w.\end{center}
\noindent[wo wie vorher \((1\,.\,2)\), \((1\,.\,21)\), u. s. w. die Richtungsverbesserungen bedeuten].

Es wird hienach die Bedingungsgleichung aus den Seitenverhältnissen folgende [da \(\delta21=-0{,}581-\mathrm{i}\,.\,0{,}368\), \(\delta1=+0{,}283+\mathrm{i}\,.\,0{,}794\) und \(\delta\log\mathrm{s}_{1.21}=-0{,}000\,0156\), also]
\[
\begin{aligned}
\frac{+0{,}0000156}{0{,}43429\ .\ .\ .}\,.\,206265&=+7{,}4091=\mu\\[4pt]
-206265\,.\,\delta21&=+119839+\mathrm{i}\,.\,75905=\nu'\\[4pt]
-206265\,.\,\delta\;1&=-58373-\mathrm{i}\,.\,163774=\nu''.
\end{aligned}
\]
\noindent[ist:]
\par\vfill\noindent\small IX.\hfill43\normalsize
\clearpage
\noindent\makebox[12mm][l]{338}%
\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{NACHLASS.}}%
\makebox[12mm][r]{}\par\nobreak\medskip
\begingroup
\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.18}
\begin{center}
\begin{tabular}{|r|l||r|l|}
\hline
[ Corr.&\multicolumn{1}{c||}{Coefficient ]}&[ Corr.&\multicolumn{1}{c|}{Coefficient ]}\\
\hline
\((1\,.\,2)\)&\(-(1-21)a'\)&\((12\,.\,10)\)&\(+(1-11)l''\)\\
\((1\,.\,21)\)&\(+(1-21)(v''+a')\)&\((12\,.\,11)\)&\(-(1-11)l''-(1-12)\mathrm{i}\)\\
\((1\,.\,20)\)&\(-(1-21)v''\)&\((12\,.\,15)\)&\(-(1-15)p'+(1-12)\mathrm{i}\)\\
\((2\,.\,3)\)&\(-(1-21)b'\)&\((12\,.\,16)\)&\(+(1-15)p'\)\\
\((2\,.\,21)\)&\(+(1-21)(a''+b')\)&\((13\,.\,14)\)&\(-(1-12)n'\)\\
\((2\,.\,1)\)&\(-(1-21)a''\)&\((13\,.\,12)\)&\(+(1-12)(m''+n')\)\\
\((3\,.\,5)\)&\(-(1-4)d'\)&\((13\,.\,11)\)&\(-(1-12)m''\)\\
\((3\,.\,4)\)&\(+(1-4)d'+(1-3)\mathrm{i}\)&\((14\,.\,15)\)&\(-(1-12)o'\)\\
\((3\,.\,21)\)&\(+(1-21)b''-(1-3)\mathrm{i}\)&\((14\,.\,12)\)&\(+(1-12)(n''+o')\)\\
\((3\,.\,2)\)&\(-(1-21)b''\)&\((14\,.\,13)\)&\(-(1-12)n''\)\\
\((4\,.\,21)\)&\(+(1-3)c''\)&\((15\,.\,17)\)&\(-(1-16)q'\)\\
\((4\,.\,3)\)&\(-(1-3)c''-(1-4)\mathrm{i}\)&\((15\,.\,16)\)&\(+(1-16)q'+(1-15)\mathrm{i}\)\\
\((4\,.\,5)\)&\(-(1-5)e'+(1-4)\mathrm{i}\)&\((15\,.\,12)\)&\(+(1-12)o''-(1-15)\mathrm{i}\)\\
\((4\,.\,6)\)&\(+(1-5)e'\)&\((15\,.\,14)\)&\(-(1-12)o''\)\\
\((5\,.\,7)\)&\(-(1-6)f'\)&\((16\,.\,12)\)&\(+(1-15)p''\)\\
\((5\,.\,6)\)&\(+(1-6)f'+(1-5)\mathrm{i}\)&\((16\,.\,15)\)&\(-(1-15)p''-(1-16)\mathrm{i}\)\\
\((5\,.\,4)\)&\(+(1-4)d''-(1-5)\mathrm{i}\)&\((16\,.\,18)\)&\(-(1-18)s'+(1-16)\mathrm{i}\)\\
\((5\,.\,3)\)&\(-(1-4)d''\)&\((16\,.\,19)\)&\(+(1-18)s'\)\\
\((6\,.\,4)\)&\(+(1-5)e''\)&\((17\,.\,18)\)&\(-(1-16)r'\)\\
\((6\,.\,5)\)&\(-(1-5)e''-(1-6)\mathrm{i}\)&\((17\,.\,16)\)&\(+(1-16)(q''+r')\)\\
\((6\,.\,9)\)&\(-(1-9)i'+(1-6)\mathrm{i}\)&\((17\,.\,15)\)&\(-(1-16)q''\)\\
\((6\,.\,10)\)&\(+(1-9)i'\)&\((18\,.\,20)\)&\(-(1-19)t'\)\\
\((7\,.\,8)\)&\(-(1-6)g'\)&\((18\,.\,19)\)&\(+(1-19)t'+(1-18)\mathrm{i}\)\\
\((7\,.\,6)\)&\(+(1-6)(f''+g')\)&\((18\,.\,16)\)&\(+(1-16)r''-(1-18)\mathrm{i}\)\\
\((7\,.\,5)\)&\(-(1-6)f''\)&\((18\,.\,17)\)&\(-(1-16)r''\)\\
\((8\,.\,9)\)&\(-(1-6)h'\)&\((19\,.\,16)\)&\(+(1-18)s''\)\\
\((8\,.\,6)\)&\(+(1-6)(g''+h')\)&\((19\,.\,18)\)&\(-(1-18)s''-(1-19)\mathrm{i}\)\\
\((8\,.\,7)\)&\(-(1-6)g''\)&\((19\,.\,20)\)&\(-(1-20)u'+(1-19)\mathrm{i}\)\\
\((9\,.\,11)\)&\(-(1-10)k'\)&\((19\,.\,21)\)&\(+(1-20)u'\)\\
\((9\,.\,10)\)&\(+(1-10)k'+(1-9)\mathrm{i}\)&\((20\,.\,1)\)&\(-(1-21)v'\)\\
\((9\,.\,6)\)&\(+(1-6)h''-(1-9)\mathrm{i}\)&\((20\,.\,21)\)&\(+(1-21)v'+(1-20)\mathrm{i}\)\\
\((9\,.\,8)\)&\(-(1-6)h''\)&\((20\,.\,19)\)&\(+(1-19)t''-(1-20)\mathrm{i}\)\\
\((10\,.\,6)\)&\(+(1-9)i''\)&\((20\,.\,18)\)&\(-(1-19)t''\)\\
\((10\,.\,9)\)&\(-(1-9)i''-(1-10)\mathrm{i}\)&\((21\,.\,19)\)&\(+(1-20)u''\)\\
\((10\,.\,11)\)&\(-(1-11)l'+(1-10)\mathrm{i}\)&\((21\,.\,20)\)&\(-(1-20)u''-(1-21)\mathrm{i}\)\\
\((10\,.\,12)\)&\(+(1-11)l'\)&\((21\,.\,3)\)&\(-(1-3)c'+(1-21)\mathrm{i}\)\\
\((11\,.\,13)\)&\(-(1-12)m'\)&\((21\,.\,4)\)&\(+(1-3)c'\)\\
\((11\,.\,12)\)&\(+(1-12)m'+(1-11)\mathrm{i}\)&&\\
\((11\,.\,10)\)&\(+(1-10)k''-(1-11)\mathrm{i}\)&&\\
\((11\,.\,9)\)&\(-(1-10)k''\)&&\\
\end{tabular}
\end{center}
\endgroup
\clearpage
\noindent\makebox[12mm][l]{}%
\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{DREIECKSKRANZ UM OLDENBURG.}}%
\makebox[12mm][r]{339}\par\nobreak\medskip
\par Dieses abgekürzte Tableau bezieht sich zunächst auf die Bedingungsgleichung für \(\nu''\). Es ist nemlich \(\nu''\) äqual dem Aggregat von 77 Theilen, wovon der erste
\[
=-(1-21)\operatorname{cotang}a'\,.\,(1\,.\,2),
\]
\noindent der zweite
\[
=+(1-21)(\operatorname{cotang}v''+\operatorname{cotang}a')(1\,.\,21)
\]
\begin{center}u. s. w.\end{center}

Die Bedingungsgleichung für \(\nu'\) findet sich, wenn man überall anstatt 1 21 schreibt, wodurch also die Glieder 1, 2, 3, 4, 5, 6, 10 und 70 wegfallen.

Endlich findet sich die Bedingungsgleichung für \(\mu\), wenn man überall den ersten Factor (resp. \(1-21\), \(1-3\), \(1-4\), u. s. w.), imgleichen die imaginären Theile herauswirft.

Auf der folgenden Seite folgen nun die 3 Bedingungsgleichungen (für \(\mu\) und die beiden Theile von \(\nu'\)) in Zahlen nebst den Logarithmen der Coefficienten.
\begin{center}\rule{.18\linewidth}{.4pt}\end{center}
\par\vfill\noindent\hfill43\textsuperscript{*}

\clearpage
\noindent340\hfill\textbf{BEMERKUNGEN.}\hfill\mbox{}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}

\par\noindent\hspace*{\parindent}Die vorstehende unvollendete Ausgleichung ist die einzige Eintragung in ein Handbuch, das den Titel führt: »Rechnungen in Beziehung auf die trigonometrischen Messungen«. Sie ist dadurch bemerkenswerth, dass hier zum ersten Male die Polygongleichungen für ein Kranzsystem aufgestellt werden. Die 3 Polygongleichungen bestehen aus der Winkelgleichung für das innere Polygon des Kranzes und aus den beiden Bedingungsgleichungen dafür, dass die Coordinaten eines Punktes wieder dieselben Werthe erhalten, wenn man längs eines von Seiten des Kranzsystems gebildeten Linienzuges zu ihm zurückkehrt. Diese beiden Bedingungen werden durch die Gleichung 2), S.~337, dargestellt, die man wie folgt ableiten kann.

\par\noindent\hspace*{\parindent}Rechnet man vom Punkte 1 aus die rechtwinkligen Coordinaten längs des Linienzuges 1. 21. 3. 4. 5. 6. 9. 10. 11. 12. 15. 16. 18. 19. 20 für die Punkte 21 und 1, so erhält man (vor der Ausgleichung) im allgemeinen nicht wieder die Ausgangswerthe für 21 und 1, sondern man gelangt zu Werthen, die den Punkten \(21^*\) und \(1^*\) entsprechen mögen. Wird die Lage des Punktes \(k\) durch \(z_k=x_k+\mathrm{i}y_k\) bezeichnet, so ist
\[
\begin{aligned}
z_{1^*}-z_1={}&(z_{21}-z_1)+(z_3-z_{21})+(z_4-z_3)+\ .\ .\ .\\
&+(z_{20}-z_{19})+(z_{21^*}-z_{20})+(z_{1^*}-z_{21^*}).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Um \(z_{1^*}\) in \(z_1\) überzuführen, wird der Linienzug einer differentiellen Änderung seiner Seiten und Winkel unterworfen, wobei der Punkt 1 als fest angenommen wird:
\[
\delta z_{1^*}=\delta(z_{21}-z_1)+\delta(z_3-z_{21})+\ .\ .\ .+\delta(z_{1^*}-z_{21^*}).
\]
\par\noindent\hspace*{\parindent}Ist \(\mathrm{s}_{\lambda\mu}\) die Länge und \(\tau_{\lambda.\mu}\) das Azimuth der Seite \(\lambda.\mu\), so ist aber
\[
z_\mu-z_\lambda=\mathrm{s}_{\lambda.\mu}\mathrm{e}^{\mathrm{i}\tau_{\lambda.\mu}}
\]
\noindent und
\[
\delta(z_\mu-z_\lambda)=(z_\mu-z_\lambda)(\delta\log\mathrm{s}_{\lambda.\mu}+\mathrm{i}\,.\,\delta\tau_{\lambda.\mu}),
\]
\noindent also wird
\[
1)\quad\delta z_{1^*}=\Sigma(z_\mu-z_\lambda)\delta\log\mathrm{s}_{\lambda.\mu}+\mathrm{i}\Sigma(z_\mu-z_\lambda)\delta\tau_{\lambda.\mu},
\]
\noindent wo die Summen sich auf die Punkte des Linienzuges beziehen. Der Logarithmus ist hier, wie auch weiterhin, der hyperbolische.

\par\noindent\hspace*{\parindent}Bezeichnet man für den Augenblick den Winkel, den die auf einander folgenden Seiten \(\lambda.\mu\) und \(\mu.\nu\) bilden, durch \(w_\mu\), so ist aber
\[
\tau_{\mu.\nu}=\tau_{\lambda.\mu}+w_\mu\pm180^0
\]
\noindent und daher
\[
\delta\tau_{\mu.\nu}=\delta\tau_{\lambda.\mu}+\delta w_\mu;
\]
\noindent mithin wird für den Linienzug, indem man vermittelst dieser Gleichung successive alle \(\delta\tau\) durch \(\delta\tau_{1.21}\) ausdrückt:
\[
\begin{aligned}
\Sigma(z_\mu-z_\lambda)\delta\tau_{\lambda.\mu}={}&(z_{1^*}-z_1)\delta\tau_{1.21}+(z_{1^*}-z_{21})\delta w_{21}\\
&+(z_{1^*}-z_3)\delta w_3+\ .\ .\ .+(z_{1^*}-z_{20})\delta w_{20}\\
&+(z_{1^*}-z_{21^*})\delta w_{21^*}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}\(z_{1^*}-z_1\) kann gegen die andern Differenzen \(z_{1^*}-z_\lambda\) als eine kleine Grösse erster Ordnung angesehen
\par\clearpage
\noindent\textbf{DREIECKSKRANZ UM OLDENBURG.}\hfill341\par\medskip
\noindent werden, also darf man das erste Glied gegen die übrigen vernachlässigen, und statt \(z_{1^*}\) und \(z_{21^*}\) darf man in den Coefficienten \(z_1\) und \(z_{21}\) schreiben. Da ferner nach der Figur auf S.~332
\[
\begin{gathered}
w_{21}=a^0+b^0,\quad w_3=360^0-c^0,\quad w_4=d^0,\\
w_5=360^0-e^0,\quad w_6=f^0+g^0+h^0,\ \text{u. s. w.,}\\
w_{20}=360^0-u^0,\qquad w_{21}=v^0
\end{gathered}
\]
\noindent ist, so ergiebt sich:
\[
\begin{aligned}
&2)\quad\Sigma(z_\mu-z_\lambda)\delta\tau_{\lambda.\mu}=(z_1-z_{21})(\delta a^0+\delta b^0+\delta v^0)\\
&-(z_1-z_3)\delta c^0+(z_1-z_4)\delta d^0-(z_1-z_5)\delta e^0\\
&+(z_1-z_6)(\delta f^0+\delta g^0+\delta h^0)\!+\ .\ .\ .-(z_1-z_{20})\delta u^0.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Auch die erste Summe in der Gleichung (1) lässt sich umformen.

\par\noindent\hspace*{\parindent}Aus
\[
\begin{aligned}
\frac{\mathrm{s}_{21.3}}{\mathrm{s}_{1.21}}&=\frac{\sin b'}{\sin b''}\,.\,\frac{\sin a'}{\sin a''}\\[7pt]
\frac{\mathrm{s}_{3.4}}{\mathrm{s}_{21.3}}&=\frac{\sin c'}{\sin c''}\\[5pt]
&\text{u. s. w.}
\end{aligned}
\]
\noindent folgt:
\[
\begin{aligned}
\delta\log\mathrm{s}_{21.3}={}&\delta\log\mathrm{s}_{1.21}+\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''\\
&+\operatorname{cotang}b'\,.\,\delta b'-\operatorname{cotang}b''\,.\,\delta b''\\
\delta\log\mathrm{s}_{3.4}={}&\delta\log\mathrm{s}_{21.3}+\operatorname{cotang}c'\,.\,\delta c'-\operatorname{cotang}c''\,.\,\delta c''\\
&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\\
&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\\
\delta\log\mathrm{s}_{20.21^*}={}&\delta\log\mathrm{s}_{19.20}+\operatorname{cotang}u'\,.\,\delta u'-\operatorname{cotang}u''\,.\,\delta u''\\
\delta\log\mathrm{s}_{21^*.1^*}={}&\delta\log\mathrm{s}_{20.21^*}+\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Daher wird:
\[
\begin{aligned}
&\Sigma(z_\mu-z_\lambda)\delta\log\mathrm{s}_{\lambda.\mu}=(z_{1^*}-z_1)\delta\log\mathrm{s}_{1.21}\\
&+(z_{1^*}-z_{21})\bigl(\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''\\
&\qquad+\operatorname{cotang}b'\,.\,\delta b'-\operatorname{cotang}b''\,.\,\delta b''\bigr)\\
&+(z_{1^*}-z_3)(\operatorname{cotang}c'\,.\,\delta c'-\operatorname{cotang}c''\,.\,\delta c'')+\ .\ .\ .\\
&+(z_{1^*}-z_{20})(\operatorname{cotang}u'\,.\,\delta u'-\operatorname{cotang}u''\,.\,\delta u'')\\
&+(z_{1^*}-z_{21^*})(\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''),
\end{aligned}
\]
\noindent oder, wenn man wie vorher für \(z_{1^*}\) und \(z_{21^*}\) wieder \(z_1\) und \(z_{21}\) schreibt,
\[
\begin{aligned}
&3)\quad\Sigma(z_\mu-z_\lambda)\delta\log\mathrm{s}_{\lambda.\mu}=\\
&\quad(z_1-z_{21})\bigl(\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''\\
&\qquad+\operatorname{cotang}b'\,.\,\delta b'-\operatorname{cotang}b''\,.\,\delta b''\\
&\qquad+\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''\bigr)\\
&+(z_1-z_3)(\operatorname{cotang}c'\,.\,\delta c'-\operatorname{cotang}c''\,.\,\delta c'')\\
&+(z_1-z_4)(\operatorname{cotang}d'\,.\,\delta d'-\operatorname{cotang}d''\,.\,\delta d'')+\ .\ .\ .\\
&+(z_1-z_{20})(\operatorname{cotang}u'\,.\,\delta u'-\operatorname{cotang}u''\,.\,\delta u'').
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mithin folgt aus der Gleichung (1), wenn die Winkelverbesserungen in Secunden gegeben sind:
\[
4)\quad\GaussOldenburgLeftBrace{\begin{aligned}
&206265\,.\,\delta z_{1^*}=\\
&\quad(z_1-z_{21})\bigl\{\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''\\
&\qquad+\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''\\
&\qquad+\operatorname{cotang}b'\,.\,\delta b'-\operatorname{cotang}b''\,.\,\delta b''\\
&\qquad+\mathrm{i}(\delta v^0+\delta a^0+\delta b^0)\bigr\}\\
&+(z_1-z_3)\{\operatorname{cotang}c'\,.\,\delta c'-\operatorname{cotang}c''\,.\,\delta c''-\mathrm{i}\,.\,\delta c^0\}\\
&+(z_1-z_4)\{\operatorname{cotang}d'\,.\,\delta d'-\operatorname{cotang}d''\,.\,\delta d''+\mathrm{i}\,.\,\delta d^0\}\\
&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\\
&+(z_1-z_{20})\{\operatorname{cotang}u'\,.\,\delta u'-\operatorname{cotang}u''\,.\,\delta u''-\mathrm{i}\,.\,\delta u^0\}.
\end{aligned}}
\]
\par\noindent\hspace*{\parindent}Sollen nun die Punkte 1 und \(1^*\) zusammen fallen, so muss
\[
z_{1^*}+\delta z_{1^*}-z_1=0,\qquad \delta z_{1^*}=z_1-z_{1^*}=-\delta z_1
\]
\noindent gesetzt werden, wenn das vorgesetzte \(\delta\) eine positiv anzubringende Verbesserung bedeutet.
\clearpage
\noindent342\hfill{\small\textbf{BEMERKUNGEN.\quad DREIECKSKRANZ UM OLDENBURG.}}\par\medskip

\par\noindent\hspace*{\parindent}Die Seitengleichung 1) auf S.~336 ist die Bedingung dafür, dass der Werth der Seite \(\mathrm{s}_{1.21}\) wieder erhalten wird, wenn durch das Kranzsystem hindurch gerechnet wird. Es ist
\[
\frac{\mathrm{s}_{1^*.21^*}}{\mathrm{s}_{1.21}}=\frac{\sin a'}{\sin a''}\,.\,\frac{\sin b'}{\sin b''}\ .\ .\ .\frac{\sin v'}{\sin v''},
\]
\noindent also
\[
\begin{aligned}
&\delta\log\mathrm{s}_{1^*.21^*}=-\delta\log\mathrm{s}_{1.21}=-\frac{\delta z_1-\delta z_{21}}{z_1-z_{21}}\\
&\quad=\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''+\ .\ .\ .\\
&\quad+\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Für den briggschen Logarithmus und wenn die Verbesserungen \(\delta a',\ \delta a''\), etc. in Secunden erhalten werden sollen, ist die linke Seite dieser Gleichung mit \(\frac{206265}{\mathrm{Mod.}}\) zu multipliciren.

\par\noindent\hspace*{\parindent}In den Formeln 1) und 2), S.~336 und 337, steht im Original
\[
\frac{\delta(1-21)}{1-21}\ \text{und}\ \delta1\qquad\text{an Stelle von}\quad-\frac{\delta(1-21)}{1-21}\ \text{und}\ -\delta1.
\]
\par\noindent\hspace*{\parindent}Im Jahre 1834 hat \textsc{Gauss} (nach dem »Generalbericht über die mitteleuropäische Gradmessung für das Jahr 1865«, S.~22/23) dem oldenburgschen Vermessungsdirector v.~\textsc{Schrenck} die 21 sphäroidischen, auf \(180^0+\text{Excess}\) abgestimmten Dreiecke des Kranzes um Oldenburg mitgetheilt. In einem Schreiben vom 3.~August 1835 sagt \textsc{Gauss} dazu (nach dem angegebenen Generalbericht, S.~23/24):

\par\noindent\hspace*{\parindent}»Was nun aber die relative Genauigkeit der Dreiecke betrifft, so sind Ew.~Hochw. im Irrthum, wenn Sie die Dreiecke 2--8 [in der Figur auf S.~332 sind dies die Dreiecke \(q,\ p,\ o,\ n,\ m,\ l,\ k\)] den übrigen 9--21 und 1 [in der Figur \(i\) bis \(a\), \(v\) bis \(r\)] entgegenstellen. Der Gegensatz soll vielmehr so sein: 3--16 [in der Figur \(p\) bis \(b\)] \textls[120]{viel} ungenauer, als 17--21 [\(a,\ v,\ u,\ t,\ s\)] und 1 [\(r\)] und 2 [\(q\)]. Die letztern 7 Dreiecke habe ich selbst gemessen mit 12-zölligen Theodolithen, grösster Sorgfalt, Heliotroplicht ohne Ausnahme die Zielpunkte bildend, und unter möglichster Sorge für Festigkeit der Standpunkte, wovon 3 zu ebener Erde. Dagegen sind die 14 andern Dreiecke zu anderm Zwecke, mit schwächerm Instrument (8-zölligem Theodolith), viel geringerm Zeitaufwand, ohne Anwendung von Heliotroplicht und mitunter auf sehr ungünstigen Standpunkten gemessen, wie z.~B. die Thürme von Twistringen und Asendorf und vielleicht auch einige der andern Thürme. Indem ich daher die 7 ersten Dreiecke für so scharf gemessen halte, wie das der Zustand der Kunst nur verstattet, würde ich die Genauigkeit der 14 übrigen nur \(\frac{1}{3}\) so gross, oder ihr Gewicht nur \(\frac{1}{9}\) so gross ansetzen.«

\par\noindent\hspace*{\parindent}Wenn man die Winkelsumme des Siebenecks 4. 6. 10. 12. 16. 19. 21 aus den von \textsc{Gauss} an v.~\textsc{Schrenck} mitgetheilten Winkeln bildet, so beträgt (Generalbericht, S.~24) der Schlussfehler \(14\overset{\prime\prime}{,}900\).
\begin{flushright}\textsc{Krüger.}\end{flushright}
\begin{center}\rule{.26\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{40mm}
\begin{center}
{\Large\bfseries ZUR\par\medskip HANNOVERSCHEN TRIANGULATION.}
\end{center}
\clearpage\null\clearpage
\begin{center}
[I.]\par\medskip
{\Large\bfseries BRIEFWECHSEL}\par\medskip
{\bfseries ZUR HANNOVERSCHEN TRIANGULATION.}\par\bigskip
[1.]\par\medskip
\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 5.~Julius 1816.
\end{center}

\par\noindent\hspace*{\parindent}Vor allen Dingen meinen herzlichen Glückwunsch zu der herrlichen grossen Unternehmung, welche Sie mir in Ihrem letzten Briefe ankündigen. Diese Gradmessung in den k.~dänischen Staaten wird uns, an sich schon, über die Gestalt der Erde schöne Aufschlüsse geben. Ich zweifle indessen gar nicht, dass es in Zukunft möglich zu machen sein wird, Ihre Messungen durch das Königreich Hannover südlich fortzusetzen. In diesem Augenblicke kann ich zwar einen solchen Wunsch in Hannover noch nicht in Anregung bringen, da erst die Astronomie selbst noch so grosser Unterstützung bedarf: allein ich bin überzeugt, dass demnächst unsere Regierung, die auch die Wissenschaften gern unterstützt, dem glorreichen Beispiele Ihres trefflichen Königs folgen werde. Wir würden dann schon einen respectabeln Meridianbogen von \(6\frac{1}{2}\) Grad haben, und leicht würden sich dann auch noch diese Operationen mit den bayerischen Dreiecken in Verbindung setzen lassen. Letztere sind gewiss mit grösster Sorgfalt gemessen, und es ist zu beklagen, dass sie der Publicität entzogen werden.

\par\noindent\hspace*{\parindent}Über die Art, die gemessenen Dreiecke im Calcül zu behandeln, habe ich mir eine eigene Methode entworfen, die aber für einen Brief viel zu weitläufig sein würde. In Zukunft, falls ich bis dahin, wo Sie Ihre Dreiecke gemessen haben, sie nicht schon öffentlich bekannt gemacht haben sollte, werde ich mit Ihnen darüber umständlich conferiren: ja ich erbiete mich, die Berechnung der Hauptdreiecke selbst auf mich zu nehmen.
\par\medskip\noindent IX.\hfill44
\clearpage
\noindent346\hfill{\small\textbf{BRIEFWECHSEL MIT SCHUMACHER.}}\par\medskip

\par\noindent\hspace*{\parindent}Bei dem zweiten Theile Ihrer Unternehmung, der Messung des Längengrades, habe ich nur einen kleinen Zweifel. Ich meinte nemlich, dass die Länder der dänischen Monarchie eher \textls[120]{flach} zu nennen sind, wenigstens keine hohe Berge haben. Ist diese Voraussetzung gegründet, und sind Sie dann dadurch genöthigt, zur Bestimmung des astronomischen Längenunterschiedes einen Zwischenpunkt oder gar \textls[120]{mehrere} zu nehmen, so wird jener Bestimmung, auch wenn sie noch so geschickte Gehülfen und Hülfsmittel haben, doch immer eine kleine Ungewissheit ankleben.

\par\noindent\hspace*{\parindent}Einen grossen Vortheil haben Sie in dem Umstande, dass Dänemark schon einmal trigonometrisch vermessen ist; ich meine natürlich nicht in den gemessenen Winkeln selbst, die weit davon entfernt sind, sich zu einer Gradmessung zu qualificiren, sondern weil jene Operationen Ihnen das Auswählen der Stationspunkte ungemein erleichtern werden. Dies Aufsuchen würde mir bei einer ähnlichen Arbeit gerade das Unangenehmste sein, weil dabei so viele Zeit umsonst verloren wird. Ich habe mir viele Mühe gegeben (in ähnlichen Rücksichten auf künftige Operationen), die von \textsc{Epailly} im Hannoverschen gemessenen Winkel zu erhalten, aber ohne Erfolg.

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Mir war eine interessante Aufgabe eingefallen, nemlich:
\begin{quote}
\noindent»\textbf{allgemein} eine gegebene Fläche so auf einer andern (gegebenen) zu projiciren (abzubilden), dass das Bild dem Original in den kleinsten Theilen ähnlich werde.«
\end{quote}
\par\noindent\hspace*{\parindent}Ein specieller Fall ist, wenn die erste Fläche eine Kugel, die zweite eine Ebene ist. Hier sind die stereographische und die merkatorsche Projection particuläre Auflösungen. Man will aber die \textls[120]{allgemeine} Auflösung, worunter alle particulären begriffen sind, für jede Art von Flächen.

\par\noindent\hspace*{\parindent}Es soll hierüber in dem Journal philomathique bereits von \textsc{Monge} und \textsc{Poinsot} gearbeitet sein (wie \textsc{Burckhardt} an \textsc{Lindenau} geschrieben hat), allein da ich nicht genau weiss, \textls[120]{wo}, so habe ich noch nicht nachsuchen können, und weiss daher nicht, ob jener Herren Auflösungen ganz meiner Idee entsprechen und die Sache erschöpfen. Im entgegengesetzten Fall schiene mir dies einmal eine schickliche Preisfrage für eine Societät zu sein.\quad.\ .\ .\ .\ .\ .

\clearpage
\noindent\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}\hfill347
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 10. September 1818.\end{center}

Ich eile Ihnen anzuzeigen, dass ich von unserm Minister \textsc{Arnswaldt} den
Auftrag erhalten, die zur Verbindung einer hannoverschen Triangulirung mit
der Ihrigen nöthigen Messungen in Lüneburg vorzunehmen und dazu das
Nöthige mit Ihnen zu verabreden. Er macht zugleich mir Hoffnung, dass
demnächst auch die Fortsetzung selbst wohl zu Stande kommen werde, und
es freut mich, dass diese nun durch die in Lüneburg vorzunehmenden Operationen
gesichert werden kann.\ .\ .\ .\ .\ .\ .

\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 20. Mai 1820.\end{center}
\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont[\textsuperscript{*})]}}
\long\def\@makefntext#1{\parindent1.5em\noindent[\textsuperscript{*})\ #1]}
\makeatother
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ In dieser Ungewissheit\footnote{Über \textsc{Schumachers} Aufenthalt.} adressire ich diesen Brief nach Copenhagen
und wünsche sehnlich, dass er Sie treffen und \textls[120]{bald} treffen möge: er
soll Ihnen nemlich die Nachricht anzeigen, dass in Folge eines Schreibens
vom Grafen \textsc{von Münster} aus London, als Antwort meines vor einem Jahre
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont[\textsuperscript{**})]}}
\long\def\@makefntext#1{\parindent1.5em\noindent[\textsuperscript{**})\ #1]}
\makeatother
von Ihnen gefälligst besorgten Briefes\footnote{Abgedruckt in Band IV, S.~482/483.},
\begin{quote}
»der König die Fortsetzung der Gradmessung durch das Königreich
Hannover genehmigt hat«.
\end{quote}
\par\medskip
.\ .\ .\ .\ .\ .
\endgroup

\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 4. März 1821.\end{center}

.\ .\ .\ .\ .\ .\ Es war früher meine Absicht, von Hamburg anzufangen und so
von Norden nach Süden zu messen, allein da ich leider so sehr durch die
Schreibfaulheit und Unzuverlässigkeit aller Künstler, mit denen ich zu thun
habe, hingehalten werde, und bis jetzt noch gar nichts von den nöthigen
Hülfsmitteln in Händen habe, so würden die daraus erwachsenden Verlegenheiten
noch viel grösser sein, wenn ich jenen Plan befolgte. Dieser und noch
\textls[120]{verschiedene andere wichtige} Gründe nöthigen und bewegen mich zu
dem umgekehrten Plan, von Süden nach Norden zu messen.\ .\ .\ .\ .\ .\ .
\par
\makeatletter
\insert\footins{\reset@font\footnotesize\hsize\columnwidth\parindent0pt
\smallskip\hbox to\hsize{\hfil44\textsuperscript{*}}\par}
\makeatother

\clearpage
\noindent348\hfill\textbf{BRIEFWECHSEL MIT SCHUMACHER.}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Wulfsode, 18. September 1822.\end{center}

.\ .\ .\ .\ .\ .\ So viel eine vorläufige Inspection des Terrains urtheilen lässt,
würde es nicht unmöglich sein, \textls[120]{die ganze Linie} von Breithorn bis Eschede
[Scharnhorst] (11220 Meter lang) unmittelbar zu messen. Welch eine herrliche
Basis wäre dies!\ .\ .\ .\ .\ .\ .

\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad [Göttingen, Januar 1825.]\end{center}

.\ .\ .\ .\ .\ .\ Wenn ich alle grössern und kleinern Durchhaue aus den Jahren
1821---1824 zusammen zähle, von solchen, wo vielleicht ein Dutzend Bäume
gefällt sind, bis zu den grössten, so mögen etwa 16 oder 17 Durchhaue vorgekommen
sein. Der Allergrösste, nach der Ausdehnung, war im Becklinger
Holz unweit der Strasse von Bergen nach Soltau.\ .\ .\ .\ .\ .\ .

\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Dangast, 1 Stunde von Varel, 20. Junius 1825.\end{center}

.\ .\ .\ .\ .\ .\ Ich selbst pflege [beim Heliotrop] durch die drei Fussspitzen
einen Kreis zu beschreiben, dessen Centrum als Zielpunkt betrachtet wird.
Bei meinen beiden neuesten Heliotropen ist noch das Centrum selbst durch eine
Spitze bezeichnet, welches viel Bequemlichkeit verschafft.\ .\ .\ .\ .\ .\ .

\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 14. Januar 1829.\end{center}

Da wir noch wenig darüber wissen, ob die Figur der Erde von der Figur
des mittlern Ellipsoids in längern oder in kürzern Undulationen abweicht, so
bin ich jedenfalls der Meinung, dass man am besten thut, immer das mittlere
Ellipsoid zum Grunde zu legen.

Wenn ich jedoch es nicht gerade unbedingt verwerfen will, einmal ein
osculirendes Ellipsoid zum Grunde zu legen, so kann ich dies doch nur da
für zulässig halten, wo man Mittel hat, ein osculirendes Ellipsoid zu bestimmen,
d.\ i.\ ein solches, in dem die Krümmung \textls[120]{sowohl} im Sinne des Meridians,
als in dem darauf senkrechten Sinn der wirklichen Gestalt so nahe wie
möglich kommt. Dies ist aber bloss aus der Verbindung von \textls[120]{Messungen}
in beiderlei Sinn zu erhalten (Breiten- und Längen-Gradmessung).\ .\ .\ .\ .\ .\ .

\clearpage
\noindent\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}\hfill349
\par\medskip
\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont\textsuperscript{*})}}
\makeatother
Wenn ein Meridian nicht wirklich elliptisch ist, so kann man allerdings
eine Ellipse berechnen, die sich an zwei Stücke eines Bogens anschliesst, und
man mag dies meinethalben eine osculirende Ellipse nennen; allein durch
Umdrehung dieser Ellipse um \textls[120]{ihre} kleine Axe\footnote{Von der man nur sagen kann, dass sie der Erdaxe parallel ist, ohne mit ihr zusammen zu fallen, ja von der sie in der Regel weit abstehen wird.} entsteht keine Fläche, die
man osculirendes Ellipsoid nennen darf, oder mit andern Worten, zwischen
dem wirklichen Werth des Längengrads und demjenigen Längengrad, den man
auf dem durch Umdrehung jener osculirenden Ellipse [entstandenen Ellipsoid]
berechnet, ist gar kein Zusammenhang. Durch Verwechselung beider setzt
man sich den grössten Fehlern aus.\ .\ .\ .\ .\ .\ .
\endgroup
\begin{center}\rule{.26\linewidth}{.4pt}\end{center}

\begin{center}
[2.]\par\medskip
\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 26.~December 1821.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Der vorige Sommer ist grösstentheils mit Vorbereitungen zum Trianguliren und dem Trianguliren selbst zugebracht.\quad.\ .\ .\ .\quad Die Winkel in Sternwarte, Meridianzeichen, Hohehagen, Hils, Brocken sind gemessen; nur am letzten Punkte ist der Winkel zwischen \textls[120]{Inselsberg} und andern Punkten missglückt, weil das unerhört schlechte Wetter während der Zeit, wo dort der Heliotrop war, fast alles Beobachten untersagte.
Nur einmal auf eine halbe Stunde konnte die Richtung kümmerlich gemessen werden, was aber mit andern frühern ebenso kümmerlichen Messungen, wo einmal auf das Haus, das andere Mal auf \textsc{Enckes} Sextanten-Viceheliotrop 3 Minuten vor Sonnenuntergang pointirt wurde, nicht gut harmonirt.

\par\noindent\hspace*{\parindent}Der Umstand, dass ich nur Einen Heliotrop zu meiner Disposition hatte, hielt ungemein auf.
Bei meinem Aufenthalt auf dem Hils musste der Heliotrop successive von Lichtenberg zum Meridianzeichen, dem Brelingerberg und Deister übergehen; ebenso wie ich auf dem Brocken war, reiste jener von Lichtenberg zum Hils, Hohehagen, Inselsberg.
Die wenigsten der Winkel haben also unmittelbar gemessen werden können; ich hatte auf diesen beiden
\par\clearpage
\noindent350\hfill{\small\textbf{BRIEFWECHSEL MIT BESSEL.}}\par\medskip
\noindent Stationen mehrere andere an sich sichtbare Punkte ausgewählt und maass allezeit, was sich eben messen liess.
Ich sehe aus dem 4.~Bande der Base du système métrique, dass die Franzosen in Spanien es ebenso gemacht haben; sie haben aber die Messungen nicht richtig combinirt.
Wenn ich im nächsten Jahre meine Triangulirung fortsetze, wird es besser gehen, indem ich zwei Heliotrope mehr haben werde.
Meinen zum Viceheliotrop eingerichteten Sextanten habe ich immer bei mir geführt und zu telegraphischen Zeichen gebraucht.
Es geht damit ganz vortrefflich, nur dass, weil jener Viceheliotrop auf Winkelabstände unter etwa \(138^{0}\) begrenzt ist, ich nicht immer zu jeder Tageszeit ihn brauchen konnte; künftiges Jahr würde ich zu diesem Zweck in der Regel einen der Heliotrope bei mir behalten.

\par\noindent\hspace*{\parindent}Die grösste Entfernung, wo das Heliotroplicht mit blossen Augen gesehen, ist die vom Brocken zum Hohehagen, indem am letztern Orte meine auf dem Brocken gegebenen telegraphischen Zeichen so gesehen wurden; die Entfernung ist \(9\frac{1}{3}\) geographische Meilen; es gehören dazu aber wohl günstige Umstände.
Bei Entfernungen bis 6 Meilen habe ich (trotz des Verlustes an Licht beim Gebrauch der Lorgnette), wenn die Umstände nur leidlich günstig waren, das Heliotroplicht mit blossem Auge bequem gesehen, ebenso in den Vormittagsstunden das Heliotroplicht vom Hils zum Brocken (\(7\frac{1}{2}\) Meilen).
Die Spiegelfläche ist \(2\frac{1}{2}\) Quadratzoll, bei den beiden neuen Heliotropen habe ich \(6\frac{1}{4}\) Quadratzoll genommen; mässigen kann man das Licht leicht, bei grossen Entfernungen kann es aber doch Fälle geben, wo das stärkere Licht angenehm ist; so drang einen Tag das Licht vom Brelingerberg zum Hils nur kurze Zeit durch, \textls[120]{obgleich} (oder vielmehr richtiger \textls[120]{weil}) ein völlig wolkenloser Himmel war.
An solchen Tagen ist in der Regel die Durchsichtigkeit der Atmosphäre am geringsten; ich erinnere mich eines solchen Tages, wo das Heliotroplicht vom Deister zwar recht gut zu sehen war, aber nicht benutzt werden konnte, weil keiner der übrigen Gegenstände, selbst nicht einmal das nur wenig über eine Meile entfernte Einbeck gesehen werden konnte.

\par\noindent\hspace*{\parindent}Einen sehr wesentlichen Vorzug hat das Heliotroplicht vor jedem andern Signale, worüber ich oft artige Erfahrungen gemacht habe; nemlich das Heliotroplicht sieht man desto besser, je stärker man vergrössert, irdische Signale hingegen (bei grossen Entfernungen) desto schlechter, denn bei letztern ist es vorzüglich die \textls[120]{Blässe}, die das Sehen hindert; von Hannover habe ich
\par\clearpage
\noindent{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill351\par\medskip
\noindent z.~B.\ auf dem Brocken, obgleich ich den Platz nach Höhe und Azimuth genau wusste, niemals eine Spur sehen können.
An dem Tage, wo ich das kümmerliche Heliotroplicht vom Inselsberg erhielt (\textls[120]{bloss} Schuld des Wetters, denn bei einigermassen günstiger Luft musste das Heliotroplicht von \(2\frac{1}{2}\) Quadratzoll Fläche noch überreichlich hell sein), sah ich dies zwar im Fernrohr des Theodolithen noch ziemlich gut, konnte damit aber keine Spur vom Umriss des Berges erkennen; dagegen sah mein Gehülfe diesen Umriss ganz leidlich in einem an sich sehr elenden Fernrohr von schwacher Vergrösserung, konnte damit aber das Heliotroplicht nur selten sehen.
Die Sache erklärt sich leicht; auch bei der stärksten Vergrösserung bleibt das Heliotroplicht ein Punkt und dessen Licht ist immer dasselbe, aber der Grund ist desto düsterer, je stärker man vergrössert etc.

\par\noindent\hspace*{\parindent}Grosse Signale habe ich nur zwei gebaut, auf dem Hohehagen und Hils, und vermuthlich wäre auch dies unterblieben, wenn mein Heliotrop sechs Wochen früher vollendet gewesen wäre.
Das Hils-Signal projicirt sich vom Brocken aus gegen nahen dunkeln Hintergrund; während des ganzen Monats, den ich auf dem Brocken zubrachte, habe ich jenes nur zweimal überhaupt \textls[120]{sehen} und nur auf etwa zwei Minuten so sehen können, dass ein Winkel sich hätte messen lassen; das Hohehagen-Signal projicirt sich gegen die entferntern Casselschen Berge, war öfters zu sehen und auch ein paar Mal zu beobachten, obwohl ich, hätte ich nicht den Heliotrop dahin geschickt, auch meine Winkelmessung nicht voll bekommen hätte.
Ausser der schweren Sichtbarkeit, Kosten und Zeitaufwand haben die Signalthürme noch eine sehr unglückliche Seite, den Reiz, welchen sie dem rohen Muthwillen zur Zerstörung darbieten.
Leider ist mein Hohehagen-Signal seit kurzem fast ganz verwüstet, und ich werde glücklich sein, wenn ich nur den Punkt mit hinreichender Schärfe wiederfinden kann.

\begin{center}
\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 15.~November 1822.
\end{center}

\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont\textsuperscript{*})}}
\long\def\@makefntext#1{\parindent1.5em\noindent\textsuperscript{*})\ #1}
\makeatother
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Die ausserordentlichen Schwierigkeiten, ein Dreiecksnetz in der Lüneburger Heide zu führen, kannte ich schon aus \textsc{Epaillys} Bericht, der es geradezu für unmöglich erklärt und seine Dreiecke, um den südlichen Theil von
\par\clearpage
\noindent352\hfill{\small\textbf{BRIEFWECHSEL MIT BESSEL.}}\par\medskip
\noindent Hannover mit Hamburg zu verbinden, über Bremen, die Weser herunter und so die Elbe wieder herauf geführt hat.
Und doch hatte er grosse Vortheile vor mir voraus; er beobachtete durchaus oben in seinen Signalthürmen, wo er sich viel leichter weitere Aussicht verschaffen konnte als ich, der überall zu ebener Erde gemessen hat; er brauchte beim Aushauen der Waldungen viel weniger auf Schonung Rücksicht zu nehmen; überall freier Transport, freie Arbeiter, etc., während ich alles ohne Ausnahme mit baarem Gelde bezahlen muss und oft die Kosten so sehr sehr weit über meine Vermuthung hinausgehen sehe; er hatte eine ganze Brigade von Ingenieurs zu Gehülfen, etc.
Diese Erwägungen liessen mich meine erste Recognoscirungsreise nicht ohne Ängstlichkeit vornehmen (gegen Ende Aprils).
Anfangs ging es selbst besser als ich erwartet hatte; ich fand, dass Garssen und Falkenberg sich unmittelbar mit Deister und Lichtenberg verbinden liessen; aber bei den Untersuchungen, wie von jenen beiden Punkten die Dreiecke weiter nördlich bis Lüneburg geführt werden könnten, fand ich das Terrain so widerspenstig, dass ich mehrere Male die Möglichkeit eines glücklichen Erfolgs bezweifelte und befürchtete, das ganze Unternehmen aufgeben zu müssen.
Das Land überall flach, keine dominirende Punkte, überall Holz, theils in grossen Waldungen, wie der Hassel, der Lüsing, das Becklinger Holz, etc., theils in unzählbaren kleinern Kämpen, die sich schachbrettartig vor einander schieben.
Die Versuche meines Gehülfen, auf der Westseite etwas brauchbares aufzufinden, waren ganz ohne Erfolg; mir selbst gelang es endlich nach den beschwerlichsten Versuchen, gleichsam im Herzen der Heide zwei Dreiecke 9.~10.~12 [Falkenberg-Hauselberg-Wulfsode] und 10.~12.~13 [Hauselberg-Wulfsode-Wilsede] zu etabliren; allein ich überzeugte mich zugleich, dass ich bei \textls[120]{dieser} Gattung von Arbeiten bald unterliegen würde, und setzte daher die weitere Aufsuchung einer Möglichkeit, diese Dreiecke mit den südlichern zu verknüpfen und weiter nördlich fortzuführen, auf die spätere Zeit hinaus, wo ich stärkeres Gehülfenpersonal (ich hatte nur einen Officier zur ersten Reise mitgenommen) und alle meine Instrumente bei mir haben würde.
Ich fing daher Mitte Junius die wirklichen Messungen in Lichtenberg an, und meine Hoffnung ist später auch so ziemlich erfüllt.
Da es ganz unmöglich befunden wurde, Garssen vermittelst Durchhaus mit Hauselberg zu verknüpfen, so wurde nach langem Suchen noch ein nördlicherer Punkt 14 [Scharnhorst]
\par\clearpage
\noindent{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill353\par\medskip
\noindent gefunden, der mehr Hoffnung darbot.
Allein später zeigte sich dies absolut unmöglich, da der Wald zwischen 10 [Hauselberg] und 14 [Scharnhorst] auf zu hohem oder vielmehr nicht genug niedrigem Terrain lag, und ich musste mich glücklich schätzen, noch einen andern Punkt, Breithorn, zu finden, womit es endlich gelang.
Inzwischen war auch die Linie 9.~13 [Falkenberg-Wilsede] vermittelst eines sehr bedeutenden Durchhaus geöffnet und so hätte nun 10 [Hauselberg], wenn man 11 [Breithorn] früher gekannt hätte, ganz wegbleiben können.
Allein ich behielt jenen Punkt mit bei, und halte es für einen überaus schätzbaren Vortheil, dass in meinem Systeme drei Vierecke vorkommen, in denen alle sechs Richtungen wirklich hin und zurück gemessen sind.
Nachdem alle Winkel vorher in jedem Dreieck zur gehörigen Summe gehörig ausgeglichen waren, bedurfte es nur noch sehr kleiner Modificationen, meistens unter \(0^{\prime\prime}{,}1\), um diese drei Vierecke in volle Harmonie zu bringen.
Es wäre zu wünschen, dass man bei jeder Messung \textls[120]{solche} Prüfungen hätte.
Es gibt Messungen, wobei die Summen der drei Winkel überall zum Bewundern stimmen, und wo eine solche Prüfung zeigt, dass manche Winkel um \(2^{\prime\prime}\) bis \(3^{\prime\prime}\) gewiss unrichtig sind.
In der That ist die Prüfung vermittelst der Summe der Winkel à la portée von jedermann; die durch Diagonalen ist es weniger, so leicht sie auch für einen Mathematiker ist, und man kann sich der Vermuthung nicht erwehren, dass die erstere Prüfung zuweilen dazu gedient haben mag, wenn auch nicht die Beobachtungen zu verfälschen, doch etwas zu \textls[120]{wählen} (man bemerkt eine Tendenz dazu selbst bei \textsc{Delambre}).
Nördlich von Wulfsode ist zum Glück noch der Timpenberg gefunden, der unmittelbar mit Hamburg verbunden werden kann; der versuchte Durchhau von Timpenberg nach Lüneburg ist missglückt, weil das Land dazwischen zu wenig deprimirt war.
Die Richtungen von 10 nach 11 und von 11 nach 14 haben grosse Durchhaue erfordert.
Immer machte ich es mir zum Gesetz, mit der Rechnung allen Messungen, wie ich sie erhalten hatte, gleichen Schritt zu halten (bis auf die allerletzte Zeile), und nur dadurch ist es möglich geworden, alle Durchhaue mit der äussersten Präcision so durchzuführen, dass auch nicht Ein Stamm ohne Noth gefällt ist, oder die Unmöglichkeit der Durchhaue so früh wie möglich bestimmt zu erkennen.
So wusste ich z.~B.\ die Depression, unter der 14 [Scharnhorst] in 10 [Hauselberg] oder 20 [Lüneburg in 19 [Timpenberg] erscheinen musste, genau voraus; für den ersten
\par\smallskip\noindent{\footnotesize IX.}\hfill{\footnotesize45}\par
\clearpage
\noindent354\hfill{\small\textbf{BRIEFWECHSEL MIT BESSEL.}}\par\medskip
\noindent Fall war schon das Terrain vor dem Holz zu hoch, im zweiten, nachdem ein schmaler Spalt 2000 Schritt weit fortgeführt war.
Ich habe von Wilsede aus noch einen Punkt [Nindorf] 3000 Meter nördlich von Timpenberg festgelegt, der unmittelbar mit 20 [Lüneburg], 21 [Lauenburg], 23 [Hamburg] communicirt und wahrscheinlich mit 19 [Timpenberg] verknüpft werden kann, aber die ganze Strecke dahin muss durchgehauen werden.
Auf Timpenberg habe ich die Winkel zwischen 12 [Wulfsode], 13 [Wilsede], 23 [Hamburg] erst vorläufig gemessen, alle südlichern Punkte sind absolvirt sowie Wilsede.
Bei Scharnhorst bin ich zuletzt gewesen; dieser Punkt liesse sich vermittelst leichter Durchhaue mit Lichtenberg und Deister unmittelbar verbinden, wodurch Garssen entbehrlich würde; allein es wäre unmöglich gewesen, die Brauchbarkeit jenes Punkts zu Anfang auszumitteln.
Dieser Punkt wie mehrere andere sind ganz unscheinbare Plätze, von denen man gar nicht vermuthen sollte, dass sie so vielen Werth haben.
Bei vielen Richtungen, z.~B.\ von Lichtenberg nach Garssen und von Lichtenberg nach Falkenberg, geht die Linie so knapp über die Zwischenhindernisse, dass [der Zielpunkt] bei gewöhnlicher Refraction nur \textls[120]{wenige Secunden} sich darüber erhebt und nur zuweilen \(30^{\prime\prime}\) bis \(40^{\prime\prime}\) erreichte; von Falkenberg nach Wulfsode und vice versa kam das Licht bei schwächerer Refraction \textls[120]{gar nicht} herüber und hob sich immer erst in den spätern Nachmittagsstunden herauf.
Vom Lichtenberg selbst sah ich auf dem Falkenberg selten etwas und vice versa, das Heliotroplicht schwebte fast immer im freien Himmel (Distanz 85542 Meter); der grossen Distanz ungeachtet stimmen die Messungen ebenso gut oder vielmehr fast besser als auf ganz kleinen Distanzen von 10000 Meter Entfernung, wo das Heliotroplicht noch immer fast zu stark ist, wenngleich der Spiegel bis auf eine Öffnung von wenigen Quadratmillimetern bedeckt war.
Um an Zeit zu gewinnen, habe ich öfters auch selbst in Distanzen von 3 bis 4 bis 5 Meilen auf meine steinernen Postamente, \(3\frac{1}{2}\) Fuss hoch, selbst pointirt.
Dadurch sind die Messungen hin und wieder etwas weniger genau geworden, als wenn ich bloss Heliotroplicht gebraucht hätte, allein dann wäre ich in diesem Jahre lange nicht so weit gekommen.
Der grösste Fehler der Summe der drei Winkel war in diesem Jahre \(1^{\prime\prime}{,}76\), auch \textls[120]{überhaupt}\footnote{In 19 Dreiecken.} der grösste nächst dem
\par\clearpage
\noindent{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill355\par\medskip
\noindent im Dreieck 4.~5.~6 [Hohehagen-Hils-Brocken], wo er \(3^{\prime\prime}{,}7\) beträgt und hauptsächlich dem schwierigen Pointiren auf den Brockenhaus-Thurm zuzuschreiben ist, welcher bei Sonnenschein nie gut geschnitten werden kann wegen der Phase.
Gern mässe ich die Winkel dieses Dreiecks, wenn es die Zeit erlaubte, noch einmal nach.
In diesem Jahre hatte ich oft drei Heliotrope zugleich in Activität, deren einen mein Sohn besorgte; es ist in der That ein prachtvoller Anblick.
Die Nachricht, welche ein gewisser \textsc{Schubach} über die Heliotrope im [Astronomischen] Jahrbuch 1825 gegeben hat, beruht auf einem Irrthum und hat gar nichts mit meinen Heliotropen gemein; diese sind künstliche Instrumente, deren Einrichtung mir erst \textls[120]{sehr viele} Mühe gekostet hat, die nun aber auch, wie ich glaube, nichts zu wünschen übrig lassen.
Ich habe von beiden Einrichtungen, die unter sich ganz verschieden sind, Exemplare für den General \textsc{Müffling} hier anfertigen lassen, auch \textsc{Gerling} hat zwei erhalten; vielleicht kann ich bald in \textsc{Schumachers} Astronomischen Nachrichten Abbildungen davon geben.
Zum Telegraphiren und um bei grossen Entfernungen den gegenüberstehenden Heliotropen erst die Richtung zu zeigen, brauchte ich oft einen grossen Spiegel von einem Fuss Quadrat, welcher wieder auf andere Art gelenkt wurde.
Der Anblick davon ist nach der Beschreibung meiner Gehülfen höchst prachtvoll gewesen; auf vier Meilen weit hat es dem blossen Auge zuweilen \textls[120]{wehe} gethan, lange hinzusehen. --- Doch jetzt genug hievon.

\par\noindent\hspace*{\parindent}Ihre Art, geodätische Beobachtungen zu behandeln, habe ich mit Vergnügen in \textsc{Schumachers} Astronomischen Nachrichten gesehen.
Sie wissen, dass dieser Gegenstand mich schon vor vielen Jahren beschäftigt hat.
Da Ihren Arbeiten nicht leicht etwas beigefügt werden kann, so würde, hätten unsere Wege sich begegnet, jene Bekanntmachung meine eigene Arbeit überflüssig gemacht haben.
Allein die Art, wie ich diesen Gegenstand behandelt habe, ist von der Ihrigen durch und durch verschieden, und so werde ich also in Zukunft bei Bekanntmachung meiner Messungen auch meine theoretischen Arbeiten ausführlich entwickeln.
Ich hoffe darin manches unerwartete geben zu können.
Aber diese Untersuchungen hängen mit einem reichen, fast unerschöpflich reichen Felde zusammen, und ich fühle oft mit inniger Wehmuth, bei dieser wie bei so vielen andern Gelegenheiten, wie meine äussern Verhältnisse mich an weitaussehenden theoretischen Arbeiten hindern.
Wenn solche ganz gedeihen sollen, muss man sich ihnen ganz hingeben können und nicht
\par\smallskip\noindent\hfill{\footnotesize45\textsuperscript{*}}\par
\clearpage
\noindent356\hfill{\small\textbf{BRIEFWECHSEL MIT BESSEL.}}\par\medskip
\noindent durch so heterogene Arbeiten wie Collegia lesen, alles kleinliche Detail beim Observiren und Rechnen der Beobachtungen, etc.\ etc.\ stündlich gehindert werden.\ .\ .\ .\ .\ .\ .

\par\noindent\hspace*{\parindent}Die Fatigen im heissen Sommer sind oft äusserst angreifend für mich gewesen, zuweilen so, dass ich glaubte, ich würde ihnen erliegen.
Auch das ist eine grosse Beschwerde bei den Arbeiten in der öden Lüneburger Heide, dass man öfters nur ein schlechtes Unterkommen und doch selbst ein solches nur meilenweit vom Arbeitspunkte haben kann.
Bei kühlem Wetter, welches meiner Constitution besser zusagt, befand ich mich im allgemeinen immer leidlich wohl, und jetzt kann ich über mein Befinden nicht klagen.\ .\ .\ .\ .\ .\ .

\par\noindent\hspace*{\parindent}Sie können aus obigem Bericht selbst sehen, was zur Vollendung meiner Triangulirung noch fehlt, aber einen eigentlichen Plan für nächsten Sommer kann ich jetzt noch nicht machen, es wird dabei auch vieles auf \textsc{Schumachers} Cooperation ankommen.
Es wäre \textls[120]{möglich}, dass ich, wenn ich mich bloss auf das Indispensable beschränke, schon im April und Mai die Dreiecke beendige und dann hieher zurückkomme; vielleicht im Julius hier und im August an einem nördlichern Punkte (Celle, Harburg, Hamburg?) mit dem Zenithsector messe.
Es könnte aber auch sein, wenn ich die Kosten nicht zu scheuen brauche, dass ich noch den ganzen Sommer auf die Triangulirung wende, um alles zur möglich grössten Vollkommenheit zu bringen.

\par\noindent\hspace*{\parindent}Vor einigen Tagen habe ich aus München ein Universalinstrument erhalten, das ich vor zwei Jahren vorzüglich behuf der Azimuthe bestellt hatte.
Inzwischen scheint nach meiner vorläufigen Reduction das von meinem Passageninstrument entlehnte und bis Hamburg übertragene Azimuth von dem, was mir \textsc{Schumacher} mitgetheilt hat (er hat auch vorläufig den Winkel zwischen Lüneburg und Wilsede, von wo ich ihm Heliotroplicht zusenden liess, gemessen), noch nicht \(1^{\prime\prime}{,}5\) zu differiren und also eine Azimuthmessung von meiner Seite an andern Punkten wohl ziemlich überflüssig zu sein.
Ob ich mich veranlasst sehen werde, mit dem Universalinstrument auch Polhöhen an mehrern Punkten zu messen, wird sich zeigen, wenn ich das Instrument erst eine Zeit lang gebraucht habe.
Es ist gut gearbeitet, scheint mir aber für den Gebrauch nicht recht bequem zu sein, besonders für ein kurzsichtiges Auge, welches zum Ablesen bei den Stellkreisen nicht gut zu kann.
Auf alle Fälle muss es sehr ermüdend sein, viel damit zu beobachten.
Meine Hori-
\par\clearpage
\noindent{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill357\par\medskip
\noindent zontalwinkel habe ich alle mit einem 12-zölligen Theodolithen gemessen, der ein sehr vortreffliches Instrument ist.
Mit dem Zenithsector habe ich im vorigen Winter nur wenige Messungen gleichsam zur Probe gemacht; optische Kraft und Bequemlichkeit des Gebrauchs stehen dem \textsc{Reichenbach}schen Meridiankreis sehr nach.

\par\noindent\hspace*{\parindent}Meine Gradmessung als solche kann eigentlich für sich allein kein sehr wichtiges Resultat liefern; ich weiss aber nicht, wann die Vollendung der \textsc{Schumacher}schen zu hoffen ist.
So viel ich weiss, hat er seine Dreiecke erst etwa ein Drittel der ganzen Länge geführt, auch die Zenithsector-Messungen in Skagen sind bloss von seinem Gehülfen \textsc{Caroc} gemacht.
Die genaue Länge seiner Basis (circa 6000 Meter) kenne ich noch nicht; erst in diesem Herbst wollte er sie mit Hamburg verbinden, in seinem letzten Briefe erwähnt er aber gar nichts davon.
Ich könnte nun zwar selbst eine Basis messen und die Linie von Breithorn bis Scharnhorst scheint in ihrer ganzen Länge (11220 Meter) keine unübersteigliche Hindernisse darzubieten.
Allein auch abgesehen von den grossen Kosten gestehe ich, mich vor einer so höchst langweiligen Arbeit zu scheuen.
Meinen trigonometrischen Messungen habe ich immer eine interessante Seite abgewinnen können, da ihre tägliche Reduction immer einige Unterhaltung gab\footnote{Meine Beobachtungsmanier war, immer zu messen, was sich eben gut messen liess, ohne Rücksicht, ob es ein unmittelbarer Dreieckswinkel war. An manchen Stationen nahm ich einige Hülfspunkte, um auch dann nicht müssig zu sein, wenn nur Ein Heliotrop leuchtete. Die Franzosen haben, wie ich sehe, etwas ähnliches in Spanien gethan, aber die Messungen ganz unrichtig ausgeglichen.}.
Ich schnitt überdies auch alle sichtbaren Objecte bei Gelegenheit, um mich für die Landesgeographie nützlich zu beweisen, und ich muss sagen, dass ich dieses Geschäft mit seinen täglichen Ausgleichungen so lieb gewann, dass das Bemerken, Ausmitteln und Berechnen eines neuen Kirchthurms wohl ebenso viel Vergnügen machte, wie das Beobachten eines neuen Gestirns.
(Vor Gott ist's am Ende auch wohl einerlei, ob wir die Lage eines Kirchthurms auf einen Fuss oder die eines Sterns auf eine Secunde bestimmt haben.)
Allein bei einer Basismessung, sobald sie einmal im Gange ist, sehe ich für den Verstand auch gar nichts, was ihn reizen oder unterhalten könnte, und man muss sich bei einer vielleicht zwei Monate dauernden angestrengten täglichen Arbeit lediglich mit dem Gedanken auf-
\par\clearpage
\noindent358\hfill{\small\textbf{BRIEFWECHSEL MIT BESSEL.}}\par\medskip
\noindent recht halten, dass es eben doch einmal geschehen \textls[120]{muss}, um zuletzt eine Zahl zu haben.

\par\noindent\hspace*{\parindent}Die grosse Genauigkeit im Messen horizontaler Winkel durch Heliotroplicht auf die ungeheuersten Distanzen, und die Genauigkeit, womit man durch Universalinstrumente absolute Azimuthe messen kann, lassen mich glauben, dass man gegenwärtig eine Längengradmessung in schicklichem Terrain mit viel Vortheil ausführen könnte, indem man den Längenunterschied nicht auf Zeitbestimmung, sondern auf die Convergenz der Meridiane gründete.
Von den Pyrenäen sieht man den Mont Ventoux, von diesem die Alpen, von diesen bis Steiermark, von da bis Ungarn, etc.
Freilich wächst hiebei die Genauigkeit nicht wie beim Meridianbogen, wie die ganze Länge des Bogens (den eigentlich geodätischen Theil kann man dabei als fehlerfrei betrachten); also wenn man sich Stücke von ungefähr gleicher Grösse denkt, wächst beim Breitengrade die Genauigkeit wie die Anzahl der Stücke, beim Längengrade ebenfalls, wenn der Längenunterschied der Endpunkte astronomisch, z.~B.\ durch Sternbedeckungen, beobachtet wird; hingegen bei der Convergenz der Meridiane nur wie die Quadratwurzel der Zahl der Stücke (ungefähr); allein ich glaube doch, dass bei \textls[120]{sehr grossen} Stücken dies Verfahren mehr Genauigkeit gibt, als man z.~B.\ erhalten kann, wenn man den Längenunterschied durch Pulversignale vermittelst \textls[120]{Zeitbestimmung} sucht.
Am vortheilhaftesten wäre dies Verfahren in nördlichen Gegenden, wenn es dort sehr grosse Fernsichten gibt.
Sollten diese nicht in Norwegen und Schweden oder in einigen Gegenden von Russland zu finden sein?

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Ich bin jetzt noch beim Ausgleichen, was ich leider einmal ganz umsonst gemacht habe, da durch ein Versehen von einer Station ein fehlerhaftes Tableau aufgenommen war.
Bei meiner Behandlung reagirt gewissermaassen jeder z.~B.\ in Wilsede gemessene Winkel auf alle übrigen bis Göttingen hin.
Ich werde Ihnen künftig einige Resultate anzeigen.
Nach vorläufiger Rechnung, Göttingen zu \(51^{0}\,31^{\prime}\,48^{\prime\prime}{,}7\) angenommen, fällt Hamburg in \(53^{0}\,33^{\prime}\,1^{\prime\prime}{,}76\), und \(0^{0}\,2^{\prime}\,2^{\prime\prime}{,}97\) östlich von Göttingen, das Absolute vorläufig auf \textsc{Zachs} Basis gestützt.
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .
\endgroup

\par\clearpage
\noindent{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill359\par\medskip
\begin{center}
\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 5.~November 1823.
\end{center}
\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont[\textsuperscript{*})]}}
\long\def\@makefntext#1{\parindent1.5em\noindent[\textsuperscript{*})\ #1}
\makeatother

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Ich habe einen Theil des Jahrs damit zugebracht, den noch übrigen Theil meiner trigonometrischen Messungen im Norden: von Timpenberg, Nindorf, Lüneburg bis Hamburg zu absolviren; dann auch vorläufig die weiter westlich liegende Gegend, nach Bremen zu, zu recognosciren, da unser Gouvernement eine weitere Fortsetzung der Messungen nach Westen zu, bis zur holländischen Grenze und zum Anschluss an die \textsc{Krayenhoff}schen Dreiecke, wünscht; endlich zuletzt habe ich noch einmal den Brocken und Hohehagen besucht, da theils die Winkel des Dreiecks Hohehagen-Hils-Brocken im Jahr 1821 unter sehr ungünstigen Umständen gemessen, theils jetzt noch die damals missglückte Verbindung des Brockens mit dem Inselsberg zu effectuiren war, sowie auch jetzt noch der hessische Dreieckspunkt Meisner angeknüpft werden sollte.
Ich habe diese Zwecke \textls[120]{meistens} zu meiner Zufriedenheit erreicht; nur den Hils hätte ich gern auch noch einmal besucht, um den Winkel dort genauer zu messen; die vorgerückte Jahreszeit hat mich aber daran gehindert.
Diesen Umstand abgerechnet, kann ich jetzt die Triangulirung zur Gradmessung, so weit sie zu meinem Ressort gehört, als geendigt ansehen.
Astronomische Beobachtungen sind noch keine weiter gemacht, als die zur Orientirung meiner ersten Dreiecksseite gehören.
Ob \textls[120]{ich} den oben erwähnten Plan der Fortsetzung der Messungen nach Westen noch ausführe, ist übrigens noch sehr ungewiss.
Es ist manches dafür, manches, fast noch mehr, dagegen, auch abgesehen davon, dass vielleicht noch die Möglichkeit einer Änderung meiner äussern Lage eintreten könnte\footnote{Es handelte sich um die Berufung nach Berlin.]}.\par

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Ich habe das System meiner Hauptdreiecke in diesen Tagen sorgfältig ausgeglichen, so dass nicht nur die Summe der Winkel jedes einzelnen Dreiecks, sondern auch die Verhältnisse der Seiten in den gekreuzten Vierecken und Fünfecken genau harmoniren, und zwar ohne alle Willkür, ohne Auswählen, ohne Ausschliessen, alles nach der Strenge der Probabilitätsrechnung.
Es sind zusammen 26 Dreiecke, worin alle Winkel von mir selbst beobachtet sind.
\par\clearpage
\noindent360\hfill{\small\textbf{BRIEFWECHSEL MIT BESSEL.}}\par\medskip
\noindent Die grösste Summe der Fehler ist \(2^{\prime\prime}{,}2\) in einem Dreiecke, wo bei einer Seite das Pointiren sehr schwierig war; die nächst grösste ist \(1^{\prime\prime}{,}8\).
Keine der 76 vorkommenden Richtungen ist bei der Ausgleichung um eine ganze Secunde geändert; die grösste Änderung beträgt \(0^{\prime\prime}{,}813\) bei der oben erwähnten Seite von Nindorf nach Hamburg.
Was ich nach meiner neuen Probabilitätstheorie den mittlern Fehler nenne, bei den Richtungen, ist \(0^{\prime\prime}{,}48\).
\par\endgroup

\begin{center}
\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 20.~November 1824.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Ich habe in diesem Jahre 12 Stationen besucht und bin mit den Dreiecken bis an die Weser (der entfernteste Punkt auf der Garlster Heide zwischen Osterholz und Vegesack) gekommen.
Die dritten Winkelpunkte liess ich anfangs immer zurück, und als ich nach der Mitte Augusts Bremen verliess, hatte ich noch 6 Plätze zu besuchen.
Mit allen ging es noch erträglich, aber bei dem letzten, dem Wilseder Berge, quälte mich das schlechte Wetter so, dass ich trotz einem dreiwöchentlichen Aufenthalt nicht ganz zu meiner Zufriedenheit fertig wurde; ich musste zuletzt einen Schlusstermin setzen und kam Ende Octobers nach Göttingen zurück.

\par\noindent\hspace*{\parindent}Ich behalte mir vor, Ihnen künftig ausführlicher über den Erfolg der Messungen, die grossen Schwierigkeiten, mit denen ich zu kämpfen gehabt (eine davon, das ewige Moorbrennen, wird Ihnen selbst noch im Gedächtniss sein), und manche interessante Phänomene, die sich dabei ergeben haben, zu schreiben.\quad.\ .\ .\ .\ .\ .

\begin{center}
\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 12.~März 1826.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Den grössten Theil des vorigen Sommers habe ich im Bremischen und Oldenburgschen mit meinen Messungen zugebracht.\quad.\ .\ .\ .\ .\ .

\par\noindent\hspace*{\parindent}Was meine Messungen betrifft, so habe ich deren trigonometrischen Theil, wenigstens dem Buchstaben nach, vollendet; meine Seite Varel-Jever schliesst sich an die \textsc{Krayenhoff}schen Dreiecke.
Ob sie aber wirklich geendigt sind, weiss ich selbst noch nicht.
Meine Winkelmessungen in Jever geben \textls[120]{ganz enorme} Unterschiede von den \textsc{Krayenhoff}schen, die bis auf \(15^{\prime\prime}\) gehen.
Ihre Quelle
\par\clearpage
\noindent{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill361\par\medskip
\noindent kann ich nicht mit Gewissheit angeben.
Meine eigenen Winkel verbürge ich bis auf eine Secunde.
Die Differenzen würden sich erklären lassen, wenn ich annehmen dürfte, dass \textsc{Krayenhoffs} Centrum der Station von dem meinigen (ich habe eine Etage tiefer beobachtet) ein Meter entfernt liegt.
Die Aufschlüsse, die ich von \textsc{Krayenhoff} erhalten habe, sind unbefriedigend in Rücksicht auf das Centriren; im allgemeinen aber geht daraus hervor, dass seine Winkelmessungen in dortiger Gegend lange nicht die Schärfe haben wie die meinigen.
Er hat in Ostfriesland ein schlechteres Instrument gebraucht; aus vielen Winkelreihen hat er immer nur diejenigen beibehalten, die am besten zu passen schienen (ohne anzugeben, wie viel die andern abwichen) und selbst unter den beibehaltenen in Jever finden sich Differenzen von \(4^{\prime\prime}\).
Unter diesen Umständen scheint es mir nicht rathsam, meine Messungen in Ostfriesland weiter auszudehnen.
Seine südlichern Messungen sind besser, und eine Verbindung meiner Dreiecke über das Osnabrücksche nach Bentheim würde ohne Zweifel zuverlässigere Resultate geben können.
Allein der wankende Zustand meiner Gesundheit hat mich bisher muthlos gemacht, auf solche Operationen, die noch eine ein- oder anderthalbjährige Campagne erfordern würden, anzutragen, und in diesem Sommer wird schwerlich etwas erhebliches darin geschehen können.\quad.\ .\ .\ .\ .\ .

\begin{center}
\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 20.~November 1826.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Die Verarbeitung der Materialien zu dem beabsichtigten Werke über meine Messungen kostet mich viele Zeit.
Meine Hauptdreiecke, 33 Punkte befassend, sind zwar längst fertig berechnet, aber die Berechnung der vielen geschnittenen Nebenpunkte, die für die Geographie eines bedeutenden Theils von Norddeutschland wichtig sind, macht viel Arbeit, da jene bisher entweder noch gar nicht oder nur provisorisch berechnet waren.
Mein Verzeichniss enthält jetzt etwa 250 Punkte, alle aus dem nördlichern Theil meiner Messungen.
Da meine Dreiecke durch die kurhessischen mit den bayerischen und württembergischen zusammenhängen, und letztere mir auch von \textsc{Bohnenberger} gefällig mitgetheilt sind (ebenso wie die darmstädtschen von \textsc{Eckhardt}), so ist es mir sehr unangenehm, dass alle meine Bemühungen, die bayerischen zu erhalten,
\par\smallskip\noindent{\footnotesize IX.}\hfill{\footnotesize46}\par
\clearpage
\noindent362\hfill{\small\textbf{BRIEFWECHSEL MIT BESSEL.}}\par\medskip
\noindent bisher vergeblich gewesen sind. \textsc{Schumacher} erzählte mir, dass \textsc{Soldner} ihm gesagt hätte, der Grund, warum die Commission in München meine Bitte um die Mittheilung nicht erfüllt habe, sei, weil man annehme, dass ich über diese Dreiecke Rechnungen anstellen wolle!
Ebenso ist mir's mit den östreichschen gegangen.
Auch General \textsc{von Müffling} sollte doch seine Dreiecke östlich von Seeberg, die Berlin anschliessen und sich bis über Schlesien erstrecken, bekannt machen.

\par\noindent\hspace*{\parindent}Noch viel mehr Verlegenheit macht mir der weit ausgedehntere theoretische Theil, der so vielfach in andere Theile der Mathematik eingreift.
Ich sehe hier kein anderes Mittel, als mehrere grosse Hauptparthien von dem Werke abzutrennen, damit sie selbstständig und in gehöriger Ausführlichkeit entwickelt werden können.
Gewissermaassen habe ich damit schon in meiner Schrift über die Abbildung der Flächen unter Erhaltung der Ähnlichkeit der kleinsten Theile den Anfang gemacht; eine zweite Abhandlung, die ich vor ein paar Monaten der königlichen Societät übergeben habe, und die hoffentlich bald gedruckt werden wird, enthält die Grundsätze und Methoden zur Ausgleichung der Messungen (beiläufig ist daraus indirect auch ersichtlich, wie weit die \textsc{Krayenhoff}schen Messungen von derjenigen Genauigkeit entfernt sind, die man ihnen mit Unrecht beigelegt hat).
Vielleicht werde ich zunächst erst noch eine dritte Abhandlung ausarbeiten, die mancherlei neue Lehrsätze über krumme Flächen, kürzeste Linien, Darstellung krummer Flächen in der Ebene, u.\ s.\ w.\ entwickeln wird.
Hätten alle diese Gegenstände in mein projectirtes Werk aufgenommen werden sollen, so hätte ich entweder manches ungründlich abfertigen oder dem Werk ein sehr buntscheckiges Ansehen geben müssen.\ .\ .\ .\ .\ .\ .

\begin{center}
\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 1.~April 1827.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Ich denke in diesem Frühjahr die Amplitudo des Bogens zwischen
Göttingen und Altona mit dem Zenithsector zu messen und bin selbst begierig
auf das Resultat. Eine Reihe Beobachtungen, die an den Meridiankreisen Anfangs
1824 gemacht war, gab \(2^{0}\,1^{\prime}\,58^{\prime\prime}\); die Polhöhen, wie ich die meinige nach den
besten Beobachtungen annehme und wie \textsc{Schumacher} die seinige angibt, geben
eher 1 oder \(1\frac{1}{2}\) Secunden weniger; die geodätischen Messungen hingegen
unter Voraussetzung der gleichförmigen Gestalt der Erde und \textsc{Walbecks} Dimen-
\par\clearpage
\noindent{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill363\par\medskip
\noindent sionen geben 4 oder 5 Secunden mehr, und fast genau ebenso viel, wie dies
letztere Resultat, geben ganz gleichzeitige Zenithdistanzen von Zenithalsternen,
die ich hier und \textsc{Nehus} in Altona am Meridiankreise beobachtet haben, indem
der Nullpunkt mit Collimatoren bestimmt war. \textsc{Nehus} ist jetzt hier, mir bei
den Sectorbeobachtungen zu helfen; er hat einen \textsc{Repsolds}chen pensilen Colli\-%
mator mitgebracht, bis jetzt aber halte ich die Methode des Nadirpunkts durch
Quecksilberreflexion für bedeutend genauer; doch, denke ich, wird jene Methode
sich noch verbessern lassen.\quad.\ .\ .\ .\ .\ .

\begin{center}
\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 9.~April 1830.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ Noch viel mehr Zeit haben mir seit Mai 1829 die trigonometrischen Messungen geraubt, wenn ich gleich keinen unmittelbaren Antheil an den Geschäften im Felde diesmal genommen habe.
Noch diese Stunde bin ich nicht ganz (obwohl Gott Lob beinahe) mit Verarbeitung der vorigjährigen Messungen fertig, wobei ich jeder Hülfe entbehre.
Doch habe ich dabei viel Freude über die zu meiner grössten Zufriedenheit ausgefallene Art gehabt, wie mein Sohn seinen Antheil an diesen Geschäften ausgeführt hat.
Er hat ganz allein ein grosses Dreiecksnetz von der Weser bis zur holländischen Grenze (über das Osnabrücksche, auch mit mehrmaliger Berührung preussischen Gebiets, wobei ihm von Seiten der dortigen Behörden sehr liberal Vorschub geleistet ist) geführt, wodurch ausser den Hauptpunkten noch gegen 250 andere festgelegt sind.
Die --- von einem andern Officier --- im Fürstenthum Hildesheim gemachten trigonometrischen Messungen sind gleichfalls so gut wie vollendet, so dass alle Messtischblätter (53, wovon etwa ein Viertel bereits aufgenommen ist) mit festen Punkten versehen werden können.\ .\ .\ .\ .\ .\ .

\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\par\smallskip\noindent\hfill{\footnotesize 46\textsuperscript{*}}\par

\clearpage
\noindent\makebox[0pt][l]{364}\hfill{\small\textbf{BRIEFWECHSEL MIT BOHNENBERGER.}}\hfill\null\par\medskip

\begin{center}
[3].\\
\textsc{Gauss} an \textsc{Bohnenberger}.\quad Göttingen, 16.~November 1823.
\end{center}

\par\noindent\hspace*{\parindent}Mit Vergnügen habe ich aus Ihrem Briefe einiges von Ihren Messungen erfahren, und möchte nichts lieber, als dass diese Antwort Veranlassung geben möchte, etwas ausführlicheres darüber mitgetheilt zu erhalten.

\par\noindent\hspace*{\parindent}Was zuerst die Heliotrope betrifft, so habe ich zwei ganz verschiedene Arten anfertigen lassen, die auf ganz verschiedenen Principien beruhen; die zweite Einrichtung finde ich aber am vortheilhaftesten.\ .\ .\ .\ .\ .\quad Durch die Möglichkeit, wo es sonst das Terrain erlaubt, die grössten Dreiecke anzuwenden, überall gleich anfangen zu können, ohne erst die so viel Zeit und Geld kostenden Signale errichten zu müssen, wird die kleine Ausgabe [für die Heliotrope] vielfach erspart, obwohl dies der geringste Vortheil ist; die Messungen werden dadurch einer Schärfe fähig, auf die man bei Signalen und Kirchthürmen selten rechnen darf.
Meine schlechtesten Dreiecke (relativ gesprochen) sind die, worin Thürme die Zielpunkte waren.
So viel von den Heliotropen.

\par\noindent\hspace*{\parindent}Was die Messungen selbst betrifft, so wünsche ich nichts sehnlicher, als bald die Verbindung mit Ihnen zu haben.
Ich habe jetzt meine Dreiecke mit den kurhessischen zusammengehängt, wovon beiliegende Zeichnung Ihnen einen Begriff gibt~[\textsuperscript{*})].
Zwar ist von den hessischen Dreiecken nur erst ein Theil wirklich gemessen, aber schon genug, um alle Punkte bis zum Feldberg mit den meinigen wenigstens vorläufig zu verknüpfen.
Meine nördlicher liegenden Dreiecke kennen Sie aus \textsc{Schumachers} Astronomischen Nachrichten, I.~Nr.~24, die in diesem Jahr noch dazu gekommenen nördlichen Punkte werden Sie wenigstens für den Augenblick nicht interessiren.

\par\noindent\hspace*{\parindent}Ich vermuthe nun, dass hiedurch und die darmstädtschen und die bayerischen Dreiecke meine Messungen mit den Ihrigen verbunden sind, besitze aber von den letztern noch \textls[120]{gar keine}, von den erstern nur einige fragmentarische Angaben.
Sollten Sie in vollständigerm Besitze sein, so verpflichten Sie mich ausserordentlich durch Mittheilung, ebenso wie von Ihren eigenen Dreiecken.
Nur wünschte ich die Winkel zwar auf die Centra reducirt, aber ohne Fehlerausgleichung zu erhalten~\textsuperscript{**}).
Ich möchte gern alles nach gleichför-
\par\smallskip\noindent\rule{.24\textwidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{1.5em}[\textsuperscript{*}) Eine Zeichnung liegt der im Gauss-Archiv befindlichen Copie des Originals nicht bei.]\par
\noindent\hspace*{1.5em}\textsuperscript{**}) Übrigens allenfalls ohne alle weitern Rechnungsresultate.\par
}
\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{365}\par\medskip
\noindent miger Methode berechnen.
Die Verknüpfung mit Tübingen, Mannheim und München interessirt mich um so dringender, da, \textls[120]{im Vertrauen gesagt}, die ersten Messungen \textsc{Schumachers} in Altona, wo er eine schöne kleine Sternwarte mit einem dem meinigen, \textsc{Soldner}schen und \textsc{Bessel}schen ganz gleichen \textsc{Reichenbach}schen Meridiankreise errichtet hat, eine Polhöhe gegeben haben, die \(5^{\prime\prime}\) von der von Göttingen durch die Dreiecke übertragenen differirt.
Bei der Rechnung habe ich die Dimensionen der Erde, die \textsc{Walbeck} aus dem Ensemble aller guten Gradmessungen abgeleitet hat, gebraucht: Abpl.\ \(\frac{1}{302{,}78}\).
Übrigens aber sind meine Rechnungsmethoden so gänzlich von den sonst angewandten verschieden, dass ich in einem Briefe Ihnen keinen Begriff davon geben kann.
Ich habe die Absicht, wenn meine Messungen erst vollendet sind, diese Methoden zu einem grössern Werke zu verarbeiten und durch Anwendung auf die hannoverschen und die damit zusammenhängenden Messungen zu erklären.
Unser Gouvernement ist geneigt, die hannoverschen Messungen weiter westlich auszudehnen, wodurch sie mit den \textsc{Krayenhoff}schen und dadurch mit den französischen und englischen in Zusammenhang kommen.
\textsc{Krayenhoffs} Messungen sind bekanntlich gedruckt; dies sollte mit allen guten Triangulirungen geschehen; die grossen Dreiecke gehören gewissermaassen der ganzen cultivirten Mit- und Nachwelt an, um so mehr, je mehr sie nach und nach unter sich in Zusammenhang kommen.
Die \textsc{Müffling}schen Dreiecke hängen zwar mit der französischen Gradmessung auch schon durch \textsc{Tranchots} Dreiecke zusammen; allein diese sind nicht gedruckt, also für das Publicum so gut wie gar nicht vorhanden, und General \textsc{von Müffling} selbst besitzt sie nur in ungenügender Form (vermuthlich die fatalen Chordenwinkel zu \(180^{0}\) schon abgeglichen).
Leider finde ich, dass die Menschen so wenig zur Communication geneigt sind; ich habe mir auf officielem diplomatischen und auf nicht officielem Privatwege viele Mühe gegeben, aus Paris die von \textsc{Epailly} 1804 und 1805 im Hannoverschen gemachten Messungen zu erhalten, aber nichts als Ausflüchte, eine blosse Namenangabe der Stationen und eine Zeichnung der Dreiecke erhalten, 2 oder 3 Zahlangaben nicht gerechnet, die, wie aus meinen Messungen folgt, entschieden grob unrichtig sind.
Lassen Sie uns eine Ausnahme davon machen.
Ich wiederhole nochmals meine Bitte um eine Mittheilung Ihrer Messungen, und um freundschaftliche Mittheilung dessen, was Sie von fremden mit den unsrigen zusammenhängenden haben, insofern ich es direct nicht erhalten kann, und erbiete mich gern ad reciproca.
\par\clearpage
\noindent\makebox[0pt][l]{366}\hfill{\small\textbf{BRIEFWECHSEL MIT BOHNENBERGER.}}\hfill\null\par\medskip
\noindent Wie schön wäre es, wenn einmal alle über Europa, von Schottland bis zum Banat und von Copenhagen bis Genua und Formentera, sich erstreckenden Messungen in Ein zusammenhängendes System gebracht werden könnten.
Ich möchte gern nach Kräften dazu vorbereiten, allein wenn man über die Mitte seines Lebens hinaus ist, muss man bei einem so ausgedehnten Gegenstand je eher je lieber anfangen.

\par\noindent\hspace*{\parindent}\textsc{Gerlings} Messungen sind mit einem 12-zölligen \textsc{Ertel}schen Theodolithen gemacht, ganz dem meinigen und \textsc{Schumacher}schen gleich\textsuperscript{*}).
Bei meinen Messungen habe ich gefunden, dass das, was ich in meiner Abhandlung in den neuesten Göttinger Commentationes »Theoria combinationis observationum etc.« den \textls[120]{mittlern} Fehler nenne, aus mehrern Stationen, gute und \textls[120]{weniger gute} Messungen durch einander gerechnet, etwa \(=\frac{3\mathord{\overset{\prime\prime}{,}}5}{\surd n}\) ist, \(n=\) Anzahl der Repetitionen.
Bei sehr fester Aufstellung, sehr günstiger (d.~i.\ nicht zitternder) Luft und ausschliesslich heliotropischen Zielpunkten ist er aber beträchtlich kleiner.
Meine sämmtlichen Messungen geben bisher 76 Hauptrichtungen (38 hin und 38 zurück) und aus der Ausgleichung der Fehler fand sich, dass der \textls[120]{mittlere} Fehler einer Hauptrichtung \(=0\mathord{\overset{\prime\prime}{,}}47\) war.
Es bilden sich daraus zusammen 26 Dreiecke, worin alle Winkel von mir gemessen sind; darunter mehrere, die gekreuzte Vierecke und Fünfecke geben, und die Ausgleichung ist ohne Willkür, ohne Auswählen und ohne Ausschliessen gemacht, nach strengen Gründen der Wahrscheinlichkeits-Rechnung, so dass zuletzt alles genau zu einander passt.
Solche gekreuzte Vierecke würden bei manchen Messungen ein trefflicher Probirstein sein, wo man findet, dass die Summen der Winkel zwar überall vortrefflich passen, so dass selten ein Dreieck viel über \(1^{\prime\prime}\) fehlt, wo aber jene Prüfung (die nicht in dem Grade à la portée von jedermann ist, wie das Berechnen eines sphärischen Excesses), wenn sie angewandt werden kann, zuweilen ganz entschieden zeigt, dass Fehler von \(2^{\prime\prime}\), \(3^{\prime\prime}\) oder darüber in einzelnen Winkeln vorhanden sind.
Der grösste Fehler in der Summe der noch nicht ausgeglichenen Winkel bei meinen 26 Dreiecken war \(2\mathord{\overset{\prime\prime}{,}}2\), wo eine Richtung auf den sehr schwer zu schneidenden und bei Sonnenschein nicht ganz phasenfreien Michaelisthurm in Hamburg ging; der nächst grösste \(1\mathord{\overset{\prime\prime}{,}}8\) in einem Dreiecke, wo auch eine Richtung auf einen äusserst schwer zu sehen-
\par\smallskip\noindent\rule{.24\textwidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{1.5em}\textsuperscript{*}) Derselbe hat auch 3 Heliotrope, von Herrn \textsc{Rumpf}, nach der zweiten Einrichtung.\par}
\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{367}\par\medskip
\noindent den nicht heliotropischen Zielpunkt ging.
Ich hatte gewünscht, die letztere betreffende Station noch einmal zu besuchen und die Richtung durch Heliotroplicht zu nehmen, konnte aber in diesem Jahre nicht mehr dazu kommen.
Das grosse Dreieck Hohehagen-Brocken-Inselsberg ist unter den 26 nicht begriffen, der Winkel auf dem Inselsberg ist von \textsc{Gerling} gemessen, und meinen Messungen auf dem Brocken war das Wetter sehr ungünstig, so dass ich den Inselsberg nur 15-mal habe schneiden können (1823); verbunden mit den 15 Schnitten von 1821, die weniger als \(1^{\prime\prime}\) von jenen differiren, geben sie aber doch einen vortrefflichen Schluss dieses grossen Dreiecks. --- In einem Lande wie Württemberg und Kurhessen, wo es so viele hohe Punkte gibt, ist das Messen ein Vergnügen, und die grössten Dreiecke leicht aufzufinden.
Ebenso im südlichen Theile des Hannoverschen.
Aber im nördlichen, der Lüneburger Heide, habe ich unsägliche Schwierigkeiten gehabt, und eine im vorigen Sommer nach Westen, gegen Bremen zu, unternommene Recognoscirung hat noch keine Resultate für die Möglichkeit nur leidlich guter Dreiecke gegeben.
Durch hohe Gerüste liessen sich die Schwierigkeiten zwar wohl überwinden, aber ich fürchte mich vor den grossen Kosten an Geld und Zeit und noch mehr vor der Einbusse solider Aufstellung.
Weiter südlich durch das Osnabrücksche nach Bentheim liesse sich vermuthlich leichter durchkommen, die Messungen würden dann aber dem grössten Theile nach über fremdes Gebiet gehen müssen.

\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\begin{center}
[4].\\
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 13.~Januar 1821.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Sollte es in Zukunft bei der wirklichen Messung mit allen äussern Umständen besser gehen, als es bisher den Anschein hat, so glaube ich, dass ich wohl Freude an der Arbeit haben könnte, und dann würde ich mich auch recht gern einer Erweiterung der Triangulation nach Westen, falls sie mir aufgetragen würde, unterziehen.
Die Anschliessung an die \textsc{Krayenhoff}schen Dreiecke ist allerdings wünschenswerth, allein wo sind denn diese zu finden?
Ich weiss nicht, ob sie irgendwo gedruckt sind, und der schlechte Erfolg mit den \textsc{Epailly}schen Dreiecken macht mich ganz muthlos.
Auch \textsc{Laplace}, an den ich
\par\clearpage
\noindent368\hfill{\small\textbf{BRIEFWECHSEL MIT OLBERS.}}\par\medskip
\noindent vor etwa 9 Wochen geschrieben habe, hat mir gar nicht geantwortet.
Meiner Meinung nach sollten alle gut gemessenen Dreiecke 1.~Ordnung als etwas betrachtet werden, worauf das ganze Publicum Anspruch hat, und nach und nach sollte ganz Europa mit solchen Dreiecken überzogen werden.
Ich habe mir schon seit Jahren eine eigene Methode entworfen, wie solche Messungen am zweckmässigsten behandelt werden können; denn alles, was ich darüber gelesen habe, finde ich herzlich werthlos.
So haben sich z.\ B.\ viele Mathematiker grosse Mühe mit der Aufgabe gegeben, aus Abständen vom Meridian und Perpendikel die Länge und Breite zu berechnen, mit Rücksicht auf die elliptische Gestalt der Erde, während, so viel ich weiss, niemand vorher gefragt hat:

\par\noindent\hspace*{\parindent}1.\ wie denn jene Abstände, so verstanden, wie man sie gewöhnlich versteht, aus der Messung mit ebenso grosser Schärfe gefunden werden können; denn es scheint, dass die meisten diese Rechnung wie in der Ebene führen, oder doch ganz unrichtige oder unbrauchbare Vorschriften dafür geben;

\par\noindent\hspace*{\parindent}2.\ ob es denn überhaupt nur zweckmässig sei, die \textls[120]{so verstandenen Abstände} zu gebrauchen, da es entschieden ist, dass, wenn man sie hinlänglich scharf aus den Dreiecken ableiten will, dies nur durch höchst beschwerliche Rechnungen geschehen kann, so wie man aus ihnen nur mit vieler Mühe wieder zu den Längen und Breiten herabsteigt.
Das Ganze würde nur ein »die Pferde hinter den Wagen spannen« sein.
»Soll etwas brauchbares \textls[120]{zwischen} die Dreiecke und die Längen und Breiten gesetzt werden, so muss es etwas ganz anderes wie jene, so wie gewöhnlich verstanden, Coordinaten sein.«
Wie dies bei meiner Theorie geschieht, kann ich hier freilich nicht umständlich ausführen; nur so viel bemerke ich, dass das, was ich zwischen die Dreiecke und die Längen und Breiten setze, \textls[120]{diejenigen Coordinaten sind, 1)~mit denen am zweckmässigsten jeder Punkt in einer Ebene dargestellt werden kann}.
Diese Coordinaten folgen höchst bequem und leicht aus den gemessenen Dreiecken, und ohne eine sehr genaue Kenntniss der Abplattung der Erde vorauszusetzen, und 2)~aus ihnen folgt wieder ebenso leicht die Länge und Breite, natürlich indem man die Abplattung kennen muss.
Ich habe die Absicht, diese Theorie, wo nicht früher, doch mit meinen künftigen Messungen bekannt zu machen und bitte vorerst, diese angedeuteten Ideen noch für sich zu behalten.
Sehr gern würde ich sie nicht bloss auf die hannoverschen Dreiecke, sondern auf alle andern damit in Verbindung kommenden anwenden
\par\clearpage
\noindent{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill369\par\medskip
\noindent und so eine \textls[120]{Description géométrique} eines grossen Theils von Europa geben, wenn ich durch Mittheilung gehörig unterstützt würde.
Aber!!

\par\noindent\hspace*{\parindent}Herr v.\ \textsc{Müffling} hat mir doch seine 15 Dreiecke vom Rhein bis Seeberg mitgetheilt.
Vorläufig, aber freilich nur sehr roh, habe ich bereits Göttingen angeschlossen.
Nemlich 1812 habe ich auf dem Hanstein, dessen Lage gegen Göttingen näherungsweise aus meinen Winkelmessungen in hiesiger Gegend folgt, die Winkel zwischen Göttingen, Brocken und der Boineburg (2.~\textsc{Müffling}scher Punkt) gemessen, freilich auf mehrere Minuten ungewiss; doch glaube ich, dass die Eintragung Göttingens, die hieraus folgt, wohl auf 100 Meter beinahe zuverlässig ist.
Es folgt daraus: Längenunterschied zwischen der Göttinger und Seeberger Sternwarte in Zeit \mbox{3\textsuperscript{m}8\rlap{\textsuperscript{s}},7}, was sehr nahe mit den astronomischen Bestimmungen zutrifft.
Paris wäre hienach, wenn es \mbox{33\textsuperscript{m}35\textsuperscript{s}} westlich von Seeberg liegt, \mbox{30\textsuperscript{m}26\rlap{\textsuperscript{s}},3} westlich von Göttingen.
Die neue Sternwarte liegt \mbox{1\rlap{\textsuperscript{s}},9} östlich von der alten, die ich früher immer \mbox{30\textsuperscript{m}23\(\tfrac{1}{2}\)\textsuperscript{s}} von Paris setzte.

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 18.~April 1822.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Bei allen meinen Rechnungen liegen folgende Dimensionen der
Erde zum Grunde
\[
\begin{array}{@{}r@{\;}c@{\;}l@{\;}c@{}}
a & = & 3\,271\,821 & \text{[Toisen]} \\
b & = & 3\,261\,011 & \text{»} \\
\text{Abpl.} & = & \tfrac{1}{302{,}68}.\;\text{[\textsuperscript{*})]} &
\end{array}
\]
Eigentlich hatte ich ganz \textsc{Walbecks} Resultat annehmen wollen: \(\frac{1}{302{,}78}\).
Durch einen Schreibfehler hatte ich aber jene schon vor längerer Zeit der Berechnung
von mancherlei Hülfstafeln untergelegt, und hielt es um so weniger der Mühe
werth, diese deshalb umzuarbeiten, da der Unterschied weit unter der durch
alle Gradmessungen zu erreichenden Genauigkeit liegt.

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Zeven, 4.~Julius 1824.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Für weiteres Fortschreiten sind die Aussichten äusserst schlecht.
Nach meiner frühern Hoffnung Bremen zu umgehen, wird nicht thunlich sein, da
\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{2.75em}[\textsuperscript{*}) Siehe die Briefe an \textsc{Olbers} vom 6.~Julius 1824, S.~320 Anmerkung, und vom 1.~März 1827, S.~378.]\par}
\par\smallskip\noindent{\footnotesize IX.}\hfill{\footnotesize47}\par
\clearpage
\noindent370\hfill{\small\textbf{BRIEFWECHSEL MIT OLBERS.}}\par\medskip
\noindent der Weierberg mit Brüttendorf nicht zu verbinden ist.
Aber auch \textls[120]{gar nichts} anderes rechtliches lässt sich mit Brüttendorf im Nordwesten oder Norden verbinden.
\textsc{Müllers} Recognoscirung von Bremervörde bis Osterholz hat durchaus \textls[120]{gar kein} Resultat gegeben.
Der einzige Punkt wäre bei Wentel, der aber an Bremen wohl nur einen Winkel von etwa \(12^{0}\), an Brüttendorf einen von \(46^{0}\), an Wentel von \(122^{0}\) p[raeterpro]pter geben würde, und wo ich auch noch gar nicht weiss, ob das Opfer, was ich durch ein so schlechtes Dreieck brächte
\par
\begin{center}
\begin{tikzpicture}[x=.0075cm,y=-.0075cm,line cap=round,line join=round]
\coordinate (Bremen) at (228,231);
\coordinate (Wentel) at (490,77);
\coordinate (Bruettendorf) at (571,97);
\coordinate (Bottel) at (470,349);
\draw[line width=1.2pt]
  (Bremen) -- (320,175) -- (400,126) -- (Wentel)
  -- (503,78) -- (530,85) -- (Bruettendorf) -- cycle;
\draw[line width=1.05pt]
  (Wentel) -- (488,83)
  (487,96) -- (486,102)
  (486,113) -- (484,145)
  (483,155) -- (482,162)
  (481,177) -- (481,184)
  (480,197) -- (480,207)
  (478,220) -- (478,230)
  (477,247) -- (476,258)
  (475,272) -- (475,284)
  (473,298) -- (473,311)
  (473,323) -- (471,345);
\draw[line width=1.05pt]
  (Bruettendorf) -- (560,109)
  (557,121) -- (554,126)
  (551,138) -- (547,145)
  (541,160) -- (539,164)
  (535,176) -- (532,182)
  (527,193) -- (524,202)
  (521,210) -- (517,220)
  (513,233) -- (509,241)
  (504,256) -- (501,261)
  (496,275) -- (492,284)
  (488,294) -- (483,306)
  (480,318) -- (471,345);
\draw[line width=.75pt,fill=white] (Bottel) ellipse [x radius=.36mm,y radius=.30mm];
\node[font=\small\bfseries\itshape,inner sep=0pt,anchor=east] at (204,229) {Bremen};
\node[font=\small\bfseries\itshape,inner sep=0pt,anchor=south] at (503,61) {W.};
\node[font=\small\bfseries\itshape,inner sep=0pt,anchor=west] at (584,92) {Brüttendorf};
\node[font=\small\bfseries\itshape,inner sep=0pt,anchor=north] at (475,365) {Bottel};
\end{tikzpicture}
\end{center}
\noindent (und welches etwas gebessert würde, wenn sich Wentel zugleich mit Bottel verbinden liesse), durch eine einigermaassen rechtliche Aussicht nach Nordwesten von Wentel aus compensirt würde.
Am Ende werde ich also doch vielleicht den Steinberg noch mit zuziehen müssen, um mich südöstlich um Bremen herum zu drehen, oder Bremen nur wie eine vorgeschobene Zunge betrachten und die Verbindung mit \textsc{Krayenhoff} nördlich über Stade, oder südlich über Osnabrück suchen müssen.
Das erstere \textls[120]{allein} zu thun, ist wegen der unerhört schlechten Beschaffenheit der nordöstlichen \textsc{Krayenhoff}schen Dreiecke (worüber ich Ihnen früher einmal geschrieben) auch wohl bedenklich.
Sehr wünschte ich Ihre Ansicht darüber zu haben .\ .\ .\ .\ .\ .

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Zeven, 8.~Julius 1824.
\end{center}

\par\noindent\hspace*{\parindent}Ihre beiden letzten gütigen Briefe habe ich richtig erhalten .\ .\ .\ .\ .\ .

\par\noindent\hspace*{\parindent}Der erstere hat mich rücksichtlich aller meiner Messungen sehr nieder\-%
geschlagen. Da Sie das Dreieck Bremen-Brüttendorf-Wentel \textls[120]{wegen des
zu spitzen Winkels an Bremen}, verwerfen, so brechen Sie dadurch zugleich
den Stab über die, wie es scheint, einzig mögliche Art, auf der andern Seite
um Bremen herum zu kommen; denn in dem Dreieck Bremen-Bottel-Stein\-%
berg wird der Winkel in Bremen noch viel spitzer sein. Sie setzen zwar mit Ihrer
gewohnten Güte hinzu, dass doch bei jenem Dreieck die Genauigkeit \textls[120]{des-}
\par\clearpage
\noindent{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill371\par\medskip
\noindent\textls[120]{wegen} nicht bedeutend leiden würde, weil ich in meine Messungen eine so
grosse Schärfe lege. Allein dieser Grund, dessen Wahrheit ich jetzt auf sich
beruhen lassen will, kann mich durchaus im geringsten \textls[120]{nicht} beruhigen.
Nach meinem Grundsatze soll man immer, so genau man nur kann, beobachten;
der Grad der Genauigkeit in den Beobachtungen, gleichviel wie gross oder
wie klein er sein mag, bedingt immer wieder den Grad der Genauigkeit, die
man von den Resultaten fordern darf, und die Genauigkeit der Beobachtungen
kann nach meiner Meinung ein an sich schlechtes Dreieck durchaus nicht
gut machen; wenigstens wäre sonst überflüssig gewesen, die übrigen guten
Dreiecke mit derselben Schärfe zu messen. Höchstens kann dadurch dann
das ganze System wieder in Parallele mit andern an sich viel schlechtern Mes\-%
sungen zurückkommen.

\par\noindent\hspace*{\parindent}Ich habe es bisher für ein blosses Vorurtheil gehalten, wenn man Dreiecke
mit sehr kleinen Winkeln der \textls[120]{Genauigkeit} für nachtheilig hielt, insofern
die den spitzen Winkeln gegenüberliegenden Seiten keine Übergangsseiten
abgeben; ich habe solche kleinwinkelige Dreiecke \textls[120]{bloss} desswegen für minder
gut gehalten, weil man damit auf einmal nicht viel weiter kommt, also mehr
Zeit und Kosten gebraucht, als wenn man auf einmal viel fortschreiten kann;
und auch dieser Grund fällt ganz weg, wenn die Aufsuchung und Instand\-%
setzung eines grossen Dreiecks vielleicht doppelt so viel Zeit kostet, als die
Messung zweier Dreiecke zusammen, die eben dahin führen, und wovon das
eine einen sehr spitzen Winkel hat. Demungeachtet habe ich nicht ganz
nach diesem Princip gehandelt, sondern ein Dreieck mit einem kleinen Winkel
nie eher adoptirt, als bis ich \textls[120]{fast alle} Möglichkeiten erschöpft hatte, es zu
vermeiden (nur diejenige Möglichkeit nicht, die zu schlechten Messungen
selbst geführt hätte, d.~i.\ \textsc{Zachs} hohe Thürme); nicht weil ich geglaubt hätte;
dadurch an \textls[120]{Genauigkeit} etwas zu gewinnen, sondern aus dem wohl verzeih\-%
lichen Wunsche, dem System so viel möglich, ausser dem innern Gehalt, auch
Schönheit und Ründung zu geben.

\par\noindent\hspace*{\parindent}Da ich nun aber \textls[120]{Sie} durch das, was ich in einem frühern Briefe
darüber schrieb, nicht überzeugt habe, sondern da Sie den Nachtheil, der für
die Genauigkeit aus dem spitzen Winkel sonst entstehen würde, durch die
Schärfe der Messungen gut gemacht verlangen, was nach meiner Ansicht
\textls[120]{unmöglich} ist, so werde ich selbst in meiner bisherigen Ansicht ganz irre
\par\smallskip\noindent\hfill{\footnotesize 47\textsuperscript{*}}\par
\clearpage
\noindent372\hfill{\small\textbf{BRIEFWECHSEL MIT OLBERS.}}\par\medskip
\noindent und zweifelhaft, ob sie nicht ganz unrichtig gewesen, und darf wenigstens
auf keinen Fall hoffen, andere von der Richtigkeit derselben zu überzeugen. Was
namentlich das Dreieck Bremen-Brüttendorf-Wentel betrifft, so hätte ich mich
selbst sehr ungern dazu entschlossen, weil es nicht \textls[120]{schön} ist, und auf ein\-%
mal nicht viel weiter bringt; rücksichtlich der \textls[120]{Genauigkeit} aber (ganz
abgesehen davon, wie genau die Winkelmessungen an sich sind), würde ich
dasselbe, seine Winkel zu \(12^{0},46^{0},122^{0}\) angenommen, \textls[120]{vollkommen} einem
andern gleichgestellt haben, dessen Winkel \(76^{0},46^{0},58^{0}\) gewesen wären.

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 19.~Februar 1825.
\end{center}

\par\noindent\hspace*{\parindent}Ich schicke Ihnen mein vollständiges Höhenverzeichniss[\textsuperscript{*})].
Bei Hamburg ist eine kleine Veränderung von \(\pm\,2{,}7\) Fuss vorgenommen, da \textsc{Schumacher} mir
den Höhenunterschied zwischen dem Knopf und den Fenstern des Cabinets,
den ich früher zu 47,9 Fuss nach \textsc{Benzenbergs} Kupfer[stich] angenommen
hatte, nach \textsc{Sonnins} Kupfer[stich] zu 53,3 angibt; ich habe also einstweilen den
Knopf (meinen Zielpunkt) um 2,7 höher, die Fenster 2,7 [Fuss] tiefer gesetzt
als vorher.
Dadurch wird dann auch \textsc{Schumachers} Barometer 2,7 [Fuss] tiefer
als vorher, also gegen Göttingen \(-\,357{,}8\) [Fuss] und gegen Ihr Barometer \(+\,70{,}4\)
[Fuss] \(= 11{,}73\) Toisen.
Der Unterschied mit Ihrer Barometerbestimmung ist
also jetzt ganz unbedeutend.
Doch wird dies noch etwas modificirt werden, da
ich auch auf einigen Stationen den Fussboden der Laterne zum Zielpunkt
gebraucht habe, dessen Tiefe unter dem Knopfe mir \textsc{Schumacher} nicht mitgetheilt hat,
und überhaupt sollte wohl die relative Höhe der drei Punkte
ordentlich trigonometrisch gemessen werden (aus einem nahen Standpunkte).

\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{2.75em}[\textsuperscript{*}) In Gauss’ Nachlass ist das Original dieses Verzeichnisses vorhanden; demselben ist das folgende zugefügt:]\par
\noindent\hspace*{2.75em}«Die Höhen bei den Hauptpunkten beziehen sich, mit Ausnahme von Göttingen, Lüneburg und Hamburg,
wo das Nähere besonders bemerkt ist, allemal auf diejenige Fläche, auf welcher der Repetitionskreis gestanden hat.
Bei den meisten Plätzen ist dies ein aufgemauertes steinernes Postament von 3\(\tfrac{1}{2}\) Fuss Höhe über der Erde,
zuweilen ein paar Zoll mehr, zuweilen weniger.
Nur beim Meridianzeichen beträgt diese Höhe etwas mehr, nemlich 5 Fuss«.\par
}

\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{373}\par\medskip
\begin{center}
\GaussNewcommand{\arraystretch}{1.2}
Relative Höhen.\par\medskip
\begin{tabular}{|r|p{.70\linewidth}|c@{\hspace{.35em}}r|}
\hline
   & & \multicolumn{2}{c|}{Pariser Fuss} \\
 1 & Göttingen, Sternwarte, Fussboden & & \(0\phantom{{,}0}\) \\
 2 & Nördl.\ Meridianzeichen (Oberfl.\ des Postaments) & \(+\) & \(201{,}0\) \\
 3 & Hohehagen (Postamentsoberfläche) & \(+\) & \(1072{,}6\) \\
 4 & Hils (P.) & \(+\) & \(841{,}2\) \\
 5 & Brockenhaus (Marmortisch auf dem Thurm) & \(+\) & \(3061{,}7\) \\
 6 & Lichtenberg (P.) & \(+\) & \(274{,}1\) \\
 7 & Deister, Calenberg (P.) & \(+\) & \(468{,}2\) \\
 8 & Garssen (P.) & \(-\) & \(242{,}5\) \\
 9 & Falkenberg (P.) & \(-\) & \(15{,}5\) \\
10 & Scharnhorst (P.) & \(-\) & \(190{,}6\) \\
11 & Breithorn (P.) & \(-\) & \(109{,}0\) \\
12 & Hauselberg (P.) & \(-\) & \(109{,}2\) \\
13 & Wulfsode (P.) & \(-\) & \(158{,}5\) \\
14 & Timpenberg (P.) & \(-\) & \(120{,}1\) \\
15 & Nindorf (P.) & \(-\) & \(120{,}0\) \\
16 & Lüneburg, Michaelis, Fussboden der Laterne & \(-\) & \(243{,}2\) \\
17 & \hspace*{1.5em}\makebox[4.45em][l]{---}\makebox[3.15em][l]{---}Knopf & \(-\) & \(178{,}6\) \\
18 & \hspace*{1.5em}\makebox[4.45em][l]{---}\makebox[3.15em][l]{---}Spitze & \(-\) & \(168{,}3\) \\
19 & \hspace*{1.5em}\makebox[3.15em][l]{---}Johannis, Knopf & \(-\) & \(109{,}5\) \\
20 & \hspace*{1.5em}\makebox[4.45em][l]{---}\makebox[2.95em][l]{---}Spitze & \(-\) & \(101{,}4\) \\
21 & \hspace*{1.5em}\makebox[3.15em][l]{---}Nicolai, Knopf & \(-\) & \(199{,}3\) \\
22 & \hspace*{1.5em}\makebox[4.3em][l]{---}\makebox[2.4em][l]{---}Spitze & \(-\) & \(188{,}4\) \\
23 & \hspace*{1.5em}\makebox[2.95em][l]{---}Lamberti, Knopf & \(-\) & \(215{,}7\) \\
24 & \hspace*{1.5em}\makebox[4.45em][l]{---}\makebox[2.95em][l]{---}Spitze & \(-\) & \(207{,}7\) \\
25 & \hspace*{1.5em}\makebox[2.95em][l]{---}Höchste Stelle des Kalkberges & \(-\) & \(291{,}6\) \\
26 & \hspace*{1.5em}\makebox[2.95em][l]{---}Platz nahe vor dem N.W.~Thor & \(-\) & \(393{,}1\) \\
27 & Lüne, Klosterthurm, Knopf & \(-\) & \(331{,}2\) \\
28 & \hspace*{.55em}\makebox[4.45em][l]{---}\makebox[3.9em][l]{---}Spitze & \(-\) & \(325{,}0\) \\
29 & Hamburg, Michaelisthurm, Knopf & \(-\) & \(31{,}2\) \\
\end{tabular}
\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{374}\hfill{\small\textbf{BRIEFWECHSEL MIT OLBERS.}}\hfill\null\par\medskip

\begin{center}
\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|r|p{.70\linewidth}|c@{\hspace{.35em}}r|}
\hline
 & & \multicolumn{2}{c|}{Pariser Fuss} \\
30 & Hamburg, Michaelisthurm, Fenster des ob.\ Cab. & \(-\) & \(84{,}5\) \\
31 & Wilsede (P.) & \(+\) & \(45{,}8\) \\
32 & Elmhorst (P.) & \(-\) & \(202{,}9\) \\
33 & Litberg (P.) & \(-\) & \(278{,}1\) \\
34 & Bullerberg (P.) & \(-\) & \(315{,}7\) \\
35 & Bottel (P.) & \(-\) & \(318{,}5\) \\
36 & Steinberg (P.) & \(-\) & \(257{,}9\) \\
37 & Brüttendorf (P.) & \(-\) & \(326{,}3\) \\
38 & Zeven, Kirchthurm, Fussboden der Laterne & \(-\) & \(347{,}0\) \\
39 & \hspace*{.6em}\makebox[5.05em][l]{---}\makebox[4.1em][l]{---}Knopf & \(-\) & \(323{,}8\) \\
40 & \hspace*{.6em}\makebox[5.05em][l]{---}\makebox[4.1em][l]{---}Spitze & \(-\) & \(316{,}8\) \\
41 & \hspace*{.6em}\makebox[3em][l]{---}Garten beim Posthause, nahe der Aue & \(-\) & \(430{,}5\) \\
42 & \hspace*{.6em}\makebox[3em][l]{---}Platz auf dem Felde beim südlichen Eingang des\newline\hspace*{4.65em}Dorfs & \raisebox{-\normalbaselineskip}[0pt][0pt]{\(-\)} & \raisebox{-\normalbaselineskip}[0pt][0pt]{\(419{,}4\)} \\
43 & Bremen, Ansgarius, Fussboden der Laterne & \(-\) & \(227{,}7\) \\
44 & \hspace*{1.2em}\makebox[5em][l]{---}\makebox[3.4em][l]{---}Knopf & \(-\) & \(172{,}1\) \\
45 & \hspace*{1.2em}\makebox[5em][l]{---}\makebox[3.4em][l]{---}Spitze & \(-\) & \(156{,}6\) \\
46 & \hspace*{1.2em}\makebox[3em][l]{---}Liebenfrauen, Knopf & \(-\) & \(215{,}4\) \\
47 & \hspace*{1.2em}\makebox[3em][l]{---}Dom, Knopf & \(-\) & \(244{,}2\) \\
48 & \hspace*{1.2em}\makebox[3.6em][l]{---}\makebox[2.15em][l]{---}Spitze & \(-\) & \(232{,}4\) \\
49 & \hspace*{1.2em}\makebox[3em][l]{---}Martini, Knopf & \(-\) & \(281{,}7\) \\
50 & \hspace*{1.2em}\makebox[3em][l]{---}Gymnasium, Knopf & \(-\) & \(315{,}9\) \\
51 & \hspace*{1.2em}\makebox[3em][l]{---}Strassenpflaster am Domhof unweit des alten Mu-\newline\hspace*{5.25em}seums & \raisebox{-\normalbaselineskip}[0pt][0pt]{\(-\)} & \raisebox{-\normalbaselineskip}[0pt][0pt]{\(453{,}8\)} \\
52 & \hspace*{1.2em}\makebox[3em][l]{---}Windmühlenberg am Herdner Thor & \(-\) & \(443{,}3\) \\
53 & \hspace*{1.2em}\makebox[3em][l]{---}Garten beim Hause des Hrn.\ Dr.\ \textsc{Olbers} & \(-\) & \(452{,}7\) \\
54 & \hspace*{1.2em}\makebox[3em][l]{---}Fussboden in Hrn.\ Dr.\ \textsc{Olbers} Observ. & \(-\) & \(430{,}7\) \\
55 & \hspace*{1.2em}\makebox[3em][l]{---}Barometer-Gefäss, daselbst & \(-\) & \(428{,}2\) \\
56 & Brillit (P.) & \(-\) & \(342{,}2\) \\
57 & Garlster Haide (P.) & \(-\) & \(328{,}7\) \\
\end{tabular}
\end{center}

\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont \textbf{375}}\par\medskip

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 25.~Februar 1825.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Jetzt noch ein paar Worte über das geodätische Nivellement.
Ich bin zwar selbst mit mir über diesen Gegenstand \textls[120]{ganz auf dem Reinen},
allein ich weiss nicht, ob ich mich in der Kürze so darüber werde erklären
können, dass ich Sie sofort zur Übereinstimmung bringen werde.

\par\noindent\hspace*{\parindent}Ich habe immer geglaubt, dass der Ausdruck »Localattraction« sehr
übel gewählt ist und leicht verkehrte Ansichten veranlassen kann. Man
sollte sagen, dass die Richtungen der Schwere nicht mit dem Gange, der bei
einem gleichförmigen Sphäroid stattfinden würde, Schritt halten. Die
Richtung der Schwere ist das Totalproduct der Anziehung aller Bestandtheile des
Erdkörpers (und der Centrifugalkraft), und bei dessen unregelmässiger
Zusammensetzung in Rücksicht der Dichtigkeit, sowie bei den Unebenheiten auf
der Oberfläche wird jene nicht dieselbe sein können, wie bei einem
regelmässigen Sphäroid. Allein \textls[120]{wie auch die Zusammensetzung sei}, immer
wird durch jeden Punkt eine Fläche, die ganz um die Erde herum geht,
gelegt werden können, auf welcher die Richtung der Schwere \textls[120]{genau} senkrecht
ist, und die Oberfläche einer zusammenhängenden ruhigen Flüssigkeit würde
dieselbe vorstellen. \textbf{Diese} Fläche ist es, die eine Horizontalfläche heisst (couche
de niveau); den Punkten \textls[120]{dieser} Fläche \textls[120]{legt man gleiche Höhe bei}, ohne
sich im mindesten darum zu bekümmern, ob oder wie viel sie von einem
elliptischen Sphäroid abweichen, und die Höhen über dieser Fläche gibt sowohl
das Barometer als die trigonometrische Messung an, so dass beide immer mit
einander übereinstimmen müssen. Dabei wird bloss vorausgesetzt\textsuperscript{*}), dass auf
jeder Dreieckslinie die Richtung der Schwere sich nach dem Gesetz der
Stetigkeit ändert (obgleich vielleicht schneller oder langsamer als bei dem
elliptischen Sphäroid), und diese Voraussetzung kann nur dann eine kleine
Unrichtigkeit hervorbringen, wenn an der einen Dreiecksstation eine \textls[120]{wahre}
Localattraction stattfindet, die bloss örtlich und auf einen kleinen Raum beschränkt

\par\smallskip\noindent\rule{.24\textwidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{.06\linewidth}\textsuperscript{*}) und natürlich auch, dass alle Zenithdistanzen reciprok gemessen werden, was bei meiner Messung
\textls[120]{ohne Ausnahme} gilt. Bei \textls[120]{einseitigen} Messungen ist Ihre Bemerkung vollkommen gegründet, da
man dabei die Amplitude sphäroidisch berechnen muss.\par
}

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont \textbf{376}}\hfill{\small\textbf{BRIEFWECHSEL MIT OLBERS.}}\hfill\null\par\medskip
\noindent (ausserhalb desselben unmerklich) ist. Allein ich halte mich überzeugt, dass,
den Brocken höchstens ausgenommen, eine \textls[120]{solche} Localattraction im ganzen
Umfange meiner und der \textsc{Schumachers}chen Dreiecke nicht statthat.\ \mbox{.\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 9.~October 1825.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Ich habe dieser Tage angefangen, in Beziehung auf mein künftiges Werk über Höhere Geodäsie, einen (sehr) kleinen Theil dessen, was die krummen Flächen betrifft, in Gedanken etwas zu ordnen.
Allein ich überzeuge mich, dass ich bei der Eigenthümlichkeit meiner ganzen Behandlung des Zusammenhanges wegen gezwungen bin, \textls[120]{sehr weit auszuholen}, so dass ich sogar meine Ansicht über die Krümmungshalbmesser bei planen Curven vorausschicken muss.
Ich bin darüber fast zweifelhaft geworden, ob es nicht gerathener sein wird, einen Theil dieser Lehren, der ganz rein geometrisch (in analytischer Form) ist und Neues mit Bekanntem gemischt in neuer Form enthält, erst besonders auszuarbeiten, ihn vielleicht von dem Werke abzutrennen und als eine oder zwei Abhandlungen in unsere Commentationen einzurücken.
Indessen kann ich noch vorerst die Form der Bekanntmachung auf sich beruhen lassen, und werde einstweilen in dem zu Papier bringen fortfahren.
\par\nobreak\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\par

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 2.~April 1826.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Rücksichtlich meiner Messungen kann ich \textls[120]{für mich allein} wenig beschliessen.
Mein \textls[120]{Auftrag} ist im Grunde rücksichtlich des trigonometrischen Theils vollendet, und ich dachte, insofern \textsc{Schumacher} mich \textls[120]{gehörig} unterstützen will, im Spätsommer die Zenithsector-Beobachtungen vorzunehmen.
Der wankende Zustand meiner Gesundheit schreckt mich ab, auf erweiterte trigonometrische Messungen anzutragen; inzwischen habe ich vor kurzem, \textls[120]{unter uns gesagt}, in einem Schreiben an \textsc{Münster} erklärt, dass ich bereit bin, meine Kräfte auch noch künftig darauf zu wenden, falls solche gefordert werden sollten.

\par\noindent\hspace*{\parindent}Meine theoretischen Arbeiten lassen bei ihrem so \textls[120]{sehr} grossen Umfange leider noch viele Lücken; am leichtesten wäre mir geholfen, wenn ich mir
\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont \textbf{377}}\par\medskip
\noindent erlaubte, mit der Bekanntmachung meiner Messungen zwar alle meine Rechnungseinrichtungen zu verbinden, aber deren \textls[120]{Ableitung} aus ihren höhern Gründen für ein ganz getrenntes Werk für glücklichere zukünftige Zeiten aufsparte.
Dann wäre nirgends ein Anstoss.
Vors erste werde ich die scharfe Ausgleichung meiner 32 Punkte, die 51 Dreiecke und 146 Richtungen liefern, vornehmen.
Die Höhenausgleichung (ein sehr viel leichteres Geschäft) habe ich in diesen Tagen vollendet.\quad\mbox{.\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 14.~Januar 1827.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Ich glaube Ihnen schon früher gemeldet zu haben, dass ich es ganz unthunlich gefunden habe, dasjenige Werk, welches ich über meine Messungen in Zukunft zu geben denke, auch in theoretischer Rücksicht ganz selbstständig zu machen, wenn ich nicht wenigstens einen grossen Theil des Theoretischen vorher anderswo besonders behandle.
Es wird schon voluminös, die Gründe meiner Operationen zu entwickeln, aber, wenn ich mich so ausdrücken darf, die \textls[120]{Gründe} der \textls[120]{Gründe} können nicht in das Werk selbst kommen, ohne es ganz buntscheckig und doch unbefriedigend zu machen.
Ich habe mich daher entschlossen, verschiedene theoretische Materien erst abgesondert in einzelnen Abhandlungen zu entwickeln, wodurch es auch allein möglich wird, diese bedeutenden neuen Capitel der Mathematik mit einem gewissen Grade von Vollständigkeit auszuführen.
Gewissermaassen ist meine Preisschrift über die Transformation der Flächen die erste dieser Abhandlungen; die zweite habe ich vor einigen Monaten der k.\ Societät übergeben als Supplementum theoriae combinationis observationum etc.
Sie enthält die Principien, die als Grundlage der \textls[120]{Ausgleichung} der Beobachtungen angewandt werden müssen, und selbst einige Beispiele von \textsc{Krayenhoffs} und meinen Messungen.\newline
\mbox{.\ .\ .\ .\ .\ .}\par

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 1.~März 1827.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Meine Abhandlung, oder vielleicht richtiger, meine erste Abhandlung über die krummen Flächen habe ich vollendet; ich werde sie aber der Societät noch nicht übergeben, da doch auf die Ostermesse kein Band
\par\smallskip\noindent\hspace*{0.03\linewidth}{\footnotesize\textbf{IX.}}\hfill{\footnotesize48}\hspace*{0.14\linewidth}\par
\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 378}\hfill{\small\textbf{BRIEFWECHSEL MIT OLBERS.}}\hfill\null\par\medskip
\noindent herauskommt.
Die beiden von mir 1825 und 1826 übergebenen Abhandlungen über die biquadratischen Reste und Suppl.\ theor.\ combin.\ observ.\ sind noch nicht zu drucken angefangen.
Jene Abhandlung enthält zur \textls[120]{unmittelbaren} Benutzung in meinem künftigen Werk über die Messung eigentlich nur ein paar Sätze, nemlich 1)~was zur Berechnung des Excesses der Summe der 3 Winkel über \(180^{0}\) in einem Dreiecke auf einer \textls[120]{nicht} sphärischen Fläche, wo die Seiten kürzeste Linien sind, erforderlich ist, 2)~wie in diesem Fall der Excess auf die drei Winkel \textls[120]{ungleich} vertheilt werden muss, damit die Sinus den Seiten gegenüber proportional werden.
In praktischer Rücksicht ist dies zwar ganz unwichtig, weil in der That bei den grössten Dreiecken, die sich auf der Erde messen lassen, diese Ungleichheit in der Vertheilung unmerklich wird; aber die Würde der Wissenschaft erfordert doch, dass man die Natur dieser Ungleichheit klar begreife.
Und so kann man allerdings hier, wie öfters, ausrufen: Tantae molis erat! um dahin zu gelangen. ---
Wichtiger aber als die Auflösung dieser 2 Aufgaben ist es, dass die Abhandlung mehrere allgemeine Principien begründet, aus denen künftig, in einer speciellern Untersuchung, die Auflösung von einer Menge wichtiger Aufgaben abgeleitet werden kann.

\par\noindent\hspace*{\parindent}Ich komme noch einmal auf den im Anfange dieses Briefes erwähnten Gegenstand zurück.
Ich habe bei allen meinen Hülfstafeln und Rechnungen \textsc{Walbecks} Abplattung \(\frac{1}{302{,}78}\) zum Grunde gelegt; aber ich glaube, dass die sämmtlichen bisherigen Gradmessungen, wenn man ihre Data \textls[120]{vollständig} aufnähme, zeigen würden, dass die \textsc{Sabine}sche Abplattung \(\scriptstyle\frac{1}{2\mkern5mu 8\mkern5mu 9}\) sich beinahe ebenso gut damit würde vereinigen lassen, und es scheint mir, dass alle bisher vorhandenen Gradmessungen noch viel zu kleine Ausdehnung haben, um die Abplattung in engere Grenzen einzuschliessen.
Was gewiss ist, ist, dass die Erde ein unregelmässiger Körper ist; die Polhöhen der Örter (ganz abstrahirt von Beobachtungsfehlern) schwanken immer mehrere Secunden (vielleicht hie und da ziemlich viele Secunden) um die Werthe, die man unter Voraussetzung irgend eines regelmässigen Ellipsoids \textls[120]{berechnet}, und ebenso schwanken die wirklichen Pendellängen um die berechneten (das \textls[120]{mittlere} Schwanken der Pendellängen vielleicht \(\scriptstyle\frac{1}{3\mkern7mu 0}\) englische Linie).
Aber eben deshalb können Gradmessungen von kleiner Ausdehnung wenig zur Kenntniss der mittlern Gestalt der Erde beitragen, namentlich halte ich den lappländischen
\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont \textbf{379}}\par\medskip
\noindent Bogen für viel zu klein.
Um so wichtiger, däucht mir, ist es, dass nach und nach alle scharfen Triangulirungen in Europa in Einen Zusammenhang gebracht werden.
Ich habe jetzt Hoffnung, die bayerischen Dreiecke mitgetheilt zu erhalten.
Wenn erst alle europäischen Sternwarten von Åbo bis Palermo und von Nicolajef bis Dublin durch Dreiecke zusammenhängen, so dass ihre relativen Lagen gegen einander mit aller Genauigkeit, die die feinsten geodätischen Messungen verschaffen können, bestimmt sind, so wird man, d.~i.\ so werden unsere Nachkommen, alles mit viel mehr Sicherheit beurtheilen \mbox{können.\ .\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 14.~Junius 1830.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Die Zeit, die mir in diesem Sommer zu eigener Arbeit übrig bleibt, denke ich der Fortsetzung meiner Abhandlung über die biquadratischen Reste zu widmen, damit diese Arbeit, deren erste Anfänge sich schon von 1805 her datiren, ihrer Vollendung näher komme.
Sie wird wenigstens noch zwei ausgedehnte Abhandlungen erfordern; vorerst werde ich es aber bei einer bewenden lassen, und die erste mir dann wieder zu Theil werdende Musse erst wieder einem andern Gegenstande widmen, wahrscheinlich den theoretischen Methoden der höhern Geodäsie.
Es ist seit geraumer Zeit mein Schicksal gewesen, immer solche Arbeiten aufzunehmen, bei denen sich in der Darstellung nicht \textls[120]{schnell} fortschreiten lässt.\quad\mbox{.\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 2.~September 1837.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad \textsc{Gerling}, der seine trigonometrischen Messungen in Hessen jetzt be\-endigt hat, hat jetzt noch eine Operation veranstaltet, die zur Bestimmung des Längenunterschiedes zwischen Göttingen und Mannheim dienen soll.
Es werden Signale auf zwei Bergen, Meisner und Feldberg, gegeben; erstere sind in meiner, letztere in der Mannheimer Sternwarte sichtbar; beide aber zugleich auf einem Zwischenberge bei Marburg, wo \textsc{Gerling} mit einem \textsc{Kessel}\-schen Chronometer beobachtet.
Die Signale sind Pulverzeichen bei Nacht und
\par\smallskip\noindent\hfill{\footnotesize 48\textsuperscript{*}}\hspace*{.12\linewidth}\par
\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont \textbf{380}}\hfill{\small\textbf{BRIEFWECHSEL MIT GERLING.}}\hfill\null\par\medskip
\noindent heliotropische bei Tage.
Das Wetter ist nicht günstig; hier sind zwar bisher schon ziemlich viele Zeichen von beiderlei Art beobachtet, aber \textsc{Gerling} hatte nach seinem letzten Briefe noch fast nichts vom Feldberge her gesehen.\ \mbox{.\ .\ .\ .\ .\ .}

\begin{center}\rule{.24\linewidth}{.4pt}\end{center}

\begin{center}
[5.]
\end{center}
\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 5.~October 1821.
\end{center}

\par\noindent\hspace*{\parindent}Meinen herzlichen Glückwunsch zu dem von Ihnen übernommenen Geschäft.
Es freut mich, dass es in Ihre Hände kommt, da Sie es sich zur Pflicht machen werden, das ganze Triangelnetz mit aller möglichen Sorgfalt auszuführen.
Ich halte dies für etwas überaus wünschenswerthes, und beklage es immer, wenn man schon bei den Triangeln der ersten Ordnung geizig überlegt, durchaus nichts mehr an Genauigkeit anwenden zu wollen, als für den allerletzten Zweck unumgänglich nöthig ist.
Die \textls[120]{genaueste} Kenntniss der relativen Lagen der interessantesten Punkte eines Landes kann in vielfacher Beziehung nützlich sein, auch ganz abgesehen davon, dass eine Detailvermessung darauf am besten zu stützen ist.
Es wäre gewiss äusserst wichtig, wenn der grösste Theil von Europa vollständig mit Einem Netz überzogen wäre, und nach und nach werden wir dahin kommen; jeder Staat sollte es sich zur Ehre rechnen, seinen Antheil daran so gut zu liefern, dass er würdig sei, neben den besten zu stehen.

\par\noindent\hspace*{\parindent}Ich sollte glauben, dass Sie gut thun würden, den Meisner auch mit zu einem Dreieckspunkt zu wählen; Sie werden denselben \textls[120]{unmittelbar} mit wenigstens 5 meiner Dreieckspunkte in Verbindung setzen können, und wahrscheinlich mit ebenso viel \textsc{Müffling}schen dazu.
Ich werde gern dabei hülfreiche Hand bieten, und insofern es sich nur irgend einrichten lässt, die diesseitigen Beobachtungen dahin machen.
Die Heliotrope erleichtern solche Arbeiten ausserordentlich, und es bedarf auf dem Meisner weiter keiner Anlage, als dass ein steinernes Postament von circa \(1\frac{3}{4}\) Fuss Quadrat und 3 Fuss Höhe über der Erde gesetzt werde, um Heliotrop und Theodolithen darauf zu stellen, und dass vielleicht einige Bäume gefällt werden, falls ohne das die
\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont \textbf{381}}\par\medskip
\noindent freie Aussicht nicht vollständig erreicht werden kann.\quad\mbox{.\ .\ .\ .\ .}\quad Von Hannover aus ist mir gar keine Communication Ihre Triangulirung betreffend zugegangen; ich habe daher den Köterberg, der sonst vortrefflich zum genauen Anschluss des Hercules gedient hätte, ausgeschlossen.
Inzwischen habe ich die Richtung der Linie Hohehagen-Hercules zu den andern dortigen sorgfältig gemessen.\\
\mbox{.\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 21.~Februar 1822.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Wenn der Anschluss an die Göttinger Sternwarte und der an den Inselsberg nicht auf Einem Platze auf dem Meisner geschehen kann, so dürfen Sie nun \textls[120]{beide} Plätze anwenden.
Es ist dabei gar nicht viel Vermehrung der Arbeit; denn nach den Principien der Wahrscheinlichkeitsrechnung brauchen Sie die Winkel zwischen den Objecten, die an beiden Punkten sichtbar sind, insofern Sie sie an beiden messen, an jedem nur halb so oft zu repetiren, als Sie gethan haben würden, wenn Sie nur Einen Standpunkt gebraucht hätten.
Die gegenseitige Lage beider Punkte gegen einander mit der grössten Schärfe und doch ohne überflüssige Mühe zu erhalten, wird Ihnen nicht schwer \mbox{fallen.\quad.\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 7.~November 1822.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Bei sehr flacher Incidenz, wo auch zuletzt die Möglichkeit der
Lenkung aufhört, habe ich immer mit dem \textls[120]{herrlichsten} Erfolg doppelte
Reflexion anwenden lassen, indem nicht die Sonne selbst, sondern ein auf der
Erde an schicklicher Stelle aufgestellter Handspiegel den Heliotrop speiste.
Ich empfehle Ihnen diesen Kunstgriff zur Nachahmung.\quad\mbox{.\ .\ .\ .\ .\ .}

\par\noindent\hspace*{\parindent}In einem bergigen Lande ist es eine Lust zu messen, desto grösser, je
grösser die Entfernungen sind, die beim Gebrauch der Heliotropen gar keine
Grenzen haben. Mein \textls[120]{grosser} Spiegel, 1 Quadratfuss, war sogar durch den
dichten Moorbrandsqualm, der mehrere Quadratmeilen bedeckte, von
Lichtenberg nach Falkenberg, fast 12 Meilen, durchgedrungen, welcher Qualm freilich
für die winzigen Heliotropspiegel zu dicht gewesen war.\quad\mbox{.\ .\ .\ .\ .\ .}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont \textbf{382}}\hfill{\small\textbf{BRIEFWECHSEL MIT GERLING.}}\hfill\null\par\medskip
\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 27.~Julius 1823.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Ich habe mir von \textsc{Repsold} noch ein neues Ocular für meinen Theodolithen verfertigen lassen, mit Spinnenfäden von fast unglaublicher Feinheit, \(29^{\prime\prime}\) von einander abstehend.
(Die in dem \textsc{Ertel}schen Ocular, auch schon recht fein, aber viel dicker als jene, sind \(36^{\prime\prime}\) von einander.)
Bei Beobachtung entfernter \textls[120]{blasser} irdischer Gegenstände ist jene Einrichtung äusserst vortheilhaft; leider bekam ich sie nur erst post festum.
Der in Nindorf, Timpenberg und Lüneburg fast immer bei dem heerrauchigen Zustand der Luft sehr blass aussehende Hamburger Thurm hat mich sehr geplagt, ebenso wie der Lüneburger in Hamburg, und im allgemeinen sind die Messungen in jenen Gegenden nicht ganz so scharf wie die frühern, wozu übrigens auch das ewige Schwanken der Thürme mit beigetragen hat.
Der Michaelis-Thurm in Hamburg ist, so lange ich dagewesen bin, nie ruhig gewesen; die horizontalen pendelartigen Schwankungen gehen oft über \(\frac{1}{2}\) Minute.
Dieser Thurm ist von allen meinen Dreieckspunkten als Standpunkt und (den Brocken abgerechnet) auch als Zielpunkt der allerschlechteste gewesen.
\textsc{Repsold} verfertigt auch neue Libellen von ausserordentlicher Vollkommenheit, die er anstatt mit Weingeist mit Naphtha füllt.
Sie kommen sehr viel schneller als die andern zur Ruhe.

\begingroup
\GaussNewcommand{\GerlingSeconds}[2]{#1\makebox[.42em][c]{,\makebox[0pt][r]{\textsuperscript{s}}}#2}
\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 11.~August 1823.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .\quad Ihr} Ausdruck, \textls[120]{wenn} ich vom Brocken aus auf Heliotroplicht pointiren wolle und nicht das Häuschen vorzöge etc., scheint auf einiges Missverständniss der Motive, um derenwillen ich zum zweiten Male auf den Brocken gehen könnte, hinzudeuten.
Die scharfe Bestimmung der Richtung zum Inselsberg ist in der That ein Hauptzweck, und von Pointiren auf das Haus kann bei dieser Entfernung und der geringen Höhe und Irregularität desselben gar keine Rede sein.
Heliotroplicht vom Inselsberg zum Brocken ist also natürlich die Conditio sine qua non meines Hingehens.
\par\noindent\hspace*{\parindent}Dieser Eine Grund allein würde mich jedoch noch nicht wegen des abermaligen Besuchs rechtfertigen.
Meine Winkelmessungen 1821 nach meinen
\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 383}\par\medskip
\noindent eigenen Hauptpunkten waren bei dem ambulirenden Heliotrop und ungünstigen Wetter zu dürftig und des Ganzen nicht völlig würdig ausgefallen; daher ich diese durch gleichzeitige Besetzung mit Heliotropen wiederholen, wie nachher auch noch einmal zum Hohehagen und Hils zurückzukehren wünschte.
\par\noindent\hspace*{\parindent}So wie ich nun mit grösstem Vergnügen vom Brocken und Hohehagen zum Inselsberg Licht für Licht zu schicken erbötig bin, so bin ich doch nicht im Stande, Ihnen einen meiner Heliotropen hiebei abzulassen; denn wenn ich Hohehagen, Hils und vielleicht Lichtenberg durch einen ambulirenden besetzen müsste, so käme ich nicht weiter als 1821.
\par\noindent\hspace*{\parindent}Es scheinen mir nun mehrere Wege, wie hier durchzukommen ist, denkbar:
\par\noindent\hspace*{\parindent}1) Kommen wir gleichzeitig resp. zum Inselsberg und Brocken und schicken uns gegenseitig Licht, so wie mein Gehülfe Ordre haben soll, Ihnen von Zeit zu Zeit Licht vom Hohehagen, und der Ihrige mir vom Meisner zu schicken, so kann ich unter Begünstigung des Wetters, wie es Anfang September häufig ist, in wenigen Tagen, vielleicht in dreien, auf dem Brocken fertig werden, den Gehülfen mit dem Heliotrop dort lassen (der fortwährend Ihnen zum Inselsberg Licht schickt, so wie der auf dem Hohehagen), zum Hohehagen eilen, Ihnen Zeichen meiner Ankunft geben und wieder in ein paar Tagen (unter Gunst des Wetters) dort das zum Inselsberg gehörige absolviren, worauf Sie dann über Ihren Inselsberg-Heliotrop nach Gefallen disponiren können.
Vom Hohehagen erhalten Sie dann \textls[120]{beständig} Licht, so lange ich da bin, und wenn Sie es noch bedürfen, ab und an, so bald ich auf dem Hils bin.
\par\noindent\hspace*{\parindent}In Beziehung auf diesen Plan wird also alles darauf ankommen, ob Sie die Verbindung mit dem Brocken und den hannoverschen Dreiecken für wichtig genug halten, die Besetzung des Knills und der Milseburg mit Heliotropen so lange aufzuschieben, bis jener effectuirt ist.
\par\noindent\hspace*{\parindent}2) Obgleich der oben angezeigte Weg mir der liebste wäre, insofern dadurch die Verbindung der Messungen am vollkommensten effectuirt wird, so könnten Sie doch den Inselsberg-Heliotrop \textls[120]{allenfalls} schon früher abgeben, nemlich so bald ich den Brocken verlasse, was durch Signale kundgemacht werden kann.
In Beziehung auf die Richtung Hohehagen-Inselsberg müsste ich mich dann mit dem begnügen, was ich 1821 durch \textsc{Enckes} Helio-
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 384}\hfill{\small\textbf{BRIEFWECHSEL MIT GERLING.}}\hfill\null\par\medskip
\noindent trop erhalten habe.
Es versteht sich, dass Sie die Lage des neuen Steins und Heliotropplatzes gegen das \textls[120]{Haus} auf das schärfste bestimmen müssten.
Ich wiederhole jedoch, dass es besser sein würde, wenn ich den Winkel vom Inselsberg zum Brocken auf dem Hohehagen unmittelbar erhalten könnte.
\par\noindent\hspace*{\parindent}3) Am allerbesten wäre es wohl, wenn Sie sogleich sich noch einen dritten Heliotrop anschafften.
Der kleine Aufwand würde gewiss reichlich durch den Genauigkeits- und Zeitgewinn überwogen, den Sie künftig davon haben würden.
Dies ginge jetzt um so leichter an, da \textsc{Rumpf} eben einen neuen Heliotrop fertig stehen hat.
Er hat nemlich einen für \textsc{Schumacher} verfertigt (und bereits abgesandt) und bei der Gelegenheit, weil, wie er sagt, es sich leichter arbeiten lässt, sogleich zwei auf einmal gearbeitet.
Der zweite ist also in diesem Augenblick noch disponibel, obwohl nicht zu zweifeln ist, dass er auch sonst leicht Gelegenheit finden wird, ihn abzusetzen.
(Bei mir sind bereits mehrere Anfragen aus dem Auslande eingegangen.)
Ich habe Hrn.~\textsc{Rumpf} ersucht, diesen Heliotrop theils ganz versendungsfertig zu machen, theils ihn nicht eher an sonst jemand wegzugeben, bis Ihre Erklärung darauf erfolgt sein würde.
Wenn Sie darauf reflectiren, so ist vielleicht das sicherste und kürzeste, ihn nach dem Meisner schicken oder abholen zu lassen.
\par\noindent\hspace*{\parindent}4) Ich könnte auch etwas früher nach dem Brocken, als Sie nach dem Inselsberge, abgehen; Sie müssten auf der Milseburg also suchen, die Richtung zum Inselsberg vor allen andern zu erhalten, damit von dem zu verabredenden Tage an, wo ich auf dem Brocken eintreffe, Ihr Gehülfe vom Inselsberg mir fortwährend Licht zum Brocken schickt.
So würden Sie Ihren Heliotrop auf dem Inselsberg eine kürzere Zeit nach Ihrer eigenen Ankunft zu behalten nöthig haben.
\par\noindent\hspace*{\parindent}Sollte aber alles dieses mit Ihren Plänen nicht vereinbar sein, so würde ich von der ganzen Expedition, für dies Jahr wenigstens, abstrahiren müssen (in welchem Fall ich aber um möglichst baldige Benachrichtigung bitte, damit ich und meine Gehülfen uns danach einrichten können); auch weiss ich nicht, ob ich im künftigen Jahre im Stande sein würde, mich in demselben Maasse einrichten zu können wie diesmal.
Diesmal nemlich erbiete ich mich, die Zeit des Anfangs ganz Ihnen zu überlassen.
Zeigen Sie mir nur den \textls[120]{Tag} genau an, von welchem an Sie mir zuverlässig Licht vom Inselsberg zum Brocken geben werden.
An dem Tage bin ich bestimmt da, und im Fall 1,
\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 385}\par\medskip
\noindent 2, 3 schicke ich Ihnen auch sogleich Heliotroplicht; im Fall 4, sobald Ihr Licht das einfache Attentionszeichen gibt, nach gewöhnlichen Uhrschlägen von \GerlingSeconds{0}{4}, nemlich
\par\smallskip
{\centering
\begin{tikzpicture}[x=.0074cm,y=.0074cm,inner sep=0pt,outer sep=0pt,line width=.65pt]
\node[font=\small,anchor=base] at (0,60) {0};
\node[font=\small,anchor=base] at (210,60) {\GerlingSeconds{0}{4}};
\node[font=\small,anchor=base] at (440,60) {\GerlingSeconds{0}{8}};
\node[font=\small,anchor=base] at (650,60) {\GerlingSeconds{1}{2}};
\node[font=\small,anchor=base] at (880,60) {\GerlingSeconds{1}{6}};
\node[font=\small,anchor=base] at (1090,60) {\GerlingSeconds{2}{0}};
\draw (0,0)--(210,0) (0,-15)--(0,15) (210,-15)--(210,15);
\draw (440,0)--(650,0) (440,-15)--(440,15) (650,-15)--(650,15);
\draw (880,0)--(1090,0) (880,-15)--(880,15) (1090,-15)--(1090,15);
\node[anchor=base west] at (1130,-15) {etc.};
\end{tikzpicture}\par}
\par\noindent\hspace*{\parindent}Doch bemerke ich dabei, dass die Bedeckungen immer recht vollständig sein und eher etwas länger dauern müssen als die Öffnungen; ich meine so:
\par\smallskip
{\centering
\begin{tikzpicture}[x=.0074cm,y=.0074cm,inner sep=0pt,outer sep=0pt,line width=.65pt]
\node[font=\small,anchor=base] at (0,70) {0};
\node[font=\small,anchor=base] at (210,70) {\GerlingSeconds{0}{4}};
\node[font=\small,anchor=base] at (440,70) {\GerlingSeconds{0}{8}};
\node[font=\small,anchor=base] at (650,70) {\GerlingSeconds{1}{2}};
\node[font=\small,anchor=base] at (880,70) {\GerlingSeconds{1}{6}};
\node[font=\small,anchor=base] at (1090,70) {\GerlingSeconds{2}{0}};
\draw (0,0)--(245,0) (0,-15)--(0,15) (245,-15)--(245,15);
\draw (440,0)--(685,0) (440,-15)--(440,15) (685,-15)--(685,15);
\draw (880,0)--(1125,0) (880,-15)--(880,15) (1125,-15)--(1125,15);
\draw (0,15)--(0,52) (210,20)--(210,52) (440,15)--(440,52) (650,20)--(650,52) (880,15)--(880,52) (1090,20)--(1090,52);
\node[anchor=base west] at (1160,-1) {etc.};
\end{tikzpicture}\par}
\par\noindent\hspace*{\parindent}Andere Zeichen gebe ich mit Zahlen, also zum Beispiel die Zahl 3, nach folgendem Schema:
\par\noindent\hspace*{\parindent}\textls[120]{Ich} Attentionszeichen von unbestimmter Anzahl, bis\\
\hspace*{\parindent}\textls[120]{Sie} dieselben erwiedern und zwar so lange, bis\\
\hspace*{\parindent}\textls[120]{Ich} aufhöre, worauf Sie auch aufhören und \textls[120]{Acht} geben.
Inzwischen mag etwa \(\frac{1}{4}\) Minute gewartet werden.
Dann gebe ich das Zeichen selbst und zwar so:
\par\smallskip
{\centering
\begin{tikzpicture}[x=.0074cm,y=.0074cm,inner sep=0pt,outer sep=0pt,line width=.65pt]
\node[font=\small,anchor=base] at (360,60) {0};
\node[font=\small,anchor=base] at (575,60) {\GerlingSeconds{1}{6}};
\node[font=\small,anchor=base] at (730,60) {\GerlingSeconds{2}{0}};
\node[font=\small,anchor=base] at (953,60) {\GerlingSeconds{3}{6}};
\node[font=\small,anchor=base] at (1105,60) {\GerlingSeconds{4}{0}};
\node[font=\small,anchor=base] at (1327,60) {\GerlingSeconds{5}{6}};
\node[font=\small,anchor=base] at (1482,60) {\GerlingSeconds{6}{0}};
\node[font=\small,anchor=base] at (1704,60) {\GerlingSeconds{7}{6}};
\draw (365,0)--(575,0) (365,-15)--(365,15) (575,-15)--(575,15);
\draw (735,0)--(953,0) (735,-15)--(735,15) (953,-15)--(953,15);
\draw (1110,0)--(1322,0) (1110,-15)--(1110,15) (1322,-15)--(1322,15);
\draw (1482,0)--(1690,0) (1482,-15)--(1482,15) (1690,-15)--(1690,15);
\node[anchor=base west] at (55,-78) {\mbox{.\ .\ .\ .}};
\node[anchor=base] at (255,-78) {offen};
\node[anchor=base] at (465,-78) {bedeckt};
\node[anchor=base] at (670,-78) {offen};
\node[anchor=base] at (1025,-78) {offen};
\node[anchor=base] at (1400,-78) {offen};
\node[anchor=base] at (1790,-78) {offen};
\node[anchor=base west] at (1880,-78) {\mbox{.\ .\ .\ .}};
\node[anchor=base] at (670,-160) {Nr.~1};
\node[anchor=base] at (1025,-160) {Nr.~2};
\node[anchor=base] at (1400,-160) {Nr.~3};
\end{tikzpicture}\par}
\par\noindent\hspace*{\parindent}Die Zahl also \(=n\) gesetzt, wechseln
\par\smallskip
{\centering
\begin{tabular}{@{}r@{\quad}c@{\quad}l@{}}
 & \(n+1\) & mal bedeckt, 4 Schläge lang,\\
mit & \(n\) & mal offen, 1 Schlag lang (quasi \(n\) Blitze);
\end{tabular}\par}
\smallskip\noindent vorher und nachher, wie bestimmt, infinite quasi offen.
\par\noindent\hspace*{\parindent}Nachher wiederholen Sie dasselbe Manöver umgekehrt; nur, insofern nicht \textls[120]{lange} Unterbrechung stattgefunden hat, ohne meine Erwiederung Ihres Attentionszeichens abzuwarten, sondern nachdem Sie dasselbe etwa 10 bis 20-mal gemacht haben, pausiren Sie (offen) \(\frac{1}{4}\) Minute lang und geben das Zeichen.
\par\noindent\hspace*{\parindent}Doppelte Zeichen, z.~B. \(3\,.\,3\), werden durch doppeltes Attentionszeichen angekündigt (\GerlingSeconds{0}{8} offen und \GerlingSeconds{0}{8} zu), und nachdem die erste Zahl gegeben ist, etwa 5 bis \(10^{\mathrm{s}}\) lang offen gelassen und dann die zweite Zahl gegeben, also
\par\smallskip\noindent\hspace*{.035\linewidth}{\scriptsize IX.}\hfill{\normalsize49}\hspace*{.14\linewidth}\par
\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 386}\hfill{\small\textbf{BRIEFWECHSEL MIT GERLING.}}\hfill\null\par\medskip
{\centering
\begin{tikzpicture}[x=.0074cm,y=.0074cm,inner sep=0pt,outer sep=0pt,line width=.65pt]
\node[font=\small,anchor=base] at (540,60) {\GerlingSeconds{6}{0}};
\node[font=\small,anchor=base] at (697,60) {\GerlingSeconds{7}{6}};
\node[font=\small,anchor=base] at (922,60) {\GerlingSeconds{12}{0}};
\node[font=\small,anchor=base] at (1078,60) {\GerlingSeconds{13}{6}};
\node[font=\small,anchor=base] at (1248,60) {\GerlingSeconds{14}{0}};
\node[font=\small,anchor=base] at (1405,60) {\GerlingSeconds{15}{6}};
\node[font=\small,anchor=base] at (1580,60) {\GerlingSeconds{16}{0}};
\node[font=\small,anchor=base] at (1736,60) {\GerlingSeconds{17}{6}};
\node[font=\small,anchor=base] at (1886,60) {\GerlingSeconds{18}{0}};
\node[font=\small,anchor=base] at (2041,60) {\GerlingSeconds{19}{6}};
\draw (516,0)--(728,0) (516,-15)--(516,15) (728,-15)--(728,15);
\draw (904,0)--(1115,0) (904,-15)--(904,15) (1115,-15)--(1115,15);
\draw (1221,0)--(1435,0) (1221,-15)--(1221,15) (1435,-15)--(1435,15);
\draw (1544,0)--(1756,0) (1544,-15)--(1544,15) (1756,-15)--(1756,15);
\draw (1846,0)--(2058,0) (1846,-15)--(1846,15) (2058,-15)--(2058,15);
\node[anchor=base west] at (20,-8) {\mbox{.\ .\ .\ .\ .\ .\ .\ .}};
\draw[line width=.45pt] (20,-35) .. controls (60,-52) and (90,-40) .. (125,-40) .. controls (139,-40) and (144,-47) .. (147,-49) .. controls (152,-43) and (165,-39) .. (178,-39) .. controls (210,-40) and (230,-48) .. (263,-36);
\node[anchor=base west] at (20,-100) {wie vorher};
\node[anchor=base west] at (340,-100) {Nr.~3};
\node[anchor=base] at (1167,-100) {1\textsuperscript{*}};
\node[anchor=base] at (1486,-100) {2\textsuperscript{*}};
\node[anchor=base] at (1800,-100) {3\textsuperscript{*}};
\node[anchor=base west] at (2110,-8) {\mbox{.\ .\ .\ .\ .\ .}};
\node[anchor=base] at (2195,-100) {offen};
\end{tikzpicture}\par}
\par\noindent\hspace*{\parindent}Den Tag des Anfangs überlasse ich, wie schon gesagt, Ihnen.
Nur muss ich so früh davon benachrichtigt werden, dass ich nach Empfang Ihres Briefes noch wenigstens 4 bis 5 Tage habe, um meine Gehülfen in Hannover zu beordern (denn jetzt ruhen die Geschäfte ganz), damit diese auch zur rechten Zeit am Platze sind.
\par\noindent\hspace*{\parindent}Noch Einen Umstand muss ich erwähnen.
Die Gehülfen auf dem Hohehagen und Meisner und eventualiter, sobald ich auf dem Hohehagen bin, der auf dem Brocken, haben nach 2 Richtungen Licht zu schicken, also alternative.
\par\noindent\hspace*{\parindent}Sie werden das nun pro aequo vertheilen, einmal einem 1 Stunde oder 2, dann dem andern.
Allein es wird gut sein, dass solche jedesmal, wo sie die Absicht haben zu wechseln, dies etwa 5 Minuten vorher durch ein \(\frac{1}{2}\) Minute dauerndes Attentionszeichen ankündigen, damit [d]er [Beobachter] durch das plötzliche Abbrechen nicht in einer Beobachtungsreihe im Stiche gelassen zu werden risquire, sondern sie erst gehörig schliessen könne.
Während ich auf dem Hohehagen bin, könnte Ihr Gehülfe mir auch wohl vom Meisner aus zuweilen Licht geben.
Inzwischen werde ich vermuthlich auch den Stein selbst pointiren können, sobald ich einmal weiss, wo er steht, \textls[120]{wenn} er, warum ich bitte, \textls[120]{schwarz} gefärbt ist (mit Theer).
Doch muss dann der Gehülfe nicht unmittelbar am Stein stehen.
Geben Sie ihm also auf, dann, besonders \textls[120]{immer} wenn die Sonne nicht scheint, und, wenn sie scheint, jedesmal, nachdem der Heliotrop eben eingestellt ist, sich auf ein Dutzend Schritte von der Richtung zum Hohehagen seitwärts zu halten.
Vielleicht geben Sie ihm auch auf, schon früher einmal Licht nach Göttingen zu schicken.
Es soll vom 18.~d.~M. an täglich zwischen 2 und \(2\frac{1}{2}\) Uhr aufgepasst und Empfang von Licht durch Erwiederung angezeigt werden.
Ich fürchte aber, dass Ihr Gehülfe Mühe haben wird, die Richtung heraus zu finden.
Wüsste ich die Stelle, so würde ich das Licht durch eigenes herlocken.
Bis jetzt kann ich aber auf dem Gipfel mit dem Teleskop nichts Steinähnliches sehen.
Die höchste Stelle des Meisner ist hier als ein (im verticalen Sinn) schmaler Saum, und als kahle Blösse über Holz her sichtbar.
\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 387}\par\medskip
\par\noindent\hspace*{\parindent}In dem Fall Nr.~4 würden Sie Ihre Ankunft auf dem Inselsberg dem Gehülfen auf dem Hohehagen durch einmalige Lichtsendung kund thun.
Er liegt \(98^{0}\,28^{\prime}\) links von der Seeberger Sternwarte.
\par\noindent\hspace*{\parindent}Ich gebe Ihnen anheim, ob Sie auch, wenn ich auf dem Hils bin, mir noch einmal Licht vom Meisner dahin schicken lassen wollen.
Es würde immer zur vollständigen Verbindung beitragen.
Herausfordern wollte ich das selber schon, da ich bis dahin den Platz scharf genug kennen werde.
\par\noindent\hspace*{\parindent}Wenn es möglich ist, soll das Heliotroplicht, von dem Platz, wo ich eben selbst messe, im genauen Alignement mit dem Dreieckspunkt sein; geht dies z.~B. auf dem Brocken nicht an, so wird natürlich die Abweichung genau gemessen.
\par\noindent\hspace*{\parindent}Am Hercules habe ich vom Hohehagen aus den Kopf pointirt; vom Brocken aus ist der Hercules nur 4-mal geschnitten und auf die ganze Station oder richtiger auf die ganze pyramidalische Spitze des Oktogons pointirt. --- Vom Hohehagen aus ist zwar der Knill unsichtbar; ich vermuthe aber, dass Amöneburg sichtbar ist, vielleicht auch \mbox{Hohelohr.\quad.\ .\ .\ .\ .\ .}
\par
\endgroup

\begingroup
\GaussNewcommand{\GerlingSeptSeconds}[2]{#1\makebox[.42em][c]{,\makebox[0pt][r]{\textsuperscript{s}}}#2}
\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 1.~September 1823.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .\quad Ich} habe Ihnen nur den Modus meines Telegraphirens angezeigt; bestimmte bleibende Werthe haben die Zahlzeichen nicht, ebenso wenig wie \(a\) und \(x,y,z\) in der Algebra; die Bedeutungen werden immer für solche Umstände, als sich eben im voraus erwarten lassen, vorher verabredet.
Ich besorge indess, dass das Telegraphiren wenigstens mit dem Meisner-Heliotrop sehr bedenklich sein würde, denn es scheint mir, dass er sehr unvollkommen berichtigt sein muss.
Besonders in der Stunde von 2---3\textsuperscript{h} (wo doch die übrigen Gegenstände gewöhnlich zu stark wallen, um etwas brauchbares messen zu können)\textsuperscript{*}), habe ich allezeit die Erfahrung gemacht, dass das Licht, wenn es im besten Leuchten ist, plötzlich abgebrochen wird, dann eine Zeit lang ganz unsichtbar bleibt, und dann allmählig äusserst klein anfängt und zuletzt erst den vollen Glanz erhält, aber leider nur kurze Zeit \textls[120]{behält} (manchmal nur \(\frac{1}{4}\) Minute); unter solchen Umständen ist aber an zuverlässiges Telegraphiren nicht zu denken.
\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\nobreak
{\footnotesize\noindent\hspace*{\parindent}\textsuperscript{*}) Nemlich zwischen 6 und 7\textsuperscript{h} habe ich es seltener beachtet, weil ich keine Zeit für Messung verlieren wollte.\par}
\smallskip\noindent\hfill{\small49\textsuperscript{*}}\hspace*{.123\linewidth}\par
\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 388}\hfill{\small\textbf{BRIEFWECHSEL MIT GERLING.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}Ich habe 1822 einen ähnlichen Fall mit dem damals auf dem Deister befindlichen ältesten Heliotrop gehabt, dessen Rectification vermuthlich durch unsanften Transport gelitten hatte.
Ich half damals durch ein Palliativmittel.
Es wurden nemlich öfters Versuche gemacht, indem ich zuerst dem Lieutenant \textsc{Hartmann} durch ein bestimmtes Zeichen andeutete, \textls[120]{dass} die Versuche gemacht werden sollten.
Dann liess er das Sonnenbild zu oft wiederholten Malen in verschiedenen Höhen durch das Fadenkreuz gehen,
\par\vspace{.7cm}
{\centering
\begin{tikzpicture}[x=.0074cm,y=-.0074cm,line width=.8pt,line cap=round,line join=round]
\draw (103,151) .. controls (103,118) and (130,91) .. (164,92) .. controls (197,92) and (224,119) .. (225,151) .. controls (225,184) and (196,211) .. (162,211) .. controls (129,209) and (103,184) .. (103,151) -- cycle;
\draw (50,151)--(163,152)--(269,152);
\draw (164,39)--(163,151)--(161,259);
\draw (515,181) .. controls (515,146) and (540,119) .. (576,120) .. controls (610,120) and (637,146) .. (637,180) .. controls (638,213) and (609,240) .. (574,241) .. controls (540,240) and (515,214) .. (515,181) -- cycle;
\draw (468,154)--(575,154)--(678,154);
\draw (576,45)--(575,154)--(574,262);
\draw (922,123) .. controls (921,89) and (949,62) .. (983,63) .. controls (1017,62) and (1043,90) .. (1043,123) .. controls (1044,157) and (1016,183) .. (983,183) .. controls (949,184) and (922,157) .. (922,123) -- cycle;
\draw (874,153)--(983,153)--(1091,153);
\draw (983,48)--(983,153)--(982,260);
\end{tikzpicture}\par}
\vspace{.7cm}\noindent und ich zeigte ihm den Augenblick, wo ich sein volles Licht zuerst sah, durch Eröffnung meines Heliotrops, und den Schluss des vollen Lichts durch Bedeckung an.
Es versteht sich, dass dabei mein Heliotrop immer beinahe central die Sonne auf dem Fadenkreuz hatte, um ganz gewiss zu sein, dass mein Licht völlig hinkomme.
Meinerseits waren also 3 Personen nöthig: Einer, der immer den Heliotrop fast central unterhielt, ein Zweiter, der mit dem Fernrohr (die Distanz war \(8\frac{1}{2}\) Meilen) den jenseitigen Heliotrop beobachtete und ein Dritter, der auf des Zweiten Zurufen den Spiegel des Heliotrops öffnete oder bedeckte (bloss durch Vortreten mit seinem Körper).
Ich wollte dies recht gern auch mit Ihnen thun.
Das 3-fache Attentionszeichen (\GerlingSeptSeconds{1}{2} zu, \GerlingSeptSeconds{1}{2} offen, \GerlingSeptSeconds{1}{2} zu, etc.\ etc.) könnte die Intention des Versuchs andeuten (den man immer nur macht, wenn wenig Gefahr von Wolkenbedeckung stattfindet), und zwar gibt der das Zeichen zuerst, der den Heliotrop des andern prüfen will.
Da Gelehrten gut predigen ist, so brauche ich wohl nichts über die Benutzung der Versuche beizufügen.
Bei ähnlicher Winkelstellung ist dies Mittel fast so gut wie wirkliche Berichtigung, da derjenige, der den geprüften Heliotrop hat, weiss, wie er das Sonnenbild durchgehen lassen muss, und ob er umstellen muss, \textls[120]{ehe} die Sonne ausgetreten ist, oder nachdem sie schon ein Stück ausgetreten, etc.
Bei dem \textls[120]{neuen} Heliotrop wird hoffentlich die Berichtigung gut sein.
\par\noindent\hspace*{\parindent}Was Sie mir von dem \textls[120]{Unterschiede} Ihres Zeichengebens mit dem meinigen schreiben, ist mir nicht ganz deutlich.
Etwas durchaus wesentliches
\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 389}\par\medskip
\noindent scheint mir zu sein, dass das Attentionszeichen nothwendig erst \textls[120]{erwiedert} sein muss, ehe das wirkliche Zeichen gegeben wird, ob aber jenes und dieses Zeichen mit einem besondern Fernrohr oder in Ermangelung eines solchen mit dem Heliotropfernrohr beobachtet wird, ist wohl eines und dasselbe.
\par\noindent\hspace*{\parindent}Der Modus meiner Zeichen ist von mir öfters verändert, derjenige, den ich Ihnen geschrieben, scheint mir der zweckmässigste.
Allein ich habe leider versäumt, mir selbst eine Abschrift zu machen, und erinnere schon jetzt bloss aus dem Gedächtniss mich nicht mehr ganz genau.
Lassen Sie mir also doch gütigst diese Stelle meines Briefes \mbox{copiren.\quad.\ .\ .\ .\ .\ .}
\par
\endgroup

\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 5.~September 1823.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Unbedingt wünsche ich, dass Sie den Heliotrop [auf dem
Inselsberg] genau in das Alignement mit dem Theodolithenplatz stellen und das Zelt
so viel wie möglich symmetrisch aufschlagen. Könnten Sie der dem Brocken
zugekehrten Seite eine dunkle Farbe geben, so wäre es so viel besser. Ich
\textls[120]{hoffe}, dass der dortige Heliotrop das Zelt weit überschreien soll; allein ich
habe 1822 doch den Fall gehabt, dass das \textls[120]{weisse} Zelt in Scharnhorst meine
Beobachtungen in Garssen einen ganzen Tag unbrauchbar machte, obwohl
dabei zu bemerken, dass erstens das Zelt mir seine Südseite, von der Sonne
beleuchtet, zukehrte, zweitens das Heliotroplicht sehr geschwächt war, welches
beides hier wegfällt. Inzwischen möchte ich doch aus Vorsicht den Heliotrop
\textls[120]{nicht excentrisch} aufgestellt wissen, da sonst das Zelt wohl ein wenig
beitragen könnte, den Winkel zu verfälschen. Ich vermuthe, wenn z.~B.\ das
Zelt \(\frac{1}{40}\) so viel Glanz hat wie der Heliotrop, und dieser so weit absteht, dass
die Distanz \(4^{\prime\prime}\) gross sein solle, der Winkel um \(0\mathord{\ooalign{\hfil\(\vphantom{0}^{\prime\prime}\)\hfil\cr\hfil\({,}\)\hfil\cr}}1\) verfälscht werden wird.\\*
\mbox{.\ .\ .\ .\ .\ .}\par

\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 3.~October 1823.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Erlauben Sie mir noch einige \mbox{Bemerkungen.\quad\mbox{.\ .\ .\ .\ .\ .}}
\par\noindent\hspace*{\parindent}1) Beim Vergleichen zweier Punkte fange ich jedesmal von demjenigen
an, von dem ich am meisten befürchte, dass er versagen könnte.
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 390}\hfill{\small\textbf{BRIEFWECHSEL MIT GERLING.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}2) Ist der zweite Punkt Heliotroplicht und nicht die allergrösste Hoffnung,
dass er nicht versagen wird, so lese ich öfters ab als gewöhnlich. Wo diese
Furcht nur äusserst gering war, habe ich wohl zuweilen mehr als 10, d.~i.\ 15,
ja wohl 20 Messungen gemacht, ehe ich wieder ablas. Inzwischen setzt man
dabei immer viel aufs Spiel. Ist viel Besorgniss des Versagens des zweiten
Punktes, so lese ich wohl nach der dritten, ja nach der zweiten oder gar bei
jeder Beobachtung ab. Dasselbe auch, wenn der erste Punkt etwas lange
ausbleibt.
\par\noindent\hspace*{\parindent}3) Bin ich in einer Beobachtungsreihe begriffen, wo der erste Punkt
geschnitten ist, so lasse ich gern, ehe ich die Alhidade löse, durch ein
Handfernrohr nachsehen, ob der zweite Punkt sichtbar ist; versagt er aber,
nachdem schon gelöst ist und kommt nicht wieder, so ist deswegen doch die
Messung nicht verloren; ich schneide dann im Nothfall einen dritten Punkt ein
und bekomme so gemischte Winkel. Bei meinem diesmaligen Brockenbesuch
ist indessen dieser Fall nur Einmal eingetreten, indem ich 2-mal
(Ilefeld-Hohehagen) \(+\) 2-mal (Ilefeld-Hils) nahm. Solche gemischte Winkel werden im
System ebenso gut und ganz pro rata benutzt wie reine. Im Jahr 1821 habe
ich viele gemischte Winkel, später seltener. Ich habe daher auch an den
meisten Stationen, ausser den Hauptrichtungen, Hülfsrichtungen; besonders im
Jahre 1821, wo ich nur Einen Heliotrop hatte. Ich wähle zu Hülfsrichtungen
gern spitze Thürme, nicht gar zu entfernt und wo möglich nicht gar zu arg
ausser der Horizontalebene. Letztere Bedingung war freilich auf dem Brocken
nicht zu erreichen. Huyseburg liegt \(1^{0}\,37^{\prime}\), Hüttenrode \(1^{0}\,54^{\prime}\) und eine Stange
auf dem Wurmberg, die ich 1821 aufpflanzen und 1823 erneuern liess
(obwohl an einem etwas andern Platz), \(2^{0}\,13^{\prime}\) unter dem Horizont.
\par

\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 19.~Julius 1827.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Obgleich ich bei meinen astronomischen Operationen nicht in
dem Maasse, wie ich gewünscht hatte, vom Wetter begünstigt bin, so glaube
ich doch die Amplitudo des Bogens zwischen den Sternwarten von Göttingen
und Altona bis auf einen sehr kleinen Bruch einer Secunde festgestellt zu
haben; ich habe eine sehr grosse Menge von Sternen genommen und
zusammen gegen 900 Beobachtungen gemacht. Es bleibt der Unterschied von
\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 391}\par\medskip
\noindent \(5^{\prime\prime}\) gegen die Rechnung aus den Dreiecken nach \textsc{Walbecks} Erddimensionen,
und es wäre daher sehr interessant gewesen, noch einen Zwischenpunkt zu
haben. Mit dem Sector war es unter den obwaltenden Umständen unmöglich;
vielleicht aber beobachten wir künftig noch mit einem im ersten Vertical
aufzustellenden Passageninstrument gemeinschaftlich in Celle, sowie \textsc{Schumacher}
vorher in Altona und ich nachher in \mbox{Göttingen.\quad\mbox{.\ .\ .\ .\ .\ .}}\quad Noch vor meiner
Reise habe ich auch die sämmtlichen bayerischen Dreiecke mitgetheilt
erhalten, welche durch die Ihrigen mit den meinigen verknüpft \mbox{sind.\quad\mbox{.\ .\ .\ .\ .\ .}}
\par

\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 12.~September 1838.
\end{center}
\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Was den Längenunterschied mit Paris betrifft, so habe ich selbst die Resultate aus Sternbedeckungen etc., die \textsc{Triesnecker}, \textsc{Wurm} u.~a. gezogen haben, niemals zusammengestellt: Sie selbst sind also ebenso gut wie ich selbst im Stande, \textls[120]{dieses} Resultat zu ermitteln. Dagegen habe ich aus den Längenunterschieden zwischen Jever und Göttingen, imgleichen Bentheim und Göttingen, wie Sie aus meinen, resp. meines Sohnes, trigonometrischen Messungen folgten, einerseits, und Jever und Bentheim mit Paris andererseits wie sie \textsc{Krayenhoff} ansetzt, denjenigen Längenunterschied zwischen Göttingen und Paris abgeleitet, welchen Sie in \textsc{Hardings} Ephemeriden angesetzt finden. Eine neue Rechnung habe ich deshalb nicht gemacht; bei einer completen Ausgleichung aller Dreiecke, die als Kranz das Oldenburgsche umgeben, leidet Jever eine, doch nur sehr geringe Abänderung; auch könnte Jever ganz weggelassen und dagegen Emden und Onstwedde gebraucht werden, bis wohin \textsc{Hartmanns} Messungen sich erstreckt haben. Indessen würde jedenfalls die Abänderung des Endresultats nur ganz unbedeutend sein, und ich habe es bisher um so weniger der Mühe werth gehalten, deshalb eine neue Rechnung zu machen, weil \textsc{Krayenhoffs} Messungen doch, wie Sie aus meinem Supplem. theor. comb. abnehmen können, weit schlechter sind als ihr Ruf.
\par\noindent\hspace*{\parindent}Eine dritte Bestimmung könnten Sie aus Altona entnehmen, dessen Differenz gegen Göttingen trigonometrisch bestimmt ist (siehe Breitenunterschied [Art.~19]), sowie die Differenz von Greenwich chronometrisch. Aber von mir selbst ist das Betreffende nicht zusammengestellt, was ich daher Ihnen überlassen muss.\quad\mbox{.\ .\ .\ .\ .\ .}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 392}\hfill{\small\textbf{BRIEFWECHSEL MIT GERLING.}}\hfill\null\par\medskip
\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 14.~November 1838.
\end{center}
\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Dass ich auf Ihren vorletzten Brief noch nicht weiter geantwortet habe, müssen Sie damit gütigst entschuldigen, dass ich eigentlich zu dem in meinem letzten Briefe [vom 12.~September] mitgetheilten kaum noch etwas hinzu zu setzen wusste.
\par\noindent\hspace*{\parindent}Thatsächliches kann ich wirklich nichts beifügen, als die Hinweisung auf \textsc{Lindenau-Bohnenbergers} Zeitschrift, Band IV, S.~119, wo Sie die relative Lage der alten und neuen hiesigen Sternwarte bereits angesetzt finden. Allenfalls mit folgenden beiden Anmerkungen.
\par\noindent\hspace*{\parindent}1) Der Längenunterschied ist in \textls[120]{Zeit} angesetzt.
\par\noindent\hspace*{\parindent}2) Die Position der neuen Sternwarte a.~a.~O. bezieht sich auf das Centrum der Rotunde, dessen Lage gegen die Mitte der Axe des \textsc{Reichenbach}schen Meridiankreises ich Ihnen, wenn ich nicht irre, bereits früher mitgetheilt habe. Wollen Sie aber die relative Lage des letztern Punktes gegen das Centrum der alten Sternwarte selbst scharf berechnen, so schreibe ich dazu aus meinem Verzeichnisse der Coordinaten folgendes ab:
\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrr@{}}
Centrum der Kuppel & \(-3{,}104\) & \(-7{,}324\)\\
Mitte der Axe des \textsc{Reichenbach}schen Meridiankreises & \(0\) & \(0\)\\
Mitte der alten Sternwarte & \(-193{,}54\) & \(+541{,}9\).
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}Die Einheit ist das Meter; bei der ersten Zahl bedeutet \(+\) südlich, bei der zweiten \(+\) westlich.
\par\noindent\hspace*{\parindent}Verlangen Sie nun \textls[120]{meine} Meinung über die \textls[120]{Reductionszahl}, die Sie bei dem Ansetzen Ihrer Längen gegen Paris anzuwenden haben, so kann ich nur sagen, dass ich dies für etwas sehr gleichgültiges ansehe, wenn Sie mir zugleich mittheilen, \textls[120]{welche} Zahl Sie zum Grunde gelegt haben. In der That, Sie mögen wählen was Sie wollen, so bleibt die Latitüde in dieser Beziehung oder die Grösse des Spielraums
\par\noindent\hspace*{\parindent}\hangindent=2.8em\hangafter=1 A.\quad \textls[120]{höchst} unbedeutend für jeden praktischen Zweck, z.~B. Kartenzeichnungen.
\par\noindent\hspace*{\parindent}\hangindent=2.8em\hangafter=1 B.\quad zwanzig- oder fünfzigmal grösser als alle \textls[120]{relativen} Differenzen zwischen allen Ihren Ansätzen.

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 393}\par\medskip
\par\noindent\hspace*{\parindent}Indem nun die letztern eigentlich das \textls[120]{Wesen Ihrer Arbeit} ausmachen, so scheint mir dadurch mein oben ausgesprochenes Urtheil hinlänglich gerechtfertigt.
\par\noindent\hspace*{\parindent}In Ihrem vorletzten Briefe sprechen Sie von den Differenzen des Längenunterschiedes zwischen Paris und Göttingen auf verschiedenen Wegen, die bis auf \(\frac{3}{4}\) Secunden in Zeit gehen, als sehr beträchtlichen. Ich würde sie nicht so nennen.
\par\noindent\hspace*{\parindent}In der That scheinen Sie mir dabei ganz ausser Acht gelassen zu haben, was ich in meiner Schrift über den Breitenunterschied zwischen Göttingen und Altona S.~73 [*)] entwickelt habe. Wenn man zwischen zwei Punkten, die nicht gar zu weit aus einander liegen, auf geodätischem Wege vermittelst zweier verschiedener Touren Längenunterschiede fände, die um 11 Bogensecunden verschieden wären, so wäre dies ein ganz ungeheurer Fehler, der bewiese, dass ganz enorm schlechte Beobachtungen untergelaufen wären, oder schlecht gerechnet.
\par\noindent\hspace*{\parindent}Aber Paris und Göttingen liegen doch sehr weit aus einander. \textsc{Delambres} und \textsc{Krayenhoffs} Messungen sind, glaube ich, an Genauigkeit mit den unsrigen gar nicht zu vergleichen, auch nach ganz verschiedenen Methoden und Elementen berechnet. Ich würde mich daher nicht wundern, wenn der so gefundene Längenunterschied um eine Anzahl Bogensecunden von einem andern auch geodätisch gefundenen, aber z.~B. über Strassburg, Mannheim, etc. geleiteten, abwiche.
\par\noindent\hspace*{\parindent}Allein \textls[120]{davon} ist ja hier gar nicht die Rede, sondern von dem Unterschiede der astronomisch bestimmten Längen, die ja, genau besehen, etwas \textls[120]{ganz anderes} bedeuten, als die geodätischen. Jene beziehen sich auf das Fortschreiten der Lage der Verticallinien und der durch sie und parallel mit der Erdaxe gelegten Plana, die andern auf die Distanzen auf der Oberfläche der Erde, die \textls[120]{gar kein Ellipsoid} ist, sondern wozu ein Ellipsoid nur wie eine Art Annäherung betrachtet werden kann.
\par\noindent\hspace*{\parindent}Nach so unzähligen vorliegenden Ungleichmässigkeiten des Geodätischen und Astronomischen in Beziehung auf die Breite muss man auf Differenzen bei der Länge von derselben Ordnung überall gefasst sein. Eine Differenz
\par\vfill
\noindent\rule{.22\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[*) S.~49/50 dieses Bandes.]\par}
\medskip\noindent{\small IX.}\hfill 50\hspace*{1.5em}\par

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 394}\hfill{\footnotesize\textbf{BRIEFWECHSEL MIT GERLING,\quad ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\null\par\medskip
\noindent von \(11^{\prime\prime}\) selbst zwischen zwei Örtern, die einander \textls[120]{viel} näher lägen als Göttingen und Paris, ist im Grunde gar nichts. Es hätte schlechterdings nichts besonderes, wenn selbst eine doppelt so grosse sich zwischen Göttingen und Marburg fände.
\par\noindent\hspace*{\parindent}Übersehen Sie also nicht, dass die von Ihnen gefundenen Unterschiede sogar sehr gut selbst dann vollkommen genau richtig sein könnten, wenn \textls[120]{alle} Beobachtungen vollkommen und absolut fehlerfrei wären (was sie nicht sind). Es ist \textls[120]{gar kein} Grund zu erwarten, dass
\par\noindent\hspace*{\parindent}1) der durch geodätische Messungen, unter Voraussetzung bestimmter Ellipsoidsdimensionen, berechnete Unterschied zwischen Göttingen und Paris,
\par\noindent\hspace*{\parindent}2) der durch astronomische Beobachtungen gefundene,
\par\noindent\hspace*{\parindent}3) der gemischt gefundene, nemlich geodätisch zwischen Göttingen und Altona und astronomisch zwischen Altona-Greenwich-Paris,
\par\noindent unter sich übereinstimmen sollten, da wirklich diese drei Zahlen ganz verschiedene Dinge bedeuten.
\par\noindent\hspace*{\parindent}Wenn ich bei einer künftigen Bekanntmachung der Resultate meiner Messungen einen Theil davon in der Form von Breiten- und von Längendifferenzen geben sollte, so werde ich letztere ganz gewiss nicht in Beziehung auf Paris ansetzen, welches mich gar nichts angeht. Finden Sie aber aus was immer für Gründen es für gerathen, die Ihrigen in einer solchen Form mitzutheilen, so wiederhole ich, dass ich es für ganz gleichgültig halte, welche Reductionszahl Sie brauchen, wenn nur der Leser nicht in Ungewissheit bleibt, dass die dabei befindlichen Bruchtheile der Secunden an sich gar keinen Anspruch auf eine scharfe Bedeutung machen können, sondern nur als Mittel dienen, jede beliebige Differenz zwischen je zweien Ihrer Zahlen mit derjenigen Schärfe wieder zu erhalten, dass nichts von der Schärfe Ihrer Messungen an sich verloren geht. Ohne Ihnen vorzugreifen, würde ich unter der eben ausgesprochenen Voraussetzung diejenige Zahl zum Grunde legen, die taliter qualiter aus der vorhandenen geodätischen Verbindung zwischen Göttingen und Paris hervorgegangen ist, da eigentlich die etwas ganz anderes bedeutenden astronomischen Längen hier ganz ausser Frage sind.\quad\mbox{.\ .\ .\ .\ .\ .}
\begin{center}\rule{.12\linewidth}{.4pt}\end{center}

\par\clearpage
\noindent\null\hfill{\footnotesize\textbf{BEMERKUNGEN. BRIEFWECHSEL ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 395}\par\medskip
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
\par\noindent\hspace*{\parindent}Der Abdruck der vorstehenden Briefe ist nach den Originalen erfolgt.
\par\noindent\hspace*{\parindent}Dem Brief an \textsc{Bessel} vom 26.~December 1821, S.~349/351, war eine Dreiecksskizze zugefügt, welche die 5 Dreiecke von der Seite Hohehagen-Inselsberg bis zur Seite Hils-Lichtenberg (vergl. die Figur auf S.~299) enthält, und ferner die Schnitte vom Hils aus nach dem Deister und dem Brelingerberge angibt. Der Brelingerberg, nördlich von Hannover, und der Wohlenberg, nordwestlich von Braunschweig, waren 1821 bei der Recognoscirung als Dreieckspunkte in Aussicht genommen. Der erstere wurde jedoch beim Beginn der Arbeiten im folgenden Jahre als untauglich erkannt, der zweite als überflüssig fortgelassen. Wahrscheinlich hat auch zu dem Brief an \textsc{Bessel} vom 15.~November 1822, S.~351/358, eine Karte gehört.
\par\noindent\hspace*{\parindent}Zu den Briefen an \textsc{Olbers} vom 4. und 8.~Juli 1824, S.~369/372, ist noch zu bemerken, dass der in ihnen erwähnte Punkt Wentel nicht in das System aufgenommen ist.
\par\noindent\hspace*{\parindent}Es war, wie es in dem \textsc{Gauss}schen Arbeitsbericht für 1824 an das hannoversche Ministerium heisst, »schneller als man bei den grossen Schwierigkeiten hatte hoffen können, ein sehr gutes Dreieckssystem bis Bremen gebildet.« »Allein desto trüber wurden nun die Aussichten für die weitere Fortsetzung der Dreiecke.\ \mbox{.\ .\ .\ .}\quad Nach dem Fehlschlagen aller Versuche, einen neuen Dreieckspunkt an Brüttendorf zu knüpfen, blieb noch ein Behelf übrig, nemlich den Steinberg mit in das Dreieckssystem aufzunehmen.« Aber auch an die Seite Bremen-Steinberg liess sich kein neues Dreieck schliessen. »Ohne einen eben jetzt eingetretenen glücklichen Umstand würde es um die Fortsetzung der Messungen sehr misslich gestanden haben, da alle Möglichkeiten jetzt erschöpft schienen.« Der erwähnte glückliche Umstand war die von \textsc{Gauss} auf dem Ansgariusthurm in Bremen gemachte Entdeckung, dass die Spitze des Thurmes von Zeven dort noch eben zu sehen war. Die Sichtbarkeit Bremens in Zeven war früher wegen Moorrauch nicht bemerkt worden; Zeven liess sich auch ausser mit Bremen mit den vorhergehenden Punkten Steinberg, Wilsede und Litberg verbinden. Von Bremen-Zeven konnte dann die Dreieckskette fortgesetzt werden. (Vergl. dazu den später folgenden Auszug aus dem \textsc{Gauss}schen Arbeitsbericht für 1825, sowie den gleichfalls noch folgenden Brief an \textsc{Olbers} aus dem Juli 1825.)
\par\noindent\hspace*{\parindent}Die im Briefe an \textsc{Gerling} vom 11.~August 1823, S.~385/386, erwähnten durch den Heliotrop übermittelten Zahlenzeichen haben (nach einigen kurzen Notizen in Beobachtungs- und Rechnungsheften zur Gradmessung) vorher verabredete, zum Theil von Station zu Station wechselnde Bedeutung gehabt (vergl. auch den Anfang des Briefes an \textsc{Gerling} vom 1.~September 1823, S.~387); z.~B. bedeutete nach einer Aufzeichnung 1: es geht so gut, 2: Licht soll geschwächt werden, 3: für heute soll aufgehört werden, 1\,.\,1: Abgang zum nächsten Punkt.
\par\noindent\hspace*{\parindent}Auf die Gradmessungsarbeiten in den Jahren 1821/1825 beziehen sich auch die Briefe an \textsc{Schumacher} vom 6. und 30.~Mai, 11.~Juli, 29.~September und 24.~October 1821; vom 10.~Mai, 10.~Juni, 6. und 30.~August, 6., 18., 24. und 29.~September, 8.~October und 10.~November 1822; vom 8. und 18.~Juni, 23.~Juli, Anfang August, 21.~August, 18.~September und 23.~October 1823; vom 24.~Juni, 1.~Juli, 27.~September, 17.~October, 28.~November 1824 und vom Januar 1825; vom 29.~April, 14., 20. und 26.~Juni, 11. und 15.~Juli und 14.~August 1825. (Vergl. den Briefwechsel \textsc{Gauss-Schumacher}, Erster Band, S.~229/245, S.~265/291, S.~311/325, S.~334/336, S.~397/413, S.~426/430. Zweiter Band, S.~1/3, S.~14/31.)
\par\noindent\hspace*{\parindent}Die mehrfach erwähnte Triangulation des Kurfürstenthums Hannover durch französische Ingenieurgeographen unter Leitung des Oberstlieutenants \textsc{Epailly} hat 1804 und 1805 während der französischen Occupation stattgefunden; sie sollte die Unterlagen für die kartographische Aufnahme geben. Das Tableau der \textsc{Epailly}schen Dreiecke, nebst einem Berichte \textsc{Epaillys} über seine Arbeiten, erhielt \textsc{Gauss} im Anfang des Jahres 1821 durch \textsc{Laplaces} Vermittelung vom französischen Kriegsministerium.
\par\noindent\hfill\textsc{Krüger}.\par
\endgroup
\begin{center}\rule{.12\linewidth}{.4pt}\end{center}
\vfill\noindent\hfill 50\textsuperscript{*}\hspace*{1.5em}\par

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 396}\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\null\par\medskip
\begin{center}
{\large\textbf{VERÖFFENTLICHUNGEN}}\par\bigskip
{\large\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\par\medskip
[II.]\par\bigskip
\rule{.74\linewidth}{.4pt}\\[-.5ex]
{\small Astronomische Nachrichten, Band I, Nr.~7, Februar 1822, S.~105---106.}\\[-.5ex]
\rule{.74\linewidth}{.4pt}
\end{center}
\par\noindent\hspace*{\parindent}\{Es ist bekannt, dass die hannoversche Regierung die von Sr.~Majestät dem Könige von Dänemark, diesem erhabenen Beförderer der Wissenschaften, begonnene Gradmessung, die sich in der Breite vom nördlichsten Punkte Jütlands bis zur südlichsten Grenze von Lauenburg erstreckt, fortsetzt, und die Ausführung dieser Arbeit dem Herrn Hofrath \textsc{Gauss} in Göttingen übertragen hat. Unsere gemeinschaftlichen Dreiecke sind Hamburg-Hohenhorn-Lüneburg und Hohenhorn-Lauenburg-Lüneburg. In diesen Dreiecken ist der Winkel in Hamburg von mir allein, die Winkel in Lüneburg von Herrn Hofrath \textsc{Gauss} und mir gemeinschaftlich beobachtet (der Unterschied unserer Messungen war unter \(0^{\prime\prime}{,}3\)); die Winkel in Hohenhorn und Lauenburg sind zu derselben Zeit (1818) von Herrn Capitain v.~\textsc{Caroc} gemessen. Im vorigen Jahre hat der Herr Hofrath seine Dreiecke an der südlichen Grenze begonnen, und der Auszug seines Briefes, den ich hier mittheile, enthält eine kurze Nachricht darüber.
\par\noindent\hfill\textit{S}[\textit{chumacher}].\}\par
\begin{center}Auszug aus einem Briefe des Herrn Hofrath und Ritter \textsc{Gauss}.\end{center}
\par\noindent\hspace*{\parindent}Den Zustand meiner Triangulation habe ich das Vergnügen auf beiliegenden Kärtchen Ihnen mitzutheilen. Die starken Linien sind die, wo die Richtungen auf schon gemachten Messungen gegründet sind, die punktirten projectirte. Ich habe leider Grund zu fürchten, dass der Brelingerberg weder vom Wohlenberg noch vom Lichtenberg sichtbar ist (an allen 3 Orten bin ich selbst nicht gewesen). Überhaupt wird die Gewinnung grosser Dreiecke in der Lüneburger Heide grosse Schwierigkeiten haben.

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 397}\par\medskip
\par\noindent\hspace*{\parindent}Brelingerberg, Deister, Lichtenberg und Inselsberg sind durch Heliotroplicht sichtbar gemacht, auf der Brockenstation auch Hohehagen und Hils, da die dort gebauten Signale nur selten (letzteres nur wenige Minuten), ich will nicht sagen zu beobachten, sondern nur zu \textls[120]{sehen} gewesen sind. Mit dem Heliotrop fällt alle Schwierigkeit weg.
\par\noindent\hspace*{\parindent}Ich lasse jetzt noch zwei andere machen (nach der neuen Einrichtung), wovon der eine bald vollendet sein wird. Dass man meine telegraphischen mit dem Sextanten-Heliotrop auf dem Brocken gegebenen Zeichen auf dem Hohehagen (Distanz \(70000\) Meter \(=9\frac{1}{3}\) geogr. Meilen) \textls[120]{mit blossen Augen} gesehen, habe ich, wie ich glaube, Ihnen bereits in meinem letzten Briefe gemeldet. Den bisherigen Heliotrop kann mein ältester Sohn Joseph schon recht gut einrichten und lenken; mit dem neuen wird es eher noch etwas leichter gehen.
\par\noindent\hspace*{\parindent}Die Richtung vom Hils auf Hannover ist zwar auch aufs schärfste gemessen; jedoch wird Hannover vermuthlich kein Hauptdreieckspunkt werden, da man von da nach N.O. nur eine sehr begrenzte Aussicht hat, und namentlich den Wohlenberg dort nicht sehen kann. Auch müssten auf dem dortigen Thurme erst grosse Abänderungen gemacht werden, wenn ein Theodolith dort aufgestellt werden sollte. Der Deister wird nach allen Richtungen noch eine ausgedehnte Aussicht beherrschen, und vielleicht wird selbst der Falkenberg da noch gesehen werden können.
\begin{center}
\rule{.74\linewidth}{.4pt}\\[-.5ex]
{\small Astronomische Nachrichten, Band I, Nr.~24, December 1822, S.~441---444.}\\[-.5ex]
\rule{.74\linewidth}{.4pt}\par\medskip
Auszug aus einem Schreiben des Herrn Hofrath \textsc{Gauss} an den Herausgeber.\\
Göttingen 1822, Nov.~10.
\end{center}
\par\noindent\hspace*{\parindent}Da Sie im \(7^{\text{ten}}\) Stück der Astronomischen Nachrichten eine Anzeige über den Stand meiner Triangulirung am Schluss des Jahrs 1821 gegeben haben, so verfehle ich nicht, Ihnen einen kurzen Bericht über den gegenwärtigen Stand der Operationen zu schicken.
\par\noindent\hspace*{\parindent}Im vorigen Jahre waren die fünf Stationen: Göttingen, Meridianzeichen, Hohehagen, Hils, Brocken absolvirt, und vier Punkte für die weitere Fort-

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 398}\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\null\par\medskip
\noindent setzung der Operationen ausgezeichnet, nemlich Lichtenberg, Deister, Wohlenberg und Brelingerberg. Ich fing die Arbeiten des laufenden Jahrs mit einer Recognoscirungsreise in der Lüneburger Heide an, welche ich um so mehr für nothwendig hielt, da ich die grossen Schwierigkeiten, in diesem flachen Lande, welches ohne alle erhebliche Anhöhen und überall schachbrettartig mit Waldung bedeckt ist, ein Dreiecksnetz zu bilden, bereits aus den Berichten des Obersten \textsc{Epailly} kannte, welcher in den Jahren 1804 und 1805 diese Schwierigkeiten unübersteiglich gefunden, und daher die Verbindung zwischen Hamburg und dem südlichen Theile von Hannover vermittelst einer Reihe von Dreiecken längs der Weser bis zu ihrer Mündung und hernach wieder die Elbe herauf effectuirt hatte.
\par\noindent\hspace*{\parindent}Ich fand den Brelingerberg, welcher 1821 vom Hils aus geschnitten war, \textls[120]{unbrauchbar}, da er sich mit Lichtenberg und dem Wohlenberg nicht verbinden liess, aber auch ebenso wie den Wohlenberg \textls[120]{überflüssig}, da sowohl der Platz bei Garssen, als der Falkenberg sich unmittelbar mit dem Lichtenberg verbinden liessen. Ich schweige von den grossen Schwierigkeiten, mit welchen ich zu kämpfen gehabt habe, um die Dreiecke von Garssen und Falkenberg weiter fortzuführen: Diese Schwierigkeiten sind jetzt überwunden, und das Netz bietet durch seinen Gliederbau vielfache zu meiner grössten Zufriedenheit ausgefallene Controllen dar. Ich bemerke nur, dass alle meine Dreieckspunkte zu ebener Erde liegen; ein etwa \(3\frac{1}{2}\)---4 Fuss hoch aufgemauertes steinernes Postament dient zur Aufstellung des Heliotrops und des Theodolithen. Mehrere Linien, namentlich die von Falkenberg nach Wilsede, von Hauselberg nach Breithorn, von Breithorn nach Scharnhorst, und von Scharnhorst [nach Garssen] erforderten beträchtliche Durchhaue durch Waldungen, und die genaue Vorausbestimmung der Richtung dieser Durchhaue künstliche Vorbereitungen.
\par\noindent\hspace*{\parindent}Ich habe im Laufe des Sommers die Stationen Lichtenberg, Deister, Garssen, Falkenberg, Hauselberg, Breithorn, Wulfsode, Wilsede und Scharnhorst vollständig abgemacht, auch auf Timpenberg die betreffenden Winkel vorläufig gemessen. Dadurch ist also Hamburg schon vorläufig angeschlossen, auch Lüneburg, da Sie den Winkel zwischen Wilsede und Lüneburg auf dem Michaelisthurm in Hamburg vorläufig gemessen haben. Hier einige vorläufige Resultate, wobei sich das Absolute vorläufig auf die von \textsc{Zach}sche Basis bei

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 399}\par\medskip
\noindent Gotha gründet, an die ich mich vermittelst der Seite vom Inselsberg zum Brocken angeschlossen habe.
\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lrrr@{\qquad}rrrl@{}}
 & \multicolumn{3}{c}{Breite} & \multicolumn{4}{c}{\shortstack{Länge von\\Göttingen}}\\[-1.5ex]
 & \multicolumn{3}{c}{\(\overbrace{\hphantom{53\quad33\quad31{,}4}}\)} & \multicolumn{4}{c}{\(\overbrace{\hphantom{0\quad27\quad29{,}5\quad\text{östl.}}}\)}\\[-1.2ex]
Hamburg, Michaelisthurm & \(53^\circ\) & \(33'\) & \(1^{\prime\prime}{,}8\) & \(0^\circ\) & \(2'\) & \(3^{\prime\prime}{,}0\) & östl.\\
Lüneburg, Michaelisthurm & 53 & 15 & \(5{,}5\) & 0 & 27 & \(29{,}5\) & \multicolumn{1}{c}{»}\\
Celle, südl. Schlossthurm & 52 & 37 & \(31{,}4\) & 0 & 8 & \(4{,}9\) & \multicolumn{1}{c}{»}\\
Göttinger Sternwarte, Platz & & & & & & &\\
\quad des \textsc{Reichenbach}schen & & & & & & &\\
\quad Meridiankreises & 51 & 31 & \(48{,}7\) & & 0 & &
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}Die Orientirung meines Dreieckssystems ist von meinem Meridianzeichen entlehnt; auf Hamburg übertragen weicht sie von den Azimuthen, welche Sie mir mitgetheilt haben, nur \(1^{\prime\prime}{,}4\) ab. Um das Absolute der Linien schärfer zu bestimmen, erwarte ich nur die Mittheilung der Länge Ihrer Basis und die Dreiecke, welche sie mit Ihren Hauptpunkten verbindet. Meine eine Dreiecksseite, Breithorn-Scharnhorst, würde sich, wie es scheint, ohne unübersteigliche Schwierigkeiten unmittelbar messen lassen.
\par\noindent\hspace*{\parindent}Um eine recht zweckmässige Verbindung meiner Dreiecke mit den Ihrigen zu erhalten, hatte ich gewünscht und gehofft, Timpenberg mit Lüneburg unmittelbar verbinden zu können. Ein Durchhau wurde versucht, allein, nachdem er eine bedeutende Strecke hindurch fortgeführt war, fand sich schon das zwischenliegende Terrain nicht deprimirt genug, und musste daher diese unmittelbare Verbindung aufgegeben werden. Es ist jedoch von Wilsede aus noch ein Punkt niedergelegt, der sich unmittelbar mit Hamburg, Lüneburg und Lauenburg und höchst wahrscheinlich vermittelst eines Durchhaues mit Timpenberg verbinden lassen wird. Das Weitere muss den Arbeiten des künftigen Jahrs vorbehalten bleiben. Von den grossen Schwierigkeiten, in einem solchen waldigen, flachen Terrain zu operiren, hat Niemand einen Begriff, der nicht unter ähnlichen Umständen gearbeitet hat.
\par\noindent\hspace*{\parindent}Die beifolgende Karte, welche in dem Maassstabe von \(\frac{1}{2000000}\) gezeichnet ist, wird Ihnen von dem Geschafften eine anschaulichere Vorstellung geben. Erst nachdem die übrigen Arbeiten vollendet waren, fand sich, dass der Punkt Scharnhorst, vermittelst zweier nicht sehr schwieriger Durchhaue, unmittelbar

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 400}\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\null\par\medskip
\noindent mit Lichtenberg und Deister sich verbinden lassen würde. Wäre es möglich gewesen, diesen Platz früher auszumitteln, und seine Brauchbarkeit und Lage festzusetzen, so hätte Garssen ganz wegfallen können. Vielleicht werde ich im künftigen Jahre die Messung der Winkel des Dreiecks Scharnhorst-Deister-Lichtenberg noch nachholen.
\par\noindent\hspace*{\parindent}Ich habe in diesem Jahre ausser dem im Jahre 1821 gebrauchten Heliotrop noch zwei andere von der neuen Einrichtung in Thätigkeit gehabt, und daneben noch einen andern Heliotrop-Apparat, welchen ich immer bei mir führte, um meinen Gehülfen telegraphische Ordres zu geben. Für Sie ist die Bemerkung überflüssig, dass die von Hrn.~\textsc{Schubach} im Astron. Jahrbuch für 1825 gegebene Nachricht über die Einrichtung der Heliotrope ganz auf einem Irrthum beruht und mit \textls[120]{meinen} Heliotropen gar nichts gemein hat. Herr \textsc{Rumpf} hat bereits sieben Heliotrope verfertigt, wovon zwei für die preussische und zwei für die hessische Triangulirung bestimmt sind. Von beiden Einrichtungen stehen Ihnen auf Verlangen Zeichnungen zu Dienste.
\begin{center}\rule{.12\linewidth}{.4pt}\end{center}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
\par\noindent\hspace*{\parindent}Die dem ersten Artikel in Band I, Nr.~7, der Astronomischen Nachrichten, beigegebene Dreieckskarte enthält in starken Linien im Süden die Dreiecke von der Seite Hohehagen-Inselsberg bis zur Seite Hils-Lichtenberg (vergl. die Figur auf S.~299), die Schnitte vom Hils zum Deister und Brelingerberg und im Norden die beiden Dreiecke Lüneburg-Hamburg-Hohenhorn und Lüneburg-Hohenhorn-Lauenburg. Durch punktirte Linien sind gebildet das Dreieck Lichtenberg-Deister-Wohlenberg, sowie die Richtungen zwischen den Punkten Deister, Brelingerberg, Falkenberg und Wilsede und die Richtungen Wilsede-Lüneburg und Wilsede-Hamburg. Wohl aus Versehen fehlt auf dieser Karte die Linie Hils-Nördl. Meridianzeichen.
\par\noindent\hspace*{\parindent}Die dem zweiten Artikel zugefügte Dreieckskarte gibt die Dreiecke der eigentlichen hannoverschen Gradmessung, also die in der Figur auf S.~299 dargestellten Dreiecke vom Inselsberg bis Hamburg bis zu den Seiten Falkenberg-Wilsede und Wilsede-Hamburg. Es fehlt aber auf ihr noch der Punkt Nindorf und seine Verbindungen; dagegen sind auf ihr die Anschlussdreiecke zwischen den Punkten Lüneburg, Wilsede, Hamburg und Hohenhorn und die beiden dänischen Punkte Syk und Lauenburg enthalten.
\par\noindent\hspace*{\parindent}Ausser diesen beiden Mittheilungen über die hannoversche Triangulirung sind von \textsc{Gauss} in Beziehung auf dieselbe noch 2 (später folgende) Aufsätze aus dem Jahre 1821 über den »Heliotrop« und ein (gleichfalls noch folgender) Artikel aus dem Jahre 1823: »Beobachtete und berechnete Triangulirung im Hannoverschen, Braunschweigschen und Lüneburgschen« veröffentlicht worden.
\par\noindent\hfill\textsc{Krüger}.\par
\endgroup
\begin{center}\rule{.16\linewidth}{.4pt}\end{center}

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 401}\par
\vspace*{4\baselineskip}
\begin{center}
{\large III.}\par\medskip
{\LARGE\textls[150]{NACHLASS}}\par\smallskip
{\large ZUR HANNOVERSCHEN TRIANGULATION.}
\end{center}
\vspace{2\baselineskip}
\begin{center}
[1.]\par\smallskip
{\large [Plan und Anfang zum Werke über die trigonometrischen Messungen\\
in Hannover.]}\par\medskip
\textls[120]{Plan des Werkes.}\par\smallskip
Acht Abschnitte.
\end{center}

\noindent
\begin{tabular*}{\linewidth}{@{}r@{\enspace}l@{\extracolsep{\fill}}r@{\hspace{3.6em}}}
1) & Über die bei den Messungen angewandten Einrichtungen & \\
   & und Methoden im allgemeinen & \makebox[0pt][r]{ungefähr\enspace}40\makebox[0pt][l]{\enspace Seiten}\\
2) & Messung der Hauptdreieckswinkel & 60\\
3) & Kleine Reductionen der Winkelmessungen & 12\\
4) & Ausgleichung der Messungen & 24\\
5) & Erste Berechnungsart der Dreiecke, in der Darstellung & \\
   & auf dem Sphäroid & 36\\
6) & Zweite Berechnungsart, in der Darstellung in der Ebene & 60\\
7) & Nebenpunkte & 24\\
8) & Höhenmessungen & 20\\
\multicolumn{3}{@{}r@{}}{Zusammen etwa 276 Seiten}\\
\multicolumn{3}{@{}r@{}}{oder \(34\tfrac{1}{2}\) Bogen.}
\end{tabular*}\par\medskip

\noindent\hspace*{\parindent}Im ersten Abschnitt ist zu handeln von folgenden Gegenständen: Nächster
Zweck der Messungen; Eigenthümlichkeit des Terrains; Zielpunkte; Standpunkte;
Instrumente; Beobachtungsmanier; Basis; provisorische Berechnung der Punkte.
\par\smallskip
\noindent\hspace*{.031\linewidth}{\footnotesize IX.}\hfill{\small 51}\hspace*{.128\linewidth}\par

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 402}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par
\vspace{2.5\baselineskip}
\begin{center}
{\large\textls[120]{Die trigonometrischen Messungen im Königreich Hannover.}}\par\medskip
\rule{.12\linewidth}{.4pt}\par\medskip
{\large\textls[120]{Einleitung.}}
\end{center}

\par\noindent\hspace*{\parindent}Die erste Veranlassung zu den von mir in dem Königreiche Hannover
in den Jahren 1821---1825 ausgeführten trigonometrischen Messungen war
durch die von dem Herrn Etatsrath \textsc{Schumacher} in den dänischen Staaten
unternommene Gradmessung gegeben. Wenn diese in der Nordspitze von
Jütland ihren natürlichen Endpunkt finden musste, so war sie im Süden einer
Erweiterung fähig, die nur erst am mittelländischen Meere ihre Begrenzung
findet. Zunächst musste eine solche Erweiterung in einer Strecke von mehr
als zwei Breitengraden durch das Königreich Hannover gehen, an dessen südlicher
Grenze die Göttingische Sternwarte die Gelegenheit zu den feinsten
und bequemsten astronomischen Bestimmungen darbot. Die wissenschaftliche
Wichtigkeit einer solchen Unternehmung und die feste Grundlage, welche
dadurch die Geographie des Königreichs und künftige umfassendere trigonometrische
Messungen erhalten mussten, konnten unserm erleuchteten Gouvernement
nicht entgehen, und ich erhielt daher im Jahre 1820 den Auftrag,
diese Fortsetzung der dänischen Gradmessung durch das Königreich Hannover
auszuführen.

\par\noindent\hspace*{\parindent}Der trigonometrische Theil dieser Arbeit wurde im Sommer 1821 am
südlichen Ende angefangen und im Sommer 1823 mit den Messungen auf dem
Michaelisthurm in Hamburg beendigt.

\par\noindent\hspace*{\parindent}Inzwischen war in dem benachbarten Kurfürstenthum Hessen eine trigonometrische
Landesvermessung unter der Leitung des Herrn Professor \textsc{Gerling}
angefangen, bei welcher die Hauptdreiecke mit ausgezeichnet guten Hülfsmitteln
und mit aller erreichbaren Genauigkeit gemessen werden sollten. Eine Verbindung
derselben mit den hannoverschen Dreiecken war daher um so wichtiger,
weil dadurch diese mit den bayerischen Dreiecken in Zusammenhang
kommen mussten, und die in verschiedenen Theilen von Europa ausgeführten
Dreiecksmessungen durch ihre Verknüpfung zu Einem Ganzen in höherer
\par\clearpage

\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 403}\par\medskip
\noindent wissenschaftlicher Beziehung einen vielfach erhöhten Werth erhalten. Jene
Verbindung der hannoverschen und kurhessischen Messungen wurde noch
im Spätjahr 1823 ausgeführt; letztere sind aber seitdem unvollendet geblieben,
obwohl so viel als zu einer nothdürftigen Verbindung der hannoverschen mit
den bayerischen Dreiecken erforderlich war, nemlich die Messung von wenigstens
zwei Winkeln in allen zu der Verbindung nöthigen Dreiecken, im Jahre
1823 vollendet ist.

\par\noindent\hspace*{\parindent}So wie nun hiedurch eine wenigstens vorläufige Verknüpfung der norddeutschen
und süddeutschen Messungen erreicht war, musste es doppelt wichtig
erscheinen, auch eine Verknüpfung mit den grossen unter sich zusammenhängenden
Messungssystemen im Westen zu bewirken, und mein ursprünglicher
Auftrag erhielt deshalb eine Erweiterung, dass ich auch noch einen Übergang
von meinen Gradmessungsdreiecken zu den \textsc{Krayenhoff}schen Messungen ausführen
sollte. Ich führte deshalb in den Jahren 1824 und 1825 zu diesem
Zwecke ein neues Dreieckssystem von Hamburg bis Jever, wodurch also der
Zusammenhang mit den niederländischen, französischen und englischen Dreiecken
bewirkt ist, so dass also schon jetzt alle grossen durch den cultivirtesten
Theil von ganz Europa sich erstreckenden Messungen in der That vorhanden
sind.

\par\noindent\hspace*{\parindent}Da inzwischen die dänische Gradmessung noch unvollendet geblieben
war, so hielt ich für nothwendig, den astronomischen Theil meines Geschäfts
so einzurichten, dass die hannoversche Gradmessung auch als ein abgeschlossenes
Ganzes für sich bestehen konnte.

\par\noindent\hspace*{\parindent}Die Göttingische Sternwarte, welche selbst ein Hauptdreieckspunkt im
System ist, und von der aus alle Dreiecksseiten ihre Orientirung erhielten,
bildete von selbst den südlichen Endpunkt; allein ein in seiner Art einziger
Umstand kam hinzu, der auch die Wahl des nördlichen Endpunkts nicht
zweifelhaft lassen konnte: die inzwischen in Altona errichtete Sternwarte des
Herrn Professor \textsc{Schumacher} liegt nemlich fast genau im Meridian der Göttingischen.
Die von mir im Jahr 1827 an beiden Plätzen mit dem \textsc{Ramsden}schen
Zenithsector gemachten Beobachtungen an 43 Sternen und die daraus
für den Breitenunterschied erhaltenen und sonstigen Resultate habe ich bereits
in einem 1828 erschienenen Werke bekannt gemacht.

\par\noindent\hspace*{\parindent}Dem trigonometrischen Theil meiner Arbeit ist gegenwärtiges Werk ge-
\par\smallskip
\noindent\hfill{\small 51\textsuperscript{*}}\hspace*{.122\linewidth}\par\clearpage

\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 404}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\noindent widmet. Ich habe dabei aus einem doppelten Grunde für nöthig gehalten,
der Darstellung alle erforderliche Ausführlichkeit zu geben.

\par\noindent\hspace*{\parindent}Bei einer \textls[120]{isolirten} Breitengradmessung von mässiger Ausdehnung,
\textls[120]{die nichts weiter als solche ist und sein soll}, kann man den trigonometrischen
Theil gewissermaassen als untergeordnet betrachten, insofern die Genauigkeit,
deren die astronomischen Beobachtungen fähig sind, doch lange
nicht der bei dem trigonometrischen Theil erreichbaren Genauigkeit entspricht,
und es also nicht so unerlässlich nothwendig ist, in Beziehung auf letztere das
Höchste zu erreichen.

\par\noindent\hspace*{\parindent}Bei der trigonometrischen Vermessung eines Landes ist es dagegen in
mehrern Rücksichten allerdings rathsam, die Genauigkeit in der Bestimmung
der gegenseitigen Lage der Hauptpunkte so weit zu treiben, wie es der Zustand
der Kunst und die Umstände nur zulassen, zumal da es dann in unzähligen
Fällen möglich wird, hinreichend genau abgeleitete Bestimmungen
secundärer Punkte mit äusserst geringer Arbeit und durch Methoden zu gewinnen,
die ohne jene Voraussetzung ins Wilde führen würden. Wenn eine solche
trigonometrische Vermessung isolirt steht, hat freilich ausführlichere Bekanntmachung
ihrer Bestandtheile wenigstens kein allgemeines Interesse. Allein
je mehr die in verschiedenen Theilen von Europa ausgeführten trigonometrischen
Messungen mit einander in Verbindung kommen und nach und nach
sich einem grossen Ganzen nähern werden, desto mehr erhalten die einzelnen
Bestandtheile den Charakter eines kostbaren Gemeinguts von einem für alle
Zeiten bleibenden Werthe, und desto wichtiger wird es, alle wesentlichen Momente
derselben in solcher Vollständigkeit aufzubewahren, dass ihre Zuverlässigkeit
im Ganzen wie im Einzelnen stets geprüft werden könne.

\par\noindent\hspace*{\parindent}Ein zweiter Beweggrund zur Ausführlichkeit lag in der Eigenthümlichkeit
der, sowohl bei den Messungen selbst, als bei ihrer Verarbeitung zu
Resultaten, von mir angewandten Methoden, welche von den sonst üblichen
zum Theil gänzlich verschieden sind, und deren Darstellung ein Hauptzweck
dieses Werks sein sollte. Ohne Zweifel ist die Verbindung einer Darstellung
dieser Methode im allgemeinen, mit einer fortlaufenden Anwendung auf ein
ausgedehntes Messungssystem, das geeignetste Mittel, die Natur derselben in
ihr wahres Licht zu setzen, und denjenigen, welche sich derselben in Zukunft
zu ähnlichen Messungen bedienen wollen, diese Anwendung zu erleichtern.
\par\clearpage

\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 405}\par\medskip
\begin{center}
\textls[120]{Erster Abschnitt.}\par\smallskip
Anordnung der Messungen im allgemeinen.\par\medskip
1.
\end{center}

\par\noindent\hspace*{\parindent}Der Landstrich von Göttingen bis Hamburg ist in seinem südlichen und
nördlichen Theile von sehr ungleicher Beschaffenheit. Jener ist gebirgig, und
die Berge sind auf ihren Gipfeln meistens mehr oder weniger bewaldet, und
die meisten Ortschaften liegen so, dass ihre Thürme eine weite Aussicht entweder
gar nicht oder höchstens nach Einer Seite darbieten. Der nördliche
Theil hingegen ist flach, vielfach mit Waldung durchschnitten, welche die
Benutzung einzelner Anhöhen von geringer Höhe sehr erschwert, und oft
ganz unthunlich macht; und an Ortschaften mit Thürmen, die sich zu Dreieckspunkten
eigneten, fehlt es auf dem grössten Theile dieser Strecke gänzlich.

\begin{center}
2.
\end{center}

\par\noindent\hspace*{\parindent}Unter diesen Umständen liess sich voraussehen, dass auf natürliche Dreieckspunkte
fast gar nicht zu rechnen, sondern an den meisten Dreieckspunkten
entweder eigene Signalthürme zu erbauen, oder auf andere künstliche Mittel
zu ihrer Sichtbarmachung Bedacht zu nehmen sein würde.

\par\noindent\hspace*{\parindent}Ein Hauptumstand in dieser Beziehung ist die Grösse, welche man den
einzelnen Dreiecken zu geben beabsichtigt. Es ist klar, dass bei einer sehr
ins Grosse gehenden, z.~B. einen ganzen Welttheil umfassenden Messung, es,
allgemein zu reden, für die Genauigkeit des Ganzen am vortheilhaftesten sein
würde, die Dreiecke so gross wie nur möglich zu machen, und dasselbe gilt
dann auch für eine Messung von kleinerm Umfang, insofern man sie als einen
Bestandtheil eines solchen grössern Systems betrachtet. Allein diese Behauptung
bleibt nur insofern wahr, als man voraussetzt, die Winkel in den
grössten Dreiecken seien mit derselben, wenigstens mit einer nicht erheblich
geringern Schärfe zu messen, wie die in kleinen Dreiecken, und diese Bedingung
findet freilich bei der Anwendung von Kirchthürmen oder künstlichen
Signalthürmen keinesweges statt, und die Augenblicke, wo dergleichen Gegenstände
in sehr grossen Entfernungen die grösste Schärfe und Sicherheit in den
Messungen verstatten, sind äusserst selten.

\begin{center}
\rule{.24\linewidth}{.4pt}
\end{center}
\clearpage

\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 406}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par
\vspace{2\baselineskip}
\begin{center}
[2.]\par\smallskip
{\large [Auszüge aus Berichten über die Triangulirung an das hannoversche\\
Cabinets-Ministerium.]}
\end{center}
\bigskip
\begin{center}
[Aus einem Bericht vom 7.~Januar 1822 »über die Arbeiten im Jahre 1821«.]
\end{center}

\par\noindent\hspace*{\parindent}Von den vielfachen Operationen, welche zu einer Gradmessung gehören,
ist die Bildung des Dreiecksnetzes und die Messung der Winkel diejenige,
welche bei weitem die meiste Zeit und Arbeit erfordert. Bei der hannoverschen
Gradmessung muss dies Dreiecksnetz im Norden bei Hamburg sich an
die dänischen Messungen anschliessen: im Süden ist zwar die Göttinger Sternwarte
der eigentliche natürliche Endpunkt der Gradmessung an sich; allein
damit diese auch der weitern Ausdehnung nach Süden fähig werde, ist es zugleich
sehr wesentlich, sie an diejenigen fremden Messungen anzuschliessen,
welche das Königreich Hannover auf der Südseite berühren. In diesem Falle
befinden sich die von der königl.\ preussischen Regierung veranstalteten und
mit grosser Sorgfalt ausgeführten Messungen, so wie gegenwärtig auch in Kurhessen
eine grosse mit aller erreichbaren Genauigkeit auszuführende Triangulirung
beabsichtigt wird.

\par\noindent\hspace*{\parindent}Die erwähnten preussischen Messungen, so weit sie bisher gediehen waren,
wurden mir im vorigen Winter mitgetheilt; ausserdem hatte ich Gelegenheit,
einen Theil der von dem französischen Obersten \textsc{Epailly} im Jahr 1804 u.\ f.
im Hannoverschen, und namentlich im südlichen Theil, gemachten Messungen
zu erhalten. Der Besitz dieser und einiger anderer Hülfsmittel, welche bei
der ersten Auswahl der Dreieckspunkte einige Erleichterungen geben konnten,
sowie die Erwägung, dass manchen kleinen von dem Anfang solcher Operationen
unzertrennlichen Schwierigkeiten und Verlegenheiten immer schneller
und leichter in der Nähe von Göttingen würde abgeholfen werden können,
bestimmten mich, die Triangulirung \textls[120]{auf der Südseite} anzufangen.

\par\noindent\hspace*{\parindent}Schon im Jahre 1820 hatte ich angemessene Einleitungen getroffen, um
mir die erforderlichen Instrumente zu verschaffen\textperiodcentered{} hier erwähne ich nur der-
\par\clearpage

\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 407}\par\medskip
\noindent jenigen, welche sich unmittelbar auf den geodätischen Theil der Gradmessung
beziehen. Zu den eigentlichen Winkelmessungen hatte ich bei \textsc{Reichenbach}
(dessen Werkstatt sein ehemaliger Werkmeister \textsc{Ertel} gegenwärtig ganz übernommen
hat) einen zwölfzölligen Theodolithen bestellt, dessen Vollendung und
Ablieferung auf das Frühjahr 1821 zugesagt war. Einen kleinern Theodolithen
von dem englischen Künstler \textsc{Troughton} hatte ich durch die gefällige Besorgung
des Professors \textsc{Schumacher} bereits in Händen.

\par\noindent\hspace*{\parindent}Eine besondere Vorsorge erforderten die Hülfsmittel, die Dreieckspunkte
in sehr grossen Entfernungen sichtbar zu machen. Da es meine Absicht und
von grösster Wichtigkeit war, die Dreiecke so gross wie möglich zu wählen,
so blieb bei der Beschaffenheit des Landstriches, durch welches sie zu führen
sind, keine Hoffnung, dass viele Kirchthürme als Dreieckspunkte würden benutzt
werden können. Besonders gebaute Signalthürme sind bisher das in
solchen Fällen am meisten angewandte Mittel gewesen: indessen kommen in
der Ausübung nicht selten Fälle vor, wo auch dieses Mittel unzureichend
wird, indem solche Signalthürme (ebenso wie die Kirchthürme) in grossen
Entfernungen, da, wo sie nicht gegen den Himmel, und besonders da, wo sie
sich gegen nahen dunkelfarbigen Hintergrund projiciren, immer sehr schwer
zu sehen, und noch viel schwerer zu beobachten sind\textsuperscript{*}). Andere Beobachter
haben aus diesen und andern Gründen häufig (einige ausschliesslich) die
Winkelbeobachtungen bei Nacht angestellt, indem sie die entfernten Dreieckspunkte
durch grosse \textsc{Argand}sche Lampen mit sehr genau parabolischen Reverberes
sichtbar machen liessen. Freilich haben diese nächtlichen Beobachtungen
wieder andere grosse Schwierigkeiten und Inconvenienzen, und besonders bei
sehr grossen Dreiecken muss gewöhnlich eine gelungene Beobachtung erst mit
vielen vergeblichen Versuchen gleichsam erkauft \mbox{werden.\enspace\mbox{.\ .\ .\ .}}\quad Wenn ich
daher gleich nicht geneigt war, mich dieser Beobachtungsart ausschliesslich
zu bedienen, zumal da meine physischen Kräfte den Beschwerden eines beständigen
nächtlichen Aufenthalts auf meistens hohen und schwer zugänglichen
Bergen schwerlich gewachsen gewesen sein würden, so musste ich mich doch,

\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}\textsuperscript{*}) Meine eigene Erfahrung im vorigen Sommer hat dies vielfach bestätigt.
So habe ich z.~B. während meines ganzen mehr als vierwöchentlichen Aufenthalts auf dem Brocken den auf dem Hils
erbauten \(7\tfrac{1}{2}\) Meilen entfernten Signalthurm nur ein- oder zweimal auf wenige Minuten, die Kirchthürme des
12 Meilen entfernten Hannover auch nicht ein einziges Mal sehen können, ungeachtet die Richtung genau bekannt war.\par}
\clearpage

\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 408}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\noindent da kein anderes Mittel bisher bekannt war, im voraus gefasst halten, dasselbe
wenigstens in manchen einzelnen Fällen zu gebrauchen, und ich hatte
daher vorläufig drei solcher Lampen bei \textsc{Repsold} in Hamburg und bei \textsc{Körner}
in Jena bestellt. Diese Lampen erhielt ich im Mai 1821, und ihre Wirkung
bei den in schicklichen Entfernungen damit verschiedentlich angestellten Versuchen
hat auch meiner Erwartung entsprochen.

\par\noindent\hspace*{\parindent}Indem mir alle die erwähnten grossen Schwierigkeiten bei Bildung grosser
Dreiecke nach fremden Erfahrungen, noch ehe ich eigene gemacht hatte, vorschwebten,
war ich auf ein ganz neues Mittel bedacht, ihnen abzuhelfen.
Theoretische Untersuchungen hatten mich überzeugt, dass reflectirtes Sonnenlicht
von nur ganz kleinen Planspiegeln hinreichende Kraft habe, um in den
grössten Entfernungen sichtbar zu sein, und sich viel leichter und besser beobachten
zu lassen, als alle Thürme und Signale, ja selbst besser, als mehrere
zusammengestellte \textsc{Argand}sche Lampen bei Nacht. Um diese Idee brauchbar
zu machen, bedurfte es eines besondern Apparats oder Instruments, wodurch
man das reflectirte Sonnenlicht mit grösster Genauigkeit und Sicherheit ununterbrochen
nach jedem beliebigen noch so weit entfernten Punkte lenken
kann. Obgleich ich die Einrichtung zu diesem Zweck im wesentlichen schon
vollständig entworfen hatte, war es doch nicht leicht, dasselbe ausgeführt zu
erhalten, zumal wenn dies durch einen auswärtigen Künstler hätte geschehen
sollen, wo der Vortheil fortwährender mündlicher Berathung bei einzelnen
technischen Schwierigkeiten weggefallen wäre, und die Vollendung daher zum
wenigsten sehr in die Länge gezogen sein würde. Diese Verlegenheit näherte
sich jedoch ihrer Erledigung, als unser geschickter Inspector \textsc{Rumpf}, welcher
während eines grossen Theils des Winters von hier abwesend gewesen war,
gegen Ostern nach Göttingen zurückkehrte, und bald nachher die Arbeit eines
solchen Instruments \mbox{übernahm.\enspace\mbox{.\ .\ .\ .\ .\ .}}

\par\noindent\hspace*{\parindent}Bei der hannoverschen Gradmessung ist es ein besonders wesentlicher und
wichtiger Umstand, dass die ersten von der hiesigen Sternwarte auslaufenden
Dreiecksseiten durch die festen Meridianinstrumente der Sternwarte selbst
auf das genaueste orientirt werden können. Die Aussicht der Sternwarte in
der Richtung des Meridians war zwar ursprünglich weder auf der Nordseite
noch auf der Südseite offen, und wenn diesem Mangel nicht abzuhelfen gewesen
wäre, so wäre nicht allein jener höchst wichtige Vortheil gar nicht
\par\clearpage

\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 409}\par\medskip
\noindent vorhanden gewesen, sondern es wäre dies auch auf immer ein wesentlicher
Radicalfehler bei der Wahl des Platzes der Sternwarte geblieben. Glücklicherweise
war aber die eine Hälfte dieser Schwierigkeit bereits überwunden;
die vorher durch die Gärten vor Göttingen versperrt gewesene Aussicht nach
Norden hatte ich schon im Herbst 1820 geöffnet, und auf einem Berge unweit
Weende ein provisorisches Meridianzeichen errichten lassen. Viel grösser
waren hingegen die Schwierigkeiten auf der Südseite des Meridians, wo eine
dichte hohe drei Stunden entfernte Waldung die Aussicht begrenzte. Dies
Hinderniss musste wo möglich überwunden \mbox{werden.\enspace\mbox{.\ .\ .\ .\ .\ .}}

\par\noindent\hspace*{\parindent}Während dieser Zeit hatte der Inspector \textsc{Rumpf} schon fleissig an dem
oben erwähnten Instrument gearbeitet, welches ich fortan mit dem ihm beigelegten
Namen Heliotrop bezeichnen werde. Allein noch vor dessen Vollendung
war ich auf die Idee gekommen, einen blossen Spiegelsextanten zu
einer Art Viceheliotrop einzurichten, freilich viel unvollkommener, als jenes
Instrument selbst, aber doch bei geschickter Behandlung gleichfalls brauchbar.
Die damit schon auf Entfernungen von beinahe 2 Meilen angestellten Versuche
bestätigten die enorme Kraft des reflectirten Sonnenlichts fast über
meine \mbox{Erwartung.\enspace\mbox{.\ .\ .\ .\ .\ .}}
\par\bigskip

\begin{center}
[Aus einem Bericht vom 31.~Januar 1823 »über die Arbeiten der Gradmessung im Jahre 1822«.]
\end{center}

\par\noindent\hspace*{\parindent}Im Jahre 1821 war die Triangulirung, als der ausgedehnteste Theil des
ganzen Geschäfts, eingeleitet, und die Messungen an fünf Dreieckspunkten
vollführt, nemlich in der Göttinger Sternwarte, beim Meridianzeichen, auf dem
Hohehagen, Hils und Brocken. Behuf der weitern Fortsetzung waren ferner
vier weiter nördlich liegende Punkte ausersehen, nemlich Lichtenberg, der
Deister, der Wohlenberg im Amte Gifhorn, und ein Berg bei Brelingen
in der Amtsvoigtei Bissendorf. Ich selbst hatte jedoch diese Punkte noch
nicht besucht, und es blieb bei einigen derselben noch problematisch, ob sie
sich zu Dreieckspunkten qualificiren würden: dies musste erst entschieden
werden, ehe der Plan zu den ersten Arbeiten des Jahrs 1822 gemacht werden
konnte.

\par\smallskip
\noindent\hspace*{.030\linewidth}{\footnotesize IX.}\hfill{\small 52}\hspace*{.137\linewidth}\par
\clearpage

\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 410}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}Allein dies war nur der kleinste Theil der nothwendigen Präliminar-Untersuchungen.
Die Operationen näherten sich nun der Lüneburger Heide,
einem ganz flachen Lande, wo der Mangel dominirender Punkte und die fast
unzählbaren grössern und kleinern Holzungen, welche es schachbrettartig bedecken,
die Bildung von einigermaassen beträchtlichen Dreiecken ausserordentlich
erschweren. Ich kannte diese Schwierigkeiten bereits aus den Berichten
des französischen Obersten \textsc{Epailly}, der im Jahr 1804 und 1805 die französischen
Messungen im Kurfürstenthum Hannover geleitet hatte: dieser Ingenieur
hatte die Schwierigkeiten des Terrains für so gross angesehen, dass er
die Bildung eines Dreieckssystems von der Aller bis zur Elbe für unmöglich
erklärt, und daher die Verbindung auf einem ungeheuer grossen Umwege,
nemlich durch Dreiecke längs der Weser bis zu ihrer Mündung und dann
wieder die Elbe herauf bis Hamburg, effectuirt hatte, ein Verfahren, das
höchstens als Nothbehelf bei einer Landesvermessung, aber durchaus nicht
bei einer Gradmessung zulässig sein könnte.

\par\noindent\hspace*{\parindent}Diese Umstände machten vor dem Anfange der eigentlichen Messungsoperationen
eine Recognoscirungsreise nothwendig. Diese Reise, bei welcher
ich von meinen drei Gehülfen nur den Hauptmann \textsc{Müller} mit zuzog,
beschäftigte mich vom 28.~April bis 1.~Junius, und ich führe, das Detail der
mühsamen Untersuchungen hier übergehend, nur die Hauptresultate derselben
an.

\par\noindent\hspace*{\parindent}Der Brelingerberg wurde zur Verbindung unbrauchbar befunden; dies
wurde aber mehr als ersetzt durch die glückliche Entdeckung, dass zwei neue
noch nördlicher liegende Punkte, ein hoher Acker bei Garssen und der Falkenberg,
jener fast eine Meile nordöstlich von Celle, dieser eine Meile nordwestlich
von Bergen entfernt, sich beide unmittelbar mit Lichtenberg und mit dem
Deister verbinden liessen: dadurch wurde der Wohlenberg überflüssig, und die
ersten Messungsarbeiten waren nun bestimmt und sicher festgesetzt. In Rücksicht
auf das weitere Fortschreiten nach Norden fand ich allerdings die
Schwierigkeiten so gross, wie ich erwartet hatte; jedoch war es mir auch gelungen,
gleichsam im Herzen der Heide die Ausführbarkeit zweier guter Dreiecke
zwischen den vier Punkten Falkenberg, Hauselberg (in der Amtsvoigtei
Hermannsburg), Wulfsode (im Amt Ebstorf) und Wilsede (an der äussersten
südwestlichen Grenze des Amts Winsen an der Luhe) festzustellen. Es zeigte

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 411}\par\medskip
\noindent sich ferner die Möglichkeit, den Falkenberg mit Wilsede vermittelst eines
Durchhaus durch das Becklinger Holz zu verbinden, und die Hoffnung, dass
die beiden Punkte Hauselberg und Garssen vermittelst eines oder einiger
Zwischenpunkte und einiger Durchhaue durch die Waldungen, welche sie
scheiden, würden verknüpft werden können. Allein rücksichtlich solcher
Durchhaue, ohne welche in diesen Gegenden schlechterdings nicht durchzukommen
ist, glaubte ich mir zwei Gesetze auflegen zu müssen; erstlich, so
viel irgend möglich, allen edlern Holzarten (als Eichenwäldern) auszuweichen,
und zweitens die Richtung der Durchhaue \textls[120]{vorher} mit \textls[120]{äusserster Präcision}
zu bestimmen, so dass sie so schmal wie möglich ausfallen sollten, und
auch nicht Ein Stamm ohne Noth gefällt zu werden brauchte. Um aber
dies zu erreichen, mussten schon sehr scharfe Messungen, die zum Theil
künstlich arrangirt und combinirt werden mussten, vorangehen, und diese
liessen sich mit Genauigkeit und mit dem möglich geringsten Zeitaufwand erst
dann ausführen, wenn die Hauptmessungen erst selbst bis in diese Gegend
vorgerückt waren, und ich darf hier im voraus bemerken, dass ich diese
Zwecke späterhin auch zu meiner vollkommensten Zufriedenheit erreicht habe.

Die Zwischenzeit von der Rückkehr von der Recognoscirungsreise bis
zum eigentlichen Anfang der Messungsoperationen verwandte ich dazu, die
Instrumente ganz in gebrauchfertigen Stand zu setzen, alles nöthige vorzubereiten,
und dem Hauptmann \textsc{Müller} und dem Lieutenant \textsc{Hartmann} diejenigen
Instructionen zu geben, die zu einem vollkommenen Ineinandergreifen
der Operationen erforderlich waren. Am 16.~Junius trat ich die Reise nach
Lichtenberg, dem ersten in diesem Jahre vorzunehmenden Dreieckspunkte an,
wohin mein Sohn mit einem Theile der Instrumente schon vorausgereist war.

Die wirklichen Messungsarbeiten haben in diesem Jahre vier Monate gedauert,
nemlich bis Mitte Octobers, und während dieser Zeit sind \textls[120]{neun}
Hauptdreieckspunkte absolvirt: im Jahr 1821 konnten in einer nicht viel
kürzern Zeit nur fünf vorgenommen werden; dies so viel raschere Fortschreiten
ist hauptsächlich der Vermehrung der Zahl der Gehülfen und der
Heliotrope zuzuschreiben; allein noch wichtiger ist der daraus erhaltene Gewinn
in der Vergrösserung der Genauigkeit der Messungen selbst.\quad\mbox{.\ .\ .\ .\ .\ .}

Der Zweck der Triangulirung, als Theil der Gradmessung, ist, die Göttinger
Sternwarte durch ein zusammenhängendes System von Dreiecken mit den \mbox{däni-}
\par\smallskip\noindent\hfill\makebox[0.18\linewidth][l]{52\textsuperscript{*}}\par
\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 412}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\noindent schen Dreiecken zu verbinden, und dazu war es am vortheilhaftesten, die Dreiecke
so gross wie möglich einzurichten, und die Dreieckspunkte im allgemeinen
auf den höchsten Stellen, die die weiteste Aussicht gewähren, zu wählen.
Diese Punkte haben an und für sich grösstentheils kein unmittelbares Interesse
für die Geographie des Königreiches. Ich habe aber überall, neben dem
Hauptzwecke, meine Operationen für diese nach Möglichkeit nützlich zu
machen gesucht. Die Lage aller Örter, die von mehr als einem Hauptdreieckspunkte
sichtbar waren, habe ich sorgfältig bestimmt, manche mit einer
Genauigkeit, die der in der Lage der Hauptdreieckspunkte gleich kommt. Ich
nenne davon die Städte Hannover, Braunschweig, Celle, Lüneburg, Neustadt
am Rübenberge, Burgdorf. Die Anzahl der Dörfer, deren Lage ich bestimmt
habe, ist sehr gross. Die Bahn ist gebrochen, diese Erndte über einen
grössern Theil des Königreichs, oder über das ganze, auszudehnen.\quad\mbox{.\ .\ .\ .\ .\ .}

\bigskip
\begin{center}
[Aus dem Bericht vom 16.~Februar 1825 »über die im Jahre 1824\par
ausgeführten trigonometrischen Arbeiten.«]
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Resultate: Der Bericht und die beigefügte Karte zeigen, dass
die Arbeiten des Jahres 1824 mehrfache Übergänge von den Dreiecken der
frühern Jahre bis Bremen darbieten; der einfachste [die Dreiecke Wilsede-Falkenberg-Elmhorst,
Wilsede-Elmhorst-Litberg, Wilsede-Litberg-Hamburg,
Wilsede-Litberg-Zeven, Wilsede-Zeven-Steinberg und Zeven-Steinberg-Bremen
umfassend\,*)] ist mit starken vollen Linien gezeichnet, und zwei neue Dreiecke
[Zeven-Bremen-Brillit und Brillit-Bremen-Garlste] sind noch an die Seite
Bremen-Zeven angeknüpft. Wäre es möglich gewesen, jenes einfachste System
gleich anfangs ausfindig zu machen, so hätten allerdings die andern mit
schwachen vollen Linien gezeichneten Dreiecke [bei denen die Punkte Bullerberg,
Bottel und Brüttendorf Eckpunkte sind] ganz wegfallen können. Allein
die Berichterstattung zeigt, nach wie vielen Schwierigkeiten der Plan zu jenem
erst ausgemittelt werden konnte, und die präcise schnelle Ausführung der
verschiedenen dazu erforderlichen Durchhaue wäre gleichfalls ohne vorgängige
\par\vfill\noindent\rule{0.25\linewidth}{0.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[*) Siehe die Dreiecksskizze auf S.~299].\par}
\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 413}\par\medskip
\noindent schon sehr genaue Kenntniss der Lage der Plätze ganz unthunlich gewesen.
Bei dem heutigen mathematischen Zustande der höhern Geodäsie dürfen übrigens
auch die letztern Dreiecke, die schwach gezeichneten, keinesweges als
überflüssig betrachtet werden: vielmehr muss ihre nach ganz bestimmten Principien
anzustellende Berücksichtigung mit dazu beitragen, die Schärfe der Endresultate
zu vergrössern.\quad\mbox{.\ .\ .\ .\ .\ .}

Endlich ist es auch noch von grosser Wichtigkeit, dass durch die drei
Dreiecke zwischen den fünf Punkten Falkenberg, Elmhorst, Wilsede, Litberg,
Hamburg ein neuer Übergang von den südlichen Dreiecken im Königreich
Hannover bis Hamburg erreicht worden ist, welcher vor dem frühern um
vieles complicirtern [über Hauselberg, Wulfsode, Timpenberg, Nindorf und
Lüneburg] vorzuziehen ist, und daher nach den vorhin angedeuteten Grundsätzen
die Genauigkeit der Resultate verdoppeln wird.\quad\mbox{.\ .\ .\ .\ .\ .}

\bigskip
\begin{center}
[Aus dem Bericht vom 21.~November 1827, »betreffend die weitere Ausdehnung\par
der Gradmessungsarbeiten.«]
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Es wurden 1821---1823 bei Messung der Dreieckskette bis Hamburg
verausgabt 11000 Thaler, und 1824, 1825 für die von da westlich bis Ostfriesland
geführte Dreieckskette etwa 7000 Thaler. Von diesen Kosten ist aber
abzurechnen, was wegen Anschaffung von Instrumenten und wegen Abholens
des englischen Zenithsectors von Altona nach Göttingen verausgabt ist, und
zwischen 2500 und 3000 Thalern betragen haben mag, so dass die eigentlichen
Triangulirungskosten etwa 15000 Thaler betragen haben mögen. Nun scheint
nach der Übersichtskarte der Inbegriff der noch nicht berührten Landestheile
wohl nicht viel grösser zu sein, als die mit Dreiecken bereits überzogene
Fläche, und bei aller Ungewissheit, in der ich wegen der Schwierigkeiten des
Terrains bin, ist es doch kaum wahrscheinlich, dass sie grösser sein können,
als diejenigen, womit ich besonders 1822 und 1824 zu kämpfen gehabt habe.
Wenn ich nun ausserdem bemerke, dass die Operationen, deren Hauptzweck
die Vervollkommnung der Landes-Geographie ist, auch bei einer würdigen
Ausführung doch nicht \textls[120]{den} Grad von äusserster Schärfe der Messungen erfordern,
welcher bei einer eigentlichen Gradmessung verlangt wird, so scheint
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 414}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\noindent die Hoffnung nicht ungegründet, dass die Erweiterung der Triangulirung über
die noch nicht berührten Theile des Königreichs sich mit einer geringern
Summe und vielleicht mit 12000 Thalern bestreiten lassen werde\,*).

Um nun aber eine solche Triangulirung für die Vervollkommnung der
Geographie möglichst nützlich zu machen, wird man sich nicht darauf einschränken
müssen, bloss Netze von Hauptdreiecken der ersten Ordnung über
die betreffenden Landestheile auszuführen, sondern damit die Bestimmung der
Lage einer möglichst grossen Anzahl secundärer Punkte verbinden, namentlich
solcher, die scharfe Bestimmungen zulassen, und in der Regel Jahrhunderte
dauern, also besonders der Kirchthürme. Ich habe mir diese Rücksicht
schon bei den frühern Messungen zur Pflicht gemacht, obwohl sie dem Hauptzweck
untergeordnet bleiben musste, und die Anzahl der bei jenen Messungen
bestimmten Punkte beträgt schon über 500.\quad\mbox{.\ .\ .\ .\ .\ .}

Diese Angabe der Lage einer grossen Anzahl fester Punkte in Zahlen
(wie viel nemlich nördlich oder südlich, westlich oder östlich, von einem beliebigen
Anfangspunkte, z.~B. der Göttinger Sternwarte), \textls[120]{bis auf wenige
Fuss genau}, muss als die Hauptausbeute der Operationen in topographischer
Rücksicht betrachtet werden. Sie behält auf Jahrhunderte einen bleibenden
Werth, insofern die Mehrzahl der Punkte bleibt, wenn auch im Laufe der
Zeit einige untergehen, und die dadurch etwa entstehenden Veränderungen
sind leicht zu ergänzen. Sie bildet eine sichere Grundlage für alle Detailaufnahmen:
alle die Unsicherheiten, welche Aufnahmen ohne solche feste Anhaltspunkte
erschweren, entstellen und ihre Vereinigung zu einem fehlerfreien
Ganzen unmöglich machen, fallen dabei ganz weg; nachlässige Arbeiter erhalten
dadurch eine strenge unausweichliche Controlle; jede Messtischplatte
wird unabhängig von der andern bearbeitet, kein Fehler pflanzt sich also auf
andere Blätter fort; endlich vereinigen sich alle einzelnen Blätter von selbst
zu einem genau orientirten und überall zusammenpassenden Ganzen. Es ist
einleuchtend, dass die grossen Kosten, welche Detailaufnahmen von bedeutendem
Umfange allezeit machen, durch einen solchen sichern Gang in einem hohen
Grade vermindert werden müssen; aber dieser sichere Gang ist es nicht allein,
\par\vfill\noindent\rule{0.25\linewidth}{0.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}*) Die im laufenden Jahr 1827 erforderlichen Kosten kommen hiebei nicht in Betracht, da ihr Gegenstand zu dem rein astronomischen Theile der Gradmessung gehört.\par}
\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 415}\par\medskip
\noindent was die Arbeit beschleunigt; sehr wichtig ist in dieser Beziehung auch der
Umstand, dass der Gebrauch der Messkette dadurch fast ganz überflüssig und
nur ausnahmsweise nöthig wird, da die Triangulirung die Grundlinien schon
von selbst gibt, und mit einer Schärfe, welche die gewöhnliche Kette gar
nicht einmal geben könnte.

Allein auch, wo schon Detailaufnahmen vorhanden sind, wie bei den
meisten Ämtern des frühern Bestandes des Königreiches, bieten die festen
Punkte das Mittel dar, die aus der Zusammensetzung entstandenen Fehler zu
berichtigen, und dadurch selbst Karten, die sich auf unvollkommene Aufnahme-Methoden
gründen, wenn sie sonst im kleinen Detail gut sind, zu Darstellungen
umzuarbeiten, die auch höhern Anforderungen Genüge leisten können.

Was demnach die Maassregeln betrifft, um die Triangulirungen zur Vervollkommnung
der Geographie möglichst nützlich zu machen, so sind dabei
die bereits ausgeführten Messungen von den eventuell über andere Landestheile
künftig zu erstreckenden zu unterscheiden.

Bei letztern wird die Gewinnung genauer Bestimmung einer möglichst
grossen Anzahl fester Punkte gleich als Hauptzweck berücksichtigt werden
müssen.

Bei den bereits ausgeführten Messungen hingegen ist allerdings diese
Rücksicht nur als untergeordnet betrachtet gewesen; allein da ich, wie schon
erwähnt, dieselbe doch stets im Auge gehabt habe, so viel, ohne das Hauptgeschäft
zu hemmen, geschehen konnte, so müssen hinsichtlich des Erfolges
hier abermals die nördlichen Gegenden von den südlichen unterschieden werden.

In der nördlichen (grössern) Hälfte, d.~i. etwa von der Stadt Hildesheim
an bis zum Meere, also in dem flachen Theile des Landes, ist die Ausbeute in
der erwähnten Beziehung so ergiebig gewesen, dass wenig oder nichts zu
wünschen übrig bleibt.\quad\mbox{.\ .\ .\ .\ .\ .}

In dem südlichsten Theil des Königreichs hingegen ist die Anzahl der
scharf bestimmten Kirchthürme viel kleiner, da theils wegen der Grösse der
Dreiecke, theils wegen der gebirgigen Beschaffenheit des Landes nur wenige
Thürme von mehr als Einem Hauptdreieckspunkte aus zugleich sichtbar waren.
Für die Vervollkommnung der Geographie des Königreichs, und namentlich
um einer Detailaufnahme der südlichen Theile des Hildesheimschen und des
Eichsfeldes ähnliche sichere Grundlagen zu verschaffen, würde es daher \mbox{aller-}
\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 416}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\noindent dings wichtig sein, die südlichen grossen Dreiecke noch in mehrere kleinere
zu zerlegen, und durch Messungen an neuen eingeschalteten Standpunkten
sichere und zureichende Grundlagen für jene Aufnahmen zu gewinnen. Auf
die Kosten \textls[120]{dieser} Operationen habe ich bei der obigen Schätzung keine
Rücksicht nehmen können: ihre Veranschlagung würde fast noch misslicher,
aber auf jeden Fall können sie doch, vergleichungsweise gegen die Kosten
neuer grosser Triangulirungen in den noch nicht berührten Landestheilen, nur
klein sein.

Dass es übrigens in Zukunft wünschenswerth sein wird, die Resultate der
Lage aller scharf bestimmten Punkte, wenn sie erst ein geschlossenes Ganzes
bilden, \textls[120]{öffentlich} bekannt zu machen, brauche ich nicht zu bemerken. Von
dem eigentlich rein wissenschaftlichen Theile der bisherigen Messungen versteht
sich dies ohnehin von selbst.\quad\mbox{.\ .\ .\ .\ .\ .}

\bigskip
\begin{center}
[Aus dem Bericht vom 26.~Junius 1828, »die Fortsetzung der Gradmessungs-\par
arbeiten betreffend.«]
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Da die Detailaufnahme der noch nicht vermessenen Landestheile
auf die trigonometrischen Operationen gegründet werden soll, und beide Geschäfte
rücksichtlich der zu verwendenden Geldmittel von einander abhängig
sein werden, so war zuvörderst eine ungefähre Überschlagung der Gesammtkosten
erforderlich. Nach einer mir vom Herrn Geh.~Cabinetsrath \textsc{Hoppenstedt}
mitgetheilten Notiz würde der Flächeninhalt der im Detail aufzunehmenden
Landestheile etwa 144 Quadratmeilen betragen; die Kosten der
Detailaufnahme durch Generalstabsofficiere werden auf 200---250 Thaler für
jede Quadratmeile geschätzt, wozu noch etwa 21 Thaler wegen der Copirungskosten
der Karte in 4 Exemplaren hinzu zu rechnen sein würden. Würden also
zusammen 250 Thaler auf die Quadratmeile gerechnet, so würden diese Kosten
etwa 36000 Thaler, folglich mit Inbegriff der Triangulirungskosten in den
von der Gradmessung noch nicht berührten Landestheilen gegen 50000 Thaler
betragen. Es möchten dazu noch ein oder ein paar tausend Thaler zu rechnen
sein wegen der Operationen, die erforderlich sein werden, um innerhalb der
grossen südlichen Dreiecke der Gradmessung eine hinlänglich grosse Anzahl
\par
\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 417}\par\medskip
\noindent fester Punkte für die Detailaufnahme festzulegen, worüber ich mich bereits
früher in der im November vorigen Jahres eingereichten Eingabe ausführlicher
erklärt habe. Es würde daher, wenn zu diesen Geschäften jährlich wirklich
5000 Thaler verwendet werden können (was ausser den Geldmitteln auch
von der steten Disponibilität des Personals abhängen wird), zur völligen Vollendung
ungefähr ein Zeitraum von 10 Jahren erforderlich sein.

Nach einem von mir selbst früher gemachten, obwohl vielleicht minder
zuverlässigen Überschlage wäre der Flächeninhalt der im Detail aufzunehmenden
Landestheile 173 Quadratmeilen; danach würde der Überschlag für den
Kostenaufwand etwa 7000 Thaler grösser und die Zeitdauer 1 bis 2 Jahr
länger ausfallen. Und so würde auch, wenn die bestimmten 5000 Thaler
nicht als alljährlich wirklich oder im Durchschnitt zu verwenden, sondern nur
als jedesmaliges Maximum zu betrachten sind, eine verhältnissmässige Verlängerung
der Dauer des ganzen Geschäfts die Folge sein.

Was die Eintheilung der trigonometrischen Arbeiten auf die einzelnen
Jahre betrifft, so möchte es, um diese als Grundlage der Detailaufnahme
schneller vollenden zu können, rathsam sein, anfangs den grössern Theil der
Geldmittel auf dieselbe und den kleinern auf die Detailaufnahme, vielleicht
in dem Verhältniss von \(\frac{2}{3}\) zu \(\frac{1}{3}\), zu verwenden: letztere würde dann in den
spätern Jahren, wo überall eine sichere Grundlage vorhanden ist, wo die Arbeiter
nach und nach immer mehr eingeübt sind, und wo die Geldmittel
allein darauf verwendet werden können, eines um so raschern Fortschreitens
gewiss sein. In Beziehung auf die Anordnung der Reihenfolge der trigonometrischen
Arbeiten ist, wie die Sachen gegenwärtig stehen, weiter kein
Grund vorhanden, eine der andern vorzuziehen, als dass nur darauf gesehen
werden muss, dass die gleichzeitige Detailaufnahme stets mit hinreichendem
Stoff an zuverlässig bestimmten Punkten versehen sei, damit dieselbe niemals
in Gefahr komme, aus Mangel an solchem in Stocken zu gerathen. Eine
speciellere Bestimmung möchte wohl \textls[120]{für den Augenblick}, theils unthunlich,
theils unnöthig, theils nicht einmal rathsam sein, weil ein gewisser Grad
von Freiheit, das den jedesmaligen Umständen nach zweckmässigste zu bearbeiten,
dem schnellern und bessern Fortschreiten nur förderlich sein kann.
\par\noindent\mbox{.\ .\ .\ .\ .\ .}\par
\medskip\noindent\hspace*{0.03\linewidth}{\footnotesize IX.}\hfill\makebox[0.18\linewidth][l]{53}\par

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 418}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\begin{center}
Historischer Bericht\\
über die von dem Hofrath \textsc{Gauss} theils ausgeführten, theils geleiteten\\
Messungen im Königreich Hannover.
\end{center}

\par\noindent\hspace*{\parindent}Die verschiedenen Messungsarbeiten, von welchen ich hier einen kurzen historischen Bericht abzustatten habe, sind zwar unter einander enge verknüpft, haben aber ungleiche Zwecke und ungleichen Charakter. Es wird am übersichtlichsten sein, sie nach der Zeitfolge der Aufträge zu ordnen, denen gemäss ich sie auf mich genommen habe.

\par\medskip
\begin{center}
I.\quad Die hannoversche Gradmessung.
\end{center}

\par\noindent\hspace*{\parindent}Durch Rescript vom 30. Junius 1820 wurde ich beauftragt, eine Gradmessung durch das Königreich Hannover auszuführen, als eine Erweiterung oder Fortsetzung einer nicht lange vorher angefangenen ähnlichen Arbeit in den dänischen Staaten. Man versteht unter jener Benennung diejenigen, theils astronomischen, theils trigonometrischen Operationen, wodurch die Grösse eines Meridiangrades in einem bekannten Längenmaasse (Fuss, Toise, etc.) bestimmt wird. Man wählt zu dem Ende zwei hinlänglich von einander entfernte Punkte in einerlei Meridian, bestimmt die Länge des zwischen ihnen enthaltenen Bogens in Fussen, etc. durch ein zwischen ihnen geführtes Dreiecksnetz, und die Anzahl von Graden, Minuten und Secunden, welche demselben Bogen entsprechen, durch astronomische an den Endpunkten angestellte Beobachtungen, woraus man dann auf die Länge Eines Grades zurückschliesst.

\par\noindent\hspace*{\parindent}Es erhellt hieraus, dass eine Gradmessung, \textls[120]{als solche}, nur die rein wissenschaftliche Tendenz hat, einen Beitrag zur mathematischen Kenntniss der Verhältnisse des Erdsphäroids zu geben, die nach den Anforderungen des Jahrhunderts eine viel grössere Schärfe und eine viel grössere Zahl von Gradmessungen nothwendig macht, als womit man früher sich begnügen musste. Es erhellt ferner hieraus, dass eine Gradmessung aus zweien sehr heterogenen Theilen besteht, einem trigonometrischen und einem astronomischen. Ohne hier in ein weiteres Detail einzugehen, will ich nur bemerken, dass ich den (25 Hauptdreiecke von Göttingen bis Hamburg umfassenden) trigonometrischen Theil in den Jahren 1821, 1822, 1823, und den astronomischen im Jahr 1827

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 419}\par\medskip

\noindent ganz vollendet habe, und dass der letztere sowie die Endresultate in einem 1828 von mir herausgegebenen Werke »Bestimmung des Breitenunterschiedes zwischen den Sternwarten von Göttingen und Altona durch Beobachtungen am \textsc{Ramsden}schen Zenithsector« bekannt gemacht sind. Die Sternwarten von Göttingen und Altona, die durch ein einziges Spiel des Zufalls genau in einerlei Meridian liegen, sind nemlich die Endpunkte des gemessenen Meridianbogens, dessen ganze Krümmung etwas über zwei Grad beträgt.

\begin{center}
II.\quad Trigonometrische Verbindung der Gradmessungsdreiecke mit den Drei-\\
ecken der königlich niederländischen Vermessungen.
\end{center}

\par\noindent\hspace*{\parindent}Der nächste wissenschaftliche Zweck dieser mir durch Rescript vom 8. März 1824 aufgetragenen Erweiterung der trigonometrischen Arbeiten war, die hannoversche Gradmessung mit der französischen und englischen in Verbindung zu bringen. Diese letztern sind bekanntlich unter sich verbunden, und an die französischen Dreiecke schliessen sich die mit vieler Sorgfalt gemessenen Dreiecke in den Niederlanden an, welche in der Zeit, wo Ostfriesland mit Holland vereinigt war, bis an die östliche Grenze dieses Fürstenthums, weiter südlich hingegen bis nach Bentheim fortgeführt waren. Ich hatte also die Wahl unter zwei Wegen, auf denen sich der vorgesetzte Zweck erreichen liess, entweder nemlich von den nördlichsten Dreiecken der Gradmessung über Bremen nach Jever, oder von den mittlern durch Westphalen nach Bentheim. Der erstere Weg wurde ausser andern Gründen auch deswegen vorgezogen, weil dadurch zugleich eine Verbindung mit der Nordsee, und damit die Bestimmung der absoluten Höhen sämmtlicher Dreieckspunkte über dem Meeresspiegel, erreicht werden konnte. Diese Dreiecksmessung wurde in den Jahren 1824 und 1825 von mir ausgeführt, und damit die Zahl sämmtlicher Hauptdreiecke auf 38[\textsuperscript{*})] gebracht.

\par\medskip
\par\noindent\hspace*{\parindent}Über diese trigonometrischen Messungen von 1821---1825 habe ich noch einige Bemerkungen beizufügen, da sie sich von ähnlichen Arbeiten, wie früher in andern Ländern ausgeführt sind, in mehrern Beziehungen unterscheiden.

\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) Die Anzahl der unabhängigen Dreiecke der Gradmessung zwischen Göttingen und Hamburg beträgt 21, die Anzahl sämmtlicher unabhängigen Dreiecke der Gradmessung und ihrer Fortsetzung nach Jever (ohne das Dreieck Hohehagen-Brocken-Inselsberg) 42; vergl. S. 297.]\par}

\par\smallskip\noindent\hfill{\footnotesize 53\textsuperscript{*}}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 420}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\par\noindent\hspace*{\parindent}1) Durch die Anwendung der von mir zuerst eingeführten \textls[120]{Heliotrope} wurden besondere Signalthürme entbehrlich, Dreiecke von einer früher impraktikabeln Grösse möglich, und eine ohne jenes Hülfsmittel nicht zu erlangende Schärfe der Messungen erreichbar.

\par\noindent\hspace*{\parindent}2) Bei der Ausführung der Messungen habe ich mich nicht auf das zu dem unmittelbaren Zwecke erforderliche (was, wie schon bemerkt ist, zunächst nur wissenschaftliche Tendenz hatte) eingeschränkt, sondern jene zugleich für die Landesgeographie so fruchtbar zu machen gesucht, wie nur, ohne dem nächsten Zwecke Abbruch zu thun, geschehen konnte. Es sind daher auch die meisten im Bereich der Dreieckspunkte liegenden Thürme sehr scharf festgelegt, nicht bloss von den in den Dreieckszug fallenden Städten, wie Göttingen, Hildesheim, Wolfenbüttel, Braunschweig, Hannover, Celle, Lüneburg, Harburg, Hamburg, Buxtehude, Stade, Verden, Bremen, Oldenburg, Varel, Jever, sondern auch von vielen hundert kleinern Ortschaften, wie die meinen Berichten über die Arbeiten von jedem Jahre beigefügten Übersichtskarten zeigen. Dadurch sind also feste Anhaltspunkte und Grundlagen für alle später in den betreffenden Landstrichen vorzunehmenden Detailaufnahmen gewonnen, und diese Bestimmungen erhalten dadurch einen bleibenden Werth.

\par\noindent\hspace*{\parindent}3) Endlich sind diese Resultate durch eine mir eigenthümliche Behandlungsweise in eine solche Form gebracht, die für die eben ausgesprochene weitere Benutzung wesentliche Vortheile darbietet.

\begin{center}
III.\quad Trigonometrische Vermessung der Landestheile,\\
welche von den Messungen 1821---1825 nicht berührt waren.
\end{center}

\par\noindent\hspace*{\parindent}Die in den Jahren 1821---1825 ausgeführten Arbeiten enthielten (wenn gleich nicht zunächst für diesen Zweck bestimmt) eine wirkliche trigonometrische Vermessung eines sehr beträchtlichen Theils des Königreichs Hannover: die allgemein anerkannten Vortheile, welche eine genaue trigonometrische Landesvermessung gewährt, liessen es als wünschenswerth erscheinen, dass hiebei nicht stehen geblieben würde. Durch Rescript vom 28. April 1828[\textsuperscript{*})] wurde mir der Auftrag ertheilt, die weitere Erstreckung der trigonometrischen Vermessung über alle durch die frühern Arbeiten noch nicht berührten Landestheile zu leiten.

\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) Das im Gauss-Archiv befindliche Rescript ist vom 14. April datirt.]\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 421}\par\medskip

\par\noindent\hspace*{\parindent}Zu gleicher Zeit wurde eine Detailaufnahme angeordnet, die alle Landestheile umfassen sollte, welche in der in den achtziger Jahren des vorigen Jahrhunderts ausgeführten Messtischaufnahme des vormaligen Kurfürstenthums Hannover noch nicht begriffen gewesen waren. Mit der speciellen Leitung dieser Detailaufnahme wurde der Oberst \textsc{Prott} beauftragt; diese Arbeit steht aber mit der trigonometrischen Vermessung insofern in unmittelbarer Verbindung, als die Resultate der letztern zur Grundlage und zu festen Anhaltspunkten für die Messtischarbeiten dienen. Welche Leichtigkeit und Sicherheit die Messtischarbeiten auf diese Weise gewinnen, hatte sich schon ein Jahr zuvor bei einigen vorläufigen Detailaufnahmen im Hildesheimschen bewährt, obgleich damals die Ausführung durch Officiere geschah, denen früher diese Methode fremd gewesen war.

\par\noindent\hspace*{\parindent}Was ich nun hier über die unter meine Leitung gestellte trigonometrische Messung zu sagen habe, betrifft theils das dabei thätig gewesene Personal, theils den Umfang der bisher vollendeten, theils endlich die nun noch rückständigen Messungen.

\begin{center}
A.\quad Das Personal.
\end{center}

\par\noindent\hspace*{\parindent}Zu einer trigonometrischen Messung sind zweierlei ganz verschiedenartige Arbeiten erforderlich, die Ausführung der Messungen an den betreffenden Plätzen im Felde, und ihre Verarbeitung zu Resultaten durch Combination und Calcül im Zimmer. Den zweiten Theil des Geschäfts habe ich bisher ganz auf mich selbst genommen, den erstern hingegen denjenigen Artillerie-Officieren übertragen, die in den Jahren 1821---1825 als Gehülfen mir zur Seite gestanden und dabei Gelegenheit gehabt hatten, nicht allein mit der Behandlung der Instrumente, sondern auch mit dem Geist und den Eigenthümlichkeiten der von mir angewandten Verfahrungsart vertraut zu werden. Diese Officiere waren: der Hauptmann \textsc{Müller}, der damalige Premier-Lieutenant \textsc{Hartmann}, und mein ältester Sohn, gegenwärtig Premier-Lieutenant im Artillerie-Regiment. Der Lieutenant \textsc{Hartmann}, welcher 1831 den Militärdienst gegen eine Anstellung bei der höhern Gewerbe-Schule in Hannover mit Hauptmanns-Charakter verliess, ist im Jahre 1834 mit Tode abgegangen.

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 422}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\begin{center}
B.\quad Bisher abgemachte Hauptdreiecksmessungen.
\end{center}

\par\noindent\hspace*{\parindent}Hätten die genannten drei Officiere ununterbrochen jedes Jahr während der ganzen tauglichen Jahreszeit sich diesem Geschäfte ausschliesslich widmen können, so würde es längst vollendet sein. Allein mancherlei Hindernisse, die theils durch die Dienstverhältnisse der Officiere, theils durch andere äussere Umstände herbeigeführt wurden, sind die Ursache gewesen, dass dieselben in einigen Jahren nur während kürzerer Zeit, in andern gar nicht daran arbeiten konnten; es kam noch dazu, ausser dem schon erwähnten Tode des Hauptmanns \textsc{Hartmann}, dass auch die fortschreitende Detailaufnahme, besonders in solchen Gegenden, wo die Kirchthürme mehr zerstreut liegen, immer noch besondere Vorbereitungsmessungen erfordert, wozu auch nur einer oder der andere jener Officiere verwendet werden konnte, dessen Zeit dann also dem Hauptgeschäfte entzogen wurde. Folgendes ist eine summarische Übersicht des in den einzelnen Jahren bisher geleisteten.

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1828}wurde die Arbeit im Spätsommer angefangen, wo Hauptmann \textsc{Müller} und Lieutenant \textsc{Gauss} die trigonometrische Messung des Eichsfeldes grösstentheils absolvirten, während der Lieutenant \textsc{Hartmann} im Amt Hunnesrück und einem Theil des Hildesheimschen Vorbereitungsmessungen für die Detailaufnahme machte.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1829.}\enspace Lieutenant \textsc{Gauss} machte zuerst einige Ergänzungsmessungen im Eichsfelde. Den grössten Theil des Jahres widmete er aber der Triangulirung in Westphalen, wo er von der Weser bis Bentheim ein Dreieckssystem ausführte. Der Hauptmann \textsc{Müller} hatte an derselben Arbeit nur eine kurze Zeit Theil nehmen können, da er bald nach dem Anfange in Folge anderer Aufträge von dem Messungsgeschäfte abberufen wurde. Die Arbeiten des Lieutenants \textsc{Hartmann} in diesem Jahre bestanden in Vorbereitungsmessungen für die Detailaufnahme, zuerst im Hildesheimschen, hernach in den Ämtern Uchte, Freudenberg und Auburg.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1830.}\enspace Trigonometrische Vermessung des östlichen Theils des Lüneburgschen durch Hauptmann \textsc{Müller} und Lieutenant \textsc{Gauss}; weitere Fortführung der im vorigen Jahre durch Westphalen gemessenen Dreieckskette bis Ostfriesland durch Lieutenant \textsc{Hartmann}.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1831}konnte nur kurze Zeit den Arbeiten gewidmet werden; Lieutenant \textsc{Gauss}\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 423}\par\medskip

{\leftskip=.075\linewidth\noindent vollendete die Messungen im Lüneburgschen, Lieutenant \textsc{Hartmann} die in Ostfriesland. Hauptmann \textsc{Müller} nahm gar nicht Theil.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1832}fielen die Messungen ganz aus.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1833.}\enspace Triangulirung des Landstrichs längs der Weser von der Gegend von Nienburg bis Holzminden durch Hauptmann \textsc{Müller} und Lieutenant \textsc{Gauss}; Triangulirung des Harzes durch Hauptmann \textsc{Hartmann}.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1834}konnte allein der Lieutenant \textsc{Gauss} eine auch nur sehr kurze Zeit den Geschäften widmen, theils für Vorbereitungsmessungen für die Detailaufnahme im Osnabrückschen, theils zur Ergänzung der vorigjährigen Messungen an der Weser.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1835.}\enspace Auch in diesem Jahre konnte nur Lieutenant \textsc{Gauss} auf kurze Zeit zu weitern Vorbereitungsmessungen im Osnabrückschen abkommen, diesmal unter Beihülfe des Dr. \textsc{Goldschmidt}, Observators an der Göttinger Sternwarte.\par}

{\leftskip=.075\linewidth\noindent In den beiden folgenden Jahren konnte allein der Hauptmann \textsc{Müller} sich den Messungen widmen, und zwar\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1836}zur Triangulirung des Landstrichs an der Oberweser zwischen Uslar, Göttingen und Münden;\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1837}zu weitern Vorbereitungen der Detailaufnahme im Osnabrückschen.\par}

{\leftskip=.075\linewidth\noindent Ausserdem machte der Hauptmann \textsc{Müller} in diesem Jahr eine vorläufige Recognoscirung der Aller-Gegend, behuf künftiger trigonometrischer Vermessung derselben.\par}

\begin{center}
C.\quad Noch fehlende Hauptdreiecksmessungen.
\end{center}

\par\noindent\hspace*{\parindent}Die bisher aufgezählten trigonometrischen Messungen hängen alle unter sich zusammen: um das \textls[120]{ganze} Königreich zu umfassen, und ein in der Hauptsache vollständiges Ganzes zu bilden, fehlt nur noch die trigonometrische Vermessung von zwei grössern Landestheilen, nemlich erstlich der Gegend rechts und links der Aller, und zweitens dem nördlichen Theile des Bremischen; in dem erstern Landestheile ist, wie schon erwähnt, eine vorläufige Recognoscirung bereits ausgeführt.

\par\noindent\hspace*{\parindent}Obgleich bei Arbeiten dieser Art unmöglich ist, den erforderlichen Zeit- und Kostenaufwand mit einiger Genauigkeit vorher zu bestimmen, da das schnellere oder langsamere Fortschreiten von so mancherlei, theils vorher nicht

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 424}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\noindent genau bekannten, theils zufälligen Umständen abhängt (z. B. besondere Terrain-Schwierigkeiten, oder Witterungszustand), so ist doch mit einiger Wahrscheinlichkeit anzunehmen, dass, wenn der Hauptmann \textsc{Müller} sich diesen Messungen allein zu widmen hat, er sie in zwei Sommern ganz oder doch grösstentheils würde vollenden können.

\par\medskip
\par\noindent\hspace*{\parindent}Die eigentlichen letzten Resultate der trigonometrischen Messungen selbst sind die \textls[120]{Zahlen}, welche die Lage der bestimmten Objecte (grösstentheils Kirchthürme) auf das schärfste festlegen, und daher einen bleibenden Werth behalten. Nach ganz vollendeter Arbeit werden dieselben geordnet, und grösserer Sicherheit wegen in mehrern Abschriften deponirt werden können, etwa eine davon in der Sternwarte. Ob solche auch durch den Druck zu publiciren sein werden, wird dann demnächst von höherer Entscheidung abhängen. Ich kann aber nicht unbemerkt lassen, dass die \textsc{Papen}sche Karte des Königreichs, welche den vollkommensten Arbeiten dieser Art in jeder Beziehung gleich kommt, und wovon 22 Blätter (also der dritte Theil des Ganzen) bereits erschienen sind, die Grundlage ihrer Genauigkeit in jenen Resultaten hat, indem dem Lieutenant \textsc{Gauss}, welcher die Graduirung und die scharfe Eintragung aller Fundamentalpositionen bei jener Karte übernommen hat, alle bisherigen Resultate zu diesem Zweck zu Gebote stehen.

\par\medskip
\par\noindent\hspace*{\parindent}Schliesslich will ich noch etwas über die Vorbereitungsmessungen zu der Detailaufnahme beifügen. Die Vollendung dieser Vorbereitungsmessungen lässt sich deswegen gar nicht im voraus bestimmen, weil sie der Natur der Sache nach nothwendig beinahe ebenso lange noch dauern müssen, wie die Detailaufnahme selbst. Denn jene bestehen eben darin, dass in Gegenden, wo die durch die Hauptdreiecksmessungen bestimmten Kirchthürme zu weit aus einander liegen und nicht zahlreich genug sind, um für jedes Messtischblatt eine hinlängliche Anzahl fester Anhaltspunkte zu liefern, besondere Signalpfähle gesetzt, und ihre Plätze noch durch kleinere Dreiecke bestimmt werden müssen. Solchen Signalpfählen kann aber kein so sicherer Schutz gegeben werden, dass auf ihr Bestehen für viele Jahre mit Gewissheit gerechnet werden könnte. Da nun aber, wenn auch nicht gerade durch das Abhandenkommen eines oder des andern einzelnen Signalpfahls, aber doch

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 425}\par\medskip

\noindent durch das Verschwinden mehrerer, vor ihrer Benutzung zu der Messtischaufnahme, die ganze auf ihre Bestimmung verwandte Arbeit eine verlorne sein würde, so dürfen dergleichen Vorbereitungsoperationen immer nur höchstens ein oder ein paar Jahre früher unternommen werden, ehe die betreffende Gegend bei der Detailaufnahme an die Reihe kommt.

\par\noindent\hspace*{\parindent}Übrigens ist die Detailaufnahme selbst im Hildesheimschen, dem Eichsfelde, dem Amt Hunnesrück, den Ämtern Freudenberg, Uchte und Auburg vollendet, und im Fürstenthum Osnabrück bereits ziemlich weit vorgeschritten: allein einen genauern und vollständigen Bericht darüber wird nur der Oberst \textsc{Prott} geben können, zu dessen Ressort diese Arbeit gehört.

\par\noindent\hspace*{\parindent}Göttingen, 8. Februar 1838.

\par\medskip
\begin{center}
[Aus dem Bericht vom 5. Julius 1840 »über die trigonometrischen Ver-\\
messungen« im Jahre 1839.]
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Bei Beurtheilung der Dreieckssysteme darf nicht übersehen werden, dass ursprünglich nicht eine allgemeine Landesvermessung beabsichtigt war, sondern zuerst nur eine Gradmessung von Göttingen bis Holstein, und sodann zunächst eine Erweiterung des Dreieckssystems zu einem Anschlusse an die \textsc{Krayenhoff}schen Dreiecke bis Ostfriesland. \textls[120]{Diesen} Zwecken gemäss waren die von mir selbst 1821---1825 gemessenen Dreiecke vom Inselsberg bis Jever \mbox{ausgewählt.\enspace\mbox{.\ .\ .\ .}}\quad Die übrigen, welche später hinzu gekommen sind, erscheinen als Abzweigungen jener Hauptdreiecke. Eine Folge dieser Entstehungsart ist, dass die Gesammtheit nicht überall in dem Maasse wie ein abgerundetes Ganzes aus Einem Guss in die Augen fällt, als der Fall gewesen sein würde, wenn eine solche Rücksicht schon von Anfang an hätte genommen werden müssen; allein der eigentliche Zweck, nemlich die scharfe Festlegung der vornehmsten sich dazu qualificirenden Punkte im ganzen Lande, ist darum nicht weniger gut \mbox{erreicht.\enspace\mbox{.\ .\ .\ .\ .\ .}}

\par\medskip
\begin{center}
[Aus einem Bericht, December 1844, »über die im Jahre 1844 ausgeführten\\
trigonometrischen Messungen.«]
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Ich erlaube mir, noch einige Worte in Beziehung auf die sämmtlichen Messungen aus den vergangenen Jahren beizufügen.

\par\smallskip\noindent\hspace*{.03\linewidth}{\footnotesize IX.}\hfill{\footnotesize 54}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 426}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Die Resultate [d. i. die Coordinaten] sind jedes Jahr nach Verarbeitung der Messungen in Verzeichnisse gebracht, und solcher partiellen Verzeichnisse sind sechzehn vorhanden, welche zusammen etwas über 3000 Bestimmungen enthalten, so jedoch, dass die Anzahl der Punkte selbst etwa um den siebenten Theil kleiner sein mag, indem viele Punkte, die in einem spätern Jahr nach dem Hinzukommen neuer Data schärfer oder zuverlässiger bestimmt werden konnten, in mehr als einem Verzeichnisse auftreten. Kirchthürme werden im ganzen Königreiche nicht viele ohne Bestimmung geblieben sein.

\par\noindent\hspace*{\parindent}Dass diese Verzeichnisse von allen seit 16 oder 17 Jahren vorgenommenen Detailaufnahmen sowie von den \textsc{Papen}schen Karten die Grundlage gewesen sind, braucht hier nicht weiter ausgeführt zu werden: von grosser Wichtigkeit ist aber, dass diese Zahlen, die ihren Werth behalten, so lange die Gegenstände existiren, nicht verloren gehen können. Die erwähnten Verzeichnisse werden in der Sternwarte aufbewahrt; Abschriften davon hat auch der Lieutenant \textsc{Gauss}, der alle Stammpunkte in die \textsc{Papen}schen Karten eingetragen hat, in Händen. Zu grösserer Sicherheit und bequemerm Gebrauch habe ich jetzt angefangen, die partiellen Verzeichnisse in Eins zu verschmelzen, welches demnach etwa 2600 Punkte enthalten wird.

\par\noindent\hspace*{\parindent}Späterhin könnte es vielleicht für gerathen erachtet werden, dieses Verzeichniss oder einen Auszug daraus durch den Druck zu veröffentlichen: für den Augenblick würde ich dies aber aus mehrern Gründen noch für vorzeitig halten.

\par\noindent\hspace*{\parindent}Erstlich, weil eine \textls[120]{wissenschaftlich} genügende Entwickelung von Bedeutung und allseitiger Benutzung dieser Zahlen nur nach und nach in Verbindung mit der Entwickelung der mir eigenthümlichen mathematischen Theorien gegeben werden kann, welche ich in einer Reihe einzelner Abhandlungen (etwa drei oder vier) zu liefern beabsichtige. Die erste davon ist bereits als Theil des demnächst erscheinenden Bandes der Denkschriften hiesiger Societät der Wissenschaften abgedruckt[\textsuperscript{*})] und auch einzeln in den Buchhandel gebracht; die andern werde ich nach und nach baldthunlichst nachfolgen lassen.

\par\noindent\hspace*{\parindent}Zweitens, weil die Zahlen des Verzeichnisses, obwohl hinreichend, ja überflüssig genau für jede praktische Benutzung, doch behuf der den strengsten

\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) Untersuchungen über Gegenstände der höhern Geodäsie. Erste Abhandlung. Der Königl. Societät überreicht am 23. October 1843. Band IV, S. 259/300.]\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 427}\par\medskip

\noindent theoretischen Forderungen entsprechenden Verschmelzung der verschiedenen Messungen in Ein System noch einige (wenn auch an sich sehr geringe) Ausfeilung und Nachhülfe zulassen.

\par\noindent\hspace*{\parindent}Drittens, weil ich die Lage der vorzüglichsten Punkte, namentlich der Kirchthürme in Städten, gern neben der Coordinatenform noch zugleich in einer andern Form, nemlich nach der geographischen Breite und Länge, beifügen möchte, welche immer einen beträchtlichen Zeitaufwand erfordernde Umformung erst nach und nach wird ausgeführt werden \mbox{können.\quad\mbox{.\ .\ .\ .\ .\ .}}

\par\medskip
\begin{center}
[3.]\\
{\large Hauptdreieckspunkte der hannoverschen Messungen.}
\end{center}

\par\smallskip
{\centering
\setlength{\tabcolsep}{0pt}
\GaussNewcommand{\GaussIXCoordinate}[7]{%
  \makebox[\linewidth][c]{%
    \makebox[1.8em][r]{\(#1\)\makebox[0pt][l]{\(\vphantom{0}#5\)}}%
    \hspace{.2em}\makebox[1.35em][r]{\(#2\)\makebox[0pt][l]{\(\vphantom{0}#6\)}}%
    \hspace{.2em}\makebox[1.55em][r]{\(#3\)\makebox[0pt][l]{\(\vphantom{0}#7\)}}%
    \( {,}#4 \)%
  }%
}
\begin{tabular}{@{\vrule width .8pt}p{.34\linewidth}|p{.23\linewidth}|p{.27\linewidth}@{\vrule width .8pt}}
\noalign{\hrule height .8pt}
\rule[-1.0\baselineskip]{0pt}{2.6\baselineskip}\makebox[\linewidth][c]{Dreieckspunkt} &
\makebox[\linewidth][c]{Breite} &
\makebox[\linewidth][c]{Länge v.\ Gött.\ Merid.} \\
\hline
\multicolumn{1}{@{\vrule width .8pt}c|}{\rule{0pt}{.45\baselineskip}} &
& \\
\hspace*{.6em}Inselsberg, hess. Dr.-P. & \GaussIXCoordinate{50}{51}{8}{619}{^{0}}{^{\prime}}{^{\prime\prime}} & \GaussIXCoordinate{-0}{31}{24}{311}{^{0}}{^{\prime}}{^{\prime\prime}} \\
\hspace*{.6em}Hohehagen & \GaussIXCoordinate{51}{28}{31}{234}{}{}{} & \GaussIXCoordinate{+0}{10}{45}{143}{}{}{} \\
\hspace*{.6em}Sternwarte in Göttingen & \GaussIXCoordinate{51}{31}{48}{028}{}{}{} & \makebox[\linewidth][c]{\(0\)} \\
\hspace*{.6em}Meridianzeichen & \GaussIXCoordinate{51}{34}{30}{309}{}{}{} & \GaussIXCoordinate{-0}{0}{0}{007}{}{}{} \\
\hspace*{.6em}Brocken & \GaussIXCoordinate{51}{48}{1}{849}{}{}{} & \GaussIXCoordinate{-0}{40}{23}{071}{}{}{} \\
\hspace*{.6em}Hils & \GaussIXCoordinate{51}{53}{53}{000}{}{}{} & \GaussIXCoordinate{+0}{6}{41}{152}{}{}{} \\
\hspace*{.6em}Lichtenberg & \GaussIXCoordinate{52}{7}{22}{020}{}{}{} & \GaussIXCoordinate{-0}{20}{33}{348}{}{}{} \\
\hspace*{.6em}Deister & \GaussIXCoordinate{52}{14}{5}{778}{}{}{} & \GaussIXCoordinate{+0}{20}{35}{702}{}{}{} \\
\hspace*{.6em}Garssen & \GaussIXCoordinate{52}{39}{40}{397}{}{}{} & \GaussIXCoordinate{-0}{12}{19}{154}{}{}{} \\
\hspace*{.6em}Scharnhorst & \GaussIXCoordinate{52}{43}{43}{000}{}{}{} & \GaussIXCoordinate{-0}{19}{1}{620}{}{}{} \\
\hspace*{.6em}Breithorn & \GaussIXCoordinate{52}{49}{45}{985}{}{}{} & \GaussIXCoordinate{-0}{19}{11}{230}{}{}{} \\
\hspace*{.6em}Falkenberg & \GaussIXCoordinate{52}{50}{52}{481}{}{}{} & \GaussIXCoordinate{+0}{4}{34}{858}{}{}{} \\
\hspace*{.6em}Hauselberg & \GaussIXCoordinate{52}{51}{36}{513}{}{}{} & \GaussIXCoordinate{-0}{14}{28}{226}{}{}{} \\
\hspace*{.6em}Elmhorst & \GaussIXCoordinate{52}{59}{42}{886}{}{}{} & \GaussIXCoordinate{+0}{18}{24}{543}{}{}{} \\
\hspace*{.6em}Steinberg & \GaussIXCoordinate{52}{59}{54}{987}{}{}{} & \GaussIXCoordinate{+0}{40}{7}{347}{}{}{} \\
\hspace*{.6em}Bottel & \GaussIXCoordinate{53}{2}{22}{919}{}{}{} & \GaussIXCoordinate{+0}{39}{22}{916}{}{}{} \\
\hspace*{.6em}Wulfsode & \GaussIXCoordinate{53}{4}{15}{113}{}{}{} & \GaussIXCoordinate{-0}{17}{48}{837}{}{}{} \\
\hspace*{.6em}Bremen, Ansgar.-Thurm & \GaussIXCoordinate{53}{4}{48}{867}{}{}{} & \GaussIXCoordinate{-1}{8}{22}{781}{}{}{} \\
\multicolumn{1}{@{\vrule width .8pt}c|}{\rule{0pt}{.45\baselineskip}} &
& \\
\end{tabular}\par
}

\par\smallskip\noindent\hfill{\footnotesize 54\textsuperscript{*}}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 428}\hfill{\small\textbf{NACHLASS. ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\null\par\medskip
\begin{center}
\begingroup\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|rrr|rrrr|}
\hline
\multicolumn{1}{|c|}{Dreieckspunkt}&\multicolumn{3}{c|}{Breite}&\multicolumn{4}{c|}{Länge v. Gött. Merid.}\\\hline
Timpenberg&$53^\circ$&$7'$&$22''{,}103$&$-$&$0^\circ$&$19'$&$35''{,}387$\\
Nindorf&53&8&56,063&$-$&0&20&32,170\\
Bullerberg&53&9&47,220&$+$&0&31&45,928\\
Wilsede&53&10&9,647&$+$&0&0&11,329\\
Lüneburg, Mich.-Thurm&53&15&4,641&$-$&0&27&29,462\\
Brüttendorf&53&15&57,245&$+$&0&40&42,934\\
Garlste&53&15&58,486&$+$&1&13&37,091\\
Zeven&53&17&55,135&$+$&0&39&43,446\\
Litberg&53&23&20,206&$+$&0&19&45,061\\
Varel&53&23&56,979&$+$&1&48&24,812\\
Brillit&53&24&47,035&$+$&0&57&0,384\\
Hamburg, Mich.-Thurm&53&33&0,900&$-$&0&2&8,755\\
Bremerlehe&53&34&7,239&$+$&1&21&2,134\\
Jever&53&34&26,427&$+$&2&2&26,615\\
Langwarden&53&36&20,450&$+$&1&38&7,093\\
\end{tabular}\endgroup
\end{center}
\par\noindent\hspace*{\parindent}Die Angabe für die Göttinger Sternwarte bezieht sich auf den Theodolithenplatz, der im Meridian des Centrums der Axe des \textsc{Reichenbach}schen Meridiankreises, aber 5,507 m nördlicher liegt.

\par\noindent\hspace*{\parindent}Die Breite der Axe des Meridiankreises ist in Folge der in meiner »Bestimmung des Breitenunterschiedes u. s. w.« angeführten Beobachtungen $=51^\circ31'47''{,}85$ angenommen. Im Frühjahr 1828 habe ich neue noch zahlreichere Beobachtungen angestellt, deren Definitivberechnung erst nach genauester Bestimmung der Theilungsfehler derjenigen bestimmten Theilstriche, auf welche die Beobachtungen sich bezogen haben, geschehen kann, obwohl sich schon voraussehen lässt, dass dieselbe höchstens ein paar Zehntheile einer Secunde von obigem Resultat abweichen wird.

\par\noindent\hspace*{\parindent}Bei Berechnung obiger Breiten und Längen sind noch \textsc{Walbecks} Dimensionen der Erde zum Grunde gelegt.
\begin{center}\rule{2.6cm}{0.4pt}\end{center}

\par\clearpage
\noindent\null\hfill{\small\textbf{BEMERKUNGEN. ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 429}\par\medskip
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
\par\noindent\hspace*{\parindent}Der Plan zu dem von \textsc{Gauss} beabsichtigten Werk über die trigonometrischen Messungen in Hannover befindet sich auf einem kleinen Blättchen; die Einleitung und der unvollendete erste Abschnitt dieses Werkes ist 2 Blättern entnommen, die in Buchform zusammen gelegt waren. Es ist nicht ersichtlich, wann \textsc{Gauss} mit ihrer Ausarbeitung begonnen hat; nach der Bemerkung über die kurhessischen Messungen, S. 403 oben, muss sie jedoch vor 1835 erfolgt sein (da in diesem Jahre die Arbeiten für die kurhessische Triangulation, die seit dem Frühjahr 1824 eingestellt waren, wieder aufgenommen wurden. \textsc{Gerling}, Beiträge zur Geographie Kurhessens etc. S. V und VIII). Von den Berichten an das hannoversche Cabinetsministerium sind die beiden ersten aus den Jahren 1820 und 1821 über die nothwendigen Instrumente und über Vorarbeiten für die Gradmessung bereits (im Auszuge) in Band IV, S. 485/486 und S. 487/489 abgedruckt. Im Ganzen sind im Gauss-Archiv gegen 40 meistens sehr umfangreiche und ausführliche Berichte über den Fortgang der Triangulirungsarbeiten, zum Theil mit Übersichtskarten, vorhanden. Aus einigen von ihnen sind unter [2] Auszüge mitgetheilt, die sich auf den allgemeinen Theil der Triangulation beziehen. Auch die Originalacten des amtlichen Schriftwechsels zur Gradmessung und zur Landesvermessung befinden sich im Gauss-Archiv; mit Einschluss der Arbeitsberichte rühren etwa 90 Schriftstücke von \textsc{Gauss}' Hand her.

\par\noindent\hspace*{\parindent}Im Jahre 1816 hatte \textsc{Schumacher} vom König \textsc{Friedrich} VI. von Dänemark den Auftrag erhalten, eine Gradmessung, im Meridian von Skagen bis Lauenburg und im Parallel von Copenhagen bis zur Westküste Jütlands, auszuführen. Der zu messende Meridianbogen erstreckte sich über $4\frac12^\circ$. Diesen Bogen durch Hannover fortzusetzen, wodurch seine Länge $6\frac12^\circ$ umfassen würde, brachte \textsc{Schumacher} sofort bei \textsc{Gauss} in Anregung. \textsc{Gauss}, der sich zwar in hohem Maasse für die »herrliche grosse Unternehmung« interessirte, glaubte aber bei der hannoverschen Regierung noch keine entsprechenden Wünsche äussern zu dürfen (vergl. S. 345), wohl weil der Bau seiner Sternwarte erst kurz vorher vollendet war und ihre Ausstattung noch Ausgaben erforderlich machte. Da war es \textsc{Schumacher}, der sich im Juli 1817 persönlich an den Minister \textsc{von Arnswaldt} in Hannover wandte und den Erfolg hatte, dass \textsc{Gauss} zunächst zu einem »Memoire« über die Fortsetzung der dänischen Breitengradmessung durch Hannover aufgefordert wurde. Als \textsc{Schumacher} 1818 seine südlichsten Dreiecke maass, ersuchte er \textsc{Gauss}, in Lüneburg, dessen Michaelisthurm von den dänischen Dreieckspunkten Hamburg (Michaelisthurm), Hohenhorn und Lauenburg aus sichtbar war, Anschlussmessungen vorzunehmen. \textsc{Gauss} trug jedoch Bedenken, die Erlaubniss dazu von seiner Regierung einzuholen, weil über die Gradmessung in Hannover noch nichts beschlossen war. In einem Briefe an \textsc{Schumacher} vom 12. August 1818 sagt er:

\par\noindent\hspace*{\parindent}»Schon im vorigen Herbst, gleich nachdem ich Ihre Notizen erhalten, habe ich ein Memoire über Ihre Gradmessung abgefasst und die mannigfaltigen Vortheile, die eine künftige Fortsetzung derselben durch das Hannoversche haben würde, nach Möglichkeit ins Licht gestellt, so dass ich nun gar nichts weiter hinzu zu setzen wüsste. Ich habe dieses Memoire eingesandt, aber bis dato ist darauf noch nichts weiter erfolgt. Unter allen schweren Künsten ist die Kunst des Sollicitirens diejenige, wozu ich --- freilich zu meinem grossen Nachtheil --- am wenigsten Talent habe, noch passe. Und daher kann ich unter den obwaltenden Umständen nicht wohl schriftlich auf den Gegenstand quaestionis zurückkommen.«

\par\noindent\hspace*{\parindent}Wiederum wandte sich \textsc{Schumacher} an den Minister \textsc{von Arnswaldt}, und \textsc{Gauss} bekam den Auftrag, die zur Verbindung der hannoverschen und dänischen Triangulation nöthigen Messungen in Lüneburg vorzunehmen (vergl. S. 347 oben). Diese sind von \textsc{Gauss}, gemeinsam mit \textsc{Schumacher}, in der ersten Hälfte des Octobers 1818 ausgeführt worden. Hiebei erhielt er auch durch ein von der Sonne beleuchtetes Fenster des Michaelisthurms in Hamburg, das ihm beim Beobachten lästig fiel, die erste Anregung zu der im Herbst 1820 gemachten Erfindung des Heliotrops.

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 430}\hfill\textbf{BEMERKUNGEN.}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}Noch immer aber erfolgte keine Entscheidung über die Ausführung einer hannoverschen Triangulation. In einem Briefe an \textsc{Schumacher} vom 25. November 1818 sagt \textsc{Gauss}:

\par\noindent\hspace*{\parindent}»Den Bericht über meine Reise [nach Lüneburg] habe ich bereits vor längerer Zeit nach Hannover abgeschickt, darin auch die Nothwendigkeit einer zeitigen Bestellung eines grössern Theodolithen vorgestellt, bisher aber noch keine Antwort erhalten. Mehr urgiren kann ich und \textls[120]{mag} ich nicht, denn überhaupt kann ich nur dann ein Geschäft, was mir Freude macht, erwarten, wenn man \textls[120]{gern} darauf entrirt. Im entgegengesetzten Falle, und wenn allerlei beengende Rücksichten stattfinden müssten, würde ich keine Freude daran haben. Ich werde also den Erfolg ruhig abwarten.«

\par\noindent\hspace*{\parindent}\textsc{Schumacher} benutzte nun den Aufenthalt in England im April 1819, von wo er den bei der englischen Triangulation benutzten \textsc{Ramsden}schen Zenithsector, der ihm zu seinen astronomischen Messungen geliehen war, abholen wollte, um in London maassgebende Persönlichkeiten, wie Sir \textsc{Joseph Banks}, für die hannoversche Gradmessung zu gewinnen. Er veranlasste weiter den dänischen Gesandten, bei dem Grafen \textsc{Münster}, dem Minister für die hannoverschen Angelegenheiten in London, in dieser Sache Schritte zu thun. Auf \textsc{Schumachers} Anregung richtete darauf \textsc{Gauss} zwei Berichte an den Grafen \textsc{Münster} und an \textsc{v. Arnswaldt}. Beide sind abgedruckt in Band IV, der erstere S. 482/483, der letztere S. 484/485. Der Vermittelung \textsc{Schumachers}, der von neuem im Juni 1819 bei \textsc{v. Arnswaldt} in Hannover vorstellig wurde, war es ferner zu danken, dass \textsc{Gauss} Ende Juni und Anfangs Juli 1819 an den Beobachtungen mit dem Zenithsector in Lauenburg theilnehmen konnte. Im folgenden Jahr wünschte \textsc{Gauss} der Grundlinienmessung in Holstein beizuwohnen; am 18. Januar 1820 schrieb er an \textsc{Schumacher}: »Grosse Freude würde es mir machen, wenn es möglich zu machen wäre, dass ich in diesem Jahre nochmals einige Wochen in Ihrer Gesellschaft und bei Ihren Arbeiten zubringen könnte. Allein theils würde es dabei auf die Zeit ankommen, wann Sie sich wieder in jenen Gegenden befinden werden, theils gestehe ich, dass ich das Gefühl einer Besorgniss habe, mich lästig zu machen, wenn ich zum dritten Male in Hannover auf eine Reise antrage, die nur in einiger Verbindung mit einer \textls[120]{möglichen}, aber vielleicht noch weit entfernten Operation in unserm Königreiche zu stehen scheinen muss.«\enspace .\ .\ .\ .\enspace In demselben Briefe heisst es weiter in Bezug darauf, dass \textsc{Gauss} von \textsc{Schumacher} um eine Besprechung der dänischen Gradmessung gebeten war:

\par\noindent\hspace*{\parindent}»Theilen Sie mir gefälligst die (wenn auch nur erst provisorischen) \textls[120]{Resultate} der Sector-Beobachtungen mit, die Sie im Januar und Februar dieses Jahres in Copenhagen machen, und zwar hauptsächlich von solchen, zu denen ich hier noch correspondirende machen kann, entweder mit dem \textsc{Reichenbach}schen Kreise, oder wenn sich die Ankunft der neuen Hemmungsarme noch bis in den Februar hinein, wider Erwarten, verzögern sollte, vorerst mit dem \textsc{Repsold}schen. Ich werde dann diese Resultate in unsern Gelehrten Anzeigen bekannt machen und dabei Gelegenheit nehmen, eine Nachricht von Ihrer Gradmessung überhaupt, in dem Sinn wie es sich gebührt, zu geben, wozu ich aber aus dem obigen Grunde Sie ersuchen muss, mir eine concentrirte Andeutung der Hauptmomente zu schicken, um so mehr, da es auch könnte, dass Sie dieses oder jenes Umstandes für jetzt noch nicht erwähnt wünschten. Auf ein paar Wochen früher oder später wird es ja wohl nicht dabei ankommen. Dass das ganze auf eine möglichst \textls[120]{ungesuchte} Art hervortrete, ist auch \textls[120]{mir} deshalb wichtig, weil ich um alles nicht den Schein haben möchte, als wollte ich dadurch verblümter Weise unserm Gouvernement die Sache wieder in Erinnerung bringen. Denn so sehr ich bereitwillig bin, die Fortsetzung der Dreiecke bis Göttingen etc. auszuführen, wenn dazu die nöthigen Mittel auf eine angemessene Art gegeben werden, so ist dies doch durchaus nicht mein eigenes, sondern nur das wissenschaftliche Interesse. Persönlich sehe ich es vielmehr als ein Opfer an, was ich jedoch unter obiger Voraussetzung recht gern bringe.«

\par\noindent\hspace*{\parindent}Auf \textsc{Schumachers} Betreiben erhielt das dänische Ministerium der auswärtigen Angelegenheiten von seinem Könige den Auftrag, von der hannoverschen Regierung \textsc{Gauss}' Gegenwart bei der Braaker Basis-\par

\clearpage
\noindent\null\hfill\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 431}\par\medskip
\noindent messung zu erbitten. Über die Theilnahme an derselben (siehe auch Band IV, S. 486/487), die einschliesslich der Reise vom 12. September bis 25. October 1820 währte, ist ein Bericht vom 1. November 1820 an das Cabinetsministerium vorhanden, in dem es heisst:

\par\noindent\hspace*{\parindent}»Während meines Aufenthalts in Holstein habe ich gemeinschaftlich mit dem Professor \textsc{Schumacher} die verabredeten Beobachtungen, Messungen und Versuche angestellt, dann ferner einem Theile der Basismessung beigewohnt, endlich auch alle auf die diesseitige Fortsetzung der Gradmessung Bezug habenden Verabredungen und Vorkehrungen getroffen.\enspace .\ .\ .\ .\enspace Der von \textsc{Repsold} in Hamburg angefertigte Apparat zu dieser Basismessung übertrifft an Genauigkeit, Solidität und Zweckmässigkeit alle andern bei ähnlichen Gelegenheiten gebrauchten.«

\par\noindent\hspace*{\parindent}Am 9. Mai 1820 erging endlich die Cabinetsordre \textsc{Georgs} IV., Königs von Grossbritannien etc. und Hannover an das Ministerium, die \textsc{Gauss} mit »der Fortsetzung der dänischen Gradmessung« durch Hannover betraute (vergl. S. 347); die Mittheilung des Ministeriums darüber an \textsc{Gauss} erfolgte unterm 30. Juni 1820 (vergl. S. 418). Die Messungen für die Gradmessung wurden von \textsc{Gauss} während der Jahre 1821, 1822 und 1823 ausgeführt.

\par\noindent\hspace*{\parindent}Der dänisch-hannoversche Meridianbogen war nach Süden zu einer grossen Ausdehnung fähig; er konnte bis zur Insel Elba fortgeführt werden und sich über etwa $16^\circ$ erstrecken (vergl. S. 402). Durch die Punkte Brocken und Inselsberg hing die hannoversche Gradmessung mit den Dreiecken des preussischen Generalstabes zusammen, an die Seite Hohehagen-Inselsberg grenzten die kurhessischen Dreiecke, deren Messung 1822 \textsc{Gerling} übertragen worden war. Südlich davon in Hessen-Darmstadt, Württemberg, Bayern und Österreich waren die geodätischen Operationen theils im Gange, theils in Aussicht genommen. Getrennt von diesem Dreieckssystem war der grosse englisch-französische Bogen im Meridian von Paris vorhanden, der weiter an der Ostküste Spaniens bis zur Insel Formentera ging (vergl. S. 419). Im Norden schlossen sich an den französischen Bogen die 1801--1811 vom Generallieutenant \textsc{von Krayenhoff} in Belgien, den Niederlanden, Ostfriesland und Oldenburg gemessenen Dreiecke (Précis historique des opérations géodésiques et astronomiques, faites en Hollande etc. La Haye 1815). Das \textsc{Krayenhoff}sche Dreiecksnetz hing nun zwar in seinem südöstlichen Theile zwischen Nederweert und Nimwegen mit dem \textsc{Tranchot}schen und dieses in der Seite Nürburg-Fleckert mit der \textsc{Müffling}schen Dreieckskette »von Berlin nach dem Rhein« zusammen, doch war über die letztern beiden nichts veröffentlicht (vergl. S. 365) und ist auch später nichts veröffentlicht worden; zudem sollten die \textsc{Tranchot}schen Dreiecke nur als Unterlage für eine Karte dienen. Die so hergestellte Querverbindung der beiden grossen Dreieckssysteme konnte daher nicht als genügend angesehen werden. In einem Promemoria an den Bremer Senat, das von diesem an die hannoversche Regierung weiter gegeben wurde, schlug nun \textsc{Olbers} gegen Ende des Jahrs 1823, wohl im Einverständniss mit \textsc{Gauss}, vor, den dänisch-hannoverschen Bogen, von den Seiten Hamburg-Wilsede und Wilsede-Falkenberg aus über Bremen und Oldenburg mit der \textsc{Krayenhoff}schen Seite Varel-Jever und dadurch mit der englisch-französischen Gradmessung zu verbinden. In längerer Ausführung vom 7. Januar 1824, die ebenso wie das Promemoria von \textsc{Olbers} im Gauss-Archiv vorhanden ist, erklärte \textsc{Gauss} seine Zustimmung zu der Fortsetzung der Gradmessung nach Jever, deren Ausführung dann durch ein Rescript des Grafen \textsc{Münster} vom 15. Februar 1824 angeordnet und am 8. März desselben Jahres durch das Cabinetsministerium ihm übertragen wurde (vergl. S. 419). Man hätte den Anschluss auch südlicher an die \textsc{Krayenhoff}sche Seite Bentheim-Kirchhesepe ausführen können; aber obgleich der nördlichere Weg, zwar kürzer als der südlichere, grössere Terrainschwierigkeiten als dieser bot, zog \textsc{Gauss} dennoch den nördlichern vor, weil sich auf demselben die Dreiecke mit der Nordsee in Verbindung bringen liessen, und dadurch die relativen Höhen seiner Dreieckspunkte in absolute über der Meeresfläche verwandelt werden konnten (vergl. S. 419). Als weitere Begründung einer Fortsetzung der Gradmessung nach Varel-Jever gibt \textsc{Gauss} in dem
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 432}\hfill\textbf{BEMERKUNGEN.}\hfill\null\par\medskip
\noindent erwähnten Bericht vom 7. Januar 1824 noch folgendes an: »Insofern eine solche Verbindung, querüber von Ost nach West geführt, grösstentheils über hannoversches Gebiet geht, ist der Vortheil, welchen die Geographie des Königreichs dadurch erhalten würde, ebenso klar. Es ist jetzt allgemein anerkannt, dass eine genaue Landesvermessung ohne eine gehörige Triangulirung unmöglich ist. Blosse Detailmessungen lassen sich niemals mit Sicherheit zu einem unverzerrten Ganzen verbinden. Allein auch abgesehen von der ohne Vergleich grössern Genauigkeit, gewinnt eine Detailaufnahme, wenn sie auf eine vorgängige gute Triangulirung gestützt wird, in ihrem ganzen Plan und Gang eine solche Leichtigkeit, Einfachheit, Sicherheit und Controllirbarkeit in jedem einzelnen Theile, dass die Hälfte der Zeit und Kosten erspart wird. Die Gradmessungsdreiecke umspannen bereits einen sehr bedeutenden Theil des Königreichs, querüber geführte Verbindungs-Dreiecke würden den umspannten Raum beinahe verdoppeln.«

\par\noindent\hspace*{\parindent}Die Beobachtungen für die Fortsetzung der Gradmessung nach Jever fanden 1824 und 1825 statt.

\par\noindent\hspace*{\parindent}Durch die Seite Varel-Jever war der Anschluss an die \textsc{Krayenhoff}schen Dreiecke hergestellt. Der nördliche Theil derselben erwies sich jedoch, wie eine directe Prüfung durch Nachmessung von Winkeln in Jever zeigte und wie auch eine von \textsc{Gauss} vorgenommene Ausgleichung, Suppl. theor. comb. Art. 23, bestätigte (vergl. die Briefe an \textsc{Bessel} vom 12. März und 20. November 1826, S. 360/362, an \textsc{Olbers} vom 4. Juli 1824, S. 370, und vom 14. Mai 1826, S. 321/322, und an \textsc{Gerling} vom 12. September und 14. November 1838, S. 391 und S. 393), als sehr ungenau. Damit war aber auch dieser Verbindung der beiden grossen Meridianbogen nur ein geringer Werth beizumessen. Auf der Rückreise von den Messungen, Ende Juli 1825, berieth sich deshalb \textsc{Gauss} (nach seinem Berichte vom 11. März 1827 über die trigonometrischen Arbeiten im Jahre 1825) in Bremen mit \textsc{Olbers}, wie dem abzuhelfen sei. \textsc{Olbers} schlug vor, da die südlichen \textsc{Krayenhoff}schen Dreiecke eine grössere Genauigkeit als die nördlichern besassen (vergl. S. 361), »eine neue Reihe von Dreiecken anzufangen, die von Bremen aus südwestlich laufend durch das Osnabrücksche sich zögen und bei Bentheim eine neue Verbindung mit den \textsc{Krayenhoff}schen Dreiecken bewirken würden; er fügte die Versicherung hinzu, dass der bremische Senat aus Interesse für wissenschaftliche Unternehmungen, die Beihülfe des Gehülfen \textsc{Klüver} [der bereits im vorhergehenden Jahre \textsc{Gauss} zur Unterstützung bei den Messungen von der Stadt Bremen beigegeben war] während der noch übrigen Zeit des Jahres dazu gern bewilligen würde«. \textsc{Gauss} trug jedoch Bedenken auf diesen Vorschlag einzugehen, der »eine Überschreitung seines Auftrages gewesen wäre«, und da ausserdem »das Terrain von Bremen bis Bentheim ihm ganz unbekannt war«. Diese Verbindung von der Seite Bremen-Steinberg bis zur Seite Kirchhesepe-Bentheim ist dann später, im Jahre 1829, von seinem Sohne, dem Lieutenant \textsc{Joseph Gauss} ausgeführt worden (vergl. den Brief an \textsc{Bessel} vom 9. April 1830, S. 363, sowie auch S. 422), allerdings mit geringerer Genauigkeit (vergl. S. 342). Das noch bestehende Project (nach dem Arbeitsbericht für 1824), in Gemeinschaft mit \textsc{Schumacher} über Wangeroog, Neuwerk und einen dänischen Dreieckspunkt an der schleswig-holsteinschen Küste die Insel Helgoland, deren Längenunterschied mit Greenwich, Altona und Bremen 1824 chronometrisch bestimmt worden war (vergl. Band VI, S. 455/459), an die Triangulation anzuschliessen, ist nicht mehr zur Ausführung gekommen, ebenso wenig wie eine geplante neue Verbindung der dänischen und hannoverschen Gradmessung über die Seite Litberg-Hamburg.

\par\noindent\hspace*{\parindent}Im Frühjahr 1827 wurde von \textsc{Gauss} der Breitenunterschied zwischen Göttingen und Altona mit dem auch ihm von der englischen Regierung geliehenen \textsc{Ramsden}schen Zenithsector beobachtet, wobei ihn der dänische Ingenieur-Lieutenant \textsc{v. Nehus} unterstützte. Gelegentlich der Zurückbringung des Zenithsectors nach England durch den Hauptmann \textsc{Müller}, richtete dieser am 3. October 1827 ein Promemoria an den Grafen \textsc{Münster}, in dem er die Erweiterung der Triangulation über das ganze Königreich Hannover vorschlug und zugleich mittheilte, dass \textsc{Gauss} bereit sei, falls es sein Gesundheitszustand gestattete, die Leitung der Arbeiten zu übernehmen; hierzu hatte \textsc{Gauss} sich auch schon früher in einem Schreiben an \textsc{Münster} (nach dem Briefe an \textsc{Olbers} vom 2. April 1826, S. 376) erboten. Am 8. November wurde \textsc{Gauss} darauf vom

\par\clearpage
\noindent\null\hfill\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 433}\par\medskip
\noindent Ministerium aufgefordert, dahin gehende Vorschläge zu machen. Auf Grund seines S. 413/416 im Auszuge gegebenen Berichts wurde durch Cabinetsordre des Königs \textsc{Georg} IV. vom 25. März 1828 an das Ministerium befohlen, »die Triangulirung fortzusetzen und zu vervollständigen, um solche zu Vervollkommnung der Landesgeographie und zu Verfertigung genauer Karten zu benutzen«; der Auftrag, die Landesvermessung zu leiten, wurde \textsc{Gauss} vom Ministerium durch Rescript vom 14. April 1828 übermittelt.

\par\noindent\hspace*{\parindent}Die Entstehung des S. 418/425 mitgetheilten historischen Berichts ist wohl auf die Trennung Englands und Hannovers im Jahre 1837 zurück zu führen.
\par\bigskip
\par\noindent\hspace*{\parindent}Nach den Beobachtungsbüchern vertheilen sich die von \textsc{Gauss} selbst ausgeführten Messungen auf die einzelnen Stationen der Zeit nach wie folgt.

\par\noindent\hspace*{\parindent}1821 ist beobachtet worden: auf der Göttinger Sternwarte vom 24. Juni bis 13. Juli, auf dem nördlichen Meridianzeichen vom 13. bis 17. Juli, auf Hohehagen vom 19. bis 29. Juli, auf dem Hils vom 7. bis 27. August und auf dem Brocken vom 2. bis 23. September.

\par\noindent\hspace*{\parindent}1822 wurde gemessen: in Lichtenberg vom 18. Juni bis 4. Juli, auf dem Deister vom 6. bis 16. Juli, in Garssen vom 18. Juli bis 3. August, in Falkenberg vom 5. August bis 6. September, in Hauselberg vom 7. bis 12. September, in Breithorn vom 13. bis 16. September, in Wulfsode vom 18. bis 21. und am 23. und 24. September, in Timpenberg am 22. September, in Wilsede vom 26. September bis 7. October und in Scharnhorst (Eschede) vom 10. bis 13. October.

\par\noindent\hspace*{\parindent}1823 fanden die Beobachtungen statt: in Timpenberg vom 30. Mai bis 2. Juni, in Nindorf vom 3. bis 10. Juni, in Lüneburg vom 11. bis 24. Juni und in Hamburg vom 27. Juni bis 11. Juli. Einige Messungen wurden am 13. Juli in Blankenese (wohl weil \textsc{Gauss} nach einem Brief an \textsc{Schumacher} vom 20. Juli 1823 daran dachte, sein »Triangelsystem ganz von der unbequemen und unsichern Station Michaelis in Hamburg zu isoliren«), am 14. Juli in Altona und am 19. Juli auf dem Ägydiusthurm in Hannover angestellt. Ferner wurde noch vom 22. August bis 3. September auf der Göttinger Sternwarte, vom 13. bis 27. September auf dem Brocken und vom 5. bis 16. October auf dem Hohehagen beobachtet.

\par\noindent\hspace*{\parindent}Die Messungen des Jahres 1824 fanden statt: in Falkenberg vom 21. bis 23. Mai, in Elmhorst vom 24. Mai bis 5. Juni, in Bullerberg vom 7. bis 18. Juni, in Bottel (Everser Feld) vom 19. bis 24. Juni, in Brüttendorf vom 28. Juni bis 10. Juli, in Bremen vom 13. Juli bis 20. August, in Garlste (Langeberg) vom 23. bis 25. August, in Brillit vom 27. bis 29. August, in Zeven vom 30. August bis 15. September, in Steinberg vom 17. bis 24. September, in Bottel am 25. September, in Litberg vom 26. September bis 3. October und in Wilsede vom 5. bis 24. October.

\par\noindent\hspace*{\parindent}1825 hat \textsc{Gauss} beobachtet: in Brüttendorf am 25. April, in Zeven vom 28. April bis 10. Mai, in Bremen vom 12. bis 22. Mai, in Garlste vom 28. Mai bis 5. Juni, in Bremerlehe vom 7. bis 13. Juni, in Varel vom 15. bis 26. Juni, in Langwarden vom 27. Juni bis 12. Juli, in Jever vom 14. bis 19. Juli, in Brillit vom 25. Juli bis 2. August und in Zeven am 4. und 5. August.

\par\noindent\hspace*{\parindent}Die vorstehende Übersicht gibt nicht die Dauer des Aufenthalts auf den Stationen, sondern nur die der Beobachtungen an.

\par\noindent\hspace*{\parindent}Auf dem Inselsberge erfolgten die Messungen 1821 durch \textsc{Encke}, 1823 durch \textsc{Gerling}.

\par\noindent\hspace*{\parindent}An den Feldarbeiten für die hannoversche Landesvermessung, die von 1828 bis 1844 währten, hat \textsc{Gauss} persönlich nicht theilgenommen; nur einmal, am 7. September 1828, ist von ihm auf der Station Hohehagen beobachtet worden. Die Messungen sind von den Gehülfen bei der Gradmessung: dem Hauptmann (späterm Major) \textsc{Müller}, dem Lieutenant (späterm Hauptmann) \textsc{Hartmann} und dem Lieutenant (späterm Baurath) \textsc{Joseph Gauss} ausgeführt worden; doch waren diese nicht dauernd zu diesem Geschäft, sondern nur während einiger Sommermonate, so weit sie in ihrer militärischen Thätigkeit entbehrlich waren, abcommandirt. \textsc{Hartmann} starb bereits 1834, \textsc{Müller} 1843. Die Bearbeitung der Beobachtungen
\par\medskip\noindent\makebox[0pt][l]{IX.}\makebox[.86\linewidth][r]{55}\par

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 434}\hfill\textbf{BEMERKUNGEN. ZUR HANNOVERSCHEN TRIANGULATION.}\hfill\null\par\medskip
\noindent war, wie auch bereits auf S. 241 mitgetheilt ist, von \textsc{Gauss} allein übernommen worden, nur 2 Monate des Winters 1830/1831 unterstützte ihn dabei sein Sohn \textsc{Joseph}. Die rechnerische Bearbeitung ist erst im Jahre 1848 abgeschlossen worden. Am 15. März 1848 sandte \textsc{Gauss} an das Ministerium des Innern 35 Hefte, die Stationsbeobachtungen, zum Theil in Abschrift, enthaltend, 6 Hefte mit Stationsabrissen und 1 Heft, welches das allgemeine Coordinatenverzeichniss enthielt. Diese Hefte befinden sich jetzt im Gauss-Archiv. Das Begleitschreiben dazu ist im Auszuge in Band IV, S. 481 abgedruckt.

\par\noindent\hspace*{\parindent}Dieser Sendung war auf einem einzelnen Blatte das unter [3] mitgetheilte Verzeichniss der geographischen Positionen der Hauptdreieckspunkte beigegeben. Wie aus einem Beobachtungs- und Rechnungshefte zur Gradmessung ersichtlich ist, hat die Übertragung der Breite und Länge von Punkt zu Punkt nach den Formeln auf S. 80/81 stattgefunden.

\par\noindent\hspace*{\parindent}Die Zahl der durch die Gradmessung und die Landesvermessung und zum Theil durch Zuziehung von Messungen in den Nachbarstaaten festgelegten Punkte beträgt 2578, deren ebene rechtwinklige Coordinaten im allgemeinen Coordinatenverzeichniss mitgetheilt sind. Dazu kommen aus den partiellen Coordinatenverzeichnissen noch die Doppelbestimmungen von 411 dieser Punkte. Siehe Band IV, S. 415/449. Von \textsc{Gauss} selbst sind über 500 Punkte bestimmt worden (vergl. S. 414).
\par\bigskip
\par\noindent\hspace*{\parindent}Es sei auch noch erwähnt, dass 1803 \textsc{Gauss} aus eigenem Antrieb an eine Aufnahme des Herzogthums Braunschweig gedacht und zu diesem Zwecke Winkelmessungen ausgeführt hatte. An \textsc{Olbers} schrieb er am 8. April 1803:

\par\noindent\hspace*{\parindent}.\ .\ .\ .\enspace »Ich habe den Plan, einst das ganze Land mit einem Dreiecksnetz zu beziehen, wozu meine jetzigen Messungen nur eine Vorübung sind.«\enspace .\ .\ .\ .

\par\noindent\hspace*{\parindent}In demselben Jahre betheiligte er sich auch an Beobachtungen von Pulversignalen zu Längenbestimmungen und an Breitenbestimmungen für die von \textsc{v. Zach} geleitete trigonometrische und astronomische Aufnahme von Thüringen (Monatliche Correspondenz, X. Band, S. 302). Für die Vermessung von Westphalen, die kurz vorher unter dem preussischen Generalmajor \textsc{von Lecoq} stattgefunden hatte, hat er Berechnungen astronomischer Bestimmungen geliefert. In dem Aufsatze \textsc{Lecoqs}: Über die trigonometrische Aufnahme in Westphalen (Monatliche Correspondenz, VIII. Band, S. 139) heisst es: »Im astronomischen Theile ist mir der Dr. \textsc{Gauss} von grossem Nutzen gewesen, seine Ausrechnungen und Briefe haben zu meinem Unterricht viel beigetragen.«
\par\bigskip
\par\noindent\hspace*{\parindent}Für die nebenstehende Übersichtskarte der hannoverschen Hauptdreiecke diente eine Karte des \textsc{Papen}schen topographischen Atlasses des Königreichs Hannover und Herzogthums Braunschweig als Vorlage. Auf der Rückseite dieser Karte. die von \textsc{Gauss} der letzten Sendung vom 15. März 1848 zugefügt war, ist von ihm bemerkt worden: »Bei der Illumination ist durch ein Versehen die Dreiecksseite vom Hohehagen zum Köterberg als dem Hauptsystem VI angehörig bezeichnet, welche Verbindung aber nur in der preussischen Catastervermessung effectuirt ist. Es hätte anstatt dessen die Seite Köterberg-Hils als südliche Begrenzung des Systems VI illuminirt sein sollen. Mit Ausnahme dieses geringfügigen Umstandes finde ich in dieser zweckmässig angeordneten Übersichtskarte eine treue Darstellung der Hauptdreiecke und ihrer Verbindungen mit den Messungen in den Nachbarstaaten.« Das Original der Dreieckskarte ist vom Lieutenant J. \textsc{Gauss} entworfen. Der angegebene Fehler ist in der nebenstehenden Übersichtskarte berichtigt worden. Es wurde ferner die fehlende Seite Brüttendorf-Litberg in dieselbe eingetragen und die Seite Steinberg-Bottel, die in der Vorlage als einseitig beobachtet gezeichnet war, ganz ausgezogen. Im Original war ausserdem irrthümlich, wie aus einem \textsc{Gauss}schen Bericht nebst Karte von 1843 ersichtlich ist, das \textsc{Krayenhoff}sche Viereck Emden-Pilsum-Hage-Aurich als zum ostfriesischen Netze gehörig gezeichnet worden; auch fehlten in letzterm die Seiten Hage-Baltrum und Langeoog-Esens.\hfill\textsc{Krüger}.
\begin{center}\rule{2.6cm}{0.4pt}\end{center}
\par\endgroup

\clearpage
\begingroup
\edef\HannoverPageWidth{\the\pdfpagewidth}
\edef\HannoverPageHeight{\the\pdfpageheight}
\newgeometry{layoutwidth=420mm,layoutheight=594mm,margin=20mm}
\pdfpagewidth=420mm\relax
\pdfpageheight=594mm\relax
\begin{landscape}
\thispagestyle{empty}
\begingroup
\definecolor{HannoverHaupt}{RGB}{190,94,93}
\definecolor{HannoverWest}{RGB}{77,123,147}
\definecolor{HannoverOst}{RGB}{82,74,53}
\definecolor{HannoverBremen}{RGB}{205,182,76}
\definecolor{HannoverLueneburg}{RGB}{86,119,76}
\definecolor{HannoverMittel}{RGB}{200,104,64}
\definecolor{HannoverEichs}{RGB}{75,66,52}
\definecolor{HannoverHarz}{RGB}{77,111,134}
\definecolor{HannoverOber}{RGB}{167,147,111}
\definecolor{HannoverAller}{RGB}{163,92,91}
\begin{center}

\end{center}
\endgroup
\end{landscape}
\restoregeometry
\pdfpagewidth=\HannoverPageWidth\relax
\pdfpageheight=\HannoverPageHeight\relax
\endgroup

\clearpage\null\vspace*{5.7cm}
\begin{center}{\fontsize{24}{30}\selectfont HÖHENMESSUNGEN.}\end{center}
\par\vspace*{11.2cm}\noindent\makebox[.86\linewidth][r]{55\textsuperscript{*}}\par
\clearpage\null
\clearpage
\vspace*{1.5cm}
\begin{center}
{\large\textbf{[Der Refractionscoefficient aus den Höhenmessungen bei der hannoverschen Gradmessung.]}}\par\bigskip
\begin{tabular}{c}\hline
\textbf{Astronomisches Jahrbuch für das Jahr 1826.\quad Berlin 1823.\quad S. 89--92.}\\\hline
\end{tabular}\par\bigskip
{\large [1.]}\par\medskip
{\large Beobachtete und berechnete Triangulirung im Hannoverschen, Braunschweigschen und Lüneburgschen, vom Hrn. Hofrath Ritter \textsc{Gauss} in Göttingen unterm 22. Januar 1823 eingesandt.}
\end{center}
\par\noindent\hspace*{\parindent}Obgleich meine Triangulirung noch nicht vollendet ist, so kann ich doch dieselbe vermittelst des Anschlusses an die von \textsc{Zach}sche Basis schon vorläufig berechnen, und folgende geographische Bestimmungen werden schon alle Genauigkeit haben, die gewünscht werden kann.
\begin{center}
\begingroup\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{l|rrr|rrrr}
&\multicolumn{3}{c|}{Breite}&\multicolumn{4}{c}{\shortstack{[Östl.] Länge\\von Göttingen}}\\
Sternwarte Seeberg&$50^\circ$&$56'$&$6''{,}7$&$+$&$0^\circ$&$47'$&$19''{,}2$\\
Göttingen, Neue Sternwarte&51&31&48,7&\multicolumn{4}{c}{0}\\
\quad---\quad Platz der alten Sternwarte&51&31&55,0&$-$&0&0&28,1\\
Brockenhausthurm&51&48&2,7&$+$&0&40&22,9\\
Hildesheim, Thurm 1&52&9&11,9&$+$&0&0&27,1\\
\quad---\qquad\quad---\quad 2&52&9&16,7&$+$&0&0&3,5\\
\quad---\qquad\quad---\quad 3&52&9&19,4&$+$&0&0&29,4\\
Braunschweig, Martinsthurm&52&15&51,5&$+$&0&34&24,6\\
\qquad---\qquad Petrusthurm&52&16&4,4&$+$&0&34&22,6\\
\qquad---\qquad Catharinenthurm&52&16&9,3&$+$&0&34&57,9\\
\qquad---\qquad Andreasthurm&52&16&10,8&$+$&0&34&37,8\\
\end{tabular}\endgroup
\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 438}\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\null\par\medskip
\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|rrr|rrrr}
&\multicolumn{3}{c|}{Breite}&\multicolumn{4}{c}{\shortstack{[Östl.] Länge\\von Göttingen}}\\
Hannover, Ägydiusthurm & \(52^\circ\)&\(22'\)&\(16^{\prime\prime}{,}4\)&\(-\)&\(0^\circ\)&\(12'\)&\(13^{\prime\prime}{,}8\)\\
\quad---\quad Neustädterthurm &52&22&\(22{,}6\)&\(-\)&0&12&\(52{,}8\)\\
\quad---\quad Marktthurm &52&22&\(24{,}8\)&\(-\)&0&12&\(28{,}4\)\\
\quad---\quad Kreuzthurm &52&22&\(30{,}7\)&\(-\)&0&12&\(37{,}8\)\\
Neustadt am Rübenberge &52&30&\(21{,}8\)&\(-\)&0&28&\(53{,}7\)\\
Celle, südlicher Schlossthurm &52&37&\(31{,}4\)&\(+\)&0&8&\(4{,}9\)\\
\quad---\quad nördlicher Schlossthurm &52&37&\(32{,}9\)&\(+\)&0&8&\(4{,}0\)\\
\quad---\quad Thurm der Stadtkirche &52&37&\(34{,}2\)&\(+\)&0&8&\(16{,}6\)\\
Lüneburg, Johannisthurm &53&14&\(59{,}2\)&\(+\)&0&28&\(11{,}7\)\\
\quad---\quad Michaelisthurm &53&15&\(5{,}5\)&\(+\)&0&27&\(29{,}5\)\\
Hamburg, Michaelisthurm &53&33&\(1{,}8\)&\(+\)&0&2&\(3{,}0\)
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}Die Namen der drei Hildesheimschen Thürme kann ich in diesem Augenblick noch nicht angeben; der erste ist ein sogenannter Dachreiter, der zweite
eine Laterne, der dritte nadelförmig. Alle diese Bestimmungen gehen von
dem Platze des \textsc{Reichenbach}schen Meridiankreises in der Göttinger Sternwarte
aus, und zur Rechnung sind die von \textsc{Walbeck} gefundenen Dimensionen des
Erdsphäroids zum Grunde gelegt. Bei der Breite des Brockenhauses weicht
von \textsc{Zachs} astronomische Bestimmung um \(10''\) ab (sein Beobachtungsplatz war
noch etwas südlich vom Thurme); ob dies bloss in der Unvollkommenheit des
von ihm gebrauchten \textsc{Lenoir}schen Kreises seinen Grund habe, wie dieser geschickte Beobachter glaubt, lasse ich dahin gestellt sein; ich möchte aber
doch fast glauben, dass die grosse Menge von Harzgebirgen, welche noch
südlich vom Brocken liegt, während im Norden sogleich das flache Land anfängt, einigen Antheil daran hat, und es wäre gewiss interessant, wenn in Zukunft neue astronomische Beobachtungen mit einem vollkommnern Instrument
auf dem Brocken oder nördlich am Fuss desselben angestellt würden.
\par\medskip\noindent\hspace*{\parindent}Da ich an jedem meiner Dreieckspunkte die Zenithdistanzen aller andern
damit verbundenen mit einem 12-zölligen Multiplicationskreise gemessen habe,
so ergeben sich daraus ihre relativen Höhen mit grosser Genauigkeit; ich
wünsche jedoch, ehe ich diese bekannt mache, erst durch eine zuverlässigere

\par\clearpage
\noindent\null\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 439}\par\medskip
\noindent Verbindung mit der Meeresfläche als bisher stattgefunden hat, die absoluten
Höhen über dieser zu erhalten. Dagegen theile ich Ihnen hier alle meine
bisher erhaltenen Resultate über die terrestrische Refraction mit in folgendem
Tableau, wobei ich nur bemerke, dass ich unter der Refraction die Verschiedenheit der Richtungen des Lichtstrahls an seinen beiden Endpunkten
verstehe. Was einige Astronomen Refraction nennen, ist eigentlich nur die
halbe Refraction.
\begin{center}
\GaussNewcommand{\arraystretch}{1.16}
\begin{tabular}{|l|r|r|r|}\hline
\multicolumn{1}{|c|}{Endpunkte}&\multicolumn{1}{c|}{\shortstack{Krümmung\\des terrestri-\\schen Bogens}}&\multicolumn{1}{c|}{\shortstack{Beobachtete\\Refraction}}&\multicolumn{1}{c|}{Verhältniss}\\\hline
Lichtenberg-Falkenberg &\(2767^{\prime\prime}{,}2\)&\(+345^{\prime\prime}{,}3\)&\(+0{,}1248\)\\
Deister-Falkenberg &\(2282{,}7\)&\(330{,}5\)&\(0{,}1448\)\\
Hohehagen-Brocken &\(2235{,}3\)&\(325{,}6\)&\(0{,}1457\)\\
Lichtenberg-Garssen &\(1961{,}7\)&\(252{,}0\)&\(0{,}1285\)\\
Deister-Garssen &\(1950{,}4\)&\(240{,}5\)&\(0{,}1233\)\\
Hils-Brocken &\(1779{,}1\)&\(292{,}6\)&\(0{,}1645\)\\
Lichtenberg-Deister &\(1597{,}2\)&\(252{,}6\)&\(0{,}1581\)\\
Hohehagen-Hils &\(1529{,}3\)&\(243{,}5\)&\(0{,}1592\)\\
Breithorn-Wilsede &\(1409{,}5\)&\(153{,}6\)&\(0{,}1090\)\\
Brocken-Lichtenberg &\(1372{,}5\)&\(185{,}2\)&\(0{,}1350\)\\
Hils-Deister &\(1316{,}8\)&\(175{,}3\)&\(0{,}1331\)\\
Hils-Lichtenberg &\(1291{,}1\)&\(187{,}1\)&\(0{,}1450\)\\
Hauselberg-Wilsede &\(1232{,}5\)&\(137{,}2\)&\(0{,}1113\)\\
Meridianzeichen-Hils &\(1188{,}9\)&\(187{,}0\)&\(0{,}1573\)\\
Falkenberg-Wilsede &\(1168{,}0\)&\(150{,}7\)&\(0{,}1290\)\\
Falkenberg-Wulfsode &\(1139{,}9\)&\(132{,}1\)&\(0{,}1159\)\\
Falkenberg-Scharnhorst &\(958{,}3\)&\(122{,}4\)&\(0{,}1277\)\\
Garssen-Falkenberg &\(910{,}0\)&\(78{,}3\)&\(0{,}0861\)\\
Falkenberg-Breithorn &\(884{,}0\)&\(109{,}2\)&\(0{,}1235\)\\
Hauselberg-Wulfsode &\(770{,}1\)&\(56{,}1\)&\(0{,}0728\)\\
Wulfsode-Wilsede &\(738{,}9\)&\(+84{,}6\)&\(+0{,}1146\)
\end{tabular}
\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 440}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip
\begin{center}
\GaussNewcommand{\arraystretch}{1.16}
\begin{tabular}{|l|r|r|r|}\hline
\multicolumn{1}{|c|}{Endpunkte}&\multicolumn{1}{c|}{\shortstack{Krümmung\\des terrestri-\\schen Bogens}}&\multicolumn{1}{c|}{\shortstack{Beobachtete\\Refraction}}&\multicolumn{1}{c|}{Verhältniss}\\\hline
Falkenberg-Hauselberg &\(691^{\prime\prime}{,}7\)&\(+87^{\prime\prime}{,}4\)&\(+0{,}1264\)\\
Meridianzeichen-Hohehagen &\(538{,}6\)&\(111{,}9\)&\(0{,}2078\)\\
Sternwarte-Hohehagen &\(447{,}0\)&\(54{,}3\)&\(0{,}1215\)\\
Scharnhorst-Breithorn &\(363{,}0\)&\(11{,}2\)&\(0{,}0309\)\\
Garssen-Scharnhorst &\(343{,}9\)&\(+20{,}6\)&\(+0{,}0599\)\\
Breithorn-Hauselberg &\(203{,}6\)&\(-23{,}2\)&\(-0{,}1141\)\\
Sternwarte-Meridianzeichen &\(162{,}3\)&\(+36{,}8\)&\(+0{,}2265\)
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}Das Mittel aus allen Bestimmungen, mit Rücksicht auf die Länge der
Linien, wäre \(0{,}1306\). Man sieht, dass die Anomalien bei kleinen Entfernungen
viel grösser sind, als bei grossen.
\par\noindent\hspace*{\parindent}An sonnigen Sommertagen ist nach meinen Erfahrungen in den Vormittags- und frühern Nachmittagsstunden in flachen Gegenden die Refraction
des Lichts, so lange es nahe über der Erdfläche wegstreicht, gewöhnlich
negativ, und die Luft ist dann immer so stark undulirend, dass sich keine sehr
scharfe Messungen machen lassen. Das Heliotroplicht ist dann öfters eine
cometenartige Scheibe, zuweilen wohl von einer Minute im Durchmesser, die
sich in den Nachmittagsstunden, so wie die Luft nach und nach günstiger
wird, immer mehr concentrirt und zuletzt in ein feines Fixsternlicht von
grosser Intensität übergeht.
\begin{center}
[2.]\par\medskip
[Der Refractionscoefficient aus den Höhenmessungen von 1824 abgeleitet.]\par\bigskip
\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 28.~November 1824.
\end{center}
\par\noindent\hspace*{\parindent}Erst heute bin ich im Stande, Ihnen das Resultat, welches meine diesjährigen Messungen für die terrestrische Refraction geben, mitzutheilen. Um
die Amplituden genau zu haben, musste ich erst die Längen und Breiten
meiner Dreieckspunkte bestimmen, und dazu mussten erst sämmtliche Dreiecke nach vorgängiger Ausgleichung der Winkel berechnet werden.

\par\clearpage
\noindent\null\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 441}\par\medskip
\par\noindent\hspace*{\parindent}Das ganze System meiner diesjährigen Messungen umfasst 29 Linien;
zwei davon gehören aber, was die Messung der gegenseitigen Zenithdistanzen
betrifft, schon zu den Arbeiten von 1822 und 1823 (nemlich Falkenberg-Wilsede
und Wilsede-Hamburg). Bei zwei Linien ist die Zenithdistanz \textls[120]{bloss} einseitig
gemessen (nemlich gar nicht von Bremen nach Bottel und von Brüttendorf
nach Zeven); bei zwei andern ist sie auch insofern nur einseitig gemessen,
als bei der Messung von der andern Seite, aus Mangel an Zeit, bloss der
Theodolith angewandt ist (nemlich von Bottel nach Steinberg und von Wilsede
nach Bullerberg\textsuperscript{*}\,). Endlich bei der Linie Litberg-Hamburg\textsuperscript{**} ist in Hamburg
der Knopf der Zielpunkt gewesen, dessen Höhe über den Fenstern des Cabinets ich noch nicht genau kenne. Es bleiben also noch 22 Linien übrig, wo
die reciproken Zenithdistanzen vollständig gemessen sind, d.~i. mit dem 12-zölligen Kreise und unter wenigstens 20-maliger Repetition, und wo \textls[120]{ohne Ausnahme} Heliotroplicht der Zielpunkt gewesen ist. Die Summe der 22 Krümmungen (Amplituden) ist \(6^\circ15'49^{\prime\prime}844\) (die grösste darunter von Wilsede nach
Steinberg \(26'4^{\prime\prime}{,}883\)); die Summe der 22 Refractionen hingegen \(55'32^{\prime\prime}{,}329\).
Also das Mittelverhältniss wie 1 zu
\[0{,}14778.\]
\par\noindent\hspace*{\parindent}Das Mittel aus den einzelnen 22 Quotienten ist \(0{,}14499\); ich ziehe aber
jenes Resultat vor, weil bei \textls[120]{kleinen} Bogen der Quotient viel mehr schwankt
als bei grössern. Ich habe schon anderswo bemerkt, dass ich unter Refraction
die Verschiedenheit der Richtungen an den beiden Endpunkten verstehe; die
meisten Schriftsteller nennen sonst Refraction die Hälfte jener Verschiedenheit,
nemlich die Winkel der Tangenten am Wege des Lichtstrahls an den beiden
Endpunkten mit der Chorde. So verstanden geben also meine diesjährigen
Messungen \(0{,}07389\). Meine sämmtlichen zu diesem Zweck brauchbaren Messungen von 1821---1823 hatten für 34 Linien die Summe der Krümmungen
\(10^\circ8'14^{\prime\prime}{,}249\), die Summe der Refractionen \(=1^\circ17'43^{\prime\prime}{,}670\), also das Verhältniss wie 1 zu \(0{,}12779\) gegeben. Die grösste Linie darunter ist Lichtenberg-Falkenberg, deren Krümmung \(46'7^{\prime\prime}{,}250\) beträgt. Man würde sich sehr irren,
wenn man glaubte, dass der grössere Quotient von 1824 den flächern Gegenden eigen wäre. In der That geben die Messungen von 1823, die ebenso
flachen Gegenden angehören, sogar noch ein kleineres Resultat, als alle von
\par\medskip\noindent\hspace*{0.03\linewidth}{\footnotesize IX.}\hfill\makebox[0.18\linewidth][l]{56}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 442}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip
\noindent 1821---1823. Ich bin vielmehr über die Quelle des Unterschiedes gar nicht
zweifelhaft. In den Jahren von 1821---1823 habe ich die Zenithdistanzen fast
alle Vormittags oder Mittags oder bald nach Mittag gemessen, da ich diese Messungen als etwas untergeordnetes betrachtete und in der Regel nur die Stunden
dazu verwandte, wo das Sehen für die Theodolithen-Messungen nicht gut
genug war. Das sind aber an \textls[120]{sonnigen Tagen} ohne Ausnahme die genannten Stunden in flachen Gegenden, und dann ist ebenso beständig an
sonnigen Tagen die Refraction allemal kleiner, als in den etwas spätern Nachmittagsstunden, wo die Bilder ruhiger und schärfer werden. Im Jahr 1824
gingen aber fast die meisten meiner Linien so knapp über zwischenliegende
Hindernisse weg, dass Vormittags bei sehr vielen gar kein Licht herüber
konnte, und ich daher mit wenigen Ausnahmen die Vormittags-Messungen bei
Hauptrichtungen ganz aufgab. Die Zenithdistanzen sind daher 1824 \textls[120]{sämmtlich} Nachmittags bei schon besserer Luft gemessen, doch nie kurz vor Sonnenuntergang, wo nach allen meinen Erfahrungen die Refraction noch bedeutend
grösser wird. Meistens sind sie Nachmittags von 3---4 Uhr gemessen\textsuperscript{*}), und
ich habe so viel als thunlich bei jeder Linie die Messung der gegenseitigen
Zenithdistanzen ungefähr unter gleicher Luftbeschaffenheit zu machen gesucht.
\par\noindent\hspace*{\parindent}Wenn Sie alle meine \(22+34=56\) Resultate einzeln zu haben wünschen,
so stehen sie Ihnen gern zu Dienste. Bei den ausgeschlossenen oben mit \textsuperscript{* **}
bezeichneten Linien sind übrigens
\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrr}
& die Krümmungen & die Refractionen & Quotient\\
{}[Wilsede-Bullerberg]\textsuperscript{*} &\(18'56^{\prime\prime}{,}002\)&\(2'42^{\prime\prime}{,}975\)&\(0{,}14346\)\\
{}[Litberg-Hamburg]\textsuperscript{**} &\(16\phantom{' }14{,}047\)&\(2\phantom{' }49{,}295\)&\(0{,}17380\)\\\cline{2-4}
\multicolumn{1}{r}{Summa}&\(35'10^{\prime\prime}{,}049\)&\(5'32^{\prime\prime}{,}270\)&\(0{,}15747\),
\end{tabular}
\end{center}
\noindent indem ich für \textsuperscript{**} die Höhe des Knopfs in Hamburg über den Fenstern
\(=15{,}558\,\mathrm{m}\) annehme; durch eine genauere Bestimmung dieser relativen Höhen
und der Ihres Barometers in Altona gegen obige beiden Punkte werden Sie
mich verbinden.\quad\mbox{.\ .\ .\ .\ .\ .}
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\noindent\hspace*{\parindent}*) So lange die Tage noch länger waren; späterhin successive etwas früher, im October wallte in
der Regel die Luft schon um \(1\frac{1}{2}\) oder 2 Uhr nicht viel mehr.\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 443}\par\medskip
\begin{center}
[3].\par\medskip
[Der Refractionscoefficient aus den Höhenmessungen bei der Gradmessung\par
und ihrer Fortsetzung bis Jever.]\par\bigskip
\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 27.~December 1846.
\end{center}
\par\noindent\hspace*{\parindent}\textsc{Bessel} erwähnt [in einem hinterlassenen Aufsatze] meines Resultats für
die irdische Strahlenbrechung und meint, die Ursache, warum ich den Coefficienten kleiner finde, als andere Astronomen, sei, weil ich nur an sonnigen
Tagen beobachtet habe, die andern aber ohne Unterschied an sonnigen und
bedeckten. Diese Äusserung ist in vielfacher Beziehung nicht richtig. Erstlich ist das Factische nicht unbedingt gültig. Vermuthlich ist jener Aufsatz
früher geschrieben, als das Buch über die preussische Gradmessung; in letzterer, S.~197, hat \textsc{Bessel} auch andere Resultate angeführt, \textls[120]{zwischen} denen
meines, wie er es angibt, liegt. Dann hat \textsc{Bessel} bloss das Resultat aus
meinen Messungen von 1821 und 1822 gekannt, wie es im Jahrbuch für 1826
gedruckt ist. Die spätern Jahre geben fortschreitend grössere Coefficienten,
nemlich
\begin{center}
\begin{tabular}{r@{\ .\ .\ .\ }l}
1823&\(0{,}14125\)\\
1824&\(0{,}14778\)\\
1825&\(0{,}15826\).
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}Das Mittelresultat aus allen 5 Jahren und zwar aus einer Anzahl von
Dreiecksseiten, deren Summe 290 geogr. Meilen beträgt, ist \(0{,}13974\), also
grösser, als das Resultat aus \textsc{Bessels} eigenen Beobachtungen. Jenes Fortschreiten kann ich aber recht gut erklären. Es ist ungenau, zu sagen, dass
an sonnigen Tagen die Refraction kleiner sei als an bedeckten. Die [Ursache]
ist vielmehr die: an sonnigen Tagen hängt die Refraction in hohem Grade \textls[120]{von
der Tageszeit} ab, ohne allen Vergleich mehr, als an bedeckten. Mittags und
in den dem Mittage nächstgelegenen Vormittags- und Nachmittagsstunden ist die
Refraction am kleinsten, in den spätern Nachmittagsstunden nimmt sie fortwährend mit einer ausserordentlichen Regelmässigkeit zu und gegen Sonnenuntergang ist sie gewiss nicht kleiner, sondern eher grösser, als an bedeckten
Tagen. Die Zeit der kleinsten Refraction ist zugleich die, wo die Luft feinen
\par\medskip\noindent\null\hfill\makebox[0.18\linewidth][l]{56\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 444}\hfill{\small\textbf{BRIEFWECHSEL.\quad HÖHENMESSUNGEN.}}\hfill\null\par\medskip
\noindent Beobachtungen am ungünstigsten ist. Da ich die Höhenmessungen nur wie
ein secundäres Geschäft betrachtete, so verwandte ich darauf in den ersten
Jahren vorzugsweise die den feinern Horizontalwinkelmessungen ungünstigsten
Stunden, namentlich auch Vormittags und Mittags. In den folgenden Jahren
wurde die Zuziehung der Vormittagsstunden immer mehr beschränkt und hörte
zuletzt fast ganz auf, so dass häufig die Zenithdistanzen auch in ziemlich
späten Nachmittagsstunden gemessen wurden. Den von \textsc{Bessel} angeführten
Grund, woraus er die grössern von den französischen Astronomen gefundenen
Resultate erklären will, nemlich weil die \textsc{Borda}schen Kreise die Zenithdistanzen zu klein gäben, halte ich für sehr unerheblich. Es könnte daraus nur
eine sehr geringe Wirkung erfolgen; auch sind meine eigenen Messungen
ebenfalls mit einem \textsc{Borda}schen Kreise gemacht.
\begin{center}\rule{.16\linewidth}{.4pt}\end{center}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
\par\noindent\hspace*{\parindent}Zu dem ersten Theil des Aufsatzes aus \textsc{Bodes} astronomischem Jahrbuch sei bemerkt, dass die endgültigen Werthe der geographischen Positionen bereits auf S.~427/428 gegeben sind. Der Abdruck des
letzten der beiden vorstehenden Briefe an \textsc{Schumacher} ist nach dem Original erfolgt, für den ersten ist
eine nach dem Original angefertigte Copie benutzt worden. Die in ihm enthaltenen Zahlenwerthe konnten
durch die Angaben eines \textsc{Gauss}schen Handbuches controllirt werden. Nach diesem sind die in der Tabelle,
S.~439, angegebenen Werthe bei der Linie Lichtenberg-Deister der Reihe nach durch die folgenden zu ersetzen: \(1566{,}9\), \(222{,}3\), \(0{,}1419\). Die Höhenbeobachtungen während der 5 Jahre der Gradmessung haben (nach
verschiedenen Stellen des \textsc{Gauss}schen Handbuches) zur Ableitung des Refractionscoefficienten folgende Resultate ergeben:
\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{|l|r|r|r|r|}\hline
\multicolumn{1}{|c|}{Jahr der Beobachtungen}&\multicolumn{1}{c|}{\shortstack{Anzahl\\der Linien}}&\multicolumn{1}{c|}{\shortstack{Summe der\\Krümmungen}}&\multicolumn{1}{c|}{\shortstack{Summe der\\Refractionen}}&\multicolumn{1}{c|}{\shortstack{Refractions-\\coefficient}}\\\hline
1821 u. 1822 (bis Wulfsode-Wilsede)&28&\(33203^{\prime\prime}{,}272\)&\(4309^{\prime\prime}{,}986\)&\(0{,}12981\)\\
1823 (bis Wilsede-Nindorf)&4&\(1778{,}089\)&\(178{,}572\)&\(0{,}12643\)\\
\phantom{1823 }(bis Hamburg)&5&\(6105{,}219\)&\(862{,}415\)&\(0{,}14126\)\\
1824 (bis Brillit-Garlste)&22&\(22549{,}844\)&\(3332{,}329\)&\(0{,}14778\)\\
1825 (bis Varel-Jever)&8&\(7763{,}012\)&\(1228{,}541\)&\(0{,}15826\)\\\hline
\multicolumn{1}{|r|}{Summe}&67&\(71399{,}436\)&\(9911{,}843\)&\(0{,}13882\)
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}\textsc{Gauss} scheint die Ergebnisse der ersten 4 Linien von 1823 bei der Bildung des Mittelresultats,
S.~443, ausgeschlossen zu haben; in diesem Falle wird der Refractionscoefficient: \(0{,}13980\).
\par\noindent\hfill\textsc{Krüger}.\par
\endgroup
\begin{center}\rule{.2\linewidth}{.4pt}\end{center}

\par\clearpage
\noindent\null\hfill{\small\textbf{NACHLASS.\quad HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 445}\par
\vspace*{2.4cm}
\begin{center}{\Large\textbf{\textls[140]{NACHLASS.}}}\par\vspace{1.3cm}
Terrestrische Refraction.\par\medskip
[1.]
\end{center}
\par\noindent\hspace*{\parindent}Es wird angenommen, dass der Weg des Lichtstrahls in Einer Ebene
bleibt, und dass die Richtungen der Schwere an den verschiedenen Punkten
jenes Weges in Einem Punkte \(C\) zusammentreffen; imgleichen, dass die Veränderungen der Richtung des Weges den Veränderungen des Winkels an \(C\)
proportional sind.
\par\noindent\hspace*{\parindent}Es seien \(P\) und \(P'\) zwei [auf einander folgende] Punkte der Lichtcurve;
\(90^\circ+u\) der Winkel zwischen \(PP'\) und \(PC\); \(PC=r\); \(A\) der Anfangspunkt
jener Linie, \(B\) der Endpunkt; \(\theta\) der Winkel zwischen \(CP\) und \(CA\); \(n\mathrm{d}\theta\) die
Richtungsveränderung; endlich seien \(a\) und \(b\) die Werthe von \(r\) in \(A\) und \(B\),
und \(\alpha\) und \(\beta\) die Werthe von \(u\) in diesen Punkten, d.~i. \(\alpha\) die Höhe, in welcher
\(B\) in \(A\) erscheint, \(\beta\) die Vertiefung, in welcher \(A\) in \(B\) erscheint.
\par\noindent\hspace*{\parindent}Man hat
\[u=\alpha+(1-n)\theta\]
\[\mathrm{d}r=r\mathrm{d}\theta.\operatorname{tang}u=r\mathrm{d}\theta.\operatorname{tang}(\alpha+(1-n)\theta)\]
\noindent [oder]
\[\log r=-\tfrac{1}{1-n}\log\cos(\alpha+(1-n)\theta)+\mathrm{const.}\]
\[\tfrac{\mathrm{const.}}{r^{1-n}}=\cos(\alpha+(1-n)\theta).\]
\par\noindent\hspace*{\parindent}Folglich [da für \(r=a,\quad\theta=0\) ist]
\[\tfrac{a^{1-n}\cos\alpha}{r^{1-n}}=\cos(\alpha+(1-n)\theta).\]

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 446}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\begingroup
\setlength{\abovedisplayskip}{4pt}\setlength{\belowdisplayskip}{4pt}
\setlength{\abovedisplayshortskip}{2pt}\setlength{\belowdisplayshortskip}{2pt}
\par\noindent\hspace*{\parindent}Ist also in \(B\)
\[\theta=t\quad[\text{und }r=b],\]
\noindent so ist
\[\beta=\alpha+(1-n)t\]
\noindent [und]
\[\tfrac{a^{1-n}\cos\alpha}{b^{1-n}}=\cos\beta,\]
\noindent [also wird]
\[\tfrac{\cos\alpha-\cos\beta}{\cos\alpha+\cos\beta}=\operatorname{tang}\tfrac12(\beta-\alpha)\operatorname{tang}\tfrac12(\beta+\alpha)=\tfrac{b^{1-n}-a^{1-n}}{b^{1-n}+a^{1-n}}.\]
\par\noindent\hspace*{\parindent}Man setze
\[\begin{aligned}\tfrac12(b+a)&=R+k\\b-a&=h,\end{aligned}\]
\noindent also
\[\begin{aligned}b&=R+k+\tfrac12h\\a&=R+k-\tfrac12h;\end{aligned}\]
\noindent [dann ist:]
\[\operatorname{tang}\tfrac12(\beta-\alpha)\operatorname{tang}\tfrac12(\beta+\alpha)=\frac{\left(1+\tfrac{h}{2(R+k)}\right)^{1-n}-\left(1-\tfrac{h}{2(R+k)}\right)^{1-n}}{\left(1+\tfrac{h}{2(R+k)}\right)^{1-n}+\left(1-\tfrac{h}{2(R+k)}\right)^{1-n}},\]
\noindent oder hinlänglich genau
\[=\tfrac{(1-n)h}{2(R+k)}.\]
\par\noindent\hspace*{\parindent}Die Länge des auf die Meeresfläche projicirten Bogens \(AB=\Delta\) gesetzt, wird
\[\Delta=Rt.\]
\par\noindent\hspace*{\parindent}Ferner ist
\[\text{I.}\hspace{3cm}\beta-\alpha=(1-n)t;\]
\noindent folglich
\[\begin{aligned}
(1-n)h&=2(R+k)\operatorname{tang}\tfrac12(\beta-\alpha)\operatorname{tang}\tfrac12(\beta+\alpha)\\
&=\tfrac{\operatorname{tang}\frac12(\beta-\alpha)}{\frac12(\beta-\alpha)}.(R+k)(\beta-\alpha)\operatorname{tang}\tfrac12(\beta+\alpha),\\
h&=\tfrac{\operatorname{tang}\frac12(\beta-\alpha)}{\frac12(\beta-\alpha)}.\tfrac{R+k}{R}.\Delta.\operatorname{tang}\tfrac12(\beta+\alpha),
\end{aligned}\]
\noindent wofür man auch
\[\text{II.}\hspace{3cm}h=\tfrac{R+k}{R}.\Delta.\operatorname{tang}\tfrac12(\beta+\alpha)\]
\noindent schreiben kann.
\par\noindent\hspace*{\parindent}Aus I findet man, wenn \(\alpha\) und \(\beta\) beide bekannt sind, \(n\); aus II \(h\).
\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 447}\par\medskip
\begingroup
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\begin{center}
[2.]\par\medskip
\begin{tabular}{l@{\ }l}
Depression des Horizonts\ .\ .\ .\ .\ .\ .\ .&\(\delta\)\\
Halbmesser der Erde\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .&\(R\)\\
Höhe des Auges\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .&\(h\)\\
Amplitude des Erdbogens\ .\ .\ .\ .\ .\ .&\(v\)\\
Ganze Refraction\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .&\(\varepsilon v\).
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}[Setzt man]
\[R+h=r\]
\noindent [so ist:]
\[r^{1-\varepsilon}\cos(1-\varepsilon)v=R^{1-\varepsilon}.\]
\par\noindent\hspace*{\parindent}Also [wird, da \(\delta=(1-\varepsilon)v\) ist:]
\[\left(\tfrac{R+h}{R}\right)^{1-\varepsilon}.\cos\delta=1\]
\noindent [oder]
\[\begin{aligned}
2\sin\tfrac12\delta^2&=1-\left(\tfrac{R}{R+h}\right)^{1-\varepsilon}\\
&=\tfrac{h}{R}(1-\varepsilon)-\tfrac{hh}{RR}\tfrac{(1-\varepsilon)(2-\varepsilon)}{2}\ .\ .\ .\ .
\end{aligned}\]
\par\noindent\hspace*{\parindent}Nimmt man die Bahn des Lichts wie einen Kreisbogen an, so ist
\[\begin{aligned}
\tfrac{R+h}{R}\left[=\tfrac{\sin(v-\delta)}{\sin v-\sin\delta}=\tfrac{\cos\frac12(v-\delta)}{\cos\frac12(v+\delta)}\right]\\
=\frac{\cos\tfrac{\varepsilon}{2-2\varepsilon}.\delta}{\cos\tfrac{2-\varepsilon}{2-2\varepsilon}.\delta}.
\end{aligned}\]
\begin{center}[3.]\end{center}
\par\noindent\hspace*{\parindent}\(A,\ B\)\ .\ .\ .\ .\ Höhen zweier Punkte, wo die gegenseitigen Depressionen
\(a,\ b\) beobachtet werden.
\par\noindent\hspace*{\parindent}\(R\)\ .\ .\ .\ .\ Krümmungshalbmesser [der Erdkugel]; \(r\)\ .\ .\ .\ .\ Entfernung;
\begin{center}\(\mu\)\ .\ .\ .\ .\ Refractionscoefficient.\end{center}
\par\noindent\hspace*{\parindent}[Es sei \(v\) der zu der Entfernung \(r\) und \(\gamma\) der zum Lichtstrahl gehörige
Centriwinkel; dann ist
\endgroup

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 448}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\begingroup
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\[
v-\gamma=a+b,
\]
\noindent oder, \(\gamma=\mu v\) gesetzt,
\[
v(1-\mu)=a+b.
\]
\par\noindent\hspace*{\parindent}Da
\[
Rv=r
\]
\noindent ist, so hat man mithin:]
\[
(1-\mu)r=R(a+b).
\]
\par\noindent\hspace*{\parindent}[Ferner ist angenähert
\[
\begin{aligned}
A-B&=(2R+A+B)\operatorname{tang}\tfrac12(a-b)\mathbin{.}\operatorname{tang}\tfrac12v,\\
\tfrac{A-B}{2R}&=\tfrac12(a-b)\mathbin{.}\tfrac12\tfrac rR
\end{aligned}
\]
\noindent oder]
\[
(a-b)r=2(A-B).
\]
\par\noindent\hspace*{\parindent}Ist also \(b=0\) und \(B=0\), [so wird]
\[
\begin{aligned}
(1-\mu)r&=Ra\\
ar&=2A;\\
A&=\tfrac{aaR}{2(1-\mu)},\\
(1-\mu)rr&=2AR.
\end{aligned}
\]
\[
\begin{array}{@{}r@{\ }l@{\quad}l@{\quad}r@{\ }l@{\ }l@{}}
\text{[Für }\mu=] & 0{,}12 & \text{[ist]} & r= & 3804\,\surd A & \text{[Meter]}\\
 &0{,}13&&&3826\,\surd A&\\
 &0{,}14&&&3848\,\surd A&\\
 &0{,}15&&&3870\,\surd A&\\
 &0{,}16&&&3893\,\surd A.&
\end{array}
\]
\par\medskip
\begin{center}
[4.]\par\smallskip
[Formel zur Höhenberechnung.]
\end{center}
\par\noindent\hspace*{\parindent}Zur schärfsten Berechnung der Höhen muss die Formel angewandt werden:
\[
h'-h=\tfrac12(a'-a)\,{}^3\!\surd(\sec a\sec a')\mathbin{.}\{r+\tfrac12(h+h')c\}.
\]
\par\noindent\hspace*{\parindent}Hier bedeuten \(a\) und \(a'\) die Höhenwinkel; \(h\) und \(h'\) die Höhen über der
Meeresfläche; \(r\) die Entfernung, auf die Meeresfläche reducirt; \(c\) die Krümmung.
\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 449}\par\medskip
\begin{center}
[5.]\par\smallskip
[Ausgleichung der Höhen der Hauptdreieckspunkte.]
\end{center}
\par\noindent\hspace*{\parindent}[Die Höhenmessungen sind in den Jahren 1821 bis 1825 gelegentlich der
Winkelmessungen für die Gradmessung mit einem \textsc{Borda}schen Kreise ausgeführt worden.
Aus ihnen ergeben sich die Höhenunterschiede der Endpunkte von 71 Dreiecksseiten
(auf den Seiten Bremen-Bottel und Hamburg-Lüneburg sowie auf und nach dem Dreieckspunkt
Inselsberg haben keine Höhenmessungen statt gefunden), aus denen durch Ausgleichung
die Höhenunterschiede von 32 Dreieckspunkten abzuleiten sind.
\par\noindent\hspace*{\parindent}Zu diesem Zweck werden für die Höhen der Dreieckspunkte zunächst die
folgenden Näherungswerthe angenommen.]
\par\medskip
{\centering
\setlength{\tabcolsep}{.85em}
\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{|r|l|r||r|l|r|}
\noalign{\hrule height .8pt}
\multicolumn{1}{|c|}{\small Nr.}&\multicolumn{1}{c|}{\small Station}&
\multicolumn{1}{c||}{\shortstack{\small Annahme\\\small für die Höhe\\[3pt]\small (Meter)}}&
\multicolumn{1}{c|}{\small Nr.}&\multicolumn{1}{c|}{\small Station}&
\multicolumn{1}{c|}{\shortstack{\small Annahme\\\small für die Höhe\\[3pt]\small (Meter)}}\\[2pt]
\hline
1 & Langwarden & 24,726 & 17 & Lüneburg & 76,832\\
2 & Jever & 33,419 & 18 & Nindorf & 116,707\\
3 & Varel & 38,776 & 19 & Timpenberg & 117,140\\
4 & Bremerlehe & 25,756 & 20 & Wulfsode & 104,510\\
5 & Garlste & 50,590 & 21 & Hauselberg & 120,443\\
6 & Brillit & 44,584 & 22 & Breithorn & 120,499\\
7 & Bremen & 82,882 & 23 & Falkenberg & 150,805\\
8 & Zeven & 44,820 & 24 & Scharnhorst & 93,957\\
9 & Steinberg & 72,336 & 25 & Garssen & 77,079\\
10 & Brüttendorf & 49,631 & 26 & Deister & 307,912\\
11 & Litberg & 65,536 & 27 & Lichtenberg & 244,879\\
12 & Wilsede & 170,876 & 28 & Brocken & 1150,368\\
13 & Bottel & 52,441 & 29 & Hils & 429,082\\
14 & Bullerberg & 53,310 & 30 & Hohehagen & 504,260\\
15 & Hamburg & 129,370 & 31 & Meridianzeichen & 221,112\\
16 & Elmhorst & 89,990 & 32 & Göttingen & 155,836\\[4pt]
\end{tabular}\par}
\par\smallskip\noindent\hspace*{.03\linewidth}{\footnotesize IX.}\hfill{\footnotesize 57}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 450}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}[Den angenommenen Werthen für die Höhen sind nun Verbesserungen
zuzufügen, die durch \((i)\) bezeichnet werden, wo \(i\) die Nummer des Dreieckspunktes
ist. Diese Verbesserungen lassen sich mit Hülfe der Verbesserungen der Höhen längs
eines von Langwarden nach Göttingen gehenden Linienzuges durch neue Verbesserungen
\(a,\ b,\ c\ .\ .\ .\) darstellen, z.\ B.\ ist die Verbesserung des Dreieckspunktes
\(20=(20)=(12)+t=(8)+l+t=(6)+g+l+t\)
\par\noindent\hfill \(=(4)+e+g+l+t=(1)+c+e+g+l+t.\)]
\par\medskip
{\centering
\setlength{\tabcolsep}{.57em}
\begin{tabular}{|r|l||r|l||r|l||r|l|}
\noalign{\hrule height .8pt}
\multicolumn{1}{|c|}{\shortstack{\small Dreiecks-\\\small punkt}}&
\multicolumn{1}{c||}{\shortstack{\small Verb. d.\\\small Annahme\\\small f. d. Höhe}}&
\multicolumn{1}{c|}{\shortstack{\small Dreiecks-\\\small punkt}}&
\multicolumn{1}{c||}{\shortstack{\small Verb. d.\\\small Annahme\\\small f. d. Höhe}}&
\multicolumn{1}{c|}{\shortstack{\small Dreiecks-\\\small punkt}}&
\multicolumn{1}{c||}{\shortstack{\small Verb. d.\\\small Annahme\\\small f. d. Höhe}}&
\multicolumn{1}{c|}{\shortstack{\small Dreiecks-\\\small punkt}}&
\multicolumn{1}{c|}{\shortstack{\small Verb. d.\\\small Annahme\\\small f. d. Höhe}}\\[3pt]
\hline
1 & \((1)\) & 9 & \((8)+h\) & 17 & \((12)+q\) & 25 & \((23)+y\)\\
2 & \((1)+a\) & 10 & \((8)+i\) & 18 & \((12)+r\) & 26 & \((23)+z\)\\
3 & \((1)+b\) & 11 & \((8)+k\) & 19 & \((12)+s\) & 27 & \((23)+\alpha\)\\
4 & \((1)+c\) & 12 & \((8)+l\) & 20 & \((12)+t\) & 28 & \((27)+\beta\)\\
5 & \((4)+d\) & 13 & \((12)+m\) & 21 & \((12)+u\) & 29 & \((27)+\gamma\)\\
6 & \((4)+e\) & 14 & \((12)+n\) & 22 & \((12)+v\) & 30 & \((29)+\delta\)\\
7 & \((6)+f\) & 15 & \((12)+o\) & 23 & \((12)+w\) & 31 & \((29)+\varepsilon\)\\
8 & \((6)+g\) & 16 & \((12)+p\) & 24 & \((23)+x\) & 32 & \((31)+\zeta\)\\
\end{tabular}\par}

\par\medskip
\par\noindent\hspace*{\parindent}[Aus den Höhenmessungen selbst sind die nachstehenden Werthe für
die Unterschiede der Höhen der Endpunkte der Dreiecksseiten hergeleitet worden.]

\par\medskip
{\centering
\setlength{\tabcolsep}{.24em}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{|c|r||c|r||c|r||c|r|}
\noalign{\hrule height .8pt}
\multicolumn{1}{|c|}{\shortstack{\small Dreiecks-\\\small seite}}&\multicolumn{1}{c||}{\shortstack{\small Beobacht.\\\small Höhen-Untersch.\\[2pt]\small (Meter)}}&
\multicolumn{1}{c|}{\shortstack{\small Dreiecks-\\\small seite}}&\multicolumn{1}{c||}{\shortstack{\small Beobacht.\\\small Höhen-Untersch.\\[2pt]\small (Meter)}}&
\multicolumn{1}{c|}{\shortstack{\small Dreiecks-\\\small seite}}&\multicolumn{1}{c||}{\shortstack{\small Beobacht.\\\small Höhen-Untersch.\\[2pt]\small (Meter)}}&
\multicolumn{1}{c|}{\shortstack{\small Dreiecks-\\\small seite}}&\multicolumn{1}{c|}{\shortstack{\small Beobacht.\\\small Höhen-Untersch.\\[2pt]\small (Meter)}}\\[2pt]
\hline
\(1\ .\ 2\) & \(+7{,}165\) & \(7\ .\ 8\) & \(-40{,}175\) & \(10\ .\ 14\) & \(+2{,}764\) & \(12\ .\ 21\) & \(-49{,}371\)\\
\(1\ .\ 3\) & \(+15{,}460\) & \(7\ .\ 9\) & \(-9{,}680\) & \(11\ .\ 12\) & \(+105{,}997\) & \(12\ .\ 22\) & \(-50{,}216\)\\
\(1\ .\ 4\) & \(+1{,}147\) & \(7\ .\ 10\) & \(-32{,}720\) & \(11\ .\ 15\) & \(+64{,}170\) & \(12\ .\ 23\) & \(-20{,}216\)\\
\(2\ .\ 3\) & \(+3{,}829\) & \(8\ .\ 9\) & \(+28{,}309\) & \(11\ .\ 16\) & \(+23{,}830\) & \(13\ .\ 14\) & \(+0{,}767\)\\
\(3\ .\ 4\) & \(-13{,}764\) & \(8\ .\ 10\) & \(+3{,}012\) & \(12\ .\ 13\) & \(-117{,}063\) & \(14\ .\ 16\) & \(+35{,}994\)\\
\(3\ .\ 5\) & \(+12{,}441\) & \(8\ .\ 11\) & \(+19{,}950\) & \(12\ .\ 14\) & \(-117{,}233\) & \(15\ .\ 18\) & \(-13{,}614\)\\
\(4\ .\ 5\) & \(+26{,}921\) & \(8\ .\ 12\) & \(+126{,}432\) & \(12\ .\ 15\) & \(-41{,}959\) & \(15\ .\ 19\) & \(-11{,}395\)\\
\(4\ .\ 6\) & \(+16{,}112\) & \(9\ .\ 12\) & \(+102{,}028\) & \(12\ .\ 16\) & \(-80{,}116\) & \(16\ .\ 23\) & \(+60{,}280\)\\
\(5\ .\ 6\) & \(-4{,}760\) & \(9\ .\ 13\) & \(-21{,}725\) & \(12\ .\ 17\) & \(-93{,}862\) & \(17\ .\ 18\) & \(+40{,}056\)\\
\(5\ .\ 7\) & \(+33{,}760\) & \(10\ .\ 11\) & \(+17{,}039\) & \(12\ .\ 18\) & \(-54{,}149\) & \(18\ .\ 19\) & \(-0{,}320\)\\
\(6\ .\ 7\) & \(+36{,}112\) & \(10\ .\ 12\) & \(+119{,}407\) & \(12\ .\ 19\) & \(-54{,}110\) & \(19\ .\ 20\) & \(-12{,}925\)\\
\(6\ .\ 8\) & \(+0{,}953\) & \(10\ .\ 13\) & \(+3{,}163\) & \(12\ .\ 20\) & \(-66{,}611\) & \(20\ .\ 21\) & \(+16{,}157\)\\
\end{tabular}\end{adjustbox}\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 451}\par\medskip

\par\medskip
{\centering
\setlength{\tabcolsep}{.24em}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{|c|r||c|r||c|r||c|r|}
\noalign{\hrule height .8pt}
\multicolumn{1}{|c|}{\shortstack{\small Dreiecks-\\\small seite}}&\multicolumn{1}{c||}{\shortstack{\small Beobacht.\\\small Höhen-Untersch.\\[2pt]\small (Meter)}}&
\multicolumn{1}{c|}{\shortstack{\small Dreiecks-\\\small seite}}&\multicolumn{1}{c||}{\shortstack{\small Beobacht.\\\small Höhen-Untersch.\\[2pt]\small (Meter)}}&
\multicolumn{1}{c|}{\shortstack{\small Dreiecks-\\\small seite}}&\multicolumn{1}{c||}{\shortstack{\small Beobacht.\\\small Höhen-Untersch.\\[2pt]\small (Meter)}}&
\multicolumn{1}{c|}{\shortstack{\small Dreiecks-\\\small seite}}&\multicolumn{1}{c|}{\shortstack{\small Beobacht.\\\small Höhen-Untersch.\\[2pt]\small (Meter)}}\\[2pt]
\hline
\(20\ .\ 23\) & \(+45{,}529\) & \(23\ .\ 25\) & \(-73{,}042\) & \(26\ .\ 27\) & \(-64{,}712\) & \(29\ .\ 30\) & \(+76{,}108\)\\
\(21\ .\ 22\) & \(-0{,}489\) & \(23\ .\ 26\) & \(+156{,}588\) & \(26\ .\ 29\) & \(+120{,}811\) & \(29\ .\ 31\) & \(-206{,}580\)\\
\(21\ .\ 23\) & \(+32{,}189\) & \(23\ .\ 27\) & \(+94{,}387\) & \(27\ .\ 28\) & \(+904{,}843\) & \(30\ .\ 31\) & \(-283{,}596\)\\
\(22\ .\ 23\) & \(+28{,}984\) & \(24\ .\ 25\) & \(-17{,}355\) & \(27\ .\ 29\) & \(+185{,}210\) & \(30\ .\ 32\) & \(-349{,}366\)\\
\(22\ .\ 24\) & \(-25{,}602\) & \(25\ .\ 26\) & \(+229{,}312\) & \(28\ .\ 29\) & \(-719{,}612\) & \(31\ .\ 32\) & \(-64{,}334\)\\
\(23\ .\ 24\) & \(-58{,}265\) & \(25\ .\ 27\) & \(+169{,}527\) & \(28\ .\ 30\) & \(-648{,}427\) &  & \\
\end{tabular}\end{adjustbox}\par}
\par\medskip
\par\noindent\hspace*{\parindent}[Mit Hülfe dieser 3 Tabellen ergeben sich jetzt die Fehlergleichungen.
Man erhält z.\ B.\ aus der Höhenbeobachtung über der Seite \(1\ .\ 2\), wenn \(v_{1.2}\)
den Beobachtungsfehler bedeutet,
\[
\begin{aligned}
+7{,}165+v_{1.2}&=+33{,}419+(2)-24{,}726-(1)\\
v_{1.2}&=+1{,}528+a,
\end{aligned}
\]
\noindent und über der Seite \(11\ .\ 15\):
\[
\begin{aligned}
+64{,}170+v_{11.15}&=+63{,}834+(12)+o-(8)-k\\
v_{11.15}&=-0{,}336-k+l+o.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Die Fehlergleichungen lauten:]
\[
\begin{aligned}
\makebox[0pt][r]{[}v_{1.2}&=+1{,}528+a &\qquad \makebox[0pt][r]{[}v_{7.8}&=+2{,}113-f+g\\
v_{1.3}&=-1{,}410+b &\qquad v_{7.9}&=-0{,}866-f+g+h\\
v_{1.4}&=-0{,}117+c &\qquad v_{7.10}&=-0{,}531-f+g+i\\
v_{2.3}&=+1{,}528-a+b &\qquad v_{8.9}&=-0{,}793+h\\
v_{3.4}&=+0{,}744-b+c &\qquad v_{8.10}&=+1{,}799+i\\
v_{3.5}&=-0{,}627-b+c+d &\qquad v_{8.11}&=+0{,}766+k\\
v_{4.5}&=-2{,}087+d &\qquad v_{8.12}&=-0{,}376+l\\
v_{4.6}&=+2{,}716+e &\qquad v_{9.12}&=-3{,}488-h+l\\
v_{5.6}&=-1{,}246-d+e &\qquad v_{9.13}&=+1{,}830-h+l+m\\
v_{5.7}&=-1{,}468-d+e+f &\qquad v_{10.11}&=-1{,}134-i+k\\
v_{6.7}&=+2{,}186+f &\qquad v_{10.12}&=+1{,}838-i+l\\
v_{6.8}&=]-0{,}717+g &\qquad v_{10.13}&=]-0{,}353-i+l+m\\
\end{aligned}
\]
\par\smallskip\noindent\hfill{\footnotesize 57\textsuperscript{*}}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 452}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\[
\begin{aligned}
\makebox[0pt][r]{[}v_{10.14}&=+0{,}915-i+l+n &\qquad \makebox[0pt][r]{[}v_{20.23}&=+0{,}766-t+w\\
v_{11.12}&=-0{,}657-k+l &\qquad v_{21.22}&=+0{,}545-u+v\\
v_{11.15}&=-0{,}336-k+l+o &\qquad v_{21.23}&=-1{,}827-u+w\\
v_{11.16}&=+0{,}624-k+l+p &\qquad v_{22.23}&=+1{,}322-v+w\\
v_{12.13}&=-1{,}372+m &\qquad v_{22.24}&=-0{,}940-v+w+x\\
v_{12.14}&=-0{,}333+n &\qquad v_{23.24}&=+1{,}417+x\\
v_{12.15}&=+0{,}453+o &\qquad v_{23.25}&=-0{,}684+y\\
v_{12.16}&=-0{,}770+p &\qquad v_{23.26}&=+0{,}519+z\\
v_{12.17}&=-0{,}182+q &\qquad v_{23.27}&=-0{,}313+\alpha\\
v_{12.18}&=-0{,}020+r &\qquad v_{24.25}&=+0{,}477-x+y\\
v_{12.19}&=+0{,}374+s &\qquad v_{25.26}&=+1{,}521-y+z\\
v_{12.20}&=+0{,}245+t &\qquad v_{25.27}&=-1{,}727-y+\alpha\\
v_{12.21}&=-1{,}062+u &\qquad v_{26.27}&=+1{,}679-z+\alpha\\
v_{12.22}&=-0{,}161+v &\qquad v_{26.29}&=+0{,}359-z+\alpha+\gamma\\
v_{12.23}&=+0{,}145+w &\qquad v_{27.28}&=+0{,}646+\beta\\
v_{13.14}&=+0{,}102-m+n &\qquad v_{27.29}&=-1{,}007+\gamma\\
v_{14.16}&=+0{,}686-n+p &\qquad v_{28.29}&=-1{,}674-\beta+\gamma\\
v_{15.18}&=+0{,}951-o+r &\qquad v_{28.30}&=+2{,}319-\beta+\gamma+\delta\\
v_{15\;19}&=-0{,}835-o+s &\qquad v_{29.30}&=-0{,}930+\delta\\
v_{16.23}&=+0{,}535-p+w &\qquad v_{29.31}&=-1{,}390+\varepsilon\\
v_{17.18}&=-0{,}181-q+r &\qquad v_{30.31}&=+0{,}448-\delta+\varepsilon\\
v_{18.19}&=+0{,}753-r+s &\qquad v_{30.32}&=+0{,}942-\delta+\varepsilon+\zeta\\
v_{19.20}&=+0{,}295-s+t &\qquad v_{31.32}&=]-0{,}942+\zeta.\\
v_{20.21}&=]-0{,}224-t+u &\qquad &\\
\end{aligned}
\]
\par\medskip
\par\noindent\hspace*{\parindent}[Damit findet man, wenn die Gewichte der Fehlergleichungen sämmtlich
gleich 1 angenommen werden, die nachfolgenden Normalgleichungen, wobei
die Constanten in Einheiten der dritten Decimalstelle zu verstehen sind.]

\par\clearpage
\noindent\null\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 453}\par\medskip
{\setlength{\tabcolsep}{0pt}
\GaussNewcommand{\arraystretch}{1.25}
\GaussNewcommand{\GaussIXNormalTerm}[1]{\makebox[1.95em][r]{\(#1\)}}
\par\noindent
\begin{tabular}{@{}r*{14}{r}@{}}
\([0=\) & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+2a} & \GaussIXNormalTerm{-b} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+1} & \GaussIXNormalTerm{-a} & \GaussIXNormalTerm{+4b} & \GaussIXNormalTerm{-2c} & \GaussIXNormalTerm{-d} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-2b} & \GaussIXNormalTerm{+3c} & \GaussIXNormalTerm{+d} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-b} & \GaussIXNormalTerm{+c} & \GaussIXNormalTerm{+4d} & \GaussIXNormalTerm{-2e} & \GaussIXNormalTerm{-f} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+2} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-2d} & \GaussIXNormalTerm{+3e} & \GaussIXNormalTerm{+f} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+2} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-d} & \GaussIXNormalTerm{+e} & \GaussIXNormalTerm{+5f} & \GaussIXNormalTerm{-3g} & \GaussIXNormalTerm{-h} & \GaussIXNormalTerm{-i} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-3f} & \GaussIXNormalTerm{+4g} & \GaussIXNormalTerm{+h} & \GaussIXNormalTerm{+i} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-f} & \GaussIXNormalTerm{+g} & \GaussIXNormalTerm{+4h} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-2l} & \GaussIXNormalTerm{-m} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+2} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-f} & \GaussIXNormalTerm{+g} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+6i} & \GaussIXNormalTerm{-k} & \GaussIXNormalTerm{-3l} & \GaussIXNormalTerm{-m} & \GaussIXNormalTerm{-n}\\
\end{tabular}\par\smallskip
\par\noindent
\begin{tabular}{@{}r*{16}{r}@{}}
\(0=\) & \GaussIXNormalTerm{+1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-i} & \GaussIXNormalTerm{+5k} & \GaussIXNormalTerm{-3l} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-o} & \GaussIXNormalTerm{-p} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-3} & \GaussIXNormalTerm{-2h} & \GaussIXNormalTerm{-3i} & \GaussIXNormalTerm{-3k} & \GaussIXNormalTerm{+9l} & \GaussIXNormalTerm{+2m} & \GaussIXNormalTerm{+n} & \GaussIXNormalTerm{+o} & \GaussIXNormalTerm{+p} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+3} & \GaussIXNormalTerm{-h} & \GaussIXNormalTerm{-i} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+2l} & \GaussIXNormalTerm{+4m} & \GaussIXNormalTerm{-n} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-2} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-i} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+l} & \GaussIXNormalTerm{-m} & \GaussIXNormalTerm{+4n} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-p} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-k} & \GaussIXNormalTerm{+l} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+4o} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-r} & \GaussIXNormalTerm{-s} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+5} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-k} & \GaussIXNormalTerm{+l} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-n} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+4p} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-w}\\
\(0=\) & \GaussIXNormalTerm{-1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+2q} & \GaussIXNormalTerm{-r} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-3} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-o} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-q} & \GaussIXNormalTerm{+4r} & \GaussIXNormalTerm{-s} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-3} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-o} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-r} & \GaussIXNormalTerm{+4s} & \GaussIXNormalTerm{-t} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-2} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-s} & \GaussIXNormalTerm{+4t} & \GaussIXNormalTerm{-u} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-w}\\
\(0=\) & \GaussIXNormalTerm{-4} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-t} & \GaussIXNormalTerm{+4u} & \GaussIXNormalTerm{-v} & \GaussIXNormalTerm{-w}\\
\end{tabular}\par\smallskip
\par\noindent
\begin{tabular}{@{}r*{13}{r}@{}}
\(0=\) & \GaussIXNormalTerm{+2} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-u} & \GaussIXNormalTerm{+4v} & \GaussIXNormalTerm{-2w} & \GaussIXNormalTerm{-x} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+1} & \GaussIXNormalTerm{-p} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-t} & \GaussIXNormalTerm{-u} & \GaussIXNormalTerm{-2v} & \GaussIXNormalTerm{+6w} & \GaussIXNormalTerm{+x} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-v} & \GaussIXNormalTerm{+w} & \GaussIXNormalTerm{+3x} & \GaussIXNormalTerm{-y} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-x} & \GaussIXNormalTerm{+4y} & \GaussIXNormalTerm{-z} & \GaussIXNormalTerm{-\alpha}\\
\end{tabular}\par\smallskip
\par\noindent
\begin{tabular}{@{}r*{9}{r}@{}}
\(0=\) & \GaussIXNormalTerm{+2} & \GaussIXNormalTerm{-y} & \GaussIXNormalTerm{+4z} & \GaussIXNormalTerm{-2\alpha} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-\gamma} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-2} & \GaussIXNormalTerm{-y} & \GaussIXNormalTerm{-2z} & \GaussIXNormalTerm{+4\alpha} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+\gamma} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+3\beta} & \GaussIXNormalTerm{-2\gamma} & \GaussIXNormalTerm{-\delta} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-3} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-z} & \GaussIXNormalTerm{+\alpha} & \GaussIXNormalTerm{-2\beta} & \GaussIXNormalTerm{+4\gamma} & \GaussIXNormalTerm{+\delta} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-\beta} & \GaussIXNormalTerm{+\gamma} & \GaussIXNormalTerm{+4\delta} & \GaussIXNormalTerm{-2\varepsilon} & \GaussIXNormalTerm{-\zeta}\\
\(0=\) & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-2\delta} & \GaussIXNormalTerm{+3\varepsilon} & \GaussIXNormalTerm{+\zeta}\\
\(0=\)\makebox[0pt][l]{]} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-\delta} & \GaussIXNormalTerm{+\varepsilon} & \GaussIXNormalTerm{+2\zeta.}\\
\end{tabular}\par
}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 454}\hfill{\small\textbf{NACHLASS.\quad HÖHENMESSUNGEN.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}Es können noch die Correctionen angebracht werden:
\[
\begin{aligned}
f&=-0{,}001 & l&=-0{,}001 & q&=+0{,}001 & t&=+0{,}001\\
i&=-0{,}001 & m&=-0{,}001 & r&=+0{,}001 & u&=+0{,}001\\
k&=-0{,}001 & p&=-0{,}001 & s&=+0{,}001 & [\gamma&=+0{,}001].
\end{aligned}
\]
\par\noindent\hspace*{\parindent}[Demnach hat man den angenommenen Werthen für die Höhen der
Dreieckspunkte (Tabelle I) noch als Verbesserungen zuzufügen, wenn zugleich
\((1)=0\) gesetzt wird:
\[
\begin{aligned}
(1)&=\phantom{-}0 & (9)&=\phantom{-}0 & (17)&=\phantom{-}0 & (25)&=-0{,}001\\
(2)&=\phantom{-}0 & (10)&=-0{,}001 & (18)&=\phantom{-}0 & (26)&=-0{,}001\\
(3)&=\phantom{-}0 & (11)&=-0{,}001 & (19)&=\phantom{-}0 & (27)&=-0{,}001\\
(4)&=\phantom{-}0 & (12)&=-0{,}001 & (20)&=\phantom{-}0 & (28)&=-0{,}001\\
(5)&=\phantom{-}0 & (13)&=-0{,}002 & (21)&=\phantom{-}0 & (29)&=\phantom{-}0\\
(6)&=\phantom{-}0 & (14)&=-0{,}001 & (22)&=-0{,}001 & (30)&=\phantom{-}0\\
(7)&=-0{,}001 & (15)&=-0{,}001 & (23)&=-0{,}001 & (31)&=\phantom{-}0\\
(8)&=\phantom{-}0 & (16)&=-0{,}002 & (24)&=-0{,}001 & (32)&=\phantom{-}0\quad.]
\end{aligned}
\]
\par\medskip
\begin{center}\rule{.18\linewidth}{.4pt}\end{center}
\par\bigskip
\begin{center}\small\textbf{BEMERKUNGEN.}\end{center}
\begingroup
\footnotesize
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\par\noindent\hspace*{\parindent}Die Notiz [1] befindet sich auf einem einzelnen Blatte.
In der Formel II) derselben sowie in der unmittelbar vorhergehenden Formel für \(h\)
wurde ein Schreibfehler verbessert, an Stelle von \(\Delta\) steht im Original beidemal \(t\).
\par\noindent\hspace*{\parindent}Die Notizen [2] und [4] sind 2 Handbüchern, die Notiz [3] einem
Rechnungsheft zur hannoverschen Gradmessung entnommen.
\par\noindent\hspace*{\parindent}Die Formeln des Art. [2] ergeben sich unmittelbar aus den Entwickelungen
im Art. [1]. Aus der Formel, S. 446 oben,
\[
\left(\tfrac ab\right)^{1-n}\mathbin{.}\cos\alpha
=\left(\tfrac{a}{a+h}\right)^{1-n}\mathbin{.}\cos\alpha
=\cos(\alpha+(1-n)t)
\]
\noindent folgt für \(\alpha=0\):
\[
\left(\tfrac{a}{a+h}\right)^{1-n}=\cos(1-n)t.
\]
\par\noindent\hspace*{\parindent}Schreibt man nun \(R\) für \(a\), \(v\) für \(t\) und
\(\varepsilon\) für den Refractionscoefficienten \(n\), so folgt hieraus,
da \(v-\varepsilon v=\delta\) ist:
\[
\left(\tfrac{R}{R+h}\right)^{1-\varepsilon}=\cos\delta.
\]
\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{BEMERKUNGEN.\quad HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 455}\par\medskip
\begingroup
\footnotesize
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\par\noindent\hspace*{\parindent}Statt der im Art. [2] angegebenen Formel für
\(\dfrac{R+h}{R}\) hatte das Original:
\[
\frac{R+h}{R}=
\frac{\cos\dfrac{2-\varepsilon}{2-2\varepsilon}\mathbin{.}\delta}
     {\cos\dfrac{\varepsilon}{2-2\varepsilon}\mathbin{.}\delta}.
\]
\par\noindent\hspace*{\parindent}Die Formel für \(h'-h\) des Art. [4], die \textsc{Gauss} bei der
Berechnung der Höhenunterschiede seiner südlichen Hauptdreieckspunkte benutzt hat,
setzt die Erde innerhalb der in Betracht kommenden Länge des Lichtstrahls ebenfalls
als Kugel voraus. Es sei \(M\) der Mittelpunkt und \(R\) der Radius derselben,
ferner \(PM=R+h\) und \(P'M=R+h'\); \(z\) sei die Zenithdistanz des Lichtstrahls
von \(P'\) in \(P\) und \(z'\) die Zenithdistanz von \(P\) in \(P'\); die zugehörigen
Refractionswinkel seien \(\delta z\) und \(\delta z'\).
\par\noindent\hspace*{\parindent}Setzt man
\[
z+\delta z=90^{0}+a\quad\text{und}\quad z'+\delta z'=90^{0}+a',
\]
\noindent so ist im Dreieck \(PMP'\):
\[
h'-h=(2R+h+h')\operatorname{tang}\tfrac12(a'-a)\operatorname{tang}\tfrac12(a'+a),
\]
\noindent oder, da für kleine Winkel angenähert \(\operatorname{tang}x=x\,{}^3\!\surd\sec x^2\) ist,
\[
h'-h=(R+\tfrac12(h+h'))c\mathbin{.}\tfrac12(a'-a)
(\sec\tfrac12(a'-a)\sec\tfrac12(a'+a))^{\frac23},
\]
\noindent wobei der Winkel \(PMP'=c=a'+a\) ist.
\par\noindent\hspace*{\parindent}Wegen \(Rc=r\), und weil ausserdem für kleine Winkel
\[
(\sec\tfrac12(a'-a)\sec\tfrac12(a'+a))^2
=1+\tfrac12(a'a'+aa)=\sec a\sec a'
\]
\noindent ist, folgt hieraus:
\[
h'-h=\tfrac12(a'-a)(\sec a\sec a')^{\frac13}(r+\tfrac12(h+h')c).
\]
\par\noindent\hspace*{\parindent}\textsc{Gauss} hat bei den Berechnungen der Höhenunterschiede
die Refractionswinkel \(\delta z\) und \(\delta z'\) einander gleich gesetzt.
In den meisten Fällen ist zu dieser Berechnung die Formel
\[
h'-h=s\operatorname{tang}\tfrac12(z'-z)
\]
\noindent benutzt worden, in der \(s\) die Dreiecksseite bezeichnet.
\par\noindent\hspace*{\parindent}Die Tabellen in der Notiz [5] über die Höhenausgleichung der
Dreieckspunkte sind nach Aufzeichnungen auf einer Seite des Handbuchs mit dem Titel:
»Aufsätze, Notizen und Rechnungen, zur Mathematik gehörig« zusammengestellt;
die Bezeichnungen der Columnen wurden ihnen zugefügt. Die Vollendung dieser
Ausgleichung ist von \textsc{Gauss} angezeigt in dem Briefe an \textsc{Olbers} vom
2. April 1826 (S. 377). Dass die benutzten Näherungswerthe (in der ersten Tabelle)
nahezu mit den Ausgleichungswerthen übereinstimmen, rührt daher, dass wahrscheinlich
schon eine Ausgleichung vorher gegangen ist. Auch bei den Ausgleichungen der
Stationsbeobachtungen findet man häufig, dass \textsc{Gauss} nach vollendeter
Ausgleichung nochmals die Fehler- und Normalgleichungen aufgestellt hat
(vergl. die Stationsausgleichungen für Brillit und Wilsede, S. 265/270).
In den Fehlergleichungen, S. 451/452, sind mehrere Schreibfehler berichtigt worden.
\par\noindent\hspace*{\parindent}Bringt man in diesen Fehlergleichungen die Werthe der Correctionen an,
so ergibt sich der mittlere Fehler eines ausgeglichenen Höhenunterschiedes
\[
=\surd\frac{100{,}3719}{71-31}=\pm1{,}584\,\text{m}.
\]
\par\noindent\hspace*{\parindent}Es sei noch erwähnt, dass die Höhenwinkel in der Regel aus
20 Repetitionen erhalten sind.
\par\noindent\hspace*{\parindent}Die im Briefe an \textsc{Olbers} vom 19. Februar 1825, S. 373/374,
mitgetheilten Höhenangaben sind vorläufige Werthe.\hfill\textsc{Krüger.}\par
\endgroup
\par\medskip
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 456}\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\null\par\medskip
\vspace*{.23\textheight}
\begin{center}
[Tafeln für barometrisches Höhenmessen.]
\par\bigskip
{\footnotesize
\begin{tabular}{c}
\hline
Astronomisches Jahrbuch für das Jahr 1818.\quad Berlin 1815.\quad S. 169---172.\\
\hline
\end{tabular}}
\end{center}
\par\noindent\hspace*{\parindent}Das Höhenmessen mit dem Barometer ist zwar kein astronomischer Gegenstand,
indessen wird unter den Lesern des Jahrbuchs keiner sein, für den nicht auch jenes Interesse hätte,
und so glaube ich wird diesen die Mittheilung einer kleinen Tafel dafür nicht unlieb sein,
die ich vor einiger Zeit zu meinem eigenen Gebrauch berechnet habe. \textls[120]{Mir} ist dieselbe
bequemer als alle weitläuftigen Hülfstafeln; sie gibt in völliger Strenge den
\textsc{Laplace}schen Ausdruck wieder. Man hat auch bei andern Gelegenheiten, z.\ B.\ der Aberration,
Nutation, correspondirenden Sonnenhöhen, die neu eingerichteten Tafeln, die in Verbindung mit
Logarithmentafeln das gesuchte möglichst bequem geben, mit Beifall aufgenommen; ich hoffe,
dass dies auch bei den gegenwärtigen der Fall sein wird, wovon man sich leicht eine Abschrift auf
das weisse Blatt derjenigen Logarithmentafel setzen kann; an die man gewöhnt ist.
\begin{center}Tafel I.\end{center}

{\centering
\setlength{\tabcolsep}{.75em}
\begin{tabular}{@{\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt}}
\noalign{\hrule height .8pt}
\rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)} & \rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)} & \rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)} & \rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)}\\
\hline
\rule{0pt}{1.35\baselineskip}\(-10^{0}\) & \(4{,}25337\) & \(-5^{0}\) & \(4{,}25892\) & \(0^{0}\) & \(4{,}26439\) & \(+5^{0}\) & \(4{,}26980\)\\
\(-9\) & \(4{,}25448\) & \(-4\) & \(4{,}26002\) & \(+1\) & \(4{,}26548\) & \(+6\) & \(4{,}27087\)\\
\(-8\) & \(4{,}25560\) & \(-3\) & \(4{,}26111\) & \(+2\) & \(4{,}26658\) & \(+7\) & \(4{,}27195\)\\
\(-7\) & \(4{,}25671\) & \(-2\) & \(4{,}26220\) & \(+3\) & \(4{,}26765\) & \(+8\) & \(4{,}27301\)\\
\(-6\) & \(4{,}25781\) & \(-1\) & \(4{,}26330\) & \(+4\) & \(4{,}26872\) & \(+9\) & \(4{,}27408\)\\
\(-5\) & \(4{,}25892\) & \(0\) & \(4{,}26439\) & \(+5\) & \(4{,}26980\) & \(+10\) & \(4{,}27514\)\\
\end{tabular}\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 457}\par\medskip

{\centering
\setlength{\tabcolsep}{.75em}
\begin{tabular}{@{\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt}}
\noalign{\hrule height .8pt}
\rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)} & \rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)} & \rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)} & \rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)}\\
\hline
\rule{0pt}{1.35\baselineskip}\(+10^{0}\) & \(4{,}27514\) & \(+20^{0}\) & \(4{,}28564\) & \(+30^{0}\) & \(4{,}29588\) & \(+40^{0}\) & \(4{,}30589\)\\
\(11\) & \(4{,}27620\) & \(21\) & \(4{,}28667\) & \(31\) & \(4{,}29689\) & \(41\) & \(4{,}30688\)\\
\(12\) & \(4{,}27726\) & \(22\) & \(4{,}28770\) & \(32\) & \(4{,}29790\) & \(42\) & \(4{,}30787\)\\
\(13\) & \(4{,}27832\) & \(23\) & \(4{,}28874\) & \(33\) & \(4{,}29891\) & \(43\) & \(4{,}30885\)\\
\(14\) & \(4{,}27937\) & \(24\) & \(4{,}28976\) & \(34\) & \(4{,}29991\) & \(44\) & \(4{,}30984\)\\
\(15\) & \(4{,}28042\) & \(25\) & \(4{,}29079\) & \(35\) & \(4{,}30092\) & \(45\) & \(4{,}31082\)\\
\(16\) & \(4{,}28147\) & \(26\) & \(4{,}29181\) & \(36\) & \(4{,}30192\) & \(46\) & \(4{,}31179\)\\
\(17\) & \(4{,}28251\) & \(27\) & \(4{,}29283\) & \(37\) & \(4{,}30291\) & \(47\) & \(4{,}31277\)\\
\(18\) & \(4{,}28356\) & \(28\) & \(4{,}29385\) & \(38\) & \(4{,}30391\) & \(48\) & \(4{,}31374\)\\
\(19\) & \(4{,}28460\) & \(29\) & \(4{,}29487\) & \(39\) & \(4{,}30490\) & \(49\) & \(4{,}31471\)\\
\(20\) & \(4{,}28564\) & \(30\) & \(4{,}29588\) & \(40\) & \(4{,}30589\) & \(50\) & \(4{,}31568\)\\
\end{tabular}\par}
\par\bigskip
\begin{center}
Tafel II.\par\medskip
Correction von \(A\).\quad Argument: die Polhöhe.
\end{center}
{\centering
\setlength{\tabcolsep}{.85em}
\begin{tabular}{r|r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r|r}
Polh. & \makebox[1.7em][c]{\(+\)} & &
Polh. & \makebox[1.7em][c]{\(+\)} & &
Polh. & \makebox[1.7em][c]{\(+\)} & \\[4pt]
\(0^{0}\) & \(124\) & \(90^{0}\) & \(15^{0}\) & \(107\) & \(75^{0}\) & \(30^{0}\) & \(62\) & \(60^{0}\)\\
\(1\) & \(123\) & \(89\) & \(16\) & \(105\) & \(74\) & \(31\) & \(58\) & \(59\)\\
\(2\) & \(123\) & \(88\) & \(17\) & \(102\) & \(73\) & \(32\) & \(54\) & \(58\)\\
\(3\) & \(123\) & \(87\) & \(18\) & \(100\) & \(72\) & \(33\) & \(50\) & \(57\)\\
\(4\) & \(122\) & \(86\) & \(19\) & \(.97\) & \(71\) & \(34\) & \(46\) & \(56\)\\
\(5\) & \(122\) & \(85\) & \(20\) & \(95\) & \(70\) & \(35\) & \(42\) & \(55\)\\
\(6\) & \(121\) & \(84\) & \(21\) & \(92\) & \(69\) & \(36\) & \(38\) & \(54\)\\
\(7\) & \(120\) & \(83\) & \(22\) & \(89\) & \(68\) & \(37\) & \(34\) & \(53\)\\
\(8\) & \(119\) & \(82\) & \(23\) & \(86\) & \(67\) & \(38\) & \(30\) & \(52\)\\
\(9\) & \(118\) & \(81\) & \(24\) & \(83\) & \(66\) & \(39\) & \(26\) & \(51\)\\
\(10\) & \(116\) & \(80\) & \(25\) & \(79\) & \(65\) & \(40\) & \(21\) & \(50\)\\
\(11\) & \(115\) & \(79\) & \(26\) & \(76\) & \(64\) & \(41\) & \(17\) & \(49\)\\
\(12\) & \(113\) & \(78\) & \(27\) & \(73\) & \(63\) & \(42\) & \(13\) & \(48\)\\
\(13\) & \(111\) & \(77\) & \(28\) & \(69\) & \(62\) & \(43\) & \(9\) & \(47\)\\
\(14\) & \(109\) & \(76\) & \(29\) & \(65\) & \(61\) & \(44\) & \(4\) & \(46\)\\
\(15\) & \(107\) & \(75\) & \(30\) & \(62\) & \(60\) & \(45\) & \(0\) & \(45\)\\
\rule{0pt}{1.35\baselineskip} & \makebox[1.7em][c]{\(-\)} & Polh &
& \makebox[1.7em][c]{\(-\)} & Polh. &
& \makebox[1.7em][c]{\(-\)} & Polh.\\
\end{tabular}\par}
\par\bigskip\noindent\hspace*{.03\linewidth}{\footnotesize IX.}\hfill{\footnotesize 58}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 458}\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\null\par\medskip
\begin{center}
{\large Tafel III.}\par\medskip
\begingroup\setlength{\tabcolsep}{12pt}\GaussNewcommand{\arraystretch}{1.05}
\begin{tabular}{r|r@{\hspace{12pt}\vrule width .9pt\hspace{12pt}}r|r@{\hspace{12pt}\vrule width .9pt\hspace{12pt}}r|r}
&$+$&&$+$&&$+$\\
1,9&1&2,8&4&3,4&17\\
2,3&1&2,9&5&3,5&22\\
2,4&2&3,0&7&3,6&27\\
2,5&2&3,1&9&3,7&34\\
2,6&3&3,2&11&3,8&43\\
2,7&3&3,3&14&3,9&54\\
2,8&4&3,4&17&&\\
\end{tabular}\endgroup
\par\bigskip\bigskip
{\large Gebrauch der Tafeln.}
\end{center}
\par\noindent\hspace*{\parindent}$t$, $t'$ Temperatur der Luft; $T$, $T'$ Temperatur des Quecksilbers (nach Réaumur); $b$, $b'$ Barometerstand (in \textls[120]{beliebigem} Maass).

\par\noindent\hspace*{\parindent}Man vermindere $\log b$ und $\log b'$ resp. um $10T$, $10T'$ (als Einheiten der $5^{\mathrm{ten}}$ Decimale betrachtet), und ziehe die so corrigirten Logarithmen von einander ab; der Unterschied sei $=u$. Man addire $\log u$ und $A$, nachdem man, wenn man es für nöthig hält, letzteres nach der zweiten Tafel (die, ebenso wie die dritte, Einheiten in der $5^{\mathrm{ten}}$ Decimale gibt) corrigirt hat; die Summe sei $=v$; diese Grösse erhält noch eine kleine Correction aus Tafel III, von der $v$ selbst das Argument ist. Das so corrigirte $v$ ist der Logarithm des Höhenunterschiedes in Metern. Verlangt man denselben in Toisen, so wird zum Logarithmen noch $9{,}71018$ addirt.
\par\medskip
\noindent\hspace*{.5em}\begin{tabular}{l@{\quad}l@{\quad}l@{\quad}l@{\quad}l}
Beispiel.&$t=15^\circ{,}3,$&$T=14{,}9,$&$b=735{,}581\,\mathrm{mm},$&Polhöhe $=45^\circ$.\\
&$t'=3{,}2,$&$T'=7{,}8,$&$b'=537{,}203$&
\end{tabular}
\par\noindent\hspace*{1.5cm}\begingroup\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{r@{\ }c@{\ }r@{\quad}c@{\ }r@{\ }l}
$\log b$&$=$&$2{,}86663$&Corr.&$-149$&\\
$\log b'$&$=$&$2{,}73014$&»&$-78$&\\\cline{2-3}\cline{5-5}
&&$0{,}13649$&»&$-71$&\qquad .\\
$u$&$=$&$0{,}13578$&&&\\\cline{2-3}
$\log u$&$=$&$9{,}13284$&&&\\
$A$&$=$&$4{,}28408$&&&\\
Corr.&$=$&$0$&&&\\\cline{2-3}
$v$&$=$&$3{,}41692$&Corr.&$+18$&$.\ .\ .\ .\ 3{,}41710=\log2612{,}8\,\mathrm{m}.$
\end{tabular}\endgroup
\begin{center}\rule{3.5cm}{.4pt}\end{center}

\clearpage\null\vspace*{6.7cm}
\begin{center}{\fontsize{24}{30}\selectfont\textls[160]{HELIOTROP.}}\end{center}
\par\vspace*{11cm}\noindent\makebox[.86\linewidth][r]{58\textsuperscript{*}}\par
\clearpage\null
\clearpage\vspace*{2.7cm}
\begin{center}
\begin{tabular}{c}\hline
\small\textbf{Göttingische gelehrte Anzeigen.\quad 126. Stück.\quad 9. August 1821.\quad S. 1249--1254.}\\\hline
\end{tabular}\par\bigskip
{\large [Über den Heliotrop.]}
\end{center}
\par\noindent\hspace*{\parindent}Den Kennern der höhern Geodäsie sind die Schwierigkeiten bekannt, sich zur Bildung \textls[120]{grosser} Dreiecke recht zweckmässige Zielpunkte zu verschaffen. Hohe Kirchthürme finden sich in manchen Gegenden nicht in dazu schicklichen Lagen, und auch die vorhandenen bieten oft nicht die gewünschte Gelegenheit zur Aufstellung der Instrumente und zum Centriren der gemessenen Winkel dar; auch ist ihr Bau öfters nicht in dem Maasse regelmässig, wie es zur Erreichung der äussersten Schärfe wünschenswerth ist. Besonders gebaute Signalthürme haben, auch abgesehen von dem Aufwand an Geld und Zeit, welchen ihre Erbauung kostet, mit den Kirchthürmen das gemein, dass sie in solchen Fällen, wo sie sich auf nahen dunkeln Hintergrund projiciren, in beträchtlichen Entfernungen schwer zu sehen und zu pointiren sind, und wenn man ihnen eine helle Farbe gibt, nach der verschiedenen Beleuchtung von der Sonne eine veränderliche höchst nachtheilige Phase zeigen. Ja selbst die vollkommensten Signalthürme, geschwärzte, die sich gegen den Himmel projiciren, sind in \textls[120]{sehr} grossen Entfernungen, wenn man zugleich eine von der Sonne beleuchtete und eine im Schatten befindliche Seitenfläche sieht, nicht gänzlich von einer beschwerlichen Phase frei. Die Messungen bei Nacht mit Hülfe \textsc{Argand}scher Lampen sind zwar diesen Fehlern nicht unterworfen, haben aber dagegen, besonders auf schwer zugänglichen Bergen, andere Inconvenienzen, die zu sehr von selbst einleuchten, als dass es nöthig wäre, sie hier zu berühren.

\par\noindent\hspace*{\parindent}Diese Betrachtungen haben den Hrn. Hofrath \textsc{Gauss} veranlasst, für die

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 462}\hfill{\small\textbf{HELIOTROP.}}\hfill\null\par\medskip
\noindent auf allerhöchsten Befehl im Königreich Hannover auszuführende Gradmessung, auf ein neues Hülfsmittel zu denken, welches, wenn auch nur neben dem genannten, mit Vortheil für die Triangulirung im Grossen anzuwenden wäre. Der Erfolg davon hat seine Erwartungen noch weit übertroffen.

\par\noindent\hspace*{\parindent}Eine auf photometrische Gründe gestützte Untersuchung hatte ihm schon früher die Überzeugung gegeben, dass das von einem nur sehr kleinen Planspiegel reflectirte Sonnenlicht auch in den allergrössten Entfernungen, welche nur bei Triangulirungen vorkommen können, noch hinlängliche Kraft haben müsse, um den schönsten Zielpunkt abzugeben. Um diese Idee zu benutzen, kam es darauf an, ein Instrument anzugeben, mit dessen Hülfe das Sonnenlicht überall genau in jede nöthige Richtung gelenkt werden kann. Es war zugleich die Bedingung zu erfüllen, dass ein solches Instrument überall leicht aufgestellt und gehandhabt werden kann, und dass der Mittelpunkt des reflectirenden Spiegels während der Bewegungen, die gemacht werden müssen, um der fortrückenden Sonne gleichsam zu folgen, stets in absoluter Ruhe bleibt. Ein solches Instrument, welches diese \textls[120]{Lenkung des Sonnenlichts} in jede beliebige Richtung aufs vollkommenste und auf die angezeigte Art auszuführen dient, scheint am schicklichsten den Namen eines \textls[120]{Heliotrops} zu führen, zum wenigsten ebenso schicklich wie zwei bekannte Producte des Pflanzen- und Mineralreichs.

\par\noindent\hspace*{\parindent}Das weitere Nachdenken über diesen Gegenstand hat den Hrn. Hofrath \textsc{Gauss} auf zwei ganz verschiedene Einrichtungen eines Heliotrops geführt; nach der einen ist ein solches Instrument von unserm geschickten Hrn. Inspector \textsc{Rumpf} bereits vortrefflich ausgeführt, und an einem zweiten nach der andern Einrichtung wird von demselben Künstler jetzt gearbeitet. Eine vollständige Beschreibung, die für unsere Blätter sich nicht eignen würde, wird an einem andern Ort gegeben werden. --- Um, noch ehe der erwähnte Heliotrop vollendet war, wirkliche Versuche über die Kraft des reflectirten Sonnenlichts anstellen zu können, kam Hr. Hofrath \textsc{Gauss} noch auf eine dritte Idee, vermittelst welcher jeder Spiegelsextant zu einem ziemlich vollkommenen Heliotrop eingerichtet werden kann, ja allenfalls ohne allen Zusatz, wenn er nur auf ein gutes Stativ gesetzt werden kann, als Heliotrop zu gebrauchen ist. Hr. Hofrath \textsc{Gauss} liess nemlich durch Hrn. Inspector \textsc{Rumpf} an dem grossen Spiegel eines Sextanten einen dritten Planspiegel so befestigen, dass dessen

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 463}\par\medskip
\noindent Ebene auf der Ebene des Sextanten senkrecht ist, und mit der Ebene des grossen Spiegels einen Winkel macht, der dem Complement des Winkels der Gesichtslinie (die nöthigenfalls erst durch eingezogene feine Kreuzfäden zu bilden ist) gegen die Ebene des kleinen Spiegels zum rechten Winkel gleich ist. Sobald ein solcher Sextant in eine solche Lage gebracht ist, als wollte man die Distanz eines Objects vom Mittelpunkt (ja, insofern alles gut gearbeitet und berichtigt ist, nur von irgend einem Punkt) der Sonnenscheibe messen, gleichviel, welches von beiden direct gesehen wird, reflectirt jener dritte Spiegel das Sonnenlicht nach dem Objecte zu. Steht ein solcher Sextant auf einem guten Stativ, so ist es einer etwas geübten Hand nicht schwer, das reflectirte Sonnenlicht ununterbrochen nach dem gewünschten Punkte hin zu senden. Ist der dritte Spiegel nicht vorhanden, so kann der grosse Spiegel selbst seine Stelle vertreten, wenn man bei völlig unverrückter Ebene die Alhidade um den vorhin erwähnten Winkel schnell vorwärts schiebt (oder nominell auf dem Gradbogen um den doppelten Winkel). Bei dieser letzten Art ist offenbar nur eine unterbrochene Reflexion zu bewirken; doch kann eine geübte Hand, bei Anwendung der nöthigen Sorgfalt und einiger kleiner Kunstgriffe, die hier anzuführen zu weitläuftig sein würde, die Reflexion des Sonnenlichtes nach dem vorgeschriebenen Punkte wohl jedesmal zwei Minuten und darüber anhaltend machen. Beide letztere Arten haben übrigens offenbar die kleine Unvollkommenheit, dass, insofern das Stativ fest steht, der Mittelpunkt des reflectirenden Spiegels nicht in absoluter Ruhe bleibt. In den meisten Fällen wird jedoch dies fast von gar keiner Erheblichkeit sein, so wie man, wenn man es für nöthig hält, auch leicht fortwährend etwas nachhelfen oder davon Rechnung tragen könnte. Auch ist die Anwendbarkeit davon natürlich auf die Winkelentfernung der Sonne vom Object beschränkt, welche die Grösse des Gradbogens des Sextanten vorschreibt.

\par\noindent\hspace*{\parindent}Ehe wir den Erfolg der Versuche, die mit dem Heliotrop angestellt sind, hier anführen, bemerken wir, dass alle zur Reflexion angewandten Spiegel eine Breite von 2 Zoll und eine Höhe von $1\frac14$ Zoll haben. Die Erfahrung hat bestätigt, was Hr. Hofrath \textsc{Gauss} schon aus photometrischen Gründen vorausberechnet hatte, dass bei nur einigermaassen günstigen Umständen grössere Dimensionen ganz unnöthig sein würden, wenigstens für den geodätischen Gebrauch. Bei der zweiten oben erwähnten Einrichtung kann man, übrigens
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 464}\hfill{\small\textbf{HELIOTROP.}}\hfill\null\par\medskip
\noindent auch nach Gefallen und ohne die Dimensionen des Instruments sonst zu vergrössern, einen grössern Spiegel anbringen lassen.
\begin{center}
\begin{tikzpicture}[x=.007cm,y=-.007cm,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (2030,910);
\draw[line width=.65pt] (655,75) circle[radius=.238cm];
\fill (655,75) circle[radius=.0301cm];
\draw[line width=.45pt] (702,125)--(1165,750);
\draw[line width=.45pt] (78,750)--(1165,750)--(1976,740);
\draw[line width=.65pt] (644,735)--(977,735)--(979,740)--(979,760)--(975,765)--(646,766)--(641,760)--(641,741)--cycle;
\draw[line width=.65pt] (608,743)--(641,741)--(642,759)--(610,759)--(606,754)--cycle;
\draw[line width=.5pt] (877,618)--(1413,858);
\draw[line width=.5pt] (1234,607)--(1102,868);
\draw[line width=.5pt,dash pattern=on 0pt off 2.7pt] (884,634)--(1403,867);
\draw[line width=.5pt,dash pattern=on 0pt off 2.7pt] (1239,618)--(1116,867);
\end{tikzpicture}
\end{center}
\par\noindent\hspace*{\parindent}In der Distanz von der hiesigen Sternwarte zum Hohehagen, einem Hauptdreieckspunkte der Gradmessung, (beinahe 2 geographische Meilen) war das Licht vom Heliotrop selbst sowohl, als das von dem zum Heliotrop eingerichteten Sextanten mit blossen Augen, wenn die Sonne hell schien, überaus schön zu sehen; im Fernrohr des Theodolithen war es im Grunde zu stark, und dagegen gab bloss das reflectirte Licht von einer hellen Wolke den schönsten Zielpunkt, der sich denken lässt. Offenbar kann übrigens das reflectirte Sonnenlicht selbst, wo man es wünscht, leicht durch Bedeckung eines Theils des Spiegels nach Gefallen gemässigt werden.

\par\noindent\hspace*{\parindent}In der Entfernung des Hils (eines andern Hauptdreieckspunktes) zum Meridianzeichen der Sternwarte, sehr nahe 5 geographische Meilen, war das Licht beider Instrumente gleichfalls noch mit blossen Augen wie ein schönes Sternchen vortrefflich zu sehen, und bot im Fernrohr des Theodolithen den herrlichsten Zielpunkt dar. Zuweilen bei nebliger Luft, wo von dem Bergrücken des Hils im Fernrohr des Theodolithen ebenso wenig, wie von dem dort erbauten Signalthurm nur eine Spur zu erkennen war, schien das Licht des Heliotrops wie ein prachtvoller Stern im blauen Himmel zu schweben.

\par\noindent\hspace*{\parindent}Die wichtigsten Versuche sind nur erst in den letzten Tagen angestellt. Hr. Professor \textsc{Encke}, Vorsteher der Seeberger Sternwarte, war auf die Einladung des Hrn. Hofrath \textsc{Gauss} hieher gekommen, um den Gebrauch des Spiegelsextanten, ohne dritten Spiegel, als Heliotrop, und die dabei anzuwendenden

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 465}\par\medskip
\noindent kleinen Kunstgriffe kennen zu lernen, und begab sich sodann auf den Inselsberg, während Hr. Hofrath \textsc{Gauss} die Messungen auf dem Hohehagen anfing. Jener sandte das Sonnenlicht mit dem als Heliotrop gebrauchten Sextanten absatzweise nach dem Hohehagen (Entfernung 85000 Meter oder $11\frac12$ geogr. Meilen), von wo das Sonnenlicht mit dem eigentlichen Heliotrop nach dem Inselsberge gelenkt wurde. Die Versuche und Beobachtungen sind vom 19. bis 29. Julius unter abwechselnd ungünstigen und günstigen Umständen fortgesetzt und haben den allererwünschtesten Erfolg gehabt. Beide Beobachter haben durch das heliotropische Licht die allerschönsten Zielpunkte erhalten, die sich nur irgend denken lassen; häufig erschien es wie ein schönes Sternchen, während man in demselben Fernrohr den Umriss des Berges kaum oder gar nicht wahrnehmen konnte; der eine Beobachter befand sich zuweilen in Nebel und Regen, während das Heliotroplicht von drüben kräftig durchdrang. Ja einige Male glaubten mehrere Anwesende auf dem Hohehagen von vorzüglich scharfer Gesichtskraft das Lichtpünktchen auf dem Inselsberge mit blossen Augen zu erkennen. Wir können noch hinzusetzen, dass die Winkelmessungen selbst, die sich auf das Heliotroplicht bezogen, beiderseitig eine Übereinstimmung gewährt haben, wie sie in einer so grossen Entfernung von keinem andern Signal, es sei denn bei ganz besonders günstigen Umständen, hätte erwartet werden dürfen.

\par\noindent\hspace*{\parindent}Diese Erfahrungen setzen bereits ausser Zweifel, dass bei Anwendung des Heliotroplichts es für die Grösse zu bildender Dreiecke keine Grenzen weiter geben wird, als die die Krümmung der Erde setzt.

\par\noindent\hspace*{\parindent}So wie das Bedürfniss der höhern Geodäsie dieses Instrument veranlasst hat, so beschränken wir uns hier auf Erzählung obiger Erfahrungen, ohne die sich von selbst darbietende Aussicht zu dem künftigen vielleicht noch wichtigern Gebrauch eines den Raum so kräftig durchdringenden Mittels zu telegraphischen Signalisirungen in Krieg und Frieden jetzt weiter zu verfolgen.
\par\vfill\noindent\makebox[0pt][l]{IX.}\makebox[.86\linewidth][r]{59}\par

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 466}\hfill{\small\textbf{HELIOTROP.}}\hfill\null\par\bigskip\bigskip
\begin{center}
\begin{tabular}{c}\hline
\small\textbf{Astronomisches Jahrbuch für das Jahr 1825.\quad Berlin 1822.\quad S. 103 und 104.}\\\hline
\end{tabular}\par\bigskip
{\large Erfindung eines Heliotrops,\\
vom Hrn. Hofrath Ritter \textsc{Gauss} in Göttingen unterm 26. December 1821\\
eingesandt.}
\end{center}
\par\noindent\hspace*{\parindent}Sie werden mich wegen meines so langen Stillschweigens entschuldigt halten, wenn ich Ihnen sage, dass ich den grössten Theil des Jahres von hier abwesend gewesen bin, und selbst noch im Spätherbst eine Reise nach Altona zur Empfangnahme des \textsc{Ramsden}schen Zenithsectors gemacht habe, von wo ich erst vor kurzem hieher zurückgekommen bin.

\par\noindent\hspace*{\parindent}Bei meiner Triangulation, wo ich bisher an fünf Dreieckspunkten die Winkel gemessen habe, habe ich die Dreiecke so gross wie möglich zu machen gesucht. Über das neue von mir zu diesem Behuf angewandte Hülfsmittel, den \textls[120]{Heliotrop}, und die ersten damit gemachten ins Grosse gehenden Versuche werden Sie die Nachricht in Nr. 126 der hiesigen gelehrten Anzeigen gelesen haben. Seit der Zeit habe ich davon beständig Gebrauch gemacht, nicht allein als Zielpunkt beim Winkelmessen, sondern auch mit nicht weniger glücklichem Erfolg zu telegraphischen Signalisirungen. Die gewaltige Wirkung des reflectirten Sonnenlichts von einem Spiegel von 2 Zoll Breite und $1\frac14$ Zoll Höhe, welches in Entfernungen von 5, 6, $7\frac12$, ja einmal von $9\frac13$ geographischen Meilen mit \textls[120]{blossen Augen} gesehen wurde, pflegt diejenigen, die es zum ersten Male erfahren, und nicht durch theoretische Berechnung darauf vorbereitet sind, gewöhnlich in Erstaunen zu setzen. Bei einem nur einigermaassen günstigen Zustande der Luft gibt es jetzt für die Grösse der Dreiecksseiten keine Grenzen mehr, als die die Krümmung der Erde setzt, zumal wenn man, wie ich es bei zwei neu angefertigten Heliotropen von ganz verschiedener Construction gethan habe, den Spiegeln noch etwas grössere Dimensionen gibt.
\begin{center}\rule{3.5cm}{.4pt}\end{center}

\par\clearpage
\noindent\null\hfill{\small\textbf{BRIEFWECHSEL.\quad HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 467}\par
\vspace*{4.2cm}
\begin{center}{\fontsize{19}{24}\selectfont\textls[80]{BRIEFWECHSEL.}}\end{center}
\vspace*{1.5cm}
\begin{center}{\large\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 1. Julius 1821.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Es lag mir inzwischen daran, vorerst nur über die Strahlkraft der Spiegel selbst einige Erfahrungen zu erhalten. Ich habe erst mancherlei versucht. Ich befestigte einen Spiegel am Deckel des Fernrohrs eines Theodolithen und suchte durch im voraus mühsam berechnete Azimuthe und Höhen dem Spiegel die richtige Lage zu geben, um das Licht nach einer bestimmten Richtung zu werfen. Dies misslang aber gänzlich. Der Deckel, etwas hart gehend, konnte nicht mit Sicherheit immer wieder in dieselbe Lage gebracht werden, sondern es blieben darin Differenzen von $20'$, die dies Verfahren ganz unbrauchbar machten, wenn nicht der Spiegel auf eine solidere Art am Fernrohr befestigt wurde, so dass dieses offen blieb. Inzwischen brachte mich der Verdruss über die verlorne Mühe auf eine andere Idee, die vollkommen gelungen ist. Der blosse Spiegelsextant auf einem guten Stativ leistet schon das Verlangte, obwohl nicht so vollkommen wie ein eigentlicher Sonnenspiegel. Ist der Winkel, den die Gesichtslinie (die, wenn sie nicht schon vorhanden, erst durch einen Faden oder ein Fadenkreuz dargestellt werden muss) mit dem kleinen Spiegel macht, $=90^\circ-a$, und ist Sonnenbild und Object, wohin das Licht zu werfen, auf gewöhnliche Art zur Berührung gebracht, als wollte man den Winkel messen --- gleichviel ob ersteres oder letzteres direct gesehen ---, so braucht man nur bei unverrückter Ebene die Alhidade um $a$ (oder nominell $2a$) vorzurücken und hat seinen Zweck erreicht. Man kann bei einiger Übung die Stellung leicht so machen, dass jene Coincidenz
\par\medskip\noindent\makebox[.86\linewidth][r]{59\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 468}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip
\noindent erst nach ein paar Minuten eintreffen würde, und wenn man sich dann beeilt, abzulesen und die Alhidade vorzurücken, so gelingt es wohl, dass der Beobachter an dem Ort, wohin das Licht geworfen wird, über 2 Minuten den vollen Glanz geniesst. Offenbar ist die Mühe ohne Vergleich geringer, wenn sogleich am grossen Spiegel, senkrecht auf der Ebene des Sextanten, unter der Neigung $a$ ein dritter Spiegel befestigt ist. Der Sextant wird dadurch ein vollkommener Sonnenspiegel, und steht nur deswegen sehr nach, weil theils das kleine Fernrohr mit seinem halben Licht nicht auf sehr grosse Distanzen trägt, und theils, weil dieser dritte Spiegel bei den Bewegungen des Sextanten auf seinem Stativ nicht in Ruhe bleibt. Ich denke jedoch behuf der Contresignale an meinem Sextanten einen solchen dritten Spiegel anbringen zu lassen.

\par\noindent\hspace*{\parindent}Bei den kleinen bisher angestellten Versuchen ist es nun so gegangen: \textls[120]{Zuerst}, bloss auf der Terrasse der Sternwarte, Distanz 60 Meter, war das Licht so, dass man auch nicht einen Augenblick ohne Schmerz hinsehen durfte. \textls[120]{Zweitens} etwas abwärts, Distanz 150 Meter, war das nur ein paar Secunden fortgesetzte Hinsehen dem Auge peinlich. Nur diese beiden Versuche habe ich selbst gemacht, da ich bisher niemand habe, der die Stellung machen könnte, und also dies selbst thun musste. (Es würde besser sein, einen andern dazu abzurichten, wenn nicht das Stativ sehr unvollkommen balancirt wäre, so dass es, wenn die Versuche nicht völlig misslingen sollen, mit äusserst leichter Hand behandelt werden muss; wenn ein dritter Spiegel erst da ist, fällt offenbar diese Schwierigkeit weg.) Bei den folgenden Versuchen haben theils der jetzt hier angesetzte Professor \textsc{Ulrich}, theils Hr. Lieutenant \textsc{Hartmann} beobachtet.

\par\noindent\hspace*{\parindent}Beim \textls[120]{dritten} Versuch war die Distanz 300 Meter. Hr. Professor \textsc{Ulrich} beschrieb das Licht als herrlich und beim anhaltenden Hinsehen dem Auge beschwerlich.

\par\noindent\hspace*{\parindent}Vorgestern \textls[120]{ein vierter Versuch}, auf die Distanz 2000 Meter. Hr. Professor \textsc{Ulrich} qualificirte das Licht wieder als herrlich und verglich es mit einem 3-fachen Glanze der Venus, wie sie, wenn sie am schönsten ist, bei Nacht erscheint. Sein Begleiter habe nicht genug sein Erstaunen zu erkennen geben können, wie ein solcher Glanz hervorgebracht sei.

\par\noindent\hspace*{\parindent}Gestern \textls[120]{fünfter Versuch}, am Platz des künftig zu errichtenden \textls[120]{süd-}

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 469}\par\medskip
\noindent\textls[120]{lichen} Meridianzeichens, wo ich eine beträchtliche Waldung habe durchhauen lassen müssen, Distanz 11890 Meter. Hr. Lieutenant \textsc{Hartmann} betitelt das Licht wieder als \textls[120]{herrlich} und meint, dass es an Intensität wohl noch der Venus in der Abenddämmerung gleich gekommen, aber für das Auge, wie er sich ausdrückte, \textls[120]{beleidigender} gewesen sei. Es versteht sich, dass alle diese Beobachtungen mit blossen Augen gemacht sind. Ein Arbeiter, den er bei sich hatte, habe beim ersten Aufblitzen erschrocken Feuer geschrien. Im Theodolithenfernrohr schien der Faden an der Stelle dieses scharfen Lichtpunkts völlig zerschnitten.

\par\noindent\hspace*{\parindent}Der Spiegel an meinem Sextanten hat genau 2 Pariser Zoll Breite und $1\frac14$ Zoll Höhe; der Spiegel des von \textsc{Rumpf} verfertigten Heliotrops hat nahe dieselben Dimensionen.

\par\noindent\hspace*{\parindent}Ich habe geglaubt, dass es Ihnen nicht unangenehm sein würde, diese Resultate zu erfahren. So lange, bis ich mit dem wirklichen Sonnenspiegel erst noch etwas mehr ins Grosse gehende Versuche angestellt habe, möchte ich nicht gern, dass auswärts etwas davon transpirte.

\par\noindent\hspace*{\parindent}Ich habe nun die beste Hoffnung, dass diese Vorrichtung auch in den grössten Distanzen meines Dreieckssystems aushelfen soll. Ich glaube, wenn man die Sonnenspiegel nach der zweiten in meinem letzten Briefe angedeuteten Einrichtung ausführt, und den Spiegel hinlänglich gross macht, so gibt es in Zukunft für die Grösse der Triangelseiten keine Grenzen mehr, als die die Kugelgestalt der Erde setzt.

\par\noindent\hspace*{\parindent}Vielleicht können diese Ideen auch in andern Beziehungen noch wichtige Anwendungen finden, z. B. als Signale für astronomische Längenbestimmungen, da man dies Licht immer ganz augenblicklich bedecken und wieder erscheinen lassen kann. Vielleicht selbst zu andern telegraphischen Signalisirungen, wenigstens zu Zeiten, wo die Sonne etwas anhaltend scheint, wenn den sehr genau zu messenden Intervallen des Erscheinens und Verschwindens verabredete Bedeutungen beigelegt werden.

\par\noindent\hspace*{\parindent}Mein Hohehagen-Signal ist gestern fertig geworden. Ich denke diese Woche noch (wenn \textsc{Rumpf} Wort hält) theils die schwierige Berichtigung des Sonnenspiegels, theils die Messung des Winkels Hohehagen-Meridianzeichen hier zu absolviren und dann nach dem Hohehagen abzugehen.\enspace .\ .\ .\ .\ .\ .

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 470}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\bigskip
\begin{center}{\large\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 11. Julius 1821.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Vielleicht könnte eine Nachricht über mein neues Instrument, dem ich den Namen Heliotrop beilegen möchte, die Eröffnung[\textsuperscript{*})] machen: ich hoffe, dass diese Manier zu beobachten für die höhere Geodäsie von der grössten Wichtigkeit werden kann. Auf kurze Distanzen (bis 2 Meilen) können Sie sich keinen schönern Zielpunkt denken, als reflectirtes Licht von einer hellen Wolke; reflectirtes Sonnenlicht, hoffe ich, soll in den allergrössten Entfernungen das schönste Ziel darbieten.\enspace .\ .\ .\ .\ .\ .
\par\bigskip
\begin{center}{\large\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 8. November 1821.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Den Artikel über den Heliotrop in den Göttingischen gelehrten Anzeigen hat \textsc{Zach} in seinem Journal[\textsuperscript{**})] übersetzt; es sind aber in der Übersetzung mehrere Unrichtigkeiten. Von den beiden neuen Heliotropen ist der eine jetzt fertig; er thut eine prachtvolle Wirkung, nur macht es uns grosse Schwierigkeit, gute Spiegel zu bekommen; die bisherigen sind äusserst schlecht, was zwar der Wirkung an sich wenig oder gar keinen Eintrag thut, aber die Berichtigung sehr erschwert. Gestern machte ich einen Versuch mit Mondlicht; in einer freilich nur kleinen Entfernung von etwa 250 Meter machte es einen überaus schönen Effect, das Licht dem der Venus (bei Nacht, wenn sie hoch steht) zwar ähnlich, aber vielfach brillanter. Das Telegraphiren habe ich ziemlich ausgebildet, ich kann allenfalls einige Tausend verschiedene Zeichen geben.\enspace .\ .\ .\ .\ .\ .
\par\bigskip
\begin{center}{\large\textsc{Gauss} an \textsc{Schumacher}.\quad Steinkrug am Deister, 10. Julius 1822.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Ich habe dieses Jahr 3 wirkliche Heliotrope und noch einen andern Heliotropapparat in Thätigkeit; zwei von jenen spielen immer in der Ferne. Es ist eine Pracht (a luxury), in schönen Abendstunden Winkel zwischen zwei Heliotroplichtern zu messen, und die Harmonie der Resultate ist dann oft ganz zum Bewundern.\enspace .\ .\ .\ .\ .\ .
\par\medskip\noindent\rule{4cm}{.4pt}\par
\begingroup\footnotesize
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textsc{Schumacher} hatte um einen Beitrag für die Astronomischen Nachrichten gebeten.]\par
\noindent\hspace*{\parindent}[\textsuperscript{**}) Correspondance astronomique, géographique, etc. du Baron \textsc{de Zach}.\quad V. Band.\quad 1821, S. 374/382.]\par
\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 471}\par\bigskip
\begin{center}{\large\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 15. Januar 1827.}\end{center}
\par\noindent\hspace*{\parindent}Hieneben erhalten Sie den Aufsatz über die Berichtigung der Heliotrope zurück[\textsuperscript{*})]. Nur bei dem $3^{\mathrm{ten}}$ Mittel zur $7^{\mathrm{ten}}$ Berichtigung ist, falls ich mich recht erinnere, meine Meinung eigentlich anders gewesen, als hier gesagt wird; ich meinte nemlich einen Sextanten so zu stellen, dass die Spiegel genau parallel sind, nemlich Index auf dem \textls[120]{wahren} Nullpunkt, und worauf es hier eigentlich ankommt, die Spiegel in Rücksicht auf ihre Verticalität zur Ebene des Sextanten gehörig berichtigt. Wenn man dann den Sextanten so hält, dass man das aus dem I. Spiegelbestandtheile reflectirte Bild eines hellen gut begrenzten Gegenstandes (besser als die Sonne würden die Fixsterne erster Grösse oder hinlänglich entferntes Heliotroplicht sein) direct, das aus dem II. Spiegelbestandtheile aber durch die Reflexion von den beiden Spiegeln des Sextanten, also im Grunde durch dreimalige Reflexion, sieht, so soll nur Ein Bild gesehen werden. Indessen gestehe ich, dass ich dies Mittel selbst nicht angewandt habe; auch ist die Brauchbarkeit von den Dimensionen des Heliotrops und Sextanten abhängig, nemlich die Entfernung der Mitten von I und II soll etwas kleiner sein, als die Entfernung der Mitte des grossen Sextantenspiegels von der Axe des Fernrohrs. Sie mögen also immerhin es so, wie es
\begin{center}
\begin{tikzpicture}[x=.008cm,y=-.008cm,line cap=round,line join=round]
\path[use as bounding box] (50,0) rectangle (970,475);
\draw[line width=.45pt,dash pattern=on 4pt off 3pt] (330,18)--(150,283)--(500,283)--(415,410)--(575,410);
\draw[line width=.45pt,dash pattern=on 4pt off 3pt] (485,42)--(240,410)--(415,410);
\draw[line width=.65pt] (130,251)--(173,315) (218,380)--(263,440) (478,250)--(522,311) (395,373)--(442,440);
\node[font=\itshape,anchor=east] at (122,280) {II};
\node[font=\itshape,anchor=east] at (194,414) {I};
\node[font=\itshape,anchor=west] at (535,247) {Gr.\ Sext.-Sp.};
\draw[line width=.65pt] (580,389)--(824,387)..controls (841,387) and (843,397)..(843,411)..controls (843,425) and (837,429)..(825,428)--(579,429)..controls (569,426) and (569,393)..(580,389);
\draw[line width=.55pt] (579,389)..controls (587,399) and (587,418)..(579,429);
\draw[line width=.65pt] (878,371)..controls (870,361) and (870,340)..(876,334)..controls (894,330) and (938,359)..(950,374);
\draw[line width=.55pt] (881,344)..controls (897,348) and (903,360)..(931,373);
\draw[line width=.65pt] (879,373)..controls (892,376) and (916,387)..(937,397)..controls (919,414) and (907,427)..(880,437)..controls (874,443) and (877,453)..(882,454)..controls (910,451) and (929,461)..(947,463);
\draw[line width=.55pt] (884,379)..controls (897,392) and (898,413)..(883,432);
\draw[line width=.55pt] (878,376)..controls (868,388) and (870,419)..(882,433);
\draw[line width=.55pt] (891,422)..controls (906,420) and (918,415)..(928,405);
\end{tikzpicture}
\end{center}
\noindent geschrieben ist, stehen lassen, zumal da jeder Leser sich die nöthigen Cautelen leicht hinzu denken kann, z. B. dass man am besten thut, das Spiegelsystem so zu stellen, dass die Sonne ungefähr in derjenigen Ebene ist, auf welcher die Spiegelaxe senkrecht ist; dass man, wenn zwischen den Messungen auf beiden Spiegelbestandtheilen einige Zeit verfliesst (mehr als einige Secunden, was jedoch von einem geschickten Beobachter wohl vermieden werden kann), darauf Rücksicht nehmen müsse.\enspace .\ .\ .\ .\ .\ .
\par\medskip\noindent\rule{4cm}{.4pt}\par
\begingroup\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) Siehe die folgende Abhandlung.]\par\endgroup
\begin{center}\rule{3.5cm}{.4pt}\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 472}\hfill{\small\textbf{HELIOTROP.}}\hfill\null\par
\vspace*{4.4cm}
\begin{center}
\begin{tabular}{c}\hline
\small\textbf{Astronomische Nachrichten, Bd. V, Nr. 116, Februar 1827, S. 329--334.}\\\hline
\end{tabular}\par\bigskip
{\large Die Berichtigung des Heliotrops.}
\end{center}
\par\noindent\hspace*{\parindent}Zur völligen Berichtigung des Heliotrops sind in allem acht Operationen erforderlich:
\par\noindent\hangindent=1.8em\hangafter=1\hspace*{1em}1.\ 2.\quad Die optische Axe des Fernrohrs wird durch die Correctionsschrauben $E$ und $F$ (Fig. 1) mit der Drehungsaxe desselben parallel gemacht.
\par\noindent\hangindent=1.8em\hangafter=1\hspace*{1em}3.\quad Die Spiegelaxe $AB$ stellt man durch die Schrauben $CC$ (Fig. 1) an dem einen Arme der Gabel, welche jene Axe trägt, auf die Drehungsaxe des Fernrohrs senkrecht.
\par\noindent\hangindent=1.8em\hangafter=1\hspace*{1em}4.\ 5.\ 6.\quad Die Ebenen der drei Spiegel (des kleinern und der beiden Bestandtheile des grössern) werden durch die Schrauben $G$, $H$, $I$ (Fig. 2) der Spiegelaxe parallel gestellt.
\par\noindent\hangindent=1.8em\hangafter=1\hspace*{1em}7.\quad Durch die Schraube $K$ (Fig. 2) wird der Bestandtheil II des grössern Spiegels in eine mit dem Bestandtheil I parallele Ebene gebracht.
\par\noindent\hangindent=1.8em\hangafter=1\hspace*{1em}8.\quad Der kleine Spiegel muss durch die Schraube am Schwanze desselben so gestellt werden, dass die Ebene des Spiegels auf den Ebenen der beiden Bestandtheile des grossen senkrecht steht.
\par\noindent\hspace*{\parindent}Die Berichtigungen 1 und 2 übergehe ich als allgemein bekannt.

\par\noindent\hspace*{\parindent}Um die Berichtigung 3 auf eine ganz selbstständige Art auszuführen, stelle ich den Heliotrop auf ein festes Postament, richte die Spiegelaxe $AB$ (Fig. 3) vertical mit dem Stiele $AD$ nach unten, und drehe diesen Stiel, bis er nach der Ocularseite\textsuperscript{*}) hin mit der Fernrohraxe parallel ist. Alles bloss nach dem Augenmaass. An dem Stiel $AD$ hänge ich eine nicht zu empfind-
\par\medskip\noindent\rule{4cm}{.4pt}\par
\begingroup\footnotesize\noindent\hspace*{\parindent}\textsuperscript{*}) Dies kann auch, mutatis mutandis, umgekehrt gehalten werden.\par\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 473}\par\medskip
\noindent liche Libelle, und bringe durch Änderung der Länge der Drähte, woran sie aufgehangen ist, die Blase \textls[120]{nahe} und nachher durch die Fussschrauben \textls[120]{genau} zum Einstehen. Hierauf drehe ich den Stiel um $180^\circ$ um die Spiegelaxe, hebe das Fernrohr vorsichtig aus, und lege es in der entgegengesetzten Lage wieder ein (Fig. 4). Die Berichtigung ist unnöthig, wenn die Blase dann wieder einsteht; sonst wird die eine Hälfte des Ausschlags an den Fussschrauben, und die andere an den Schrauben $CC$ (Fig. 1) corrigirt. Eine Restitution in die vorige Lage zeigt, ob die Vertheilung richtig gemacht ist. Die bei diesem Verfahren nöthigen Cautelen übergehe ich, da jeder sie auch ohne Anleitung finden wird, und ich das Verfahren späterhin entweder gar nicht oder nur zur ersten groben Berichtigung angewandt habe\textsuperscript{*}).

\par\noindent\hspace*{\parindent}Ein Verfahren, welches ich für die Berichtigungen 4, 5 und 6 angewandt habe, beruht auf dem Princip, dass eine Ebene $ab$ (Fig. 5) durch eine halbe Umdrehung um eine ihr parallele Axe $AB$ in eine mit ihrer ersten Lage $ab$ parallele, aber entgegengesetzte Lage $cd$ gebracht wird. Sind die Axe und die Ebene aber nicht parallel, wie in Fig. 6, so werden die beiden Lagen $ab$ und $cd$ auch nicht parallel sein. Um dies an einem Spiegel zu prüfen, stelle ich zwei mit Kreuzfäden versehene Fernrohre $M$, $N$ (Fig. 7) so auf, dass deutliche Objecte $O$, $P$ auf ihren optischen Axen erscheinen, und dass letztere sich nahe schneiden, oder nahe in einer Ebene liegen. Den zu prüfenden Spiegel stelle ich, nachdem ich die Gabel vom Fernrohre abgenommen und auf einem Kästchen oder Brett befestigt habe, auf einen Tisch nahe in den Schnitt der optischen Axen, so dass die Drehungsaxe $AB$ ungefähr in ihrer Ebene liegt und den Winkel derselben bisecirt. Ich stelle dann den Spiegel $L$ perpendiculär auf jene Ebene und bewirke durch kleine Drehungen und sanfte Anschläge sowohl an den Spiegel selbst als an das Kästchen, dass das Bild von $O$, aus dem Spiegel reflectirt, auf der optischen Axe von $M$ erscheine. Darauf drehe ich den Spiegel um $180^\circ$ um seine Axe und sehe nach, ob in dieser Lage (Fig. 8) das Bild von $P$ auf der optischen Axe von $N$ erscheint. Kann dies nicht durch blosse Drehung des Spiegels um die Axe $AB$ erreicht werden, so muss die Hälfte an dem Kästchen und die
\par\medskip\noindent\rule{4cm}{.4pt}\par
\begingroup\footnotesize\noindent\hspace*{\parindent}\textsuperscript{*}) Übrigens beruht die Brauchbarkeit dieser Methode darauf\rlap{\hspace{.05em}\raisebox{2ex}{.}}, dass die cylindrischen Ansätze, mit welchen das Fernrohr in den Lagern ruht, genau gleiche Dicke haben, auf welchen Umstand bei den von Hrn. \textsc{Rumpf} verfertigten Instrumenten sorgfältig Rücksicht genommen ist.\par\endgroup
\par\medskip\noindent\makebox[0pt][l]{\small IX.}\makebox[.86\linewidth][r]{60}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 474}\hfill{\small\textbf{HELIOTROP.}}\hfill\null\par\medskip
\noindent andere Hälfte an der Lage des Spiegels gegen seine Axe corrigirt werden. Die Objecte $O$, $P$ brauchen, insofern der Spiegel hart an seiner Axe sitzt, nicht weit entfernt zu sein; ich habe sie in eine Entfernung von etwa 70--80 Fuss gestellt.

\par\noindent\hspace*{\parindent}Zur Erreichung der Berichtigung 7 lassen sich mancherlei Mittel anwenden. Das einfachste, und welches auch hinreichende Genauigkeit gewährt, ist, eine gerade Linie, mit der die Spiegelaxe ungefähr parallel ist, in den beiden Hälften des grossen Spiegels zu betrachten, worin sie als eine gerade Linie erscheinen muss, was das blosse Auge schon mit grosser Genauigkeit beurtheilt.\ \raisebox{.55ex}{.}\ Ich habe dazu die Façade der Sternwarte gebraucht. --- Ein zweites Mittel ist: ein feines Object (Heliotroplicht) mit einem Fernrohr von grossem Objectiv (Cometensucher) in beiden Spiegeln zugleich zu sehen, und an dem Bestandtheile II zu corrigiren, bis man nur ein Bild hat. Offenbar wird hiedurch auch die Correction 6 erhalten, wenn 5 schon gemacht ist. --- Ein drittes Mittel ist: von den beiden Bestandtheilen des grossen Spiegels als künstliche Horizonte die Sonnenhöhen mit einem Sextanten zu nehmen, die, wenn die Berichtigung gemacht ist, sich gleich sein müssen. --- Ein viertes Mittel wird sich sogleich darbieten.

\par\noindent\hspace*{\parindent}Um die $8^{\mathrm{te}}$ Berichtigung zu machen, habe ich folgendes Verfahren am besten gefunden. Ich stelle den Heliotrop und ein Hülfsfernrohr mit Kreuzfäden so auf, dass die optische Axe des letztern mit der des Heliotropfernrohrs parallel ist, und etwa um die Hälfte der Entfernung der Mitten der beiden Bestandtheile des grossen Spiegels in derselben Verticalebene höher liegt (Fig. 9). Dies bewirke ich dadurch, dass ich den Heliotrop auf ein gut zu sehendes entferntes Object richte, das Fernrohr herausnehme, und nachdem das Hülfsfernrohr in der angegebenen Höhe auf dasselbe Object gerichtet ist, in umgekehrter Lage wieder einlege. Die Spiegelaxe wird darauf senkrecht gestellt, mit dem Bestandtheile I nach oben, und durch Drehung des Spiegelsystems und nöthigenfalls auch des Fernrohrs bewirkt, dass ein Object durch Reflexion aus dem kleinen Spiegel auf der optischen Axe des Heliotropfernrohrs erscheine. Erscheint dasselbe Object durch Reflexion aus dem Bestandtheile I des grossen Spiegels auf der optischen Axe des Hülfsfernrohrs, so macht die Ebene des kleinen Spiegels mit dem des Bestandtheils I einen rechten Winkel; sonst wird das Fehlende an der Schwanzschraube corri-

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 475}\par\medskip
\noindent girt. Die Berichtigung 7 kann hierauf auch auf dieselbe Weise geprüft werden, indem man das Heliotropfernrohr $180^\circ$ um seine Axe dreht, dass der Bestandtheil II oben kommt, wobei aber offenbar Objecte auf der andern Seite genommen werden müssen.

\par\noindent\hspace*{\parindent}Die bisher angeführten Methoden sind alle von einander unabhängig, bloss mit der Einschränkung, dass 7 nach 6 gemacht werden muss, weil eine Berührung der Schraube $I$ die Berichtigung 7 afficiren würde. Zur Berichtigung 3 aber, insofern 4 schon gemacht ist, oder zu beiden zugleich, habe ich ein Verfahren angewandt, was auf dem Princip beruht, dass eine Fläche, die um eine auf ihr senkrechte Axe gedreht wird, immer in derselben Ebene bleibt. Wird daher der kleine Spiegel senkrecht auf die Axe des Heliotropfernrohrs gestellt (welches auf doppelte Weise geschehen kann, indem nemlich die reflectirende Fläche dem Fernrohr \textls[120]{zu-} oder davon \textls[120]{abgewandt} wird), so muss das Bild eines jeden Objects in diesem Spiegel ruhen, während das Fernrohr um seine Axe gedreht wird. Ich stelle demnach den kleinen Spiegel, zuerst nach dem Augenmaasse, senkrecht auf die Fernrohraxe, die reflectirende Fläche abwärts vom Objective (Fig. 10), und bewirke dies genauer, indem ich zuerst mit blossen Augen beurtheile, ob das Bild eines seitwärts liegenden Gegenstandes durch Drehung des Fernrohrs um seine Axe unbeweglich bleibt. Hierauf stelle ich, indem die Spiegelaxe vertical steht, ein Hülfsfernrohr mit Kreuzfäden so auf, dass das aus dem kleinen Spiegel reflectirte Bild irgend eines seitwärts liegenden Gegenstandes auf der optischen Axe desselben erscheint, und zwar so, dass diese Axe nahe auf die Mitte des kleinen Spiegels gerichtet ist. Ich drehe jetzt das Heliotropfernrohr halb um seine Axe herum und sehe zu, ob das reflectirte Bild auf der optischen Axe des Hülfsfernrohrs geblieben ist. Die Hälfte der Abweichung links oder rechts wird sonst durch Drehung des Spiegelsystems, die Hälfte der Abweichung nach oben oder unten aber an den Schrauben $CC$ (Fig. 1) corrigirt, und das Hülfsfernrohr\textsuperscript{*}) wieder so gerichtet, dass das reflectirte Bild genau auf der optischen Axe erscheint. Eine abermalige halbe Umdrehung des Heliotropfernrohrs um seine Axe wird dann zeigen, ob die Vertheilung richtig gemacht ist. Die Ebene des kleinen Spiegels $ab$ (Fig. 11) steht also jetzt genau senkrecht auf der Fernrohraxe;
\par\medskip\noindent\rule{4cm}{.4pt}\par
\begingroup\footnotesize\noindent\hspace*{\parindent}\textsuperscript{*}) Oder der Heliotrop, welches aber ohne Gehülfen nicht bequem geschehen kann.\par\endgroup
\par\medskip\noindent\makebox[.86\linewidth][r]{60\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 476}\hfill{\small\textbf{HELIOTROP.}}\hfill\null\par\medskip
\noindent mithin ist, wenn die Berichtigung 4 schon gemacht ist, auch 3 vollkommen. Ist aber die Ebene des kleinen Spiegels nicht mit der Axe $AB$ (Fig. 11) parallel, so wird er durch Drehung des Spiegelsystems nicht in eine auf der Fernrohraxe senkrechte aber entgegengesetzte Lage gebracht werden können, sondern bei der grössten Abweichung um die doppelte Neigung gegen die Spiegelaxe davon abstehen (Fig. 12). Man wiederhole also in dieser Lage das vorige Experiment, wobei aber das Object in einer Richtung liegen muss, die mit der Fernrohraxe einen stumpfen Winkel bildet (Fig. 13). Ist der Spiegel nun so gestellt, dass das reflectirte Bild, welches zuerst bei der senkrechten Lage der Spiegelaxe auf der optischen Axe erschien, nach einer halben Umdrehung um die Fernrohraxe weder rechts noch links erscheint, so sind in dem Falle, dass es auch weder höher noch tiefer liegt, die Berichtigungen 3 und 4 beide vollkommen; sonst wird von dem Unterschiede $\frac14$ an der Schraube $CC$ (Fig. 1) und $\frac14$ an der Schraube $G$ corrigirt. Das Hülfsfernrohr wird dann wieder auf das reflectirte Bild gestellt, und nach einer halben Umdrehung des Heliotropfernrohrs um seine Axe zur Prüfung nachgesehen, ob das Bild auf der optischen Axe geblieben ist. Wenn noch etwas nachzuhelfen ist, so ist es gut, die Prüfung in der ersten Lage des Spiegels zu wiederholen. Die Objecte brauchen hiezu nicht entfernt zu sein, wenn nur das Fadensystem des Hülfsfernrohrs dieser Entfernung gemäss gestellt ist.
\par\vspace{2.5cm}\begin{center}\rule{3.5cm}{.4pt}\end{center}

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 477}\par\bigskip
\begin{center}
\begin{tikzpicture}[x=.0062cm,y=-.0062cm,line cap=round,line join=round,line width=.45pt,
  every node/.style={font=\fontsize{9}{10}\selectfont\itshape,inner sep=0pt},
  ray/.style={line width=.45pt,dash pattern=on 1pt off 1.7pt},
  caption/.style={font=\fontsize{11}{12}\selectfont\bfseries\itshape}]
\path[use as bounding box] (30,415) rectangle (2735,3560);
\draw[line width=1pt] (35,422)--(2726,418)--(2730,3546)--(58,3560)--cycle;
\begin{scope}[shift={(110,500)}]
\draw (95,98)--(248,109)--(248,352)--(150,351)
 (100,94)--(258,105)--(258,357)--(150,357)
 (103,107)--(208,146)--(208,306)--(101,293)--cycle;
\draw (98,295)..controls (112,319) and (190,344)..(216,325)--(216,150)--(208,146)
 (98,295)..controls (123,315) and (184,327)..(208,306);
\draw (106,174)--(141,187)--(182,183)--(184,234)--(133,243)--(106,233)--cycle
 (141,187)--(139,236) (106,181)--(132,194)--(132,236)
 (181,184)..controls (197,193) and (202,227)..(185,239)--(133,243);
\draw (154,67)--(154,100) (158,84)--(338,55)--(341,61)--(158,91)
 (154,351)--(154,378) (154,387)--(154,399);
\draw (155,87) ellipse[x radius=1.8pt,y radius=.8pt]
 (156,381) ellipse[x radius=2.2pt,y radius=.8pt]
 (157,401) ellipse[x radius=2.2pt,y radius=.6pt];
\draw (132,345) circle[radius=.8pt] (257,344) circle[radius=.8pt];
\node at (151,39) {$A$}; \node at (341,72) {$D$}; \node at (153,432) {$B$};
\node at (101,348) {$c$}; \node at (283,349) {$c$};
\draw (253,190)--(253,254) (260,188)--(260,255)
 (266,192)--(278,191)--(278,252)--(266,254)--cycle
 (280,196)--(296,195)--(296,246)--(280,248)--cycle
 (297,201)--(307,203)--(307,239)--(297,244)--cycle;
\draw (307,203)--(670,205)--(677,213)--(677,237)--(670,241)--(306,237)
 (308,233)--(669,236)
 (673,204)--(690,185)--(719,190)--(716,240)--(694,259)--(677,242)
 (691,190)--(691,247) (698,188)--(698,250) (710,190)--(710,243);
\draw (273,260)--(698,266)--(715,256)--(731,195)--(742,195)--(733,276)--(724,293)--(267,290)--(267,254)
 (274,270)--(707,275)--(719,265) (276,283)--(713,285)
 (731,203)--(749,203)--(749,249)--(728,249)
 (750,207)--(763,207)--(763,246)--(750,246)
 (765,210)--(791,211)--(791,245)--(765,245)
 (791,211)--(823,210)--(823,246)--(791,245)
 (810,211)--(810,246) (816,219)--(827,219) (816,239)--(827,239);
\draw (753,167)--(750,531);
\fill (753,166) circle[radius=1pt] (750,531) circle[radius=.7pt];
\node at (811,177) {$E$}; \node at (808,282) {$F$};
\draw (486,265) ellipse[x radius=8.5pt,y radius=1.9pt];
\draw (453,282)--(470,310)--(513,311)--(528,283)
 (470,310)--(470,327)--(513,328)--(513,311)
 (466,334)--(519,334)--(519,340)--(466,340)--cycle
 (474,341)--(474,567) (512,342)--(511,568)
 (463,585)--(463,665)--(476,679)--(516,682)--(520,589);
\draw (492,577) ellipse[x radius=5.1pt,y radius=1.6pt];
\draw (465,675)--(465,695)--(478,705)--(514,705)--(518,681)
 (464,663)--(264,701)--(268,726)--(466,681)
 (269,708)--(463,670)
 (518,672)--(631,786)--(631,821)--(516,705)
 (521,681)--(634,798)
 (520,654)--(541,600)--(549,620)--(550,588)
 (522,666)--(556,621)--(558,591);
\draw (259,677) ellipse[x radius=4.4pt,y radius=2.6pt]
 (539,555) ellipse[x radius=4.9pt,y radius=2.5pt]
 (644,770) ellipse[x radius=4pt,y radius=2.5pt];
\draw (236,682)..controls (240,704) and (276,711)..(283,683)
 (251,704)--(251,746)--(271,746)--(271,705)
 (257,746)--(257,754)--(265,754)--(265,747)
 (517,560)..controls (520,583) and (556,590)..(566,562)
 (533,580)--(533,591)--(553,592)--(553,581)
 (545,592)--(545,615)--(558,622)--(558,590)
 (621,773)..controls (623,795) and (658,803)..(667,776)
 (632,790)--(632,835)--(656,837)--(656,791)
 (637,836)--(637,847)--(647,848)--(648,836);
\node[caption] at (410,790) {Fig. 1.};
\draw (858,365)--(1075,404)--(1083,706)--(858,684)--cycle
 (864,363)--(1083,399)--(1086,706)--(1083,706)
 (870,380)--(1063,417)--(1065,490)--(870,464)--cycle
 (868,591)--(1065,614)--(1065,695)--(866,675)--cycle
 (880,521)--(968,483)--(1048,502)--(1049,553)--(889,625)--(877,620)--cycle
 (884,528)--(884,618)
 (883,510)..controls (901,468) and (939,465)..(969,481)
 (1066,500)--(1066,606)--(1022,599);
\draw (879,422) circle[radius=1pt] (1050,420) circle[radius=.7pt]
 (972,500) circle[radius=.8pt] (960,681) circle[radius=.8pt];
\node at (907,427) {$K$}; \node at (1025,437) {$J$};
\node at (969,533) {$G$}; \node at (993,669) {$H$};
\node at (1112,450) {II}; \node at (1111,644) {I};
\node[caption] at (979,776) {Fig. 2.};
\end{scope}
\begin{scope}[shift={(1310,600)}]
\draw (61,115)--(122,116)--(123,230)--(63,225)--cycle
 (67,120)--(115,122)--(116,225) (72,128)--(112,128)--(112,218)--(73,220)
 (53,158)--(94,159)--(94,185)--(53,184)--cycle
 (69,88)--(69,116) (61,96)--(77,96) (61,105)--(77,105)
 (69,225)--(69,248) (48,247)--(242,247) (48,252)--(239,252);
\draw (47,247) circle[radius=.8pt] (242,245) circle[radius=1pt];
\draw (127,252)--(127,270) (220,253)--(220,269)
 (121,270)--(233,270)--(233,285)--(121,285)--cycle
 (127,276)..controls (159,284) and (190,281)..(226,277);
\node at (68,285) {$A$}; \node at (78,57) {$B$}; \node at (227,230) {$D$};
\draw (125,155)--(134,155)--(134,199)--(125,199)--cycle
 (136,159)--(146,159)--(146,195)--(136,195)--cycle
 (148,162)--(159,164)--(159,189)--(148,193)--cycle
 (159,164)--(529,165)--(529,185)--(159,185)
 (132,194)--(132,215)--(547,214)--(547,193)
 (143,204)--(540,205) (290,203)--(294,190)--(304,191)
 (530,158)--(543,157)--(543,192)--(530,192)--cycle
 (545,160)--(558,161)--(558,190)--(545,190)--cycle
 (559,163)--(571,165)--(571,185)--(559,188)--cycle
 (571,165)--(596,164)--(596,179)--(571,184)
 (554,55)--(554,218);
\fill (554,55) circle[radius=1pt];
\draw (318,216)--(370,216)--(370,227)--(318,227)--cycle
 (326,227)--(326,510) (361,227)--(361,510)
 (318,511)--(370,511)--(370,588)
 (318,511)--(318,587)--(128,605)--(128,617)--(342,599)--(545,619)--(548,607)--(368,588)
 (130,610)--(340,591)--(545,612)
 (132,591)--(132,628) (123,597)--(141,597)
 (544,592)--(544,629) (535,598)--(553,598);
\draw (132,597) ellipse[x radius=1.7pt,y radius=.5pt]
 (544,598) ellipse[x radius=1.6pt,y radius=.5pt];
\node[caption] at (337,83) {Fig. 3.};
\draw (644,165)--(658,165)--(658,183)--(644,184)--cycle
 (659,160)--(674,161)--(674,188)--(659,187)--cycle
 (676,158)--(690,159)--(690,191)--(676,191)--cycle
 (691,161)--(704,161)--(704,188)--(691,188)--cycle
 (705,163)--(715,163)--(715,186)--(705,188)--cycle
 (715,163)--(1087,164)--(1086,187)--(715,185)
 (1089,159)--(1100,159)--(1100,192)--(1089,191)--cycle
 (1103,155)--(1115,155)--(1115,196)--(1103,195)--cycle
 (1117,154)--(1129,155)--(1129,198)--(1117,198)--cycle
 (702,205)--(1125,210) (696,192)--(696,215)--(1129,216)--(1129,200)
 (686,60)--(686,214);
\fill (686,60) circle[radius=.8pt];
\draw (1129,119)--(1184,119)--(1184,229)--(1129,228)--cycle
 (1137,126)--(1174,127)--(1174,220)--(1137,219)--cycle
 (1146,160)--(1196,160)--(1196,185)--(1146,184)--cycle
 (1172,96)--(1172,120) (1164,104)--(1180,104) (1163,112)--(1180,112)
 (1172,230)--(1172,253) (1155,250)--(1357,246) (1156,255)--(1355,252);
\draw (1155,250) circle[radius=.8pt] (1357,246) circle[radius=.8pt];
\draw (1228,254)--(1228,269) (1330,253)--(1330,269)
 (1221,269)--(1337,269)--(1337,285)--(1221,285)--cycle
 (1228,275)..controls (1265,286) and (1305,280)..(1332,275);
\node at (1173,300) {$A$}; \node at (1183,57) {$B$}; \node at (1386,217) {$D$};
\draw (882,218)--(934,218)--(934,226)--(882,226)--cycle
 (890,225)--(890,515) (924,225)--(924,515)
 (881,516)--(934,516)--(934,598)
 (881,516)--(881,598)--(704,615)--(704,628)--(906,606)--(1115,630)--(1115,620)--(934,598)
 (706,622)--(906,598)--(1114,624)
 (705,596)--(705,637) (696,603)--(714,603)
 (1109,597)--(1109,639) (1100,604)--(1118,604);
\draw (705,603) ellipse[x radius=1.6pt,y radius=.5pt]
 (1109,604) ellipse[x radius=1.6pt,y radius=.5pt];
\node[caption] at (918,98) {Fig. 4.};
\end{scope}
\begin{scope}[shift={(70,1470)}]
\draw (309,78)--(307,483) (275,160)--(273,382)--(261,382) (349,164)--(349,382);
\node at (313,47) {$A$}; \node at (310,516) {$B$};
\node at (275,137) {$a$}; \node at (266,408) {$b$};
\node at (358,135) {$c$}; \node at (362,408) {$d$};
\node[caption] at (126,257) {Fig. 5.};
\draw (313,584)--(315,1002) (192,680)--(262,902) (422,680)--(369,909);
\node at (354,587) {$A$}; \node at (315,1033) {$B$};
\node at (228,663) {$a$}; \node at (280,912) {$b$};
\node at (452,661) {$c$}; \node at (405,912) {$d$};
\node[caption] at (103,795) {Fig. 6.};
\end{scope}
\begin{scope}[shift={(650,1450)}]
\node at (38,40) {$\ast$}; \node at (705,55) {$\ast$};
\node at (38,80) {$O$}; \node at (739,64) {$P$};
\draw[ray] (48,50)--(469,446) (696,65)--(320,451);
\draw (255,523)--(320,451)--(329,459)--(264,531)--cycle
 (312,448)--(324,443)--(333,452)--(329,462)--cycle
 (255,523)--(253,530)--(258,534)--(264,531)
 (469,446)--(541,511)--(533,521)--(461,455)--cycle
 (464,441)--(474,444)--(477,453)--(468,462)--(459,452)--cycle
 (541,511)--(545,518)--(540,524)--(533,521);
\node at (216,497) {$M$}; \node at (583,501) {$N$};
\node[caption] at (405,165) {Fig. 7.};
\node at (82,584) {$\ast$}; \node at (710,563) {$\ast$};
\node at (138,582) {$O$}; \node at (654,568) {$P$};
\draw[ray] (92,594)--(481,975) (701,575)--(315,970);
\draw (244,1045)--(315,970)--(325,979)--(254,1053)--cycle
 (309,970)--(319,965)--(329,974)--(322,984)--cycle
 (244,1045)--(242,1050)--(247,1056)--(254,1053)
 (481,975)--(552,1045)--(543,1054)--(472,984)--cycle
 (476,970)--(486,975)--(490,983)--(480,990)--(469,981)--cycle
 (552,1045)--(556,1051)--(550,1057)--(543,1054);
\node at (195,1044) {$M$}; \node at (607,1036) {$N$};
\node[caption] at (394,778) {Fig. 8.};
\end{scope}
\begin{scope}[shift={(1380,1820)}]
\node at (47,250) {$\ast$}; \draw[ray] (84,249)--(459,250);
\draw (459,245)--(475,245)--(475,269)--(459,269)--cycle
 (470,243)--(711,242)--(711,270)--(470,268)
 (477,249)--(705,248) (477,262)--(705,263)
 (707,237)--(718,238)--(718,275)--(707,274)--cycle
 (718,228)--(752,231)--(752,280)--(716,280)--cycle
 (725,235)--(747,236)--(747,274)--(725,274)--cycle
 (736,237)--(736,272) (720,245)--(741,245)--(741,260)--(720,260)--cycle
 (736,215)--(736,229) (728,222)--(743,222)
 (736,280)--(736,304) (728,287)--(744,287) (731,296)--(741,296);
\draw (568,272)--(577,286)--(602,287)--(612,273)
 (579,290)--(579,422) (602,290)--(602,422)
 (573,422)--(605,422)--(605,452)--(698,475)--(693,484)--(592,458)--(484,482)--(487,472)--(574,453)--cycle
 (487,477)--(592,451)--(693,478)
 (487,460)--(487,483) (479,464)--(495,464)
 (688,458)--(688,484) (680,463)--(696,463);
\draw (829,232)--(842,232)--(842,248)--(829,248)--cycle
 (841,233)--(1088,231)--(1088,247)--(841,247)
 (1088,231)--(1097,235)--(1097,244)--(1088,247)
 (1097,236)--(1115,236)--(1115,244)--(1097,244)
 (1115,229)--(1115,251) (1119,229)--(1119,251)
 (961,265)--(978,249)--(956,249)--(943,259);
\draw (945,273) circle[radius=2.5pt] (945,273) circle[radius=.65pt];
\draw (938,287)--(938,389)--(935,391)--(935,423)--(852,461)--(848,466)--(859,469)--(947,432)--(1035,468)--(1040,463)--(958,424)--(958,391)--(952,389)--(952,287)
 (935,391)--(958,391) (938,423)--(947,428)--(958,424);
\node[caption] at (763,76) {Fig. 9.};
\end{scope}
\begin{scope}[shift={(55,2710)}]
\node at (40,98) {$\ast$};
\draw[ray] (50,110)--(332,511) (336,505)--(393,434);
\draw (390,430)--(505,255)--(514,261)--(399,436)--cycle
 (499,254)--(503,249)--(517,258)--(514,264)--cycle
 (386,430)--(390,424)--(403,433)--(400,440)--cycle;
\draw (308,501)--(360,504)--(360,531)--(308,528)--cycle
 (313,505)--(324,505)--(324,525)--(313,525)--cycle
 (327,505)--(340,505)--(340,527)--(327,526)--cycle
 (344,507)--(355,507)--(355,528)--(344,528)--cycle
 (327,508)--(339,524) (339,508)--(327,523)
 (309,519)--(360,522)
 (298,518)--(298,541)--(366,542)--(367,518)
 (303,536)--(361,538) (308,547)--(359,548)--(359,555)--(308,554)--cycle
 (317,557)--(350,558)--(350,563)--(317,563)--cycle
 (325,563)--(325,765) (345,563)--(345,764);
\draw (325,665)--(222,664)--(222,674)--(325,676)
 (347,651)--(390,583)--(399,590)--(347,668)
 (347,695)--(384,766)--(393,763)--(347,680);
\draw (214,669) circle[radius=1.8pt] (395,573) circle[radius=2.5pt];
\draw (377,770)..controls (377,765) and (397,765)..(397,770)--(397,780)..controls (389,786) and (380,785)..(377,779)--cycle
 (322,766)--(348,766)--(348,777)--(322,777)--cycle
 (311,779)--(357,779)--(357,789)--(311,789)--cycle
 (322,792)--(347,792)--(347,800)--(322,800)--cycle
 (330,806)--(345,806)--(345,815)--(330,815)--cycle;
\node[caption] at (330,278) {Fig. 10.};
\end{scope}
\begin{scope}[shift={(790,2630)}]
\draw (125,164)--(403,49) (202,107)--(318,111);
\node at (82,192) {$A$}; \node at (448,44) {$B$};
\node at (202,80) {$a$}; \node at (347,112) {$b$};
\draw[ray] (262,112)--(263,229) (264,333)--(264,915);
\node[caption] at (246,280) {Fig. 11.};
\node[rotate=90] at (238,647) {Fernrohraxe};
\draw (799,161)--(1080,45) (899,141)--(981,64);
\node at (778,196) {$A$}; \node at (1118,33) {$B$};
\node at (891,170) {$a$}; \node at (998,38) {$b$};
\draw[ray] (944,108)--(943,220) (943,330)--(940,915);
\node[caption] at (951,282) {Fig. 12.};
\node[rotate=90] at (916,664) {Fernrohraxe};
\end{scope}
\begin{scope}[shift={(2000,2490)}]
\draw[ray] (385,137)--(80,795) (438,157)--(471,231) (480,254)--(497,292);
\node at (80,796) {$\ast$};
\draw (370,82)--(370,100)--(438,100)--(438,82)
 (379,67)--(430,68)--(430,94)--(379,94)--cycle
 (383,70)--(392,70)--(392,91)--(383,91)--cycle
 (397,70)--(410,70)--(410,92)--(397,92)--cycle
 (397,81)--(410,82)
 (416,71)--(425,72)--(425,93)--(416,92)--cycle
 (382,104)--(426,104)--(426,115)--(382,115)--cycle
 (389,117)--(421,117)--(421,125)--(389,125)--cycle
 (399,125)--(399,323) (415,125)--(415,323)
 (399,200)--(358,120)--(366,116)--(399,181)
 (415,234)--(523,241)--(523,251)--(415,244)
 (399,246)--(342,317)--(350,324)--(399,265);
\draw (355,113) circle[radius=1.9pt] (533,245) circle[radius=2.1pt]
 (335,326) circle[radius=2.5pt];
\draw (388,326)--(425,326)--(425,338)--(388,338)--cycle
 (381,340)--(428,340)--(428,350)--(381,350)--cycle
 (398,354)--(415,354)--(415,367)--(398,367)--cycle
 (500,298)--(588,515)--(600,510)--(512,293)--cycle
 (495,293)--(498,285)--(513,289)--(518,298)--(507,303)--cycle
 (586,513)--(589,520)--(603,515)--(600,508);
\node[caption] at (410,502) {Fig. 13.};
\end{scope}
\end{tikzpicture}
\end{center}

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 478}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par
\vspace*{32mm}
\begin{center}
{\Large\bfseries NACHLASS.}\par\vspace{15mm}
[1.]\par\medskip
\textbf{Einfluss unvollkommner Berichtigung am ersten Heliotrop.}
\end{center}
Grösserer Einfachheit wegen nehmen wir an, dass die Richtung der Axe
horizontal und zum Azimuth 0 gerichtet ist, der leuchtende Punkt aber gleichfalls
im Horizont im Azimuth $A$ liegt. Die Fehler sind nun doppelter Art:

\noindent I. Rücksichtlich des Azimuths.
\begin{list}{}{\setlength{\leftmargin}{9mm}\setlength{\labelwidth}{6mm}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}\setlength{\topsep}{3pt}}
\item[1.] Wenn das Fadennetz um $\alpha$ zu weit rechts steht,
wird das Licht nicht in das Azimuth 0, sondern
in das Azimuth $-\alpha$ reflectirt. Also die Wirkung $=-\alpha$
\item[2.] Ist der Spiegel von der senkrechten Lage gegen
die Führungsstange um $\beta$ vorwärts gedreht, so
entsteht daraus die Wirkung\hfill $=+2\beta$
\item[3.] Ist die Axe der Hülse zu weit von der Fernrohraxe
entfernt, im Verhältniss $(1+\gamma):1$, so ist die
Wirkung\hfill $=+206265.\gamma.\operatorname{tg}\frac12 A$
\end{list}
\noindent II. Rücksichtlich der Höhe.
\begin{list}{}{\setlength{\leftmargin}{9mm}\setlength{\labelwidth}{6mm}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}\setlength{\topsep}{3pt}}
\item[4.] Ist der Spiegel nach oben zu gerichtet um $\delta$
(die Schraube zu stark angezogen):\hfill $+2\delta\cos\frac12 A$
\item[5.] Die Spiegelaxe unten zu weit vorwärts gelehnt
um $\varepsilon$:\hfill $+2\varepsilon\cos\frac12 A^2$
\item[6.] Die Spiegelaxe unten zu weit rechts um $\zeta$:\hfill $+\zeta\sin A$
\end{list}

\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 479}\par\medskip
\begin{list}{}{\setlength{\leftmargin}{9mm}\setlength{\labelwidth}{6mm}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[7.] Die Fernrohraxe unten zu weit vorwärts um $\eta$,
so dass doch die optische Axe der Hauptaxe
parallel werden kann:\hfill $+2\eta\sin\frac12 A^2$
\item[8.] Das Fadennetz zu hoch um $\theta$:\hfill $+\theta$
\end{list}
\noindent Noch ist für das Azimuth nachzuholen\par
\hspace*{9mm}Wirkung der Parallaxe $\pi$:\hfill $-\pi\sin A.$
\begin{center}\textbf{Für den zweiten Heliotrop.}\end{center}
Für das Azimuth kommt bloss die Neigung der beiden Spiegel gegen
einander in Frage. Ist der kleine Spiegel zu weit vorwärts gedreht um $\alpha$, so
wird das Bild nach $-2\alpha$ hin reflectirt.
\begin{center}
[2.]\par\medskip
\textbf{Zur Berichtigung des Heliotrops.}
\end{center}
1. Ein wesentliches Bedürfniss für die Berichtigung des Heliotrops sind
ein paar Stative, wovon wenigstens das eine in der Höhe stellbar ist, und
denen man mit Leichtigkeit und Genauigkeit jede erforderliche Höhenungleichheit
verschaffen kann.\ .\ .\ .\ .\ .\ .

2. Die einfachste Bestimmung des geometrischen Orts des Spiegelbildes
eines ruhenden Gegenstandes, während der an einer Axe festsitzende Spiegel
sich um diese dreht, ist folgende:

Es sei $A$ der Schnitt der Spiegel\textls[120]{fläche} mit der Drehungsaxe, $B$ ein
Punkt in der Normalen gegen die Spiegelfläche, und zwar auf der Rückseite
des Spiegels, $AB$ willkürlich. Es ist also $B$ fest gegen den Spiegel, beschreibt
aber bei dessen Drehung im Raume einen Kreis, und zwar in demselben
Sinn wie irgend ein anderer zum Spiegel fester Punkt, z.\,B. die Mitte
einer der vier Seiten seiner rectangularen Begrenzung. Zugleich ist der Mittelpunkt
jenes Kreises $C$ in der Drehungsaxe, und $AC=AB\cos\theta$, wenn $90^\circ-\theta$
die Neigung des Spiegels gegen die Drehungsaxe bedeutet. Nun wird das
Spiegelbild $P$ von einem im Raume festen Punkt $D$ gefunden, wenn man
durch $D$ eine Parallele mit $AB$ zieht, und nöthigenfalls sie so weit verlängert,
bis $AP=AD$. Das bisher willkürliche $AB$ kann man so gross annehmen,
dass $AC=AE$ wird, wenn $DE$ auf die Drehungsaxe $AE$ normal gezogen ist.

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 480}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par
\begin{center}
\begin{tikzpicture}[x=12mm,y=12mm,line width=.45pt,every node/.style={font=\small,inner sep=1pt}]
\draw (0,0)--(0,5)--(4.8,4)--(0,3)--cycle;
\draw (0,4)--(4.8,4)--(4.8,.7)--(0,.7);
\draw (0,1.4)--(3.3,.7)--(0,0);
\draw (1.9,4.604)--(1.9,.297);
\draw (.7,3.146) .. controls (1.05,3.55) and (1.48,3.83) .. (1.9,4) .. controls (2.40,4.23) and (2.95,4.40) .. (3.38,4.296);
\draw[dashed] (3.38,4.296) .. controls (3.9,4.32) and (4.4,4.16) .. (4.8,4);
\draw[densely dashed] (3.10,.32)--(3.50,1.08) (3.10,1.08)--(3.50,.32) (3.3,.32)--(3.3,1.08);
\foreach \q in {(0,5),(0,3),(0,1.4),(0,0)} \draw[fill=white] \q circle (.045);
\node[left] at (0,5) {$b$}; \node[left] at (0,4) {$c$};
\node[left] at (0,3) {$b'$}; \node[left] at (0,1.4) {$B$};
\node[left] at (0,.7) {$C$}; \node[left] at (0,0) {$B'$};
\node[above] at (1.9,4.604) {$b$}; \node[above left] at (1.9,4) {$c$};
\node[below left] at (1.9,3.396) {$b'$};
\node[above left] at (1.9,.997) {$B$}; \node[left] at (1.9,.7) {$C$};
\node[below] at (1.9,.297) {$B'$};
\node[above] at (3.38,4.296) {$P$}; \node[below] at (.7,3.146) {$P'$};
\node[right] at (4.8,4) {$D$}; \node[right] at (4.8,.7) {$E$};
\node[right] at (3.45,.7) {$A$};
\node[above left] at (3.12,1.08) {$n'$}; \node[above right] at (3.5,1.08) {$m$};
\node[below left] at (3.12,.32) {$n$}; \node[below right] at (3.5,.32) {$m'$};
\node[left] at (-.5,.7) {\textit{vorher}};
\node[below] at (1.9,-.14) {\textit{jetzt}};
\end{tikzpicture}
\end{center}
Zieht man dann $Dc$ mit $AC$ und $Cc$ mit $ED$ parallel, so ist $Dc=2AC$,
$Ac=AD$, also $c$ auf der Oberfläche einer mit Radius $AD$ um $A$ beschriebenen
Kugel. Legt man durch $c$ eine gegen $Dc$ normale Ebene, und beschreibt
darin mit Halbmesser $cb=2CB$ um $c$ einen Kreis $bb'$, so liegt
$PP'$ in der Oberfläche des geraden Kegels, dessen Spitze $D$, Axe $Dc$, Seiten
$Db$, $Db'$, Öffnungswinkel $bDb'=BAB'=2\theta$. Auf der Kugelfläche selbst ist
der Weg von $P$ zwar keine sphärische Ellipse\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Unter sphärischer Ellipse verstehe ich diejenige Curve auf der Kugelfläche, von welcher jede centrale Projection eine Ellipse ist; die hier in Rede stehende hingegen ist eine solche, von welcher eine stereographische Projection eine Ellipse ist.}\endgroup,\ .
aber doch sehr wenig davon verschieden. Der Durchmesser, in dessen Fortsetzung $D$ liegt, ist genau $=4\theta$;
der dagegen senkrechte sehr nahe $2\theta.\frac{cD}{Ac}=4\theta.\frac{AE}{AD}$.
Dieses Bild dreht sich um seinen Mittelpunkt in demselben Sinn, wie $b$ um den seinigen $c$ für
einen Betrachter innerhalb des Raumes $DcC$, oder wie ein Punkt $m$ oder $n$
für einen Betrachter vor dem Spiegel, und diese Gleichheit des Sinnes der
Drehung gilt, man mag das Bild mit blossem Auge oder durch ein umkehrendes
Fernrohr sehen.

3. Es ist nun leicht, diese Sätze zu benutzen, um den kleinen Spiegel
gegen die Drehungsaxe normal zu bringen, möge dies nun für die vom Fernrohr
abgekehrte oder für die ihm zugekehrte Lage verlangt werden.

Eine ganz rohe Annäherung, z.\,B. auf 5--10 Grad, bewirkt man ohne
weiteres nach dem Augenmaass. Man stelle dann das Fernrohr so, dass die

\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 481}\par\medskip
\noindent Spiegelaxe nach dem Augenmaass vertical steht und betrachte mit blossem
Auge das Bild eines schicklichen Gegenstandes. Wenn nun bei einer Drehung
des Fernrohrs das Bild nicht ruhig bleibt, so muss man diejenige verticale
Seitenwand des Spiegels von sich \textls[120]{abdrehen}, welche mit dem Bilde gleichnamige
Bewegung zeigt, d.\,i. die steigende Seite, wenn das Bild steigt, die
sinkende, wenn es sinkt. Dies wiederholt man jedesmal, von der nahe verticalen
Lage der Spiegelwand anfangend, bis das blosse Auge keine Bewegung
des Bildes mehr erkennt.

Man wiederholt nun dieses Geschäft, indem man dem Spiegel gegenüber
ein Fernrohr aufstellt. Ist der Fehler noch so gross, dass das Bild bei der
Drehung das Gesichtsfeld verlassen würde, so muss zugleich das Fernrohr gedreht
und nöthigenfalls mit seinem Stativ verschoben werden. Um im voraus
zu beurtheilen, wie viel etwa und in welchem Sinn das Hülfsfernrohr gedreht
und verschoben werden muss, ist vor allem nöthig, den Sinn der beiden möglichen
Drehungen ein für allemal zweckmässig zu unterscheiden.

Ich nenne eine positive Drehung die, in der die Gewinde einer auf gewöhnliche
Art geschnittenen Schraube sich von dem in der Axe der Schraube
gedachten Betrachter entfernen. Durch eine solche Drehung schraubt man
also eine Schraube in die Mutter, oder zieht die Mutter an. Bei einer Drehung
um eine verticale Axe, den Betrachter oberhalb des gedrehten angenommen,
geht also die positive Bewegung in dem Sinne der täglichen Sonnenbewegung
für die nördliche Hemisphäre; bei Drehung um eine horizontale Axe
geht die Bewegung in der Ordnung Links, Oben, Rechts, Unten: L.O.R.U,
O.R.U.L, R.U.L.O, U.L.O.R; negative wäre L.U.R.O, U.R.O.L, R.O.L.U,
O.L.U.R.

Die allgemeine Regel ist nun folgende.

Es sei $e$ die Neigung der nach dem Gegenstande gehenden Geraden gegen
die Spiegelebene, $p$ eine kleine Drehung des Fernrohrs um seine Axe (wobei
der positive Sinn nach der Stellung des Betrachters vor dem Spiegel, also an
der Ocularseite des Heliotropfernrohrs, dann wenn der Spiegel dem Fernrohr
zugekehrt bleiben soll, und vice versa im umgekehrten Fall, zu beurtheilen
ist), und \textls[120]{steigt} das Bild bei dieser Drehung um $h$ für das blosse Auge, oder
sinkt so viel beim Sehen durch das Hülfsfernrohr, so muss behuf der Berichtigung
gedreht werden um die Grösse
\vfill\noindent IX.\hfill61

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 482}\hfill{\small\textbf{NACHLASS.\quad HELIOTROP.}}\hfill\null\par
\[
\frac{h}{\sin e\sin p}
\]
\[
\left.\begin{aligned}
&\text{1) der Spiegel um die Spiegelaxe}\\
&\text{2) das Hülfsfernrohr ebenso viel um diese}
\end{aligned}\right\}\ \text{von oben her betrachtet.}
\]
Die letztere Bewegung geschieht durch Drehung der Alhidade des Fernrohrs
um die Verticalaxe des Theodolithen (wenn das Hülfsfernrohr an einem
solchen sitzt) und ausserdem durch Verschiebung um
\[
\frac{h}{4\sin e\sin p}\times\delta,
\]
wenn $\delta$ die Entfernung der Spiegelaxe von der Theodolithenaxe bedeutet.

$h$ ist übrigens leicht zu schätzen, wenn der Halbmesser des Gesichtsfeldes
bekannt ist; bei dem kleinen Theodolithen ist der Durchmesser $=58'$.
In der Ausübung wird aber eine Rechnung nie nöthig, sondern zureichend sein,
nur den Sinn der erforderlichen Drehungen voraus zu bestimmen.

4. Von den übrigen bei Berichtigung des Heliotrops vorkommenden
Operationen braucht hier nur noch eine erwähnt zu werden, nemlich die, wodurch
Heliotropfernrohr und Hülfsfernrohr in entgegengesetzt parallele Lage
gebracht werden, mit einem Abstande der Parallelen, welcher der halben Distanz
der Mittelpunkte der grossen Spiegel gleich sein soll. Früher geschah
dies so, dass man zuerst das Heliotropfernrohr auf einen Gegenstand richtete
und verkehrt wieder in die Pfannen legte, vor der Wiedereinlegung aber das
Hülfsfernrohr in angemessener Höhe auf dasselbe Object richtete.

Jetzt ändere ich das Verfahren dahin ab, dass ich zuerst das Hülfsfernrohr
auf einen Gegenstand richte, dann das Heliotropfernrohr genau gegenüber,
was durch die Coincidenz der Fadenkreuze mit den gegenseitigen Bildern
erkannt wird, endlich das Hülfsfernrohr, welches auf einem beweglichen
Stative stehen muss, um die aufgegebene Distanz der Parallelen erhöhe und
nöthigenfalls, durch Visiren über dem Heliotropfernrohr weg, von neuem
scharf auf denselben Gegenstand richte. Ist der Gegenstand nahe, so muss
er zwei Zielpunkte darbieten, deren Höhe über einander der aufgegebenen
Distanz gleich ist; mit dem Hülfsfernrohr zielt man nach dem untern oder
nach dem obern Punkte, je nachdem jenes in seiner tiefern oder in seiner
höhern Stellung ist.
\begin{center}\rule{30mm}{.4pt}\end{center}

\clearpage
\noindent\null\hfill{\small\textbf{BEMERKUNGEN.\quad HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 483}\par
\vspace*{28mm}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
Die Notiz [1], S.~478, zur Berichtigung des Heliotrops ist einem Handbuche, die Notiz [2], S.~479,
die vom 2.~Mai 1843 datirt ist, mehrern losen Blättern entnommen. Über den Heliotrop sind ausser
den vorstehenden Abdrücken aus den Göttinger gelehrten Anzeigen, dem Astronomischen Jahrbuch, den
Astronomischen Nachrichten und den mitgetheilten Briefen an \textsc{Olbers} und \textsc{Schumacher} auch die bereits
früher abgedruckten Briefe an \textsc{Bessel} vom 26.~December 1821 und vom 15.~November 1822, an \textsc{Gerling}
vom 7.~November 1822, vom 11.~August, 1.~und 5.~September 1823, sowie die beiden Veröffentlichungen zur
hannoverschen Triangulation in den Astronomischen Nachrichten und der Bericht an das hannoversche
Cabinetsministerium für 1821 (S.~349/351, 355, 381, 382/389, 397, 400 und 407/409) nachzusehen.

Anfangs October 1818 hatte \textsc{Gauss} in Lüneburg gemeinschaftlich mit \textsc{Schumacher} Anschlussbeobachtungen
an dessen südliche Dreieckspunkte ausgeführt (vergl. S.~396). Die von ihm gemachten Beobachtungen
sind in ein Tagebuch der Sternwarte eingetragen. Bei den Messungsergebnissen für den Winkel
Hamburg-Hohenhorn hat er bemerkt:

\glqq Hamburg schlecht zu sehen; das westliche von der Sonne beleuchtete Fenster genirte das Pointiren.\grqq

Später hat \textsc{Gauss} hinzugesetzt:

\glqq N.B. Diese Erfahrung ist die erste Veranlassung zu der im Herbst 1820 gemachten Erfindung des
Heliotrops gewesen.\grqq

Von den beiden Constructionen des Heliotrops gab \textsc{Gauss} nach einem Briefe an \textsc{Schumacher} vom
30.~März 1823 (vergl. auch den Anfang des Briefes an \textsc{Bohnenberger}, S.~364) der zweiten den Vorzug, \glqq da
ihr Gebrauch bequemer, die Berichtigung etwas einfacher und die grössere Spiegelfläche (die leicht nöthigenfalls
durch Bedeckung gemässigt wird) in manchen Fällen angenehm ist; auch ist der zweite Heliotrop
etwas wohlfeiler.\grqq\ (Der letztere kostete 125, der Heliotrop nach der ersten Einrichtung 145 Thaler Conv.
Münze.) Der Heliotrop der zweiten Construction ist auf der Tafel S.~477 abgebildet. Eine Beschreibung
des Heliotrops der ersten und ältern Construction wurde von \textsc{Poggendorff} in seinen Annalen der Physik
und Chemie, Band XVII 1829, S.~83, und von \textsc{Helmert} in dem Bericht über die wissenschaftlichen Apparate
auf der Londoner internationalen Ausstellung 1876, S.~169/170, gegeben. Eine um ihren horizontalen
Durchmesser $AB$ drehbare Kreisscheibe trägt in ihrem Mittelpunkte $C$ eine
verticale Axe, um die das Fernrohr $HD$ drehbar ist. Dies Fernrohr nimmt
in einer Hülse $E$ zwischen $C$ und dem Ocularende $H$, in der Entfernung
$CE=CA$, den Stiel $AG$ eines Spiegels $F$ auf, der gegen den Stiel senkrecht
ist und sich um eine in $A$ zur Scheibe normale Axe dreht, wenn sich das
Fernrohr um die Axe in $C$ dreht. Da der Winkel $CAE=\frac12 DCA$ ist, so
\par\endgroup
\begin{center}
\begin{tikzpicture}[x=14mm,y=14mm,line width=.45pt,every node/.style={font=\small,inner sep=1pt}]
\draw (0,0) circle (1);
\draw (-1,0)--(1,0);
\draw[<-] (-1.25,.83)--(1.18,-.79);
\draw (-1,0)--(1.21,-.65);
\draw[line width=.8pt] (-1.08,-.29)--(-.92,.23);
\draw[densely dashed,->] (-1,0)--(-2.18,0);
\draw[densely dashed] (-2,.67)--(-1,0);
\draw[->] (-1.62,.42)--(-1.37,.25);
\node[above right] at (-1.25,.83) {$D$};
\node[above right] at (-1,0) {$A$};
\node[above] at (0,0) {$C$}; \node[right] at (1,0) {$B$};
\node[above left] at (.83,-.55) {$E$};
\node[below left] at (-1.08,-.20) {$F$};
\node[above right] at (1.21,-.65) {$G$};
\node[below] at (1.18,-.79) {$H$};
\end{tikzpicture}
\end{center}
\vfill\noindent\hfill61*

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 484}\hfill{\small\textbf{BEMERKUNGEN.\quad HELIOTROP.}}\hfill\null\par\medskip
\begingroup\small
\noindent wird mithin, wenn das Fernrohr $HD$ auf die Sonne gerichtet ist, der Spiegel $F$ das Licht in der Richtung
$CA$ reflectiren. Um den Gegenstand, dem Licht zugesandt werden soll, in diese Richtung zu bringen, wird
das Instrument, dessen Horizontalaxe $AB$ von einer sich auf einem Dreifuss erhebenden Säule getragen
wird, so aufgestellt, dass das Object im Fernrohr $HD$ erscheint, wenn dieses der Axe $BA$ parallel ist.
Damit der Spiegel diese Beobachtung nicht hinderte, war er an einem Ringe befestigt.

Im Jahre 1821 hatte \textsc{Gauss} nur einen Heliotrop (vergl. S.~349 und 390), 1822 und 1823 je 3 (vergl.
S.~355 und 470), 1824 und 1825 (nach den Arbeitsberichten) je 4 Heliotrope im Gebrauch. Zu ihrer Bedienung
standen ihm neben den drei ständigen Gehülfen bei der Gradmessung (\textsc{Müller}, \textsc{Hartmann} und
\textsc{J.~Gauss}) 1824 noch zwei andere (Studiosus \textsc{Klüver}, der von der Stadt Bremen gestellt war, und Studiosus
\textsc{Baumann}), 1825 nur ein Gehülfe (\textsc{Klüver}) zur Verfügung.
\par\hfill\textsc{Krüger.}\par\endgroup
\vspace{20mm}
\begin{center}\rule{40mm}{.4pt}\end{center}

\clearpage
\vspace*{40mm}
\begin{center}{\Large\bfseries MESSUNGSFEHLER.}\end{center}
\clearpage\null\clearpage
\vspace*{14mm}
\begin{center}
{\Large\bfseries NACHLASS UND BRIEFWECHSEL.}\par\vspace{10mm}
[Über die bei der Landestriangulirung erforderlichen Instrumente.]
\end{center}
.\ .\ .\ .\ .\ .\ Bei einer ausgedehnten trigonometrischen Vermessung sind allerdings
Winkelmessungswerkzeuge von verschiedenem Range zu den einzelnen
Arbeiten anzuwenden. Der Rang bestimmt sich nach der grössern oder geringern
Schärfe, die mit jedem Instrumente zu erreichen ist, und wird nicht
sowohl durch eine grössere oder geringere Vollkommenheit in der Ausarbeitung,
als durch die Dimensionen des Werkzeuges bestimmt. Es liessen sich
darin viele Abstufungen machen; ich beschränke mich aber auf eine Rangirung
in 3 Klassen.

Die in München verfertigten Theodolithen von 12 Zoll Durchmesser können
zu den feinsten Winkelmessungen auf der Erde gebraucht werden. Zum zweiten
Rang zähle ich die Repetitionstheodolithen von 8 Zoll Durchmesser aus der
\textsc{Reichenbach-Ertel}schen Werkstatt; diese dienen für secundäre Messungen.
Zu noch mehr untergeordneten Messungen sowie für die Recognoscirungsarbeiten
sind noch kleinere Theodolithen dritten Ranges zureichend, wobei
allenfalls das Repetiren wegfallen kann.

Ein Theodolith vom ersten Range \textls[120]{könnte} allerdings für \textls[120]{alle}, auch
untergeordnete Arbeiten gebraucht werden. Der Grund, warum man das im
allgemeinen nicht thut, ist, theils die grössern Instrumente zu schonen, theils
weil jene ihrer Natur nach schwerer transportabel sind, und bei ihrer Aufstellung
viel mehr Zurüstungen erfordern.

Bei den eigentlichen Gradmessungsarbeiten, die zunächst nur einen wissenschaftlichen
Zweck hatten, habe ich nur einen Theodolithen ersten und ein

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 488}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\noindent paar dritten Ranges für die Recognoscirungen gebraucht. Die Messungen mit jenem habe ich alle auf mich allein genommen.

\par\noindent\hspace*{\parindent}Bei dem neuen unmittelbar die Landesgeographie angehenden Geschäft, wobei eine Menge secundärer und tertiärer Messungen gemacht werden müssen, werden daher auch mehrere Theodolithen vom zweiten und dritten Range beständig zu gebrauchen sein. Einen Theodolithen vom zweiten Range (welchen die Sternwarte seit 1813 besitzt) hat der Hr. Hauptmann \textsc{Müller} im vorigen Sommer benutzt, eigentlich damit seine ersten Übungen gemacht. Einen andern (aber nicht ganz befriedigenden) besitzt Hr. Lieutenant \textsc{Hartmann} selbst, der damit im vorigen Jahre seine Messungen gemacht hat. Einen englischen Theodolithen dritten Ranges, auch nicht besonders gut und öftern Derangements unterworfen, benutzte mein Sohn, der sonst, wenn noch einer zweiten Ranges vorhanden gewesen wäre, solchen auch mit Vortheil hätte benutzen können.

\par\noindent\hspace*{\parindent}Ein zweckmässigerer Theodolith dritten Ranges war von mir schon im Frühjahr 1828 in München bestellt; er ist im Herbst angelangt, kostet nur eine sehr geringfügige Summe, und wird doch bei untergeordneten Arbeiten und zum Recognosciren viel brauchbarer sein, als der vorhin erwähnte englische. Einen ähnlichen hat zu gleicher Zeit der Hr. Hauptmann \textsc{Müller} durch meine Vermittelung acquirirt. Für die Recognoscirungsarbeiten ist daher, insofern das Personal nicht vergrössert wird, hinlänglich gesorgt.

\par\noindent\hspace*{\parindent}Für die Messungen des zweiten Ranges sind aber bisher viel zu wenig Hülfsmittel vorhanden. Ich habe daher schon im Herbst noch einen 8-zölligen Theodolithen bestellt, dessen Ablieferung für den April d. J. wenigstens versprochen ist.

\par\noindent\hspace*{\parindent}Was nun aber die Messungen ersten Ranges betrifft, die ich bisher allein auf mich genommen habe, so hoffe ich, dass es späterhin möglich sein wird, auch die andern Officiere nach und nach zu solchen feinern Arbeiten einzuüben, wo dann höchst wünschenswerth und für die Arbeiten förderlich sein wird, wenn wenigstens zwei taugliche Instrumente dazu verwandt werden können. Ich würde daher schon im vorigen Herbst ausser der Bestellung des 8-zölligen Theodolithen zugleich noch auf einen 12-zölligen Bestellung gegeben haben, wenn ich nicht schon damals die Aussicht gehabt hätte, einen solchen 12-zölligen Theodolithen auf andere Weise herbeiziehen zu können,

\par\clearpage
\noindent\null\hfill{\small\textbf{MESSUNGSFEHLER.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 489}\par\medskip
\noindent ohne den Fonds für das Vermessungsgeschäft in Anspruch zu nehmen. Ich wusste nemlich, dass gewünscht werde, für die Generalstabs-Akademie ein solches Instrument anzuschaffen. Nach verschiedenen deshalb mit Hrn. \textsc{Ertel} in München gepflogenen Anfragen habe ich dann auch in der That auf Ersuchen des Hrn. Oberstlieutenant \textsc{Prott} einen solchen 12-zölligen Theodolithen in München bestellt, der hoffentlich im Laufe des Sommers fertig werden wird, und demnächst in den Händen des Hrn. Hauptmann \textsc{Müller}; wenn derselbe die erforderliche Einübung erhalten haben wird, nützliche Dienste leisten wird.

\par\noindent\hspace*{\parindent}Die Münchener Preise für Instrumente dieser Art sind übrigens äusserst mässig. Der 12-zöllige Theodolith, welchen ich seit 1822 zu allen Winkelmessungen bei der Gradmessung gebraucht habe, kostete nur 800 Gulden (leicht Gold); der 8-zöllige oben erwähnte (freilich in den 16 Jahren \textls[120]{etwas} abgenutzte, aber noch immer sehr brauchbare) damals 400 Gulden. Die beiden von ähnlichen Dimensionen, gegenwärtig für die Generalstabs-Akademie und die trigonometrische Vermessung respective bestellten, werden, da ich dabei in mehrern Beziehungen eine einfachere Einrichtung (unbeschadet der \textls[120]{Hauptsache}) angeordnet habe, respective noch bedeutend geringere Preise haben.

\par\noindent\hspace*{\parindent}Bei einer sehr ins Grosse gehenden Unternehmung ist es allerdings zum raschern Fortschreiten, zum angemessenen Ineinandergreifen, und daher selbst in Rücksicht der Gesammtkosten, sehr zweckmässig, eine sehr ansehnliche Zahl von Theodolithen verwenden zu können. Nach einer Privatnachricht werden im nächsten Sommer in Frankreich 160 Theodolithen in Thätigkeit sein. Allein bei unserm kleinen Lande und bei dem beschränkten Personal, welches zu den trigonometrischen Messungen verwandt werden kann und schon einen gewissen Grad von Einübung hat, glaube ich, dass wir wenigstens vorerst mit den vorhandenen und respective in Arbeit befindlichen Instrumenten uns begnügen können. Es kommt dazu, dass man, wie ich die Ehre gehabt habe, Ihnen mündlich zu sagen, auch im Herzogthum Braunschweig eine trigonometrische Messung beabsichtigt, für welche ich auch bereits einen 12-zölligen Theodolithen bestellt habe, und dass es sich wahrscheinlich so wird einrichten lassen, dass diese Messungen zum gegenseitigen Vortheil in einander eingreifend und sich wechselseitig die Hand bietend arrangirt werden können.
\begin{center}\rule{3.5cm}{.4pt}\end{center}
\noindent\makebox[0pt][l]{\small IX.}\makebox[.86\linewidth][r]{62}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 490}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\bigskip
\begin{center}{\large [Über Messungsfehler.]}\par\bigskip
{\large\textsc{Gauss} an \textsc{Olbers}.\quad Gnarrenburg, Julius 1825.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Ich sehe nicht ohne Missmuth auf meine 5-jährigen Messungen zurück; ich sehe mich, gegen das Ende derselben, ungefähr in einer solchen Lage und in solchen Gefühlen, wie sie wohl viele, vielleicht die meisten Menschen in Beziehung auf das Erdenleben, wenn sie sich dessen Schluss nähern, haben mögen, mit dem Gefühl, dass, wenn mit den eingesammelten und erst spät zur Reife und Klarheit gekommenen Erfahrungen, mit frischer Kraft und mit der erlernten Würdigung so mancher Dinge von vorn her hätte angefangen werden können, viel mehr Zufriedenheit stattgefunden haben könnte. Was die Messungen betrifft, so halte ich mich jetzt überzeugt:

\par\noindent\hspace*{\parindent}1) dass der so wie der meinige gebaute Theodolith alle Winkel zu klein gibt und zwar im Durchschnitt um eine freilich nur sehr kleine, aber bei der sonstigen Trefflichkeit des Instruments, wenn man nur \textls[120]{unter günstigen} Umständen beobachtet, doch sehr scharf anzugebende Grösse --- von der Grösse der Winkel fast unabhängig; es scheint fast, dass das \textls[120]{erste} Drehen sie hauptsächlich hervorbringt, wo der Zapfen doch immer in gewissem Grade gleichsam festgesogen war ---, die freilich mit dem Abnutzen des Instruments grösser werden mag. Meine Jeverschen Messungen, die recht ex professo angelegt waren, diese Grösse mit zu bestimmen, geben sie $0\overset{\prime\prime}{,}4$, und ich glaube nicht, dass sie um $0\overset{\prime\prime}{,}1$ unrichtig ist. Leider bieten meine frühern Messungen keine so nachdrückliche Bestimmungsmittel dar, da ich, obgleich von Anfang an schon das Dasein dieser Fehlerquelle vermuthend, doch glaubte, sie sei zu klein, um nicht als $=0$ betrachtet werden zu müssen. Hätte ich anstatt einer Gradmessung eine Landesvermessung und damit häufiger Gelegenheit zu einem Gyrus horizontis gehabt, so wäre ich ohne Zweifel früher von dieser Ansicht zurück gekommen. Ich werde künftigen Winter die Grösse für jedes Jahr, so gut es angeht, zu bestimmen suchen. Ich halte mich jetzt überzeugt, dass erstens bei steter Berücksichtigung dieser Grösse, zweitens beim Enthalten von allen Messen, wenn die Umstände nicht günstig sind, und drittens bei Beachtung der beiden andern noch zu erwähnenden Umstände, die Messungen auf Heliotroplicht eine fast unglaubliche Feinheit erhalten können, von der ich

\par\clearpage
\noindent\null\hfill{\small\textbf{MESSUNGSFEHLER.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 491}\par\medskip
\noindent nun leider viel mehr entfernt bleibe. Eine Discussion der in Göttingen 1823 gemachten Messungen gibt mir die obige Grösse $=0\overset{\prime\prime}{,}140$, aber nur mit einem Gewicht von 47 Repetitionen, wobei aber doch der wahrscheinliche Fehler nur fast genau $\pm0\overset{\prime\prime}{,}140$ wird, so dass 1 gegen 1 gewettet werden kann, jene Grösse liege nicht ausserhalb der Grenzen $0$ und $+0\overset{\prime\prime}{,}28$. Die Messungen auf dem Timpenberg 1823 gaben die Grösse $+0\overset{\prime\prime}{,}070$ mit dem Gewicht 28. Darf man sie vereinigen, so wäre der Werth für 1823
\[
+0\overset{\prime\prime}{,}114\ \text{mit dem Gewicht }75.
\]
\par\noindent\hspace*{\parindent}Ich werde nach und nach sämmtliche Stationen berechnen, und dann den Einfluss mit in Rechnung bringen.

\par\noindent\hspace*{\parindent}2) Man sollte nie anders als unter günstigen Umständen beobachten, wo die Luft nicht wallt, kein Wind das Instrument erschüttert, die Aufstellung ganz solide ist. Freilich wird man dann oft in mancher Woche gar nicht beobachten und selten an einem Tage mehr als 1--2 Stunden, hohe Bergstationen vielleicht ausgenommen; dafür aber sind 50 solche Messungen mehr werth, als 500 unter ungünstigen Umständen. \textls[120]{Unsere} Instrumente sind eigentlich, falls ihre Trefflichkeit \textls[120]{ganz} benutzt wird, zu gut für den habituellen Zustand der Atmosphäre; die Fehler durch die Wallungen in letzterer sind zehnfach grösser, als die unvermeidlichen vom Instrument herrührenden. Dasselbe gilt wohl auch von den astronomischen Beobachtungen.

\par\noindent\hspace*{\parindent}3) Wenn es irgend möglich ist, sollen die Heliotroplichter ganz frei erscheinen, wo das aber nicht sein kann, soll \textls[120]{nie zwischen den Fäden}, sondern immer auf einem pointirt werden; durch die Befangenheit der Bisection kann sonst ein in constantem Sinne wirkender und vielleicht auf $1\frac12$ bis $2''$ steigender Fehler entstehen. Dass ein solcher Fehler entstehen kann, habe ich zwar immer vermuthet, aber ohne die Erfahrungen in Langwarden hätte ich nie geglaubt, dass er so gross sei. Ich habe früher öfters auf dem Faden pointirt, aber freilich fast nur, wo das Licht frei erschien, und dann nie einen entschiedenen Unterschied gefunden; ich habe diese Beobachtungsart --- wie ich \textls[120]{jetzt} bedaure --- daher fahren lassen, weil sie mir viel beschwerlicher ist, und ich, im \textls[120]{allgemeinen} auch gewiss mit Recht, glaubte, ich könne auf den Fäden nicht so genau pointiren als dazwischen.

\par\noindent\hspace*{\parindent}4) Bei allem dem aber halte ich mich überzeugt, dass Lateralrefractionen
\par\medskip\noindent\makebox[.86\linewidth][r]{62\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 492}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip
\noindent existiren, in constantem Sinn bei der zum Beobachten tauglichen Tageszeit, wenn das Licht nahe bei Bäumen etc. vorbei streicht. Die oben bei 1) bis 3) angegebenen Umstände wirken doch in mehrern Dreiecken nicht so stark, um die grossen Anomalien der Winkelsumme zu erklären, und sie würden von der Fehlersumme in dem Dreieck, z. B. Garlste-Lehe-Varel, wo sie $4\overset{\prime\prime}{,}9$ beträgt, schwerlich mehr als $1\frac12$ bis $2''$ abdingen können, und das übrige ist dann noch viel zu gross, um auf die unregelmässigen Messungsfehler geschoben werden zu können. Zu meinem grossen Missvergnügen hat auch gewiss auf der Seite Brillit-Lehe eine solche Seitenrefraction statt und zwar in dem Sinn, dass auch hier die Winkel zu klein werden; der sehr kostspielige Durchhau ging anfangs zu weit links, er wurde noch etwas erweitert, dass Lehe hier sichtbar wurde, aber so hart an der rechten Wand, dass gewiss eine Lateralrefraction stattfindet; ich werde versuchen, einige vortretende dicklaubige Zweige auffinden und wegnehmen zu lassen; es ist aber ungewiss, ob sie aufgefunden werden, und selbst dann bleibt es noch sehr knapp an der rechten Wand. Leider ist auf alle Fälle höchst wahrscheinlich der Winkel in Lehe davon schon stark afficirt, und ungern möchte ich noch einmal dahin zurück; es sei dann, dass es möglich wäre, Bremervörde, welches in Lehe sichtbar sein soll, in Brillit und in Zeven sichtbar zu machen; leider scheint aber ausser Obstbäumen auch ein Bauernhaus in der Richtung Brillit-Bremervörde zu stehen, obwohl ich dies noch nicht gewiss weiss, da ich noch keine Mittel habe, das Azimuth mit einiger Sicherheit anzugeben. Sonst bin ich gewiss, dass diese neue Verbindung sehr viel neues Licht verbreiten würde. Der Winkel in Brillit zwischen Zeven und Bremen scheint sich um $2''$ bessern, d. i. vergrössern, zu wollen, wodurch die Fehlersumme von $4\frac12{}''$ auf
\begin{center}
\begin{tikzpicture}[x=.0055cm,y=-.0055cm,line width=.55pt,line cap=round,line join=round,
 every node/.style={font=\small\itshape,inner sep=1pt}]
\path[use as bounding box] (0,0) rectangle (930,700);
\coordinate (Lehe) at (168,78); \coordinate (Voerde) at (541,136);
\coordinate (Brillit) at (452,239); \coordinate (Zeven) at (658,364);
\coordinate (Garlste) at (267,416); \coordinate (Bremen) at (340,626);
\draw (Lehe)--(Voerde)--(Zeven)--(Bremen)--(Garlste)--(Lehe)
 (Lehe)--(Brillit)--(Zeven) (Voerde)--(Brillit)--(Garlste) (Brillit)--(Bremen);
\foreach \v in {Lehe,Voerde,Brillit,Zeven,Garlste,Bremen}
 \draw[fill=white] (\v) circle[radius=1.4pt];
\node[anchor=south west] at (178,70) {Bremerlehe};
\node[anchor=south west] at (558,148) {Bremervörde.};
\node[anchor=east] at (434,240) {Brillit};
\node[anchor=west] at (676,354) {Zeven};
\node[anchor=east] at (246,439) {Garlste};
\node[anchor=north west] at (330,638) {Bremen};
\end{tikzpicture}
\end{center}
\noindent $2\frac12{}''$ kommt; aber ganz kann dieser Überrest gewiss auch nicht auf die Mes-

\par\clearpage
\noindent\null\hfill{\small\textbf{MESSUNGSFEHLER.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 493}\par\medskip
\noindent sungsfehler kommen, namentlich ist in Bremen der obige Fehler 1) durch das Vor- und Rückwärtsmessen fast ganz eliminirt, und die Pointirungsart kann auch wenig Einfluss haben, da bei der bedeutenden Entfernung und der gewöhnlichen Unsichtbarkeit der Thürme die Lichter so gut wie frei erschienen.\par
\noindent .\ .\ .\ .\ .\ .
\begin{center}{\large\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 14. August 1825.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Bedeutende Anomalien in meinen Messungen haben mich diesen Sommer sehr gequält: ich bin zwar jetzt überzeugt, dass in den flachen Gegenden beim harten Wegstreichen über oder neben Holz starke Lateralrefractionen stattfinden können, die in den zum Messen tauglichen Stunden immer in Einem Sinn wirken; allein eben so gewiss ist’s, dass sie sich mit andern Fehlerquellen gemischt haben, denen ich jetzt ziemlich auf die Spur gekommen bin. Besonders folgenden beiden.\quad 1) Das Pointiren bei Heliotroplicht \textls[120]{zwischen} den Fäden, zumal auf schwaches, taugt nicht, wenn es nicht frei ist, sondern z. B. in der Laterne eines Thurms, die selbst ziemlich gut sichtbar ist, excentrisch sich befindet: es können daher constante Fehler von mehr als $2''$ entstehen; ich habe, seitdem ich mich davon überzeugt habe, in solchen Fällen immer auf einem Faden pointirt, und dadurch zum Theil bedeutende Verminderung der Anomalien erhalten.\quad 2) Der Theodolith, so gebaut wie die unsrigen, gibt entschieden alle Winkel zu klein, und der Durchschnittswerth des Fehlers (der von der Grösse des Winkels wenig abhängig zu sein scheint) lässt sich mit vieler Schärfe bestimmen, mag aber, wie das Instrument sich immer mehr abnutzt, immer zunehmen. In Brillit fand ich $0\overset{\prime\prime}{,}723$, wobei der wahrscheinliche Fehler unter $0\overset{\prime\prime}{,}1$ sein wird. In Jever hatte ich nur etwa $0\overset{\prime\prime}{,}5$. Ich bin noch nicht gewiss, ob die Hauptquelle des Fehlers in der Hemmung des Limbuskreises (besonders der Kugel) oder in der Hülse, die das untere Fernrohr trägt, oder der Schraube, die sie gegen den Fuss des Instruments hält, liegt; letztere ist an meinem Instrument ziemlich ausgenutzt, und ich lasse jetzt, um Versuche zu machen, die Hemmung des Limbuskreises unmittelbar an den Fuss des Instruments anbringen, wobei ich das untere Fernrohr ganz wegnehmen werde; ich halte solches nicht blos für unnütz, wo man eine solide Aufstellung hat, sondern für nachtheilig, insofern seine Hülse, als Zwischeninstanz zur Befestigung des

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 494}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip
\noindent Limbuskreises an den Fuss, die Gefahr von Beweglichkeit des Limbuskreises, während er fest vorausgesetzt wird, vervielfältigt. Ich hätte sehr gewünscht, über diese Gegenstände einmal recht ausführlich mit Ihnen zu sprechen und meine Erfahrungen und Ansichten gegen die Ihrigen auszutauschen.
\par\bigskip
\begin{center}{\large\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 29. October 1843.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Es handelt sich um eine Erfahrung, die mich oft gequält hat, nemlich die, dass die Theodolithen nach \textsc{Reichenbach}s Construction die Tendenz haben, alle Winkel zu klein zu geben. Vielleicht haben Sie ähnliche Erfahrungen gemacht, die ich gern gegen die meinigen austauschen möchte.

\par\noindent\hspace*{\parindent}Bei meinen Winkelmessungen zur Gradmessung 1821 bis 1823 und bei der nachherigen Erweiterung meiner Dreiecke 1824 und 1825 habe ich zwei verschiedene 12-zöllige Theodolithen gebraucht (Verniers $4''$ gebend, Vergrösserung etwa 35-mal), den einen, welchen \textsc{Schumacher} mir borgte, von \textsc{Reichenbach} selbst, bloss im Jahre 1821, den andern von \textsc{Ertel}, welcher jenem ganz gleich und der Eigenthum der Sternwarte ist, 1822 bis 1825. An dem ersten habe ich die Erscheinung gar nicht bemerkt, an dem andern in den ersten drei Jahren und Anfangs 1825 auch nicht; erst in der letzten Hälfte der Messungen bemerkte ich sie, zwar nur in geringer Grösse, aber doch so entschieden, dass nicht daran gezweifelt war. Eine Erklärung, wenigstens der Hauptquelle, liegt nun allerdings nahe genug. Zur Abkürzung nenne ich $A$, $B$ die beiden Objecte und setze voraus, dass $B$ rechts von $A$ liegt, und dass immer die erste Pointirung $A$, die zweite $B$ gilt. Nachdem man abgelesen und auf $A$ eingestellt hat, löst und bewegt man die Alhidade, um $B$ zu erreichen. Allein die Voraussetzung, dass während dieser Bewegung der Kreis selbst \textls[120]{absolut} fest steht, ist allerdings precär; existirt die geringste für sich nicht erkennbare Unfestigkeit, so wird die Drehung der Alhidade den Kreis ein klein wenig in demselben Sinn (von links nach rechts) mitdrehen: der Ablesungsunterschied wird also den Winkel zu klein geben. Bei einer auch noch so grossen Anzahl von Repetitionen wird das Endresultat immer zu klein bleiben.

\par\noindent\hspace*{\parindent}Ich habe, als ich dies erkannt hatte, (in Jever) das Auskunftsmittel ergriffen, zu einer Anzahl von auf gewöhnliche Art gemachten Repetitionen

\par\clearpage
\noindent\null\hfill{\small\textbf{MESSUNGSFEHLER.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 495}\par\medskip
\noindent immer ebenso viele hinzu zu setzen, wo ich\ \raisebox{1.5ex}{\scriptsize.}\ die Alhidade von rechts nach links durch das Supplement zu $360^\circ$ bewegte. Hier wurden nun immer alle Winkel grösser als vorher, und der Unterschied, durchschnittlich gegen 2 Secunden betragend, schien gar nicht oder wenigstens nicht merklich von der Grösse der Winkel abzuhängen. Das Mittel beider Resultate konnte also für den wahren Werth des Winkels gelten, und in der That waren alle auf diese Art, sowohl auf dieser Station wie auf den übrigen, gewonnenen Resultate vollkommen befriedigend. Es schien also, dass dieser Theodolith in seinem damaligen Zustande alle auf gewöhnliche Art gemessenen Winkel gegen eine Secunde zu klein gab.

\par\noindent\hspace*{\parindent}Die Bewegung des ganzen Kreises vom ersten Ablesen bis zum ersten\linebreak
Pointiren, nachher vom \begin{tabular}[c]{@{}c@{}}2.\\4.\\6.\end{tabular}\ etc. zum \begin{tabular}[c]{@{}c@{}}3.\\5.\\7.\end{tabular}\ etc. Pointiren, wurde immer von der\linebreak
rechten nach der linken gemacht (durch den Winkel $<180^\circ$); allerdings ist es wenigstens denkbar, dass auch hier ein Einfluss in constantem Sinn stattfinden kann. Liegt nemlich die Unfestigkeit zum Theil in den Stellschrauben, Muttern, Kugeln, so kann auch, während der ganze Kreis sich dreht, in Folge der Reibung des Alhidadenzapfens auf den ihn unten unterstützenden Federn eine kleine Verstellung der Ablesung stattfinden, welche dann gerade die umgekehrte Wirkung hat, also zur Vergrösserung der Winkel beitragen würde. Ich habe aber vorausgesetzt, dass dieser Einfluss unmerklich sei. Es würde einen sehr grossen Zeitaufwand kosten, a posteriori darüber Aufschluss zu erhalten. Ich brauche nicht zu erinnern, dass ich \textls[120]{stets} dafür gesorgt habe, dass die Stellschrauben nicht zu leicht gingen.

\par\noindent\hspace*{\parindent}An irgend einer Unfestigkeit muss es ohne Zweifel liegen, aber es ist schwer auszumitteln, wo hauptsächlich. Ich habe nachher an diesem Theodolithen eine Abänderung machen lassen, um diejenige Unfestigkeit, die denkbarer Weise bei derjenigen Drehungsbewegung stattfinden könnte, vermittelst welcher man das Versicherungsfernrohr bewegt, weg zu schaffen. Ich habe nemlich das bei fester Aufstellung ganz unnütze Versicherungsfernrohr ganz weggeworfen und den Arm, an welchem die Kreishemmung ist, durch starke Kniestücke unmittelbar mit dem Fuss verbinden lassen. Allein nach dieser Veränderung sind zu wenige Messungen mit diesem Instrument gemacht, um über den Effect sicher urtheilen zu können.

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 496}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}Bei den spätern Messungen von 1828 bis 1843 sind von meinen Officieren drei andere Theodolithen gebraucht.
\par\noindent\hspace*{\parindent}1) von \textsc{Hartmann} ein 8-zölliger \textsc{Reichenbach}scher Theodolith, schon seit 1813 im Besitz der Sternwarte;
\par\noindent\hspace*{\parindent}2) von \textsc{Müller} ein 12-zölliger \textsc{Ertel}scher Theodolith, dem hannoverschen Generalstab gehörend (von mir besorgt), dem obigen ganz ähnlich, aber ohne Höhenkreis und Versicherungsfernrohr;
\par\noindent\hspace*{\parindent}3) von meinem Sohn ein 8-zölliger \textsc{Ertel}scher Theodolith, auch ohne Höhenkreis und Versicherungsfernrohr, aber das Fernrohr ganz von derselben Stärke wie bei Nr. 2. Der Vernier gibt hier $10''$.

\par\noindent\hspace*{\parindent}An Nr. 1 hat sich das Phänomen nicht bemerklich gemacht; das Instrument ist übrigens nur ein paar Jahre gebraucht; die Winkelresultate fielen immer recht sehr gut aus. Das Fernrohr ist von schwächerer optischer Kraft, aber \textsc{Hartmann} hatte immer ein anderes stärkeres Fernrohr eingelegt, welches ihm selbst gehörte. Ich erwähne diesen Umstand bloss, um zu erklären, warum dieser Theodolith nachher nicht mehr gebraucht ist.

\par\noindent\hspace*{\parindent}Über Nr. 2 schreibe ich jetzt bloss aus dem Gedächtniss und kann in diesem Augenblick nicht genau sagen, wann das Phänomen angefangen hat, sich zu zeigen. Irre ich nicht, so ist in den ersten Jahren keine besondere Spur davon erschienen, aber in den spätern war es unverkennbar und wenigstens doppelt so gross, wie an dem von mir gebrauchten Instrument. Jenes ist oft zerlegt, gereinigt, auch, wenn ich mich recht erinnere, mit neuen Stellschrauben von \textsc{Hohnbaum} in Hannover versehen, ohne den Fehler zu heben. Ich habe dem seligen \textsc{Müller} immer das oben erwähnte Mittel dringend empfohlen; ich glaube aber nicht, dass er es immer consequent angewandt hat.

\par\noindent\hspace*{\parindent}Mit Nr. 3 hat mein Sohn in den Jahren 1829, 1830, 1831, 1833 sehr ausgedehnte Messungen ausgeführt; die Winkel (beiläufig gesagt, an jeder Station werden in der Regel \textls[120]{alle} Combinationen zwischen allen Hauptrichtungen gemessen, wie Sie auch aus \textsc{Gerling}s Arbeiten sehen können) stimmten immer zu meiner vollen Zufriedenheit, wenigstens ebenso gut oder fast noch besser, als die \textsc{Müller}schen mit Nr. 2, und der Fehler zeigte sich wenigstens nicht in erheblichem Grade.

\par\noindent\hspace*{\parindent}Von 1834 an ist dieser Theodolith etwa 5 oder 6 Jahr im magnetischen Observatorium, nachher zu Zeiten von \textsc{Goldschmidt} bei Winkelmessungen ge-

\par\clearpage
\noindent\null\hfill{\small\textbf{MESSUNGSFEHLER.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 497}\par\medskip
\noindent braucht, die aber von zu untergeordneter Natur waren, als dass dabei obiger Fehler hätte in Frage kommen können.

\par\noindent\hspace*{\parindent}Diesen selben Theodolithen Nr. 3 hat nun aber mein Sohn im vorigen Sommer wieder bei Hauptwinkeln gebraucht: allerdings waren an den Standpunkten, wo die meisten Winkel gemessen wurden (Thürmen in Hamburg und Stade), die Umstände in vielfacher Beziehung äusserst ungünstig, aber dennoch ging das jetzige Vorhandensein jenes Minusfehlers, und zwar wohl 3 bis $4''$ betragend, auf das entschiedenste hervor. Der Theodolith war vor der Absendung hier gereinigt und nachgesehen, und durchaus keine Unfestigkeit bemerkt. Doch fand mein Sohn das Ende der Stellschraube des Kreises ziemlich ausgeschliffen, und die Beobachtungen der ersten Tage, wo dieser Umstand nicht beachtet war, wurden deshalb verworfen; später wurde der Gebrauch dieses Schraubenstücks sorgfältig vermieden, und es liess sich keine Unfestigkeit daran erkennen. Ich werde den Theodolithen nun wieder hieher kommen lassen und versuchen, ob ich durch Abänderungen dem Fehler oder wenigstens seiner Wirksamkeit nicht abhelfen kann. Ich werde neue Klemmbacken machen lassen; unschlüssig bin ich noch, ob ich ganz neue Schrauben mit Zubehör machen lasse, aus Besorgniss, vom Regen in die Traufe zu kommen. Da Sie selbst einen kleinen Theodolithen von \textsc{Meyerstein} erhalten haben, so bitte ich Sie, gerade \textls[120]{diesen} Theil der Arbeit einer recht sorgfältigen Prüfung zu unterwerfen und mir den Befund vertraulich mitzutheilen. Dann habe ich noch eine Idee zu einem Mittel, welches zwar den Fehler (eine versteckte Unfestigkeit) nicht wegschaffen, aber doch, wie ich hoffe, ihn unschädlich machen kann.

\par\noindent\hspace*{\parindent}Bekanntlich sind Alhidadenzapfen und die Büchse dieses Zapfens, die selbst wieder Limbuskreiszapfen ist, von unten, jedes für sich, auf Federn gestützt. Diese Federn will ich so abändern lassen, dass man mit Leichtigkeit und augenblicklich ihre Spannung nach Gefallen verstärken oder schwächen kann. Mit diesen Spannungsänderungen soll dann während der Messungen immer planmässig abgewechselt werden, so dass, wenn die Alhidade gedreht wird, die Federn, worauf ihr Zapfen sich stützt, stark, die Federn, die die Büchse stützen, fast gar nicht gespannt sind, und umgekehrt, wenn der ganze Kreis gedreht wird. \textsc{Meyerstein} glaubt eine solche Änderung recht zweckmässig einrichten zu können, und ich verspreche mir davon viel Erfolg. Nur schade,
\par\medskip\noindent\makebox[0pt][l]{\small IX.}\makebox[.86\linewidth][r]{63}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 498}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip
\noindent dass in meiner Sternwarte keine recht schickliche Aufstellung zu erhalten ist zu dergleichen Probemessungen, auch wenig geeignete Objecte sichtbar sind, endlich die Winterjahreszeit für meinen sehr empfindlichen Körper ungünstig ist. Ich will aber wenigstens versuchen, was in meinen Kräften steht.

\par\noindent\hspace*{\parindent}Sollten Sie nun vielleicht selbst ähnliche Erfahrungen, und in deren Veranlassung allerlei darauf bezügliche Versuche gemacht haben, so werden Sie mich durch Mittheilung sehr verpflichten. Es ist in der That eine Lebensfrage bei Theodolithen von dieser Construction. Bei \textsc{Borda}schen Kreisen kann der Fehler vermöge des Constructionsprincips gar nicht eintreten; es ist gar kein Grund da, dass Bewegung der Alhidade die Lage des untern Fernrohrs \textls[120]{gegen den Limbus}kreis verrücke, und ebenso wenig verrückt die Bewegung des ganzen Kreises die Lage der Alhidade gegen den Limbuskreis. Man kann Theodolithen nach demselben Princip bauen, aber dann sind es ganz andere Instrumente wie die \textsc{Reichenbach}schen; wenn ich nicht irre, hat \textsc{Schumacher} einen solchen von \textsc{Gambey} (wo dann das untere Fernrohr eine ganz andere Rolle spielt); ich kenne aber das Detail der Einrichtung nicht.\enspace .\ .\ .\ .\ .\ .

\par\noindent\hspace*{\parindent}Es ist auffallend, wie Sachen zu Papiere gebracht einen andern Eindruck machen, als wenn man sie nur im Kopfe überdenkt. Indem ich obige Zeilen noch einmal flüchtig übersehe, kommt es mir vor, dass einem bloss unbefangenen Leser, der selbst gar keine eigene Erfahrungen gemacht hatte, ein Umstand importanter erscheinen muss, als ich ihn selbst bisher gehalten habe, der Umstand, dass alle Theodolithen \textls[120]{zu Anfang} diese Erscheinung gar nicht oder nicht merklich gezeigt haben. Irgend eine \textls[120]{Ausnutzung} muss also nothwendig im Spiel sein, und ich werde also doch wohl jedenfalls neue Schrauben, Muttern und Kugeln machen lassen, obgleich, wie gesagt, irgend eine Vacillation an diesen Theilen im Einzelnen nicht erkannt werden kann. Ich werde aber versuchen, ob vielleicht ein \textls[120]{viel stärkeres} Fernrohr doch im Einzelnen schon etwas von einer solchen Vacillation erkennen lassen wird.

\par\bigskip
\begin{center}{\large\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 15. August 1844.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Der Gegenstand, worüber ich mit Ihnen zuletzt correspondirte, nemlich die Tendenz der Repetitions-\textls[120]{Theodolithen}, die Winkel zu klein zu

\par\clearpage
\noindent\null\hfill{\small\textbf{MESSUNGSFEHLER.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 499}\par\medskip
\noindent geben, hat mich in vorigem Winter noch sehr geplagt. Die Ursache kann keine andere sein, als dass der Kreis nicht absolut fest bleibt während derjenigen Manipulationen der Alhidade, bei welchen vorausgesetzt wird, dass jener fest bleibe. Die Abänderungen aber, die ich habe anbringen lassen, haben sich sehr wirksam bewiesen, nicht nur während der äusserst zahlreichen Probemessungen, die ich selbst im Januar bis März machte, sondern auch bei dem wirklichen Gebrauch, den mein Sohn noch fortwährend von diesem Instrument macht. Die Resultate des vorigen Jahres waren zum Theil so schlecht, dass sie ganz verworfen werden mussten, während sie dies Jahr sämmtlich so gut sind, wie man von einem Instrument von dieser Dimension nur erwarten kann. Die Hauptveränderung besteht übrigens darin, dass Alhidadenzapfen und dessen Büchse (die ihrerseits den Limbuskreiszapfen bildet) jedes für sich durch eine Tragfeder dergestalt unterstützt wird, dass man jede dieser Tragfedern unabhängig von der andern nach Gefallen und augenblicklich anspannen oder abspannen (ganz oder theilweise) kann. Bei dem Gebrauch findet dann ein \textls[120]{planmässiger} beständiger Wechsel zwischen den Zuständen dieser Federn statt, so dass, alles gezählt, für jede Repetition 19 Operationen erfordert werden (das Ablesen mitgezählt); indessen macht man sich die Reihenfolge dieser Operationen so mechanisch, dass man fast ebenso schnell operiren kann, wie bei der gewöhnlichen Einrichtung.
\par\bigskip
\begin{center}\rule{2.6cm}{.4pt}\end{center}
\vspace{1.2cm}
{\small
\begin{center}BEMERKUNGEN.\end{center}
\par\noindent\hspace*{\parindent}Die Notiz über die bei der hannoverschen Gradmessung und Landesvermessung benutzten sowie für die letztere noch erforderlichen Instrumente ist einem im Gauss-Archiv befindlichen Bericht von \textsc{Gauss} vom 21. März 1829 an den Geheimen Cabinetsrath \textsc{Hoppenstedt} entnommen.
\par\noindent\hspace*{\parindent}Zu den vorstehenden Briefen an \textsc{Olbers}, \textsc{Schumacher} und \textsc{Bessel}, die nach den Originalen abgedruckt sind, ist die Stationsausgleichung für Brillit, S. 265/267, sowie auch eine Bemerkung von Professor \textsc{Goldschmidt}, S. 289, zu vergleichen.
\par\noindent\hfill\textsc{Krüger.}\hspace*{1em}\par}
\vspace{1cm}
\begin{center}\rule{3.5cm}{.4pt}\end{center}
\par\medskip\noindent\makebox[.86\linewidth][r]{63\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 500}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par
\vspace*{3.2cm}
\begin{center}
{\LARGE BRIEFWECHSEL UND NACHLASS.}\par
\vspace{1.5cm}
{\large [Berechnung des mittlern Ablesungsfehlers einschliesslich des Theilungsfehlers\par am Theodolithen.]}\par
\bigskip\bigskip
{\large [1.]}\par\medskip
{\large\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 17. April 1844.}
\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Über eine andere Prüfungsrechnung an Theodolithenbeobachtungen (welche zum Zweck hat, den mittlern Fehler der \textls[120]{Ablesungen} incl. der Theilungsfehler zu bestimmen) muss ich mir vorbehalten, Ihnen ein andermal zu schreiben. Ich habe diese Rechnungen schon vor 19 Jahren ausgeführt, und sie haben mir viel Vergnügen gemacht. Ich habe nemlich für \textls[120]{jede} vorgekommene vollständige Ablesung $a-b+c-d=l$ berechnet, wo (mit Weglassung der Grade) $a$, $b$, $c$, $d$ die 4 Ablesungen bedeuten. Dies $l$ sollte (\textls[120]{trotz} der Excentricität, ja trotz einer etwa veränderlichen Excentricität) \textls[120]{constant} sein; es ist nur variabel in Folge der Ablesungs- und der Theilungsfehler. Setzt man den mittlern Werth aus sehr vielen, $n$, Ablesungen $=\lambda$ (der bei einem gegebenen Theodolithen aus vielen Beobachtungen sich sehr scharf finden lässt und unveränderlich sein sollte) und $\frac{\Sigma(l-\lambda)^2}{n-1}=kk$, so ist $\frac12k$ der mittlere Fehler, den man bei der Ablesung Eines Index, und $\frac14k$ der mittlere Fehler, den man bei dem Mittel aus allen 4 Indicibus riskirt. Ich finde nun den letztern oder $\frac14k$ aus vollständigen Ablesungen:

\par\clearpage
\noindent\null\hfill{\small\textbf{MESSUNGSFEHLER.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 501}\par\medskip
\begin{center}
\begingroup\GaussNewcommand{\arraystretch}{1.3}\setlength{\tabcolsep}{11pt}
\begin{tabular}{@{\vrule width .8pt\hspace{11pt}}c|c|c@{\hspace{11pt}\vrule width .8pt}}
\noalign{\hrule height .8pt}
[im Jahre & Anzahl der Ables. & mittl. Fehler]\\[4pt]
\hline
1821 & \makebox[2.4em][r]{410} & \makebox[3em][r]{$1\overset{\prime\prime}{,}25$}\\[7pt]
1822 & \makebox[2.4em][r]{717} & \makebox[3em][r]{$1{,}57$}\\
1823 & \makebox[2.4em][r]{449} & \makebox[3em][r]{$1{,}61$}\\
1824 & \makebox[2.4em][r]{843} & \makebox[3em][r]{$1{,}60$}\\
1825 & \makebox[2.4em][r]{609} & \makebox[3em][r]{$1{,}55$}\\
\hline
1822---1825 & \makebox[2.4em][r]{2618} & \makebox[3em][r]{$1{,}58$}\\
\end{tabular}
\endgroup
\end{center}
\par\noindent\hspace*{\parindent}Aus der so sehr nahen Übereinstimmung der Jahre 1822---1825 lässt sich schon schliessen, dass der abweichende Werth von 1821 nicht zufällig ist; in der That waren die Striche an \textsc{Schumacher}s Theodolithen noch etwas schöner, als an meinem eigenen. Jener rührte noch aus der Zeit her, wo \textsc{Reichenbach} selbst die Werkstatt hatte; der meinige war bei \textsc{Reichenbach} bestellt, aber doch unter seiner Aufsicht von \textsc{Ertel} gearbeitet. Auch an meinem 8-zölligen (von 1829) ist die Theilung merklich weniger schön, als an dem 8-zölligen von \textsc{Reichenbach}, den ich 1813 acquirirte; jener hat aber ein \textls[120]{viel} besseres .Fernrohr.

\par\noindent\hspace*{\parindent}Ich sehe, dass ich Ihnen nun doch das Wesentlichste über diesen Gegenstand geschrieben habe, und bemerke also nur noch der Vollständigkeit wegen eine wesentliche Abkürzung jener Rechnung. Es ist nemlich $\Sigma l=n\lambda$, also
\[
\Sigma(l-\lambda)^2=\Sigma ll-2n\lambda\lambda+n\lambda\lambda=\Sigma ll-n\lambda\lambda
\left[=\Sigma ll-\frac{(\Sigma l)^2}{n}\right],
\]
\noindent also
\[
k=\frac{\Sigma ll}{n-1}-\frac{n}{n-1}\lambda\lambda
\left[=\frac{\Sigma ll}{n-1}-\frac{(\Sigma l)^2}{n(n-1)}\right].
\]
\par\bigskip\bigskip
\begin{center}{\large [2.]}\end{center}
\par\noindent\hspace*{\parindent}Zur Ausmittelung der Fehler, die aus der Theilung und dem Ablesen entspringen, wurden alle vollständigen Ablesungen am Theodolithen, 449 an der Zahl [aus dem Jahre 1823], auf folgende Art discutirt.

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 502}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}Summe der Ablesungen am ersten und dritten Index weniger Summe der Ablesungen am zweiten und vierten $=l$.
\[
\begin{aligned}
\Sigma l&=+133\\
\Sigma ll&=\phantom{+}18521,
\end{aligned}
\]
\noindent also der mittlere Werth von $l=\left[\frac{133}{449}=\right]+0\overset{\prime\prime}{,}30=\lambda$;
\[
\text{mittlerer Werth von }(l-\lambda)^2=
\left[\frac{1}{448}\left(18521-\frac{133^2}{449}\right)=\right]41{,}254.
\]
\par\noindent\hspace*{\parindent}Also der mittlere Fehler bei Einem Vernier inclusive des Theilungsfehlers:
\[
\left[\frac{\sqrt{41{,}254}}{2}=\right]\pm3\overset{\prime\prime}{,}211.
\]
\par\noindent\hspace*{\parindent}An \textsc{Schumacher}s Theodolithen gaben 410 Ablesungen vom Jahre 1821
\[
\begin{aligned}
\Sigma l&=-1896\\
\Sigma ll&=\phantom{-}18982.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mittlerer Werth von $l=-4\overset{\prime\prime}{,}62=\lambda$.
\par\noindent\hspace*{\parindent}Mittlerer Werth von $(l-\lambda)^2=24{,}97$.
\par\noindent\hspace*{\parindent}Mittlerer Ablesungsfehler Eines Verniers inclusive des Theilungsfehlers $=\pm2\overset{\prime\prime}{,}499$.
\par\bigskip\bigskip
\par\noindent\hspace*{\parindent}Der Theodolith gab 1822 aus 717 Ablesungen
\[
\begin{aligned}
\Sigma l&=+212\\
\Sigma ll&=\phantom{+}28433.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mittlerer Werth von $l=+0\overset{\prime\prime}{,}30=\lambda$.
\par\noindent\hspace*{\parindent}Mittlerer Werth von $(l-\lambda)^2=39{,}623$.
\par\noindent\hspace*{\parindent}Mittlerer Ablesungsfehler bei Einem Vernier inclusive des Theilungsfehlers $=\pm3\overset{\prime\prime}{,}147$.
\par\bigskip\bigskip
\par\noindent\hspace*{\parindent}Dies Resultat harmonirt so nahe mit dem von 1823, dass wir beide zusammenfassen können. Wir haben also aus 1166 Ablesungen:

\par\clearpage
\noindent\null\hfill{\small\textbf{MESSUNGSFEHLER.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 503}\par\medskip
\[
\begin{aligned}
\Sigma l&=+345\\
\Sigma ll&=\phantom{+}46954\\
\lambda&=+0\overset{\prime\prime}{,}296.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mittlerer Werth von $(l-\lambda)^2=40{,}216$.
\par\noindent\hspace*{\parindent}Mittlerer Fehler bei Einem Vernier $=\pm3\overset{\prime\prime}{,}1708$.
\par\noindent\hspace*{\parindent}Das Vorkommen der einzelnen Werthe von $l$, ohne Rücksicht auf das Zeichen, war:
\begin{center}
\begingroup\GaussNewcommand{\arraystretch}{1.15}\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{\vrule width .8pt\hspace{10pt}}c|c@{\hspace{10pt}\vrule width .8pt\hspace{10pt}}c|c@{\hspace{10pt}\vrule width .8pt\hspace{10pt}}c|c@{\hspace{10pt}\vrule width .8pt}}
\noalign{\hrule height .8pt}
\makebox[0pt][l]{$[$}\makebox[2em]{$l$} & Anzahl & \makebox[2em]{$l$} & Anzahl & \makebox[2em]{$l$} & Anzahl $]$\\[4pt]
\hline
\makebox[.6em][r]{0}\rlap{$''$} & \makebox[1.8em][r]{45} & \makebox[1.2em][r]{6}\rlap{$''$} & \makebox[1.8em][r]{133} & \makebox[1.2em][r]{11}\rlap{$''$} & \makebox[1.2em][r]{38}\\
\makebox[.6em][r]{1} & \makebox[1.8em][r]{106} & \makebox[1.2em][r]{7} & \makebox[1.8em][r]{104} & \makebox[1.2em][r]{12} & \makebox[1.2em][r]{24}\\
\makebox[.6em][r]{2} & \makebox[1.8em][r]{108} & \makebox[1.2em][r]{8} & \makebox[1.8em][r]{82} & \makebox[1.2em][r]{13} & \makebox[1.2em][r]{15}\\
\makebox[.6em][r]{3} & \makebox[1.8em][r]{123} & \makebox[1.2em][r]{9} & \makebox[1.8em][r]{84} & \makebox[1.2em][r]{14} & \makebox[1.2em][r]{9}\\
\makebox[.6em][r]{4} & \makebox[1.8em][r]{113} & \makebox[1.2em][r]{10} & \makebox[1.8em][r]{52} & \makebox[1.2em][r]{15} & \makebox[1.2em][r]{4}\\
\makebox[.6em][r]{5} & \makebox[1.8em][r]{126} &  &  &  & \\
\end{tabular}
\endgroup
\end{center}
\par\noindent\hspace*{\parindent}Im Jahr 1824 gab der Theodolith aus 843 Ablesungen
\[
\begin{aligned}
\Sigma l&=+104\\
\Sigma ll&=\phantom{+}34506\\
\lambda&=+0\overset{\prime\prime}{,}12.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mittlerer Werth von $(l-\lambda)^2=40{,}966$.
\par\noindent\hspace*{\parindent}Mittlerer Fehler bei Einem Vernier inclusive des Theilungsfehlers $=\pm3\overset{\prime\prime}{,}200$.
\par\noindent\hspace*{\parindent}Also aus allen 3 Jahren [1822---1824] 2009 Ablesungen
\[
\begin{aligned}
\Sigma l&=+449\\
\Sigma ll&=\phantom{+}81460\\
\lambda&=+0\overset{\prime\prime}{,}2235.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mittlerer Werth von $(l-\lambda)^2=40{,}518$.
\par\noindent\hspace*{\parindent}Mittlerer Fehler Eines Verniers $=\pm3\overset{\prime\prime}{,}1827$. Das Vorkommen der einzelnen Werthe von $l$, ohne Rücksicht auf das Zeichen, war:

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 504}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\begin{center}
\begingroup\GaussNewcommand{\arraystretch}{1.15}\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{\vrule width .8pt\hspace{10pt}}c|c@{\hspace{10pt}\vrule width .8pt\hspace{10pt}}c|c@{\hspace{10pt}\vrule width .8pt\hspace{10pt}}c|c@{\hspace{10pt}\vrule width .8pt}}
\noalign{\hrule height .8pt}
\makebox[0pt][l]{$[$}\makebox[2em]{$l$} & Anzahl & \makebox[2em]{$l$} & Anzahl & \makebox[2em]{$l$} & Anzahl $]$\\[4pt]
\hline
\makebox[.6em][r]{0}\rlap{$''$} & \makebox[1.8em][r]{80} & \makebox[1.2em][r]{7}\rlap{$''$} & \makebox[1.8em][r]{191} & \makebox[1.2em][r]{14}\rlap{$''$} & \makebox[1.2em][r]{13}\\
\makebox[.6em][r]{1} & \makebox[1.8em][r]{182} & \makebox[1.2em][r]{8} & \makebox[1.8em][r]{155} & \makebox[1.2em][r]{15} & \makebox[1.2em][r]{6}\\
\makebox[.6em][r]{2} & \makebox[1.8em][r]{185} & \makebox[1.2em][r]{9} & \makebox[1.8em][r]{138} & \makebox[1.2em][r]{16} & \makebox[1.2em][r]{1}\\
\makebox[.6em][r]{3} & \makebox[1.8em][r]{195} & \makebox[1.2em][r]{10} & \makebox[1.8em][r]{101} & \makebox[1.2em][r]{17} & \makebox[1.2em][r]{1}\\
\makebox[.6em][r]{4} & \makebox[1.8em][r]{205} & \makebox[1.2em][r]{11} & \makebox[1.8em][r]{63} & \makebox[1.2em][r]{18} & \makebox[1.2em][r]{---}\\
\makebox[.6em][r]{5} & \makebox[1.8em][r]{217} & \makebox[1.2em][r]{12} & \makebox[1.8em][r]{38} & \makebox[1.2em][r]{19} & \makebox[1.2em][r]{1}\\
\makebox[.6em][r]{6} & \makebox[1.8em][r]{214} & \makebox[1.2em][r]{13} & \makebox[1.8em][r]{23} &  & \\
\end{tabular}
\endgroup
\end{center}
\begin{center}\rule{3.5cm}{.4pt}\end{center}
\par\bigskip
\par\noindent\hspace*{\parindent}Am [\textsc{Borda}schen] Kreise sind [1823] 46 vollständige Ablesungen gemacht. Es fand sich
\[
\begin{aligned}
\Sigma l&=-174\\
\Sigma ll&=\phantom{-}1534\\
\lambda&=-3\overset{\prime\prime}{,}78.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mittlerer Werth von $(l-\lambda)^2=19{,}46$.
\par\noindent\hspace*{\parindent}Mittlerer Ablesungsfehler Eines Verniers inclusive des Theilungsfehlers $=\pm2\overset{\prime\prime}{,}206$.
\par\noindent\hspace*{\parindent}Der Kreis gab 1821 mit 92 Ablesungen
\[
\begin{aligned}
\Sigma l&=-650\\
\Sigma ll&=\phantom{-}11578\\
\lambda&=-7\overset{\prime\prime}{,}07.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mittlerer Werth von $(l-\lambda)^2=76{,}767$.
\par\noindent\hspace*{\parindent}Mittlerer Ablesungsfehler Eines Verniers inclusive des Theilungsfehlers $=\pm4\overset{\prime\prime}{,}381$.
\par\noindent\hspace*{\parindent}Am Kreise sind 1822 gemacht 137 Ablesungen; diese gaben
\[
\begin{aligned}
\Sigma l&=-543\\
\Sigma ll&=\phantom{-}6155\\
\lambda&=-3\overset{\prime\prime}{,}96.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mittlerer Werth von $(l-\lambda)^2=29{,}432$.

\par\clearpage
\noindent\null\hfill{\small\textbf{MESSUNGSFEHLER.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 505}\par\medskip
\par\noindent\hspace*{\parindent}Mittlerer Ablesungsfehler bei Einem Vernier inclusive des Theilungsfehlers $=\pm2\overset{\prime\prime}{,}713$.
\par\noindent\hspace*{\parindent}Erlaubt man sich, die Messungen von 1822 und 1823 zu verbinden, so wird [bei 183 Ablesungen]
\[
\begin{aligned}
\Sigma l&=-717\\
\Sigma ll&=\phantom{-}7689\\
\lambda&=-3\overset{\prime\prime}{,}92.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mittlerer Werth von $(l-\lambda)^2=\left[26{,}812.\right.$
\par\noindent\hspace*{\parindent}Mittlerer Ablesungsfehler bei Einem Vernier inclusive des Theilungsfehlers $=\pm2\overset{\prime\prime}{,}589.]$
\par\bigskip\bigskip
\begin{center}\rule{2.6cm}{.4pt}\end{center}
\vspace{1.5cm}
{\small
\begin{center}BEMERKUNGEN.\end{center}
\par\noindent\hspace*{\parindent}Der vorstehende Brief an \textsc{Gerling}, Art. [1], ist nach dem Original abgedruckt worden; Art. [2] wurde einem Beobachtungsheft für die hannoversche Gradmessung entnommen.
\par\noindent\hfill\textsc{Krüger.}\hspace*{1em}\par}
\vspace{2cm}
\begin{center}\rule{3.5cm}{.4pt}\end{center}

\vfill
\noindent IX.\hfill 64\hspace*{1cm}\par

\par\clearpage
\null

\par\clearpage
\vspace*{4cm}
\begin{center}
{\fontsize{22}{30}\selectfont
REDUCTION SCHIEFER WINKEL\par
AUF DEN HORIZONT.\par
REPETITIONSBEOBACHTUNGEN.\par}
\end{center}
\vspace{8.2cm}
\noindent\makebox[.86\linewidth][r]{64\textsuperscript{*}}\par

\par\clearpage\null\clearpage
\begin{center}
{\Large\textbf{N A C H L A S S.}}\par\bigskip
{\large [Reduction schiefer Winkel auf den Horizont.]}\par\bigskip
{[}1.]\par\medskip
{\large Reduction auf den Horizont.}
\end{center}
\[
\begin{array}{ll}
{[}A\ .\ .\ .\ .\ .\ .\ .&\text{schiefer Winkel}\\
A+x\ .\ .\ .\ .&\text{horizontaler Winkel}\\
h,\,h'\ .\ .\ .\ .\ .&\text{Höhen.}
\end{array}
\]
\noindent Man setze]
\[
\begin{gathered}
\tfrac12(A+h+h')=s\\
\tfrac12(h+h')=\sigma,\qquad\tfrac12(h-h')=\delta;
\end{gathered}
\]
\noindent [dann ist]
\[
\begin{aligned}
\operatorname{tang}\tfrac12(A+x)
&=\sqrt{\frac{\sin(\frac12A+\delta)\sin(\frac12A-\delta)}{\cos(\frac12A+\sigma)\cos(\frac12A-\sigma)}}\\
&=\sqrt{\frac{\sin(s-h)\sin(s-h')}{\cos s\cos(A-s)}}.
\end{aligned}
\]
\begin{center}[2.]\par\medskip
{\large Reduction schiefer Winkel auf den Horizont.}\end{center}
\[
\begin{array}{ll}
A\ .\ .\ .\ .\ .\ .&\text{schiefer Winkel}\\
x\ .\ .\ .\ .\ .\ .&\text{Correction}\\
h,\,h'\ .\ .\ .\ .&\text{Höhen}
\end{array}
\]
\[
\frac{\operatorname{tang}\frac12A}{4\,.\,206265}(h+h')^2=M,\qquad
\frac{\operatorname{cotang}\frac12A}{4\,.\,206265}(h-h')^2=N.
\]
\noindent Genäherter Werth von $x=M-N$.

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 510}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\[
\begin{aligned}
\sec\tfrac12x^{\frac13}\,.\,\frac{\sin(A+x)}{\sin(A+\frac12x)}&=\alpha\\[4pt]
\frac{\operatorname{tang}\frac12(A+x)}{\operatorname{tang}\frac12A}&=\beta\\[4pt]
\left(\sec\frac{h+h'}2\right)^{\frac23}&=\mu\\[4pt]
\left(\sec\frac{h-h'}2\right)^{\frac23}&=\nu.
\end{aligned}
\]
\noindent Berichtigter Werth: $\displaystyle x=\frac{\alpha\beta M}{\mu}-\frac{\alpha N}{\beta\nu}$.
\begin{center}Beispiel.\end{center}
\noindent Zwischen Clausberg und Geismar gemessener schiefer Winkel
\[
A=105^\circ27'0\overset{\prime\prime}{,}78,\qquad
\tfrac12A=52^\circ43'30\overset{\prime\prime}{,}39;
\]
\[
\begin{array}{r@{\;}c@{\;}r@{\;}r@{\;}r@{\;}c@{\;}r}
h&=&2^\circ&19'&39\overset{\prime\prime}{,}75&=&8379\overset{\prime\prime}{,}75\\
h'&=&1&4&3{,}17&=&3843{,}17.
\end{array}
\]
\noindent\begin{minipage}[t]{.31\linewidth}\centering
$\begin{array}{r@{\ }r}
h+h'\ .\ .\ .\ .\ .&\underline{4{,}087175}\\
{[}(h+h')^2\ .\ .\ .&8{,}174350\\
\frac{\operatorname{tang}\frac12A}{4\,.\,206265}]\ .\ .\ .&\underline{4{,}202072}\\
M\ .\ .\ .\ .\ .\ .\ .&2{,}376422\\[3pt]
\beta\ .\ .\ .\ .\ .\ .\ .\ .&+477\\
1:\mu\ .\ .\ .\ .\ .\ .&-127\\
\alpha\ .\ .\ .\ .\ .\ .\ .\ .&\underline{-\phantom{1}64}\\
&2{,}376708\\[3pt]
&238\overset{\prime\prime}{,}07
\end{array}$
\end{minipage}\hfill
\begin{minipage}[t]{.31\linewidth}\centering
$\begin{array}{r@{\ }r}
h-h'\ .\ .\ .\ .\ .&\underline{3{,}656728}\\
{[}(h-h')^2\ .\ .\ .&7{,}313456\\
\frac{\operatorname{cotang}\frac12A}{4\,.\,206265}]\ .\ .\ .&\underline{3{,}964958}\\
N\ .\ .\ .\ .\ .\ .\ .&1{,}278414\\[3pt]
1:\beta\ .\ .\ .\ .\ .\ .&-477\\
\makebox[0pt][r]{$-$\qquad}1:\nu\ .\ .\ .\ .\ .\ .&-\phantom{1}17\\
\alpha\ .\ .\ .\ .\ .\ .\ .\ .&\underline{-\phantom{1}64}\\
&1{,}277856\\[3pt]
&18\overset{\prime\prime}{,}96
\end{array}$
\end{minipage}\hfill
\begin{minipage}[t]{.34\linewidth}\centering
$\begin{array}{r@{\ }r}
{[}1:4\,.\,206265]\ .\ .\ .&4{,}083515\\
\operatorname{tang}\tfrac12A\ .\ .\ .\ .\ .\ .\ .&0{,}118557\\
\operatorname{tang}\tfrac12(A+x)\ .\ .\ .&\underline{0{,}119034}\\
{[}\sqrt[3]{\sec\tfrac12x}\ .\ .\ .\ .\ .\ .\ .&0{,}000000\\
\sin(A+x)\ .\ .\ .\ .\ .&9{,}983887\\
\sin(A+\tfrac12x)\ .\ .&\underline{9{,}983951]}\\
M=&237\overset{\prime\prime}{,}91\\
N=&\underline{18{,}99}\\
M-N=&218{,}92
\end{array}$
\end{minipage}
\[
x=+219\overset{\prime\prime}{,}11.
\]
\noindent Horizontaler Winkel $=105^\circ30'39\overset{\prime\prime}{,}89$.

\par\clearpage
\noindent\null\hfill{\small\textbf{REDUCTION SCHIEFER WINKEL AUF DEN HORIZONT.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 511}\par\bigskip
\begin{center}[3].\par\medskip
{\large Reduction eines schiefen Winkels auf den Horizont.}\end{center}
\noindent [Es seien]
\[
\begin{array}{ll}
\alpha\ \text{und}\ \beta\ .\ .\ .\ .\ .\ .&\text{Höhen, in Secunden ausgedrückt}\\
A\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .&\text{[gemessene] Distanz}\\
A'=A+r\ .\ .\ .\ .&\text{Horizontaldistanz.}
\end{array}
\]
\noindent [Dann ist]
\[
2\sin\tfrac12r=\frac{\sin\frac12(\alpha+\beta)^2\operatorname{tang}\frac12A-\sin\frac12(\alpha-\beta)^2\operatorname{cotang}\frac12A}{\cos\alpha\cos\beta}\,.\,\frac{\sin A}{\sin(A+\frac12r)}.
\]
\noindent [Da angenähert
\[
\sin\tfrac12u=\frac{u''}{2\,.\,206265}\sqrt[3]{\cos\tfrac12u}
\]
\noindent ist, so hat man zur Berechnung von $r$ das folgende Schema:]
\[
\begin{array}{r@{\ }l}
\mathrm C\log\cos\alpha=&\\
\mathrm C\log\cos\beta=&\\
\log\mathrm{const}=[\log\frac1{4\,.\,206265}=&\underline{4{,}083\,5149-10]}\\
{[}\log c=]&
\end{array}
\]
\noindent\begin{minipage}[t]{.49\linewidth}\centering
$\begin{array}{r@{\ }l}
\log\operatorname{tang}\tfrac12A=&\\
2\log(\alpha+\beta)=&\\
\tfrac23\log\cos\tfrac12(\alpha+\beta)=&\underline{\hspace{2.7cm}}\\
\log a=&\\
a=&
\end{array}$
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}\centering
$\begin{array}{r@{\ }l}
\log\operatorname{cotang}\tfrac12A=&\\
2\log(\alpha-\beta)=&\\
\tfrac23\log\cos\tfrac12(\alpha-\beta)=&\underline{\hspace{2.2cm}}\\
\log b=&\\
b=&
\end{array}$
\end{minipage}
\par\bigskip
\noindent\begin{minipage}[t]{.34\linewidth}\centering $a-b=$\end{minipage}\hfill
\begin{minipage}[t]{.65\linewidth}\raggedleft
$\begin{array}{r@{\ }l}
\log(a-b)=&\\
{[}\log c=]&\\
\mathrm{Corr.}=\left[\log\left\{\sec\tfrac12r^{\frac13}\,.\,\frac{\sin A}{\sin(A+\frac12r)}\right\}=\right]&\underline{\hspace{1.8cm}}\\
\log r=&\\
r=&
\end{array}$
\end{minipage}
\begin{center}\vspace{1cm}\rule{2.7cm}{.4pt}\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 512}\hfill{\small\textbf{BEMERKUNGEN.}}\hfill\null\par\bigskip
\begingroup\small
\begin{center}\vspace{2cm}\textbf{BEMERKUNGEN.}\end{center}
\par\noindent\hspace*{\parindent}Die Notiz [1] findet sich in einem Tagebuch der Sternwarte, II 1813--1817, die Notiz [2] auf der letzten Seite einer Logarithmentafel und die Notiz [3] auf der letzten Seite des \textsc{Gauss}schen Exemplars von »G. F. \textsc{Röslers} Handbuch der praktischen Astronomie für Anfänger und Liebhaber, Erster Theil. Tübingen 1788.«
\par\noindent\hspace*{\parindent}Bei [2] lautet im Original der Ausdruck für $\alpha$:
\[
\alpha=\sec x^{\frac13}\,.\,\frac{\sin(A+x)}{\sin(A+\frac12x)},
\]
\noindent während es heissen muss, wie vorn angegeben ist. In dem Zahlenbeispiel sind einige kleine Rechenfehler verbessert worden.
\par\noindent\hspace*{\parindent}Die der Notiz [2] zu Grunde liegende Formel lässt sich wie folgt ableiten. Ist $A$ der schiefe Winkel, $A+x$ der dazu gehörige Horizontalwinkel, und sind ferner $h$ und $h'$ die Höhenwinkel, also $90^\circ-h$ und $90^\circ-h'$ die Zenithdistanzen, so hat man:
\[
\begin{aligned}
\text{1)}\quad\cos A&=\sin h\sin h'+\cos h\cos h'\cos(A+x)\\
&=\sin h\sin h'\{\cos\tfrac12(A+x)^2+\sin\tfrac12(A+x)^2\}\\
&\qquad+\cos h\cos h'\{\cos\tfrac12(A+x)^2-\sin\tfrac12(A+x)^2\}\\
&=\cos\tfrac12(A+x)^2\cos(h-h')-\sin\tfrac12(A+x)^2\cos(h+h');
\end{aligned}
\]
\noindent subtrahirt man davon
\[
\cos(A+x)=\cos\tfrac12(A+x)^2-\sin\tfrac12(A+x)^2,
\]
\noindent so erhält man die Gleichung
\[
\sin\tfrac12x\sin(A+\tfrac12x)=-\cos\tfrac12(A+x)^2\sin\tfrac12(h-h')^2+\sin\tfrac12(A+x)^2\sin\tfrac12(h+h')^2
\]
\noindent oder
\[
\text{2)}\quad\sin\tfrac12x\,.\,\frac{\sin(A+\frac12x)}{\sin(A+x)}
=\tfrac12\operatorname{tang}\tfrac12(A+x)\sin\tfrac12(h+h')^2-\tfrac12\operatorname{cotang}\tfrac12(A+x)\sin\tfrac12(h-h')^2.
\]
\par\noindent\hspace*{\parindent}In erster Näherung ist also, wenn $x$, $h$ und $h'$ in Secunden ausgedrückt werden und $\rho=\frac1{206265}$ gesetzt wird:
\[
\begin{aligned}
x&=\tfrac14\rho(h+h')^2\operatorname{tang}\tfrac12A-\tfrac14\rho(h-h')^2\operatorname{cotang}\tfrac12A\\
\text{3)}\qquad&=M-N.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Da für kleine Winkel angenähert
\[
\sin u=\rho\,.\,u''\cos u^{\frac13}
\]
\par\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{REDUCTION SCHIEFER WINKEL AUF DEN HORIZONT.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 513}\par\medskip
\begingroup\small
\noindent ist, so folgt aus der Gleichung (2) der genauere Näherungswerth
\[
\text{4)}\quad x=\left(\sec\frac x2\right)^{\frac13}\,.\,\frac{\sin(A+x)}{\sin(A+\frac12x)}
\left\{\tfrac14\rho\frac{(h+h')^2}{\left(\sec\frac{h+h'}2\right)^{\frac23}}\operatorname{tang}\tfrac12(A+x)
-\tfrac14\rho\frac{(h-h')^2}{\left(\sec\frac{h-h'}2\right)^{\frac23}}\operatorname{cotang}\tfrac12(A+x)\right\}
\]
\noindent oder mit den Bezeichnungen von S. 510 oben:
\[
x=\alpha\left\{\frac{\beta M}{\mu}-\frac N{\beta\nu}\right\}.
\]
\par\bigskip\noindent\hspace*{\parindent}Die Formel der Notiz [3] ist für die Anwendung noch etwas bequemer, da sie weniger indirectes Rechnen erfordert. Man kann sie in folgender Weise ableiten. Nach der Gleichung (1) ist
\[
\cos(A+x)=\frac{\cos A-\sin h\sin h'}{\cos h\cos h'};
\]
\noindent mithin wird
\[
\begin{aligned}
\cos(A+x)-\cos A=\frac1{\cos h\cos h'}\bigl\{&(\cos\tfrac12A^2-\sin\tfrac12A^2)(1-\cos h\cos h')\\
&-(\cos\tfrac12A^2+\sin\tfrac12A^2)\sin h\sin h'\bigr\}
\end{aligned}
\]
\noindent oder
\[
-\sin(A+\tfrac12x)\sin\tfrac12x=\frac1{\cos h\cos h'}\{\cos\tfrac12A^2\sin\tfrac12(h-h')^2-\sin\tfrac12A^2\sin\tfrac12(h+h')^2\}
\]
\noindent oder
\[
\text{5)}\quad\sin\tfrac12x\frac{\sin(A+\frac12x)}{\sin A}
=\frac1{2\cos h\cos h'}\{\operatorname{tang}\tfrac12A\sin\tfrac12(h+h')^2-\operatorname{cotang}\tfrac12A\sin\tfrac12(h-h')^2\}.
\]
\par\noindent\hspace*{\parindent}Setzt man wieder $\sin u=\rho\,.\,u''\cos u^{\frac13}$, so erhält man hieraus:
\[
\text{6)}\quad x=\frac{\rho\left(\sec\frac x2\right)^{\frac13}}{4\cos h\cos h'}\,.\,\frac{\sin A}{\sin(A+\frac12x)}
\left\{\frac{(h+h')^2}{\left(\sec\frac{h+h'}2\right)^{\frac23}}\operatorname{tang}\tfrac12A
-\frac{(h-h')^2}{\left(\sec\frac{h-h'}2\right)^{\frac23}}\operatorname{cotang}\tfrac12A\right\}
\]
\noindent oder, wenn man noch
\[
\text{7)}\qquad\alpha'=\left(\sec\frac x2\right)^{\frac13}\,.\,\frac{\sin A}{\sin(A+\frac12x)}
\]
\noindent und wie vorher
\[
\begin{gathered}
M=\rho\left(\frac{h+h'}2\right)^2\operatorname{tang}\tfrac12A,\qquad N=\rho\left(\frac{h-h'}2\right)^2\operatorname{cotang}\tfrac12A\\
\mu=]\sqrt[3]{\left(\sec\frac{h+h'}2\right)^2},\qquad\nu=\sqrt[3]{\left(\sec\frac{h-h'}2\right)^2}
\end{gathered}
\]
\noindent setzt:
\[
\text{8)}\qquad x=\frac{\alpha'}{\cos h\cos h'}\left\{\frac M\mu-\frac N\nu\right\}.
\]
\begin{flushright}\textsc{Krüger.}\end{flushright}
\par\endgroup
\begin{center}\rule{3.5cm}{.4pt}\end{center}
\noindent\makebox[0pt][l]{\small IX.}\makebox[.86\linewidth][r]{65}\par

\par\clearpage
\begin{center}
{\Large NACHLASS UND BRIEFWECHSEL.}\par\vspace{1cm}
{\large [Repetitionsbeobachtungen.]}\par\bigskip
{[}1.]
\end{center}
\[
\frac{\text{Wahrscheinlicher Fehler des Ablesens}}{\text{Wahrscheinlicher Fehler des Pointirens}}=\frac1k.
\]
\noindent [$A$, $B$, $C$,\ .\ .\ .\ seien die gleichmässig vertheilten Ablesungen.]
\begin{center}Wahrscheinlichstes Resultat\end{center}
\noindent aus Beobachtungen
\[
\begin{array}{c@{\qquad\qquad}l}
3&\dfrac{(kk+3)(D-A)+(C-B)}{3kk+10}\\[10pt]
4&\dfrac{(kk+2)(E-A)+(D-B)}{4kk+10}\\[10pt]
5&\dfrac{(k^4+5kk+5)(F-A)+(kk+3)(E-B)+(D-C)}{5k^4+28kk+35}\\[10pt]
6&\dfrac{(k^4+4kk+3)(G-A)+(kk+2)(F-B)+(E-C)}{6k^4+28kk+28}.
\end{array}
\]
\par\noindent\hspace*{\parindent}Die Coefficienten bilden eine wiederkehrende Reihe, Scale $kk+2$, $-1$.
\par\bigskip\noindent\hspace*{\parindent}Ist bloss zu Anfang, nach der ersten, $(n-1)^{\text{ten}}$ und $n^{\text{ten}}$ Beobachtung abgelesen [und sind diese Ablesungen $A$, $B$, $Y$, $Z$], so ist das wahrscheinlichste Resultat
\[
=\frac{((n-2)kk+n)(Z-A)+(n-2)(Y-B)}{n(n-2)kk+nn+(n-2)^2}.
\]
\par\noindent\hspace*{\parindent}Wahrscheinlicher Fehler
\[
=\sqrt{\frac{(n-2)k^4+(2n-2)kk+2}{(nn-2n)k^4+(2nn-4n+4)kk}}.
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{NACHLASS UND BRIEFWECHSEL.\quad REPETITIONSBEOBACHTUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 515}\par\medskip
\par\noindent\hspace*{\parindent}Der wahrscheinliche .Fehler, wenn \textls[120]{bloss} zu Anfang und zu Ende abgelesen ist:
\[
\sqrt{\frac{nkk+2}{nnkk}};
\]
\noindent nach \textsc{Svanbergs} Methode:
\[
\frac{60+6(n(n+2)+2)kk}{5n(n+1)(n+2)kk}.
\]
\begin{center}\vspace{.7cm}[2.]\par\bigskip
{\large\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 27. Januar 1819.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Ich gehe jetzt damit um, noch einige Zusätze zu meiner Theorie der kleinsten Quadrate zu machen. Ein Punkt ist die Behandlung der Beobachtungen mit Repetitionswerkzeugen. \textsc{Laplace} hat darüber kürzlich eine Abhandlung gegeben und unter andern \textsc{Svanbergs} Verfahren getadelt. Man könnte aber was \textsc{Laplace} von \textsc{Svanberg} sagt »c’est un nouvel exemple des illusions auxquelles on est exposé dans ces recherches délicates« gewissermaassen auf jenen grossen Geometer selbst anwenden. Das Verfahren, den ganzen durchlaufenen Bogen bloss mit $n$ zu dividiren (welches \textsc{Laplace} in Schutz nimmt) ist nur dann der Wahrscheinlichkeits-Theorie gemäss, wenn die Ablesungs- (und Theilungs)fehler gegen die Pointirungsfehler verschwinden, besonders wenn die Anzahl der Beobachtungen nicht sehr gross ist. \textls[120]{Jene} Fehler hat \textsc{Laplace} ganz ignorirt. Es ist sehr merkwürdig, dass wenn umgekehrt die Pointirungsfehler gegen die Ablesungs- und Theilungsfehler verschwinden, das der Wahrscheinlichkeits-Theorie gemässe Verfahren ganz mit dem \textsc{Svanberg}schen identisch ist, und letztere Fehler (die bei französischen Instrumenten auch wohl bedeutend die Pointirungsfehler überwiegen) scheint \textsc{Svanberg} auch nur im Sinn gehabt zu haben. Betrachtet man beide Fehler als coexistirend, so scheint das Problem sehr schwierig, allein wenn man es auf die rechte Art angreift, so ist es äusserst einfach und elementarisch, wie Sie ohne Zweifel auch gleich finden werden. Indessen möchte doch diese Art wie Columbus’ Ei sich wohl nicht gerade jedem gleich darbieten, wie ich überhaupt bemerke, dass manche Astronomen, z. B. \textsc{Lindenau} und \textsc{Littrow}, die Anwendung der Methode
\par\medskip\noindent\makebox[.86\linewidth][r]{65\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 516}\hfill{\small\textbf{BRIEFWECHSEL.\quad REPETITIONSBEOBACHTUNGEN.}}\hfill\null\par\medskip
\noindent der kleinsten Quadrate nicht immer im wahren Geiste derselben machen. Aus dieser Ursache scheint es mir nicht ganz unverdienstlich, mehrere Momente dieser Theorie noch besonders zu entwickeln. Bei 12 Beobachtungen ist, wenn die Theilungsfehler 3-mal so gross sind als die Pointirungsfehler, das Gewicht des Resultats
\[
\begin{array}{l@{\;}c@{\;}l}
\text{nach \textsc{Laplaces} Methode}&=&4{,}80\\
\text{nach \textsc{Svanbergs} Methode}&=&7{,}00\\
\text{nach der strengen Methode}&=&7{,}08,
\end{array}
\]
\noindent das Gewicht aus Einer Beobachtung, \textls[120]{ohne} Ablesungsfehler, $=1$ gesetzt.
\par\noindent\hspace*{\parindent}Schon durch Zuziehung der ersten und elften Ablesung würde das Gewicht nach der richtigen Methode auf 6,26 erhöht.\ .\ .\ .\ .\ .\ .
\begin{center}\rule{2.7cm}{.4pt}\end{center}
\begingroup\small
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\par\noindent\hspace*{\parindent}Die Notiz über Repetitionsbeobachtungen ist auf das letzte Blatt des \textsc{Gauss}schen Exemplars von \textsc{Laplace}: »Deuxième supplément à la théorie analytique des probabilités, Février 1818« eingetragen. Auf diese Abhandlung bezieht sich auch der unter [2] im Auszug mitgetheilte Brief an \textsc{Bessel}, dessen Abdruck nach dem Original erfolgt ist. Eine Theorie der Repetitionsbeobachtungen, sowohl für gleichmässig als auch für ungleichmässig vertheilte Ablesungen ist 1834 von \textsc{Bessel} veröffentlicht worden (Astronomische Nachrichten, XI. Band, Nr. 256, S. 269 u. f.).
\par\noindent\hspace*{\parindent}Das Gewicht eines Ablesefehlers sei 1 und das Gewicht eines einzelnen Visurfehlers sei $p$. Wenn die Ablesungen gleichmässig nach je $r$ Repetitionen stattfinden, so ist mithin das Gewicht des Fehlers, der gleich der Summe der Fehler der Visuren zwischen 2 auf einander folgenden Ablesungen ist, gleich $\frac{p}{2r}$. \textsc{Gauss} setzt $\dfrac{p}{2r}=\dfrac1{kk}$.
\par\noindent\hspace*{\parindent}Es bezeichne $x$ den gesuchten Winkelwerth, so dass also $rx$ aus je 2 auf einander folgenden Ablesungen erhalten wird. Die Ablesungen selbst seien $l_0$, $l_1$,\ldots, $l_n$. Ferner sollen $\mu_1$, $\mu_2$, $\mu_3$,\ldots\ eine Reihe von Zahlengrössen sein, die aus der Recursionsformel
\[
-\mu_{i-1}+g\mu_i-\mu_{i+1}=0,\qquad g=\frac{2r}p+2=kk+2
\]
\noindent unter der Bedingung $\mu_0=0$ und $\mu_1=1$ hergeleitet werden. Es ist also
\[
\begin{array}{r@{\;}c@{\;}l@{\;}c@{\;}l}
\mu_1&=&1&&\\
\mu_2&=&g&=&kk+2\\
\mu_3&=&gg-1&=&k^4+4kk+3\\
\mu_4&=&g^3-2g&=&k^6+6k^4+10kk+4\\
\multicolumn{5}{c}{\text{u. s. w.}}
\end{array}
\]
\par\noindent\hspace*{\parindent}Zur directen Berechnung der $\mu$ dient die Formel:
\[
k\sqrt{kk+4}\,.\,\mu_i=u^i-u^{-i};\qquad u=\tfrac12(kk+2+k\sqrt{kk+4}).
\]
\par\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{BEMERKUNGEN.\quad REPETITIONSBEOBACHTUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 517}\par\medskip
\begingroup\small
\par\noindent\hspace*{\parindent}Ist nun die Anzahl der Ablesungen $n=2m$, so wird (nach \textsc{Andrae} und \textsc{Zachariae}, Den danske Gradmaaling II. Band, 1872, S. 296 u. f.) allgemein
\[
x=\frac2p\,.\,\frac{\displaystyle\sum_{\lambda=0}^{m-1}\mu_{m-\lambda}(l_{n-\lambda}-l_\lambda)}{n\mu_{m+1}-(n+2)\mu_m}
\]
\noindent oder auch
\[
rx=\frac{\displaystyle\sum_{\lambda=0}^{m-1}\mu_{m-\lambda}(l_{n-\lambda}-l_\lambda)}{\dfrac1{kk}\{(nkk+n-2)\mu_m-n\mu_{m-1}\}}.
\]
\par\noindent\hspace*{\parindent}Das reciproke Gewicht von $x$ ist:
\[
\frac1P=\frac2{pr}\,.\,\frac{\mu_{m+1}-\mu_m}{n\mu_{m+1}-(n+2)\mu_m}
=\frac{kk}{rr}\left(\frac1n+\frac1n\,.\,\frac{2\mu_{\frac n2}}{(nkk+n-2)\mu_{\frac n2}-n\mu_{\frac n2-1}}\right).
\]
\par\noindent\hspace*{\parindent}Setzt man also
\[
(nkk+n-2)\mu_m-n\mu_{m-1}=kkM,
\]
\noindent so wird
\[
\frac1P=\frac{kk}{rr}\left(\frac1n+\frac{2\mu_m}{nkkM}\right)
=\frac1{rrM}((kk+1)\mu_m-\mu_{m-1})=\frac1{rrM}(\mu_{m+1}-\mu_m).
\]
\par\noindent\hspace*{\parindent}Und ist die Anzahl der Ablesungen $n=2m+1$, so ist
\[
x=\frac2p\,.\,\frac{\displaystyle\sum_{\lambda=0}^{m}(\mu_{m-\lambda+1}+\mu_{m-\lambda})(l_{n-\lambda}-l_\lambda)}{n\mu_{m+2}-2\mu_{m+1}-(n+2)\mu_m}
\]
\noindent oder
\[
rx=\frac{\displaystyle\sum_{\lambda=0}^{m}(\mu_{m-\lambda+1}+\mu_{m-\lambda})(l_{n-\lambda}-l_\lambda)}{\dfrac1{kk}\{(nkk+2n-2)\mu_{m+1}-2(n+1)\mu_m\}}.
\]
\par\noindent\hspace*{\parindent}Hierbei ist das reciproke Gewicht von $x$
\[
\begin{aligned}
\frac1P&=\frac2{pr}\,.\,\frac{\mu_{m+2}-\mu_m}{n\mu_{m+2}-2\mu_{m+1}-(n+2)\mu_m}\\
&=\frac{kk}{rr}\left(\frac1n+\frac1n\,.\,\frac{2(\mu_{\frac{n+1}2}+\mu_{\frac{n-1}2})}{(nkk+2n-2)\mu_{\frac{n+1}2}-2(n+1)\mu_{\frac{n-1}2}}\right).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Wird mithin
\[
(nkk+2n-2)\mu_{m+1}-2(n+1)\mu_m=kkN
\]
\noindent gesetzt, so ist
\[
\frac1P=\frac{kk}{rr}\left(\frac1n+\frac{2(\mu_{m+1}+\mu_m)}{nkkN}\right)
=\frac1{rrN}((kk+2)\mu_{m+1}-2\mu_m)=\frac1{rrN}(\mu_{m+2}-\mu_m).
\]
\par\noindent\hspace*{\parindent}Schreibt man $A$, $B$, $C$,\ldots\ anstatt $l_0$, $l_1$, $l_2$,\ldots, so ergeben sich damit für $n=4$ bezw. 6 und für $n=3$ bezw. 5 die auf S. 514 aufgeführten Resultate, die also für den $r$-fachen Winkel gelten. Die $\mu$ und also auch die Coefficienten im Zähler des Ausdrucks für den $r$-fachen Winkel bei geradem $n$ sind die Coefficienten der Entwickelung des Bruchs $\dfrac1{1-(kk+2)y+yy}$ in eine nach $y$ fortschreitende Reihe. Ist dagegen $n$ ungerade, so sind die Coefficienten im Zähler des Bruchs, der den $r$-fachen Winkel gibt, gleich den Coefficienten der Reihe aus der Entwickelung des Bruchs $\dfrac{1+y}{1-(kk+2)y+yy}$.
\par\endgroup

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 518}\hfill{\small\textbf{BEMERKUNGEN.}}\hfill\null\par\medskip

Für die reciproken Gewichte erhält man aus den obigen Formeln
\[
\begin{alignedat}{3}
 \text{bei }n&=4\quad&
 \frac{1}{P}&=\frac{1}{rr}\left(\tfrac14g-\tfrac14\frac{3g+2}{2g+1}\right)&
 &=\frac{kk}{rr}\left(\tfrac14+\tfrac14\frac{kk+2}{kk(2kk+5)}\right)\\
 n&=6&
 \frac{1}{P}&=\frac{1}{rr}\left(\tfrac16g-\tfrac16\frac{5gg+4g-3}{3gg+2g-2}\right)&
 &=\frac{kk}{rr}\left(\tfrac16+\tfrac16\frac{k^4+4kk+3}{kk(3k^4+14kk+14)}\right)\\
 n&=3&
 \frac{1}{P}&=\frac{1}{rr}\left(\tfrac13g-\tfrac23\frac{2g+3}{3g+4}\right)&
 &=\frac{kk}{rr}\left(\tfrac13+\tfrac23\frac{kk+3}{kk(3kk+10)}\right)\\
 n&=5&
 \frac{1}{P}&=\frac{1}{rr}\left(\tfrac15g-\tfrac25\frac{4gg+7g}{5gg+8g-1}\right)&
 &=\frac{kk}{rr}\left(\tfrac15+\tfrac25\frac{k^4+5kk+5}{kk(5k^4+28kk+35)}\right).
\end{alignedat}
\]
\textsc{Gauss} gibt dagegen in der vorstehenden Notiz an: »Wahrscheinlicher Fehler des Resultats, den des Ablesens $=1$ gesetzt:
\[
 \surd\bigl((kk+1)c^{(n)}-c^{(n-1)}\bigr)
 =k\left\delimiter"270370\relax\vphantom{\frac{1}{n}}\right.\!
 \left(\frac{1}{n}+\frac{2c^{(n)}}{nkk}\right).
\]
\indent Auch ist, wenn die Coefficienten mit $c^{(n)}$, $c^{(n-1)}$, etc. bezeichnet werden,
\[
 (nkk+(n-2))c^{(n)}-nc^{(n-1)}=kk.\text{«}
\]

Für den Fall, dass am Anfang, nach der $1^{\text{ten}}$, $(n-1)^{\text{ten}}$ und $n^{\text{ten}}$ Beobachtung abgelesen ist, möge eine Ableitung des Winkelwerthes und seines reciproken Gewichts hier folgen.

Es seien\par
\noindent
\begin{tabular}{@{}c@{\quad}p{.80\linewidth}@{}}
 $v_0$, $v_1$, $v_{n-1}$, $v_n$ & die Fehler der Ablesungen $A$, $B$, $Y$, $Z$;\\
 $\delta_1$, $\delta_{n-1}$, $\delta_n$ & die Summe der Fehler der Visuren zwischen den Ablesungen $A$ und $B$, $B$ und $Y$, $Y$ und $Z$;\\
 $x$ & der gesuchte Winkelwerth.
\end{tabular}\par

Das Gewicht eines Fehlers der Ablesung sei wie vorher $1$, das Gewicht eines einzelnen Visurfehlers sei $p$. Die Gewichte von $\delta_1$, $\delta_{n-1}$, $\delta_n$ sind demnach $\dfrac{p}{2}$, $\dfrac{p}{2(n-2)}$, $\dfrac{p}{2}$, da sich $\delta_1$ und $\delta_n$ je aus $2$ Einstellungen, $\delta_{n-1}$ aber aus $n-2$ Einstellungen zusammensetzen. Man setze jetzt $\dfrac{p}{2}=\dfrac{1}{kk}$.

Zwischen den Fehlern bestehen die Gleichungen
\[
\makebox[\linewidth]{\hspace*{\parindent}\makebox[0pt][l]{\small 1)}\hfill
\(\displaystyle
 \begin{aligned}
  \delta_1 &= -A+B-x-v_0+v_1\\
  \delta_{n-1} &= -B+Y-(n-2)x-v_1+v_{n-1}\\
  \delta_n &= -Y+Z-x-v_{n-1}+v_n.
 \end{aligned}
\)\hfill\hspace*{\parindent}}
\]
\indent Es muss
\[
\makebox[\linewidth]{\hspace*{\parindent}\makebox[0pt][l]{\small 2)}\hfill
\(\displaystyle
 v_0v_0+v_1v_1+v_{n-1}v_{n-1}+v_nv_n+
 \frac{1}{kk}\left(\delta_1\delta_1+
 \frac{1}{n-2}\delta_{n-1}\delta_{n-1}+\delta_n\delta_n\right)=\min.
\)\hfill\hspace*{\parindent}}
\]
werden.

Setzt man für den Augenblick
\[
 -A+B=L_1,\qquad -B+Y=L_2,\qquad -Y+Z=L_3,
\]
so lauten die Normalgleichungen, wenn man gleichzeitig mit $kk$ multiplicirt:
{\small
\[
\begin{array}{@{}l@{\;}r@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{}}
 & L_1+L_2+L_3 &=& nx & +v_0 & * & * & -v_n\\
 & \multicolumn{1}{l@{\;}}{L_1} &=& +x & +(kk+1)v_0 & -v_1 & * & *\\
 \text{3)} & -L_1+\dfrac{1}{n-2}L_2 &=& * & -v_0 &
  +\left(kk+1+\dfrac{1}{n-2}\right)v_1 & -\dfrac{1}{n-2}v_{n-1} & *\\[3pt]
 & -\dfrac{1}{n-2}L_2+L_3 &=& * & * &
  -\dfrac{1}{n-2}v_1 & +\left(kk+1+\dfrac{1}{n-2}\right)v_{n-1} & -v_n\\[3pt]
 & -L_3 &=& -x & * & * & -v_{n-1} & +(kk+1)v_n.
\end{array}
\]
}

\par\clearpage
\noindent\null\hfill{\small\textbf{REPETITIONSBEOBACHTUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 519}\par\medskip

Addirt man die letzten $4$ Gleichungen, so folgt
\[
 v_0+v_1+v_{n-1}+v_n=0;
\]
nach der zweiten und fünften Gleichung ist mithin:
\[
 L_1-L_3=(kk+2)(v_0+v_n)=-(kk+2)(v_1+v_{n-1}).
\]

Die erste Normalgleichung gibt
\[
 \delta_1+\delta_{n-1}+\delta_n=0.
\]

Subtrahirt man die fünfte Gleichung von der zweiten und die vierte von der dritten, so hat man
\[
\begin{array}{@{}l@{\;}r@{\;}r@{\;}c@{\;}c@{\;}r@{\;}l@{}}
 L_1 && +L_3 &=& 2x & +(1+kk)(v_0-v_n) & -\hphantom{\dfrac{kk(n-2)+n}{n-2}}(v_1-v_{n-1})\\
 -L_1 & +\dfrac{2}{n-2}L_2 & -L_3 &=& * & -(v_0-v_n) & +\dfrac{kk(n-2)+n}{n-2}(v_1-v_{n-1}),
\end{array}
\]
woraus sich ergibt:
\[
 (kk(n-2)+2)(L_1+L_3)+2L_2=2(kk(n-2)+n)x+
 (k^2(n-2)+2kk(n-1)+2)(v_0-v_n).
\]

Eliminirt man nun vermittelst dieser Gleichung $v_0-v_n$ aus der ersten der Gleichungen 3), so folgt, wenn man zugleich für die $L$ ihre Werthe einsetzt:
\[
 x=\frac{((n-2)kk+n)(Z-A)+(n-2)(Y-B)}{n(n-2)kk+2nn-4n+4}.
\]

Um das reciproke Gewicht von $x$ zu erhalten, hat man an Stelle der Constanten der Gleichungen 3) (weil die ursprünglichen Normalgleichungen mit $kk$ multiplicirt sind) der Reihe nach $kk$, $0$, $0$, $0$, $0$ zu setzen. Der damit erhaltene Werth von $x$ gibt das reciproke Gewicht an. Man erhält
\[
 \frac{1}{P}=\frac{(n-2)k^4+2(n-1)kk+2}{n(n-2)kk+2nn-4n+4}.
\]

Setzt man dagegen, wie es \textsc{Gauss} in der letzten Formel auf S.~514 und in den beiden folgenden Formeln auf S.~515 gethan hat, das Gewicht der zu einer Beobachtung gehörigen Visurfehler $=1$, das Gewicht eines Ablesefehlers $=kk$, so ist im Nenner des vorstehenden Ausdrucks noch $kk$ als Factor hinzu zu fügen.

Für $n=12$ und $kk=\frac19$ wird alsdann z.~B. das Gewicht des Winkelwerths:
\[
 P=\frac{\frac19\left\{12.10.\frac19+2.144-4.12+4\right\}}{10.\frac{1}{81}+2.11.\frac19+2}
 =6{,}26.
\]

Wäre aber nach jeder Beobachtung abgelesen, so hätte man nach S.~516/517 für $kk=\frac19$ zunächst
\[
 \mu_1=1,\qquad \mu_2=2{,}111,\qquad \mu_3=3{,}457,\qquad
 \mu_4=5{,}187,\qquad \mu_5=7{,}493,\qquad \mu_6=10{,}631;
\]
und weiter mit $n=12$:
\[
 (nkk+n-2)\mu_m-n\mu_{m-1}=30{,}574=kkM.
\]

Damit ergibt sich, da in diesem Falle der Ausdruck für das reciproke Gewicht noch durch $kk$ zu dividiren, und da ausserdem $r=1$ ist:
\[
 \frac{1}{P}=\frac{1}{n}+\frac{2\mu_m}{nkkM}
\]
oder

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 520}\hfill{\small\textbf{BEMERKUNGEN.\quad REPETITIONSBEOBACHTUNGEN.}}\hfill\null\par\medskip
\[
 P=\frac{12kkM}{kkM+2\mu_6}=\frac{12.30{,}574}{51{,}836}=7{,}08.
\]
\indent Vergl. dazu den Schluss des Briefes an \textsc{Bessel}, S.~516.

Ist nur im Anfang und nach der $n^{\text{ten}}$ Beobachtung abgelesen, so findet man, entweder direct wie vorher oder indem man in der allgemeinen Formel auf S.~517 $n=2m+1=1$ setzt, für das reciproke Gewicht von $x=\dfrac{Z-A}{n}$:
\[
 \frac{1}{P}=\frac{nkk+2}{nn}.
\]

Dabei ist das Gewicht eines Ablesungsfehlers $=1$ und das Gewicht des Gesammtfehlers des Pointirens $=\dfrac{1}{nkk}$ gesetzt.

Das \textsc{Svanberg}sche Verfahren (Exposition des opérations faites en Laponie, pour la détermination d'un arc du méridien, en 1801, 1802 et 1803, Stockholm 1805, p.~29/33) besteht darin, dass zur Ableitung des Winkelwerths $x$ aus $(n+1)$ Ablesungen $l_0$, $l_1$, \ldots, $l_n$ alle möglichen Differenzen $l_i-l_k=(i-k)x$, $i>k$, gebildet werden, aus deren Summe man erhält
\[
 \frac{n(n+1)(n+2)}{1.2.3}x=\sum_{i=0}^{n}(2i-n)l_i.
\]

Wie \textsc{Gauss} in dem vorstehenden Briefe an \textsc{Bessel} bemerkt, findet man dasselbe Resultat, wenn man die Pointirungsfehler, $\delta$, gleich Null setzt. In der That ergibt sich dieser Werth von $x$ auch mit Hülfe der Fehlergleichungen:
\[
 l_0+v_0=u,\quad l_1+v_1=u+x,\quad l_2+v_2=u+2x,\quad \ldots,\quad l_n+v_n=u+nx,
\]
worin $u$ die Entfernung des Anfangspunktes der Theilung von der ersten Ablesestelle bedeutet.\par
\hfill\textsc{Krüger.}\hspace*{\parindent}\par

\vspace{2.5cm}
\begin{center}\rule{4cm}{.4pt}\end{center}

\par\clearpage
\vspace*{.11\textheight}
\begin{center}
 {\Large BEMERKUNGEN ZUM NEUNTEN BANDE.}\par
 \vspace{1em}
 \rule{1.5cm}{.4pt}
\end{center}
\vspace{1em}

Der vorliegende neunte Band von \textsc{Gauss}' Werken ist von Herrn L.~\textsc{Krüger} in Potsdam bearbeitet worden, welcher von Herrn A.~\textsc{Börsch} bei der Sichtung des Materials unterstützt wurde; er enthält einestheils den Abdruck derjenigen von \textsc{Gauss} publicirten geodätischen Schriften, welche in Band IV nicht Platz gefunden haben, anderntheils eine Bearbeitung des geodätischen Nachlasses.

Die von \textsc{Gauss} hinterlassenen geodätischen Notizen beziehen sich fast ausschliesslich auf die \textit{hannoversche Gradmessung} und auf Fragen, die durch sie und auch durch ihre Vorgängerin, die dänische Gradmessung, veranlasst sind. Herr L.~\textsc{Krüger} hat sich der mühsamen Arbeit unterzogen, den Inhalt der im Nachlass vorhandenen zusammenhangslosen Blätter, auf denen \textsc{Gauss} die \textit{Projectionsmethode der hannoverschen Gradmessung} entwickelt hat, ebenso wie die auf die \textit{Triangulirung} selbst bezüglichen Aufzeichnungen zu einem geordneten Ganzen zusammen zu setzen. Der \textit{Fortgang der Arbeiten zur Gradmessung und zu der sich anschliessenden Landesvermessung} ist durch eine Zusammenstellung aller wichtigen sie betreffenden Veröffentlichungen, officiellen Berichte und Briefstellen ausführlich dargestellt. Im Einzelnen sind die den verschiedenen Notizen zugefügten Bemerkungen des Bearbeiters nachzusehen; eine Übersicht der wesentlichsten Theile dieses Bandes enthält auch der vom Unterzeichneten im April 1902 erstattete »Bericht über den Stand der Herausgabe von \textsc{Gauss}' Werken« (Nachrichten der K.~Gesellschaft der Wissenschaften zu Göttingen. Geschäftliche Mittheilungen 1902, Heft 1).

Die allgemeine Redaction lag, wie bei Band VIII, in den Händen von Herrn M.~\textsc{Brendel}. Der Abdruck der Nachlassstellen schliesst sich so eng wie möglich an die Originale an; bezüglich der Orthographie wurde, wie in den frühern Bänden, diejenige Schreibweise gewählt, die \textsc{Gauss} am häufigsten gebraucht zu haben schien, und diese durch den ganzen Band beibehalten. Ebenso wie früher sind Einschaltungen des Bearbeiters in den Text der Originale durch eckige Klammern [] kenntlich gemacht oder in den Bemerkungen besonders erwähnt, sowie Abdrücke von Notizen und Briefstellen, die nicht von \textsc{Gauss} herrühren, in geschweifte Klammern \{\} gesetzt.

Die Briefstellen wurden nach den Originalen abgedruckt, soweit diese vorhanden sind. Der Nachweis der aus dem Nachlass zum Abdruck gelangten Notizen findet sich, wie andere redactionelle Mittheilungen, in den Bemerkungen zu den einzelnen Abtheilungen.\par
\hfill F.~\textsc{Klein.}\hspace*{\parindent}\par

\begin{center}\rule{4cm}{.4pt}\end{center}
\noindent\makebox[0pt][l]{\small IX.}\makebox[.86\linewidth][r]{66}\par

\par\clearpage
\begingroup
\small
\newcount\IXContentsDot
\GaussNewcommand{\IXContentsEntry}[5]{%
  \par\noindent\hbox to \linewidth{%
    \hspace*{#1}\strut#2%
    \ifnum#3>0\relax
      \hskip.35em
      \IXContentsDot=0\relax
      \loop\ifnum\IXContentsDot<#3\relax
        \hfil.\advance\IXContentsDot by 1\relax
      \repeat
      \hskip.55em
    \fi
    \hfil\makebox[2.35em][c]{#4}\makebox[1.8em][r]{#5}%
  }\par
}
\GaussNewcommand{\IXContentsText}[2]{%
  \par\noindent\hspace*{#1}\strut#2\par
}
\GaussNewcommand{\IXContentsHeading}[1]{%
  \par\medskip\noindent\makebox[\linewidth][c]{#1}\par\smallskip
}

\vspace*{.11\textheight}
\begin{center}
 {\Large\textls[200]{INHALT.}}\par
 \vspace{1em}
 {\large GAUSS WERKE BAND IX.\\
 GEODÄSIE.\quad FORTSETZUNG VON BAND IV.}\par
 \vspace{1em}
 \rule{1.5cm}{.4pt}
\end{center}
\vspace{1em}
\begin{center}
 BESTIMMUNG DES BREITENUNTERSCHIEDES ZWISCHEN DEN STERNWARTEN\\
 VON GÖTTINGEN UND ALTONA DURCH BEOBACHTUNGEN\\
 AM RAMSDENSCHEN ZENITHSECTOR.
\end{center}
\IXContentsEntry{1.8em}{Einleitung}{29}{Seite}{5}
\IXContentsEntry{1.8em}{Die beobachteten Sterne}{24}{—}{8}
\IXContentsEntry{1.8em}{Die Beobachtungen}{26}{—}{10}
\IXContentsText{1.8em}{Resultate}
\IXContentsText{3.6em}{Einfachste Combination der Beobachtungen zur Bestimmung des Breitenunterschiedes,}
\IXContentsEntry{5.4em}{Art.~1}{28}{—}{29}
\IXContentsEntry{3.6em}{Genauigkeit der Beobachtungen, Art.~2}{17}{—}{30}
\IXContentsEntry{3.6em}{Collimationsfehler, Art.~3}{23}{—}{31}
\IXContentsEntry{3.6em}{Absolut vortheilhafteste Combination der Beobachtungen, Art.~4—7}{7}{—}{32}
\IXContentsEntry{3.6em}{Berücksichtigung der unregelmässigen Theilungsfehler, Art.~8—11}{8}{—}{36}
\IXContentsEntry{3.6em}{Lage der Beobachtungsplätze, Art.~12}{18}{—}{40}
\IXContentsText{3.6em}{Bestimmung der absoluten Polhöhe der Göttinger Sternwarte aus Beobachtungen des}
\IXContentsEntry{5.4em}{Nordsterns am \textsc{Reichenbach}schen Meridiankreise, Art.~13—17}{7}{—}{40}
\IXContentsEntry{3.6em}{Endresultat der hannoverschen Gradmessung, Art.~18—20}{11}{—}{47}
\IXContentsText{3.6em}{Vergleichung der Declinationen der beobachteten Zenithalsterne mit \textsc{Bradley}s und}
\IXContentsEntry{5.4em}{\textsc{Piazzi}s Bestimmungen, Art.~21}{19}{—}{50}
\IXContentsEntry{1.8em}{Breitenbestimmung der Sternwarte Seeberg}{18}{—}{52}
\IXContentsEntry{1.8em}{Zusatz zu Art.~20, S.~48}{24}{—}{56}
\IXContentsText{0pt}{\textit{Anzeige.}}
\IXContentsText{1.8em}{Bestimmung des Breitenunterschiedes zwischen den Sternwarten von Göttingen und Altona}
\IXContentsEntry{3.6em}{durch Beobachtungen am \textsc{Ramsden}schen Zenithsector}{12}{—}{59}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{63}

\par\clearpage
\noindent\null\hfill{\small\textbf{INHALT.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 523}\par\medskip

\IXContentsHeading{ERDELLIPSOID UND GEODÄTISCHE LINIE.}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Das Erdellipsoid}{27}{Seite}{67}
\IXContentsEntry{1.8em}{Gleichung der Verticalebene des Rotationsellipsoids}{15}{—}{70}
\IXContentsEntry{1.8em}{Gleichung des Rotationsellipsoids in Beziehung auf eine berührende Ebene}{6}{—}{70}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{71}
\IXContentsEntry{1.8em}{Begründung meiner Theorie der geodätischen Linie}{15}{—}{72}
\IXContentsEntry{1.8em}{Kürzeste Linie auf dem Sphäroid}{21}{—}{74}
\IXContentsEntry{1.8em}{Geodätische Linie}{26}{—}{78}
\IXContentsEntry{1.8em}{Geodätische Übertragung von Breite, Länge und Azimuth}{12}{—}{80}
\IXContentsEntry{1.8em}{Geodätische Übertragung auf der Kugel}{19}{—}{88}
\IXContentsText{1.8em}{Berechnung der linearen Länge der geodätischen Linie und ihrer Azimuthe aus den geo-}
\IXContentsEntry{3.6em}{graphischen Coordinaten}{23}{—}{89}
\IXContentsEntry{1.8em}{Vollkommen genaue Formeln für ein Dreieck auf dem elliptischen Sphäroid}{6}{—}{92}
\IXContentsText{1.8em}{Übertragung der geographischen Lage vermittelst der Sehne und des Azimuths des Vertical-}
\IXContentsEntry{3.6em}{schnittes}{28}{—}{93}
\IXContentsEntry{1.8em}{Der Unterschied zwischen dem geodätischen und dem beobachteten Azimuth}{6}{—}{94}
\IXContentsEntry{1.8em}{Reduction des astronomischen Azimuthes auf das geodätische}{11}{—}{95}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{96}
\IXContentsText{0pt}{\textit{Briefwechsel.}}
\IXContentsEntry{1.8em}{Änderung der Polhöhe mit der Höhe: \textsc{Gauss} an J.~J. \textsc{Baeyer} 1853 Juni 22}{6}{—}{99}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{102}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Reduction der sphärischen Dreieckswinkel $A$, $B$, $C$ auf die Chordenwinkel $\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{C}$}{3}{—}{103}
\IXContentsText{1.8em}{Bedingung dafür, dass 3 Punkte auf der Oberfläche einer Kugel auf einem grössten Kreise}
\IXContentsEntry{3.6em}{liegen}{29}{—}{103}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{104}

\IXContentsHeading{CONFORME DOPPELPROJECTION DES SPHÄROIDS AUF DIE KUGEL UND DIE EBENE.}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Das elliptische Sphäroid auf die Kugel übertragen}{15}{—}{107}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{115}
\IXContentsEntry{1.8em}{Stereographische Projection der Kugel auf die Ebene}{14}{—}{117}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{121}
\IXContentsEntry{1.8em}{Übertragung der Kugel auf die Ebene durch \textsc{Mercator}s Projection}{8}{—}{123}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{132}
\medskip
\IXContentsEntry{1.8em}{Stereographische Darstellung des Sphäroids in der Ebene}{12}{—}{133}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{134}

\vspace{1.7cm}
\noindent\makebox[.86\linewidth][r]{66\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 524}\hfill{\small\textbf{INHALT.}}\hfill\null\par\medskip

\IXContentsHeading{CONFORME ÜBERTRAGUNG DES SPHÄROIDS AUF DEN KEGELMANTEL.}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Zur zweiten Darstellungsart des Sphäroids, auf einen Parallelkreis bezogen}{6}{Seite}{137}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{140}

\IXContentsHeading{CONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE}
\noindent\makebox[\linewidth][c]{(PROJECTIONSMETHODE DER HANNOVERSCHEN LANDESVERMESSUNG).}\par\smallskip
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Berechnung der geographischen Breite und Länge aus den ebenen rechtwinkligen Coordinaten}{0}{—}{143}
\IXContentsEntry{1.8em}{Berechnung der Meridianconvergenz aus den ebenen rechtwinkligen Coordinaten}{4}{—}{146}
\IXContentsEntry{1.8em}{Formeln zur numerischen Berechnung der Länge, Breite und Meridianconvergenz}{4}{—}{148}
\IXContentsEntry{1.8em}{Berechnung des Vergrösserungsverhältnisses $n$}{17}{—}{152}
\IXContentsEntry{1.8em}{Beziehungen zwischen $x$, $y$ und $\xi$, $\lambda$}{20}{—}{155}
\IXContentsEntry{1.8em}{Berechnung der ebenen rechtwinkligen Coordinaten aus der geographischen Breite und Länge}{0}{—}{156}
\IXContentsEntry{1.8em}{Berechnung der Meridianconvergenz aus den geographischen Coordinaten}{7}{—}{158}
\IXContentsEntry{1.8em}{Die Reduction des Azimuths auf dem Sphäroid auf das Azimuth in plano}{6}{—}{159}
\IXContentsText{1.8em}{Der Unterschied zwischen der Projection der geodätischen Linie und der ihre Endpunkte}
\IXContentsText{3.6em}{verbindenden Geraden bei der conformen Darstellung einer krummen Fläche in der}
\IXContentsEntry{3.6em}{Ebene}{29}{—}{162}
\IXContentsEntry{1.8em}{Zur Transformation der Coordinaten}{20}{—}{168}
\IXContentsEntry{1.8em}{Reihen zwischen $\varphi$, $\psi$ und $\omega$}{22}{—}{171}
\IXContentsEntry{1.8em}{Zur Berechnung von $\log\cos\varphi$}{22}{—}{180}
\IXContentsEntry{1.8em}{Berechnung von $\log(1-ee\sin\varphi^2)$, $\log\frac{(1-ee\sin\varphi^2)^2}{aa(1-ee)}$ und $\frac{a\cos\varphi}{\surd(1-ee\sin\varphi^2)}$}{7}{—}{181}
\IXContentsEntry{1.8em}{Numerische Werthe der Coefficienten in den Reihen zwischen $\varphi$, $\psi$ und $\omega$}{6}{—}{182}
\IXContentsText{1.8em}{Berechnung der ebenen rechtwinkligen Coordinaten aus den geographischen Coordinaten mit}
\IXContentsEntry{3.6em}{Hülfe der Reihen zwischen $\varphi$, $\psi$ und $\omega$}{17}{—}{185}
\IXContentsEntry{1.8em}{Berechnung der Länge und Breite aus den ebenen Coordinaten}{10}{—}{191}
\IXContentsEntry{1.8em}{Die Darstellung der Oberfläche des Sphäroids in der Ebene}{11}{—}{193}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{195}
\IXContentsText{0pt}{\textit{Briefwechsel.}}
\IXContentsText{1.8em}{Über die Formeln für die hannoversche Landesvermessung:}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} an \textsc{Schumacher} 1830 April 18}{7}{—}{205}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} an \textsc{Schumacher} 1830 April 30}{7}{—}{212}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} an \textsc{Schumacher} 1831 Mai 17}{7}{—}{213}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} an \textsc{Schumacher} 1831 Juni 25}{7}{—}{215}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} an \textsc{Schumacher} 1838 Dec.~9}{7}{—}{217}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{218}

\IXContentsHeading{TRIGONOMETRISCHE PUNKTBESTIMMUNG.}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsText{1.8em}{Endresultat für den Ort eines Punktes in einer Ebene, der von drei bekannten aus ange-}
\IXContentsEntry{3.6em}{schnitten ist}{27}{—}{221}

\par\clearpage
\noindent\null\hfill{\small\textbf{INHALT.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 525}\par\medskip

\IXContentsText{1.8em}{Bestimmung der Lage eines Punktes $P^\circ$ aus der Lage dreier anderer: $P$, $P'$, $P''$, wo jener}
\IXContentsEntry{3.6em}{beobachtet}{27}{Seite}{223}
\IXContentsEntry{1.8em}{Ausgleichung dreier Schnitte}{23}{—}{224}
\IXContentsEntry{1.8em}{Zur Ausgleichung dreier Schnitte}{21}{—}{226}
\IXContentsText{1.8em}{Bestimmung eines Nebenpunktes (Scheessel) aus den Beobachtungen auf Hauptdreieckspunkten}
\IXContentsEntry{3.6em}{(Litberg, Wilsede, Bottel, Bullerberg und Brüttendorf)}{12}{—}{228}
\IXContentsText{0pt}{\textit{Abhandlung.}}
\IXContentsEntry{1.8em}{Anwendung der Wahrscheinlichkeitsrechnung auf eine Aufgabe der praktischen Geometrie}{1}{—}{231}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsText{1.8em}{Bestimmung der Lage des Punktes $X$ durch Beobachtung der Winkel $\alpha$ und $\beta$ zwischen}
\IXContentsEntry{3.6em}{3 gegebenen Punkten $A$, $B$, $C$}{21}{—}{238}
\IXContentsEntry{1.8em}{Orientirung des Messtisches}{23}{—}{239}
\IXContentsEntry{1.8em}{Aufgabe der praktischen Geometrie}{20}{—}{239}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{240}

\IXContentsHeading{AUSGLEICHUNG EINFACHER FIGUREN.}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Ausgleichung eines Vierecks}{23}{—}{245}
\IXContentsEntry{1.8em}{Gleichung zwischen den Seiten und Diagonalen eines Vierecks}{10}{—}{248}
\IXContentsText{0pt}{\textit{Briefwechsel.}}
\IXContentsText{1.8em}{Über die Wahl der Bedingungsgleichung aus den Seitenverhältnissen:}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} an \textsc{Gerling} 1824 Febr.~11}{8}{—}{249}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} an \textsc{Gerling} 1840 Jan.~19}{9}{—}{250}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Zur Ausgleichung der Winkel im Viereck}{18}{—}{254}
\IXContentsEntry{1.8em}{Viereck zwischen 4 Punkten 1.~2.~3.~4}{19}{—}{257}
\IXContentsEntry{1.8em}{Ausgleichung eines Polygons}{23}{—}{257}
\IXContentsEntry{1.8em}{Gewicht von Höhenbestimmungen}{21}{—}{258}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{259}

\IXContentsHeading{STATIONSAUSGLEICHUNGEN.}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsText{1.8em}{Stationsausgleichung für Zeven aus sämmtlichen Messungen von 1824 und 1825 (ohne die}
\IXContentsEntry{3.6em}{vom 4. und 5. August)}{23}{—}{263}
\IXContentsEntry{1.8em}{Stationsausgleichung für Brillit}{22}{—}{265}
\IXContentsEntry{1.8em}{Wilsede aus sämmtlichen Messungen von 1822 und 1824}{12}{—}{267}
\IXContentsEntry{1.8em}{Ausgleichung der auf dem Windberge gemessenen Winkel}{12}{—}{271}
\IXContentsEntry{1.8em}{Beobachtungen auf Breithorn 1822}{20}{—}{274}
\IXContentsText{0pt}{\textit{Briefwechsel.}}
\IXContentsEntry{1.8em}{\rlap{Über Stationsausgleichungen:}\hspace{.32\linewidth}\textsc{Gauss} an \textsc{Gerling} 1823 Dec.~26}{10}{—}{278}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} an \textsc{Schumacher} 1827 Dec.~22}{8}{—}{281}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} an \textsc{Schumacher} 1828 Jan.~7}{9}{—}{285}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{287}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 526}\hfill{\small\textbf{INHALT.}}\hfill\null\par\medskip

\IXContentsHeading{ZUR NETZAUSGLEICHUNG.}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Anzahl der Bedingungsgleichungen in einem Dreieckssystem}{11}{Seite}{297}
\IXContentsEntry{1.8em}{Die 33 Hauptdreieckspunkte und ihre Verbindungen}{14}{—}{297}
\IXContentsEntry{1.8em}{Zusammenstellung der beobachteten Dreiecke und ihrer Widersprüche}{8}{—}{300}
\IXContentsEntry{1.8em}{Normalgleichungen, die den Winkelgleichungen entsprechen}{11}{—}{302}
\IXContentsEntry{1.8em}{Bedingungsgleichungen der zweiten Art}{19}{—}{304}
\IXContentsEntry{1.8em}{Normalgleichungen, die den Seitengleichungen entsprechen}{12}{—}{311}
\IXContentsEntry{1.8em}{Die Verbesserungen}{26}{—}{312}
\IXContentsEntry{1.8em}{Ausgleichungswerthe}{26}{—}{314}
\IXContentsEntry{1.8em}{Die Azimuthe der Seiten des sphäroidischen und des ebenen Dreieckssystems}{5}{—}{317}
\IXContentsText{0pt}{\textit{Briefwechsel.}}
\IXContentsEntry{1.8em}{\textsc{Gauss} an \textsc{Olbers} 1823 Nov.~2}{22}{—}{319}
\IXContentsEntry{1.8em}{\textsc{Gauss} an \textsc{Olbers} 1824 Juli 6}{22}{—}{320}
\IXContentsEntry{1.8em}{\textsc{Gauss} an \textsc{Olbers} 1826 Mai 14}{22}{—}{320}
\IXContentsEntry{1.8em}{\textsc{Gauss} an \textsc{Gerling} 1837 Mai 2}{22}{—}{323}
\IXContentsEntry{1.8em}{\textsc{Gauss} an \textsc{Gerling} 1838 Juni 5}{21}{—}{323}
\IXContentsEntry{1.8em}{\textsc{Gauss} an \textsc{Gerling} 1838 Nov.~14}{21}{—}{326}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{327}

\IXContentsHeading{DREIECKSKRANZ UM OLDENBURG.}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Zur Ausgleichung des Dreieckskranzes, der das Oldenburgsche umgibt}{8}{—}{331}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{340}

\IXContentsHeading{ZUR HANNOVERSCHEN TRIANGULATION.}
\IXContentsText{0pt}{\textit{Briefwechsel.}}
\IXContentsText{1.8em}{\textsc{Gauss} an \textsc{Schumacher}: 1816 Juli 5, 1818 Sept.~10, 1820 Mai 20, 1821 März 4, 1822 Sept.~18,}
\IXContentsEntry{3.6em}{1825 Januar, 1825 Juni 20, 1829 Jan.~14}{17}{—}{345}
\IXContentsText{1.8em}{\textsc{Gauss} an \textsc{Bessel}: 1821 Dec.~26, 1822 Nov.~15, 1823 Nov.~5, 1824 Nov.~20, 1826 März 12,}
\IXContentsEntry{3.6em}{1826 Nov.~20, 1827 April 1, 1830 April 9}{16}{—}{349}
\IXContentsEntry{1.8em}{\textsc{Gauss} an \textsc{Bohnenberger}: 1823 Nov.~16}{18}{—}{364}
\IXContentsText{1.8em}{\textsc{Gauss} an \textsc{Olbers}: 1821 Jan.~13, 1822 April 18, 1824 Juli 4, 1824 Juli 8, 1825 Febr.~19,}
\IXContentsText{3.6em}{1825 Febr.~25, 1825 Oct.~9, 1826 April 2, 1827 Jan.~14, 1827 März 1, 1830 Juni 14,}
\IXContentsEntry{3.6em}{1837 Sept.~2}{27}{—}{367}
\IXContentsText{1.8em}{\textsc{Gauss} an \textsc{Gerling}: 1821 Oct.~5, 1822 Febr.~21, 1822 Nov.~7, 1823 Juli 27, 1823 Aug.~11,}
\IXContentsEntry{3.6em}{1823 Sept.~1, 1823 Sept.~5, 1823 Oct.~3, 1827 Juli 19, 1838 Sept.~12, 1838 Nov.~14}{2}{—}{380}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{395}
\IXContentsText{0pt}{\textit{Veröffentlichungen.}}
\IXContentsEntry{1.8em}{Auszug aus einem Briefe des Herrn Hofrath und Ritter \textsc{Gauss}}{10}{—}{396}
\IXContentsEntry{1.8em}{Auszug. aus einem Schreiben des Herrn Hofrath \textsc{Gauss}}{13}{—}{397}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{400}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsText{1.8em}{Plan und Anfang zum Werke über die trigonometrischen Messungen in Hannover.}
\IXContentsEntry{3.6em}{Plan des Werkes}{25}{—}{401}

\par\clearpage
\noindent\null\hfill{\small\textbf{INHALT.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 527}\par\medskip

\IXContentsEntry{3.6em}{Einleitung}{28}{Seite}{402}
\IXContentsEntry{3.6em}{Erster Abschnitt.\quad Anordnung der Messungen im allgemeinen}{9}{—}{405}
\IXContentsText{1.8em}{Auszüge aus Berichten über die Triangulirung an das hannoversche Cabinets-Ministerium.}
\IXContentsEntry{3.6em}{Aus einem Bericht vom 7. Januar 1822 über die Arbeiten im Jahre 1821}{5}{—}{406}
\IXContentsText{3.6em}{Aus einem Bericht vom 31. Januar 1823 über die Arbeiten der Gradmessung im Jahre}
\IXContentsEntry{5.4em}{1822}{28}{—}{409}
\IXContentsText{3.6em}{Aus dem Bericht vom 16. Februar 1825 über die im Jahre 1824 ausgeführten trigono-}
\IXContentsEntry{5.4em}{metrischen Arbeiten}{23}{—}{412}
\IXContentsText{3.6em}{Aus dem Bericht vom 21. November 1827, betreffend die weitere Ausdehnung der Grad-}
\IXContentsEntry{5.4em}{messungsarbeiten}{24}{—}{413}
\IXContentsEntry{3.6em}{Aus dem Bericht vom 26. Juni 1828, die Fortsetzung der Gradmessungsarbeiten betreffend}{0}{—}{416}
\IXContentsText{3.6em}{Historischer Bericht über die von dem Hofrath \textsc{Gauss} theils ausgeführten, theils ge-}
\IXContentsEntry{5.4em}{leiteten Messungen im Königreich Hannover}{14}{—}{418}
\IXContentsText{3.6em}{Aus dem Bericht vom 5. Juli 1840 über die trigonometrischen Vermessungen im Jahre}
\IXContentsEntry{5.4em}{1839}{28}{—}{425}
\IXContentsText{3.6em}{Aus einem Bericht, December 1844, über die im Jahre 1844 ausgeführten trigono-}
\IXContentsEntry{5.4em}{metrischen Messungen}{22}{—}{425}
\IXContentsEntry{1.8em}{Geographische Coordinaten der Hauptdreieckspunkte der hannoverschen Messungen}{3}{—}{427}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{429}

\bigskip
\IXContentsHeading{HÖHENMESSUNGEN.}
\IXContentsText{0pt}{\textit{Veröffentlichung und Briefwechsel.}}
\IXContentsText{1.8em}{Der Refractionscoefficient aus den Höhenmessungen bei der hannoverschen Gradmessung.}
\IXContentsText{3.6em}{Beobachtete und berechnete Triangulirung im Hannoverschen, Braunschweigschen und}
\IXContentsEntry{5.4em}{Lüneburgschen}{24}{—}{437}
\IXContentsText{3.6em}{Der Refractionscoefficient aus den Höhenmessungen von 1824 abgeleitet: \textsc{Gauss} an}
\IXContentsEntry{5.4em}{\textsc{Schumacher} 1824 Nov.~28}{20}{—}{440}
\IXContentsText{3.6em}{Der Refractionscoefficient aus den Höhenmessungen bei der Gradmessung und ihrer}
\IXContentsEntry{5.4em}{Fortsetzung bis Jever: \textsc{Gauss} an \textsc{Schumacher} 1846 Dec.~27}{8}{—}{443}
\IXContentsEntry{3.6em}{Bemerkungen}{26}{—}{444}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Terrestrische Refraction}{25}{—}{445}
\IXContentsEntry{1.8em}{Formel zur Höhenberechnung}{22}{—}{448}
\IXContentsEntry{1.8em}{Ausgleichung der Höhen der Hauptdreieckspunkte}{15}{—}{449}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{454}
\IXContentsText{0pt}{\textit{Veröffentlichung.}}
\IXContentsEntry{1.8em}{Tafel für barometrisches Höhenmessen}{19}{—}{456}

\bigskip
\IXContentsHeading{HELIOTROP.}
\IXContentsText{0pt}{\textit{Veröffentlichungen.}}
\IXContentsEntry{1.8em}{Über den Heliotrop}{26}{—}{461}
\IXContentsEntry{1.8em}{Erfindung eines Heliotrops}{23}{—}{466}
\endgroup

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 528}\hfill{\small\textbf{INHALT.}}\hfill\null\par\medskip
\begingroup
\fontsize{8.5}{11.5}\selectfont
\setlength{\parindent}{0pt}
\noindent\textit{Briefwechsel.}\par
\noindent\hbox to\linewidth{\hspace*{2em}Uber den Heliotrop: \textsc{Gauss} an \textsc{Olbers} {\fontsize{7.5}{9}\selectfont\textls[60]{1821}} Juli {\fontsize{7.5}{9}\selectfont\textls[60]{1}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{Seite}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{467}}}}\par
\noindent\hbox to\linewidth{\hspace*{13em}\textsc{Gauss} an \textsc{Schumacher} {\fontsize{7.5}{9}\selectfont\textls[60]{1821}} Juli {\fontsize{7.5}{9}\selectfont\textls[60]{11}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{470}}}}\par
\noindent\hbox to\linewidth{\hspace*{13em}\textsc{Gauss} an \textsc{Schumacher} {\fontsize{7.5}{9}\selectfont\textls[60]{1821}} Nov. {\fontsize{7.5}{9}\selectfont\textls[60]{8}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{470}}}}\par
\noindent\hbox to\linewidth{\hspace*{13em}\textsc{Gauss} an \textsc{Schumacher} {\fontsize{7.5}{9}\selectfont\textls[60]{1822}} Juli {\fontsize{7.5}{9}\selectfont\textls[60]{10}}\hfill.\rlap{\hspace{.25em}.}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{470}}}}\par
\noindent\hbox to\linewidth{\hspace*{13em}\textsc{Gauss} an \textsc{Schumacher} {\fontsize{7.5}{9}\selectfont\textls[60]{1827}} Jan. {\fontsize{7.5}{9}\selectfont\textls[60]{15}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{471}}}}\par
\noindent\textit{Veröffentlichung.}\par
\noindent\hbox to\linewidth{\hspace*{2em}Die Berichtigung des Heliotrops\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{472}}}}\par
\noindent\textit{Nachlass.}\par
\noindent\hbox to\linewidth{\hspace*{2em}Einfluss unvollkommener Berichtigung am ersten Heliotrop\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{478}}}}\par
\noindent\hbox to\linewidth{\hspace*{21.5em}für den zweiten Heliotrop\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{479}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Zur Berichtigung des Heliotrops\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{479}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Bemerkungen\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{483}}}}\par
\par\bigskip\begin{center}MESSUNGSFEHLER.\end{center}
\noindent\textit{Nachlass und Briefwechsel.}\par
\noindent\hbox to\linewidth{\hspace*{2em}Über die bei der Landestriangulirung erforderlichen Instrumente\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{487}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Uber Messungsfehler\enspace \textsc{Gauss} an \textsc{Olbers} {\fontsize{7.5}{9}\selectfont\textls[60]{1825}} Juli\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{490}}}}\par
\noindent\hbox to\linewidth{\hspace*{13.5em}\textsc{Gauss} an \textsc{Schumacher} {\fontsize{7.5}{9}\selectfont\textls[60]{1825}} August {\fontsize{7.5}{9}\selectfont\textls[60]{14}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{493}}}}\par
\noindent\hbox to\linewidth{\hspace*{13.5em}\textsc{Gauss} an \textsc{Bessel} {\fontsize{7.5}{9}\selectfont\textls[60]{1843}} Oct. {\fontsize{7.5}{9}\selectfont\textls[60]{29}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{494}}}}\par
\noindent\hbox to\linewidth{\hspace*{13.5em}\textsc{Gauss} an \textsc{Bessel} {\fontsize{7.5}{9}\selectfont\textls[60]{1844}} August {\fontsize{7.5}{9}\selectfont\textls[60]{15}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{498}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Bemerkungen\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{499}}}}\par
\noindent\textit{Briefwechsel.}\par
\noindent\hspace*{2em}Berechnung des mittlern Ablesungsfehlers einschliesslich des Theilungsfehlers am Theodo-\par
\noindent\hbox to\linewidth{\hspace*{4.5em}lithen: \textsc{Gauss} an \textsc{Gerling} {\fontsize{7.5}{9}\selectfont\textls[60]{1844}} April {\fontsize{7.5}{9}\selectfont\textls[60]{17}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{500}}}}\par
\noindent\textit{Nachlass.}\par
\noindent\hbox to\linewidth{\hspace*{2em}Berechnung des mittlern Ablesungsfehlers am Theodolithen und \textsc{Borda}schen Kreise {\fontsize{7.5}{9}\selectfont\textls[60]{1821---1824}}\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{501}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Bemerkungen\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{505}}}}\par
\par\bigskip\begin{center}REDUCTION SCHIEFER WINKEL AUF DEN HORIZONT.\quad REPETITIONSBEOBACHTUNGEN.\end{center}
\noindent\textit{Nachlass.}\par
\noindent\hbox to\linewidth{\hspace*{2em}Reduction schiefer Winkel auf den Horizont\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{509}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Bemerkungen\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{512}}}}\par
\noindent\textit{Nachlass und Briefwechsel.}\par
\noindent\hbox to\linewidth{\hspace*{2em}Repetitionsbeobachtungen\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{514}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Über die Fehler bei Repetitionsbeobachtungen\enspace \textsc{Gauss} an \textsc{Bessel} {\fontsize{7.5}{9}\selectfont\textls[60]{1819}} Jan. {\fontsize{7.5}{9}\selectfont\textls[60]{27}}\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{515}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Bemerkungen\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{516}}}}\par
\begin{center}\rule{2cm}{.3pt}\end{center}
\noindent\hbox to\linewidth{\hspace*{0pt}\textit{Bemerkungen zum neunten Bande}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{521}}}}\par
\vspace{1.3cm}
\begin{center}
\rule{4cm}{.4pt}\par\bigskip
{\fontsize{7.5}{9}\selectfont Göttingen, Druck der Dieterichschen Univ.-Buchdruckerei (W. Fr. Kaestner).}
\end{center}
\endgroup

\par\clearpage
\null

\par\clearpage
\begin{tikzpicture}[remember picture,overlay]
\draw[line width=.7pt] ([xshift=8mm,yshift=-9mm]current page.north west) rectangle ([xshift=-8mm,yshift=9mm]current page.south east);
\draw[line width=.35pt] ([xshift=16mm,yshift=-17mm]current page.north west) rectangle ([xshift=-16mm,yshift=17mm]current page.south east);
\end{tikzpicture}
\begingroup
\fontsize{9}{12}\selectfont
\vspace*{1.3cm}
\begin{center}
{\fontsize{18}{22}\selectfont\textls[90]{C. F. GAUSS WERKE}}\par\bigskip
{\fontsize{11}{14}\selectfont HERAUSGEGEBEN VON DER KGL. GESELLSCHAFT DER WISSENSCHAFTEN\par
ZU GÖTTINGEN.}\par\medskip
{\fontsize{10}{13}\selectfont IN COMMISSION BEI B. G. TEUBNER IN LEIPZIG.}\par\medskip
\rule{3cm}{.3pt}\par\bigskip
{\fontsize{13}{16}\selectfont A.\quad AUSGABE AUF DRUCKPAPIER.}
\end{center}
\noindent
\begin{tabular}{@{}l@{\hspace{1em}}r@{\hspace{.8em}}p{.83\linewidth}@{}}
Band & I. & DISQUISITIONES ARITHMETICAE. Zweiter Abdruck. {\fontsize{8}{10}\selectfont 1870.} Preis Mk. {\fontsize{8}{10}\selectfont 20.---.}\\
& II. & HÖHERE ARITHMETIK. Zweiter Abdruck. {\fontsize{8}{10}\selectfont 1876.} Preis Mk. {\fontsize{8}{10}\selectfont 20.---.}\\
& & Nachträge zum ersten Abdruck des zweiten Bandes. {\fontsize{8}{10}\selectfont 1876.} Preis Mk. {\fontsize{8}{10}\selectfont 2.---.}\\
& III. & ANALYSIS. Zweiter Abdruck. {\fontsize{8}{10}\selectfont 1876.} Preis Mk. {\fontsize{8}{10}\selectfont 20.---.}\\
& IV. & WAHRSCHEINLICHKEITSRECHNUNG UND GEOMETRIE. Zweiter Abdruck. {\fontsize{8}{10}\selectfont 1880.}\newline Preis Mk. {\fontsize{8}{10}\selectfont 25.---.}\\
& V. & MATHEMATISCHE PHYSIK. Zweiter Abdruck. {\fontsize{8}{10}\selectfont 1877.} Preis Mk. {\fontsize{8}{10}\selectfont 25.---.}\\
& VI. & ASTRONOMISCHE ABHANDLUNGEN UND AUFSÄTZE. {\fontsize{8}{10}\selectfont 1874.} Preis Mk. {\fontsize{8}{10}\selectfont 33.---.}\\
& VIII. & ARITHMETIK, ANALYSIS, WAHRSCHEINLICHKEITSRECHNUNG, GEOMETRIE.\newline (Nachträge zu Band I---IV.) {\fontsize{8}{10}\selectfont 1900.} Preis Mk. {\fontsize{8}{10}\selectfont 24.---.}\\
& IX. & GEODÄSIE. (Fortsetzung von Band IV.) {\fontsize{8}{10}\selectfont 1903.} Preis Mk. {\fontsize{8}{10}\selectfont 26.---.}
\end{tabular}
\par\medskip\noindent Die Bände VII und X nebst einem Generalregister befinden sich in Vorbereitung.
\begin{center}
{\fontsize{13}{16}\selectfont\mbox{\llap{\raisebox{.4ex}{\fontsize{5}{6}\selectfont,}\hspace{2.5em}}B.\quad AUSGABE AUF SCHREIBPAPIER.}}
\end{center}
\noindent Band I---VI (nur vollständig abzugeben). Preis Mk. {\fontsize{8}{10}\selectfont 180.---.}\par
\noindent Band VIII. Preis Mk. {\fontsize{8}{10}\selectfont 30.---.}\par
\noindent Band IX. Preis Mk. {\fontsize{8}{10}\selectfont 32.---.}\par
\begin{center}\rule{3cm}{.3pt}\end{center}
\par\noindent\hspace*{\parindent}{\fontsize{11}{14}\selectfont Berichte über den Stand der Herausgabe von \textsc{Gauss}' Werken werden, von 1898 beginnend, alljährlich in den Nachrichten der Kgl. Gesellschaft der Wissenschaften zu Göttingen (geschäftliche Mitteilungen) veröffentlicht.\par}
\vfill
\begin{center}
\rule{8cm}{.3pt}\par\bigskip
{\fontsize{14}{18}\selectfont\textls[400]{GÖTTINGEN}}\par\bigskip
{\fontsize{8}{11}\selectfont\textbf{GEDRUCKT IN DER DIETERICHSCHEN UNIVERSITÄTS-BUCHDRUCKEREI}}\par\medskip
{\fontsize{8}{11}\selectfont\textbf{W. FR. KAESTNER.}}\par\bigskip
\rule{8cm}{.3pt}
\end{center}
\endgroup

\clearpage
\section*{Carl Friedrich Gauss: Werke IX}
\begingroup\footnotesize
\noindent\textit{Werke}, Band IX, Nachlass. \EditionScope.

The reader contains the historical outer cover, half-title and title with
its portrait. The determination of the difference of latitude between the
observatories of Göttingen and Altona includes its title and contents,
introduction, 43-star catalogue and observation series. The Resultate include
the weighting formulas, collimation errors, residuals, statistical reductions,
direct and reflected observations, and star comparisons. The Seeberg section includes its sixty
observation results, followed by the Zusatz with twenty-five survey
localities and the Anzeige with its historical remarks.
Erdellipsoid
und geodätische Linie includes its title and blank reverse, the three
Nachlass articles on the ellipsoid with their numerical calculations
and remarks, and Articles [1]--[13] on the geodesic line. These include
the auxiliary tables, the two 61-row tables, the worked calculations,
the editable diagrams and the historical remarks on pages 96--98.
The letter to J. J. Baeyer on the variation of latitude with height occupies
pages 99--102, with its editable diagram and historical remarks.
The following two
Nachlass notes concern spherical triangle angles and points on a great
circle, with an editable diagram and remarks signed Krüger and Börsch.
Conforme Doppelprojection includes its title and blank reverse, Articles
[1]--[10] on transferring the ellipsoidal surface to the sphere, the
numerical table and historical remarks, followed by stereographic
projection of the sphere onto the plane and its remarks.
The Mercator-projection component
contains Articles [1]--[8], the numerical table and the historical remarks
signed Krüger and Börsch. The stereographic representation of the spheroid
contains the formulas and historical remarks on pages 133--134. The conical
mapping component contains its title and blank reverse, the Nachlass with
its formulas and two numerical tables, and the historical remarks.
The conformal-mapping component contains its title and blank reverse, the opening Nachlass heading,
Articles [1]--[32] and the historical Bemerkungen.
Its coordinate transformations, logarithmic and curvature formulas,
numerical tables and worked Varel calculation are represented as editable text.
The Landesvermessung component contains the letters to Schumacher of
18 April 1830, 30 April 1830, 17 May 1831, 25 June 1831 and 9 December 1838,
including the auxiliary tables and Neuwerk calculations, followed by the
historical remarks signed Krüger and Börsch. The trigonometrical
point-determination component contains its title and blank reverse,
Articles [1]--[9] and historical remarks, with editable diagrams, tables,
the Goldschmidt quotation and Krüger credit.
Ausgleichung einfacher Figuren includes its title and blank reverse,
Articles [1]--[7], the letters of 11 February 1824 and 19 January 1840,
and the remarks signed Krüger, with editable diagrams, formulas and tables.
The Stationsausgleichungen component includes its title and blank reverse,
the Zeven, Brillit, Wilsede and Windberg observations and normal equations,
with the historical Hartmann credit, the Breithorn observations of 13--16 September 1822, and the letters
to Gerling of 26 December 1823 and to Schumacher of 22 December 1827
and 7 January 1828. Their tables, triangle drawing and historical notes
are followed by the Bemerkungen signed Krüger, including the quotation
from Goldschmidt's Geodätischer Calcül nach Gauss. The opening of Zur Netzausgleichung
contains its title and blank leaves, the condition-count formulas [1],
the 33 connection-list entries and editable network with 75 edges [2],
and all 51 observed-triangle groups and concluding relations [3].
This component also contains Article [4], including its 51 numbered equations,
the opening and all twelve worked cases I--XII of Article [5], Article [6] with its
relation table, correction expressions and twelve normal equations,
Article [7] with its 150 direction corrections and concluding text,
Article [8] with its 51 triangle groups and Hamburg--Hohenhorn connection table,
Article [9] with its 150 azimuth and reduction rows,
and the six letter excerpts in Article [10]: Gauss to Olbers,
2 November 1823, 6 July 1824 and 14 May 1826, and Gauss to Gerling,
2 May 1837, 5 June 1838 and 14 November 1838, including the historical footnotes,
the six-point triangulation diagram and the quadrilateral ring diagram,
and the complete historical Bemerkungen, signed Krüger.
The Oldenburg component contains its title leaf and blank reverse, opening paragraph,
84 preliminary table rows in 21 station groups, and the triangulation
diagram with 21 numbered vertices and 42 edges, the 22 angle-sum errors,
the condition examples, all 22 normal equations and correlate values,
the correction discussion, the complete triangle overview with 63 angle
and side-logarithm rows, and the coordinate formulas and table with
23 coordinate rows and two difference rows, and the second-adjustment
formulas with six direction relations, the 77 coefficient pairs and
their explanation, and the complete historical Oldenburg remarks,
signed Krüger, including the quotation from Gauss's letter to v. Schrenck
of 3 August 1835. The historical adjustment itself is unfinished.
The Hannover component contains its title leaf, blank reverse and the eight letter
excerpts from Gauss to Schumacher in [1], 5 July 1816 to 14 January 1829,
including all three historical footnotes, and all eight dated excerpts
in [2], Gauss to Bessel, 26 December 1821, 15 November 1822,
5 November 1823, 20 November 1824, 12 March 1826, 20 November 1826, 1 April 1827 and 9 April 1830, including their three historical footnotes.
The Hannover component also contains the letter from Gauss to Bohnenberger in [3],
16 November 1823, including its three historical footnotes, and all twelve
Gauss-to-Olbers excerpts in [4], dated 13 January 1821, 18 April 1822, 4 July 1824, 8 July 1824, 19 February 1825, 25 February 1825, 9 October 1825, 2 April 1826, 14 January 1827, 1 March 1827, 14 June 1830 and 2 September 1837,
including three historical footnotes, the triangulation diagram labelled Bremen, W., Brüttendorf and Bottel,
and the 57-row \textit{Relative Höhen} table.
All eleven Gauss-to-Gerling excerpts in [5] are included: 5 October 1821,
21 February 1822, 7 November 1822, 27 July 1823, 11 August 1823, 1 September 1823, 5 September 1823, 3 October 1823, 19 July 1827, 12 September 1838 and 14 November 1838,
including the four heliotrope signalling diagrams, three optical diagrams,
coordinate table and historical footnote, followed by the Bemerkungen signed Krüger.
Section [II.] contains the two published reports of 1821 and 1822,
Schumacher's introduction, the coordinate table and the historical Bemerkungen.
Section [III.1] contains the plan of the work, its introduction and the
opening of its first section. Section [III.2] contains the excerpts from
the reports of 7 January 1822, 31 January 1823, 16 February 1825,
21 November 1827 and 26 June 1828, the historical report dated
8 February 1838, and the excerpts of 5 July 1840 and December 1844,
followed by the complete thirty-three-row coordinate table [III.3]
and the historical Bemerkungen signed Krüger. The associated foldout
map, devised by Lieutenant J. Gauss, is represented as an editable
vector drawing with its triangulation networks, geographical outlines,
legends and scale. The accompanying historical note identifies
Krüger's editorial corrections to the map.
The Höhenmessungen component contains its title leaf and blank reverse,
the three refraction texts [1]--[3], including the letters to Schumacher
of 28 November 1824 and 27 December 1846, and the historical editorial note.
It also contains the Nachlass on terrestrial refraction and height adjustment,
including the 71 error equations, 31 normal equations, station corrections
and historical Bemerkungen signed Krüger, and the three tables with
instructions for barometric height measurement.
The Heliotrop component contains its title leaf and blank reverse,
the Göttingische gelehrte Anzeigen article of 9 August 1821 with its optical
diagram, the Astronomisches Jahrbuch contribution submitted on 26 December
1821, the letter to Olbers dated 1 July 1821 and four letters to Schumacher
of 11 July 1821, 8 November 1821, 10 July 1822 and 15 January 1827,
including their notes and drawing. It contains the article on heliotrope
adjustment, its thirteen-figure plate, the two Nachlass notes with their
formulas and geometric drawing, and the historical Bemerkungen signed Krüger
with the diagram of the first construction.
The Messungsfehler component contains its title leaf and blank reverse,
the text on surveying instruments, the letters on measurement errors
to Olbers (July 1825), Schumacher (14 August 1825), Bessel
(29 October 1843 and 15 August 1844) and Gerling (17 April 1844),
the observation calculations and historical Bemerkungen signed Krüger.
The following component contains its title leaf and blank reverse,
the three notes on reducing inclined angles to the horizon, their worked
example, calculation scheme and historical Bemerkungen, and
Repetitionsbeobachtungen, including the letter to Bessel of 27 January
1819, the recurrence and error formulas and the historical remarks signed
Krüger. The Bemerkungen zum neunten Bande signed F. Klein, historical
contents, final blank leaf and publisher advertisement are included.
The historical contents retain the original page references.

\par\endgroup
\clearpage
\begingroup\small
Source: the historical edition digitized by the Göttinger
Digitalisierungszentrum.\par
\noindent Identifier PPN23601515X; printed pages
1--528, including the unnumbered Hannover foldout map and the Conforme Doppelprojection des Sphäroids auf die Kugel und die Ebene, Conforme Übertragung des Sphäroids auf den Kegelmantel, Conforme Abbildung des Sphäroids in der Ebene, Trigonometrische Punktbestimmung, Ausgleichung einfacher Figuren, Stationsausgleichungen, Netzausgleichung, Oldenburg, Hannover, Höhenmessungen, Heliotrop, Messungsfehler and Reduction schiefer Winkel title leaves and the blank leaves at pages 66, 106, 136, 142, 220, 244, 262, 294, 296, 330, 344, 436, 460, 486, 506 and 508, together with the final unnumbered blank leaf and publisher advertisement. The historical editorial wording, notes,
numerical values and signs are retained.

\noindent\href{https://gdz.sub.uni-goettingen.de/download/pdf/PPN23601515X/PPN23601515X.pdf}{Historical source scan, Göttinger Digitalisierungszentrum}.

Comparison scan: Google Books digitization, Internet Archive identifier:\\
\texttt{carlfriedrichga01gausgoog}.

The separate point before den on page 51 follows the principal copy;
its function is uncertain. The gathering signature on that page follows
the Google copy. The compact cross-shaped Greek designation in star row
8 is represented by the kappa variant, with its precise historical
typeform qualified. Numerical and geographical spellings in the Seeberg
and survey tables follow the printed text, including unreduced seconds.

The historical title-page portrait is reproduced from the principal scan
as an original illustration; its creator is not named on the inspected leaf.
It is not AI-created. All title text, body text, mathematics, tables and
mathematical diagrams are editable LaTeX. Library ownership stamps,
accession handwriting and the modern digitizer cover are copy-specific
additions outside the historical edition and are not reproduced.

The two low marks in the running head on page 6 and the trailing mark
after 54,24 in the page 18 observation table follow the principal copy;
their functions are uncertain. The star designation on page 9 uses the
same qualified kappa variant as page 51. The Altona colon on page 12 and
Jun without a period on page 15 follow the principal text.

The principal copy's separate point after beta-prime in the weighting
formula on page 30 is retained; its function is uncertain. The differing
latitude values on pages 38 and 39 follow the printed text without correction.
The signature on page 35 is supplied from the Google and HKUST copies.

Faint citation delimiters on pages 64 and 71, small digits on page 69,
formula delimiters and the outer square on page 70, and a faint
parenthesis on page 72 follow the clearer HKUST copy. The separate point
before the final logarithm on page 69 follows the principal copy; its
function remains uncertain. The auxiliary table on page 77 preserves
the printed blank cells and abbreviated values. Diagrams on pages 73
and 75 preserve their labelled connections with approximate geometry.

The clipped rightmost column of the table on page 82 follows the HKUST
copy. The flattening values on pages 82 and 84 differ from those on
pages 83 and 87, as printed. The separate points on pages 84, 88, 93 and
94 and the raised point in the formula ending on page 91 are retained
without assigning them an additional mathematical function. A faint
closing parenthesis on page 86 and the fourth power on page 98 follow
the clearer HKUST copy. The diagrams on pages 100 and 103 use approximate
geometry while preserving their labelled connections and crossings.

The page range 30--32 cited on page 102 and small notation on pages
109--112 follow the clearer HKUST copy. The separate point before the
denominator on page 113 follows the principal copy; its function is
uncertain. The vertical stroke after cos on page 119 is present in the
principal, Google and HKUST copies; its function remains uncertain.
Unclassified peripheral ink on pages 112, 117--118 and 120--121 is not
represented as additional mathematical characters. The page 103 diagram
preserves the printed connections and labels with approximate geometry.

The lowered point beneath 2345.09 on page 126 is retained separately
from the digits; its function is uncertain. The short stroke near 8504.24
is unclassified. A faint closing parenthesis on page 129 follows the
clearer HKUST copy. That copy also clarifies the denominator 45360 and
delimiters on page 132 and the series on page 138.
On page 139 the gaps in 6,709 8436 473 and 1180 553 follow the principal
copy; Google has points at those positions. The separate point before
860 in the lower table follows the principal and is absent from Google.
The separate points on pages 138--140 are retained with uncertain functions.
Unclassified peripheral ink on pages 132, 137 and 140 is not represented
as additional mathematical characters.

Faint closing parentheses on page 144 follow the clearer HKUST copy;
those in the first log hyp D formula on page 147 follow Google.
On page 160 the point after 89,437 follows the principal copy and is absent
from Google and HKUST. The two marks before 109 on page 161 and the
raised quote-like mark before 89 on page 162 are retained with uncertain
functions. The table value 788 on page 162 and denominator 5040 on
page 171 follow the clearer comparison witnesses. The separate points
on pages 163, 167, 169--171 follow the principal copy; their functions
are uncertain. Unclassified peripheral ink on pages 144, 147--150 and
166 is not represented as additional mathematical characters.

On page 195 the comma after zugefügt worden follows the principal copy;
Google and HKUST have a semicolon. On page 197 the period after the first
displayed 3,418 9411.803 follows the principal; the other copies have a comma.
The small coefficient on page 195 and cramped notation on pages 196--199
and 201--202 are supported by the clearer HKUST copy. The unclassified
isolated marks on pages 192 and 198 and in the otherwise blank degree cell
of the page 210 table are not represented as additional characters.
The separate points in the calculation field on page 203, after Es and
beside the first longitude equation on page 208, and above the minus
in formula 6) on page 209 follow the principal copy; their functions are uncertain.

On page 212 the exponent 2 in the denominator of F follows the clearer
HKUST copy. The upper and lower marks between 434 and 2945 in k
follow the principal copy; their functions remain uncertain. The separate
short stroke after the comma following gebrauchen on page 225 follows
the principal copy and is absent from Google; its textual status is uncertain.

On page 233 the principal semicolon after scheint differs from the counterpart comma;
the raised comma-like mark by the title on page 239 has uncertain function.
On page 242 the principal period after sein differs from the counterpart colon.
Its point before Rechnungen and the raised point before eine on page 249 are
retained with uncertain function; obscured Google page 250 text follows the principal.
The principal scan clips the right-hand part of the system on page 270;
the complete Google copy supplies that portion and the sideways orientation.
Unreadable areas of Google page 254 follow the principal copy. Separate marks
on pages 254--257, 260, 263--264 and 268--269 follow the principal; their
functions remain uncertain. The repeated e headings on page 265 are retained.

The separate marks beside the formulas on pages 272--273, the folios
on pages 274 and 276, the value 253 on page 276, the footnote on
page 278 and the two prose/display positions on page 281 follow the
principal copy; their functions and physical origins are uncertain.
The closing rule on page 277 in Google is absent from the principal
copy and is not imported.
On page 286 the first item has a comma after I in the principal copy;
the comparison copy has a point. The inferior logarithmic marks on
page 287 are represented by n; their exact printed type is uncertain.
The separate marks on pages 292 and 297 and in the Wilsede row on
page 298 follow the principal copy; their functions are uncertain.
The first Wilsede leader is comma-shaped in the principal copy and
point-shaped in HKUST. On page 300 the triangle 20 sum has a point
in 0.545, whereas Google has a comma; the separate point in triangle 8
and the dash below the middle table follow the principal positions.
The upper point above the comma in triangle 48 on page 301 follows
the principal copy. Counterpart-only isolated marks on pages 283, 293
and 301 are not imported. Unidentified peripheral ink on pages 282--285
is not represented as additional characters. The page 299 network
preserves the printed incidences and labels with approximate geometry.

An additional copy at HKUST Library supports the clipped table on page 82 and small notation on pages 86, 98, 102, 109--112, 119, 125, 129, 132, 138, 144,
152--162, 171 and 195--199,
201--202 and 212, the network and connection list on
pages 298--299 and both \(\tfrac13\,\text{Excess}\) table headings on pages 304--305 and the damaged letter in
\textit{20-maliger} on page 441.\par
\noindent\href{https://lbezone.hkust.edu.hk/rse/?p=13258}{Comparison copy, HKUST Library}.\par
\noindent\href{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v9/pg00220.jpg}{Page 212, HKUST Library}.
The signature on page 465 and the terminal rule on page 466 follow the
Google comparison copy; they are absent from the principal scan.
The isolated points on pages 473, 474 and 480 follow the principal copy;
their function is uncertain. The plate labels on page 477 retain the
printed J and lower-case c, differing from the prose references I and CC.
The semicolon after Müller on page 489 and the raised point on page 495
follow the principal copy; Google has a comma and no raised point, respectively.
The terminal point after Bremervörde in the page 492 diagram is uncertain
in the principal copy and dot-like in Google. The irregular ink attached
to the readable word Ich on page 495 is not reproduced as an additional sign.
The separate points before Fernrohr on page 501 and Fehler on page 515
follow the principal copy and are absent from Google; their function is uncertain.
The signature IX. / 64 on page 505 follows Google and is absent from the
principal scan. Faint parentheses on page 512 follow the readable comparison
copy. The bracket-like mark between the equals sign and cube root in the
definition of mu on page 513 is represented by ]; its function is uncertain.
Irregular peripheral ink near Aus and the final exponent on page 516 is
not represented as additional text.
On page 519 the exponent 2 in the elimination equation and exponent 4
in the reciprocal-weight numerator follow the principal copy; the Google
superscripts are filled. The date 18 September 1822 on page 526 follows
the principal copy; Google appears to read 19. The separate point after
Auszug on page 526 is retained. Unidentified peripheral ink near the
heading on page 521, Azimuth on page 524 and an Olbers on page 526 is
not represented as additional characters. On page 528 the unaccented Uber
in Uber Messungsfehler and the absent colons after Messungsfehler and
Repetitionsbeobachtungen follow the principal copy. The extra point in
the 1822 Juli 10 leader and comma-shaped mark before heading B. in the
advertisement are retained with uncertain functions. The advertisement
follows the principal final leaf; it has no counterpart in the Google copy.

The unfolded Hannover map follows the separate digital copy at
SUB Göttingen; the principal PDF omits it, and the Google PDF shows
folded strips only. Its geometry, stroke weights and colour-band offsets
are approximations to the printed drawing. Overprinted contour
centre-lines at Pugelatz, Fuhrenberg and the Inselsberg ray cannot be
distinguished throughout; no hidden continuation is supplied.\par
\noindent\href{https://webdoc.sub.gwdg.de/ebook/e/2005/gausscd/html/kapitel_landv_karte.htm}{Hannover triangulation map, SUB Göttingen}.

The quoted letter also appears in the \textit{General-Bericht über die
mitteleuropäische Gradmessung für das Jahr 1865}, Berlin: Georg Reimer,
1866, pp.~23--24.\par
\noindent\href{https://books.google.com/books?id=VBNDAAAAcAAJ\&pg=PA24}{Earlier printed letter, Google Books}.

The editable text and mathematical typesetting are AI-transcribed
and AI-produced. Modern fonts, spacing and line breaks represent
the historical content without reproducing the original type.

\par\endgroup

\clearpage
\endgroup
\clearpage
\markboth{}{}
\renewcommand{\EdPrefix}{en-}
\pdfbookmark[-1]{Part II. English translation}{en-edition}
\hypertarget{part-en}{}\zlabel{part-en}
\begingroup
\pdfglyphtounicode{tfm:lmex10/parenleftbig}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightbig}{0029}
\pdfglyphtounicode{tfm:lmex10/braceleftbig}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightbig}{007D}
\pdfglyphtounicode{tfm:lmex10/summationdisplay}{2211}
\pdfglyphtounicode{tfm:lmex10/bracketleftBig}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketleftbig}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightBig}{005D}
\pdfglyphtounicode{tfm:lmex10/parenleftBig}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightBig}{0029}
\pdfglyphtounicode{tfm:lmex10/parenleftbigg}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightbigg}{0029}
\pdfglyphtounicode{tfm:lmex10/parenleftBigg}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightBigg}{0029}
\pdfglyphtounicode{tfm:lmex10/bracketrightbig}{005D}
\pdfglyphtounicode{tfm:lmex10/bracketleftbigg}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightbigg}{005D}
\pdfglyphtounicode{tfm:lmex10/bracketleftBigg}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightBigg}{005D}
\pdfglyphtounicode{tfm:lmex10/braceleftBig}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightBig}{007D}
\pdfglyphtounicode{tfm:lmex10/braceleftbigg}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightbigg}{007D}
\pdfglyphtounicode{tfm:lmex10/braceleftBigg}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightBigg}{007D}
\pdfglyphtounicode{tfm:eufm10/A}{D835 DD04}
\pdfglyphtounicode{tfm:eufm10/B}{D835 DD05}
\pdfglyphtounicode{tfm:eufm10/C}{212D}
\pdfglyphtounicode{tfm:eufm10/D}{D835 DD07}
\pdfglyphtounicode{tfm:eufm10/E}{D835 DD08}
\pdfglyphtounicode{tfm:eufm10/F}{D835 DD09}
\pdfglyphtounicode{tfm:eufm10/x}{D835 DD35}
\pdfglyphtounicode{tfm:eufm10/Y}{D835 DD1C}
\pdfglyphtounicode{tfm:eufm10/Z}{2128}
\pdfglyphtounicode{tfm:lmex10/radicalBig}{221A}
\pdfglyphtounicode{tfm:lmex10/radicalbig}{221A}
\pdfglyphtounicode{tfm:lmex10/radicalBigg}{221A}
\pdfglyphtounicode{tfm:lmex10/radicalbigg}{221A}
\pdfglyphtounicode{tfm:lmex10/integraltext}{222B}
\pdfglyphtounicode{tfm:lmex10/integraldisplay}{222B}
\newbox\GaussOldenburgBraceBody
\newbox\GaussOldenburgBraceMeasure
\GaussNewcommand{\GaussOldenburgMarkedBrace}[3]{%
  \pdfliteral direct{/Span << /ActualText <FEFF#1> >> BDC}%
  \hbox{$\nulldelimiterspace=0pt\relax
    \displaystyle\left#2\copy\GaussOldenburgBraceMeasure\right#3$}%
  \pdfliteral direct{EMC}%
}
\GaussNewcommand{\GaussOldenburgBraceAssembly}[2]{%
  \mathinner{\hbox{%
    \mathsurround=0pt\relax
    \setbox\GaussOldenburgBraceBody=\hbox{$\displaystyle#1$}%
    \setbox\GaussOldenburgBraceMeasure=\hbox{}%
    \ht\GaussOldenburgBraceMeasure=\ht\GaussOldenburgBraceBody
    \dp\GaussOldenburgBraceMeasure=\dp\GaussOldenburgBraceBody
    \GaussOldenburgMarkedBrace{007B}{\{}{.}%
    \copy\GaussOldenburgBraceBody
    #2%
  }}%
}
\GaussNewcommand{\GaussOldenburgBracePair}[1]{%
  \GaussOldenburgBraceAssembly{#1}{\GaussOldenburgMarkedBrace{007D}{.}{\}}}%
}
\GaussNewcommand{\GaussOldenburgLeftBrace}[1]{%
  \GaussOldenburgBraceAssembly{#1}{\kern\nulldelimiterspace}%
}
\GaussNewcommand{\GaussRightBrace}[1]{%
  \mathinner{\hbox{%
    \mathsurround=0pt\relax
    \setbox\GaussOldenburgBraceBody=\hbox{$\displaystyle#1$}%
    \setbox\GaussOldenburgBraceMeasure=\hbox{}%
    \ht\GaussOldenburgBraceMeasure=\ht\GaussOldenburgBraceBody
    \dp\GaussOldenburgBraceMeasure=\dp\GaussOldenburgBraceBody
    \kern\nulldelimiterspace
    \copy\GaussOldenburgBraceBody
    \GaussOldenburgMarkedBrace{007D}{.}{\}}%
  }}%
}
\GaussNewcommand{\GaussSquareBracketPair}[1]{%
  \mathinner{\hbox{%
    \mathsurround=0pt\relax
    \setbox\GaussOldenburgBraceBody=\hbox{$\displaystyle#1$}%
    \setbox\GaussOldenburgBraceMeasure=\hbox{}%
    \ht\GaussOldenburgBraceMeasure=\ht\GaussOldenburgBraceBody
    \dp\GaussOldenburgBraceMeasure=\dp\GaussOldenburgBraceBody
    \GaussOldenburgMarkedBrace{005B}{[}{.}%
    \copy\GaussOldenburgBraceBody
    \GaussOldenburgMarkedBrace{005D}{.}{]}%
  }}%
}
\pagestyle{empty}
\setlength{\parindent}{1.5em}
\GaussNewcommand{\GaussIXMathCopy}[2]{%
  \pdfliteral direct{/Span << /ActualText (#1) >> BDC}#2\pdfliteral direct{EMC}%
}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\begin{center}
{\Large Carl Friedrich Gauss\par}\medskip
{\LARGE Collected Works, Volume IX\par}\bigskip
{\large Geodetic Writings\par}\medskip
English translation\par
\end{center}
\section*{About this translation}
\noindent Carl Friedrich Gauss, \textit{Werke}, Volume IX, \textit{Geodesy. Continuation of Volume IV}. The Royal Society of Sciences at Göttingen issued the historical edition in 1903, with B. G. Teubner in Leipzig as distributor. L. Krüger prepared the volume with A. Börsch’s assistance. M. Brendel directed the general editorial work.

This English edition covers the historical preliminaries and pp.~1--528, with the Hanover foldout map and publisher's advertisement. OpenAI GPT-6.1 Sol (Ultra) produced the AI translation and typesetting from the editable transcription of the 1903 edition. The volume preserves the attributions of the historical texts, editorial remarks and illustrations.

\noindent\hyperlink{gaussix-sources}{Sources and textual notes}

\begingroup
\clearpage\thispagestyle{empty}
\noindent\makebox[\linewidth][c]{%
\begin{tikzpicture}
\draw[line width=.65pt] (0,0) rectangle (\textwidth,224mm);
\draw[line width=.3pt] (6mm,6mm) rectangle (\textwidth-6mm,218mm);
\node[anchor=north,inner sep=0pt,text width=\dimexpr\textwidth-16mm\relax,align=center] at (.5\textwidth,197mm) {%
{\Large\bfseries CARL FRIEDRICH GAUSS}\par\vspace{12mm}
{\Huge\bfseries COLLECTED WORKS}\par\vspace{16mm}
{\large\textls[200]{NINTH VOLUME}}\par\vspace{17mm}
{\footnotesize ISSUED}\par\vspace{8mm}
{\scriptsize BY THE}\par\vspace{9mm}
{\normalsize\bfseries ROYAL SOCIETY OF SCIENCES}\par\vspace{7mm}
{\scriptsize AT}\par\vspace{6mm}
{\large\textls[180]{GÖTTINGEN}}\par\vspace{28mm}
{\small DISTRIBUTED BY B. G. TEUBNER IN LEIPZIG}\par\vspace{3mm}
{\small 1903.}};
\end{tikzpicture}}\par
\clearpage\null
\clearpage\thispagestyle{empty}
\vspace*{76mm}
\begin{center}
{\Large CARL FRIEDRICH GAUSS COLLECTED WORKS}\par\vspace{12mm}
{\large VOLUME IX.}
\end{center}
\clearpage\null
\clearpage\thispagestyle{empty}
\begin{center}
\vspace*{10mm}
{\Large CARL FRIEDRICH GAUSS}\par\vspace{10mm}
{\Huge\bfseries COLLECTED WORKS}\par\vspace{14mm}
{\large\textls[200]{NINTH VOLUME.}}\par\vspace{11mm}
\includegraphics[trim=12bp 14bp 14bp 27bp,clip,width=44mm]{en_gauss_title_vignette_1870.jpg}\par\vspace{18mm}
{\footnotesize ISSUED}\par\vspace{3mm}
{\scriptsize BY THE}\par\vspace{3mm}
{\small ROYAL SOCIETY OF SCIENCES}\par\vspace{3mm}
{\scriptsize AT}\par\vspace{4mm}
{\large\textls[180]{GÖTTINGEN.}}\par\vspace{3mm}
{\small DISTRIBUTED BY B. G. TEUBNER IN LEIPZIG.}\par\vspace{3mm}
{\small 1903.}
\end{center}
\clearpage\null
\endgroup

\clearpage
\begin{center}
{\Large DETERMINATION}\par\vspace{8mm}
{\small OF THE}\par\vspace{8mm}
{\LARGE\textls[100]{DIFFERENCE IN LATITUDE}}\par\vspace{8mm}
{\small BETWEEN THE}\par\vspace{7mm}
{\large OBSERVATORIES OF GÖTTINGEN AND ALTONA}\par\vspace{7mm}
{\small BY}\par\vspace{7mm}
{\normalsize OBSERVATIONS WITH RAMSDEN'S ZENITH SECTOR}\par\vspace{7mm}
{\small BY}\par\vspace{7mm}
{\large\textls[100]{CARL FRIEDRICH GAUSS,}}\par\smallskip
{\scriptsize
KNIGHT OF THE GUELPHIC ORDER AND THE ORDER OF THE DANNEBROG;\\
ROYAL BRITISH-HANOVERIAN COURT COUNCILLOR;\\
PROFESSOR OF ASTRONOMY AND DIRECTOR OF THE OBSERVATORY IN GÖTTINGEN;\\
MEMBER OF THE ACADEMIES AND SOCIETIES OF BERLIN, COPENHAGEN, EDINBURGH, GÖTTINGEN,
LONDON, MUNICH, NAPLES, PARIS, ST PETERSBURG, AND STOCKHOLM, AND OF THE
AMERICAN, ITALIAN, COURLAND, AND LONDON ASTRONOMICAL SOCIETIES, AMONG OTHERS.
}\par\vspace{15mm}
\rule{.35\textwidth}{.4pt}\par\medskip
{\large\textls[170]{GÖTTINGEN,}}\par\medskip
PUBLISHED BY VANDENHOECK AND RUPRECHT.\par\medskip
1828.
\end{center}
\vfill\noindent IX.\hfill 1\par

\clearpage
\null

\clearpage
\begin{center}
{\LARGE\textls[170]{CONTENTS.}}\par\medskip
\rule{.09\textwidth}{.4pt}
\end{center}
\noindent Introduction\dotfill p.\quad 5\par
\noindent\makebox[8mm][r]{I.}\quad The Stars Observed.\dotfill \quotedblbase\quad 8\par
\noindent\makebox[8mm][r]{II.}\quad The Observations\dotfill \quotedblbase\quad 10\par
\noindent\makebox[8mm][r]{III.}\quad Results\dotfill \quotedblbase\quad 29\par
\noindent\hspace*{12mm}\begin{minipage}{\dimexpr\textwidth-24mm\relax}
Simplest combination of the observations for determining the difference in latitude, Art.\ 1.
Accuracy of the observations, Art.\ 2. Collimation error, Art.\ 3.
Absolutely most advantageous combination of the observations, Art.\ 4---7.
Allowance for irregular errors of graduation, Art.\ 8---11. Positions of the observing sites, Art.\ 12.
Determination of the absolute altitude of the pole at the Göttingen Observatory from observations
of the Pole Star with \textsc{Reichenbach}'s meridian circle, Art.\ 13---17.
Final result of the Hanoverian arc measurement, Art.\ 18---20.
Comparison of the declinations of the zenith stars observed with the determinations
of \textsc{Bradley} and \textsc{Piazzi}, Art.\ 21.
\end{minipage}\par
\noindent\makebox[8mm][r]{IV.}\quad Determination of the Latitude of the Seeberg Observatory\dotfill \quotedblbase\quad 52\par
\noindent Supplement to [Art.\ 20] p.\ 48\dotfill \quotedblbase\quad 56\par
\begin{center}\rule{.23\textwidth}{.4pt}\end{center}
\vfill\begin{flushright}$1^{\ast}$\end{flushright}

\clearpage
\null

\clearpage
\vspace*{12mm}
\begin{center}
{\large DETERMINATION OF THE DIFFERENCE IN LATITUDE}\par\medskip
{\small BETWEEN}\par\medskip
{\large THE OBSERVATORIES OF GÖTTINGEN AND ALTONA\\
BY OBSERVATIONS\\
WITH RAMSDEN'S ZENITH SECTOR.}\par\medskip
\rule{.12\textwidth}{.4pt}\par\bigskip
{\large INTRODUCTION.}
\end{center}

The chain of triangles that I ran through the Kingdom of Hanover along the Göttingen meridian
in the years 1821---1824 connects the observatories of Göttingen and Altona trigonometrically
with the utmost precision. These measurements will be published in detail in due course.
I note here only that the absolute magnitudes are based on the baseline measured in Holstein
with the utmost precision by Professor \textsc{Schumacher}, to which the system of triangles
is connected by the Hamburg-Hohenhorn side. The orientation is based on observations with the
Göttingen transit telescope, since the observatory and the northern meridian mark are themselves
triangulation points. By a remarkable coincidence, the observatories of Göttingen and Altona
lie on the same meridian to within less than the width of a house. Although the absolute
altitudes of the pole have been determined by observations with fixed meridian instruments,
it was nevertheless important to determine the difference in latitude by another method with
one and the same instrument, and I was fortunate

\clearpage
\noindent\makebox[10mm][l]{6}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize DETERMINATION OF THE\,\quotedblbase\,DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\par
\noindent to be able to use for this purpose the excellent zenith sector of \textsc{Ramsden},
which, as is well known, was used for a similar purpose in the English arc measurement.
The observations I made with it in the spring of 1827 and their results are the principal
subject of this work.

When many stars have to be observed in succession, observations with this instrument can
hardly be made without the help of a practised assistant. Professor \textsc{Schumacher} was
therefore kind enough, with the consent of His Majesty the King of Denmark, to assign Engineer
Lieutenant von \textsc{Nehus}[\textsuperscript{*})] to the observations at both sites. This very
skilful observer continuously attended to the reading of the micrometer screw and the adjustment
of the plumb line, while I myself observed the crossings of the meridian wires and set the wire
perpendicular to the meridian on the stars. Only on the first two nights of observation at
Altona was the former task performed by another assistant. Those observations have therefore
been left out, especially since experience confirmed that different people judged the bisection
of the points by the plumb line differently.

The instrument is sufficiently well known from \textsc{Mudge}'s detailed description.
In Göttingen it could be set up in the observatory itself, under the eastern meridian slit.
In Altona this was impracticable. It was therefore set up in Professor \textsc{Schumacher}'s
garden, where the observatory itself stands, under the same observing tent that
\textsc{Mudge} used in England. The stability of the mounting on driven piles left nothing
to be desired. The levelling of the vertical axis was checked daily, and usually almost nothing
was found to need adjustment. The same applies to the horizontal axis.

To bring the plane of the limb into the meridian, we used the southern meridian mark in
Göttingen. It stands in the meridian of the western slit, but its azimuth at the site of the
sector could be calculated with the greatest precision. No similar means could be used in
Altona. There the limb was first brought, with the help of the known absolute time and by means
of a culminating star, very nearly into the

\vfill\noindent\rule{.24\textwidth}{.4pt}\par
{\footnotesize\noindent [\textsuperscript{*}) Manuscript note:] \textsc{Nehus} died of influenza that had receded, 17 April 1844.\par}

\clearpage
\noindent\mbox{}\hfill INTRODUCTION.\hfill 7\par
\noindent meridian. Observing several stars over the full extent of the limb then readily gave
the small correction still needed for the setting. As already mentioned, the crossings of the
meridian wires by the stars culminating at the sector were also observed each night, and the
right ascensions of the stars were known. This afforded a continual and reliable check of
the correct setting in the meridian, and only once was a slight readjustment necessary.
As a rule the position of the limb was alternated from night to night, east or west. It was
only toward the end of the observations, in order to distribute the number of observations
fairly evenly between the two positions, that we sometimes departed from this rule and turned
the sector once or several times in a single night.

The readings of the barometer and of the inside and outside thermometers were recorded at
least three times each night, at the beginning, middle, and end of the observations.
Following \textsc{Mudge}'s example, the difference in temperature at the top and bottom of
the sector was also recorded, since it changes the limb and the radius in unequal proportions.
It hardly needs separate mention that every other precaution required by the design of the
instrument was carefully observed, for example, keeping the vessel of water in which the plumb
bob hangs properly filled, keeping the same threads of the micrometer screw in play as far as
possible, and the like. For each star the plumb line was set afresh on the upper point
(the centre of the graduated arc), independently of the preceding setting. The setting on the
nearest division (or the two nearest divisions) was generally repeated several times, and the
mean was taken of the several readings of the micrometer screw, which usually agreed to within
a few decimal fractions of a second.

\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{18mm}
\begin{center}
{\large I.}\par\medskip
{\Large THE STARS OBSERVED.}
\end{center}

At first I had selected 38 stars suitably placed for observation. Toward the end of the
observations at Göttingen I added five others, fearing that unfavourable weather might delay
the end of the observations at Altona so much that a considerable number of the original stars,
now culminating by daylight, could not be observed often enough. This fear proved justified
only to a small degree, and only one star was observed at Altona on one side alone. I give here
the mean positions of these stars, reduced to the beginning of 1827. The declinations are the
results yielded by the observations with the zenith sector itself. For the right ascensions,
which need not be determined with the utmost precision for the present purpose, the basis
is usually only a single observation with the meridian circle, whose reduction Mr.\
\textsc{von Heiligenstein} kindly calculated. For convenience I designate the stars by
consecutive numbers. Nos.\ 8, 13, 15, and 31 are double stars. For the first the following star
was always set on the wire, and for the next two the midpoint. In No.\ 31 the companion is so
faint that it remained invisible in the sector telescope, even when the field was darkened
as a trial. Professor \textsc{Schumacher}, however, noticed it immediately in the brighter
telescope of the \textsc{Reichenbach} meridian circle, although at the time we did not know
that other astronomers had already recognized this star as double.

\clearpage
\noindent\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize DETERMINATION OF THE DIFFERENCE IN LATITUDE ETC.\quad I.\quad THE STARS OBSERVED.}\makebox[10mm][r]{9}\par
\begin{center}
\begin{minipage}[t]{.49\textwidth}\centering
{\scriptsize\setlength{\tabcolsep}{1.2pt}\GaussNewcommand{\arraystretch}{1.2}\begin{tabular}{r|l|rrr|rrr|}
\multicolumn{2}{c|}{Designation}&\multicolumn{3}{c|}{R.A. 1827}&\multicolumn{3}{c|}{Decl. 1827}\\\hline
1&24 Canum&$13^{\mathrm h}$&$27^{\mathrm m}$&$22^{\mathrm s}{,}39$&$49^\circ$&$54'$&$11''{,}62$\\
2&83 Ursae&&$34$&$9{,}77$&$55$&$33$&$34{,}98$\\
3&$\eta$ Ursae&&$40$&$42{,}86$&$50$&$10$&$46{,}20$\\
4&86 Ursae&&$47$&$28{,}48$&$54$&$34$&$55{,}55$\\
5&&&$50$&$45{,}55$&$55$&$25$&$59{,}22$\\
6&P. 13. 289&&$55$&$19{,}44$&$46$&$35$&$39{,}14$\\
7&13 Bootis&$14$&$1$&$49{,}02$&$50$&$16$&$43{,}44$\\
8&$\varkappa$ Bootis seq.&&$7$&$16{,}93$&$52$&$36$&$7{,}47$\\
9&P. 14. 56&&$12$&$5{,}39$&$56$&$13$&$36{,}51$\\
10&$\theta$ Bootis&&$19$&$18{,}40$&$52$&$39$&$12{,}05$\\
11&P. 14. 131&&$27$&$50{,}42$&$53$&$39$&$33{,}02$\\
12&P. 14. 164&&$35$&$24{,}18$&$52$&$58$&$55{,}66$\\
13&39 Bootis med.&&$43$&$48{,}37$&$49$&$26$&$9{,}46$\\
14&P. 14. 235&&$50$&$38{,}71$&$50$&$20$&$22{,}49$\\
15&44 Bootis med.&&$58$&$5{,}30$&$48$&$19$&$52{,}47$\\
16&&$15$&$7$&$8{,}12$&$49$&$13$&$46{,}68$\\
17&P. 15. 39&&$10$&$33{,}95$&$51$&$34$&$53{,}72$\\
18&&&$15$&$0{,}55$&$52$&$35$&$5{,}87$\\
19&&&$21$&$50{,}88$&$54$&$37$&$34{,}87$\\
20&&&$30$&$42{,}13$&$54$&$29$&$54{,}30$\\
21&&&$38$&$9{,}07$&$52$&$54$&$37{,}09$\\
22&&&$42$&$14{,}32$&$46$&$16$&$4{,}70$\\
\end{tabular}}\end{minipage}\hfill
\begin{minipage}[t]{.49\textwidth}\centering
{\scriptsize\setlength{\tabcolsep}{1.2pt}\GaussNewcommand{\arraystretch}{1.2}\begin{tabular}{r|l|rrr|rrr}
\multicolumn{2}{c|}{Designation}&\multicolumn{3}{c|}{R.A. 1827}&\multicolumn{3}{c|}{Decl. 1827}\\\hline
23&&$15^{\mathrm h}$&$48^{\mathrm m}$&$16^{\mathrm s}{,}24$&$56^\circ$&$20'$&$27''{,}00$\\
24&&&$54$&$10{,}23$&$50$&$22$&$39{,}41$\\
25&$\theta$ Draconis&&$58$&$39{,}70$&$59$&$1$&$47{,}14$\\
26&&$16$&$4$&$24{,}06$&$50$&$38$&$13{,}12$\\
27&P. 16. 33&&$7$&$24{,}92$&$46$&$20$&$17{,}04$\\
28&P. 16. 56&&$11$&$34{,}31$&$53$&$40$&$13{,}41$\\
29&&&$16$&$2{,}19$&$52$&$27$&$11{,}06$\\
30&&&$20$&$38{,}75$&$55$&$36$&$4{,}73$\\
31&&&$26$&$34{,}90$&$45$&$58$&$5{,}85$\\
32&16 Draconis&&$32$&$6{,}42$&$53$&$15$&$3{,}64$\\
33&&&$37$&$53{,}85$&$50$&$16$&$13{,}67$\\
34&&&$42$&$1{,}51$&$57$&$5$&$37{,}79$\\
35&&&$45$&$2{,}26$&$46$&$56$&$48{,}53$\\
36&P. 16. 253&&$49$&$21{,}51$&$46$&$49$&$22{,}01$\\
37&P. 16. 291&&$56$&$11{,}73$&$56$&$56$&$42{,}35$\\
38&P. 16. 310&$17$&$0$&$15{,}10$&$49$&$2$&$47{,}09$\\
39&P. 17. 20&&$4$&$23{,}12$&$58$&$29$&$49{,}33$\\
40&P. 17. 38&&$8$&$1{,}46$&$56$&$52$&$21{,}74$\\
41&74 Herculis&&$15$&$28{,}30$&$46$&$24$&$52{,}90$\\
42&P. 17. 120&&$20$&$53{,}56$&$57$&$10$&$13{,}11$\\
43&$\beta$ Draconis&&$26$&$31{,}90$&$52$&$25$&$57{,}91$\\
&&&&&&&\\
\end{tabular}}\end{minipage}
\end{center}
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{18mm}
\begin{center}
{\large II.}\par\medskip
{\Large THE OBSERVATIONS.}
\end{center}

A complete printing of the journal in its original form, which would have more than doubled
the length of this work, seemed unnecessary to me. I therefore give the observations at once
in order by star.

The first column contains the zenith distances as given by the instrument, that is, the mere
reduction of the reading. Northern zenith distances are taken as positive, southern ones as negative.

The second column gives the combined effect of refraction and the unequal expansion of the
instrument owing to the difference in temperature between its upper and lower parts. The extreme
differences that occurred were $+1^\circ{,}2$ Réaum.\ (the upper thermometer reading higher) and
$-0^\circ{,}6$. To obtain a result suitable for judging how well the observations agree with
one another, I took the trouble to compute the amount for each individual observation, taking
advantage of a few minor computational shortcuts that readily presented themselves.

The third column contains the reduction to the mean position at the beginning of the year
for aberration, nutation, and precession. For some stars the proper motion is added as well.
Specifically, the annual proper motion in declination is taken to be
\begin{center}
\begin{tabular}{@{}lr@{\quad}c@{\quad}l@{}}
for&10&.\ .\ .\ .\ .\ .\ .&$-0''{,}42$\\
&25&.\ .\ .\ .\ .\ .\ .&$+0{,}33$\\
&37&.\ .\ .\ .\ .\ .\ .&$+0{,}38$.
\end{tabular}
\end{center}

\clearpage
\noindent\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize DETERMINATION OF THE DIFFERENCE IN LATITUDE ETC.\quad II.\quad THE OBSERVATIONS.}\makebox[10mm][r]{11}\par
\noindent For the first two stars the proper motion has long been established. In No.\ 37 it
emerges from comparison with \textsc{Piazzi}'s determination in such a way that, assuming the
latter is correct, it cannot be doubted\textsuperscript{*}). \textsc{Baily}'s valuable tables
are the basis of the calculation of aberration, nutation, and precession. From them an
ephemeris at ten-day intervals was calculated for each star with the help of Messrs.\
von \textsc{Nehus} and \textsc{Petersen}, and interpolation was carried out in it with allowance
for the second differences.

Finally, the fourth column contains the sum of the first three, hence the true zenith
distance, still affected only by the collimation error, for the mean position at the
beginning of 1827 as obtained from each individual observation.

\medskip\noindent\rule{.24\textwidth}{.4pt}\par
{\footnotesize
\noindent\textsuperscript{*}) The correctness of \textsc{Piazzi}'s determination of this star,
based on 8 observations, is corroborated by its close agreement with the value in the earlier
edition of his catalogue, from 1803, which was based on 6 observations. The exact magnitude of
the proper motion nevertheless remains somewhat uncertain, since the year corresponding to the
mean of the observations is unknown. It is remarkable to find this considerable proper motion
in a star of the 7th magnitude. No.\ 11 also seems to deserve the attention of astronomers in
this respect.\par}
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\begingroup
\setlength{\arraycolsep}{2.2pt}
\setlength{\tabcolsep}{0pt}
\GaussNewcommand{\arraystretch}{1.00}
\def\ixStar#1{\par\noindent\hfill{\normalsize\textls[80]{#1}}\hfill\null\par\smallskip}
\footnotesize

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 12}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\makebox[12mm][r]{}\par\medskip

\vspace*{.19\textheight}
\ixStar{1.\quad (24 Canum Venaticorum)}
\noindent
\par\medskip

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 14}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\makebox[12mm][r]{}\par\medskip

\noindent%
\par\medskip
\ixStar{8.\quad (\(\kappa\) Bootis, following star)}
\noindent%
\par\medskip

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 16}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\makebox[12mm][r]{}\par\medskip

\ixStar{11.\quad (Piazzi 14.131)}
\noindent%
\par\medskip
\noindent\textbf{IX.}\hfill 3\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 18}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\makebox[12mm][r]{}\par\medskip

\ixStar{16.}
\noindent%
\par\medskip
\noindent\hfill \(3^{*}\)\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 20}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\makebox[12mm][r]{}\par\medskip

\ixStar{21.}
\noindent%
\par\medskip

\par
\endgroup

\clearpage
\noindent\makebox[10mm][l]{22}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\par
\begin{center}26.\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}\hfill\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limb west.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}\hfill\begin{minipage}[t]{.495\textwidth}\centering Altona. Limb west.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}27.\quad (Piazzi 16.33)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}\hfill\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limb west.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}\hfill\begin{minipage}[t]{.495\textwidth}\centering Altona. Limb west.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}28.\quad (Piazzi 16.56)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}\hfill\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limb west.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\clearpage
\noindent\mbox{}\hfill II.\quad THE OBSERVATIONS.\hfill 23\par

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}\hfill\begin{minipage}[t]{.495\textwidth}\centering Altona. Limb west.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}29.\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}30.\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\clearpage
\noindent\makebox[10mm][l]{24}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\par
\begin{center}31.\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}32.\quad (16 Draconis)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}33.\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\clearpage
\noindent\mbox{}\hfill II.\quad THE OBSERVATIONS.\hfill 25\par

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\noindent IX.\hfill 4\par

\clearpage
\noindent\makebox[10mm][l]{26}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\par
\begin{center}36.\quad (Piazzi 16.253)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}37.\quad (Piazzi 16.291)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\clearpage
\noindent\mbox{}\hfill II.\quad THE OBSERVATIONS.\hfill 27\par

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}41.\quad (74 Herculis)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{flushright}$4^{\ast}$\end{flushright}

\clearpage
\noindent\makebox[10mm][l]{28}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize DETERMINATION OF THE DIFFERENCE IN LATITUDE ETC.\quad II. THE OBSERVATIONS.}\par

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}43.\quad ($\beta$ Draconis)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Limb east.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}\rule{.23\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{18mm}
\begin{center}
{\large III.}\par\medskip
{\Large RESULTS.}\par\medskip
\rule{.09\textwidth}{.4pt}\par\bigskip
1.
\end{center}

The simplest way to combine the observations into a result for
the difference in latitude between the observing sites is to consider each star
separately. If, with the limb to the east and to the west respectively,
the observed zenith distances in Göttingen are $a$ and $a'$, and in Altona $b$ and $b'$, then
the difference in latitude is $=\frac12(a+a')-\frac12(b+b')$. We therefore obtain as
many results as there are stars with complete observations. Our observations yield
42 results, since only No.\ 5 is excluded, having been observed at Altona in just one limb position.

Were the observations on which the determinations $a$, $a'$, $b$, $b'$ are based
equally numerous for all stars, all the individual results
for the difference in latitude would be regarded as equally reliable, and hence the
simple arithmetic mean would be the most probable final result. In our
observations the counts vary. The results must therefore be assigned
unequal weights according to the number of
observations.

If we allow ourselves to regard the errors of all the individual observations as
independent of one another, take the weight of a single observation
as the unit, and denote the numbers of observations contributing to
the determinations $a$, $a'$, $b$, $b'$ by $\alpha$, $\alpha'$, $\beta$, $\beta'$, then
we can express the weight of the result $\frac12a+\frac12a'-\frac12b-\frac12b'$

\clearpage
\noindent\makebox[10mm][l]{30}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\par

\noindent in the form
\[
\frac{4}{\dfrac1\alpha+\dfrac1{\alpha'}+\dfrac1\beta+\dfrac1{\beta'\mathord{\text{\raisebox{.3ex}{.}}}}}
\]
using the usual reasoning. Our 42 results and their weights are
as follows:

\begin{center}
{\small\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.05}
\begin{tabular}{r|c|c||r|c|c}
Star& Difference in latitude& Weight& Star& Difference in latitude& Weight\\
\cline{1-3}\cline{4-6}
$1$&$2^\circ0'56''{,}65$&$4{,}44$&$23$&$2^\circ0'56''{,}45$&$5{,}71$\\
$2$&$57{,}07$&$5{,}51$&$24$&$56{,}53$&$5{,}71$\\
$3$&$57{,}36$&$6{,}22$&$25$&$56{,}71$&$6{,}00$\\
$4$&$55{,}85$&$4{,}80$&$26$&$57{,}88$&$6{,}00$\\
$6$&$57{,}81$&$3{,}69$&$27$&$57{,}17$&$2{,}61$\\
$7$&$56{,}11$&$5{,}71$&$28$&$56{,}39$&$5{,}71$\\
$8$&$56{,}03$&$6{,}46$&$29$&$55{,}51$&$4{,}00$\\
$9$&$56{,}07$&$3{,}78$&$30$&$56{,}37$&$5{,}71$\\
$10$&$55{,}46$&$6{,}46$&$31$&$57{,}11$&$5{,}71$\\
$11$&$55{,}35$&$5{,}27$&$32$&$55{,}78$&$6{,}00$\\
$12$&$56{,}05$&$5{,}27$&$33$&$56{,}31$&$5{,}45$\\
$13$&$57{,}78$&$5{,}45$&$34$&$57{,}19$&$6{,}00$\\
$14$&$57{,}19$&$5{,}92$&$35$&$56{,}06$&$5{,}00$\\
$15$&$56{,}65$&$5{,}71$&$36$&$57{,}48$&$5{,}45$\\
$16$&$55{,}85$&$5{,}00$&$37$&$57{,}24$&$5{,}71$\\
$17$&$55{,}92$&$6{,}13$&$38$&$56{,}62$&$5{,}45$\\
$18$&$55{,}78$&$5{,}92$&$39$&$58{,}57$&$2{,}18$\\
$19$&$56{,}40$&$5{,}64$&$40$&$55{,}75$&$2{,}67$\\
$20$&$56{,}24$&$5{,}45$&$41$&$56{,}61$&$3{,}24$\\
$21$&$55{,}48$&$5{,}33$&$42$&$56{,}64$&$2{,}76$\\
$22$&$56{,}59$&$5{,}33$&$43$&$56{,}82$&$2{,}86$\\
\end{tabular}}
\end{center}

The mean of these 42 determinations, taking into account the differences
in weight, is
\[
2^\circ0'56''{,}52
\]
and the weight of this result is $=213{,}42$.

\begin{center}2.\end{center}

If $n$ different determinations of a quantity have yielded the values $A$, $A'$, $A''$
etc.\ with weights $p$, $p'$, $p''$ etc., and if $A^\ast$ denotes the mean calculated
with these weights and $M$ denotes the sum
\[
p(A-A^\ast)^2+p'(A'-A^\ast)^2+p''(A''-A^\ast)^2+\text{etc.}
\]
then, by the more general theorem in the Theoria Combinationis
Observationum, Art.\ 38,

\clearpage
\noindent\mbox{}\hfill III.\quad RESULTS.\hfill 31\par
\[
\sqrt{\frac{M}{n-1}}
\]
gives an approximate value of the mean error of an observation of the same
kind whose weight is $=1$. Applying this rule to
our case gives $M=103{,}4126$ and hence the mean error of an observation
\[
\sqrt{\frac{103{,}41}{41}}=1''{,}5882.
\]

The mean error to be expected in our result for the difference in latitude
is obtained by dividing the mean error of an observation
by the square root of the weight of that result. It follows from the above
value that this error is $=0''{,}1087$.

\begin{center}3.\end{center}

For each star, the observations give a collimation error of the instrument
in Göttingen $=\frac12(a'-a)$ with weight $\dfrac{4\alpha\alpha'}{\alpha+\alpha'}$, and in
Altona $=\frac12(b'-b)$ with weight $\dfrac{4\beta\beta'}{\beta+\beta'}$. The following table gives these
values.

\begin{center}
{\small\setlength{\tabcolsep}{10pt}\GaussNewcommand{\arraystretch}{1.05}
\begin{tabular}{r||c|c||c|c}
Star&\multicolumn{2}{c||}{\textls[120]{Göttingen.}}&\multicolumn{2}{c}{\textls[120]{Altona.}}\\
&Coll. err.&Weight&Coll. err.&Weight\\
\hline
$1$&$3''{,}77$&$8{,}89$&$1''{,}58$&$8{,}89$\\
$2$&$3{,}44$&$12{,}92$&$1{,}19$&$9{,}60$\\
$3$&$3{,}69$&$12{,}92$&$1{,}65$&$12{,}00$\\
$4$&$3{,}76$&$12{,}00$&$0{,}91$&$8{,}00$\\
$5$&$3{,}73$&$12{,}00$&\textemdash&\textemdash\\
$6$&$3{,}46$&$12{,}00$&$2{,}35$&$5{,}33$\\
$7$&$4{,}10$&$12{,}00$&$1{,}69$&$10{,}91$\\
$8$&$4{,}10$&$14{,}00$&$0{,}90$&$12{,}00$\\
$9$&$3{,}75$&$12{,}92$&$1{,}99$&$4{,}00$\\
$10$&$3{,}99$&$14{,}00$&$1{,}26$&$12{,}00$\\
$11$&$3{,}19$&$12{,}92$&$1{,}39$&$8{,}89$\\
$12$&$3{,}06$&$12{,}92$&$0{,}87$&$8{,}89$\\
$13$&$3{,}48$&$12{,}00$&$2{,}04$&$10{,}00$\\
$14$&$3{,}67$&$12{,}92$&$1{,}30$&$10{,}91$\\
$15$&$3{,}87$&$12{,}00$&$1{,}36$&$10{,}91$\\
$16$&$3{,}50$&$10{,}00$&$1{,}77$&$10{,}00$\\
$17$&$3{,}53$&$14{,}00$&$0{,}74$&$10{,}91$\\
$18$&$3{,}63$&$12{,}92$&$0{,}68$&$10{,}91$\\
$19$&$3{,}42$&$11{,}67$&$1{,}38$&$10{,}91$\\
$20$&$3{,}66$&$10{,}91$&$0{,}84$&$10{,}91$\\
$21$&$3{,}45$&$9{,}60$&$1{,}26$&$12{,}00$\\
$22$&$3{,}10$&$9{,}60$&$2{,}96$&$12{,}00$\\
$23$&$4{,}49$&$10{,}91$&$1{,}42$&$12{,}00$\\
\end{tabular}}
\end{center}

\begingroup
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\def\ixrad{\mathord{\vcenter{\hbox{\Large\(\surd\)}}}}
\def\ixangle#1#2#3{%
  \makebox[1.95em][r]{\(#1\)}%
  \makebox[1.45em][r]{\(#2\)}%
  \makebox[3.10em][r]{\(#3\)}}
\def\ixobsCount#1#2{\makebox[.8em][r]{#1}\enspace\makebox[2.6em][c]{#2}}
\def\ixobs#1#2#3#4#5#6#7#8#9{%
  #1 & \(\left\{\begin{array}{@{}l@{\enspace}l@{}}
  \text{Direct}&\ixangle{#2}{#3}{#4}\\
  \text{Reflected}&\ixangle{#5}{#6}{#7}
  \end{array}\right.\) &
  \begin{tabular}{@{}l@{}}#8\\#9\end{tabular}}

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 32}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\makebox[12mm][r]{}\par\medskip

{\small
\setlength{\arraycolsep}{.85em}
\[
\begin{array}{r||r|r||r|r}
\smash{\raisebox{-.7ex}{Star}}&
\multicolumn{2}{c||}{\text{\normalsize\textls[100]{Göttingen.}}}&
\multicolumn{2}{c}{\text{\normalsize\textls[100]{Altona.}}}\\
&\text{Coll. err.}&\text{Weight}&\text{Coll. err.}&\text{Weight}\\
\hline
24&3''{,}93&10{,}91&1''{,}21&12{,}00\\
25&3{,}88&12{,}00&0{,}83&12{,}00\\
26&3{,}54&12{,}00&0{,}76&12{,}00\\
27&4{,}44&4{,}00&1{,}97&7{,}50\\
28&3{,}27&10{,}91&0{,}95&12{,}00\\
29&3{,}89&6{,}00&1{,}15&12{,}00\\
30&4{,}54&10{,}91&1{,}70&12{,}00\\
31&4{,}52&10{,}91&1{,}73&12{,}00\\
32&3{,}26&12{,}00&1{,}13&12{,}00\\
33&3{,}49&10{,}91&1{,}11&10{,}91\\
34&4{,}58&12{,}00&1{,}66&12{,}00\\
35&3{,}61&10{,}00&1{,}37&10{,}00\\
36&4{,}33&12{,}00&1{,}34&10{,}00\\
37&3{,}97&12{,}00&1{,}91&10{,}91\\
38&3{,}52&12{,}00&1{,}56&10{,}00\\
39&4{,}16&3{,}00&1{,}45&8{,}00\\
40&5{,}04&4{,}80&1{,}02&6{,}00\\
41&3{,}46&4{,}80&1{,}75&10{,}00\\
42&3{,}84&4{,}00&2{,}45&8{,}89\\
43&4{,}40&4{,}00&1{,}01&10{,}00
\end{array}
\]
\par
}

The mean values are as follows:
\begin{center}
\begin{tabular}{@{}l@{\qquad}r@{\enspace}l@{}}
Collimation error in Göttingen & \(3''{,}75\) & with weight \(455{,}17\)\\
Collimation error in Altona & \(1{,}40\) & with weight \(432{,}18\).
\end{tabular}
\end{center}

That the collimation error really changed is evident, and there can be
no doubt that the change occurred during transport, even though every
possible precaution was taken.

\begin{center}\textbf{4.}\end{center}

Although the result obtained for the difference in latitude is entirely
satisfactory, it is worth observing, at least on theoretical grounds,
that the combination of the observations used in Art. 1 is still not
the most advantageous possible unless every star at each site was observed
as often in one position of the sector as in the other. In fact, the
determination of the true zenith distance in Göttingen
by the formula \(\tfrac12(a+a')\) has weight
\(\dfrac{4\alpha\alpha'}{\alpha+\alpha'}\). If the collimation error in Göttingen were known exactly
and were \(=f\),
the determination of the true zenith distance there by the formula
\[
\frac{\alpha(a+f)+\alpha'(a'-f)}{\alpha+\alpha'}
\]

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{III.\quad RESULTS.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 33}\par\medskip

\noindent would have weight \(\alpha+\alpha'=\dfrac{4\alpha\alpha'}{\alpha+\alpha'}+
\dfrac{(\alpha-\alpha')^2}{\alpha+\alpha'}\), i.\ e. a greater weight than by the
other method, whenever \(\alpha\) and \(\alpha'\) are unequal. The same holds for
the true zenith distance in Altona, and in this way even observations made
in only one position (such as those of No. 5) would contribute, however slightly,
to improving the precision. The collimation errors at the two sites are
indeed known without \textls[100]{absolute} precision, but it is easy
to see that using the mean values found for them reduces the weight
only very slightly.

\begin{center}\textbf{5.}\end{center}

To obtain a pure result that fully satisfies the requirements of rigorous
theory, however, one must treat the determination of the difference in
latitude, the collimation errors, and the true zenith distances of the
individual stars at one of the two sites as a single problem, in which these unknown
quantities (46 in our case) are to be derived from all the observed quantities
(171) that they determine, by means of as many equations, combined according
to the rules of the calculus of probabilities. If we set the collimation errors
in Göttingen and Altona \(=f\) and \(g\), the difference in latitude \(=h\), and the
true zenith distance of a star in Göttingen \(=k\), the observations of
that star give the four equations with weights
\(\alpha,\alpha',\beta,\beta'\):
\[
\begin{aligned}
a&=k-f\\
a'&=k+f\\
b&=k-g-h\\
b'&=k+g-h.
\end{aligned}
\]

It is scarcely necessary to recall that, to ease the calculation, it is
preferable to introduce, in place of those unknown quantities, the corrections
still to be applied to the values already determined to a close approximation.
If the symbols \(f^0,g^0,h^0,k^0\) denote these approximate values,
one may take
\[
k^0=\frac{\alpha(a+f^0)+\alpha'(a'-f^0)+\beta(b+g^0+h^0)+\beta'(b'-g^0+h^0)}
{\alpha+\alpha'+\beta+\beta'}.
\]

Following that prescription (which should never be lost sight of when applying the method
\par\smallskip
\noindent\textbf{IX.}\hfill 5\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 34}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\makebox[12mm][r]{}\par\medskip

\noindent of least squares to cases of even moderate complexity), and using
a suitable \textls[100]{indirect} method of solution, turns a task that would
be intolerably lengthy without the prescription and with direct elimination
into an easy exercise.

\begin{center}\textbf{6.}\end{center}

This calculation, which need not be set out in detail here, yields no
appreciable corrections to the earlier determinations. The correction to
the difference in latitude is \(=-0''{,}014\),
the correction to the collimation error in Göttingen \(=+0''{,}012\), and the
correction to the collimation error in Altona \(=-0''{,}014\). Hence the new
determinations are
\begin{center}
\begin{tabular}{@{}l@{\quad}r@{\enspace}c@{\enspace}l@{}}
Difference in latitude & \(2^\circ0'56''{,}51\), & Weight & \(=217{,}67\)\\
Collimation error in Göttingen & \(3{,}76\) & » & \(\phantom{=}457{,}03\)\\
Collimation error in Altona & \(1{,}39\) & » & \(\phantom{=}437{,}64\).
\end{tabular}
\end{center}

The changes in the true zenith distances of the individual stars in Göttingen
adopted as a basis according to the prescription in the preceding article
are likewise nearly all below \(0''{,}01\). It would be superfluous to list the
resulting values here, since these are the values from which the stellar
declinations given above were derived, on the assumption that the altitude of the
pole at the observing site was \(51^\circ31'47''{,}92\). Here we give, however, the differences
that remain after substituting the values found into the
171 equations.

{\small
\[
\begin{array}{@{}c|c||c|c||c|c||c|c@{}}
\text{Star}&\text{Difference}&\text{Star}&\text{Difference}&
\text{Star}&\text{Difference}&\text{Star}&\text{Difference}\\[.8ex]
1&+0''{,}07&5&+0''{,}03&9&-0''{,}06&13&+0''{,}87\\
&+0{,}09&&-0{,}03&&-0{,}09&&+0{,}30\\
&-0{,}26&&\text{—}&&-0{,}23&&-1{,}35\\
&+0{,}13&&-0{,}03&&+0{,}97&&-0{,}04\\
2&+0{,}56&6&+0{,}62&10&-0{,}71&14&+0{,}40\\
&-0{,}08&&+0{,}03&&-0{,}25&&+0{,}21\\
&-0{,}12&&-1{,}95&&+0{,}70&&-0{,}29\\
&-0{,}53&&-0{,}02&&+0{,}44&&-0{,}48\\
3&+0{,}48&7&-0{,}52&11&+0{,}12&15&-0{,}04\\
&+0{,}34&&+0{,}16&&-1{,}03&&+0{,}19\\
&-0{,}70&&-0{,}08&&+0{,}72&&-0{,}04\\
&-0{,}18&&+0{,}52&&+0{,}71&&-0{,}11\\
4&-0{,}35&8&-0{,}56&12&+0{,}52&16&-0{,}07\\
&-0{,}35&&+0{,}12&&-0{,}87&&-0{,}60\\
&+0{,}79&&+0{,}76&&+0{,}80&&-0{,}05\\
&-0{,}17&&-0{,}23&&-0{,}24&&+0{,}72
\end{array}
\]
\par
}

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{III.\quad RESULTS.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 35}\par\medskip

{\small
\[
\begin{array}{@{}c|c||c|c||c|c||c|c@{}}
\text{Star}&\text{Difference}&\text{Star}&\text{Difference}&
\text{Star}&\text{Difference}&\text{Star}&\text{Difference}\\[.8ex]
17&-0''{,}06&24&-0''{,}17&31&-0''{,}41&38&+0''{,}30\\
&-0{,}52&&+0{,}18&&+1{,}11&&-0{,}19\\
&+0{,}96&&+0{,}16&&-0{,}59&&-0{,}24\\
&-0{,}35&&-0{,}20&&+0{,}09&&+0{,}11\\
18&-0{,}23&25&-0{,}03&32&+0{,}14&39&+0{,}90\\
&-0{,}49&&+0{,}22&&-0{,}87&&+1{,}71\\
&+1{,}09&&+0{,}46&&+0{,}63&&-0{,}82\\
&-0{,}34&&-0{,}67&&+0{,}11&&-0{,}69\\
19&+0{,}32&26&+0{,}90&33&+0{,}19&40&-1{,}81\\
&-0{,}36&&+0{,}46&&-0{,}35&&+0{,}75\\
&+0{,}10&&-0{,}06&&+0{,}41&&+0{,}60\\
&+0{,}08&&-1{,}32&&-0{,}16&&-0{,}14\\
20&-0{,}06&27&-0{,}14&34&-0{,}48&41&+0{,}39\\
&-0{,}26&&+1{,}22&&+1{,}17&&-0{,}21\\
&+0{,}66&&-0{,}71&&-0{,}62&&-0{,}38\\
&-0{,}44&&+0{,}46&&-0{,}07&&+0{,}35\\
21&-0{,}22&28&+0{,}46&35&-0{,}08&42&+0{,}09\\
&-0{,}85&&-0{,}53&&-0{,}37&&+0{,}25\\
&+0{,}63&&+0{,}52&&+0{,}25&&-1{,}02\\
&+0{,}37&&-0{,}36&&+0{,}21&&+1{,}11\\
22&+0{,}77&29&-0{,}80&36&-0{,}14&43&-0{,}42\\
&-0{,}55&&-0{,}53&&+1{,}02&&+0{,}86\\
&-1{,}55&&+0{,}58&&-0{,}47&&+0{,}29\\
&+1{,}60&&+0{,}10&&-0{,}58&&-0{,}47\\
23&-0{,}80&30&-0{,}83&37&+0{,}11&&\\
&+0{,}67&&+0{,}74&&+0{,}54&&\\
&-0{,}03&&-0{,}21&&-0{,}93&&\\
&+0{,}03&&+0{,}42&&+0{,}11&&
\end{array}
\]
\par
}

\begin{center}\textbf{7.}\end{center}

The sum of the products of the squares of these 171 differences by the
corresponding numbers of observations is found to be \(=292{,}8249\). By
the theorem already cited (Theoria Comb. Observ. Art. 38), the approximate
value of the mean error of a single observation is the square root of the
fraction whose numerator is that sum and whose denominator is the excess
of the number of observational data compared over the number of unknown
quantities derived from them by the method of least squares, in our case
\(171-46=125\). The resulting mean error is \(=1''{,}5308\), differing little from that
found in Art. 2. The mean error to be expected
in the final result for the
difference in latitude would thus be
\[
=\frac{1''{,}5308}{\surd 217{,}67}=0''{,}1038.
\]
\par\vfill
\noindent\hfill \(5^{*}\)\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 36}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\makebox[12mm][r]{}\par\medskip

\begin{center}\textbf{8.}\end{center}

The calculations so far assume that the errors affecting the various
observations can all be regarded as wholly independent of one another
or purely random. This assumption, however, is clearly not quite correct,
since all \(\alpha\) observations used in determining an \(a\) refer, by the
nature of the instrument, to one and the same graduation mark. They therefore
involve, in addition to the purely random errors of observation proper,
the error in the graduation at that mark.
The same holds for \(a'\), \(b\), and \(b'\). The graduation errors are themselves
unknown quantities that may also be regarded as purely random and mutually
independent with respect to the individual 171 observational results, since
the few cases in which several of these referred to the same graduation mark
may be disregarded. Taking this circumstance into account requires a
modification of the above calculations,
although in the end the results
are altogether unaffected for practical purposes.

If the mean error of observation proper, which arises solely from random
causes apart from graduation errors, is denoted by \(m\),
and the mean graduation error by \(\mu\), then the total mean error of an
observation must be set \(=\surd(mm+\mu\mu)\), and the mean error of an
average of \(\alpha\) observations referring to the same graduation mark,
\[
=\ixrad\left(\frac{mm}{\alpha}+\mu\mu\right),
\]
\noindent or, if we set \(\mu\mu=mm\theta\),
\[
=m\ixrad\left(\frac1\alpha+\theta\right).
\]

Thus, insofar as we take the weight of an observation \textls[100]{without graduation error}
as the unit, the weight of \(a\) will now
\[
=\frac{\alpha}{1+\alpha\theta}
\]
\noindent be, and likewise the weights of \(a'\), \(b\), \(b'\), respectively
\[
=\frac{\alpha'}{1+\alpha'\theta},\qquad
\frac{\beta}{1+\beta\theta},\qquad
\frac{\beta'}{1+\beta'\theta}.
\]
With the first method of combination, therefore, the weight of the
\par

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{III.\quad RESULTS.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 37}\par\medskip

\noindent result for the difference in latitude from the observations of one star
when we write the previous expression as
\[
\frac4{\dfrac1\alpha+\dfrac1{\alpha'}+\dfrac1\beta+\dfrac1{\beta'}}=p
\]
\noindent must now be taken as
\[
=\frac p{1+p\theta}
\]
\noindent and the mean must be taken from the 42 determinations using these weights.
With the second method of combination, however, it is only necessary
to assign to each of the 171 equations a weight determined
by one of the formulas \(\dfrac{\alpha}{1+\alpha\theta}\), and\ so\ on.

Clearly, a change in the final result itself or in the mean error to be
expected in it can occur only because the new weights are not proportional
to the old ones. The former method merely gave somewhat too much weight
to the results from the longer series of observations. Taking the graduation
errors into account brings their weights closer to equality, the more so the
larger those errors are assumed to be. Thus, in observations with an
instrument whose graduation errors far outweighed
the errors of observation proper, one could only
regard all determinations as equally
reliable.

\begin{center}\textbf{9.}\end{center}

The methods described therefore present no difficulty once the coefficient
\(\theta\) is known. An approximate value for it, which is of course all
that is required here, can be obtained
indirectly.

First, we note that the observations themselves provide a means of determining
the mean error of observation proper, \(m\), with great reliability.
In fact, this error shows up independently of the graduation error in the
differences between the \textls[100]{individual} values of which each \(a\)
(or \(a'\), \(b\), \(b'\)) is the mean, or in their differences from that mean.
If \(\alpha\) were very large, the sum of the squares of the deviations of the
individual values of \(a\) from their mean could be taken as an approx-
\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 38}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\makebox[12mm][r]{}\par\medskip

\noindent imate determination of \((\alpha-1)mm\). One such determination may
deviate considerably from the correct value in our case, where \(\alpha\) is
never greater than 7. But by the principles of the calculus of probabilities,
the sum of all 171 partial sums (for all \(a\), \(a'\), \(b\), \(b'\) and for all stars)
must differ little from
\[
(\Sigma(\alpha-1)+\Sigma(\alpha'-1)+\Sigma(\beta-1)+\Sigma(\beta'-1))mm,
\]
\noindent which in our case is \(728mm\). We found the sum
of the 171 partial sums to be
\[
=844{,}50
\]
\noindent which gives the very reliable value for \(m\)
\[
=1''{,}0770
\]
\noindent considerably smaller than the value found in Arts. 2 and 7.
The influence of the graduation errors is thus fully confirmed, and accounts
for why the figures obtained previously could not give a pure result.

\begin{center}\textbf{10.}\end{center}

In the absence of direct knowledge of the mean graduation error, \(\theta\)
can now be determined indirectly so that, whether using the first method
with the procedure of Art. 2 or the second method with the procedure of
Art. 7, the mean error of an observation whose weight was taken as the
unit again agrees with the value found for
\(m\).

It did not, however, seem worth repeating such trials until perfect
agreement had been reached. After other considerations had shown that
the final value of \(\theta\) could differ only slightly from \(0{,}2\),
it seemed sufficient to use this value as the basis for the first method
of combination alone, which gave
the following results
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{}}
Difference in latitude & \(=2^\circ0'56''{,}50\)\\
Weight of this determination & \(=104{,}29\)\\
\multicolumn{2}{@{}l@{}}{Mean error of an observation with unit weight,}
\end{tabular}
\end{center}
\[
=1''{,}131
\]

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{III.\quad RESULTS.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 39}\par\medskip

\noindent and hence the mean error to be expected in the above final result
\[
=0''{,}1108.
\]

Applying the second method of combination with the same value of
\(\theta\) would probably have given still closer agreement with the above
value of \(m\), perhaps reduced the final result for the difference in latitude
by \(0''{,}01\), and certainly increased the weight of that determination
slightly. It was not considered worth doing the calculation over again on
that account. One may therefore retain the difference in latitude found,
\(2^\circ5'56''50\), and regard its error as probably lying between
the limits \(\pm0''{,}07\).

\begin{center}\textbf{11.}\end{center}

If we retain the above value of \(\theta\), the mean graduation error is
\(=m\surd\theta=0''{,}48\), so the so-called probable graduation error
of the individual marks may be set \(=0''{,}32\). Clearly, this refers
only to the irregular graduation errors, that is, to the deviations of
the individual marks from an imagined uniform graduation fitted to
them as closely as possible. Its
\textls[100]{absolute} accuracy could not properly enter into the question here.
In other words, strictly speaking, the result found for the difference in
latitude, with the precision assigned to it, refers only to mean degrees of
the sector and remains dependent on their absolute accuracy.
The instrument itself gives the astronomer no independent means of
checking \textls[100]{this}. If one considers, however, that the end points of the arc
were laid off by the instrument maker with the greatest care and that only
a small part of the whole arc is involved here, one must grant that this
source can increase the uncertainty of the difference in latitude found
only very slightly. Some check of the absolute accuracy of the graduation
is also afforded by the zenith distances of the same
43 stars which I observed with \textsc{Reichenbach}'s meridian circle.
Their differences from the distances observed with the sector,
when arranged by declination,
show no trace of regularity.

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 40}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\makebox[12mm][r]{}\par\medskip

\begin{center}\textbf{12.}\end{center}

The centre of the sector in Göttingen was \(1{,}060\) toises north
and \(7{,}595\) toises east of the centre of the axis of \textsc{Reichenbach}'s
meridian circle. In Altona, by contrast, the centre of the sector was \(13{,}511\)
toises south and \(2{,}578\) west of the centre of the meridian circle there.
The reduction of the difference in latitude between the sector sites to that between
the meridian circles is thus \(0''{,}07\) for Göttingen and \(0''{,}85\) for Altona, and hence
the difference in latitude between the Göttingen and Altona observatories,
referred to the sites of \textsc{Reichenbach}'s meridian circles, is
\[
=2^\circ0'57''{,}42.
\]

\begin{center}\textbf{13.}\end{center}

The absolute altitude of the pole used above to derive the stellar
declinations from the zenith distances rests on 89
observations of Polaris with \textsc{Reichenbach}'s meridian circle, at both
culminations, directly and by reflection from a water surface. Since the
observations from 1824, which make up the greater part, have yet to be
published, I collect all the observations here and remark only that
the direct sighting was usually made as the star reached the
second, fourth (middle), and sixth wires, while the sighting of the
reflected image was made as it reached the first, third, fifth, and
seventh wires. The mean of these zenith distances, reduced to the time of
culmination, is given here with only the refraction removed, using
\textsc{Bessel}'s tables. It therefore still includes the collimation error and the
effect of the flexure of the telescope.

\begin{center}
\textls[100]{Zenith distances of Polaris.}\par\smallskip
1820.\quad Circle east.\par\smallskip
\GaussNewcommand{\arraystretch}{1.12}%
\begin{tabular}{@{}r@{\enspace}l|l@{}}
\ixobs{May 13. Lower culm.}{319^\circ}{50'}{20''{,}73}{220}{5}{3{,}94}{\ixobsCount{3}{Obs.}}{\ixobsCount{4}{»}}\\[.6ex]
\ixobs{13. Upper culm.}{323}{8}{41{,}51}{216}{46}{44{,}31}{\ixobsCount{1}{»}}{\ixobsCount{1}{»}}
\end{tabular}
\end{center}

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{III.\quad RESULTS.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 41}\par\medskip

\begin{center}
1824.\quad Circle east.\par\smallskip
\GaussNewcommand{\arraystretch}{1.18}%
\begin{tabular}{@{}r@{\enspace}l|l@{}}
\ixobs{Apr, 20. Upper culm.}{323^\circ}{7'}{52''{,}62}{216}{48}{54{,}93}{\ixobsCount{1}{Obs.}}{\ixobsCount{2}{»}}\\[.7ex]
\ixobs{21. Lower culm.}{319}{52}{30{,}27}{220}{4}{19{,}32}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{21. Upper culm.}{323}{7}{54{,}16}{216}{48}{54{,}21}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{25. Lower culm.}{319}{52}{30{,}03}{220}{4}{21{,}10}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{27. Upper culm.}{323}{7}{55{,}70}{216}{48}{52{,}93}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{28. Upper culm.}{323}{7}{55{,}40}{216}{48}{52{,}22}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{29. Lower culm.}{319}{52}{29{,}17}{220}{4}{21{,}34}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{May 1. Lower culm.}{319}{52}{28{,}59}{220}{4}{22{,}62}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{1. Upper culm.}{323}{7}{57{,}22}{216}{48}{51{,}66}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\
\multicolumn{2}{@{}c|}{\rule{0pt}{3.3ex}Circle west.}&\\[.5ex]
\ixobs{May 2. Lower culm.}{40^\circ}{4'}{20''{,}00}{139}{52}{27{,}15}{\ixobsCount{3}{Obs.}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{8. Upper culm.}{36}{48}{49{,}32}{143}{7}{57{,}63}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{9. Lower culm.}{40}{4}{22{,}93}{139}{52}{25{,}68}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}
\end{tabular}
\end{center}

The changes in the declination of Polaris are obtained from \textsc{Bessel}'s
tables as follows:
\par\smallskip
\noindent\textbf{IX.}\hfill 6\hspace{.12\textwidth}\par
\par
\endgroup

\clearpage
\noindent\makebox[10mm][l]{42}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\par
1820, reckoned from the lower culmination of 13 May:
\begin{center}May 13.\quad Upper culm.\ $-0''{,}10$;\end{center}
1824, reckoned from the upper culmination of 20 April:
\[
\begin{array}{rl|r}
\text{Apr.}&21.\ \text{L. C.}&-0''{,}13\\
&21.\ \text{U. C.}&-0{,}26\\
&25.\ \text{L. C.}&-1{,}29\\
&27.\ \text{U. C.}&-2{,}04\\
&28.\ \text{U. C.}&-2{,}32\\
&29.\ \text{L. C.}&-2{,}45\\
\text{May}&1.\ \text{L. C.}&-2{,}93\\
&1.\ \text{U. C.}&-3{,}03\\
&2.\ \text{L. C.}&-3{,}14\\
&8.\ \text{U. C.}&-4{,}64\\
&9.\ \text{L. C.}&-4{,}77
\end{array}
\]
\begin{center}14.\end{center}
Let $f$ and $g$ denote the flexure of the telescope with its optical axis horizontal and vertical, respectively. By flexure is meant the change in position of the optical axis projected onto the plane of the graduated circle, relative to the graduations, owing to the effect of gravity on all the connected parts of the instrument. If we assume that this flexure is proportional to the force of gravity (an assumption that seems safe given the extremely small magnitude of the whole effect), then for an inclination $z$ of the optical axis the flexure is expressed by $f\sin z+g\cos z$. Thus, if the collimation error is $=e$ and the zenith distance as read is $=z$, the true zenith distance
\[
=z-e+f\sin(z-e)+g\cos(z-e)
\]
is obtained. If the telescope were perfectly symmetrical, $g$ would vanish entirely. But since no material object made by human hands is absolutely perfect, and since the balancing weights themselves already disturb perfect symmetry to some extent, it seems quite reasonable to admit that one or a couple of tenths of a second might be the

\clearpage
\noindent\mbox{}\hfill III.\quad RESULTS.\hfill 43\par
\noindent value of $g$. Once the calculation is carried to individual tenths or even hundredths of a second, it would be inconsistent to omit the second part of the flexure where it can be taken into account.
\begin{center}15.\end{center}
The complement to $90^\circ$ of half the difference between the zenith distances measured directly and by reflection gives the zenith distance freed from the collimation error and from the first part of the flexure. It thus contains only the second part of the flexure, with opposite signs [depending on] whether the circle is to the east or to the west. This zenith distance evidently refers to the vertical at the point where the optical axis meets the water vessel. That vertical differs imperceptibly between the two culminations of Polaris and is $0''{,}05$ farther north than the axis of the circle. This combination also better suits our purpose in that it avoids the assumption that the collimation error remained constant throughout the observations of 1824. If the number of direct observations is $=\alpha$ and the number of observations by reflection is $=\beta$, the weight of that determination is $=\dfrac{4\alpha\beta}{\alpha+\beta}$, insofar as the observational errors are regarded as purely random and independent of one another.
\begin{center}16.\end{center}
If we now denote by
\begin{quote}
\begin{tabular}{@{}l@{\quad}p{.84\textwidth}@{}}
$\varphi$&the altitude of the pole at the site of the water vessel\\
$\delta$&the declination of Polaris at the lower culmination of 13 May 1820\\
$\delta'$&the declination at the upper culmination of 20 April 1824,
\end{tabular}
\end{quote}
then the observations give us the following determinations:
\begin{center}
\begin{tabular}{lllcll}
\multicolumn{6}{l}{for $\delta+\varphi-0{,}765g$}\\
\quad1820&May 13&$\ldots\,\ldotp$&$139^\circ52'38''{,}40$&Weight&$6{,}86$\\
\multicolumn{6}{l}{for $\delta-\varphi+0{,}800g$}\\
\quad1820&May 13&$\ldots\,\ldotp$&$36^\circ49'\phantom0 1''{,}50$&Weight&$2{,}00$
\end{tabular}
\end{center}
\noindent\hfill $6^*$\par

\clearpage
\noindent\makebox[10mm][l]{44}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\par
\begin{center}
\begin{tabular}{rrrc rr r c r}
\multicolumn{9}{l}{for $\delta'+\varphi-0{,}765g$}\\
1824&Apr.&21&$\ldots\,\ldotp$&$139^\circ$&$54'$&$5''{,}61$&Weight&$6{,}86$\\
&&25&$\ldots\,\ldotp$&139&54&$5{,}76$&»&$6{,}86$\\
&&29&$\ldots\,\ldotp$&139&54&$6{,}36$&»&$6{,}86$\\
&May&1&$\ldots\,\ldotp$&139&54&$5{,}91$&»&$6{,}86$\\
\multicolumn{9}{l}{for $\delta'-\varphi+0{,}800g$}\\
1824&Apr.&20&$\ldots\,\ldotp$&$36^\circ$&$50'$&$31''{,}15$&Weight&$2{,}67$\\
&&21&$\ldots\,\ldotp$&36&50&$30{,}29$&»&$6{,}86$\\
&&27&$\ldots\,\ldotp$&36&50&$30{,}65$&»&$6{,}86$\\
&&28&$\ldots\,\ldotp$&36&50&$30{,}73$&»&$6{,}86$\\
&May&1&$\ldots\,\ldotp$&36&50&$30{,}25$&»&$6{,}86$\\
\multicolumn{9}{l}{for $\delta'+\varphi+0{,}765g$}\\
1824&May&2&$\ldots\,\ldotp$&$139^\circ$&$54'$&$6''{,}71$&Weight&$6{,}86$\\
&&9&$\ldots\,\ldotp$&139&54&$6{,}15$&»&$6{,}86$\\
\multicolumn{9}{l}{for $\delta'-\varphi-0{,}800g$}\\
1824&May&8&$\ldots\,\ldotp$&$36^\circ$&$50'$&$30''{,}48$&Weight&$6{,}86$.
\end{tabular}
\end{center}
We thus obtain the following six equations for determining the four unknown quantities $\delta$, $\delta'$, $\varphi$, $g$
\[
\begin{array}{rclrrrcr}
\delta+\varphi-0{,}765g&=&139^\circ&52'&38''{,}40&&\text{Weight}&6{,}86\\
\delta-\varphi+0{,}800g&=&36&49&1{,}50&&\text{»}&2{,}00\\
\delta'+\varphi-0{,}765g&=&139&54&5{,}91&&\text{»}&27{,}43\\
\delta'-\varphi+0{,}800g&=&36&50&30{,}54&&\text{»}&30{,}10\\
\delta'+\varphi+0{,}765g&=&139&54&6{,}43&&\text{»}&13{,}71\\
\delta'-\varphi-0{,}800g&=&36&50&30{,}48&&\text{»}&6{,}86.
\end{array}
\]
from which the method of least squares\textsuperscript{*)} gives the following values:
\[
\begin{array}{rcrrr}
\delta&=&88^\circ&20'&50''{,}33\\
\delta'&=&88&22&18{,}28\\
\varphi&=&51&31&47{,}90\\
g&=&\multicolumn{3}{r}{+\ 0{,}17.}
\end{array}
\]
The weight of the determination of $\varphi$ is then $=60{,}8$.
\par\noindent\rule{.25\textwidth}{.4pt}\par
{\footnotesize *) Somewhat more conveniently here by the procedure in Supplem.\ Theor.\ Comb.\ Observ.\par}

\clearpage
\noindent\mbox{}\hfill III.\quad RESULTS.\hfill 45\par
To obtain some measure of the accuracy of the observations, we substitute these values into the fourteen equations from which the preceding six were derived. The following errors then remain:
\begin{center}
\begin{tabular}{r|c}
Error&Weight of equation\\\hline
$-0''{,}30$&$6{,}86$\\
$+1{,}07$&$2{,}00$\\
$+0{,}44$&$6{,}86$\\
$+0{,}29$&$6{,}86$\\
$-0{,}31$&$6{,}86$\\
$+0{,}14$&$6{,}86$\\
$-0{,}63$&$2{,}67$\\
$+0{,}23$&$6{,}86$\\
$-0{,}13$&$6{,}86$\\
$-0{,}21$&$6{,}86$\\
$+0{,}27$&$6{,}86$\\
$-0{,}40$&$6{,}86$\\
$+0{,}16$&$6{,}86$\\
$-0{,}24$&$6{,}86$
\end{tabular}
\end{center}
The sum of the products of the squares of these errors and their weights is $=9{,}6154$. Hence an approximate value for the mean error of an observation
\[
=\sqrt{\frac{9{,}6154}{10}}=0''{,}981.
\]
The mean error to be expected in the final result for the altitude of the pole, insofar as it arises from causes acting irregularly, is therefore
\[
=\frac{0''{,}981}{\sqrt{60{,}8}}=0''{,}126.
\]
The uncertainty of the result must, however, be somewhat greater, since the assumption that all observational errors occur without pattern and are independent of one another is not quite correct. For observa-

\clearpage
\noindent\makebox[10mm][l]{46}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\par
\noindent tions of the same kind at one culmination, and for culminations of the same kind on several days, the underlying reading is practically the same. Although readings taken with verniers almost always bring different graduation marks into play, so that in our procedure their irregular graduation errors are included in the mean error of an observation, $0''{,}981$, it is natural that different average errors should prevail in different parts of the limb. In any event they are very small. In 1826 I used four excellent microscopes by \textsc{Repsold} to examine 30 graduation marks at intervals of 12 degrees with the utmost care, setting each mark almost 200 times in different combinations. The result is that the mean of the errors of two diametrically opposite graduation marks, $A$ and $A+180^\circ$, insofar as any regularity can still be discerned, is represented as closely as possible by the formula
\[
-1''{,}23\cos(2A-28^\circ28')-0''{,}22\cos(4A-47^\circ56')
\]
while the errors then remaining appear irregular, and the square root of the mean of their squares is $=0''{,}32$. I had intended to extend this examination to twice as many graduation marks. Given the small magnitude of the results, however, the examination hardly seems to warrant the considerable time it would require. The first part of the regular error, $-1''{,}23\cos(2A-28^\circ28')$, of course cancels of its own accord when all four verniers are read, as was always done in the observations above. It does, however, provide an actual correction if the graduations are read at only two opposite points, as I now always do, having gained considerably in the precision of my readings by using two \textsc{Repsold} microscopes in place of the verniers.
\begin{center}17.\end{center}
If one prefers to assume $g=0$, the altitude of the pole comes out $0''{,}07$ smaller, and the weight of this determination is $=84{,}1$. Other observations, to be reported elsewhere, do appear to confirm the above

\clearpage
\noindent\mbox{}\hfill III.\quad RESULTS.\hfill 47\par
\noindent value of $g$ in sign and very nearly also in magnitude, but are still insufficient to decide so delicate a matter.

The coefficient $f$ cannot be determined from the present observations without assuming that the collimation error remained constant during the observations of 1824. If we allow ourselves this assumption, we have 28 equations, and treating them in the appropriate way gives
\[
\begin{array}{rcll}
\varphi&=&51^\circ31'47''{,}89&\text{with weight }60{,}9\\
f&=&\phantom{51^\circ31'}+\ 0{,}76&\\
g&=&\phantom{51^\circ31'}+\ 0{,}23&
\end{array}
\]
Since the collimation error can now be determined every hour with remarkable accuracy, without reversal, by setting the telescope on the nadir point\textsuperscript{*)}, I reserve the matter for further examination.
\begin{center}18.\end{center}
Subject to a correction that further investigations have yet to determine and that can scarcely amount to half a second, I therefore take the altitude of the pole to be
\begin{center}
\begin{tabular}{p{.72\textwidth}r}
in Göttingen&\\
\quad at the site of the water vessel used in observing Polaris&$51^\circ31'47''{,}90$\\
\quad at the site of \textsc{Reichenbach}'s meridian circle&$47{,}85$\\
\quad at the site of the zenith sector&$47{,}92$\\
\multicolumn{2}{p{.94\textwidth}}{\quad\quad (the latter being used as the basis for reducing the declinations of the zenith stars)}\\
in Altona&\\
\quad at the site of the zenith sector&$53^\circ32'44''{,}42$\\
\quad at the site of the meridian circle&$45{,}27$.
\end{tabular}
\end{center}
\par\noindent\rule{.25\textwidth}{.4pt}\par
{\footnotesize *) I have used this invaluable means continually for two years. \textsc{Bohnenberger} first showed that it was practicable.\par}

\clearpage
\noindent\makebox[10mm][l]{48}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\par
\begin{center}19.\end{center}
According to the trigonometrical connection between the observatories of Göttingen and Altona, the latter lies
\[
\begin{array}{rl}
115163{,}725&\text{toises north}\\
7{,}211&\text{toises west}
\end{array}
\]
of the former. These figures refer to the sites of the meridian circles. They are based on the value of the Hamburg-Hohenhorn side of the triangle, $13841{,}815$ toises, which in turn is based on the baseline measured in Holstein in 1820 by Prof.\ \textsc{Schumacher}. Since the comparison of the measuring rods used for this purpose with the standard toise has yet to be \textls[150]{definitively} completed, the above distance will eventually have to be changed in the same proportion as the baseline itself, though in any event this change can only be very small. The mean length of a degree of latitude between the two observatories accordingly comes out
\[
=57127{,}2\text{ toises},
\]
appreciably greater than one would have expected from the mean values of the degrees measured in France and England.
\begin{center}20.\end{center}
The Hanoverian arc measurement thus provides further confirmation of the now indubitable fact that the surface of the Earth is not altogether regular in shape. The anomalies in parts of the French and English arc measurements have already supplied evidence of this irregularity, and the anomalies in the altitudes of the pole at several places in Italy have supplied still stronger evidence. In the Hanoverian arc measurement, besides the anomaly between Göttingen and Altona, there is a considerably greater one at an intermediate triangulation point, the Brocken. If my triangles are computed as lying on the surface of an elliptical spheroid, with the dimensions that \textsc{Walbeck} derived from all the arc measurements made up to that time, and which to the best of our present knowledge most closely fits the actual shape

\clearpage
\noindent\mbox{}\hfill III.\quad RESULTS.\hfill 49\par
\noindent\textls[150]{as a whole} (flattening $\dfrac1{302{,}78}$, the three hundred and sixtieth part of the Earth's meridian $=57009{,}758$ toises), and if the altitude of the pole at Göttingen $=51^\circ31'47''{,}85$ is taken as the starting point, one finds the latitude
\[
\begin{array}{lcrrr}
\text{of the Brocken}&=&51^\circ&48'&1''{,}85\\
\text{of Altona}&=&53&32&50{,}79.
\end{array}
\]
Now whereas the astronomical observations gave the altitude of the pole at Altona as $5''{,}52$ \textls[150]{smaller}, the observations made by Mr.\ von \textsc{Zach} on the Brocken give the altitude of the pole at that point as $10\text{—}11''$ \textls[150]{greater}\textsuperscript{*)}, a difference of which in any case only a small part can be ascribed to the instrument and the declinations used in the calculation. Comparing the difference in latitude between Altona and the Brocken with the curvature corresponding to the spheroid that best fits the Earth as a whole would therefore give a discrepancy of $16''$.

In our view, to speak in such cases only of local deflections of the plumb line, as if these phenomena were merely isolated exceptions, is to look at the matter from the wrong point of view. What we call the surface of the Earth in the geometrical sense is simply the surface that everywhere intersects the direction of gravity at right angles and of which the surface of the oceans forms part. The direction of gravity at each point is determined by the shape of the solid part of the Earth and its uneven density. At the outer crust of the Earth, the only part we know anything about, this shape and density prove highly irregular. The irregularity in density may well extend to a considerable depth beneath the outer crust and lies entirely beyond our calculations, for which almost all the data are lacking. The geometrical surface is the product of the combined effect of these unevenly distributed elements. When unmistakable evidence of irregularity presents itself, the greater wonder would seem to be that the irregularity is not greater still.
\par\noindent\rule{.25\textwidth}{.4pt}\par
{\footnotesize *) Monatl.\ Corresp.\ vol.\ X.\ p.\ 203. At a site about $0''{,}5$ south of the triangulation point, this skilled observer found, from 188 observations of $\alpha$ Aquilae, $51^\circ48'12''{,}12$. From observations of the Sun he found $51^\circ48'11''{,}17$.\par}
\noindent IX.\hfill 7\par

\clearpage
\noindent\makebox[10mm][l]{50}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\par
\noindent If astronomical observations were capable of ten or a hundred times their present accuracy, they would no doubt detect this irregularity everywhere.

As matters stand, nothing prevents us from regarding the Earth as a whole as an elliptical spheroid of revolution, from which the actual (geometrical) surface departs everywhere in undulations that are sometimes stronger, sometimes weaker, sometimes shorter, sometimes longer. If it were possible to cover the whole Earth, as it were, with a single trigonometrical network and thereby compute the relative positions of all points, the ideal spheroid of revolution would be the one on which the computed directions of the verticals would agree as closely as possible with the astronomical observations. Although we will always remain far from this unattainable ideal, there is no doubt that future centuries will be able to advance our mathematical knowledge of the figure of the Earth very considerably. Multiplying the number of arc measurements is really only the beginning, yielding only individual results for a small number of points on isolated lines. How much richer the yield will be if the trigonometrical operations carried out in various countries with carefully chosen means are linked and brought together into a single large system. Perhaps the prospect that all the observatories in Europe will one day be connected trigonometrically is not fanciful, since such connections already exist from Scotland to the Adriatic Sea and from Formentera to Funen, although thus far only some of them have been made public. May this last circumstance receive more attention than it has so far, and may valuable materials that should belong to the scientific world neither be withheld from it nor even be exposed to the risk of being lost!
\begin{center}21.\end{center}
Comparing the stellar declinations obtained from the sector observations with earlier determinations, where such exist, yields a result of some interest. Of our 43 stars,

\clearpage
\noindent\mbox{}\hfill III.\quad RESULTS.\hfill 51\par
\noindent 27 are in \textsc{Piazzi}'s catalogue and 13 in \textsc{Bessel}'s \textsc{Bradley} catalogue. Here follows the comparison of our determinations (1827) with \raisebox{.3ex}{.}those of \textsc{Bradley} (1755) and \textsc{Piazzi} (1800), reduced according to \textsc{Bessel}'s new determination of precession. Positive signs indicate a more northerly position according to our determination.
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|l|r|r||r|l|r|r}
\multicolumn{2}{c|}{Designation}&\textsc{Bradley}&\textsc{Piazzi}&\multicolumn{2}{c|}{Designation}&\textsc{Bradley}&\textsc{Piazzi}\\\cline{1-4}\cline{5-8}
1&24 Canum&$+0''{,}2$&$+1''{,}1$&17&P.\ 15.39&—&$-0''{,}7$\\
2&83 Ursae&$-1{,}5$&$-2{,}0$&25&$\theta$ Draconis&$+23''{,}5$&$+8{,}6$\\
3&$\eta$ Ursae&$-2{,}4$&$-2{,}3$&27&P.\ 16.33&—&$-2{,}6$\\
4&86 Ursae&$-5{,}4$&$-0{,}8$&28&P.\ 16.56&—&$-2{,}6$\\
6&P.\ 13.289&—&$-1{,}3$&32&16 Draconis&$+1{,}2$&$-3{,}7$\\
7&13 Bootis&$+1{,}4$&$+2{,}4$&36&P.\ 16.253&—&$-2{,}1$\\
8&$\varkappa$ Bootis sq.&$-2{,}9$&$-2{,}2$&37&P.\ 16.291&—&$+10{,}3$\\
9&P.\ 14.56&—&$-0{,}4$&38&P.\ 16.310&—&$-4{,}9$\\
10&$\theta$ Bootis&$-30{,}6$&$-10{,}8$&39&P.\ 17.20&—&$-3{,}0$\\
11&P.\ 14.131&—&$+7{,}4$&40&P.\ 17.38&—&$-2{,}9$\\
12&P.\ 14.164&—&$+0{,}1$&41&74 Herculis&$+1{,}7$&$+0{,}7$\\
13&39 Bootis med.&$+4{,}8$&$+2{,}7$&42&P.\ 17.120&—&$-2{,}1$\\
14&P.\ 14.235&—&$-5{,}0$&43&$\beta$ Draconis&$-0{,}5$&$-1{,}5$\\
15&44 Bootis med.&$+1{,}9$&$+1{,}1$&&&&
\end{tabular}}
\end{center}
\vspace{14mm}
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\noindent\hfill $7^*$\par

\begingroup
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}

\par\clearpage

\vspace*{.19\textheight}
\begin{center}
{\large IV.}\par\medskip
{\Large LATITUDE DETERMINATION\\FOR THE SEEBERG OBSERVATORY.}
\end{center}

At the same time as I made my observations in Göttingen and Altona,
Mr. \textsc{Hansen}, director of the Seeberg Observatory near Gotha, also
observed the same stars at my request with the two-foot \textsc{Ertel} meridian
circle there.
The resulting difference in latitude between that observatory and the one
in Göttingen is of still greater interest because the former is connected to the
Hanoverian system of triangles by several triangles measured under the direction
of Lieutenant General \textsc{von Müffling}.

The circle was reversed several times during the observations.
Independently of these reversals, the collimation error was determined every day,
usually twice a day, by setting the instrument on the nadir point. Mr. \textsc{Hansen}
had learned the procedure already mentioned above in practice at this observatory
in the autumn of 1826. The readings were made with microscopes instead of verniers.
The following table gives the principal results of these observations. The first
column gives the designation of the star, the second the position of the circle,
the third the number of observations, the fourth the zenith distance (positive
to the north) as I reduced it to the beginning of 1827, and the fifth the latitude
that follows from the declinations given on p.~9 above.

\par\clearpage
\noindent\makebox[12mm][l]{}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries DETERMINATION OF THE DIFFERENCE IN LATITUDE ETC.\quad IV. LATITUDE DETERMINATION FOR SEEBERG.}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 53}\par\medskip

{\small
\setlength{\arraycolsep}{3.2pt}
\GaussNewcommand{\arraystretch}{1.06}
\[
\begin{array}{@{}r|c|c|r@{\;}r@{\;}r|r||r|c|c|r@{\;}r@{\;}r|r@{}}
1&\text{East}&5&-1^\circ&1'&53''{,}14&50^\circ56'4''{,}76&
16&\text{East}&5&-1^\circ&42'&19''{,}87&50^\circ56'6''{,}55\\
&\text{West}&4&&&52{,}80&4{,}42&&\text{West}&5&&&17{,}05&3{,}73\\
2&\text{East}&5&+4&37&29{,}41&5{,}57&17&\text{East}&5&+0&38&48{,}22&5{,}50\\
&\text{West}&6&&&30{,}86&4{,}12&&\text{West}&5&&&48{,}79&4{,}93\\
3&\text{East}&5&-0&45&19{,}00&5{,}20&18&\text{East}&5&+1&38&59{,}63&6{,}24\\
&\text{West}&7&&&17{,}70&3{,}90&&\text{West}&6&&&61{,}51&4{,}36\\
4&\text{East}&6&+3&38&50{,}38&5{,}17&19&\text{West}&2&+3&41&30{,}38&4{,}49\\
&\text{West}&6&&&51{,}05&4{,}50&20&\text{East}&1&+3&33&50{,}19&4{,}11\\
5&\text{East}&6&+4&29&54{,}35&4{,}87&&\text{West}&1&&&47{,}87&6{,}43\\
&\text{West}&6&&&54{,}30&4{,}92&21&\text{East}&1&+1&58&31{,}74&5{,}35\\
6&\text{East}&6&-4&20&26{,}87&6{,}01&&\text{West}&1&&&32{,}90&4{,}19\\
&\text{West}&4&&&25{,}92&5{,}06&22&\text{East}&1&-4&39&61{,}37&6{,}07\\
7&\text{East}&6&-0&39&22{,}12&5{,}56&&\text{West}&1&&&58{,}90&3{,}60\\
&\text{West}&4&&&20{,}70&4{,}14&23&\text{East}&1&+5&24&21{,}09&5{,}91\\
8&\text{East}&5&+1&40&1{,}41&6{,}06&&\text{West}&1&&&22{,}88&4{,}12\\
&\text{West}&4&&&3{,}24&4{,}23&24&\text{West}&1&-0&33&26{,}54&5{,}95\\
9&\text{East}&5&+5&17&29{,}69&6{,}82&25&\text{West}&1&+8&5&40{,}64&6{,}50\\
&\text{West}&4&&&33{,}72&2{,}79&26&\text{West}&1&-0&17&51{,}91&5{,}03\\
10&\text{East}&5&+1&43&6{,}51&5{,}54&27&\text{West}&1&-4&35&46{,}53&3{,}57\\
&\text{West}&5&&&8{,}63&3{,}42&28&\text{West}&1&+2&44&9{,}48&3{,}93\\
11&\text{East}&5&+2&43&27{,}76&5{,}26&29&\text{West}&1&+1&31&5{,}78&5{,}28\\
&\text{West}&4&&&28{,}89&4{,}13&30&\text{West}&2&+4&40&0{,}22&4{,}51\\
12&\text{East}&5&+2&2&48{,}89&6{,}77&31&\text{West}&1&-4&57&58{,}28&4{,}13\\
&\text{West}&3&&&50{,}29&5{,}37&32&\text{West}&1&+2&18&59{,}76&3{,}88\\
13&\text{East}&5&-1&29&56{,}73&6{,}19&33&\text{West}&1&-0&39&51{,}61&5{,}28\\
&\text{West}&5&&&56{,}64&6{,}10&34&\text{West}&1&+6&9&34{,}85&2{,}94\\
14&\text{East}&5&-0&35&42{,}51&5{,}00&35&\text{West}&1&-3&59&15{,}56&4{,}09\\
&\text{West}&3&&&42{,}84&5{,}33&36&\text{West}&2&-4&6&42{,}83&4{,}84\\
15&\text{East}&5&-2&36&14{,}46&6{,}93&37&\text{West}&1&+6&0&36{,}97&5{,}38\\
&\text{West}&4&&&12{,}88&5{,}35&38&\text{West}&1&-1&53&16{,}75&3{,}84
\end{array}
\]
\par
}

These sixty results for the latitude are, of course, of unequal reliability.
To assign weights to them without arbitrariness, one would have to know the ratio
of the mean observational error proper to the mean graduation error. If this ratio
is \(1\) to \(\surd\theta\), then, disregarding the slight uncertainty still
attaching to the declinations,
\[
\frac n{1+n\theta}
\]
\noindent will be the weight of a determination based on \(n\) observations
relating to one and the same graduation mark.

If one simply takes \(n\) in place of this weight, the mean of the 206
observations is
\[
=50^\circ56'5''{,}16.
\]

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 54}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\makebox[12mm][r]{}\par\medskip

The observations show, however, that the graduation errors must be considerably
larger than in \textsc{Ramsden}'s zenith sector, while the observational errors
proper may even be somewhat smaller. That procedure thus gives far too much
weight to determinations based on a greater number of observations over those
based on only one or two.

If we wish to account for the influence of graduation errors, we must also consider
that each determination of the collimation error involves a constant error that
depends on the errors of the graduation marks involved. This plainly affects the
altitude of the pole in opposite directions depending on whether the circle is
east or west. We must therefore separate the observations corresponding to the
different positions of the circle, compute the mean of each series using the
weight \(\dfrac n{1+n\theta}\) for each determination, and finally take the simple
arithmetic mean of these two means.

In the absence of definite knowledge of \(\theta\), this calculation was made
under the three hypotheses \(\theta=0\), \(\theta=1\), \(\theta=\infty\), giving
the following for the altitude of the pole:
\begin{center}
\GaussNewcommand{\arraystretch}{1.18}%
\begin{tabular}{c|c|c|c}
&\(\theta=0\)&\(\theta=1\)&\(\theta=\infty\)\\
\hline
Circle east & \(50^\circ56'5''{,}75\) & \(50^\circ56'5''{,}69\) & \(50^\circ56'5''{,}71\)\\
Circle west & \hfill \(4{,}62\) & \hfill \(4{,}65\) & \hfill \(4{,}65\)\\
\hline
Altitude of the pole & \(50\enspace56\enspace5{,}18\) & \(50\enspace56\enspace5{,}17\) & \(50\enspace56\enspace5{,}18\)
\end{tabular}
\end{center}

We thus see that applying the more rigorous principles leaves the first result
virtually unchanged, and that we can adopt the figure \(50^\circ56'5''{,}17\).

These calculations have yet to account for the flexure of the telescope. According
to Mr. \textsc{Hansen}, at the horizon it is \(=1''{,}00\), to be subtracted from
the observed zenith distance, or \(f=-1''{,}00\) in our notation. We see that
allowing for this flexure makes the altitude of the pole derived from the stars
culminating north of the zenith somewhat greater, and that derived from the
southern stars smaller. Since the former slightly out-
\par

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\textbf{IV.\quad LATITUDE DETERMINATION FOR SEEBERG OBSERVATORY.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 55}\par\medskip

\noindent weigh the latter, the mean result will increase by \(0''{,}02\).
The second part of the flexure, or the flexure in the vertical position, may
be regarded as a constant change in the collimation error, since all the zenith
distances occurring here are small. With our procedure it is therefore
eliminated automatically, just like the graduation errors of the marks involved
in determining the collimation error.

We accordingly have as the definitive value of the altitude of the pole from these observations
\[
50^\circ56'5''{,}19.
\]

The aforementioned trigonometric connection of the two observatories, calculated
with the dimensions of the Earth's spheroid given above, yields the difference
in latitude
\[
35'41''{,}86,
\]
\noindent and thus, together with the altitude of the pole for Göttingen determined
above, gives that of the Seeberg Observatory
\[
=50^\circ56'5''{,}99.
\]

This refers to the triangulation point, namely the centre of the axis of the
transit telescope. The centre of the axis of the meridian circle lies \(1{,}168\)
toises, or \(0''{,}07\) in arc, farther south. Thus the altitude of the pole at
the latter point, derived from Göttingen by the trigonometric connection, is
\[
=50^\circ56'5''{,}92
\]
\noindent or \(0''{,}73\) greater than that found from the astronomical observations.

The difference in longitude from the trigonometric connection is \(47'9''{,}20\)
in arc, or \(3^{\mathrm m}8^{\mathrm s}{,}61\) in time, in very good agreement
with what we know from astronomical observations. Finally, these measurements
give the azimuth of the triangle side Seeberg---southern meridian mark near
Schwabhausen as \(4''{,}6\) west. This too may be regarded as good agreement,
given the considerable number of intermediate points, the discrepancies in the
reported values of some angles in the Prussian survey, and the uncertainty
as to whether the triangulation point lay exactly on the meridian.

\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\par\clearpage

\vspace*{.055\textheight}
\begin{center}{\Large ADDENDUM TO [ART. 20] P. 48.}\end{center}

\textsc{Walbeck}'s determination of the dimensions of the Earth's spheroid is
found in a short treatise, \textit{De forma et magnitudine telluris, ex dimensis
arcubus meridiani, definiendis}, of which only the first two sheets appeared in
print (Åbo, 1819). \textsc{Walbeck} included the Peruvian, the two East Indian,
the French, the English, and the more recent Lapland arc measurements in his
calculations, and to my knowledge he is so far the only person who has carried
out this task on sound principles free of arbitrariness. For each individual arc
measurement, however, he considered only the whole arc, or the altitudes of the
pole observed at the endpoints, without accounting for the intermediate points
available for several of them. In his calculation he stopped at the first power
of the flattening.

I therefore recently asked Dr. \textsc{Schmidt}, already favourably known for
several works, to undertake a new calculation of all these arc measurements.
He completed it while the last sheets of the present work were being printed.
He took into account both the higher powers of the flattening and the altitudes
of the pole observed at all intermediate points. He also included the Hanoverian
arc measurement and, following the principle indicated on p.~50 above, determined
the ellipsoid on which the astronomically observed altitudes of the pole
require the smallest possible adjustments to agree exactly with the geodetic
measurements, i.e.\ for which the sum of the squares of the required adjustments
is a minimum. The result of this calculation is:
\par

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\textbf{DETERMINATION OF THE DIFFERENCE IN LATITUDE ETC.\quad ADDENDUM.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 57}\par\medskip

\begin{center}
\begin{tabular}{@{}l@{\quad}l@{}}
\makebox[.62\linewidth][s]{Flattening\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}
& \(\dfrac1{298{,}39}\)\\
\makebox[.62\linewidth][s]{One three-hundred-sixtieth of the Earth's meridian\hfill .}
& \(57010{,}35\) toises.
\end{tabular}
\end{center}

The following table gives the observed altitudes of the pole at the 25 points
of the seven arc measurements and the smallest adjustments they require
to agree exactly with the dimensions found for the Earth:
\[
\GaussNewcommand{\arraystretch}{1.38}
\begin{array}{@{}l@{\quad}|r@{\enspace}r@{\enspace}r|l@{}}
\multicolumn{5}{c}{\textit{Peruvian measurement.}}\\[.3ex]
\text{Tarqui}&-3^\circ&4'&30''{,}83&+2''{,}05\\
\text{Cotchesqui}&+0&2&37{,}83&-2{,}05\\[.8ex]
\multicolumn{5}{c}{\textit{First East Indian measurement.}}\\[.3ex]
\text{Trivandeporum}&+11&44&52{,}59&-0{,}48\\
\text{Paudree}&13&19&49{,}02&+0{,}47\\[.8ex]
\multicolumn{5}{c}{\textit{Second East Indian measurement.}}\\[.3ex]
\text{Punnae}&8&9&38{,}39&-1{,}43\\
\text{Putchapolliam}&10&59&48{,}93&-1{,}18\\
\text{Dodagoontah}&12&59&59{,}91&+3{,}37\\
\text{Namthabad}&15&6&0{,}64&-0{,}77\\[.8ex]
\multicolumn{5}{c}{\textit{French measurement.}}\\[.3ex]
\text{Formentera}&38&39&56{,}11&+3{,}95\\
\text{Montjouy}&41&21&45{,}45&+2{,}81\\
\text{Barcelona}&41&22&47{,}16&+1{,}07\\
\text{Perpignan}&42&41&58{,}01&-3{,}67\\
\text{Carcassonne}&43&12&54{,}31&-0{,}96\\
\text{Evaux}&46&10&42{,}19&-6{,}14\\
\text{Pantheon}&48&50&48{,}94&-0{,}17\\
\text{Dünkirchen}&51&2&8{,}74&+3{,}12\\[.8ex]
\multicolumn{5}{c}{\textit{English measurement.}}\\[.3ex]
\text{Dunnose}&50&37&7{,}81&-1{,}73\\
\text{Greenwich}&51&28&39{,}60&+1{,}00\\
\text{Blenheim}&51&50&27{,}50&+3{,}02\\
\text{Arburyhill}&52&13&27{,}79&+1{,}80\\
\text{Clifton}&53&27&31{,}59&-4{,}07
\end{array}
\]
\noindent\textbf{IX.}\hfill 8\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 58}\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\textbf{DETERMINATION OF THE DIFFERENCE IN LATITUDE ETC.\quad ADDENDUM.}}\makebox[12mm][r]{}\par\medskip

\[
\GaussNewcommand{\arraystretch}{1.38}
\begin{array}{@{}l@{\quad}|r@{\enspace}r@{\enspace}r|l@{}}
\multicolumn{5}{c}{\textit{Hanoverian measurement.}}\\[.3ex]
\text{Göttingen}&51^\circ&31'&47''{,}85&-2''{,}65\\
\text{Altona}&53&32&45{,}27&+2{,}66\\[.8ex]
\multicolumn{5}{c}{\textit{Swedish measurement.}}\\[.3ex]
\text{Mallörn}&65&31&31{,}06&+1{,}40\\
\text{Pahtavara}&67&8&51{,}41&-1{,}40
\end{array}
\]

The numbers in the last column must by no means be taken as errors in the
astronomical observations. They are the algebraic sum of those errors and the
irregularities in the direction of the vertical. If we treat these total
deviations by the same rules as random errors, we find a mean deviation of
\(3''{,}18\), and hence the mean error to be expected
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{}}
\makebox[.64\linewidth][s]{in the denominator of the flattening\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}
& \(12{,}5\) units\\
in the value of one three-hundred-sixtieth &\\
\makebox[.64\linewidth][r]{of the Earth's meridian} & \(5{,}0\) toises.
\end{tabular}
\end{center}

The so-called probable error may therefore be estimated at 8 units in the
denominator of the flattening and 3 toises in the mean degree of latitude.
This clarification of the degree of accuracy that may properly be attributed
to the determination of the dimensions of the Earth's spheroid from all the arc
measurements of latitude made so far is to be regarded as an important result of
this valuable work by Dr. \textsc{Schmidt}, which is to be published in detail
elsewhere.

\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\par\clearpage

\vspace*{.075\textheight}
\begin{center}{\LARGE N\,O\,T\,I\,C\,E.}\end{center}
\vspace{.045\textheight}
\begin{center}
\rule{.52\textwidth}{.4pt}\\[-.2ex]
{\small Göttingische gelehrte Anzeigen.\enspace 16 June 1828.}\\[-.2ex]
\rule{.52\textwidth}{.4pt}
\end{center}

From Vandenhoeck and Ruprecht: \textit{Bestimmung des Breitenunterschiedes
zwischen den Sternwarten von Göttingen und Altona durch Beobachtungen am}
\textsc{Ramsden}\textit{schen Zenithsector, von} \textsc{Carl Friedrich Gauss}.
1828. 84 pages in 4to.

The measurements made by the author of this work in the Kingdom of Hanover
during the past few years were intended in the first instance to extend the arc measurement
undertaken by Professor \textsc{Schumacher} in the Danish states two degrees
farther south. A chain of triangles from the southern border of the Kingdom of
Hanover to Hamburg was completed in 1821---1823 and connected to the Danish
system of triangles. To derive an independent result as an arc measurement from
this chain, it was still necessary to determine the curvature of the whole
meridian arc astronomically. This, however, had to be postponed until 1827
because in the intervening years the system of triangles was extended by order
of higher authority to connect with \textsc{Krayenhoff}'s triangles. As publication
of the trigonometric work is reserved for a larger work for several reasons
that need not be set out here, Court Councillor \textsc{Gauss} took the opportunity
to issue the astronomical part of the arc measurement at once as a separate
work, so that the final result could be added immediately to the other arc
measurements and put to use.

One could not have wished for more favourably situated endpoints than those
that presented themselves here. They are the
\par\smallskip
\noindent\hfill \(8^{*}\)\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 60}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{NOTICE.}}\makebox[12mm][r]{}\par\medskip

\noindent observatories of Göttingen and Altona, both equipped with excellent
instruments, and both, by a singular coincidence, lying so nearly on one and
the same meridian that specific locations in the observatories must be given
to state a difference. With reference to the centres of the axes of the
\textsc{Reichenbach} meridian circles, the Altona Observatory lies only
\(7\tfrac12\) toises farther west.

The extent of the celestial arc corresponding to the portion of the Earth's
meridian between the two observatories already follows from their absolute
altitudes of the pole, for whose determination the continuing observations
constantly supply new contributions. Nevertheless, it was of great importance
to obtain a determination of the difference in latitude by another method,
with one and the same instrument of the first rank. Court Councillor \textsc{Gauss}
was able to use the excellent \textsc{Ramsden} zenith sector for this purpose.
It had been used for similar operations in the English arc measurement and,
as is well known, was described in detail by \textsc{Mudge}.

The work is divided into four sections. The first lists the stars observed.
It is characteristic of the modern art of observation that on important
occasions the number of observations is greatly increased. The aim is to
reduce the influence of the imperfections of the senses and instruments
(for none \textls[100]{can} be absolutely perfect) and of unavoidable external
disturbances to a very small fraction of its usual magnitude, since eliminating
it is impossible. This aim can be achieved only by letting the individual
sources of error come into play in many different ways over a large number of
observations. Thus, in particular, the irregular graduation errors of a
non-repeating instrument can be made to cancel out as well as possible only
by observing a considerable number of stars with different declinations.
The author therefore selected 43 stars in suitable positions for observation,
some of which do not yet appear in any star catalogue.

The second section deals with the observations themselves. They were made
in Göttingen from the beginning of April to the middle of May, and afterwards
in Altona during June, and numbered 900
\par

\par\clearpage
\noindent\makebox[12mm][l]{}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN GÖTTINGEN AND ALTONA.}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 61}\par\medskip

\noindent in all. Every observation is listed individually, arranged at once
by star together with its reduction to the mean position for the beginning of
1827. The author considered the original journal format unnecessary, and it
would have doubled the length of the work.

The third section develops the results obtained from the observations. The
principal result is the difference in latitude between the two observatories.
For the locations of the meridian circles, it is fixed at \(2^\circ0'57''{,}42\)
after several combinations from different points of view, with only a
probable uncertainty of \(0''{,}07\) remaining. The observations show most
clearly a remarkable change in the collimation error. It was \(3''{,}76\)
in the Göttingen observations and \(1''{,}39\) in the Altona observations, and
must have undergone this change during transport, although that was conducted
with the greatest care. This fact is particularly important in assessing
the confidence due to the older Lapland arc measurement. It has rightly
been faulted for failing to reverse the zenith sector at each observation
site, and the claim that the collimation error was the same is by no means
satisfactorily justified by what has recently been advanced on this point
in an otherwise very valuable treatise. One also finds here the author's
observations of 1820 and 1824, used to establish the absolute altitude of the
pole at the Göttingen Observatory, the comparison of the result for the
degree of latitude from the Hanoverian arc measurement with the dimensions
of the Earth's spheroid that \textsc{Walbeck} derived in 1819 from all reliable
earlier arc measurements, the author's views on the irregularities of the
Earth's figure generally, and finally the comparison of the declinations of
the zenith stars obtained from the present observations with the determinations
by \textsc{Bradley} and \textsc{Piazzi}. For one of the smaller stars
(\textsc{Piazzi} 16. 291), a difference of \(10''{,}3\) from \textsc{Piazzi}'s
catalogue is remarkable. For the reasons given by the author, a proper motion
is unmistakable in this difference.

The fourth section contains the determination of the latitude of Seeberg
Observatory from the observations that the director of that observatory,
\par
\par
\endgroup

\clearpage
\noindent\makebox[2em][l]{62}\parbox{\dimexpr\linewidth-4em\relax}{\centering\small NOTICE.\quad DETERMINATION OF THE DIFFERENCE IN LATITUDE ETC.}\hfill\mbox{}\par
\noindent Mr.\ \textsc{Hansen}, made with \textsc{Ertel}'s meridian circle on the same zenith stars
at the same time as the author, by arrangement with him. The result, based on 206 observations,
is of still greater interest because the Seeberg Observatory is connected to the Hanoverian
triangulation network by the triangles measured under the direction of Lieutenant General
von \textsc{Müffling}.

Finally, the work closes with the result of a new calculation of all previous reliable arc
measurements, carried out by Dr.\ \textsc{Schmidt} at the author's request. The principles are similar
to those underlying \textsc{Walbeck}'s work mentioned above, but the calculation is more precise,
takes account of \textls[150]{all} the astronomical points occurring in the individual arc
measurements (rather than only the endpoints), and incorporates the results of the Hanoverian
arc measurement contained in the present work. This determination of the dimensions of the
Earth ellipsoid may be regarded as the most reliable conclusion that can so far be drawn from
all the latitude arc measurements. It is also of interest to see our conception of the degree
of accuracy so far attainable by this means established according to definite principles.
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{14mm}
\begin{center}\textbf{REMARKS.}\end{center}
{\small
In the original printing of the Difference in Latitude, which could also be checked against
\textsc{Gauss}'s surviving manuscript, some slight inaccuracies were found in the numerical
data. These were corrected only in part.

In the foregoing reprint, the original entry on p.\ 9 was changed for
\begin{center}
\par\noindent\begin{tabular}{ccccccl}
the&declination&of&star&26:&$50^\circ28'13''{,}12$&to $50^\circ38'13''{,}12$\\
»&»&»&»&40:&$56\quad42\quad21{,}84$&» $56\quad52\quad21{,}74$,
\end{tabular}
\end{center}
since otherwise the observed values given for these stars on pp.\ 22 and 27 are inconsistent
with the errors remaining after the adjustment on p.\ 35.

In Chapter II, the Observations, small changes of 1 to 2 hundredths of a second were made to
the final values on a few occasions to bring them into agreement with the observed values
and the reductions. This was done on the condition that the mean final values entering into
the subsequent calculation were unaffected. The following entries had to be left uncorrected.
\par\noindent\begin{tabular}{@{}p{.065\linewidth}p{.91\linewidth}@{}}
P.\ 21&For star 25 ($\theta$ Draconis), Altona. Limb west. June 16, the final value obtained
from the observed value and the two reductions is $1''$ greater than stated.\\
P.\ 22&For star 26, Altona. Limb east. June 27, the observed value and the reductions yield
a final value of $\ldots\ 34''{,}98$ instead of $\ldots\ 34''{,}89$. The latter value was used,
however, in taking the mean.\\
P.\ 26&For star 36, Göttingen. Limb west, the mean of the final values is $\ldots\ 21''{,}14$.
The stated value $\ldots\ 21''{,}13$ was used for the calculation.\\
P.\ 27&For star 40, Altona. Limb west. June 22, the final value derived from the observed value
and the reductions is $0''{,}10$ greater than stated there.
\end{tabular}

The following changes were made in Chapter III, Results.
\par\noindent\begin{tabular}{@{}p{.065\linewidth}p{.91\linewidth}@{}}
P.\ 30&The difference in latitude from the observations of star 39, given as $2^\circ0'58''{,}51$
in the original, was changed to $\ldots\ 58''{,}57$, as follows from the values on p.\ 27.
The stated mean value of the difference in latitude on p.\ 30 is unaffected.
The weight of the result is $213{,}42$, as stated. The original gives $213{,}41$ for this.\\
P.\ 34&In Art.\ 6, line 8 from the top, the original value for the correction to the collimation
error in Göttingen, $-0''{,}012$, was changed to $+0''{,}012$, in accordance with the values $3''{,}75$
on p.\ 32, line 2 from the top, and $3''{,}76$ on p.\ 34, line 12 from the top.
Recalculation confirmed that the $+$ sign is correct.
\end{tabular}\par
}

\clearpage
\noindent\makebox[2em][l]{64}\parbox{\dimexpr\linewidth-4em\relax}{\centering\small REMARKS.\quad DETERMINATION OF THE DIFFERENCE IN LATITUDE ETC.}\hfill\mbox{}\par
{\small
\par\noindent\begin{tabular}{@{}p{.065\linewidth}p{.91\linewidth}@{}}
P.\ 45&In the error column of the table
\end{tabular}
\begin{center}
\par\noindent\begin{tabular}{llllll}
the first&value&$-0''{,}31$&in the original&to&$-0''{,}30$,\\
the last&»&$-0{,}23$&»\quad »&»&$-0{,}24$;
\end{tabular}
\end{center}
\begin{quote}
and the sum of the products of the squared errors and the weights, given twice in the original
as $9{,}6184$, was changed to $9{,}6154$.
\end{quote}
The following entry was left unchanged.
\par\noindent\begin{tabular}{@{}p{.065\linewidth}p{.91\linewidth}@{}}
P.\ 31&For star 9, Altona, the weight of the collimation error, $4{,}00$. According to the number
of observations on p.\ 15, it must be $5{,}33$. The value $4{,}00$ was retained because it was used
to derive the final result on p.\ 32.
\end{tabular}

A further remark concerns Art.\ 7, p.\ 35. The sum of the products of the squares of the
differences listed in Art.\ 6 and the corresponding numbers of observations is given there as
$292{,}8249$. Since it did not yield exactly the mean error of an observation derived therefrom,
$1''{,}5308$, these values were recalculated. The recalculation gave $291{,}8422$ in place of the
first value, and hence $\pm1''{,}5280$ as the mean error of an observation and $\pm0''{,}1036$ as the
mean error of the difference in latitude in place of the original $\pm0''{,}1038$.

Finally, in Chapter IV, in the table on p.\ 53 for star 31, the zenith distance stated in the
original, $+4^\circ48'58''{,}28$, was changed to $+4^\circ57'58''{,}28$. The latter value can be
recovered from the latitude given alongside and the declination listed for the star on p.\ 9.

The treatise on the Lapland arc measurement mentioned by \textsc{Gauss} in the Notice of the
Determination of the Difference in Latitude etc., p.\ 61, is probably the one by
O.\ A.\ \textsc{Rosenberger}, Über die, auf Veranstaltung der französischen Academie, während der
Jahre 1736 und 1737 in Schweden vorgenommene Gradmessung. (Astr.\ Nachr.\ Sixth Volume, 1828.
Pp.\ 1--32).
\par\hfill\textsc{Krüger, Börsch.}\par
}
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{45mm}
\begin{center}
{\Huge EARTH ELLIPSOID}\par\vspace{10mm}
{\large AND}\par\vspace{10mm}
{\Huge GEODESIC.}
\end{center}
\clearpage
\null
\clearpage
\begin{center}
{\Large\textls[180]{POSTHUMOUS PAPERS.}}\par\vspace{12mm}
[1.]\par
The [Earth] ellipsoid.
\end{center}
Let $a$ be the semimajor and $b$ the semiminor axis. At a given place let $\varphi$ be the
astronomical latitude, $\varphi'$ the so-called corrected latitude
[and $\psi$ the reduced latitude]. Let $r$ be the distance from the centre, $x$ the
distance from the Earth's axis, and $y$ the distance from the equator.

Then, since the equation of the ellipse gives $\dfrac{xx}{aa}+\dfrac{yy}{bb}=1$, one can set
\[
x=r\cos\varphi'=a\cos\psi,\qquad y=r\sin\varphi'=b\sin\psi
\]
If $s$ denotes the elliptic arc between the place and the equator, one has
\[
-\sin\varphi\cdot\mathrm ds=\mathrm dx,\qquad\cos\varphi\cdot\mathrm ds=\mathrm dy,
\]
and thus
\[
\sin\varphi\cdot\mathrm ds=a\sin\psi\cdot\mathrm d\psi,\qquad\cos\varphi\cdot\mathrm ds=b\cos\psi\cdot\mathrm d\psi.
\]
It follows that
\[
\operatorname{tang}\psi=\frac ba\operatorname{tang}\varphi,\qquad\operatorname{tang}\varphi'=\frac{bb}{aa}\operatorname{tang}\varphi.
\]
Furthermore
\[
\begin{aligned}
\cos\psi&=\frac{a\cos\varphi}{\sqrt{(aa\cos\varphi^2+bb\sin\varphi^2)}}=\sqrt{\frac{\cos\varphi\cos\varphi'}{\cos(\varphi-\varphi')}},\quad&\cos\varphi'&=\frac{aa\cos\varphi}{\sqrt{(a^4\cos\varphi^2+b^4\sin\varphi^2)}}\\
\sin\psi&=\frac{b\sin\varphi}{\sqrt{(aa\cos\varphi^2+bb\sin\varphi^2)}}=\sqrt{\frac{\sin\varphi\sin\varphi'}{\cos(\varphi-\varphi')}},&\sin\varphi'&=\frac{bb\sin\varphi}{\sqrt{(a^4\cos\varphi^2+b^4\sin\varphi^2)}}
\end{aligned}
\]
\[
r=\sqrt{\frac{a^4\cos\varphi^2+b^4\sin\varphi^2}{aa\cos\varphi^2+bb\sin\varphi^2}}=a\sqrt{\frac{\cos\varphi}{\cos\varphi'\cos(\varphi-\varphi')}}=b\sqrt{\frac{\sin\varphi}{\sin\varphi'\cos(\varphi-\varphi')}}
\]
\noindent\hfill $9^*$\par

\clearpage
\noindent 68\hfill POSTHUMOUS PAPERS.\hfill\mbox{}\par
\[
\frac{a\,\mathrm d\psi}{\cos\psi^2}=\frac{b\,\mathrm d\varphi}{\cos\varphi^2},\quad\text{thus}\quad\frac{\mathrm ds}{\mathrm d\varphi}=\frac{bb\cos\psi^3}{a\cos\varphi^3}=\frac{aa\sin\psi^3}{b\sin\varphi^3}=\frac{aabb}{(aa\cos\varphi^2+bb\sin\varphi^2)^{\frac32}}
\]
\[
ee=1-\frac{bb}{aa}.
\]
If one quadrant of the Earth's meridian is $=Q$, then one quadrant of the equator is [cf.\ Volume IV, p.\ 330]
\[
\begin{aligned}
&=Q\cdot(1+\tfrac14ee+\tfrac7{64}e^4+\tfrac{15}{256}e^6+\tfrac{579}{16384}e^8+\tfrac{1515}{65536}e^{10}+\ldots)\\
&=Q:(1-\tfrac14ee-\tfrac3{64}e^4-\tfrac5{256}e^6-\tfrac{175}{16384}e^8-\tfrac{441}{65536}e^{10}-\ldots).
\end{aligned}
\]
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
For a flattening of $\tfrac1{310}$, $e=\dfrac{\sqrt{619}}{310}$, $\log e=8{,}9044836$
\[
\begin{array}{l@{\quad}l@{\quad}l}
ee\ldots\ 7{,}808\,9672&e^4\ldots\,\ldotp\ 5{,}617\,9344&e^6\ldots\,\ldotp\,\ldotp\ 3{,}426\,9016\\[4pt]
\tfrac14\ldots\,\ldotp\ 9{,}397\,9400&\tfrac7{64}\ldots\ 9{,}038\,9180&\tfrac{15}{256}\ldots\ 8{,}767\,8513
\end{array}
\]
Quadr.\ of the equat.\ [if $Q=10\,000\,000$ metres is assumed:]
\[
\begin{array}{r@{\quad}c@{\quad}r}
10\,016\,103^{\mathrm m}{,}015&&\\
45{,}379&&\\
0{,}157&&\\\cline{1-1}
10\,016\,148^{\mathrm m}{,}551&\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&7{,}000\,7008\\
&\left[\dfrac\pi2\right]\ldots&0{,}196\,1199\\\cline{3-3}
&\log a=&6{,}804\,5809.
\end{array}
\]
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\[
\text{Flattening}=\omega,\qquad b=a(1-\omega),\qquad ee=(2-\omega)\omega.
\]
\[
e=\sin E,\qquad\frac{1-\sqrt{(1-ee)}}{1+\sqrt{(1-ee)}}=\operatorname{tang}\tfrac12E^2.
\]
For $\omega=\dfrac1{302{,}68}$ [one has]
\[
E=4^\circ39'31''{,}355,\qquad\operatorname{tang}\tfrac12E\ldots\ 8{,}609\,3534
\]
\[
\begin{array}{l@{\quad}l@{\quad}l}
ee\ldots\ 7{,}819\,3287&e^4\ldots\,\ldotp\ 5{,}638\,6574&e^6\ldots\,\ldotp\ 3{,}457\,9861\\[4pt]
\tfrac14\ldots\ 9{,}397\,9400&\tfrac7{64}\ldots\ 9{,}038\,9180&\tfrac{15}{256}\ldotp\,\ldotp\ 8{,}767\,8513
\end{array}
\]
[For $Q=10000000$ metres the quadrant of the equator is therefore:]

\clearpage
\noindent\mbox{}\hfill THE EARTH ELLIPSOID.\hfill 69\par
\[
\begin{array}{r@{\quad}c@{\quad}r}
10\,016\,491^{\mathrm m}{,}8250&&\\
47{,}5954&&\\
0{,}1682&&\\\cline{1-1}
10\,016\,539^{\mathrm m}{,}5886&\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&7{,}000\,7177\,118\\
&\left[\dfrac\pi2\right]\ldots&0{,}196\,1198\,770\\\cline{3-3}
\multicolumn{2}{r}{\log a\text{ (in metres)}=}&6{,}804\,5978\,348
\end{array}
\]
[Given the] meridian quadrant $=5130878{,}3$ toises[, one has]
\[
\log a\text{ (in toises)}=6{,}514\,7893\,106.
\]
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
Numbers concerning the Earth's spheroid.
\[
\text{Flattening}=\frac1{302{,}78},\quad ee=\frac{604{,}56}{(302{,}78)^2},\quad\log ee=7{,}81918\,50399{\scriptstyle45}.
\]
[The circumference of the meridian $=$] the circumference of the equator times
\[
\begin{aligned}
\bigg(1-\tfrac14ee&-\frac{1.3}{4.16}e^4-\frac{1.3.15}{4.16.36}e^6-\frac{1.3.15.35}{4.16.36.64}e^8-\frac{1.3.15.35.63}{4.16.36.64.100}e^{10}\\
&\bigg[-\frac{1.3.15.35.63.99}{4.16.36.64.100.144}e^{12}-\frac{1.3.15.35.63.99.143}{4.16.36.64.100.144.196}e^{14}\bigg]-\ldots\bigg).
\end{aligned}
\]
\[
\begin{array}{rcl}
\tfrac14ee&=&\multicolumn{1}{r}{0{,}00164\,86370\,23537\,4099}\\[3pt]
\tfrac3{64}e^4&=&\multicolumn{1}{r}{20385\,03026\,5312}\\[3pt]
\tfrac5{256}e^6&=&\multicolumn{1}{r}{56\,01252\,6094}\\[3pt]
\tfrac{175}{16384}e^8&=&\multicolumn{1}{r}{20200\,3209}\\[3pt]
\tfrac{441}{65536}e^{10}&=&\multicolumn{1}{r}{83\,9236}\\[3pt]
\tfrac{4851}{1048576}e^{12}&=&\multicolumn{1}{r}{3805}\\[3pt]
\left[\tfrac{693693}{205520896}e^{14}\right]&=&\multicolumn{1}{r}{18}\\\cline{3-3}
&&0{,}00165\,06811\,48101\,1773\\[3pt]
\text{Sum of the series}&=&0{,}99834\,93188\,51898\,8227
\end{array}
\]
\[
\begin{array}{rcl}
\text{Logarithm.}&\ldots&9{,}99928\,25259{\scriptstyle92}\\
\dfrac{20\,000\,000}{\pi}&\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&6{,}80388\,01229{\scriptstyle70}\\\cline{3-3}
\text{\raisebox{.5ex}{.}}\quad\log a&=&6{,}80459\,75969{\scriptstyle78}.
\end{array}
\]

\clearpage
\noindent 70\hfill POSTHUMOUS PAPERS.\hfill\mbox{}\par
\begin{center}[2.]\par
[Equation of the vertical plane of the ellipsoid of revolution.]\end{center}
Consider a plane that is perpendicular to the surface of the ellipsoid at longitude $0$ and latitude
$\varphi^0$ and that intersects the northern part of the meridian there at an angle
$\zeta^0$. For points in the intersection of this plane and the surface, the condition is
\[
\frac{\cos\varphi\cos\lambda\sin\varphi^0}{\sqrt{(1-ee\sin\varphi^2)}}+\frac{\cos\varphi\sin\lambda\operatorname{cotang}\zeta^0}{\sqrt{(1-ee\sin\varphi^2)}}-\frac{(1-ee)\sin\varphi\cos\varphi^0}{\sqrt{(1-ee\sin\varphi^2)}}=\frac{ee\cos\varphi^0\sin\varphi^0}{\sqrt{(1-ee\sin\varphi^{0^2})}}
\]
or, more simply,
\[
\cos\varphi\cos\lambda\sin\varphi^0+\cos\varphi\sin\lambda\operatorname{cotang}\zeta^0-(1-ee)\sin\varphi\cos\varphi^0=ee\cos\varphi^0\sin\varphi^0\sqrt{\frac{1-ee\sin\varphi^2}{1-ee\sin\varphi^{0^2}}}.
\]
\begin{center}[3.]\end{center}
Equation of the ellipsoid [of revolution] with respect to a tangent plane:
\[
xx(1-ee\sin\varphi^2)+yy(1-ee)+xzee\sin2\varphi+zz(1-ee\cos\varphi^2)-\frac{2bbz}{a\sqrt{(1-ee\sin\varphi^2)}}=0.
\]
[The $x$-axis is tangent to the meridian ellipse, positive towards the south. The $z$-axis
coincides with the direction of the normal and is positive towards the interior of the ellipsoid.]

[One also has:]
\[
\left(\frac{x\sin\varphi-z\cos\varphi}{a}\right)^2+\left(\frac{x\cos\varphi+z\sin\varphi}{b}\right)^2+\frac{yy}{aa}=\frac{2z}{a\sqrt{(1-ee\sin\varphi^2)}}.
\]
[If one sets]
\[
\begin{aligned}
x&=s\cos\delta\cos\theta\\
y&=s\cos\delta\sin\theta\\
z&=s\sin\delta,
\end{aligned}
\]
[where $\delta$ is the angle of depression and $\theta$ the azimuth, the result is]
\[
s\left(1+\frac{ee}{1-ee}(\cos\varphi\cos\theta\cos\delta+\sin\varphi\sin\delta)\right)^2\sqrt{(1-ee\sin\varphi^2)}=2a\sin\delta.
\]
[Approximately one has]
\[
\sin\lambda=\frac{s\cos\delta\sin\theta\sqrt{(1-ee\sin\varphi^2)}}{a\cos\varphi}.
\]
\begin{center}\rule{.18\textwidth}{.4pt}\end{center}

\clearpage
\noindent\mbox{}\hfill THE EARTH ELLIPSOID.\hfill 71\par
\vspace{12mm}
\begin{center}\textbf{REMARKS.}\end{center}
{\small
Note [1] is taken from a notebook. The corresponding numerical values were found in two other
notebooks. The numbers concerning the ellipsoid are entered on the last page of \textsc{Gauss}'s
copy of »Mathematischen Abhandlungen von Dr.\ H.\ F.\ \textsc{Scherk}. Berlin, 1825«. The flattening
$\tfrac1{310}$ was the value used by General von \textsc{Müffling} as the basis for the Prussian
surveys. As the letter to \textsc{Olbers} of 18 April 1822 shows, at the beginning of his arc
measurement work \textsc{Gauss} inadvertently used the flattening $\dfrac1{302{,}68}$ in place of
\textsc{Walbeck}'s value. Indeed, several tables and calculations are based on it. \textsc{Gauss}
at first intended to keep this value, but later decided (see \textsc{Gauss}'s letter to
\textsc{Olbers} of 1 March 1827) to adopt \textsc{Walbeck}'s value $\dfrac1{302{,}78}$. This is
therefore the basis for the calculation of \textsc{Gauss}'s measurements. The length of the meridian
quadrant according to \textsc{Walbeck} is $5130878{,}22$ toises (Dissertatio de forma et magnitudine
telluris ex dimensis arcubus meridiani definiendis. Aboae, 1819).

[2] and the first part of [3] belong to the same notebook as [1]. The second part of [3]
was found on a single leaf.
\par\hfill\textsc{Krüger, Börsch.}\par
}
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}

\begingroup
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\def\ixrad{\mathord{\vcenter{\hbox{\Large\(\surd\)}}}}
\def\ixeq#1#2{%
  \par\noindent\hspace{.06\linewidth}%
  \makebox[.10\linewidth][l]{#1}%
  \makebox[.68\linewidth][c]{\(\displaystyle #2\)}\par\smallskip}
\def\ixmathdots#1{\mathinner{\ifcase#1\or.\or.\,.\or.\,.\,.\or.\,.\,.\,.\or.\,.\,.\,.\,.\fi}}
\def\ixpoints#1{\(\ixmathdots{#1}\)}

\par\clearpage

\vspace*{.10\textheight}
\begin{center}{\LARGE P\,O\,S\,T\,H\,U\,M\,O\,U\,S\quad P\,A\,P\,E\,R\,S.}\end{center}
\vspace{.05\textheight}
\begin{center}
[1.]\\[.5ex]
Foundation of my theory of the geodesic.
\end{center}

[Let]
\begin{quote}
\(\varphi\) denote latitude, \(\lambda\) longitude, \(\zeta\) azimuth [reckoned eastward from north], and \(s\) the length
[of a geodesic. Let \(a\) also denote the semimajor axis and \(e\) the
eccentricity of the meridian ellipse].
\end{quote}

For well-known reasons we have [if \(r\) is the radius of the parallel]
\[
r\sin\zeta=\text{const.},
\]
\noindent hence
\[
\frac{1-ee\sin\varphi^2}{\cos\varphi^2\sin\zeta^2}=\text{const.}
\]
Let
\[
\operatorname{cotang}\zeta=t,
\]
\noindent then
\[
\frac{(1-ee+ee\cos\varphi^2)(1+tt)}{\cos\varphi^2}
=\text{const.}=
\frac{(1-ee+ee\cos\varphi'{}^2)(1+t't')}{\cos\varphi'{}^2},
\]
\noindent or, on subtracting \(ee\),
\[
\frac{1-ee+(1-ee\sin\varphi^2)tt}{\cos\varphi^2}
=\frac{1-ee+(1-ee\sin\varphi'{}^2)t't'}{\cos\varphi'{}^2}.
\]
Thus if we set
\[
\ixrad\frac{1-ee\sin\varphi^2}{1-ee}\,.\,\operatorname{cotang}\zeta
=\operatorname{cotang}R,
\]
\noindent we obtain
\[
\cos\varphi\sin R=\cos\varphi'\sin R'=\text{const.}
\]

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{GEODESIC.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 73}\par\medskip

Write
\[
\ixrad\frac{1-ee\sin\varphi^2}{1-ee}=A,
\]
\noindent then
\ixeq{1)}{\operatorname{tang}\zeta=A\operatorname{tang}R}
\ixeq{2)}{\sin H=\cos\varphi\sin R}
\ixeq{3)}{\cos R=\cos\zeta\ixrad\frac{1-ee\cos H^2}{1-ee}}
\ixeq{\(3^{*})\)}{\sin R=\sin\zeta\ixrad\frac{1-ee\cos H^2}{1-ee\sin\varphi^2}}
\noindent\hfill
\begin{tikzpicture}[x=.145mm,y=-.145mm,line width=.44pt]
\draw (0,95) .. controls (47,53) and (102,13) .. (159,0)
  .. controls (171,35) and (172,76) .. (167,110)
  .. controls (104,110) and (54,107) .. (0,95) -- cycle;
\node[font=\scriptsize,inner sep=1pt] at (79,21) {\(Q\)};
\node[font=\scriptsize,inner sep=1pt] at (146,15) {\(R\)};
\node[font=\scriptsize,inner sep=1pt] at (180,48) {\(\varphi\)};
\node[font=\scriptsize,inner sep=1pt] at (58,90) {\(90^\circ-H\)};
\node[font=\scriptsize,inner sep=1pt] at (149,96) {\(90^\circ\)};
\node[font=\scriptsize,inner sep=1pt] at (96,118) {\(P\)};
\end{tikzpicture}\hfill\null\par
\ixeq{4)}{\operatorname{tang}P=\sin\varphi\operatorname{tang}R}
\ixeq{5)}{\operatorname{tang}Q=\frac{\operatorname{tang}\varphi}{\cos R}}
\ixeq{6)}{\operatorname{tang}H=\frac{\sin P}{\operatorname{tang}\varphi}.}
[Now
\[
\begin{aligned}
\mathrm ds\,.\,\cos\zeta
&=\mathrm ds\,.\,\cos R\ixrad\frac{1-ee}{1-ee\cos H^2}
=\frac{a(1-ee)}{(1-ee\sin\varphi^2)^{\frac32}}\mathrm d\varphi\\
\mathrm ds\,.\,\sin\zeta
&=\mathrm ds\,.\,\sin R\ixrad\frac{1-ee\sin\varphi^2}{1-ee\cos H^2}
=\frac{a\cos\varphi}{(1-ee\sin\varphi^2)^{\frac12}}\mathrm d\lambda.
\end{aligned}
\]
\noindent But since
\[
\begin{aligned}
\cos R\,.\,\mathrm dQ&=\mathrm d\varphi\\
\sin R\,.\,\mathrm dQ&=\cos\varphi\,.\,\mathrm dP
\end{aligned}
\]
\noindent we obtain]
\[
\begin{aligned}
\frac{\mathrm ds}{a\,\mathrm dQ}
&=\frac{\surd(1-ee)\surd(1-ee\cos H^2)}
{(1-ee\sin\varphi^2)^{\frac32}}\\
\frac{\mathrm ds}{a\,\mathrm dQ}
&=\frac{\surd(1-ee\cos H^2)}{1-ee\sin\varphi^2}\frac{\mathrm d\lambda}{\mathrm dP},
\end{aligned}
\]
\noindent [hence]
\par\smallskip
\noindent\textbf{IX.}\hfill 10\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 74}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{POSTHUMOUS PAPERS.}}\makebox[12mm][r]{}\par\medskip

\[
[\mathrm d\lambda=\ixrad\frac{1-ee}{1-ee\sin\varphi^2}\,.\,\mathrm dP
=\ixrad\frac{1-ee}{1-ee\sin\varphi^2}\,.\,\frac{\sin H}{\cos\varphi^2}\mathrm dQ
\]
\noindent or, since \(\sin\varphi=\cos H\sin Q\),]
\[
\mathrm ds=\frac{a\surd(1-ee)\surd(1-ee\cos H^2)}
{(1-ee\cos H^2\sin Q^2)^{\frac32}}\mathrm dQ
\]
\[
\left[\mathrm d\lambda=\frac{\surd(1-ee)\,.\,\sin H}
{(1-\cos H^2\sin Q^2)\surd(1-ee\cos H^2\sin Q^2)}\mathrm dQ\right].
\]

\bigskip
\begin{center}
[2.]\\[.5ex]
Shortest line on the spheroid.
\end{center}

\(\zeta\) azimuth, reckoned eastward from north.

Suppose
\[
\frac{\cos\varphi\sin\zeta}{\surd(1-ee\sin\varphi^2)}=\cos I,
\]
\noindent which is constant,
\[
\frac{\operatorname{tang}I}{\surd(1-ee)}=\operatorname{tang}i
\]
\noindent [\(i\) has the same meaning here as \(90^\circ-H\) above]
\[
\frac{\operatorname{tang}\varphi}{\operatorname{tang}i}=\sin P,\qquad
\left[\frac{\sin\varphi}{\sin i}=\sin Q\right],
\]
\noindent then
\[
\begin{aligned}
\cos P\sin I&=\cos\zeta\\
\cos P\sin i&=\cos R\\
\cos R&=\frac{\cos\zeta\surd(1-ee\sin i^2)}{\surd(1-ee)}\\
\sin R&=\frac{\sin\zeta\surd(1-ee\sin i^2)}{\surd(1-ee\sin\varphi^2)}\\
\operatorname{tang}R&=\frac{\operatorname{tang}\zeta\surd(1-ee)}{\surd(1-ee\sin\varphi^2)},
\end{aligned}
\]
\[
\begin{aligned}
\mathrm d\lambda&=\mathrm dP\ixrad\frac{1-ee}{1-ee\sin\varphi^2}\\
\mathrm ds&=a\,\mathrm dQ\frac{1-ee}{(1-ee\cos I^2)^{\frac12}(1-ee\sin\varphi^2)^{\frac32}}\\
&=a\,\mathrm dQ\frac{\surd(1-ee)\surd(1-ee\sin i^2)}
{(1-ee\sin\varphi^2)^{\frac32}}.
\end{aligned}
\]

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{GEODESIC.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 75}\par\medskip

\noindent [Since]
\[
\mathrm d\zeta=\mathrm ds\frac{\sin\zeta(1-ee\sin\varphi^2)^{\frac12}\operatorname{tang}\varphi}{a}
[=\mathrm d\lambda\,.\,\sin\varphi]
\]
\noindent [we also obtain]
\[
\mathrm d\zeta=\mathrm dP\,.\,\sin\varphi\ixrad\frac{1-ee}{1-ee\sin\varphi^2}
\]
\noindent [or, since \(\mathrm dP\,.\,\sin\varphi=\mathrm dR\),]
\[
\mathrm d\zeta=\mathrm dR\ixrad\frac{1-ee}{1-ee\sin\varphi^2}.
\]
Let
\[
\ixrad\frac{1-ee\sin\varphi^2}{1-ee}=A
\]
\[
\frac{a\cos R}{\cos\zeta\surd(1-ee)}
=\frac a{\surd(1-ee)\surd(1-ee\cos I^2)}=\text{const.}=B,
\]
\noindent [we have]
\[
\begin{aligned}
\frac{\operatorname{tang}\zeta}{A}&=\operatorname{tang}R\\
\mathrm dQ&=\frac{A^3}{B}\mathrm ds\\
\mathrm d\lambda&=\frac{\mathrm dP}A\\
\mathrm d\zeta&=\frac{\mathrm dR}A.
\end{aligned}
\]

The following formulas are very convenient for determining \(\varphi'-\varphi\), \(R'-R\), and \(\Delta P\) indirectly.
For brevity, the notation
\[
\varphi^{*}=\tfrac12(\varphi+\varphi'),\qquad R^{*}=\tfrac12(R+R')
\]
\noindent is used.

\noindent\hfill
\begin{tikzpicture}[x=.129mm,y=-.129mm,line width=.45pt]
\draw (16,225) .. controls (1,166) and (15,59) .. (72,22)
  .. controls (95,5) and (115,0) .. (134,1)
  .. controls (96,31) and (85,98) .. (97,148);
\draw (0,226) .. controls (31,189) and (74,143) .. (119,115);
\node[font=\scriptsize,inner sep=1pt] at (80,38) {\(\Delta P\)};
\node[font=\scriptsize,inner sep=1pt,anchor=west] at (112,53) {\(90^\circ-\varphi'\)};
\node[font=\scriptsize,inner sep=1pt,anchor=east] at (15,93) {\(90^\circ-\varphi\)};
\node[font=\scriptsize,inner sep=1pt] at (111,103) {\(R'\)};
\node[font=\scriptsize,inner sep=1pt] at (23,180) {\(R\)};
\node[font=\scriptsize,inner sep=1pt] at (67,184) {\(\Delta Q\)};
\end{tikzpicture}\hfill\null\par
\[
\begin{aligned}
\varphi'-\varphi&=\alpha\,.\,\Delta Q\cos R^{*}\\
R'-R&=\beta\,.\,\Delta Q\sin R^{*}\operatorname{tang}\varphi^{*}\\
\Delta P&=\gamma\,.\,\frac{\Delta Q\sin R^{*}}{\cos\varphi^{*}}
\end{aligned}
\]
\noindent\hfill \(10^{*}\)\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 76}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{POSTHUMOUS PAPERS.}}\makebox[12mm][r]{}\par\medskip

\[
\begin{array}{@{}l@{\qquad}l@{}}
\begin{aligned}[t]
\log\alpha&=\frac{\mathrm{III}+2\mathrm{IV}}3\\[.4ex]
\log\beta&=\frac{\mathrm{III}+2\mathrm I}3\\[.4ex]
\log\gamma&=\frac{\mathrm{IV}-\mathrm I}3=\frac{\mathrm{III}-\mathrm{II}}3
\end{aligned}
&
\begin{array}[t]{@{}r@{\;}l@{}}
\mathrm{I}&=\log\sec\tfrac12\Delta Q\\
\mathrm{II}&=\log\sec\tfrac12(\varphi'-\varphi)\\
\mathrm{III}&=\log\sec\tfrac12(R'-R)\\
\mathrm{IV}&=\log\sec\tfrac12\Delta P\\
\multicolumn{2}{@{}l@{}}{\text{and as a check: }\mathrm I+\mathrm{III}=\mathrm{II}+\mathrm{IV}.}
\end{array}
\end{array}
\]

\begin{center}Example.\end{center}
[Given are \(\varphi\), \(\Delta s\), and \(\zeta\). In this example azimuths are
reckoned eastward from south. The calculation concerns an ellipsoid whose
flattening is \(\frac1{302{,}68}\).]

\[
\begin{array}{@{}l@{\quad}r@{\;}l@{\quad}r@{\;}l@{\quad}r@{\;}l@{}}
\text{Kirchhesepe}&\varphi=&52^\circ\,37'\,32''{,}228&
\zeta=&284^\circ\,54'\,46''{,}185&R=&284^\circ\,55'\,48''{,}901\\
\text{Queckenberg}&\varphi'=&52\quad32\quad23{,}593&
\zeta'=&285\quad19\quad35{,}649&R'=&285\quad20\quad40{,}189\\
\cline{2-3}\cline{6-7}
&\varphi^*=&52\quad34\quad57{,}910&&&R^*=&285\qquad8\quad14{,}545
\end{array}
\]

{\small
\[
\GaussNewcommand{\arraystretch}{1.16}
\begin{array}{@{}l@{\;}r@{\qquad}l@{\;}r@{\qquad}l@{\;}r@{}}
A\ \ldotp\,\ldotp\,\ldotp&0{,}000\,5306.81&
{[}\log a=&6{,}804\,5978&
\Delta Q\ \ldotp\,\ldotp\,\ldotp\,\ldotp&3{,}072\,5772\\
A'\ \ldotp\,\ldotp\,\ldotp&0{,}000\,5327.56&
\log\rho=&4{,}685\,5749]&
\cos R^*\ \ldotp\,\ldotp&9{,}416\,8638\\
\cline{6-6}
\operatorname{tang}\zeta\ \ldotp\,\ldotp&0{,}574\,5975_n&
\cos\zeta\ \ldotp\,\ldotp\,\ldotp&9{,}410\,5228&&2{,}489\,4410\\
1:A\ \ldotp\,\ldotp\,\ldotp&-5307&
\cos R\ \ldotp\,\ldotp\,\ldotp&9{,}411\,0183&
\alpha\ \ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&+40\\
\cline{2-2}\cline{4-4}
\operatorname{tang}R\ \ldotp\,\ldotp&0{,}574\,0668_n&&-4955&
\multicolumn{2}{r}{-(\varphi'-\varphi)=308''{,}635}\\
\cline{5-6}\noalign{\vskip .45pt}\cline{5-6}
&&\dfrac{\surd(1-ee)}{a\rho}\ \ldotp\,\ldotp&8{,}508\,3901&
\Delta Q\ \ldotp\,\ldotp\,\ldotp\,\ldotp&3{,}072\,5772\\
\cline{4-4}
\mathrm I=&0{,}000\,0018&
1:B\ \ldotp\,\ldotp\,\ldotp\,\ldotp&8{,}507\,8946&
\sin R^*\ \ldotp\,\ldotp&9{,}984\,6634_n\\
\cline{6-6}
\mathrm{II}=&1&
{A^{*}}^3\ \ldotp\,\ldotp\,\ldotp\,\ldotp&+15952&&3{,}057\,2406_n\\
\cline{4-4}
\mathrm{III}=&29&&8{,}509\,4898&
\operatorname{tang}\varphi^*\ \ldotp\,\ldotp&0{,}116\,3188\\
\mathrm{IV}=&45&
\Delta s\ \ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&4{,}563\,0874&
\cos\varphi^*\ \ldotp\,\ldotp&9{,}783\,6284\\
\cline{4-4}\cline{6-6}
&&\Delta Q\ \ldotp\,\ldotp\,\ldotp\,\ldotp&3{,}072\,5772&&3{,}173\,5594_n\\
&&&&\beta\ \ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&+22\\[1ex]
&&&&\multicolumn{2}{r}{R'-R=1491''{,}288}\\
\cline{5-6}\noalign{\vskip .45pt}\cline{5-6}
&&R'-R\ \ldotp\,\ldotp&3{,}173\,5616&&3{,}273\,6122\\
&&\Delta P\ \ldotp\,\ldotp\,\ldotp\,\ldotp&3{,}273\,6131&
\gamma\ \ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&+9\\
&&1:A^*\ \ldotp\,\ldotp\,\ldotp&-5317&
\multicolumn{2}{r}{\Delta P=1877''{,}643}\\
\cline{4-4}\cline{5-6}\noalign{\vskip .45pt}\cline{5-6}
&&\multicolumn{2}{r}{\zeta'-\zeta=1489''{,}464}&&\\
\cline{3-4}\noalign{\vskip .45pt}\cline{3-4}
&&\lambda=&1875''{,}346&&\\
&&=&31'\,15''{,}346&&\\
\cline{3-4}\noalign{\vskip .45pt}\cline{3-4}
\end{array}
\]
\par
}

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{GEODESIC.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 77}\par\medskip

All these rules can be replaced by much simpler ones
if we retain the true azimuths and introduce modified latitudes \(\psi\)
such that \(\operatorname{tang}\psi=\surd(1-ee)\,.\,\operatorname{tang}\varphi\).

\begin{center}
Auxiliary table for \(\mathrm C\,.\log\surd(1-ee\sin\varphi^2)\);
\(\mathrm C\,.\log\surd(1-ee)=14372.073\)\\
{[in units of the 7th decimal place].}
\end{center}

\noindent\hfill
{\small\setlength{\tabcolsep}{4.5pt}\GaussNewcommand{\arraystretch}{1.12}%
\begin{tabular}{@{}rr|r||rr|r||rr|r||rr|r@{}}
\hline
\(48^\circ\)&\(0'\)&7925.420&\(50^\circ\)&\(0'\)&8422.342&\(52^\circ\)&\(0'\)&8913.294&\(54^\circ\)&\(0'\)&9395.884\\
&4&42.053&&4&&&4&29.528&&4&\\
&8&58.683&&8&55.284&&8&45.753&&8&9427.701\\
&12&75.309&&12&71.745&&12&61.969&&12&\\
&16&7991.932&&16&8488.200&&16&78.175&&16&59.469\\
\hline
&20&8008.550&&20&8504.648&&20&8994.371&&20&\\
&24&25.163&&24&21.088&&24&9010.558&&24&9491.188\\
&28&41.772&&28&37.521&&28&26.735&&28&\\
&32&58.376&&32&53.947&&32&42.902&&32&9522.856\\
&36&74.976&&36&70.366&&36&59.059&&36&\\
\hline
&40&8091.571&&40&8586.777&&40&75.205&&40&54.474\\
&44&8108.162&&44&8603.180&&44&9091.341&&44&\\
&48&24.748&&48&19.576&&48&9107.467&&48&9586.042\\
&52&41.329&&52&35.964&&52&23.583&&52&9601.806\\
&56&57.904&&56&52.344&&56&39.688&&56&17.557\\
\hline
49&0&74.475&51&0&68.716&53&0&55.783&55&0&33.296\\
&4&8191.040&&4&8685.080&&4&71.868&&4&49.022\\
&8&8207.599&&8&8701.436&&8&9187.941&&8&64.734\\
&12&24.154&&12&17.784&&12&9204.004&&12&80.433\\
&16&40.703&&16&34.124&&16&20.056&&16&9696.119\\
\hline
&20&57.246&&20&50.455&&20&36.097&&20&9711.791\\
&24&73.783&&24&66.778&&24&52.127&&24&27.450\\
&28&8290.315&&28&83.092&&28&68.146&&28&9743.095\\
&32&8306.840&&32&8799.398&&32&9284.154&&&\\
&36&23.360&&36&8815.695&&36&9300.150&&&\\
\hline
&40&39.876&&40&31.984&&40&16.135&&&\\
&44&56.385&&44&48.264&&44&32.108&&&\\
&48&&&48&64.535&&48&&&&\\
&52&8389.374&&52&80.797&&52&64.019&&&\\
&56&&&56&8897.050&&56&&&&\\
\hline
50&0&8422.342&52&0&8913.294&54&0&9395.884&&&
\end{tabular}}\hfill\null\par

\begin{center}
[This table is based on a flattening of \(\frac1{302{,}68}\).]
\end{center}

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 78}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{POSTHUMOUS PAPERS.}}\makebox[12mm][r]{}\par\medskip

\begin{center}
[3.]\\[.5ex]
Geodesic.
\end{center}
\begin{quote}
\noindent \(\varphi\) \ixpoints{4} latitude\\
{[}\(\psi\) \ixpoints{4} reduced latitude]\\
\(\lambda\) \ixpoints{4} longitude\\
\(\left.
\begin{array}{@{}l@{}}
\zeta\ \text{\ixpoints{4} azimuth [reckoned eastward from south]}\\
s\ \text{\ixpoints{4} length}
\end{array}
\right\}\ \text{[of the geodesic]}\)\\
{[}\(a\) \ixpoints{4} semimajor axis\\
\(e\) \ixpoints{4} eccentricity].
\end{quote}
\[
\begin{aligned}
\surd(1-ee)\,.\,\operatorname{tang}\varphi&=\operatorname{tang}\psi\\
\frac{\cos\varphi}{\surd(1-ee\sin\varphi^2)}&=\cos\psi\\
\sin\varphi\ixrad\frac{1-ee}{1-ee\sin\varphi^2}&=\sin\psi\\
(1-ee\sin\varphi^2)(1-ee\cos\psi^2)&=1-ee\\
\frac{\mathrm d\varphi}{\sin\varphi\cos\varphi}
&=\frac{\mathrm d\psi}{\sin\psi\cos\psi}\\
\frac{\surd(1-ee)}{1-ee\sin\varphi^2}\mathrm d\varphi&=\mathrm d\psi.
\end{aligned}
\]
\noindent [We have]
\[
\begin{aligned}
\frac{\cos\varphi\sin\zeta}{\surd(1-ee\sin\varphi^2)}&=\cos I=\text{const.}\\
\mathrm d\lambda
\left[=\mathrm ds\,.\,\sin\zeta\frac{\surd(1-ee\sin\varphi^2)}{a\cos\varphi}\right]
&=\frac{\mathrm ds\,.\,\sin\zeta}{a\cos\psi}\\
-\mathrm d\varphi
&=\mathrm ds\,.\,\cos\zeta\frac{(1-ee\sin\varphi^2)^{\frac32}}{a(1-ee)}\\
-\mathrm d\psi&=\frac{\mathrm ds\,.\,\cos\zeta}{a\surd(1-ee\cos\psi^2)}.
\end{aligned}
\]
Suppose
\[
\mathrm d\sigma=\frac{\mathrm ds}{a\surd(1-ee\cos\psi^2)},\qquad
\mathrm dl=\frac{\mathrm d\lambda}{\surd(1-ee\cos\psi^2)},
\]
\noindent we obtain
\[
\mathrm dl=\frac{\mathrm d\sigma\,.\,\sin\zeta}{\cos\psi},\qquad
-\mathrm d\psi=\mathrm d\sigma\,.\,\cos\zeta.
\]
\noindent [Since]
\ixeq{1)}{\cos\psi\sin\zeta=\cos I,}
\noindent [we have]
\par

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{GEODESIC.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 79}\par\medskip

\[
\begin{aligned}
\mathrm d\sigma
&=-\frac{\mathrm d\psi\,.\,\cos\psi}{\surd(\cos\psi^2-\cos I^2)}
=-\frac{\mathrm d\sin\psi}{\surd(\sin I^2-\sin\psi^2)}\\
\sigma&=\operatorname{arc\,cos}\frac{\sin\psi}{\sin I}+\text{const.}
\end{aligned}
\]
\noindent Setting the constant \(=0\) gives
\ixeq{2)}{\sin\psi=\cos\sigma\sin I}
\noindent [and hence]
\ixeq{3)}{\operatorname{cotang}I=\operatorname{tang}\zeta\sin\sigma.}
\noindent [Furthermore,]
\[
\begin{aligned}
\mathrm dl&=-\frac{\mathrm d\psi}{\cos\psi}\operatorname{tang}\zeta
=-\frac{\mathrm d\psi\,.\,\cos I}{\cos\psi\surd(\cos\psi^2-\cos I^2)}\\
&=-\frac{\operatorname{cotang}I\,.\,\mathrm d\operatorname{tang}\psi}
{\surd(1-\operatorname{cotang}I^2\operatorname{tang}\psi^2)}.\\
l&=\operatorname{arc\,cos}(\operatorname{cotang}I\operatorname{tang}\psi)+\text{const.}
\end{aligned}
\]
\noindent Thus setting the constant \(=0\) gives
\ixeq{4)}{\operatorname{tang}\psi=\operatorname{tang}I\cos l,}
\noindent [consequently]
\ixeq{5)}{\sin\sigma=\sin l\cos\psi}
\ixeq{6)}{\operatorname{tang}l=\frac{\operatorname{tang}\sigma}{\cos I}.}
\noindent [Thus we obtain]
\ixeq{7)}{\mathrm dl=\frac{\cos I}{\cos\psi^2}\mathrm d\sigma
=\frac{\cos l^2}{\cos\sigma^2\cos I}\mathrm d\sigma.}

\noindent The integral \(\int\mathrm ds\) is easily found from 2, and the integral \(\int\mathrm d\lambda\)
from 2 and 7, namely
\[
\begin{gathered}
{[}\mathrm d\lambda=(1-ee\cos\psi^2)^{\frac12}\mathrm dl
=(1-\tfrac12 ee\cos\psi^2-\tfrac18e^4\cos\psi^4-\ldots)\mathrm dl]\\
\mathrm d\lambda=\mathrm dl-\tfrac12ee\cos I\,.\,\mathrm d\sigma
\{1+\tfrac14 ee(1-\cos\sigma^2\sin I^2)+\text{etc.}\}\\
\left[\frac{\mathrm ds}a=\mathrm d\sigma-\tfrac12ee(1-\cos\sigma^2\sin I^2)\mathrm d\sigma
\{1+\tfrac14 ee(1-\cos\sigma^2\sin I^2)+\text{etc.}\}\right].
\end{gathered}
\]

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 80}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{POSTHUMOUS PAPERS.}}\makebox[12mm][r]{}\par\medskip

\bigskip
\begin{center}
[Geodetic transfer of latitude, longitude, and azimuth.]\\[.8ex]
{[4.]}
\end{center}
[Let \(\rho\) denote the length of an arc of one second in units of the
radius, \(M\) the modulus of the chosen system of logarithms, \(a\) the
semimajor axis of the meridian ellipse of the ellipsoid of revolution, and \(e\) its
eccentricity. Further, let
\[
\begin{alignedat}{2}
\tfrac1{12}M\rho\rho&=\mu &\qquad \frac{\mu}{1-ee}&=E\\
\frac1{a\rho(1-ee)}&=A &\qquad \frac{M}{12aa(1-ee)}&=F\\
\frac1{a\rho}&=B &\qquad \frac{Mee}{12aa(1-ee)}&=G\\
\frac{\mu}{2(1-ee)}&=C &\qquad \tfrac32 ee\mu&=H\\
\frac{\mu(1-ee)}2&=D &\qquad \tfrac52 ee\mu&=I]
\end{alignedat}
\]
\[
\begin{aligned}
\frac1{1-ee\sin\varphi^2}&=QQ\\
\frac A{Q^3}&=A'\\
\frac BQ&=B'\\[.5ex]
C(1-3ee+2ee\sin\varphi^2)&=C'\\
DQ^4(1-8ee\sin\varphi^2)&=D'\\[.5ex]
\frac E{QQ}&=E'\\
\frac F{QQ}&=F'\\
\frac{G\sin\varphi^2}{QQ}&=G'\\[.5ex]
HQ^4(1-(2-4ee)\sin\varphi^2-3ee\sin\varphi^4)&=H'\\
IQ^4\left(1+\frac{2-12ee}{5}\sin\varphi^2+ee\sin\varphi^4\right)&=I'.
\end{aligned}
\]
\noindent [If \(\Delta\varphi\), \(\Delta\zeta\), and \(\Delta\lambda\) are the differences in latitude, azimuth, and longitude
between the initial and final points of the geodesic \(s\), and if \(\varphi\) and \(\zeta\)
are the arithmetic means of the latitudes and azimuths at the two points, then]
\par

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{GEODESIC.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 81}\par\medskip

\[
\begin{alignedat}{2}
\Delta\varphi&=A'\,.\,s\cos\zeta
&\,.\,\text{Number with }\log&(E'\Delta\lambda^2+C'\Delta\zeta^2-H'\Delta\varphi^2)\\
\Delta\zeta&=B'\,.\,s\sin\zeta\operatorname{tang}\varphi
&\,.\,\text{Number with }\log&(F'ss+C'\Delta\zeta^2+I'\Delta\varphi^2)\\
\Delta\lambda&=B'\,.\,s\frac{\sin\zeta}{\cos\varphi}
&\,.\,\text{Number with }\log&(G'ss+C'\Delta\zeta^2-D'\Delta\varphi^2).
\end{alignedat}
\]
\noindent [The coefficients \(A'\), \(B'\), \(C'\), \(D'\), etc., have \(\varphi\) as their argument.]

\begin{center}
[Example.]\\[.5ex]
{[Transfer of the geographical coordinates from Göttingen Observatory, 1,
to the principal triangulation station Hohehagen, 3. Here azimuths are
reckoned westward from south. Longitude is positive westward.]}
\end{center}
\[
\begin{array}{@{}r@{\;}l@{\qquad}r@{\;}l@{}}
51^\circ\,31'\,48''{,}1782&=\varphi_1&64^\circ\phantom{0}\,1'\,17''{,}5880&=\zeta_1\\
51\quad28\quad31{,}3844&=\varphi_3&243\quad52\quad52{,}6744&=\zeta_3\\
\hline
51\quad30\qquad9{,}7813&=\varphi&63\quad57\qquad5{,}1312&=\zeta\\
-3\quad16{,}7938&=\Delta\varphi&-8\quad24{,}9136&=\Delta\zeta
\end{array}
\]

{\small
\[
\GaussNewcommand{\arraystretch}{1.1}
\begin{array}{@{}l@{\;}r@{\qquad}l@{\;}r@{\qquad}r@{}}
s\ \ixmathdots{5}&4{,}141\,3507&&&\\
A'\ \ixmathdots{5}&8{,}510\,0643&&&\\
B'\ \ixmathdots{5}&8{,}508\,9486&&&\\
\cline{2-2}
A's\ \ixmathdots{4}&2{,}651\,4150&B's\ \ixmathdots{5}&2{,}650\,2993&\\
\cos\zeta\ \ixmathdots{3}&9{,}642\,5960&\sin\zeta\ \ixmathdots{4}&9{,}953\,4804&\\
\cline{2-2}\cline{4-4}
&2{,}294\,0110&&2{,}603\,7797&\\
&+5&\operatorname{tang}\varphi\ \ixmathdots{3}&0{,}099\,4371&\\
\multicolumn{2}{r}{-\Delta\varphi=196''{,}7938}&
\cos\varphi\ \ixmathdots{4}&9{,}794\,1237&\\
\cline{1-2}\cline{4-4}\noalign{\vskip .45pt}\cline{1-2}
&&&2{,}703\,2168&2{,}809\,6560\\
&&&+3&+1\\
&&\multicolumn{2}{r}{-\Delta\zeta=504''{,}9136}&
\Delta\lambda=645''{,}1431\\
\cline{3-4}\cline{5-5}\noalign{\vskip .45pt}\cline{3-4}\cline{5-5}
\end{array}
\]
\[
\begin{array}{@{}l@{\quad}l@{\quad}l@{\quad}l@{}}
ss\ \ixmathdots{4}\ 8{,}28270&
\Delta\varphi^2\ \ixmathdots{3}\ 4{,}58802&
\Delta\zeta^2\ \ixmathdots{3}\ 5{,}40643&
\Delta\lambda^2\ \ixmathdots{3}\ 5{,}61931\\
\hline
F'\ \ixmathdots{4}\ 1{,}95052&
-D'\ \ixmathdots{3}\ 4{,}61510_n&
C'\ \ixmathdots{4}\ 4{,}62648&
E'\ \ixmathdots{4}\ 4{,}93087\\
G'\ \ixmathdots{4}\ 9{,}55683&
\phantom{-}I'\ \ixmathdots{3}\ 3{,}24304&&\\
&-H'\ \ixmathdots{3}\ 2{,}26361&&
\end{array}
\]
\[
\begin{alignedat}{3}
-H'\Delta\varphi^2&=0.000
&\qquad F'ss&=1.711
&\qquad G'ss&=\phantom{-}0.007\\
C'\Delta\zeta^2&=1.079
&\qquad I'\Delta\varphi^2&=0.007
&\qquad -D'\Delta\varphi^2&=-0.160\\
E'\Delta\lambda^2&=3.550
&\qquad C'\Delta\zeta^2&=1.079
&\qquad C'\Delta\zeta^2&=\phantom{-}1.079
\end{alignedat}
\]
\par
}
\noindent\textbf{IX.}\hfill 11\hspace{.12\textwidth}\par
\par
\endgroup

\begingroup
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\clearpage
\noindent\makebox[12mm][l]{82}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Posthumous Papers.}}\makebox[12mm][r]{}\par\medskip
\begin{center}
\begingroup\fontsize{7.5}{9.0}\selectfont
\setlength{\tabcolsep}{1.8pt}\GaussNewcommand{\arraystretch}{1.03}
\begin{tabular}{r|r|r|r|r|r|r|r|r|r}\hline
\(51^\circ\)&\shortstack{\([\log A'\)\\\(8{,}510\ldotp\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log B'\)\\\(8{,}5089\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log10^7.F'\)\\\(1{,}9505.-10\)}&
\shortstack{\(\log10^7.G'\)\\\(9{,}5\ldotp\ldotp\ldotp\ldotp-20\)}&
\shortstack{\(\log10^7.D'\)\\\(4{,}61\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log10^7.I'\)\\\(3{,}24\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log(-10^7.H')\)\\\(2{,}2\ldotp\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log10^7.C'\)\\\(4{,}626\ldotp\ldotp-10\)}&
\shortstack{\(\log10^7.E'\)\\\(4{,}9308.-10]\)}\\\hline\hline
\(0'\) & \(8{,}510\,1012\) & \(8{,}508\,9610\) & \(1{,}95055\) & \(9{,}55074\) & \(4{,}61525\) & \(3{,}24181\) & \(2{,}22778\) & \(4{,}62643\) & \(4{,}93089\) \\
\(1\) & \(8{,}510\,1000\) & \(05\) &  & \(094\) & \(25\) & \(85\) & \(2{,}22902\) & \(4{,}62643\) &  \\
\(2\) & \(8{,}510\,0988\) & \(8{,}508\,9601\) &  & \(115\) & \(24\) & \(89\) & \(2{,}23025\) & \(4{,}62644\) &  \\
\(3\) & \(76\) & \(8{,}508\,9597\) & \(1{,}95055\) & \(135\) & \(24\) & \(93\) & \(148\) &  &  \\
\(4\) & \(63\) & \(93\) & \(1{,}95054\) & \(155\) & \(23\) & \(3{,}24197\) & \(271\) &  &  \\
\(5\) & \(8{,}510\,0951\) & \(8{,}508\,9589\) &  & \(9{,}55176\) & \(4{,}61523\) & \(3{,}24201\) & \(2{,}23394\) &  &  \\
\hline
\(6\) & \(8{,}510\,0939\) & \(8{,}508\,9585\) &  & \(9{,}55196\) & \(4{,}61522\) & \(3{,}24206\) & \(2{,}23516\) &  &  \\
\(7\) & \(27\) & \(81\) &  & \(216\) & \(22\) & \(10\) & \(637\) & \(4{,}62644\) &  \\
\(8\) & \(14\) & \(77\) &  & \(236\) & \(21\) & \(14\) & \(759\) & \(4{,}62645\) &  \\
\(9\) & \(8{,}510\,0902\) & \(73\) &  & \(257\) & \(21\) & \(18\) & \(2{,}23880\) &  & \(4{,}93089\) \\
\(10\) & \(8{,}510\,0890\) & \(8{,}508\,9569\) &  & \(9{,}55277\) & \(4{,}61520\) & \(3{,}24222\) & \(2{,}24000\) &  & \(4{,}93088\) \\
\hline
\(11\) & \(8{,}510\,0878\) & \(8{,}508\,9565\) &  & \(9{,}55297\) & \(4{,}61520\) & \(3{,}24226\) & \(2{,}24121\) &  &  \\
\(12\) & \(65\) & \(60\) &  & \(318\) & \(19\) & \(30\) & \(241\) &  &  \\
\(13\) & \(53\) & \(56\) &  & \(338\) & \(19\) & \(34\) & \(360\) & \(4{,}62645\) &  \\
\(14\) & \(41\) & \(52\) &  & \(358\) & \(18\) & \(38\) & \(480\) & \(4{,}62646\) &  \\
\(15\) & \(8{,}510\,0829\) & \(8{,}508\,9548\) &  & \(9{,}55378\) & \(4{,}61518\) & \(3{,}24242\) & \(2{,}24599\) &  &  \\
\hline
\(16\) & \(8{,}510\,0816\) & \(8{,}508\,9544\) & \(1{,}95054\) & \(9{,}55398\) & \(4{,}61517\) & \(3{,}24246\) & \(2{,}24717\) &  &  \\
\(17\) & \(8{,}510\,0804\) & \(40\) & \(1{,}95053\) & \(419\) & \(17\) & \(50\) & \(836\) &  &  \\
\(18\) & \(8{,}510\,0792\) & \(36\) &  & \(439\) & \(16\) & \(55\) & \(2{,}24953\) &  &  \\
\(19\) & \(80\) & \(32\) &  & \(459\) & \(16\) & \(59\) & \(2{,}25071\) & \(4{,}62646\) &  \\
\(20\) & \(8{,}510\,0767\) & \(8{,}508\,9528\) &  & \(9{,}55479\) & \(4{,}61515\) & \(3{,}24263\) & \(2{,}25188\) & \(4{,}62647\) &  \\
\hline
\(21\) & \(8{,}510\,0755\) & \(8{,}508\,9524\) &  & \(9{,}55499\) & \(4{,}61515\) & \(3{,}24267\) & \(2{,}25305\) &  &  \\
\(22\) & \(43\) & \(20\) &  & \(519\) & \(14\) & \(71\) & \(422\) &  & \(4{,}93088\) \\
\(23\) & \(31\) & \(16\) &  & \(539\) & \(14\) & \(75\) & \(538\) &  & \(4{,}93087\) \\
\(24\) & \(18\) & \(11\) &  & \(559\) & \(13\) & \(79\) & \(654\) &  &  \\
\(25\) & \(8{,}510\,0706\) & \(8{,}508\,9507\) &  & \(9{,}55580\) & \(4{,}61513\) & \(3{,}24283\) & \(2{,}25770\) & \(4{,}62647\) &  \\
\hline
\(26\) & \(8{,}510\,0694\) & \(8{,}508\,9503\) &  & \(9{,}55600\) & \(4{,}61512\) & \(3{,}24287\) & \(2{,}25885\) & \(4{,}62648\) &  \\
\(27\) & \(81\) & \(8{,}508\,9499\) &  & \(620\) & \(12\) & \(91\) & \(2{,}26000\) &  &  \\
\(28\) & \(69\) & \(95\) & \(1{,}95053\) & \(640\) & \(11\) & \(95\) & \(115\) &  &  \\
\(29\) & \(57\) & \(91\) & \(1{,}95052\) & \(660\) & \(11\) & \(3{,}24299\) & \(229\) &  &  \\
\(30\) & \(8{,}510\,0645\) & \(8{,}508\,9487\) &  & \(9{,}55680\) & \(4{,}61510\) & \(3{,}24303\) & \(2{,}26343\) &  &  \\
\hline
\(31\) & \(8{,}510\,0633\) & \(8{,}508\,9483\) &  & \(9{,}55700\) & \(4{,}61509\) & \(3{,}24307\) & \(2{,}26457\) & \(4{,}62648\) &  \\
\(32\) & \(21\) & \(79\) &  & \(720\) & \(09\) & \(11\) & \(570\) & \(4{,}62649\) &  \\
\(33\) & \(8{,}510\,0608\) & \(75\) &  & \(740\) & \(08\) & \(16\) & \(684\) &  &  \\
\(34\) & \(8{,}510\,0596\) & \(71\) &  & \(760\) & \(08\) & \(20\) & \(796\) &  & \(4{,}93087\) \\
\(35\) & \(8{,}510\,0584\) & \(8{,}508\,9467\) &  & \(9{,}55780\) & \(4{,}61507\) & \(3{,}24324\) & \(2{,}26909\) &  & \(4{,}93086\) \\
\hline
\(36\) & \(8{,}510\,0572\) & \(8{,}508\,9463\) &  & \(9{,}55800\) & \(4{,}61507\) & \(3{,}24328\) & \(2{,}27021\) &  &  \\
\(37\) & \(59\) & \(59\) &  & \(820\) & \(06\) & \(32\) & \(133\) & \(4{,}62649\) &  \\
\(38\) & \(47\) & \(54\) &  & \(839\) & \(06\) & \(36\) & \(245\) & \(4{,}62650\) &  \\
\(39\) & \(35\) & \(50\) &  & \(859\) & \(05\) & \(40\) & \(356\) &  &  \\
\(40\) & \(8{,}510\,0523\) & \(8{,}508\,9446\) & \(1{,}95052\) & \(9{,}55879\) & \(4{,}61505\) & \(3{,}24344\) & \(2{,}27467\) &  &  \\
\hline
\(41\) & \(8{,}510\,0511\) & \(8{,}508\,9442\) & \(1{,}95051\) & \(9{,}55899\) & \(4{,}61504\) & \(3{,}24348\) & \(2{,}27578\) &  &  \\
\(42\) & \(8{,}510\,0498\) & \(38\) &  & \(919\) & \(04\) & \(52\) & \(688\) &  &  \\
\(43\) & \(86\) & \(34\) &  & \(939\) & \(03\) & \(56\) & \(798\) & \(4{,}62650\) &  \\
\(44\) & \(74\) & \(30\) &  & \(959\) & \(03\) & \(60\) & \(2{,}27908\) & \(4{,}62651\) &  \\
\(45\) & \(8{,}510\,0462\) & \(8{,}508\,9426\) &  & \(9{,}55979\) & \(4{,}61502\) & \(3{,}24364\) & \(2{,}28018\) &  &  \\
\hline
\(46\) & \(8{,}510\,0450\) & \(8{,}508\,9422\) &  & \(9{,}55999\) & \(4{,}61502\) & \(3{,}24368\) & \(2{,}28127\) &  & \(4{,}93086\) \\
\(47\) & \(37\) & \(18\) &  & \(9{,}56018\) & \(01\) & \(72\) & \(236\) &  & \(4{,}93085\) \\
\(48\) & \(25\) & \(14\) &  & \(038\) & \(01\) & \(76\) & \(344\) &  &  \\
\(49\) & \(13\) & \(10\) &  & \(058\) & \(00\) & \(80\) & \(453\) & \(4{,}62651\) &  \\
\(50\) & \(8{,}510\,0401\) & \(8{,}508\,9406\) &  & \(9{,}56078\) & \(4{,}61500\) & \(3{,}24384\) & \(2{,}28561\) & \(4{,}62652\) &  \\
\hline
\(51\) & \(8{,}510\,0389\) & \(8{,}508\,9402\) &  & \(9{,}56098\) & \(4{,}61499\) & \(3{,}24388\) & \(2{,}28669\) &  &  \\
\(52\) & \(76\) & \(8{,}508\,9398\) &  & \(117\) & \(99\) & \(93\) & \(776\) &  &  \\
\(53\) & \(64\) & \(93\) & \(1{,}95051\) & \(137\) & \(98\) & \(3{,}24397\) & \(884\) &  &  \\
\(54\) & \(52\) & \(89\) & \(1{,}95050\) & \(157\) & \(98\) & \(3{,}24401\) & \(2{,}28990\) &  &  \\
\(55\) & \(8{,}510\,0340\) & \(8{,}508\,9385\) &  & \(9{,}56176\) & \(4{,}61497\) & \(3{,}24405\) & \(2{,}29097\) & \(4{,}62652\) &  \\
\hline
\(56\) & \(8{,}510\,0328\) & \(8{,}508\,9381\) &  & \(9{,}56196\) & \(4{,}61497\) & \(3{,}24409\) & \(2{,}29204\) & \(4{,}62653\) &  \\
\(57\) & \(15\) & \(77\) &  & \(216\) & \(96\) & \(13\) & \(310\) &  &  \\
\(58\) & \(8{,}510\,0303\) & \(73\) &  & \(236\) & \(96\) & \(17\) & \(416\) &  &  \\
\(59\) & \(8{,}510\,0291\) & \(69\) &  & \(255\) & \(95\) & \(21\) & \(521\) &  & \(4{,}93085\) \\
\(60\) & \(8{,}510\,0279\) & \(8{,}508\,9365\) & \(1{,}95050\) & \(9{,}56275\) & \(4{,}61495\) & \(3{,}24425\) & \(2{,}29627\) & \(4{,}62653\) & \(4{,}93084\) \\
\end{tabular}
\endgroup
\end{center}
\noindent[The flattening \(\frac1{302{,}78}\) was used in computing this table.]

\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Geodesic.}}\makebox[12mm][r]{83}\par\medskip
\begin{center}[5.]\end{center}
The result of the new method for the shortest line on the spheroid
is [if azimuth is taken as positive from south toward west and longitude as positive eastward]:
\begingroup\small
\[
\begin{array}{@{}lcl@{}}
\displaystyle A=\frac{206\,265(1-ee\sin\varphi^2)^{\frac32}}{a(1-ee)}
&\text{[Logarithm:]}&8{,}512\,7017.130-10-\tfrac32\mathrm{C}.\log(1-ee\sin\varphi^2)\\[2ex]
\displaystyle B=\frac{206\,265(1-ee\sin\varphi^2)^{\frac12}}a
&\text{»}&8{,}509\,8272.984-10-\tfrac12\mathrm{C}.\log(1-ee\sin\varphi^2)\\[2ex]
\displaystyle\alpha=\frac{\mathrm{Mod}.10^7}{24.206\,265^2}
&\text{»}&4{,}628\,7228.053-10\\[2ex]
\displaystyle\beta=\alpha.\frac{1-ee\sin\varphi^2}{1-ee}
&\text{»}&4{,}631\,5972.199-10-\mathrm{C}.\log(1-ee\sin\varphi^2)\\[2ex]
\displaystyle\gamma=\frac\beta{aa}.206\,265^2
&\text{»}&1{,}651\,2518.167-10-\mathrm{C}.\log(1-ee\sin\varphi^2)\\[2ex]
\displaystyle\delta=\frac{\alpha(1-ee)}{(1-ee\sin\varphi^2)^2}
&\text{»}&4{,}625\,8483.907-10+2\mathrm{C}.\log(1-ee\sin\varphi^2).
\end{array}
\]
\endgroup
\noindent[\(\alpha,\beta,\gamma,\delta\) are obtained in units of the seventh decimal place.
\(A\) and \(B\) were denoted by \(A'\) and \(B'\) in the preceding article.
The flattening \(\frac1{302{,}68}\) and the corresponding value
\[
\log(1-ee)=9{,}997\,1255.854
\]
\noindent were used to compute the numerical values.]
\[
\begin{aligned}
\log a&=6{,}804\,5978.348\\
\log206\,264{,}806\ldotp\ldotp&=5{,}314\,4251.332.
\end{aligned}
\]
\[
\begin{array}{rcl@{\qquad}l}
\mathrm I&=&\alpha.\delta\zeta^2&\log(1)=\mathrm I+2\mathrm{II}\\
\mathrm{II}&=&\beta.\delta\lambda^2&\log(2)=\mathrm I+2\mathrm{III}\\
\mathrm{III}&=&\gamma.ss&\log(3)=\mathrm{II}-\mathrm{III}=\mathrm I-\mathrm{IV}\\
\mathrm{IV}&=&\delta.\delta\varphi^2&\text{Approximately }\mathrm I+\mathrm{III}=\mathrm{II}+\mathrm{IV}.
\end{array}
\]
\[
\begin{aligned}
\Delta\varphi&=-(1)A.s\cos\zeta\\
\Delta\zeta&=-(2)B.s\sin\zeta\operatorname{tang}\varphi\\
\Delta\lambda&=-\frac{(3)B.s\sin\zeta}{\cos\varphi}.
\end{aligned}
\]
In these calculations, take \(\zeta\) and \(\varphi\) to be the means of their
values at the two points. [The coefficients
\(A,B,\alpha,\beta,\gamma,\delta\) correspond to this mean \(\varphi\). The quantity
\(\varepsilon=\rho.\frac{AB}{2}=\frac{206265(1-ee\sin\varphi^2)^2}{2aa(1-ee)}\)
in the table on p.~84 is used to compute the excess.]
\par\smallskip\noindent\hfill\(11^*\)\hspace{.12\textwidth}\par

\clearpage
\noindent\makebox[12mm][l]{84}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Posthumous Papers.}}\makebox[12mm][r]{}\par\medskip
\begin{center}
\begingroup\fontsize{8}{9.3}\selectfont
\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.03}
\begin{tabular}{r||r|r|r|r|r|r}\hline
\(50^\circ\)&\shortstack{\([\log A\)\\\(8{,}5101\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log B\)\\\(8{,}5089\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log\beta\)\\\(4{,}629\ldotp\ldotp-10\)}&
\shortstack{\(\log\gamma\)\\\(1{,}6495.-10\)}&
\shortstack{\(\log\delta\)\\\(4{,}629\ldotp\ldotp-10\)}&
\shortstack{\(\log\varepsilon\)\\\(1{,}403\ldotp\ldotp-10]\)}\\\hline\hline
\(0'\) & \(8{,}510\,1751\) & \(8{,}508\,9856\) & \(4{,}62991\) & \(1{,}64957\) & \(4{,}62922\) & \(1{,}40371\) \\
\(1\) & \(39\) & \(52\) &  &  &  & \(1{,}40370\) \\
\(2\) & \(27\) & \(48\) &  & \(1{,}64957\) &  &  \\
\(3\) & \(14\) & \(43\) &  & \(1{,}64956\) &  &  \\
\(4\) & \(8{,}510\,1702\) & \(39\) &  &  & \(4{,}62922\) &  \\
\(5\) & \(8{,}510\,1690\) & \(8{,}508\,9835\) &  &  & \(4{,}62923\) &  \\
\hline
\(6\) & \(77\) & \(8{,}508\,9831\) &  &  &  & \(1{,}40370\) \\
\(7\) & \(65\) & \(27\) &  &  &  & \(1{,}40369\) \\
\(8\) & \(53\) & \(23\) & \(4{,}62991\) &  &  &  \\
\(9\) & \(40\) & \(19\) & \(4{,}62990\) &  &  &  \\
\(10\) & \(28\) & \(8{,}508\,9815\) &  &  & \(4{,}62923\) &  \\
\hline
\(11\) & \(15\) & \(8{,}508\,9811\) &  &  & \(4{,}62924\) &  \\
\(12\) & \(8{,}510\,1603\) & \(06\) &  &  &  & \(1{,}40369\) \\
\(13\) & \(8{,}510\,1591\) & \(8{,}508\,9802\) &  &  &  & \(1{,}40368\) \\
\(14\) & \(78\) & \(8{,}508\,9798\) &  &  &  &  \\
\(15\) & \(66\) & \(8{,}508\,9794\) &  & \(1{,}64956\) &  &  \\
\hline
\(16\) & \(54\) & \(8{,}508\,9790\) &  & \(1{,}64955\) & \(4{,}62924\) &  \\
\(17\) & \(41\) & \(86\) &  &  & \(4{,}62925\) &  \\
\(18\) & \(29\) & \(82\) &  & \raisebox{.6ex}{.} &  & \(1{,}40368\) \\
\(19\) & \(17\) & \(78\) &  &  &  & \(1{,}40367\) \\
\(20\) & \(8{,}510\,1504\) & \(8{,}508\,9774\) &  &  &  &  \\
\hline
\(21\) & \(8{,}510\,1492\) & \(8{,}508\,9769\) & \(4{,}62990\) &  &  &  \\
\(22\) & \(80\) & \(65\) & \(4{,}62989\) &  & \(4{,}62925\) &  \\
\(23\) & \(67\) & \(61\) &  &  & \(4{,}62926\) &  \\
\(24\) & \(55\) & \(57\) &  &  &  & \(1{,}40367\) \\
\(25\) & \(43\) & \(8{,}508\,9753\) &  &  &  & \(1{,}40366\) \\
\hline
\(26\) & \(31\) & \(8{,}508\,9749\) &  &  &  &  \\
\(27\) & \(18\) & \(45\) &  & \(1{,}64955\) &  &  \\
\(28\) & \(8{,}510\,1406\) & \(41\) &  & \(1{,}64954\) &  &  \\
\(29\) & \(8{,}510\,1394\) & \(37\) &  &  & \(4{,}62926\) &  \\
\(30\) & \(81\) & \(8{,}508\,9732\) &  &  & \(4{,}62927\) & \(1{,}40366\) \\
\hline
\(31\) & \(69\) & \(8{,}508\,9728\) &  &  &  & \(1{,}40365\) \\
\(32\) & \(57\) & \(24\) &  &  &  &  \\
\(33\) & \(44\) & \(20\) & \(4{,}62989\) &  &  &  \\
\(34\) & \(32\) & \(16\) & \(4{,}62988\) &  &  &  \\
\(35\) & \(20\) & \(8{,}508\,9712\) &  &  & \(4{,}62927\) &  \\
\hline
\(36\) & \(8{,}510\,1307\) & \(8{,}508\,9708\) &  &  & \(4{,}62928\) & \(1{,}40365\) \\
\(37\) & \(8{,}510\,1295\) & \(04\) &  &  &  & \(1{,}40364\) \\
\(38\) & \(83\) & \(8{,}508\,9700\) &  &  &  &  \\
\(39\) & \(70\) & \(8{,}508\,9696\) &  & \(1{,}64954\) &  &  \\
\(40\) & \(58\) & \(8{,}508\,9691\) &  & \(1{,}64953\) &  &  \\
\hline
\(41\) & \(46\) & \(8{,}508\,9687\) &  &  & \(4{,}62928\) &  \\
\(42\) & \(34\) & \(83\) &  &  & \(4{,}62929\) & \(1{,}40364\) \\
\(43\) & \(21\) & \(79\) &  &  &  & \(1{,}40363\) \\
\(44\) & \(8{,}510\,1209\) & \(75\) &  &  &  &  \\
\(45\) & \(8{,}510\,1197\) & \(8{,}508\,9671\) & \(4{,}62988\) &  &  &  \\
\hline
\(46\) & \(84\) & \(8{,}508\,9667\) & \(4{,}62987\) &  &  &  \\
\(47\) & \(72\) & \(63\) &  &  & \(4{,}62929\) &  \\
\(48\) & \(60\) & \(59\) &  &  & \(4{,}62930\) &  \\
\(49\) & \(48\) & \(55\) &  &  &  & \(1{,}40363\) \\
\(50\) & \(35\) & \(8{,}508\,9650\) &  &  &  & \(1{,}40362\) \\
\hline
\(51\) & \(23\) & \(8{,}508\,9646\) &  & \(1{,}64953\) &  &  \\
\(52\) & \(8{,}510\,1111\) & \(42\) &  & \(1{,}64952\) &  &  \\
\(53\) & \(8{,}510\,1098\) & \(38\) &  &  & \(4{,}62930\) &  \\
\(54\) & \(86\) & \(34\) &  &  & \(4{,}62931\) &  \\
\(55\) & \(74\) & \(8{,}508\,9630\) &  &  &  & \(1{,}40362\) \\
\hline
\(56\) & \(62\) & \(8{,}508\,9626\) &  &  &  & \(1{,}40361\) \\
\(57\) & \(49\) & \(22\) & \(4{,}62987\) &  &  &  \\
\(58\) & \(37\) & \(18\) & \(4{,}62986\) &  & \(4{,}62931\) &  \\
\(59\) & \(25\) & \(14\) &  &  & \(4{,}62932\) &  \\
\(60\) & \(8{,}510\,1012\) & \(8{,}508\,9610\) & \(4{,}62986\) & \(1{,}64952\) & \(4{,}62932\) & \(1{,}40361\) \\
\end{tabular}
\endgroup
\end{center}
\noindent[The flattening \(\frac1{302{,}78}\) was used in computing this table.]

\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Geodesic.}}\makebox[12mm][r]{85}\par\medskip
\begin{center}[6.]\end{center}
The preceding procedure [Arts.~4 and 5] gives the indirect solution. The direct
solution is obtained as follows:
\[
\begin{aligned}
\surd(1-ee).\operatorname{tang}\varphi&=\operatorname{tang}\psi\\
\surd(1-ee\sin\varphi^2)&=\frac{\cos\varphi}{\cos\psi}
=\sqrt{\frac{1-ee}{1-ee\cos\psi^2}}\\
S&=\frac sa\sqrt{\frac{1-ee\sin\varphi^2}{1-ee}}
\end{aligned}
\]
\noindent[where \(s\) is the linear length of the shortest line on the ellipsoid].
(Strictly speaking, \(\varphi\) here should be replaced by \(\tfrac12(\varphi+\varphi')\)).
Solve the spherical triangle with the following
\[
\begin{array}{c|c}
\text{Sides}&\text{Angles}\\\hline
90^\circ-\psi&\zeta'\\
90^\circ-\psi'&180^\circ-\zeta\\
S&L
\end{array}
\]
\noindent[Cf. Vol.~IV, p.~286 ff.] Here my formulas give
\[
\begin{aligned}
\sin\tfrac12\zeta\sin(45^\circ-\tfrac12\psi-\tfrac12S)
&=\sin\tfrac12(\zeta'-L)\sin(45^\circ-\tfrac12\psi')\\
\cos\tfrac12\zeta\sin(45^\circ-\tfrac12\psi+\tfrac12S)
&=\cos\tfrac12(\zeta'-L)\sin(45^\circ+\tfrac12\psi')\\
\sin\tfrac12\zeta\cos(45^\circ-\tfrac12\psi-\tfrac12S)
&=\sin\tfrac12(\zeta'+L)\cos(45^\circ-\tfrac12\psi')\\
\cos\tfrac12\zeta\cos(45^\circ-\tfrac12\psi+\tfrac12S)
&=\cos\tfrac12(\zeta'+L)\cos(45^\circ+\tfrac12\psi'),
\end{aligned}
\]
\noindent and then
\[
\operatorname{tang}\varphi'=\frac{\operatorname{tang}\psi'}{\surd(1-ee)}
\qquad\text{[and approximately]}\qquad
\begin{aligned}
\varphi-\varphi'&=(\psi-\psi')\frac{1-ee\sin\varphi^{*2}}{\surd(1-ee)}\\
&=(\psi-\psi')\frac{\surd(1-ee)}{1-ee\cos\psi^{*2}}
\end{aligned}
\]
\[
\lambda=L\surd(1-ee\cos\psi^{*2})
=L\sqrt{\frac{1-ee}{1-ee\sin\varphi^{*2}}}
\]
\[
[\varphi^*=\tfrac12(\varphi+\varphi'),\qquad
\psi^*=\tfrac12(\psi+\psi').
\]
\noindent\(\zeta\) is reckoned from south toward west and \(\zeta'\) from north toward east. \(\lambda\) and \(L\) are positive westward].

Here, however, the following formulas are more convenient:
\[
\begin{aligned}
\sin\psi'&=\sin\psi\cos S-\cos\psi\sin S\cos\zeta\\
\cos\psi'\cos\zeta'&=\sin\psi\sin S+\cos\psi\cos S\cos\zeta\\
\cos\psi'\sin\zeta'&=\cos\psi\sin\zeta.
\end{aligned}
\]

\clearpage
\noindent\makebox[12mm][l]{86}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Posthumous Papers.}}\makebox[12mm][r]{}\par\medskip
Thus
\[
\operatorname{cotang}\zeta'=\cos S\operatorname{cotang}\zeta
+\frac{\surd(1-ee).\operatorname{tang}\varphi\sin S}{\sin\zeta}
\]
\noindent or approximately:
\[
\operatorname{cotang}\zeta'=\operatorname{cotang}\zeta
\left(1-\frac{ss}{2aa}.\frac{1-ee\sin\varphi^2}{1-ee}\right)
\left(1+\frac{\operatorname{tang}\varphi}{\cos\zeta}.\frac sa\surd(1-ee\sin\varphi^2)\right).
\]
\noindent Furthermore,
\[
\begin{aligned}
\cos\psi'\cos L&=\cos\psi\cos S+\sin\psi\sin S\cos\zeta\\
\cos\psi'\sin L&=\sin S\sin\zeta.
\end{aligned}
\]
\noindent Approximately through the \(2^{\text{nd}}\) order,
\[
L=\frac{S\sin\zeta}{\cos\varphi}
-\frac{SS\operatorname{tang}\psi}{\cos\psi}\cos\zeta\sin\zeta.
\]
The problem above can also be solved as follows:
\[
\begin{array}{r@{\qquad}l}
1)&\operatorname{tang}\psi=\surd(1-ee).\operatorname{tang}\varphi\\[1ex]
2)&\operatorname{tang}u=\operatorname{tang}S\cos\zeta\\[1ex]
3)&\displaystyle\operatorname{tang}L=\frac{\sin u\operatorname{tang}\zeta}{\cos(\psi-u)}
=\frac{\operatorname{tang}S\sin p}{\cos(\psi-u)}\\[1.5ex]
4)&\operatorname{tang}\psi'=\operatorname{tang}(\psi-u)\cos L\\[1ex]
5)&\displaystyle\operatorname{tang}\varphi'=\frac{\operatorname{tang}\psi'}{\surd(1-ee)}\\[1.5ex]
6)&\operatorname{tang}p=\operatorname{tang}\zeta\cos S\\[1ex]
7)&\operatorname{tang}q=\operatorname{tang}(\psi-u)\sin\zeta\sin S=\operatorname{tang}L\sin\psi'\\[1ex]
8)&p-q=\zeta'\\[1ex]
9)&\displaystyle\lambda=L\sqrt{\frac{1-ee}{1-ee\sin\varphi^2}}.
\end{array}
\]
If we set
\[
\operatorname{tang}(\psi-u)=\surd(1-ee).\operatorname{tang}(\varphi-w),
\]
\noindent then to a sufficient degree of accuracy
\[
w=(4)A.s\cos\zeta,
\]
\begingroup\small
\[
\left[A=\frac{(1-ee\sin\varphi^2)^{\frac32}}{a(1-ee)}\quad\text{and}\right]
\quad\begin{aligned}
\log(4)&=\tfrac13\frac{ss}{aa}.\frac{1-ee\sin\varphi^2}{1-ee}
-\tfrac13ww\frac{1-ee}{(1-ee\sin\varphi^2)^2}\\
&=\mu-\nu.
\end{aligned}
\]
\endgroup

\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Geodesic.}}\makebox[12mm][r]{87}\par\medskip
\noindent[Furthermore, approximately]
\[
p=\zeta-\tfrac12(5).\frac{1-ee\sin\varphi^2}{1-ee}\frac{ss}{aa}\cos\zeta\sin\zeta
\]
\[\log(5)=\tfrac54\mu-\tfrac32\nu.\]
\begin{center}[7.]\\[.5ex]\textbf{Sample computation.}\end{center}
\noindent[Transfer of the geographical coordinates from Mannheim to Seeberg.]

[The flattening \(\frac1{302,68}\) was used here.

1. Application. of the formulas of Art.~5.]
\begingroup\small
\[
\begin{array}{lrlrl}
\text{Mannheim}&\varphi=&49^\circ29'12'',930&\zeta=224^\circ18'2'',100&\log s=5,358\,6482\\
\text{Seeberg}&\varphi'=&50\quad56\quad5,514&\zeta'=226\quad2\quad41,480&\Delta\lambda=2^\circ16'10'',868\\\cline{2-4}
&\varphi^*=&50\quad12\quad39,222&\zeta^*=225\quad10\quad21,790&
\end{array}
\]
\noindent\begin{minipage}[t]{.28\linewidth}\vspace{0pt}\centering
\begin{adjustbox}{max width=\linewidth}\(\begin{array}{l@{\;}r}
s\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&5,358\,6482\\
A\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&8,510\,1594\\
\cos\zeta^*\ldotp\,\ldotp\,\ldotp&9,848\,1718_n\\\cline{2-2}
&3,716\,9794_n\\
(1)\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&737
\end{array}\)\end{adjustbox}
\par\vspace{3.7ex}
\(\begin{aligned}
\Delta\varphi&=5212'',584\\
\Delta\zeta&=6279,380\\
\Delta\lambda&=8170,868
\end{aligned}\)
\end{minipage}\hfill
\begin{minipage}[t]{.317\linewidth}\vspace{0pt}\centering
\begin{adjustbox}{max width=\linewidth}\(\begin{array}{l@{\;}r}
s\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&5,358\,6482\\
B\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&8,508\,9799\\
\sin\zeta^*\ldotp\,\ldotp\,\ldotp\,\ldotp&9,850\,7902_n\\\cline{2-2}
&3,718\,4183_n\\
\operatorname{tang}\varphi^*\ldotp\,\ldotp&0,079\,4351\\
\cos\varphi^*\ldotp\,\ldotp\,\ldotp&9,806\,1553\\\cline{2-2}
&3,797\,8534_n\\
(2)\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&633\\
&3,912\,2630_n\\
(3)\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&52
\end{array}\)\end{adjustbox}
\end{minipage}\hfill
\begin{minipage}[t]{.387\linewidth}\vspace{0pt}\centering
\(\begin{array}{lr@{\quad}lr}
\alpha\ldotp\,\ldotp\,\ldotp\,\ldotp&4,62872&\beta\ldotp\,\ldotp\,\ldotp\,\ldotp&4,62990\\
\delta\zeta^2\ldotp\,\ldotp\,\ldotp&7,59571&\delta\lambda^2\ldotp\,\ldotp\,\ldotp&7,82453\\
\mathrm{I}=&167.66&\mathrm{II}=&284.73\\
2\mathrm{II}=&569.46&&\\
2\mathrm{III}=&465.46&&\\
\gamma\ldotp\,\ldotp\,\ldotp\,\ldotp&1,64955&\delta\ldotp\,\ldotp\,\ldotp\,\ldotp&4,62924\\
ss\ldotp\,\ldotp\,\ldotp&0,71730&\delta\varphi^2\ldotp\,\ldotp&7,43396\\
\mathrm{III}=&232.73&\mathrm{IV}=&115.66
\end{array}\)
\end{minipage}
\par\medskip
[2. Application of the formulas of Art.~6.]\quad Direct method.
\par\medskip
\noindent\begin{minipage}[t]{.34\linewidth}\vspace{0pt}\centering
\(\begin{array}{lr}
\operatorname{tang}\varphi\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&0,068\,3004\\
\sqrt{1-ee}\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&-1\,4372\\\cline{2-2}
\operatorname{tang}\psi\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&0,066\,8632
\end{array}\)
\par\vspace{7ex}
\(\varphi-\psi=5'37'',206\)
\end{minipage}\hfill
\begin{minipage}[t]{.64\linewidth}\vspace{0pt}\centering
or, more precisely: \(\displaystyle\frac{1-\sqrt{1-ee}}{1+\sqrt{1-ee}}\sin(\varphi+\psi)=\sin(\varphi-\psi)\)
\par\medskip
\(\begin{array}{lr}
\displaystyle\frac1\rho.\frac{1-\sqrt{1-ee}}{1+\sqrt{1-ee}}\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&2,533\,1319\\[1.3ex]
\sin(\varphi+\psi)\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&9,994\,7628\\
&+2\\\cline{2-2}
\varphi-\psi\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&2,527\,8949
\end{array}\)
\end{minipage}
\par\endgroup

\clearpage
\noindent\makebox[12mm][l]{88}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Posthumous Papers.}}\makebox[12mm][r]{}\par\medskip
\begingroup\small
\noindent\begin{minipage}[t]{.52\linewidth}\vspace{0pt}\centering
\(\begin{array}{rcl}
\psi&=&49^\circ23'35'',724\\
90^\circ-\psi&=&40\quad36\quad24,276\\
45^\circ-\tfrac12\psi&=&20\quad18\quad12,138\\
\tfrac12S&=&1\quad1\quad38,582\\
45^\circ-\tfrac12\psi-\tfrac12S=\mathrm{I}&=&19^\circ16'33'',556\\
45^\circ-\tfrac12\psi+\tfrac12S=\mathrm{II}&=&21\quad19\quad50,720\\
\tfrac12\zeta&=&112\quad9\quad1,050
\end{array}\)
\end{minipage}\hfill
\begin{minipage}[t]{.46\linewidth}\vspace{0pt}\centering
\(\begin{array}{lr}
1:\sqrt{1-ee}\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&0,001\,4372.07\\
1:\sqrt{1-ee\sin\varphi^{*2}}\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&8474.43\\\cline{2-2}
&0,000\,5897.64\\
a\rho\ldotp\,\ldotp\,\ldotp\,\ldotp&1,490\,1727.02\\
&1,489\,5829\\
s\ldotp\,\ldotp\,\ldotp\,\ldotp&5,358\,6482\\\cline{2-2}
S\ldotp\,\ldotp\,\ldotp\,\ldotp&3,869\,0653\\
\multicolumn2c{S=7397'',164}
\end{array}\)
\end{minipage}
\par\medskip
\noindent\begin{minipage}[t]{.65\linewidth}\vspace{0pt}\centering
\(\begin{array}{lr@{\quad}lr}
\sin\mathrm{I}\ldotp\,\ldotp&9,518\,6703&\sin\mathrm{II}\ldotp\,\ldotp&9,560\,8046\\
\sin\tfrac12\zeta\ldotp\,\ldotp&9,966\,7039&\cos\tfrac12\zeta\ldotp\,\ldotp&9,576\,3844_n\\
\cos\mathrm{I}\ldotp\,\ldotp&9,974\,9441&\cos\mathrm{II}\ldotp\,\ldotp&9,969\,1810\\\hline
\sin\tfrac12\zeta\sin\mathrm{I}\ldotp\,\ldotp&9,485\,3742&\sin\tfrac12\zeta\cos\mathrm{I}\ldotp\,\ldotp&9,941\,6480\\
\cos\tfrac12\zeta\sin\mathrm{II}\ldotp\,\ldotp&9,137\,1890_n&\cos\tfrac12\zeta\cos\mathrm{II}\ldotp\,\ldotp&9,545\,5654_n\\
\sin\tfrac12(\zeta'-L)\ldotp\,\ldotp&9,960\,1922&\sin\tfrac12(\zeta'+L)\ldotp\,\ldotp&9,967\,5138
\end{array}\)
\par\vspace{2.7ex}
\(\begin{array}{lr@{\quad}lr}
\sin(45^\circ-\tfrac12\psi')\ldotp\,\ldotp&9,525\,1820&\cos(45^\circ-\tfrac12\psi')\ldotp\,\ldotp&9,974\,1342
\end{array}\)
\par\smallskip
\(\psi'=50^\circ50'31'',424\)
\par\smallskip
\noindent\begin{minipage}[t]{.45\linewidth}\vspace{0pt}\centering
\(\begin{array}{lr}
\operatorname{tang}\psi'\ldotp\,\ldotp\,\ldotp&0,089\,1844\\
\sqrt{1-ee}\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&+1\,4372\\\cline{2-2}
&0,090\,6216
\end{array}\)
\par\vspace{3ex}
\(\underline{\underline{\varphi'=50^\circ56'5'',536}}\)
\end{minipage}\hfill
\begin{minipage}[t]{.53\linewidth}\vspace{0pt}\centering
\(\begin{array}{lr}
\displaystyle\frac1\rho.\frac{1-\sqrt{1-ee}}{1+\sqrt{1-ee}}\ldotp\,\ldotp&2,533\,1319\\[1.2ex]
\sin(\varphi'+\psi')\ldotp\,\ldotp\,\ldotp&9,990\,7603\\
&+2\\\cline{2-2}
&2,523\,8924
\end{array}\)
\par\smallskip
\(\varphi'-\psi'=334'',112\)
\end{minipage}
\end{minipage}\hfill
\begin{minipage}[t]{.33\linewidth}\vspace{0pt}\centering
\(\begin{array}{rcl}
\tfrac12(\zeta'-L)&=&114^\circ9'31'',723\\
\tfrac12(\zeta'+L)&=&111\quad53\quad9,737\\\cline{3-3}
\mathord{\raisebox{-.2ex}{.}}\,\zeta'&=&226\quad2\quad41,460\\\cline{1-3}\noalign{\vskip .45pt}\cline{1-3}
-L&=&2\quad16\quad21,986\\
&=&8181'',986
\end{array}\)
\par\smallskip
\(\begin{array}{lr}
L\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&3,912\,8588_n\\[1.3ex]
\displaystyle\sqrt{\frac{1-ee}{1-ee\sin\varphi^{*2}}}\ldotp\,\ldotp\,\ldotp&-5898\\\cline{2-2}
\lambda\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&3,912\,2690_n
\end{array}\)
\par\smallskip
\(\underline{\underline{-\lambda=8170'',883}}\)
\end{minipage}
\par\medskip
Thus the differences from the results of the preceding method are
\[
\begin{array}{lr}
\text{in azimuth}&-0'',020\\
\text{in longitude}&+0,015\\
\text{in the altitude of the pole}&+0,022.
\end{array}
\]
\endgroup
\begin{center}[8.]\\[.5ex][Geodetic transfer on the sphere.]\end{center}
[For the sphere, if \(R\) denotes the arc of the great circle divided by the
radius, the following relations hold approximately]

\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Geodesic.}}\makebox[12mm][r]{89}\par\medskip
\[
\begin{aligned}
\Delta\varphi&=R\cos\zeta\frac{\sin\tfrac12R}{\tfrac12R}.
\frac{\tfrac12\Delta\varphi}{\sin\tfrac12\Delta\varphi}\sec\tfrac12\Delta\lambda\\[1ex]
\Delta\zeta&=R\sin\zeta\operatorname{tang}\varphi\frac{\tfrac12\Delta\zeta}{\sin\tfrac12\Delta\zeta}.
\frac{\operatorname{tang}\tfrac12R}{\tfrac12R}\\[1ex]
\Delta\lambda&=R\frac{\sin\zeta}{\cos\varphi}.\frac{\sin\tfrac12R}{\tfrac12R}.
\frac{\tfrac12\Delta\lambda}{\sin\tfrac12\Delta\lambda}
\end{aligned}
\]
\noindent[where \(\zeta\) and \(\varphi\) again denote the means of the azimuths and latitudes
of the great circle at the endpoints].
\begin{center}[9.]\\[1ex]
[Computation of the linear length of the geodesic and of its azimuths\\
from the geographical coordinates.]
\end{center}
[Let the following denote
\begin{center}
\begin{tabular}{r@{\quad}p{.87\linewidth}}
\(r\)&the linear length of the geodesic on a surface of revolution\\
\(\varphi_1\)&the geographical latitude of the initial point\\
\(\varphi_1+t\)&the geographical latitude of the endpoint\\
\(N\)&the southwest azimuth of the endpoint at the initial point\\
\(M\)&the northeast azimuth of the initial point at the endpoint\\
\(\lambda\)&the difference in longitude.
\end{tabular}
\end{center}
\noindent\(\lambda\) is taken as positive if the endpoint lies west of the initial point.]
\[
\begin{aligned}
dr&=\surd(ppdt^2+\pi\pi d\lambda^2)\\
p&=a+bt+\tfrac12ctt+\tfrac16dt^3+\ldots\\
\pi&=\alpha+\beta t+\tfrac12\gamma tt+\tfrac16\delta t^3+\ldots.
\end{aligned}
\]
\noindent[According to Disqu. gen. c. superf. curv., Art.~22, Vol.~IV, p.~249, we have:]
\[
\begin{aligned}
\frac{\partial r}{\partial t}&=-p\cos M&
m\frac{\partial N}{\partial\lambda}&=\pi\cos M\\
\frac{\partial r}{\partial\lambda}&=\pi\sin M=\alpha\sin N&
m\frac{\partial N}{\partial t}&=p\sin M.
\end{aligned}
\]
[From the equation
\[
\left(\frac1p\frac{\partial rr}{\partial t}\right)^2+
\left(\frac1\pi\frac{\partial rr}{\partial\lambda}\right)^2=4rr
\]
\noindent it follows that]
\par\vfill\noindent IX.\hfill12

\clearpage
\noindent\makebox[12mm][l]{90}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Posthumous Papers.}}\makebox[12mm][r]{}\par\medskip
\begingroup\small
\[
\begin{aligned}
rr={}&aatt+\alpha\alpha\lambda\lambda+abt^3+\alpha\beta t\lambda\lambda\\
&+(\tfrac13ac+\tfrac14bb)t^4+
\left(\tfrac16\frac{b\alpha\beta}{a}+\tfrac13\alpha\gamma\right)tt\lambda\lambda
-\tfrac1{12}\frac{\alpha\alpha\beta\beta}{aa}\lambda^4\ldots
\end{aligned}
\]
\noindent[and hence, since
\[
-r\cos M=\frac1{2p}\frac{\partial rr}{\partial t}\quad\text{and}\quad
r\sin M=\frac1{2\pi}\frac{\partial rr}{\partial\lambda}
\]
\noindent hold, we obtain:]
\[
\begin{aligned}
-r\cos M&=at+\tfrac12btt+\tfrac12\frac{\alpha\beta}{a}\lambda\lambda+\tfrac16ct^3
+\left(\tfrac13\frac{\alpha\gamma}{a}-\tfrac13\frac{b\alpha\beta}{aa}\right)t\lambda\lambda\ldots\\[1ex]
r\sin M&=\alpha\lambda\qquad\ast\qquad
+\left(\tfrac16\frac{b\beta}{a}-\tfrac16\gamma\right)tt\lambda
-\tfrac16\frac{\alpha\beta\beta}{aa}\lambda^3\ldots.
\end{aligned}
\]
\noindent[From the equations
\[
\begin{aligned}
r\cos N&=-\frac1p r\cos M\frac{\partial(r\cos N)}{\partial t}
+\frac1\pi r\sin M\frac{\partial(r\cos N)}{\partial\lambda}\\[1ex]
r\sin N&=-\frac1p r\cos M\frac{\partial(r\sin N)}{\partial t}
+\frac1\pi r\sin M\frac{\partial(r\sin N)}{\partial\lambda}\\
&=\frac{r\pi}{\alpha}\sin M
\end{aligned}
\]
\noindent we further obtain:]
\[
\begin{aligned}
-r\cos N&=at+\tfrac12btt-\tfrac12\frac{\alpha\beta}{a}\lambda\lambda+\tfrac16ct^3
+\left(\tfrac16\frac{b\alpha\beta}{aa}-\tfrac16\frac{\alpha\gamma}{a}-\tfrac12\frac{\beta\beta}{a}\right)t\lambda\lambda\ldots\\[1ex]
r\sin N&=\alpha\lambda\qquad+\beta t\lambda\qquad
+\left(\tfrac16\frac{b\beta}{a}+\tfrac13\gamma\right)tt\lambda
-\tfrac16\frac{\alpha\beta\beta}{aa}\lambda^3\ldots
\end{aligned}
\]
[Furthermore, we have:]
\[
\begin{aligned}
-\cos M\frac{\partial p}{\partial\lambda}+p\sin M\frac{\partial M}{\partial\lambda}
&=\sin M\frac{\partial\pi}{\partial t}+\pi\cos M\frac{\partial M}{\partial t}\\[1ex]
p\sin M\frac{\partial N}{\partial\lambda}&=\pi\cos M\frac{\partial N}{\partial t},
\end{aligned}
\]
\noindent[consequently, since \(\frac{\partial p}{\partial\lambda}=0\) here, if we set
\[N-M=\Delta\]
\noindent we obtain:]
\[
\pi r\cos M\frac{\partial\Delta}{\partial t}
-pr\sin M\frac{\partial\Delta}{\partial\lambda}=r\sin M\frac{\partial\pi}{\partial t}
\]
\noindent[or]
\begingroup\footnotesize
\[
\begin{aligned}
&(\alpha+\beta t+\tfrac12\gamma tt\ldots)
\left(at+\tfrac12btt+\tfrac12\frac{\alpha\beta}{a}\lambda\lambda+\tfrac16ct^3+
\left(\tfrac13\frac{\alpha\gamma}{a}-\tfrac13\frac{b\alpha\beta}{aa}\right)t\lambda\lambda\ldots\right)\frac{\partial\Delta}{\partial t}\\[1ex]
&+(a+bt+\tfrac12ctt\ldots)
\left(\alpha\lambda\qquad\ast\qquad+
\left(\tfrac16\frac{b\beta}{a}-\tfrac16\gamma\right)tt\lambda-\tfrac16\frac{\alpha\beta\beta}{aa}\lambda^3\ldots\right)\frac{\partial\Delta}{\partial\lambda}\\[1ex]
&=-(\beta+\gamma t+\tfrac12\delta tt\ldots)
\left(\alpha\lambda\qquad\ast\qquad+
\left(\tfrac16\frac{b\beta}{a}-\tfrac16\gamma\right)tt\lambda-\tfrac16\frac{\alpha\beta\beta}{aa}\lambda^3\ldots\right)
\end{aligned}
\]
\endgroup\endgroup

\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Geodesic.}}\makebox[12mm][r]{91}\par\medskip
\begingroup\small
\noindent[or]
\begingroup\footnotesize
\[
\begin{aligned}
&\left\{1+\frac\beta\alpha t+\left(\tfrac23\frac\gamma\alpha-\tfrac16\frac{b\beta}{a\alpha}\right)tt
+\tfrac16\frac{\beta\beta}{aa}\lambda\lambda\ldots\right\}\\[1ex]
&\quad\left\{at+\tfrac12btt+\tfrac12\frac{\alpha\beta}{a}\lambda\lambda+\tfrac16ct^3+
\left(\tfrac13\frac{\alpha\gamma}{a}-\tfrac13\frac{b\alpha\beta}{aa}\right)t\lambda\lambda\ldots\right\}\frac{\partial\Delta}{\partial t}
+(a+bt+\tfrac12ctt\ldots)\lambda\frac{\partial\Delta}{\partial\lambda}\\[1ex]
&\hfill=-(\beta+\gamma t+\tfrac12\delta tt\ldots)\lambda,
\end{aligned}
\]
\endgroup
\noindent[from which it follows that]
\[
\begin{aligned}
-\Delta={}&\frac\beta a\lambda+\frac{a\gamma-b\beta}{2aa}t\lambda+
\left(\tfrac16\frac\delta a-\tfrac14\frac{b\gamma}{aa}-\tfrac16\frac{c\beta}{aa}
-\tfrac16\frac{\beta\gamma}{a\alpha}+\tfrac14\frac{bb\beta}{a^3}+\tfrac16\frac{b\beta\beta}{aa\alpha}\right)tt\lambda\\[1ex]
&\hfill-\frac{\alpha\beta(a\gamma-b\beta)}{12a^4}\lambda^3\ldots.
\end{aligned}
\]
\noindent[If we set
\[\frac{M+N}{2}=A,\]
\noindent so that \(M=A-\tfrac12\Delta\) and \(N=A+\tfrac12\Delta\), we first obtain:]
\[
\begin{aligned}
r\cos A\sin\tfrac12\Delta&=\tfrac12\beta t\lambda+\tfrac14\gamma tt\lambda\ldots\\[1ex]
-r\sin A\sin\tfrac12\Delta&=\tfrac12\frac{\alpha\beta}{a}\lambda\lambda+
\left(\tfrac14\frac{\alpha\gamma}{a}+\tfrac14\frac{\beta\beta}{a}-\tfrac14\frac{b\alpha\beta}{aa}\right)t\lambda\lambda\ldotp\ldotp:\\[1ex]
-r\cos A\cos\tfrac12\Delta&=at+\tfrac12btt+\tfrac16ct^3+
\left(\tfrac1{12}\frac{\alpha\gamma}{a}-\tfrac14\frac{\beta\beta}{a}-\tfrac1{12}\frac{b\alpha\beta}{aa}\right)t\lambda\lambda\ldots\\[1ex]
r\sin A\cos\tfrac12\Delta&=\alpha\lambda+\tfrac12\beta t\lambda+
\left(\tfrac16\frac{b\beta}{a}+\tfrac1{12}\gamma\right)tt\lambda-\tfrac16\frac{\alpha\beta\beta}{aa}\lambda^3\ldots,
\end{aligned}
\]
\noindent[hence]
\[
\begin{aligned}
-r\cos A&=at+\tfrac12btt+\tfrac16ct^3+
\left(\tfrac1{12}\frac{\alpha\gamma}{a}-\tfrac18\frac{\beta\beta}{a}-\tfrac1{12}\frac{b\alpha\beta}{aa}\right)t\lambda\lambda\ldots\\[1ex]
r\sin A&=\alpha\lambda+\tfrac12\beta t\lambda+
\left(\tfrac16\frac{b\beta}{a}+\tfrac1{12}\gamma\right)tt\lambda-\tfrac1{24}\frac{\alpha\beta\beta}{aa}\lambda^3\ldots.
\end{aligned}
\]
[If we express the coefficients \(a,b,c\ldots,\ \alpha,\beta,\gamma\ldots,\) corresponding to the argument
\(\varphi_1\) in terms of the values \(a',b',c'\ldots,\ \alpha',\beta',\gamma'\ldots,\) corresponding to the
argument \(\varphi_1+\tfrac12t\), that is, if we set
\(a=a'-\tfrac12b't+\tfrac18c'tt-\tfrac1{48}d't^3\ldots\)
and so on, we obtain:]
\[
\begin{aligned}
-r\cos A&=a't+\tfrac1{24}c't^3+
\left(\tfrac1{12}\frac{\alpha'\gamma'}{a'}-\tfrac18\frac{\beta'\beta'}{a'}-\tfrac1{12}\frac{b'\alpha'\beta'}{a'a'}\right)t\lambda\lambda\ldots\\[1ex]
r\sin A&=\alpha'\lambda+
\left(\tfrac16\frac{b'\beta'}{a'}-\tfrac1{24}\gamma'\right)tt\lambda
-\tfrac1{24}\frac{\alpha'\beta'\beta'}{a'a'}\lambda^3\ldots\\[1ex]
-\Delta&=\frac{\beta'}{a'}\lambda+
\left(\tfrac1{24}\frac{\delta'}{a'}-\tfrac1{24}\frac{c'\beta'}{a'a'}-\tfrac16\frac{\beta'\gamma'}{a'\alpha'}
+\tfrac16\frac{b'\beta'\beta'}{a'a'\alpha'}\right)tt\lambda
-\frac{\alpha'\beta'(a'\gamma'-b'\beta')}{12{a'}^4}\lambda^3\ldots.
\end{aligned}
\]
[For the oblate ellipsoid of revolution, the following relations hold if, for brevity,
\par\vfill\hfill12*\par
\endgroup
\endgroup

\clearpage
\noindent 92\hfill POSTHUMOUS PAPERS.\hfill\mbox{}\par
\[
\begin{aligned}
\varphi_1+\tfrac12t&=\varphi\\
\sqrt{(1-ee\sin\varphi^2)}&=k
\end{aligned}
\]
are set and $a_0$ denotes the semimajor axis:
\[
\begin{aligned}
a'&=\frac{a_0(1-ee)}{k^3}\\
b'&=a'\cdot\frac{3ee\sin\varphi\cos\varphi}{kk}\\
c'&=a'\cdot\frac{3ee}{k^4}(1-(2-4ee)\sin\varphi^2-3ee\sin\varphi^4)
\end{aligned}
\]
and
\[
\begin{aligned}
\alpha'&=\frac{a_0\cos\varphi}{k}\quad\bigg]\\
-\beta'&=a'\sin\varphi\\
-\gamma'&=a'\cos\varphi+b'\sin\varphi\\
-\delta'&=-a'\sin\varphi+2b'\cos\varphi+c'\sin\varphi.
\end{aligned}
\]
[This gives:
\[
\begin{aligned}
-r\cos A&=a't\{1+\tfrac1{24}\tfrac{c'}{a'}tt-(\tfrac1{12}\tfrac{a'}{\alpha'}\cos\varphi+\tfrac18\sin\varphi^2)\lambda\lambda\}\\
r\sin A&=\alpha'\lambda\{1+(\tfrac1{24}\tfrac{a'}{\alpha'}\cos\varphi-\tfrac18\tfrac{b'}{\alpha'}\sin\varphi)tt-\tfrac1{24}\sin\varphi^2\cdot\lambda\lambda\}\\
\Delta&=\lambda\sin\varphi\{1+(-\tfrac1{24}+\tfrac16\tfrac{a'}{\alpha'}\cos\varphi+\tfrac1{12}\tfrac{b'}{a'}\operatorname{cotang}\varphi)tt+\tfrac1{12}\tfrac{\alpha'}{a'}\cos\varphi\cdot\lambda\lambda\}
\end{aligned}
\]
or
\[
\begin{aligned}
-r\cos A&=\frac{a_0(1-ee)}{k^3}t\bigg\{1+\frac{ee}{8k^4}(1-(2-4ee)\sin\varphi^2-3ee\sin\varphi^4)tt\\
&\hspace{20mm}-\frac{1}{24(1-ee)}(2+(1-5ee)\sin\varphi^2+2ee\sin\varphi^4)\lambda\lambda\bigg\}\\
r\sin A&=\frac{a_0\cos\varphi}{k}\lambda\{1+\frac{1}{24k^4}(1-ee)(1-10ee\sin\varphi^2)tt-\tfrac1{24}\sin\varphi^2\cdot\lambda\lambda\}\\
\Delta&=\lambda\sin\varphi\{1+\frac{1}{24kk}(3+2ee-5ee\sin\varphi^2)tt+\frac{kk}{12(1-ee)}\cos\varphi^2\cdot\lambda\lambda\}.]
\end{aligned}
\]
\begin{center}[10.]\end{center}
Completely exact formulas for a triangle on the elliptic spheroid.
\begin{quote}
$\varphi,\varphi'$ latitudes; $L,L+\lambda$ longitudes of two places $P,P'$\\
$a$ radius of the Earth's equator; $e$ eccentricity
\end{quote}

\clearpage
\noindent\mbox{}\hfill GEODESIC.\hfill 93\par
\begin{quote}
$A,A'$ azimuths [reckoned eastward from north] [of the vertical sections] of the places $P'$ and $P$ at $P$ and $P'$, respectively\\
$h,h'$ heights of the same places above the level surface\\
$K$ chord between the two places projected onto the level surface
\end{quote}
\[
\rho=(1-ee\sin\varphi^2)^{-\frac12},\quad\rho'=(1-ee\sin\varphi^{\prime2})^{-\frac12}.
\]
[Form a] spherical triangle [whose]
\begin{center}
\begin{tabular}{cc}
Sides&Angles\\
$90^\circ-\varphi$&$360^\circ-B'$\\
$90^\circ-\varphi'$&$B$\\
$\Delta$&$\lambda$
\end{tabular}
\end{center}
[Then]
\[
\begin{aligned}
\operatorname{cotang}B&=\operatorname{cotang}A+\frac{\cos\varphi}{\cos\varphi'\sin\lambda}\cdot\frac{ee(\rho'\sin\varphi'-\rho\sin\varphi)}{\rho'+\dfrac{h'}a}\\
\operatorname{cotang}B'&=\operatorname{cotang}A'+\frac{\cos\varphi'}{\cos\varphi\sin\lambda}\cdot\frac{ee(\rho'\sin\varphi'-\rho\sin\varphi)}{\rho+\dfrac ha}.
\end{aligned}
\]
[Furthermore,]
\[
K=a\sqrt{\{2-2\rho\rho'(\cos\varphi\cos\varphi'\cos\lambda+(1-ee)\sin\varphi\sin\varphi)-ee(1-ee)(\rho'\sin\varphi'-\rho\sin\varphi)^2\}}.
\]
\begin{center}[11.]\end{center}
\begin{center}[Transfer of geographical position by means of the chord and the azimuth of the vertical section.]\end{center}
\begin{quote}
$\varphi$ latitude of a place $p$; $x=\cos\varphi$, $y=\sin\varphi$, $\rho=\dfrac1{\sqrt{(1-ee\sin\varphi^2)}}$\\
The same for the observation site $P$: $\Phi,X,Y,\mathrm P$\\
$\lambda$ difference in longitude between the places $p$ and $P$, positive if $P$ is west [of $p$]\\
$K$ chord\\
$\delta$ angle of depression of $P$ at $p$\\
$A$ azimuth [reckoned westward from south] [of the vertical plane at $p$ toward $P$].
\end{quote}
\[
\begin{aligned}
\mathrm PX\cos\lambda-\rho x&=\frac Ka y\mathop{\dot{\mathrm c}\mathrm{os}}\delta\cos A-\frac Ka x\sin\delta\\
\mathrm PX\sin\lambda&=\frac Ka\cos\delta\sin A\\
(1-ee)(\mathrm PY-\rho y)&=-\frac Ka x\cos\delta\cos A-\frac Ka y\sin\delta.
\end{aligned}
\]

\clearpage
\noindent 94\hfill POSTHUMOUS PAPERS.\hfill\mbox{}\par
\begin{center}[12.]\end{center}
\begin{center}[The difference between the geodetic and the observed azimuth.]\end{center}
If $V=0$ is the equation of a surface whose points have coordinates $x,y,z$, where $V$ is a given function of $x,y,z$, and if $\mathrm ds=\sqrt{(\mathrm dx^2+\mathrm dy^2+\mathrm dz^2)}$, then, treating $\mathrm ds$ as constant, we have for the shortest line on this surface
\[
\frac{\mathrm ddx}{\dfrac{\mathrm dV}{\mathrm dx}}=\frac{\mathrm ddy}{\dfrac{\mathrm dV}{\mathrm dy}}=\frac{\mathrm ddz}{\dfrac{\mathrm dV}{\mathrm dz}}.
\]
I assume that at the origin of coordinates the plane of $x,y$ is also the tangent plane to the surface and that the shortest line starts at this point.

Then, setting the radius of curvature in the plane of $x,z$ equal to $R$ and the\textperiodcentered\ radius of curvature in the plane of $y,z$ equal to $R'$, and assuming that these are the respective extreme radii of curvature, we have
\[
V=z+\frac{xx}{2R}+\frac{yy}{2R'}+\ldots\ [=0],
\]
[and if] the azimuth of the shortest line at the origin of coordinates is further set equal to $\zeta$:
\[
\begin{array}{rclcl}
x=&s\cos\zeta&*&-s^3\dfrac{\cos\zeta}{6R}\left(\dfrac{\cos\zeta^2}{R}+\dfrac{\sin\zeta^2}{R'}\right)\ldots\\[4pt]
y=&s\sin\zeta&*&-s^3\dfrac{\sin\zeta}{6R'}\left(\dfrac{\cos\zeta^2}{R}+\dfrac{\sin\zeta^2}{R'}\right)\ldots\\[4pt]
z=&*&\multicolumn{2}{l}{-ss\left(\dfrac{\cos\zeta^2}{2R}+\dfrac{\sin\zeta^2}{2R'}\right)-\ldots\ .}
\end{array}
\]
For the ellipsoid we set
\[
\begin{aligned}
\frac1R&=\sqrt{(aa\cos\varphi^2+bb\sin\varphi^2)}\cdot\left(\frac{\cos\varphi^2}{bb}+\frac{\sin\varphi^2}{aa}\right)=\frac{(1-ee\sin\varphi^2)^{\frac32}}{a(1-ee)}\\
\frac1{R'}&=\sqrt{(aa\cos\varphi^2+bb\sin\varphi^2)}\cdot\left(\frac{\cos\varphi^2}{aa}+\frac{\sin\varphi^2}{aa}\right)=\frac{(1-ee\sin\varphi^2)^{\frac12}}a\\
\frac1\rho&=\frac1a\left(1+\frac{ee}{1-ee}\cos\varphi^2\cos\zeta^2\right)\sqrt{(1-ee\sin\varphi^2)}.
\end{aligned}
\]
[On the ellipsoid of revolution, if the] observed azimuth $=\mathfrak Z$,

\clearpage
\noindent\mbox{}\hfill GEODESIC.\hfill 95\par
\[
\zeta=\mathfrak Z-\tfrac1{12}\frac{ss}{aa}\sin2\zeta\frac{ee\cos\varphi^2(1-ee\sin\varphi^2)}{1-ee}\left(1+\frac{ee\cos\varphi^2}{1-ee}\cos\zeta^2\right).
\]
In general [we obtain], if
\[
z=axx+2bxy+cyy+ex^3+3fxxy+3gxyy+hy^3+\ldots
\]
[and $\theta$ is the angle that the geodesic makes with the $x$-axis,]
\[
\begin{array}{rcll}
x=&s\cos\theta&*&-\tfrac23s^3(a\cos\theta+b\sin\theta)(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2)\ldots\\
y=&s\sin\theta&*&-\tfrac23s^3(b\cos\theta+c\sin\theta)(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2)\ldots\\
z=&*&\multicolumn{2}{l}{ss(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2)}\\
&&&+s^3(e\cos\theta^3+3f\cos\theta^2\sin\theta+3g\cos\theta\sin\theta^2+h\sin\theta^3)\ldots\ .
\end{array}
\]
[This gives, for the arc element $\sigma$ of an arbitrary curve on the surface,
\[
\mathrm d\sigma^2=\mathrm ds^2+mm\,\mathrm d\theta^2]
\]
\[
m=s+\tfrac23s^3(bb-ac)\ldots\ .
\]
\begin{center}[13.]\end{center}
\begin{center}[Reduction of the astronomical azimuth to the geodetic azimuth.]\end{center}
The correction to the observed azimuth $\theta$ due to the height $h$ of the object is [approximately]
\[
\begin{aligned}
P&=\frac h{2a\rho}\frac{ee}{1-ee}\sin2\theta\cos\varphi^2\sqrt{(1-ee\sin\varphi^2)}\\
&=\tfrac12B\frac{ee}{1-ee}h\cos\varphi^2\sin2\theta
\end{aligned}
\]
[$\log B$ is to be taken from the table on p.\ 84].

Correction [of the observed azimuth to the azimuth] of the shortest line:
\[
-\tfrac1{12}\frac{ss}{aa\rho}\sin2\theta\frac{ee\cos\varphi^2(1-ee\sin\varphi^2)}{1-ee}=-Q
\]
\[
\left[\rho=\frac1{206\,264{,}8\ldots}\right].
\]
[Thus, approximately,]
\[
Q=\tfrac16\frac{ss}{ha}P.
\]
\begin{center}\rule{.18\textwidth}{.4pt}\end{center}

\clearpage
\noindent 96\hfill REMARKS.\hfill\mbox{}\par
\vspace{12mm}
\begin{center}\textbf{REMARKS.}\end{center}
{\small
Notes [1] and [3] were found on separate sheets. They were probably written, like [2], at the end of the second decade of the preceding century. [2] is taken from a notebook. The points Kirchhesepe and Queckenberg mentioned in the example belong to the Hanoverian land survey. Some inaccuracies in the calculations in the example itself have been corrected, so the position of Queckenberg differs slightly from the value obtained by \textsc{Gauss}.

The formulas in [2] for determining $\varphi'-\varphi$, $R'-R$, and $\Delta P$ indirectly are readily obtained from \textsc{Gauss}'s equations:
\[
\begin{aligned}
\cos R^*\sin\tfrac12\Delta Q&=\sin\tfrac12(\varphi'-\varphi)\cos\tfrac12\Delta P\\
\cos\tfrac12(R'-R)\cos\tfrac12\Delta Q&=\cos\tfrac12(\varphi'-\varphi)\cos\tfrac12\Delta P\\
\sin R^*\sin\tfrac12\Delta Q&=\cos\varphi^*\sin\tfrac12\Delta P\\
\sin\tfrac12(R'-R)\cos\tfrac12\Delta Q&=\sin\varphi^*\sin\tfrac12\Delta P,
\end{aligned}
\]
taking into account the following approximate relations for small angles:
\[
\sin x=x\cos x^{\frac13},\qquad\operatorname{tang}x=x\sec x^{\frac13}
\]
It follows from the first equation that
\[
\varphi'-\varphi=\frac{\cos R^*}{\cos\tfrac12\Delta P}\left(\frac{\cos\tfrac12\Delta Q}{\cos\tfrac12(\varphi'-\varphi)}\right)^{\frac13}\Delta Q,
\]
and hence, with the aid of the second equation,
\[
\varphi'-\varphi=\cos R^*\cdot\Delta Q(\sec\tfrac12(R'-R)\sec\tfrac12\Delta P^2)^{\frac13}.
\]
$R'-R$ is obtained from the fourth and third equations:
\[
\begin{aligned}
\sin\tfrac12(R'-R)&=\operatorname{tang}\varphi^*\sin R^*\operatorname{tang}\tfrac12\Delta Q\\
R'-R&=\operatorname{tang}\varphi^*\sin R^*\cdot\Delta Q(\sec\tfrac12(R'-R)\sec\tfrac12\Delta Q^2)^{\frac13}.
\end{aligned}
\]
The stated values for $\Delta P$ are obtained from the third equation and from the third and second equations.

The final formula for $\mathrm d\lambda$ in note [3] reads in the original
\[
\mathrm d\lambda=\mathrm dl-\tfrac12\frac{ee}{\cos I}\cdot\mathrm d\sigma\{1-\tfrac12ee(1-\cos\sigma^2\sin I^2)+etc.\}.
\]
\textsc{Gauss} entered the formulas in [4] on the last page of his copy of »Mathematischen Abhandlungen von Dr.\ H.\ F.\ \textsc{Scherk}, Berlin, 1825«. The corresponding table, which covers $47^\circ$--$55^\circ$ and of which p.\ 82 gives a sample, was on loose sheets. There is also a table of $\log(-H)$ calculated to seven places for the same interval. These formulas for geodetic transfer, which may have been obtained by a special procedure, were probably already in existence before the somewhat simpler ones in »Untersuchungen über Gegenstände der höhern Geodäsie«, Art.\ 23--25 or Art.\ 30--33,
\par}

\clearpage
\noindent\mbox{}\hfill GEODESIC.\hfill 97\par
{\small
\noindent were developed. The latter can be obtained from the former by noting the following relations for the terms in parentheses:
\[
\begin{aligned}
(1-ee\sin\varphi^2)\frac{ss}{aa}+\Delta\zeta^2&=\left(\frac{1-ee}{1-ee\sin\varphi^2}\right)^2\Delta\varphi^2+\Delta\lambda^2\\
\Delta\zeta^2&=\Delta\lambda^2\sin\varphi^2,
\end{aligned}
\]
and thus
\[
\frac{1-3ee+2ee\sin\varphi^2}{24(1-ee)}\Delta\zeta^2=\tfrac1{24}\Delta\zeta^2-\frac{ee\sin\varphi^2(1-ee\sin\varphi^2)ss}{12(1-ee)aa}+\frac{ee(1-ee)\sin\varphi^2}{12(1-ee\sin\varphi^2)^2}\Delta\varphi^2
\]
and
\[
\frac{1-ee\sin\varphi^2}{12(1-ee)}\Delta\lambda^2=\tfrac1{12}\Delta\zeta^2+\frac{1-ee\sin\varphi^2}{12(1-ee)}\frac{ss}{aa}-\frac{1-ee}{12(1-ee\sin\varphi^2)^2}\Delta\varphi^2
\]
In these formulas $\Delta\varphi$, $\Delta\lambda$, and $\Delta\zeta$ must be multiplied by the factor $\rho=\dfrac1{206\,265}$.

\textsc{Gauss} used formulas [4] to calculate the geodetic positions of his principal triangulation stations. Latitude, longitude, and azimuth were transferred from station to station, starting at the Göttingen Observatory. The example accompanying the formulas is taken from these calculations, which are on the last pages of an 1825 notebook of observations and calculations for the arc measurement. The notation has been added in the example.

The formulas given in [5], which come from a notebook, are approximations to formulas [4]. They are accompanied by a table covering $50^\circ$ to $54^\circ$, based on the value $\dfrac1{302{,}78}$ for the flattening and contained in a separate booklet. The table on p.\ 84 gives a sample of it.

In note [6], the formula for $\log\operatorname{hyp}(4)$ has $\tfrac12ww\dfrac{(1-ee\sin\varphi^2)^2}{1-ee}$ as its second term in \textsc{Gauss}, whereas it should read, as given, $\tfrac12ww\dfrac{1-ee}{(1-ee\sin\varphi^2)^2}$. Further, his formula for $\log\operatorname{hyp}(5)$ reads $\log(5)=\tfrac12\mu-\tfrac34\nu$.

In examples [7], which are in the same notebook as [5] and [6], the notation for the numerical values has been added and some minor errors in calculation have also been corrected.

[8] is taken from a single sheet.

Note [9] was found on a torn slip of paper. Some of the formulas were written out of order. In the final formulas with mean arguments, primes have been added to the constants. Judging from the handwriting, this derivation belongs to a later period than the preceding notes.

Among the formulas in [10] for calculating the chord and the azimuths of the two vertical sections from the geographical positions of two points, \textsc{Gauss}'s formula for $K$ lacks the following term:
\[
-ee(1-ee)(\rho'\sin\varphi'-\rho\sin\varphi)^2
\]
In the formulas in [11], the original, a notebook that also contains the preceding note, always has $K$ in place of $\dfrac Ka$ and, in the last formula, $-Kx\cos\delta$ in place of $-\dfrac Ka x\cos\delta\cos A$.

The expansion of $x,y,z$ in powers of $s$ in the more general case in note [12], which is taken from another notebook, is carried out with the aid of the differential equations of the shortest line. Because
\[
z=axx+2bxy+cyy+\ldots
\]
they read
\[
\begin{aligned}
-\frac{\mathrm ddx}{\mathrm ds^2}&=(2ax+2by+3exx+\ldots)\frac{\mathrm ddz}{\mathrm ds^2}\\
-\frac{\mathrm ddy}{\mathrm ds^2}&=(2bx+2cy+3fxx+\ldots)\frac{\mathrm ddz}{\mathrm ds^2}.
\end{aligned}
\]
\par}
\noindent IX.\hfill 13\par

\clearpage
\noindent 98\hfill REMARKS.\quad GEODESIC.\hfill\mbox{}\par
{\small
\noindent Thus, for the initial point,
\[
\left(\frac{\mathrm ddx}{\mathrm ds^2}\right)_1=0,\qquad\left(\frac{\mathrm ddy}{\mathrm ds^2}\right)_1=0;
\]
and since for this point we also have
\[
\left(\frac{\mathrm dx}{\mathrm ds}\right)_1=\cos\theta,\quad\text{\raisebox{1.2ex}{,}}\quad\left(\frac{\mathrm dy}{\mathrm ds}\right)_1=\sin\theta
\]
we first obtain
\[
x=s\cos\theta+\tfrac16s^3(\ldots),\qquad y=s\sin\theta+\tfrac16s^3(\ldots),
\]
and hence
\[
z=ss(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2)+s^3(e\cos\theta^3+3f\cos\theta^2\sin\theta+3g\cos\theta\sin\theta^2+h\sin\theta^3)+\ldots\ .
\]
From the differential equations it now follows further that, at the initial point,
\[
\begin{aligned}
\left(\frac{\mathrm d^3x}{\mathrm ds^3}\right)_1&=-4(a\cos\theta+b\sin\theta)(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2)\\
\left(\frac{\mathrm d^3y}{\mathrm ds^3}\right)_1&=-4(b\cos\theta+c\sin\theta)(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2),
\end{aligned}
\]
which gives the stated series for $x$ and $y$. The difference between the geodetic and the observed azimuth follows from the equation:
\[
\text{\raisebox{-.6ex}{.}}\quad\operatorname{tang}(\theta-Z)=\frac{x\sin\theta-y\cos\theta}{x\cos\theta+y\sin\theta}
\]
or
\[
\theta-Z=\tfrac23ss(\tfrac12(c-a)\sin2\theta+b\cos2\theta)(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2)+s^4(\ldots),
\]
from which, for
\[
\theta=\zeta,\quad Z=\mathfrak Z\quad\text{and}\quad a=\frac1{2R},\quad b=0,\quad c=\frac1{2R'},\quad\frac{\cos\zeta^2}{R}+\frac{\sin\zeta^2}{R'}=\frac1\rho
\]
and with the values of $R,R',\rho$ for the ellipsoid of revolution on p.\ 94, the formula given on p.\ 95 follows. Note [12] likewise probably dates from about 1820.

For note [13], which is on a single sheet, see the letter to \textsc{Olbers} of 14 May 1826. In \textsc{Gauss} the final formula reads $Q=\tfrac16\dfrac{ss}{h\rho}P$, because in the formula \textsuperscript{.}for $-Q$ \textsc{Gauss} had inadvertently written $\dfrac{ss}{a\rho}$ in place of $\dfrac{ss}{aa\rho}$ and in the formula for $P$ had omit-\\
\textsuperscript{.}ted the factor $\dfrac1\rho$.\hfill\textsc{Krüger, Börsch.}\par
}
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\clearpage
\begin{center}
{\Large CORRESPONDENCE.}\par\vspace{10mm}
{\large [Variation of the Altitude of the Pole with Height.]}\par\vspace{8mm}
\textsc{Gauss} to \textsc{J. J. Baeyer}.\quad Göttingen, 22 June 1853.
\end{center}
I still owe you my most sincere thanks for your kind letter of 19 May and for the interesting information concerning the connection between the various triangulation networks. I must explain the delay in offering my thanks by saying that I could not immediately give a satisfactory answer to the question you raised in your letter. I could not remember having seen it touched on anywhere, and I found nothing in several places where one might have expected it to be addressed. I therefore had no choice but to investigate it myself first, and I soon became convinced that mere impressions would accomplish nothing here and that a more searching investigation was indispensable.

I shall explain my first observation on this matter with the accompanying figure, which is to be imagined in the meridian plane of the point $A$. Here $DAE$ is a part of the Earth's surface (that is, of its intersection with the meridian plane). $AB$ represents (on an arbitrary scale) the gravitation at $A$ (that is, the attraction toward the body of the Earth), $BC$, parallel to the Earth's equator, represents the centrifugal force on the same scale, and thus $AC$ represents gravity.

On the upward extension of the straight line $CA$, let there be a second point $a$, and there let $ab$ represent (still on the previous scale) the direction and magnitude of
\par\noindent\hfill $13^{*}$\par

\clearpage
\noindent 100\hfill CORRESPONDENCE.\hfill\mbox{}\par
\noindent gravitation, $bc$, parallel to $BC$, the centrifugal force, and thus $ac$ gravity at $a$. You remark quite correctly that $ab<AB$, whereas $bc>BC$.
\begin{center}
\begin{tikzpicture}[x=.007cm,y=-.007cm,line width=.45pt]
\coordinate (a) at (398,80);
\coordinate (b) at (320,248);
\coordinate (c) at (426,197);
\coordinate (A) at (395,563);
\coordinate (B) at (293,716);
\coordinate (C) at (395,669);
\draw (a)--(A)--(C);
\draw (a)--(b)--(c)--cycle;
\draw (A)--(B)--(C);
\draw (143,614) .. controls (216,583) and (318,563) .. (A)
 .. controls (478,563) and (578,586) .. (637,614);
\node[anchor=south west,inner sep=1pt] at (a) {$a$};
\node[anchor=east,inner sep=3pt] at (b) {$b$};
\node[anchor=west,inner sep=3pt] at (c) {$c$};
\node[anchor=south west,inner sep=2pt] at (A) {$A$};
\node[anchor=east,inner sep=3pt] at (B) {$B$};
\node[anchor=west,inner sep=3pt] at (C) {$C$};
\node[anchor=south,inner sep=3pt] at (143,614) {$D$};
\node[anchor=south,inner sep=3pt] at (637,614) {$E$};
\end{tikzpicture}
\end{center}
This, however, is \textls[150]{insufficient} for judging the difference in the direction of gravity (the plumb line) observed at $A$ and $a$ relative to the equator, since we have no grounds for assuming that $ab$ is parallel to $AB$. The difference between the directions of $ab$ and $AB$ is in fact of the same order as the difference between the angles $BAC$ and $bac$ arising from the two causes you cite. At first glance one would be inclined to suppose that the two straight lines $AB$ and $ab$, extended indefinitely in both directions, would intersect below rather than above, in which case this third cause would act in the same sense, namely by making the altitude of the pole at $a$ greater than at $A$. A more searching investigation, however, shows that this presumption is false and that $ab$ makes a greater, not a smaller, angle with $aAC$ than $AB$ does with $AC$. The third cause therefore acts \textls[150]{against} the first two, and the magnitudes must be worked out to establish whether the altitude of the pole at $a$ might actually be smaller than at $A$.

At the time I lacked the leisure for such an investigation, quite apart from the poor state of my health. However, as soon as I was able to do so, I carried out the investigation for the case in which the Earth is treated as homogeneous. The result was that the altitude of the pole at $a$ is
\[
206\,265''\cdot\frac s{a_0}\sin2\varphi\cdot K
\]
greater than at $A$, where $a_0$ denotes the radius of the equator, $s$ the height $Aa$

\clearpage
\noindent\mbox{}\hfill VARIATION OF THE ALTITUDE OF THE POLE WITH HEIGHT.\hfill 101\par
\noindent in the figure above, $\varphi$ the altitude of the pole at $A$, and $K$ a coefficient that, on the assumption of homogeneity, simply equals the flattening $=\theta$. It is in any case accurate only to the first order of the flattening, which is quite sufficient here. I add that this $K$ may be regarded as made up of three parts: $+\tfrac25\theta$ because $bc>BC$, $+\tfrac45\theta$ because $ab<AB$, and $-\tfrac15\theta$ because $ab$ and $AB$ are not parallel. I did not, however, wish to communicate this result to you immediately, as I wanted to make the investigation independent of the assumption that the Earth is homogeneous. It is of course impossible to obtain a result entirely free of assumptions. I wanted my further investigation to rest solely on the assumption that has as its basis (in one form or another) the famous theorem of \textsc{Clairaut},
\[
\tfrac52\frac hg=\theta+\frac{g'-g}g
\]
where $g$ and $g'$ denote gravity at the equator and the pole, and $h$ the centrifugal force at the equator. The validity of this theorem depends on treating the body of the Earth as composed of similar layers (the density being the same at all points in any one layer, but varying arbitrarily between different layers), or merely assuming that the Earth is an elliptic spheroid, or, thirdly, assuming only that the increase in pendulum length from the equator to the pole is proportional to the square of the sine of the altitude of the pole. In all cases quantities of the second order in the flattening are disregarded.

I have now also carried out this further investigation, though not exactly in the form of a result composed of the three parts mentioned, which can nevertheless be recognized in it. Here the three parts no longer stand in the ratio of the numbers $+2$, $+4$, and $-1$. The third will correspond to a more complicated expression. Remarkably, however, the final result is very simple, namely
\[
K=\frac{g'-g}g,
\]
which thus includes the preceding special case, since, as is well known, for a homogeneous Earth

\begingroup
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 102}\makebox[\dimexpr\linewidth-24mm\relax][c]{\scriptsize\textbf{CORRESPONDENCE.\quad VARIATION OF THE ALTITUDE OF THE POLE WITH HEIGHT.}}\makebox[12mm][r]{}\par\medskip

\[
\theta=\frac{g'-g}{g}=\tfrac54\frac hg
\]
\noindent holds (\textsc{Newton}'s flattening).

In this new, more general form, if, with \textsc{Sabine}, I set
\[
\frac{g'-g}{g}=\frac1{192{,}7}
\]
\noindent we obtain for the altitude of the pole at \(a\)
\[
=\varphi+1070''\,.\,\frac{s}{a_0}\sin 2\varphi.
\]

Thus, for the highest mountains in Silesia, only about \(\tfrac14\) of a second. I must
frankly confess to you, however, that I can regard the entire investigation only
as a theoretical curiosity, wholly devoid of practical significance.
It would have such significance only if, on the smooth surface of the Earth
\(DAE\), a thin, tall column \(Aa\) were erected, at the top
and foot of which the altitude of the pole could be observed. In reality, when
\(a\) is, say, on a high mountain, the point \(A\) is in the first place
quite inaccessible. Even if one could reach it and could
precisely determine by measurement the difference in the direction of the plumb line at \(A\) and \(a\),
one would still have no grounds for regarding the above formula
as representing this difference, since the attractions of the parts
of the body of the Earth lying above the level of \(A\) will produce much larger differences
in the final results for gravity
at \(A\) and \(a\), differences that cannot be subjected to any calculation.

I have already expressed myself in general terms on this subject in my work
of 1828 on the difference in latitude between Göttingen and Altona, p.~73 [cf.\
this volume, p.~49], and I know of nothing better to say
about it now.

\begin{center}\rule{.18\textwidth}{.4pt}\end{center}
{\small
\begin{center}\textbf{REMARKS.}\end{center}
The preceding letter, of which a copy is held in the Gauss Archive, is reprinted in
»Protocollen der Verhandlungen der permanenten Commission der europäischen Gradmessung vom 23. bis
29. September 1869 in Florenz«. (Printed as a manuscript.) pp.~30---32.
\par\hfill\textsc{Krüger, Börsch.}\hspace{.06\textwidth}\par
}
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\par\clearpage

\vspace*{.09\textheight}
\begin{center}{\LARGE P\,O\,S\,T\,H\,U\,M\,O\,U\,S\ P\,A\,P\,E\,R\,S.}\end{center}
\vspace{.05\textheight}
\begin{center}
[1.]\\[.5ex]
Reduction of the spherical triangle angles \(A,B,C\) to the chord angles\\
\(\mathfrak{A},\mathfrak{B},\mathfrak{C}\).
\end{center}

\noindent\begin{minipage}[t]{.65\textwidth}
\setlength{\parindent}{1.5em}
\indent Circumscribe a circle about the triangle.\\
Thus the 3 quadrilaterals the measure [of the corrections].

Let
\[
\frac{a}{\sin A}=\frac{b}{\sin B}=\frac{c}{\sin C}=\nu
\]
\[
\nu a\cos A=\alpha,\quad \nu b\cos B=\beta,\quad \nu c\cos C=\gamma.
\]
\noindent Then the reductions are
\[
\frac{\beta+\gamma}{8},\quad
\frac{\alpha+\gamma}{8},\quad
\frac{\alpha+\beta}{8}.
\]
\end{minipage}\hfill
\begin{minipage}[t]{.33\textwidth}
\vspace{0pt}\centering
\begin{tikzpicture}[x=1.55cm,y=1.55cm,line width=.45pt]
\coordinate (A) at (-.01,1.39);
\coordinate (B) at (-1.298,-.50);
\coordinate (C) at (1.298,-.50);
\coordinate (O) at (.005,0);
\path (A)--(B) coordinate[pos=.52] (AB);
\path (A)--(C) coordinate[pos=.514] (AC);
\path (B)--(C) coordinate[pos=.502] (BC);
\draw (0,0) circle[radius=1.39];
\draw (A)--(B)--(C)--cycle;
\draw (AB)--(O)--(AC) (O)--(BC);
\node[above,inner sep=1pt] at (A) {\(A\)};
\node[left,inner sep=1.5pt] at (B) {\(B\)};
\node[right,inner sep=1.5pt] at (C) {\(C\)};
\node[font=\scriptsize,inner sep=0pt] at (-.035,.32) {\(180^\circ-\mathfrak A\)};
\node[font=\scriptsize,inner sep=0pt] at (-.46,-.11) {\(180^\circ-\mathfrak B\)};
\node[font=\scriptsize,inner sep=0pt] at (.45,-.11) {\(180^\circ-\mathfrak C\)};
\end{tikzpicture}
\end{minipage}
\par\bigskip

\begin{center}
[2.]\\[.5ex]
{[Condition for 3 points on the surface of a sphere}\\
to lie on a great circle.]
\end{center}

The condition for three points on the surface of a sphere whose
respective longitudes and latitudes are
\[
\begin{array}{l}
L,\ B\\
L',\ B'\\
L'',\ B''
\end{array}
\]
\noindent to lie on a great circle is given by the equation
\[
\operatorname{tang}B\sin(L'-L'')+\operatorname{tang}B'\sin(L''-L)+
\operatorname{tang}B''\sin(L-L')=0.
\]

\begin{center}\rule{.18\textwidth}{.4pt}\end{center}

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 104}\makebox[\dimexpr\linewidth-24mm\relax][c]{\scriptsize\textbf{REMARKS.\quad REDUCTION OF THE SPHERICAL TRIANGLE ANGLES ETC.}}\makebox[12mm][r]{}\par\medskip

\vspace*{.11\textheight}
{\small
\begin{center}\textbf{REMARKS.}\end{center}

Note [1] is entered in a calculation notebook for the Hanoverian arc measurement. \textsc{Gauss}
here gives the values \(\frac{\beta+\gamma}{4}\), \(\frac{\alpha+\gamma}{4}\), \(\frac{\alpha+\beta}{4}\) for the corrections. The reduction of \(A\) to \(\mathfrak A\) can be obtained
from the equation
\[
\cos\mathfrak A=\sin\frac b{2r}\sin\frac c{2r}
+\cos\frac b{2r}\cos\frac c{2r}\cos A,\quad (r=\text{radius of the sphere})
\]
\noindent by expanding it. The expansion begins with
\[
A-\mathfrak A=\frac1{4rr}\,.\,\frac{bc}{\sin A}
-\frac1{8rr}(bb+cc)\operatorname{cotang}A\ldots
\]
\noindent and if we restrict ourselves to terms of second order, we may set
\[
bb+cc=aa+2bc\cos A
\]
\noindent to obtain
\[
A-\mathfrak A=\frac1{8rr}(2bc\sin A-aa\operatorname{cotang}A)
=\frac1{8rr}(bb\operatorname{cotang}B+cc\operatorname{cotang}C).
\]
\noindent The same result follows by noting that \(A-\mathfrak A\) equals the excess of the spherical
quadrilateral whose vertices are the pole of the triangle, the feet of the perpendiculars from this pole to sides
\(b\) and \(c\), and the point \(A\).

Note [2] is on the last leaf of \textsc{Gauss}'s copy of
“Analytischen Trigonometrie von G. S. \textsc{Klügel}. Braunschweig 1770.” According to a lecture by \textsc{Gauss}
entitled “Anleitung zur höhern Geodäsie,” of which a written record survives, the derivation of the condition
equation given in [2] rests on the fact that when
\[
\begin{aligned}
m&=n\sin(\varphi-\Phi)\\
m'&=n\sin(\varphi'-\Phi)\\
m''&=n\sin(\varphi''-\Phi)
\end{aligned}
\]
\noindent one has
\[
m\sin(\varphi'-\varphi'')+m'\sin(\varphi''-\varphi)+m''\sin(\varphi-\varphi')=0
\]
\noindent Now let \(i\) be the angle of inclination of the plane of the great circle to the equatorial plane, and
let the longitudes \(L-L_0\), \(L'-L_0\), \(L''-L_0\) be reckoned from the meridian passing through the intersection of the two planes.
Then we have
\[
\begin{aligned}
\operatorname{tang}B&=\operatorname{tang}i\sin(L-L_0)\\
\operatorname{tang}B'&=\operatorname{tang}i\sin(L'-L_0)\\
\operatorname{tang}B''&=\operatorname{tang}i\sin(L''-L_0).
\end{aligned}
\]
\par\hfill\textsc{Krüger, Börsch.}\hspace{.06\textwidth}\par
}
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\par\clearpage

\thispagestyle{empty}
\vspace*{\fill}
\begin{center}
\LARGE
CONFORMAL DOUBLE PROJECTION\\[.5ex]
OF THE SPHEROID ONTO THE SPHERE\\[.5ex]
AND THE PLANE.
\end{center}
\vspace*{\fill}

\par\clearpage

\thispagestyle{empty}
\null

\par\clearpage

\vspace*{.11\textheight}
\begin{center}{\LARGE P\,O\,S\,T\,H\,U\,M\,O\,U\,S\ P\,A\,P\,E\,R\,S.}\end{center}
\vspace{.05\textheight}
\begin{center}
[I.]\par\bigskip
{\Large THE ELLIPTIC SPHEROID\\
{[MAPPED ONTO THE SPHERE].}}\par\bigskip
\rule{.09\textwidth}{.4pt}\par\bigskip
[1.]
\end{center}

The first problem is to map the surface of the ellipsoid onto
the surface of the sphere.

[Let]
\[
\begin{array}{l@{\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;}l}
\varphi & \text{latitude on the spheroid}\\
\psi & \text{corresponding latitude on the sphere}\\
e & \text{eccentricity}\\
a & \text{equatorial radius.}
\end{array}
\]
\noindent [Then the following holds (cf.\ Vol.~IV, Art.~13, p.~207 and following).]
\[
\frac{\mathrm d\psi}{\cos\psi}
=\frac{(1-ee)\,\mathrm d\varphi}{\cos\varphi(1-ee\sin\varphi^2)}
\]
\noindent or
\[
\operatorname{tang}(45^\circ+\tfrac12\psi)
=\operatorname{tang}(45^\circ+\tfrac12\varphi)
\left(\frac{1-e\sin\varphi}{1+e\sin\varphi}\right)^{\frac12 e}\,.\,\text{Const.}
\]

\noindent Every infinitesimal figure on the sphere is thus similar to the
corresponding figure on the spheroid, and equal to it if the radius of the sphere
is set to \(r=\frac{a\cos\varphi}{\cos\psi\surd(1-ee\sin\varphi^2)}\). For \(r\) to attain a maximum at \(\varphi=P\),
one sets the constant multiplier
\(=\bigl(\frac{1+e\sin P}{1-e\sin P}\bigr)^{\frac12 e}\), which also gives \(\psi=P\) on that parallel.
It is precisely there, then, that the figures attain their most perfect equal-
\par\smallskip
\noindent\hfill \(14^{*}\)\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 108}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{POSTHUMOUS PAPERS.}}\makebox[12mm][r]{}\par\medskip

\noindent ity if the radius of the sphere is set
\(=\frac a{\surd(1-ee\sin P^2)}\). At other parallels the linear dimensions
on the spheroid are then to those on the sphere as
\[
\frac{\cos\varphi\surd(1-ee\sin P^2)}{\cos\psi\surd(1-ee\sin\varphi^2)}:1=1:n.
\]

\noindent [From this it follows that
\[
\frac{\mathrm d\log n}{\mathrm d\psi}=\Big]
\frac{\mathrm dn}{n\,\mathrm d\psi}=\frac{\sin\varphi-\sin\psi}{\cos\psi}.
\]

\noindent The image on the sphere of a segment of the geodesic is here a
small circle. If we set its radius \(=R\), then
\[
\operatorname{cotang} R=\frac{\sin\varphi-\sin\psi}{\cos\psi}\sin\zeta
\left[=\frac{\mathrm d\log n}{\mathrm d\psi}\sin\zeta\right],
\]
\noindent [where] \(\zeta\) [denotes the] azimuth [of the geodesic].

[The image is] concave toward the south if \(\sin\varphi>\sin\psi\).

\bigskip
\begin{center}[2.]\end{center}
Let
\[
\begin{aligned}
\sin\varphi&=s\\
\sin\psi&=\sigma,
\end{aligned}
\]
\noindent [so that]
\[
\begin{aligned}
\frac{\mathrm ds}{\mathrm d\sigma}
&=\frac{(1-eess)(1-ss)}{(1-ee)(1-\sigma\sigma)}
=\frac{1-(1+ee)ss+ees^4}{(1-ee)(1-\sigma\sigma)}\\
\frac{\mathrm{dd}s}{\mathrm d\sigma^2}
&=\frac{(1-eess)(1-ss)}{(1-ee)^2(1-\sigma\sigma)^2}
\{(2-2ee)\sigma-(2+2ee)s+4ees^3\}
\end{aligned}
\]
\noindent\hfill etc.\hfill\null\par

\noindent For [\(\varphi=\)] \(\psi=P\), these values become:
\[
\begin{aligned}
\frac{\mathrm ds}{\mathrm d\sigma}
&=\frac{1-ee\sin P^2}{1-ee}\\
\frac{\mathrm{dd}s}{\mathrm d\sigma^2}
&=-\frac{4ee}{(1-ee)^2}(1-ee\sin P^2)\sin P\\
\mathopen{\Big[}\frac{\mathrm d^3s}{\mathrm d\sigma^3}
&=-2ee\frac{1-ee\sin P^2}{(1-ee)^3\cos P^2}
\{3-ee-(3+13ee)\sin P^2+14ee\sin P^4\}\Big].
\end{aligned}
\]
\noindent Consequently
\[
\sin\varphi=\sin P+\frac{1-ee\sin P^2}{1-ee}(\sin\psi-\sin P)
-\frac{2ee}{(1-ee)^2}(1-ee\sin P^2)\sin P(\sin\psi-\sin P)^2-\ldots
\]

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\textbf{CONFORMAL PROJECTION OF THE SPHEROID ONTO THE SPHERE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 109}\par\medskip

\noindent [or]
\[
\begin{gathered}
\sin\varphi-\sin\psi=\frac{ee\cos P^2}{1-ee}(\sin\psi-\sin P)
-\frac{2ee}{(1-ee)^2}(1-ee\sin P^2)\sin P(\sin\psi-\sin P)^2\\
-\left[\frac{ee}{3(1-ee)^3}\,.\,\frac{1-ee\sin P^2}{\cos P^2}
\{3-ee-(3+13ee)\sin P^2+14ee\sin P^4\}(\sin\psi-\sin P)^3\right]\ldots.
\end{gathered}
\]
\noindent Furthermore,
\[
\cos\psi^2=\cos P^2-2\sin P(\sin\psi-\sin P)-[(\sin\psi-\sin P)^2].
\]
\noindent Thus
\[
\begin{aligned}
&\frac{\mathrm d\log n}{\mathrm d\sin\psi}
\left[=\frac{\sin\varphi-\sin\psi}{\cos\psi^2}\right]\\
&=\frac{ee}{1-ee}(\sin\psi-\sin P)-\frac{2e^4\sin P}{(1-ee)^2}(\sin\psi-\sin P)^2
-\frac{e^4(5-ee(3+14\sin P^2))}{3(1-ee)^3}(\sin\psi-\sin P)^3\ldots
\end{aligned}
\]
\noindent and
\[
\begin{aligned}
\log n
&=\frac{ee}{2(1-ee)}(\sin\psi-\sin P)^2
-\frac{2e^4\sin P}{3(1-ee)^2}(\sin\psi-\sin P)^3\ldots\\
&=\alpha(\sin\psi-\sin P)^2-\beta(\sin\psi-\sin P)^3\ldots.
\end{aligned}
\]
\noindent [For the flattening \(\frac1{303{,}45..}\) and \(P=51^\circ31'48''{,}70\), we have]
\[
\begin{array}{@{}r@{\quad}l@{}}
\makebox[25mm][s]{\(\displaystyle\frac{ee}{1-ee}\)\hfill .\hfill .\hfill .\hfill .\hfill .}
&7{,}821\,0885\\[.7ex]
\makebox[25mm][s]{\(\displaystyle\frac{\mathrm{Mod.}}2\)\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}
&9{,}336\,7543\\[.7ex]\hline
\log\alpha=&7{,}157\,8428\\[.5ex]
\makebox[25mm][s]{\(\displaystyle\frac{ee}{1-ee}\)\hfill .\hfill .\hfill .\hfill .\hfill .}
&7{,}821\,0885\\[.7ex]
\makebox[25mm][s]{\(\tfrac43\)\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}
&0{,}124\,9387\\
\makebox[25mm][s]{\(\sin P\)\hfill .\hfill .\hfill .\hfill .\hfill .}
&9{,}893\,7263\\\hline
\log\beta=&4{,}997\,5963
\end{array}
\]
\noindent [so, for Briggsian logarithms,]
\[
\log n=0{,}001\,4382.78(\sin\psi-\sin P)^2-0{,}000\,0099.45(\sin\psi-\sin P)^3\ldots.
\]

\begin{center}[3.]\end{center}
Furthermore,
\[
\begin{aligned}
\frac{\mathrm ds}{\mathrm d\psi}
&=\frac{1-(1+ee)ss+ees^4}{(1-ee)\surd(1-\sigma\sigma)},\\
\frac{\mathrm{dd}s}{\mathrm d\psi^2}
&=\frac{(1-ss)(1-eess)}{(1-ee)^2(1-\sigma\sigma)}
\{(1-ee)\sigma-2(1+ee)s+4ees^3\}
\end{aligned}
\]
\noindent\hfill etc.\hfill\null\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 110}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{POSTHUMOUS PAPERS.}}\makebox[12mm][r]{}\par\medskip

\noindent Thus for [\(\varphi=\)] \(\psi=P\):
\[
\begin{aligned}
\frac{\mathrm ds}{\mathrm d\psi}
&=\frac{(1-ee\sin P^2)\cos P}{1-ee}\\
\frac{\mathrm{dd}s}{\mathrm d\psi^2}
&=-\frac{(1-ee\sin P^2)\sin P}{(1-ee)^2}(1+3ee-4ee\sin P^2)\\
\mathopen{\Big[}\frac{\mathrm d^3s}{\mathrm d\psi^3}
&=-\frac{(1-ee\sin P^2)\cos P}{(1-ee)^3}
\{1+4ee-e^4-(18ee+14e^4)\sin P^2+28e^4\sin P^4\},
\end{aligned}
\]
\noindent consequently]
\[
\begin{gathered}
\sin\varphi=\sin P+\frac{(1-ee\sin P^2)\cos P}{1-ee}(\psi-P)
-\frac{(1-ee\sin P^2)\sin P}{2(1-ee)^2}(1+3ee-4ee\sin P^2)(\psi-P)^2\\
-\left[\frac{(1-ee\sin P^2)\cos P}{6(1-ee)^3}
\{1+4ee-e^4-(18ee+14e^4)\sin P^2+28e^4\sin P^4\}(\psi-P)^3\right]\ldots.
\end{gathered}
\]
\noindent [Since]
\[
\sin\psi=\sin P+\cos P\,.\,(\psi-P)-\tfrac12\sin P\,.\,(\psi-P)^2
-[\tfrac16\cos P\,.\,(\psi-P)^3]\ldots
\]
\noindent [holds, it follows that]
\[
\begin{aligned}
\sin\varphi-\sin\psi&=\frac{ee\cos P^3}{1-ee}(\psi-P)\\
&\quad-\frac{ee}{2(1-ee)^2}\sin P\{5-ee-(5+3ee)\sin P^2+4ee\sin P^4\}(\psi-P)^2\\
&\quad-\Big[\frac{ee}{6(1-ee)^3}\cos P\{7-4ee+e^4-(19+18ee-e^4)\sin P^2\\
&\qquad\qquad\qquad+(46ee+14e^4)\sin P^4-28e^4\sin P^6\}(\psi-P)^3\Big]\ldots.
\end{aligned}
\]
\noindent [Using]
\[
\cos\psi=\cos P-\sin P\,.\,(\psi-P)-[\tfrac12\cos P\,.\,(\psi-P)^2]\ldots
\]
\noindent [we therefore obtain]
\[
\begin{aligned}
&\frac{\mathrm d\log n}{\mathrm d\psi}
\left[=\frac{\sin\varphi-\sin\psi}{\cos\psi}\right]\\
&\quad=\frac{ee}{1-ee}\cos P^2\,.\,(\psi-P)
-\tfrac12\frac{ee}{1-ee}\sin P\cos P
\left(3+4\frac{ee}{1-ee}\cos P^2\right)(\psi-P)^2\\
&\qquad-\Big\{\frac{ee}{1-ee}(\tfrac23\cos P^2-\tfrac12\sin P^2)
-\left(\frac{ee}{1-ee}\right)^2(4\sin P^2-\tfrac53\cos P^2)\cos P^2\\
&\qquad\qquad\qquad-\left(\frac{ee}{1-ee}\right)^3
(4\sin P^2-\tfrac23\cos P^2)\cos P^4\Big\}(\psi-P)^3\ldots.
\end{aligned}
\]

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\textbf{CONFORMAL PROJECTION OF THE SPHEROID ONTO THE SPHERE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 111}\par\medskip

\begin{center}[4.]\end{center}
[Set
\[
\psi-P=\frac{x\surd(1-ee\sin P^2)}a
\]
\noindent and]
\[
\frac{ee}{1-ee}=h;
\]
\noindent \(x\) [is] positive southward.\quad [Then]
\[
\begin{aligned}
\log n&=\tfrac12h\cos P^2\,\frac{xx(1-ee\sin P^2)}{aa}\\
&\quad+\tfrac12h\sin P\cos P(1+\tfrac43h\cos P^2)
\frac{x^3(1-ee\sin P^2)^{\frac32}}{a^3}\\
&\quad-\{h(\tfrac16\cos P^2-\tfrac18\sin P^2)
-hh(\sin P^2-\tfrac5{12}\cos P^2)\cos P^2\\
&\qquad\qquad-h^3(\sin P^2-\tfrac16\cos P^2)\cos P^4\}
\frac{x^4(1-ee\sin P^2)^2}{a^4}
\end{aligned}
\]
\noindent\hfill etc.\hfill\null\par

\bigskip
\begin{center}[5.]\end{center}
[If \(\xi\) is the value on the spheroid corresponding to \(x\), then
\[
\frac{\mathrm d\xi}{\mathrm dx}=\frac1n=1-\log n+\tfrac12(\log n)^2\ldots,
\]
\noindent so that if]
\[
r=\frac a{\surd(1-ee\sin P^2)}
\]
\noindent [is also set, we obtain:]
\[
\xi=x-\alpha x^3-\beta x^4+\gamma x^5\ldots;
\]
\[
\begin{aligned}
\alpha&=\frac{h\cos P^2}{6rr}\\
\beta&=\frac{h\sin P\cos P}{8r^3}(1+\tfrac43h\cos P^2)\\
\gamma&=\frac1{r^4}\{h(\tfrac1{30}\cos P^2-\tfrac1{40}\sin P^2)
-hh(\tfrac15\sin P^2-\tfrac{13}{120}\cos P^2)\cos P^2\\
&\qquad\qquad-h^3(\tfrac15\sin P^2-\tfrac1{30}\cos P^2)\cos P^4\}.
\end{aligned}
\]
\par
\endgroup

\begingroup
\clearpage
\noindent112\hfill\textsc{Posthumous Papers.}\hfill\mbox{}\par\bigskip
\begin{center}[6.]\end{center}
For the computation [of $\psi$ or $\varphi$], one may also use the following when
\[
\varphi=P+\delta
\]
is set:
\[
\begin{aligned}
\psi&=P+\frac{1-ee}{1-ee\sin P^2}\delta+\tfrac34\frac{ee(1-ee)\sin2P}{(1-ee\sin P^2)^2}\delta\delta+\text{ etc.}\\[5pt]
&=\varphi-\frac{ee\cos P^2}{1-ee\sin P^2}\delta+\tfrac34\frac{ee(1-ee)\sin2P}{(1-ee\sin P^2)^2}\delta\delta+\text{ etc.};
\end{aligned}
\]
[when]
\[
\psi=P+\varepsilon
\]
is set:
\[
\varphi=\psi+\frac{ee\cos P^2}{1-ee\sin P^2}\varepsilon-\tfrac34\frac{ee(1-ee\sin P^2)\sin2P}{(1-ee)^2}\varepsilon\varepsilon-\text{ etc.}
\]
\bigskip
\begin{center}[7.]\end{center}
[If one sets]
\[
\begin{aligned}
e\sin\varphi&=\sin u\\
e\sin P&=\sin U,
\end{aligned}
\]
[then one also has]
\[
\psi=\varphi-\cos\tfrac12(\varphi+\psi).Ae\log\frac{\operatorname{tang}(45^\circ+\frac12u)}{\operatorname{tang}(45^\circ+\frac12U)}\ldots,
\]
where
\[
A=\frac{206\,265}{\mathrm{Mod.}}.
\]
[For a flattening of $\dfrac1{302{,}68}$,] $\log Ae=4{,}586\,3052$.

To a close approximation [we have]
\[
\varphi=\psi+\frac{ee}{1-ee}(\psi-P)\cos(\tfrac14P+\tfrac34\psi)^2,
\]
more accurately
\[
\varphi=\psi+\frac{ee}{1-ee}(\psi-P)\cos(\tfrac14P+\tfrac34\varphi)^2,
\]
more accurately still
\[
\varphi=\psi+\frac{ee(\varphi-P)\sqrt[3]{(\cos\frac12(\varphi-P))}.\cos\frac12(\varphi+P)\cos\frac12(\varphi+\psi)}{1-ee\sin\frac12(P+\varphi)^2},
\]
or more accurately still if the denominator [is set] $=1-ee\sin P\sin\varphi$.
\clearpage
\noindent\mbox{}\hfill{\small\textsc{Conformal Projection of the Spheroid onto the Sphere.}}\hfill113\par\bigskip
\begin{center}[8.]\end{center}
If
\[
\begin{aligned}
\operatorname{tang}(45^\circ+\tfrac12\psi)&=\operatorname{tang}(45^\circ+\tfrac12\varphi)\left(\frac{1-e\sin\varphi}{1+e\sin\varphi}\right)^{\frac12e}.\left(\frac{1+e\sin P}{1-e\sin P}\right)^{\frac12e}\\
&=\operatorname{tang}(45^\circ+\tfrac12\varphi).e^u
\end{aligned}
\]
is set, then
\begingroup\footnotesize
\[
\frac{\mathrm d\psi}{\mathrm du}=\left[\cos\psi=\frac{2\operatorname{tang}(45^\circ+\frac12\psi)}{1+\operatorname{tang}(45^\circ+\frac12\psi)^2}=\right]
\frac{\cos\varphi}{1+\sin\varphi.u+\frac12uu+\frac16\sin\varphi.u^3+\frac1{24}u^4+\frac1{120}\sin\varphi.u^5+\cdots}
\]
\par\endgroup
and hence
\[
\psi=\varphi+\cos\varphi.u-\tfrac12\cos\varphi\sin\varphi.uu-\tfrac16\cos\varphi\cos2\varphi.u^3\ldots.
\]
[Furthermore, it follows from
\[
\mathrm du=-\frac{ee\cos\varphi}{1-ee\sin\varphi^2}\mathrm d\varphi=-ee(1+ee\sin\varphi^2+e^4\sin\varphi^4+\cdots)\mathrm d\sin\varphi:\,]
\]
\[
-u=ee(\sin\varphi-\sin P)+\tfrac13e^4(\sin\varphi^3-\sin P^3)+\tfrac15e^6(\sin\varphi^5-\sin P^5)+\cdots
\]
or, putting $\sin\varphi=\sin P+x=\sigma$,
\begingroup\small
\[
\begin{aligned}
u&=-eex-\tfrac13e^4(3x\sigma\sigma-3xx\sigma+x^3)-\tfrac15e^6(5x\sigma^4-10xx\sigma^3+10x^3\sigma\sigma-5x^4\sigma+x^5)\ldots\\
&=-\frac{eex}{1-ee\sigma\sigma}-\ldots.
\end{aligned}
\]
\par\endgroup
[One has]
\begingroup\small
\[
\begin{aligned}
\frac{\cos\varphi}{\cos\psi}\bigg[&=\frac{1+\operatorname{tang}(45^\circ+\frac12\psi)^2}{.\,2\operatorname{tang}(45^\circ+\frac12\psi)}\cos\varphi=\cos iu+\sin\varphi\frac{\sin iu}{i}\bigg]\\
&=1+\sin\varphi.u+\tfrac12uu+\tfrac16\sin\varphi.u^3+\tfrac1{24}u^4+\tfrac1{120}\sin\varphi.u^5+\cdots,
\end{aligned}
\]
\[
\log\frac{\cos\varphi}{\cos\psi}=\sin\varphi.u+\tfrac12\cos\varphi^2.uu-\tfrac13\cos\varphi^2\sin\varphi.u^3-\cdots
\]
\par\endgroup
[and]
\begingroup\footnotesize
\[
\sin\psi=\GaussSquareBracketPair{\frac{\operatorname{tang}(45^\circ+\frac12\psi)^2-1}{\operatorname{tang}(45^\circ+\frac12\psi)^2+1}=\frac{\sin\varphi\cos iu+\dfrac{\sin iu}{i}}{\cos iu+\sin\varphi\dfrac{\sin iu}{i}}=}
\frac{\sin\varphi+u+\frac12\sin\varphi.uu+\frac16u^3+\cdots}{1+\sin\varphi.u+\frac12uu+\frac16\sin\varphi.u^3+\cdots},
\]
\[
\sin\varphi-\sin\psi=\GaussSquareBracketPair{-\frac{\cos\varphi^2\dfrac{\sin iu}{i}}{\cos iu+\sin\varphi\dfrac{\sin iu}{i}}=}-\cos\varphi^2.
\frac{u+\frac16u^3+\frac1{120}u^5+\cdots}{1+\sin\varphi.u+\frac12uu+\frac16\sin\varphi.u^3+\cdots},
\]
\[
\frac{\sin\varphi-\sin\psi}{\cos\psi}=\left[-\cos\varphi\frac{\sin iu}{i}=\right]-\cos\varphi.(u+\tfrac16u^3+\tfrac1{120}u^5+\cdots)\left[=\frac{\mathrm d\log n}{\mathrm d\psi}\right].
\]
\par\endgroup
\vfill\noindent{\footnotesize IX.}\hfill15\hspace*{2cm}\par
\clearpage
\noindent114\hfill\textsc{Posthumous Papers.}\hfill\mbox{}\par\bigskip
\begin{center}[9.]\end{center}
[For $P$ (Göttingen) $=51^\circ31'48''{,}70$ and a flattening of $\dfrac1{302{,}68}$, one obtains:]
\begin{center}
\begingroup\GaussNewcommand{\arraystretch}{1.45}\setlength{\tabcolsep}{12pt}
\begin{tabular}[t]{|r|r|r|}
\hline
$\varphi$&$\psi-\varphi$&\\\hline\hline
$48^\circ\ 0'$&$+36''{,}365$&\raisebox{-.7\baselineskip}{\small$1{,}888$}\\
$10$&$34{,}477$&\raisebox{-.7\baselineskip}{\small$1{,}870$}\\
$20$&$32{,}607$&\raisebox{-.7\baselineskip}{\small$1{,}854$}\\
$30$&$30{,}753$&\raisebox{-.7\baselineskip}{\small$1{,}837$}\\
$40$&$28{,}916$&\raisebox{-.7\baselineskip}{\small$1{,}820$}\\
$50$&$27{,}096$&\raisebox{-.7\baselineskip}{\small$1{,}803$}\\
$49\quad0$&$25{,}293$&\raisebox{-.7\baselineskip}{\small$1{,}786$}\\
$10$&$23{,}507$&\raisebox{-.7\baselineskip}{\small$1{,}770$}\\
$20$&$21{,}737$&\raisebox{-.7\baselineskip}{\small$1{,}752$}\\
$30$&$19{,}985$&\raisebox{-.7\baselineskip}{\small$1{,}736$}\\
$40$&$18{,}249$&\raisebox{-.7\baselineskip}{\small$1{,}718$}\\
$50$&$16{,}531$&\raisebox{-.7\baselineskip}{\small$1{,}702$}\\
$50\quad0$&$14{,}829$&\raisebox{-.7\baselineskip}{\small$1{,}684$}\\
$10$&$13{,}145$&\raisebox{-.7\baselineskip}{\small$1{,}668$}\\
$20$&$11{,}477$&\raisebox{-.7\baselineskip}{\small$1{,}650$}\\
$30$&$9{,}827$&\raisebox{-.7\baselineskip}{\small$1{,}634$}\\
$40$&$8{,}193$&\raisebox{-.7\baselineskip}{\small$1{,}616$}\\
$50$&$6{,}577$&\raisebox{-.7\baselineskip}{\small$1{,}600$}\\
$51\quad0$&$4{,}977$&\raisebox{-.7\baselineskip}{\small$1{,}583$}\\
$10$&$3{,}394$&\raisebox{-.7\baselineskip}{\small$1{,}566$}\\
$20$&$1{,}828$&\raisebox{-.7\baselineskip}{\small$1{,}549$}\\
$30$&$+0{,}279$&\raisebox{-.7\baselineskip}{\small$1{,}532$}\\
$40$&$-1{,}253$&\raisebox{-.7\baselineskip}{\small$1{,}516$}\\
$50$&$2{,}769$&\raisebox{-.7\baselineskip}{\small$1{,}499$}\\
$52\quad0$&$4{,}268$&
\end{tabular}\qquad
\begin{tabular}[t]{|r|r|r|}
\hline
$\varphi$&$\psi-\varphi$&\\\hline\hline
$52^\circ\ 0'$&$-4''{,}268$&\raisebox{-.7\baselineskip}{\small$1{,}482$}\\
$10$&$5{,}750$&\raisebox{-.7\baselineskip}{\small$1{,}465$}\\
$20$&$7{,}215$&\raisebox{-.7\baselineskip}{\small$1{,}449$}\\
$30$&$8{,}664$&\raisebox{-.7\baselineskip}{\small$1{,}432$}\\
$40$&$10{,}096$&\raisebox{-.7\baselineskip}{\small$1{,}415$}\\
$50$&$11{,}511$&\raisebox{-.7\baselineskip}{\small$1{,}399$}\\
$53\quad0$&$12{,}910$&\raisebox{-.7\baselineskip}{\small$1{,}382$}\\
$10$&$14{,}292$&\raisebox{-.7\baselineskip}{\small$1{,}364$}\\
$20$&$15{,}656$&\raisebox{-.7\baselineskip}{\small$1{,}348$}\\
$30$&$17{,}004$&\raisebox{-.7\baselineskip}{\small$1{,}331$}\\
$40$&$18{,}335$&\raisebox{-.7\baselineskip}{\small$1{,}315$}\\
$50$&$19{,}650$&\raisebox{-.7\baselineskip}{\small$1{,}298$}\\
$54\quad0$&$20{,}948$&\raisebox{-.7\baselineskip}{\small$1{,}282$}\\
$10$&$22{,}230$&\raisebox{-.7\baselineskip}{\small$1{,}265$}\\
$20$&$23{,}495$&\raisebox{-.7\baselineskip}{\small$1{,}248$}\\
$30$&$24{,}743$&\raisebox{-.7\baselineskip}{\small$1{,}232$}\\
$40$&$25{,}975$&\raisebox{-.7\baselineskip}{\small$1{,}215$}\\
$50$&$27{,}190$&\raisebox{-.7\baselineskip}{\small$1{,}198$}\\
$55\quad0$&$-28{,}388$&
\end{tabular}
\par\endgroup
\end{center}
\clearpage
\noindent\mbox{}\hfill{\small\textsc{Conformal Projection of the Spheroid onto the Sphere.}}\hfill115\par\bigskip
\begin{center}[10.]\end{center}
The corrections to the computed azimuths [on the sphere] for ellipticity are, [if]
\[
\begin{array}{rccl}
\text{at the first point:}&(\varphi-\psi)\sin\zeta&=&a\\
\text{in the middle:}&\text{»}&=&b\\
\text{at the second point:}&\text{»}&=&c
\end{array}
\]
[and]
\[
s=\text{the entire arc [and $\zeta$ is its southwest azimuth],}
\]
\[
\begin{array}{rl}
\text{at the first point:}&(\tfrac13b+\tfrac16a)s\\
\text{»\quad second\quad »\quad :}&-(\tfrac13b+\tfrac16c)s.
\end{array}
\]
[Thus] the following is added to the \textls[120]{observed} [azimuth]
\[
\begin{array}{rl}
\text{[at the first point:]}&-(\tfrac13b+\tfrac16a)s\\
\text{[ »\quad second\quad »\quad :]}&+(\tfrac13b+\tfrac16c)s.
\end{array}
\]
\begin{center}\rule{.18\textwidth}{.4pt}\par\vspace{12mm}\textsc{Remarks.}\end{center}
\begingroup\small
The preceding formulas for the conformal mapping of the Earth's ellipsoid onto the sphere, and substantially also the formulas in [II] and [III] for mapping the sphere onto the plane, were devised at the same time as the formulas for the conformal representation of the ellipsoid in the plane that were subsequently used in the Hanoverian arc measurement and land survey. They probably date, therefore, from the end of the second decade of the previous century. The mapping of the ellipsoid of revolution onto the sphere as given here, based on Art.~13 of the “Allgemeinen Auflösung der Aufgabe, die Theile einer gegebenen Fläche auf einer andern gegebenen Fläche so abzubilden etc.,” was later superseded by the second mapping given in the “Untersuchungen über Gegenstände der höhern Geodäsie, 1844,” which --- as \textsc{Gauss} himself says (Vol.~IV, p.~262) --- is much better suited to geodetic applications.

The entries [1], [6], [10], as well as [1], p.~117, for the stereographic projection and [1], p.~123, for the Mercator projection, follow one another directly in the same notebook.

The notes [2], [3], [7], [8], and [9] are scattered among formulas for the conformal representation of the Earth's ellipsoid in the plane in another notebook; [4] and [5] are on separate sheets among numerical calculations.
\par\endgroup
\vfill\hfill$15^*$\hspace*{2cm}\par
\clearpage
\noindent116\hfill{\footnotesize\textsc{Remarks.\quad Conformal Projection of the Spheroid onto the Sphere.}}\par\medskip
\begingroup\small
In [3], in the formula for $\dfrac{\mathrm d\log n}{\mathrm d\psi}$, the term multiplied by $(\psi-P)^3$ has $\tfrac23\cos P^2+\tfrac12\sin P^2$ in the original in place of $\tfrac23\cos P^2-\tfrac12\sin P^2$. Accordingly, the last term in the formula for $\log n$ in [4] has $\tfrac16\cos P^2+\tfrac18\sin P^2$ in place of $\tfrac16\cos P^2-\tfrac18\sin P^2$, and the expression for $\gamma$ in [5] has $\tfrac1{30}\cos P^2+\tfrac1{40}\sin P^2$ in place of $\tfrac1{30}\cos P^2-\tfrac1{40}\sin P^2$.

In the formulas for $\psi$ and $\varphi$ in [6], \textsc{Gauss} uses in the last terms, in place of the factor $\tfrac34$, the factor $\tfrac14$. Accordingly (and also because of a small computational error), in the formula $\psi=\varphi-(1)\delta+(2)\delta\delta$ in the example on p.~119, $\log(2)=1{,}86733-10$, as given in the original, has been replaced by $\log(2)=2{,}35885-10$.

The differences $\psi_1$ and $\psi_2$ between the azimuths of the image of the geodesic on the spheroid and the azimuths of the great circle on the sphere, Art.~[10], follow, according to Vol.~IV, p.~278 ff., from the equations:
\[
\begin{aligned}
\psi_1&=\tfrac12l_1s+\tfrac16\lambda ss\ldots\\
\psi_2&=-\tfrac12l_1s-\tfrac13\lambda ss\ldots\\
&=-\tfrac12l_2s+\tfrac16\lambda ss\ldots;
\end{aligned}
\]
$l_1$ and $l_2$ are the values of $l=\dfrac{\mathrm dn}{n\,\mathrm d\psi}\sin\zeta$ at the initial and final points of the geodesic. If $l_m$ is the value of $l$ at the midpoint, then
\[
l_m=l_1+\lambda\frac s2\ldots=l_2-\lambda\frac s2\ldots.
\]
Thus
\[
\psi_1=(\tfrac16l_1+\tfrac13l_m)s\ldots,\qquad\psi_2=-(\tfrac16l_2+\tfrac13l_m)s\ldots.
\]
By [1], p.~108, $l=\dfrac{\sin\varphi-\sin\psi}{\cos\psi}\sin\zeta=(\varphi-\psi)\sin\zeta-\ldots.$\par
\noindent\hfill\textsc{Krüger, Börsch.}\par
\par\endgroup
\vfill\begin{center}\rule{.24\textwidth}{.4pt}\end{center}
\clearpage
\begin{center}
[II.]\par\bigskip
{\large [STEREOGRAPHIC PROJECTION OF THE SPHERE\\ONTO THE PLANE.]}\par\bigskip
\rule{.1\textwidth}{.4pt}\par\bigskip
[1.]
\end{center}
If the sphere is then mapped onto the plane by \textls[110]{stereographic} projection, the position of the location whose abscissa and ordinate [are] $x$, $y$ is found as follows. Put
\[
\begin{aligned}
2r\operatorname{tang}(45^\circ-\tfrac12P)+x&=A\cos\alpha&\qquad y&=A\sin\alpha\\
2r\operatorname{tang}(45^\circ+\tfrac12P)-x&=B\cos\beta&y&=B\sin\beta.
\end{aligned}
\]
[$x$ is positive toward the south. $P$ is the geographical latitude of the central point. If $n$ and $s$ are the projections of the two poles and $q$ is the projection of any point whose latitude is $\psi$ and whose longitude is $\lambda$, then $nq=A$ and $sq=B$; $\alpha$ and $\beta$ are the angles that $A$ and $B$ make with the $x$-axis.] The longitude of the location is then $=\alpha+\beta$ [with longitude increasing with $y$]; and the latitude is found from
\[
\operatorname{tang}(45^\circ+\tfrac12\psi)=\frac BA\operatorname{tang}(45^\circ-\tfrac12P).
\]
[Furthermore,]
\[
x+y\operatorname{tang}\tfrac12(\alpha-\beta)=2r\operatorname{tang}\tfrac12(P-\psi).
\]
[The] inclination of the location's meridian to the abscissa axis [is] $\alpha-\beta$.
\begin{center}Example.\end{center}
Let $P$ [Marseille] $=43^\circ17'50''{,}1$; [the coordinates of] the island of Planier [are]:
\[
x=+5628{,}56\ \text{Tois.}\qquad y=+5679{,}67\ \text{Tois.}
\]
\clearpage
\noindent118\hfill\textsc{Posthumous Papers.}\hfill\mbox{}\par\medskip
[$r$ was computed using a flattening of $\tfrac1{310}$, cf. p.~68.]
\begin{center}
\begingroup\fontsize{8}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.4}
\begin{tabular}{@{}r@{ }r@{\quad}r@{ }r@{\quad}l@{}}
$a\ \text{(in toises)} .\,.\,.\,.\,.\,.$&$6{,}514\,7609$&$y.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$3{,}754\,3231$&\\
$\sqrt{(1-ee\sin P^2)}.\,.\,.\,.$&$\underline{9{,}999\,3412}$&$A\cos\alpha.\,.\,.\,.\,.\,.$&$6{,}452\,5266$&$\alpha=6'53''{,}258$\\
$r.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$6{,}515\,4197$&$B\cos\beta.\,.\,.\,.\,.\,.$&$7{,}181\,0749$&$\underline{\beta=1\ 17{,}210}$\\\cline{3-4}
$2r.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$6{,}816\,4497$&$\dfrac BA.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$0{,}728\,5474$&$\lambda=8'10''{,}468$\\
$\operatorname{tang}(45^\circ+\tfrac12P).\,.\,.\,.$&$0{,}364\,7863$&$\operatorname{tang}(45^\circ+\tfrac12P).\,.\,.$&$\underline{0{,}364\,7863}$&\\
$2r\operatorname{tang}(45^\circ-\tfrac12P)=$&$2\,829\,199$&$\operatorname{tang}(45^\circ+\tfrac12\psi).\,.\,.$&$0{,}363\,7611$&\\
$2r\operatorname{tang}(45^\circ+\tfrac12P)=$&$15\,178\,749$&$45^\circ+\tfrac12\psi=$&$66^\circ35'57''{,}71$&\\
$x=$&$5628{,}56$&$\psi=$&$43\ 11\ 55{,}42.$&
\end{tabular}\par\endgroup
\end{center}
For the inverse problem one uses the formula
\[
x+iy=2r\frac{\cos\frac12\lambda\sin\frac12(P-\psi)-i\sin\frac12\lambda\cos\frac12(P+\psi)}{\cos\frac12\lambda\cos\frac12(P-\psi)+i\sin\frac12\lambda\sin\frac12(P+\psi)}.
\]
[Here $\lambda$ is positive toward the east and, as before, $x$ is positive toward the south and $y$ toward the west. If the northeast azimuth of the great circle passing through the origin and the location $(\psi,\lambda)$ is $=T$ at the origin and $=T'$ at the location, then
\[
\begin{aligned}
\cos\tfrac12(T'+T)\sin\tfrac12\Delta&=\sin\tfrac12(\psi-P)\cos\tfrac12\lambda\\
\sin\tfrac12(T'+T)\sin\tfrac12\Delta&=\cos\tfrac12(\psi+P)\sin\tfrac12\lambda\\
\cos\tfrac12(T'-T)\cos\tfrac12\Delta&=\cos\tfrac12(\psi-P)\cos\tfrac12\lambda\\
\sin\tfrac12(T'-T)\cos\tfrac12\Delta&=\sin\tfrac12(\psi+P)\sin\tfrac12\lambda.
\end{aligned}
\]
This gives
\[
x+iy=-2re^{iT}\operatorname{tang}\tfrac12\Delta,
\]
hence
\[
x=-2r\operatorname{tang}\frac\Delta2\cos T\qquad y=-2r\operatorname{tang}\frac\Delta2\sin T.\,]
\]
\begin{center}[Example.]\end{center}
\[
\begin{array}{rcl@{\qquad}rl}
\text{Göttingen:}&P=&51^\circ31'55''&\text{Longitude}=&27^\circ35'45''\\
\text{Brocken:}&\varphi=&51\ 48\ 12&&\underline{28\ 17\ 1}\\
&&&\lambda=&+41'16''
\end{array}
\]
[First, by [7], p.~112, with a flattening of $\tfrac1{310}$, one has]
\clearpage
\noindent\mbox{}\hfill{\small\textsc{Stereographic Projection of the Sphere onto the Plane.}}\hfill119\par\medskip
\begin{center}
\begingroup\fontsize{8}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.4}
\begin{tabular}{@{}r@{ }r@{\quad}r@{ }r@{\quad}l@{}}
$\sin P.\,.\,.$&$9{,}893\,7368$&$\sin\varphi.\,.\,.$&$9{,}895\,3633$&[One also has:]\\
$e.\,.\,.\,.\,.\,.$&$8{,}904\,4836$&$e.\,.\,.\,.\,.\,.$&$8{,}904\,4836$&$\varphi=P+\delta$\\
$U=$&$3^\circ36'9''{,}755$&$u=$&$3^\circ36'58''{,}484$&$\psi=\varphi-(1)\delta+(2)\delta\delta$\\
$\operatorname{tang}(45^\circ+\tfrac12U).\,.\,.$&$0{,}027\,3261$&&&$(1).\,.\,. 7{,}39837-10$\\
$\operatorname{tang}(45^\circ+\tfrac12u).\,.\,.\,.$&$\underline{0{,}027\,4289}$&&&$(2).\,.\,. 2{,}35885-10$\\
&$0{,}000\,1028$&$1028.\,.\,.\,.\,.\,.\,.\,.$&$3{,}01199$&\\
&&$e.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$8{,}90448$&$[\delta=977''$\\
&&$\dfrac{206\,265}{\mathrm{Mod.}\,10^7}\cos\varphi.\,.\,.$&$\underline{8{,}46788}$&$\psi=\varphi-2''{,}42]$\\
&&$\varphi-\psi.\,.\,.\,.\,.\,.\,.\,.$&$0{,}38435$&\\
&&\multicolumn{2}{c}{$\varphi-\psi=2''{,}42$}&$\psi=51^\circ48'9''{,}58$
\end{tabular}\par\endgroup
\end{center}
\begin{center}
\begingroup\fontsize{8}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.4}
\begin{tabular}{@{}r@{ }r@{\quad}r@{ }r@{\quad}l@{}}
$\sin\tfrac12(\psi-P).\,.\,.\,.$&$7{,}37336$&$\cos\tfrac12(\psi+P).\,.\,.\,.$&$9{,}79255$&$\tfrac12(T'+T)=57^\circ36'\ 0''$\\
$\cos\tfrac12\lambda.\,.\,.\,.\,.\,.\,.\,.$&$9{,}99999$&$\sin\tfrac12\lambda.\,.\,.\,.\,.\,.\,.\,.\,.$&$7{,}77829$&$\tfrac12(T'-T)=\phantom{5}0\ 16\ 11$\\
$\cos\tfrac12(\psi-P).\,.\,.$&$0{,}00000$&$\sin\tfrac12(\psi+P).\,.\,.\,.$&$9{,}89455$&$T=57\ 19\ 49$\\\cline{1-2}\cline{3-4}
$\sin\tfrac12\lambda\cos\tfrac12(\psi+P).\,.$&$7{,}57084$&$\sin\tfrac12\lambda\sin\tfrac12(\psi+P).\,.$&$7{,}67284$&\\
$\cos\tfrac12\lambda\sin\tfrac12(\psi-P).\,.$&$\underline{7{,}37335}$&$\cos\mathord{|}\tfrac12\lambda\cos\tfrac12(\psi-P).\,.$&$\underline{9{,}99999}$&\\
$[\operatorname{tang}\tfrac12(T'+T).\,.\,.\,.$&$0{,}19749$&$\operatorname{tang}\tfrac12(T'-T).\,.\,.\,.\,.$&$7{,}67285]$&\\
$\sin\tfrac12(T'+T).\,.\,.\,.\,.\,.$&$9{,}92651$&$\cos\tfrac12(T'-T).\,.\,.\,.\,.$&$0{,}00000$&\\
$\sin\tfrac12\Delta.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$7{,}64433$&$\cos\tfrac12\Delta.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$9{,}99999$&
\end{tabular}\par\endgroup
\end{center}
\begin{center}
\begingroup\small\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{r@{ }r@{\qquad}l}
$2a.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$7{,}105\,6109$&\\
$\cos U.\,.\,.\,.\,.\,.\,.$&$\underline{9{,}999\,1408}$&\\
$2r.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$7{,}106\,4701$&\\
$\operatorname{tang}\tfrac12\Delta.\,.\,.\,.\,.$&$\underline{7{,}64434}$&\\
$2r\operatorname{tang}\tfrac12\Delta.\,.\,.$&$4{,}75081$&$56339\ \mathrm m=\sqrt{(xx+yy)}$\\
$\cos T.\,.\,.\,.\,.\,.\,.$&$9{,}73223$&$-30411\ \text{»}=x$\\
$\sin T.\,.\,.\,.\,.\,.\,.\,.$&$9{,}92521$&$-47427\ \text{»}=y.$
\end{tabular}\par\endgroup
\end{center}
Twice the auxiliary angle of the denominator [namely $\tfrac12(T'-T)$] gives the convergence of the meridians, or the angle $\alpha-\beta$ above, here $32'22''$.

Finally, the correction to the azimuth of the location $x'$, $y'$, as seen from the location $x$, $y$ and computed along a straight line, is found from the formula:
\[
\operatorname{tang}\mathrm{Corr.}=\frac{x'y-xy'}{4rr+xx'+yy'}\quad\text{exactly}\quad=\frac{\dfrac{2rd}{\operatorname{tang}\frac12\delta}\sin\mathrm{Corr.}}{\dfrac{2rd}{\operatorname{tang}\frac12\delta}\cos\mathrm{Corr.}},
\]
\clearpage
\noindent120\hfill\textsc{Posthumous Papers.}\hfill\mbox{}\par\medskip
where
\[
\begin{array}{rcccl}
d&\text{[is] the}&\text{distance}&\text{in the plane}&\\
\delta&\text{»}&\text{»}&\text{on the sphere}&\text{.}
\end{array}
\]
\bigskip
\begin{center}
[2.]\par\medskip
The stereographic projection onto the horizon of a location\\whose latitude is $B$ [and the] longitude [is] $0$.
\end{center}
Let the latitude of the location to be mapped [be] $\beta$, [and its] longitude $\lambda$. [Then we have]
\[
\begin{aligned}
\text{its projection, northward:}\quad&\frac{\sin\beta\cos B-\cos\beta\sin B\cos\lambda}{1+\sin B\sin\beta+\cos B\cos\beta\cos\lambda}=y\\[6pt]
\text{eastward:}\quad&\frac{\cos\beta\sin\lambda}{1+\sin B\sin\beta+\cos B\cos\beta\cos\lambda}=x
\end{aligned}
\]
[if the diameter of the sphere is taken $=1$].

Or
\[
x=\frac{\cos\beta\sin\lambda}{1+\cos\frac12\lambda^2\cos(\beta-B)-\sin\frac12\lambda^2\cos(\beta+B)}
\]
\[
\begin{aligned}
y&=\frac{\cos\frac12\lambda^2\sin(\beta-B)+\sin\frac12\lambda^2\sin(\beta+B)}{1+\cos\frac12\lambda^2\cos(\beta-B)-\sin\frac12\lambda^2\cos(\beta+B)}\\[6pt]
&=\frac{\dfrac1{\cos B}(\sin B+\sin\beta)}{\mathrm{Denomin.}}-\operatorname{tang}B.
\end{aligned}
\]
The common denominator [is also]
\[
=2\cos\tfrac12\lambda^2\cos\tfrac12(\beta-B)^2+2\sin\tfrac12\lambda^2\sin\tfrac12(\beta+B)^2.
\]
1) The meridians become circles of radius $\dfrac1{\sin\lambda\cos B}$ with center:
\[
\begin{aligned}
y&=-\operatorname{tang}B\\
x&=\frac1{\cos B\operatorname{tang}\lambda}.
\end{aligned}
\]
\bigskip
2) The parallels become circles of radius
\[
\tfrac12\operatorname{cotang}\tfrac12(\beta+B)-\tfrac12\operatorname{tang}\tfrac12(\beta-B)
\]
with center:
\[
\begin{aligned}
y&=\tfrac12\operatorname{cotang}\tfrac12(\beta+B)+\tfrac12\operatorname{tang}\tfrac12(\beta-B)\\
x&=0.
\end{aligned}
\]
\clearpage
\noindent\mbox{}\hfill{\small\textsc{Stereographic Projection of the Sphere onto the Plane.}}\hfill121\par\bigskip
\begin{center}[3.]\end{center}
[Let]
\[
\begin{gathered}
\left.\begin{array}{ll}
2p\, .\, .\, .\, .&\text{polar distance}\\
\lambda\, .\, .\, .\, .\, .&\text{longitude}
\end{array}\right\}\ \text{[of any point on the sphere]}\\[5pt]
2q\, .\, .\, .\, .\ \text{polar distance of the central point;}
\end{gathered}
\]
[furthermore, let the $x$-axis in the plane be the image of the initial meridian, with its positive direction toward the south. The ordinate $y$ has the same sign as $\lambda$.

If the diameter of the sphere is $=1$, then]
\[
x+iy=\frac{\operatorname{tang}p(\cos\lambda+i\sin\lambda)-\operatorname{tang}q}{1+\operatorname{tang}q\operatorname{tang}p(\cos\lambda+i\sin\lambda)}.
\]
[Put]
\[
\begin{aligned}
\cos\lambda\operatorname{tang}p-\operatorname{tang}q&=a\cos A\\
\sin\lambda\operatorname{tang}p&=a\sin A\\
1+\operatorname{tang}q\operatorname{tang}p\cos\lambda&=b\cos B\\
\operatorname{tang}q\operatorname{tang}p\sin\lambda&=b\sin B.
\end{aligned}
\]
[This gives]
\[
x+iy=\frac ab\{\cos(A-B)+i\sin(A-B)\}.
\]
More simply still
\[
x+iy=\frac{\sin(p-q)\cos\frac12\lambda+i\sin(p+q)\sin\frac12\lambda}{\cos(p-q)\cos\frac12\lambda-i\cos(p+q)\sin\frac12\lambda}.
\]
\begin{center}\rule{.18\textwidth}{.4pt}\par\vspace{10mm}\textsc{Remarks.}\end{center}
\begingroup\small
As already mentioned on p.~115, note [1] is in a notebook; in the numerical examples, the labels have been added and a few small computational inaccuracies removed. The azimuth reduction at the end of this note can be obtained as follows. Let $x$ be positive toward the south and let $y$ have the same sign as $\lambda$. Then
\[
x=-2r\operatorname{tang}\frac\Delta2\cos T=-\rho\cos T,\qquad y=2r\operatorname{tang}\frac\Delta2\sin T=\rho\sin T,
\]
where $\Delta$ is thus the great-circle arc that joins the point to be mapped to the central point, and
\par\endgroup
\vfill\noindent{\footnotesize IX.}\hfill16\hspace*{2cm}\par
\endgroup

\begingroup
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 122}\hfill{\fontsize{8}{10}\selectfont\textbf{REMARKS.\quad STEREOGRAPHIC PROJECTION OF THE SPHERE ONTO THE PLANE.}}\hfill\null\par\medskip

{\small
\noindent \(T\) denotes the azimuth of \(\Delta\). If \(\zeta_1\) is the angle between
\(\Delta_1\) and the great-circle arc \(\delta\) joining \((\Delta_1,T_1)\) and
\((\Delta_2,T_2)\), and \(z_1\) is the angle between \(\rho_1\) and \(d\),
then \(-(\zeta_1-z_1)\) is the reduction from the spherical azimuth to the plane azimuth.
Here the azimuth increases from the positive \(x\)-axis toward the positive \(y\)-axis.
If, for example, we substitute into the equation
\[
\sin(\zeta_1-z_1)=\sin z_1(\sin\zeta_1\operatorname{cotang}z_1-\cos\zeta_1):
\]
\[
\begin{alignedat}{2}
\sin z_1&=\frac1{2r\operatorname{tang}\dfrac{\Delta_1}2\,.\,d}(x_1y_2-x_2y_1),
&\qquad\operatorname{cotang}z_1&=\frac{\rho_1-\rho_2\cos(T_2-T_1)}{\rho_2\sin(T_2-T_1)}\\
\sin\zeta_1&=\frac{\sin(T_2-T_1)\sin\Delta_2}{\sin\delta},
&\cos\zeta_1&=\frac{\cos\Delta_2-\cos\delta\cos\Delta_1}{\sin\delta\sin T_1},
\end{alignedat}
\]
\noindent and also use
\(\sin\Delta_1\sin\Delta_2\cos(T_2-T_1)=\cos\delta-\cos\Delta_1\cos\Delta_2\), we obtain:
\[
-\sin(\zeta_1-z_1)=\frac1{2rd}\operatorname{tang}\frac{\delta}2\,.\,(x_2y_1-x_1y_2).
\]
Note [2] was entered by \textsc{Gauss} on the last leaf of his copy of
»Lehrbegriffs der gesammten Mathematik. Aufgesetzt von \textsc{Wencesl.\ Joh.\ Gust.\
Karsten} etc. Der siebente Theil: Die Optik und Perspectiv. Greifswald, 1775«.
\textsc{Gauss} gave it the heading »ad pag.\ 718«.
\par\noindent [3] is found on the last leaf of \textsc{Gauss}'s copy of
»Beyträge zum Gebrauche der Mathematik etc. von \textsc{J.\ H.\ Lambert.}
Dritter Theil. Berlin, 1772.«
\par
\noindent\hfill\textsc{Krüger, Börsch.}\hspace*{.06\linewidth}\par}
\vspace{2\baselineskip}
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}

\par\clearpage

\thispagestyle{empty}
\vspace*{4\baselineskip}
\begin{center}
{\large [III.]}\par\bigskip
{\Large [MAPPING OF THE SPHERE ONTO THE PLANE\\
BY MERCATOR'S PROJECTION.]}\par\bigskip
\rule{.09\linewidth}{.4pt}\par\bigskip
[1.]
\end{center}
If the survey extends chiefly along the meridian, with little extent
to the east and west, \textsc{Mercator}'s projection is better suited when the
meridian is taken as the principal great circle.

The main problems here are as follows.

[Let
\begin{quote}
\setlength{\tabcolsep}{0pt}
\begin{tabular}{@{}lp{.82\linewidth}@{}}
\(r\)\enspace.\,.\,.\,.\,.\,. & radius of the sphere\\
\(P\)\enspace.\,.\,.\,.\,. & geographic latitude of the origin on the principal meridian\\
\(\psi,\lambda\)\,.\,.\,.\,. & geographic latitude and longitude of any point on the surface
of the sphere whose orthogonal spherical coordinates are \(X,Y\)\\
\(x,y\)\enspace.\,.\,. & rectangular coordinates of the corresponding point in the plane.
\(x\) is positive southward, and \(y\) increases with the difference in longitude \(\lambda\).
\quad \(X=\frac xr,\ \operatorname{tang}(45^\circ+\tfrac12Y)=e^{\frac yr}\).]
\end{tabular}
\end{quote}
I.\quad Correction to the computed direction of the line:
\[
\frac{(x'-x)(y'+2y)}{6rr}.
\]
\noindent\hfill \(16^{*}\)\hspace*{.14\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 124}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

II.\quad True distance:
\[
\surd\left\{\left((x'-x)^2+(y'-y)^2\right)
 \left(1-\tfrac16\frac{yy+yy'+y'y'}{rr}\right)\right\}.
\]
III.\quad Geographic position:
\[
\begin{aligned}
\operatorname{tang}\lambda&=\frac{y\left(1+\dfrac{yy}{6rr}\right)}{r\cos\left(P-\dfrac xr\right)}\\
\operatorname{tang}\text{Merid.\ conv.}
 &=\frac yr\left(1-\frac{yy}{3rr}\right)\operatorname{tang}\left(P-\frac xr\right)\\
\sin\text{Merid.\ conv.}&=\sin\lambda\sin\left(P-\frac xr\right)\\
\operatorname{tang}\tfrac12\left(P-\frac xr-\psi\right)
 &=\tfrac12\frac yr\left(1-\frac{yy}{12rr}\right)\operatorname{tang}\tfrac12
 \text{Merid.\ conv.}
\end{aligned}
\]
IV.\quad The inverse problem:
\[
\begin{aligned}
y&=r\sin\lambda\cos\psi\,.\,\left(1+\frac{yy}{3rr}\right)\\
\sin\text{Merid.\ conv.}&=\frac yr\left(1+\frac{yy}{6rr}\right)\operatorname{tang}\psi\\
 &=\sin\lambda\sin\psi\,.\,\left(1+\frac{yy}{2rr}\right)\\
\operatorname{tang}\text{Merid.\ conv.}&=\operatorname{tang}\lambda\sin\psi.
\end{aligned}
\]

\begin{center}[2.]\end{center}
Convergence of the meridians \(=c\).
\[
\begin{aligned}
\operatorname{tang}Y&=\frac yr+\tfrac16\left(\frac yr\right)^3+
 \tfrac1{120}\left(\frac yr\right)^5\ldots\\
\sec Y&=1+\tfrac12\frac{yy}{rr}+\tfrac1{24}\left(\frac yr\right)^4\ldots\\
\sin Y&=\frac yr-\tfrac13\left(\frac yr\right)^3+
 \left[\tfrac2{15}\left(\frac yr\right)^5\right]\ldots\\
\operatorname{tang}\lambda&=
 \frac{\dfrac yr+\tfrac16\left(\dfrac yr\right)^3+\tfrac1{120}\left(\dfrac yr\right)^5\ldots}
 {\cos\left(P-\dfrac xr\right)}\\
\operatorname{tang}c&=\operatorname{tang}\left(P-\frac xr\right)\,.\,
 \left(\frac yr-\tfrac13\left(\frac yr\right)^3+\tfrac2{15}\left(\frac yr\right)^5\ldots\right)\\
\sin c&=\sin\lambda\sin\left(P-\frac xr\right).
\end{aligned}
\]
\noindent [Setting]
\[
P-\frac xr-\psi=R,
\]

\par\clearpage
\noindent\null\hfill{\fontsize{8}{10}\selectfont\textbf{MAPPING OF THE SPHERE ONTO THE PLANE BY MERCATOR'S PROJECTION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 125}\par\medskip

\noindent [we obtain]
\[
\begin{aligned}
\sin\tfrac12R
 &=\frac{\sin\tfrac12 c}{\cos\tfrac12\lambda}\,.\,\tfrac12\frac yr
 \left(1-\tfrac5{24}\frac{yy}{rr}+\tfrac{121}{1920}\left(\frac yr\right)^4\ldots\right)\\
\cos\tfrac12R
 &=\frac{\cos\tfrac12 c}{\cos\tfrac12\lambda}
 \left(1-\tfrac18\frac{yy}{rr}+\tfrac{17}{384}\left(\frac yr\right)^4\ldots\right)\\
\operatorname{tang}\tfrac12R
 &=\operatorname{tang}\tfrac12c\,.\,\tfrac12\frac yr
 \left(1-\tfrac1{12}\frac{yy}{rr}+\tfrac1{120}\left(\frac yr\right)^4\ldots\right)\\
 &=\operatorname{tang}\tfrac12Y^2\operatorname{tang}\left(P-\frac xr-\tfrac12R\right)\\
\sin R&=\frac{\sin c}{\cos\tfrac12\lambda^2}\,.\,\tfrac12\frac yr
 \left(1-\tfrac13\frac{yy}{rr}+\tfrac2{15}\left(\frac yr\right)^4\ldots\right)\\
 &=\tfrac12\frac{\sin c\operatorname{tang}c}{\cos\tfrac12\lambda^2}
 \operatorname{cotang}\left(P-\frac xr\right)\\
 &=\operatorname{tang}\tfrac12\lambda\operatorname{tang}c\cos\left(P-\frac xr\right)\\
 &=\frac{\sin\tfrac12\lambda^2\sin2\left(P-\dfrac xr\right)}{\cos c}\\
 &=\tfrac12\left(\frac{yy}{rr}\ldots\right)\operatorname{tang}\left(P-\frac xr\right)
\end{aligned}
\]
\[
R=\tfrac12\frac{yy}{rr}\operatorname{tang}\left(P-\frac xr\right)
 -\left(\frac yr\right)^4\left(\tfrac18\operatorname{tang}\left(P-\frac xr\right)^2+\tfrac5{24}\right)\ldots;
\]
\noindent [for \(r=1\), we have]
\[
\frac{\partial R}{\partial y}=
\frac{\sin(P-x)\,.\,(y-\tfrac13y^3+\tfrac2{15}y^5\ldots)}
{\surd(\cos(P-x)^2+yy+\tfrac13y^4+\tfrac2{45}y^6\ldots)}.
\]

\begin{center}
[3.]\par\medskip
Auxiliary table for \(\log\sec Y\).
\end{center}
For \(r=1\), [the logarithm of the scale factor] is
\[
\log\sec Y=\tfrac12 yy-\tfrac1{12}y^4+\tfrac1{45}y^6-\tfrac{17}{2520}y^8\ldots.
\]
For the Göttingen value of \(r\) [with \(P=51^\circ31^{\prime}48^{\prime\prime}{,}70\)
and flattening \(\frac1{302{,}68}\), \(r=\frac a{\surd(1-ee\sin P^2)}\) gives
\(\log r=6{,}805\,4777\)], the [Briggsian] logarithms of the coefficients
to 7 decimal places are:
\[
2{,}725\,7989-10\qquad 8{,}336\,6923-30\qquad
4{,}151\,7056-40\qquad 0{,}023\,0111-50.
\]
[The table on the next page was calculated from these.]

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 126}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

\vspace{2.4\baselineskip}
{\small
\setlength{\tabcolsep}{6pt}
\GaussNewcommand{\arraystretch}{1.12}
\noindent\makebox[\linewidth][c]{%
\begin{tabular}{|r|r|r||r|r|r||r|r|r|}
\hline
\multicolumn{1}{|c|}{\llap{[\hspace{1.15em}}\(y\)} & \raisebox{0pt}[\dimexpr\height+2pt\relax]{\shortstack{\(\log\sec Y\)\\in units\\of 7th dec.}} &
\multicolumn{1}{c||}{diff.} &
\multicolumn{1}{c|}{\(y\)} & \raisebox{0pt}[\dimexpr\height+2pt\relax]{\shortstack{\(\log\sec Y\)\\in units\\of 7th dec.}} &
\multicolumn{1}{c||}{diff.} &
\multicolumn{1}{c|}{\(y\)} & \raisebox{0pt}[\dimexpr\height+2pt\relax]{\shortstack{\(\log\sec Y\)\\in units\\of 7th dec.}} &
\multicolumn{1}{c|}{diff.\rlap{\hspace{.85em}]}} \\
\hline
\rule{0pt}{.5em}&&&&&&&&\\[-.6ex]
\multicolumn{1}{|c|}{0} & \multicolumn{1}{c|}{0} & \raisebox{-6.7pt}[0pt][0pt]{5.32} & 250\,000 & 3323.29 & \raisebox{-6.7pt}[0pt][0pt]{271.10} & 500\,000 & 13283.00 & \raisebox{-6.7pt}[0pt][0pt]{536.06} \\
10\,000 & 5.32 & \raisebox{-6.7pt}[0pt][0pt]{15.95} & 260\,000 & 3594.39 & \raisebox{-6.7pt}[0pt][0pt]{281.73} & 510\,000 & 13819.06 & \raisebox{-6.7pt}[0pt][0pt]{546.64} \\
20\,000 & 21.27 & \raisebox{-6.7pt}[0pt][0pt]{26.60} & 270\,000 & 3876.12 & \raisebox{-6.7pt}[0pt][0pt]{292.34} & 520\,000 & 14365.70 & \raisebox{-6.7pt}[0pt][0pt]{557.20} \\
30\,000 & 47.87 & \raisebox{-6.7pt}[0pt][0pt]{37.23} & 280\,000 & 4168.46 & \raisebox{-6.7pt}[0pt][0pt]{302.96} & 530\,000 & 14922.90 & \raisebox{-6.7pt}[0pt][0pt]{567.77} \\
40\,000 & 85.10 & \raisebox{-6.7pt}[0pt][0pt]{47.86} & 290\,000 & 4471.42 & \raisebox{-6.7pt}[0pt][0pt]{313.58} & 540\,000 & 15490.67 & \raisebox{-6.7pt}[0pt][0pt]{578.33} \\
50\,000 & 132.96 & \raisebox{-6.7pt}[0pt][0pt]{58.51} & 300\,000 & 4785.00 & \raisebox{-6.7pt}[0pt][0pt]{324.19} & 550\,000 & 16069.00 & \raisebox{-6.7pt}[0pt][0pt]{588.88} \\
\cline{1-2}\cline{4-5}\cline{7-8}
60\,000 & 191.47 & \raisebox{-6.7pt}[0pt][0pt]{69.14} & 310\,000 & 5109.19 & \raisebox{-6.7pt}[0pt][0pt]{334.80} & 560\,000 & 16657.88 & \raisebox{-6.7pt}[0pt][0pt]{599.44} \\
70\,000 & 260.61 & \raisebox{-6.7pt}[0pt][0pt]{79.77} & 320\,000 & 5443.99 & \raisebox{-6.7pt}[0pt][0pt]{345.41} & 570\,000 & 17257.32 & \raisebox{-6.7pt}[0pt][0pt]{610.00} \\
80\,000 & 340.38 & \raisebox{-6.7pt}[0pt][0pt]{90.41} & 330\,000 & 5789.40 & \raisebox{-6.7pt}[0pt][0pt]{356.02} & 580\,000 & 17867.32 & \raisebox{-6.7pt}[0pt][0pt]{620.55} \\
90\,000 & 430.79 & \raisebox{-6.7pt}[0pt][0pt]{101.05} & 340\,000 & 6145.42 & \raisebox{-6.7pt}[0pt][0pt]{366.63} & 590\,000 & 18487.87 & \raisebox{-6.7pt}[0pt][0pt]{631.09} \\
100\,000 & 531.84 & \raisebox{-6.7pt}[0pt][0pt]{111.69} & 350\,000 & 6512.05 & \raisebox{-6.7pt}[0pt][0pt]{377.24} & 600\,000 & 19118.96 & \raisebox{-6.7pt}[0pt][0pt]{641.63} \\
\cline{1-2}\cline{4-5}\cline{7-8}
110\,000 & 643.53 & \raisebox{-6.7pt}[0pt][0pt]{122.31} & 360\,000 & 6889.29 & \raisebox{-6.7pt}[0pt][0pt]{387.83} & 610\,000 & 19760.59 & \raisebox{-6.7pt}[0pt][0pt]{652.18} \\
120\,000 & 765.84 & \raisebox{-6.7pt}[0pt][0pt]{132.95} & 370\,000 & 7277.12 & \raisebox{-6.7pt}[0pt][0pt]{398.45} & 620\,000 & 20412.77 & \raisebox{-6.7pt}[0pt][0pt]{662.71} \\
130\,000 & 898.79 & \raisebox{-6.7pt}[0pt][0pt]{143.58} & 380\,000 & 7675.57 & \raisebox{-6.7pt}[0pt][0pt]{409.04} & 630\,000 & 21075.48 & \raisebox{-6.7pt}[0pt][0pt]{673.25} \\
140\,000 & 1042.37 & \raisebox{-6.7pt}[0pt][0pt]{154.21} & 390\,000 & 8084.61 & \raisebox{-6.7pt}[0pt][0pt]{419.63} & 640\,000 & 21748.73 & \raisebox{-6.7pt}[0pt][0pt]{683.78} \\
150\,000 & 1196.58 & \raisebox{-6.7pt}[0pt][0pt]{164.84} & 400\,000 & 8504.24 & \raisebox{-6.7pt}[0pt][0pt]{430.23} & 650\,000 & 22432.51 & \raisebox{-6.7pt}[0pt][0pt]{694.31} \\
\cline{1-2}\cline{4-5}\cline{7-8}
160\,000 & 1361.42 & \raisebox{-6.7pt}[0pt][0pt]{175.48} & 410\,000 & 8934.47 & \raisebox{-6.7pt}[0pt][0pt]{440.83} & 660\,000 & 23126.82 & \raisebox{-6.7pt}[0pt][0pt]{704.83} \\
170\,000 & 1536.90 & \raisebox{-6.7pt}[0pt][0pt]{186.10} & 420\,000 & 9375.30 & \raisebox{-6.7pt}[0pt][0pt]{451.42} & 670\,000 & 23831.65 & \raisebox{-6.7pt}[0pt][0pt]{715.36} \\
180\,000 & 1723.00 & \raisebox{-6.7pt}[0pt][0pt]{196.74} & 430\,000 & 9826.72 & \raisebox{-6.7pt}[0pt][0pt]{462.00} & 680\,000 & 24547.01 & \raisebox{-6.7pt}[0pt][0pt]{725.88} \\
190\,000 & 1919.74 & \raisebox{-6.7pt}[0pt][0pt]{207.36} & 440\,000 & 10288.72 & \raisebox{-6.7pt}[0pt][0pt]{472.59} & 690\,000 & 25272.89 & \raisebox{-6.7pt}[0pt][0pt]{736.38} \\
200\,000 & 2127.10 & \raisebox{-6.7pt}[0pt][0pt]{217.99} & 450\,000 & 10761.31 & \raisebox{-6.7pt}[0pt][0pt]{483.18} & 700\,000 & 26009.27 & \raisebox{-6.7pt}[0pt][0pt]{746.90} \\
\cline{1-2}\cline{4-5}\cline{7-8}
210\,000 & 2345.09\llap{\raisebox{-.85ex}[0pt][0pt]{.}} & \raisebox{-6.7pt}[0pt][0pt]{228.61} & 460\,000 & 11244.49 & \raisebox{-6.7pt}[0pt][0pt]{493.76} & 710\,000 & 26756.17 & \raisebox{-6.7pt}[0pt][0pt]{757.40} \\
220\,000 & 2573.70 & \raisebox{-6.7pt}[0pt][0pt]{239.24} & 470\,000 & 11738.25 & \raisebox{-6.7pt}[0pt][0pt]{504.34} & 720\,000 & 27513.57 & \raisebox{-6.7pt}[0pt][0pt]{767.91} \\
230\,000 & 2812.94 & \raisebox{-6.7pt}[0pt][0pt]{249.86} & 480\,000 & 12242.59 & \raisebox{-6.7pt}[0pt][0pt]{514.92} & 730\,000 & 28281.48 & \raisebox{-6.7pt}[0pt][0pt]{778.41} \\
240\,000 & 3062.80 & \raisebox{-6.7pt}[0pt][0pt]{260.49} & 490\,000 & 12757.51 & \raisebox{-6.7pt}[0pt][0pt]{525.49} & 740\,000 & 29059.89 & \raisebox{-6.7pt}[0pt][0pt]{788.90} \\
250\,000 & 3323.29 &  & 500\,000 & 13283.00 &  & 750\,000 & 29848.79 &  \\
\end{tabular}%
}\par}
\par\clearpage
\noindent\null\hfill{\fontsize{8}{10}\selectfont\textbf{MAPPING OF THE SPHERE ONTO THE PLANE BY MERCATOR'S PROJECTION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 127}\par\medskip

\begin{center}[4.]\end{center}
[If the] radius [of the sphere] \(=1\), [then]
\[
\begin{aligned}
y&=\log\operatorname{tang}(45^\circ+\tfrac12Y)\\
\operatorname{tang}\tfrac12iy&=i\operatorname{tang}\tfrac12Y\\
\cos\tfrac12iy&=\frac{\cos\tfrac12Y}{\surd\cos Y}=\cos\tfrac12Y\surd\cos iy\\
\sin iy&=i\operatorname{tang}Y\\
\operatorname{tang}iy&=i\sin Y\\
\cos iy&=\frac1{\cos Y}=\text{scale factor.}
\end{aligned}
\]

\begin{center}[5.]\end{center}
[Let \(Q\) be the latitude of any point on the surface of the sphere
with ordinate \(Y\), and \(Q^{*}\) the latitude at the foot of \(Y\).
Let \(c\) be the meridian convergence. Then:]
\[
\begin{aligned}
\operatorname{tang}\lambda&=\frac{\sin iy}{i\cos Q^{*}}=\frac{\operatorname{tang}c}{\sin Q}\\
\sin\lambda&=\frac{\operatorname{tang}iy}{i\cos Q}=\frac{\sin c}{\sin Q^{*}}\\
\operatorname{tang}c&=\frac{\operatorname{tang}iy}{i}\operatorname{tang} Q^{*}\\
\sin c&=\sin\lambda\sin Q^{*}\\
\cos c&=\cos\lambda\cos iy\\
\operatorname{tang}\tfrac12(Q^{*}-Q)&=\operatorname{tang}\tfrac12c
 \frac{\operatorname{tang}\tfrac12iy}{i}.
\end{aligned}
\]

\begin{center}[6.]\end{center}
To use
\[
\operatorname{tang}iy\,[=i\sin Y]
\]
\noindent to find \(y\), set
\[
\sin Y=\operatorname{tang}(Y-\delta);
\]
\noindent then [approximately]
\[
y=\frac{\sin Y}{\cos(Y-\tfrac1{15}\delta)^{\frac23}}.
\]

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 128}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

[For, if we set \(\sin Y=s\), we have:]
\[
\begin{aligned}
Y&=s+\tfrac16s^3+\tfrac3{40}s^5+\tfrac5{112}s^7\ldots\\
Y-\delta&=s-\tfrac13s^3+\tfrac15s^5-\tfrac17s^7\ldots,
\end{aligned}
\]
\noindent hence
\[
\begin{aligned}
Y-\tfrac1{15}\delta&=s+\tfrac2{15}s^3+\tfrac1{12}s^5+\tfrac9{280}s^7\ldots\\
\cos(Y-\tfrac1{15}\delta)&=1-\tfrac12ss-\tfrac{11}{120}s^4-\tfrac{257}{3600}s^6\ldots\\
\cos(Y-\tfrac1{15}\delta)^{-\frac23}&=1+\tfrac13ss+\tfrac15s^4+\tfrac{649}{4050}s^6\ldots,
\end{aligned}
\]
\noindent [and therefore
\[
\frac{\sin Y}{\cos(Y-\tfrac1{15}\delta)^{\frac23}}
=\sin Y+\tfrac13\sin Y^3+\tfrac15\sin Y^5+\tfrac{649}{4050}\sin Y^7\ldots.
\]
\noindent The exact expression is
\[
y=\sin Y+\tfrac13\sin Y^3+\tfrac15\sin Y^5+\tfrac17\sin Y^7\ldots\mathclose{]}.
\]
\medskip
For the derivation of \(\log y\) from \(\log\sin Y\) [the last equation gives]
\[
\log y=\log\sin Y+\tfrac13\sin Y^2+\tfrac{13}{90}\sin Y^4+
 \tfrac{251}{2835}\sin Y^6\ldots.
\]

\begin{center}
[7.]\par\medskip
\textsc{Mercator}'s projection.
\end{center}
\begin{quote}
\setlength{\tabcolsep}{0pt}
\begin{tabular}{@{}lp{.83\linewidth}@{}}
\(x,x'\)\,.\,.\,.\,.\,. &
\makebox[5.6em][l]{Abscissae}\raisebox{-.5\baselineskip}[0pt][0pt]{\(\left.\vphantom{\begin{matrix}x\\x\end{matrix}}\right\}\)}
\raisebox{-.5\baselineskip}[0pt][0pt]{\enspace[of two points in the plane]}\\
\(y,y'\)\,.\,.\,.\,.\,. & \makebox[5.6em][l]{Ordinates}\\
\(Y,Y'\)\,.\,.\,.\,. & arcs corresponding to the ordinates [on the sphere]\\
\(D\)\,.\,.\,.\,.\,.\,.\,. & distance between the two points [on the sphere]\\
{[}\(d\)\,.\,.\,.\,.\,.\,.\,.\,. & distance between the two points in the plane]\\
\(A,A'\)\,.\,.\,.\,. & angles of inclination of \(D\), or of the tangents at its two
endpoints, to the line of abscissae
\end{tabular}

Radius [of the sphere] \(=1\).
\end{quote}
When the surface of the sphere is represented in the plane using
\textsc{Mercator}'s projection, the following relations hold:
\[
\begin{aligned}
\sin\tfrac12(A+A')\sin\tfrac12D&=\cos\tfrac12(x'-x)\sin\tfrac12(Y'-Y)\\
\cos\tfrac12(A+A')\sin\tfrac12D&=\sin\tfrac12(x'-x)\cos\tfrac12(Y'+Y)\\
\sin\tfrac12(A-A')\cos\tfrac12D&=\sin\tfrac12(x'-x)\sin\tfrac12(Y'+Y)\\
\cos\tfrac12(A-A')\cos\tfrac12D&=\cos\tfrac12(x'-x)\cos\tfrac12(Y'-Y)
\end{aligned}
\]

\par\clearpage
\noindent\null\hfill{\fontsize{8}{10}\selectfont\textbf{MAPPING OF THE SPHERE ONTO THE PLANE BY MERCATOR'S PROJECTION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 129}\par\medskip

\noindent [or, since
\[
\sin\tfrac12Y=\frac1i\frac{\sin\frac{iy}2}{\surd\cos iy},\qquad
\cos\tfrac12Y=\frac{\cos\frac{iy}2}{\surd\cos iy}\quad\text{ hold,]}
\]
\[
\begin{aligned}
i\sin\tfrac12(A+A')\sin\tfrac12D\,.\,\surd(\cos iy'\cos iy)
 &=\cos\tfrac12(x'-x)\sin\tfrac12 i(y'-y)\\
\cos\tfrac12(A+A')\sin\tfrac12D\,.\,\surd(\cos iy'\cos iy)
 &=\sin\tfrac12(x'-x)\cos\tfrac12 i(y'-y)\\
i\sin\tfrac12(A-A')\cos\tfrac12D\,.\,\surd(\cos iy'\cos iy)
 &=\sin\tfrac12(x'-x)\sin\tfrac12 i(y'+y)\\
\cos\tfrac12(A-A')\cos\tfrac12D\,.\,\surd(\cos iy'\cos iy)
 &=\cos\tfrac12(x'-x)\cos\tfrac12 i(y'+y);
\end{aligned}
\]
\noindent [and from these]
\[
\begin{aligned}
\operatorname{tang}\tfrac12(A+A')&=
\frac{\operatorname{tang}\tfrac12 i(y'-y)}{i\operatorname{tang}\tfrac12(x'-x)}\\
\operatorname{tang}\tfrac12(A-A')&=\frac1i\operatorname{tang}\tfrac12(x'-x)
 \operatorname{tang}\tfrac12 i(y'+y).
\end{aligned}
\]
\noindent [Since]
\[
\log\operatorname{tang}u=\log u+\tfrac13uu+\tfrac7{90}u^4+\tfrac{62}{2835}u^6\ldots
\]
\noindent [holds, we first obtain
\[
\log\operatorname{tang}\tfrac12(A+A')=\log\operatorname{tang}\alpha
 -\tfrac1{12}dd-\tfrac7{1440}d^4\cos2\alpha
 -\tfrac{31}{725760}(5+3\cos4\alpha)\ldots,
\]
\noindent where]
\[
\begin{aligned}
x'-x&=d\cos\alpha\\
y'-y&=d\sin\alpha
\end{aligned}
\]
\noindent [are used].

Now, if
\[
\log\operatorname{tang}(t+G)=\log\operatorname{tang}t+g
\]
\noindent [holds], then
\[
\begin{aligned}
\frac{\mathrm dG}{\mathrm dg}&=\tfrac12\sin2(t+G)\\
\frac{\mathrm d\mathrm dG}{\mathrm dg^2}&=\tfrac14\sin4(t+G)\\
\frac{\mathrm d^3G}{\mathrm dg^3}&=\tfrac14\sin6(t+G)-\tfrac14\sin2(t+G)
\end{aligned}
\]
\centerline{etc.,}
\medskip
\noindent [hence]
\[
\begin{aligned}
G&=\tfrac12g\sin2t+\tfrac18gg\sin4t+\tfrac1{24}g^3(\sin6t-\sin2t)\ldots\\
 &=\tfrac12g\sin2t(1+\tfrac12g\cos2t+\tfrac16gg\cos4t\ldots).
\end{aligned}
\]
\noindent\textsc{ix.}\hfill 17\hspace*{.13\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 130}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

From this we obtain [when
\[
G=\tfrac12(A+A')-\alpha,\qquad t=\alpha,\qquad
g=-\tfrac1{12}dd-\tfrac7{1440}d^4\cos2\alpha-\ldots
\]
\noindent are substituted:]
\[
\begin{aligned}
\tfrac12(A+A')&=\alpha-\tfrac1{24}dd\sin2\alpha-\tfrac1{2880}d^4\sin4\alpha
 -\tfrac1{181440}d^6\sin6\alpha\ldots\\
 &=\alpha-\tfrac1{12}(x'-x)(y'-y)
 -\tfrac1{720}(x'-x)(y'-y)((x'-x)^2-(y'-y)^2)\ldots.
\end{aligned}
\]
From
\[
\operatorname{tang}u=\operatorname{tang}v\frac{\operatorname{tang}iw}{i}
\]
\noindent it follows that
\[
u=vw\{1+\tfrac13(vv-ww)+\tfrac2{45}(3vv-ww)(vv-3ww)\ldots\},
\]
\noindent [hence for \(u=\tfrac12(A-A')\), \(v=\tfrac12(x'-x)\),
\(w=\tfrac12(y'+y)\), we obtain:]
\[
\tfrac12(A-A')=\tfrac14(x'-x)(y'+y)
 +\tfrac1{48}(x'-x)(y'+y)((x'-x)^2-(y'+y)^2)\ldots.
\]
\noindent [If we set]
\[
\begin{aligned}
x'-x&=a\\
y'-y&=b\\
y'+y&=c
\end{aligned}
\]
\noindent [then we also have]
\[
\begin{aligned}
\tfrac12(A+A')&=\alpha-\tfrac1{12}ab-\tfrac1{720}ab(aa-bb)\ldots\\
\tfrac12(A-A')&=\tfrac14ac-\tfrac1{48}ac(cc-aa)\ldots\\
A&=\alpha+\frac{2y+y'}6a-\tfrac1{720}a(15c^3-b^3)+\tfrac1{720}a^3(15c-b)\ldots\\
\mathopen{[}A'&=\alpha-\frac{y+2y'}6a+\tfrac1{720}a(15c^3+b^3)
 -\tfrac1{720}a^3(15c+b)\ldots\mathclose{]}.
\end{aligned}
\]

\begin{center}
[8.]\par\medskip
Reduction of the auxiliary sphere to the plane.
\end{center}
[If we set
\[
e^{\frac12i(x'-x)}=\xi,
\]
\noindent then the equations listed first in Art.\ 7 at the bottom of p.\ 128 give:]
\[
\sin\tfrac12D\,.\,e^{\frac12i(A+A')}
 =\frac{\xi\xi-1}{2i\xi}\cos\tfrac12(Y'+Y)
 +\frac{i(\xi\xi+1)}{2\xi}\sin\tfrac12(Y'-Y)
\]

\par\clearpage
\noindent\null\hfill{\fontsize{8}{10}\selectfont\textbf{MAPPING OF THE SPHERE ONTO THE PLANE BY MERCATOR'S PROJECTION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 131}\par\medskip

\noindent [or, if
\[
Y'=90^\circ-p',\qquad Y=90^\circ-p
\]
\noindent are substituted,]
\[
\begin{aligned}
\sin\tfrac12D\,.\,e^{\frac12i(A+A')}
 &=-\tfrac12i\xi\{\sin\tfrac12(p+p')-\sin\tfrac12(p-p')\}\\
 &\quad+\tfrac12i\xi^{-1}\{\sin\tfrac12(p+p')+\sin\tfrac12(p-p')\}\\
 &=-i\xi\cos\tfrac12p\sin\tfrac12p'+i\xi^{-1}\sin\tfrac12p\cos\tfrac12p'
\end{aligned}
\]
\noindent [or, since]
\[
e^y=\operatorname{cotang}\tfrac12p,
\]
\[
\begin{aligned}
\sin\tfrac12D\,.\,e^{\frac12i(A+A')}
 &=\frac{-i\xi}{\surd\{(1+e^{2y'})(1+e^{-2y})\}}
 +\frac{i\xi^{-1}}{\surd\{(1+e^{-2y'})(1+e^{2y})\}}\\
 &=\frac{-i\xi\,.\,e^{\frac12(y-y')}+i\xi^{-1}\,.\,e^{\frac12(y'-y)}}
 {\surd\{(e^y+e^{-y})(e^{y'}+e^{-y'})\}}\\
 &=\frac{-ie^{\frac12(y-y')+\frac12i(x'-x)}
 +ie^{-\{\frac12(y-y')+\frac12i(x'-x)\}}}{\surd\{(e^y+e^{-y})(e^{y'}+e^{-y'})\}}\\
 &=\frac{2\sin\{\tfrac12(x'-x)+\tfrac12i(y'-y)\}}
 {\surd\{(e^y+e^{-y})(e^{y'}+e^{-y'})\}}.
\end{aligned}
\]
\noindent [Likewise]
\[
\begin{aligned}
\cos\tfrac12D\,.\,e^{\frac12i(A-A')}
 &=\frac{\xi\xi+1}{2\xi}\cos\tfrac12(Y'-Y)
 +\frac{\xi\xi-1}{2\xi}\sin\tfrac12(Y'+Y)\\
 &=\frac{\xi\xi+1}{2\xi}\cos\tfrac12(p-p')
 +\frac{\xi\xi-1}{2\xi}\cos\tfrac12(p+p')\\
 &=\xi\cos\tfrac12p\cos\tfrac12p'
 +\xi^{-1}\sin\tfrac12p\sin\tfrac12p'\\
 &=\frac{\xi}{\surd\{(1+e^{-2y})(1+e^{-2y'})\}}
 +\frac{\xi^{-1}}{\surd\{(1+e^{2y})(1+e^{2y'})\}}\\
 &=\frac{\xi e^{\frac12(y+y')}+\xi^{-1}e^{-\frac12(y+y')}}
 {\surd\{(e^y+e^{-y})(e^{y'}+e^{-y'})\}}\\
 &=\frac{e^{\frac12(y+y')+\frac12i(x'-x)}
 +e^{-\{\frac12(y+y')+\frac12i(x'-x)\}}}{\surd\{(e^y+e^{-y})(e^{y'}+e^{-y'})\}}\\
 &=\frac{2\cos i\{\tfrac12(y+y')+\tfrac12i(x'-x)\}}
 {\surd\{(e^y+e^{-y})(e^{y'}+e^{-y'})\}}.
\end{aligned}
\]
\noindent [For one case, set]
\[
\begin{aligned}
x'-x&=\delta\cos\alpha\\
y'-y&=\delta\sin\alpha,
\end{aligned}
\]
\noindent\hfill \(17^{*}\)\hspace*{.13\linewidth}\par
\endgroup

\begingroup
\clearpage
\noindent132\hfill{\small\textsc{Posthumous Papers.\quad Mapping of the Sphere onto the Plane, etc.}}\hfill\mbox{}\par\medskip
\begingroup\small
[for the other case]
\[
\begin{aligned}
x'-x&=\varepsilon\sin\beta\\
y'+y&=\varepsilon\cos\beta,
\end{aligned}
\]
[then, since $\tfrac12(e^y+e^{-y})=\cos iy=\sec Y$, we obtain:]
\[
\begin{aligned}
\sin\tfrac12D.e^{\frac12i(A+A')}&=\frac{\sin\{\frac12\delta(\cos\alpha+i\sin\alpha)\}}{\sqrt{(\sec Y\sec Y')}}\\[5pt]
\cos\tfrac12D.e^{\frac12i(A-A')}&=\frac{\cos\{\frac12i\varepsilon(\cos\beta+i\sin\beta)\}}{\sqrt{(\sec Y\sec Y')}}.
\end{aligned}
\]
[Now]
\[
\begin{aligned}
\log\sin u&=\log u-\tfrac16uu-\tfrac1{180}u^4-\tfrac1{2835}u^6\ldots\\
\log\cos u&=\phantom{\log u}-\tfrac12uu-\tfrac1{12}u^4-\tfrac1{45}u^6\ldots,
\end{aligned}
\]
[hence, taking $u=\tfrac12\delta e^{i\alpha}$ and $\tfrac12i\varepsilon e^{i\beta}$, respectively, we obtain:]
\[
\begin{aligned}
\tfrac12(A+A')&=\alpha-\tfrac1{24}\delta\delta\sin2\alpha-\tfrac1{2880}\delta^4\sin4\alpha-\tfrac1{181440}\delta^6\sin6\alpha\ldots\\
\tfrac12(A-A')&=\phantom{\alpha-}\tfrac18\varepsilon\varepsilon\sin2\beta-\tfrac1{192}\varepsilon^4\sin4\beta+\tfrac1{2880}\varepsilon^6\sin6\beta\ldots,
\end{aligned}
\]
\[
\begin{aligned}
\log\sin\tfrac12D&=\log\tfrac12\delta-\tfrac1{24}\delta\delta\cos2\alpha-\tfrac1{2880}\delta^4\cos4\alpha-[\tfrac1{181440}\delta^6\cos6\alpha]\ldots\\
&\hspace{6em}-\tfrac12\log(\sec Y\sec Y')\\
\log\cos\tfrac12D&=\hspace{4em}\tfrac18\varepsilon\varepsilon\cos2\beta-\tfrac1{192}\varepsilon^4\cos4\beta+[\tfrac1{2880}\varepsilon^6\cos6\beta]\ldots\\
&\hspace{6em}-\tfrac12\log(\sec Y\sec Y').
\end{aligned}
\]
\begin{center}\rule{.18\textwidth}{.4pt}\par\medskip\textsc{Remarks.}\end{center}
\begingroup\footnotesize
[1] is taken from a notebook, as already mentioned on p.~115. Note [2] comes from another notebook. The formulas for $R$ and $\dfrac{\partial R}{\partial y}$ have been corrected. In \textsc{Gauss} they read:
\[
R=\tfrac12yy\operatorname{tang}\left(P-\frac xr\right)-\left(\tfrac14\operatorname{tang}\left(P-\frac xr\right)^2+\tfrac5{24}\right)y^4-\text{etc.}
\]
\[
\frac{\partial R}{\partial y}=\frac{\sin(P-x).(y+\tfrac16y^3+\tfrac1{120}y^5\ldots)}{\sqrt{(\cos(P-x)^2+2yy+\tfrac23y^4+\tfrac4{45}y^6\ldots)}}.
\]
Table [3] and notes [4], [5], [6], and [8] are taken from various loose leaves, where they appear among numerical calculations from the early 1820s. Note [7] was compiled from entries in two notebooks and a loose slip of paper. The two formulas for $\tfrac12(A+A')$ at the top of p.~130 have been changed. In the original they read:
\[
\begin{aligned}
\tfrac12(A+A')&=\alpha-\tfrac1{24}dd\sin2\alpha-\tfrac1{1440}d^4\sin4\alpha-\tfrac1{45360}.\tfrac1{64}d^6(2387\sin2\alpha+1039\sin6\alpha)\\
&=\alpha-\tfrac1{12}(x'-x)(y'-y)-\tfrac1{360}(x'-x)(y'-y)((x'-x)^2-(y'-y)^2).
\end{aligned}
\]
\hfill\textsc{Krüger, Börsch.}\par
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}
\par\endgroup\par\endgroup
\clearpage
\begin{center}
{\large STEREOGRAPHIC REPRESENTATION OF THE SPHEROID\\{}[IN THE PLANE].}
\end{center}
\vspace{12mm}
\begin{center}
\begin{tabular}{@{}l@{ }l@{}}
$a\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .$&Semimajor axis\\[3pt]
$\varepsilon\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .$&Eccentricity\\[3pt]
$90^\circ-W\, .\, .\, .\, .\, .$&Latitude of the first central point\\[3pt]
$90^\circ-w\, .\, .\, .\, .\, .$&Latitude of an arbitrary location\\[3pt]
$\lambda\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .$&its west longitude\\[3pt]
$x+iy=t\, .\, .\, .$&[plane] coordinates of that location
\end{tabular}
\end{center}
\[
\left(\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w}\right)^{\frac12\varepsilon}=\mathrm f(w),\qquad
\frac{2a}{\sqrt{(1-\varepsilon\varepsilon\cos w^2)}}=\mathrm F(w).
\]
\[
\begin{aligned}
\operatorname{tang}\tfrac12w&=b\\
\operatorname{tang}\tfrac12W&=B\\
\frac{e^{i\lambda}\mathrm f(w)}{\mathrm f(W)}&=h
\end{aligned}
\]
\[
\begin{array}{r@{\qquad}l}
1)&\displaystyle t=\frac{bh-B}{1+bhB}.\mathrm F(W).
\end{array}
\]
$x'+iy'=t'$ coordinates of the same location relative to the second central point;

$b^0$, $h^0$ have the same meaning as before, now relative to the second central point $[(90^\circ-w^0,\lambda^0)$, so $b^0=\operatorname{tang}\tfrac12w^0$, $h^0=\dfrac{e^{i\lambda^0}\mathrm f(w^0)}{\mathrm f(W)}]$.
\[
\begin{array}{r@{\quad}l}
2)&\displaystyle t'=\GaussSquareBracketPair{\mathrm F(w^0)\frac{\dfrac{bh}{h^0}-b^0}{1+\dfrac{bhb^0}{h^0}}=}
\mathrm F(w^0)\frac{1+b^0Bh^0}{b^0-Bh^0}.
\frac{t-\dfrac{b^0h^0-B}{1+b^0Bh^0}\mathrm F(W)}{t+\dfrac{h^0+b^0B}{b^0-Bh^0}\mathrm F(W)}.
\end{array}
\]
Scale factor:
\[
\sqrt{\frac{1-\varepsilon\varepsilon\cos w^2}{1-\varepsilon\varepsilon\cos W^2}}.
\frac{1+\dfrac{xx+yy}{(\mathrm F(W))^2}}{\cos\tfrac12w^2.\dfrac{\mathrm F(W)}{\mathrm f(w)}+\sin\tfrac12w^2.\dfrac{\mathrm F(w)}{\mathrm f(W)}}.
\]
\clearpage
\noindent134\hfill{\footnotesize\textsc{Posthumous Papers.\quad Stereographic Representation of the Spheroid in the Plane.}}\par\medskip
N.B. If the aim is ultimately to represent the spheroid stereographically in the plane, there is no need to map it onto the sphere by the method on p.~22, which gives
\[
x=A\operatorname{tang}\tfrac12(W-U)
\]
and has the inconvenience that no general table for $U$ can be used. The method on p.~21 suffices and gives $x$ in the form
\[
x=A'+B'\operatorname{tang}\tfrac12(W^*-U).
\]
Here the general table for $U$ can then be used.
\begin{center}\rule{.18\textwidth}{.4pt}\par\bigskip\textsc{Remarks.}\end{center}
\begingroup\small
The page numbers given above (21 and 22) refer to “Allgemeine Auflösung der Aufgabe: Die Theile einer gegebenen Fläche etc.”, which appeared in 1825 in issue 3 of the “Astronomische Abhandlungen”, edited by H.~C.~\textsc{Schumacher}. The reference is to Art.~13 of that work, Vol.~IV, p.~207 and following. The note above, taken from a single leaf, follows on from Art.~12, Vol.~IV, p.~206. According to the note, the conformal representation of the surface of the spheroid in the plane is given by the equation
\[
x+iy=\mathrm f\left(\lambda+i\log\left\{\operatorname{cotang}\tfrac12w\left(\frac{1-\varepsilon\cos w}{1+\varepsilon\cos w}\right)^{\frac12\varepsilon}\right\}\right)=\mathrm f(v)
\]
For the stereographic projection, however, one must set
\[
\mathrm f(v)=k\operatorname{tang}(\operatorname{arc\,tang}e^{iv}-\tfrac12W)=k\frac{e^{iv}-\operatorname{tang}\tfrac12W}{1+e^{iv}\operatorname{tang}\tfrac12W}
\]
where $90^\circ-W$ denotes the latitude of the point diametrically opposite the viewpoint, which is the origin of the coordinates. For the sphere (see note [3] on p.~121), if $2q$ and $2p$ are the complements of the latitudes of the central point and of an arbitrary point, the result is
\[
x+iy=k\frac{e^{iv}-\operatorname{tang}q}{1+e^{iv}\operatorname{tang}q},\qquad e^{iv}=e^{i\lambda}\operatorname{tang}p.
\]
\hfill\textsc{Krüger, Börsch.}\par
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}
\par\endgroup
\clearpage
\null\vfill
\begin{center}
{\LARGE CONFORMAL MAPPING\\[8pt]OF THE SPHEROID\\[8pt]ONTO THE CONICAL SURFACE.}
\end{center}
\vfill\null
\clearpage
\null
\clearpage
\begin{center}
{\LARGE\textls[180]{POSTHUMOUS PAPERS.}}\par\vspace{13mm}
{\large [CONFORMAL MAPPING OF THE SPHEROID\\ONTO THE CONICAL SURFACE.]}
\end{center}
On the second method of representing the spheroid, with reference to a parallel of latitude.
\begin{center}
\begin{tabular}{@{}l@{ }p{.72\textwidth}@{}}
$P\, .\, .\, .\, .$&latitude of the principal parallel\\[3pt]
$m\, .\, .\, .\, .$&scale factor\\[3pt]
$\lambda\, .\, .\, .\, .\, .$&longitude of an arbitrary point\\[3pt]
$\varphi\, .\, .\, .\, .$&its latitude\\[3pt]
$x,y\, .\, .$&coordinates of its representation in the plane [after developing the conical surface onto the plane]\\
&\hspace{3em}$x=r\cos\Theta$, $y=r\sin\Theta$\\[3pt]
$R\, .\, .\, .\, .$&value of $r$ for $\varphi=P$
\end{tabular}
\end{center}
\[
\begin{aligned}
\mu&=\sin P\\
e\sin\varphi&=\sin u\\
e\sin P&=\sin U.
\end{aligned}
\]
\[
\begin{aligned}
\Theta&=\mu\lambda\\[4pt]
R&=\frac{a\cos P}{\mu\sqrt{(1-ee\sin P^2)}}=\frac{a\cos P}{\mu\cos U}=\frac{a}{\cos U\operatorname{tang}P}\\[5pt]
\frac rm&=\frac{a\cos\varphi}{\mu\sqrt{(1-ee\sin\varphi^2)}}=\frac{a\cos\varphi}{\mu\cos u}\\[5pt]
\frac{\mathrm dr}{r}&=-\frac{\mu(1-ee)\mathrm d\varphi}{(1-ee\sin\varphi^2)\cos\varphi}\\[5pt]
\frac{\mathrm dm}{m}&=\frac{\sin\varphi-\mu}{\cos\varphi}.\frac{1-ee}{1-ee\sin\varphi^2}\mathrm d\varphi=\frac{\mathrm dr}{r}\left(1-\frac{\sin\varphi}{\mu}\right)\\[5pt]
k&=\frac{a\operatorname{tang}(45^\circ+\frac12P)^\mu}{\cos U\operatorname{tang}(45^\circ+\frac12U)^{\mu e}\operatorname{tang}P}
\end{aligned}
\]
\vfill\noindent{\footnotesize IX.}\hfill18\hspace*{2cm}\par
\clearpage
\noindent138\hfill\textsc{Posthumous Papers.}\hfill\mbox{}\par\medskip
\[
\begin{aligned}
r&=k\operatorname{tang}(45^\circ-\tfrac12\varphi)^\mu.\left(\frac{1+e\sin\varphi}{1-e\sin\varphi}\right)^{\frac12\mu e}\\
&=k\operatorname{tang}(45^\circ-\tfrac12\varphi)^\mu.\operatorname{tang}(45^\circ+\tfrac12u)^{\mu e}.
\end{aligned}
\]
If $\zeta$ is the azimuth of an element of a geodesic relative to the first meridian, then
\[
\mathrm d\zeta=\left(1-\frac{\sin\varphi}{\mu}\right)\mathrm d\Theta=6q\,\mathrm d\Theta.
\]
If $q^0$, $q'$ are the values of $q$ at the endpoints of a straight line in the plane with azimuth $=Z$, and $\zeta^0$ and $\zeta'$ are the azimuths of the geodesic at the same endpoints, [and if] $\Theta^0$, $\Theta'$ are the [corresponding] values of $\Theta$, then
\[
Z=\zeta^0+(2q^0+q')(\Theta'-\Theta^0)=180^\circ+\zeta'+(q^0+2q')(\Theta^0-\Theta').
\]
For $6q$, upon setting
\[
\log\operatorname{hyp}\frac rR=\rho\quad\text{and}\quad r=R(1+\delta)
\]
we have the following series:
\begingroup\footnotesize
\[
\begin{aligned}
{[}6q={]}&\frac{(1-ee\mu\mu)(1-\mu\mu)}{(1-ee)\mu\mu}\rho+\frac{(1+ee-2ee\mu\mu)(1-ee\mu\mu)(1-\mu\mu)}{(1-ee)^2\mu\mu}\rho\rho\\
&-\frac{(1+ee-3(1+4ee+e^4)\mu\mu+15ee(1+ee)\mu^4-14e^4\mu^6)(1-ee\mu\mu)(1-\mu\mu)}{3(1-ee)^3\mu^4}\rho^3\ldots\\[5pt]
=&\frac{(1-ee\mu\mu)(1-\mu\mu)}{(1-ee)\mu\mu}\delta+\frac{(1+3ee-4ee\mu\mu)(1-ee\mu\mu)(1-\mu\mu)}{2(1-ee)^2\mu\mu}\delta\delta\qquad\qquad .\\
&-\frac{(1+ee-(1+10ee+7e^4)\mu\mu+(9ee+21e^4)\mu^4-14e^4\mu^6)(1-ee\mu\mu)(1-\mu\mu)}{3(1-ee)^3\mu^4}\delta^3\ldots.
\end{aligned}
\]
\par\endgroup
It is most convenient to set $q=\alpha(r-R)\sqrt r$ (or, probably just as conveniently, $q=\alpha'r\log\frac rR$) and $\log m=\dfrac{\beta(r-R)^2}{\sqrt[3]r}$, and to give the logarithms of $\alpha$ [and $\beta$] in a table.

For a flattening $=\dfrac1{302{,}78}$, that is, a ratio of the axes $=\dfrac{301{,}78}{302{,}78}$, we obtain [cf. p.~69]
\[
\begin{aligned}
\log ee&=7{,}819\,1850\,399\\
\log\sqrt{(1-ee)}&=9{,}998\,5632\,696\\
\log a&=6{,}804\,5975\,970.
\end{aligned}
\]
[The two tables that follow were computed with these values and for $P$ (Göttingen) $=51^\circ31'48''{,}7$.]
\clearpage
\noindent\mbox{}\hfill{\small\textsc{Conformal Mapping of the Spheroid onto the Conical Surface.}}\hfill139\par\bigskip
\begin{center}
\begingroup\fontsize{6.7}{8.4}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{|r|r|r|r|r|r|r|r|}
\hline
$\varphi$&\shortstack{$\log m$\\(units of\\the 7th\\dec. place)}&$\log r$&\raisebox{0pt}[\dimexpr\height+2pt\relax]{\shortstack{$\log\dfrac1{\sqrt{(1-ee\sin\varphi^2)}}$\\(units of the\\7th dec. place)}}&\shortstack{$r$\\\\(metres)}&$6q=1-\dfrac{\sin\varphi}{\sin P}$&$\log\alpha$&$\log\beta$\\\hline\hline
&&&&&&$-20$&$-20$\\[-3pt]
$47^\circ58'20''$&$8149.362$&$6{,}738\,2224.191$&$7915.864$&$547\,2961{,}838$&$0{,}051\,2376.087$&$8{,}964\,7419$&$7{,}962\,0287$\\
$48\ 25\ 0$&$6258.626$&$6{,}734\,2772.859$&$8026.658$&$542\,3470{,}546$&$0{,}044\,6331.717$&$8{,}964\,7802$&$7{,}962\,0627$\\
$48\ 51\ 40$&$4612.904$&$6{,}730\,2973.085$&$8137.252$&$537\,3993{,}625$&$0{,}038\,0862.194$&$8{,}964\,8096$&$7{,}962\,0902$\\
$49\ 18\ 20$&$3214.161$&$6{,}726\,2816.265$&$8247.620$&$532\,4534{,}268$&$0{,}031\,5971.467$&$8{,}964\,8304$&$7{,}962\,1111$\\
$49\ 45\ 0$&$2064.452$&$6{,}722\,2293.517$&$8357.734$&$527\,5083{,}660$&$0{,}025\,1663.435$&$8{,}964\,8430$&$7{,}962\,1257$\\
$50\ 11\ 40$&$1165.907$&$6{,}718\,1395.670$&$8467.569$&$522\,5640{,}957$&$0{,}018\,7941.974$&$8{,}964\,8476$&$7{,}962\,1336$\\
$50\ 38\ 20$&$520.757$&$6{,}714\,0113.250$&$8577.096$&$517\,6203{,}297$&$0{,}012\,4810.908$&$8{,}964\,8441$&$7{,}962\,1351$\\
$51\ 5\ 0$&$131.317$&$6{,}709\,8436\ 473$&$8686.291$&$512\,6767{,}793$&$0{,}006\,2274.051$&$8{,}964\,8333$&$7{,}962\,1302$\\
$51\ 31\ 40$&$0.004$&$6{,}705\,6355.223$&$8795.127$&$507\,7331{,}533$&$\underline{0{,}000\,0335.151}$&$8{,}964\,8152$&$7{,}962\,1188$\\
$51\ 58\ 20$&$129.337$&$6{,}701\,3859.037$&$8903.578$&$502\,7891{,}575$&$0{,}006\,1002.053$&$8{,}964\,7900$&$7{,}962\,1007$\\
$52\ 25\ 0$&$521.942$&$6{,}697\,0937.094$&$9011.617$&$497\,8444{,}952$&$0{,}012\,1733.878$&$8{,}964\,7581$&$7{,}962\,0761$\\
$52\ 51\ 40$&$1180\ 553$&$6{,}692\,7578.194$&$9119.218$&$492\,8988{,}664$&$0{,}018\,1856.670$&$8{,}964\,7202$&$7{,}962\,0460$\\
$53\ 18\ 20$&$2108.021$&$6{,}688\,3770.740$&$9226.356$&$487\,9519{,}681$&$0{,}024\,1366.806$&$8{,}964\,6761$&$7{,}962\,0107$\\
$53\ 45\ 0$&$3307.317$&$6{,}683\,9502.712$&$9333.004$&$483\,0034{,}926$&$0{,}030\,0260.713$&$8{,}964\,6263$&$7{,}961\,9676$\\
$54\ 11\ 40$&$4781.541$&$6{,}679\,4761.666$&$9439.136$&$478\,0531{,}307$&$0{,}035\,8534.839$&$8{,}964\,5713$&$7{,}961\,9186$\\
$54\ 38\ 20$&$6533.927$&$6{,}674\,9534.689$&$9544.727$&$473\,1005{,}674$&$0{,}041\,6155.684$&$8{,}964\,5115$&$7{,}961\,8636$\\
$55\ 5\ 0$&$8567.844$&$6{,}670\,3808.390$&$9649.754$&$468\,1454{,}848$&$0{,}047\,3209.773$&$8{,}964\,4470$&$7{,}961\,8019$\\[8pt]
$51\ 31\ 48{,}7$&$0$&$6{,}705\,6125.281$&$8795.718$&$507\,7062{,}715$&$0$&$8{,}964\,8150$&$7{,}962\,1184$\\
\end{tabular}\par\endgroup
\end{center}
\noindent\makebox[0pt][r]{.\hspace{2.5em}}[In the column for $6q$ the values below the line are negative.]
\vspace{12mm}
\begin{center}
\begingroup\fontsize{6.7}{8.4}\selectfont\setlength{\tabcolsep}{1.6pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{|r|r|r||r|r|r||r|r|r||r|r|r|}
\hline
$\log r$&$\log\alpha$&$\log\beta$&$\log r$&$\log\alpha$&$\log\beta$&$\log r$&$\log\alpha$&$\log\beta$&$\log r$&$\log\alpha$&$\log\beta$\\\hline\hline
&$-20$&$-20$&&$-20$&$-20$&&$-20$&$-20$&&$-20$&$-20$\\[-3pt]
$6{,}670$&$8{,}964\,4414$&$7{,}961\,7965$&$6{,}687$&$8{,}964\,6612$&$7{,}961\,9980$&$6{,}704$&$8{,}964\,8063$&$7{,}962\,1126$&$6{,}721$&$8{,}964\,8449$&$7{,}962\,1288$\\
$6{,}671$&$559$&$7{,}961\,8106$&$6{,}688$&$721$&$7{,}962\,0073$&$6{,}705$&$119$&$165$&$6{,}722$&$434$&$263$\\
$6{,}672$&$702$&$244$&$6{,}689$&$827$&$161$&$6{,}706$&$170$&$200$&$6{,}723$&$413$&$235$\\
$6{,}673$&$844$&$381$&$6{,}690$&$8{,}964\,6930$&$245$&$6{,}707$&$219$&$232$&$6{,}724$&$386$&$201$\\
$6{,}674$&$8{,}964\,4984$&$514$&$6{,}691$&$8{,}964\,7031$&$326$&$6{,}708$&$263$&$260$&$6{,}725$&$354$&$164$\\
$6{,}675$&$8{,}964\,5121$&$642$&$6{,}692$&$130$&$404$&$6{,}709$&$303$&$284$&$6{,}726$&$316$&$123$\\
$6{,}676$&$257$&$769$&$6{,}693$&$225$&$478$&$6{,}710$&$338$&$305$&$6{,}727$&$273$&$079$\\
$6{,}677$&$391$&$7{,}961\,8892$&$6{,}694$&$316$&$552$&$6{,}711$&$370$&$321$&$6{,}728$&$226$&$7{,}962\,1030$\\
$6{,}678$&$522$&$7{,}961\,9012$&$6{,}695$&$405$&$622$&$6{,}712$&$399$&$336$&$6{,}729$&$173$&$7{,}962\,0977$\\
$6{,}679$&$652$&$131$&$6{,}696$&$491$&$690$&$6{,}713$&$423$&$345$&$6{,}730$&$114$&$920$\\
$6{,}680$&$780$&$246$&$6{,}697$&$573$&$755$&$6{,}714$&$441$&$351$&$6{,}731$&$8{,}964\,8051$&$\raisebox{-.3ex}{.}\;860$\\
$6{,}681$&$8{,}964\,5905$&$359$&$6{,}698$&$653$&$818$&$6{,}715$&$454$&$353$&$6{,}732$&$8{,}964\,7981$&$795$\\
$6{,}682$&$8{,}964\,6028$&$469$&$6{,}699$&$729$&$877$&$6{,}716$&$463$&$351$&$6{,}733$&$906$&$725$\\
$6{,}683$&$150$&$576$&$6{,}700$&$803$&$934$&$6{,}717$&$465$&$346$&$6{,}734$&$826$&$649$\\
$6{,}684$&$269$&$681$&$6{,}701$&$874$&$7{,}962\,0987$&$6{,}718$&$466$&$337$&$6{,}735$&$739$&$567$\\
$6{,}685$&$386$&$784$&$6{,}702$&$8{,}964\,7941$&$7{,}962\,1037$&$6{,}719$&$464$&$325$&$6{,}736$&$647$&$478$\\
$6{,}686$&$500$&$884$&$6{,}703$&$8{,}964\,8004$&$083$&$6{,}720$&$458$&$309$&$6{,}737$&$547$&$382$\\
$6{,}687$&$8{,}964\,6612$&$7{,}961\,9980$&$6{,}704$&$8{,}964\,8063$&$7{,}962\,1126$&$6{,}721$&$8{,}964\,8449$&$7{,}962\,1288$&$6{,}738$&$8{,}964\,7442$&$7{,}962\,0280$\\
\end{tabular}\par\endgroup
\end{center}
\vfill\hfill$18^*$\hspace*{2cm}\par
\clearpage
\noindent140\hfill{\footnotesize\textsc{Remarks.\quad Conformal Mapping of the Spheroid onto the Conical Surface.}}\par\bigskip
\begin{center}\textsc{Remarks.}\end{center}
\begingroup\small
The foregoing entry, taken from a notebook together with the two tables, probably dates from 1823 or 1824.

In the two formulas for $6q$, the expressions for the terms of third order have been changed. In \textsc{Gauss} they read
\begingroup\footnotesize
\[
-\frac{(1+ee-3(1+4ee+e^4)\mu\mu+15(1+ee)(1+ee)\mu^4-14e^4\mu^6)(1-ee\mu\mu)(1-\mu\mu)}{3(1-ee)^3\mu^4}\rho^3\qquad .
\]
\par\endgroup
and
\begingroup\footnotesize
\[
-\frac{(1+ee-(1+6ee+7e^4)\mu\mu+(9ee+21e^4)\mu^4-14e^4\mu^6)(1-ee\mu\mu)(1-\mu\mu)}{3(1-ee)^3\mu^4}\delta^3.
\]
\par\endgroup
In the first table, the headings for the individual columns have been added.

For the geodesic,
\[
\frac{\cos\varphi\sin A}{\sqrt{(1-ee\sin\varphi^2)}}=\text{const};\qquad(A=\text{azimuth})
\]
and therefore, by
\[
\frac rm=\frac{a\cos\varphi}{\mu\sqrt{(1-ee\sin\varphi^2)}},
\]
\[
\frac rm\sin A=\text{const.}
\]
Differentiating this equation gives:
\[
\operatorname{cotang}A.\mathrm dA=\frac{\mathrm dm}{m}-\frac{\mathrm dr}{r}=-\frac{\sin\varphi}{\mu}.\frac{\mathrm dr}{r}
\]
or, since $\operatorname{cotang}A=\dfrac{\mathrm dr}{r\,\mathrm d\Theta}$ and $A=\zeta-\Theta$:
\[
\mathrm d\zeta=\left(1-\frac{\sin\varphi}{\mu}\right)\mathrm d\Theta.
\]
Following Vol.~IV, p.~278, the azimuth reduction $\zeta^0-Z$ is obtained from the equation
\[
\zeta^0-Z=(\tfrac13l^0+\tfrac16l')s\ldots,
\]
where $l^0$ and $l'$ are the values of $l=-\dfrac{\mathrm dm}{m\,\mathrm dr}\sin\zeta=-\dfrac{6q}{r}\sin\zeta$ at the endpoints. If we take for $\dfrac{\sin\zeta}{r}$ a mean value $=\dfrac{\Theta'-\Theta^0}{s}$, we obtain:
\[
\zeta^0-Z=-(2q^0+q')(\Theta'-\Theta^0).
\]
\hfill\textsc{Krüger, Börsch.}\par
\par\endgroup
\vfill\begin{center}\rule{.24\textwidth}{.4pt}\end{center}
\clearpage
\null\vfill
\begin{center}
{\LARGE CONFORMAL MAPPING\\[8pt]OF THE SPHEROID IN THE PLANE.}\par\bigskip
{\Large (PROJECTION METHOD\\OF THE HANOVERIAN LAND SURVEY.)}
\end{center}
\vfill\null
\endgroup

\par\clearpage\null\thispagestyle{empty}\clearpage
\begin{center}
{\Large\textbf{POSTHUMOUS PAPERS.}}\par\medskip
{\large\textbf{[CONFORMAL MAPPING OF THE SPHEROID\\IN THE PLANE.]}}\par\smallskip
\rule{18mm}{.4pt}\par\medskip
[1.]\par\smallskip
[Calculation of geographic latitude and longitude from plane rectangular coordinates.]
\end{center}
[In the conformal mapping of the surface of the spheroid onto the plane, one meridian, the principal meridian, is represented by a straight line, the \(x\)-axis. Every segment of the abscissa axis is equal in length to the portion of the principal meridian of which it is the image.

Let \(a\) be the semimajor axis and \(e\) the eccentricity of the meridian ellipse. Let a point on the surface of the ellipsoid with latitude \(\Phi\) and longitude \(\lambda\) correspond to the rectangular coordinates \(x,y\) in the plane. Let the intersection of the parallel at latitude \(\Phi\) with the principal meridian have abscissa \(\xi\), and let the endpoint of the abscissa \(x\) have latitude \(\varphi\). Thus \(\xi\) and \(x\) are also the corresponding meridian arcs measured from the equator.]

Let a line element be
\[=\sqrt{\{\mathrm d\Phi^2+(\Theta(\Phi))^2\mathrm d\lambda^2\}};\]
\noindent and set
\[\int\frac{\mathrm d\Phi}{\Theta(\Phi)}=\mathrm f(\xi),\]

\par\clearpage
\noindent144\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\noindent then
\[\mathrm f(x+iy)=\mathrm f(\xi)+i\lambda=\mathrm F(\Phi)+i\lambda.\]
[For the spheroid,
\[
\begin{aligned}
\mathrm ds^2&=\frac{aa(1-ee)^2}{(1-ee\sin\Phi^2)^3}\mathrm d\Phi^2+\frac{aa\cos\Phi^2}{1-ee\sin\Phi^2}\mathrm d\lambda^2\\
&=\frac{aa(1-ee)^2}{(1-ee\sin\Phi^2)^3}\GaussOldenburgBracePair{\mathrm d\Phi^2+\left(\frac{(1-ee\sin\Phi^2)\cos\Phi}{1-ee}\right)^2\mathrm d\lambda^2}.
\end{aligned}
\]
Expanding \(\mathrm f(x+iy)\) in powers of \(iy\) gives:
\[
\begin{aligned}
\mathrm f(\xi)=\mathrm F(\Phi)&=\mathrm f(x)-\tfrac12yy\mathrm f''(x)+\tfrac1{24}y^4\mathrm f^{\mathrm{IV}}(x)-\ldots\\
\lambda&=y\mathrm f'(x)-\tfrac16y^3\mathrm f'''(x)+\tfrac1{120}y^5\mathrm f^{\mathrm V}(x)-\ldots.
\end{aligned}
\]
For \(y=0\), we have \(\Phi=\varphi\), so]
\[\mathrm F(\varphi)=\mathrm f(x).\]
[Since \(\dfrac1{\Theta(\varphi)}=\mathrm F'(\varphi)\), we have]
\[\mathrm F'(\varphi)=\frac{1-ee}{(1-ee\sin\varphi^2)\cos\varphi}.\]
[\(x\) increases with \(\varphi\), so]
\[\mathrm dx=\frac{a(1-ee)\mathrm d\varphi}{(1-ee\sin\varphi^2)^{\frac32}},\]
\noindent[hence]
\[\mathrm f'(x)=\frac{(1-ee\sin\varphi^2)^{\frac12}}{a\cos\varphi},\]
\noindent[and further]
\[
\begin{aligned}
\mathrm f''(x)&=\frac{(1-ee\sin\varphi^2)\sin\varphi}{aa\cos\varphi^2}\\
\mathrm f'''(x)&=\frac{(1-ee\sin\varphi^2)^{\frac32}}{a^3(1-ee)\cos\varphi^3}\{1+(1-3ee)\sin\varphi^2+ee\sin\varphi^4\}\\
&\left[=\frac{(1-ee\sin\varphi^2)^{\frac32}}{a^3(1-ee)\cos\varphi^3}\{(1-ee)(2-\cos\varphi^2)+ee\cos\varphi^4\}\right]\\
\mathrm f^{\mathrm{IV}}(x)&=\frac{(1-ee\sin\varphi^2)^2\sin\varphi}{a^4(1-ee)^2\cos\varphi^4}\{5-9ee+(1-4ee+15e^4)\sin\varphi^2\\
&\hspace{32mm}+(ee-13e^4)\sin\varphi^4+4e^4\sin\varphi^6\}\\
&\left[=\frac{(1-ee\sin\varphi^2)^2\sin\varphi}{a^4(1-ee)^2\cos\varphi^4}\{(1-ee)^2(6-\cos\varphi^2)+ee(1-ee)\cos\varphi^4-4e^4\cos\varphi^6\}\right]
\end{aligned}
\]
{\centering etc.\par}
[The rule for differentiation is as follows.]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill145\par\medskip
Set
\[\frac{\sqrt{(1-ee\sin\varphi^2)}}{a\cos\varphi}=t,\qquad[\sin\varphi=s]\]
\noindent and
\[\mathrm f^n(x)=t^nu,\]
\noindent then
\[\mathrm f^{n+1}(x)=t^{n+1}\left\{nus+\frac{\partial u}{\partial s}.\frac{(1-ss)(1-eess)}{1-ee}\right\}\]
\noindent or, if powers of \(ee\) are neglected,
\[\mathrm f^{n+1}(x)=t^{n+1}\left\{nus+\frac{\partial u}{\partial s}(1-ss)(1+ee(1-ss))\right\}.\]
This gives
\[
\begin{array}{c|c}
n&u\\\hline
1&1\\2&s\\3&1+ss+ee(1-ss)^2\\4&5s+s^3+ee(1-ss)^2s
\end{array}
\]
[Substituting the values of \(\mathrm f'(x)\) and \(\mathrm f'''(x)\) into the equation for \(\lambda\) gives:]
\[
\lambda=\frac{(1-ee\sin\varphi^2)^{\frac12}}{a\cos\varphi}y-\frac{(1-ee\sin\varphi^2)^{\frac32}}{6a^3(1-ee)\cos\varphi^3}(2(1-ee)-(1-ee)\cos\varphi^2+ee\cos\varphi^4)y^3\ldots
\]
[If we set]
\[\mathrm F(\Phi)=\mathrm F(\varphi)+\omega,\]
\noindent[where, consequently,
\[\omega=-\tfrac12yy\mathrm f''(x)+\tfrac1{24}y^4\mathrm f^{\mathrm{IV}}(x)\ldots\]
\noindent then]
\[\begin{aligned}\Phi&=\mathrm G\{\mathrm F(\varphi)+\omega\}\\&=\varphi+A\omega+B\omega\omega+C\omega^3+\ldots,\end{aligned}\]
\noindent[where]
\[A=\left[\frac{\mathrm d\varphi}{\mathrm dF}=\right]\frac{(1-ee\sin\varphi^2)\cos\varphi}{1-ee}.\]
[If we set
\[-\mathrm F'(\varphi)=\frac{\partial\omega}{\partial\varphi}\]
\noindent then, however,]
\[
\begin{aligned}
&1+\frac{\partial A}{\partial\varphi}.\omega+\frac{\partial B}{\partial\varphi}.\omega\omega+\frac{\partial C}{\partial\varphi}.\omega^3\ldots\\
&=A\mathrm F'+2B\mathrm F'.\omega+[3C\mathrm F'.\omega\omega+4D\mathrm F'.\omega^3+]\ldots;
\end{aligned}
\]
\noindent{\small IX.\hfill19}\par

\par\clearpage
\noindent146\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\noindent[it follows that]
\[
\begin{array}{cc}
A\mathrm F'=1&2B=AA'\\2B\mathrm F'=A'&3C=AB'\\3C\mathrm F'=B'&4D=AC'\\\text{etc.}&\text{etc.}
\end{array}
\]
\[
\begin{aligned}
A'&=-\frac{\sin\varphi}{1-ee}(1+2ee-3ee\sin\varphi^2)\\
B&=-\frac{1-ee\sin\varphi^2}{2(1-ee)^2}\sin\varphi\cos\varphi(1+2ee-3ee\sin\varphi^2).
\end{aligned}
\]
[In the equation \(\Phi=\varphi+A\omega+B\omega\omega+\ldots\), substituting the value of \(\omega\) first gives
\[\Phi=\varphi-\tfrac12A\mathrm f''(x).yy+\left(\tfrac1{24}A\mathrm f^{\mathrm{IV}}(x)+\tfrac14B(\mathrm f''(x))^2\right)y^4\ldots;\]
\noindent so with the above values of \(A\) and \(B\) and the values of \(\mathrm f''(x)\) and \(\mathrm f^{\mathrm{IV}}(x)\) on p.~144, we obtain:]
\[
\begin{aligned}
\Phi={}&\varphi-\frac{(1-ee\sin\varphi^2)^2\operatorname{tang}\varphi}{2aa(1-ee)}yy\\
&+\frac{(1-ee\sin\varphi^2)^3\sin\varphi}{24a^4(1-ee)^3\cos\varphi^3}\{5-9ee-(2+7ee-21e^4)\sin\varphi^2\\
&\hspace{45mm}+(10ee-22e^4)\sin\varphi^4+4e^4\sin\varphi^6\}y^4\ldots
\end{aligned}
\]
\noindent[or]
\[
\begin{aligned}
\Phi={}&\varphi-\frac{(1-ee\sin\varphi^2)^2\operatorname{tang}\varphi}{2aa(1-ee)}yy\\
&+\frac{(1-ee\sin\varphi^2)^3\sin\varphi}{24a^4(1-ee)^3\cos\varphi^3}\{3(1-ee)^2+(2-11ee)(1-ee)\cos\varphi^2\\
&\hspace{45mm}+10ee(1-ee)\cos\varphi^4-4e^4\cos\varphi^6\}y^4\ldots
\end{aligned}
\]
[If we set \(\Phi=\varphi-z\), then
\[\log\operatorname{hyp}\sin\Phi=\log\operatorname{hyp}\sin\varphi-\frac1{\operatorname{tang}\varphi}z-\tfrac12\frac1{\sin\varphi^2}zz\ldots;\]
\noindent hence:]
\[
\begin{aligned}
\log\operatorname{hyp}\sin\Phi={}&\log\operatorname{hyp}\sin\varphi-\frac{(1-ee\sin\varphi^2)^2}{2aa(1-ee)}yy\\
&+\frac{(1-ee\sin\varphi^2)^3}{12a^4(1-ee)^2}\left\{1-7ee+5ee\cos\varphi^2-\frac{2e^4}{1-ee}\cos\varphi^4\right\}y^4\ldots.
\end{aligned}
\]
{\centering [2.]\par
[Calculation of meridian convergence from plane rectangular coordinates.]\par}
[The meridian convergence \(c\) is the angle that the image of the meridian makes with the line parallel to the \(x\)-axis. Let \(x\) be positive northward. Then:
\[\operatorname{tang}c=-\frac{\mathrm dy}{\mathrm dx}.\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill147\par\medskip
From the equation that represents the meridian of longitude \(\lambda\) in the plane,
\[\lambda=\operatorname{const.}=y\mathrm f'(x)-\tfrac16y^3\mathrm f'''(x)\ldots,\]
\noindent it follows, however, that
\[\frac{\mathrm dy}{\mathrm dx}=-\frac{y\mathrm f''(x)-\tfrac16y^3\mathrm f^{\mathrm{IV}}(x)\ldots}{\mathrm f'(x)-\tfrac12yy\mathrm f'''(x)\ldots},\]
\noindent so that:]
\[
\begin{aligned}
\operatorname{tang}c&=\frac{y\mathrm f''(x)-\tfrac16y^3\mathrm f^{\mathrm{IV}}(x)\ldots}{\mathrm f'(x)-\tfrac12yy\mathrm f'''(x)\ldots}\\
&\left[=y\frac{\mathrm f''(x)}{\mathrm f'(x)}\left\{1-yy\left(\tfrac16\frac{\mathrm f^{\mathrm{IV}}(x)}{\mathrm f''(x)}-\tfrac12\frac{\mathrm f'''(x)}{\mathrm f'(x)}\right)\ldots\right\}. \right.
\end{aligned}
\]
Hence, by p.~144, we have]
\[\operatorname{tang}c=D.\frac{\sqrt{(1-ee\sin\varphi^2)}}a y\operatorname{tang}\varphi,\]
\noindent where
\[
\begin{aligned}
\log\operatorname{hyp}D&=\left(-\tfrac16\frac{\mathrm f^{\mathrm{IV}}(x)}{\mathrm f''(x)}+\tfrac12\frac{\mathrm f'''(x)}{\mathrm f'(x)}\right)yy\ldots\\
&=-\tfrac13yy\frac{(1-ee\sin\varphi^2)^2}{aa(1-ee)^2}(1-3ee+2ee\sin\varphi^2)\ldots
\end{aligned}
\]
\noindent[or approximately]
\[=-\tfrac13\frac{yy}{aa}(1-ee).\]
[We also have:]
\[c=y\frac{\mathrm f''(x)}{\mathrm f'(x)}-\tfrac16y^3\left\{\frac{\mathrm f^{\mathrm{IV}}(x)}{\mathrm f'(x)}-\frac{3\mathrm f''(x)\mathrm f'''(x)}{(\mathrm f'(x))^2}+2\left(\frac{\mathrm f''(x)}{\mathrm f'(x)}\right)^3\right\}\ldots\]
\noindent[or, if we set
\[\frac{\mathrm f''(x)}{\mathrm f'(x)}=\mathrm h(x)\]
\noindent then
\[c=y\mathrm h(x)-\tfrac16y^3\mathrm h''(x)\ldots].\]
\[
\begin{aligned}
\mathrm h(x)&=\frac{(1-ee\sin\varphi^2)^{\frac12}\sin\varphi}{a\cos\varphi}\\
\mathrm h'(x)&=\frac{1-ee\sin\varphi^2}{aa(1-ee)\cos\varphi^2}\{1-2ee\sin\varphi^2+ee\sin\varphi^4\}\\
{[}\mathrm h''(x)&=\frac{2(1-ee\sin\varphi^2)^{\frac32}\sin\varphi}{a^3(1-ee)^2\cos\varphi^3}\{1-3ee+(2ee+4e^4)\sin\varphi^2\\
&\hspace{37mm}-(ee+5e^4)\sin\varphi^4+2e^4\sin\varphi^6\}\\
&=\frac{2(1-ee\sin\varphi^2)^{\frac32}\sin\varphi}{a^3(1-ee)^2\cos\varphi^3}\{(1-ee)^2-ee(1-ee)\cos\varphi^4-2e^4\cos\varphi^6\}].
\end{aligned}
\]
\noindent\hfill{\small19*}\par

\par\clearpage
\noindent148\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
Thus:
\[
\begin{aligned}
c={}&\frac{\sqrt{(1-ee\sin\varphi^2)}}a\operatorname{tang}\varphi.y\\
&-\tfrac13\frac{(1-ee\sin\varphi^2)^{\frac32}\sin\varphi}{a^3(1-ee)^2\cos\varphi^3}\{1-3ee+(2ee+4e^4)\sin\varphi^2\\
&\hspace{44mm}-(ee+5e^4)\sin\varphi^4+2e^4\sin\varphi^6\}y^3\ldots
\end{aligned}
\]
\noindent[or]
\[
\begin{aligned}
c={}&\frac{\sqrt{(1-ee\sin\varphi^2)}}a\operatorname{tang}\varphi.y\\
&-\tfrac13\frac{(1-ee\sin\varphi^2)^{\frac32}\sin\varphi}{a^3(1-ee)^2\cos\varphi^3}\{(1-ee)^2\quad *\quad-ee(1-ee)\cos\varphi^4-2e^4\cos\varphi^6\}y^3\ldots.
\end{aligned}
\]
[Introducing \(\lambda\), we also have:]
\[c=\lambda\sin\varphi-\frac{(1-ee\sin\varphi^2)^{\frac32}\operatorname{tang}\varphi}{6a^3(1-ee)^2}\{(1-ee)^2-3ee(1-ee)\cos\varphi^2-4e^4\cos\varphi^4\}y^3\ldots.\]
\medskip
{\centering [3.]\par}
The following formulas are the most convenient for numerical calculation. Let
\[
\begin{aligned}
L&=\frac{(1-ee\sin\varphi^2)^{\frac12}y}{a\rho\cos\varphi}\\
M&=\frac{(1-ee\sin\varphi^2)^2\operatorname{tang}\varphi.yy}{2aa(1-ee)\rho}\\
N&=\frac{(1-ee\sin\varphi^2)^{\frac12}}{a\rho}\operatorname{tang}\varphi.y.
\end{aligned}
\]
Then
\[
\begin{aligned}
\log\lambda&=\log L-A.LL\\
\log(\varphi-\Phi)&=\log M-B.LL\\
\log c&=\log N-C.LL,
\end{aligned}
\]
\noindent where the logarithms of \(A,B,C\) are most conveniently taken from a separate table with argument \(\varphi\).

The following formulas are used to calculate this table:
\[
\begin{aligned}
A&=H\left\{0{,}75-\tfrac14\cos2\varphi+\frac{ee}{2(1-ee)}\cos\varphi^4\right\}\\
B&=H\left\{0{,}75+\frac{2-11ee}{4(1-ee)}\cos\varphi^2+\frac{5ee}{2(1-ee)}\cos\varphi^4-\frac{e^4}{(1-ee)^2}\cos\varphi^6\right\}\\
C&=H\left\{1-\frac{ee}{1-ee}\cos\varphi^4-\frac{2e^4}{(1-ee)^2}\cos\varphi^6\right\},
\end{aligned}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill149\par\medskip
\noindent where
\[H=\tfrac13k\rho\rho.10^7,\qquad\log H=5{,}531\,8128-10\]
[\(k=\) modulus of the Briggsian logarithms and \(\rho=\dfrac1{206264{,}8\ldots}\)

The corrections \(A.LL,B.LL,C.LL\) are obtained in units of the seventh decimal place. \(\lambda,\varphi-\Phi\) and \(c\) are obtained in arcseconds.

The following table of the logarithms of \(A,B,C\) is based on the flattening value \(\frac1{302{,}68}\)].
\begin{center}
\begingroup\scriptsize\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}[t]{|r|r|r|r|}\hline
\(\varphi\)&\(\log A\)&\(\log B\)&\(\log C\)\\\hline\hline
&\(-10\)&\(-10\)&\(-10\)\\
\(50^\circ\;0'\)&\(5{,}431\,6218\)&\(5{,}510\,4149\)&\(5{,}531\,3175\)\\
\(3\)&\(8555\)&\(2206\)&\(95\)\\
\(6\)&\(5{,}432\,0889\)&\(0263\)&\(5{,}531\,3216\)\\
\(9\)&\(3222\)&\(5{,}509\,8319\)&\(36\)\\
\(12\)&\(5552\)&\(6376\)&\(57\)\\
\(15\)&\(7881\)&\(4432\)&\(77\)\\
\hline
\(18\)&\(5{,}433\,0208\)&\(2488\)&\(97\)\\
\(21\)&\(2532\)&\(0544\)&\(5{,}531\,3318\)\\
\(24\)&\(4854\)&\(5{,}508\,8600\)&\(38\)\\
\(27\)&\(7174\)&\(6656\)&\(59\)\\
\(30\)&\(9494\)&\(4712\)&\(79\)\\
\hline
\(33\)&\(5{,}434\,1810\)&\(2768\)&\(99\)\\
\(36\)&\(4124\)&\(0823\)&\(5{,}531\,3419\)\\
\(39\)&\(6438\)&\(5{,}507\,8878\)&\(39\)\\
\(42\)&\(8748\)&\(6934\)&\(59\)\\
\(45\)&\(5{,}435\,1057\)&\(4989\)&\(79\)\\
\hline
\(48\)&\(3364\)&\(3044\)&\(99\)\\
\(51\)&\(5668\)&\(1100\)&\(5{,}531\,3519\)\\
\(54\)&\(7971\)&\(5{,}506\,9155\)&\(38\)\\
\(57\)&\(5{,}436\,0271\)&\(7210\)&\(58\)\\
\(51\quad0\)&\(2570\)&\(5265\)&\(78\)\\
\hline
\(3\)&\(4867\)&\(3320\)&\(98\)\\
\(6\)&\(7161\)&\(1375\)&\(5{,}531\,3617\)\\
\(9\)&\(9454\)&\(5{,}505\,9430\)&\(37\)\\
\(12\)&\(5{,}437\,1745\)&\(7485\)&\(56\)\\
\(15\)&\(4033\)&\(5540\)&\(76\)\\
\hline
\(18\)&\(6319\)&\(3595\)&\(95\)\\
\(21\)&\(8604\)&\(1650\)&\(5{,}531\,3714\)\\
\(24\)&\(5{,}438\,0886\)&\(5{,}504\,9704\)&\(34\)\\
\(27\)&\(3166\)&\(7759\)&\(53\)\\
\(30\)&\(5444\)&\(5814\)&\(72\)\\
\hline
\(33\)&\(7720\)&\(3869\)&\(91\)\\
\(36\)&\(9994\)&\(1924\)&\(5{,}531\,3810\)\\
\(39\)&\(5{,}439\,2266\)&\(5{,}503\,9979\)&\(30\)\\
\(42\)&\(4535\)&\(8034\)&\(49\)\\
\(45\)&\(6803\)&\(6089\)&\(68\)\\
\hline\end{tabular}
\hfill
\begin{tabular}[t]{|r|r|r|r|}\hline
\(\varphi\)&\(\log A\)&\(\log B\)&\(\log C\)\\\hline\hline
&\(-10\)&\(-10\)&\(-10\)\\
\(51^\circ45'\)&\(5{,}439\,6803\)&\(5{,}503\,6089\)&\(5{,}531\,3868\)\\
\(48\)&\(9068\)&\(4144\)&\(87\)\\
\(51\)&\(5{,}440\,1332\)&\(2199\)&\(5{,}531\,3906\)\\
\(54\)&\(3593\)&\(0254\)&\(24\)\\
\(57\)&\(5852\)&\(5{,}502\,8310\)&\(43\)\\
\(52\quad0\)&\(8109\)&\(6365\)&\(62\)\\
\hline
\(3\)&\(5{,}441\,0364\)&\(4420\)&\(81\)\\
\(6\)&\(2616\)&\(2476\)&\(99\)\\
\(9\)&\(4867\)&\(0531\)&\(5{,}531\,4018\)\\
\(12\)&\(7115\)&\(5{,}501\,8587\)&\(36\)\\
\(15\)&\(9361\)&\(6643\)&\(55\)\\
\hline
\(18\)&\(5{,}442\,1605\)&\(4699\)&\(73\)\\
\(21\)&\(3847\)&\(2755\)&\(91\)\\
\(24\)&\(6087\)&\(0812\)&\(5{,}531\,4110\)\\
\(27\)&\(8325\)&\(5{,}500\,8868\)&\(28\)\\
\(30\)&\(5{,}443\,0560\)&\(6925\)&\(46\)\\
\hline
\(33\)&\(2793\)&\(4982\)&\(64\)\\
\(36\)&\(5024\)&\(3039\)&\(82\)\\
\(39\)&\(7254\)&\(1096\)&\(5{,}531\,4200\)\\
\(42\)&\(9480\)&\(5{,}499\,9153\)&\(18\)\\
\(45\)&\(5{,}444\,1705\)&\(7211\)&\(36\)\\
\hline
\(48\)&\(3927\)&\(5269\)&\(54\)\\
\(51\)&\(6148\)&\(3327\)&\(72\)\\
\(54\)&\(8366\)&\(1384\)&\(89\)\\
\(57\)&\(5{,}445\,0581\)&\(5{,}498\,9443\)&\(5{,}531\,4307\)\\
\(53\quad0\)&\(2795\)&\(7501\)&\(25\)\\
\hline
\(3\)&\(5006\)&\(5560\)&\(43\)\\
\(6\)&\(7215\)&\(3618\)&\(60\)\\
\(9\)&\(9422\)&\(1677\)&\(78\)\\
\(12\)&\(5{,}446\,1627\)&\(5{,}497\,9737\)&\(95\)\\
\(15\)&\(3829\)&\(7796\)&\(5{,}531\,4413\)\\
\hline
\(18\)&\(6029\)&\(5856\)&\(30\)\\
\(21\)&\(8227\)&\(3916\)&\(48\)\\
\(24\)&\(5{,}447\,0423\)&\(1976\)&\(65\)\\
\(27\)&\(2617\)&\(0036\)&\(83\)\\
\(30\)&\(4808\)&\(5{,}496\,8097\)&\(5{,}531\,4500\)\\
\hline\end{tabular}
\hfill
\begin{tabular}[t]{|r|r|r|r|}\hline
\(\varphi\)&\(\log A\)&\(\log B\)&\(\log C\)\\\hline\hline
&\(-10\)&\(-10\)&\(-10\)\\
\(53^\circ30'\)&\(5{,}447\,4808\)&\(5{,}496\,8097\)&\(5{,}531\,4500\)\\
\(33\)&\(6997\)&\(6158\)&\(17\)\\
\(36\)&\(9184\)&\(4219\)&\(34\)\\
\(39\)&\(5{,}448\,1369\)&\(2281\)&\(51\)\\
\(42\)&\(3551\)&\(0343\)&\(68\)\\
\(45\)&\(5731\)&\(5{,}495\,8405\)&\(85\)\\
\hline
\(48\)&\(7909\)&\(6468\)&\(5{,}531\,4602\)\\
\(51\)&\(5{,}449\,0084\)&\(4530\)&\(19\)\\
\(54\)&\(2258\)&\(2594\)&\(35\)\\
\(57\)&\(4428\)&\(0657\)&\(52\)\\
\(54\quad0\)&\(6597\)&\(5{,}494\,8721\)&\(5{,}531\,4669\)\\
\hline
\(3\)&\(8763\)&\(6785\)&\(86\)\\
\(6\)&\(5{,}450\,0927\)&\(4850\)&\(5{,}531\,4702\)\\
\(9\)&\(3089\)&\(2915\)&\(19\)\\
\(12\)&\(5248\)&\(0980\)&\(35\)\\
\(15\)&\(7405\)&\(5{,}493\,9046\)&\(52\)\\
\hline
\(18\)&\(9560\)&\(7112\)&\(68\)\\
\(21\)&\(5{,}451\,1712\)&\(5179\)&\(84\)\\
\(24\)&\(3863\)&\(3245\)&\(5{,}531\,4801\)\\
\(27\)&\(6010\)&\(1313\)&\(17\)\\
\(30\)&\(8156\)&\(5{,}492\,9380\)&\(33\)\\
\hline
\(33\)&\(5{,}452\,0299\)&\(7448\)&\(49\)\\
\(36\)&\(2440\)&\(5516\)&\(65\)\\
\(39\)&\(4579\)&\(3585\)&\(81\)\\
\(42\)&\(6715\)&\(1654\)&\(97\)\\
\(45\)&\(8849\)&\(5{,}491\,9724\)&\(5{,}531\,4913\)\\
\hline
\(48\)&\(5{,}453\,0981\)&\(7794\)&\(29\)\\
\(51\)&\(3110\)&\(5865\)&\(45\)\\
\(54\)&\(5237\)&\(3936\)&\(60\)\\
\(57\)&\(7362\)&\(2007\)&\(76\)\\
\(55\quad0\)&\(9484\)&\(0079\)&\(92\)\\
\hline\end{tabular}
\endgroup
\end{center}

\par\clearpage
\noindent150\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
{\centering [4.]\par}
[We also have]
\[\lambda=A'\frac{\sqrt{(1-ee\sin\varphi^2)}}a.\frac y{\cos\varphi},\]
\noindent where
\[\log\operatorname{hyp}A'=-\tfrac13cc-\tfrac16\frac{(1-ee\sin\varphi^2)^2}{aa(1-ee)}yy\ldots\]
\noindent or
\[=-\tfrac13\lambda\lambda+\frac{1-ee}{6aa}\left(1-\frac{e^4}{(1-ee)^2}\cos\varphi^4\right)yy\ldots\]
\noindent[and approximately]
\[=-\tfrac13\lambda\lambda+\frac{1-ee}{6aa}yy.\]
[Furthermore,]
\[\Phi=\varphi-B'\frac{(1-ee\sin\varphi^2)^2}{2aa(1-ee)}\operatorname{tang}\varphi.yy,\]
\noindent where [approximately]
\[
\begin{aligned}
\log\operatorname{hyp}B'&=-\tfrac14\lambda\lambda-\tfrac16\frac{yy}{aa}\\
&=-\tfrac5{12}\lambda\lambda+\tfrac16cc\\
&=-\tfrac14cc-\tfrac5{12}\frac{yy}{aa}.
\end{aligned}
\]
We can also set
\[c=C'\frac{\sqrt{(1-ee\sin\varphi^2)}}a\operatorname{tang}\varphi.y,\]
\noindent where
\[
\log\operatorname{hyp}C'=-\tfrac13cc-\tfrac13\left\{\frac{1-ee\sin\varphi^2}{aa}-\frac{ee(1-ee\sin\varphi^2)\cos\varphi^2(1-ee+2ee\cos\varphi^2)}{aa(1-ee)^2}\right\}yy\ldots
\]
\noindent[or approximately
\[=-\tfrac13cc-\tfrac13\frac{1-ee}{aa}yy].\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill151\par\medskip
{\centering [5.]\par}
If the positions of points are represented by coordinates \(x,y\), the former increasing uniformly along the meridian, the latitude \(\Phi\) of a place, the convergence \(c\) of its meridian, and its longitude \(\lambda\) are found as follows.

Let \(\varphi\) be the latitude corresponding to the abscissa \(x\) on the meridian,
\[
\begin{aligned}
q&=\operatorname{Compl.}\log\sqrt{(1-ee\sin\varphi^2)}\\
E&=\frac{1-ee}{6aa}.k.10^7\\
H&=\frac{k.10^7}{3.206265^2}.
\end{aligned}
\]
[\(k\) modulus of the Briggsian logarithms
\[
\begin{aligned}
\log B&=\log\frac{206264{,}8\ldotp\ldotp}a-q,\qquad\log A=\log\frac{206264{,}8\ldotp\ldotp}{a(1-ee)}-3q\\
\log C&=\log\frac{206264{,}8\ldotp\ldotp}{2aa(1-ee)}-4q.
\end{aligned}
\]
For the flattening value \(\frac1{302{,}68}\), we have:]
\[
\begin{aligned}
\log E&=2{,}24756\,29768-10,\qquad\log H=5{,}53181\,27903-10\\
\log B&=8{,}50982\,72984-10-q\\
\log C&=\log\frac{AB}{2.206264{,}8\ldotp\ldotp}=1{,}40707\,38825-10-4q.
\end{aligned}
\]
[To calculate \(A\) and \(B\), the table on p.~84 can be used directly, or \(q\) can be taken from the table on p.~77.]
\[
\begin{aligned}
c&=(1)By\operatorname{tang}\varphi&\log(1)&=-2Eyy-Hcc\\
\lambda&=(2)B\frac y{\cos\varphi}&\log(2)&=+Eyy-H\lambda\lambda\\
\Phi&=\varphi-(3)Cyy\operatorname{tang}\varphi&\log(3)&=-\tfrac34H\lambda\lambda-Eyy\\
&&&=-\tfrac54H\lambda\lambda+\tfrac12Hcc\\
&&&=-\tfrac34Hcc-\tfrac52Eyy.
\end{aligned}
\]
[\(\log(1),\log(2),\log(3)\) are obtained in units of the seventh decimal place. \(c,\lambda,\Phi-\varphi\) are obtained in arcseconds.]

\begingroup
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 152}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

\begin{center}
[Calculation of the scale factor \(n\).]\par\medskip
[6.]
\end{center}
[\(n\) is the ratio of a line element in the plane to the corresponding
element on the ellipsoid.]

Let
\[
\begin{aligned}
f'(x)&=a\\
f''(x)&=b\\
f'''(x)&=c\\
f^{\mathrm{IV}}(x)&=d
\end{aligned}
\]
\centerline{etc.}
\medskip
[Let
\[
\xi=x-w,
\]
\noindent then it follows from
\[
f(x+iy)=f(x-w)+i\lambda:\mathclose{]}
\]
\[
f(x)-\tfrac12byy+\tfrac1{24}dy^4-\tfrac1{720}fy^6\ldots
=f(x)-aw+\tfrac12bww-\tfrac16cw^3\ldots.
\]
[If we set]
\[
at=\tfrac12byy-\tfrac1{24}dy^4+\tfrac1{720}fy^6\ldots,
\]
\noindent [then]
\[
t=w-\frac b{2a}ww+\frac c{6a}w^3\ldots
\]
\noindent [or, conversely,]
\[
w=t+\frac b{2a}tt+\left(\frac{bb}{2aa}-\frac c{6a}\right)t^3\ldots;
\]
\noindent [hence]
\[
w=\frac b{2a}yy+\left(\frac{b^3}{8a^3}-\frac d{24a}\right)y^4
+\left(\frac{b^5}{16a^5}-\frac{b^3c}{48a^4}-\frac{bbd}{48a^3}+\frac f{720a}\right)y^6\ldots
\]
\noindent [and]
\[
\xi=x-\frac b{2a}yy+\frac{aad-3b^3}{24a^3}y^4
-\frac{a^4f-15aabbd-15ab^3c+45b^5}{720a^5}y^6\ldots.
\]
[From
\[
\begin{aligned}
f'(\xi)&=f'(x)-wf''(x)+\tfrac12wwf'''(x)-\tfrac16w^3f^{\mathrm{IV}}(x)+\ldots\\
&=a-bw+\tfrac12cww-\tfrac16dw^3+\ldots
\end{aligned}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 153}\par\medskip

\noindent we obtain]
\[
\begin{aligned}
f'(\xi)=a\biggl\{1-\tfrac12\frac{bb}{aa}yy
 &+\left(\tfrac1{24}\frac{bd}{aa}+\tfrac18\frac{bbc}{a^3}-\tfrac18\frac{b^4}{a^4}\right)y^4\\
 &-\left(\tfrac1{720}\frac{bf}{aa}+\tfrac1{48}\frac{bcd}{a^3}
 -\tfrac1{12}\frac{b^4c}{a^5}+\tfrac1{16}\frac{b^6}{a^6}\right)y^6\ldots\biggr\}.
\end{aligned}
\]
[From p.\ 144 we have
\[
\begin{aligned}
f(\xi)&=f(x)-\tfrac12byy+\tfrac1{24}dy^4\ldots\\
\lambda&=ay-\tfrac16cy^3+\tfrac1{120}ey^5\ldots;
\end{aligned}
\]
\noindent if we set
\[
\begin{aligned}
\frac{\partial f(\xi)}{\partial x}={]}&\ a\left(1-\tfrac12\frac ca yy+\tfrac1{24}\frac ea y^4\ldots\right)=u\\
\left[\frac{\partial\lambda}{\partial x}={}\right]&\ a\left(\frac ba y-\tfrac16\frac da y^3+\tfrac1{120}\frac fa y^5\ldots\right)=v,
\end{aligned}
\]
\noindent [then]
\[
\begin{aligned}
\frac{u}{f'(\xi)}&=\frac{\cos c}{n}=1+\left(-\tfrac12\frac ca+\tfrac12\frac{bb}{aa}\right)yy\\
 &\quad+\left(\tfrac1{24}\frac ea-\tfrac1{24}\frac{bd}{aa}-\tfrac38\frac{bbc}{a^3}
 +\tfrac38\frac{b^4}{a^4}\right)y^4\ldots\\
\frac{v}{f'(\xi)}&=\frac{\sin c}{n}=\frac ba y
-\left(\tfrac16\frac da-\tfrac12\frac{b^3}{a^3}\right)y^3\ldots,
\end{aligned}
\]
\noindent [where \(c\) again denotes meridian convergence. Hence we obtain]
\[
\frac1{nn}=1+\left(-\frac ca+2\frac{bb}{aa}\right)yy
+\left(\tfrac1{12}\frac ea-\tfrac5{12}\frac{bd}{aa}+\tfrac14\frac{cc}{aa}
-\tfrac54\frac{bbc}{a^3}+2\frac{b^4}{a^4}\right)y^4\ldots
\]
\noindent [and]
\[
2\log n=\left(\frac ca-2\frac{bb}{aa}\right)yy
+\left(-\tfrac1{12}\frac ea+\tfrac5{12}\frac{bd}{aa}+\tfrac14\frac{cc}{aa}
-\tfrac34\frac{bbc}{a^3}\right)y^4\ldots.
\]
\noindent [The logarithm here, as in the following articles, is the hyperbolic logarithm.]

\begin{center}[7.]\end{center}
[We also have]
\[
\log n-ic=\log f'(\xi)-\log f'(x+iy),
\]
\noindent [hence]
\[
\log n=\log f'(\xi)-\text{Real part of }\log f'(x+iy).
\]
[Now]
\[
\log f'(\xi)=\log a-\frac{bb}{2aa}yy+\frac{aabd+3abbc-6b^4}{24a^4}y^4\ldots,
\]
\[
[f'(x+iy)=a\left(1+i\frac ba y-\tfrac12\frac ca yy-\tfrac16i\frac da y^3
+\tfrac1{24}\frac ea y^4\ldots\right)
\]
\noindent\textsc{ix.}\hfill 20\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 154}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

\[
\begin{aligned}
\log f'(x+iy)=\log a
 &+\tfrac12\left(\frac{bb}{aa}-\frac ca\right)yy
 +\left(\frac{ae-4bd+3cc}{24aa}-\frac{(bb-ac)^2}{4a^4}\right)y^4\ldots\\
 &+i\left(\frac ba y-\left(\tfrac16\frac da-\tfrac12\frac{bc}{aa}
 +\tfrac13\frac{b^3}{a^3}\right)y^3\ldots\right)\mathclose{]}
\end{aligned}
\]
\[
\text{Real part of }\log f'(x+iy)=\log a+\frac{bb-ac}{2aa}yy
+\frac{a^3e-4aabd-3aacc+12abbc-6b^4}{24a^4}y^4\ldots.
\]
\noindent Thus
\[
\begin{aligned}
\log n&=\frac{ac-2bb}{2aa}yy-\frac{aae-5abd-3acc+9bbc}{24a^3}y^4\ldots
 \quad\text{[cf.\ p.\ 153;}\\
c&=\frac ba y-\frac{aad-3abc+2b^3}{6a^3}y^3\ldots,
 \quad\text{cf.\ p.\ 147.}
\end{aligned}
\]
\noindent Substituting the values from p.\ 144 for \(a=f'(x)\), \(b=f''(x)\), etc.,
in the first equation gives]
\[
\begin{aligned}
\log n={}&\frac{(1-ee\sin\varphi^2)^2}{2aa(1-ee)}yy\\
 &-\frac{(1-ee\sin\varphi^2)^3}{12a^4(1-ee)^3}
 \{1-3ee+(ee+15e^4)\sin\varphi^2-14e^4\sin\varphi^4\}y^4\ldots
\end{aligned}
\]
\noindent [where \(a\) again denotes the semimajor axis and \(e\) the eccentricity].

\begin{center}[8.]\end{center}
Or, if we set
\[
\begin{aligned}
\frac1{f'(x)}&=\theta(x)=\alpha=\frac1a\\
\theta'(x)&=\beta=-\frac b{aa}=-\sin\varphi\\
\theta''(x)&=\gamma=\frac{2bb-ac}{a^3}\\
\theta'''(x)&=\delta=\frac{-6b^3+6abc-aad}{a^4}\\
\theta^{\mathrm{IV}}(x)&=\varepsilon
=\frac{24b^4-36abbc+6aacc+8aabd-a^3e}{a^5}\qquad\text{etc.,}
\end{aligned}
\]
\noindent [then]
\[
\begin{aligned}
\log n&=-\frac{\gamma}{2\alpha}yy+
 \frac{\alpha\alpha\varepsilon-3\alpha\beta\delta-3\alpha\gamma\gamma+3\beta\beta\gamma}{24\alpha^3}
 y^4\ldots,\\
n&=1-\frac{\gamma}{2\alpha}yy+
 \frac{\alpha\alpha\varepsilon-3\alpha\beta\delta+3\beta\beta\gamma}{24\alpha^3}
 y^4\ldots.
\end{aligned}
\]

\begin{center}[9.]\end{center}
We also have [on setting \(\dfrac{1}{f'(\xi)}=\theta(\xi)\)]
\[
\frac{\partial\partial\log n}{\partial x^2}+\frac{\partial\partial\log n}{\partial y^2}
=-\frac{\theta''(\xi)}{nn\theta(\xi)}.
\]
If now
\[
\frac{\theta''(\xi)}{\theta(\xi)}=-A-Byy-Cy^4-\ldots,
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 155}\par\medskip

\noindent then \(\left[\text{writing }\dfrac{\partial A}{\partial x}=A',
\dfrac{\partial A'}{\partial x}=A'',\ \text{etc.}\right]\)
\[
\begin{aligned}
\log n={}&\tfrac12Ayy+\tfrac1{12}(B-AA-\tfrac12 A'')y^4\\
 &+\bigl(\tfrac1{30}C-\tfrac1{360}B''-\tfrac7{180}AB+\tfrac1{45}A^3
 +\tfrac1{180}A'A'+\tfrac1{120}AA''+\tfrac1{720}A^{\mathrm{IV}}\bigr)y^6\ldots.
\end{aligned}
\]

\begin{center}[10.]\end{center}
[We have]
\[
\begin{gathered}
\log n=N\\
\frac{\partial\partial N}{\partial x^2}+\frac{\partial\partial N}{\partial y^2}
=\frac{(1-ee\sin\Phi^2)^2}{aann(1-ee)}
\end{gathered}
\]
\noindent or
\[
\frac{n\partial\partial n}{\partial x^2}+\frac{n\partial\partial n}{\partial y^2}
-\left(\frac{\partial n}{\partial x}\right)^2-\left(\frac{\partial n}{\partial y}\right)^2
=\frac{(1-ee\sin\Phi^2)^2}{aa(1-ee)}.
\]

\begin{center}
[Relations between \(x,y\) and \(\xi,\lambda\).]\par\medskip
[11.]
\end{center}
[Inverting the series for \(\xi\) and \(\lambda\) in Art.\ 6 gives the following, since by Art.\ 8 we have
\[
a=\frac1\alpha,\quad b=-\frac{\beta}{\alpha\alpha},\quad
c=-\frac{\gamma}{\alpha\alpha}+\frac{2\beta\beta}{\alpha^3},\quad
d=-\frac{\delta}{\alpha\alpha}+\frac{6\beta\gamma}{\alpha^3}
-\frac{6\beta^3}{\alpha^4},\quad\text{etc.,]}
\]
\[
\begin{aligned}
x&=\xi-\tfrac12\alpha\beta\lambda\lambda
+\tfrac1{24}(\alpha^3\delta-2\alpha\alpha\beta\gamma-5\alpha\beta^3)\lambda^4\ldots\\
y&=\alpha\lambda-\tfrac16(\alpha\alpha\gamma-2\alpha\beta\beta)\lambda^3\ldots.
\end{aligned}
\]

\begin{center}[12.]\end{center}
If we set
\[
\int\mathrm e^{-\vartheta(t)}\,\mathrm dt=f(t),\qquad
\text{[hence by Art.\ 8: }\theta(t)=\mathrm e^{\vartheta(t)}\text{]}
\]
\noindent und
\[
\begin{array}{l@{\quad}l@{\quad}l}
\vartheta'(x)=\alpha_1&\text{[then]:}&f''(x)=(-\alpha_1)f'(x)\\
\vartheta''(x)=\beta_1&&f'''(x)=(\alpha_1\alpha_1-\beta_1)f'(x)\\
\vartheta'''(x)=\gamma_1&&
 f^{\mathrm{IV}}(x)=(-\alpha_1^3+3\alpha_1\beta_1-\gamma_1)f'(x)\\
\vartheta^{\mathrm{IV}}(x)=\delta_1&&
 f^{\mathrm V}(x)=(\alpha_1^4-6\alpha_1\alpha_1\beta_1+4\alpha_1\gamma_1
 +3\beta_1\beta_1-\delta_1)f'(x)\\
\mathopen{[}\vartheta^{\mathrm V}(x)=\varepsilon_1&&
 f^{\mathrm{VI}}(x)=(-\alpha_1^5+10\alpha_1^3\beta_1-10\alpha_1\alpha_1\gamma_1
 -15\alpha_1\beta_1\beta_1+5\alpha_1\delta_1\\
&&\multicolumn{1}{r}{{}+10\beta_1\gamma_1-\varepsilon_1)f'(x)]}\\
\qquad\text{etc.}&&\multicolumn{1}{c}{\text{etc.,}}
\end{array}
\]
\noindent\hfill \(20^{*}\)\hspace*{.17\linewidth}\par
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 156}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

\noindent [and the series for \(\xi\) and \(\lambda\) in Art.\ 6 become]
\[
\begin{aligned}
\xi&=x+\tfrac12\alpha_1yy+
  (\tfrac1{12}\alpha_1^3+\tfrac18\alpha_1\beta_1-\tfrac1{24}\gamma_1)y^4\\
 &\quad+(\tfrac1{45}\alpha_1^5+\tfrac5{72}\alpha_1^3\beta_1
 -\tfrac1{144}\alpha_1\alpha_1\gamma_1+\tfrac1{48}\alpha_1\beta_1\beta_1
 -\tfrac1{144}\alpha_1\delta_1-\tfrac1{72}\beta_1\gamma_1
 +\tfrac1{720}\varepsilon_1)y^6\ldots\\
\lambda&=yf'(x)\{1-\tfrac16(\alpha_1\alpha_1-\beta_1)yy+
  \tfrac1{120}(\alpha_1^4-6\alpha_1\alpha_1\beta_1+4\alpha_1\gamma_1
  +3\beta_1\beta_1-\delta_1)y^4\ldots\}.
\end{aligned}
\]

\begin{center}
[13.]\par\medskip
[Calculation of the plane rectangular coordinates from the geographic latitude and longitude.]
\end{center}
In the inverse problem [of calculating the coordinates \(x,y\) from the latitude \(\Phi\) and
longitude \(\lambda\)] we write \(\mathrm g\) for the inverse function of
\(f\), so that \(\mathrm g(f(x))=x\), and set \(\mathrm F(\Phi)=\mathrm F\).

We then have
\[
\begin{aligned}
\mathopen{[}x+iy&=\mathrm g(\mathrm F+i\lambda)\\
x&=\mathrm g(\mathrm F)-\frac{\lambda\lambda}{2}\mathrm g''(\mathrm F)
 +\frac{\lambda^4}{24}\mathrm g^{\mathrm{IV}}(\mathrm F)\ldots\\
y&=\lambda\mathrm g'(\mathrm F)-\frac{\lambda^3}{6}\mathrm g'''(\mathrm F)
 +\frac{\lambda^5}{120}\mathrm g^{\mathrm V}(\mathrm F)\ldots]\\
\mathrm g(\mathrm F)&=\mathrm X,
\end{aligned}
\]
\noindent [if \(\mathrm X\) now denotes the abscissa corresponding to the intersection of
the parallel \(\Phi\) with the principal meridian. Thus by Art.\ 1
\(f(\mathrm X)=\mathrm F(\Phi)\), so that
\(\dfrac{\mathrm d\mathrm X}{\mathrm d\mathrm F}=\dfrac1{f'(\mathrm X)}\). This gives]
\[
\begin{gathered}
\mathrm g'(\mathrm F)=\frac1{f'(\mathrm X)}=\frac{ac}{p}=h,\\
c=\cos\Phi,\qquad s=\sin\Phi,\qquad p=\surd(1-ee\sin\Phi^2)
\end{gathered}
\]
[\(a\) the semimajor axis and \(e\) the eccentricity].

For further differentiation [from p.\ 144 we have]
\[
\frac{\mathrm d\Phi}{\mathrm d\mathrm F}=\frac{ppc}{1-ee}
 \left[=c+\delta c^3;\qquad\frac{ee}{1-ee}=\delta\right]
\]
\noindent or, if we neglect the higher powers of \(ee\),
\(\dfrac{\mathrm d\Phi}{\mathrm d\mathrm F}=c+eec^3\). Hence

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 157}\par\medskip

\[
\begin{aligned}
\frac{\mathrm ds}{\mathrm d\mathrm F}
 &=\frac{pp(1-ss)}{1-ee}\left[=cc+\delta c^4,\qquad
 \frac{\mathrm dc}{\mathrm d\mathrm F}=-\frac{ppsc}{1-ee}=-s(c+\delta c^3)\right];\\
\frac{\mathrm dh}{\mathrm d\mathrm F}&=-sh.
\end{aligned}
\]
Thus if \(\mathrm g^n(\mathrm F)=hu\), where \(u\) is a rational function of \(c\), we obtain
\[
\left[\mathrm g^{n+1}(\mathrm F)=-sh\left\{u+\frac{\mathrm du}{\mathrm dc}(c+\delta c^3)\right\}\right.
\]
\noindent and, if we neglect the higher powers of \(ee\),]
\[
\mathrm g^{n+1}(\mathrm F)=-sh\left\{u+\frac{\mathrm du}{\mathrm dc}(c+eec^3)\right\};
\]
\noindent whereas if
\[
\mathrm g^n\mathrm F=shu,
\]
\noindent where \(u\) is a rational function of \(c\), we obtain
\[
\left[\mathrm g^{n+1}(\mathrm F)=-h\left\{u(1-2cc-\delta c^4)
 +\frac{\mathrm du}{\mathrm dc}(1-cc)(c+\delta c^3)\right\}\right.
\]
\noindent and, if we neglect the higher powers of \(ee\),]
\[
\mathrm g^{n+1}(\mathrm F)=-h\left\{u(1-2cc-eec^4)
 +\frac{\mathrm du}{\mathrm dc}(1-cc)(c+eec^3)\right\}.
\]
If [then] for brevity we denote
\(\dfrac{ee}{1-ee}=\dfrac{2\omega-1}{(\omega-1)^2}\) by \(\delta\),
[where \(\omega\) is the flattening,] the successive derivatives are
\[
\begin{aligned}
\mathopen{[}\mathrm g'(\mathrm F)&=\phantom{+}h\\
\mathrm g''(\mathrm F)&=-hs\\
\mathrm g'''(\mathrm F)&=+h(1-2cc-\delta c^4)\\
\mathrm g^{\mathrm{IV}}(\mathrm F)&=-hs(1-6cc-9\delta c^4-4\delta\delta c^6)\\
\mathrm g^{\mathrm V}(\mathrm F)&={]}+h(1-20cc+(24-58\delta)c^4+(72\delta-64\delta\delta)c^6
 +(77\delta\delta-24\delta^3)c^8+28\delta^3c^{10})
\end{aligned}
\]
\centerline{etc.}
\medskip

Consequently [if both \(x\) and \(\mathrm X\) are now taken as positive southwards from
a fixed origin and \(y\) has the same sign as \(\lambda\)]
\[
\begin{aligned}
x&=\mathrm X-\frac{asc}{2\surd(1-eess)}\lambda\lambda
 +\frac{asc}{24\surd(1-eess)}(1-6cc-9\delta c^4-4\delta\delta c^6)\lambda^4\ldots\\
y&=\frac{ac}{\surd(1-eess)}\lambda
 -\frac{ac}{6\surd(1-eess)}(1-2cc-\delta c^4)\lambda^3\\
 &\quad+\frac{ac}{120\surd(1-eess)}(1-20cc+(24-58\delta)c^4\ldots)\lambda^5\ldots
\end{aligned}
\]

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 158}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

\noindent [or alternatively]
\[
\begin{aligned}
x&=\mathrm X-\frac{asc}{2p}\lambda\lambda-\frac{asc}{24p(1-ee)^2}
 (5-ee-(6+6ee)ss+(9ee+3e^4)s^4-4e^4s^6)\lambda^4\ldots\\
y&=\frac{ac}{p}\lambda+\frac{ac}{6p(1-ee)}(1-2ss+ees^4)\lambda^3\ldots
\end{aligned}
\]
\noindent [or]
\[
y=\frac{ac}{p}\sin\lambda+\frac{ac^3}{3p(1-ee)}
 (1-\tfrac12ee-\tfrac12eess)\sin\lambda^3\ldots,
\]
\noindent which may also be written [if the higher powers of \(ee\) are neglected]
\[
y=\frac{ac}{p}\sin\lambda+\frac{ac^3}{3\surd(1-ee)}\sin\lambda^3.
\]
[With the same terms neglected, we have]
\[
\begin{aligned}
x&=\mathrm X-\frac{2asc}{p}\sin\tfrac12\lambda^2
 \left(1+cc(2+3eecc)\sin\tfrac12\lambda^2\right)\\
 &=\mathrm X-\frac{2asc}{p}\sin\tfrac12\lambda^2
 \left(1+2cc\frac{p^3}{(1-ee)^{\frac32}}\sin\tfrac12\lambda^2\right).
\end{aligned}
\]

\begin{center}
[14.]\par\medskip
Calculation of meridian convergence from the geographic coordinates.
\end{center}
[The meridian convergence \(c\) is also equal to the angle that the meridian at the point
\(\Phi,\lambda\) makes with the curve whose image in the plane is a line parallel
to the \(x\)-axis. Then
\[
\begin{aligned}
\operatorname{tang}c&=\frac{-\lambda\mathrm g''(\mathrm F)+\tfrac16\lambda^3\mathrm g^{\mathrm{IV}}(\mathrm F)\ldots}
 {\mathrm g'(\mathrm F)-\tfrac12\lambda\lambda\mathrm g'''(\mathrm F)\ldots}\\
 &=-\lambda\frac{\mathrm g''(\mathrm F)}{\mathrm g'(\mathrm F)}
 +\tfrac16\lambda^3\left(\frac{\mathrm g^{\mathrm{IV}}(\mathrm F)}{\mathrm g'(\mathrm F)}
 -3\frac{\mathrm g''(\mathrm F)\mathrm g'''(\mathrm F)}{(\mathrm g'(\mathrm F))^2}\right)\ldots\mathclose{]}\\
\operatorname{tang}c&=\lambda\sin\Phi+\tfrac13\lambda^3\sin\Phi
 (1+3\delta\cos\Phi^4+2\delta\delta\cos\Phi^6)\ldots
\end{aligned}
\]
\noindent [or]
\[
\begin{aligned}
\operatorname{tang}c&=\operatorname{tang}\lambda\sin\Phi
 \left\{1+\tfrac13\operatorname{tang}\lambda^2\cos\Phi^4\,.\,ee
 \frac{3-ee-2ee\sin\Phi^2}{(1-ee)^2}\ldots\right\}\\
 &=\operatorname{tang}\lambda\sin\Phi
 \left\{1+\tfrac13\operatorname{tang}\lambda^2\cos\Phi^4\,.\,ee
 \frac{3(1-ee)+2ee\cos\Phi^2}{(1-ee)^2}\ldots\right\}
\end{aligned}
\]
\noindent [or alternatively]
\[
c=\lambda\sin\Phi+\tfrac13\lambda^3\sin\Phi\cos\Phi^2
 (1+3\delta\cos\Phi^2+2\delta\delta\cos\Phi^4)\ldots.
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 159}\par\medskip

\begin{center}
[15.]\par\medskip
[Reduction of the azimuth on the spheroid to the azimuth in the plane.]
\end{center}
The correction to the observed azimuths is
\[
-\alpha(x'-x)\eta+\beta(x'-x)\eta^3+\gamma(y'-y)\eta\eta,
\]
\noindent where \(\eta=\tfrac13(y'+2y)\).

[\(x,y\) are the plane coordinates of the point of observation, and \(x'y'\) are the
coordinates of the point towards which the azimuth is determined. Here the
\(x\)-axis is positive southwards and the \(y\)-axis westwards.]
\[
\begin{aligned}
\alpha&=\frac1{2aa(1-ee)qq}\\
\beta&=\frac{1-3ee+(ee+15e^4)\sin\varphi^2-14e^4\sin\varphi^4}{6a^4(1-ee)^3q^3}\\
\gamma&=\frac{ee\sin2\Phi}{2a^3(1-ee)^2q^{\frac52}}\\
\mathopen{[}q&=\frac1{1-ee\sin\varphi^2},
\end{aligned}
\]
\noindent or in arcseconds and for Briggsian logarithms]
\[
\alpha=\frac{\mathfrak A}{qq},\qquad
\beta=\frac{\mathfrak B}{q^3}\{1+\mathfrak C\sin\varphi^2-\mathfrak D\sin\varphi^4\},\qquad
\gamma=\frac{\mathfrak E\sin2\Phi}{q^{\frac52}}
\]
\[
\begin{alignedat}{2}
{[}\mathfrak A&=\frac1{2aa(1-ee)\rho}
 &\qquad \log\mathfrak A&=1{,}407\,0739-10\\
\mathfrak B&=\frac{1-3ee}{6a^4(1-ee)^3\rho}
 &\log\mathfrak B&=7{,}317\,8248-30\\
\mathfrak C&=\frac{ee+15e^4}{1-3ee}
 &\log\mathfrak C&=7{,}868\,9880-10\\
\mathfrak D&=\frac{14e^4}{1-3ee}
 &\log\mathfrak D&=6{,}793\,4664-10\\
\mathfrak E&=\frac{ee}{2a^3(1-ee)\rho}
 &\log\mathfrak E&=2{,}424\,6792-20\\
\rho&=\frac1{206264{,}8..}\mathclose{]},
\end{alignedat}
\]
\noindent [where the flattening value \(\dfrac1{302{,}68}\) has been used.
\(\alpha,\beta,\gamma\) correspond to the argument
\(\tfrac13(x'+2x)=x+\tfrac13(x'-x)\)].

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 160}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

\begin{center}
\(\left[\text{Table for }\log\frac{1}{1-ee\sin\varphi^2}=\log q.\right]\)
\end{center}
{\footnotesize
\setlength{\tabcolsep}{4pt}
\GaussNewcommand{\arraystretch}{1.03}
\noindent\makebox[\linewidth][c]{%
\begin{tabular}{|l|r|r|r||l|r|r|r|}
\hline
\multicolumn{1}{|c|}{\rule{0pt}{18pt}\shortstack{\(x\)\\(metres)}} & \(\log\dfrac{10^7}{1-ee\sin\varphi^2}\) & \multicolumn{2}{c||}{diff.}
 & \multicolumn{1}{c|}{\shortstack{\(x\)\\(metres)}} & \(\log\dfrac{10^7}{1-ee\sin\varphi^2}\) & \multicolumn{2}{c|}{diff.} \\[.5ex]
\cline{1-4}\cline{5-8}
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{800}\,000 & 14014,096 & \raisebox{-5pt}[0pt][0pt]{90,289} &  & \makebox[1.15em][r]{}\makebox[1.65em][r]{0} & 17597,264 & \raisebox{-5pt}[0pt][0pt]{87,869} & 129 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{78} & 104,385 & \raisebox{-5pt}[0pt][0pt]{90,298} & 9 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{2} & 685,133 & \raisebox{-5pt}[0pt][0pt]{87,737} & 132 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{76} & 194,683 & \raisebox{-5pt}[0pt][0pt]{90,303} & 5 & \makebox[1.15em][r]{}\makebox[1.65em][r]{4} & 772,870 & \raisebox{-5pt}[0pt][0pt]{87,601} & 136 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{74} & 284,986 & \raisebox{-5pt}[0pt][0pt]{90,304} & 1 & \makebox[1.15em][r]{}\makebox[1.65em][r]{6} & 860,471 & \raisebox{-5pt}[0pt][0pt]{87,461} & 140 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{72} & 375,290 & \raisebox{-5pt}[0pt][0pt]{90,302} & 2 & \makebox[1.15em][r]{}\makebox[1.65em][r]{8} & 17947,932 & \raisebox{-5pt}[0pt][0pt]{87,319} & 142 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{700}\,000 & 465,592 & \raisebox{-5pt}[0pt][0pt]{90,296} & 6 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{100}\,000 & 18035,251 & \raisebox{-5pt}[0pt][0pt]{87,173} & 146 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{68} & 555,888 & \raisebox{-5pt}[0pt][0pt]{90,287} & 9 & \makebox[1.15em][r]{}\makebox[1.65em][r]{12} & 122,424 & \raisebox{-5pt}[0pt][0pt]{87,023} & 150 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{66} & 646,175 & \raisebox{-5pt}[0pt][0pt]{90,273} & 14 & \makebox[1.15em][r]{}\makebox[1.65em][r]{14} & 209,447 & \raisebox{-5pt}[0pt][0pt]{86,870} & 153 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{64} & 736,448 & \raisebox{-5pt}[0pt][0pt]{90,257} & 16 & \makebox[1.15em][r]{}\makebox[1.65em][r]{16} & 296,317 & \raisebox{-5pt}[0pt][0pt]{86,713} & 157 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{62} & 826,705 & \raisebox{-5pt}[0pt][0pt]{90,237} & 20 & \makebox[1.15em][r]{}\makebox[1.65em][r]{18} & 383,030 & \raisebox{-5pt}[0pt][0pt]{86,554} & 159 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{600}\,000 & 14916,942 & \raisebox{-5pt}[0pt][0pt]{90,214} & 23 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{200}\,000 & 469,584 & \raisebox{-5pt}[0pt][0pt]{86,391} & 163 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{58} & 15007,156 & \raisebox{-5pt}[0pt][0pt]{90,187} & 27 & \makebox[1.15em][r]{}\makebox[1.65em][r]{22} & 555,975 & \raisebox{-5pt}[0pt][0pt]{86,224} & 167 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{56} & 097,343 & \raisebox{-5pt}[0pt][0pt]{90,156} & 31 & \makebox[1.15em][r]{}\makebox[1.65em][r]{24} & 642,199 & \raisebox{-5pt}[0pt][0pt]{86,054} & 170 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{54} & 187,499 & \raisebox{-5pt}[0pt][0pt]{90,122} & 34 & \makebox[1.15em][r]{}\makebox[1.65em][r]{26} & 728,253 & \raisebox{-5pt}[0pt][0pt]{85,881} & 173 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{52} & 277,621 & \raisebox{-5pt}[0pt][0pt]{90,085} & 37 & \makebox[1.15em][r]{}\makebox[1.65em][r]{28} & 814,134 & \raisebox{-5pt}[0pt][0pt]{85,704} & 177 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{500}\,000 & 367,706 & \raisebox{-5pt}[0pt][0pt]{90,043} & 42 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{300}\,000 & 899,838 & \raisebox{-5pt}[0pt][0pt]{85,525} & 179 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{48} & 457,749 & \raisebox{-5pt}[0pt][0pt]{89,999} & 44 & \makebox[1.15em][r]{}\makebox[1.65em][r]{32} & 18985,363 & \raisebox{-5pt}[0pt][0pt]{85,341} & 184 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{46} & 547,748 & \raisebox{-5pt}[0pt][0pt]{89,950} & 49 & \makebox[1.15em][r]{}\makebox[1.65em][r]{34} & 19070,704 & \raisebox{-5pt}[0pt][0pt]{85,155} & 186 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{44} & 637,698 & \raisebox{-5pt}[0pt][0pt]{89,898} & 52 & \makebox[1.15em][r]{}\makebox[1.65em][r]{36} & 155,859 & \raisebox{-5pt}[0pt][0pt]{84,964} & 191 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{42} & 727,596 & \raisebox{-5pt}[0pt][0pt]{89,843} & 55 & \makebox[1.15em][r]{}\makebox[1.65em][r]{38} & 240,823 & \raisebox{-5pt}[0pt][0pt]{84,771} & 193 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{400}\,000 & 817,439 & \raisebox{-5pt}[0pt][0pt]{89,784} & 59 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{400}\,000 & 325,594 & \raisebox{-5pt}[0pt][0pt]{84,574} & 197 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{38} & 907,223 & \raisebox{-5pt}[0pt][0pt]{89,722} & 62 & \makebox[1.15em][r]{}\makebox[1.65em][r]{42} & 410,168 & \raisebox{-5pt}[0pt][0pt]{84,374} & 200 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{36} & 15996,945 & \raisebox{-5pt}[0pt][0pt]{89,656} & 66 & \makebox[1.15em][r]{}\makebox[1.65em][r]{44} & 494,542 & \raisebox{-5pt}[0pt][0pt]{84,171} & 203 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{34} & 16086,601 & \raisebox{-5pt}[0pt][0pt]{89,587} & 69 & \makebox[1.15em][r]{}\makebox[1.65em][r]{46} & 578,713 & \raisebox{-5pt}[0pt][0pt]{83,964} & 207 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{32} & 176,188 & \raisebox{-5pt}[0pt][0pt]{89,514} & 73 & \makebox[1.15em][r]{}\makebox[1.65em][r]{48} & 662,677 & \raisebox{-5pt}[0pt][0pt]{83,754} & 210 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{300}\,000 & 265,702 & \raisebox{-5pt}[0pt][0pt]{89,437\rlap{.}} & 77 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{500}\,000 & 746,431 & \raisebox{-5pt}[0pt][0pt]{83,540} & 214 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{28} & 355,139 & \raisebox{-5pt}[0pt][0pt]{89,357} & 80 & \makebox[1.15em][r]{}\makebox[1.65em][r]{52} & 829,971 & \raisebox{-5pt}[0pt][0pt]{83,324} & 216 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{26} & 444,496 & \raisebox{-5pt}[0pt][0pt]{89,274} & 83 & \makebox[1.15em][r]{}\makebox[1.65em][r]{54} & 913,295 & \raisebox{-5pt}[0pt][0pt]{83,104} & 220 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{24} & 533,770 & \raisebox{-5pt}[0pt][0pt]{89,187} & 87 & \makebox[1.15em][r]{}\makebox[1.65em][r]{56} & 19996,399 & \raisebox{-5pt}[0pt][0pt]{82,881} & 223 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{22} & 622,957 & \raisebox{-5pt}[0pt][0pt]{89,096} & 91 & \makebox[1.15em][r]{}\makebox[1.65em][r]{58} & 20079,280 & \raisebox{-5pt}[0pt][0pt]{82,655} & 226 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{200}\,000 & 712,053 & \raisebox{-5pt}[0pt][0pt]{89,002} & 94 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{600}\,000 & 161,935 & \raisebox{-5pt}[0pt][0pt]{82,425} & 230 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{18} & 801,055 & \raisebox{-5pt}[0pt][0pt]{88,905} & 97 & \makebox[1.15em][r]{}\makebox[1.65em][r]{62} & 244,360 & \raisebox{-5pt}[0pt][0pt]{82,193} & 232 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{16} & 889,960 & \raisebox{-5pt}[0pt][0pt]{88,803} & 102 & \makebox[1.15em][r]{}\makebox[1.65em][r]{64} & 326,553 & \raisebox{-5pt}[0pt][0pt]{81,957} & 236 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{14} & 16978,763 & \raisebox{-5pt}[0pt][0pt]{88,699} & 104 & \makebox[1.15em][r]{}\makebox[1.65em][r]{66} & 408,510 & \raisebox{-5pt}[0pt][0pt]{81,717} & 240 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{12} & 17067,462 & \raisebox{-5pt}[0pt][0pt]{88,591} & 108 & \makebox[1.15em][r]{}\makebox[1.65em][r]{68} & 490,227 & \raisebox{-5pt}[0pt][0pt]{81,474} & 243 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{100}\,000 & 156,053 & \raisebox{-5pt}[0pt][0pt]{88,479} & 112 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{700}\,000 & 571,701 & \raisebox{-5pt}[0pt][0pt]{81,230} & 244 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{8} & 244,532 & \raisebox{-5pt}[0pt][0pt]{88,364} & 115 & \makebox[1.15em][r]{}\makebox[1.65em][r]{72} & 652,931 & \raisebox{-5pt}[0pt][0pt]{80,980} & 250 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{6} & 332,896 & \raisebox{-5pt}[0pt][0pt]{88,246} & 118 & \makebox[1.15em][r]{}\makebox[1.65em][r]{74} & 733,911 & \raisebox{-5pt}[0pt][0pt]{80,728} & 252 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{4} & 421,142 & \raisebox{-5pt}[0pt][0pt]{88,124} & 122 & \makebox[1.15em][r]{}\makebox[1.65em][r]{76} & 814,639 & \raisebox{-5pt}[0pt][0pt]{80,473} & 255 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{2} & 509,266 & \raisebox{-5pt}[0pt][0pt]{87,998} & 126 & \makebox[1.15em][r]{}\makebox[1.65em][r]{78} & 895,112 & \raisebox{-5pt}[0pt][0pt]{80,214} & 259 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{0} & 17597,264 &  & 129 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{800}\,000 & 20975,326 &  &  \\
\end{tabular}%
}\par}
\begin{center}
[The table is calculated with the flattening value \(\frac1{302{,}68}\). The
origin for the \(x\)-coordinates has latitude
\(\varphi=51^\circ31^{\prime}48^{\prime\prime}{,}70\).]
\end{center}
\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 161}\par\medskip

\begin{center}
[Table for calculating the azimuth correction.]
\end{center}
{\scriptsize
\setlength{\tabcolsep}{1.6pt}
\GaussNewcommand{\arraystretch}{1.08}
\noindent\makebox[\linewidth][c]{%
\begin{tabular}{|r|r|r|r|r||r|r|r|r|r|}
\hline
\multicolumn{1}{|c|}{\rule{0pt}{18pt}\shortstack{\(x\)\\(metres)}} & \multicolumn{1}{c|}{\(\varphi\)} & \multicolumn{1}{c|}{\shortstack{\(\log\alpha\)\\\( 1{,}\ldots.-10\)}} & \multicolumn{1}{c|}{\shortstack{\(\log\beta\)\\\( 7{,}\ldots.-30\)}} & \multicolumn{1}{c||}{\shortstack{\(\log\gamma\)\\\( 2{,}\ldots.-20\)}} &
\multicolumn{1}{c|}{\shortstack{\(x\)\\(metres)}} & \multicolumn{1}{c|}{\(\varphi\)} & \multicolumn{1}{c|}{\shortstack{\(\log\alpha\)\\\( 1{,}\ldots.-10\)}} & \multicolumn{1}{c|}{\shortstack{\(\log\beta\)\\\( 7{,}\ldots.-30\)}} & \multicolumn{1}{c|}{\shortstack{\(\log\gamma\)\\\( 2{,}\ldots.-20\)}} \\[.65ex]
\cline{1-5}\cline{6-10}
\rule{0pt}{1.5em}&&&&&&&&&\\
$+800\,000$ & \makebox[1.8em][r]{$44^\circ$}\makebox[1.5em][r]{$20^{\prime}$}\makebox[3.3em][r]{$1^{\prime\prime}{,}546$} & 1,404\,2711 & 7,31511 & 2,42106 & $+300\,000$ & \makebox[1.8em][r]{$48^\circ$}\makebox[1.5em][r]{$49^{\prime}$}\makebox[3.3em][r]{$57^{\prime\prime}{,}275$} & 1,403\,8208 & 7,31467 & 2,41671 \\
$790\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$25$}\makebox[3.3em][r]{$25{,}585$} & 621 & 10 & 108 & $290\,000$ & \makebox[1.8em][r]{$48$}\makebox[1.5em][r]{$55$}\makebox[3.3em][r]{$21{,}061$} & 118 & 66 & 652 \\
$780\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$30$}\makebox[3.3em][r]{$49{,}618$} & 530 & 09 & \makebox[0pt][r]{\(\mathord{{}^{\prime}_{.}}\)\,}109 & $280\,000$ & \makebox[1.8em][r]{$49$}\makebox[1.5em][r]{$0$}\makebox[3.3em][r]{$44{,}843$} & 1,403\,8029 & 65 & 633 \\
$770\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$36$}\makebox[3.3em][r]{$13{,}646$} & 440 & 09 & 110 & $270\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$6$}\makebox[3.3em][r]{$8{,}619$} & 1,403\,7939 & 64 & 611 \\
$760\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$41$}\makebox[3.3em][r]{$37{,}669$} & 350 & 08 & 111 & $260\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$11$}\makebox[3.3em][r]{$32{,}390$} & 850 & 63 & 590 \\
\cline{1-5}\cline{6-10}
$+750\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$47$}\makebox[3.3em][r]{$1{,}687$} & 259 & 07 & 111 & $+250\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$16$}\makebox[3.3em][r]{$56{,}157$} & 761 & 62 & 569 \\
$740\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$52$}\makebox[3.3em][r]{$25{,}700$} & 169 & 06 & 110 & $240\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$22$}\makebox[3.3em][r]{$19{,}918$} & 671 & 61 & 547 \\
$730\,000$ & \makebox[1.8em][r]{$44$}\makebox[1.5em][r]{$57$}\makebox[3.3em][r]{$49{,}708$} & 1,404\,2079 & 05 & 110 & $230\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$27$}\makebox[3.3em][r]{$43{,}674$} & 582 & 60 & 525 \\
$720\,000$ & \makebox[1.8em][r]{$45$}\makebox[1.5em][r]{$3$}\makebox[3.3em][r]{$13{,}710$} & 1,404\,1988 & 04 & 108 & $220\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$33$}\makebox[3.3em][r]{$7{,}426$} & 493 & 59 & 502 \\
$710\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$8$}\makebox[3.3em][r]{$37{,}708$} & 898 & 03 & 107 & $210\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$38$}\makebox[3.3em][r]{$31{,}172$} & 404 & 58 & 479 \\
\cline{1-5}\cline{6-10}
$+700\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$14$}\makebox[3.3em][r]{$1{,}701$} & 808 & 02 & 105 & $+200\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$43$}\makebox[3.3em][r]{$54{,}914$} & 315 & 58 & 455 \\
$690\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$19$}\makebox[3.3em][r]{$25{,}689$} & 718 & 01 & 102 & $190\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$49$}\makebox[3.3em][r]{$18{,}650$} & 226 & 57 & 431 \\
$680\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$24$}\makebox[3.3em][r]{$49{,}671$} & 627 & 00 & 099 & $180\,000$ & \makebox[1.8em][r]{$49$}\makebox[1.5em][r]{$54$}\makebox[3.3em][r]{$42{,}381$} & 137 & 56 & 406 \\
$670\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$30$}\makebox[3.3em][r]{$13{,}649$} & 537 & 7,31500 & 096 & $170\,000$ & \makebox[1.8em][r]{$50$}\makebox[1.5em][r]{$0$}\makebox[3.3em][r]{$6{,}108$} & 1,403\,7048 & 55 & 381 \\
$660\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$35$}\makebox[3.3em][r]{$37{,}621$} & 447 & 7,31499 & 092 & $160\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$5$}\makebox[3.3em][r]{$29{,}829$} & 1,403\,6959 & 54 & 356 \\
\cline{1-5}\cline{6-10}
$+650\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$41$}\makebox[3.3em][r]{$1{,}589$} & 356 & 98 & 088 & $+150\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$10$}\makebox[3.3em][r]{$53{,}546$} & 870 & 53 & 330 \\
$640\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$46$}\makebox[3.3em][r]{$25{,}551$} & 266 & 97 & 084 & $140\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$16$}\makebox[3.3em][r]{$17{,}258$} & 781 & 52 & 304 \\
$630\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$51$}\makebox[3.3em][r]{$49{,}509$} & 176 & 96 & 079 & $130\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$21$}\makebox[3.3em][r]{$40{,}964$} & 693 & 51 & 277 \\
$620\,000$ & \makebox[1.8em][r]{$45$}\makebox[1.5em][r]{$57$}\makebox[3.3em][r]{$13{,}461$} & 1,404\,1086 & 95 & 073 & $120\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$27$}\makebox[3.3em][r]{$4{,}666$} & 604 & 51 & 250 \\
$610\,000$ & \makebox[1.8em][r]{$46$}\makebox[1.5em][r]{$2$}\makebox[3.3em][r]{$37{,}408$} & 1,404\,0995 & 94 & 067 & $110\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$32$}\makebox[3.3em][r]{$28{,}362$} & 515 & 50 & 223 \\
\cline{1-5}\cline{6-10}
$+600\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$8$}\makebox[3.3em][r]{$1{,}350$} & 905 & 93 & 061 & $+100\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$37$}\makebox[3.3em][r]{$52{,}054$} & 427 & 49 & 195 \\
$590\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$13$}\makebox[3.3em][r]{$25{,}288$} & 815 & 92 & 054 & $90\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$43$}\makebox[3.3em][r]{$15{,}741$} & 338 & 48 & 166 \\
$580\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$18$}\makebox[3.3em][r]{$49{,}220$} & 725 & 92 & 047 & $80\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$48$}\makebox[3.3em][r]{$39{,}423$} & 250 & 47 & 137 \\
$570\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$24$}\makebox[3.3em][r]{$13{,}147$} & 634 & 91 & 039 & $70\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$54$}\makebox[3.3em][r]{$3{,}100$} & 162 & 46 & 108 \\
$560\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$29$}\makebox[3.3em][r]{$37{,}069$} & 544 & 90 & 031 & $60\,000$ & \makebox[1.8em][r]{$50$}\makebox[1.5em][r]{$59$}\makebox[3.3em][r]{$26{,}772$} & 1,403\,6073 & 45 & 078 \\
\cline{1-5}\cline{6-10}
$+550\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$35$}\makebox[3.3em][r]{$0{,}986$} & 454 & 89 & 023 & $+50\,000$ & \makebox[1.8em][r]{$51$}\makebox[1.5em][r]{$4$}\makebox[3.3em][r]{$50{,}439$} & 1,403\,5985 & 44 & 048 \\
$540\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$40$}\makebox[3.3em][r]{$24{,}898$} & 364 & 88 & 014 & $40\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$10$}\makebox[3.3em][r]{$14{,}101$} & 897 & 43 & 2,41017 \\
$530\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$45$}\makebox[3.3em][r]{$48{,}805$} & 274 & 87 & 2,42005 & $30\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$15$}\makebox[3.3em][r]{$37{,}758$} & 809 & 43 & 2,40986 \\
$520\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$51$}\makebox[3.3em][r]{$12{,}707$} & 184 & 86 & 2,41995 & $20\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$21$}\makebox[3.3em][r]{$1{,}410$} & 720 & 42 & 954 \\
$510\,000$ & \makebox[1.8em][r]{$46$}\makebox[1.5em][r]{$56$}\makebox[3.3em][r]{$36{,}603$} & 094 & 85 & 985 & $+10\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$26$}\makebox[3.3em][r]{$25{,}058$} & 632 & 41 & 922 \\
\cline{1-5}\cline{6-10}
$+500\,000$ & \makebox[1.8em][r]{$47$}\makebox[1.5em][r]{$2$}\makebox[3.3em][r]{$0{,}495$} & 1,404\,0004 & 84 & 974 & $0$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$31$}\makebox[3.3em][r]{$48{,}700$} & 544 & 40 & 890 \\
$490\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$7$}\makebox[3.3em][r]{$24{,}382$} & 1,403\,9914 & 83 & 963 & $-10\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$37$}\makebox[3.3em][r]{$12{,}337$} & 457 & 39 & 857 \\
$480\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$12$}\makebox[3.3em][r]{$48{,}264$} & 824 & 83 & 952 & $20\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$42$}\makebox[3.3em][r]{$35{,}970$} & 369 & 38 & 823 \\
$470\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$18$}\makebox[3.3em][r]{$12{,}140$} & 733 & 82 & 940 & $30\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$47$}\makebox[3.3em][r]{$59{,}598$} & 281 & 37 & 790 \\
$460\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$23$}\makebox[3.3em][r]{$36{,}012$} & 644 & 81 & 927 & $40\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$53$}\makebox[3.3em][r]{$23{,}221$} & 193 & 36 & 755 \\
\cline{1-5}\cline{6-10}
$+450\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$28$}\makebox[3.3em][r]{$59{,}879$} & 554 & 80 & 915 & $-50\,000$ & \makebox[1.8em][r]{$51$}\makebox[1.5em][r]{$58$}\makebox[3.3em][r]{$46{,}838$} & 106 & 36 & 721 \\
$440\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$34$}\makebox[3.3em][r]{$23{,}740$} & 464 & 79 & 902 & $60\,000$ & \makebox[1.8em][r]{$52$}\makebox[1.5em][r]{$4$}\makebox[3.3em][r]{$10{,}451$} & 1,403\,5018 & 35 & 685 \\
$430\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$39$}\makebox[3.3em][r]{$47{,}597$} & 374 & 78 & 888 & $70\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$9$}\makebox[3.3em][r]{$34{,}059$} & 1,403\,4931 & 34 & 650 \\
$420\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$45$}\makebox[3.3em][r]{$11{,}448$} & 284 & 77 & 874 & $80\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$14$}\makebox[3.3em][r]{$57{,}663$} & 843 & 33 & 614 \\
$410\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$50$}\makebox[3.3em][r]{$35{,}295$} & 194 & 76 & 859 & $90\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$20$}\makebox[3.3em][r]{$21{,}261$} & 756 & 32 & 577 \\
\cline{1-5}\cline{6-10}
$+400\,000$ & \makebox[1.8em][r]{$47$}\makebox[1.5em][r]{$55$}\makebox[3.3em][r]{$59{,}136$} & 104 & 75 & 844 & $-100\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$25$}\makebox[3.3em][r]{$44{,}855$} & 668 & 31 & 540 \\
$390\,000$ & \makebox[1.8em][r]{$48$}\makebox[1.5em][r]{$1$}\makebox[3.3em][r]{$22{,}973$} & 1,403\,9014 & 75 & 829 & $110\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$31$}\makebox[3.3em][r]{$8{,}443$} & 581 & 30 & 503 \\
$380\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$6$}\makebox[3.3em][r]{$46{,}804$} & 1,403\,8925 & 74 & 813 & $120\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$36$}\makebox[3.3em][r]{$32{,}027$} & 494 & 29 & 465 \\
$370\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$12$}\makebox[3.3em][r]{$10{,}631$} & 835 & 73 & 797 & $130\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$41$}\makebox[3.3em][r]{$55{,}606$} & 407 & 29 & 426 \\
$360\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$17$}\makebox[3.3em][r]{$34{,}452$} & 745 & 72 & 780 & $140\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$47$}\makebox[3.3em][r]{$19{,}180$} & 320 & 28 & 387 \\
\cline{1-5}\cline{6-10}
$+350\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$22$}\makebox[3.3em][r]{$58{,}268$} & 655 & 71 & 763 & $-150\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$52$}\makebox[3.3em][r]{$42{,}749$} & 233 & 27 & 348 \\
$340\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$28$}\makebox[3.3em][r]{$22{,}080$} & 566 & 70 & 746 & $160\,000$ & \makebox[1.8em][r]{$52$}\makebox[1.5em][r]{$58$}\makebox[3.3em][r]{$6{,}313$} & 146 & 26 & 308 \\
$330\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$33$}\makebox[3.3em][r]{$45{,}886$} & 476 & 69 & 728 & $170\,000$ & \makebox[1.8em][r]{$53$}\makebox[1.5em][r]{$3$}\makebox[3.3em][r]{$29{,}872$} & 1,403\,4060 & 25 & 268 \\
$320\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$39$}\makebox[3.3em][r]{$9{,}687$} & 387 & 68 & 710 & $180\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$8$}\makebox[3.3em][r]{$53{,}427$} & 1,403\,3973 & 24 & 227 \\
$310\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$44$}\makebox[3.3em][r]{$33{,}484$} & 297 & 67 & 693 & $190\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$14$}\makebox[3.3em][r]{$16{,}977$} & 886 & 23 & 186 \\
\cline{1-5}\cline{6-10}
$+300\,000$ & \makebox[1.8em][r]{$48$}\makebox[1.5em][r]{$49$}\makebox[3.3em][r]{$57{,}275$} & 1,403\,8208 & 7,31467 & 2,41671 & $-200\,000$ & \makebox[1.8em][r]{$53$}\makebox[1.5em][r]{$19$}\makebox[3.3em][r]{$40{,}521$} & 1,403\,3800 & 7,31422 & 2,40145 \\
\end{tabular}%
}\par}
\medskip
\noindent\textsc{ix.}\hfill 21\hspace*{.12\linewidth}\par
\endgroup

\begingroup
\clearpage
\noindent162\hfill\textsc{Posthumous Papers.}\hfill\mbox{}\par\medskip
\begin{center}
\begingroup\fontsize{7.6}{9}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.07}
\begin{tabular}{|r|r|r|r|r||r|r|r|r|r|}
\hline
\rule{0pt}{18pt}\shortstack{$x$\\(metres)}&$\varphi$&\shortstack{$\log\alpha$\\$1{,}....-10$}&\shortstack{$\log\beta$\\$7{,}....-30$}&\shortstack{$\log\gamma$\\$2{,}....-20$}&\shortstack{$x$\\(metres)}&$\varphi$&\shortstack{$\log\alpha$\\$1{,}....-10$}&\shortstack{$\log\beta$\\$7{,}....-30$}&\shortstack{$\log\gamma$\\$2{,}....-20$}\\\hline
$-200\,000$&$53^\circ19'40''{,}521$&$1{,}4033800$&$7{,}31422$&$2{,}40145$&$-500\,000$&$56^\circ1'24''{,}643$&$1{,}4031246$&$7{,}31397$&$2{,}38676$\\
$210\,000$&$25\ 4{,}061$&$713$&$22$&$103$&$510\,000$&$6\ 48{,}041$&$163$&$96$&$620$\\
$220\,000$&$30\ 27{,}597$&$627$&$21$&$060$&$520\,000$&$12\ 11{,}434$&$1{,}4031079$&$95$&$563$\\
$230\,000$&$35\ 51{,}127$&$541$&$20$&$2{,}40017$&$530\,000$&$17\ 34{,}822$&$1{,}4030996$&$94$&$506$\\
$240\,000$&$41\ 14{,}653$&$455$&$19$&$2{,}39974$&$540\,000$&$22\ 58{,}205$&$912$&$93$&$448$\\
\hline
$-250\,000$&$46\ 38{,}173$&$369$&$18$&$930$&$-550\,000$&$28\ 21{,}584$&$829$&$92$&$389$\\
$260\,000$&$52\ 1{,}689$&$282$&$17$&$885$&$560\,000$&$33\ 44{,}958$&$746$&$92$&$330$\\
$270\,000$&$53\ 57\ 25{,}200$&$197$&$16$&$840$&$570\,000$&$39\ 8{,}329$&$663$&$91$&$271$\\
$280\,000$&$54\ 2\ 48{,}707$&$111$&$15$&$795$&$580\,000$&$44\ 31{,}693$&$580$&$90$&$211$\\
$290\,000$&$8\ 12{,}208$&$1{,}4033025$&$15$&$749$&$590\,000$&$49\ 55{,}053$&$498$&$\raisebox{.6ex}{\tiny\textquoteleft}89$&$150$\\
\hline
$-300\,000$&$13\ 35{,}705$&$1{,}4032939$&$14$&$703$&$-600\,000$&$56\ 55\ 18{,}409$&$415$&$88$&$089$\\
$310\,000$&$18\ 59{,}197$&$854$&$13$&$656$&$610\,000$&$57\ 0\ 41{,}760$&$333$&$87$&$2{,}38028$\\
$320\,000$&$24\ 22{,}684$&$768$&$12$&$609$&$620\,000$&$6\ 5{,}106$&$250$&$87$&$2{,}37966$\\
$330\,000$&$29\ 46{,}167$&$683$&$11$&$561$&$630\,000$&$11\ 28{,}448$&$168$&$86$&$904$\\
$340\,000$&$35\ 9{,}644$&$598$&$10$&$513$&$640\,000$&$16\ 51{,}785$&$086$&$85$&$841$\\
\hline
$-350\,000$&$40\ 33{,}117$&$512$&$09$&$464$&$-650\,000$&$22\ 15{,}118$&$1{,}4030004$&$84$&$777$\\
$360\,000$&$45\ 56{,}585$&$427$&$09$&$415$&$660\,000$&$27\ 38{,}446$&$1{,}4029922$&$83$&$713$\\
$370\,000$&$51\ 20{,}049$&$342$&$08$&$366$&$670\,000$&$33\ 1{,}770$&$840$&$83$&$648$\\
$380\,000$&$54\ 56\ 43{,}508$&$257$&$07$&$316$&$680\,000$&$38\ 25{,}089$&$759$&$82$&$583$\\
$390\,000$&$55\ 2\ 6{,}961$&$173$&$06$&$265$&$690\,000$&$43\ 48{,}403$&$677$&$81$&$518$\\
\hline
$-400\,000$&$7\ 30{,}411$&$088$&$05$&$214$&$-700\,000$&$49\ 11{,}713$&$596$&$80$&$452$\\
$410\,000$&$12\ 53{,}855$&$1{,}4032003$&$04$&$162$&$710\,000$&$54\ 35{,}018$&$514$&$79$&$385$\\
$420\,000$&$18\ 17{,}295$&$1{,}4031919$&$03$&$110$&$720\,000$&$57\ 59\ 58{,}319$&$433$&$78$&$318$\\
$430\,000$&$23\ 40{,}730$&$834$&$03$&$058$&$730\,000$&$58\ 5\ 21{,}615$&$352$&$78$&$250$\\
$440\,000$&$29\ 4{,}160$&$750$&$02$&$2{,}39005$&$740\,000$&$10\ 44{,}907$&$271$&$77$&$182$\\
\hline
$-450\,000$&$34\ 27{,}586$&$666$&$01$&$2{,}38951$&$-750\,000$&$16\ 8{,}194$&$190$&$76$&$113$\\
$460\,000$&$39\ 51{,}007$&$582$&$7{,}31400$&$897$&$760\,000$&$21\ 31{,}476$&$110$&$75$&$2{,}37044$\\
$470\,000$&$45\ 14{,}423$&$498$&$7{,}31399$&$843$&$770\,000$&$26\ 54{,}755$&$1{,}4029029$&$74$&$2{,}36974$\\
$480\,000$&$50\ 37{,}834$&$414$&$98$&$788$&$780\,000$&$32\ 18{,}028$&$1{,}4028949$&$73$&$904$\\
$490\,000$&$55\ 56\ 1{,}241$&$330$&$98$&$732$&$790\,000$&$37\ 41{,}297$&$869$&$73$&$833$\\
\hline
$-500\,000$&$56\ 1\ 24{,}643$&$1{,}4031246$&$7{,}31397$&$2{,}38676$&$-800\,000$&$58\ 43\ 4{,}562$&$1{,}4028788$&$7{,}31372$&$2{,}36762$\\
\end{tabular}\par\endgroup
\end{center}
[This table is based on the flattening value $\frac1{302{,}68}$. The values of $x$ are to be corrected by $-26{,}264\,\mathrm m$ if $\varphi=51^\circ31'47''{,}85$ is taken for Göttingen instead of $51^\circ31'48''{,}70$.]
\bigskip
\begin{center}
[The Difference Between the Projection of a Geodesic\\and the Straight Line Joining Its Endpoints in the Conformal\\Mapping of a Curved Surface in the Plane.]\par\medskip
[16.]
\end{center}
A very fruitful principle for the general theory of curved surfaces is the following.

The individual points of the curved surface are [represented] by two variable quantities $p$, $q$ in any desired manner. All points
\clearpage
\noindent\mbox{}\hfill\textsc{Conformal Mapping of the Spheroid in the Plane.}\hfill163\par\medskip
\noindent for which $q$ is constant thus form a line on the surface. Let its element be $\mathrm du=t\,\mathrm dp$, where $t$ will be a function of $p$ and $q$.

Now draw a shortest line to the arbitrary point of the curved surface determined by $p$, $q$, either from a fixed point or perpendicular to a given line. Its length $r$ will thus itself be a function of $p$ and $q$. If $\varphi$ is the angle that the element of $r$ makes with the element $\mathrm du$, then
\[
\frac{\partial r}{\partial p}=t\cos\varphi.
\]
In the plane representation that preserves the similarity of infinitesimal elements, let a shortest line on the curved surface be represented by the curve whose points are determined by $R$, the distance from the starting point, [and] $\theta$, the direction. Let $n^*$ be the [reciprocal] scale factor, i.e. corresponding elements in the plane and on the surface are in the ratio $1$ to $n^*$.

Further, let
\[
\begin{aligned}
n^*&=N+aR+bRR+cR^3+\ldots\\
\rlap{\hspace{-1.4em}\raisebox{.7ex}{.}}\log n^*&=\log N+\alpha R+\beta RR+\gamma R^3+\ldots,
\end{aligned}
\]
where $a$, $b$, $c$, $\ldots$ and $\alpha$, $\beta$, $\gamma$, $\ldots$ denote functions of $\theta$.

We then have [$\mathrm dn^*=n^*\mathrm d\log n^*$ or]
\[
(a+2bR+3cRR\ldots)=(N+aR+bRR\ldots)(\alpha+2\beta R+3\gamma RR\ldots)
\]
[and hence]
\[
\begin{aligned}
a&=N\alpha\\
2b&=2N\beta+a\alpha\\
3c&=3N\gamma+2a\beta+b\alpha
\end{aligned}
\]
\begin{center}etc.\end{center}
[or]
\[
\begin{aligned}
a&=N\alpha\\
b&=N\beta+\tfrac12N\alpha\alpha\\
c&=N\gamma+N\alpha\beta+\tfrac16N\alpha^3
\end{aligned}
\]
\begin{center}etc.\end{center}
\vfill\hfill$21^*$\hspace*{2cm}\par
\clearpage
\noindent164\hfill\textsc{Posthumous Papers.}\hfill\mbox{}\par\medskip
\begingroup\small
From the above we now have
\[
\begin{gathered}
\frac{\partial r}{\partial R}=n^*\cos\varphi\\
\frac{\partial r}{R\partial\theta}=-n^*\sin\varphi,\\
\left(\frac{\partial r}{\partial R}\right)^2+\left(\frac{\partial r}{R\partial\theta}\right)^2={n^*}^2;
\end{gathered}
\]
[furthermore, we have
\[
m\frac{\partial(\theta+\psi)}{\partial R}=n^*\sin\varphi,\qquad m\frac{\partial(\theta+\psi)}{R\partial\theta}=n^*\cos\varphi,
\]
where $m\,\mathrm d(\theta+\psi)$ denotes the element of the curve of constant $r$. From this it follows that
\[
\frac{\partial(\theta+\psi)}{\partial R}\cos\varphi-\frac{\partial(\theta+\psi)}{R\partial\theta}\sin\varphi=0
\]
or]
\[
\frac{\partial(\theta+\psi)}{\partial R}.\frac{\partial r}{\partial R}+\frac{\partial(\theta+\psi)}{R\partial\theta}.\frac{\partial r}{R\partial\theta}=0.
\]
[$\psi$ and $\varphi$ denote the angles that the image of the geodesic in the plane makes with $R$ at the starting point and endpoint, respectively.]

From this one finds, on setting
\[
\frac{\partial a}{\partial\theta}=a',\qquad\frac{\partial b}{\partial\theta}=b',\ \text{etc.;}\qquad
\frac{\partial a'}{\partial\theta}=a'',\qquad\frac{\partial b'}{\partial\theta}=b'',\ \text{etc.}
\]
and noting that $a''=-a$ [holds because $a$ has the form $C_1\cos\theta+C_2\sin\theta$],
\[
\begin{aligned}
r&=NR+\tfrac12aRR+\left(\tfrac13b-\frac{a'a'}{24N}\right)R^3+\left(\tfrac14c-\frac{a'b'}{24N}+\frac{aa'a'}{48NN}\right)R^4\ldots;\\
n^*\cos\varphi&=N+aR+\left(b-\frac{a'a'}{8N}\right)RR+\left(c-\frac{a'b'}{6N}+\frac{aa'a'}{12NN}\right)R^3\ldots\\
-n^*\sin\varphi&=\tfrac12a'R+\left(\tfrac13b'+\frac{aa'}{12N}\right)RR
+\left(\tfrac14c'+\frac{ab'}{24N}-\frac{a'b''}{24N}+\frac{{a'}^3}{48NN}-\frac{aaa'}{24NN}\right)R^3\ldots.
\end{aligned}
\]
Thus
\[
\begin{aligned}
-\sin\varphi&=\frac{a'}{2N}R+\left(\frac{b'}{3N}-\frac{5aa'}{12NN}\right)RR\ldots\\
-\varphi&=\frac{a'}{2N}R+\left(\frac{b'}{3N}-\frac{5aa'}{12NN}\right)RR\ldots\\
&=\tfrac12\alpha'R+\left(\tfrac13\beta'-\tfrac1{12}\alpha\alpha'\right)RR\ldots.
\end{aligned}
\]
The above partial differential equation further gives
\[
\begin{aligned}
-\psi&=\frac{a'}{2N}R+\left(\frac{b'}{6N}-\frac{aa'}{12NN}\right)RR\ldots\\
&=\tfrac12\alpha'R+\left(\tfrac16\beta'+\tfrac1{12}\alpha\alpha'\right)RR\ldots.
\end{aligned}
\]
If the positions of the points in the plane are expressed by $x$, $y$, where $x=R\cos\theta$, $y=R\sin\theta$, let
\par\endgroup
\clearpage
\noindent\mbox{}\hfill\textsc{Conformal Mapping of the Spheroid in the Plane.}\hfill165\par\medskip
\begingroup\small
\[
\log n^*=\log N-Ax-By-\tfrac12Cxx-Dxy-\tfrac12Eyy\ldots,
\]
from which we obtain
\[
\begin{array}{rl@{\qquad}rl}
\alpha R&=-Ax-By&\alpha'R&=Ay-Bx\\
\beta RR&=-\tfrac12Cxx-Dxy-\tfrac12Eyy&\beta'RR&=(C-E)xy-D(xx-yy)\\
&\text{etc.}&&\text{etc.}
\end{array}
\]
\[
\begin{aligned}
\varphi&=+\tfrac12Bx+(\tfrac13D+\tfrac1{12}AB)(xx-yy)\\
&\qquad-\tfrac12Ay+(-\tfrac13C+\tfrac13E-\tfrac1{12}AA+\tfrac1{12}BB)xy\ldots\\
\psi&=+\tfrac12Bx+(\tfrac16D-\tfrac1{12}AB)(xx-yy)\\
&\qquad-\tfrac12Ay+(-\tfrac16C+\tfrac16E+\tfrac1{12}AA-\tfrac1{12}BB)xy\ldots;\\[5pt]
r&=N\left(R+\tfrac12\alpha RR+(\tfrac13\beta+\tfrac16\alpha\alpha-\tfrac1{24}\alpha'\alpha')R^3\ldots\right)\\
\log r&=\log NR+\tfrac12\alpha R+\left(\tfrac13\beta+\tfrac1{24}(\alpha\alpha-\alpha'\alpha')\right)RR\ldots\\
&=\log N^0R+\left(\tfrac1{12}\beta+\tfrac1{24}(\alpha\alpha-\alpha'\alpha')\right)RR\ldots\\
&=\log N^0R-\tfrac1{24}(C+BB-AA)xx\\
&\qquad\qquad-\tfrac1{12}(D-2AB)xy\\
&\qquad\qquad-\tfrac1{24}(E+AA-BB)yy
\end{aligned}
\]
\begin{center}etc.,\end{center}
where $N^0$ is the value of $n^*$ at the midpoint of the straight line [so $\log N^0=\log N+\tfrac12\alpha R+\tfrac14\beta RR+\ldots$].

Now let
\[
\begin{aligned}
\mathopen{[}\log n=]\log\frac1{n^*}&=(e+e'x+e''xx+\ldots)(Y+y)^2\\
&\quad+(f+f'x+f''xx+\ldots)(Y+y)^4\\
&\quad+(g+g'x+g''xx+\ldots)(Y+y)^6
\end{aligned}
\]
\begin{center}etc.,\end{center}
with the second coordinate [at the starting point] [being] $=Y$. Then
\[
\begin{aligned}
-\log N&=eYY+fY^4+gY^6\ldots\\
A&=e'YY+f'Y^4+g'Y^6\ldots\\
B&=2eY+4fY^3+6gY^5\ldots\\
\tfrac12C&=e''YY+f''Y^4+g''Y^6\ldots\\
D&=2e'Y+4f'Y^3+6g'Y^5\ldots\\
\tfrac12E&=e+6fYY+15gY^4\ldots
\end{aligned}
\]
\begin{center}etc.\end{center}
\par\endgroup
\clearpage
\noindent166\hfill\textsc{Posthumous Papers.}\hfill\mbox{}\par\medskip
In the mapping of the spherical surface of radius $h$, $n^*$ is independent of $x$, and
\[
\begin{aligned}
\frac1{n^*}&=1+\tfrac12\frac{(Y+y)^2}{hh}+\tfrac1{24}\frac{(Y+y)^4}{h^4}\ldots\\
\log\frac1{n^*}&=\tfrac12\frac{(Y+y)^2}{hh}-\tfrac1{12}\frac{(Y+y)^4}{h^4}\ldots.
\end{aligned}
\]
Thus [we have]
\[
A=C=D=0
\]
[and]
\[
B=\frac{Y}{hh}-\tfrac13\frac{Y^3}{h^4}\ldots.
\]
The term $\tfrac1{12}BBxy$ [in $\varphi$ and $\psi$] therefore cannot exceed $\tfrac1{24}\frac{YY}{h^4}RR$, hence for $R=\lambda.100000\,\mathrm m$, $Y=\mu.400000\,\mathrm m$ [it cannot exceed] $\lambda\lambda.\mu\mu.0''{,}008$.

For $\varphi$ and $\psi$ the terms are [essentially, on the spheroid as well] accounted for by the formula $\tfrac12Bx-\tfrac12Ay$ if, in the two cases, the values of $B$ and $A$ are taken at points on the straight line lying $\frac23$ and $\frac13$ of its length from the starting point, respectively. These values are given above [Art.~15] to sufficient accuracy.

[If $A_{\frac23}$, $B_{\frac23}$ and $A_{\frac13}$, $B_{\frac13}$ are the values of $A$ and $B$ just described, then
\[
\begin{aligned}
\varphi&=\tfrac12B_{\frac23}.x-\tfrac12A_{\frac23}.y+\tfrac13(Dx-Cy)x+\tfrac1{12}(Ax+By)(Bx-Ay)\ldots\\
\psi&=\tfrac12B_{\frac13}.x-\tfrac12A_{\frac13}.y+\tfrac16(Dx-Cy)x+\tfrac1{12}(Ax+By)(-Bx+Ay)\ldots.]
\end{aligned}
\]
\begin{center}[17.]\end{center}
Generalizing the above principles leads to the following treatment.

Let $p$, $q$ be two variable quantities that determine the various points of the curved surface. Let $r$ denote the length of the shortest line and $\psi$ its direction at the start. Finally, let $\int\rho\,\mathrm d\psi$ be the length of the line of constant $r$ and $\mathrm ds$ [the] element of a line on the curved surface, expressed in general by $\sqrt{(A\,\mathrm dp^2+2B\,\mathrm dp\mathrm dq+C\,\mathrm dq^2)}$.

Set
\[
\begin{aligned}
\mathrm dr&=g\,\mathrm dp+h\,\mathrm dq\\
\rho\,\mathrm d\psi&=G\,\mathrm dp+H\,\mathrm dq.
\end{aligned}
\]
\clearpage
\noindent\mbox{}\hfill\textsc{Conformal Mapping of the Spheroid in the Plane.}\hfill167\par\medskip
From this [it follows that]
\[
\begin{aligned}
gg+GG&=A\\
gh+GH&=B\\
hh+HH&=C,
\end{aligned}
\]
thus [we obtain]
\[
(A-gg)(C-hh)=(B-gh)^2
\]
[or]
\[
\begin{array}{r@{\quad}l}
\mathrm I.&\begin{aligned}[t]
AC-BB&=Ahh-2Bgh+Cgg\\
&\left[=A\left(\frac{\partial r}{\partial q}\right)^2-2B\frac{\partial r}{\partial p}\frac{\partial r}{\partial q}+C\left(\frac{\partial r}{\partial p}\right)^2.\right.
\end{aligned}
\end{array}
\]
Furthermore, we have]
\[
\begin{aligned}
Ah-Bg&=G(Gh-Hg)\\
Bh-Cg&=H(Gh-Hg),
\end{aligned}
\]
thus
\[
\frac G\rho(Cg-Bh)+\frac H\rho(Ah-Bg)=0,
\]
i.e.
\[
\begin{array}{r@{\qquad}l}
\mathrm{II}.&\displaystyle\frac{\partial\psi}{\partial p}(Cg-Bh)+\frac{\partial\psi}{\partial q}(Ah-Bg)=0.
\end{array}
\]
If the angles that the lines of constant $p$ or $q$ make with the lines of constant $\psi$ are $\mathrm M$, $\mathrm N$, respectively, then
\[
\begin{array}{rl@{\qquad}rl}
g&=\cos\mathrm N\sqrt A&[G&=\sin\mathrm N\sqrt A\\
h&=\cos\mathrm M\sqrt C&H&=\sin\mathrm M\sqrt C;
\end{array}
\]
\rlap{\hspace{1.2em}\raisebox{-1.1ex}{.}}hence]
\[
B=\cos(\mathrm M-\mathrm N)\sqrt{AC}.
\]
If, for example,
\[
\begin{array}{rl@{\qquad}rl}
p&=R&x&=R\cos\theta\\
q&=\theta&y&=R\sin\theta\\
&&z&=1+tRR+uR^3\ldots
\end{array}
\]
where $t$, $u$ are functions of $\theta$, [then]
\[
\mathrm ds=\sqrt{\{\mathrm dR^2+RR\,\mathrm d\theta^2+\mathrm dz^2\}},
\]
and
\[
A=1+\left(\frac{\partial z}{\partial R}\right)^2,\qquad
B=\frac{\partial z}{\partial R}.\frac{\partial z}{\partial\theta},\qquad
C=RR+\left(\frac{\partial z}{\partial\theta}\right)^2.
\]
[By equation I, if $t'$, $u'$, $\ldots$ are the derivatives of $t$, $u$, $\ldots$ with respect to $\theta$, then
\clearpage
\noindent168\hfill\textsc{Posthumous Papers.}\hfill\mbox{}\par\medskip
\begingroup\small
\[
\begin{aligned}
&(1+t't'RR+2t'u'R^3\ldots)\left(\frac{\partial r}{\partial R}\right)^2
+(1+4ttRR+12tuR^3\ldots)\left(\frac{\partial r}{R\partial\theta}\right)^2\\
&\qquad-2(2tt'RR+(2tu'+3ut')R^3\ldots)\frac{\partial r}{\partial R}.\frac{\partial r}{R\partial\theta}\\
&\quad=1+(4tt+t't')RR+(12tu+2t'u')R^3\ldots,
\end{aligned}
\]
from which it follows that]
\[
r=R\qquad\ast\qquad+\tfrac23ttR^3+\tfrac32tuR^4\ldots.
\]
[Equation II then gives
\[
\begin{aligned}
&(1+(2tt+t't')RR+(6tu+2t'u')R^3\ldots)\frac{\partial\psi}{\partial R}\\
&+(-\tfrac23tt'RR-(\tfrac12tu'+\tfrac32ut')R^3\ldots)\frac{\partial\psi}{R\partial\theta}=0,
\end{aligned}
\]
consequently,
\[
\psi=\theta+\tfrac13tt'RR+(\tfrac12ut'+\tfrac16tu')R^3\ldots.]
\]
\bigskip
\begin{center}
On the Transformation of Coordinates.\par\medskip
[18.]
\end{center}
The fundamental equation is
\[
\mathrm f(x+iy+\omega)-\tfrac12\mathrm f(x+iy)+\tfrac12\mathrm f(x-iy)=\mathrm f(x+\Omega).
\]
We write
\[
\begin{aligned}
\mathrm f'(x)&=a\\
\mathrm f''(x)&=b\\
\mathrm f'''(x)&=c\\
\mathrm f^{\mathrm{IV}}(x)&=d
\end{aligned}
\]
\begin{center}etc.\end{center}
[Then we obtain]
\[
\begin{aligned}
&\mathrm f(x)+a\omega+\tfrac12b(\omega\omega+2iy\omega-yy)+\tfrac16c(\omega^3+3iy\omega\omega-3yy\omega)\\
&\qquad+\tfrac1{24}d(\omega^4+4iy\omega^3-6yy\omega\omega-4iy^3\omega+y^4)\ldots\\
&\quad=\mathrm f(x)+a\Omega+\tfrac12b\Omega\Omega+\tfrac16c\Omega^3+\tfrac1{24}d\Omega^4\ldots
\end{aligned}
\]
[and hence]
\par\endgroup
\clearpage
\noindent\mbox{}\hfill\textsc{Conformal Mapping of the Spheroid in the Plane.}\hfill169\par\medskip
\begingroup\small
\[
\begin{aligned}
x+\Omega&=x-\frac b{2a}yy+\left(\frac d{24a}\mathbin{\overset{\scriptscriptstyle .}{-}}\frac{b^3}{8a^3}\right)y^4\ldots\\
&\quad+\omega\left\{1+\frac ba.iy-\left(\frac c{2a}-\frac{bb}{2aa}\right)yy-\left(\frac d{6a}-\frac{b^3}{2a^3}\right)iy^3\ldots\right\}\\
&\quad+\omega\omega\left\{\left(\frac c{2a}-\frac{bb}{aa}\right)iy-\left(\frac d{4a}-\frac{3bc}{4aa}\right)yy\ldots\right\}\\
&\quad+\omega^3\left\{\left(\frac d{6a}-\frac{bc}{aa}+\frac{b^3}{a^3}\right)iy\ldots\right\}
\end{aligned}
\]
\begin{center}etc.\end{center}
\bigskip
\begin{center}[19.]\end{center}
The expansion is based on the following problem.

If
\[
u-Auu-Bu^3-Cu^4-Du^5-\ldots=p+Aq+Br+Cs+Dt+\ldots,
\]
[where $p$ is of the same order as $u$, $q$ is of order $uu$, etc.,] then
\[
\begin{aligned}
u&=p+A(pp+q)+AA(2p^3+2pq)+A^3(5p^4+6ppq+qq)\\
&\qquad\qquad+B(\ p^3+r)\qquad+AB(5p^4+3ppq+2pr)\\
&\qquad\qquad\qquad\qquad\qquad+C(\ p^4+s)\\
&\quad+\phantom{AA}A^4(14p^5+20p^3q+6pqq)\\
&\quad+AAB(21p^5+20p^3q+6ppr+3pqq+2qr)\\
&\quad+\phantom{A}AC(\ 6p^5+\ 4p^3q+2ps)\\
&\quad+\phantom{A}BB(\ 3p^5+3ppr)\\
&\quad+\phantom{AA}D(\ p^5+t)
\end{aligned}
\]
\begin{center}etc.\end{center}
In general,
\[
u=\sum A^\alpha B^\beta C^\gamma\ldots p^\pi q^\chi r^\rho s^\sigma\ldots.
\frac{\Pi(\alpha+\beta+\gamma+\ldots+\pi+\chi+\rho+\sigma+\ldots-1)}{\Pi(\alpha-\chi).\Pi(\beta-\rho).\Pi(\gamma-\sigma)\ldots\Pi\pi.\Pi\chi.\Pi\rho.\Pi\sigma\ldots},
\]
where
\[
\alpha,\ \beta,\ \gamma,\ \ldots,\ \pi,\ \chi,\ \rho,\ \sigma,\ \ldots,\ \alpha-\chi,\ \beta-\rho,\ \gamma-\sigma,\ \ldots
\]
must be nonnegative integers, and
\[
1+\alpha+2\beta+3\gamma+\ldots=\pi+2\chi+3\rho+4\sigma+\ldots
\]
[holds].
\par\endgroup
\vfill\noindent{\footnotesize IX.}\hfill22\hspace*{2cm}\par
\clearpage
\noindent170\hfill\textsc{Posthumous Papers.}\hfill\mbox{}\par\medskip
We now have
\[
u=\Omega
\]
[and]
\[
\begin{aligned}
\rlap{\hspace{-1.3em}.}p&=-z+(\omega+z)=\omega\\
q&=\phantom{z^3}-(\omega+z)^2\\
r&=z^3-(\omega+z)^3\\
s&=\phantom{z^3}-(\omega+z)^4\\
t&=z^5-(\omega+z)^5
\end{aligned}
\]
\begin{center}etc.\end{center}
\noindent\llap{\raisebox{-.4ex}{.}\,}[to set]. Thus
\begingroup\small
\[
\begin{aligned}
\Omega&=\omega-A(2\omega z+zz)-AA(4\omega\omega z+2\omega zz)\\
&\qquad\qquad\qquad\qquad-B(3\omega\omega z+3\omega zz)\\[5pt]
&\quad-A^3(\ 8\omega^3z\qquad\ast\qquad-4\omega z^3-z^4)\\
&\quad-AB(12\omega^3z+9\omega\omega zz\qquad\ast\qquad\ast\ )\\
&\quad-C(\ 4\omega^3z+6\omega\omega zz+4\omega z^3+z^4)\\[5pt]
&\qquad\qquad-A^4(16\omega^4z-16\omega^3zz-24\omega\omega z^3-6\omega z^4)\\
&\qquad\qquad-AAB(36\omega^4z\qquad\ast\qquad-30\omega\omega z^3-9\omega z^4)\\
&\qquad\qquad-AC(16\omega^4z+16\omega^3zz+8\omega\omega z^3+2\omega z^4)\\
&\qquad\qquad-BB(\ 9\omega^4z+9\omega^3zz\qquad\ast\qquad\ast\ )\\
&\qquad\qquad-D(\ 5\omega^4z+10\omega^3zz+10\omega\omega z^3+5\omega z^4)
\end{aligned}
\]
\begin{center}etc.\end{center}
\par\endgroup
To return to the previous notation [Art.~18], it only remains to set
\[
\begin{aligned}
z&=iy\\[5pt]
A&=-\frac b{2a}\\[5pt]
B&=-\frac c{6a}\\[5pt]
C&=-\frac d{24a}\\[5pt]
D&=-\frac e{120a}
\end{aligned}
\]
\begin{center}etc.\end{center}
\clearpage
\noindent\mbox{}\hfill\textsc{Conformal Mapping of the Spheroid in the Plane.}\hfill171\par\medskip
\begin{center}[20.]\end{center}
On the sphere [of radius $1$, according to p.~144, if $x$ is reckoned positively southward from an arbitrary starting point, we have
\[
\frac{\mathrm d\varphi}{\mathrm dx}=-1,\qquad\mathrm f'(x)=-\frac1{\cos\varphi};
\]
if one sets
\[
\sin\varphi=s,\qquad\cos\varphi=c,]\qquad\operatorname{tang}\varphi=t,
\]
[one therefore obtains
\begingroup\small
\[
\begin{array}{ll@{\quad}l}
\displaystyle\rlap{\hspace{-.3em}\raisebox{1.2ex}{.}}\mathrm f''(x)=+\frac{s}{cc}&\text{and hence}&A=+\tfrac12t\\[6pt]
\displaystyle\mathrm f'''(x)=-\frac{1+ss}{c^3}&&B=-\tfrac16(1+2tt)\\[6pt]
\displaystyle\mathrm f^{\mathrm{IV}}(x)=+\frac{5s+s^3}{c^4}&&C=+\tfrac1{24}(5t+6t^3)\\[6pt]
\displaystyle\mathrm f^{\mathrm V}(x)=-\frac{5+18ss+s^4}{c^5}&&D=-\tfrac1{120}(5+28tt+24t^4)\\[6pt]
\displaystyle\mathrm f^{\mathrm{VI}}(x)=+\frac{61s+58s^3+s^5}{c^6}&&E=+\tfrac1{720}(61t+180t^3+120t^5)\\[6pt]
\displaystyle\mathrm f^{\mathrm{VII}}(x)=-\frac{61+479ss+179s^4+s^6}{c^7}\Big]&&F=-\tfrac1{5040}(61+662tt+1320t^4+720t^6)
\end{array}
\]
\begin{center}etc.;\end{center}
\par\endgroup
[consequently, by Art.~19 or 20,]
\begingroup\footnotesize
\[
\begin{aligned}
x+\Omega&=x+\tfrac12tyy-(\tfrac5{24}t+\tfrac18t^3)y^4\ldots\\
&\quad+\omega\left\{1-\tfrac12(1+tt)yy+(\tfrac5{24}+\tfrac7{12}tt+\tfrac38t^4)y^4\ldots-i\left(ty-(\tfrac56t+\tfrac12t^3)y^3\ldots\right)\right\}\\
&\quad+\omega\omega\left\{\tfrac12tyy\ldots+i\left(\tfrac12y-(\tfrac5{12}+\tfrac14tt)y^3\ldots\right)\right\}\\
&\quad+\omega^3\left\{-(\tfrac16-\tfrac13tt)yy\ldots+i(\tfrac16ty\ldots)\right\}\\
&\quad+\omega^4\left\{\ldots-i(\tfrac1{24}y\ldots)\right\}
\end{aligned}
\]
\begin{center}etc.\end{center}
\par\endgroup
\bigskip
\begin{center}
[Series Relating $\varphi$, $\psi$ and $\omega$.]\par\medskip
[21.]
\end{center}
[For the numerical computation of $\varphi$ from $x$, Art.~1, or of $X$ from $\Phi$, Art.~13, the following equations between $\varphi$ and $\psi$ are used.

For the elliptical meridian arc with semimajor axis $a$ and eccentricity $e$, let the length from the equator to latitude $\varphi$ be $x$. Then we have]
\vfill\hfill$22^*$\hspace*{2cm}\par
\endgroup

\par\clearpage
\noindent172\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\[
\begin{aligned}
\frac{x}{a}={}&\varphi\left\{1-\frac1{2.2}ee-\frac{1.3}{2.2.4.4}e^4-\frac{1.3.3.5}{2.2.4.4.6.6}e^6-\ldots\right\}\\
&-\frac{1.3}{2.4}.ee\sin2\varphi\left\{1+\frac{1.3}{2.6}ee+\frac{1.3.3.5}{2.4.6.8}e^4+\frac{1.3.5.3.5.7}{2.4.6.6.8.10}e^6+\ldots\right\}\\
&+\frac{1.3.3.5}{2.4.6.8}.\tfrac12e^4\sin4\varphi\left\{1+\frac{3.5}{2.10}ee+\frac{3.3.5.5.7}{2.4.10.12}e^4+\frac{3.5.7.5.7.9}{2.4.6.10.12.14}e^6+\ldots\right\}\\
&-\frac{1.3.3.5.5.7}{2.4.6.8.10.12}.\tfrac13e^6\sin6\varphi\left\{1+\frac{5.7}{2.14}ee+\frac{5.7.7.9}{2.4.14.16}e^4+\frac{5.7.9.7.9.11}{2.4.6.14.16.18}e^6+\ldots\right\}
\end{aligned}
\]
{\centering etc.\par}
[or]
\[
\begin{aligned}
&\frac{x}{a}\left\{1+\tfrac14ee+\tfrac7{64}e^4+\tfrac{15}{256}e^6+\tfrac{579}{16384}e^8+\ldots\right\}\\
&\qquad=\varphi-ee\sin2\varphi\left\{\tfrac38+\tfrac3{16}ee+\tfrac{111}{1024}e^4+[\tfrac{141}{2048}e^6+]\ldots\right\}\\
&\qquad\quad+e^4\sin4\varphi\left\{\tfrac{15}{256}+\tfrac{15}{256}ee+[\tfrac{405}{8192}e^4+]\ldots\right\}\\
&\qquad\quad-e^6\sin6\varphi\left\{\tfrac{35}{3072}+[\tfrac{35}{2048}ee+]\ldots\right\}\\
&\qquad\quad[+e^8\sin8\varphi\left\{\tfrac{315}{131072}+\ldots\right\}
\end{aligned}
\]
{\centering etc.]\par}
[Now let \(\psi\) be the latitude on a sphere whose meridian quadrant has the same length as the meridian quadrant of the spheroid, namely \(10\,000\,000\) metres. Let the meridian arcs from the equator to the latitudes \(\varphi\) and \(\psi\) on the spheroid and sphere, respectively, also be equal in length. Then we have
\[
\psi=\frac{x\pi}{20\,000\,000}=\frac{x}{a}\left(1+\tfrac14ee+\tfrac7{64}e^4+\tfrac{15}{256}e^6+\ldots\right).
\]
With the flattening \(\frac1{302{,}68}\), \(\log ee=7{,}819\,3287\), we therefore obtain:]
\[
\begin{array}{@{}r@{\;}r@{\;}l@{\quad}l@{\;}r@{}}
\psi=\varphi-&511''{,}94191&\sin2\varphi&\log\,.\,.\,.\,.&2{,}709\,2207\\
+&0{,}52942&\sin4\varphi&&9{,}723\,80\\
-&0{,}00068&\sin6\varphi&&6{,}833\,33
\end{array}
\]
{\centering etc.\par}
For \(\varphi\) [Göttingen] \(=51^\circ\,31'\,48''{,}7\) we [accordingly] obtain \(\psi=51^\circ\,23'\,29''{,}768\,245\).
[Using the flattening \(\frac1{302{,}78}\), \(\log ee=7{,}819\,1850\), we obtain:]
\[
\begin{array}{@{}r@{\;}r@{\;}l@{\quad}l@{\;}r@{}}
\psi=\varphi-&511''{,}772\,0192&\sin2\varphi&\log\,.\,.\,.\,.&2{,}70907\,65375\\
+&0{,}529\,0745&\sin4\varphi&&9{,}72351\,68\\
-&0{,}000\,6807&\sin6\varphi&&6{,}83295\\
+&0{,}000\,0009&\sin8\varphi&&3{,}97197
\end{array}
\]
{\centering etc.\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill173\par\medskip
{\centering [22.]\par}
If
\[\alpha=\beta-A\sin2\beta-B\sin4\beta-C\sin6\beta-D\sin8\beta\ldots\]
\noindent holds [where \(A\) is of order \(ee\), \(B\) of order \(e^4\), \(C\) of order \(e^6\), and \(D\) of order \(e^8\), then up to and including the eighth order:]
\[
\begin{aligned}
\beta={}&\alpha+\sin2\alpha(A-AB-\tfrac12A^3)\\
&+\sin4\alpha(B+AA-2AC-4AAB-\tfrac43A^4)\\
&+\sin6\alpha(C+3AB+\tfrac32A^3)\\
&+\sin8\alpha(D+2BB+4AC+8AAB+\tfrac83A^4).
\end{aligned}
\]
[The inverse of the series]
\[
\begin{aligned}
\psi={}&\varphi-\sin2\varphi(\tfrac38ee+\tfrac3{16}e^4+\tfrac{111}{1024}e^6+\tfrac{141}{2048}e^8\ldots)\\
&+\sin4\varphi(\tfrac{15}{256}e^4+\tfrac{15}{256}e^6+\tfrac{405}{8192}e^8\ldots)\\
&-\sin6\varphi(\tfrac{35}{3072}e^6+\tfrac{35}{2048}e^8\ldots)\\
&+\sin8\varphi(\tfrac{315}{131072}e^8\ldots)-\text{etc.}
\end{aligned}
\]
[is therefore]
\[
\begin{aligned}
\varphi={}&\psi+\sin2\psi(\tfrac38ee+\tfrac3{16}e^4+\tfrac{213}{2048}e^6+\tfrac{255}{4096}e^8\ldots)\\
&+\sin4\psi(\tfrac{21}{256}e^4+\tfrac{21}{256}e^6+\tfrac{533}{8192}e^8\ldots)\\
&+\sin6\psi(\tfrac{151}{6144}e^6+\tfrac{151}{4096}e^8\ldots)\\
&+\sin8\psi(\tfrac{1097}{131072}e^8\ldots)+\text{etc.}
\end{aligned}
\]
[Since the meridian quadrant \(=10\,000\,000\) metres by assumption, \(1\) metre of the spherical meridian \(=\frac{60.60.90}{10\,000\,000}\) arcseconds \(=0''{,}0324\). If \(\psi_0\) corresponds to the origin of coordinates, then the abscissa \(x\), with \(x\) positive southwards, corresponds to the geographical latitude
\[\psi=\psi_0-0''{,}0324\,x.\]
For the flattening \(\frac1{302{,}68}\) we have:]
\[
\begin{array}{@{}r@{\;}r@{\;}l@{\quad}l@{\;}r@{}}
\varphi=\psi+&511''{,}94157&\sin2\psi&\log\,.\,.\,.&2{,}709\,2204\\
+&0{,}74092&\sin4\psi&&9{,}869\,77\\
+&0{,}00147&\sin6\psi&&7{,}167\,21
\end{array}
\]
{\centering etc.\par}

\par\clearpage
\noindent174\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
{\centering [23.]\par}
Let the following relation hold between the true latitude \(\varphi\) and the fictitious latitude \(\omega\)
\[
\frac{\mathrm d\omega}{\cos\omega}=\frac{\mathrm d\varphi}{\cos\varphi}.\frac{1-ee}{1-ee\sin\varphi^2},
\]
\noindent from which, on setting
\[\sin\varphi=x,\qquad\sin\omega=y\]
\noindent we obtain:
\[
\frac{\mathrm dy}{(1-ee)(1-yy)}=\frac{\mathrm dx}{(1-eexx)(1-xx)},
\]
\noindent hence, if \(x\) and \(y\) are to vanish together,
\[
\begin{aligned}
&y+\tfrac13y^3+\tfrac15y^5+\tfrac17y^7+\tfrac19y^9\ldots\\
&\qquad=(1-ee)x+\tfrac13(1-e^4)x^3+\tfrac15(1-e^6)x^5+\tfrac17(1-e^8)x^7+\tfrac19(1-e^{10})x^9\ldots\\
&\qquad=z.
\end{aligned}
\]
From this, by inversion, [we obtain]
\[
\begin{aligned}
x={}&\frac{z}{1-ee}-\frac{1+ee}{3}\left(\frac{z}{1-ee}\right)^3+\frac{2+7ee+2e^4}{15}\left(\frac{z}{1-ee}\right)^5\\
&-\frac{17+129ee+129e^4+17e^6}{315}\left(\frac{z}{1-ee}\right)^7\\
&+\frac{62+824ee+1776e^4+824e^6+62e^8}{2835}\left(\frac{z}{1-ee}\right)^9
\end{aligned}
\]
{\centering etc.\par}
Substituting the value of \(z\) gives
\[
\begin{aligned}
x={}&\frac{y}{1-ee}-\frac{(3-ee)ee}{3}\left(\frac{y}{1-ee}\right)^3+\frac{(25-17ee+3e^4)e^4}{15}\left(\frac{y}{1-ee}\right)^5\\
&-\frac{(1008-1039ee+368e^4-45e^6)e^6}{315}\left(\frac{y}{1-ee}\right)^7\\
&+\frac{(18621-25758ee+13708e^4-3338e^6+315e^8)e^8}{2835}\left(\frac{y}{1-ee}\right)^9
\end{aligned}
\]
{\centering etc.\par}
If we put
\[\frac{ee}{1-ee}=\delta,\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill175\par\medskip
\noindent this expression takes the following form:
\[
\begin{aligned}
x=(1+\delta)\biggl\{y&-\frac{3\delta+2\delta\delta}{3}y^3+\frac{25\delta\delta+33\delta^3+11\delta^4}{15}y^5\\
&-\frac{1008\delta^3+1985\delta^4+1314\delta^5+292\delta^6}{315}y^7\\
&+\frac{18621\delta^4+48726\delta^5+48160\delta^6+21288\delta^7+3548\delta^8}{2835}y^9\text{ etc.}\biggr\}.
\end{aligned}
\]
It also follows that
\[
\begin{aligned}
xx=(1+\delta)^2\biggl\{yy&-\frac{6\delta+4\delta\delta}{3}y^4+\frac{195\delta\delta+258\delta^3+86\delta^4}{45}y^6\\
&-\frac{3066\delta^3+6056\delta^4+4014\delta^5+892\delta^6}{315}y^8\\
&+\frac{316305\delta^4+830340\delta^5+822217\delta^6+363738\delta^7+60623\delta^8}{14175}y^{10}\text{ etc.}\biggr\}
\end{aligned}
\]
[and, on further multiplying the resulting expression for \(1-xx\) by \((1-yy)(1+yy+y^4+y^6+\ldots)\),]
\[
\begin{aligned}
1-xx=(1-yy)\biggl\{1&-(2\delta+\delta\delta)yy+\frac{13\delta\delta+14\delta^3+4\delta^4}{3}y^4\\
&-\frac{438\delta^3+737\delta^4+430\delta^5+86\delta^6}{45}y^6\\
&+\frac{7029\delta^4+16182\delta^5+14374\delta^6+5798\delta^7+892\delta^8}{315}y^8\text{ etc.}\biggr\}.
\end{aligned}
\]
From this, furthermore,
\[
\begin{aligned}
\sqrt{\frac{1-xx}{1-yy}}=\frac{\cos\varphi}{\cos\omega}={}&1-\frac{2\delta+\delta\delta}{2}yy+\frac{40\delta\delta+44\delta^3+13\delta^4}{24}y^4\\
&-\frac{2304\delta^3+3976\delta^4+2390\delta^5+493\delta^6}{720}y^6
\end{aligned}
\]
{\centering etc.\par}
Now, since
\[
\begin{aligned}
\frac{1-ee\sin\varphi^2}{1-ee}=1+\delta\cos\varphi^2=[(1+\delta)-\delta xx={}]\,(1+\delta)\biggl\{1&-(\delta+\delta\delta)yy+\frac{6\delta\delta+10\delta^3+4\delta^4}{3}y^4\\
&-\frac{195\delta^3+453\delta^4+344\delta^5+86\delta^6}{45}y^6\text{ etc.}\biggr\},
\end{aligned}
\]
\noindent it follows that
\[
\begin{aligned}
\frac{\mathrm d\varphi}{\mathrm d\omega}=(1+\delta)\biggl\{1&-\frac{4\delta+3\delta\delta}{2}yy+\frac{112\delta\delta+160\delta^3+57\delta^4}{24}y^4\\
&-\frac{8064\delta^3+16864\delta^4+11764\delta^5+2739\delta^6}{720}y^6\text{ etc.}\biggr\}.
\end{aligned}
\]
Accordingly, integration gives
\[ [\varphi=\omega+c_1\sin\omega\cos\omega+c_2\sin\omega^3\cos\omega+c_3\sin\omega^5\cos\omega\ldots,\]

\par\clearpage
\noindent176\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\noindent hence,] since
\[
\begin{gathered}
\mathrm d(\sin\omega\cos\omega)=(1-2yy)\mathrm d\omega,\qquad
\mathrm d(\sin\omega^3\cos\omega)=(3yy-4y^4)\mathrm d\omega,\\
\mathrm d(\sin\omega^5\cos\omega)=(5y^4-6y^6)\mathrm d\omega,\text{ etc.}
\end{gathered}
\]
\noindent hold,
\[
[\frac{\mathrm d\varphi}{\mathrm d\omega}=1+c_1+(-2c_1+3c_2)yy+(-4c_2+5c_3)y^3+(-6c_3+7c_4)y^4\ldots.
\]
Comparison with the preceding expression for \(\frac{\mathrm d\varphi}{\mathrm d\omega}\) gives the values of the coefficients \(c_1,c_2,c_3,\ldots\) and thus yields]
\[
\begin{aligned}
\varphi={}&\omega+\delta\sin\omega\cos\omega-\frac{7\delta\delta+3\delta^3}{6}\sin\omega^3\cos\omega\\
&+\frac{224\delta^3+217\delta^4+57\delta^5}{120}\sin\omega^5\cos\omega\\
&-\frac{17116\delta^4+26576\delta^5+14503\delta^6+2739\delta^7}{5040}\sin\omega^7\cos\omega
\end{aligned}
\]
{\centering etc.\par}
\bigskip
{\centering [24.]\par}
The inverse problem is easier, [where \(\omega\) is the quantity that the equation
\[
\frac{\mathrm d\omega}{\mathrm d\varphi}=\sqrt{\frac{1-yy}{1-xx}}.\frac{1-ee}{1-eexx}
\]
\noindent is to be solved for,] and the result is as follows:
\[
\begin{aligned}
\omega={}&\varphi-ee\sin\varphi\cos\varphi-\frac{5e^4-e^6}{6}\sin\varphi^3\cos\varphi\\
&-\frac{104e^6-45e^8+5e^{10}}{120}\sin\varphi^5\cos\varphi
-\frac{4948e^8[-3360e^{10}+777e^{12}-61e^{14}]}{5040}\sin\varphi^7\cos\varphi
\end{aligned}
\]
{\centering etc.\par}
Furthermore, if \(\psi\) is proportional to the arc, the latter \(=K\psi\), [where]
\[K=a(1-\tfrac14ee-\tfrac3{64}e^4-\tfrac5{256}e^6-\tfrac{175}{16384}e^8\ldots),\]
[and by Art.~22]
\[
\begin{aligned}
\psi={}&\varphi-\sin\varphi\cos\varphi(\tfrac34ee+\tfrac9{64}e^4+\tfrac{13}{256}e^6+\tfrac{381}{16384}e^8\ldots)\\
&-\sin\varphi^3\cos\varphi(\tfrac{15}{32}e^4+\tfrac5{48}e^6+\tfrac{335}{8192}e^8\ldots)\\
&-\sin\varphi^5\cos\varphi(\tfrac{35}{96}e^6+\tfrac{175}{2048}e^8\ldots)\\
&-\sin\varphi^7\cos\varphi(\tfrac{315}{1024}e^8\ldots)
\end{aligned}
\]
{\centering etc.;\par}
[consequently, we first obtain:]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill177\par\medskip
\[
\begin{aligned}
\psi={}&\omega+\sin\varphi\cos\varphi(\tfrac14ee-\tfrac9{64}e^4-\tfrac{15}{256}e^6-\tfrac{381}{16384}e^8\ldots)\\
&+\sin\varphi^3\cos\varphi(\tfrac{35}{96}e^4-\tfrac{13}{48}e^6-\tfrac{335}{8192}e^8\ldots)\\
&+\sin\varphi^5\cos\varphi(\tfrac{211}{480}e^6-\tfrac{913}{2048}e^8\ldots)\\
&+\sin\varphi^7\cos\varphi(\tfrac{217447}{322560}e^8\ldots)
\end{aligned}
\]
{\centering etc.\par}
Here it suffices [following pp.~174 and 175] to put:
\[
\begin{aligned}
\mathopen{[}x={}]\sin\varphi={}&\sin\omega\left\{(1+ee+e^4+e^6)-\frac{3ee+8e^4+15e^6}{3}yy+\frac{25e^4+108e^6}{15}y^4-\frac{16e^6}{5}y^6\right\}\\
\cos\varphi={}&\cos\omega\left\{1-\frac{2ee+3e^4+4e^6}{2}yy+\frac{10e^4+31e^6}{6}y^4-\frac{16e^6}{5}y^6\right\},
\end{aligned}
\]
[hence]
\[
\begin{aligned}
\sin\varphi\cos\varphi=\sin\omega\cos\omega\biggl\{1+ee+e^4+e^6&-\frac{12ee+31e^4+57e^6}{6}yy\\
&+\frac{65e^4+273e^6}{15}y^4-\frac{146}{15}e^6y^6\biggr\}
\end{aligned}
\]
\[
\begin{aligned}
\sin\varphi^3\cos\varphi&=\sin\omega^3\cos\omega\biggl\{1+3ee+6e^4-\biggl[\frac{8ee+37e^4}{2}yy+\frac{38}{3}e^4y^4\biggr\}\\
\sin\varphi^5\cos\varphi&=\sin\omega^5\cos\omega\{1+5ee-6eeyy\}\\
\sin\varphi^7\cos\varphi&=\sin\omega^7\cos\omega.
\end{aligned}
\]
This gives:
\[
\begin{aligned}
\psi={}&\omega+\sin\omega\cos\omega(\tfrac14ee+\tfrac7{64}e^4+\tfrac{15}{256}e^6+\tfrac{579}{16384}e^8\ldots)\\
&-\sin\omega^3\cos\omega(\tfrac{13}{96}e^4+\tfrac3{16}e^6+\tfrac{1743}{8192}e^8\ldots)\\
&+\sin\omega^5\cos\omega(\tfrac{61}{480}e^6+\tfrac{10111}{30720}e^8\ldots)\\
&-\sin\omega^7\cos\omega(\tfrac{49561}{322560}e^8\ldots)
\end{aligned}
\]
{\centering etc.\par}
or]
\[
\begin{aligned}
\psi={}&\omega+\sin2\omega(\tfrac18ee+\tfrac1{48}e^4+\tfrac7{3072}e^6-\tfrac{83}{92160}e^8\ldots)\\
&+\sin4\omega(\tfrac{13}{768}e^4+\tfrac{29}{3840}e^6+\tfrac{833}{368640}e^8\ldots)\\
&+\sin6\omega(\tfrac{61}{15360}e^6+\tfrac{221}{71680}e^8\ldots)\\
&+\sin8\omega(\tfrac{49561}{41287680}e^8\ldots)
\end{aligned}
\]
{\centering etc.\par}
[From the final formula of Art.~23 we obtain]
\par\noindent{\small IX.}\hfill{\small23}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent178\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\[
\begin{aligned}
\varphi={}&\omega+\sin2\omega(\tfrac12\delta-\tfrac7{24}\delta\delta+\tfrac16\delta^3-\tfrac4{45}\delta^4\ldots)\\
&+\sin4\omega(\tfrac7{48}\delta\delta-\tfrac{41}{240}\delta^3+\tfrac{335}{2304}\delta^4\ldots)\\
&+\sin6\omega(\tfrac7{120}\delta^3-\tfrac{23}{224}\delta^4\ldots)\\
&+\sin8\omega(\tfrac{4279}{161280}\delta^4\ldots)
\end{aligned}
\]
{\centering etc.\par}
\[\delta=\frac{ee}{1-ee}\]
[and from the first formula of this article:]
\[
\begin{aligned}
\omega={}&\varphi-\sin2\varphi(\tfrac12ee+\tfrac5{24}e^4+\tfrac3{32}e^6+\tfrac{281}{5760}e^8\ldots)\\
&+\sin4\varphi(\tfrac5{48}e^4+\tfrac7{80}e^6+\tfrac{697}{11520}e^8\ldots)\\
&-\sin6\varphi(\tfrac{13}{480}e^6+\tfrac{461}{13440}e^8\ldots)\\
&+\sin8\varphi(\tfrac{1237}{161280}e^8\ldots)
\end{aligned}
\]
{\centering etc.\par}
\bigskip
{\centering [25.]\par}
[If we set
\[\tfrac14e=f,\]
\noindent hence
\[f=\frac{\sqrt{2n-1}}{4n},\]
\noindent where \(\frac1n\) denotes the flattening, we then obtain [by Arts.~22 and 24]:]
\[
\begin{aligned}
\psi={}&\varphi-(6ff+48f^4+444f^6+4512f^8\ldots)\sin2\varphi\\
&+(15f^4+240f^6+3240f^8\ldots)\sin4\varphi\\
&-(\tfrac{140}{3}f^6+1120f^8\ldots)\sin6\varphi\\
&+(\tfrac{315}{2}f^8\ldots)\sin8\varphi
\end{aligned}
\]
{\centering etc.\par}
[According to p.~172 or 176, \(a(1-\tfrac14ee-\tfrac3{64}e^4\ldots)\mathrm d\psi=\mathrm dx\), hence]
\[
\frac{\mathrm d\psi}{\mathrm d\varphi}(1-4ff-12f^4-80f^6-700f^8\ldots)=\frac{1-16ff}{(1-16ff\sin\varphi^2)^{\frac32}},
\]
[Furthermore,]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill179\par\medskip
\[
\begin{aligned}
\varphi={}&\psi+(6ff+48f^4+426f^6+4080f^8\ldots)\sin2\psi\\
&+(21f^4+336f^6+4264f^8\ldots)\sin4\psi\\
&+(\tfrac{302}{3}f^6+2416f^8\ldots)\sin6\psi\\
&+(\tfrac{1097}{2}f^8\ldots)\sin8\psi
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
\varphi={}&\omega+(8ff+\tfrac{160}{3}f^4+\tfrac{1024}{3}f^6+\tfrac{106496}{45}f^8\ldots)\sin2\omega\\
&+(\tfrac{112}{3}f^4+\tfrac{7424}{15}f^6+\tfrac{207616}{45}f^8\ldots)\sin4\omega\\
&+(\tfrac{3584}{15}f^6+\tfrac{165888}{35}f^8\ldots)\sin6\omega\\
&+(\tfrac{547712}{315}f^8\ldots)\sin8\omega
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
\omega={}&\varphi-(8ff+\tfrac{160}{3}f^4+384f^6+\tfrac{143872}{45}f^8\ldots)\sin2\varphi\\
&+(\tfrac{80}{3}f^4+\tfrac{1792}{5}f^6+\tfrac{178432}{45}f^8\ldots)\sin4\varphi\\
&-(\tfrac{1664}{15}f^6+\tfrac{236032}{105}f^8\ldots)\sin6\varphi\\
&+(\tfrac{158336}{315}f^8\ldots)\sin8\varphi
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
\psi={}&\omega+(2ff+\tfrac{16}{3}f^4+\tfrac{28}{3}f^6-\tfrac{2656}{45}f^8\ldots)\sin2\omega\\
&+(\tfrac{13}{3}f^4+\tfrac{464}{15}f^6+\tfrac{6664}{45}f^8\ldots)\sin4\omega\\
&+(\tfrac{244}{15}f^6+\tfrac{7072}{35}f^8\ldots)\sin6\omega\\
&+(\tfrac{49561}{630}f^8\ldots)\sin8\omega
\end{aligned}
\]
{\centering etc.\par}
[and from this, using the formula at the top of p.~173:]
\[
\begin{aligned}
\omega={}&\psi-(2ff+\tfrac{16}{3}f^4+14f^6-\tfrac{272}{45}f^8\ldots)\sin2\psi\\
&-(\tfrac13f^4+\tfrac{48}{5}f^6+\tfrac{4472}{45}f^8\ldots)\sin4\psi\\
&-(\tfrac{34}{15}f^6+\tfrac{4528}{105}f^8\ldots)\sin6\psi\\
&-(\tfrac{4397}{630}f^8\ldots)\sin8\psi
\end{aligned}
\]
{\centering etc.\par}
\par\noindent\null\hfill{\small23*}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent180\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
{\centering [26.]\par\medskip On the calculation of \(\log\cos\varphi\).\par}
If
\[p=q+h\sin q,\]
\noindent then
\[\log\sin p=\log\sin q+h\cos q-\tfrac12hh+\tfrac13h^3\cos q-\tfrac1{12}h^4(1+2\cos q^2)\ldots.\]
[The logarithms here, as in Art.~27, are hyperbolic.]

Thus, setting
\[h=a\cos q+b\cos3q+c\cos5q+d\cos7q\ldots\]
\noindent gives
\[
\begin{aligned}
\log\sin p={}&\log\sin q\\
&+(\tfrac12a-\tfrac14aa+\tfrac18a^3-\tfrac1{12}a^4+\tfrac18aab-\tfrac14bb\ldots)\\
&+\cos2q(\tfrac12a-\tfrac14aa+\tfrac12b-\tfrac12ab+\tfrac16a^3-\tfrac{23}{192}a^4+\tfrac38aab\ldots)\\
&+\cos4q(\tfrac12b-\tfrac12ab+\tfrac12c+\tfrac1{24}a^3-\tfrac1{24}a^4+\tfrac38aab-\tfrac12ac\ldots)\\
&+\cos6q(\tfrac12c-\tfrac1{192}a^4+\tfrac18aab-\tfrac12ac-\tfrac14bb+\tfrac12d\ldots)\\
&+\cos8q(\tfrac12d\ldots)
\end{aligned}
\]
{\centering etc.\par}
In our case we put [\(p=90^\circ-\varphi\) and \(q=90^\circ-\psi\). Then, starting from the second series relating \(\varphi\) and \(\psi\) in Art.~25, we obtain:]
\[
\begin{aligned}
a&=-12ff-54f^4-\frac{1144}{3}f^6-3367f^8\ldots\\
b&=\phantom{-12ff-}+42f^4+\frac{1412}{3}f^6+4793f^8\ldots\\
c&=\phantom{-12ff-54f^4}-\frac{604}{3}f^6-3735f^8\ldots\\
d&=\phantom{-12ff-54f^4-\frac{1144}{3}f^6}+1097f^8\ldots
\end{aligned}
\]
{\centering etc.\par}
Thus:
\[
\begin{aligned}
\log\cos\varphi={}&\log\cos\psi-6ff-63f^4-\tfrac{2192}{3}f^6-\tfrac{18059}{2}f^8\ldots\\
&+(6ff+42f^4+\tfrac{946}{3}f^6+2450f^8\ldots)\cos2\psi\\
&+(21f^4+\tfrac{944}{3}f^6+3711f^8\ldots)\cos4\psi\\
&+(\tfrac{302}{3}f^6+2320f^8\ldots)\cos6\psi\\
&+(\tfrac{1097}{2}f^8\ldots)\cos8\psi
\end{aligned}
\]
{\centering etc.\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill181\par\medskip
{\centering [27.]\par\medskip
\(\left[\text{Calculation of }\log(1-ee\sin\varphi^2),\quad
\log\frac{(1-ee\sin\varphi^2)^2}{aa(1-ee)}\text{ and }\frac{a\cos\varphi}{\sqrt{1-ee\sin\varphi^2}}.\right]\)\par}
We also have [by taking the expansion
\[
\begin{aligned}
\sin\varphi={}&(1+3ff+15f^4+87f^6+528f^8\ldots)\sin\psi\\
&+(3ff+30f^4+264f^6+2235f^8\ldots)\sin3\psi\\
&+(15f^4+\tfrac{790}{3}f^6+3360f^8\ldots)\sin5\psi\\
&+(\tfrac{259}{3}f^6+2184f^8\ldots)\sin7\psi\\
&+(531f^8\ldots)\sin9\psi
\end{aligned}
\]
{\centering etc.\par}
\noindent into account:]
\[
\begin{aligned}
\log(1-ee\sin\varphi^2)={}&-8ff-96f^4-\tfrac{3584}{3}f^6-15424f^8\ldots\\
&+(8ff+64f^4+520f^6+4288f^8\ldots)\cos2\psi\\
&+(32f^4+512f^6+\tfrac{18944}{3}f^8\ldots)\cos4\psi\\
&+(\tfrac{488}{3}f^6+3904f^8\ldots)\cos6\psi\\
&+(\tfrac{2752}{3}f^8\ldots)\cos8\psi
\end{aligned}
\]
{\centering etc.\par}
\noindent and for the logarithm of the measure of curvature:
\[
\begin{aligned}
-2\log a\qquad\ast\quad&-64f^4-1024f^6-14464f^8\ldots\\
&+(16ff+128f^4+1040f^6+8576f^8\ldots)\cos2\psi\\
&+(64f^4+1024f^6+\tfrac{37888}{3}f^8\ldots)\cos4\psi\\
&+(\tfrac{976}{3}f^6+7808f^8\ldots)\cos6\psi\\
&+(\tfrac{5504}{3}f^8\ldots)\cos8\psi
\end{aligned}
\]
{\centering etc.\par}
[For the measure of curvature itself we obtain:]
\[
\begin{aligned}
\frac1{aa}.\frac{(1-16ff\sin\varphi^2)^2}{1-16ff}=\frac1{aa}\biggl\{1&+(16ff+128f^4+1040f^6+8576f^8\ldots)\cos2\psi\\
&+(128f^4+2048f^6+\tfrac{74752}{3}f^8\ldots)\cos4\psi\\
&+(1008f^6+24192f^8\ldots)\cos6\psi\\
&+(\tfrac{23552}{3}f^8\ldots)\cos8\psi\text{ etc.}\biggr\}
\end{aligned}
\]

\par\clearpage
\noindent182\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
It remains to expand \(\frac{a\cos\varphi}{\sqrt{1-ee\sin\varphi^2}}\), which is obtained from the formula \(-\int\mathrm{d}\psi.\sin\varphi\) [multiplied by the factor \(K=a(1-4ff-12f^4-80f^6-700f^8\ldots)\)].

From this we have found the following value:
\[
\begin{aligned}
\left[\frac{a\cos\varphi}{K\sqrt{1-ee\sin\varphi^2}}={}\right]
&\,(1+3ff+15f^4+87f^6+528f^8\ldots)\cos\psi\\
&+(ff+10f^4+88f^6+745f^8\ldots)\cos3\psi\\
&+\left(3f^4+\frac{158}{3}f^6+672f^8\ldots\right)\cos5\psi\\
&+\left(\frac{37}{3}f^6+312f^8\ldots\right)\cos7\psi\\
&+(59f^8\ldots)\cos9\psi
\end{aligned}
\]
{\centering etc.\par}
\bigskip
{\centering [28.]\par}
[For \(n=302{,}78\) we have]
\[
\log ff=6{,}615\,0650.573
\]
\[
\begin{array}{@{}r@{\;}c@{\;}l@{\qquad}r@{\;}c@{\;}r@{}}
[\text{or }\log ff\dfrac{2.10^7}{\pi}&=&3{,}418\,9451.803;&[\dfrac{2.10^7}{\pi}ff&=&2623{,}887\,3172\\[3pt]
\log f^4\quad\text{»}&=&0{,}034\,0102.376;&\text{»}\quad f^4&=&1{,}081\,4594\\
\log f^6\quad\text{»}&=&6{,}649\,0752.949-10;&\text{»}\quad f^6&=&0{,}000\,4457\\
\log f^8\quad\text{»}&=]&3{,}264\,1403.522-10;&\text{»}\quad f^8&=]&0{,}000\,0002.
\end{array}
\]
[For the following table, however, it was assumed that]
\[
\log\frac{2.10^7}{\pi}ff=3{,}418\,9411.803;\qquad
\frac{2.10^7}{\pi}ff=2623{,}863\,1498,
\]
\noindent [to which \(n=302{,}7827\ldots\) would correspond. For this value of \(ff\), the following relations hold between \(\psi,\varphi\) and \(\omega\) when these quantities are measured in metres, that is, in \(10\,000\,000\)ths of the quadrant:]
\[
\begin{aligned}
\varphi-\psi={}&15795^{\mathrm{m}}{,}278\,6227\sin2\psi\\
&+22{,}860\,7756\sin4\psi\\
&+0{,}045\,3131\sin6\psi\\
&+0{,}000\,1008\sin8\psi
\end{aligned}
\]
{\centering etc.\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill183\par\medskip
\[
\begin{aligned}
\omega-\psi={}&-5253^{\mathrm{m}}{,}500\,2000\sin2\psi\\
&-0{,}364\,7702\sin4\psi\\
&-0{,}001\,0182\sin6\psi\\
&-0{,}000\,0013\sin8\psi
\end{aligned}
\]
{\centering etc.\par}
[The table on p.~184 was calculated using these two equations. The other relations between \(\psi,\varphi\) and \(\omega\) are:]
\[
\begin{aligned}
\psi-\omega={}&+5253^{\mathrm{m}}{,}498\,1263\sin2\omega\\
&+4{,}700\,0528\sin4\omega\\
&+0{,}007\,2875\sin6\omega\\
&+0{,}000\,0145\sin8\omega
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
\omega-\varphi={}&-21048^{\mathrm{m}}{,}753\,7173\sin2\varphi\\
&+28{,}998\,8622\sin4\varphi\\
&-0{,}049\,9078\sin6\varphi\\
&+0{,}000\,0923\sin8\varphi
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
\varphi-\omega={}&+21048^{\mathrm{m}}{,}734\,5472\sin2\omega\\
&+40{,}595\,1921\sin4\omega\\
&+0{,}107\,3684\sin6\omega\\
&+0{,}000\,3194\sin8\omega
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
\psi-\varphi={}&-15795^{\mathrm{m}}{,}286\,7250\sin2\varphi\\
&+16{,}329\,1611\sin4\varphi\\
&-0{,}021\,0061\sin6\varphi\\
&+0{,}000\,0289\sin8\varphi
\end{aligned}
\]
{\centering etc.\par}
The radius of the equator [is then, when \(ff,f^4,\ldots\) are already expressed in metres,]
\[
\frac{20\,000\,000}{\pi}+4ff+28f^4+240f^6+2316f^8+24240f^{10}+\ldots
=637\,6723{,}563\,9821\,\mathrm{m}.
\]

\par\clearpage
\noindent184\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
{\small\GaussNewcommand{\arraystretch}{.82}
\[\begin{array}{|r|r|r|r|r|r|r|}\hline
\rule{0pt}{2.1ex}\psi&\varphi&\multicolumn{2}{c|}{\text{diff.}}&\omega&\multicolumn{2}{c|}{\text{diff.}}\\
\rule[-3.6pt]{0pt}{3.6pt}\text{(metres)}&\text{(metres)}&\multicolumn{2}{c|}{}&\text{(metres)}&\multicolumn{2}{c|}{}\\\hline\hline
\rule{0pt}{2.5ex}578\,0000&579\,5312{,}62571&&&577\,4903{,}61218&&\\
&&9987{,}75983&&&10004{,}03110&\\
579\,0000&580\,5300{,}38554&&15068&578\,4907{,}64328&&5026\\
\cline{1-2}\cline{5-5}
&&60915&&&08136&\\
580\,0000&581\,5287{,}99469&&56&579\,4911{,}72464&&21\\
&&45859&&&13157&\\
581\,0000&582\,5275{,}45328&&42&580\,4915{,}85621&&17\\
&&30817&&&18174&\\
582\,0000&583\,5262{,}76145&&31&581\,4920{,}03795&&13\\
&&15786&&&23187&\\
583\,0000&584\,5249{,}91931&&17&582\,4924{,}26982&&10\\
&&9987{,}00769&&&28197&\\
584\,0000&585\,5236{,}92700&&15004&583\,4928{,}55179&&04\\
\cline{1-2}\cline{5-5}
&&9986{,}85765&&&33201&\\
585\,0000&586\,5223{,}78465&&14990&584\,4932{,}88380&&5001\\
&&70775&&&38202&\\
586\,0000&587\,5210{,}49240&&78&585\,4937{,}26582&&4996\\
&&55797&&&43198&\\
587\,0000&588\,5197{,}05037&&63&586\,4941{,}69780&&91\\
&&40834&&&48189&\\
588\,0000&589\,5183{,}45871&&50&587\,4946{,}17969&&88\\
&&25884&&&53177&\\
589\,0000&590\,5169{,}71755&&35&588\,4950{,}71146&&83\\
\cline{1-2}\cline{5-5}
&&9986{,}10949&&&58160&\\
590\,0000&591\,5155{,}82704&&22&589\,4955{,}29306&&78\\
&&9985{,}96027&&&63138&\\
591\,0000&592\,5141{,}78731&&14908&590\,4959{,}92444&&74\\
&&81119&&&68112&\\
592\,0000&593\,5127{,}59850&&14893&591\,4964{,}60556&&69\\
&&66226&&&73081&\\
593\,0000&594\,5113{,}26076&&78&592\,4969{,}33637&&64\\
&&51348&&&78045&\\
594\,0000&595\,5098{,}77424&&64&593\,4974{,}11682&&60\\
\cline{1-2}\cline{5-5}
&&36484&&&83005&\\
595\,0000&596\,5084{,}13908&&50&594\,4978{,}94687&&55\\
&&21634&&&87960&\\
596\,0000&597\,5069{,}35542&&33&595\,4983{,}82647&&50\\
&&9985{,}06801&&&92910&\\
597\,0000&598\,5054{,}42343&&20&596\,4988{,}75557&&46\\
&&9984{,}91981&&&10004{,}97856&\\
598\,0000&599\,5039{,}34324&&14804&597\,4993{,}73413&&40\\
&&77177&&&10005{,}02796&\\
599\,0000&600\,5024{,}11501&&14788&598\,4998{,}76209&&4935\\
\cline{1-2}\cline{5-5}
&&9984{,}62389&&&10005{,}07731&\\
600\,0000&601\,5008{,}73890&&&599\,5003{,}83940&&\\
\end{array}\]
}
\begin{center}[The table is based on the flattening \(\frac1{302{,}7827\ldots}\).]\end{center}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill185\par\medskip
{\centering [29.]\par\medskip
Calculation of the [plane rectangular] coordinates [from the geographical\\
coordinates using the series relating \(\varphi,\psi\) and \(\omega\)].\par\smallskip
Test calculation for Varel.\par}
\[
\left.\begin{aligned}
\lambda&=1^\circ\,48'\,24''{,}7109\\
\Phi&=53^\circ\,23'\,57''{,}0322
\end{aligned}\right\}\quad
\begin{gathered}
\text{[Coordinates of Varel. For Göttingen,}\\
\lambda=0\text{ is assumed.]}
\end{gathered}
\]
\[
\left[=\frac{53{,}399\,175\,611}{90}.10^7\right]=5933241{,}735\,\mathrm{m}.
\]
From this [by looking up the value of \(\Phi\) in the column for \(\varphi\) in the preceding table and reading off the corresponding \(\omega\):]
\[
\Omega=5913075{,}164\,\mathrm{m}=53^\circ\,13'\,3''{,}6353.
\]
[\(\Omega\) can also be calculated from the series for \(\omega-\varphi\), p.~183.

Now let \(x',y'\) be the rectangular coordinates of the point in the plane corresponding to the point \(\Omega,\lambda\) on the sphere with the same meridian circumference as the spheroid, when the sphere is mapped conformally onto the plane in such a way that the meridian \(\lambda=0\) becomes the principal meridian. Thus \(\mathrm{f}(x'+iy')=\int\frac{\mathrm{d}\Omega}{\cos\Omega}+i\lambda=\log\operatorname{hyp}\operatorname{tang}(45^\circ+\frac12\Omega)+i\lambda\). To calculate \(x',y'\), one can use the formulas for \textsc{Mercator}'s projection:
\[
\begin{gathered}
\operatorname{tang}c=\operatorname{tang}\lambda\sin\Omega\\
\sin Q=\sin\lambda\cos\Omega\\
\operatorname{tang}Q=\frac{\sin c}{\operatorname{tang}\Omega}\,]\\
\operatorname{tang}\tfrac12(x'-\Omega)=\operatorname{tang}\tfrac12c\operatorname{tang}\tfrac12Q\\
{[}x'-\Omega=\tfrac12(Q+y')\operatorname{tang}\tfrac12c\ldots\\
y'=Q+\frac{Q^3}{6rr}+\frac{Q^5}{24r^4}+\ldots,
\end{gathered}
\]
\noindent where \(r=\frac{20\,000\,000}{\pi}\)].
\[
\begin{array}{@{}l@{\;}r@{\quad}l@{\;}r@{\quad}l@{\;}r@{}}
\sin\Omega\,.\,.\,.\,.&9{,}903\,5870&\cos\Omega\,.\,.\,.\,.&9{,}777\,2648&\sin c\,.\,.\,.\,.\,.&8{,}402\,3953\\
\operatorname{tang}\lambda\,.\,.\,.&8{,}498\,9469&\sin\lambda\,.\,.\,.\,.&8{,}498\,7309&\operatorname{tang}\Omega\,.\,.&0{,}126\,3223\\\cline{2-2}\cline{4-4}\cline{6-6}
\operatorname{tang}c\,.\,.\,.&8{,}402\,5339&\sin Q\,.\,.\,.\,.&8{,}275\,9957&\operatorname{tang}Q\,.\,.&8{,}276\,0730
\end{array}
\]
\[
\begin{aligned}
c&=1^\circ\,26'\,50''{,}3465\qquad
Q\,[&=1^\circ\,4'\,54''{,}4540\,]\\
&&=120199{,}197\,\mathrm{m}.
\end{aligned}
\]
\noindent{\small IX.}\hfill{\small24}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent186\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\[
\begin{array}{@{}l@{\;}r@{\qquad}l@{\;}r@{}}
[Q^3\,.\,.\,.\,.&15{,}239\,705&Q^5\,.\,.\,.\,.&25{,}3995\\
6rr\,.\,.\,.\,.&14{,}385\,912&24r^4\,.\,.&28{,}5957\\\cline{2-2}\cline{4-4}
&0{,}853\,793&&6{,}8038\\
&7{,}1416&&0{,}0006
\end{array}
\]
\[y'-Q=7{,}142\,\mathrm{m}.\]
To obtain \(y'\) from \(Q\), one can also use the following table, Art.~30. Look up the value of \(Q\) in the column for \(x\) and read off the corresponding \(y\).]
\[y'=120206{,}339\,\mathrm{m}.\]
[Further, we have]
\[
\begin{array}{@{}r@{\;}r@{\quad}l@{}}
\operatorname{tang}\tfrac12c\,.\,.\,.&8{,}101\,4346&\\
\tfrac12(Q+y')\,.\,.&5{,}079\,9145&\\\cline{2-2}
&3{,}181\,3491\,.\,.\,.\,.\,.\,.\,.\,.&1518{,}270\,\mathrm{m}\\
&&\Omega=5913075{,}164\\\cline{3-3}
&&x'=5914593{,}434\,\mathrm{m}\,[=53^\circ\,13'\,52''{,}8273].
\end{array}
\]
[If \(x,y\) are the plane coordinates corresponding to the point \(\Phi,\lambda\) on the spheroid, then
\[
\mathrm{f}(x+iy)=\int\frac{(1-ee)\mathrm{d}\Phi}{(1-ee\sin\Phi^2)\cos\Phi}+i\lambda
=\mathrm{f}(\psi)+i\lambda,\quad\text{or}\quad x+iy=\mathrm{g}(\mathrm{f}(\psi)+i\lambda),
\]
\noindent where \(\psi\) denotes the length of the meridian arc from the equator to latitude \(\Phi\). For \(\lambda=0\), we have \(y=0\) and \(x=\psi\). Let \(\omega\) further denote the length of the meridian arc from the equator to latitude \(\Omega\) on the sphere. For \(\lambda=0\), we have \(y'=0\) and \(x'=\omega\). But since
\[
\mathrm{g}(\mathrm{f}(\psi))=\psi=\omega+A\sin2\omega+B\sin4\omega+C\sin6\omega+\ldots
\]
\noindent where, according to p.~179,
\[
A=2ff+\frac{16}{3}f^4+\frac{28}{3}f^6-\ldots,\quad
B=\frac{13}{3}f^4+\frac{464}{15}f^6+\ldots,\quad
C=\frac{244}{15}f^6+\ldots,\text{ and so on,}
\]
\noindent it follows in general that
\[
\mathrm{g}(\mathrm{f}(\psi)+i\lambda)=x+iy=x'+iy'+A\sin2(x'+iy')+B\sin4(x'+iy')+C\sin6(x'+iy')\ldots
\]
If we set
\[\mathfrak{x}=x'+A\sin2x'+B\sin4x'+C\sin6x'+\ldots,\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill187\par\medskip
\noindent where \(\mathfrak{x}\) is obtained from the preceding table, p.~184 (for the value of \(x'\) in the column for \(\omega\), look up the corresponding \(\mathfrak{x}\) in the column for \(\psi\)), then
\[
\begin{aligned}
x-\mathfrak{x}+i(y-y')={}&-2A\sin2x'\sin iy^{\prime 2}+iA\cos2x'\frac{\sin2iy'}{i}\\
&-2B\sin4x'\sin2iy^{\prime 2}+iB\cos4x'\frac{\sin4iy'}{i}\\
&-2C\sin6x'\sin3iy^{\prime 2}+iC\cos6x'\frac{\sin6iy'}{i}
\end{aligned}
\]
{\centering etc.\par}
One can also replace \(y'\) by \(Q\). We have
\[\operatorname{tang}Q=\frac{\sin iy'}{i}.]\]
If we set \(\operatorname{tang}Q=t\), then
\[
\begin{aligned}
x={}&\mathfrak{x}+2A\sin2x'.tt\\
&+8B\sin4x'.(tt+t^4)
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
y={}&y'+2A\cos2x'.t\sqrt{1+tt}\\
&+4B\cos4x'.(t+2t^3)\sqrt{1+tt}
\end{aligned}
\]
{\centering etc.\par}
[According to p.~183, for the flattening \(\frac1{302{,}7827\ldots}\) we have \(A=5253{,}498\,1263\,\mathrm{m}\), \(B=4{,}700\,0528\,\mathrm{m}\), \(C=0{,}007\,2875\,\mathrm{m}\).

The calculation of \(x,y\) is now to be carried out using the formula given first. For this we have
\[
\log\frac{\sin i.ny'}{i}=\log ny'+\frac{k}{6}(ny')^2-\frac{k}{180}(ny')^4\ldots,\quad n=1,2,3,\ldots,
\]
\noindent where \(y'\) has already been divided by the radius \(r\) of the sphere. Here \(k\) denotes the modulus of the Briggsian logarithms. The calculation of \(\log\frac{\sin i.ny'}{i}\) can also be carried out according to the procedure in Art.~30.]
\[
\begin{array}{@{}l@{\;}r@{\qquad}l@{\;}r@{}}
A\,.\,.\,.\,.\,.\,.\,.&3{,}720\,4486&&\\
\sin2x'\,.\,.\,.&9{,}981\,8206&&\\
\cos2x'\,.\,.\,.&9{,}452\,3858_n&&\\\cline{2-2}
A\sin2x'\,.\,.\,.&3{,}702\,2692&A\cos2x'\,.\,.\,.&3{,}172\,8344_n\\
\sin iy^{\prime 2}\,.\,.\,.\,.&6{,}552\,1460_n&\dfrac{\sin2iy'}{i}\,.\,.\,.\,.&8{,}577\,1804\\\cline{4-4}
2\,.\,.\,.\,.\,.\,.\,.\,.&0{,}301\,0300&&1{,}750\,0148_n\\\cline{2-2}
&0{,}555\,4452&&
\end{array}
\]
\noindent\null\hfill{\small24*}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent188\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\[
\begin{array}{@{}l@{\;}r@{\qquad}l@{\;}r@{}}
B\,.\,.\,.\,.\,.\,.\,.&0{,}672\,1028&&\\
\sin4x'\,.\,.\,.&9{,}735\,2364_n&&\\
\cos4x'\,.\,.\,.&9{,}923\,9583_n&&\\\cline{2-2}
B\sin4x'\,.\,.\,.&0{,}407\,3392_n&B\cos4x'\,.\,.\,.&0{,}596\,0611_n\\
\sin2iy^{\prime 2}\,.\,.\,.&7{,}154\,3608_n&\dfrac{\sin4iy'}{i}\,.\,.\,.\,.&8{,}878\,5200\\\cline{4-4}
2\,.\,.\,.\,.\,.\,.\,.\,.&0{,}301\,0300&&9{,}474\,5811_n\\\cline{2-2}
&7{,}862\,7300&&\\[3pt]
C\,.\,.\,.\,.\,.\,.\,.&7{,}86258&&\\
\sin6x'\,.\,.\,.&9{,}81354_n&&\\
\cos6x'\,.\,.\,.&9{,}88032&&\\\cline{2-2}
C\sin6x'\,.\,.\,.&7{,}67612_n&C\cos6x'\,.\,.\,.&7{,}74290\\
\sin3iy^{\prime 2}\,.\,.\,.&7{,}50680_n&\dfrac{\sin6iy'}{i}\,.\,.\,.\,.&9{,}05513\\\cline{4-4}
2\,.\,.\,.\,.\,.\,.\,.\,.&0{,}30103&&6{,}79803\\\cline{2-2}
&5{,}48395&&
\end{array}
\]
[For]
\[x'=5914593{,}434\,\mathrm{m}\]
\noindent [the corresponding \(\mathfrak{x}\), as already mentioned, is obtained from the table on p.~184 or by using the series for \(\psi-\omega\) in Art.~28.]
\[
\begin{array}{@{}r@{\;}r@{\qquad}r@{\;}r@{}}
\mathfrak{x}=&5919629{,}003\,\mathrm{m}&y'=&120206{,}339\,\mathrm{m}\\
+&3{,}593&-&56{,}236\\
-&0{,}007&-&0{,}298\\
-&0{,}000&+&0{,}001\\\cline{2-2}\cline{4-4}
x=&5919632{,}589\,\mathrm{m}&y=&120149{,}806\,\mathrm{m}\\
\text{Göttingen }[51^\circ\,31'\,48''{,}00]={}&5710161{,}658&&\\\cline{2-2}
\text{Varel}={}&209470{,}931\,\mathrm{m}.&&
\end{array}
\]
\bigskip
{\centering [30.]\par}
The [following] table is used to calculate the hyperbolic functions. If the entries of the two columns are denoted by \(x,y\), then
\[i\operatorname{tang}x=\sin iy\]
\[
\log\operatorname{tang}\tfrac12(90^\circ+x)=\tfrac12k\pi y:10^7
\quad[k=\text{modulus of the Briggsian logarithms}]
\]
\[\log\tfrac12k\pi:10^7=2{,}833\,9042-10.\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill189\par\medskip
For larger \(y\) outside the range of the table, one can set:
\[\log\sec\psi=\tfrac12k\pi y:10^7\]
\[\frac{\sin iy}{i}=\frac{\sin\psi^2}{2\cos\psi}=\tfrac12\operatorname{tang}\psi\sin\psi,\]
\noindent or one looks up in my table of logarithms
\[
\begin{array}{@{}r@{\quad}|@{\quad}l@{}}
\begin{aligned}
k\pi y:10^7&=C\\[3pt]
\log\frac{\sin iy}{i}&=\tfrac12C-B-\log2\\
&=A-\tfrac12C-\log2\\
&=\tfrac12(A-B)-\log2
\end{aligned}
&\begin{aligned}
\mathopen{[}k\pi y:10^7={}]&\,B\\[3pt]
[\log\frac{\sin iy}{i}&=-A-\tfrac12B-\log2\\
&=\tfrac12B-C-\log2\\
&=]-\tfrac12(A+C)-\log2
\end{aligned}
\end{array}
\]
We have
\[
\begin{aligned}
y&=x+\tfrac16x^3+\tfrac1{24}x^5+\tfrac{61}{5040}x^7\ldots\\
x&=y-\tfrac16y^3+\tfrac1{24}y^5-\tfrac{61}{5040}y^7\ldots
\end{aligned}
\]
[To calculate the following table, replace \(x\) and \(y\) in these two series by \(\frac{x}{r}\) and \(\frac{y}{r}\), with \(r=\frac{20\,000\,000}{\pi}\).]
{\small\GaussNewcommand{\arraystretch}{.60}
\[\begin{array}{|r|r|r|r|r|}\hline
\rule{0pt}{2.1ex}x&y&\multicolumn{3}{c|}{\text{diff.}}\\
\rule[-3.6pt]{0pt}{3.6pt}\text{(metres)}&\text{(metres)}&\multicolumn{3}{c|}{}\\\hline\hline
\rule{0pt}{2.5ex}0&0&&0&\\
&&10000{,}00411&&2468\\
10\,000&10000{,}00411&&2468&\\
&&02879&&2466\\
20\,000&20000{,}03290&&4934&\\
&&07813&&2469\\
30\,000&30000{,}11103&&7403&\\
&&15216&&2467\\
40\,000&40000{,}26319&&9870&\\
&&25086&&2467\\
50\,000&50000{,}51405&&12337&\\
&&37423&&2469\\
60\,000&60000{,}88828&&14806&\\
&&52229&&2468\\
70\,000&70001{,}41057&&17274&\\
&&69503&&2467\\
80\,000&80002{,}10560&&19741&\\
&&10000{,}89244&&2470\\
90\,000&90002{,}99804&&22211&\\
&&10001{,}11455&&2467\\
100\,000&100004{,}11259&&24678&\\
\cline{1-2}
&&1{,}36133&&2471\\
110\,000&110005{,}47392&&27149&\\
&&1{,}63282&&2469\\
120\,000&120007{,}10674&&29618&\\
&&1{,}92900&&2469\\
130\,000&130009{,}03574&&32087&\\
&&2{,}24987&&2470\\
140\,000&140011{,}28561&&34557&\\
&&2{,}59544&&2472\\
150\,000&150013{,}88105&&37029&\\
&&2{,}96573&&2470\\
160\,000&160016{,}84678&&39499&\\
&&3{,}36072&&2472\\
170\,000&170020{,}20750&&41971&\\
&&3{,}78043&&2472\\
180\,000&180023{,}98793&&44443&\\
&&4{,}22486&&2472\\
190\,000&190028{,}21279&&46915&\\
&&10004{,}69401&&2474\\
200\,000&200032{,}90680&&49389&\\
\end{array}\]
}

\par\clearpage
\noindent190\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
{\footnotesize\GaussNewcommand{\arraystretch}{.63}
\[\begin{array}{|r|r|r|r|r|}\hline
\rule{0pt}{2ex}x&y&\multicolumn{3}{c|}{\text{diff.}}\\
\rule[-3.6pt]{0pt}{3.6pt}\text{(metres)}&\text{(metres)}&\multicolumn{3}{c|}{}\\\hline\hline
\rule{0pt}{2.5ex}&&10004{,}69401&&2474\\
200\,000&200032{,}90680&&49389&\\
\cline{1-2}
&&5{,}18790&&2473\\
210\,000&210038{,}09470&&51862&\\
&&5{,}70652&&2475\\
220\,000&220043{,}80122&&54337&\\
&&6{,}24989&&2476\\
230\,000&230050{,}05111&&56813&\\
&&6{,}81802&&2474\\
240\,000&240056{,}86913&&59287&\\
&&7{,}41089&&2478\\
250\,000&250064{,}28002&&61765&\\
&&8{,}02854&&2477\\
260\,000&260072{,}30856&&64242&\\
&&8{,}67096&&2477\\
270\,000&270080{,}97952&&66719&\\
&&10009{,}33815&&2480\\
280\,000&280090{,}31767&&69199&\\
&&10010{,}03014&&2480\\
290\,000&290100{,}34781&&71679&\\
&&10{,}74693&&2480\\
300\,000&300111{,}09474&&74159&\\
\cline{1-2}
&&11{,}48852&&2481\\
310\,000&310122{,}58326&&76640&\\
&&12{,}25492&&2484\\
320\,000&320134{,}83818&&79124&\\
&&13{,}04616&&2484\\
330\,000&330147{,}88434&&81608&\\
&&13{,}86224&&2483\\
340\,000&340161{,}74658&&84091&\\
&&14{,}70315&&2485\\
350\,000&350176{,}44973&&86576&\\
&&15{,}56891&&2488\\
360\,000&360192{,}01864&&89064&\\
&&16{,}45955&&2488\\
370\,000&370208{,}47819&&91552&\\
&&17{,}37507&&2488\\
380\,000&380225{,}85326&&94040&\\
&&18{,}31547&&2491\\
390\,000&390244{,}16873&&96531&\\
&&19{,}28078&&2490\\
400\,000&400263{,}44951&&99021&\\
\cline{1-2}
&&20{,}27099&&2493\\
410\,000&410283{,}72050&&101514&\\
&&21{,}28613&&2494\\
420\,000&420305{,}00663&&104008&\\
&&22{,}32621&&2495\\
430\,000&430327{,}33284&&106503&\\
&&23{,}39124&&2496\\
440\,000&440350{,}72408&&108999&\\
&&24{,}48123&&2498\\
450\,000&450375{,}20531&&111497&\\
&&25{,}59620&&2499\\
460\,000&460400{,}80151&&113996&\\
&&26{,}73616&&2501\\
470\,000&470427{,}53767&&116497&\\
&&27{,}90113&&2501\\
480\,000&480455{,}43880&&118998&\\
&&29{,}09111&&2504\\
490\,000&490484{,}52991&&121502&\\
&&30{,}30613&&2504\\
500\,000&500514{,}83604&&124006&\\
\cline{1-2}
&&31{,}54619&&2508\\
510\,000&510546{,}38223&&126514&\\
&&32{,}81133&&2507\\
520\,000&520579{,}19356&&129021&\\
&&34{,}10154&&2510\\
530\,000&530613{,}29510&&131531&\\
&&35{,}41685&&2511\\
540\,000&540648{,}71195&&134042&\\
&&36{,}75727&&2513\\
550\,000&550685{,}46922&&136555&\\
&&38{,}12282&&2515\\
560\,000&560723{,}59204&&139070&\\
&&39{,}51352&&2516\\
570\,000&570763{,}10556&&141586&\\
&&40{,}92938&&2518\\
580\,000&580804{,}03494&&144104&\\
&&42{,}37042&&2521\\
590\,000&590846{,}40536&&146625&\\
&&10043{,}83667&&2521\\
600\,000&600890{,}24203&&149146&\\
\end{array}\]
}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill191\par\medskip
{\small\GaussNewcommand{\arraystretch}{.85}
\[\begin{array}{|r|r|r|r|r|}\hline
x&y&\multicolumn{3}{c|}{\text{diff.}}\\
\text{(metres)}&\text{(metres)}&\multicolumn{3}{c|}{}\\\hline\hline
&&10043{,}83667&&2521\\
600\,000&600890{,}24203&&149146&\\
\cline{1-2}
&&45{,}32813&&2524\\
610\,000&610935{,}57016&&151670&\\
&&46{,}84483&&2525\\
620\,000&620982{,}41499&&154195&\\
&&48{,}38678&&2528\\
630\,000&631030{,}80177&&156723&\\
&&10049{,}95401&&\\
640\,000&641080{,}75578&&&\\
\end{array}\]
}

\bigskip
{\centering [31.]\par\medskip
[Calculation of longitude and latitude from the plane coordinates.]\par}
If
\[p=q-h\sin q,\]
\noindent then [for hyperbolic logarithms] we have
\[
\begin{aligned}
\log\operatorname{tang}\tfrac12p={}&\log\operatorname{tang}\tfrac12q-h-\tfrac12hh\cos q\\
&-\tfrac16h^3(2-\sin q^2)-\tfrac1{24}h^4\cos q(6-\sin q^2)\ldots.
\end{aligned}
\]
If
\[h=a\cos q+b\cos3q+c\cos5q+d\cos7q+\ldots,\]
\noindent then
\[
\begin{aligned}
\log\operatorname{tang}\tfrac12p={}&\log\operatorname{tang}\tfrac12q\\
&-\cos q\left(a+\tfrac38aa+\tfrac14ab+\tfrac14bb+\tfrac{11}{48}a^3+\tfrac9{32}aab+\tfrac{235}{1536}a^4\ldots\right)\\
&-\cos3q\left(b+\tfrac18aa+\tfrac12ab+\tfrac14ac+\tfrac3{32}a^3+\tfrac7{16}aab+\tfrac{121}{1536}a^4\ldots\right)\\
&-\cos5q\left(c+\tfrac14ab+\tfrac18bb+\tfrac12ac+\tfrac1{96}a^3+\tfrac14aab+\tfrac9{512}a^4\ldots\right)\\
&-\cos7q\left(d+\tfrac18bb+\tfrac14ac+\tfrac1{32}aab+\tfrac1{1536}a^4\ldots\right)
\end{aligned}
\]
{\centering etc.\par}
[Set \(p=90^\circ+\omega\) and \(q=90^\circ+\psi\). Starting from the last series relating \(\omega\) and \(\psi\) in Art.~25, one first obtains:]
\[
\begin{aligned}
a&=-4ff-10f^4-\frac{40}{3}f^6+\frac{1247}{9}f^8\ldots\\
b&=\phantom{-4ff-}\frac23f^4+\frac{44}{3}f^6+\frac{1897}{15}f^8\ldots\\
c&=\phantom{-4ff-10f^4}-\frac{68}{15}f^6-\frac{3253}{45}f^8\ldots\\
d&=\phantom{-4ff-10f^4-\frac{40}{3}f^6}+\frac{4397}{315}f^8\ldots
\end{aligned}
\]
{\centering etc.\par}

\begingroup
\csname tagsleft@true\endcsname
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 192}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

From this one finally derives (in our notation)
\[
\begin{aligned}
\log\operatorname{tang}(45^\circ+\tfrac12\omega)&=\log\operatorname{tang}(45^\circ+\tfrac12\psi)\\
&\phantom{={}}-\left(4ff+4f^4-\frac43f^6-132f^8\ldots\right)\sin\psi\\
&\phantom{={}}-\left(\frac83f^4+\frac{52}3f^6+104f^8\ldots\right)\sin3\psi\\
&\phantom{={}}-\left(\frac{88}{15}f^6+\frac{232}3f^8\ldots\right)\sin5\psi\\
&\phantom{={}}-\left(\frac{400}{21}f^8\ldots\right)\sin7\psi.
\end{aligned}
\]
[Now, for the flattening \(\frac{1}{302{,}7827\ldots}\), p.\ 183 gives:]
{\small\setlength{\arraycolsep}{1.5pt}
\[
\begin{array}{rr@{\quad}rr@{\quad}rr@{\quad}rr}
4ff={}&10495{,}452\,5992\,\mathrm m\\
4f^4={}&4{,}325\,7581\phantom{\,\mathrm m}
 & \dfrac83 f^4={}&2{,}883\,8387\,\mathrm m\\[6pt]
-\dfrac43 f^6={}&-0{,}000\,5943\phantom{\,\mathrm m}
 & \dfrac{52}3 f^6={}&0{,}007\,7258\phantom{\,\mathrm m}
 & \dfrac{88}{15}f^6={}&0{,}002\,6149\,\mathrm m\\[6pt]
-132f^8={}&-0{,}000\,0242\phantom{\,\mathrm m}
 & 104f^8={}&0{,}000\,0191\phantom{\,\mathrm m}
 & \dfrac{232}3 f^8={}&0{,}000\,0142\phantom{\,\mathrm m}
 & \dfrac{400}{21}f^8={}&0{,}000\,0035\,\mathrm m\\
 &\overline{10499{,}777\,7388}\,\mathrm m
 & &\overline{2{,}891\,5836}\,\mathrm m
 & &\overline{0{,}002\,6291}\,\mathrm m
 & &\overline{0{,}000\,0035}\,\mathrm m\\[.6ex]
\multicolumn{8}{@{}l}{\text{[or] in arcseconds [(}1\,\mathrm m=0^{\prime\prime}{,}0324\text{)]}}\\[.6ex]
 &340^{\prime\prime}{,}192\,7987\phantom{\,\mathrm m}
 & &0^{\prime\prime}{,}093\,6873\phantom{\,\mathrm m}
 & &0^{\prime\prime}{,}000\,0852\phantom{\,\mathrm m}
 & &0^{\prime\prime}{,}000\,0001.\phantom{\mathrm m}
\end{array}
\]
\par}
[Since] we have
\[
[\operatorname{tang}(45^\circ+\tfrac12(x+iy))=
\frac{\cos x+\sin iy}{\cos iy-\sin x}=
\frac{\cos iy+\sin x}{\cos x-\sin iy},
\]
\noindent it follows]
\[
\log\operatorname{tang}(45^\circ+\tfrac12(x+iy))
=\log\surd\frac{\cos iy+\sin x}{\cos iy-\sin x}
+i\operatorname{arc}\operatorname{tang}\frac{\sin iy}{i\cos x}.
\]
If, then, \(\Omega\) corresponds to the latitude of the place whose coordinates are \(x,y\),
and if \(\lambda\) is its longitude, we have
\[
\begin{aligned}
\mathopen{[}\log\operatorname{tang}(45^\circ+\tfrac12\Omega)+i\lambda
  &=\log\operatorname{tang}(45^\circ+\tfrac12(x+iy))\\
  &\quad-D\sin(x+iy)-E\sin3(x+iy)-F\sin5(x+iy)\ldots,
\end{aligned}
\]
\noindent where \(D,E,F,\ldots\) are the coefficients of the series for
\(\log\operatorname{tang}(45^\circ+\tfrac12\omega)\). If \(D,E,F,\ldots\)
are given in arcseconds, then with \(\rho=\tfrac{1}{206265}\) and for
Briggsian logarithms of modulus \(k\), we have:
\[
\begin{aligned}
\lambda&=\frac1\rho\operatorname{arc}\operatorname{tang}\frac{\sin iy}{i\cos x}
-D\cos x\frac{\sin iy}{i}-E\cos3x\frac{\sin3iy}{i}-\ldots\\
\log\operatorname{tang}(45^\circ+\tfrac12\Omega)
&=\log\surd\frac{\cos iy+\sin x}{\cos iy-\sin x}
-k\rho(D\sin x\cos iy+E\sin3x\cos3iy+\ldots).
\end{aligned}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 193}\par\medskip

With the stated values of \(D,E,F,\ldots\), we therefore obtain:]
\[
\begin{aligned}
\lambda=\frac1\rho\operatorname{arc}\operatorname{tang}\frac{\sin iy}{i\cos x}
&-340^{\prime\prime}{,}192\,7987\cos x\frac{\sin iy}{i}\\
&-\phantom{34}0^{\prime\prime}{,}093\,6873\cos3x\frac{\sin3iy}{i}\\
&-\phantom{34}0^{\prime\prime}{,}000\,0852\cos5x\frac{\sin5iy}{i}\\
&-\phantom{34}0^{\prime\prime}{,}000\,0001\cos7x\frac{\sin7iy}{i}\\
&\quad\text{etc.}
\end{aligned}
\]
\[
\begin{aligned}
\log\operatorname{tang}(45^\circ+\tfrac12\Omega)
&=\log\surd\frac{\cos iy+\sin x}{\cos iy-\sin x}\\
&\phantom{={}}-0{,}000\,716\,2824\sin x\cos iy\\
&\phantom{={}}-0{,}000\,000\,1973\sin3x\cos3iy\\
&\phantom{={}}-0{,}000\,000\,0002\sin5x\cos5iy\\
&\qquad\qquad\text{etc.}
\end{aligned}
\]
[Using the table on p.\ 184, we then obtain for \(\Omega\) the corresponding \(\Phi\).]

\begin{center}[32.]\end{center}

[The representation of the surface of the spheroid in the plane is] expressed by the following two formulas:
\begin{equation*}
\operatorname{cotang}\tfrac12 p\left(\frac{1-e\cos p}{1+e\cos p}\right)^{\frac12 e}
\cdot(\cos\lambda+i\sin\lambda)
=\operatorname{cotang}\tfrac12 P\left(\frac{1-e\cos P}{1+e\cos P}\right)^{\frac12 e}
\tag*{1)}
\end{equation*}
\begin{equation*}
x+iy=\int\frac{a(1-ee)\,\mathrm dP}{(1-ee\cos P^2)^{\frac32}},
\tag*{2)}
\end{equation*}
\noindent where \(a\) and \(a\surd(1-ee)\) are the two semiaxes of the ellipsoid
[and \(p=90^\circ-\Phi\) is set.

If we set
\[
\operatorname{cotang}\tfrac12 p\left(\frac{1-e\cos p}{1+e\cos p}\right)^{\frac12 e}
=\operatorname{cotang}\tfrac12 q
\]
\noindent and]
\[
\operatorname{cotang}\tfrac12 q(\cos\lambda+i\sin\lambda)=\operatorname{cotang}\tfrac12 Q,
\]
\noindent [as well as]
\[
Q=R+iS,
\]
\noindent\textsc{ix.}\hfill 25\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 194}\makebox[\dimexpr\linewidth-24mm\relax][c]{\scriptsize\textbf{POSTHUMOUS PAPERS.\quad CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\makebox[12mm][r]{}\par\medskip

\noindent [then we have]
\[
\begin{aligned}
\operatorname{tang}\tfrac12 q(\cos\lambda-i\sin\lambda)&=\operatorname{tang}\tfrac12(R+iS)\\
\operatorname{tang}\tfrac12 q(\cos\lambda+i\sin\lambda)&=\operatorname{tang}\tfrac12(R-iS).
\end{aligned}
\]
[From this it follows:
\[
\begin{alignedat}{2}
2\operatorname{tang}\tfrac12 q\cos\lambda&=\frac{\sin R}{\tfrac12(\cos R+\cos iS)},\qquad&
-2i\operatorname{tang}\tfrac12 q\sin\lambda&=\frac{\sin iS}{\tfrac12(\cos R+\cos iS)},\\
1-\operatorname{tang}\tfrac12 q^2&=\frac{\cos R}{\tfrac12(\cos R+\cos iS)},&
1+\operatorname{tang}\tfrac12 q^2&=\frac{\cos iS}{\tfrac12(\cos R+\cos iS)};
\end{alignedat}
\]
\noindent hence]
\[
\begin{aligned}
\operatorname{tang} R&=\frac{2\cos\lambda\operatorname{tang}\tfrac12 q}{1-\operatorname{tang}\tfrac12 q^2}
=\cos\lambda\operatorname{tang} q\\
\operatorname{tang} iS&=-\frac{2i\sin\lambda\operatorname{tang}\tfrac12 q}{1+\operatorname{tang}\tfrac12 q^2}
=-i\sin\lambda\sin q
\end{aligned}
\]
\noindent [or]
\[
S=\tfrac12\log\frac{1-\sin\lambda\sin q}{1+\sin\lambda\sin q}.
\]
\begin{center}\rule{.18\linewidth}{.4pt}\end{center}
\small
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{3pt}

\par\clearpage

\thispagestyle{empty}
\vspace*{1.6\baselineskip}
\begin{center}\large\textbf{REMARKS.}\end{center}
{\small
A continuous account of the conformal mapping of the spheroid in the plane,
which served as the projection method for the Hanoverian arc measurement and land survey,
was not found among the posthumous papers. The preceding developments were compiled
with the aid of notes in two notebooks and a series of loose sheets which \textsc{Gauss}
may have used for calculations while deriving his formulas.

The notebook »Den astronomischen Wissenschaften gewidmet« contains the formulas for
calculating the geographic coordinates, meridian convergence and scale factor from
the plane rectangular coordinates. Articles [4], [9], [10], [11] were taken directly
from it, as were the articles on azimuth reduction [15], with the table for \(\log q\),
[16], [17], and those on the transformation of coordinates [18], [19], [20].
Articles [7], [13] and [14] were assembled from various passages in this notebook.

A second notebook, entitled »Kleine Aufsätze aus verschiedenen Theilen der
Mathematik«, supplied articles [5], [26], [27] and [31]. A loose sheet was also
used for [27].

Articles [1], [2], [6], [8], [21] and [22] were compiled from notes in the first
notebook and on loose sheets.

Articles [3], with its accompanying table, [12], [23], [29] and [32] were taken
from loose sheets, as was the second table for [15]. This table is reproduced here
in full because there is no other one based on a flattening different from
\(1:302{,}68\). This table is in a separate booklet. The headings of the individual
columns have been added here, as in the first table for [15]. \textsc{Gauss}
had written Corrige \(-26{,}264\) above the first column, which, as already
mentioned, corresponds to a decrease in the latitude of the origin by
\(0^{\prime\prime}{,}85\). The table for [28], of which only an extract has been
given above --- in the original it extends from \(\psi=5000000\,\mathrm m\) to
\(\psi=6500000\,\mathrm m\) --- and the table under [30] are on the same sheet.

Finally, articles [24], [25] and [28] were assembled from notes on various
sheets.

\medskip
A number of changes have been made in the individual articles.

\medskip
\noindent In [2]:\quad In place of the last formula for \(c\), \textsc{Gauss} has on a loose sheet
\[
c=\lambda\sin\varphi-
\frac{(1-ee\sin\varphi^2)^{\frac32}\operatorname{tang}\varphi}{6a^3(1-ee)^2}
\left\{1-ee+ee(3+ee)\cos\varphi^2+4e^4\cos\varphi^4\right\}y^3.
\]
\noindent »\quad [4]:\quad In the formula for \(c\), his expression for \(\log\operatorname{hyp} C'\) lacks the term
\[
-\tfrac18\frac{1-ee\sin\varphi^2}{aa}yy.
\]
\noindent »\quad [7]:\quad In place of the first formula the original reads
\[
N+i\log\mathrm{Conv.}=\log f'(\xi)-\log f'(x+iy),\qquad N=\log n,
\]
\noindent\hspace*{3.5em}which is probably just a slip of the pen.
\par}
\noindent\hfill \(25^{*}\)\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 196}\hfill{\small\textbf{REMARKS.}}\hfill\null\par\medskip

{\small
\noindent In [8]:\quad The last formula is on a loose sheet, where it reads
\[
n=1-\frac{\gamma}{2\alpha}yy+
\frac{\alpha\alpha\varepsilon-6\alpha\beta\delta+6\beta\beta\gamma}{24\alpha^3}y^4.
\]
\noindent »\quad [9]:\quad In the formula for \(\log n\), \textsc{Gauss}'s coefficient of \(y^6\) lacks the term \(\tfrac1{720}A^{\mathrm{IV}}\).

\noindent »\quad [11]:\quad In place of the stated formulas for \(x\) and \(y\), the original reads:
\[
\begin{aligned}
x&=\xi-\tfrac12\alpha\beta\lambda\lambda
+\tfrac1{24}(\alpha\beta^3+4\alpha\alpha\beta\gamma+\alpha^3\delta)\lambda^4\\
y&=\alpha\lambda-\tfrac16(\alpha\alpha\gamma+\alpha\beta\beta)\lambda^3.
\end{aligned}
\]
\noindent »\quad [12]:\quad The factor of \(y^6\) in the formula for \(\xi\) is given as follows on a slip of paper that lay on \textsc{Gauss}'s desk with other slips at his death:
\[
\tfrac1{45}\alpha_1^5+\tfrac5{144}\alpha_1^3\beta_1
-\tfrac1{144}\alpha_1\alpha_1\gamma_1+\tfrac1{48}\alpha_1\beta_1\beta_1
+\tfrac1{72}\beta_1\gamma_1-\tfrac1{144}\alpha_1\delta_1+\tfrac1{720}\varepsilon_1.
\]
\noindent »\quad [13]:\quad In the expression for \(\mathrm g^{\mathrm V}(\mathrm F)\),
and correspondingly in the first formula for \(y\), in the factor of \(\lambda^5\)
on p.\ 157, the value in parentheses in the original reads:
\[
(1-20cc+(24-57\delta)c^4+\ldots),
\]
\noindent whereas it should read as stated above:
\[
(1-20cc+(24-58\delta)c^4+\ldots).
\]
\noindent »\quad [15]:\quad In place of \(\log\mathfrak{B}=7{,}317\,8248-30\),
\textsc{Gauss} has \(\log\mathfrak{B}=7{,}317\,8148-30\). Consequently, in the
second table of Art.\ [15], pp.\ 161 and 162, the values for \(\log\beta\)
are to be increased by one unit in the last place.

\noindent »\quad [16]:\quad The coefficient of \(R^3\) in the formula for \(-n^*\sin\varphi\),
p.\ 164, reads in the original
\[
\tfrac14c'+\frac{ab'}{24N}-\frac{a'b''}{24N}
+\frac{a^{\prime3}}{48NN}+\frac{aaa'}{24NN}.
\]
\noindent In the formula for \(\log n^*\) at the top of p.\ 165, \textsc{Gauss}
writes the terms of second degree as
\[
-Cxx-2Dxy-Eyy;
\]
\noindent but the expansion that follows disagrees with this.

\noindent »\quad [17]:\quad For \(r\), p.\ 168, the original gives
\[
r=R+\tfrac23ttR^3+(\tfrac32tu-\tfrac12t^4)R^4\ldots;
\]
\noindent so the resulting differential equation for \(\psi\) is
\[
\begin{aligned}
&\left(1+(2tt+t't')RR+(6tu-2t^4+2t'u')R^3\ldots\right)
 \frac{\partial\psi}{\partial R}\\
&\qquad+\left(-\tfrac23tt'R-(\tfrac12tu'+\tfrac32t'u+2t't^3)RR\ldots\right)
 \frac{\partial\psi}{\partial\theta}=0,
\end{aligned}
\]
\noindent from which we then obtain:
\[
\psi=\theta+\tfrac13tt'RR+\left((\tfrac12u+\tfrac23t^3)t'+\tfrac16tu'\right)R^3\ldots.
\]
\noindent »\quad [20]:\quad In the formula for \(x+\Omega\), \textsc{Gauss} has as the factor of \(\omega\)
\[
1-\tfrac12(1+tt)yy+(\tfrac5{24}-\tfrac{13}{24}tt-\tfrac{15}8t^4)y^4\ldots.
\]
\noindent »\quad [23]:\quad In the original the coefficient of \(y^9\) in the formula for \(x\), p.\ 175, reads
\[
\frac{18621\delta^4+48826\delta^5+48160\delta^6+21288\delta^7+3548\delta^8}{2835},
\]
\noindent and correspondingly the coefficient of \(y^{10}\) in the formula for \(xx\) reads:
\[
\frac{316305\delta^4+831340\delta^5+822217\delta^6+363738\delta^7+60623\delta^8}{14175};
\]
\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 197}\par\medskip

{\small
\noindent In the next formula, for \(1-xx\), the original gives the following as the coefficient of \(y^8\):
\[
\frac{7029\delta^4+16182\delta^5+21574\delta^6+5798\delta^7+892\delta^8}{315}.
\]
\noindent In [24]:\quad The factor of \(\sin\varphi^5\cos\varphi\) in the second formula
for \(\psi\) at the top of p.\ 177 reads in the original:
\[
\tfrac{241}{480}e^6-\tfrac{3777}{30420}e^8.
\]
\noindent As the expression for \(\sin\varphi\cos\varphi\), p.\ 177, \textsc{Gauss} gives:
\[
\sin\omega\cos\omega\left(1+ee+e^4+e^6-\frac{12ee+25e^4+39e^6}{6}yy
+\frac{65e^4+258e^6}{15}y^4-\frac{146}{15}e^6y^6\right).
\]
\noindent The formula for \(\psi\) expressed in terms of \(\omega\), at the bottom of p.\ 177, reads in the original:
\[
\begin{aligned}
\psi=\omega&+\sin2\omega\left(\frac18ee-\frac{13}{192}e^4+\frac{173}{1024}e^6
+\frac{29029}{368640}e^8\ldots\right)\\
&-\sin4\omega\left(\frac{47}{768}e^4-\frac{293}{3840}e^6+\frac{1220619}{884736}e^8\ldots\right)\\
&+\sin6\omega\left(\frac{979}{15360}e^6-\frac{4124089}{10321920}e^8\ldots\right)\\
&-\sin8\omega\left(\frac{12895751}{123863040}e^8\ldots\right).
\end{aligned}
\]
\noindent In \textsc{Gauss}'s text the factor of \(-\sin2\varphi\) in the last formula,
which gives \(\omega\) as a function of \(\varphi\), p.\ 178, reads
\[
\tfrac12ee+\tfrac5{24}e^4+\tfrac3{32}e^6+\tfrac{281}{11520}e^8.
\]
\noindent »\quad [26]:\quad In place of the first two lines of the expression
for \(\log\cos\varphi\), the original reads:
\[
\begin{aligned}
\log\cos\varphi&=\log\cos\psi-6ff-63f^4-\frac{2192}3f^6-\frac{17559}2f^8\ldots\\
&\qquad+\left(6ff+42f^4+\frac{946}3f^6+2200f^8\ldots\right)\cos2\psi.
\end{aligned}
\]
\noindent »\quad [28]:\quad In the formula expressing \(\psi\) as a function
of \(\omega\), p.\ 183, \textsc{Gauss} has
\[
4{,}800\,0528\sin4\omega
\]
\[
\text{in place of }4{,}700\,0528\sin4\omega,
\]
\noindent and correspondingly, in the calculation in [29], p.\ 188,
\(\log B=0{,}681\,2460\) in place of \(\log B=0{,}672\,1028\). His value of \(y\),
p.\ 188, is thus \(0{,}007\,\mathrm m\) smaller than the value stated above.

\noindent The value used in the developments under [28]
\[
\log\frac{2\,.\,10^7}{\pi}ff=3{,}418\,9411.803.
\]
\noindent which also underlies the table on p.\ 184 for passing from \(\psi\) to \(\varphi\)
and \(\omega\), probably arose from a slip of the pen by \textsc{Gauss}. On a loose
sheet the value of \(\log\frac{2\,.\,10^7}{\pi}ff\) just given is accompanied by
\(n=302{,}78\). That assignment is incorrect. The value corresponding to this
flattening is
\[
\log\frac{2\,.\,10^7}{\pi}ff=3{,}418\,9451.803.
\]
\par}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 198}\hfill{\small\textbf{REMARKS.}}\hfill\null\par\medskip

{\small
\noindent In [31]:\quad In the second formula for \(\log\operatorname{tang}\tfrac12 p\), p.\ 191, the original reads:
\[
\begin{array}{cccc@{\quad}ccc@{\quad}rcl}
\text{in the}&\text{coefficient}&\text{of}&-\cos q&
 \text{in}&\text{place}&\text{of}&\tfrac{11}{48}a^3&:&\tfrac{11}{24}a^3\\
\text{»}&\text{»}&\text{»}&-\cos3q&
 \text{»}&\text{»}&\text{»}&\tfrac3{32}a^3&:&\tfrac3{16}a^3\\
\text{»}&\text{»}&\text{»}&-\cos5q&
 \text{»}&\text{»}&\text{»}&\tfrac1{96}a^3&:&\tfrac1{48}a^3.
\end{array}
\]
\noindent Consequently \textsc{Gauss}'s text reads:
\[
\begin{aligned}
\log\operatorname{tang}(45^\circ+\tfrac12\omega)
 &=\log\operatorname{tang}(45^\circ+\tfrac12\psi)
 -\left(4ff+4f^4+\frac{40}3f^6-22f^8\ldots\right)\sin\psi\\
 &\quad-\left(\frac83f^4+\frac{34}3f^6+59f^8\ldots\right)\sin3\psi
 -\left(\frac{98}{15}f^6+\frac{247}3f^8\ldots\right)\sin5\psi\\
 &\quad-\left(\frac{400}{21}f^8\ldots\right)\sin7\psi.
\end{aligned}
\]
\noindent As numerical values of the coefficients of this series, \textsc{Gauss} gives:
\[
\begin{array}{r@{\quad}l@{\quad}l@{\quad}l}
10494{,}784\,2962\,\mathrm m;&2{,}888\,891\,3195\,\mathrm m;&
0{,}002\,927\,170\,360\,\mathrm m;&0{,}000\,003\,499\,170\,05\,\mathrm m;\\
340^{\prime\prime}{,}031\,0112;&0^{\prime\prime}{,}093\,600\,078\,75;&
0^{\prime\prime}{,}000\,094\,840\,32;&0^{\prime\prime}{,}000\,000\,113\,373\,11;
\end{array}
\]
\noindent and as final formulas:
\[
\begin{aligned}
\lambda={}&\operatorname{arc}\operatorname{tang}\frac{\sin iy}{i\cos x}\\
&-340^{\prime\prime}{,}031\,0112\cos x\frac{\sin iy}{i}
 -0^{\prime\prime}{,}093\,6001\cos3x\frac{\sin3iy}{i}\\
&-0^{\prime\prime}{,}000\,0948\cos5x\frac{\sin5iy}{i}
 -0^{\prime\prime}{,}000\,0001\cos7x\frac{\sin7iy}{i},
\end{aligned}
\]
\[
\begin{aligned}
\log\operatorname{tang}(45^\circ+\tfrac12\Omega)
={}&\log\surd\frac{\cos iy+\sin x}{\cos iy-\sin x}\\
&-0{,}000\,715\,9403\sin x\cos iy
 -0{,}000\,000\,1971\sin3x\cos3iy\\
&-0{,}000\,000\,0002\sin5x\cos5iy.
\end{aligned}
\]
\noindent In [32]:\quad The expression for \(S\), p.\ 194, lacks the factor \(\tfrac12\) in the original.
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}

The following further remarks concern the formulas themselves.

The basic formulas of \textsc{Gauss}'s development, Art.\ [1], are obtained by
mapping the plane conformally onto the spheroid. The problem is thus the inverse
of the mapping treated in Art.\ 12 of the »Allgemeinen Auflösung der Aufgabe:
Die Theile einer gegebnen Fläche auf einer andern gegebnen Fläche so abzubilden,
dass die Abbildung dem Abgebildeten in den kleinsten Theilen ähnlich wird«,
Vol.\ IV, p.\ 205 ff. Here there is the additional condition that segments on
the abscissa axis in the plane must equal the corresponding arcs of a particular
meridian, the principal meridian. If \(x,y\) are the rectangular coordinates of a point
in the plane, and \(\Phi,\lambda\) the geographic coordinates of the corresponding
point on the spheroid, then following Art.\ 12 we have:
\[
\omega=\mathrm dx^2+\mathrm dy^2,
\]
\noindent and the differential equation \(\omega=0\) gives \(x\pm iy=\mathrm{const.}\)

Further,
\[
\begin{aligned}
\Omega&=\frac{aa(1-ee)^2}{(1-ee\sin\Phi^2)^3}\,\mathrm d\Phi^2
 +\frac{aa\cos\Phi^2}{1-ee\sin\Phi^2}\,\mathrm d\lambda^2\\
&=\frac{aa\cos\Phi^2}{1-ee\sin\Phi^2}
\left\{\left(\frac{1-ee}{(1-ee\sin\Phi^2)\cos\Phi}\right)^2
 \mathrm d\Phi^2+\mathrm d\lambda^2\right\};
\end{aligned}
\]
\noindent so the differential equation \(\Omega=0\) gives
\[
\frac{1-ee}{(1-ee\sin\Phi^2)\cos\Phi}\,\mathrm d\Phi\pm i\,\mathrm d\lambda=0,
\]
\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 199}\par\medskip

{\small
\noindent or, if we set
\begin{equation*}
\frac{(1-ee\sin\Phi^2)\cos\Phi}{1-ee}=\Theta(\Phi)
\tag*{1)}
\end{equation*}
\noindent then we have
\[
\frac{\mathrm d\Phi}{\Theta(\Phi)}\pm i\,\mathrm d\lambda=0,
\]
\noindent whose integral is
\[
\int\frac{\mathrm d\Phi}{\Theta(\Phi)}\pm i\lambda=\mathrm{const.},
\]
\noindent or, if we set
\begin{equation*}
\mathrm F(\Phi)=\int\frac{\mathrm d\Phi}{\Theta(\Phi)}
=\log\operatorname{hyp}\operatorname{tang}(45^\circ+\tfrac12\Phi)
+\tfrac12 e\log\operatorname{hyp}\frac{1-e\sin\Phi}{1+e\sin\Phi}
\tag*{2)}
\end{equation*}
\noindent the equation
\[
\mathrm F(\Phi)\pm i\lambda=\mathrm{const.}
\]
\noindent holds.

The latitude \(\Phi\) is to correspond to the meridian arc \(\xi\), measured from the
equator, so that the equation
\begin{equation*}
\mathrm F(\Phi)=f(\xi)=\int\frac{\mathrm d\Phi}{\Theta(\Phi)}
\tag*{3)}
\end{equation*}
\noindent also holds.

If \(\mathfrak F\) denotes an arbitrary function, the plane is thus mapped
conformally onto the ellipsoid by the equation
\[
f(\xi)+i\lambda=\mathfrak F(x+iy).
\]
Now each segment on the abscissa axis is to equal the corresponding meridian arc.
Thus, for \(\lambda=0\), we must have \(\xi=x\) and \(y=0\), from which it follows that
\[
f(x)=\mathfrak F(x).
\]
\noindent Thus the mapping equation is:
\begin{equation*}
f(\xi)+i\lambda=\mathrm F(\Phi)+i\lambda=f(x+iy).
\tag*{4)}
\end{equation*}
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}

The formulas for the scale factor, Arts.\ [6] to [10], may be derived as follows.

Since
\[
\begin{gathered}
\mathrm df(\xi)=\frac{\mathrm d\Phi}{\Theta(\Phi)}
=\frac{(1-ee)\,\mathrm d\Phi}{\cos\Phi(1-ee\sin\Phi^2)}\\
f'(\xi)=\frac{1-ee}{\cos\Phi(1-ee\sin\Phi^2)}
\,.\,\frac{(1-ee\sin\Phi^2)^{\frac32}}{a(1-ee)}
=\frac{\surd(1-ee\sin\Phi^2)}{a\cos\Phi},
\end{gathered}
\]
\noindent where \(\xi\) increases with \(\Phi\) and is thus taken to be positive northward, we obtain
\[
\begin{aligned}
\frac1{nn}=\frac{\Omega}{\omega}
 &=\left(\frac1{f'(\xi)}\right)^2
 \frac{(\mathrm df(\xi))^2+\mathrm d\lambda^2}{\mathrm dx^2+\mathrm dy^2}
 =\left(\frac1{f'(\xi)}\right)^2
 \frac{\mathrm d(f(\xi)+i\lambda)}{\mathrm d(x+iy)}
 \,.\,\frac{\mathrm d(f(\xi)-i\lambda)}{\mathrm d(x-iy)}\\
 &=\left(\frac1{f'(\xi)}\right)^2
 \left\{\left(\frac{\partial\lambda}{\partial x}\right)^2+
 \left(\frac{\partial\lambda}{\partial y}\right)^2\right\}.
\end{aligned}
\]
Introducing the meridian convergence \(c\), we first have
\(\operatorname{tang}c=-\dfrac{\mathrm dy}{\mathrm dx}\), where
\(\dfrac{\mathrm dy}{\mathrm dx}\) is obtained from the equation
\(\lambda=\mathrm{const.}\). Hence
\par}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 200}\hfill{\small\textbf{REMARKS.}}\hfill\null\par\medskip

{\small
\[
\frac1{\cos c^2}=\frac{\left(\dfrac{\partial\lambda}{\partial x}\right)^2
 +\left(\dfrac{\partial\lambda}{\partial y}\right)^2}
 {\left(\dfrac{\partial\lambda}{\partial y}\right)^2},\qquad
\frac1{\sin c^2}=\frac{\left(\dfrac{\partial\lambda}{\partial x}\right)^2
 +\left(\dfrac{\partial\lambda}{\partial y}\right)^2}
 {\left(\dfrac{\partial\lambda}{\partial x}\right)^2},
\]
\noindent and therefore
\begin{equation*}
\GaussOldenburgLeftBrace{\begin{aligned}
\frac{\partial\lambda}{\partial y}
 &=\phantom{-}\frac{\partial f(\xi)}{\partial x}=\frac1n f'(\xi)\cos c=u\\
\frac{\partial\lambda}{\partial x}
 &=-\frac{\partial f(\xi)}{\partial y}=\frac1n f'(\xi)\sin c=v.
\end{aligned}}
\tag*{1)}
\end{equation*}
These formulas follow more simply by observing that, in the plane (assuming
that \(x\) is positive northward and \(y\) increases with \(\lambda\)), for the
image of an element of the parallel the relation
\begin{equation*}
\frac{n\,.\,a\cos\Phi}{\surd(1-ee\sin\Phi^2)}\,\mathrm d\lambda
=\frac n{f'(\xi)}\,\mathrm d\lambda=\mathrm dx\sin c+\mathrm dy\cos c
\tag*{2)}
\end{equation*}
\noindent holds.

From 1) we obtain:
\begin{equation*}
\frac1{nn}=\left(\frac u{f'(\xi)}\right)^2+\left(\frac v{f'(\xi)}\right)^2.
\tag*{3)}
\end{equation*}
Using this formula, \textsc{Gauss} calculated the scale factor in [6].

The same factor could have been obtained somewhat more easily using the formula that follows from 3),
\begin{equation*}
\frac1{nn}=\left(\frac{\partial\xi}{\partial x}\right)^2+
\left(\frac{\partial\xi}{\partial y}\right)^2
\tag*{4)}
\end{equation*}
\noindent This formula follows directly by writing, for the image of an element
of the meridian,
\[
\frac{n\,.\,a(1-ee)}{\surd(1-ee\sin\Phi^2)^3}\,\mathrm d\Phi
=n\,\mathrm d\xi=\mathrm dx\cos c-\mathrm dy\sin c,
\]
\noindent from which it follows that
\[
\frac{\partial\xi}{\partial x}=\frac1n\cos c,\qquad
\frac{\partial\xi}{\partial y}=-\frac1n\sin c.
\]
By 1) we further have
\[
\frac1{f'(\xi)}\left\{\frac{\partial f(\xi)}{\partial x}
+i\frac{\partial\lambda}{\partial x}\right\}
=\frac1n(\cos c+i\sin c)
\]
\noindent or
\[
\frac{f'(x+iy)}{f'(\xi)}=\frac1n e^{ic},
\]
\noindent or, if we set
\[
\log n=N
\]
\noindent then
\begin{equation*}
N-ic=\log f'(\xi)-\log f'(x+iy).
\tag*{5)}
\end{equation*}
The resulting value
\[
N=\log f'(\xi)-\text{Real part of }\log f'(x+iy)
\]
\noindent is also obtained immediately from the first formula given on the preceding page.
From that formula we have
\[
n=\frac{f'(\xi)}{\surd\{f'(x+iy)f'(x-iy)\}}.
\]
Differentiating equation 5) twice with respect to \(x\) and \(y\), we obtain
the following by 4),
\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 201}\par\medskip

{\small
\noindent taking into account that
\[
\frac{\partial\partial f(\xi)}{\partial x^2}
+\frac{\partial\partial f(\xi)}{\partial y^2}=0
\]
\noindent holds:
\begin{equation*}
\frac{\partial\partial c}{\partial x^2}
+\frac{\partial\partial c}{\partial y^2}=0
\tag*{6)}
\end{equation*}
\noindent and
\begin{equation*}
\frac{\partial\partial N}{\partial x^2}
+\frac{\partial\partial N}{\partial y^2}
=\frac1{nn}\frac{f'''(\xi)f'(\xi)-2(f''(\xi))^2}{(f'(\xi))^2}
=-\frac1{nn}\frac{\theta''(\xi)}{\theta(\xi)},
\tag*{7)}
\end{equation*}
\noindent where the relation
\[
\theta(\xi)=\frac1{f'(\xi)}=\frac{a\cos\Phi}{\surd(1-ee\sin\Phi^2)}
\]
\noindent holds.

Since \(\theta'(\xi)=-\sin\Phi\) and
\(\theta''(\xi)=-\cos\Phi\dfrac{(1-ee\sin\Phi^2)^{\frac32}}{a(1-ee)}\) by the above, and since
\[
r=\frac{a(1-ee)}{\surd(1-ee\sin\Phi^2)^3},\qquad
r'=\frac{a}{\surd(1-ee\sin\Phi^2)},
\]
\noindent we obtain
\begin{equation*}
\frac{\partial\partial N}{\partial x^2}
+\frac{\partial\partial N}{\partial y^2}=\frac1{rr'nn}.
\tag*{8)}
\end{equation*}
\noindent Cf.\ Vol.\ VIII, p.\ 385.
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}

The following should also be noted about the azimuth reduction given in Arts.\ [15]
and [16] (cf.\ the letter to \textsc{Schumacher} of 25 June 1831).
By the plane azimuth of the point \(x_2,y_2\) at the point \(x_1,y_1\), \textsc{Gauss}
means the angle that the straight line joining the two points makes with the line
through \(x_1,y_1\) parallel to the \(x\)-axis. The azimuth on the spheroid, on the other
hand, is the angle that the geodesic at the point corresponding to \(x_1,y_1\) makes with
the curve whose image in the plane is a line parallel to the abscissa axis.
If \(x\) is positive southward, and if at the point \((x_1y_1)\)
\(T\) denotes the astronomical azimuth, \(t\) the azimuth on the spheroid, \(\theta\) the
plane azimuth, \(c\) the meridian convergence, and \(\psi\) the angle that the image
of the geodesic makes with the straight line through \((x_1y_1)\) and \((x_2y_2)\), then
\[
T=t-c,\qquad \theta=t-\psi.
\]
The formulas listed under [15] for reducing the azimuth on the spheroid to the
plane azimuth follow from the equation for \(\psi\) derived in Art.\ [16], p.\ 166,
when its terms of second order are neglected. We then have
\[
\psi=\tfrac12 B_{\frac13}\,.\,(x_2-x_1)-\tfrac12 A_{\frac13}\,.\,(y_2-y_1).
\]
The coordinates \(x_1,y_1\) correspond to the starting point and the coordinates \(x_2,y_2\)
to the endpoint of the geodesic. To obtain the coefficients \(A_{\frac13}\) and
\(B_{\frac13}\), \(\log n\) is to be expressed as a function of the coordinates.
Let \(x,y\) be any point to which a point at latitude \(\varphi\) corresponds
on the ellipsoid. If we then set
\begin{equation*}
\tfrac12\frac{(1-ee\sin\varphi^2)^2}{aa(1-ee)}=\alpha
\tag*{1)}
\end{equation*}
\par}
\noindent\textsc{ix.}\hfill 26\hspace*{.12\linewidth}\par
\endgroup

\begingroup
\clearpage
\noindent202\hfill\textsc{Remarks.}\hfill\mbox{}\par\medskip
\begingroup\footnotesize
\[
\begin{array}{r@{\qquad}l}
2)&\displaystyle \tfrac1{12}\frac{(1-ee\sin\varphi^2)^3}{a^4(1-ee)^3}
\{1-3ee+(ee+15e^4)\sin\varphi^2-14e^4\sin\varphi^4\}=\beta,
\end{array}
\]
then by Art.~[7], p.~154, we have
\[
\log n=\alpha yy-\beta y^4+\cdots.
\]
Let $x$ be positive southward, so that
\[
\begin{array}{r@{\qquad}l}
3)&\displaystyle\frac{\partial\alpha}{\partial x}
=\frac{\partial\alpha}{\partial\varphi}.\frac{\mathrm d\varphi}{\mathrm dx}
=+\frac{ee\sin2\varphi(1-ee\sin\varphi^2)^{\frac52}}{a^3(1-ee)^2}=\gamma
\end{array}
\]
holds. Hence for a point $x+x'$, $y+y'$ we have
\[
\begin{aligned}
\log n&=(\alpha+\gamma x'+\cdots)(yy+2yy'+y'y')-(\beta+\cdots)(y^4+4y^3y'+\cdots)+\cdots\\
&=\alpha yy-\beta y^4+\cdots+(\gamma yy-\cdots)x'+(2\alpha y-4\beta y^3+\cdots)y'\cdots.
\end{aligned}
\]
Thus, by [16], p.~165, with the stated terms neglected,
\[
A=\gamma yy,\qquad B=2\alpha y-4\beta y^3.
\]
Consequently, for the point whose coordinates are
\[
\begin{gathered}
x_1+\tfrac13(x_2-x_1)=\xi\\
y_1+\tfrac13(y_2-y_1)=\eta
\end{gathered}
\]
we obtain
\[
A_{\frac13}=\gamma\eta\eta,\qquad B_{\frac13}=2\alpha\eta-4\beta\eta^3,
\]
where $\alpha$, $\beta$, $\gamma$ are now evaluated at the abscissa $\xi$.

This gives for $\psi$
\[
\psi=(\alpha\eta-2\beta\eta^3)(x_2-x_1)-\tfrac12\gamma\eta\eta(y_2-y_1)
\]
or
\[
\begin{array}{r@{\qquad}l}
4)&-\psi=-\alpha\eta(x_2-x_1)+2\beta\eta^3(x_2-x_1)+\tfrac12\gamma\eta\eta(y_2-y_1).
\end{array}
\]
$\alpha$, $2\beta$, $\tfrac12\gamma$ are the same quantities as $\alpha$, $\beta$, $\gamma$ on p.~159.
\begin{center}\rule{4cm}{.4pt}\end{center}
\bigskip
For mapping the surface of the sphere onto the plane, the formulas for the \textsc{Mercator} projection in Art.~[29], p.~185, may also be replaced by those of Art.~[13] with $\delta=0$. If the point $x'$, $y'$ in the plane corresponds to the point $\Omega$, $\lambda$ on the sphere, then the equation
\[
x'+iy'=\mathrm g(\mathrm F(\Omega)+i\lambda),\qquad
\mathrm F(\Omega)=\int\frac{\mathrm d\Omega}{\cos\Omega}
=\log\operatorname{hyp}\operatorname{tang}(45^\circ+\tfrac12\Omega),
\]
gives the following when $x'$ is now taken as positive northward and $\omega$ denotes the meridian arc from the equator to latitude $\Omega$ $\left(\omega=10000000.\frac{\Omega^\circ}{90^\circ}\right)$
\[
\begin{aligned}
x'&=\omega+\frac r4\sin2\Omega.\lambda\lambda+\frac r{48}\sin2\Omega(6\cos\Omega^2-1)\lambda^4\cdots\\
y'&=r\cos\Omega.\lambda+\frac r6\cos\Omega\cos2\Omega.\lambda^3
+\frac r{120}\cos\Omega(1-20\cos\Omega^2+24\cos\Omega^4)\lambda^5\cdots;
\end{aligned}
\]
\[
r=\frac{20000000}{\pi}.
\]
\par\endgroup
\clearpage
\noindent\mbox{}\hfill\textsc{Conformal Mapping of the Spheroid in the Plane.}\hfill203\par\medskip
\begingroup\footnotesize
For
\[
\begin{array}{rcl@{\qquad}rcl}
\Omega&=&53^\circ13'3''{,}6353&\lambda&=&1^\circ48'24''{,}7109=6504''{,}7109\\
2\Omega&=&106\quad26\quad7{,}2706&&&
\end{array}
\]
we have
\begin{center}
\begin{tikzpicture}[x=.007cm,y=-.007cm,every node/.style={anchor=base west,inner sep=0pt,font=\fontsize{7.5}{9}\selectfont},line width=.3pt]
\node at (0,0) {$\lambda$};
\node at (72,0) {$.$};
\node at (96,0) {$.$};
\node at (120,0) {$.$};
\node at (144,0) {$.$};
\node at (168,0) {$.$};
\node at (192,0) {$.$};
\node at (216,0) {$.$};
\node at (240,0) {$.$};
\node at (264,0) {$.$};
\node at (288,0) {$.$};
\node at (312,0) {$.$};
\node at (336,0) {$.$};
\node at (360,0) {$3{,}813\,2279\,992$};
\node at (0,70) {$1:206264{,}8$};
\node at (288,70) {$.$};
\node at (312,70) {$.$};
\node at (336,70) {$.$};
\node at (360,70) {$4{,}685\,5748\,668$};
\draw (360,82)--(650,82);
\node at (360,140) {$8{,}498\,8028\,660$};
\node at (780,0) {$r$};
\node at (837,0) {$.$};
\node at (861,0) {$.$};
\node at (885,0) {$.$};
\node at (909,0) {$.$};
\node at (933,0) {$.$};
\node at (957,0) {$.$};
\node at (981,0) {$.$};
\node at (1005,0) {$6{,}803\,8801$};
\node at (780,70) {$\lambda\lambda$};
\node at (861,70) {$.$};
\node at (885,70) {$.$};
\node at (909,70) {$.$};
\node at (933,70) {$.$};
\node at (957,70) {$.$};
\node at (981,70) {$.$};
\node at (1005,70) {$6{,}997\,6057$};
\node at (780,140) {$\frac14$};
\node at (837,140) {$.$};
\node at (861,140) {$.$};
\node at (885,140) {$.$};
\node at (909,140) {$.$};
\node at (933,140) {$.$};
\node at (957,140) {$.$};
\node at (981,140) {$.$};
\node at (1005,140) {$9{,}397\,9400$};
\node at (780,210) {$\sin2\Omega$};
\node at (933,210) {$.$};
\node at (957,210) {$.$};
\node at (981,210) {$.$};
\node at (1005,210) {$9{,}981\,8818$};
\draw (1005,224)--(1215,224);
\node at (1005,280) {$3{,}181\,3076$};
\node at (1340,0) {$r$};
\node at (1387,0) {$.$};
\node at (1411,0) {$.$};
\node at (1435,0) {$.$};
\node at (1459,0) {$.$};
\node at (1483,0) {$.$};
\node at (1507,0) {$.$};
\node at (1531,0) {$.$};
\node at (1555,0) {$6{,}80388$};
\node at (1340,70) {$\lambda^4$};
\node at (1387,70) {$.$};
\node at (1411,70) {$.$};
\node at (1435,70) {$.$};
\node at (1459,70) {$.$};
\node at (1483,70) {$.$};
\node at (1507,70) {$.$};
\node at (1531,70) {$.$};
\node at (1555,70) {$3{,}99521$};
\node at (1340,140) {$\frac1{48}$};
\node at (1411,140) {$.$};
\node at (1435,140) {$.$};
\node at (1459,140) {$.$};
\node at (1483,140) {$.$};
\node at (1507,140) {$.$};
\node at (1531,140) {$.$};
\node at (1555,140) {$8{,}31876$};
\node at (1340,210) {$\sin2\Omega$};
\node at (1483,210) {$.$};
\node at (1507,210) {$.$};
\node at (1531,210) {$.$};
\node at (1555,210) {$9{,}98188$};
\node at (1555,280) {$0{,}06115$};
\draw (1555,295)--(1720,295);
\node at (1555,350) {$9{,}16088$};
\node at (1840,0) {$6$};
\node at (1882,0) {$.$};
\node at (1906,0) {$.$};
\node at (1930,0) {$.$};
\node at (1954,0) {$.$};
\node at (1978,0) {$.$};
\node at (2002,0) {$.$};
\node at (2026,0) {$.$};
\node at (2050,0) {$0{,}77815$};
\node at (1840,70) {$\cos\Omega^2$};
\node at (1978,70) {$.$};
\node at (2002,70) {$.$};
\node at (2026,70) {$.$};
\node at (2050,70) {$9{,}55453$};
\draw (2050,84)--(2210,84);
\node at (2050,140) {$0{,}33268$};
\node at (2050,210) {$2{,}1512$};
\node at (2050,280) {$1{,}1512$};
\node at (1735.00,280) {$.$};
\node at (1757.69,280) {$.$};
\node at (1780.38,280) {$.$};
\node at (1803.08,280) {$.$};
\node at (1825.77,280) {$.$};
\node at (1848.46,280) {$.$};
\node at (1871.15,280) {$.$};
\node at (1893.85,280) {$.$};
\node at (1916.54,280) {$.$};
\node at (1939.23,280) {$.$};
\node at (1961.92,280) {$.$};
\node at (1984.62,280) {$.$};
\node at (2007.31,280) {$.$};
\node at (2030.00,280) {$.$};
\node at (1005,350) {$.$};
\node at (2070,445) {$.$};
\node at (1080,430) {$+1518{,}1250$};
\node at (1080,500) {$+\phantom{1518}0{,}1448$};
\draw (1080,518)--(1360,518);
\node at (260,570) {$\omega=5913075{,}164\ \mathrm m$};
\node at (820,570) {$x'-\omega=+1518{,}270\ \mathrm m$};
\node at (1510,570) {$x'=5914593{,}434\ \mathrm m.$};

\node at (90,660) {$r$};
\node at (136,660) {$.$};
\node at (160,660) {$.$};
\node at (184,660) {$.$};
\node at (208,660) {$.$};
\node at (232,660) {$.$};
\node at (256,660) {$.$};
\node at (280,660) {$6{,}803\,8801\,230$};
\node at (90,730) {$\lambda$};
\node at (136,730) {$.$};
\node at (160,730) {$.$};
\node at (184,730) {$.$};
\node at (208,730) {$.$};
\node at (232,730) {$.$};
\node at (256,730) {$.$};
\node at (280,730) {$8{,}498\,8028\,660$};
\node at (90,800) {$\cos\Omega$};
\node at (208,800) {$.$};
\node at (232,800) {$.$};
\node at (256,800) {$.$};
\node at (280,800) {$9{,}777\,2647\,719$};
\draw (280,818)--(580,818);
\node at (280,870) {$5{,}079\,9477\,609$};
\node at (340,940) {$120211{,}982$};
\node at (400,1010) {$-5{,}637$};
\node at (400,1080) {$-0{,}005$};
\draw (280,1098)--(580,1098);
\node at (130,1160) {$y'=+120206{,}340\ \mathrm m.$};
\node at (700,660) {$\frac16$};
\node at (752,660) {$.$};
\node at (776,660) {$.$};
\node at (800,660) {$.$};
\node at (824,660) {$.$};
\node at (848,660) {$.$};
\node at (872,660) {$.$};
\node at (896,660) {$.$};
\node at (920,660) {$9{,}22185$};
\node at (700,730) {$r$};
\node at (752,730) {$.$};
\node at (776,730) {$.$};
\node at (800,730) {$.$};
\node at (824,730) {$.$};
\node at (848,730) {$.$};
\node at (872,730) {$.$};
\node at (896,730) {$.$};
\node at (920,730) {$6{,}80388$};
\node at (700,800) {$\lambda^3$};
\node at (752,800) {$.$};
\node at (776,800) {$.$};
\node at (800,800) {$.$};
\node at (824,800) {$.$};
\node at (848,800) {$.$};
\node at (872,800) {$.$};
\node at (896,800) {$.$};
\node at (920,800) {$5{,}49641$};
\node at (700,870) {$\cos\Omega$};
\node at (824,870) {$.$};
\node at (848,870) {$.$};
\node at (872,870) {$.$};
\node at (896,870) {$.$};
\node at (920,870) {$9{,}77726$};
\node at (700,940) {$\cos2\Omega$};
\node at (848,940) {$.$};
\node at (872,940) {$.$};
\node at (896,940) {$.$};
\node at (920,940) {$9{,}45168_n$};
\draw (920,955)--(1080,955);
\node at (920,1010) {$0{,}75108_n$};
\node at (1220,660) {$20$};
\node at (1272,660) {$.$};
\node at (1296,660) {$.$};
\node at (1320,660) {$.$};
\node at (1344,660) {$.$};
\node at (1368,660) {$.$};
\node at (1392,660) {$.$};
\node at (1416,660) {$.$};
\node at (1440,660) {$1{,}30103$};
\node at (1220,730) {$\cos\Omega^2$};
\node at (1344,730) {$.$};
\node at (1368,730) {$.$};
\node at (1392,730) {$.$};
\node at (1416,730) {$.$};
\node at (1440,730) {$9{,}55453$};
\draw (1440,748)--(1600,748);
\node at (1440,800) {$0{,}85556$};
\node at (1400,870) {$+1$};
\node at (1400,940) {$-7{,}1707$};
\node at (1400,1010) {$+3{,}0851$};
\draw (1460,1025)--(1610,1025);
\node at (1400,1080) {$-3{,}0856$};
\node at (1740,660) {$24$};
\node at (1802,660) {$.$};
\node at (1826,660) {$.$};
\node at (1850,660) {$.$};
\node at (1874,660) {$.$};
\node at (1898,660) {$.$};
\node at (1922,660) {$.$};
\node at (1946,660) {$.$};
\node at (1970,660) {$1{,}38021$};
\node at (1740,730) {$\cos\Omega^4$};
\node at (1874,730) {$.$};
\node at (1898,730) {$.$};
\node at (1922,730) {$.$};
\node at (1946,730) {$.$};
\node at (1970,730) {$9{,}10906$};
\draw (1970,748)--(2130,748);
\node at (1970,800) {$0{,}48927$};
\node at (1740,870) {$1:120$};
\node at (1874,870) {$.$};
\node at (1898,870) {$.$};
\node at (1922,870) {$.$};
\node at (1946,870) {$.$};
\node at (1970,870) {$7{,}92082$};
\node at (1740,940) {$r$};
\node at (1778,940) {$.$};
\node at (1802,940) {$.$};
\node at (1826,940) {$.$};
\node at (1850,940) {$.$};
\node at (1874,940) {$.$};
\node at (1898,940) {$.$};
\node at (1922,940) {$.$};
\node at (1946,940) {$.$};
\node at (1970,940) {$6{,}80388$};
\node at (1740,1010) {$\lambda^5$};
\node at (1802,1010) {$.$};
\node at (1826,1010) {$.$};
\node at (1850,1010) {$.$};
\node at (1874,1010) {$.$};
\node at (1898,1010) {$.$};
\node at (1922,1010) {$.$};
\node at (1946,1010) {$.$};
\node at (1970,1010) {$2{,}49401$};
\node at (1970,1080) {$0{,}48934_n$};
\draw (1970,1098)--(2130,1098);
\node at (1970,1160) {$7{,}70805_n$};
\node at (1620.00,1080) {$.$};
\node at (1643.21,1080) {$.$};
\node at (1666.43,1080) {$.$};
\node at (1689.64,1080) {$.$};
\node at (1712.86,1080) {$.$};
\node at (1736.07,1080) {$.$};
\node at (1759.29,1080) {$.$};
\node at (1782.50,1080) {$.$};
\node at (1805.71,1080) {$.$};
\node at (1828.93,1080) {$.$};
\node at (1852.14,1080) {$.$};
\node at (1875.36,1080) {$.$};
\node at (1898.57,1080) {$.$};
\node at (1921.79,1080) {$.$};
\node at (1945.00,1080) {$.$};
\end{tikzpicture}
\end{center}
\begin{center}\rule{4cm}{.4pt}\end{center}
Concerning Art.~[30], note that \textsc{Gauss}'s logarithmic table (\textsc{von Zach}'s \emph{Monatliche Correspondenz}. Vol.~XXVI. Gotha 1812, pp.~498---528) gives
\[
\mathrm A=\log n,\qquad\mathrm B=\log\left(1+\frac1n\right),\qquad
\mathrm C=\log(1+n),
\]
where $n$ denotes a positive number. $\mathrm A+\mathrm B=\mathrm C$.

Setting $\mathrm C=2\log\sec\psi=\frac{k\pi y}{10^7}$ gives $\mathrm A=2\log\operatorname{tang}\psi$, $\mathrm B=-2\log\sin\psi$. Setting $\mathrm B=2\log\sec\psi=\frac{k\pi y}{10^7}$ gives $\mathrm A=-2\log\operatorname{tang}\psi$, $\mathrm C=-2\log\sin\psi$. This yields the stated values for $\log\frac{\sin iy}{i}=\log\frac{\sin\psi^2}{2\cos\psi}$.
\begin{center}\rule{4cm}{.4pt}\end{center}
\bigskip
The two formulas in [32] are obtained as follows.

Setting $\Phi=90^\circ-p$, we have by 2) and 3), p.~199, when the origin of coordinates corresponds to a fixed point on the principal meridian,
\[
\begin{array}{r@{\qquad}l}
1)&\displaystyle\mathrm f(\xi)=\log\operatorname{hyp}
\left(\operatorname{cotang}\frac p2.\left(\frac{1-e\cos p}{1+e\cos p}\right)^{\frac12e}\right)-K,
\end{array}
\]
\par\endgroup
\vfill\noindent\hfill26\textsuperscript{$\ast$}\hspace*{2cm}
\clearpage
\noindent204\hfill\textsc{Remarks. Conformal Mapping of the Spheroid in the Plane.}\par\medskip
\begingroup\footnotesize
where $K$ is the value of the logarithm at the origin. Hence
\[
\mathrm f(\xi)+i\lambda=\log\operatorname{hyp}\left\{\operatorname{cotang}\frac p2.\left(\frac{1-e\cos p}{1+e\cos p}\right)^{\frac12e}.(\cos\lambda+i\sin\lambda)\right\}-K.
\]
Here $\xi$ is also the length of the meridian arc from the origin to latitude $90^\circ-p$. Like the abscissae, this arc is to be counted positive southward. Thus
\[
\begin{array}{r@{\qquad}l}
2)&\displaystyle\xi=\int\frac{a(1-ee)\,\mathrm dp}{\sqrt{(1-ee\cos p^2)^3}}.
\end{array}
\]
Now set
\[
\begin{array}{r@{\quad}l}
3)&\displaystyle\operatorname{cotang}\frac P2.\left(\frac{1-e\cos P}{1+e\cos P}\right)^{\frac12e}
=\operatorname{cotang}\frac p2.\left(\frac{1-e\cos p}{1+e\cos p}\right)^{\frac12e}.(\cos\lambda+i\sin\lambda),
\end{array}
\]
where, for $\lambda=0$, we have $P=p$, as well as $y=0$ and $x=\xi$. Then, since $\mathrm f(\xi)+i\lambda=\mathrm f(x+iy)$, we have
\[
\begin{array}{r@{\qquad}l}
4)&\displaystyle\mathrm f(x+iy)=\log\operatorname{hyp}\left(\operatorname{cotang}\frac P2.\left(\frac{1-e\cos P}{1+e\cos P}\right)^{\frac12e}\right)-K;
\end{array}
\]
and consequently the equation corresponding to 2)
\[
\begin{array}{r@{\qquad}l}
5)&\displaystyle x+iy=\int\frac{a(1-ee)\,\mathrm dP}{\sqrt{(1-ee\cos P)^3}}
\end{array}
\]
must hold.
\begin{center}\rule{4cm}{.4pt}\end{center}
\bigskip
The developments for articles [1]--[15], [21] and [22] probably date from between 1816 and 1820, while the remaining articles appear to date from the years 1825--1827.
\begin{flushright}\textsc{Krüger.}\end{flushright}
\begin{center}\rule{7cm}{.5pt}\end{center}
\par\endgroup
\clearpage
\vspace*{1.3cm}
\begin{center}
{\Large\bfseries CORRESPONDENCE.}\par
\vspace{1.7cm}
{\large\bfseries [On the Formulas for the Hanoverian Land Survey.]}\par
\bigskip
\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 18~April 1830.
\end{center}
\medskip
.\ .\ .\ .\ .\ .\ In your survey, if you intend to restrict yourself to one of the two methods discussed in my earlier letter, it seems to me most appropriate for you to calculate your results for the positions of the individual points in coordinate form. From these coordinates you can then calculate longitudes and latitudes for all the points for which you find this necessary. This procedure requires only a few compact auxiliary tables. Indeed, all the tables then needed can fit on one octavo page. The distinctive features of the method are then also very easy to learn. The material will fall into two chapters.

I. Modifications that the calculation of the coordinates must undergo because the surface of the Earth is not planar. This requires a short treatise, and the calculation itself requires a small auxiliary table.

II. Method for calculating from the given coordinates of a point 1) its longitude, 2) its latitude, 3) the direction of its meridian in the coordinate system.

This will require a second treatise and several small auxiliary tables. I shall begin with this chapter today.

The distance of a point from the equator, measured in fractions $\frac1{90}$, $\frac1{90.60}$, $\frac1{90.60.60}$ of the entire terrestrial quadrant instead of in toises or some other similar unit, I denote by $\psi$, and the latitude of the same point by $\varphi$. One problem, then, is to find $\varphi$ from $\psi$.
\clearpage
\noindent206\hfill\textsc{Correspondence.}\hfill\mbox{}\par\medskip
I do this with a table that, with $\psi$ as its argument, gives $\varphi-\psi$ directly. I have calculated this table using \textsc{Schmidt}'s latest flattening $\frac1{297{,}732}$ from $51^\circ$ to $56^\circ$, and I send it to you here.
\begin{center}
\GaussNewcommand{\arraystretch}{1.07}
\begin{tabular}[t]{|r@{\;}r|r@{\;}r|}
\hline
\multicolumn{2}{|c|}{$\psi$}&\multicolumn{2}{c|}{$\varphi-\psi$}\\\hline\hline
$51^\circ$&$0'$&$8'$&$28''{,}78$\\\hline
&$10$&&$28{,}14$\\
&$20$&&$27{,}47$\\
&$30$&&$26{,}79$\\
&$40$&&$26{,}10$\\
&$50$&&$25{,}38$\\
$52$&$0$&$8$&$24{,}65$\\\hline
&$10$&&$23{,}90$\\
&$20$&&$23{,}13$\\
&$30$&&$22{,}35$\\
&$40$&&$21{,}55$\\
&$50$&&$20{,}73$\\
$53$&$0$&$8$&$19{,}90$\\\hline
&$10$&&$19{,}05$\\
&$20$&&$18{,}18$\\
&$30$&&$17{,}30$\\
&$40$&&$16{,}40$\\
&$50$&&$15{,}48$\\
$54$&$0$&$8$&$14{,}54$
\end{tabular}
\hspace{2cm}
\begin{tabular}[t]{|r@{\;}r|r@{\;}r|}
\hline
\multicolumn{2}{|c|}{$\psi$}&\multicolumn{2}{c|}{$\varphi-\psi$}\\\hline\hline
$54^\circ$&$0'$&$8'$&$14''{,}54$\\\hline
&$10$&&$13{,}59$\\
&$20$&&$12{,}63$\\
&$30$&&$11{,}64$\\
&$40$&&$10{,}64$\\
&$50$&&$9{,}62$\\
$55$&$0$&$8$&$8{,}59$\\\hline
&$10$&&$7{,}54$\\
&$20$&&$6{,}47$\\
&$30$&&$5{,}39$\\
&$40$&&$4{,}29$\\
&$50$&&$3{,}17$\\
$56$&$0$&$8$&$2{,}04$
\end{tabular}
\end{center}
If you wish to extend this table or calculate it to more decimal places, the following formula serves that purpose.
\[
\begin{aligned}
\varphi=\psi&+520''{,}4633364\sin2\psi\\
&+0{,}7660757\sin4\psi\\
&+0{,}0015444\sin6\psi\\
&+0{,}0000035\sin8\psi.
\end{aligned}
\]
No instructions are needed for finding $\psi$ for any point on the principal meridian from its $x$ and the value of $\psi$ corresponding to the origin, $\psi^\circ$, since this is a simple rule-of-three calculation.
\clearpage
\noindent{\small\textsc{On the Formulas for the Hanoverian Land Survey.}}\hfill207\par\medskip
Naturally this preliminary calculation is more or less expeditious depending on the choice of the unit of length. For this reason, and for others, I have chosen the 10\,000\,000th part of the terrestrial quadrant as my unit of length. For brevity I call it a metre, though it differs from the legal metre. With \textsc{Schmidt}'s dimensions my metre is $443^{\mathrm{lin}}{,}29849$. Therefore setting
\[
\psi=\psi^\circ-0''{,}0324.x\ [=\psi^\circ-0'{,}00054.x]
\]
is enough. If you choose toises, the equation
\[
\psi=\psi^\circ-1^\circ.\frac{x}{57008{,}551}
\]
must be written.

You can also easily find $\psi^\circ$ indirectly from the auxiliary table above if $\varphi^\circ$ is given. For Göttingen I set
\[
\psi^\circ=51^\circ23'20''{,}6082,
\]
to which $\varphi^\circ=51^\circ31'47''{,}85$ corresponds.

If, for example, $x=-115163{,}725$ toises, we obtain
\[
\begin{array}{r@{\quad}r@{\;}r@{\;}r}
\psi=&51^\circ&23'&20''{,}6082\\
+&2&1&12{,}4074\\\cline{2-4}
=&53&24&33{,}02
\end{array}
\]
From this the table gives
\[
\varphi=53^\circ32'50''{,}80.
\]
This is the latitude of your meridian circle when it is derived from the latitude of mine using \textsc{Schmidt}'s dimensions for the Earth.

This differs from my astronomical determination by $5''{,}53$. These $5''{,}53$ are the sum of the irregularities in the figure of the Earth at Göttingen and Altona (more precisely, the algebraic difference). The latitude $53^\circ32'45''{,}27$ would correspond to $\psi=53^\circ24'27''{,}48$. So if one wished to divide that difference equally, one could also set
\[
\begin{array}{r@{\quad}r@{\;}r@{\;}r}
\text{for Göttingen: }\psi=&51^\circ&23'&17''{,}84\\
\text{for Altona: }\psi=&53&24&30{,}25.
\end{array}
\]
\clearpage
\noindent208\hfill\textsc{Correspondence.}\hfill\mbox{}\par\medskip
As for the main problem, I denote the given coordinates [by] $x$, $y$. I denote the latitude (calculated according to the rule above) of the point whose coordinates are $x$ and $0$ by $\varphi$, the longitude sought by $\lambda$ (reckoned from the principal meridian), the latitude sought by $\Phi$, and the angle that the meridian of the place makes with the line of constant $y$ (the convergence of the meridians) by $c$.

These\raisebox{.65ex}{.} three quantities can then be expressed by series of the following form
\[
\begin{aligned}
\llap{\text{\raisebox{.45ex}{.}\hspace{1em}}}\lambda&=\alpha y-\beta y^3+\gamma y^5-\text{etc.}\\
\Phi&=\varphi-\alpha'yy+\beta'y^4-\gamma'y^6+\text{etc.}\\
c&=\alpha''y-\beta''y^3+\gamma''y^5-\text{etc.},
\end{aligned}
\]
where the coefficients $\alpha$, $\alpha'$, $\alpha''$, $\beta$, etc. depend on $\varphi$. In the cases to which I restrict the use of the coordinate method, however, one never needs to go beyond $y^4$. On this assumption I find it more convenient to modify the form of the series slightly. Namely, I set $\alpha y=l$ and then write
\[
\begin{aligned}
\lambda&=\frac lA\\
\Phi&=\varphi-\frac{\alpha'yy}{B}\\
c&=\frac{\alpha''y}{C},
\end{aligned}
\]
where $A$, $B$, $C$ will be only very slightly greater than $1$. The Briggsian logarithms can now simply be set equal to
\[
\begin{aligned}
\log A&=Dll\\
\log B&=Ell\\
\log C&=Fll,
\end{aligned}
\]
where $D$, $E$, $F$ are functions of $\varphi$. For example, $D=\frac{\beta k}{\alpha^3}$ if $k$ is the modulus of the Briggsian logarithms, or, if $\log A$ is to be expressed directly in units of the seventh decimal place, $D=\frac{10^7.\beta k}{\alpha^3}$ (as it is to be understood in my table copied below).

Thus we need only a second auxiliary table, which could be arranged to give, with $\varphi$ as the argument, the logarithms of $\alpha$, $\alpha'$, $\alpha''$, $D$, $E$ and $F$. Here too, however, it is more convenient to make a slight modi-\par
\clearpage
\noindent{\small\textsc{On the Formulas for the Hanoverian Land Survey.}}\hfill209\par\medskip
\noindent fication. Namely, setting the eccentricity $=e$ and the radius of the Earth's equator $=a$, we have
\[
\begin{aligned}
\alpha&=\frac{\sqrt{(1-ee\sin\varphi^2)}}{a\cos\varphi}.206265\\
\alpha'&=\frac{(1-ee\sin\varphi^2)^2.\operatorname{tang}\varphi}{2aa(1-ee)}.206265\\
\alpha''&=\frac{\sqrt{(1-ee\sin\varphi^2)}}a.\operatorname{tang}\varphi.206265.
\end{aligned}
\]
I therefore write
\[
\begin{aligned}
\frac{206265.\sqrt{(1-ee\sin\varphi^2)}}a&=G\\
\frac{206265.(1-ee\sin\varphi^2)^2}{2aa(1-ee)}&=H,
\end{aligned}
\]
and include in my table, in place of the logarithms of $\alpha$, $\alpha'$, $\alpha''$, those of $G$ and $H$. In this way I save one column, and I gain the advantage that the values of these logarithms change very slowly. I therefore need to advance the argument $\varphi$ in the table only from one $10$-minute mark to the next $10$-minute mark, whereas a table for $\log\alpha$, etc. themselves would have to be intolerably large to be convenient to use. The entire calculation therefore rests on the formulas[*)]
\[
\begin{array}{r@{\qquad}l}
1)&\displaystyle l=\frac{Gy}{\cos\varphi},\\[3pt]
2)&\log A=Dll\\[3pt]
3)&\log B=Ell\\[3pt]
4)&\log C=Fll;\\[3pt]
5)&\displaystyle\lambda=\frac lA\\[3pt]
6)&\displaystyle\Phi=\varphi\mathbin{\overset{\raisebox{.15ex}{\scriptsize.}}{-}}\frac{Hyy\operatorname{tang}\varphi}{B}\\[3pt]
7)&\displaystyle c=\frac{Gy\operatorname{tang}\varphi}{C}.
\end{array}
\]
I have calculated this table from $\varphi=51^\circ$ to $\varphi=55^\circ$ and send it to you. Note, however, that if you choose another unit of length, toises for example, your $\log G$ must exceed mine by the logarithm of the ratio $\left(\text{by }\log\frac{864}{443{,}29849}\right)$, and your $\log H$ by twice that amount. Should you ever wish to extend the table any
\par\medskip\noindent\rule{4cm}{.4pt}\par
{\footnotesize [*) Cf. Art.~3, p.~148.]\par}
\vfill\noindent{\footnotesize IX.}\hfill27\hfill\mbox{}\par
\clearpage
\noindent210\hfill\textsc{Correspondence.}\hfill\mbox{}\par\medskip
\noindent further, I shall gladly send you the formulas for $D$, $E$ and $F$ (those for $G$ and $H$ have already been given above).

To illustrate, I give the calculation of an example twice, first with \textsc{Delambre}'s expansiveness, and then in the form in which I usually write the calculation myself, leaving out everything superfluous.\ .\ .\ .\ .\ .\ .\ .\ .\ .
\begin{center}
Second auxiliary table.\par\medskip
\begingroup\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.08}
\begin{tabular}{|r@{\;}r|r|r|r|r|r|}
\hline
\multicolumn{2}{|c|}{$\varphi$}&$\log G$&$\log H$&$\log D$&$\log E$&$\log F$\\\hline\hline
&&$-10$&$-10$&$-10$&$-10$&$-10$\\
$51^\circ$&$0'$&$8{,}508\,9341$&$1{,}403\,5727$&$5{,}43626$&$5{,}50708$&$5{,}53135$\\
&$10$&$299$&$561$&$703$&$643$&$36$\\
&$20$&$258$&$395$&$779$&$578$&$36$\\
&$30$&$216$&$229$&$855$&$513$&$37$\\
&$40$&$175$&$1{,}403\,5063$&$5{,}43931$&$448$&$38$\\
&$50$&$133$&$1{,}403\,4898$&$5{,}44006$&$383$&$38$\\\hline
$52$&$0$&$8{,}508\,9092$&$1{,}403\,4733$&$5{,}44082$&$5{,}50317$&$5{,}53139$\\
&$10$&$051$&$568$&$157$&$252$&$40$\\
&$20$&$8{,}508\,9010$&$403$&$231$&$187$&$40$\\
&$30$&$8{,}508\,8969$&$239$&$306$&$122$&$41$\\
&$40$&$928$&$1{,}403\,4074$&$380$&$5{,}50057$&$41$\\
&$50$&$887$&$1{,}403\,3910$&$454$&$5{,}49992$&$42$\\\hline
$53$&$0$&$8{,}508\,8846$&$1{,}403\,3747$&$5{,}44528$&$5{,}49927$&$5{,}53143$\\
&$10$&$805$&$583$&$602$&$862$&$43$\\
&$20$&$764$&$420$&$675$&$797$&$44$\\
&$30$&$723$&$257$&$748$&$732$&$44$\\
&$40$&$683$&$1{,}403\,3095$&$821$&$667$&$45$\\
&$50$&$642$&$1{,}403\,2932$&$894$&$602$&$46$\\\hline
$54$&$0$&$8{,}508\,8602$&$1{,}403\,2770$&$5{,}44966$&$5{,}49537$&$5{,}53146$\\
&$10$&$561$&$609$&$5{,}45038$&$472$&$47$\\
&$20$&$521$&$447$&$110$&$407$&$47$\\
&$30$&$481$&$286$&$182$&$342$&$48$\\
&$40$&$440$&$1{,}403\,2125$&$253$&$278$&$48$\\
&$50$&$400$&$1{,}403\,1965$&$324$&$213$&$49$\\\hline
$55$&$0$&$8{,}508\,8360$&$1{,}403\,1805$&$5{,}45395$&$5{,}49148$&$5{,}53149$\\
\end{tabular}\par\endgroup
\end{center}
\underline{Note}. In coordinates I communicated earlier, the unit is $\frac1{10000000}$ of the terrestrial quadrant according to \textsc{Walbeck}'s dimensions. To convert them into coordinates based on the unit $\frac1{10000000}$ of the terrestrial quadrant according to \textsc{Schmidt}'s latest dimensions, they must first be multiplied by $\frac{57009738}{57008551}$ or by $1+\frac1{47282}$.
\clearpage
\noindent{\small\textsc{On the Formulas for the Hanoverian Land Survey.}}\hfill211\par\medskip
\begin{center}
Detailed sample calculation for\\Neuwerk.\par\medskip
\begin{tikzpicture}[x=.006cm,y=-.006cm,every node/.style={anchor=base west,inner sep=0pt,font=\fontsize{8.8}{10}\selectfont},line width=.35pt]
\node at (280,60) {$x=-266575{,}038$};
\node at (940,60) {$y=+95076{,}254$};
\node at (50,330) {$\frac{54}{100000}x=-$};
\node at (460,375) {$\left\{\begin{array}{r}133{,}287\,519\\[5pt]10{,}663\,002\end{array}\right.$};
\draw (480,455) -- (825,455);
\node at (320,520) {$=-143'{,}950\,521$};
\node at (-20,610) {$-0{,}00054x=$};
\node at (490,610) {$2^\circ23'57''{,}03$};
\node at (255,695) {$\psi^\circ=$};
\node at (465,695) {$51\ \ 23\ \ 20{,}61$};
\draw (480,735) -- (825,735);
\node at (265,790) {$\psi=$};
\node at (465,790) {$53\ \ 47\ \ 17{,}64$};
\node at (165,880) {$\varphi-\psi=$};
\node at (600,880) {$8\ \ 15{,}73$};
\draw (480,915) -- (748,915);
\draw (758,915) -- (825,915);
\node at (265,970) {$\varphi=$};
\node at (465,970) {$53\ \ 55\ \ 33{,}37$};
\node at (5,1080) {$-\frac{Hyy\operatorname{tang}\varphi}{B}=$};
\node (PhiCorrection) at (465,1080) {$-\qquad31{,}40$};
\draw (480,1105) -- (825,1105);
\node at (270,1170) {$\Phi=$};
\node at (465,1170) {$53^\circ55'\ \ 1''{,}97$};
\node at (940,330) {$y$};
\node at (996,330) {$.$};
\node at (1030,330) {$.$};
\node at (1064,330) {$.$};
\node at (1098,330) {$.$};
\node at (1132,330) {$.$};
\node at (1166,330) {$.$};
\node at (1200,330) {$.$};
\node at (1240,330) {$4{,}978\,0721$};
\node at (940,420) {$G$};
\node at (1030,420) {$.$};
\node at (1064,420) {$.$};
\node at (1098,420) {$.$};
\node at (1132,420) {$.$};
\node at (1166,420) {$.$};
\node at (1200,420) {$.$};
\node at (1240,420) {$8{,}508\,8620-10$};
\node at (940,605) {$Gy$};
\node at (1064,605) {$.$};
\node at (1098,605) {$.$};
\node at (1132,605) {$.$};
\node at (1166,605) {$.$};
\node at (1200,605) {$.$};
\node at (1240,605) {$3{,}486\,9341$};
\node at (940,695) {$\cos\varphi$};
\node at (1098,695) {$.$};
\node at (1132,695) {$.$};
\node at (1166,695) {$.$};
\node at (1200,695) {$.$};
\node at (1240,695) {$9{,}769\,9904-10$};
\node at (940,880) {$A$};
\node at (996,880) {$.$};
\node at (1030,880) {$.$};
\node at (1064,880) {$.$};
\node at (1098,880) {$.$};
\node at (1132,880) {$.$};
\node at (1166,880) {$.$};
\node at (1200,880) {$.$};
\node (Aval) at (1240,880) {$0{,}000\,0764$};
\node at (940,1030) {$\lambda$};
\node at (996,1030) {$.$};
\node at (1030,1030) {$.$};
\node at (1064,1030) {$.$};
\node at (1098,1030) {$.$};
\node at (1132,1030) {$.$};
\node at (1166,1030) {$.$};
\node at (1200,1030) {$.$};
\node at (1240,1030) {$3{,}716\,8673$};
\node at (940,1325) {$yy$};
\node at (1030,1325) {$.$};
\node at (1064,1325) {$.$};
\node at (1098,1325) {$.$};
\node at (1132,1325) {$.$};
\node at (1166,1325) {$.$};
\node at (1200,1325) {$.$};
\node at (1240,1325) {$9{,}956\,1442$};
\node at (940,1415) {$\operatorname{tang}\varphi$};
\node at (1132,1415) {$.$};
\node at (1166,1415) {$.$};
\node at (1200,1415) {$.$};
\node at (1240,1415) {$0{,}137\,5588$};
\node at (940,1505) {$H$};
\node at (1030,1505) {$.$};
\node at (1064,1505) {$.$};
\node at (1098,1505) {$.$};
\node at (1132,1505) {$.$};
\node at (1166,1505) {$.$};
\node at (1200,1505) {$.$};
\node at (1240,1505) {$1{,}403\,2842-10$};
\node at (940,1690) {$B$};
\node at (996,1690) {$.$};
\node at (1030,1690) {$.$};
\node at (1064,1690) {$.$};
\node at (1098,1690) {$.$};
\node at (1132,1690) {$.$};
\node at (1166,1690) {$.$};
\node at (1200,1690) {$.$};
\node (Bval) at (1240,1690) {$0{,}000\,0850$};
\node at (940,1965) {$Gy$};
\node at (1064,1965) {$.$};
\node at (1098,1965) {$.$};
\node at (1132,1965) {$.$};
\node at (1166,1965) {$.$};
\node at (1200,1965) {$.$};
\node at (1240,1965) {$3{,}486\,9341$};
\node at (940,2055) {$\operatorname{tang}\varphi$};
\node at (1132,2055) {$.$};
\node at (1166,2055) {$.$};
\node at (1200,2055) {$.$};
\node at (1240,2055) {$0{,}137\,5588$};
\node at (940,2240) {$C$};
\node at (996,2240) {$.$};
\node at (1030,2240) {$.$};
\node at (1064,2240) {$.$};
\node at (1098,2240) {$.$};
\node at (1132,2240) {$.$};
\node at (1166,2240) {$.$};
\node at (1200,2240) {$.$};
\node (Cval) at (1240,2240) {$0{,}000\,0923$};
\node at (940,2345) {$c$};
\node at (996,2345) {$.$};
\node at (1030,2345) {$.$};
\node at (1064,2345) {$.$};
\node at (1098,2345) {$.$};
\node at (1132,2345) {$.$};
\node at (1166,2345) {$.$};
\node at (1200,2345) {$.$};
\node at (1240,2345) {$3{,}624\,4006$};
\node at (1240,790) {$3{,}716\,9437$};
\node at (1240,1595) {$1{,}496\,9872$};
\node at (1240,1785) {$1{,}496\,9022$};
\node at (1240,2145) {$3{,}624\,4929$};
\draw (1240,455) -- (1690,455);
\draw (1240,735) -- (1690,735);
\draw (1240,915) -- (1690,915);
\draw (1060,1275) -- (1550,1275);
\draw (1240,1545) -- (1660,1545);
\draw (1240,1725) -- (1550,1725);
\draw (1240,1905) -- (1550,1905);
\draw (1240,2095) -- (1550,2095);
\draw (1240,2290) -- (1550,2290);
\node at (940,1165) {$\lambda=5210''{,}355$};
\node at (995,1255) {$=1^\circ26'50''{,}355$};
\node (Zahl) at (940,1875) {$\text{Number}\quad=31{,}398$};
\node at (940,2440) {$c=4211''{,}149$};
\node at (995,2530) {$=1^\circ10'11''{,}15$};
\node at (1800,60) {$ll$};
\node at (1860,60) {$.$};
\node at (1894,60) {$.$};
\node at (1928,60) {$.$};
\node at (1962,60) {$.$};
\node at (1996,60) {$.$};
\node at (2030,60) {$7{,}43389$};
\node at (1800,150) {$D$};
\node at (1860,150) {$.$};
\node at (1894,150) {$.$};
\node at (1928,150) {$.$};
\node at (1962,150) {$.$};
\node at (1996,150) {$.$};
\node at (2030,150) {$5{,}44934-10$};
\node at (1800,605) {$ll$};
\node at (1860,605) {$.$};
\node at (1894,605) {$.$};
\node at (1928,605) {$.$};
\node at (1962,605) {$.$};
\node at (1996,605) {$.$};
\node at (2030,605) {$7{,}43389$};
\node at (1800,695) {$E$};
\node at (1860,695) {$.$};
\node at (1894,695) {$.$};
\node at (1928,695) {$.$};
\node at (1962,695) {$.$};
\node at (1996,695) {$.$};
\node at (2030,695) {$5{,}49566-10$};
\node at (1800,1060) {$ll$};
\node at (1860,1060) {$.$};
\node at (1894,1060) {$.$};
\node at (1928,1060) {$.$};
\node at (1962,1060) {$.$};
\node at (1996,1060) {$.$};
\node at (2030,1060) {$7{,}43389$};
\node at (1800,1150) {$F$};
\node at (1860,1150) {$.$};
\node at (1894,1150) {$.$};
\node at (1928,1150) {$.$};
\node at (1962,1150) {$.$};
\node at (1996,1150) {$.$};
\node at (2030,1150) {$5{,}53146-10$};
\node at (2030,240) {$2{,}88323$};
\node at (2030,790) {$2{,}92955$};
\node at (2030,1240) {$2{,}96535$};
\node (Dll) at (1800,420) {$Dll=764$};
\node (Ell) at (1800,880) {$Ell=850$};
\node (Fll) at (1800,1325) {$Fll=923$};
\draw (2030,195) -- (2335,195);
\draw (1800,455) -- (2350,455);
\draw (2030,735) -- (2390,735);
\draw (1800,915) -- (2350,915);
\draw (2030,1195) -- (2390,1195);
\draw ([xshift=-.5pt]Dll.base west) -- (1740,420) -- (1740,880) -- ([xshift=.5pt]Aval.base east);
\draw ([xshift=-1pt,yshift=-2pt]Ell.base west) -- (1680,990);
\draw (1680,1000) -- (1680,1690) -- ([xshift=.5pt]Bval.base east);
\draw ([xshift=-.5pt]Fll.base west) -- (1740,1325) -- (1740,2240) -- ([xshift=.5pt]Cval.base east);
\draw ([xshift=.5pt]PhiCorrection.base east) -- (880,1080) -- (880,1868);
\draw (880,1875) -- ([xshift=-.5pt]Zahl.base west);
\draw (1700,590) -- (1700,670);
\draw (1691,654) -- (1700,670) -- (1709,654);
\draw (1692,590) -- (1700,598) -- (1708,590);
\draw (1692,600) -- (1700,608) -- (1708,600);
\draw (1692,610) -- (1700,618) -- (1708,610);
\draw (1640,1230) -- (1640,1310);
\draw (1631,1294) -- (1640,1310) -- (1649,1294);
\draw (1632,1230) -- (1640,1238) -- (1648,1230);
\draw (1632,1240) -- (1640,1248) -- (1648,1240);
\draw (1632,1250) -- (1640,1258) -- (1648,1250);
\draw (1700,1710) -- (1700,1790);
\draw (1691,1774) -- (1700,1790) -- (1709,1774);
\draw (1692,1710) -- (1700,1718) -- (1708,1710);
\draw (1692,1720) -- (1700,1728) -- (1708,1720);
\draw (1692,1730) -- (1700,1738) -- (1708,1730);
\draw (845,1545) -- (845,1465);
\draw (836,1481) -- (845,1465) -- (854,1481);
\draw (837,1545) -- (845,1537) -- (853,1545);
\draw (837,1535) -- (845,1527) -- (853,1535);
\draw (837,1525) -- (845,1517) -- (853,1525);
\end{tikzpicture}
\end{center}
\vfill\hfill$27^*$\hspace*{2cm}\par
\endgroup

\par\clearpage
\noindent212\hfill\textsc{Correspondence.}\hfill\mbox{}\par\medskip
\begin{center}Concise Sample Calculation.\\Neuwerk.\end{center}
\[
\begin{array}{r@{\qquad}r@{\qquad}r}
-266575{,}038&+95076{,}254&\\[8pt]
\begin{array}[t]{r}
133{,}287\,519\\10{,}663\,002\\\hline
143{,}950\,521\\2^\circ\,23'\,57''{,}03\\51\quad23\quad20{,}61\\\hline
53\quad47\quad17{,}64\\8\quad15{,}73\\\hline
53\quad55\quad33{,}37\\-31{,}40\\\hline
53^\circ\,55'\quad1''{,}97\\\hline
\end{array}&
\begin{array}[t]{r}
4{,}978\,0721\\8{,}508\,8620\\\hline
3{,}486\,9341\\9{,}769\,9904\\0{,}137\,5588\\9{,}956\,1442\\1{,}403\,2842\\\hline
3{,}716\,9437\\-764\\\hline
1{,}496\,9872\\-850\\\hline
3{,}624\,4929\\-923
\end{array}&
\begin{array}[t]{r}
7{,}43389\\\hline5{,}44934\\5{,}49566\\5{,}53146\\[8pt]
5210''{,}355\\1^\circ\,26'\,50''{,}355\\\hline
4211''{,}149\\1^\circ\,10'\,11''{,}15\\\hline
\end{array}
\end{array}
\]
\bigskip
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 30 April 1830.\end{center}
. . . . . . I now continue with the auxiliary tables. Today I give only the formulas for the remaining three columns used in calculating longitude, latitude and convergence. I do not know, however, whether I denoted them by \(D,E\) and \(F\) in my previous letter.

Numbers whose logarithms are entered:
\[
\begin{array}{@{}l@{\;}l@{}}
\text{Longitude . . . . }[D=]&h\left(\frac34-\frac14\cos2\varphi+\frac{ee}{2(1-ee)}\cos\varphi^4\right)\\[6pt]
\text{Latitude . . . . }[E=]&h\left(\frac34+\frac{2-11ee}{4(1-ee)}\cos\varphi^2+\frac{5ee}{2(1-ee)}\cos\varphi^4-\frac{e^4}{(1-ee)^2}\cos\varphi^6\right)\\[6pt]
\text{Convergence }[F=]&h\left(1-\frac{ee}{1-ee}\cos\varphi^4-\frac{2e^4}{(1-ee)^2}\cos\varphi^6\right).
\end{array}
\]
\[
\text{Here we have }h=\frac{k\,.\,10^7}{3\,.\,(206265)^2};\qquad
\begin{array}{l}
k=\text{modulus}=0{,}434\rlap{\raisebox{-.5ex}{\tiny.}}^{\prime}2945\\
\log h=5{,}531\,8128-10.
\end{array}
\]

\par\clearpage
\noindent\mbox{}\hfill{\small\textsc{On the Formulas for the Hanoverian Land Survey.}}\hfill213\par\medskip
Note that these formulas are complete, that is, they are not infinite series and contain only these terms. . . . . . .

To increase your confidence in \textsc{Schmidt}'s calculation, I note that he calculated the two principal elements of the Earth's dimensions four times, but only once did he recalculate because of an error in arithmetic. Specifically:
\begin{list}{}{\setlength{\leftmargin}{2em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item[1)] The numbers in my determination of latitude, etc.

These had contained an error in arithmetic, which he later corrected, hence
\item[2)] the numbers in his Geography and in your A. N.

Only later did I draw his attention to the correction of the standards of length used in the East Indies, hence
\item[3)] the calculation whose result is in the preface to the book.

Finally, he has since made a fourth calculation. He did so to include among the data the results of \textsc{Struve}'s arc measurement, which had only subsequently come to his attention, and not on account of an error in arithmetic. The result
\item[4)] was communicated to me by him in manuscript and is the same as that underlying my new auxiliary tables, namely
\end{list}
\[
\text{Flattening}=\frac1{297{,}732};\qquad
\frac{\text{Earth's meridian quadrant}}{90}=57008{,}551.
\]
. . . . . .
\bigskip
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 17 May 1831.\end{center}
. . . . . . There are \textls[120]{several} ways of calculating the coordinates from latitudes and longitudes, each with its own advantages in the appropriate situation. For the case in which you need such calculations, it is most convenient to use the series, which then converge so rapidly that very few terms suffice.

If the coordinates \(x,y\) correspond to latitude \(\varphi\) and longitude \(\lambda\), the form is as follows\textsuperscript{[*)]}:
\[
\begin{array}{l}
x=A-A'\lambda\lambda-A''\lambda^4-\text{etc.}\\
y=B\lambda+B'\lambda^3+\text{etc.},
\end{array}
\]
\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) Cf. Art. 13, p. 158.]\par}

\par\clearpage
\noindent214\hfill\textsc{Correspondence.}\hfill\mbox{}\par\medskip
\noindent where \(A,A',A''\), etc., and \(B,B'\), etc., are functions of \(\varphi\). Their numerical values are to be calculated for the whole degrees (or half degrees, etc.) that occur within the map.

You need no instructions from me for calculating \(A\), since it depends solely on the rectification of an elliptic arc. Let \(\varphi^\circ\) be the latitude of the place from which the coordinates \(x\) are counted southward, \(u^\circ\) its actual distance from the equator, and \(u\) the variable distance of the parallel \(\varphi\) from the equator (both \(u,u^\circ\) expressed in the unit chosen for the coordinates). Then \(A=u^\circ-u\). For this you can also use an auxiliary table I sent you earlier\textsuperscript{[*)]}. You can calculate the values of the other coefficients using the following formulas, which are \textls[120]{absolutely} exact.
\[
\begin{aligned}
A'&=\frac{asc}{2p}\\[4pt]
A''&=\frac{asc}{24(1-ee)^2p}\bigl(5-ee-(6+6ee)ss+(9ee+3e^4)s^4-4e^4s^6\bigr)\\[4pt]
B&=\frac{ac}{p}\\[4pt]
B'&=\frac{ac}{6(1-ee)p}(1-2ss+ees^4).
\end{aligned}
\]
The following points should be noted.

The notation is as follows:
\begin{quote}
\(a\) denotes the radius of the equator and \(e\) the eccentricity;
\[
\GaussRightBrace{\begin{array}{l}
c=\cos\varphi\\s=\sin\varphi\\p=\surd(1-eess)
\end{array}}\ \text{for brevity;}
\]
\end{quote}
\noindent moreover, the unit taken for \(\lambda\) is the arc \(57^\circ17'45''\). If, for instance, you ultimately wish to calculate the coordinates for successive degrees of \(\lambda\), it is best at the outset to give the coefficient \(B\) the factor \(\frac1{57{,}296}=\frac{3600}{206265}=\frac\pi{180}\) and likewise to multiply the coefficients \(A',B',A''\) at once by the second, third and fourth powers of \(\frac\pi{180}\).

The formulas become somewhat simpler if you set \(\frac{ee}{1-ee}=m\) and recast them accordingly. I myself used them in this form for my
\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) Page 206.]\par}

\par\clearpage
\noindent\mbox{}\hfill{\small\textsc{On the Formulas for the Hanoverian Land Survey.}}\hfill215\par\medskip
\noindent calculations, but did not keep them\textsuperscript{[*)]}. I therefore leave the very small task of that transformation to you. Taking \(\varphi^\circ=51^\circ31'47''{,}85\), using Mr. \textsc{Schmidt}'s latest determination of the flattening, and choosing the \(10\,000\,000\)th part of the Earth's meridian quadrant in this shape as the unit of length, I find, with \(\lambda=n\) degrees:
\[
\begin{array}{c@{\quad}l@{\qquad}l}
\varphi&x=&y=\\
51^\circ&+58947{,}1-475{,}95nn-0{,}0167n^4&70180{,}0n-0{,}737n^3\\
52^\circ&-52287{,}0-472{,}16nn-0{,}0154n^4&68660{,}7n-0{,}840n^3\\
53^\circ&-163539{,}8-467{,}79nn-0{,}0140n^4&67120{,}2n-0{,}936n^3\\
54^\circ&-274811{,}2-462{,}85nn-0{,}0127n^4&65559{,}1n-1{,}026n^3\\
55^\circ&-386100{,}9-457{,}34nn-0{,}0114n^4&63977{,}8n-1{,}109n^3.
\end{array}
\]
. . . . . .
\bigskip
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 25 June 1831.\end{center}
. . . . . . As for calculating the coordinates, there are two problems to solve, namely:

1) Given the actual length \(R\) of a shortest line on the spheroid whose endpoints have coordinates \(x,y;\ x',y'\) respectively in the projection, find the distance [in] the projection, that is, the quantity \(r=\surd((x'-x)^2+(y'-y)^2)\). Here is the solution of the inverse problem. For all your cases the following is sufficiently accurate:
\[
\log R=\log r-k\,.\,\frac{(1-ee\sin\varphi^2)^2}{2aa(1-ee)}\,.\,\frac{yy+yy'+y'y'}3.
\]
Since \(y\) and \(y'\) need only be known approximately here, it is enough to make a preliminary calculation of the coordinates as though everything were in plano. The formula thus also serves to find \(r\) from \(R\). \(k\) is the modulus of Briggsian logarithms.

For the actual computation I put the formula in the following form:
\[
\log r=\log R+\{\alpha(y+y')^2+\beta(y-y')^2\}q,
\]
\noindent where
\[
\alpha=\frac{k}{4\,.\,206265},\quad\beta=\frac{k}{12\,.\,206265},\quad q=206265\,.\,\frac{(1-ee\sin\varphi^2)^2}{2aa(1-ee)};
\]
\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) These formulas are found in Art. 13 at the bottom of p. 157.]\par}

\par\clearpage
\noindent216\hfill\textsc{Correspondence.}\hfill\mbox{}\par\medskip
\noindent here we have
\[
\begin{array}{l}
\log\alpha=3{,}72130-10\\
\log\beta=3{,}24418-10.
\end{array}
\]
For \(q\) I have an auxiliary table which need depend only on \(x\) and which I believe I have already sent you\textsuperscript{[*)]}. Clearly \(\alpha,\beta\) are independent of the unit of measure, whereas \(q\) is not. An auxiliary table for it depends both on the unit of measure and on the origin of the \(x\)-coordinates. If you use a different unit and a different origin, you would therefore have to transform my table first.

This gives you \(\log r-\log R\) as a decimal fraction. If you want the value directly in units of the seventh decimal place, you need only use \(\log\alpha=0{,}72130,\ \log\beta=0{,}24418\).

2) Given an angle measured at \(P\) between \(PP'\) and \(PP''\), find the angle corresponding to it in the projection. Here again the inverse problem takes its place.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\normalsize]
\node at (1.8,2) {Spheroid};\node at (9,2) {Drawing in plano};
\draw (0,.7) circle(.035);\node[above left] at (0,.7) {$P''$};
\draw (2.1,1.2) circle(.035);\node[above right] at (2.1,1.2) {$P$};
\draw (2.85,.25) circle(.035);\node[above right] at (2.85,.25) {$P'$};
\draw (7.1,.7) circle(.035);\node[above left] at (7.1,.7) {$p''$};
\draw (9.3,1.2) circle(.035);\node[above right] at (9.3,1.2) {$p$};
\draw (10.05,.25) circle(.035);\node[above right] at (10.05,.25) {$p'$};
\end{tikzpicture}
\end{center}
Let the coordinates of \(p,p',p''\) be respectively
\[
\begin{array}{ccc}x,&x',&x'',\\y,&y',&y'',\end{array}
\]
\noindent then:
\[
\begin{aligned}
P'PP''={}&p'pp''-q^*(x'-x)\left(\frac{2y+y'}3\right)\\
&+q^{**}(x''-x)\left(\frac{2y+y''}3\right).
\end{aligned}
\quad\text{(gives the required result in arcseconds)}
\]
For \(q^*,q^{**}\) you can use the value of \(q\) that corresponds to the argument \(x\). If you want greater precision, the argument for \(q^*\) is \(\frac{2x+x'}3=x+\frac13(x'-x)\), and the argument for \(q^{**}\) is \(\frac{2x+x''}3=x+\frac13(x''-x)\). I always write \(\frac{2y+y'}3\) in the form \(y+\frac13(y'-y)\), etc. You see that the whole procedure then comes down to first adding to each measured azimuth (from
\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) Page 210, where \(H=q\).]\par}

\par\clearpage
\noindent\mbox{}\hfill{\small\textsc{On the Formulas for the Hanoverian Land Survey.}}\hfill217\par\medskip
\noindent \(P\) to \(P'\)) the correction \(-q(x'-x)(y+\frac13(y'-y))\), which gives what I call the azimuth in plano. Here I use azimuth on the spheroid in a sense distinct from astronomical azimuth, which is the angle with the actual meridian. I mean the angle with a line parallel to the fundamental meridian, or, more strictly, with a line on the spheroid whose projection in plano is parallel to the axis of abscissas.

Thus the azimuth in plano is always \(\operatorname{arc\,tang}\frac{y'-y}{x'-x}\).

Once these corrections are applied, the calculation with all the angles proceeds as if everything were in plano. You need no instructions for calculating the coordinates from there. Clearly, an approximate knowledge of \(x,y,x'\), etc., also suffices for this computation, as obtained by calculating initially without corrections. If you want everything to agree to \(0''{,}001\), you can, if necessary, refine the calculation once \(x,y\), etc., are known more precisely.

You can readily see, moreover, that calculation 1) above, that is, the passage from \(R\) to \(r\), need only be carried out for one line (the baseline). Thereafter, knowledge of the individual lines on the spheroid is, generally speaking, of no interest unless you come to another baseline, where the reverse procedure (from \(r\) to \(R\)) is to be applied. In any event, in all your cases \(R\) and \(r\) are always very nearly equal, and the difference has no appreciable effect on centering the angles. In the westernmost part of Westphalia I did take it into account, but only for the honor of the calculation, since it makes no difference even there.
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 9 December 1838.\end{center}
The requested formula is as follows\textsuperscript{[*)]}:
\[
\begin{aligned}
\varphi={}&\psi+(6ff+48f^4+426f^6+4080f^8\ldots)\sin2\psi\\
&\quad+(21f^4+336f^6+4264f^8\ldots)\sin4\psi\\
&\qquad+\left(\frac{302}3f^6+2416f^8\ldots\right)\sin6\psi\\
&\qquad\quad+\left(\frac{1097}2f^8\ldots\right)\sin8\psi\\
&\qquad\qquad\text{etc.}
\end{aligned}
\]
\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) Cf. Art. 25, p. 179.]\par}
\noindent{\small IX.}\hfill28\hspace*{.12\linewidth}\par

\par\clearpage
\noindent218\hfill{\footnotesize\textsc{Correspondence.\quad On the Formulas for the Hanoverian Land Survey.}}\par\medskip
Since I have not worked on these matters for quite a few years, it took me a great deal of searching to find the formula again, and then more searching, or rather calculating, to determine the meaning of \(f\), which was not written on the sheet. It is \(f=\frac14e\), where \(e\) denotes the eccentricity of the generating ellipse. Or, if the flattening is \(\frac1n\), that is, \(\frac{\text{Earth's axis}}{\text{diam. of the equator}}=\frac{n-1}n\), then \(f=\frac{\surd(2n-1)}{4n}\). I used this \(f\) because using \(e\) would have made all the coefficients fractions, whereas here most of them are integers. I carried out the numerical calculation throughout with logarithms to 10 decimal places.
\begin{center}\rule{3cm}{.4pt}\end{center}
\bigskip
\begin{center}\textsc{Remarks.}\end{center}
\begingroup\footnotesize
The first two and the last of the preceding letters are printed from the originals held in the \textsc{Gauss} Archive. Copies made from the originals were used for the letters of 17 May and 25 June 1831. A few slips of the pen and minor errors in arithmetic have been corrected in the printed text. The letter of 9 December 1838 is a reply to \textsc{Schumacher}'s request for the derivation of the numerical formula for \(\varphi-\psi\) given in the letter of 18 April 1830. \textsc{Gauss}'s expression
\[
\varphi=\psi+520''{,}469\,3364\sin2\psi\ \text{etc.}
\]
\noindent contains an error in arithmetic, however, as the surviving sheet that \textsc{Gauss} used for the calculation also shows. It should read as given on p. 206:
\[
\varphi=\psi+520''{,}463\,3364\sin2\psi\ \text{etc.}
\]
\noindent This also makes the last digit in the table given there for \(\varphi-\psi\) uncertain. Furthermore, for Göttingen one obtains \(\psi^\circ=51^\circ23'20''{,}6082\), p. 207, in place of \(\ldots20''{,}6024\), as it reads in the original.
\par\noindent\hfill\textsc{Krüger, Börsch.}\par
\endgroup
\vspace{1.8cm}\begin{center}\rule{4cm}{.4pt}\end{center}

\par\clearpage\thispagestyle{empty}
\null\vspace*{.23\textheight}
\begin{center}{\Large TRIGONOMETRIC POINT DETERMINATION.}\end{center}
\vfill\noindent\hfill28\textsuperscript{*}\hspace*{.15\linewidth}\par\vspace*{.14\textheight}

\par\clearpage\null\thispagestyle{empty}

\par\clearpage\thispagestyle{empty}
\vspace*{2.8\baselineskip}
\begin{center}{\Large\textls[160]{POSTHUMOUS PAPERS.}}\end{center}
\vspace{2\baselineskip}
\begin{center}[1.]\\[5pt]Final Result for the Position of a Point in a Plane Fixed\\by Intersection from Three Known Points.\end{center}
Let \(10,20,30\) denote the three observed directions [toward \(P\)] and \(\alpha,\beta,\gamma\) the corresponding distances.

Let the three individual results from the combinations \(2-3,\ 1-3,\ 1-2\) be \(A,B,C\), which are also the angles of the triangle formed by them, and let the sides opposite them be \(a,b,c\).
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line width=.6pt,font=\normalsize]
\coordinate (one) at (0,1.4);\coordinate (two) at (9.4,6.045);\coordinate (three) at (10.5,-.06);
\coordinate (B) at (4,2.8);\coordinate (C) at (7,3.85);\coordinate (A) at (5.25,2.25);\coordinate (P) at (5.44,2.86);
\draw (one)--(B)--(C);\draw (A)--(C)--(two);\draw (B)--(A)--(three);
\draw[line width=.4pt] (5.30155,3.25555)--(P)--(5.6573,2.62236) (P)--(5.1843,2.2789);
\foreach \p in {one,two,three,P}{\fill[white] (\p) circle(.045);\draw (\p) circle(.045);}
\node[above] at (one) {$1$};\node[right] at (two) {$2$};\node[right] at (three) {$3$};
\node[below] at (A) {$A$};\node[above left] at (B) {$B$};\node[right] at (C) {$C$};\node[above right] at (P) {$P$};
\node at (5.48,3.54) {$a$};\node at (6.46,2.92) {$b$};\node at (4.62,2.31) {$c$};
\node at (5.18,3.05) {$x$};\node at (5.49,2.61) {$y$};\node at (5.10,2.65) {$z$};
\end{tikzpicture}
\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 222}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

Let the perpendiculars from the point sought to the sides \(a,b,c\) be \(x,y,z\). \(S\) is twice the area of the triangle.

Then
\[
 \frac{x}{\alpha},\qquad \frac{y}{\beta},\qquad \frac{z}{\gamma}
\]
\noindent are the remaining errors, so that
\[
 \frac{xx}{\alpha\alpha}+\frac{yy}{\beta\beta}+\frac{zz}{\gamma\gamma}
 \quad\text{Minimum}
\]
\noindent and
\[
 ax+by+cz=S.
\]

Thus \(x,y,z\) are proportional to the quantities \(\alpha\alpha a,\beta\beta b,\gamma\gamma c\);
\[
 x=\frac{\alpha\alpha aS}{\alpha\alpha aa+\beta\beta bb+\gamma\gamma cc},
\]
{\centering etc.\par}

\bigskip
[If \((ABC)\) denotes the area of triangle \(ABC\), and so on, then
\[
\begin{aligned}
 S=2(ABC)&=(\alpha\alpha aa+\beta\beta bb+\gamma\gamma cc)k\\
 2(BPC)&=\alpha\alpha aak\\
 2(APC)&=\beta\beta bbk\\
 2(APB)&=\gamma\gamma cck,
\end{aligned}
\]
\noindent where \(k\) is the correlate of the condition equation. \(P\) is the point determined by the perpendiculars \(x,y,z\).

Consequently, if \(A,B,C,P\) denote the complex quantities to which the vertices of triangle \(ABC\) and the point \(P\) correspond, then:
\[
 (\alpha\alpha aa+\beta\beta bb+\gamma\gamma cc)P
 =\alpha\alpha aaA+\beta\beta bbB+\gamma\gamma ccC.]
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{TRIGONOMETRIC POINT DETERMINATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 223}\par\medskip

It follows that the final result*)
\[
 \frac{\alpha\alpha aaA+\beta\beta bbB+\gamma\gamma ccC}
      {\alpha\alpha aa+\beta\beta bb+\gamma\gamma cc}
\]
\noindent is a mean of the three partial results \(A,B,C\), when they are assigned the weights
\[
 \alpha\alpha aa,\qquad \beta\beta bb,\qquad \gamma\gamma cc
\]
\noindent or
\[
 \alpha\alpha\sin A^2,\qquad
 \beta\beta\sin B^2,\qquad
 \gamma\gamma\sin C^2.
\]
Clearly \(A\) here is also the angle between \(20\) and \(30\), and so on.

\bigskip
{\centering
[2.]\par\smallskip
Determination of the Position of a Point \(P^0\) from the Positions of Three Others:\\
\(P,P',P''\), at which that point is observed.\par}
\smallskip
\noindent
\(A,A',A''\) \makebox[6.8em][s]{.\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .} observed azimuths\\
\([\,\delta A,\delta A',\delta A''\) \makebox[5.2em][s]{.\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .} their corrections]

\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize
\setlength{\abovedisplayskip}{3pt}
\setlength{\belowdisplayskip}{3pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{2pt}
\noindent\hspace*{\parindent}*) The following identity is easily shown to hold in general.
\[
 P(ABC)=A(BPC)+B(APC)+C(APB)
\]
\par\smallskip
{\centering
\begin{tikzpicture}[x=.72cm,y=.72cm,line width=.45pt,font=\footnotesize]
 \coordinate (A) at (0,0);
 \coordinate (B) at (1.70,1.73);
 \coordinate (C) at (3.20,.56);
 \coordinate (P) at (1.67,.85);
 \coordinate (Q) at (0.966324,0.983377);
 \coordinate (AC) at (1.650872,0.288903);
 \coordinate (BC) at (2.370863,1.206727);
 \draw (A)--(B)--(C)--cycle;
 \draw (A)--(P) (B)--(P) (P)--(C);
 \draw[dash pattern=on 2.1pt off .9pt] (Q)--(P) (P)--(BC) (P)--(AC);
 \node[inner sep=0pt] at (-.17,-.02) {\(A\)};
 \node[inner sep=0pt] at (1.87,1.96) {\(B\)};
 \node[inner sep=0pt] at (3.38,.60) {\(C\)};
 \node[inner sep=0pt] at (1.96,1.19) {\(P\)};
 \node[inner sep=0pt] at (.78,1.08) {\(Q\)};
\end{tikzpicture}\par}
Since
\[
 Q(AB)=A(BQ)+B(AQ)
\]
\noindent [where \((AB)\) denotes the line segment \(AB\), and so on, it follows that]
\[
 Q(ABC)=A(BQC)+B(AQC)
\]
\noindent [and
\[
 Q(ABP)=A(BQP)+B(AQP);
\]
\noindent hence
\[
 Q(APBC)=A(BPC)+B(APC).
\]
Since, moreover,]
\[
 P(CQ)=Q(PC)+C(PQ)
\]
\noindent [one also has
\[
 P(ABC)=Q(APBC)+C(APB),
\]
\noindent from which the relation first stated follows].\par
}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 224}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

\noindent
\begin{tabular}{@{}l@{\enspace}p{.65\linewidth}@{}}
 \(g,g',g''\) \makebox[11em]{\dotfill}&weights [of the corrections]\\
 \(A+\alpha,A'+\alpha',A''+\alpha''\) . . .&azimuths calculated from an approximate position\\
 \(r,r',r''\) \makebox[11.5em]{\dotfill}&distances [according to the approximate position of the point \(P^0\)].
\end{tabular}

Put
\[
 r\sin(A''-A')=l,\qquad
 r'\sin(A-A'')=l',\qquad
 r''\sin(A'-A)=l'';
\]
\[
 \frac{l\alpha+l'\alpha'+l''\alpha''}
 {\frac{ll}{g}+\frac{l'l'}{g'}+\frac{l''l''}{g''}}=k.
\]

Then the corrected azimuths are:
\[
\begin{aligned}
 {[}A+\delta A={}]&\,A+\frac{lk}{g}\\
 {[}A'+\delta A'={}]&\,A'+\frac{l'k}{g'}\\
 {[}A''+\delta A''={}]&\,A''+\frac{l''k}{g''}.
\end{aligned}
\]

\medskip
{\centering
[3.]\par\smallskip
Adjustment of Three Intersections.\par}
\[
\begin{array}{@{}l@{\;}l@{}}
 a+ib,a'+ib',a''+ib''&\text{the observation stations}\\
 t,t',t''\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\text{the three measured azimuths}\\
 \mathrm{d}t,\mathrm{d}t',\mathrm{d}t''\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\text{their corrections}\\
 \theta,\theta',\theta''\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\text{their tangents}\\
 x+iy\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\text{the position to be determined}\\
 X\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\text{approximate value of }x\\
 &x=X+\xi.
\end{array}
\]
{\centering Formulas.\par}
\[
\begin{array}{@{}l@{\qquad}c@{}}
 1)&
 \GaussOldenburgLeftBrace{\begin{aligned}
 Y&=b+\theta(X-a)\\
 Y'&=b'+\theta'(X-a')\\
 Y''&=b''+\theta''(X-a'')
 \end{aligned}}\\[3pt]
 2)&r=\dfrac{X-a}{\cos t},\qquad r'=\dfrac{X-a'}{\cos t'},\qquad r''=\dfrac{X-a''}{\cos t''}\\[3pt]
 3)&l=r\sin(t''-t'),\qquad l'=r'\sin(t-t''),\qquad l''=r''\sin(t'-t)
\end{array}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{TRIGONOMETRIC POINT DETERMINATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 225}\par\medskip

\[
\begin{array}{@{}l@{\qquad}c@{}}
 4)&
 \lambda=\dfrac{mlr}{\cos t},\qquad
 \lambda'=\dfrac{ml'r'}{\cos t'},\qquad
 \lambda''=\dfrac{ml''r''}{\cos t''}.
\end{array}
\]

\(m\) is a quantity chosen at will. It is most convenient to choose it so that the smallest of the three numbers \(\lambda,\lambda',\lambda''\) becomes \(1\).
\[
\begin{array}{@{}l@{\qquad}c@{}}
 5)&
 \GaussOldenburgLeftBrace{\begin{aligned}
 y&=Y+\theta\xi+\lambda\varphi\\
 y&=Y'+\theta'\xi+\lambda'\varphi\\
 y&=Y''+\theta''\xi+\lambda''\varphi
 \end{aligned}}
\end{array}
\]
\noindent [are] the equations whose combination determines \(y,\xi,\varphi\).
\[
\begin{array}{@{}l@{\qquad}c@{}}
 6)&\mu=206265m\varphi\\
 7)&\mathrm{d}t=\mu l,\qquad
 \mathrm{d}t'=\mu l',\qquad
 \mathrm{d}t''=\mu l''.
\end{array}
\]

\noindent [The weights of the observations are assumed equal here.]

The same formulas can be used,\kern.45mm\raisebox{.08ex}{\rule{.70mm}{.18mm}} starting from an approximate value of \(y\). Then, apart from the obvious interchanges of \(a\) and \(b\) and of \(X\) and \(Y\), [\(\xi\) and \(\eta\),] \(x\) and \(y\), one need only replace the tangents and cosines of \(t,t',t''\) with their cotangents and sines, and \(\mu\) must be set \(=-206265m\varphi\).

\medskip
{\centering Example for Case 2.\quad (Reduction to the plane already applied)\par}
\[
\begin{array}{@{}l@{\quad}r@{\quad}r@{\quad}r@{\;}r@{\;}l@{}}
 &\multicolumn{1}{c}{[\,a}&\multicolumn{1}{c}{b}
 &\multicolumn{3}{c@{}}{t\,]}\\
 \text{Hamburg}&-224765{,}616\,\mathrm{m}&-2368{,}668\,\mathrm{m}&84^\circ&44'&59''{,}228\\
 \text{Horneburg}&-220411{,}663&+23705{,}056&248&7&57{,}643\\
 \text{Stade}&-230811{,}734&+30884{,}678&300&11&46{,}416\\[3pt]
 \text{York}&&Y=+17377{,}200&&&
\end{array}
\]
\[
\resizebox{\linewidth}{!}{\(\begin{array}{@{}l@{\;}l@{\quad}r@{\;}l@{\quad}r@{\;}l@{}}
 \theta[=\operatorname{cotang}t]\,.&8{,}963\,2724&&9{,}603\,5071&&9{,}764\,8676_{n}\\
 Y-b\,.\,.\,.\,.\,.\,.&4{,}295\,4762&&3{,}801\,2566_{n}&&4{,}130\,5743_{n}\\
 \sin t\,.\,.\,.\,.\,.\,.\,.\,.&9{,}998\,1741&&9{,}967\,5708_{n}&&9{,}936\,6685_{n}\\
 r\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&4{,}297\,3021&&3{,}833\,6858&&4{,}193\,9058\\
 \sin(t''-t')\,.\,.\,.&9{,}896\,91&\sin(t-t'')\,.\,.\,.&9{,}763\,38&\sin(t'-t)\,.\,.\,.&9{,}456\,33\\
 r:\sin t\,.\,.\,.\,.\,.\,.&4{,}299\,1280&&3{,}866\,1150_{n}&&4{,}257\,2373_{n}\\
 l\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&4{,}194\,21&&3{,}597\,07&&3{,}650\,24\\
 lr:\sin t\,.\,.\,.\,.\,.&8{,}493\,34&&7{,}463\,18_{n}&&7{,}907\,48_{n}\\
 m\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&2{,}536\,82_{n}&&2{,}536\,82_{n}&&2{,}536\,82_{n}
\end{array}\)}
\]
\noindent{\small IX.}\hfill{\small 29}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 226}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

\[
\begin{array}{@{}r@{\;}r@{\quad}r@{\quad}r@{}}
 a=&-224765{,}616&-220411{,}663&-230811{,}734\\
 {[}\theta(Y-b)]=&+1814{,}465&-2539{,}591&+7860{,}351\\
 \hline
 X=&-222951{,}151&-222951{,}254&-222951{,}383\\
 \theta\eta=&+0{,}09189\eta&+0{,}40134\eta&-0{,}58193\eta\\
 \lambda\varphi=&-10{,}7192\varphi&+1{,}00000\varphi&+2{,}7816\varphi.
\end{array}
\]

[Solving the equations
\[
\begin{aligned}
 x&=X+\theta\eta+\lambda\varphi\\
 x&=X'+\theta'\eta+\lambda'\varphi\\
 x&=X''+\theta''\eta+\lambda''\varphi
\end{aligned}
\]
\noindent gives:]
\[
\begin{array}{@{}r@{\quad}l@{\quad}r@{}}
 \eta=-0{,}110,&\varphi=+0{,}01169,&x=-222951{,}286\,\mathrm{m},\\
 &\varphi\,.\,.\,.\quad 8{,}06795&y=Y+\eta=+17377{,}090\quad .\\
 \multicolumn{2}{c}{-206265m\,.\,.\,.\quad 7{,}85125}&
\end{array}
\]
\[
 \mathrm{d}t=+1''{,}298,\qquad
 \mathrm{d}t'=+0''{,}328,\qquad
 \mathrm{d}t''=+0''{,}371.
\]

One can also modify the method above by setting
\[
 l=\frac{r}{\cos t}(\theta''-\theta'),\qquad
 l'=\frac{r'}{\cos t'}(\theta-\theta''),\qquad
 l''=\frac{r''}{\cos t''}(\theta'-\theta)
\]
\noindent which saves at least one more logarithm.

\bigskip
{\centering
[4.]\par\smallskip
[On the Adjustment of Three Intersections.]\par}
In general, [let the error equations be]
\[
\begin{aligned}
 ax+by+m&=e\\
 a'x+b'y+m'&=e'\\
 a''x+b''y+m''&=e''.
\end{aligned}
\]
\noindent \(a,b,m,a'\), etc., given; \(x,y\) sought such that
\[
 ee+e'e'+e''e''=\Sigma
\]
\noindent is a minimum.

Put

\par\clearpage
\noindent\null\hfill{\small\textbf{TRIGONOMETRIC POINT DETERMINATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 227}\par\medskip

\[
\begin{array}{@{}r@{\;=\;}l@{\qquad}r@{\;=\;}l@{}}
 a&b\theta&m&bn\\
 a'&b'\theta'&m'&b'n'\\
 a''&b''\theta''&m''&b''n'';
\end{array}
\]
\[
 (n-N)(\theta''-\theta')+(n'-N)(\theta-\theta'')+
 (n''-N)(\theta'-\theta)=h,
\]
{\centering \(N\) an arbitrary quantity;\par}
\[
 \frac{\theta''-\theta'}{b}=f,\qquad
 \frac{\theta-\theta''}{b'}=f',\qquad
 \frac{\theta'-\theta}{b''}=f'',
\]
\noindent [then the condition equation follows from the error equations:
\[
 fe+f'e'+f''e''=h].
\]

Then we have [when \(\Sigma\) is minimized subject to this condition:]
\[
\begin{array}{@{}l@{\qquad}c@{}}
 1)&\begin{gathered}
 e=fg,\qquad e'=f'g,\qquad e''=f''g\\
 g=\frac{h}{ff+f'f'+f''f''}
 \end{gathered}
\end{array}
\]
\noindent and
\[
 \Sigma=gh;
\]
\noindent [furthermore, the error equations give:]
\[
\begin{array}{@{}l@{\qquad}c@{}}
 2)&\begin{aligned}
 (\theta''-\theta')x+(n''-n')&=\left(\frac{f''}{b''}-\frac{f'}{b'}\right)g\\
 (\theta-\theta'')x+(n-n'')&=\left(\frac{f}{b}-\frac{f''}{b''}\right)g\\
 (\theta'-\theta)x+(n'-n)&=\left(\frac{f'}{b'}-\frac{f}{b}\right)g.
 \end{aligned}
\end{array}
\]

\(x\) is determined from one of these equations.\\
\hspace*{\parindent}Finally, \(y\) is determined from one of the following:
\[
\begin{array}{@{}l@{\qquad}c@{}}
 3)&\begin{aligned}
 \theta x+y+n&=\frac{e}{b}=\frac{f}{b}g\\
 \theta'x+y+n'&=\frac{e'}{b'}=\frac{f'}{b'}g\\
 \theta''x+y+n''&=\frac{e''}{b''}=\frac{f''}{b''}g.
 \end{aligned}
\end{array}
\]

\medskip
The rules for the adjustment [of three intersections] can [therefore] also be stated as follows, [since, as \(y-b=(x-a)\operatorname{tang}(t+\mathrm{d}t)\) shows, the error equations here have the form
\[
 Y+\eta-b=(X+\xi-a)\left(\operatorname{tang}t+\frac{\mathrm{d}t}{206265\cos t^2}\right),
\]
\noindent\hfill{\small 29\textsuperscript{*}}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 228}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

\noindent or, putting \(\operatorname{tang}t=\theta\),
\[
 \frac{\mathrm{d}t}{206265}=\frac{\cos t^2}{X-a}
 \{-\theta\xi+y-(b+\theta(X-a))\} :]
\]
\[
\begin{array}{@{}c@{\qquad}r@{\qquad}l@{}}
 \ast&1)&Y=b+\theta(X-a)\\[2pt]
 \ast&2)&\rho=\dfrac{X-a}{\cos t^2}\\[4pt]
 \ast&3)&f=\rho(\theta''-\theta')\\[2pt]
 \ast&4)&\nu=\rho f\\[2pt]
 &5)&-h=(\theta''-\theta')(Y-N)+(\theta-\theta'')(Y'-N)+(\theta'-\theta)(Y''-N)\\[2pt]
 &6)&g=\dfrac{h}{ff+f'f'+f''f''}\\[4pt]
 \ast&7)&\mathfrak{Y}=Y+\nu g\\[2pt]
 &8)&y=\mathfrak{Y}+\theta\xi=\mathfrak{Y}'+\theta'\xi=\mathfrak{Y}''+\theta''\xi\\[2pt]
 \ast&9)&\mathrm{d}t=206265fg\\[2pt]
 &10)&\mathrm{d}t^2+\mathrm{d}t^{\prime 2}+\mathrm{d}t^{\prime\prime 2}=206265^2gh.
\end{array}
\]

Each of the formulas 1), 2), 3), 4), 7), 9) marked with \(\ast\) applies in all three cases. In formula 5), \(N\) is arbitrary. One takes one of the quantities \(Y,Y',Y''\) for it.

\(\xi\) and \(y\) are determined from two of the equations in 8).

\bigskip
{\centering
[5.]\par\smallskip
[Determination of a Secondary Point (Schessel) from Observations at Primary Triangulation Stations (Litberg, Wilsede, Bottel, Bullerberg and Brüttendorf).]\par}
\medskip
[Let \(x,y\) be approximate values of the coordinates of the point to be determined, \(a_i,b_i\) the coordinates of the fixed points, and \(T_i\) the azimuths at these points reduced to the plane. If one puts
\[
 x-a_i=r_i\cos t_i,\qquad y-b_i=r_i\sin t_i
\]
\noindent and
\[
 -206265\,.\,\frac{y-b_i}{r_ir_i}=\alpha_i,\qquad
 206265\,.\,\frac{x-a_i}{r_ir_i}=\beta_i
\]
\[
 t_i-T_i=n_i,
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{TRIGONOMETRIC POINT DETERMINATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 229}\par\medskip

\noindent then, if \(\mathrm{d}x,\mathrm{d}y\) are the corrections to the approximate values \(x,y\), the error equations have the form:
\[
 v_i=n_i+\alpha_i\mathrm{d}x+\beta_i\mathrm{d}y.
\]
If \(p_i\) is the corresponding weight, the normal equations are therefore:
\[
\begin{aligned}
 {[}p\alpha\alpha]\mathrm{d}x+[p\alpha\beta]\mathrm{d}y+[p\alpha n]&=0\\
 {[}p\alpha\beta]\mathrm{d}x+[p\beta\beta]\mathrm{d}y+[p\beta n]&=0.]
\end{aligned}
\]
\[
\resizebox{\linewidth}{!}{\(\begin{array}{@{}r@{\;}l@{\quad}r@{\quad}r@{\quad}c@{\quad}c@{\quad}l@{}}
 [\,i&&\multicolumn{1}{c}{a_i}&\multicolumn{1}{c}{b_i}&
 \substack{\text{Observed}\\\text{azimuths}}&
 \substack{\text{Reduction}\\\text{to the plane}}&T_i\,]\\
 1&\text{Litberg}&-206866{,}630\,\mathrm{m}&+21895{,}743\,\mathrm{m}
 &20^\circ\,14'\,5''{,}596&-1''{,}522&[\,4''{,}074\\
 2&\text{Wilsede}&-182381{,}889&+210{,}307&90\quad34\quad52{,}1&+0{,}008&\phantom{[\,}52{,}108\\
 3&\text{Bottel}&-168158{,}341&+44014{,}670&222\quad15\quad49{,}801&+1{,}457&\phantom{[\,}51{,}258\\
 4&\text{Bullerberg}&-181819{,}664&+35400{,}829&259\quad15\quad12{,}587&+0{,}075&\phantom{[\,}12{,}662\\
 5&\text{Brüttendorf}&-193340{,}040&+45266{,}609&306\quad22\quad9{,}726&-1{,}090&\phantom{[\,}8{,}636]\\
 \cline{2-4}
 \multicolumn{2}{@{}l}{\text{Schessel:}}&x=-182691{,}501&y=+30807{,}073&&&
\end{array}\)}
\]
\[
\resizebox{\linewidth}{!}{\(\begin{array}{@{}l@{\;}l@{\quad}l@{\quad}l@{\quad}l@{\quad}l@{}}
 &\multicolumn{1}{c}{\text{Litberg}}
 &\multicolumn{1}{c}{\text{Wilsede}}
 &\multicolumn{1}{c}{\text{Bottel}}
 &\multicolumn{1}{c}{\text{Bullerberg}}
 &\multicolumn{1}{c@{}}{\text{Brüttendorf}}\\
 {[}y-b_i\,.\,.\,.\,.\,.\,.&3{,}949\,9425&4{,}485\,6742&4{,}120\,8238_{n}&3{,}662\,1679_{n}&4{,}160\,1544_{n}\\
 x-a_i\,.\,.\,.\,.\,.\,.&4{,}383\,3688&2{,}490\,8178_{n}&4{,}162\,3601_{n}&2{,}940\,4353_{n}&4{,}027\,2900\\
 \cos t_i\,.\,.\,.\,.\,.\,.\,.&9{,}972\,3342&&9{,}869\,2616_{n}&&\\
 \sin t_i\,.\,.\,.\,.\,.\,.\,.&&9{,}999\,9778&&9{,}992\,3161_{n}&9{,}905\,9100_{n}\\
 r_i\,.\,.\,.\,.\,.\,.\,.\,.\,.&4{,}411\,0346&4{,}485\,6964&4{,}293\,0985&3{,}669\,8518&4{,}254\,2444\\
 r_ir_i\,.\,.\,.\,.\,.\,.\,.\,.&8{,}822\,0692&8{,}971\,3928&8{,}586\,1970&7{,}339\,7036&8{,}508\,4888\\
 1:206265\,.\,.&4{,}685\,5749&4{,}685\,5749&4{,}685\,5749&4{,}685\,5749&4{,}685\,5749\\
 r_ir_i:206265\,.&3{,}507\,6441&3{,}656\,9677&3{,}271\,7719&2{,}025\,2785&3{,}194\,0637\\
 \alpha_i\,.\,.\,.\,.\,.\,.\,.\,.\,.&0{,}442\,30_{n}&0{,}828\,71_{n}&0{,}849\,05&1{,}636\,89&0{,}966\,09\\
 \beta_i\,.\,.\,.\,.\,.\,.\,.\,.]&0{,}875\,72&8{,}833\,85_{n}&0{,}890\,59_{n}&0{,}915\,16_{n}&0{,}833\,23
\\[2pt]
 \multicolumn{6}{@{}l@{}}{t_i=20^\circ\,14'\,4''{,}823,\quad
 90^\circ\,34'\,47''{,}151,\quad222^\circ\,15'\,51''{,}324,\quad
 259^\circ\,15'\,13''{,}643,\quad306^\circ\,22'\,9''{,}500}\\
 \hline
 [\,n_i=&+0{,}749&-4{,}957&+0{,}066&+0{,}981&+0{,}864\\
 \alpha_i\mathrm{d}x=&-2{,}769\,\mathrm{d}x&-6{,}741\,\mathrm{d}x&+7{,}064\,\mathrm{d}x&+43{,}340\,\mathrm{d}x&+9{,}249\,\mathrm{d}x\\
 \beta_i\mathrm{d}y=]&+7{,}511\,\mathrm{d}y&-0{,}068\,\mathrm{d}y&-7{,}773\,\mathrm{d}y&-8{,}225\,\mathrm{d}y&+6{,}811\,\mathrm{d}y.
\end{array}\)}
\]

[The error equation for Wilsede was given the weight \(p_2=\tfrac1{25}\), and the remaining error equations were given equal weights, \(p_i=1\).]

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 230}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

\[
\resizebox{\linewidth}{!}{\(\begin{array}{@{}r@{\;}r@{\;}r@{\quad}r@{\;}r@{\;}r@{\quad}l@{\quad}l@{}}
 p\alpha\alpha&p\alpha\beta&p\alpha n&p\beta\beta&p\beta n&pnn&&\\[1pt]
 7{,}666&-20{,}798&-2{,}074&56{,}421&+5{,}626&0{,}5610&
 \Bigl[[p\alpha\alpha]\,.\,.\,.\,.\,.\,.\,3{,}30606&\\[5pt]
 1{,}818&+0{,}018&+1{,}337&0{,}000&+0{,}014&0{,}9829&
 [p\alpha\beta]\,.\,.\,.\,.\,.\,.\,2{,}56724_{n}&
 \Biggl[\dfrac{[p\alpha\beta]}{\surd[p\alpha\alpha]}\,.\,.\,.\,.\,.\,.\,0{,}91421_{n}\\[5pt]
 49{,}900&-54{,}909&+0{,}466&60{,}420&-0{,}513&0{,}0044&
 [p\alpha n]\,.\,.\,.\,.\,.\,.\,\underline{1{,}70102}&
 \phantom{\Biggl[}\dfrac{[p\alpha n]}{\surd[p\alpha\alpha]}\,.\,.\,.\,.\,.\Biggr]\,0{,}04799\\[5pt]
 1878{,}360&-356{,}492&+42{,}517&67{,}658&-8{,}069&0{,}9624&
 \surd[p\alpha\alpha]\,.\,.\,.\,.\,1{,}65303&\\[7pt]
 85{,}542&+62{,}997&+7{,}991&46{,}394&+5{,}884&0{,}7465&
 [p\beta\beta.1]\,.\,.\,.\,.\,2{,}21360&\\[4pt]
 \cline{1-6}
 2023{,}286&-369{,}184&+50{,}237&230{,}893&+2{,}942&3{,}2572&&\\[4pt]
 &&&67{,}363&-9{,}166&1{,}2473&
 [p\beta n.1]\,.\,.\,.\,.\,\underline{1{,}08307}&
 \left[\dfrac{[p\beta n.1]}{\surd[p\beta\beta.1]}\,.\,.\,.\right]9{,}97627\\[5pt]
 \cline{4-6}
 &&&163{,}530&+12{,}108&2{,}0099&
 \surd[p\beta\beta.1]\,.\,.\,.\,1{,}10680&\\[4pt]
 \multicolumn{6}{r}{\left[\dfrac{[p\beta n.1]^2}{[p\beta\beta.1]}=\right]\underline{0{,}8965}}&
 \mathrm{d}y\,.\,.\,.\,.\,.\,.\,.\,.\,8{,}86947_{n}&\\[5pt]
 \multicolumn{6}{r}{\bigl[[pvv]=\bigr]1{,}1134}&
 \dfrac{[p\alpha\beta]}{[p\alpha\alpha]}\,.\,.\,.\,.\,.\Biggr]\,\underline{9{,}26118_{n}}&
\end{array}\)}
\]

\noindent
\begin{minipage}[t]{.55\linewidth}
 [The coordinates of \textls[120]{Schessel}\\
 are therefore:
 \[
 \begin{aligned}
  x&=-182691{,}539\,\mathrm{m}\\
  y&=+\phantom{1}30806{,}999\quad .]
 \end{aligned}
 \]
\end{minipage}\hfill
\begin{minipage}[t]{.43\linewidth}
 \[
 \begin{array}{@{}r@{\;}r@{}}
  \Biggl[\dfrac{[p\alpha\beta]}{[p\alpha\alpha]}\mathrm{d}y=&+0{,}01351\\[5pt]
  \dfrac{[p\alpha n]}{[p\alpha\alpha]}=\Biggr]&+0{,}02483\\
  \cline{2-2}
  \mathrm{d}x=&-0{,}038\\
  \mathrm{d}y=&-0{,}074.
 \end{array}
 \]
\end{minipage}\par

[The errors remaining after the adjustment are:]
\[
\begin{array}{@{}r@{\;}r|r|r|r|r@{}}
 [t_i-T_i=&+0{,}749&-4{,}957&+0{,}066&+0{,}981&+0{,}864\\
 \alpha_i\mathrm{d}x=&+0{,}1052&+0{,}2562&-0{,}2684&-1{,}6469&-0{,}3515\\
 \beta_i\mathrm{d}y=&-0{,}5558&+0{,}0050&+0{,}5752&+0{,}6087&-0{,}5040\\
 \hline
 v_i=]&+0{,}298&-4{,}696&+0{,}373&-0{,}057&+0{,}009.
\end{array}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{TRIGONOMETRIC POINT DETERMINATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 231}\par\medskip

\vspace*{3.6\baselineskip}
{\centering
[6.]\par\medskip
{\footnotesize
\begin{tabular}{c}
\hline
Astronomische Nachrichten. Vol. I. No. 6, pp. 81—86. 1823.\\
\hline
\end{tabular}\par}
\medskip
Application of the Calculus of Probabilities to a Problem\\
in Practical Geometry.\par}
\medskip

In accordance with your request, I am sending you the rules for applying the method of least squares to the following problem in practical geometry. Find the position of a point from the horizontal angles measured at it between other points whose positions are known exactly. The subject is quite elementary, and anyone familiar with the spirit of the method of least squares can easily derive the rules for themselves. Yet since the problem is one of the most useful in practical geometry, it may often be taken up by people who are not quite in that position and who will therefore welcome having the formulas.

Let the coordinates of one of the known points be \(a,b\), the former counted positively from north to south and the latter from east to west. Whether the axis of abscissas is a true meridian is immaterial here. Likewise, let \(x,y\) be approximate coordinates of the point to be determined and \(\mathrm{d}x,\mathrm{d}y\) their as yet unknown corrections. Determine \(\varphi\) and \(r\) by the formulas
\[
 \operatorname{tang}\varphi=\frac{b-y}{a-x},\qquad
 r=\frac{a-x}{\cos\varphi}=\frac{b-y}{\sin\varphi},
\]
\noindent choosing \(\varphi\) in the quadrant that makes \(r\) positive, and also put
\[
 \alpha=\frac{206265\,.\,(b-y)}{rr},\qquad
 \beta=-\frac{206265\,.\,(a-x)}{rr}.
\]

Then the azimuth of the first point as seen from the second (taking the direction of the axis of abscissas as \(0\)),
\[
 =\varphi+\alpha\mathrm{d}x+\beta\mathrm{d}y,
\]
\noindent where the last two terms are expressed in arcseconds.

\begingroup
\clearpage
\noindent232\hfill\textsc{Trigonometric Point Determination.}\hfill\mbox{}\par\medskip
With respect to a second point of known position, let $\varphi'$, $\alpha'$, $\beta'$, and with respect to a third, let $\varphi''$, $\alpha''$, $\beta''$, and so on, have the same meanings as $\varphi$, $\alpha$, $\beta$ have with respect to the first.

If the angles at the station to be determined were measured in a single set with a theodolite without repetition, by directing the telescope successively at the various known points while the instrument remained fixed, then, if $h$, $h'$, $h''$, and so on denote the angle readings, the expressions
\[
\begin{gathered}
\varphi-h+\alpha\,\mathrm dx+\beta\,\mathrm dy\\
\varphi'-h'+\alpha'\mathrm dx+\beta'\mathrm dy\\
\varphi''-h''+\alpha''\mathrm dx+\beta''\mathrm dy\\
\text{and so on}
\end{gathered}
\]
would all take the same value upon substituting the true values of $\mathrm dx$ and $\mathrm dy$ if the observations were absolutely exact. Thus, by equating three of these expressions, one would obtain the values of $\mathrm dx$ and $\mathrm dy$ by elimination. If only three known points were observed, this is as far as one can go. If there are more, the errors in the angle measurements are most fully adjusted by adding all the expressions above, dividing the sum by their number, setting the difference between this quotient and each individual expression $=0$, and treating these equations according to the familiar rule of the method of least squares.

If the angles were measured independently of one another, each measurement immediately gives an equation between the unknown quantities $\mathrm dx$ and $\mathrm dy$. All these equations are then to be combined by the method of least squares, allowing, if desired, for any difference in the reliability of the angles. If, for example, the angle between the first and second points were found to be $=i$, that between the second and third $=i'$, and so on, always reckoned from left to right, one would have the equations
\[
\begin{gathered}
\varphi'-\varphi-i+(\alpha'-\alpha)\mathrm dx+(\beta'-\beta)\mathrm dy=0\\
\varphi''-\varphi'-i'+(\alpha''-\alpha')\mathrm dx+(\beta''-\beta')\mathrm dy=0\\
\text{and so on}
\end{gathered}
\]

\clearpage
\noindent\mbox{}\hfill\textsc{Trigonometric Point Determination.}\hfill233\par\medskip
If these angle measurements are equally reliable, one forms two normal equations from these equations. The first is formed by multiplying the equations in order by the respective coefficients of $\mathrm dx$, that is, the first by $\alpha'-\alpha$, the second by $\alpha''-\alpha'$, and so on, and adding them all. The second is formed by doing the same with the coefficients of $\mathrm dy$ and again adding them. If the angle measurements are of unequal precision and, for example, the first is based on $\mu$ repetitions, the second on $\mu'$, and so on, the equations must in both cases also be multiplied by the respective numbers $\mu$, $\mu'$, and so on before addition. From the two normal equations thus obtained, $\mathrm dx$ and $\mathrm dy$ are then found by elimination. (These rules are added solely for those unfamiliar with the method of least squares, who may also need to be reminded that in these multiplications the algebraic signs of $\alpha'-\alpha$, and so on, must be carefully observed.) Finally, I would add that \textls[100]{only} the errors in the angle measurements are to be adjusted here, since the coordinates of the known points are regarded as \textls[100]{exact}.

I shall illustrate these rules for the second case using the angles measured on Holkensbastion near Copenhagen that you sent me, although the last assumption mentioned appears to hold with insufficient accuracy in this instance. At such small distances, slight errors of a few tenths of a foot in the given coordinates have a much greater effect than errors in the angle measurements. It is therefore hardly surprising that even after the angles have been adjusted as far as possible, differences remain that greatly exceed what can be supposed possible in the observations of the angles. For the present purpose of giving an example of the calculation, however, this need be of no consequence.
\begin{center}
Angles on Holkensbastion\textsuperscript{*)}.
\end{center}
\begin{center}
\begin{tabular}{lrrr}
Friedrichsberg---Petri&$73^\circ$&$35'$&$22''{,}8$\\
Petri---Erlösersthurm&104&57&$33{,}0$
\end{tabular}
\end{center}
\vfill
\noindent\rule{4cm}{.4pt}\par
{\footnotesize *) The coordinates of the points and the angles on Holkensbastion are both based on measurements by Captain von \textsc{Caroc}.\quad $S$\textit{[chumacher].}\par}
\medskip\noindent{\small IX.}\hfill30\hspace*{2cm}

\clearpage
\noindent234\hfill\textsc{Trigonometric Point Determination.}\hfill\mbox{}\par\medskip
\begin{center}
\begin{tabular}{lrrr}
Erlösersthurm---Friedrichsberg&$181^\circ$&$27'$&$5''{,}0$\\
Friedrichsberg---Frauenthurm&80&37&$10{,}8$\\
Frauenthurm---Friedrichsthurm&101&11&$50{,}8$\\
Friedrichsthurm---Friedrichsberg&178&11&$1{,}5$.
\end{tabular}
\end{center}
\begin{center}
Coordinates reckoned from the Copenhagen Observatory, in Paris feet.
\end{center}
\begin{center}
\begin{tabular}{lrr}
Petri&$+487{,}7$&$+1007{,}7$\\
Frauenthurm&$+710{,}0$&$+684{,}2$\\
Friedrichsberg&$+2430{,}6$&$+8335{,}0$\\
Erlösersthurm&$+2940{,}0$&$-3536{,}0$\\
Friedrichsthurm&$+3059{,}3$&$-2231{,}2$.
\end{tabular}
\end{center}
The following were adopted as approximate coordinates of the observing station:
\[
x=+2836{,}44,\qquad y=+444{,}33.
\]
These gave the azimuths:
\[
\begin{array}{lrrr@{\;}l}
\text{Petri}&166^\circ&30'&42''{,}56&+19{,}92\mathrm dx+83{,}04\mathrm dy\\
\text{Frauenthurm}&173&33&50{,}54&+10{,}80\mathrm dx+95{,}78\mathrm dy\\
\text{Friedrichsberg}&92&56&39{,}46&+26{,}07\mathrm dx+\phantom01{,}34\mathrm dy\\
\text{Erlösersthurm}&271&29&25{,}38&-51{,}79\mathrm dx-\phantom01{,}35\mathrm dy\\
\text{Friedrichsthurm}&274&45&41{,}39&-76{,}56\mathrm dx-\phantom06{,}38\mathrm dy.
\end{array}
\]
The calculated angle Friedrichsberg---Petri is therefore
\[
73^\circ34'3''{,}10-6{,}15\mathrm dx+81{,}70\mathrm dy,
\]
which, when compared with the observed angle, gives the equation
\[
-79{,}70-\phantom06{,}15\mathrm dx+\phantom081{,}70\mathrm dy=0
\]
The other five equations are obtained in the same way
\[
\begin{array}{r@{\;}r@{\;}r@{\;}l}
+69{,}82&-71{,}71\mathrm dx&-84{,}39\mathrm dy&=0\\
+9{,}08&+77{,}86\mathrm dx&+2{,}69\mathrm dy&=0\\
+0{,}28&-15{,}27\mathrm dx&+94{,}44\mathrm dy&=0\\
+0{,}05&-87{,}36\mathrm dx&-102{,}16\mathrm dy&=0\\
-3{,}43&+102{,}63\mathrm dx&+7{,}72\mathrm dy&=0.
\end{array}
\]
\clearpage
\noindent\mbox{}\hfill\textsc{Trigonometric Point Determination.}\hfill235\par\medskip
Combining these six equations and assigning equal reliability to the observations gives the two normal equations
\[
\begin{aligned}
+29640\mathrm dx+14033\mathrm dy&=+\phantom04170\\
+14033\mathrm dx+33219\mathrm dy&=+12384,
\end{aligned}
\]
and from these the values
\[
\mathrm dx=-0{,}04,\qquad\mathrm dy=+0{,}39,
\]
or the corrected coordinates of Holkensbastion
\[
+2836{,}40\quad\text{and}\quad+444{,}72.
\]
The differences that remain between the calculated and observed angles after substitution of these values of $\mathrm dx$ and $\mathrm dy$ are still much too large to be attributed to the measurements. They show, as remarked above, that the coordinates of the known points could not be relied on to tenths of a foot, so that in this case the correction itself naturally remains somewhat doubtful.

The approximate coordinates of Holkensbastion used as the basis for this calculation were computed by the \textls[100]{direct} method from the fourth and fifth of the angles above. Although this direct method may be regarded as a fairly thoroughly treated subject, for completeness I give it here as well, in the form in which I usually apply it.

Let $a$, $b$ be the coordinates of the first known point (which may be chosen at will from the three known points). Write the coordinates of the second in the form
\[
a+R\cos E,\qquad b+R\sin E
\]
and those of the third in the same form:
\[
a+R'\cos E',\qquad b+R'\sin E'.
\]
Denote the sought coordinates of the observation point by
\[
a+\rho\cos\varepsilon,\qquad b+\rho\sin\varepsilon.
\]
Furthermore, let the angle observed here between the first and second
\vfill\noindent\hfill30\textsuperscript{$\ast$}\hspace*{2cm}

\clearpage
\noindent236\hfill\textsc{Trigonometric Point Determination.}\hfill\mbox{}\par\medskip
\noindent points be $=M$, and that between the first and third be $=M'$. I assume that these angles are taken from left to right and that any angle thus greater than $180^\circ$ has first been reduced by $180^\circ$. Equivalently, if an angle taken in the reverse order was less than $180^\circ$, its supplement to $180^\circ$ has been taken instead\textsuperscript{*)}. I further set
\[
\begin{array}{rcl@{\qquad}rcl}
\frac R{\sin M}&=&n,&\frac{R'}{\sin M'}&=&n'\\[5pt]
E-M&=&N,&E'-M'&=&N'
\end{array}
\]
(where, if necessary, $360^\circ$ is first added).

With these assumptions one has the two equations
\[
\rho=n\sin(\varepsilon-N),\qquad\rho=n'\sin(\varepsilon-N'),
\]
which, when written as
\[
\frac1n=\frac1\rho\sin(\varepsilon-N),\qquad\frac1{n'}=\frac1\rho\sin(\varepsilon-N'),
\]
fall under the problem in Theor. Mot. C. C. p.~82 [**)]. One of the solutions given there leads to the following rule:

I assume that $n'$ is greater than, or at least as large as, $n$. This is permissible, since the choice of which point is to be considered the second or the third is arbitrary. Let
\[
\begin{gathered}
\frac n{n'}=\operatorname{tang}\zeta\\[5pt]
\frac{\operatorname{tang}\frac12(N'-N)}{\operatorname{tang}(45^\circ-\zeta)}=\operatorname{tang}\psi.
\end{gathered}
\]
Then
\[
\varepsilon=\tfrac12(N+N')+\psi,
\]
and once $\varepsilon$ has been found, $\rho$ is calculated by one of the formulas above, or, better, by both.

In our example, taking the Frauenthurm as the first point, Friedrichsberg provisionally as the second, and the Friedrichsthurm as the third, we have:
\vfill
\noindent\rule{4cm}{.4pt}\par
{\footnotesize
*) The purpose is to make the quantities $n$, $n'$ that follow always positive, so that less attention need be paid to algebraic signs.\par
[**) Volume VII, page 100.]\par}

\clearpage
\noindent\mbox{}\hfill\textsc{Trigonometric Point Determination.}\hfill237\par\medskip
\[
\begin{array}{rcl@{\qquad}rcl}
a&=&+710{,}0&b&=&+684{,}2\\
E&=&77^\circ19'31''{,}91&E'&=&308^\circ51'45''{,}78\\
\log R&=&3{,}894\,4206&\log R'&=&3{,}573\,3549\\
M&=&99^\circ22'49''{,}20&M'&=&101^\circ11'50''{,}80\\
\multicolumn{3}{c}{\text{(see the note above)}}&&&\\
N&=&337^\circ56'42''{,}71&N'&=&207^\circ39'54''{,}98\\
\log n&=&3{,}900\,2671&\log n'&=&3{,}581\,7019.
\end{array}
\]
Since $n>n'$ here, we reverse the order and set
\[
\begin{array}{rcl@{\qquad}rcl}
N&=&207^\circ39'54''{,}98&N'&=&337^\circ56'42''{,}71\\
\log n&=&3{,}581\,7019&\log n'&=&3{,}900\,2671.
\end{array}
\]
We then find
\[
\zeta=25^\circ39'3''{,}49,\qquad
\psi=80^\circ45'31''{,}50,\qquad
\varepsilon=353^\circ33'50''{,}34
\]
and $\log\rho=3{,}330\,3996$, with coordinates $+2836{,}444$ and $+444{,}327$ for Holkensbastion.
\vspace{1cm}
\begin{center}\rule{4cm}{.4pt}\end{center}

\clearpage
\noindent238\hfill\textsc{Posthumous Papers.}\hfill\mbox{}\par
\vspace{1.5cm}
\begin{center}{\Large\textls[150]{POSTHUMOUS PAPERS.}}\end{center}
\bigskip
\begin{center}[7.]\\[5pt]
[Determination of the Position of Point X by Observing the Angles $\alpha$ and $\beta$ Between 3 Given Points $A$, $B$, $C$.]
\end{center}
[From
\[
\frac{BA}{BX}.\frac{BX}{BC}.\frac{BC}{BA}=1
\]
it follows that
\[
\frac{\sin XCB}{\sin BAX}=\frac{\sin C}{\sin A}=\frac{c\sin\beta}{a\sin\alpha}\,\bigg]
\]
\begin{center}
\begin{tikzpicture}[x=.75cm,y=.75cm,line width=.5pt]
\coordinate (X) at (0,0);
\coordinate (A) at (3.85,2.57);
\coordinate (B) at (7.25,.67);
\coordinate (C) at (4.68,-1.43);
\draw (X)--(A)--(B)--(C)--cycle;
\draw (X)--(B) (A)--(C);
\node[above,inner sep=2pt] at (A) {$A$};
\node[right,inner sep=2pt] at (B) {$B$};
\node[below right,inner sep=1pt] at (C) {$C$};
\node[left,inner sep=1pt] at (X) {$X$};
\node at (1.22,.40) {$\alpha$};
\node at (1.78,-.19) {$\beta$};
\node at (3.65,1.00) {$b$};
\node at (5.75,1.84) {$c$};
\node at (5.95,1.00) {$\omega$};
\node at (6.12,-.66) {$a$};
\end{tikzpicture}
\end{center}
[If one sets
\[
\begin{gathered}
180^\circ-A=]\ \alpha+\omega=\lambda,\qquad [C=360^\circ-(A+\varepsilon),]\\
\alpha+\beta+B=\varepsilon\\[5pt]
\operatorname{tang}\varphi=\sqrt{\frac{c\sin\beta}{a\sin\alpha\cos\varepsilon}},
\end{gathered}
\]
then
\[
\begin{gathered}
\operatorname{tang}\lambda=\operatorname{tang}\varepsilon\cos\varphi^2,\\
BX=\frac{c\sin\lambda}{\sin\alpha}.
\end{gathered}
\]
\clearpage
\noindent\mbox{}\hfill\textsc{Trigonometric Point Determination.}\hfill239\par\medskip
\begin{center}[8.]\\[5pt]Orientation of the Plane Table.\rlap{\hspace{.12em}\raisebox{1.15ex}{\scriptsize,}}\end{center}
Three places $A$, $B$, $C$ are represented on the p[lane] t[able] by $a$, $b$, $c$. The straight lines $Aa$, $Bb$, $Cc$ intersect one another at the points $\alpha$, $\beta$, $\gamma$.

The perpendiculars erected at $b$ to $ab$ and at $\gamma$ to $a\gamma$ intersect at $e$. The perpendiculars at $c$ to $ac$ and at $\beta$ to $a\beta$ intersect at $f$. Join $e$ and $f$ and from $a$ drop the perpendicular $aM$ to this line. Then $M$ is the station on the plane table.
\bigskip
\begin{center}[9.]\\[5pt]A Problem in Practical Geometry.\end{center}
$A$, $B$, $C$, $D$ are four points in a horizontal plane. The points $B$, $C$, $D$ lie on a straight line and
\[
BC=CD.
\]
Let the azimuths of the lines be
\[
\begin{array}{l@{\;}l}
DB\ .\ .\ .\ .&f\\
AB\ .\ .\ .\ .&f+g-\delta\\
AC\ .\ .\ .\ .&f+g-x\\
AD\ .\ .\ .\ .&f+g+\delta.
\end{array}
\]
\begin{center}
\begin{tikzpicture}[x=.65cm,y=.65cm,line width=.5pt]
\coordinate (B) at (0,0);
\coordinate (D) at (5.35,4.25);
\coordinate (C) at (2.675,2.125);
\coordinate (A) at (8.75,-1.05);
\draw (B)--(D)--(A)--cycle;
\draw (C)--(A);
\draw[->,>=stealth] (5.35,5.15)--(5.35,-4.65);
\draw[->,>=stealth] (8.75,-.42)--(8.75,-4.7);
\node[left,inner sep=2pt] at (B) {$B$};
\node[above left,inner sep=1pt] at (C) {$C$};
\node[above right,inner sep=2pt] at (D) {$D$};
\node[right,inner sep=2pt] at (A) {$A$};
\node at (1.35,.39) {$g-\delta$};
\node at (4.92,3.55) {$f$};
\node at (7.04,.57) {$\delta+x$};
\node at (6.55,-.44) {$\delta-x$};
\node at (7.52,-1.83) {$f+g-\delta$};
\end{tikzpicture}
\end{center}

\clearpage
\noindent240\hfill\textsc{Remarks.}\hfill\mbox{}\par\medskip
\[
\bigg[\frac{AC}{BC}=\frac{AC}{CD}\quad\text{or}\quad
\frac{\sin(g-\delta)}{\sin(\delta-x)}=\frac{\sin(g+\delta)}{\sin(\delta+x)}.\bigg]
\]
Then
\[
\begin{gathered}
\operatorname{tang}x=\frac{\operatorname{tang}\delta^2}{\operatorname{tang}g},\\[6pt]
\sin x=\frac{\sin\delta^2\cos(g-x)}{\sin g},
\end{gathered}
\]
or, approximately,
\[
x=206265''\sin\delta^2\operatorname{cotang}g.
\]
\bigskip
\begin{center}\rule{3cm}{.4pt}\\[6pt]\textsc{Remarks.}\end{center}
\begingroup\footnotesize
Notes [1] and [9], [3] and [4], and [8] were taken from 3 different notebooks. Notes [2] and [7] are entered on the last pages of logarithm tables. Note [5] comes from a calculation sheet for the Hanoverian arc measurement.

The formulas of Art.~[2], which are also used in Art.~[3], can be derived as follows. Let $x$, $y$ be the coordinates of the point to be determined, $x_0$, $y_0$ the coordinates of its approximate position, $a$, $b$, $a'$, $b'$, $a''$, $b''$ the coordinates of the observing stations, and $r$, $r'$, $r''$ the distances of these stations from the point $(x_0,y_0)$. Then by differentiating the equation
\[
\operatorname{tang}(A+\alpha)=\frac{y_0-b}{x_0-a},
\]
and setting $\mathrm dx_0=x-x_0$, $\mathrm dy_0=y-y_0$, $A+\alpha+\mathrm d(A+\alpha)=A+\delta A$, one obtains the error equation:
\[
\delta A-\alpha=-\sin A.\frac{x-x_0}{r}+\cos A.\frac{y-y_0}{r}.
\]
Similarly one obtains
\[
\delta A'-\alpha'=-\sin A'.\frac{x-x_0}{r'}+\cos A'.\frac{y-y_0}{r'}
\]
and
\[
\delta A''-\alpha''=-\sin A''.\frac{x-x_0}{r''}+\cos A''.\frac{y-y_0}{r''}.
\]
Eliminating $x-x_0$, $y-y_0$ gives the condition equation:
\[
r\sin(A'-A'').(\delta A-\alpha)+r'\sin(A''-A).(\delta A'-\alpha')+r''\sin(A-A').(\delta A''-\alpha'')=0
\]
or
\[
l.\delta A+l'.\delta A'+l''.\delta A''=l\alpha+l'\alpha'+l''\alpha''.
\]
Now if, taking this into account, one reduces
\[
g.\delta A^2+g'.\delta A'^2+g''.\delta A''^2\quad\text{to a minimum},
\]
then
\par\endgroup

\clearpage
\noindent\mbox{}\hfill\textsc{Trigonometric Point Determination.}\hfill241\par\medskip
\begingroup\footnotesize
\[
\delta A=\frac{lk}{g},\qquad\delta A'=\frac{l'k}{g'},\qquad\delta A''=\frac{l''k}{g''};
\]
\[
k=\frac{l\alpha+l'\alpha'+l''\alpha''}{\dfrac{ll}{g}+\dfrac{l'l'}{g'}+\dfrac{l''l''}{g''}}.
\]
Hence
\[
y-b=(x-a)\operatorname{tang}(A+\delta A)=(x-a)\operatorname{tang}A+\frac{r.\delta A}{\cos A}
=(x-a)\operatorname{tang}A+\frac{rlk}{g\cos A}.
\]
A few small errors in the numerical example under [3] have been corrected, so the coordinate values obtained here for York differ somewhat from those given in the coordinate register, Volume IV, p.~436.

A small oversight has likewise been corrected in the example of forward intersection under [5]. The azimuths observed at the fixed points and the coordinates are also given in the »Abrissen u.\,s.\,w.«, Volume IV, pp.~454, 456 and 457.

To determine secondary points, \textsc{Gauss} and the officers assigned to him usually used the procedure of Art.~[5]. The calculations, however, were carried out almost entirely by \textsc{Gauss} alone, in the manner indicated. The report on the work for 1830 to the Hanoverian ministry reads: »In the trigonometric survey here I have so far undertaken this part of the work [reducing the measurements to results] entirely on my own. My reports on the work of 1828 and 1829 give an overview of the extent of what was accomplished in those years. Without going into lengthy details here, I must mention that I was able to carry out the reduction only by devoting to it \textls[100]{all} the time left to me by my immediate official duties.« In the report submitted to the ministry on 8~February 1838, \textsc{Gauss} says: »A trigonometric survey requires two quite different kinds of work: making the measurements at the relevant stations in the field, and reducing them to results by combination and calculation indoors. I have so far undertaken the second part of the work entirely on my own.« His son, Lieutenant J.~\textsc{Gauss}, helped him with this for only two months during the winter of 1830/31. Professor \textsc{Goldschmidt} also appears to have helped in the last years of the Hanoverian land survey. The following remarks are taken from a »geodätischen Calcül nach \textsc{Gauss}« that Goldschmidt drew up in 1835 and intended as a »brief account based on private communications from \textsc{Gauss}«:

»In establishing the secondary points, we begin by determining those that can be determined \textls[100]{precisely} from the points of the principal triangulation alone, so that 1) the directions do not intersect at angles that are too acute and 2) one is certain that the azimuths given really refer to the point in question, since in extensive operations names are unfortunately confused only too often. If, however, the point has been determined from more than 2 principal points, or measurements have been made at the point itself, such a confusion is hardly possible. To establish these secondary points and obtain precise results, one takes into account all the points of the principal triangulation as well as the intersections made toward and from other secondary points already determined. There are 3 unknown quantities here, namely the coordinates of the point and the orientation at that point. These elements are then calculated for the remaining secondary points as well. If it should later be thought advisable to introduce new secondary points, perhaps because the advisability of introducing them was overlooked in the original plan, there is still no need to go to the stations from which the new
\par\endgroup
\vfill\noindent{\small IX.}\hfill31\hspace*{2cm}
\endgroup

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 242}\hfill{\small\textbf{REMARKS.\quad TRIGONOMETRIC POINT DETERMINATION.}}\hfill\null\par\medskip

{\small
\noindent points could be intersected. It is sufficient to observe from these points toward other points that have already been fixed, but there must be at least 3 of them. If 4 have been observed, there is a check. If these 4 do not agree, however, which is also not uncommon because a mix-up can occur quite easily, one does not know where the error lies. It is therefore better to observe toward 5 or more. . . . . In general, one cannot recommend strongly enough intersecting every point as often as is practicable, even if one does not intend to combine the intersections by the method of least squares. This guards against errors, and even a point that is neither principal nor secondary, once precisely determined, can often help establish the identity of another point. Once the coordinates have been calculated for the secondary points as well, one goes on to determine the remaining points that have been intersected. After all the\\
\makebox[0pt][r]{.\enspace}calculations are complete, \textsc{Gauss} records the results in the following log.
\[
 \overbrace{\text{\textls[120]{Krückeberg}}}^{A}
 \quad\overbrace{-71364{,}939\qquad+45842{,}386}^{B}
\]
\[
\begin{array}{@{}l@{\qquad}r@{\qquad}r@{\qquad}r@{\;}r@{\;}r@{\qquad}r@{}}
 \multicolumn{1}{c}{a}&\multicolumn{1}{c}{b}&\multicolumn{1}{c}{c}&
 \multicolumn{3}{c}{d}&\multicolumn{1}{c@{}}{e}\\
 \text{Süntel}&-70637{,}258&+37481{,}447&94^\circ&58'&27''{,}964&-0{,}885\\
 \text{Klütberg}&-63179{,}059&+41387{,}660&151&26&44{,}009&-1{,}553\\
 \text{Wittekindstein}&-80356{,}285&+71875{,}835&289&3&13{,}703&-0{,}329\\
 \text{Pagenburg}&-75427{,}470&+50454{,}707&311&22&31{,}882&+0{,}448\\
 \hline
 \multicolumn{7}{c@{}}{\text{\textls[120]{Sachsenhagen, Castle}}\;-96486{,}713\qquad+46075{,}741}\\
 \text{Wittekindstein}&-80356{,}285&+71875{,}835&237&59&11{,}516&\\
 \text{Bergkirchen}&-99061{,}252&+47440{,}144&332&4&3{,}954.&\\
 \hline
\end{array}
\]

\(A\) is the location whose coordinates are being determined. These coordinates are given under \(B\). \(a\) lists the names of the locations from which \(A\) is determined. The coordinates of those locations are given under \(b,c\), the observed azimuth under \(d\), and the difference between the azimuth calculated from the coordinates and the observed azimuth under \(e\). This last column is therefore omitted whenever we have \textls[120]{no more} data than are necessary to determine the point in question. No particular order is imposed on the points recorded in this log, but it is advisable to leave some space for adding remarks that arise later and intersections found only after calculation and entry. The points are entered in this log in the order in which they are calculated. In the tables, the intersections already used in calculation are marked so that it is easier to see which intersections are still outstanding.«

A large number of such logs are still among the posthumous papers. In the report on the work for 1844, \textsc{Gauss} says, »Each year, after processing the measurements, the results [coordinates] were entered in lists. There are sixteen such partial lists, containing a little over 3000 determinations in all. The number of points themselves may, however, be smaller by about one seventh, since many points that could be determined more precisely or reliably in a later year after new data became available appear in more than one list. . . . . For greater assurance and ease of use, I have now begun merging the partial lists into a single one, which will accordingly contain about 2600 points.« (Volume IV, p. 413).

Several typographical and computational errors have been corrected in Art. 6 of the reprint of the paper taken from the Astr. Nachr.\hfill\textsc{Krüger.}\par
\begin{center}\rule{4cm}{.4pt}\end{center}
}

\par\clearpage

\thispagestyle{empty}
\vspace*{.23\textheight}
{\centering
{\LARGE ADJUSTMENT\par}
\medskip
{\LARGE\bfseries OF SIMPLE FIGURES.\par}
}
\vfill
\noindent\hfill31\textsuperscript{*}\hspace*{.15\linewidth}\par
\vspace*{.14\textheight}

\par\clearpage

\null\thispagestyle{empty}

\par\clearpage

\thispagestyle{empty}
\vspace*{3\baselineskip}
{\centering\Large\bfseries POSTHUMOUS PAPERS AND CORRESPONDENCE.\par}
\vspace{3\baselineskip}
{\centering
[1.]\par\smallskip
Adjustment of a quadrilateral.\par}
\begin{flushleft}
\hspace*{1.8em}\(0,1,2,3\) . . . the four points\\
\hspace*{1.8em}\(01\) . . . . . . . . both the length and the direction of the line \(01\)\\
\hspace*{1.8em}\(C^{01}\), etc., adjustments that make everything consistent,
\end{flushleft}
\[
 C^{01}=\left[\tfrac12(C^{01}+C^{10})+\tfrac12(C^{01}-C^{10})=\right]S^{01}+D^{01},
\]
\noindent where
\[
 S^{01}=S^{10},\qquad D^{01}=-D^{10};
\]
{\centering etc.\par}

[Set]
\[
 \log\operatorname{hyp}
 \frac{\sin(30-31)\sin(10-12)\sin(20-23)}
      {\sin(32-30)\sin(13-10)\sin(21-20)}
 =\lambda^0
\]
\[
\begin{array}{@{}r@{\;=\;}l@{}}
 12\,.\,13\,.\sin(12-13)&T^0\\
 02\,.\,03\,.\sin(03-02)&T'\\
 03\,.\,13\,.\sin(30-31)&T''\\
 02\,.\,12\,.\sin(21-20)&T'''.
\end{array}
\]

Here \(T^0,T',T'',T'''\) denote twice the areas of the four triangles. Note that two permutations must always be made together. Thus \(T'\) is obtained from \(T^0\) by interchanging \(0\) and \(1\) and \(2\) and \(3\). We have [since \(T^0\) and \(T''\) have the opposite sign to \(T'\) and \(T'''\)]
\[
 0=T^0+T'+T''+T'''.
\]
Similarly, \(\lambda',\lambda'',\lambda'''\) are obtained from \(\lambda^0\).

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 246}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

We then have
\[
\resizebox{\linewidth}{!}{\(\begin{aligned}
 {[}0={}&\lambda^0+\frac{\sin(13-12)}{\sin(10-12)\sin(13-10)}C^{10}
 -\operatorname{cotang}(10-12)\,.\,C^{12}
 -\operatorname{cotang}(13-10)\,.\,C^{13}\\
 &+\frac{\sin(21-23)}{\sin(20-23)\sin(21-20)}C^{20}
 -\operatorname{cotang}(21-20)\,.\,C^{21}
 -\operatorname{cotang}(20-23)\,.\,C^{23}\\
 &+\frac{\sin(32-31)}{\sin(30-31)\sin(32-30)}C^{30}
 -\operatorname{cotang}(30-31)\,.\,C^{31}
 -\operatorname{cotang}(32-30)\,.\,C^{32}
\end{aligned}\)}
\]
\noindent or
\[
\begin{aligned}
 0={}&\lambda^0-\frac{01^2\,.\,T^0}{T''T'''}C^{10}
 -\tfrac12\frac{01^2+12^2-02^2}{T'''}C^{12}
 -\tfrac12\frac{01^2+13^2-03^2}{T''}C^{13}\\
 &-\frac{02^2\,.\,T^0}{T'T'''}C^{20}
 -\tfrac12\frac{02^2+12^2-01^2}{T'''}C^{21}
 -\tfrac12\frac{02^2+23^2-03^2}{T'}C^{23}\\
 &-\frac{03^2\,.\,T^0}{T'T''}C^{30}
 -\tfrac12\frac{03^2+13^2-01^2}{T''}C^{31}
 -\tfrac12\frac{03^2+23^2-02^2}{T'}C^{32}
\end{aligned}
\]
\noindent or]
\[
\begin{array}{@{}r@{\;}r@{\;}l@{}}
 -T'T''T'''\lambda^0={}&-T^0T'\,.\,01^2\,.\,S^{01}&+T^0T'\,.\,01^2\,.\,D^{01}\\
 &-T^0T''\,.\,02^2\,.\,S^{02}&+T^0T''\,.\,02^2\,.\,D^{02}\\
 &-T^0T'''\,.\,03^2\,.\,S^{03}&+T^0T'''\,.\,03^2\,.\,D^{03}\\
 &-T'T'''\,.\,13^2\,.\,S^{13}&+T'T'''\,.\,(03^2-01^2)D^{13}\\
 &-T'T''\,.\,12^2\,.\,S^{21}&+T'T''\,.\,(01^2-02^2)D^{21}\\
 &-T''T'''\,.\,23^2\,.\,S^{32}&+T''T'''\,.\,(02^2-03^2)D^{32}\\
 =&\Sigma^0&+\qquad\Delta^0.
\end{array}
\]

\(\Sigma',\Sigma'',\Sigma'''\) are identically equal to \(\Sigma^0\). The quantities \(\lambda^0,\allowbreak \lambda',\allowbreak \lambda'',\allowbreak \lambda'''\) are proportional to \(T^0,\allowbreak T',\allowbreak T'',\allowbreak T'''\) once the angle sums have been adjusted. By contrast, \(\Delta',\Delta'',\Delta'''\) must become numerically equal to \(\Delta^0\) if that adjustment is preserved. In symmetric form this value is
\[
\begin{aligned}
 \tfrac14(\Delta^0+\Delta'+\Delta''+\Delta''')=\tfrac14\bigl\{&
 T^0T'D^{01}(12^2+13^2-02^2-03^2)\\
 &+T^0T''D^{02}(12^2+23^2-01^2-03^2)\\
 &+T^0T'''D^{03}(13^2+23^2-01^2-02^2)\\
 &+T'T'''D^{13}(03^2+23^2-01^2-12^2)\\
 &+T'T''D^{21}(01^2+13^2-02^2-23^2)\\
 &+T''T'''D^{32}(02^2+12^2-03^2-13^2)\bigr\}.
\end{aligned}
\]

Each expression written as \(\Delta=H^{01}D^{01}+H^{02}D^{02}+\cdots\) is put into the form in which the sum of the squares of the coefficients is a minimum by

\par\clearpage
\noindent\null\hfill{\small\textbf{ADJUSTMENT OF SIMPLE FIGURES.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 247}\par\medskip

\noindent writing
\[
\begin{array}{@{}l@{\;}l@{\;}l@{}}
 \text{instead of}&
 H^{01}\,.\,.\,.\,.\,.\,.\,.\,.&
 \tfrac14(2H^{01}-H^{20}-H^{30}+H^{21}+H^{31})\\
 \text{\quad»}&
 H^{02}\,.\,.\,.\,.\,.\,.\,.\,.&
 \tfrac14(2H^{02}-H^{10}-H^{30}+H^{12}+H^{32})\\
 \multicolumn{3}{c@{}}{\text{etc.,}}
\end{array}
\]
\noindent where \(H^{\alpha\beta}=-H^{\beta\alpha}\).

[Indeed, if one adds to the expression for \(\Delta^0\) the 3 angle equations corresponding to \(T',T'',T'''\), which are assumed to have been adjusted already, after multiplying them by the factors \(\tfrac12\mu_1,\tfrac12\mu_2,\tfrac12\mu_3\), then \(\Delta^0\) is unchanged. (The constant \(\lambda^0\) must of course now also be calculated using the values obtained by adjusting the angle equations). Thus we also have, since the angle equations now read
\[
 \resizebox{\linewidth}{!}{\(0=-C^{02}+C^{03}-C^{23}+C^{20}-C^{30}+C^{32}
 =2(-D^{02}+D^{03}+D^{32}),\ \text{etc.:}\)}
\]
\[
\begin{aligned}
 \Delta^0={}&H^{01}D^{01}+H^{02}D^{02}+H^{03}D^{03}
             +H^{13}D^{13}+H^{21}D^{21}+H^{32}D^{32}\\
 &+\mu_1(-D^{02}+D^{03}+D^{32})+\mu_2(-D^{01}+D^{03}-D^{13})\\
 &\hspace{3.3em}+\mu_3(-D^{01}+D^{02}+D^{21}).
\end{aligned}
\]

If one now determines \(\mu_1,\mu_2,\mu_3\) so that the sum of the squares of the coefficients of \(D^{01},D^{02}\), etc., is a minimum, one obtains
\[
\begin{array}{@{}r@{\;}r@{\;}r@{\;=\;}l@{}}
 3\mu_1&+\mu_2&-\mu_3&H^{02}-H^{03}-H^{32}\\
 \mu_1&+3\mu_2&+\mu_3&H^{01}-H^{03}+H^{13}\\
 -\mu_1&+\mu_2&+3\mu_3&H^{01}-H^{02}-H^{21},
\end{array}
\]
\noindent hence
\[
\begin{array}{@{}r@{\;=\;}l@{}}
 \mu_1&\tfrac14(H^{02}-H^{03}-H^{13}-H^{21}-2H^{32})\\
 \mu_2&\tfrac14(H^{01}-H^{03}+2H^{13}+H^{21}+H^{32})\\
 \mu_3&\tfrac14(H^{01}-H^{02}-H^{13}-2H^{21}-H^{32});
\end{array}
\]
\noindent which gives
\[
\begin{array}{@{}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}l@{}}
 4\Delta^0=&(\,2H^{01}&+H^{02}&+H^{03}&-H^{13}&+H^{21}&\ast&\,)D^{01}\\
 +(&H^{01}&+2H^{02}&+H^{03}&\ast&-H^{21}&+H^{32}&)D^{02}\\
 +(&H^{01}&+H^{02}&+2H^{03}&+H^{13}&\ast&-H^{32}&)D^{03}\\
 +(&-H^{01}&\ast&+H^{03}&+2H^{13}&-H^{21}&-H^{32}&)D^{13}\\
 +(&H^{01}&-H^{02}&\ast&-H^{13}&+2H^{21}&-H^{32}&)D^{21}\\
 +(&\ast&+H^{02}&-H^{03}&-H^{13}&-H^{21}&+2H^{32}&)D^{32}.
\end{array}
\]

This expression can be transformed into the following

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 248}\hfill{\small\textbf{POSTHUMOUS PAPERS AND CORRESPONDENCE.}}\hfill\null\par\medskip

\[
\resizebox{\linewidth}{!}{\(\begin{array}{@{}r@{}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}r@{}l@{}}
 4\Delta^0=&\{&\ast&+02^2\,.\,T^0T''&+03^2\,.\,T^0T'''&-12^2\,.\,T'T''&-13^2\,.\,T'T'''&\ast&\}D^{01}\\
 +&\{&+01^2\,.\,T^0T'&\ast&+03^2\,.\,T^0T'''&-12^2\,.\,T'T''&\ast&-23^2\,.\,T''T'''&\}D^{02}\\
 +&\{&+01^2\,.\,T^0T'&+02^2\,.\,T^0T''&\ast&\ast&-13^2\,.\,T'T'''&-23^2\,.\,T''T'''&\}D^{03}\\
 +&\{&-01^2\,.\,T^0T'&+02^2\,.\,T^0T''&\ast&\ast&-13^2\,.\,T'T'''&+23^2\,.\,T''T'''&\}D^{21}\\
 +&\{&+01^2\,.\,T^0T'&\ast&-03^2\,.\,T^0T'''&+12^2\,.\,T'T''&\ast&-23^2\,.\,T''T'''&\}D^{13}\\
 +&\{&\ast&-02^2\,.\,T^0T''&+03^2\,.\,T^0T'''&-12^2\,.\,T'T''&+13^2\,.\,T'T'''&\ast&\}D^{32}.
\end{array}\)}
\]

The same value is obtained by making the corresponding expansions for \(\Delta',\Delta'',\Delta'''\). This can also be seen from the fact that under the permutations carrying \(\Delta^0\) into \(\Delta',\Delta'',\Delta'''\), the right-hand sides of the equation above and the preceding one remain unchanged, if one takes into account that \(D^{ik}=-D^{ki}\). For example, \(\Delta^0\) goes over into \(\Delta'\) if \(0\) and \(1\), \(2\) and \(3\), and likewise \({}^0\) and \({}'\), and \({}''\) and \({}'''\), are interchanged. Thus, assuming that the angle equations of the triangle were adjusted before the side equations were set up, we have
\[
 T'T''T'''\lambda^0=T^0T''T'''\lambda'=T^0T'T'''\lambda''=T^0T'T''\lambda'''
\]
\noindent or
\[
 \frac{\lambda^0}{T^0}=\frac{\lambda'}{T'}=\frac{\lambda''}{T''}=\frac{\lambda'''}{T'''}.\biggr]
\]

\medskip
{\centering
[2.]\par\smallskip
Equation relating the sides and diagonals of a quadrilateral.\par}
The sides and \(T',T'',T'''\) are related by the equations
\[
\begin{aligned}
 0={}&2\,.\,01^2\,.\,T'+(01^2+02^2-12^2)T''+(01^2+03^2-13^2)T'''\\
 0={}&(01^2+02^2-12^2)T'+2\,.\,02^2\,.\,T''+(02^2+03^2-23^2)T'''\\
 0={}&(01^2+03^2-13^2)T'+(02^2+03^2-23^2)T''+2\,.\,03^2\,.\,T'''.
\end{aligned}
\]
Writing these as
\[
\begin{aligned}
 0&=AT'+cT''+bT'''\\
 0&=cT'+BT''+aT'''\\
 0&=bT'+aT''+CT''',
\end{aligned}
\]
\noindent gives
\[
 ABC+2abc=aaA+bbB+ccC,
\]
\noindent which is the condition equation relating the six sides.

\par\clearpage
\noindent\null\hfill{\small\textbf{ADJUSTMENT OF SIMPLE FIGURES.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 249}\par\medskip

Expanding gives
\[
\begin{aligned}
 &01^2\,.\,23^2\{02^2+03^2+12^2+13^2\}-01^4\,.\,23^2-01^2\,.\,23^4\\
 +{}&02^2\,.\,13^2\{01^2+03^2+12^2+23^2\}-02^4\,.\,13^2-02^2\,.\,13^4\\
 +{}&03^2\,.\,12^2\{01^2+02^2+13^2+23^2\}-03^4\,.\,12^2-03^2\,.\,12^4\\
 ={}&01^2\,.\,02^2\,.\,12^2+01^2\,.\,03^2\,.\,13^2+02^2\,.\,03^2\,.\,23^2+12^2\,.\,13^2\,.\,23^2.
\end{aligned}
\]

\medskip
{\centering
[3.]\par\smallskip
[On the choice of the condition equation from the side ratios.]\par\smallskip
\textsc{Gauss} to \textsc{Gerling}. \quad Göttingen, 11 February 1824.\par}

. . . . . . \textit{To} check the quadrilateral, you have a condition equation with eight factors. Only one with \textls[120]{six} is needed, and it can be put in 4 different forms:

\begin{center}
\begin{tikzpicture}[x=.72cm,y=.72cm,line width=.6pt,font=\footnotesize\sffamily]
 \coordinate (A) at (.416,2.599);
 \coordinate (B) at (0,0);
 \coordinate (C) at (6,.01);
 \coordinate (D) at (4.934,3.117);
 \draw (A)--(B)--(C)--(D)--cycle;
 \draw (A)--(C) (B)--(D);
 \node at (-.041,2.843) {A};
 \node at (-.467,.091) {B};
 \node at (6.447,.081) {C};
 \node at (5.279,3.401) {D};
 \node at (.619,2.132) {1};
 \node at (.355,.609) {2};
 \node at (1.035,.233) {3};
 \node at (4.66,.253) {4};
 \node at (5.54,.61) {5};
 \node at (4.75,2.63) {6};
 \node at (3.71,2.64) {7};
 \node at (1.40,2.44) {8};
\end{tikzpicture}
\end{center}
\[
\GaussRightBrace{\begin{array}{@{}l@{\;=\;}l@{}}
 \sin1\,.\sin3\,.\sin(6+7)&\sin(2+3)\,.\sin6\,.\sin8\\
 \sin3\,.\sin5\,.\sin(8+1)&\sin(4+5)\,.\sin8\,.\sin2\\
 \sin5\,.\sin7\,.\sin(2+3)&\sin(6+7)\,.\sin2\,.\sin4\\
 \sin7\,.\sin1\,.\sin(4+5)&\sin(8+1)\,.\sin4\,.\sin6.
\end{array}}\quad\text{\tikz[baseline=-.55ex,x=1mm,y=1mm,line width=.4pt]{\draw (0,1.2)--(-1.25,-.6)--(1.25,-.6)--cycle;\draw (0,-1.2)--(-1.25,.6)--(1.25,.6)--cycle;}}
\]

It is most advantageous to use the \(1^{\mathrm{st}},2^{\mathrm{nd}},3^{\mathrm{rd}}\) or \(4^{\mathrm{th}}\) form according as the triangle \(ABD,\allowbreak ABC,\allowbreak BCD,\allowbreak ACD\) is the largest.

It is not quite clear to me how you intended to use \raisebox{.8ex}{.}\,a measured diagonal direction\textsuperscript{[*)]}. The implication is that if six quantities \(A,B,C,D,E,F\) were measured, a condition equation
\[
 \partial A-\partial B+\partial C-\partial D+\partial E-\partial F=\text{Given quantity}
\]

\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) \textsc{Gerling} believed that two further angle equations, each with a constant term of zero, had to be set up when one diagonal of a quadrilateral had been observed from only one end.]\par}
\noindent{\small IX.}\hfill{\small 32}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 250}\hfill{\small\textbf{CORRESPONDENCE.}}\hfill\null\par\medskip

\noindent would hold among their corrections, and now, since the sixth, \(F\), has \textls[120]{not} been measured, the condition equation
\[
 \partial A-\partial B+\partial C-\partial D+\partial E=0
\]
\noindent would have to hold. In fact, such a condition equation is wholly inadmissible, and adding the two you give would even yield something in direct contradiction with the rest.

All diagonal intersections can be taken into account only through \textls[120]{those} condition equations furnished by equations such as those marked above with \mbox{\tikz[baseline=-.55ex,x=1mm,y=1mm,line width=.4pt]{\draw (0,1.2)--(-1.25,-.6)--(1.25,-.6)--cycle;\draw (0,-1.2)--(-1.25,.6)--(1.25,.6)--cycle;}}. It makes no difference here whether or not the intersection was also observed reciprocally. In the first case alone the condition equation arising from the angle sum of one triangle is added (the equation for the other [triangle] is then already implicit in the others). This equation is absent in the other [case].

I repeat, incidentally, that everything is much simpler with the method I favored for my measurements. Furthermore, my own principal triangulation system contains no such diagonal that was not also measured reciprocally. I did not include in the system the few of this kind occurring on the boundaries, such as Hohehagen—Meisner, etc., and several new triangulation points, Syk and Hohenhorn. Instead, I have so far based all adjustment solely on the complete measurements, treating the other points as secondary points, so to speak, with respect to which the positions of my principal points are regarded as absolutely exact. . . . . . .

\bigskip
{\centering
\textsc{Gauss} to \textsc{Gerling}. \quad Göttingen, 19 January 1840.\par}
\medskip

. . . . . . Reading through your fine work on your \(\Delta\Delta\) has led me to think the matter through again a little, and a few remarks will probably be of some interest to you. Although I had predicted that you would obtain only slow convergence by treating the condition equations in zigzag fashion in two groups, I was nevertheless somewhat surprised that, according to one of your letters, you

\par\clearpage
\noindent\null\hfill{\small\textbf{ADJUSTMENT OF SIMPLE FIGURES.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 251}\par\medskip

\noindent went through everything 15 times (13 times according to the book. I do not know how to explain this discrepancy). In my own arc-measurement system I had about 50 condition equations of the second kind and 12 of the third kind. Here, however, convergence was very rapid, so that by the third [calculation] the results were stable to \(\frac{1}{1000}''\). This would certainly have been impossible without a particular device that, it seems to me, you did \textls[120]{not} use. I do not know whether I pointed it out to you 15 years ago (in one of your letters you refer to communications made at the time), and I am also unsure whether I had already used it myself then. I believe my large adjustment calculations were made early in 1826, but I did not note a date anywhere. I will try to give you an idea of it, although a detailed development could make for a fairly substantial paper.

I assume, then, that the adjustment with respect to the condition equations depending on the angle sums has already been carried out once, and that one now wishes to proceed to the condition equations from the side ratios. For brevity I consider only a system of four points \(0\,.\,1\,.\,2\,.\,3\). If, of the four \(\Delta\Delta\), \(123\) is the largest, you use the formula \(\frac{01}{02}\,.\,\frac{02}{03}\,.\,\frac{03}{01}=1\) (here \(01\), etc., are sides, but from now on I denote by \(01\) the \textls[120]{angle} that this side makes with the zero line at \(0\)). That equation gives you \textls[120]{directly} a condition equation among \(9\) corrections, since \(\mathrm{d}01,\mathrm{d}02,\mathrm{d}03\) do not appear. Had you used the formula \(\frac{10}{12}\,.\,\frac{12}{13}\,.\,\frac{13}{10}=1\), you would have obtained a condition equation among \textls[120]{9 other} corrections, since \(\mathrm{d}10,\mathrm{d}12,\mathrm{d}13\) would have been absent. These two condition equations are therefore distinct, but one can be derived from the other by bringing in the condition equations of the second kind that belong to the quadrilateral. Here we encounter a case that often arises and to which a piece of advice that cannot be commended enough applies. When the components of an investigation are arranged symmetrically and the goal can be reached in more than one way, each apparently as good as the next, so that one is in the position of Buridan's ass, one should \textls[120]{choose none of these paths}, but seek another in which all the components receive equal treatment. Of course, no general rules can be given for
\par\smallskip
\noindent\hfill{\small 32\textsuperscript{*}}\hspace*{.12\linewidth}\par

\begingroup
\clearpage
\noindent252\hfill\textsc{Correspondence.}\hfill\mbox{}\par\medskip
\noindent how this is to be done. In the present case the aim is to modify the condition equation
\[
\alpha\mathrm d10+\beta\mathrm d12+\gamma\mathrm d13+\delta\mathrm d20+\varepsilon\mathrm d21+\zeta\mathrm d23+\eta\mathrm d30+\theta\mathrm d31+\varkappa\mathrm d32=\lambda
\]
so that it contains all the corrections. This is very easily done. One need only add
\[
\begin{aligned}
x(\mathrm d01-\mathrm d10+\mathrm d12-\mathrm d21+\mathrm d20-\mathrm d02)&=0\\
y(\mathrm d01-\mathrm d10+\mathrm d13-\mathrm d31+\mathrm d30-\mathrm d03)&=0\\
z(\mathrm d12-\mathrm d21+\mathrm d23-\mathrm d32+\mathrm d31-\mathrm d13)&=0
\end{aligned}
\]
with $x$, $y$, $z$ chosen at will. But we are no better off unless we know how to choose them. I say: choose $x$, $y$, $z$ so that the sum of the 12 squares of the coefficients in the resulting equation is a minimum, thus
\[
(x+y)^2+x^2+y^2+(\alpha-x-y)^2+(\beta+x+z)^2+\text{etc.}=\text{Minimum},
\]
from which you can determine $x$, $y$, $z$ with little effort.

It can be proved (though the proof does require some intricate calculation):

I. That if one carried out this operation four times, namely starting the second time from $\frac{10}{12}.\frac{12}{13}.\frac{13}{10}=1$, then from $\frac{20}{21}.\frac{21}{23}.\frac{23}{20}=1$, and the fourth time from $\frac{30}{31}.\frac{31}{32}.\frac{32}{30}=1$, one obtains 4 final equations which, on closer inspection, are identical to one another, i.e. all 13 terms (including the constant term) are proportional in all of them. The advice [to take] the first expansion based on the largest triangle is intended solely to obtain everything in the largest numbers, which are indeed proportional respectively to the areas of the $\Delta\Delta$ $123$, $023$, $013$, $012$. For safety I usually work out all 4 in any case.

For a configuration of the form \tikz[baseline=-.4ex,x=.027cm,y=.027cm]{\coordinate (a) at (0,0);\coordinate (b) at (1,10);\coordinate (c) at (13,11);\coordinate (d) at (16,0);\draw[line width=.8pt] (a)--(b)--(c)--(d)--cycle;\draw[line width=.3pt] (a)--(c) (b)--(d);} two added together give the same sum as the other two. For a configuration of the form \tikz[baseline=-.4ex,x=.027cm,y=.027cm]{\coordinate (a) at (0,0);\coordinate (b) at (8,11);\coordinate (c) at (20,0);\coordinate (o) at (8,5);\coordinate (t) at (8,8.2);\draw[line width=.8pt] (a)--(b)--(c)--cycle;\draw[line width=.3pt] (a)--(o)--(t) (o)--(c);} one is the sum of the other three. I add all 4, of course taking them in such a way that \textls[100]{absolute} addition takes place.

Thus symmetry is given its full due. There is also a way to shorten the work here, which I pass over since this work is in any case quite negligible compared with the whole operation.

\clearpage
\noindent\mbox{}\hfill\textsc{Adjustment of Simple Figures.}\hfill253\par\medskip
II. But symmetry is only one reason. If there were just one such quadrilateral, the great advantage here would be that adjustment in this form does not disturb at all the adjustment of the 4 (of which only 3 are mutually independent) condition equations [of the 2nd kind] supplied by this quadrilateral. If there are several such quadrilaterals that are separate from one another (have no side in common), as happened repeatedly in my system, the same advantage holds for all of them. Then in each case only the angle sums in the \textls[100]{adjacent} $\Delta\Delta$ are disturbed. But I am convinced that even in a system as intricate as yours, this approach would make the adjustment \textls[100]{very considerably faster}.

I believe you will take pleasure in trying this method on even one of your quadrilaterals. It is entirely analogous for 5-sided figures, 6-sided figures, etc.

I had really almost forgotten this method, so I rediscovered it only while inspecting old calculations from 1826. For the later $\Delta\Delta$, as also for this year's measurements in the Bremen area, I proceed somewhat differently, since they do not warrant so much time. I first adjust just the angle sums precisely. I have become so proficient at this that, for example, I need only one hour for the very intricate Bremen survey. Then I turn to the condition equations of the 3rd kind (side ratios), which I treat in such a way that they are satisfied exactly and those angle sums are \textls[100]{not} disturbed again in the slightest. This does not yield the \textls[100]{absolute minimum} of the sum of squares, but in any case comes close to it and brings everything into perfect agreement. For the Westphalian measurements I believe I modified the method so that I went through the operation several times. This can be arranged so that the more often one repeats it, the closer one comes to the absolute minimum sum of squares. It is, however, quite impossible to describe this procedure briefly.

\clearpage
\noindent254\hfill\textsc{Posthumous Papers.}\hfill\mbox{}\par\medskip
\begin{center}[4.]\\[5pt]On the Adjustment of Angles in a Quadrilateral.\end{center}
Let the 4 points be $a$, $b$, $c$, $d$;
\[
\begin{array}{rlllll}
A&\text{twice}&\text{the area}&\text{of}&\text{triangle}&bcd\\
{[}B&\text{»}&\text{»}&\text{»}&\text{»}&cda\\
C&\text{»}&\text{»}&\text{»}&\text{»}&dab\\
D&\text{»}&\text{»}&\text{»}&\text{»}&abc].
\end{array}
\]
Let the angle $bcd$ be denoted by $Ac$, and similarly for the others.

Set
\[
\begin{aligned}
\log\tfrac{\sin Bc.\sin Cd.\sin Db}{\sin Bd.\sin Cb.\sin Dc}&=\alpha\\[4pt]
\log\tfrac{\sin Cd.\sin Da.\sin Ac}{\sin Ca.\sin Dc.\sin Ad}&=\beta\\[4pt]
\log\tfrac{\sin Da.\sin Ab.\sin Bd}{\sin Db.\sin Ad.\sin Ba}&=\gamma\\[4pt]
\llap{\raisebox{-.5ex}{\text{\tiny.}}\hspace{3.5cm}}\log\tfrac{\sin Ab.\sin Bc.\sin Ca}{\sin Ac.\sin Ba.\sin Cb}&=\delta.
\end{aligned}
\]
One then has [if the angle sums in the triangles have already been adjusted:]
\[
\frac\alpha A=\frac\beta B=\frac\gamma C=\frac\delta D=\mu,
\]
\noindent[and approximately, according to Art. 1, if one sets the direction corrections $C^{01}$ and $C^{10}$, etc., now denoted by $\partial ab$ and $\partial ba$, etc., equal to one another, and at the same time writes $A$ for $-T^0$, $B$ for $T'$, $C$ for $-T''$ and $D$ for $T'''$,]
\[
M\mu=\frac{ab^2}{CD}.\partial ab-\frac{ac^2}{BD}.\partial ac+\frac{ad^2}{BC}.\partial ad+\frac{bc^2}{AD}.\partial bc-\frac{bd^2}{AC}.\partial bd+\frac{cd^2}{AB}.\partial cd;
\]
\[
M=\frac{206265}{k},\qquad k=\text{modulus of Briggsian logarithms}
\]
\noindent\hspace*{.7cm}$\log M=5{,}676\,6408$.
\begin{center}Example.\end{center}
\begin{center}
\begin{tabular}{rcccc}
Quadrilateral:&Deister,&Lichtenberg,&Garssen,&Falkenberg.\\
&$d$&$c$&$b$&$a$
\end{tabular}
\end{center}
[The adjustment of the angle sums of the 4 triangles of the quadrilateral in the plane had given the following values.]

\clearpage
\noindent\mbox{}\hfill\textsc{Adjustment of Simple Figures.}\hfill255\par\medskip
\[
\setlength{\arraycolsep}{2pt}
\begin{array}{l|rrr|l|rrr|l|rrr|l|rrr}
[Ab&47^\circ&18'&46''{,}567&[Ba&34^\circ&33'&59''{,}066&[Ca&57^\circ&33'&17''{,}328&[Da&22^\circ&59'&18''{,}262\\
Ac&66&1&16{,}315&Bc&55&34&13{,}347&Cb&99&14&52{,}202&Db&146&33&38{,}770\\
Ad]&66&39&57{,}118&Bd]&89&51&47{,}587&Cd]&23&11&50{,}470&Dc]&10&27&2{,}968\\ \hline
&180&0&0{,}000&&180&0&0{,}000&&180&0&0{,}000&&180&0&0{,}000
\end{array}
\]
[The approximate values of the logarithms of the sides are:
\[
\begin{array}{l@{\;}r@{\qquad}l@{\;}r}
ab\ .\ .\ .&4{,}44961&bc\ .\ .\ .&4{,}78266\\
ac\ .\ .\ .&4{,}93218&bd\ .\ .\ .&4{,}78052\\
ad\ .\ .\ .&4{,}84854&cd\ .\ .\ .&4{,}68605.
\end{array}
\]
This gives:]
\[
\begin{array}{l@{\;}r@{\qquad}l@{\;}r@{\qquad}l@{\;}r}
\log A=&9{,}42951&\sin Cd\ .\ .\ .&9{,}595\,3854&\sin Ca\ .\ .\ .&9{,}926\,2936\\
\log B=&9{,}53459&\sin Da\ .\ .\ .&9{,}591\,6709&\sin Dc\ .\ .\ .&9{,}258\,6170\\
\log C=&9{,}22445&\sin Ac\ .\ .\ .&9{,}960\,8017&\sin Ad\ .\ .\ .&9{,}962\,9423\\ \cline{4-4}\cline{6-6}
\log D=&8{,}97346&&9{,}147\,8580&&9{,}147\,8529
\end{array}
\]
\noindent\makebox[\linewidth][c]{\hspace{.27\linewidth}$[\beta=0{,}000\,0051]$}\par\medskip
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{l@{}r|@{\quad}l@{}r@{\quad}l@{}r@{\quad}l@{}r}
[\beta.\ .\ .\ .\ .\ &4{,}70757&[ab^2\ .\ .\ .\ &8{,}89922&[ac^2\ .\ .\ .\ .\ &\rlap{\raisebox{1.5ex}{\text{\tiny.}}}9{,}86436&[ad^2\ .\ .\ .\ .\ &9{,}69708\\
B\ .\ .\ .\ .\ &\underline{9{,}53459}&CD\ .\ .\ .\ &8{,}19791&BD\ .\ .\ .\ &8{,}50805&BC\ .\ .\ .\ .\ &8{,}75904\\ \cline{4-4}\cline{6-6}\cline{8-8}
\mu\ .\ .\ .\ .\ &5{,}17298&&0{,}70131&&1{,}35631&&0{,}93804\\[5pt]
M\ .\ .\ .\ .\ &\underline{5{,}67664}&bc^2.\ .\ .\ .\ &9{,}56532&bd^2\ .\ .\ .\ .\ &9{,}56104&cd^2\ .\ .\ .\ .\ &9{,}37210\\ 
M\mu.\ .\ ]&0{,}84962&AD\ .\ .\ ]&8{,}40297&AC\ .\ .\ ]&8{,}65396&AB\ .\ .\ .\ ]&8{,}96410\\ \cline{4-4}\cline{6-6}\cline{8-8}
&&&1{,}16235&&0{,}90708&&0{,}40800
\end{array}
\]
\[
\begin{aligned}
7''{,}073={}&5{,}027\partial ab-22{,}715\partial ac+8{,}670\partial ad+14{,}533\partial bc\\
&\hspace{5.5cm}-8{,}074\partial bd+2{,}559\partial cd.
\end{aligned}
\]
[From this one obtains the corrections
\[
\partial ab=5{,}027\varkappa,\qquad\partial ac=-22{,}715\varkappa,\quad\text{etc.,}
\]
\noindent where
\[
899{,}35\varkappa=7{,}073,
\]
\noindent hence
\[
\log\varkappa=7{,}89567-10
\]
\noindent holds.]

\clearpage
\noindent256\hfill\textsc{Posthumous Papers.}\hfill\mbox{}\par\medskip
\[
\begin{array}{r@{\;}c@{\;}r}
\partial ab&=&+0''{,}0395\\
\partial ac&=&-0{,}1786\\
\partial ad&=&+0{,}0682.\\
\partial bc&=&+0{,}1143\\
\partial bd&=&-0{,}0635\\
\partial cd&=&+0{,}0201.
\end{array}
\]
[The angle corrections are therefore
\[
\begin{aligned}
\partial Ab&=-\partial bc+\partial bd=-0''{,}178\\
\partial Ac&=-\partial cd+\partial bc=+0{,}094\\
\partial Ad&=-\partial bd+\partial cd=+0{,}084
\end{aligned}
\]
\begin{center}etc.\end{center}
Taking the given value of the side $cd$ (Lichtenberg---Deister) as the starting value for computing the sides, one thus obtains the following table:]
\begin{center}
\GaussNewcommand{\arraystretch}{1.08}
\begin{tabular}{|l|r@{\quad}r@{\quad}r|r|r|}
\hline
\multicolumn{1}{|c|}{[ Station}&\multicolumn{3}{c|}{Angles}&\multicolumn{1}{c|}{$\log\sin$}&\begin{tabular}{c}Log. of\\the sides\end{tabular} ]\\ \hline\hline
Garssen&$47^\circ$&$18'$&$46''{,}389$&$9{,}866\,3270$&$4{,}686\,0451$\\
Lichtenberg&66&1&$16{,}409$&$9{,}960\,8018$&$4{,}780\,5199$\\
Deister&66&39&$57{,}202$&$9{,}962\,9424$&$4{,}782\,6605$\\[9pt]
Falkenberg&34&33&$59{,}313$&$9{,}753\,8603$&$4{,}686\,0451$\\
Lichtenberg&55&34&$13{,}148$&$9{,}916\,3595$&$4{,}848\,5443$\\
Deister&89&51&$47{,}539$&$9{,}999\,9988$&$4{,}932\,1836$\\[9pt]
Falkenberg&57&33&$17{,}357$&$9{,}926\,2937$&$4{,}780\,5199$\\
Garssen&99&14&$52{,}305$&$9{,}994\,3182$&$4{,}848\,5444$\\
Deister&23&11&$50{,}338$&$9{,}595\,3848$&$4{,}449\,6110$\\[9pt]
Falkenberg&22&59&$18{,}044$&$9{,}591\,6698$&$4{,}782\,6605$\\
Garssen&146&33&$38{,}695$&$9{,}741\,1930$&$4{,}932\,1837$\\
Lichtenberg&10&27&$3{,}261$&$9{,}258\,6204$&$4{,}449\,6111$\\[5pt]
\end{tabular}
\end{center}

\clearpage
\noindent\mbox{}\hfill\textsc{Adjustment of Simple Figures.}\hfill257\rlap{\hspace{.4em}\raisebox{1.3ex}{\tiny.}}\par\medskip
\begin{center}[5.]\hspace{.5em}.\\[5pt]Quadrilateral between 4 Points 1. 2. 3. 4.\end{center}
The condition equation is formed as follows. Let the product of the perpendiculars to side $12$ from points $3$ and $4$ be $p'p'$, etc. Then, denoting the direction of side $12$ by $a$ [its correction by $\mathrm da=\mathrm d12$], setting $p'p'=A$, and proceeding similarly for the others, one has:
\[
0=\frac{\mathrm da}A+\frac{\mathrm db}B+\cdots
\]
\noindent[or]
\[
\begin{aligned}
0={}&\mathrm d12-\tfrac{\sin142\sin321}{\sin314\sin132}\,\mathrm d13+\tfrac{\sin213\sin421}{\sin314\sin142}\,\mathrm d14\\
&+\tfrac{\sin213\sin421}{\sin324\sin132}\,\mathrm d23-\tfrac{\sin214\sin321}{\sin324\sin142}\,\mathrm d24
+\left\{\begin{array}{cl}
&\tfrac{\sin214\sin321}{\sin143\sin432}\,\mathrm d34\\[5pt]
\text{or}&\tfrac{\sin213\sin421}{\sin431\sin243}\,\mathrm d34.
\end{array}\right.
\end{aligned}
\]
\bigskip
\begin{center}[6.]\\[5pt][Adjustment of a Polygon.]\end{center}
If a number $n$ of triangles close around a single point and
\[
\begin{array}{rlllllll}
A&\text{is the correction}&\text{of the sum}&\text{of the angles}&a,a',a''&\text{in the}&\text{first}&\text{triangle}\\
B&\text{»}&\text{»}&\text{»}&b,b',b''&\text{»}&\text{second}&\text{»}\\
C&\text{»}&\text{»}&\text{»}&c,c',c''&\text{»}&\text{third}&\text{»}
\end{array}
\]
\begin{center}etc.,\end{center}
and $S$ is the correction of the sum of the angles $a+b+c+\text{etc.}$ [that lie around the point], one corrects
\[
\begin{array}{r@{\quad}l@{\;}l}
a&\text{by}&\tfrac{n-1}{3n}A-\tfrac1{3n}B-\tfrac1{3n}C-\cdots+\tfrac1nS\\[6pt]
\left.\begin{array}{r}a'\\a''\end{array}\right\}&\text{each by}&\tfrac{2n+1}{6n}A+\tfrac1{6n}B+\tfrac1{6n}C+\cdots-\tfrac1{2n}S
\end{array}
\]
\begin{center}etc.\end{center}
[It is assumed here that one takes into account only the angle equations, and not
\vfill\noindent{\small IX.}\hfill33

\clearpage
\noindent258\hfill\textsc{Posthumous Papers.}\hfill\mbox{}\par\medskip
\noindent the side equation, and that all angle observations have the same weight, 1.]

This rule can also be formulated as follows.

1) First correct each angle in the first triangle by $\frac13A$, in the second by $\frac13B$, etc.

2) Then correct again those that lie around the single point, so that they close.

3) Then also apply half of this second correction, with the opposite sign, to each of the remaining angles.

The mean error still to be expected [for each $a$, $b$, $c$, $\ldots$ is equal to]
\[
m\sqrt{\frac{2n-2}{3n}}
\]
\noindent[and for each $a'$, $b'$, $a''$, $b''$, $\ldots$ it is equal to]
\[
m\sqrt{\frac{4n-1}{6n}}.
\]
[$m$ is the mean error of unit weight.]
\bigskip
\begin{center}[7.]\\[5pt]Weight of Height Determinations.\end{center}
An initial point $P$ is connected to a series of other [points] $p$, $p'$, $p''$, $p'''$, $\ldots$ $p^{(n)}$, and so on, in such a way that the height differences $Pp$, $Pp'$, $pp'$, $pp''$, $p'p''$, $p'p'''$, $p''p'''$, $p''p^{\mathrm{IV}}$, and so on, that is, the differences between each height and the heights of the two preceding and the two following points, have been observed with equal reliability. Then the weight of the determination of the height difference between $P$ and $p^{(n)}$ by the method of least squares is
\[
\setlength{\arraycolsep}{7pt}
\begin{array}{r@{\;}cccccccccc}
n=&0&1&2&3&4&5&6&7&8&9\\[4pt]
\text{Weight:}&\frac11&\frac32&\frac88&\frac{21}{24}&\frac{55}{75}&\frac{144}{224}&\frac{377}{663}&\frac{987}{1932}&\frac{2584}{5576}&\frac{6765}{15950}.
\end{array}
\]
The numerators are the coefficients of the series obtained by expanding the fraction
\[
\frac1{1-3x+xx}
\]

\clearpage
\noindent\mbox{}\hfill\textsc{Adjustment of Simple Figures.}\hfill259\par\medskip
\noindent and are therefore given by the formula
\[
\tfrac15(3r^{n+1}-2r^n-2r^{-n}+3r^{-n-1})
\]
\noindent where the following relations hold:
\[
\begin{gathered}
2r=3+\sqrt5\quad\text{or}\quad r=2{,}618\,0340\\
\log r=0{,}417\,9752
\end{gathered}
\]
\noindent Likewise, the denominators arise from expanding the fraction
\[
\tfrac{(1-x)^2}{(1+x)(1-3x+xx)^2}
\]
\noindent and are therefore represented by the formula
\[
\tfrac1{25}\{(3n+7)r^{n+1}-(2n+2)r^n-(2n+2)r^{-n}+(3n+7)r^{-n-1}+(-1)^n8\}.
\]
The limiting expression for the weight becomes
\[
\frac{25}{5n+5+4\sqrt5}.
\]
\begin{center}\rule{3cm}{.4pt}\end{center}
\bigskip
\begin{center}\textsc{Remarks.}\end{center}
\begingroup\footnotesize
Note [1] and most of [2], as well as note [7], are in the same notebook. [6] belongs to another notebook. The final result of [2] is on the last page of \textsc{Gauss}'s copy of \textsc{Carnot}'s Geometrie der Stellung, übersetzt von \textsc{Schumacher}. Erster Theil, 1810.

If in a quadrilateral the side equation is transformed with the aid of 3 angle equations, as indicated under [3] in the letter to \textsc{Gerling} of 19 January 1840, it is easy to show (cf. II, p. 253) that the corrections resulting from the adjustment of the quadrilateral are made up of the corrections required to adjust the 3 angle equations alone and those required to adjust the transformed side equation alone. For if one forms the expressions for the correlates from the angle equations and the transformed side equation and uses these expressions to form the normal equations, the normal equations corresponding to the angle equations are \textls[100]{not} coupled with the normal equation arising from the transformed side equation. This presupposes that the factors by which the angle equations were multiplied before being added to the original side equation are chosen so that the sum of the squares of the coefficients in the resulting side equation is a minimum. The constant terms of the angle equations used to transform the side equation need not have been reduced to zero by adjustment beforehand. But if this has been
\par\endgroup
\vfill\noindent\hfill33\textsuperscript{$\ast$}\hspace*{2cm}

\clearpage
\noindent260\hfill\textsc{Remarks.\quad Adjustment of Simple Figures.}\hfill\mbox{}\par\medskip
\begingroup\footnotesize
\noindent done, the constant term of the side equation must of course be computed with the values yielded by the adjustment of the angle equations.

The note under [4] is taken from a calculation notebook belonging to the Hanover arc measurement. The side equations in the form given were set up there in an adjustment of the triangles from the years 1821 to 1823 as far as the side Hamburg-Timpenberg. The triangle angle sums are adjusted first, followed by the adjustment of the abbreviated condition equations arising from the side ratios. The triangle angle sums are unchanged by this adjustment. The end of the letter given under [3], addressed to \textsc{Gerling} on 19 January 1840, presumably refers to this procedure. For numerical calculations one obtains this side equation just as conveniently by forming the coefficients of its corrections in the usual way, either by means of logarithmic differences or by means of the cotangents of the corresponding angles, and then setting the correction of the direction $hi$ equal to the correction of the direction $ih$.

The first formula of Art. [5] is in the same calculation notebook as [4], while the second formula is entered on the front endpaper of a table of logarithms. If the product of the perpendiculars from points $3$ and $4$ to side $12$ is denoted by $P_{12}$, the product of the perpendiculars from $2$ and $4$ to $13$ by $P_{13}$, etc., and if $\mathrm d12$, $\mathrm d13$, etc., denote the changes in direction of $12$, $13$, etc., then, when the quadrilateral is adjusted, the side equation according to Art. [4] reads in approximate form:
\[
\frac{\mathrm d12}{P_{12}}-\frac{\mathrm d13}{P_{13}}+\frac{\mathrm d14}{P_{14}}+\frac{\mathrm d23}{P_{23}}-\frac{\mathrm d24}{P_{24}}+\frac{\mathrm d34}{P_{34}}=0.
\]
The second formula of Art. [5] follows at once. In the original, the term with $\mathrm d14$ in that formula has the minus sign, while the remaining terms are all positive. However, \textsc{Gauss} has added to this formula: “Subject to the signs.”

The following should also be noted about note [7]. If
\[
\llap{\raisebox{1ex}{\text{\tiny.}}\hspace{4cm}}-N_{i-1}+3N_i-N_{i+1}=0,
\]
\noindent where $N_0=0$ and $N_1=1$, the reciprocal of the weight of the height difference is obtained by the formula
\[
\frac{(5n+17)N_{n+1}-8N_n+(-1)^n8}{25N_{n+1}}
\]
\noindent from which, since $\displaystyle\lim_{n=\infty}\frac{N_n}{N_{n+1}}=\frac{3-\sqrt5}{2}$, the limiting expression
\[
\frac{5n+5+4\sqrt5}{25}
\]
\noindent follows.\hfill\textsc{Krüger.}\par
\endgroup
\vspace{1.6cm}
\begin{center}\rule{4cm}{.4pt}\end{center}

\clearpage
\null\vspace*{\stretch{4}}
\begin{center}{\LARGE STATION ADJUSTMENTS.}\end{center}
\vspace*{\stretch{6}}
\endgroup

\par\clearpage
\null\thispagestyle{empty}

\par\clearpage
\thispagestyle{empty}
\vspace*{2.8\baselineskip}
{\centering\Large\bfseries POSTHUMOUS PAPERS AND CORRESPONDENCE.\par}
\vspace{3.3\baselineskip}
{\centering
[1.]\par\smallskip
[Station adjustment for] Zeven from all measurements\\
taken in 1824 and 1825 (except those of 4 and 5 August).\par\smallskip
[Assumed values for the azimuths.]\par}
\[
\begin{array}{@{}r|l|r@{\;}r@{\;}r@{}l@{}}
 1&\text{Steinberg}&1^\circ&17'&45''{,}262&+a\\
 &\text{Brüttendorf, Ctr.}&17&21&48{,}275&\\
 2&\text{\hbox to 8.5em{\quad—\hfil Mark}}&17&21&58{,}264&+f\\
 &\text{Bremen, Ctr.}&53&26&10{,}871&\\
 3&\text{\hbox to 8.5em{\quad—\hfil Heliotrope}}&53&26&13{,}375&+b\\
 4&\text{Brillit}&124&13&47{,}128&+c\\
 5&\text{Selsingen}&152&47&56{,}646&+d\\
 6&\text{Litberg}&246&0&49{,}110&+e\\
 7&\text{Wilsede}&288&22&42{,}653&+f
\end{array}
\]
{\small
\[
\begin{array}{@{}c@{\quad}r@{\;}c@{\;}r@{\;}c@{\;}r@{\quad}r@{\;}r@{\;}r@{}}
 \Bigl[\,\substack{\text{Observed}\\\text{Angles}}&
 \multicolumn{5}{c}{\text{Number of repetitions}}&
 \multicolumn{3}{c@{}}{\text{Observed values}\,\Bigr]}\\[-2pt]
 &&&\multicolumn{3}{c}{\text{Circle}}&&&\\[-3pt]
 &&&\mathit{l.}&&\mathit{r.}&&&\\
 1.3&57&=&35&+&22&52^\circ&8'&27''{,}798\\
 1.4&68&&40&&28&122&56&1{,}603\\
 1.5&9&&2&&7&151&30&11{,}417\\
 3.4&132&&70&&62&70&47&33{,}506\\
 3.5&16&&2&&14&99&21&44{,}047.\\
 4.5&12&&\ast&&12&28&34&8{,}541\\
 4.7&48&&30&&18&164&8&54{,}719\\
 6.7&45&&15&&30&42&21&53{,}578\\
 6.1&53&&29&&24&115&16&56{,}075
\end{array}
\]
}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 264}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
{\small
\[
\begin{array}{@{}c@{\quad}r@{\;}c@{\;}r@{\;}c@{\;}r@{\quad}r@{\;}r@{\;}r@{}}
 \Bigl[\,\substack{\text{Observed}\\\text{Angles}}&
 \multicolumn{5}{c}{\text{Number of repetitions}}&
 \multicolumn{3}{c@{}}{\text{Observed values}\,\Bigr]}\\[-2pt]
 &&&\multicolumn{3}{c}{\text{Circle}}&&&\\[-3pt]
 &&&\mathit{l.}&&\mathit{r.}&&&\\
 6.3&2&=&2&+&\ast&167^\circ&25'&25''{,}500\\
 7.1&27&&5&&22&72&55&1{,}408\\
 7.2&20&&10&&10&88&59&15{,}611\\
 7.3&3\mathord{\cdot}&&3&&\ast&125&3&29{,}167\\
 3.4+3.1&\frac12&&\mathord{\raisebox{.4ex}{.}}\ast&&\frac12&18&39&5{,}500.
\end{array}
\]
}

{\centering [The expressions for the errors in the observed values are then:]\par}
\[
\begin{array}{@{}r@{\;}l@{}}
 +0''{,}315&-a+b\\
 +0{,}263&-a+c\\
 -0{,}033&-a+d\\
 +0{,}247&-b+c\\
 -0{,}776&-b+d\\
 +0{,}977&-c+d\\
 +0{,}806&-c+f\\
 -0{,}035&-e+f\\
 +0{,}077&+a-e\\
 -1{,}235&+b-e\\
 +1{,}201&+a-f\\
 \makebox[2.4em][c]{\(\ast\)}&\quad\ast\\
 +1{,}555&+b-f\\
 +0{,}140&+a-2b+c.
\end{array}
\]

[If these expressions are assigned the numbers of repetitions for the corresponding angles as weights, the following normal equations result:]
\[
\begin{array}{@{}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}c@{\;}c@{}}
 [0=\phantom{]}&+1{,}036&+214{,}5a&-58b&-67{,}5c&-9d&-53e&-27f\\
 0=\phantom{]}&-0{,}178&-58a&+212b&-133c&-16d&-2e&-3f\\
 0=\phantom{]}&+0{,}146&-67{,}5a&-133b&+260{,}5c&-12d&\ast&-48f\\
 0=\phantom{]}&-0{,}989&-9a&-16b&-12c&+37d&\ast&\ast\\
 0=\phantom{]}&-0{,}036&-53a&-2b&\ast&\ast&+100e&-45f\\
 0=]&+0{,}021&-27a&-3b&-48c&\ast&-45e&+123f.
\end{array}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{STATION ADJUSTMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 265}\par\medskip

[To solve them, we have the following table, in which the values of the constants and unknowns are given in units of the 3rd decimal place of an arcsecond.]
\[
\begin{array}{c|c|c|c|c|c}
 d=+27&a=-4&b=+2&e=-2&f=-2&e=-1\\
 \hline
 +793&-65&-181&-75&-21&+32\\
 -610&-378&+46&+50&+56&+58\\
 -178&+92&-174&-174&-78&-78\\
 +10&+46&+14&+14&+14&+14\\
 -36&+176&+172&-28&+62&-38\\
 +21&+129&+123&+213&-33&+12.
\end{array}
\]
\[
\begin{array}{r|r}
 a&-4\\
 b&+2\\
 c&0\\
 d&+27\\
 e&-3\\
 f&-2.
\end{array}
\]

\medskip
{\centering
[2.]\par\smallskip
[Station adjustment for] Brillit.\par\smallskip
[Assumed values for the azimuths.]\par}
\[
\begin{array}{@{}r|r@{\;}r@{\;}r@{}l@{\quad}l@{}}
 1&19^\circ&41'&57''{,}982&+a&\text{Bremen, Heliotrope}\\
 2&49&19&52{,}539&+b&\text{Garlste}\\
 3&124&0&37{,}967&+c&\text{Bremerlehe, Heliotrope}\\
 4&304&13&51{,}679&+d&\text{Zeven, Heliotrope.}
\end{array}
\]
{\centering[Table of observations.]\par}
{\small
\[
\begin{array}{c|c|rr|rr}
 \Bigl[\,\substack{\text{Measured}\\\text{Angles}}&
 \substack{\text{Number of}\\\text{repetitions}}\,\Bigr]&
 \multicolumn{2}{c|}{\substack{\text{[Circle]}\\\mathit{l.}\qquad\mathit{r.}}}&
 \text{dir.}&\text{suppl.}\\
 \hline
 1.2&42&22&20&21&21\\
 2.3&48&24&24&24&24\\
 4.1&44&23&21&23&21\\
 4.2&40&20&20&20&20\\
 4.3&24&7&17&13&11.
\end{array}
\]
}
\noindent{\small IX.}\hfill{\small 34}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 266}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

Taking into account the constant correction to the angles \(=x'\), the table is as follows:
\[
\begin{array}{@{}c@{\quad}c@{\quad}r@{\;}r@{\;}r@{}r@{}l@{}}
 \bigl[\,\text{Angles}&\text{Repetition count}&
 \multicolumn{4}{c@{}}{\text{Observed value}\,\bigr]}&\\
 1.2&21&29^\circ&37'&53''{,}381&+x'&\\
 &21&&&55{,}845&-x'&\\
 2.3&24&74&40&44{,}844&+x'&\\
 &24&&&46{,}021&-x'&\\
 4.1&21&75&28&5{,}631&+x'&\\
 &20&&&7{,}050&-x'&\\
 &3&&&6{,}333&+\frac13x'&\text{[*)]}\\
 4.2&15&105&6&0{,}317&+x'&\\
 &15&&&1{,}533&-x'&\\
 &10&&&0{,}450&\ast&\text{[**)]}\\
 4.3&13&179&46&45{,}962&+x'&\\
 &11&&&46{,}522&-x'.&
\end{array}
\]

[If] \(x'=+0''{,}723+x\) [is set, the expressions for the observational errors in the angles are:]
\[
\begin{array}{@{}r@{\;}l@{\;}r@{}}
 +0''{,}453&-a+b&-x\\
 -0{,}565&-a+b&+x\\
 -0{,}139&-b+c&-x\\
 +0{,}130&-b+c&+x\\
 -0{,}051&+a-d&-x\\
 -0{,}024&+a-d&+x\\
 -0{,}271&+a-d&-\frac13x\\
 -0{,}180&+b-d&-x\\
 +0{,}050&+b-d&+x\\
 +0{,}410&+b-d&\ast\\
 -0{,}397&+c-d&-x\\
 +0{,}489&+c-d&+x,
\end{array}
\]
\noindent [from which, if the corresponding numbers of repetitions are taken

\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize
\noindent\hspace*{\parindent}[*) The following is added to this measurement in the observation book:] »1. and 3. [repetition] direct, 2. supplement.«\par
\noindent\hspace*{\parindent}[**) The observation book notes for this measurement:] »alternating dir. and suppl.; 1. 3. 5. 7. 9. direct, 2. 4. 6. 8. 10. supplement.«\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{STATION ADJUSTMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 267}\par\medskip

\noindent as weights, the following normal equations result:]
\[
\begin{array}{@{}r@{\;}r@{\;}r@{\;}c@{\;}c@{\;}c@{\;}c@{}}
 [0=\phantom{]}&-0{,}070&+185\frac13x&-2a&\ast&-2c&+4d\\
 0=\phantom{]}&-0{,}012&-2x&+86a&-42b&\ast&-44d\\
 0=\phantom{]}&+0{,}014&\ast&-42a&+130b&-48c&-40d\\
 0=\phantom{]}&+0{,}002&-2x&\ast&-48b&+72c&-24d\\
 0=]&-0{,}004&+4x&-44a&-40b&-24c&+108d.
\end{array}
\]

[Their solution does not affect the third decimal place of an arcsecond in the assumed values; hence these are also the adjusted values.]

Sum of the [products of the corresponding repetition counts and the] squares [of the errors]: \(19{,}052630.\)
\[
\begin{array}{@{}r@{\quad}r@{\;=\;}l@{}}
 \text{[Mean square error:]}&
 \frac18\,.\,19{,}052630&2{,}381579.\\
 \text{[Mean error of unit weight:]}&
 \surd 2{,}381579&\pm1''{,}543236.
\end{array}
\]

[After the adjustment, we have the] weight of \(x'=+0''{,}723+x\) equal to \(185{,}1624\); [hence]
\[
\begin{array}{@{}l@{\;}l@{\;=\;}l@{}}
 \text{E.\ m.}&\left[=\frac{1{,}543}{\surd 185{,}16}\right]&\pm0''{,}113\\
 \text{E.\ pr.}&[=\pm0{,}113\,.\,0{,}674\ldots]&\pm0{,}076.
\end{array}
\]

For the new measurements at Zeven we have
\[
\begin{gathered}
 \GaussRightBrace{\begin{array}{@{}l@{\;}r@{\;}c@{\;}l@{\;}r@{}}
 \text{Bremen—Brillit}&25&\text{[Rep.]}&\text{direct}&70^\circ\,47'\,32''{,}810\\
 &25&\text{»}&\text{Supplement}&34{,}510
 \end{array}}\;50\text{ [Rep.]}\,.\,.\;70^\circ\,47'\,33''{,}660\\[3pt]
 x=0''{,}850.
\end{gathered}
\]

\medskip
{\centering
[3.]\par\smallskip
Wilsede\par\smallskip
from all measurements taken in 1822 and 1824.\par\smallskip
[Assumed values.]\par}
\[
\begin{array}{@{}r|l|r@{\;}r@{\;}r@{}l@{}}
 1&\text{Falkenberg}&7^\circ&51'&9''{,}430&+a\\
 2&\text{Elmhorst}&46&31&36{,}382&+b\\
 3&\text{Steinberg}&67&11&27{,}430&+c\\
 4&\text{Bottel}&72&0&39{,}776&+d\\
 5&\text{Bullerberg}&89&5&3{,}816&+e
\end{array}
\]
\noindent\hfill{\small 34\textsuperscript{*}}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 268}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

\[
\begin{array}{@{}r|l|r@{\;}r@{\;}r@{}l@{}}
 6&\text{Brüttendorf}&103^\circ&40'&9''{,}194&+f\\
 7&\text{Zeven}&108&22&39{,}286&+g\\
 8&\text{Litberg}&138&28&9{,}283&+h\\
 9&\text{Hamburg}&183&29&1{,}167&+i\\
 10&\text{Syk}&204&28&34{,}438&+k\\
 11&\text{Hohenhorn}&219&29&33{,}893&+l\\
 12&\text{Lüneburg}&253&20&5{,}387&+m\\
 13&\text{Nindorf}&275&29&13{,}209&+n\\
 14&\text{Timpenberg}&283&5&9{,}299&+o\\
 15&\text{Wulfsode}&298&29&57{,}926&+p\\
 16&\text{Breithorn}&330&3&15{,}798&+q\\
 17&\text{Hauselberg}&334&25&35{,}152&+r.
\end{array}
\]

\[
\begin{array}{@{}c|c|r@{\;}r@{\;}r|l@{}}
 \Bigl[\,\substack{\text{Observed}\\\text{Angles}}&
 \text{Weights}&\multicolumn{3}{c|}{\text{Observed values}}&
 \multicolumn{1}{c@{}}{\text{Error expressions}\,\Bigr]}\\
 \hline
 1.5&7&81^\circ&13'&53''{,}429&+0''{,}957-a+e\\
 1.6&20&95&49&0{,}287&-0{,}523-a+f\\
 2.3&40&20&39&50{,}369&+0{,}679-b+c\\
 2.6&8&57&8&33{,}469&-0{,}657-b+f\\
 2.7&29&61&51&3{,}103&\mathord{\raisebox{.55ex}{.}}-0{,}199-b+g\\
 2.8&68&91&56&33{,}140&-0{,}239-b+h\\
 2.9&3&136&57&24{,}167&+0{,}618-b+i\\
 3.6&10&36&28&41{,}225&+0{,}539-c+f\\
 3.7&11&41&11&10{,}773&+1{,}083-c+g\\
 3.8&11&71&16&42{,}455&-0{,}602-c+h\\
 3.9&12&116&17&32{,}417&+1{,}320-c+i\\
 4.5&15&17&4&23{,}800&+0{,}240-d+e\\
 4.6&20&31&39&29{,}687&-0{,}269-d+f\\
 4.7&5&36&21&59{,}300&+0{,}210-d+g\\
 5.6&20&14&35&4{,}863&+0{,}515-e+f\\
 6.7&18&4&42&30{,}458&-0{,}366-f+g\\
 6.8&50&34&48&0{,}125&-0{,}036-f+h\\
 7.8&41&30&5&30{,}067&-0{,}070-g+h\\
 8.9&30&45&0&52{,}592&-0{,}708-h+i
\end{array}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{STATION ADJUSTMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 269}\par\medskip

\[
\begin{array}{@{}c|c|r@{\;}r@{\;}r|l@{}}
 \Bigl[\,\substack{\text{Observed}\\\text{Angles}}&
 \text{Weights}&\multicolumn{3}{c|}{\text{Observed values}}&
 \multicolumn{1}{c@{}}{\text{Error expressions}\,\Bigr]}\\
 \hline
 8.12&10&114^\circ&51'&56''{,}275&-0''{,}171-h+m\\
 9.10&30&\mathord{\raisebox{.55ex}{.}}20&59&33{,}575&-0{,}304-i+k\\
 9.11&50&36&0&32{,}745&-0{,}019-i+l\\
 9.12&58&69&51&3{,}840&+0{,}380-i+m\\
 9.17&20&150&56&34{,}762&-0{,}777-i+r\\
 10.11&20&15&0&59{,}912&-0{,}457-k+l\\
 11.17&21&114&56&1{,}738&-0{,}479-l+r\\
 12.13&30&22&9&7{,}983&-0{,}161-m+n\\
 12.14&15&29&45&3{,}917&-0{,}005-m+o\\
 12.15&2&45&9&52{,}875&-0{,}336-m+p\\
 12.17&27&81&5&29{,}213&+0{,}552-m+r\\
 12.1&20&114&31&3{,}413&+0{,}630-m+a\\
 12.4&12&178&40&34{,}521&-0{,}132-m+d\\
 13.14&4&7&35&56{,}812&-0{,}722-n+o\\
 13.16&20&54&34&2{,}687&-0{,}098-n+q\\
 14.15&72&15&24&48{,}837&-0{,}210-o+p\\
 14.16&52&46&58&6{,}423&+0{,}076-o+q\\
 14.17&21&51&20&25{,}464&+0{,}389-o+r\\
 15.16&54&31&33&17{,}733&+0{,}139-p+q\\
 15.17&52&35&55&37{,}356&-0{,}130-p+r\\
 15.1&38&69&21&11{,}941&-0{,}437-p+a\\
 16.17&10&4&22&18{,}400&+0{,}954-q+r\\
 17.1&55&33&25&34{,}273&+0{,}005-r+a\\
 (2.3)+(2.7)&\frac12&82&30&55{,}250&-1{,}298-2b+c+g\\[2pt]
 (2.7)+(6.7)&\frac12&66&33&34{,}000&-1{,}004-b-f+2g\\[2pt]
 (6.8)+9(7.8)&\frac{1}{10}&305&37&28{,}000&+2{,}062-f-9g+10h\\[2pt]
 (6.4)+3(6.8)&\frac14&72&44&27{,}500&+3{,}349+d-4f+3h.
\end{array}
\]

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 270}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

\noindent\hfil
\rotatebox{-90}{%
\begin{minipage}{.88\textheight}
[With the corresponding weights taken into account, the following normal equations correspond to the error expressions:]
\begin{center}
\resizebox{\linewidth}{!}{%
\(\begin{array}{@{}rr*{17}{@{\;}r}@{}}
 [0=\phantom{]}&+0{,}030&+140a&\ast&\ast&\ast&-7e&-20f&\ast&\ast&\ast&\ast&\ast&-20m&\ast&\ast&-38p&\ast&-55r\\
 0=\phantom{]}&+0{,}065&\ast&+150{,}5b&-41c&\ast&\ast&-7{,}5f&-31g&-68h&-3i&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}010&\ast&-41b&+84{,}5c&\ast&\ast&-10f&-10{,}5g&-11h&-12i&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}016.75&\ast&\ast&\ast&+52{,}25d&-15e&-21f&-5g&+0{,}75h&\ast&\ast&\ast&-12m&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}001&-7a&\ast&\ast&-15d&+42e&-20f&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}071.2&-20a&-7{,}5b&-10c&-21d&-20e&+150{,}6f&-18{,}1g&-54h&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}034.8&\ast&-31b&-10{,}5c&-5d&\ast&-18{,}1f&+114{,}6g&-50h&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}020.25&\ast&-68b&-11c&+0{,}75d&\ast&-54f&-50g&+222{,}25h&-30i&\ast&\ast&-10m&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&+0{,}024&\ast&-3b&-12c&\ast&\ast&\ast&\ast&-30h&+203i&-30k&-50l&-58m&\ast&\ast&\ast&\ast&-20r\\
 0=\phantom{]}&+0{,}020&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-30i&+50k&-20l&\ast&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}031&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-50i&-20k&+91l&\ast&\ast&\ast&\ast&\ast&-21r\\
 0=\phantom{]}&-0{,}013&-20a&\ast&\ast&-12d&\ast&\ast&\ast&-10h&-58i&\ast&\ast&+174m&-30n&-15o&-2p&\ast&-27r\\
 0=\phantom{]}&+0{,}018&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-30m&+54n&-4o&\ast&-20q&\ast\\
 0=\phantom{]}&+0{,}036&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-15m&-4n&+164o&-72p&-52q&-21r\\
 0=\phantom{]}&+0{,}068&-38a&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-2m&\ast&-72o&+218p&-54q&-52r\\
 0=\phantom{]}&-0{,}042&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-20n&-52o&-54p&+136q&-10r\\
 0=]&-0{,}021&-55a&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-20i&\ast&-21l&-27m&\ast&-21o&-52p&-10q&+206r.
\end{array}\)%
}
\end{center}
[Solving these normal equations does not affect the thousandths place of an arcsecond in the assumed azimuths.\\
Mean error of an angle measured once \(=\)] \(\pm2''{,}5106.\)
\end{minipage}%
}\hfil\par

\par\clearpage
\noindent\null\hfill{\small\textbf{STATION ADJUSTMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 271}\par\medskip

\vspace*{2.8\baselineskip}
{\centering
[4.]\par\medskip
\{Adjustment of the angles measured on the \textls[120]{Windberg}\\
{[}by Art.-Lieut. F. \textsc{Hartmann}].\par}
\[
\begin{array}{@{}r@{\enspace}l@{\;}r@{\;}r@{\;}r@{}l@{}}
 &\text{Target points}&\multicolumn{4}{c@{}}{\text{[Assumed values]}}\\
 1&\text{\hbox to 12em{Kirchhesepe\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&37^\circ&1'&38''{,}0&\\
 2&\text{\hbox to 12em{Kloster ter Apel\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&91&23&46{,}2&+a\\
 3&\text{\hbox to 12em{Onstwedde\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&119&22&52{,}6&+b\\
 4&\text{\hbox to 12em{Leer\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&174&5&30{,}3&+c\\
 5&\text{\hbox to 12em{Bassel\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&205&42&28{,}0&+d\\
 6&\text{\hbox to 12em{Molbergen\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&276&35&42{,}5&+e\\
 7&\text{\hbox to 12em{Queckenberg, Signal\hfil.\hfil.\hfil.\hfil.}}&339&44&55{,}9&+f.
\end{array}
\]
\[
\begin{array}{@{}c@{\quad}r@{\;}r@{\;}r@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\quad}r@{\;}r@{\;}r@{}}
 [\text{Angles}&\multicolumn{3}{c}{\text{Assumed values}}&&&&&&&&
 \multicolumn{3}{c@{}}{\text{Observation}] }\\
 1.2&54^\circ&22'&8''{,}2&+a&&&&&&=&54^\circ&22'&7''{,}575\\
 1.3&82&21&14{,}6&\ast&+b&&&&&=&82&21&13{,}925\\
 1.4&137&3&52{,}3&\ast&\ast&+c&&&&=&137&3&52{,}650\\
 1.5&168&40&50{,}0&\ast&\ast&\ast&+d&&&=&168&40&49{,}575\\
 6.1&120&25&55{,}5&\ast&\ast&\ast&\ast&-e&&=&120&25&55{,}400\\
 7.1&57&16&42{,}1&\ast&\ast&\ast&\ast&\ast&-f&=&57&16&41{,}900\\[5pt]
 2.3&27&59&6{,}4&-a&+b&&&&&=&27&59&6{,}237\\
 2.4&82&41&44{,}1&-a&\ast&+c&&&&=&82&41&45{,}100\\
 2.5&114&18&41{,}8&-a&\ast&\ast&+d&&&=&114&18&41{,}465\\
 2.6&185&11&56{,}3&-a&\ast&\ast&\ast&+e&&=&185&11&55{,}500\\
 7.2&111&38&50{,}3&+a&\ast&\ast&\ast&\ast&-f&=&111&38&51{,}240\\[5pt]
 3.4&54&42&37{,}7&\ast&-b&+c&&&&=&54&42&37{,}625\\
 3.5&86&19&35{,}4&\ast&-b&\ast&+d&&&=&86&19&36{,}900\\
 3.6&157&12&49{,}9&\ast&-b&\ast&\ast&+e&&=&157&12&50{,}350\\
 7.3&139&37&56{,}7&\ast&+b&\ast&\ast&\ast&-f&=&139&37&58{,}450
\end{array}
\]

\begingroup
\clearpage
\noindent272\hfill\textsc{Posthumous Papers.}\hfill\mbox{}\par\medskip
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{c@{\quad}rrr@{\quad}rrrrrr@{\;}c@{\;}rrr}
4\,.\,5&31^\circ&36'&57''{,}7&\ast&\ast&-c&+d&&&=&31^\circ&36'&56''{,}275\\
4\,.\,6&102&30&12{,}2&\ast&\ast&-c&\ast&+e&&=&102&30&13{,}050\\
4\,.\,7&165&39&25{,}6&\ast&\ast&-c&\ast&\ast&+f&=&165&39&26{,}450\\[7pt]
5\,.\,6&70&53&14{,}5&\ast&\ast&\ast&-d&+e&&=&70&53&14{,}900\\
5\,.\,7&134&2&27{,}9&\ast&\ast&\ast&-d&\ast&+f&=&134&2&29{,}475\\[7pt]
6\,.\,7&63&9&13{,}4&\ast&\ast&\ast&\ast&-e&+f&=&63&9&13{,}255.
\end{array}
\]
\begin{center}[Error expressions for the observed angles:]\end{center}
\[
\GaussNewcommand{\arraystretch}{1.15}
\begin{array}{rrrrrrr}
+0''{,}625&+a&&&&&\\
+0{,}675&\ast&+b&&&&\\
-0{,}350&\ast&\ast&+c&&&\\
+0{,}425&\ast&\ast&\ast&+d&&\\
+0{,}100&\ast&\ast&\ast&\ast&-e&\\
+0{,}200&\ast&\ast&\ast&\ast&\ast&-f\\[7pt]
+0{,}163&-a&+b&&&&\\
-1{,}000&-a&\ast&+c&&&\\
+0{,}335&-a&\ast&\ast&+d&&\\
\llap{\raisebox{-.6ex}{\text{\tiny.}}\hspace{1.3cm}}+0{,}800&-a&\ast&\ast&\ast&+e&\\
-0{,}940&+a&\ast&\ast&\ast&\ast&-f\\[7pt]
+0{,}075&\ast&-b&+c&&&\\
-1{,}500&\ast&-b&\ast&+d&&\\
-0{,}450&\ast&-b&\ast&\ast&+e&\\
-1{,}750&\ast&+b&\ast&\ast&\ast&-f\\[7pt]
+1{,}425&\ast&\ast&-c&+d&&\\
-0{,}850&\ast&\ast&-c&\ast&+e&\\
-0{,}850&\ast&\ast&-c&\ast&\ast&+f\\[7pt]
-0{,}400&\ast&\ast&\ast&-d&+e&\\
-1{,}575&\ast&\ast&\ast&-d&\ast&+f\\[7pt]
+0{,}145&\ast&\ast&\ast&\ast&-e&+f.
\end{array}
\]

\clearpage
\noindent\mbox{}\hfill\textsc{Station Adjustments.}\hfill273\par\medskip
\begin{center}Normal equations.\end{center}
\[
\begin{array}{r@{\;}c@{\;}rrrrrrr}
0&=&-0{,}613&+6a&-b&-c&-d&-e&-f\\
0\mathord{\cdot}&=&+0{,}963&-a&+6b&-c&-d&-e&-f\\
0&=&-1{,}000&-a&-b&+6c&-d&-e&-f\\
0&=&+2{,}660&-a&-b&-c&+6d&-e&-f\\
0&=&-1{,}145&-a&-b&-c&-d&+6e&-f\\
0&=&+0{,}210&-a&-b&-c&-d&-e&+6f
\end{array}
\]
[from which it follows, since $0=+1{,}075+a+b+c+d+e+f$ results:
\[
\begin{array}{r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r}
a&=&-0''{,}066&c&=&-0''{,}011&e&=&+0''{,}010\\
b&=&-0{,}291&d&=&-0{,}534&f&=&-0{,}183,
\end{array}
\]
and hence the mean angular error: $\pm0''{,}96$].

Remarks. The angles were measured with the old 8-inch \textsc{Reichenbach} theodolite, but I sighted with my own telescope of 40-fold magnification; each individual angle was repeated 20 times, with readings from one set of 5 to the next set of 5, the first 5 measured forward and the next 5 backward. The vernier circle was clamped and the telescope was set with the right hand (vernier circle clamp on the right). The movement of the arm with the check telescope was prevented entirely by tightening the screws that pass through the strap; the ball and nut of the micrometer screw on the clamp of the graduated circle were pressed together so firmly that at least no play remained; the ball and nut of the micrometer screw of the vernier circle were clamped not quite so firmly, but firmly enough. The vernier circle was clamped with great care, and only so tightly that the momentum from turning the entire instrument could not shift the vernier circle. The vertical thread and the optical axis were adjusted almost every day; the leveling remained virtually unchanged throughout, and the instrument was mounted very firmly.\}
\vfill
\noindent{\small IX.}\hfill35

\clearpage
\noindent\llap{\raisebox{.2ex}{\tiny.}}274\hfill\textsc{Posthumous Papers.}\hfill\mbox{}\par\medskip
\begin{center}
[5.]\\[3pt]
[Observations on] Breithorn [1822].\\[4pt]
Sept. 13. Afternoon.\\[4pt]
Z[enith-]D[istance] of the surface of the Hauselberg stone.
\end{center}
\noindent[Rep. readings on 4 verniers]
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&101^\circ&41'&22''.22''.22''.24''&=&101^\circ&41'&22''{,}50\\
20&102&17&22.23.20.22&=&102&17&21{,}75
\end{array}}\quad90^\circ\ 1'\ 47''{,}9625.
\]
\begin{center}Z.-D. of the surface of the Eschede stone[\textsuperscript{*})].\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&102&17&22.\ \text{etc.}&=&102&17&21{,}75\\
20&105&49&28.30.30.29&=&105&49&29{,}25
\end{array}}\quad90\ 10\ 36{,}375.
\]
\begin{center}
Theodolite. Circle on the left.\\[4pt]
Eschede, stone --- Hauselberg, stone.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&283&13&63.59.70.65&=&283&14&4{,}25\\
10&62&35&21.24.29.19&=&62&35&23{,}25
\end{array}}\quad121\ 56\ 7{,}900.
\]
\begin{center}
Eschede, stone --- Falkenberg, stone (difficult to distinguish from a nearby treetop).
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&62&35&21.\ \text{etc.}&=&62&35&23{,}25\\
10&278&59&39.38.47.43&=&278&59&41{,}75
\end{array}}\quad93\ 38\ 25{,}850.
\]
\begin{center}Eschede, stone --- Hauselberg, stone.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&278&59&39.\ \text{etc.}&=&278&59&41{,}75\\
10&58&21&15.19.20.14&=&58&21&17{,}00\\
20&197&42&39.37.39.46&=&197&42&40{,}25
\end{array}
\quad
\GaussRightBrace{\begin{array}{rrr}
121&56&9{,}525\\&&8{,}325
\end{array}}\quad121^\circ56'\,8''{,}925.
\]
\begin{center}Wilsede signal tree --- Hauselberg, stone.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&197&42&39.\ \text{etc.}&=&197&42&40{,}25\\
2&142&46&40.38.37.38&=&142&46&38{,}25
\end{array}}\quad27\ 28\ 1{,}000.
\]
\vfill\noindent\rule{\textwidth}{.4pt}\par
{\footnotesize [\textsuperscript{*}) The point Eschede is later called Scharnhorst.]}

\clearpage
\noindent\mbox{}\hfill\textsc{Station Adjustments.}\hfill275\par\bigskip
\begin{center}
Sept. 14. Morning, $11^{\mathrm h}$. Very strong air shimmer.\\[4pt]
Z.-D. of the Wilsede heliotrope.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&108^\circ&47'&14''.11''.17''.17''&=&108^\circ&47'&14''{,}75\\
2&289&2&45.50.49.47&=&289&2&47{,}75\\
4&109&17&29.35.33.31&=&109&17&32{,}00\\
6&289&33&29.38.35.31&=&289&33&33{,}25
\end{array}
\quad
\GaussRightBrace{\begin{array}{rrr}
90^\circ&7'&46''{,}500\\&7&22{,}125\\&8&0{,}625
\end{array}}\quad90^\circ\ 7'\ 43''{,}083.
\]
\begin{center}Z.-D. of the Eschede heliotrope.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&289&33&29.\ \text{etc.}&=&289&33&33{,}25\\
4&290&18&29.38.33.30&=&290&18&32{,}50\\
8&291&4&5.\ 9.\ 6.\ 6&=&291&4&6{,}50\\
12&291&48&23.30.24.24&=&291&48&25{,}25
\end{array}
\quad
\GaussRightBrace{\begin{array}{rrr}
90&11&14{,}812\\&11&23{,}500\\&11&4{,}687
\end{array}}\quad90\ 11\ 14{,}333.
\]
\begin{center}
Z.-D. of the Wilsede heliotrope (from $2^{\mathrm h}$ onward). Air somewhat better.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&291&48&23.\ \text{etc.}&=&291&48&25{,}25\\
8&292&42&19.23.18.17&=&292&42&19{,}25\\
20&293&58&30.33.34.31&=&293&58&32{,}00
\end{array}
\quad
\GaussRightBrace{\begin{array}{rrr}
90&6&44{,}250\\&6&21{,}062
\end{array}}\quad90\ 6\ 30{,}337.
\]
\begin{center}
Theodolite. Circle on the right.\\[4pt]
Wilsede [heliotrope] --- Hauselberg, stone.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&322&46&31.32.34.35&=&322&46&33{,}00\\
5&185&30&26.22.17.23&=&185&30&22{,}00
\end{array}}\quad27\ 27\ 14{,}200.
\]
\begin{center}Wilsede, heliotrope --- Eschede, stone.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&185&30&26.\ \text{etc.}&=&185&30&22{,}00\\
4&307&57&4.\ 6.10.\ 9&=&307&57&7{,}25
\end{array}}\quad149\ 23\ 18{,}6875.
\]
\begin{center}Wilsede, heliotrope --- Hauselberg, stone.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&307&57&4.\ \text{etc.}&=&307&57&7{,}25\\
5&170&41&6.\ 9.\ 1.\ 7&=&170&41&5{,}75
\end{array}}\quad27\ 27\ 12{,}300.
\]
\vfill\noindent\hfill35\textsuperscript{$\ast$}\hspace*{2cm}

\clearpage
\noindent276\rlap{\hspace{.12em}\raisebox{.8ex}{\tiny.}}\hfill\textsc{Posthumous Papers.}\hfill\mbox{}\par\medskip
\begin{center}Wilsede [heliotrope] --- Eschede, heliotrope.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&170^\circ&41'&6''.\ \text{etc.}&=&170^\circ&41'&5''{,}75\\
2&231&54&30.24.26.30&=&231&54&27{,}50\\
12&178&0&68.63.59.67&=&178&1&4{,}25\\
19&212&17&58.53.54.59&=&212&17&56{,}00\\
26&246&34&37.30.35.33&=&246&34&33{,}75\\
33&280&50&59.57.59.58&=&280&50&58{,}25\\
35&342&4&14.20.17.18&=&342&4&17{,}25\\
38&253\rlap{\hspace{.13em}\raisebox{.9ex}{\text{\tiny.}}}&54&20.14.19.14&=&253&54&16{,}75\\
39&104&30&60.56.51.49&=&104&30&54{,}00
\end{array}
\quad
\GaussRightBrace{\begin{array}{rrr}
149^\circ&23'&19''{,}125\\&&20{,}325\\&&18{,}321\\&&20{,}321\\
&&22{,}214\\&&20{,}500\\&&20{,}167\\&&22{,}750
\end{array}}\quad149^\circ23'\,20''{,}300.
\]
\noindent\rule{\textwidth}{.4pt}
\begin{center}
Sept. 15. Theodolite. Circle on the left.\\[4pt]
Wilsede [heliotrope] --- Eschede, stone. Paper strip $0{,}0475\,\mathrm m$ W. of the ctr., amounts to $0''{,}873$.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&284&30&48.51.61.54&=&284&30&53{,}50\\
10&230&37&58.52.59.59&=&230&37&57{,}00
\end{array}}\quad149\ 23\ 17{,}650.
\]
\begin{center}Eschede (as above) --- Falkenberg, stone.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&230&37&58.\ \text{etc.}&=&230&37&57{,}00\\
8&259&45&13.13.22.17&=&259&45&16{,}25
\end{array}}\quad93\ 38\ 24{,}906.
\]
\begin{center}Eschede (as above) --- Hauselberg, stone.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&259&45&13.\ \text{etc.}&=&259&45&16{,}25\\
5&149&25&49.51.47.50&=&149&25&49{,}25
\end{array}}\quad121\ 56\ 6{,}600.
\]
\noindent\rule{\textwidth}{.4pt}
\begin{center}
Sept. 16.\\[4pt]
Z.-D. of the Falkenberg heliotrope. The first 20 [rep.] in the morning from $9\frac34$---$10\frac34{}^{\mathrm h}$, the rest resumed in the afternoon at $2^{\mathrm h}40^{\mathrm m}$.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&293&58&29.36.34.29&=&293&58&32{,}00\\
2&114&3&49.54.50.51&=&114&3&51{,}00\\
4&294&9&19.23.19.18&=&294&9&19{,}75\\
6&114&14&50.50.48.48&=&114&14&49{,}00\\
8&294&20&26.33.27.25&=&294&20&27{,}75\\
10&114&25&54.58.58.57&=&114&25&56{,}75\\
12&294&31&35.35.35.36&=&294&31&35{,}25\\
20&294&53&50.58.55.51&=&294&53&53{,}50\\
22&114&59&14.18.14.14&=&114&59&15{,}00\\
30&115&20&41.50.42.43&=&115&20&44{,}00
\end{array}
\quad
\GaussRightBrace{\begin{array}{rrr}
90&2&39{,}500\\&&44{,}375\\&&44{,}625\\&&49{,}375\\&&44{,}500\\
&&49{,}250\\&&47{,}281\\&&40{,}750\\&&41{,}125
\end{array}}\quad90\ 2\ 44{,}400.
\]

\clearpage
\noindent\mbox{}\hfill\textsc{Station Adjustments.}\hfill277\par\medskip
\begin{center}
Theodolite. Circle on the right.\\[4pt]
Falkenberg, heliotrope --- Wilsede, heliotrope.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&329^\circ&25'&48''.49''.50''.49''&=&329^\circ&25'&49''{,}00\\
1&25&10&39.46.38.40&=&25&10&40{,}75\\
2&80&55&40.35.33.29&=&80&55&34{,}25\\
5&248&10&21.10.16.16&=&248&10&15{,}75\\
9&111&9&58.53.47.46&=&111&9&51{,}00\\
19&308&38&48.47.52.52&=&308&38&49{,}75\\
27&34&38&7.\ 7.\ 4.\ 1&=&34&38&4{,}75\\
35&120&37&33.25.22.23&=&120&37&25{,}75\\
49&181&6&19.15.10.19&=&181&6&15{,}75\\
52&348&20&57.59.53.59&=&348&20&57{,}00
\end{array}
\quad
\GaussRightBrace{\begin{array}{rrr}
55^\circ&44'&51''{,}750\\&&53{,}500\\&&53{,}833\\&&53{,}812\\&&53{,}875\\
&&54{,}375\\&&55{,}125\\&&55{,}000\\&&53{,}750
\end{array}}\quad55^\circ44'\,54''{,}385.
\]
\begin{center}Falkenberg, heliotrope --- Hauselberg, stone.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&348&20&57.\ \text{etc.}&=&348&20&57{,}00\\
11&299&35&41.41.41.45&=&299&35&42{,}00
\end{array}}\quad28\ 17\ 42{,}275.
\]
\begin{center}Wilsede [heliotrope] --- Hauselberg, stone.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&299&35&41.\ \text{etc.}&=&299&35&42{,}00\\
6&134&52&30.29.21.25&=&134&52&26{,}25
\end{array}}\quad27\ 27\ 12{,}625.
\]
\medskip
\noindent\begin{minipage}[t]{.43\textwidth}
\begin{center}Simple angles.\end{center}
\[
\begin{array}{rrrlr}
122^\circ&36'&6''&\text{Hauselberg, stone}&\\
121&26&22&\text{Tempelbäume}&1\\
121&25&47&\text{---}&2\\
121&25&26&\text{---}&3\\
121&23&37&\text{---}&4\\
121&22&49&\text{---}&5\\
121&22&17&\text{---}&6\\
121&20&54&\text{---}&7
\end{array}
\]
\end{minipage}\hfill
\begin{minipage}[t]{.54\textwidth}
\vspace{2.7\baselineskip}
Several were not sighted; partly because it had already grown too late (the sun had long been below the horizon), partly because the Tempelbäume could not be distinguished clearly enough from the Wichelbäume, to which one or another of those already sighted might belong.
\end{minipage}

\clearpage
\noindent278\hfill\textsc{Correspondence.}\hfill\mbox{}\par\bigskip
\begin{center}
[6.]\\[7pt]
[On Station Adjustments.]\\[14pt]
\textsc{Gauss} to \textsc{Gerling}. Göttingen, 26 December 1823.
\end{center}
My letter reached the post too late and was brought back to me. I am therefore breaking it open again to add the practical instructions for elimination. Of course, there are various little advantages peculiar to particular cases that can be learned only ex usu.

I take your measurements on \textls[120]{Orber-Reisig} as an example[\textsuperscript{*})].

I first set
\[
\begin{array}{r@{\quad}r@{\;}c@{\;}l}
\text{[Direction to]}&1&=&0,
\end{array}
\]
\noindent next from $1\,.\,3$
\[
3=77^\circ57'\,53''{,}107
\]
\begin{center}(I prefer this because $1\,.\,3$ has more weight than $1\,.\,2$);\end{center}
\noindent then from
\[
\GaussRightBrace{\begin{array}{r|c|r@{\;}c@{\;}rrr}
13&1\,.\,2&2&=&26^\circ&44'&7''{,}423\\
50&2\,.\,3&2&=&&&6{,}507
\end{array}}\quad2=26^\circ44'\,6''{,}696;
\]
\noindent finally from
\[
\GaussRightBrace{\begin{array}{r|c|r@{\;}c@{\;}rrr}
26&1\,.\,4&4&=&136^\circ&21'&13''{,}481\\
6&2\,.\,4&4&=&&&8{,}529\\
78&3\,.\,4&4&=&&&11{,}268
\end{array}}\quad4=136^\circ21'\,11''{,}641.
\]
To refine the approximation a little further before proceeding, I find from

\vfill\noindent\rule{4cm}{.4pt}\par\smallskip
{\footnotesize
[\textsuperscript{*}) The angle measurements communicated by \textsc{Gerling} were (according to a sheet among \textsc{Gauss}' papers), where 1 denotes \textls[100]{Berger Warte}, 2 \textls[100]{Johannisberg}, 3 \textls[100]{Taufstein} and 4 \textls[100]{Milseburg}:
\[
\begin{array}{r@{\qquad}c@{\;}c@{\;}rrr}
\text{Rep.}&\multicolumn{5}{c}{\text{Angle}}\\
13&1\,.\,2&=&26^\circ&44'&7''{,}423\\
28&1\,.\,3&=&77&57&53{,}107\\
26&1\,.\,4&=&136&21&13{,}481\\
50&2\,.\,3&=&51&13&46{,}600\\
6&2\,.\,4&=&109&37&1{,}833\\
78\rlap{\hspace{.8em}\raisebox{.7ex}{\tiny.}}&3\,.\,4&=&58&23&18{,}161.\text{]}
\end{array}
\]
}

\clearpage
\noindent\mbox{}\hfill\textsc{Station Adjustments.}\hfill279\par\medskip
\[
\GaussRightBrace{\begin{array}{r|c|r@{\;}c@{\;}r}
13&1\,.\,2&1&=&-0''{,}727\\
28&1\,.\,3&1&=&0\\
26&1\,.\,4&1&=&-1{,}840
\end{array}}\quad1=-0''{,}855.
\]
Since any change common to all the directions is permissible as long as only their relative positions matter, I change all four by $+0''{,}855$ and set
\[
\begin{array}{r@{\;}c@{\;}rrr@{\;}l}
1&=&0^\circ&0'&0''{,}000&+a\\
2&=&26&44&7{,}551&+b\\
3&=&77&57&53{,}962&+c\\
4&=&136&21&12{,}496&+d.
\end{array}
\]
In the indirect method it is very advantageous to assign a correction to \textls[120]{each} direction. You can easily see this for yourself by working through the same example without this device, in which case you also lose the great convenience of always having the sum of the constant terms $=0$ as a check. I now form the four condition equations according to this scheme (when doing this myself and there are more terms, I generally separate the positive and negative terms), [where the constants are expressed in units of the third decimal place:]
\[
\begin{array}{rr@{\quad}rr@{\quad}rr@{\quad}rr}
ab&-1664&ba&+1664&ca&+23940&da&-25610\\
ac&-23940&bc&+9450&cb&-9450&db&+18672\\
ad&+25610&bd&-18672&cd&-29094&dc&+29094.
\end{array}
\]
The condition equations are thus:
\[
\begin{array}{r@{\;}c@{\;}rrrrr}
0&=&+6&+67a&-13b&-28c&-26d\\
0&=&-7558&-13a&+69b&-50c&-6d\\
0&=&-14604&-28a&-50b&+156c&-78d\\
0&=&+22156&-26a&-6b&-78c&+110d;
\end{array}
\]
\begin{center}Sum $=0$.\end{center}
To eliminate indirectly, I now note that if 3 of the quantities $a$, $b$, $c$, $d$ are set equal to 0, the fourth takes its largest value when $d$ is chosen as that quantity. Each quantity must of course be determined from its own equation, thus $d$ from the fourth. I therefore set $d=-201$

\clearpage
\noindent280\hfill\textsc{Correspondence.}\hfill\mbox{}\par\medskip
\noindent and substitute this value. The constant terms then become: $+5232$, $-6352$, $+1074$, $+46$; the rest stays the same.

I now take $b$ in turn, find $b=+92$, substitute and find the constant terms: $+4036$, $-4$, $-3526$, $-506$. I continue in this way until nothing remains to be corrected. In practice, however, I write down only the following scheme for this whole calculation:
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|r|r|r|r|r|r|r}
&d=-201&b=+92&a=-60&c=+12&a=+5&b=-2&a=-1\\ \hline
+6&+5232&+4036&+16&-320&+15&+41&-26\\
-7558&-6352&-4&+776&+176&+111&-27&-14\\
-14604&+1074&-3526&-1846&+26&-114&-14&+14\\
+22156&+46&-506&+1054&+118&-12&0&+26.
\end{array}
\]
Since I carry the calculation only to the nearest $2000^{\mathrm{th}}$ [of an] arcsecond, I see that nothing now remains to be corrected. I therefore collect
\[
\begin{array}{r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r}
a&=&-60&b&=&+92&c&=&+12&d&=&-201\\
&&+5&&&-2&&&&&&\\
&&-1&&&&&&&&&\\ \cline{3-3}\cline{6-6}\cline{9-9}\cline{12-12}
&&-56&&&+90&&&+12&&&-201
\end{array}
\]
and add the Correctio communis $+56$, which gives:
\[
a=0\qquad b=+146\qquad c=+68\qquad d=-145,
\]
hence the values [of the directions]
\[
\begin{array}{r|rrr}
1&0^\circ&0'&0''{,}000\\
2&26&44&7{,}697\\
3&77&57&54{,}030\\
4&136&21&12{,}351.
\end{array}
\]
Almost every evening I make a new edition of the table, which is always easy to adjust further. Amid the monotony of measuring this always provides a pleasant diversion; one then also sees right away whether anything doubtful has crept in, what is still to be desired, etc. I recommend that you adopt this method. You will hardly ever eliminate directly again, at least when more than 2 unknowns are

\clearpage
\noindent\mbox{}\hfill\textsc{Station Adjustments.}\hfill281\par\medskip
\noindent involved. The indirect method can be carried out half asleep, or one can think about other things while doing it.

\noindent\hspace*{1.5em}.\ .\ .\ .\ .\ .

\vspace{2cm}
\begin{center}
\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 22 December 1827.
\end{center}
The unit in my list of coordinates is $443{,}307885$ [Paris] lines; the logarithm for conversion to toises
\[
\llap{\raisebox{1.2ex}{\text{\tiny.}}\hspace{4cm}}=9{,}710\,1917.
\]
As things stand, the absolute scale rests solely on your baseline, or rather on the distance from Hamburg to Hohenhorn given to me by \textsc{Caroc}, $\log=4{,}141\,1930$, for which I have therefore taken: $4{,}431\,0013$. If, after the definitive calibration of your rods, your baseline and with it the distance given above from Hamburg to Hohenhorn should change, then all my coordinates will also have to be changed in the same ratio.

An important point in the way the work is organized is that a table is drawn up for each observation site, in which all the azimuths (in my sense of the term) are entered in order. Thus everything one needs from the observations is ready for the most convenient use, so that one refers back to the original records only in exceptional cases to settle this or that doubt. \ .\ .\ .\ .\ If the station differs from the target point, I do not in any way reduce the observations to the latter (centering), since they can be used just as conveniently without this reduction (that is, in the case of numerous intersections of subsidiary points that are themselves not stations).

\noindent\hfill\raisebox{.3ex}{\textbullet}\hspace*{1.2cm}\par
Drawing up such a table in turn depends on several considerations, and instructions for it can only be spread over several letters, so you might do well first to study this table yourself, as it were, and compare it with the observations, so that you can tell me more particu-
\vfill
\noindent{\small IX.}\hfill36
\endgroup

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 282}\hfill{\small\textbf{CORRESPONDENCE.}}\hfill\null\par\medskip

\noindent larly what you would like explained. For now I shall only point out that there are two main steps in forming it.

I.\quad Form a table derived \textls[120]{solely} from the measurements at the site and therefore still unoriented.

II.\quad Orient the table by adding a constant. For convenience I like to arrange the first table so that its orientation is already very close.

The first table need only include the directions based on angular measurements that provide some check on one another, together with any of the other directions that may be needed to obtain the absolute orientation. In the present case, the former are [the directions]
\[
\GaussRightBrace{
\begin{array}{@{}r@{\enspace}l@{}}
 1&\text{Neuenfelde}\\
 2&\text{Altenwerder}\\
 3&\text{Altona, heliotrope}\\
 4&\text{Hamburg}\\
 5&\text{Wilhelmsburg}
\end{array}
}\quad\odot
\]
and the latter are [the directions to] the stake, the meridian stake, and perhaps Rönneberg. I would also have included Harburg among the latter if it had been sighted by repetition.

All the measurements relating to the points \(\odot\) are as follows*)
\[
\GaussRightBrace{
\begin{array}{@{}r@{\quad}r@{\qquad}r@{\;}r@{\;}r@{}}
 1.2&5&41^\circ&4'&39''{,}700\\
 1.3&4&45&11&31{,}400\\
 1.4&4&54&45&31{,}562\\
 1.5&5&85&36&40{,}200\\
 2.3&1&4&6&50{,}750\\
 2.5&10&44&32&2{,}275\\
 3.4&28&9&34&1{,}973\\
 3.5&2&40&25&10{,}000\\
 4.5&20&30&51&9{,}255
\end{array}
}\quad\mathrm{A}
\]

\par\smallskip\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}*) I took the means somewhat differently from Mr.~\textsc{Peters} in some cases.\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{STATION ADJUSTMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 283}\par\medskip

To obtain Table I for the points \(\odot\), we must first form another, approximate table in which the measurements A have \textls[120]{not yet} been adjusted. To give it at least an approximate orientation, I note that my earlier table for Altona contains the following.
\[
\begin{array}{@{}l@{\;}r@{\;}r@{\;}l@{}}
 \text{\hbox to 8.7em{Harburg\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&344^\circ&52'&54''{,}294\\
 \text{\hbox to 8.7em{Meridian stake\hfil.\hfil.\hfil.\hfil.}}&359&59&56{,}741.
\end{array}
\]

We therefore obtain Vahrendorf as follows.
\[
\begin{array}{@{}l@{\quad}r@{\quad}l@{}}
 \text{from Harburg}&
 \GaussOldenburgLeftBrace{\begin{array}{@{}r@{\;}r@{\;}r@{}}344^\circ&52'&54''{,}294\\28&41&26{,}413\end{array}}&\\[3.5pt]
 \cline{2-2}
 &13\quad34\quad20{,}707&
 \begin{array}[t]{@{}c@{}}\text{15 obs., to which I assign}\\\text{only half weight.}\end{array}\\[5pt]
 \text{from meridian stake}&
 \GaussOldenburgLeftBrace{\begin{array}{@{}r@{\;}r@{\;}r@{}}359&59&56{,}741\\13&34&23{,}400\end{array}}&\\[3.5pt]
 \cline{2-2}
 &13\quad34\quad20{,}141&\text{43 obs.}\\
 \cline{2-2}
 &13^\circ\;34'\;20''{,}225&\text{Mean.}
\end{array}
\]

From the Vahrendorf \textls[120]{stake}, then, the azimuth of Altona would be \(193^\circ\,34'\,20''{,}225\) if the Earth were a plane. Its curvature requires a small reduction, which can be computed only once the position of Vahrendorf is known. There is also the centering correction to the observation site, which likewise cannot yet be computed, though it is negative.

(I inadvertently wrote [positive] here and chose the first number accordingly. This makes no difference at all in Table I, which contained only the relative positions. It is convenient to start close to the true value, so as to work with small numbers later.)

We may therefore begin by setting Altona \(=193^\circ\,34'\,30''{,}000\). To obtain approximate values for the other directions first, I proceed as follows.
\[
\begin{array}{@{}r@{\;=\;}r@{\;}r@{\;}l@{}}
 3&193^\circ&34'&30''{,}000\\
 1.3&45&11&31{,}400\\
 \hline
 1&148^\circ&22'&58''{,}600.
\end{array}
\]
\par\noindent\makebox[.86\linewidth][r]{36\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 284}\hfill{\small\textbf{CORRESPONDENCE.}}\hfill\null\par\medskip

Next,
\[
\begin{array}{@{}r@{\enspace}c@{\enspace}r@{\;}c@{\;}r@{\;}r@{\;}r@{\quad}r@{\enspace}l@{}}
 4&\text{from}&3+3.4&=&203^\circ&8'&31''{,}973&28&\text{meas.}\\
 &\text{»}&1+1.4&=& &&30{,}162&4&\\
 \cline{4-7}
 \multicolumn{3}{r@{\;}}{\text{Mean: }4}&=&203^\circ&8'&31''{,}747.& &
\end{array}
\]
\indent Then,
\[
\begin{array}{@{}r@{\enspace}c@{\enspace}r@{\;}c@{\;}r@{\;}r@{\;}r@{\quad}r@{}}
 5&\text{from}&3+3.5&=&233^\circ&59'&40''{,}000&2\\
 &\text{»}&1+1.5&=& &&38{,}800&5\\
 &\text{»}&4+4.5&=& &&41{,}002&20\\
 \cline{4-7}
 \multicolumn{3}{r@{\;}}{\text{Mean: }5}&=&233^\circ&59'&40''{,}520.&
\end{array}
\]
\indent Finally,
\[
\begin{array}{@{}r@{\enspace}c@{\enspace}r@{\;}c@{\;}r@{\;}r@{\;}r@{\quad}r@{}}
 2&\text{from}&1+1.2&=&189^\circ&27'&38''{,}300&5\\
 &\text{»}&3-2.3&=& &&39{,}250&1\\
 &\text{»}&5-2.5&=& &&38{,}245&10\\
 \cline{4-7}
 \multicolumn{3}{r@{\;}}{\text{[Mean: }2]}&=&189^\circ&27'&38''{,}325.&
\end{array}
\]

These determinations must now be rigorously adjusted to \textls[120]{all} the measurements A by the method of least squares. One of the five quantities can be regarded as fixed. It is best to choose the place sighted most often, in this case 4. The other four still require corrections, which I denote by \(a,b,c,d\). Thus I write
\[
\begin{array}{@{}r@{\;=\;}r@{\;}r@{\;}r@{\;}l@{}}
 1&148^\circ&22'&58''{,}600&+a\\
 2&189&27&38{,}325&+b\\
 3&193&34&30{,}000&+c\\
 4&203&8&31{,}747&\phantom{+}*\\
 5&233&59&40{,}520&+d.
\end{array}
\]

The 9 measurements A now give the following condition equations,
\[
\begin{array}{@{}lr|r@{\;=\;}r@{\;}l||lr|r@{\;=\;}r@{\;}l@{}}
 \text{Weight}&5&0&+0''{,}025&-a+b&
 \text{Weight}&10&0&-0''{,}080&-b+d\\
 &4&0&0&-a+c&&28&0&-0{,}226&-c\\
 &4&0&+1{,}585&-a&&2&0&+0{,}520&-c+d\\
 &5&0&+1{,}720&-a+d&&20&0&-0{,}482&+d,\\
 &1&0&+0{,}925&-b+c&&&&&
\end{array}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{STATION ADJUSTMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 285}\par\medskip

\noindent which must be solved by the method of least squares. There are, however, various very important devices that would take a great deal of space to explain in writing. I must leave the rest for another letter. I am also too short of time today to copy out the final table.

.\enspace.\enspace.\enspace.\enspace.\enspace.

\vspace{1.4cm}
\begin{center}
 \textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 7 January 1828.
\end{center}

Today I continue my account of how to process the Vahrendorf measurements.

Elimination from the 4 normal equations gives the following results
\[
\begin{aligned}
 a&=+1''{,}061\\
 b&=+0{,}520\\
 c&=-0{,}024\\
 d&=+0{,}304
\end{aligned}
\]
and thus a new table of azimuths. I also include in it the stake, the meridian stake, and Rönneberg, signal, since the last two directions were also measured by repetition.
\[
\begin{array}{@{}l|r@{\;}r@{\;}l@{}}
 \text{\hbox to 11em{Stake\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&63^\circ&57'&32''\\
 \text{\hbox to 11em{Neuenfelde\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&148&22&59{,}661\\
 \text{\hbox to 11em{Altenwerder\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&189&27&38{,}845\\
 \text{\hbox to 11em{Altona, heliotrope\hfil.\hfil.}}&193&34&29{,}976\\
 \text{\hbox to 11em{Hamburg\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&203&8&31{,}747\\
 \text{\hbox to 11em{Wilhelmsburg\hfil.\hfil.\hfil.\hfil.\hfil.}}&233&59&40{,}824\\
 \text{\hbox to 11em{Meridian stake\hfil.\hfil.\hfil.\hfil.\hfil.}}&261&12&32{,}414\\
 \text{\hbox to 11em{Rönneberg\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&278&15&23{,}322.
\end{array}
\]

This table is still unoriented, though already close. In the present case Altona gives the best means of obtaining the exact orientation. The following are required.

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 286}\hfill{\small\textbf{CORRESPONDENCE.}}\hfill\null\par\medskip

\noindent
\begin{minipage}[t]{.26\linewidth}
 \vspace{0pt}
 \centering
 \begin{tikzpicture}[x=1mm,y=1mm,line width=.8pt,line cap=round]
  \coordinate (Pfahl) at (0,0);
  \coordinate (Altona) at (11.1,29.4);
  \coordinate (Standpunkt) at (11.0,1.6);
  \draw (Pfahl) -- (5.9,14.1) -- (Altona) -- (11.0,14.0) -- (Standpunkt);
  \draw (Pfahl) -- (4.7,.9) -- (10.45,1.6);
  \node[font=\footnotesize,anchor=east,inner sep=1pt] at (Pfahl) {Stake};
  \node[font=\footnotesize,anchor=west,inner sep=2pt] at (Altona) {Altona};
  \node[font=\footnotesize,anchor=west,inner sep=2pt] at (Standpunkt) {Station};
 \end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.71\linewidth}
 \vspace{0pt}
 \setlength{\parindent}{1.5em}
 \indent I,\quad The angle at Altona between the directions to the stake and to the station.

 II.\quad A small correction for the curvature of the Earth, owing to which the difference between the directions Altona-station and station-Altona is slightly different from \(180^\circ\). The two adjustments can
\end{minipage}\par
\noindent only be computed when the position of the station is already known at least approximately. One may therefore find this position first, leaving those two adjustments aside for the time being. This needs no instruction. You may use the \(\Delta\) Altona, station, Hamburg or Altona, station, Rönneberg, etc., as you please. I only note that computing I requires just the distance from Altona to the station. In the triangle above, 2 sides and one angle are then known. I now find
\[
\raisebox{\baselineskip}{\(\displaystyle
\GaussRightBrace{
\begin{array}{@{}l@{\;=\;}l@{}}
 \log(\text{Altona-station})&4{,}09915\\
 \log(\text{station-stake})&0{,}16643\\
 \text{Angle [at] station}&129^\circ36'58''
\end{array}}
\)}
\begin{array}{@{}l@{\;}c@{\;}r@{}}
 \text{The angle at Altona}&=&18''{,}551\\
 \text{and hence, since at Altona}&&\\
 \text{Azimuth of the stake}&=&13^\circ\,34'\,20''{,}225,\\
 \cline{2-3}
 \text{at the same place}&&\\
 \text{Azimuth of the station}&=&13^\circ\,34'\,1''{,}674.
\end{array}
\]

As to II, I note that this correction requires the approximate coordinates of the station.

If the coordinates of Altona are \(a,b\),\par
and those of the station \(x,y\),\par
the correction is \(=-A(x-a)(y+b)\),\par
\noindent where \(A\) is a quantity that is actually a function of \(x\), or more precisely of \(\frac12(x+a)\), but varies very slowly[*)].
\[
\begin{array}{@{}c@{\quad}l@{\quad}c@{\enspace}c@{\;=\;}l@{}}
 \text{For}&\text{Altona,}&\text{we have}&\log A&1{,}40336-10\\
 \text{»}&\text{Lysabbel}&\text{»}&\text{»}&1{,}40323-10.
\end{array}
\]
\indent The calculation therefore runs as follows.
\[
\begin{array}{@{}r@{\;=\;}r@{\qquad}r@{\;=\;}r@{\enspace}l@{}}
 a&-224495{,}3&b&+16{,}4&\\
 x&-212281{,}4&y&+2963{,}7&\text{(already good coordinates, incidentally)}
\end{array}
\]

\par\smallskip\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) Cf. pp.~216/217, where \(q\) is written for \(A\). If \(A\) is assumed to be the same for both points, the correction is \(-A(x-a)\dfrac{2b+y}{3}+A(a-x)\dfrac{2y+b}{3}\).]\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{STATION ADJUSTMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 287}\par\medskip

\[
\begin{array}{@{}r@{\;=\;}r@{\qquad}l@{\enspace}l@{}}
 x-a&+12213{,}9&\log.\,.\,.\,.\,.\,.&4{,}08686\\
 y+b&+2980{,}1&\log.\,.\,.\,.\,.\,.&3{,}47423\\
 \multicolumn{2}{c}{}&\log(-A).\, .&1{,}40336_n-10\\
 \cline{3-4}
 \multicolumn{2}{c}{}&&8{,}96445_n-10.
\end{array}
\]
\[
\begin{array}{@{}r@{\quad}c@{\;}l@{}}
 \text{Number}&=&\qquad-0''{,}092.\\[3pt]
 \text{Azimuth \textls[120]{at} Altona}&=&13^\circ\,34'\,1''{,}674\\
 &&180\\
 \cline{3-3}
 \text{Azimuth \textls[120]{from} Altona}&=&193^\circ\,34'\,1''{,}582.
\end{array}
\]
\indent To orient the table above, a correction of \(-28''{,}394\) is therefore required, giving the following.
\[
\begin{array}{@{}l@{\enspace}r@{\;}r@{\;}l@{}}
 \text{\hbox to 8.7em{Stake\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&63^\circ&57'&4''\\
 \text{\hbox to 8.7em{Neuenfelde\hfil.\hfil.\hfil.\hfil.}}&148&22&31{,}267\\
 \text{\hbox to 8.7em{Altenwerder\hfil.\hfil.\hfil.}}&189&27&10{,}451\\
 \multicolumn{4}{c}{\text{etc.}}
\end{array}
\]

\begin{center}\rule{3cm}{.4pt}\end{center}
\vspace{.8cm}
\begingroup\small
\begin{center}
 REMARKS.
\end{center}

There is no compilation of the final adjustments of station observations whose results were incorporated into the network adjustment. The results of the station adjustments themselves are given in Volume IV, pp.~449 ff., in the »Abrissen der auf den verschiedenen Stationen der Gradmessung, 1821, 1822, 1823, und deren Fortsetzung bis Jever, 1824, 1825, festgelegten Richtungen.« Yet the direction values that \textsc{Gauss} used for the network adjustment, as can be seen from the tabulation by triangle of the observed angles in the next section, still differ slightly from those values. The differences arise from the reductions for the height of the object sighted and for the departure of the geodesic from the vertical section (cf. the letter to \textsc{Olbers} of 14 May 1826 reproduced below). For some directions they must also arise from centering corrections.

The station adjustments for Zeven and Brillit given here, [1] and [2], are provisional and were taken from a notebook in which \textsc{Gauss} had recorded 8 adjustments of station observations in all. In place of the stated constants in the third and fourth normal equations for Zeven, \textsc{Gauss} mistakenly had \(+0{,}346\) and \(-1{,}189\). His solution table consequently differs from the one given above. As the observations progressed, \textsc{Gauss} repeated the adjustments several times (cf. p.~280, at the bottom). Thus the adjustment for the Wilsede station given here, Note [3], was the fourth, which was found in a book of observations and computations for the Hanoverian arc measurement. Its result agrees with the entry in the »Abrissen

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 288}\hfill{\small\textbf{REMARKS.}}\hfill\null\par\medskip

\noindent etc.«, Volume IV, p.~454, if the orientation here is changed by \(-0''{,}665\). If we calculate for Wilsede, according to Art.~13, p.~95, the corrections to the observed directions for the elevation above sea level of the object sighted and for the departure of the geodesic from the vertical section, we obtain \(+0''{,}001\) for the direction to Falkenberg (150,8 m), \(+0''{,}003\) to Elmhorst (90,0 m), \(0''{,}000\) each for the directions to Steinberg (72,3 m), Bottel (52,4 m), Bullerberg (53,3 m), Brüttendorf (49,6 m), and Zeven (44,8 m), \(-0''{,}001\) for the direction to Litberg (65,5 m), \(0''{,}000\) to Hamburg (144,9 m), \(+0''{,}002\) to Lüneburg (99,1 m), \(-0''{,}001\) to Nindorf (116,7 m), \(-0''{,}002\) to Timpenberg (117,1 m), \(-0''{,}003\) to Wulfsode (104,5 m), \(-0''{,}002\) to Breithorn (120,5 m), and \(-0''{,}002\) to Hauselberg (120,4 m). The elevations above sea level in parentheses are taken from one of \textsc{Gauss}'s notebooks. Applying these corrections to the adjustment results gives the values for Wilsede incorporated into the network adjustment.

All the surviving station adjustments are found partly in small books of observations and computations for the arc measurement and partly scattered on loose sheets. At all the principal triangulation points the form of adjustment is as at Zeven or Wilsede, and in a few cases as at Brillit (cf. the letters to \textsc{Olbers} of July 1825, to \textsc{Schumacher} of 14 August 1825, and to \textsc{Bessel} of 29 October 1843).

The measurements were not arranged symmetrically at any principal triangulation point. All angle combinations seem to have been observed only at a few secondary points. One example is provided by the observations on the Windberg, Note [4], by artillery lieutenant F.~\textsc{Hartmann}, one of \textsc{Gauss}'s assistants in the triangulation. (On the original, a single sheet, \textsc{Hartmann} also added, “Incomplete because the mail is leaving. I intend to measure the angle \(7.3\) once more. Perhaps repeating it will also have a favorable effect on the angle \(3.5\).” According to the observation book, however, he did not repeat it.) The measurements on the Windberg were made in June 1830.

The extract from an observation book for the arc measurement point Breithorn, Note [5], shows how \textsc{Gauss} observed.

The following extract from the booklet mentioned earlier, entitled »Geodätischer Calcül nach \textsc{Gauss}« by Prof. \textsc{Goldschmidt}, also describes the procedure used in the Hanoverian triangulation. As already mentioned, \textsc{Goldschmidt} probably helped \textsc{Gauss} with the calculations in the final years of the land survey. In 1834 he took part in the measurements for the detailed survey with Lieutenant \textsc{Gauss}.

»In the triangulation itself one first selects a moderate number of points covering the area to be surveyed in such a way that they command a wide view. One selects only as many of these \textls[120]{principal points} as are needed to determine the so-called points of the second order, which we shall discuss shortly. Their spacing is made as large as the terrain and the power of the telescopes to be used will permit. At \textls[120]{each} of the selected principal triangulation points one sights every visible object whose position is to be determined, but chiefly measures, by multiple repetitions, the angles between the other principal points visible from there. The angles between the selected secondary points and the principal points are measured in the same way.

The principal triangulation points serve to give the whole system a stable framework. One therefore selects only a few of them and sets them as far apart as possible, so as to have fewer intermediate stations at which the errors made could accumulate further and further.

The small number of principal triangulation points selected would, however, make it impossible to determine accurately all the points enclosed by them, even if the terrain allowed us

\par\clearpage
\noindent\null\hfill{\small\textbf{STATION ADJUSTMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 289}\par\medskip

\noindent to sight every point whose position is to be fixed. Many points would inevitably have to be determined by very acute triangles, in which, as is well known, a very small error in measuring the angles would change the position of the point enormously. This is why a larger number of \textls[120]{secondary points} is also selected.

These are selected so that 1) they suffice to determine \textls[120]{all} the points to be fixed, and 2) \textls[120]{where possible} they can themselves be determined \textls[120]{precisely} from the principal triangulation points. There is no need to insist too strictly on the latter condition, since a point that cannot be determined from principal triangulation points can be determined from secondary points. For the sake of orientation, however, it is always advisable to sight at least one principal triangulation point. From the secondary points, too, one sights \textls[120]{every visible} object to be determined. The principal and secondary points are sighted with multiple repetitions and readings. If need be, the remaining points, which are not stations, are sighted only once.

That is the general outline of the triangulation. A few remarks on the details now follow.\par
\noindent Turning the alidade circle always causes the graduated circle to turn, however slightly. This can produce constant errors, such that if one measures from left to right and always moves the alidade circle to the object along the shorter path, the angles will always come out too small. (In analyzing the measurements that Lieutenant \textsc{Gauss} made in Westphalia in 1833, I found the mean error resulting from this to be about \(1''{,}5\), and in Captain \textsc{Müller}'s measurements, \(3''\).) To compensate for this, \textsc{Gauss} brings the alidade circle into the direction of the second object by the shorter path as often as by the longer one.

\begin{center}
 \textls[120]{Measuring angles from a station.}
\end{center}

We first select a few points whose shape permits precise pointing. For precise results there should probably be at least 4, and to avoid unnecessary work there should be no more than 6. It is best if they are principal points of the system and at the same time divide the horizon into equal parts. There is no need to insist too strictly on these conditions, however. We then measure the angles between pairs of these objects, taking all possible combinations. Next we adjust the values found by the method of least squares. We then compare every other point to be fixed with one of the directions determined in this way. If the point is to be determined more precisely, we use several repetitions, and may even compare it with two of the directions. If these give different results, we apply the method of least squares here as well. We shall now explain how this is done.

We shall illustrate the application of the method of least squares by an example. From the station \textls[120]{Hoheegge}, \textls[120]{Enegerloh} (1), \textls[120]{Dörenberg} (2), \textls[120]{Nonnenstein} (3), and \textls[120]{Hünenburg} (4) were selected as comparison points, and the following angles were measured, each with 20 repetitions.
\[
\begin{array}{@{}r@{\;=\;}r@{\;}r@{\;}l@{}}
 1.2&77^\circ&42'&38''{,}313\\
 1.3&162&40&2{,}500\\
 2.3&84&57&24{,}750\\
 3.4&107&59&41{,}375\\
 4.1&89&20&16{,}438\\
 4.2&167&2&53{,}025.
\end{array}
\]

Now take the azimuths of the 4 points 1, 2, 3, 4, that is, refer them all to one and the same fundamental direction. It is immaterial whether this is actually the meridian, though it is advisable
\par\smallskip\noindent\makebox[0pt][l]{\small IX.}\makebox[.86\linewidth][r]{37}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 290}\hfill{\small\textbf{REMARKS.}}\hfill\null\par\medskip

\noindent to keep this direction fairly close to the meridian so that the correction for orientation will be modest. If necessary, the approximate direction of the meridian can always be obtained with a surveyor's compass (as \textsc{Hartmann} did in the Harz where he knew no azimuth). An approximate value for the azimuth of 1 is \(41^\circ25'0''{,}0\). If all the angles with 1 as one of their sides were measured correctly, the azimuths would be
\[
\begin{array}{@{}r@{\;=\;}r@{\;}r@{\;}l@{}}
 2&119^\circ&7'&38''{,}313\\
 3&204&5&2{,}500\\
 4&312&4&43{,}562.
\end{array}
\]

For example, suppose we replace the computation of 3 from 1 and \(1.3\) with the computation from 2 and \(2.3\). We obtain \(3=2+2.3=204^\circ5'3''{,}063\), which differs from the value given above. We must therefore still apply corrections to 2, 3, 4. The values for 2, 3, 4 are only approximate. To simplify the calculation, we leave out the decimal parts of the arcsecond and include them in the correction. This gives
\[
\begin{array}{@{}r@{\;=\;}r@{\;}r@{\;}r@{\;}l@{}}
 1&41^\circ&25'&0''{,}0&\\
 2&119&7&38{,}0&+x\\
 3&204&5&2{,}0&+y\\
 4&312&4&43{,}0&+z.
\end{array}
\]

Computing the angles from these values gives the following.
\[
\begin{array}{@{}r@{\;=\;}r@{\;}r@{\;}r@{\;}l|r|r@{\;}l@{\;=\;}l@{}}
 \multicolumn{5}{c}{\text{Calc.}}&
 \multicolumn{1}{c}{\text{Obs.}}&
 \multicolumn{3}{c}{\text{Obs.-Calc.}}\\
 1.2&77^\circ&42'&38''{,}0&+x&38''{,}313&-0''{,}313&+x&\varepsilon'\\
 1.3&162&40&2{,}0&+y&2{,}500&-0{,}500&+y&\varepsilon''\\
 2.3&84&57&24{,}0&-x+y&24{,}750&-0{,}750&-x+y&\varepsilon'''\\
 3.4&107&59&41{,}0&-y+z&41{,}375&-0{,}375&-y+z&\varepsilon^{\mathrm{IV}}\\
 4.1&89&20&17{,}0&-z&16{,}438&+0{,}562&-z&\varepsilon^{\mathrm{V}}\\
 4.2&167&2&55{,}0&+x-z&53{,}025&+1{,}975&+x-z&\varepsilon^{\mathrm{VI}}
\end{array}
\raisebox{-.5\baselineskip}{%
 \(\GaussRightBrace{\vphantom{\begin{array}{c}0\\0\\0\\0\\0\\0\end{array}}}\)%
 \enspace\rotatebox[origin=c]{-90}{Error equations.}%
}
\]

Forming the fundamental equations from these by the method of least squares gives
\[
\begin{array}{@{}r@{\;}r@{\;}r@{\;}r@{\;=\;}l@{}}
 +2{,}412&+3x&-y&-z&0\\
 -0{,}875&-x&+3y&-z&0\\
 -2{,}912&-x&-y&+3z&0.
\end{array}
\]

Equations of this form are most easily solved as follows. Adding them gives
\[
 -1{,}375+x+y+z=0,
\]
and adding this equation to each individual fundamental equation gives the following.
\[
\begin{array}{@{}r@{\;}l@{\;=\;}r@{\qquad}c@{\;=\;}l@{}}
 +1{,}037&+4x&0&x&-0{,}259\\
 -2{,}250&+4y&0&y&+0{,}563\\
 -4{,}287&+4z&0&z&+1{,}072.
\end{array}
\]

This simple elimination method can always be used with the symmetric fundamental equations to which this problem leads whenever all combinations of directions have been measured with the same number of repetitions. We thus obtain the adjusted azimuths.

\par\clearpage
\noindent\null\hfill{\small\textbf{STATION ADJUSTMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 291}\par\medskip

\[
\begin{array}{@{}l@{\quad}r@{\;}r@{\;}r@{\quad}l@{\quad}r@{\quad}r@{\;}r@{\;}r|l@{}}
 \multicolumn{6}{c}{}&\multicolumn{3}{c}{\text{Calc.}}&\multicolumn{1}{c}{\text{Calc.-Obs.}}\\
 1.&41^\circ&25'&0''{,}000&&1.2&77^\circ&42'&37''{,}741&-0''{,}572\\
 2.&119&7&37{,}741&&1.3&162&40&2{,}563&+0{,}063\\
 3.&204&5&2{,}563&&2.3&84&57&24{,}822&+0{,}072\\
 4.&312&4&44{,}072&\text{and hence}&3.4&107&59&41{,}509&+0{,}134\\
 &&&&&4.1&89&20&15{,}928&-0{,}510\\
 &&&&&4.2&167&2&53{,}669&+0{,}644.
\end{array}
\]

If the numbers of repetitions used to measure the angles vary, giving them different weights, each contribution of the error equations for \(\varepsilon',\varepsilon'',\varepsilon''',\ldots\) to the fundamental equations must be multiplied by its weight, that is, by the number proportional to the number of repetitions. To give an example of this case as well, we take the angles measured by [Lieutenant] \textsc{Gauss} at \textls[120]{Neuenkirchen}.

\begin{center}
 1. Dörenberg\qquad 2. Quekenberg\qquad 3. Quackenbrück\qquad 4. Mordkuhlenberg.
\end{center}

He found
\[
\begin{array}{@{}r@{\quad}r@{\;}r@{\;}r@{\quad}c@{\qquad}l@{\quad}r@{\;}r@{\;}r@{\;}l@{}}
 \multicolumn{4}{c}{}&\text{Wt.}&
 \multicolumn{5}{c}{\text{Azimuths}}\\
 1.2&93^\circ&9'&2''{,}875&5&1.&6^\circ&25'&58''{,}000&\quad\text{[*)]}\\
 1.3&147&10&10{,}938&1&2.&99&35&0{,}875&+b\\
 2.3&54&1&4{,}125&5&3.&153&36&5{,}656&+c\\
 3.4&86&21&14{,}875&5&4.&239&57&22{,}453&+d\\
 4.1&126&28&33{,}625&5&&&&&\\[3pt]
 &\multicolumn{3}{c}{\text{Calc.-Obs.}}&\text{Wt.}&&&&&\\
 1.2&&&0''{,}000+b&5&&&&&\\
 1.3&&&-3{,}282+c&1&&&&&\\
 2.3&&&+0{,}656-b+c&5&&&&&\\
 3.4&&&+1{,}922-c+d&5&&&&&\\
 4.1&&&+1{,}922-d&5.&&&&&
\end{array}
\]

Forming the fundamental equations by multiplying the contributions of the error equations above by their respective weights gives
\[
\begin{array}{@{}r@{\;}c@{\;}r@{\;}c@{\;=\;}l@{}}
 -3{,}280&+10b&-5c&*&0\\
 -9{,}612&-5b&+11c&-5d&0\\
 \multicolumn{1}{c@{\;}}{0}&*&-5c&+10d&0,
\end{array}
\]
and \(b,c,d\) are now found by the usual rules, thus improving the azimuth values above.

Once the angles measured between the principal directions have been adjusted in this way, they are used to determine the remaining directions, which, as already stated, are linked to one of the adopted principal directions when sighted. If, for example, a point \(A\) is linked to principal direction 1, whose azimuth we call 1, by measuring the angle \(1.A\), then we have the azimuth of \(A=1+1.A\).

\par\smallskip\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) In a set of lecture notes on higher geodesy that also contains this example, a correction is likewise assigned to the direction toward 1, so that the sum of the normal equations becomes zero.]\par}
\par\smallskip\noindent\makebox[.86\linewidth][r]{37\textsuperscript{*}}\par
\endgroup

\begingroup
\GaussNewcommand{\IXarc}[1]{\overset{\frown}{#1}}
\clearpage
\noindent 292\hfill\textsc{Remarks.}\hfill\mbox{}\par\medskip
\noindent If, on the other hand, $A.1$ had been measured, the azimuth would be $1-A.1$. If point $A$ is also linked to another principal direction, for example to 2, we have
\[
\begin{aligned}
A'&=1+1.A\\
A''&=2+2.A.
\end{aligned}
\]
If both determinations give the same value for $A$, no further calculation is of course necessary. Otherwise one takes the mean of the two, allowing for their different weights. For if $1.A$ had been measured $p'$ times by repetition and $2.A$ had been measured $p''$ times, the most probable value would be $A=\dfrac{A'p'+A''p''}{p'+p''}$.

Each day's measurements must without exception be entered in ink on the same day. \textsc{Gauss}, however, records the mean of all the vernier readings directly instead of giving the individual readings. His log takes the following form:
\begin{center}
(1833) 21 Sept. \textls[100]{Wittekindstein.}\\
The air clear and pure.\\
Hünenburg --- Nonnenstein

\smallskip
{\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{c|c|c|c}
\multicolumn{1}{c}{(Rep.)}&
\multicolumn{1}{c}{(reading)}&
\multicolumn{1}{c}{(5-fold angle)}&
\multicolumn{1}{c}{(single angle obtained from all readings)}\\
0 &$113^\circ\ 5'\ 19''{,}250$&&\\
5 &$341\ 18\ 40{,}725$&$228^\circ13'\,21''{,}475$&\\
10&$209\ 32\ \phantom{0}0{,}050$&$19{,}325$&\\
15&$\phantom{0}77\ 45\ 18{,}125$&$18{,}075$&\\
20&$305\ 58\ 43{,}750$&$25{,}625$&$45^\circ38'\,40''{,}225$\\
\multicolumn{4}{c}{etc.}
\end{tabular}}
\end{center}
\textsc{Gauss} also adjusted the angles and drew up the first table at the stations themselves. This table is prepared as follows. Once a provisional orientation has been set and the principal directions have been adjusted, the azimuths of all the objects sighted for intersection are calculated by the method given above and arranged in order of magnitude. The table thus takes the following form:
\begin{center}
\textls[120]{Wittekindstein}\\[3pt]
\begin{tabular}{l@{\quad}r@{\;}r@{\;}r}
\multicolumn{4}{c}{\makebox[8.4cm]{.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}}\\
\textit{Deister}&270&29&$32{,}770$\\
Hattendorf&273&3&$53{,}768$\\
\textit{Pagenburg}&282&57&$28{,}391$\\
Schaumburg (small red pinnacle)&283&43&$54{,}766$\\
Schaumburg (higher pinnacle)&283&55&$39{,}766$\\
\multicolumn{1}{c}{etc.}&\multicolumn{3}{c}{etc.}
\end{tabular}
\end{center}
\noindent\hbox to0pt{\raisebox{.3ex}{\scriptsize--}\hss}%
\par
The points written in italics indicate the principal directions.

For principal triangulation points and secondary points alike, it will often happen that the point sighted from other stations cannot serve as the instrument station, because the site does not allow the instrument to be set up there. In such a case a suitable point nearby must be chosen for setting up the instrument, and a centering correction must then be made so that the directions taken from the other stations to the point in question can be compared with the angles measured here. This centering correction can be applied in two ways, either by correcting the azimuths \textls[150]{toward the point} so

\clearpage
\noindent\mbox{}\hfill\textsc{Station Adjustments.}\hfill293\par\medskip
\noindent that they refer to the instrument station, or by reducing the angles measured from the instrument station to the target point. It is simplest, however, to center the azimuths derived from the measured angles rather than the angles themselves. To carry out the centering one must know the so-called centering elements, that is, the distance from the instrument station to the target point and the azimuth of this direction. If 1 is the target point, 2 the instrument station, and $P$ the more distant point that was sighted, then, denoting azimuths by a $\frown$ above them and distances by ---, we have:
\[
\begin{aligned}
\IXarc{2P}&=\IXarc{1P}+\frac{206265''\cdot\overline{21}}{\overline{2P}}\sin(\IXarc{1P}-\IXarc{12})
=\IXarc{1P}+\frac{206265''\cdot\overline{21}}{\overline{2P}}\sin(\IXarc{21}-\IXarc{1P})\\[4pt]
&=\IXarc{1P}+\frac{206265''\cdot\overline{21}}{\overline{1P}}\sin(\IXarc{2P}-\IXarc{12})
=\IXarc{1P}+\frac{206265''\cdot\overline{21}}{\overline{1P}}\sin(\IXarc{21}-\IXarc{2P}),
\end{aligned}
\]
where, of course, the lengths $\overline{21}$, $\overline{1P}$ or $\overline{21}$, $\overline{2P}$ must be measured in the same units. This reduction therefore requires knowledge of the length $\overline{1P}$ or $\overline{2P}$. Since this length is determined definitively only from measurements at both stations, one seems to be reasoning in a circle here. But the correction $\dfrac{206265''\cdot\overline{21}}{\overline{2P}}\sin(\IXarc{1P}-\IXarc{12})$ will always be very small, since the ratio $\dfrac{\overline{21}}{\overline{2P}}$ is very small. An approximate value of $\overline{1P}$, which can always be obtained without knowing the measurements at 2, is therefore sufficient to determine the correction. ---

Calculating the centering correction thus presents no difficulty once the centering elements are known. Determining these elements may in some cases involve difficulties, and nothing can be said about it in general. The observer must find the most suitable method in each case. We consider here only the case where one can actually measure from 1 to 2. \textsc{Gauss} then determines the azimuth by placing a fine object, such as a pin, over the center of the theodolite. He then brings his eye into line with the pin and point 2 and notes the point on the horizon that corresponds to this direction. If there is no suitable object there, he has his assistant set up a pole. He then measures the angle between any principal point visible from 1 and this pole, thereby obtaining the azimuth of 2. Knowing it to within 2--4 arcminutes is sufficient in almost all cases. If this procedure cannot be used, perhaps because 2 is not visible from 1, one chooses two points $s$, $s'$ from which 1 and 2 can be seen and sights 1 and 2 from those points. The orientation at the two chosen points can be found by sighting them for intersection from 1. By then measuring the distance $ss'$, one obtains by a simple calculation the positions of 1 and 2 relative to $s$, $s'$, and from these both $\overline{12}$ and $\IXarc{12}$.«

\medskip
A few slips of the pen have been corrected in the letters to \textsc{Schumacher} under [6].

\hfill\textsc{Krüger.}
\vfill
\begin{center}\rule{4cm}{.4pt}\end{center}

\clearpage\null
\clearpage
\vspace*{\fill}
\begin{center}{\LARGE ON NETWORK ADJUSTMENT.}\end{center}
\vfill
\clearpage\null
\clearpage
\begin{center}
{\Large POSTHUMOUS PAPERS AND CORRESPONDENCE.}\\[2cm]
[1.]\\[3pt]
[Number of Condition Equations in a Triangulation System.]
\end{center}
A system of $p$ points connected by $l$ lines gives
\[
\begin{aligned}
l-p+1\quad&\text{condition equations from angular relations,}\\
l-2p+3\quad&\text{from side ratios, thus in all}\\
2l-3p+4.&
\end{aligned}
\]
\noindent\llap{.\hspace{1em}}\indent For the measurements of 1824, $p=13$, $l=29$, giving 17 and 6 condition equations respectively.

For the whole system, $p=33$, $l=75$. We therefore have
\begin{quote}
43 condition equations of the first kind,\\
12 condition equations of the second kind.
\end{quote}
\begin{center}
[2.]\\[3pt]
The 33 principal triangulation points and their connections.
\end{center}
\noindent


\clearpage
\noindent\mbox{}\hfill\textsc{On Network Adjustment.}\hfill299\par\smallskip
\begin{center}
%
\end{center}
\noindent\hfill38\textsuperscript{$\ast$}\hspace*{2.3cm}
\clearpage
\noindent300\hfill\textsc{Posthumous Papers.}\hfill\mbox{}\par\medskip
\begin{center}
[3.]\\[4pt]
[Compilation of the observed triangles and their misclosures.]
\end{center}
\begin{center}
\begingroup
\fontsize{7.6}{9.2}\selectfont
\setlength{\tabcolsep}{2.1pt}
\GaussNewcommand{\arraystretch}{1.04}
%
\endgroup
\end{center}
\noindent\hspace*{10cm}\raisebox{.4ex}{\scriptsize--}
\clearpage
\noindent\mbox{}\hfill\textsc{On Network Adjustment.}\hfill301\par\medskip
\begin{center}
\begingroup
\fontsize{7.6}{9.2}\selectfont
\setlength{\tabcolsep}{2.1pt}
\GaussNewcommand{\arraystretch}{1.04}
%
\endgroup
\end{center}

[The relations between the misclosures in the following triangles (and likewise between the corresponding normal equations in Art.~4) are:
\[
%
\]
\endgroup

\clearpage
\noindent302\hfill\textbf{POSTHUMOUS PAPERS.}
\begin{center}[4.]\\[4pt]
[Normal equations corresponding to the angle equations.]\end{center}

[If $(1.2)$, $(1.3)$, $(2.3)$, etc. denote the corrections to the direction observations
$1.2$, $1.3$, $2.3$, etc., the following condition equations result
for the 51 triangles:
\[
\begin{aligned}
+(1.2)-(2.1)+(2.3)-(3.2)+(3.1)-(1.3)-1{,}436&=0\\
+(2.4)-(4.2)+(4.3)-(3.4)+(3.2)-(2.3)+1{,}294&=0
\end{aligned}
\]
\begin{center}etc.\end{center}

Only 43 of these are independent of one another. Let the correlates
of the condition equations be $(1)$, $(2)$, $(3)$, etc., according to the triangle numbers.
Then, assuming equal weights for the directions
and disregarding the condition equations arising from the ratios of the sides,
we have:
\[
\begin{aligned}
(1.2)&=-(2.1)=+(1)\\
(1.3)&=-(3.1)=-(1)\\
(2.3)&=-(3.2)=+(1)-(2)\\
(2.4)&=-(4.2)=+(2)\\
(3.4)&=-(4.3)=-(2)-(3)
\end{aligned}
\]
\begin{center}etc.\end{center}

Only the direction $24.26$ (Bottel---Steinberg) has been assigned the weight $\frac14$.
Its correction is therefore
\[
(24.26)=4(36)-4(44).
\]

Substituting these values into the condition equations yields
the normal equations:
\[
\begin{aligned}
6(1)-2(2)\qquad-1{,}436&=0\\
-2(1)+6(2)+2(3)+1{,}294&=0
\end{aligned}
\]
\begin{center}etc.\end{center}

Since we need only compute the correlates here,
all these equations can be divided by 2. This gives
the following equations for determining the correlates.]

\newpage
\noindent\textbf{ON NETWORK ADJUSTMENT.}\hfill303
\begingroup
\GaussNewcommand{\arraystretch}{1.16}
\begin{longtable}{@{}r@{\quad}l@{}}
1.&$0=-0{,}718+3(1)-(2)$\\
2.&$0=+0{,}647-(1)+3(2)+(3)$\\
3.&$0=+0{,}931+(2)+3(3)-(4)-(5)$\\
4.&$0=-0{,}340-(3)+3(4)$\\
5.&$0=-0{,}331-(3)+3(5)-(6)$\\
6.&$0=-0{,}032-(5)+3(6)-(7)-(8)$\\
(7.&$0=+0{,}233.5-(6)+3(7)+(8)+(9)-(10))$\\
8.&$0=+0{,}510.5-(6)+(7)+3(8)-(9)+(10)$\\
9.&$0=-0{,}442+(7)-(8)+3(9)+(10)-(11)$\\
10.&$0=-0{,}164.5-(7)+(8)+(9)+3(10)-(11)$\\
11.&$0=+0{,}600-(9)-(10)+3(11)-(12)$\\
12.&$0=-0{,}164-(11)+3(12)-(13)-(14)$\\
(13.&$0=-0{,}684-(12)+3(13)+(14)-(15)-(16)-(19))$\\
14.&$0=-0{,}569.5-(12)+(13)+3(14)+(16)+(17)-(18)+(19)$\\
(15.&$0=+0{,}886.5-(13)+3(15)+(16)-(17)+(20))$\\
16.&$0=+0{,}521-(13)+(14)+(15)+3(16)+(17)-(18)-(19)-(20)$\\
17.&$0=-0{,}740.5+(14)-(15)+(16)+3(17)-(18)+(20)-(21)$\\
18.&$0=-0{,}918.5-(14)-(16)-(17)+3(18)-(27)-(28)$\\
19.&$0=-0{,}406.5-(13)+(14)-(16)+3(19)+(20)$\\
20.&$0=-0{,}375+(15)-(16)+(17)+(19)+3(20)-(21)$\\
21.&$0=-0{,}672-(17)-(20)+3(21)-(22)-(23)$\\
22.&$0=+0{,}752.5-(21)+3(22)+(23)-(24)-(25)+(38)$\\
23.&$0=-0{,}228-(21)+(22)+3(23)+(25)+(26)-(29)-(38)$\\
24.&$0=+0{,}660-(22)+3(24)+(25)-(26)+(39)$\\
25.&$0=+0{,}108-(22)+(23)+(24)+3(25)+(26)-(29)+(38)-(39)$\\
26.&$0=-0{,}688.5+(23)-(24)+(25)+3(26)-(29)+(39)$\\
27.&$0=-1{,}577.5-(18)+3(27)+(28)-(29)+(30)+(31)$\\
28.&$0=-0{,}914-(18)+(27)+3(28)-(32)+(33)$\\
29.&$0=-0{,}600.5-(23)-(25)-(26)-(27)+3(29)-(30)-(31)$\\
30.&$0=-0{,}378+(27)-(29)+3(30)+(31)-(32)-(34)+(35)-(40)$\\
31.&$0=-0{,}900+(27)-(29)+(30)+3(31)-(35)-(37)+(40)$\\
32.&$0=+0{,}290-(28)-(30)+3(32)-(33)+(34)-(35)-(41)$\\
33.&$0=+0{,}061.5+(28)-(32)+3(33)+(34)-(36)-(41)$\\
(34.&$0=-0{,}179-(30)+(32)+(33)+3(34)-(35)-(36)+(41)-(42))$\\
\end{longtable}
\endgroup
\newpage
\noindent304\hfill\textbf{POSTHUMOUS PAPERS.}
\begingroup
\GaussNewcommand{\arraystretch}{1.16}
\begin{longtable}{@{}r@{\quad}l@{}}
(35.&$0=-0{,}270.5+(30)-(31)-(32)-(34)+3(35)+(37)+(40)-(43))$\\
36.&$0=-0{,}533.5-(33)-(34)+\frac92(36)+(37)-\frac52(44)$\\
37.&$0=-0{,}891-(31)+(35)+(36)+3(37)-(45)$\\
(38.&$0=+1{,}088+(22)-(23)+(25)+3(38)-(39))$\\
(39.&$0=-0{,}136+(24)-(25)+(26)-(38)+3(39))$\\
40.&$0=-0{,}792.5-(30)+(31)+(35)+3(40)-(43)$\\
41.&$0=-0{,}530.5-(32)-(33)+(34)+3(41)-(42)$\\
42.&$0=+0{,}684.5-(34)-(41)+3(42)-(43)-(44)$\\
43.&$0=+1{,}421-(35)-(40)-(42)+3(43)+(45)-(46)$\\
(44.&$0=-1{,}819-\frac52(36)-(42)+\frac92(44)+(45))$\\
45.&$0=+0{,}194.5-(37)+(43)+(44)+3(45)-(46)$\\
46.&$0=-1{,}470.5-(43)-(45)+3(46)-(47)$\\
47.&$0=-0{,}137.5-(46)+3(47)-(48)$\\
48.&$0=-0{,}649.5-(47)+3(48)-(49)$\\
49.&$0=-2{,}460-(48)+3(49)-(50)$\\
50.&$0=-0{,}774.5-(49)+3(50)-(51)$\\
51.&$0=+0{,}020-(50)+3(51).$\\
\end{longtable}
\endgroup

[The normal equations in parentheses correspond to the 8 dependent
condition equations. When solving the equations, the correlates $(7)$, $(13)$, $(15)$,
$(34)$, $(35)$, $(38)$, $(39)$, $(44)$ are to be set equal to zero.]

\par\bigskip
\begin{center}
[5.]\\[4pt]
Condition equations of the second kind.
\end{center}

[Once the triangle misclosures have been eliminated by adjustment, the
condition equations arising from the ratios of the sides are set up.

For the quadrilateral $7.\ 8.\ 10.\,.\,.\,.\,.\,.\ 9$, with 9 chosen as the central point:
\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}r r@{: }r r r l@{}}
\shortstack{in the\\triangle}&\multicolumn{2}{c}{adjusted angles}&$\frac13$ excess&$\log\sin$&correction\quad]\\
7 at&$7$&$66^\circ\ 1'\ 19''{,}151$&$-2''{,}269$&$9{,}960\,8021.983$&$+9.36\{(7.9)-(7.8)\}$\\
&$8$&$66\ \ 39\ \ 58{,}666$&$-2{,}269$&$9{,}962\,9416.342$&$+9.08\{(8.7)-(8.9)\}$\\[4pt]
$9$&$10$&$22\ \ 59\ \ 17{,}428$&$-0{,}794$&$9{,}591\,6628.409$&$+49.63\{(10.7)-(10.9)\}$\\
&$7$&$10\ \ 27\ \ 3{,}217$&$-0{,}794$&$9{,}258\,6108.427$&$+114.15\{(7.9)-(7.10)\}$\\
\end{tabular}
\end{center}
\newpage
\noindent\textbf{ON NETWORK ADJUSTMENT.}\hfill305
\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}r r@{: }r r r l@{}}
$\bigl[$\shortstack{in the\\triangle}&\multicolumn{2}{c}{adjusted angles}&$\frac13$ excess&$\log\sin$&correction\quad]\\
10 at&$8$&$23^\circ\ 11'\ 52''{,}167$&$-1''{,}415$&$9{,}595\,3867.516$&$+49.13\{(8.9)-(8.10)\}$\\
&$10$&$57\ \ 33\ \ 19{,}333$&$-1{,}415$&$9{,}926\,2943.910$&$+13.39\{(10.8)-(10.9)\}$\\
\multicolumn{3}{@{}r}{}&&$9{,}997\,8605.641$&\\
\multicolumn{3}{@{}r}{}&&$0{,}333\,0519.982$&\\
\multicolumn{3}{@{}r}{}&&$9{,}669\,0923.606$&\\
\cline{5-5}
\multicolumn{3}{@{}r}{}&&$+49.229$&\\
\multicolumn{3}{@{}r}{}&&\textnormal{(previously $+57$) [*)]}&\\
\end{tabular}
\end{center}

[Hence the side equation for $7.\ 8.\ 10.\,.\,.\,.\,.\,.\ 9$ is:]
\[
\begin{aligned}
0={}&+49{,}229-9{,}36(7.8)-104{,}79(7.9)+114{,}15(7.10)\\
&-9{,}08(8.7)+58{,}21(8.9)-49{,}13(8.10)\\
&+49{,}63(10.7)-13{,}39(10.8)-36{,}24(10.9).
\end{aligned}
\]

[This equation is transformed as follows. If the adjustment
of a figure requires satisfying a number of angle equations with zero constant
terms and just one side equation, this can be done by adjusting
\textls[120]{a single} equation. This equation is obtained by multiplying
the angle equations by certain factors
and adding them to the side equation. These factors are to be chosen
so that the sum of the squares of the coefficients in the transformed
side equation is a minimum. Thus, take the already adjusted angle equations
for triangles 7, 9, 10:
\[
\begin{aligned}
+(7.9)-(9.7)+(9.8)-(8.9)+(8.7)-(7.8)&=0\\
+(7.9)-(9.7)+(9.10)-(10.9)+(10.7)-(7.10)&=0\\
+(8.9)-(9.8)+(9.10)-(10.9)+(10.8)-(8.10)&=0,
\end{aligned}
\]
Multiplying them by $x,y,z$ and adding them to the side equation above
first gives:
\[
\begin{aligned}
0={}&+49{,}229-(9{,}36+x)(7.8)-(104{,}79-x-y)(7.9)+(114{,}15-y)(7.10)\\
&-(9{,}08-x)(8.7)+(58{,}21-x+z)(8.9)-(49{,}13+z)(8.10)\\
&-(x+y)(9.7)+(x-z)(9.8)+(y+z)(9.10)\\
&+(49{,}63+y)(10.7)-(13{,}39-z)(10.8)-(36{,}24+y+z)(10.9),
\end{aligned}
\]
\par\smallskip
\noindent\rule{0.25\textwidth}{0.4pt}\par
{\footnotesize
[*) The value in parentheses, $+57$, is obtained by calculating the side equation using
the observed angles in Art. 3.]\par}
\vfill
\noindent\textsc{IX.}\hfill39
\newpage
\noindent306\hfill\textbf{POSTHUMOUS PAPERS.}\par\medskip
\noindent and if we now minimize the sum of the squares of the coefficients
of the corrections, then
\[
\begin{aligned}
6x+2y-2z&=+162{,}7\\
2x+6y+2z&=+133{,}1\\
-2x+2y+6z&=-130{,}2
\end{aligned}
\]
must hold.] We obtain
\[
\begin{aligned}
x&=+7{,}76\\
y&=+29{,}21\\
z&=-28{,}85,
\end{aligned}
\]
and hence the corrected condition equation:
\[
\begin{aligned}
\mathrm{I.}\quad 0={}&+49{,}229-17{,}12(7.8)-67{,}82(7.9)+84{,}94(7.10)\\
&-1{,}32(8.7)+21{,}60(8.9)-20{,}28(8.10)\\
&-36{,}97(9.7)+36{,}61(9.8)+0{,}36(9.10)\\
&+78{,}84(10.7)-42{,}24(10.8)-36{,}60(10.9).
\end{aligned}
\]

[In what follows, only the original and transformed side equations
are given. The heading always identifies the figure to which the side equation
belongs and the triangles whose angle equations are used
to transform it. The triangle numbers are written in place of the factors
$x,y,z$.]

\par\bigskip
\begin{center}
$10.\ 12.\ 15\ .\,.\,.\,.\,.\ 13;$ triangles 13, 16, 19.
\end{center}
\[
\begin{aligned}
0={}&-52{,}512+149{,}57(10.12)-153{,}88(10.13)+4{,}31(10.15)\\
\text{\scriptsize(previously $+25$)}\quad&+39{,}11(12.10)-79{,}64(12.13)+40{,}53(12.15)\\
&+31{,}90(15.10)+275{,}39(15.12)-307{,}29(15.13).
\end{aligned}
\]
We obtain
\[
13=-10{,}99,\qquad16=-10{,}52,\qquad19=+69{,}91,
\]
and hence the supplemented condition equation:
\[
\begin{aligned}
\mathrm{II.}\quad 0={}&-52{,}512+138{,}58(10.12)-153{,}41(10.13)+14{,}83(10.15)\\
&+50{,}10(12.10)-160{,}54(12.13)+110{,}44(12.15)\\
&-0{,}47(13.10)+80{,}90(13.12)-80{,}43(13.15)\\
&+21{,}38(15.10)+205{,}48(15.12)-226{,}86(15.13).
\end{aligned}
\]

\newpage
\noindent\textbf{ON NETWORK ADJUSTMENT.}\hfill307
\begin{center}
$10.\ 14.\ 15\ .\,.\,.\,.\,.\ 13;$ triangles 15, 16, 20.
\end{center}
\[
\begin{aligned}
0={}&-24{,}795+19{,}85(10.13)-24{,}16(10.14)+4{,}31(10.15)\\
\text{\scriptsize(previously $-3$)}\quad&-28{,}59(14.10)+36{,}11(14.13)-7{,}52(14.15)\\
&+31{,}90(15.10)-60{,}96(15.13)+29{,}06(15.14).
\end{aligned}
\]
We obtain
\[
15=+2{,}02,\qquad16=-12{,}98,\qquad20=+17{,}28,
\]
and hence the supplemented condition equation:
\[
\begin{aligned}
\mathrm{III.}\quad0={}&-24{,}795+8{,}89(10.13)-26{,}18(10.14)+17{,}29(10.15)\\
&+10{,}96(13.10)+19{,}30(13.14)-30{,}26(13.15)\\
&-26{,}57(14.10)+16{,}81(14.13)+9{,}76(14.15)\\
&+18{,}92(15.10)-30{,}70(15.13)+11{,}78(15.14).
\end{aligned}
\]

\par\bigskip
\begin{center}
$15.\ 17.\ 21\ .\,.\,.\,.\,.\ 16;$ triangles 22, 23, 38.
\end{center}
\[
\begin{aligned}
0={}&+244{,}621+161{,}39(15.16)-157{,}83(15.17)-3{,}56(15.21)\\
\text{\scriptsize(previously $-136$)}\quad&-5{,}33(17.15)+26{,}82(17.16)-21{,}49(17.21)\\
&+43{,}59(21.15)-543{,}19(21.16)+499{,}60(21.17).
\end{aligned}
\]
We obtain
\[
22=-114{,}19,\qquad23=-15{,}66,\qquad38=+214{,}69,
\]
and hence the supplemented condition equation:
\[
\begin{aligned}
\mathrm{IV.}\quad0={}&+244{,}621+31{,}54(15.16)-43{,}64(15.17)+12{,}10(15.21)\\
&+129{,}85(16.15)+100{,}50(16.17)-230{,}35(16.21)\\
&-119{,}52(17.15)-73{,}68(17.16)+193{,}20(17.21)\\
&+27{,}93(21.15)-312{,}84(21.16)+284{,}91(21.17).
\end{aligned}
\]

\par\bigskip
\begin{center}
$15.\ 18.\ 21\ .\,.\,.\,.\,.\ 17;$ triangles 24, 25, 39.
\end{center}
\[
\begin{aligned}
0={}&-153{,}010+52{,}46(15.17)-51{,}72(15.18)-0{,}74(15.21)\\
\text{\scriptsize(previously $-114$)}\quad&-25{,}59(18.15)+31{,}52(18.17)-5{,}93(18.21)\\
&+39{,}28(21.15)-114{,}35(21.17)+75{,}07(21.18).
\end{aligned}
\]
We obtain
\[
24=-14{,}27,\qquad25=-17{,}47,\qquad39=+36{,}75,
\]
\par\smallskip\noindent\hfill$39^\ast$
\newpage
\noindent308\hfill\textbf{POSTHUMOUS PAPERS.}\par\medskip
\noindent and hence the supplemented condition equation:
\[
\begin{aligned}
\mathrm{V.}\quad0={}&-153{,}010+20{,}72(15.17)-37{,}45(15.18)+16{,}73(15.21)\\
&+31{,}74(17.15)+22{,}48(17.18)-54{,}22(17.21)\\
&-39{,}86(18.15)+9{,}04(18.17)+30{,}82(18.21)\\
&+21{,}81(21.15)-60{,}13(21.17)+38{,}32(21.18).
\end{aligned}
\]

\par\bigskip
\begin{center}
$10.\ 14.\ 16.\ 21.\ 20.\ 19\ .\,.\,.\,.\,.\ 15;$ triangles 17, 21, 23, 29, 27, 18.
\end{center}
\[
\begin{aligned}
0={}&+51{,}578+27{,}57(10.14)-44{,}56(10.15)+16{,}99(10.19)\\
\text{\scriptsize(previously $+52$)}\quad&+6{,}33(14.10)-9{,}97(14.15)+3{,}64(14.16)\\
&+2{,}06(16.14)-17{,}01(16.15)+14{,}95(16.21)\\
&-0{,}09(19.10)-18{,}72(19.15)+18{,}81(19.20)\\
&-27{,}13(20.15)+25{,}24(20.19)+1{,}89(20.21)\\
&-61{,}19(21.15)+43{,}59(21.16)+17{,}60(21.20).
\end{aligned}
\]
We obtain
\[
\begin{gathered}
17=-7{,}40,\quad21=+2{,}09,\quad23=+10{,}93,\\
29=-5{,}71,\quad27=-3{,}16,\quad18=+3{,}63,
\end{gathered}
\]
and hence the supplemented condition equation:
\[
\begin{aligned}
\mathrm{VI.}\quad0={}&+51{,}578+20{,}17(10.14)-33{,}53(10.15)+13{,}36(10.19)\\
&+13{,}73(14.10)-19{,}46(14.15)+5{,}73(14.16)\\
&-11{,}03(15.10)+9{,}49(15.14)+8{,}84(15.16)\\
&\qquad\quad+6{,}79(15.19)+2{,}55(15.20)-16{,}64(15.21)\\
&-0{,}03(16.14)-25{,}85(16.15)+25{,}88(16.21)\\
&+3{,}54(19.10)-25{,}51(19.15)+21{,}97(19.20)\\
&-29{,}68(20.15)+22{,}08(20.19)+7{,}60(20.21)\\
&-44{,}55(21.15)+32{,}66(21.16)+11{,}89(21.20).
\end{aligned}
\]

\par\bigskip
\begin{center}
$15.\ 20.\ 23\ .\,.\,.\,.\,.\ 25;$ triangles 31, 35, 40.
\end{center}
\[
\begin{aligned}
0={}&-76{,}113+36{,}33(15.20)+255{,}65(15.23)-291{,}98(15.25)\\
\text{\scriptsize(previously $-185$)}\quad&-6{,}66(20.15)-197{,}84(20.23)+204{,}50(20.25)\\
&+1{,}36(23.15)-22{,}92(23.20)+21{,}56(23.25).
\end{aligned}
\]
We obtain
\[
31=-19{,}16,\qquad35=+119{,}26,\qquad40=-93{,}01,
\]
\newpage
\noindent\textbf{ON NETWORK ADJUSTMENT.}\hfill309\par\medskip
\noindent and hence the supplemented condition equation:
\[
\begin{aligned}
\mathrm{VII.}\quad0={}&-76{,}113+17{,}17(15.20)+136{,}39(15.23)-153{,}56(15.25)\\
&+12{,}50(20.15)-104{,}83(20.23)+92{,}33(20.25)\\
&+120{,}62(23.15)-115{,}93(23.20)-4{,}69(23.25)\\
&-138{,}42(25.15)+112{,}17(25.20)+26{,}25(25.23).
\end{aligned}
\]

\par\bigskip
\begin{center}
$15.\ 23.\ 24\ .\,.\,.\,.\,.\ 22;$ triangles 32, 33, 41.
\end{center}
\[
\begin{aligned}
0={}&+63{,}032-149{,}58(15.22)+80{,}92(15.23)+68{,}66(15.24)\\
\text{\scriptsize(previously $+98$)}\quad&+29{,}24(23.15)-56{,}45(23.22)+27{,}21(23.24)\\
&+25{,}29(24.15)-55{,}27(24.22)+29{,}98(24.23).
\end{aligned}
\]
We obtain
\[
32=-18{,}79,\qquad33=+16{,}52,\qquad41=-0{,}49,
\]
and hence the supplemented condition equation:
\[
\begin{aligned}
\mathrm{VIII.}\quad0={}&+63{,}032-114{,}27(15.22)+62{,}13(15.23)+52{,}14(15.24)\\
&-35{,}31(22.15)+18{,}30(22.23)+17{,}01(22.24)\\
&+48{,}03(23.15)-74{,}75(23.22)+26{,}72(23.24)\\
&+41{,}81(24.15)-72{,}28(24.22)+30{,}47(24.23).
\end{aligned}
\]

\par\bigskip
\begin{center}
$19.\ 20.\ 23.\ 22\ .\,.\,.\,.\,.\ 15;$ triangles 27, 30, 32, 28.
\end{center}
\[
\begin{aligned}
0={}&-25{,}870+16{,}89(19.15)-18{,}81(19.20)+1{,}92(19.22)\\
\text{\scriptsize(previously $-17$)}\quad&+29{,}51(20.15)-25{,}24(20.19)-4{,}27(20.23)\\
&+1{,}39(22.15)+16{,}07(22.19)-17{,}46(22.23)\\
&-51{,}25(23.15)+22{,}01(23.20)+29{,}24(23.22).
\end{aligned}
\]
We obtain
\[
27=+3{,}33,\quad30=+11{,}16,\quad32=-16{,}71,\quad28=-11{,}62,
\]
and hence the supplemented condition equation:
\[
\begin{aligned}
\mathrm{IX.}\quad0={}&-25{,}870+8{,}29(15.19)+14{,}49(15.20)+5{,}09(15.22)\\
&\qquad\quad-27{,}87(15.23)\\
&+8{,}60(19.15)-22{,}14(19.20)+13{,}54(19.22)\\
&+15{,}02(20.15)-21{,}91(20.19)+6{,}89(20.23)\\
&-3{,}70(22.15)+4{,}45(22.19)-0{,}75(22.23)\\
&-23{,}38(23.15)+10{,}85(23.20)+12{,}53(23.22).
\end{aligned}
\]

\newpage
\noindent310\hfill\textbf{POSTHUMOUS PAPERS.}
\begin{center}
$15.\ 25.\ 27.\ 24\ .\,.\,.\,.\,.\ 23;$ triangles 35, 43, 42, 34.
\end{center}
\[
\begin{aligned}
0={}&+332{,}394-289{,}80(15.23)+255{,}65(15.25)+34{,}15(15.24)\\
\text{\scriptsize(previously $+36$)}\quad&+5{,}70(24.15)-9{,}98(24.23)+4{,}28(24.27)\\
&+0{,}37(25.15)-29{,}27(25.23)+28{,}90(25.27)\\
&-371{,}54(27.23)+347{,}95(27.25)+23{,}59(27.24).
\end{aligned}
\]
We obtain
\[
35=-48{,}79,\quad43=+85{,}19,\quad42=-26{,}30,\quad34=+26{,}35,
\]
and hence the supplemented condition equation:
\[
\begin{aligned}
\mathrm{X.}\quad0={}&+332{,}394-214{,}66(15.23)+7{,}80(15.24)+206{,}86(15.25)\\
&-75{,}14(23.15)+52{,}65(23.24)+133{,}98(23.25)\\
&\qquad\quad-111{,}49(23.27)\\
&+32{,}05(24.15)-62{,}63(24.23)+30{,}58(24.27)\\
&+49{,}16(25.15)-163{,}25(25.23)+114{,}09(25.27)\\
&-260{,}05(27.23)-2{,}71(27.24)+262{,}76(27.25).
\end{aligned}
\]

\par\bigskip
\begin{center}
$15.\ 23.\ 27.\ 26\ .\,.\,.\,.\,.\ 24;$ triangles 34, 42, 44, 36.
\end{center}
\[
\begin{aligned}
0={}&-305{,}978+34{,}15(15.23)-283{,}83(15.24)+249{,}68(15.26)\\
\text{\scriptsize(previously $-268$)}\quad&+6{,}24(23.15)-18{,}52(23.24)+12{,}28(23.27)\\
&+13{,}99(26.15)-16{,}19(26.24)+2{,}20(26.27)\\
&+23{,}59(27.23)-171{,}12(27.24)+147{,}53(27.26).
\end{aligned}
\]
We obtain, [taking into account that the correction occurring in XI and in
the following condition equation XII, namely \((24.26)\), has
weight \(\frac{1}{2}\)]
\[
34=-26{,}82,\quad42=+17{,}56,\quad44=-2{,}46,\quad36=+48{,}60,
\]
and hence the supplemented condition equation:
\[
\begin{aligned}
\mathrm{XI.}\quad0={}&-305{,}978+7{,}33(15.23)-208{,}41(15.24)+201{,}08(15.26)\\
&+33{,}06(23.15)-62{,}90(23.24)+29{,}84(23.27)\\
&-75{,}42(24.15)+44{,}38(24.23)+102{,}12\frac{(24.26)}{2}\\
&\qquad\quad-20{,}02(24.27)\\
&+62{,}59(26.15)-67{,}25(26.24)+4{,}66(26.27)\\
&+6{,}03(27.23)-151{,}10(27.24)+145{,}07(27.26).
\end{aligned}
\]

\newpage
\noindent\textbf{ON NETWORK ADJUSTMENT.}\hfill311
\begin{center}
$23.\ 24.\ 26.\ 25\ .\,.\,.\,.\,.\ 27;$ triangles 42, 44, 45, 43.
\end{center}
\[
\begin{aligned}
0={}&+10{,}719-12{,}28(23.24)+25{,}51(23.25)-13{,}23(23.27)\\
\text{\scriptsize(previously $+39$)}\quad&-4{,}28(24.23)-0{,}79(24.26)+5{,}07(24.27)\\
&-28{,}90(25.23)+16{,}37(25.26)+12{,}53(25.27)\\
&-2{,}20(26.24)+5{,}83(26.25)-3{,}63(26.27).
\end{aligned}
\]
We obtain
\[
42=-5{,}14,\quad44=-3{,}53,\quad45=+5{,}92,\quad43=-17{,}05,
\]
and hence the supplemented condition equation:
\[
\begin{aligned}
\mathrm{XII.}\quad0={}&+10{,}719-7{,}14(23.24)+8{,}46(23.25)-1{,}32(23.27)\\
&-9{,}42(24.23)+5{,}48\frac{(24.26)}{2}+6{,}68(24.27)\\
&-11{,}85(25.23)+10{,}45(25.26)+1{,}40(25.27)\\
&-5{,}73(26.24)+11{,}75(26.25)-6{,}02(26.27)\\
&-11{,}91(27.23)-1{,}61(27.24)+11{,}13(27.25)\\
&\qquad\quad+2{,}39(27.26).
\end{aligned}
\]

\begin{center}
\textbf{[6.]}\par\medskip
[Normal equations corresponding to the side equations.]
\end{center}

[The condition equations of the preceding article are connected by
shared corrections as follows:
\begin{center}
\begin{tabular}{rcl}
I    & with & none\\
II   & \guillemotright & III, VI\\
III  & \guillemotright & II, VI\\
IV   & \guillemotright & V, VI\\
V    & \guillemotright & IV, VI\\
VI   & \guillemotright & II, III, IV, V, VII, IX\\
VII  & \guillemotright & VI, VIII, IX, X, XI, XII\\
VIII & \guillemotright & VII, IX, X, XI, XII\\
IX   & \guillemotright & VI, VII, VIII, X, XI\\
X    & \guillemotright & VII, VIII, IX, XI, XII\\
XI   & \guillemotright & VII, VIII, IX, X, XII\\
XII  & \guillemotright & VII, VIII, X, XI.
\end{tabular}
\end{center}

\medskip
\noindent312\hfill\textbf{POSTHUMOUS PAPERS.}\par\medskip
From the 12 condition equations derived from the ratios of the sides,
the following expressions for the corrections result, if $A$, $B$,
$\ldots$, $M$ denote the correlates of equations I, II, $\ldots$, XII:
\[
\begin{array}[t]{r@{\,=\,}r}
(7\mathpunct{.}8) & -17{,}12\,A\\
(7\mathpunct{.}9) & -67{,}82\,A\\
(7\mathpunct{.}10) & +84{,}94\,A\\
(8\mathpunct{.}7) & -1{,}32\,A\\
\multicolumn{2}{c}{\text{etc.}}
\end{array}
\qquad
\begin{array}[t]{r@{\,=\,}r@{\;}r@{\;}r}
(10\mathpunct{.}12) & +138{,}58\,B & &\\
(10\mathpunct{.}13) & -153{,}41\,B & +8{,}89\,C &\\
(10\mathpunct{.}14) & \multicolumn{1}{c}{\ast} & -26{,}18\,C & +20{,}17\,F\\
(10\mathpunct{.}15) & +14{,}83\,B & +17{,}29\,C & -33{,}53\,F\\
(10\mathpunct{.}19) & \multicolumn{1}{c}{\ast} & \multicolumn{1}{c}{\ast} & +13{,}36\,F\\
\multicolumn{4}{c}{\text{etc.}}
\end{array}
\]

Substituting these values of the corrections into the condition equations
gives the normal equations:]

\begin{landscape}
\begingroup
\setlength{\arraycolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.45}
\[
\begin{array}{r@{\;}r*{7}{r}}
0={} & +49{,}229 & +25034{,}2\,A & & & & & &\\[1em]
0={} & -52{,}512 & +190599\,B & +8690{,}5\,C & \multicolumn{1}{c}{\ast} & \multicolumn{1}{c}{\ast} & -733{,}0\,F & &\\
0={} & -24{,}795 & +8690{,}5\,B & +4994{,}7\,C & \multicolumn{1}{c}{\ast} & \multicolumn{1}{c}{\ast} & -1759{,}42\,F & &\\
0={} & +244{,}621 & \multicolumn{1}{c}{\ast} & \multicolumn{1}{c}{\ast} & +319933\,D & -31493\,E & -20702{,}3\,F & &\\
0={} & -153{,}010 & \multicolumn{1}{c}{\ast} & \multicolumn{1}{c}{\ast} & -31493\,D & +14744{,}5\,E & -1250{,}04\,F & &\\
0={} & +51{,}578 & -733{,}0\,B & -1759{,}42\,C & -20702{,}3\,D & -1250{,}04\,E & +10026{,}51\,F & -327{,}22\,G & -1542{,}13\,I
\\[1.5em]
0={} & -76{,}113 & -327{,}22\,F & +122589\,G & +14267{,}2\,H & -8163{,}9\,I & -81824\,K & +4987{,}3\,L & -350{,}74\,M\\
0={} & +63{,}032 & \multicolumn{1}{c}{\ast} & +14267{,}2\,G & +38017\,H & -4255{,}8\,I & -15700\,K & -12305{,}1\,L & -477{,}81\,M\\
0={} & -25{,}870 & -1542{,}13\,F & -8163{,}9\,G & -4255{,}8\,H & +3438{,}56\,I & +7739{,}4\,K & -977{,}22\,L & \multicolumn{1}{c}{\ast}\\
0={} & +332{,}394 & \multicolumn{1}{c}{\ast} & -81824\,G & -15700\,H & +7739{,}4\,I & +312374\,K & -19289{,}1\,L & +9819{,}25\,M\\
0={} & -305{,}978 & \multicolumn{1}{c}{\ast} & +4987{,}3\,G & -12305{,}1\,H & -977{,}22\,I & -19289{,}1\,K & +160725\,L & +1292{,}98\,M\\
0={} & +10{,}719 & \multicolumn{1}{c}{\ast} & -350{,}74\,G & -477{,}81\,H & \multicolumn{1}{c}{\ast} & +9819{,}25\,K & +1292{,}98\,L & +1020{,}37\,M.
\end{array}
\]
\endgroup
\end{landscape}

\clearpage
\begin{center}
\textbf{[7.]}\par\medskip
[The corrections.]
\end{center}

[The 4 rounds of alternating adjustment in 2 groups, in which first only
the angle equations were taken into account, then only the side equations modified
as a result, then once more the corrected angle equations, and so on, yielded
the following corrections:]

\medskip
\noindent\textbf{ON NETWORK ADJUSTMENT.}\hfill313\par
\begin{center}
\small
\setlength{\arraycolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.04}
$\begin{array}[t]{r@{\,=\,}r}
(1\mathpunct{.}3)&-0^{\prime\prime}{,}225\\
(1\mathpunct{.}2)&+0{,}225\\[.55em]
(2\mathpunct{.}1)&-0{,}225\\
(2\mathpunct{.}3)&+0{,}267\\
(2\mathpunct{.}4)&-0{,}042\\[.55em]
(3\mathpunct{.}4)&+0{,}337\\
(3\mathpunct{.}2)&-0{,}267\\
(3\mathpunct{.}5)&-0{,}310\\
(3\mathpunct{.}1)&+0{,}225\\
(3\mathpunct{.}6)&+0{,}015\\[.55em]
(4\mathpunct{.}3)&-0{,}337\\
(4\mathpunct{.}8)&+0{,}073\\
(4\mathpunct{.}7)&-0{,}061\\
(4\mathpunct{.}5)&+0{,}283\\
(4\mathpunct{.}2)&+0{,}042\\[.55em]
(5\mathpunct{.}6)&-0{,}015\\
(5\mathpunct{.}3)&+0{,}310\\
(5\mathpunct{.}4)&-0{,}283\\
(5\mathpunct{.}7)&-0{,}012\\[.55em]
(6\mathpunct{.}3)&-0{,}015\\
(6\mathpunct{.}5)&+0{,}015\\[.55em]
(7\mathpunct{.}4)&+0{,}061\\
(7\mathpunct{.}8)&+0{,}183\\
(7\mathpunct{.}10)&-0{,}395\\
(7\mathpunct{.}9)&+0{,}139\\
(7\mathpunct{.}5)&+0{,}012\\[.55em]
(8\mathpunct{.}10)&+0{,}176\\
(8\mathpunct{.}9)&+0{,}044\\
(8\mathpunct{.}7)&-0{,}146\\
(8\mathpunct{.}4)&-0{,}073\\[.55em]
(9\mathpunct{.}8)&-0{,}160\\
(9\mathpunct{.}10)&+0{,}212\\
(9\mathpunct{.}11)&-0{,}122\\
(9\mathpunct{.}7)&+0{,}070
\end{array}\quad
\begin{array}[t]{r@{\,=\,}r}
(10\mathpunct{.}8)&-0^{\prime\prime}{,}051\\
(10\mathpunct{.}19)&-1{,}046\\
(10\mathpunct{.}15)&+0{,}214\\
(10\mathpunct{.}14)&+0{,}542\\
(10\mathpunct{.}13)&-0{,}210\\
(10\mathpunct{.}12)&+0{,}321\\
(10\mathpunct{.}11)&+0{,}301\\
(10\mathpunct{.}9)&-0{,}140\\
(10\mathpunct{.}7)&+0{,}069\\[.55em]
(11\mathpunct{.}9)&+0{,}122\\
(11\mathpunct{.}10)&-0{,}301\\
(11\mathpunct{.}12)&+0{,}179\\[.55em]
(12\mathpunct{.}11)&-0{,}179\\
(12\mathpunct{.}10)&-0{,}312\\
(12\mathpunct{.}13)&+0{,}113\\
(12\mathpunct{.}15)&+0{,}378\\[.55em]
(13\mathpunct{.}10)&+0{,}295\\
(13\mathpunct{.}15)&-0{,}304\\
(13\mathpunct{.}14)&+0{,}125\\
(13\mathpunct{.}12)&-0{,}117\\[.55em]
(14\mathpunct{.}13)&+0{,}046\\
(14\mathpunct{.}10)&-0{,}806\\
(14\mathpunct{.}15)&+0{,}237\\
(14\mathpunct{.}16)&+0{,}525\\[.55em]
(15\mathpunct{.}10)&-0{,}020\\
(15\mathpunct{.}19)&-0{,}136\\
(15\mathpunct{.}26)&-0{,}401\\
(15\mathpunct{.}24)&-0{,}180\\
(15\mathpunct{.}22)&+0{,}399\\
(15\mathpunct{.}23)&+0{,}093\\
(15\mathpunct{.}25)&-0{,}320\\
(15\mathpunct{.}20)&+0{,}625\\
(15\mathpunct{.}21)&+0{,}318\\
(15\mathpunct{.}18)&+0{,}108\\
(15\mathpunct{.}17)&+0{,}304\\
(15\mathpunct{.}16)&-0{,}301\\
(15\mathpunct{.}14)&-0{,}131
\end{array}\quad
\begin{array}[t]{r@{\,=\,}r}
(15\mathpunct{.}12)&-0^{\prime\prime}{,}361\\
(15\mathpunct{.}13)&+0{,}001\\[.55em]
(16\mathpunct{.}14)&-0{,}528\\
(16\mathpunct{.}15)&+0{,}359\\
(16\mathpunct{.}21)&+0{,}548\\
(16\mathpunct{.}17)&-0{,}379\\[.55em]
(17\mathpunct{.}16)&+0{,}386\\
(17\mathpunct{.}15)&+0{,}225\\
(17\mathpunct{.}21)&-0{,}620\\
(17\mathpunct{.}18)&+0{,}008\\[.55em]
(18\mathpunct{.}17)&+0{,}338\\
(18\mathpunct{.}15)&-0{,}958\\
(18\mathpunct{.}21)&+0{,}620\\[.55em]
(19\mathpunct{.}22)&-0{,}207\\
(19\mathpunct{.}20)&-1{,}176\\
(19\mathpunct{.}15)&+0{,}346\\
(19\mathpunct{.}10)&+1{,}037\\[.55em]
(20\mathpunct{.}23)&+0{,}118\\
(20\mathpunct{.}25)&+0{,}448\\
(20\mathpunct{.}21)&-0{,}954\\
(20\mathpunct{.}15)&-0{,}242\\
(20\mathpunct{.}19)&+0{,}630\\[.55em]
(21\mathpunct{.}15)&+0{,}148\\
(21\mathpunct{.}20)&+0{,}946\\
(21\mathpunct{.}18)&+0{,}140\\
(21\mathpunct{.}17)&-0{,}496\\
(21\mathpunct{.}16)&-0{,}738\\[.55em]
(22\mathpunct{.}24)&-0{,}256\\
(22\mathpunct{.}23)&+0{,}152\\
(22\mathpunct{.}15)&-0{,}317\\
(22\mathpunct{.}19)&+0{,}421\\[.55em]
(23\mathpunct{.}27)&+0{,}479\\
(23\mathpunct{.}25)&-0{,}462\\
(23\mathpunct{.}20)&-0{,}048
\end{array}\quad
\begin{array}[t]{r@{\,=\,}r}
(23\mathpunct{.}15)&-0^{\prime\prime}{,}182\\
(23\mathpunct{.}22)&+0{,}013\\
(23\mathpunct{.}24)&+0{,}201\\[.55em]
(24\mathpunct{.}26)&-0{,}472\\
(24\mathpunct{.}27)&+0{,}500\\
(24\mathpunct{.}23)&-0{,}183\\
(24\mathpunct{.}22)&+0{,}282\\
(24\mathpunct{.}15)&-0{,}482\\[.55em]
(25\mathpunct{.}26)&+0{,}260\\
(25\mathpunct{.}23)&+0{,}523\\
(25\mathpunct{.}27)&-0{,}960\\
(25\mathpunct{.}28)&+0{,}648\\
(25\mathpunct{.}20)&-0{,}318\\
(25\mathpunct{.}15)&-0{,}153\\[.55em]
(26\mathpunct{.}27)&-0{,}676\\
(26\mathpunct{.}25)&-0{,}353\\
(26\mathpunct{.}24)&+0{,}097\\
(26\mathpunct{.}15)&+0{,}934\\[.55em]
(27\mathpunct{.}29)&-0{,}547\\
(27\mathpunct{.}28)&-0{,}100\\
(27\mathpunct{.}25)&+0{,}484\\
(27\mathpunct{.}23)&+0{,}068\\
(27\mathpunct{.}24)&-0{,}898\\
(27\mathpunct{.}26)&+0{,}993\\[.55em]
(28\mathpunct{.}27)&+0{,}101\\
(28\mathpunct{.}29)&-0{,}310\\
(28\mathpunct{.}30)&+0{,}857\\
(28\mathpunct{.}25)&-0{,}648\\[.55em]
(29\mathpunct{.}31)&-1{,}373\\
(29\mathpunct{.}30)&+0{,}516\\
(29\mathpunct{.}28)&+0{,}310\\
(29\mathpunct{.}27)&+0{,}547\\[.55em]
(30\mathpunct{.}31)&+0{,}570\\
(30\mathpunct{.}32)&+0{,}803\\
(30\mathpunct{.}28)&-0{,}857
\end{array}$
\end{center}
\noindent\footnotesize IX.\hfill40\normalsize

\newpage
\noindent314\hfill\textbf{POSTHUMOUS PAPERS.}\par\medskip
\begin{center}
\small
\setlength{\arraycolsep}{1.5pt}
$\begin{array}[t]{r@{\,=\,}r}
(30\mathpunct{.}29)&-0^{\prime\prime}{,}516
\end{array}\quad
\begin{array}[t]{r@{\,=\,}r}
(31\mathpunct{.}33)&-0^{\prime\prime}{,}261\\
(31\mathpunct{.}32)&-0{,}542\\
(31\mathpunct{.}30)&-0{,}570\\
(31\mathpunct{.}29)&+1{,}373
\end{array}\quad
\begin{array}[t]{r@{\,=\,}r}
(32\mathpunct{.}31)&+0^{\prime\prime}{,}542\\
(32\mathpunct{.}33)&+0{,}261\\
(32\mathpunct{.}30)&-0{,}803
\end{array}\quad
\begin{array}[t]{r@{\,=\,}r}
(33\mathpunct{.}32)&-0^{\prime\prime}{,}261\\
(33\mathpunct{.}31)&+0{,}261.
\end{array}$
\end{center}

[For each station the sum of the corrections is zero. At station 24,
however, it should be noted that the direction correction $(24\mathpunct{.}26)$
has weight $\frac{1}{4}$.

The mean error of a direction is therefore]
\[
\mathop{\vcenter{\hbox{\Large$\surd$}}}\nolimits\frac{31{,}332385}{55}
=\pm0^{\prime\prime}{,}7548.
\]

[If the angle corrections are formed from the direction corrections and used
to correct the observed angle values of Art.\ 3, one obtains the adjusted triangle
angles compiled in the following table.]

\begin{center}\textbf{[8.]}\par\medskip
\textbf{Adjusted values.}\end{center}
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.02}
\end{center}
\clearpage
\noindent\textbf{ON NETWORK ADJUSTMENT.}\hfill315
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.02}
%
\end{center}

[The connection to the side 21 (Hamburg)---Hohenhorn, whose logarithm
is $4{,}431\,0013$, is established by the following triangles.]

\begin{center}\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.04}
%
\end{center}

\clearpage
\noindent\textbf{ON NETWORK ADJUSTMENT.}\hfill317
\begin{center}\textbf{[9.]}\par\medskip
\textbf{[The azimuths of the sides of the spheroidal and plane systems of triangles.]}\end{center}
\begin{center}\footnotesize\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.05}
%
\end{center}
\clearpage
\noindent318\hfill\textbf{POSTHUMOUS PAPERS AND CORRESPONDENCE.}
\begin{center}\footnotesize\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.05}
%
\end{center}

[The azimuth of the side Göttingen,
Sternwarte (theodolite site used in 1823)---Nördliches Meridianzeichen served to orient the triangulation network.]
\begin{center}\rule{.23\linewidth}{.35pt}\end{center}

\clearpage
\noindent\textbf{ON NETWORK ADJUSTMENT.}\hfill319
\begin{center}\textbf{[10.]}\par\medskip
\textbf{[Correspondence on Network Adjustment.]}\end{center}

\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 2 November 1823.\end{center}

.\ .\ .\ .\ .\ .\ I have now completed the laborious adjustment of all my
measurements from 1821---1823, as far as the principal triangles are concerned,
so that both the sums of the angles in the individual triangles and the ratios of
the sides in the crossed quadrilaterals and pentagons now agree exactly, in
accordance with the strict principles of the calculus of probabilities, sine
ira et studio, and without any arbitrariness. It does not seem that the latter
can be said of the measurements of other geodesists. In the entire system
there are 76 directions, i.e. 38, each measured both ways. For \textls[120]{none}
of them did the adjustment amount to $1^{\prime\prime}$. The largest is
$0^{\prime\prime}{,}813$ for the direction from Nindorf to Hamburg, where
pointing at the Michaelisthurm was always very difficult in the smoke-like haze
and with the phase error. The next largest is $0^{\prime\prime}{,}788$ for the
direction from Lüneburg to Wilsede. There the target was a heliotrope light,
but the mounting on a wooden tripod in the lantern of the tower was certainly
less solid than on stone pedestals, and the observer's weight may have affected
the instrument as he changed position. The \textls[120]{mean} error of all the
directions, in the sense used in my Theoria Combinationis, is $0^{\prime\prime}{,}486$.

In the entire system there are 26 triangles in which I measured all
the angles. The greatest error in the sum of the angles is now $2^{\prime\prime}{,}175$
in the triangle Nindorf-Hamburg-Timpenberg, for which the direction from
Nindorf to Hamburg may be chiefly to blame. The next greatest error, as
mentioned above, is in the triangle Brocken-Hohehagen-Hils. It amounts
to $1^{\prime\prime}{,}806$, and the direction from Hils to Brocken is now
likely to be chiefly to blame.
\par\medskip
.\ .\ .\ .\ .\ .

\clearpage
\noindent320\hfill\textbf{CORRESPONDENCE.}
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Zeven, 6 July 1824.\end{center}

\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont\textsuperscript{*})}}
\makeatother
.\ .\ .\ .\ .\ .\ The new measurements from 1823 [have] produced some
changes in the entire system, albeit very small ones\footnote{In my current calculation I have also used \textsc{Walbeck}'s flattening \textls[120]{exactly}, whereas in the previous one, as you know, an oversight led to a discrepancy, albeit an extremely small one.}.
\par\medskip
.\ .\ .\ .\ .\ .
\endgroup

\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 14 May 1826.\end{center}

.\ .\ .\ .\ .\ .\ I have spent a considerable time adjusting my system
of angles. Since I wanted to rule out all arbitrariness, this was very arduous
work, for everything is interconnected and in a sense the measurements in
Jever affect those in Göttingen. Perhaps no one has ever carried out so
complicated an elimination, involving 55 equations and as many unknowns.
Today I finished it, so that now all 150 directions contained in the system
have been adjusted with the smallest possible changes to agree exactly with
one another. Among the 150, five had to be changed by more than $1^{\prime\prime}$
(the largest changes are $1^{\prime\prime}{,}373$, namely Garlste-Varel and
Varel-Garlste), and the so-called mean direction error comes to
$0^{\prime\prime}{,}755$, much larger than the close agreement among the
measurements at each station would allow. I can therefore have no doubt
that lateral refraction occurs in the flat regions. In the higher regions
the adjustments are always much smaller. ---

It was tedious work to prepare all the measurements carefully first,
since I wanted to neglect nothing and, for consistency, the small reductions
had to be included throughout. As far as I know, \textsc{Bessel} was the first
to speak publicly of the reduction due to the difference between the angle
of the shortest line and that of the vertical plane. He considered only the case in which the points
lie on the surface of the spheroid:
\clearpage
\noindent\textbf{ON NETWORK ADJUSTMENT.}\hfill321\par\medskip
\noindent This reduction usually amounts to only a couple of thousandths of
an arcsecond. Once I decided to include it, however, I could not pass over another
that is usually much larger (though still insignificant) and arises because
points lying on one and the same vertical line do not appear in one and the same
vertical plane, giving rise to a reduction that depends on height. This always
has the opposite sign to \textsc{Bessel}'s correction and is always larger even
at moderate heights, often 4 or 8 times as large, so that the former correction
is always cancelled and far surpassed. The largest amount in my system is
from Lichtenberg to Brocken, where it comes to $-0^{\prime\prime}{,}041$. --- The
exact calculation of the 51 triangles themselves will now be an easy task.
\par\medskip
.\ .\ .\ .\ .\ .

Today I also took a further look at the system of \textsc{Krayenhoff}'s
triangles in the interior of Holland. I see more and more how little cause
I have to worry about my largest direction error of $1^{\prime\prime}{,}4$.
If one examines \textsc{Krayenhoff}'s measurements superficially, i.e. checks
the sums of the 3 angles of each triangle and the horizon closure, one finds
such close agreement everywhere that one is led to ascribe to these
measurements a precision they are in fact \textls[120]{very} far from attaining.
For testing this, nothing is more suitable than connections of more than 3
points that give linked triangles. Here one often finds much larger discrepancies.
\begin{center}
\begin{tikzpicture}[x=1.3cm,y=1.3cm,line width=.45pt,font=\small\itshape]
\coordinate (H) at (0,1.30);
\coordinate (B) at (1.97,2.91);
\coordinate (D) at (3.33,2.27);
\coordinate (R) at (3.73,.33);
\coordinate (S) at (1.48,0);
\coordinate (L) at (2.24,1.28);
\draw (H)--(B)--(D)--(R)--(S)--cycle;
\draw (L)--(H) (L)--(B) (L)--(D) (L)--(R) (L)--(S);
\foreach \p in {H,B,D,R,S,L}{\draw[fill=white] (\p) circle[radius=1.6pt];}
\node[above=2pt] at (B) {Ballum};
\node[right=2pt] at (D) {Dockum};
\node[right=2pt] at (R) {Drachten};
\node[below left=1pt] at (S) {Sneek};
\node[below left=1pt] at (H) {Harlingen};
\node[anchor=east,xshift=-.18cm,yshift=.25cm] at (L) {Leeuwarden};
\end{tikzpicture}
\end{center}
\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont[\textsuperscript{*})]}}
\GaussNewcommand{\@makefntext}[1]{\parindent1em\noindent\hbox to1.8em{\hss[\textsuperscript{*})\ }#1]}
\makeatother
\noindent For example, the system of 6 points\footnote{Cf.\ Vol.\ IV,
pp.\ 82/87.} gives an excellent horizon closure at Leeuwarden, to within
$2^{\prime\prime}{,}197$. The angle sums in the 5 triangles are off respectively by
\[
\begin{array}{r}
1^{\prime\prime}{,}432\\
0{,}714\\
0{,}759\\
2{,}842\\
2{,}590,
\end{array}
\]
\endgroup
\makeatletter
\def\ps@gaussIXfortyone{\def\@oddhead{}\def\@evenhead{}\def\@oddfoot{\small IX.\hfil41}\let\@evenfoot\@oddfoot}
\makeatother
\thispagestyle{gaussIXfortyone}
\clearpage
\noindent322\hfill\textbf{CORRESPONDENCE.}\par\medskip
\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont\textsuperscript{*})}}
\makeatother
\noindent which are therefore also tolerable. But if one checks the
ratios of the sides, one finds that the measurements cannot be reconciled
without making much larger changes to the 10 angles on the perimeter. Under
the method of least squares they would have to be changed by
$3^{\prime\prime}{,}8$, $3^{\prime\prime}{,}6$, $3^{\prime\prime}{,}6$, $3^{\prime\prime}{,}3$, $3^{\prime\prime}{,}0$, $2^{\prime\prime}{,}7$, $2^{\prime\prime}{,}7$,
$1^{\prime\prime}{,}9$, $1^{\prime\prime}{,}1$, $0^{\prime\prime}{,}8$. If one wanted
the changes to be as small as possible, all 10 would have to be set equal,
each $=3^{\prime\prime}$\footnote{\textsc{Krayenhoff}'s own adjustment, which is not clearly set out and must be searched for, contains some much larger changes here, e.g. one of $6^{\prime\prime}{,}253$ to one angle at Drachten and one of $5^{\prime\prime}{,}530$ to an angle at Dockum, etc.}.
It is thus clear that with such measurements the sum of the 3 angles of
a triangle would often be off by more than $10^{\prime\prime}$. The figures
given are far from this, however, and so it [is] certain that at least the
values have always been \textls[120]{selected} simply to agree under
\textls[120]{this} test. In consequence, the angles must evidently often
be made worse instead of better, giving an entirely false measure of their
precision. To judge the precision of measurements properly, nothing may
be arbitrarily excluded. The easy tests using the sums of the 3 angles of
each triangle and the horizon closure are surely all too tempting, if
not to falsify, then to select and exclude, which is little better.
Unfortunately other measurements, such as those of \textsc{Delambre},
allow practically no tests beyond those mentioned. Otherwise one would
probably often find similar discrepancies.

In my system I have had the satisfaction of finding that tests of both
kinds give discrepancies of quite the same order. I am doubtful, however,
that lateral refraction could produce effects as large as the discrepancies
that appear in \textsc{Krayenhoff}'s triangles, since his sides are always so
short, his stations high in the air, and Holland is probably much less broken
up by woods than my northern terrain. The light in his system thus probably
seldom, if ever, passed as close to obstacles as it did so very often in the
latter. I would therefore be more inclined to ascribe the anomalies to
the measurements themselves.
\endgroup

\clearpage
\noindent\textbf{ON NETWORK ADJUSTMENT.}\hfill323
\begin{center}\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 2 May 1837.\end{center}

.\ .\ .\ .\ .\ .\ As for the computation of the geodetic measurements, I did carry
out the elimination for my own principal triangles from Göttingen to Jever,
about 40 triangles between 33 points, completely and with full rigor. Even
with the devices I did in fact use, it was a very arduous and protracted
task at the time. Merely to explain these devices to you adequately would
take a small book, and to write it I would first have to study the matter
afresh, which I cannot contemplate now.

\begingroup
\def\letterfourstars{*}
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont[\textsuperscript{\letterfourstars})]}}
\GaussNewcommand{\@makefntext}[1]{\parindent1em\noindent\hbox to2em{\hss[\textsuperscript{\letterfourstars})\ }#1]}
\makeatother
For the later triangles surveyed by my son, \textsc{Hartmann}, and \textsc{Müller}
in Westphalia, the Lüneburg region, the Harz, and the Weser region, as well
as for last year's triangles, I relaxed the utmost rigor somewhat and
proceeded as follows.
\begin{list}{}{\setlength{\leftmargin}{2.4em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{.3em}\setlength{\topsep}{.3em}}
\item[1)] I considered the angle conditions \textls[120]{alone} and adjusted rigorously on that basis. Then
\item[2)] I sought the new adjustment to these adjusted numbers required by the
ratios of the sides\footnote{See p.\ 253.}.
\end{list}
\def\letterfourstars{**}
\par\noindent\hspace*{\parindent}If one takes the trouble to apply this procedure alternately and repeatedly
until the results stabilize, as I already recommended in
Supplementum etc.\ p.\ 28\footnote{Volume IV, pp.\ 77/79.}, one arrives, as proved there, at
\textls[120]{exactly} the same results as if one took all the conditions into account at once.
\par\medskip
.\ .\ .\ .\ .\ .
\endgroup

\bigskip
\begin{center}\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 5 June 1838.\end{center}

According to a theorem that I am unsure whether I have communicated to you before,
if $p$ points in a system of triangles are connected by $l$ lines, whether
the directions of those lines are fixed in only one direction or in both
directions, one must obtain, in addition to the condi-\par
\makeatletter
\def\ps@gaussIXfortyonestar{\def\@oddhead{}\def\@evenhead{}\def\@oddfoot{\hfil41\textsuperscript{*}\hspace{2em}}\let\@evenfoot\@oddfoot}
\makeatother
\thispagestyle{gaussIXfortyonestar}
\clearpage
\noindent324\hfill\textbf{CORRESPONDENCE.}\par\medskip
\noindent tion equations of the (first and) second classes [the horizon closures
and the angle equations], a further $l-2p+3$ mutually independent condition
equations. \textls[120]{Neither more nor fewer.} It may happen that they cannot all
be put in the form of the third class [the side equations], for example in
a ring of triangles.
\begin{center}
\begin{tikzpicture}[x=.58cm,y=.58cm,line width=.65pt,line cap=round,line join=round]
\coordinate (A) at (1.05,5.3);
\coordinate (B) at (5.45,5.25);
\coordinate (C) at (5.35,0.1);
\coordinate (D) at (0,0.45);
\coordinate (E) at (1.68,3.85);
\coordinate (F) at (4.25,4.02);
\coordinate (G) at (4.75,1.45);
\coordinate (H) at (1.55,1.52);
\draw (A)--(B)--(C)--(D)--cycle;
\draw (E)--(F)--(G)--(H)--cycle;
\draw (A)--(E) (A)--(F) (B)--(F) (B)--(G)
      (C)--(G) (C)--(H) (D)--(H) (D)--(E);
\end{tikzpicture}
\end{center}

I leave this exception aside, however, as it need not be considered in your
system.

I now count
\[
\begin{aligned}
p&=24\ \text{points}\\
l&=66,\ \text{namely }\begin{aligned}[t]22\ &\text{one-way directions,}\\44\ &\text{reciprocal directions,}\end{aligned}
\end{aligned}
\]
so that there must be 21 condition equations of the kind in question, and
that is indeed how many you have. One can test their independence by
ordering the $p$ points suitably, in doing which I had to depart in part from the
order of your numbers 1 .\ .\ .\ .\ 112, and applying the same theorem
repeatedly as one brings in the $p$ points in succession until all are
included. Your 21 equations passed this test as well. There is some
confusion in \textls[120]{your} numbering; 24 and 61 are missing, so that there
are in all (as above $22+2\mathbin{.}44)=110$ directions, and 112 is in the wrong place.

After this test I have no doubt that you can present your 21 equations
without hesitation.

If I have counted correctly, you must also have 24 condition equations of
the $2^{\mathrm{nd}}$ class.

I must call your attention to one point about carrying out the work. If I
have already done so, let the good intention excuse my forgetfulness.

In setting out your tables you depart from my form in that you reckon all
directions from \textls[120]{one of them}, whereas I reckon from a direction that
is to some extent arbitrary, or, more accurately,\par
\clearpage
\noindent\textbf{ON NETWORK ADJUSTMENT.}\hfill325\par\medskip
\noindent external to the system. You must therefore remember when carrying out the
work that all directions are equally reliable, or, more accurately, equally
unreliable, so that you must include your 0 each time among the directions
requiring correction. In every case the result will be that the sum of all
corrections at a single station becomes $=0$.

\begingroup
\def\letterfivestars{*}
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont[\textsuperscript{\letterfivestars})]}}
\GaussNewcommand{\@makefntext}[1]{\parindent1em\noindent\hbox to2.4em{\hss[\textsuperscript{\letterfivestars})\ }#1]}
\makeatother
But I admire your intrepidity in taking on so great a task of elimination.
I would not have had the same courage. For my 33 points the number of
condition equations of the $3^{\mathrm{rd}}$ class [the side equations] was
much smaller (7, I believe)\footnote{There are 12.}. When one took into account
at first only the equations of the $2^{\mathrm{nd}}$ class [the angle equations],
elimination by an indirect method was easy despite the large number of these
equations, and errors in the calculation were impossible. The fact that all directions
had been measured both ways allowed modifications that greatly eased the
work and let me reach stable results quickly. I fear the latter will hold
to a much lesser degree in your case\def\letterfivestars{**}\footnote{See pp.\ 250/251.}.
But once you have set yourself the objective, the only means are attention
and patience.

Had I had to carry out these calculations myself, I would have left the
three places at which no measurements were made entirely out of the system,
not because I disapprove of including them, but because I would have
shied away from the great amount of work. If all directions observed from
only one end were excluded, the adjustment of the system would be
very easy, but to be sure, in your undertaking taking them fully into
account adds considerably to the reliability. .\ .\ .\ .\ .\ .

The arrangement for the quadrilaterals is in itself arbitrary, and it is
only to eliminate that arbitrariness that I follow the rule you
cited\def\letterfivestars{***}\footnote{See the letter to \textsc{Gerling} of 11 February 1824, p.\ 249. With reference to it,
\textsc{Gerling} had written (on 2 June 1838): “So far I have been able to give myself no other account of the reason
for the rule than that in this way the comparatively largest coefficients appear.”}, which has no advantage beyond the one you correctly surmised.
\endgroup

\clearpage
\noindent326\hfill\textbf{CORRESPONDENCE.\quad ON NETWORK ADJUSTMENT.}
\begin{center}\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 14 November 1838.\end{center}

.\ .\ .\ .\ .\ .\ As for the formulas for the number of condition equations,
I have no objection at all to their publication. But it is impossible
for me \textls[120]{now} to specify the exceptional cases precisely and
exhaustively, and I do not know whether that will be \textls[120]{possible}
at all without going into the matter more deeply. S[ine] m[editatione]
it should suffice to say that if in a system of $p$ points joined by $l$
connecting lines the direction of each connecting line is measured at
\textls[120]{both} endpoints, that is, tied to another direction line of
the system, there must be

$l-p+1$ mutually independent condition equations from angle sums alone
and, in addition,

$l-2p+3$ \textls[120]{other} condition equations, which in the \textls[120]{most usual}
cases all fall into the category of those given in
Supplem. Theor.\ p.\ 31 under III[\textsuperscript{*})].
\par\medskip
\noindent\rule{.24\textwidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{1.5em}[\textsuperscript{*}) Volume IV, p.\ 81.]\par}
\vspace{2em}
\begin{center}\rule{.18\textwidth}{.4pt}\end{center}

\clearpage
\noindent\textbf{REMARKS. ON NETWORK ADJUSTMENT.}\hfill327

\begin{center}\textbf{REMARKS.}\end{center}

\par\noindent\hspace*{\parindent}Only a number of loose, unnumbered leaves survive from the network adjustment.
A complete reconstruction in every detail on the basis of these leaves
--- if it is possible at all --- would entail lengthy calculations.

\par\noindent\hspace*{\parindent}Art.~[2], the normal equations of Art.~[4], the side equations in Art.~[5],
and the table under [9], to which only the column headings have been added,
are taken directly from these leaves. Art.~[3], the tables in Arts.~[7] and [8],
and the normal equations of Art.~[6] have been compiled from them. Note [1]
is taken from an observation and computation notebook for the Hanoverian
arc measurement dating from 1825.

\par\noindent\hspace*{\parindent}\textsc{Gauss}'s adjustment procedure is as follows.
After setting up the normal equations on pp.~303 and 304 from the angle
equations in accordance with the method of least squares, \textsc{Gauss}
solved them (by an indirect method, see p.~325) and calculated from them
the corrections that satisfy the triangle angle equations \textls[120]{alone}.
With the angle values after this first correction, the 12 side equations
were set up in the manner peculiar to \textsc{Gauss}, pp.~304---311.
By means of the modified side equation, \textsc{Gauss} ensures that whenever
it is unconnected to another, the adjustment affects only the angle sums
of the adjacent triangles, leaving those of the interior triangles of the
figure to which the side equation refers unaffected. See the letter to
\textsc{Gerling} of 19~January 1840, p.~253. From the transformed side
equations the 12 normal equations on p.~312 were derived. Solving them
yields new values for the corrections to the directions that satisfy the
side equations \textls[120]{alone}. After this first adjustment, the newly
arising triangle misclosures are adjusted again. The corrections obtained
are used to set up the side equations and their associated normal equations
anew. These now differ from their predecessors only in the constant terms.
Solving them again gives new values of the corrections to the directions.
In this way \textsc{Gauss} repeated the adjustment twice more.
As shown in Supplementum theor.~comb.~observ.~Art.~19, this procedure
leads to the same values as adjusting all angle and side equations at once.
According to \textsc{Gauss}, the calculation yielded stable results so quickly
owing to his choice of form for the side equations. See p.~251.

\par\noindent\hspace*{\parindent}If one substituted the corrections in Art.~[7] into all 51 angle equations,
then, as can be seen from the tabulation in Art.~[8], 11 equations would
have an error of $0$, 18 equations an error of $0^{\prime\prime}{,}001$,
18 equations an error of $0^{\prime\prime}{,}002$, and 4 equations an error
of $0^{\prime\prime}{,}003$.

\par\noindent\hspace*{\parindent}\textsc{Gauss} applied further corrections to the directions from points 28
through 33, and the origin of these corrections is unclear. They probably
result from a subsequent change to the two angles observed at Langwarden
by $0^{\prime\prime}{,}128$ and $0^{\prime\prime}{,}015$. In any event, the
corrections given under [7], which were used in deriving the following
tables, are those obtained from his adjustment.

\par\noindent\hspace*{\parindent}From the 51 triangle misclosures $w_i$ one obtains for the mean error $m$
of a direction, using the approximate formula
$\displaystyle m^2=\frac{1}{6\mathbin{.}51}\sum_{1}^{51}w_i^2$,
\[
m=\pm\,0^{\prime\prime}{,}643.
\]

\clearpage
\noindent328\hfill\textbf{REMARKS. ON NETWORK ADJUSTMENT.}
\par\medskip

\par\noindent\hspace*{\parindent}In connecting the point Hohenhorn to the triangulation network on p.~316
by means of the figure Hohenhorn.~21.~15.~17.~18, the side ratios and angles
of the arc measurement were held fixed. The triangle side Hamburg--Hohenhorn
served as the baseline for the Hanoverian arc measurement and land survey.
See Bestimmung des Breitenunterschiedes etc., p.~48, and the letter to
\textsc{Schumacher} of 22~December 1827, p.~281.

\par\noindent\hspace*{\parindent}The following should be noted about the table in Art.~[9].
Let the representation in the plane of a triangle side $i.k$ make the
angles $\psi_{i.k}$ and $\psi_{k.i}$ with the straight line through its
starting and ending points. Let $T$ denote the astronomical azimuth, $t$
the azimuth on the spheroid, $\Theta$ the azimuth in the plane, and
$\mathrm{c}$ the meridian convergence. Then (see p.~201)
\[
\begin{array}{r@{\qquad}c}
1)&t_{i.k}=T_{i.k}+c_i\\[4pt]
2)&\Theta_{i.k}=t_{i.k}-\psi_{i.k},\qquad
\Theta_{k.i}=\Theta_{i.k}\pm180^\circ,\qquad
t_{k.i}=\Theta_{k.i}+\psi_{k.i}.
\end{array}
\]

\par\noindent\hspace*{\parindent}The calculation of $\psi$ follows the formula in Art.~15, p.~159.
See also pp.~216/217. This formula, like the one for reducing a spheroidal
triangle side to the plane, requires approximate coordinates of the
triangle vertices, which must be obtained by a preliminary calculation
of low precision.

\par\noindent\hspace*{\parindent}Thus if the astronomical azimuth of \textls[120]{one} triangle side
in the spheroidal triangulation network is known, one can calculate $t$
and $\Theta$ for all sides by successive application of equations (2)
and with the aid of the angles of the network. Now for all points on the
principal meridian $\mathrm{c}=0$. Hence if the triangle side $1\,.\,2$,
whose azimuth has been observed, starts from a point on that meridian, then
\[
\begin{array}{r@{\qquad}c}
3)&t_{1.2}=T_{1.2}.
\end{array}
\]

\par\noindent\hspace*{\parindent}The side Göttingen, Theodolithplatz 1823---Nördliches Meridianzeichen
orients the Hanoverian system of triangles. According to Art.~[9]
its azimuth is $T_{1.2}=t_{1.2}=5^{\prime\prime}{,}473$.
In a letter to \textsc{Gerling} of 26~December 1823 (see also \textsc{Gerling},
Beiträge zur Geographie Kurhessens etc., p.~69), \textsc{Gauss} gives
$5^{\prime\prime}{,}471$ for it. The coordinates of the 1823 theodolite
station at the Göttingen Observatory, $x=-5{,}507\,\mathrm{m}$, $y=0$, and
those of the northern meridian mark, $x=-5019{,}756\,\mathrm{m}$,
$y=-0{,}133\,\mathrm{m}$, Volume~IV, pp.~416/417, likewise give the azimuth
$=5^{\prime\prime}{,}471$.

\par\noindent\hspace*{\parindent}Once the plane azimuths have been computed, as in the table under [9],
one can use them to assemble the angles of the plane triangles and then,
if the linear length of one triangle side is known, calculate the lengths
of all the other triangle sides. One therefore need only \textls[120]{once}
reduce a spheroidal triangle side to a plane one. This conversion is made
by the formula given on p.~215. Applying it to all spheroidal triangle
sides likewise gives the plane triangle sides.

\par\noindent\hspace*{\parindent}Once the sides of the plane triangles and their azimuths are known, one
can readily use them to calculate the plane rectangular coordinates of
the triangle vertices in succession.

\par\noindent\hspace*{\parindent}The map on p.~299 of the triangulation network subjected to adjustment is
a copy of a drawing that \textsc{Gauss} submitted to the Hanoverian cabinet
ministry. The directions Wilsede-Brüttendorf and Timpenberg-Hamburg were
omitted in the original by oversight. The original does, however, also show
the connection of the points Hohenhorn and Lauenburg, and that of the points
Wangeroog and Neuwerk.

\par\noindent\hspace*{\parindent}For the adjustment of the triangles observed in the first years of the
arc measurement, see the letters below to \textsc{Bessel} of 5~November 1823
and to \textsc{Bohnenberger} of 16~November 1823.
\hfill\textsc{Krüger.}

\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{40mm}
\begin{center}
\Large\bfseries RING OF TRIANGLES AROUND OLDENBURG.
\end{center}
\vfill
\noindent IX.\hfill42
\clearpage\null\clearpage
\begin{landscape}
\begin{center}
\Large\bfseries POSTHUMOUS PAPERS.
\end{center}
\begin{center}
\bfseries On the adjustment of the ring of triangles surrounding the territory of Oldenburg.
\end{center}
\par\noindent\hspace*{\parindent}The original table is tied to the side Zeven-Steinberg,
[whose] assumed azimuth in the plane is \(1^{0}\,17'\,40''{,}568\) and whose logDist is \(4{,}523\,5878\).
The table below gives all azimuths reduced to the plane.
\par\medskip
\begingroup
\small
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.05}
\noindent
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tabular}{r|rrr|r||}
&\multicolumn{3}{c|}{\shortstack{[Plane\\obs.\ angle]}}&[1st adj.]\\[4pt]
&\multicolumn{3}{c|}{\textbf{1. Zeven}}&\\[3pt]
2&\(1^{0}\)&\(17'\)&\(39''{,}871\)&\(40''{,}568\)\\
21&53&26&5,943&5,235.5\\
20&124&13&47,140&47,150.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{2. Steinberg}}&\\[3pt]
3&36&16&55,159&57,067\\
21&106&46&4,198&2,987\\
1&181&17&41,266&40,569\\[6pt]
&\multicolumn{3}{c|}{\textbf{3. Asendorf}}&\\[3pt]
5&25&49&22,245&24,092\\
4&98&13&54,829&55,023\\
21&159&2&46,795&46,682\\
2&216&16&58,976&57,068\\[6pt]
&\multicolumn{3}{c|}{\textbf{4. Twistringen}}&\\[3pt]
6&47&24&55,642&56,367.5\\
21&200&32&28,288&27,951\\
3&278&13&55,217&55,023\\
5&330&2&34,130&33,935.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{5. Knickberg}}&\\[3pt]
7&37&16&32,547&33,219.5\\
6&87&27&23,007&23,987\\
4&150&2&33,742&33,936.5\\
3&205&49&25,941&24,094
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tabular}{r|rrr|r||}
&\multicolumn{3}{c|}{\shortstack{[Plane\\obs.\ angle]}}&[1st adj.]\\[4pt]
&\multicolumn{3}{c|}{\textbf{\shortstack{6. Mordkuhlen-\\berg}}}&\\[3pt]
8&\(16^{0}\)&\(10'\)&\(32''{,}113\)&\(32''{,}784\)\\
9&88&47&59,913&61,059.5\\
10&160&48&58,348&59,114.5\\
4&227&24&57,094&56,368.5\\
5&267&27&24,968&23,988\\
7&332&14&35,728&34,849.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{7. Nonnenstein}}&\\[3pt]
8&73&3&40,746&40,540\\
6&152&14&33,970&34,848.5\\
5&217&16&33,892&33,219.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{8. Dörenberg}}&\\[3pt]
9&155&5&19,362&19,827\\
6&196&10&33,455&32,784\\
7&253&3&40,334&40,540\\[6pt]
&\multicolumn{3}{c|}{\textbf{9. Quekenberg}}&\\[3pt]
11&159&44&54,268&55,012.5\\
10&210&48&6,055&6,922\\
6&268&48&2,206&1,059.5\\
8&335&5&20,293&19,828
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tabular}{r|rrr|r}
&\multicolumn{3}{c|}{\shortstack{[Plane\\obs.\ angle]}}&[1st adj.]\\[4pt]
&\multicolumn{3}{c|}{\textbf{10. Krapendorf}}&\\[3pt]
9&\(30^{0}\)&\(48'\)&\(7''{,}788\)&\(6''{,}921\)\\
11&98&33&4,402&4,679\\
12&172&39&16,470&17,826.5\\
6&340&48&59,881&59,114.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{11. Windberg}}&\\[3pt]
13&174&6&1,682&2,017.5\\
12&214&9&23,903&24,589\\
10&278&33&4,956&4,679\\
9&339&44&55,757&55,012.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{12. Westerstede}}&\\[3pt]
11&34&9&25,276&24,590\\
13&86&4&31,500&31,113\\
14&130&8&55,475&55,597.5\\
15&178&53&40,498&41,124\\
16&223&18&2,675&4,356\\
10&352&39&19,183&17,826.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{13. Leer}}&\\[3pt]
14&186&16&22,030&21,978.5\\
12&266&4&30,726&31,113\\
11&354&6&2,354&2,018.5
\end{tabular}
\end{minipage}
\par\endgroup
\vfill\hfill\(42^{*}\)
\clearpage
\noindent332\hfill\textbf{POSTHUMOUS PAPERS.}
\par\bigskip
\begingroup
\small
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.1}
\noindent
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tabular}{r|rrr|r||}
&\multicolumn{3}{c|}{\shortstack{[Plane\\obs.\ angle]}}&[1st adj.]\\[4pt]
&\multicolumn{3}{c|}{\textbf{14. Aurich}}&\\[3pt]
13&\(6^{0}\)&\(16'\)&\(21''{,}927\)&\(21''{,}978.5\)\\
15&249&39&8,645&8,716\\
12&310&8&55,720&55,597.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{15. Jever}}&\\[3pt]
14&69&39&8,787&8,716\\
17&263&59&50,022&50,186.5\\
16&322&58&6,388&6,920.5\\
12&358&53&41,751&41,125\\[6pt]
&\multicolumn{3}{c|}{\textbf{16. Varel}}&\\[3pt]
12&43&18&6,038&4,357\\
15&142&58&7,453&6,920.5\\
17&207&44&1,620&1,240\\
18&239&21&2,220&2,335.5\\
19&292&10&0,264&2,742
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tabular}{r|rrr|r||}
&\multicolumn{3}{c|}{\shortstack{[Plane\\obs.\ angle]}}&[1st adj.]\\[4pt]
&\multicolumn{3}{c|}{\textbf{17. Langwarden}}&\\[3pt]
16&\(27^{0}\)&\(44'\)&\(0''{,}860\)&\(1''{,}240\)\\
15&83&59&50,352&50,187.5\\
18&283&31&20,848&20,632.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{18. Bremerlehe}}&\\[3pt]
16&59&21&2,451&2,335.5\\
17&103&31&20,418&20,633.5\\
20&304&0&38,544&38,541.5\\
19&347&18&42,192&42,094.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{19. Garlste}}&\\[3pt]
16&112&10&5,220&2,742\\
18&167&18&41,997&42,094.5\\
20&229&19&45,572&46,317\\
21&345&11&48,789&50,424.5
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tabular}{r|rrr|r}
&\multicolumn{3}{c|}{\shortstack{[Plane\\obs.\ angle]}}&[1st adj.]\\[4pt]
&\multicolumn{3}{c|}{\textbf{20. Brillit}}&\\[3pt]
21&\(19^{0}\)&\(41'\)&\(48''{,}938\)&\(49''{,}691\)\\
19&49&19&47,063&46,318\\
18&124&0&38,541&38,543.5\\
1&304&13&47,159&47,148.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{21. Bremen}}&\\[3pt]
4&20&32&27,614&27,951\\
19&165&11&52,061&50,425.5\\
20&199&41&50,445&49,692\\
1&233&26&4,528&5,235.5\\
2&286&46&1,776&2,987\\
3&339&2&46,529&46,682
\end{tabular}
\end{minipage}
\par\endgroup
\end{landscape}
\clearpage
\begin{center}
\begin{tikzpicture}[x=.0115cm,y=-.0115cm,line width=.5pt]
\coordinate (O1) at (1283,419);
\coordinate (O2) at (1286,751);
\coordinate (O3) at (1117,1005);
\coordinate (O4) at (864,992);
\coordinate (O5) at (1020,1230);
\coordinate (O6) at (582,1266);
\coordinate (O7) at (768,1582);
\coordinate (O8) at (479,1688);
\coordinate (O9) at (271,1292);
\coordinate (O10) at (454,943);
\coordinate (O11) at (108,905);
\coordinate (O12) at (381,484);
\coordinate (O13) at (55,525);
\coordinate (O14) at (70,250);
\coordinate (O15) at (351,129);
\coordinate (O16) at (512,328);
\coordinate (O17) at (622,92);
\coordinate (O18) at (814,127);
\coordinate (O19) at (903,464);
\coordinate (O20) at (1088,292);
\coordinate (O21) at (973,668);
\draw (O1)--(O2)--(O3)--(O5)--(O7)--(O8)--(O9)--(O11)--(O13)--(O14)--(O15)--(O17)--(O18)--(O20)--cycle;
\draw (O4)--(O6)--(O10)--(O12)--(O16)--(O19)--(O21)--cycle;
\draw (O21)--(O1) (O21)--(O2) (O21)--(O3) (O4)--(O3) (O4)--(O5);
\draw (O6)--(O5) (O6)--(O7) (O6)--(O8) (O6)--(O9);
\draw (O10)--(O9) (O10)--(O11) (O12)--(O11) (O12)--(O13) (O12)--(O14) (O12)--(O15);
\draw (O16)--(O15) (O16)--(O17) (O16)--(O18) (O19)--(O18) (O19)--(O20) (O21)--(O20);
\foreach \n in {1,...,21}{\draw[fill=white] (O\n) circle[radius=1.2pt];}
\node[right,font=\small\itshape] at (O1) {1};
\node[right,font=\small\itshape] at (O2) {2};
\node[right,font=\small\itshape] at (O3) {3};
\node[left,font=\small\itshape] at (O4) {4};
\node[right,font=\small\itshape] at (O5) {5};
\node[above,font=\small\itshape] at (O6) {6};
\node[below,font=\small\itshape] at (O7) {7};
\node[below,font=\small\itshape] at (O8) {8};
\node[left,font=\small\itshape] at (O9) {9};
\node[right,font=\small\itshape] at (O10) {10};
\node[left,font=\small\itshape] at (O11) {11};
\node[right,font=\small\itshape] at (O12) {12};
\node[left,font=\small\itshape] at (O13) {13};
\node[above left,font=\small\itshape] at (O14) {14};
\node[above,font=\small\itshape] at (O15) {15};
\node[below,font=\small\itshape] at (O16) {16};
\node[above,font=\small\itshape] at (O17) {17};
\node[above right,font=\small\itshape] at (O18) {18};
\node[below left,font=\small\itshape] at (O19) {19};
\node[above right,font=\small\itshape] at (O20) {20};
\node[left,font=\small\itshape] at (O21) {21};
\foreach \lab/\x/\y in {a/1174/601,b/1120/801,c/977/876,d/997/1070,e/835/1137,f/791/1370,g/610/1484,h/452/1415,i/438/1142,k/284/1057,l/313/752,m/167/632,n/168/414,o/267/291,p/418/309,q/489/194,r/629/188,s/735/299,t/943/295,u/981/472,v/1116/451}{\node[font=\large] at (\x,\y) {$\lab$};}
\node[font=\footnotesize] at (1025,649) {$a^{0}$};
\node[font=\footnotesize] at (1256,466) {$a'$};
\node[font=\footnotesize] at (1255,717) {$a''$};
\node[font=\footnotesize] at (1019,710) {$b^{0}$};
\node[font=\footnotesize] at (1247,768) {$b'$};
\node[font=\footnotesize] at (1129,948) {$b''$};
\node[font=\footnotesize] at (1081,971) {$c^{0}$};
\node[font=\footnotesize] at (967,737) {$c'$};
\node[font=\footnotesize] at (895,962) {$c''$};
\node[font=\footnotesize] at (912,1019) {$d^{0}$};
\node[font=\footnotesize] at (1081,1031) {$d'$};
\node[font=\footnotesize] at (1016,1172) {$d''$};
\node[font=\footnotesize] at (1043,353) {$u^{0}$};
\node[font=\footnotesize] at (929,463) {$u'$};
\node[font=\footnotesize] at (966,588) {$u''$};
\node[font=\footnotesize] at (1016,609) {$v^{0}$};
\node[font=\footnotesize] at (1100,333) {$v'$};
\node[font=\footnotesize] at (1236,423) {$v''$};
\end{tikzpicture}
\end{center}

\clearpage
\noindent\textbf{RING OF TRIANGLES AROUND OLDENBURG.}\hfill333

\par\noindent\hspace*{\parindent}The 21 triangles and the heptagon have the following errors in their angle sums.
\begin{center}
\begin{minipage}[t]{.48\linewidth}\centering
\begin{tabular}{lrl}
Triangle&\(21.\ 1.\ 2,\)&\(a:+0''{,}388\)\\
\guillemotright&\(21.\ 2.\ 3,\)&\(b:+5{,}973\)\\
\guillemotright&\(21.\ 3.\ 4,\)&\(c:-0{,}020\)\\
\guillemotright&\(3.\ 5.\ 4,\)&\(d:+3{,}696\)\\
\guillemotright&\(4.\ 5.\ 6,\)&\(e:+0{,}121\)\\
\guillemotright&\(5.\ 7.\ 6,\)&\(f:+1{,}142\)\\
\guillemotright&\(6.\ 7.\ 8,\)&\(g:-3{,}512\)\\
\guillemotright&\(6.\ 8.\ 9,\)&\(h:-0{,}020\)\\
\guillemotright&\(6.\ 9.\ 10,\)&\(i:+2{,}493\)\\
\guillemotright&\(9.\ 11.\ 10,\)&\(k:-0{,}798\)\\
\guillemotright&\(10.\ 11.\ 12,\)&\(l:-0{,}786\)\\
\guillemotright&\(11.\ 13.\ 12,\)&\(m:+0{,}073\)
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.50\linewidth}\centering
\begin{tabular}{lrl}
Triangle&\(12.\ 13.\ 14,\)&\(n:-1''{,}122\)\\
\guillemotright&\(12.\ 14.\ 15,\)&\(o:-0{,}866\)\\
\guillemotright&\(12.\ 15.\ 16,\)&\(p:-1{,}045\)\\
\guillemotright&\(15.\ 17.\ 16,\)&\(q:+0{,}025\)\\
\guillemotright&\(16.\ 17.\ 18,\)&\(r:-1{,}421\)\\
\guillemotright&\(16.\ 18.\ 19,\)&\(s:-4{,}920\)\\
\guillemotright&\(18.\ 20.\ 19,\)&\(t:-1{,}299\)\\
\guillemotright&\(19.\ 20.\ 21,\)&\(u:-0{,}274\)\\
\guillemotright&\(20.\ 1.\ 21,\)&\(v:-2{,}941\)\\[4pt]
\multicolumn{3}{l}{Heptagon}\\[4pt]
\multicolumn{3}{l}{\(4.\ 6.\ 10.\ 12.\ 16.\ 19.\ 21,\quad w:+17''{,}963.\)}
\end{tabular}
\end{minipage}
\end{center}

\par\noindent\hspace*{\parindent}This gives the following condition equations.
\[
21\, .\,1+1\, .\,2+2\, .\,21=+0{,}388
\]
\begin{center}etc.\end{center}
\[
4\, .\,6+6\, .\,10+10\, .\,12+12\, .\,16+16\, .\,19+19\, .\,21+21\, .\,4=+17{,}963.
\]
\par\noindent\hspace*{\parindent}Here \(21\, .\,1\) denotes the correction to be applied to [the direction observation] \(21\, .\,1\)
minus the correction to be applied to \(1\, .\,21\), etc.

\par\noindent\hspace*{\parindent}Denoting the correlates of the condition equations by the corresponding
capital letters \(A,B,C\), etc., we obtain the following
22 equations for them.
\[
\begin{aligned}
-V+3A-B&=+0{,}388 & -G+3H-I&=-0{,}020\\
-A+3B-C&=+5{,}973 & -H+3I-K-W&=+2{,}493\\
-B+3C-D-W&=-0{,}020 & -I+3K-L&=-0{,}798\\
-C+3D-E&=+3{,}696 & -K+3L-M-W&=-0{,}786\\
-D+3E-F-W&=+0{,}121 & -L+3M-N&=+0{,}073\\
-E+3F-G&=+1{,}142 & -M+3N-O&=-1{,}122\\
-F+3G-H&=-3{,}512 & -N+3O-P&=-0{,}866
\end{aligned}
\]
\clearpage
\noindent334\hfill\textbf{POSTHUMOUS PAPERS.}
\[
\begin{aligned}
-O+3P-Q-W&=-1{,}045 & -T+3U-V-W&=-0{,}274\\
-P+3Q-R&=+0{,}025 & -U+3V-A&=-2{,}941\\
-Q+3R-S&=-1{,}421\\
-R+3S-T-W&=-4{,}920\\
-S+3T-U&=-1{,}299
\end{aligned}
\]
\[
-C-E-I-L-P-S-U+7W=+17{,}963,
\]
\noindent which yields the following values.
\[
W=+4{,}756
\]
\[
\begin{array}{l@{\qquad}l@{\qquad}l@{\qquad}l@{\qquad}l}
A=+1{,}394&E=+3{,}305&I=+3{,}223&N=-0{,}103&R=-0{,}431\\
B=+3{,}816&F=+1{,}345&K=+1{,}489&O=+0{,}142&S=-0{,}200\\
C=+4{,}082&G=-0{,}412&L=+2{,}043&P=+1{,}394&T=-0{,}005\\
D=+3{,}694&H=+0{,}930&M=+0{,}671&Q=+0{,}329&U=+1{,}485\\
&&&&V=-0{,}021.
\end{array}
\]
\par\noindent\hspace*{\parindent}The differences of the corrections are related to these values as follows.

\par\noindent\hspace*{\parindent}For an outer side, \(1\, .\,2=A\). For an inner side, \(21\, .\,4=W-C\). For
an intermediate side, \(21\, .\,1=A-V\). [If \((1\, .\,2)\) denotes the correction of the
direction from 1 to 2, etc., then \(+(1\, .\,2)=-(2\, .\,1)=\frac12\times1\, .\,2=\frac12A\),
\((21\, .\,4)=-(4\, .\,21)=\frac12W-\frac12C\), etc.]

\par\noindent\hspace*{\parindent}These values, incidentally, have already been used to bring the preceding
table [pp.\ 331/332, 1st column] into absolute orientation,
as far as 3 decimal places allow.

\par\noindent\hspace*{\parindent}Applied directly, those correlates give a new table after one adjustment,
[which appears in the column headed \guillemotright{}1st adjustment\guillemotleft{}
in the first compilation. From it we obtain the following table of triangles.]

\clearpage
\begin{center}
\begin{tabular}{|c|r|r@{\ }r@{\ }l|l|}
\hline
[Triangle&\shortstack{Vertex}&\multicolumn{3}{c|}{Angle}&\(\log\mathrm{s}\quad]\)\\
\hline
&\({}^{*}21\)&\(53^{0}\)&\(19'\)&\(57''{,}751.5\)&\(4{,}523\,5878\)\\
\(a\)&1&52&8&\(24{,}667.5\)&\(4{,}516\,7105\)\\
&2&74&31&\(37{,}582\)&\(4{,}603\,3177\)\\[6pt]
&\({}^{*}21\)&52&16&\(43{,}695\)&\(4{,}490\,1366\)\\
\(b\)&2&70&29&\(5{,}920\)&\(4{,}566\,2678\)\\
&3&57&14&\(10{,}386\)&\(4{,}516\,7105\)\\[6pt]
&21&41&29&\(41{,}269\)&\(4{,}397\,5879\)\\
\(c\)&\({}^{*}3\)&60&48&\(51{,}659\)&\(4{,}517\,4043\)\\
&4&77&41&\(27{,}072\)&\(4{,}566\,2678\)\\
\end{tabular}

\medskip
\begin{tabular}{|c|r|r@{\ }r@{\ }l|l|}
\hline
[Triangle&\shortstack{Vertex}&\multicolumn{3}{c|}{Angle}&\(\log\mathrm{s}\quad]\)\\
\hline
&3&\(72^{0}\)&\(24'\)&\(30''{,}931\)&\(4{,}459\,3405\)\\
\(d\)&5&55&46&\(50{,}157.5\)&\(4{,}397\,5879\)\\
&\({}^{*}4\)&51&48&\(38{,}912.5\)&\(4{,}375\,5480\)\\[6pt]
&4&77&22&\(22{,}432\)&\(4{,}640\,2697\)\\
\(e\)&\({}^{*}5\)&62&35&\(9{,}949.5\)&\(4{,}599\,1709\)\\
&6&40&2&\(27{,}619.5\)&\(4{,}459\,3405\)\\[6pt]
&5&50&10&\(50{,}767.5\)&\(4{,}568\,2778\)\\
\(f\)&7&65&1&\(58{,}371\)&\(4{,}640\,2697\)\\
&\({}^{*}6\)&64&47&\(10{,}861.5\)&\(4{,}639\,3947\)\\
\end{tabular}
\end{center}

\clearpage
\noindent\textbf{RING OF TRIANGLES AROUND OLDENBURG.}\hfill335
\begin{center}
\begin{tabular}{|c|r|r@{\ }r@{\ }l|l|}
\hline
[Triangle&\shortstack{Vertex}&\multicolumn{3}{c|}{Angle}&\(\log\mathrm{s}\quad]\)\\
\hline
&\({}^{*}6\)&\(43^{0}\)&\(55'\)&\(57''{,}934.5\)&\(4{,}486\,4942\)\\
\(g\)&7&79&10&\(54{,}308.5\)&\(4{,}637\,4634\)\\
&8&56&53&\(7{,}756\)&\(4{,}568\,2778\)\\[6pt]
&\({}^{*}6\)&72&37&\(28{,}275.5\)&\(4{,}655\,4820\)\\
\(h\)&8&41&5&\(12{,}957\)&\(4{,}493\,4658\)\\
&9&66&17&\(18{,}768.5\)&\(4{,}637\,4634\)\\[6pt]
&6&72&0&\(58{,}055\)&\(4{,}587\,5500\)\\
\(i\)&\({}^{*}9\)&57&59&\(54{,}137.5\)&\(4{,}537\,7168\)\\
&10&49&59&\(7{,}806.5\)&\(4{,}493\,4658\)\\[6pt]
&9&51&3&\(11{,}909.5\)&\(4{,}535\,7345\)\\
\(k\)&11&61&11&\(50{,}333.5\)&\(4{,}587\,5500\)\\
&\({}^{*}10\)&67&44&\(57{,}758\)&\(4{,}611\,2986\)\\[6pt]
&10&74&6&\(13{,}147.5\)&\(4{,}697\,5200\)\\
\(l\)&\({}^{*}11\)&64&23&\(40{,}090\)&\(4{,}669\,5596\)\\
&12&41&30&\(6{,}763.5\)&\(4{,}535\,7345\)\\[6pt]
&11&40&3&\(22{,}571.5\)&\(4{,}506\,3533\)\\
\(m\)&13&88&1&\(30{,}905.5\)&\(4{,}697\,5200\)\\
&\({}^{*}12\)&51&55&\(6{,}523\)&\(4{,}593\,8266\)\\[6pt]
&\({}^{*}12\)&44&4&\(24{,}484.5\)&\(4{,}429\,4936\)\\
\(n\)&13&79&48&\(9{,}134.5\)&\(4{,}580\,2315\)\\
&14&56&7&\(26{,}381\)&\(4{,}506\,3533\)\\[6pt]
&\({}^{*}12\)&48&44&\(45{,}527.5\)&\(4{,}481\,2969\)\\
\(o\)&14&60&29&\(46{,}881.5\)&\(4{,}544\,8795\)\\
&15&70&45&\(27{,}591\)&\(4{,}580\,2315\)\\
\end{tabular}
\end{center}

\clearpage
\begin{center}
\begin{tabular}{|c|r|r@{\ }r@{\ }l|l|}
\hline
[Triangle&\shortstack{Vertex}&\multicolumn{3}{c|}{Angle}&\(\log\mathrm{s}\quad]\)\\
\hline
&12&\(44^{0}\)&\(24'\)&\(23''{,}232\)&\(4{,}396\,0301\)\\
\(p\)&\({}^{*}15\)&35&55&\(34{,}204.5\)&\(4{,}319\,5384\)\\
&16&99&40&\(2{,}563.5\)&\(4{,}544\,8795\)\\[6pt]
&15&58&58&\(16{,}734\)&\(4{,}409\,0498\)\\
\(q\)&17&56&15&\(48{,}947.5\)&\(4{,}396\,0301\)\\
&\({}^{*}16\)&64&45&\(54{,}319.5\)&\(4{,}432\,5558\)\\[6pt]
&\({}^{*}16\)&31&37&\(1{,}095.5\)&\(4{,}285\,4630\)\\
\(r\)&17&104&12&\(40{,}607.5\)&\(4{,}552\,4361\)\\
&18&44&10&\(18{,}298\)&\(4{,}409\,0498\)\\[6pt]
&16&52&49&\(0{,}406.5\)&\(4{,}539\,6066\)\\
\(s\)&\({}^{*}18\)&72&2&\(20{,}241\)&\(4{,}616\,6102\)\\
&19&55&8&\(39{,}352.5\)&\(4{,}552\,4361\)\\[6pt]
&18&43&18&\(3{,}553\)&\(4{,}391\,5346\)\\
\(t\)&20&74&40&\(52{,}225.5\)&\(4{,}539\,6066\)\\
&\({}^{*}19\)&62&1&\(4{,}222.5\)&\(4{,}501\,3244\)\\[6pt]
&19&115&52&\(4{,}107.5\)&\(4{,}592\,5563\)\\
\(u\)&\({}^{*}20\)&29&37&\(56{,}627\)&\(4{,}332\,5166\)\\
&21&34&29&\(59{,}266.5\)&\(4{,}391\,5346\)\\[6pt]
&20&75&28&\(2{,}542.5\)&\(4{,}603\,3021\)\\
\(v\)&1&70&47&\(41{,}915\)&\(4{,}592\,5563\)\\
&\({}^{*}21\)&33&44&\(15{,}543.5\)&\(4{,}362\,0234\)\\
\end{tabular}
\end{center}

\clearpage
[Starting from point 1 or 2 (vol.\ IV, p.~458), we can
now use the formulas
\[
x_\nu-x_\mu=\mathrm{s}_{\mu.\nu}\cos\tau_{\mu.\nu}
\qquad
y_\nu-y_\mu=\mathrm{s}_{\mu.\nu}\sin\tau_{\mu.\nu},
\]
where \(\tau_{\mu.\nu}\) denotes the azimuth of side \(\mathrm{s}_{\mu.\nu}\), to compute the plane coordinates of the
points of the ring system. This gives the following values.]
\begin{center}
\begin{tabular}{|c|r|r|}
\hline
\shortstack{\(\Bigl[\)Triangulation\\point}&\multicolumn{1}{c|}{\shortstack{\(x\)\\(metres)}}&\multicolumn{1}{c|}{\shortstack{\(y\quad\Bigr]\)\\(metres)}}\\
\hline
21&\(-173074{,}708\)&\(+76350{,}926\)\\
1&\(-196973{,}309\)&\(+44130{,}578\)\\
2&\(-163594{,}034\)&\(+44884{,}912\)\\
3&\(-138675{,}054\)&\(+63178{,}019\)\\
\end{tabular}
\end{center}

\clearpage
\noindent336\hfill\textbf{POSTHUMOUS PAPERS.}
\begin{center}
\begin{tabular}{|c|r|r|}
\hline
\shortstack{\(\Bigl[\)Triangulation\\point}&\multicolumn{1}{c|}{\shortstack{\(x\)\\(metres)}}&\multicolumn{1}{c|}{\shortstack{\(y\quad\Bigr]\)\\(metres)}}\\
\hline
4&\(-142251{,}677\)&\(+87900{,}386\)\\
5&\(-117302{,}389\)&\(+73520{,}724\)\\
6&\(-115364{,}146\)&\(+117156{,}400\)\\
7&\(-82615{,}970\)&\(+99921{,}647\)\\
8&\(-73684{,}811\)&\(+129246{,}257\)\\
9&\(-114711{,}937\)&\(+148300{,}127\)\\
10&\(-147940{,}705\)&\(+128490{,}294\)\\
11&\(-153046{,}113\)&\(+162443{,}404\)\\
12&\(-194283{,}391\)&\(+134463{,}972\)\\
13&\(-192087{,}067\)&\(+166477{,}506\)\\
14&\(-218810{,}103\)&\(+163540{,}108\)\\
15&\(-229342{,}324\)&\(+135140{,}342\)\\
16&\(-209472{,}265\)&\(+120150{,}094\)\\
17&\(-232173{,}634\)&\(+108214{,}579\)\\
18&\(-227661{,}782\)&\(+89453{,}677\)\\
19&\(-193865{,}475\)&\(+81844{,}596\)\\
20&\(-209919{,}630\)&\(+63160{,}451\)\\
21&\(-173075{,}289\)&\(+76350{,}558\)\\
1&\(-196973{,}026\)&\(+44131{,}372\)\\[6pt]
&\multicolumn{2}{c|}{Differences}\\[3pt]
21&\(-0{,}581\)&\(-0{,}368\)\\
1&\(+0{,}283\)&\(+0{,}794\)\\
\end{tabular}
\end{center}

\par The following notation is used for the second adjustment.

\(m',m'',m^0\) are the three angles of triangle \(m\). The angles \(m'',m'\) are opposite the transition sides, respectively, and \(m^0\) lies between them and is marked with an asterisk in the table above.

For brevity, the numbers denote the complex positions [so, for example, \(21=x_{21}+\mathrm{i}y_{21}\), where \(\mathrm{i}=\surd-1\)].

We have
\[
\begin{aligned}
1)\quad-\frac{\delta(1-21)}{1-21}
&=\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''\\
&\quad+\operatorname{cotang}b'\,.\,\delta b'-\operatorname{cotang}b''\,.\,\delta b''\\
&\quad+\operatorname{cotang}c'\,.\,\delta c'-\operatorname{cotang}c''\,.\,\delta c''+\ .\ .\ .\\
&\quad+\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''\\
&=\mu.
\end{aligned}
\]
\clearpage
\noindent\textbf{RING OF TRIANGLES AROUND OLDENBURG.}\hfill337\par\medskip
\begingroup\small\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\[
\begin{aligned}
2)\quad-\delta1={}&(1-21)\GaussOldenburgBracePair{\begin{aligned}
&\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''\\
&+\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''\\
&+\operatorname{cotang}b'\,.\,\delta b'-\operatorname{cotang}b''\,.\,\delta b''\\
&+\mathrm{i}(\delta v^0+\delta a^0+\delta b^0)
\end{aligned}}\\[2pt]
&+(1-3)\{\operatorname{cotang}c'\,.\,\delta c'-\operatorname{cotang}c''\,.\,\delta c''-\mathrm{i}\,.\,\delta c^0\}\\[2pt]
&+(1-4)\{\operatorname{cotang}d'\,.\,\delta d'-\operatorname{cotang}d''\,.\,\delta d''+\mathrm{i}\,.\,\delta d^0\}\\[2pt]
&+(1-5)\{\operatorname{cotang}e'\,.\,\delta e'-\operatorname{cotang}e''\,.\,\delta e''-\mathrm{i}\,.\,\delta e^0\}\\[2pt]
&+(1-6)\GaussOldenburgBracePair{\begin{aligned}
&\operatorname{cotang}f'\,.\,\delta f'-\operatorname{cotang}f''\,.\,\delta f''\\
&+\operatorname{cotang}g'\,.\,\delta g'-\operatorname{cotang}g''\,.\,\delta g''\\
&+\operatorname{cotang}h'\,.\,\delta h'-\operatorname{cotang}h''\,.\,\delta h''\\
&+\mathrm{i}(\delta f^0+\delta g^0+\delta h^0)
\end{aligned}}\\[2pt]
&+(1-9)\{\operatorname{cotang}i'\,.\,\delta i'-\operatorname{cotang}i''\,.\,\delta i''-\mathrm{i}\,.\,\delta i^0\}\\[2pt]
&+(1-10)\{\operatorname{cotang}k'\,.\,\delta k'-\operatorname{cotang}k''\,.\,\delta k''+\mathrm{i}\,.\,\delta k^0\}\\[2pt]
&+\ .\ .\ .\ .\ .\ .\\[2pt]
&+(1-20)\{\operatorname{cotang}u'\,.\,\delta u'-\operatorname{cotang}u''\,.\,\delta u''-\mathrm{i}\,.\,\delta u^0\}.
\end{aligned}
\]
\par\smallskip Here
\[
\begin{aligned}
\delta v'&=(20\,.\,21)-(20\,.\,1)\\
\delta v''&=(1\,.\,20)-(1\,.\,21)\\
\delta v^0&=(21\,.\,1)-(21\,.\,20)\\
\delta a'&=(1\,.\,21)-(1\,.\,2)\\
\delta a''&=(2\,.\,1)-(2\,.\,21)\\
\delta a^0&=(21\,.\,2)-(21\,.\,1)
\end{aligned}
\]
\begin{center}and so on.\end{center}
\noindent[where, as before, \((1\,.\,2)\), \((1\,.\,21)\), and so on denote the direction corrections].

The condition equation from the side ratios is therefore as follows [since \(\delta21=-0{,}581-\mathrm{i}\,.\,0{,}368\), \(\delta1=+0{,}283+\mathrm{i}\,.\,0{,}794\) and \(\delta\log\mathrm{s}_{1.21}=-0{,}000\,0156\), hence]
\[
\begin{aligned}
\frac{+0{,}0000156}{0{,}43429\ .\ .\ .}\,.\,206265&=+7{,}4091=\mu\\[4pt]
-206265\,.\,\delta21&=+119839+\mathrm{i}\,.\,75905=\nu'\\[4pt]
-206265\,.\,\delta\;1&=-58373-\mathrm{i}\,.\,163774=\nu''.
\end{aligned}
\]
\noindent[the equation is:]
\endgroup
\par\vfill\noindent\small IX.\hfill43\normalsize
\clearpage
\noindent338\hfill\textbf{POSTHUMOUS PAPERS.}\par\medskip
\begingroup
\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.18}
\begin{center}
\begin{tabular}{|r|l||r|l|}
\hline
[ Corr.&\multicolumn{1}{c||}{Coefficient ]}&[ Corr.&\multicolumn{1}{c|}{Coefficient ]}\\
\hline
\((1\,.\,2)\)&\(-(1-21)a'\)&\((12\,.\,10)\)&\(+(1-11)l''\)\\
\((1\,.\,21)\)&\(+(1-21)(v''+a')\)&\((12\,.\,11)\)&\(-(1-11)l''-(1-12)\mathrm{i}\)\\
\((1\,.\,20)\)&\(-(1-21)v''\)&\((12\,.\,15)\)&\(-(1-15)p'+(1-12)\mathrm{i}\)\\
\((2\,.\,3)\)&\(-(1-21)b'\)&\((12\,.\,16)\)&\(+(1-15)p'\)\\
\((2\,.\,21)\)&\(+(1-21)(a''+b')\)&\((13\,.\,14)\)&\(-(1-12)n'\)\\
\((2\,.\,1)\)&\(-(1-21)a''\)&\((13\,.\,12)\)&\(+(1-12)(m''+n')\)\\
\((3\,.\,5)\)&\(-(1-4)d'\)&\((13\,.\,11)\)&\(-(1-12)m''\)\\
\((3\,.\,4)\)&\(+(1-4)d'+(1-3)\mathrm{i}\)&\((14\,.\,15)\)&\(-(1-12)o'\)\\
\((3\,.\,21)\)&\(+(1-21)b''-(1-3)\mathrm{i}\)&\((14\,.\,12)\)&\(+(1-12)(n''+o')\)\\
\((3\,.\,2)\)&\(-(1-21)b''\)&\((14\,.\,13)\)&\(-(1-12)n''\)\\
\((4\,.\,21)\)&\(+(1-3)c''\)&\((15\,.\,17)\)&\(-(1-16)q'\)\\
\((4\,.\,3)\)&\(-(1-3)c''-(1-4)\mathrm{i}\)&\((15\,.\,16)\)&\(+(1-16)q'+(1-15)\mathrm{i}\)\\
\((4\,.\,5)\)&\(-(1-5)e'+(1-4)\mathrm{i}\)&\((15\,.\,12)\)&\(+(1-12)o''-(1-15)\mathrm{i}\)\\
\((4\,.\,6)\)&\(+(1-5)e'\)&\((15\,.\,14)\)&\(-(1-12)o''\)\\
\((5\,.\,7)\)&\(-(1-6)f'\)&\((16\,.\,12)\)&\(+(1-15)p''\)\\
\((5\,.\,6)\)&\(+(1-6)f'+(1-5)\mathrm{i}\)&\((16\,.\,15)\)&\(-(1-15)p''-(1-16)\mathrm{i}\)\\
\((5\,.\,4)\)&\(+(1-4)d''-(1-5)\mathrm{i}\)&\((16\,.\,18)\)&\(-(1-18)s'+(1-16)\mathrm{i}\)\\
\((5\,.\,3)\)&\(-(1-4)d''\)&\((16\,.\,19)\)&\(+(1-18)s'\)\\
\((6\,.\,4)\)&\(+(1-5)e''\)&\((17\,.\,18)\)&\(-(1-16)r'\)\\
\((6\,.\,5)\)&\(-(1-5)e''-(1-6)\mathrm{i}\)&\((17\,.\,16)\)&\(+(1-16)(q''+r')\)\\
\((6\,.\,9)\)&\(-(1-9)i'+(1-6)\mathrm{i}\)&\((17\,.\,15)\)&\(-(1-16)q''\)\\
\((6\,.\,10)\)&\(+(1-9)i'\)&\((18\,.\,20)\)&\(-(1-19)t'\)\\
\((7\,.\,8)\)&\(-(1-6)g'\)&\((18\,.\,19)\)&\(+(1-19)t'+(1-18)\mathrm{i}\)\\
\((7\,.\,6)\)&\(+(1-6)(f''+g')\)&\((18\,.\,16)\)&\(+(1-16)r''-(1-18)\mathrm{i}\)\\
\((7\,.\,5)\)&\(-(1-6)f''\)&\((18\,.\,17)\)&\(-(1-16)r''\)\\
\((8\,.\,9)\)&\(-(1-6)h'\)&\((19\,.\,16)\)&\(+(1-18)s''\)\\
\((8\,.\,6)\)&\(+(1-6)(g''+h')\)&\((19\,.\,18)\)&\(-(1-18)s''-(1-19)\mathrm{i}\)\\
\((8\,.\,7)\)&\(-(1-6)g''\)&\((19\,.\,20)\)&\(-(1-20)u'+(1-19)\mathrm{i}\)\\
\((9\,.\,11)\)&\(-(1-10)k'\)&\((19\,.\,21)\)&\(+(1-20)u'\)\\
\((9\,.\,10)\)&\(+(1-10)k'+(1-9)\mathrm{i}\)&\((20\,.\,1)\)&\(-(1-21)v'\)\\
\((9\,.\,6)\)&\(+(1-6)h''-(1-9)\mathrm{i}\)&\((20\,.\,21)\)&\(+(1-21)v'+(1-20)\mathrm{i}\)\\
\((9\,.\,8)\)&\(-(1-6)h''\)&\((20\,.\,19)\)&\(+(1-19)t''-(1-20)\mathrm{i}\)\\
\((10\,.\,6)\)&\(+(1-9)i''\)&\((20\,.\,18)\)&\(-(1-19)t''\)\\
\((10\,.\,9)\)&\(-(1-9)i''-(1-10)\mathrm{i}\)&\((21\,.\,19)\)&\(+(1-20)u''\)\\
\((10\,.\,11)\)&\(-(1-11)l'+(1-10)\mathrm{i}\)&\((21\,.\,20)\)&\(-(1-20)u''-(1-21)\mathrm{i}\)\\
\((10\,.\,12)\)&\(+(1-11)l'\)&\((21\,.\,3)\)&\(-(1-3)c'+(1-21)\mathrm{i}\)\\
\((11\,.\,13)\)&\(-(1-12)m'\)&\((21\,.\,4)\)&\(+(1-3)c'\)\\
\((11\,.\,12)\)&\(+(1-12)m'+(1-11)\mathrm{i}\)&&\\
\((11\,.\,10)\)&\(+(1-10)k''-(1-11)\mathrm{i}\)&&\\
\((11\,.\,9)\)&\(-(1-10)k''\)&&\\
\end{tabular}
\end{center}
\endgroup
\clearpage
\noindent\textbf{RING OF TRIANGLES AROUND OLDENBURG.}\hfill339\par\medskip
\par This abbreviated table applies first to the condition equation for \(\nu''\). Namely, \(\nu''\) equals the sum of 77 terms, of which the first is
\[
=-(1-21)\operatorname{cotang}a'\,.\,(1\,.\,2),
\]
\noindent the second
\[
=+(1-21)(\operatorname{cotang}v''+\operatorname{cotang}a')(1\,.\,21)
\]
\begin{center}and so on.\end{center}

The condition equation for \(\nu'\) is obtained by replacing 1 with 21 throughout, so that terms 1, 2, 3, 4, 5, 6, 10 and 70 drop out.

Finally, the condition equation for \(\mu\) is obtained by dropping the respective first factors (\(1-21\), \(1-3\), \(1-4\), and so on) and also dropping the imaginary parts.

The following page gives the 3 condition equations (for \(\mu\) and the two parts of \(\nu'\)) in numerical form, together with the logarithms of the coefficients.
\begin{center}\rule{.18\linewidth}{.4pt}\end{center}
\par\vfill\noindent\hfill43\textsuperscript{*}

\clearpage
\noindent340\hfill\textbf{REMARKS.}\hfill\mbox{}
\begin{center}\textbf{REMARKS.}\end{center}

\par\noindent\hspace*{\parindent}The preceding unfinished adjustment is the sole entry in a notebook entitled »Rechnungen in Beziehung auf die trigonometrischen Messungen«. It is noteworthy because the polygon equations for a ring system are set up here for the first time. The 3 polygon equations consist of the angle equation for the inner polygon of the ring and the two condition equations that ensure that a point's coordinates recover their original values upon returning to it along a traverse formed by sides of the ring system. Equation 2) on p.~337 expresses these two conditions and can be derived as follows.

\par\noindent\hspace*{\parindent}Calculating from point 1 along the traverse 1. 21. 3. 4. 5. 6. 9. 10. 11. 12. 15. 16. 18. 19. 20 gives rectangular coordinates for points 21 and 1. In general, before adjustment, the resulting coordinates differ from the starting values for 21 and 1 and may be taken to correspond to points \(21^*\) and \(1^*\). Let \(k\) have position \(z_k=x_k+\mathrm{i}y_k\). Then
\[
\begin{aligned}
z_{1^*}-z_1={}&(z_{21}-z_1)+(z_3-z_{21})+(z_4-z_3)+\ .\ .\ .\\
&+(z_{20}-z_{19})+(z_{21^*}-z_{20})+(z_{1^*}-z_{21^*}).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}To bring \(z_{1^*}\) to \(z_1\), the sides and angles of the traverse are varied differentially, with point 1 held fixed.
\[
\delta z_{1^*}=\delta(z_{21}-z_1)+\delta(z_3-z_{21})+\ .\ .\ .+\delta(z_{1^*}-z_{21^*}).
\]
\par\noindent\hspace*{\parindent}If \(\mathrm{s}_{\lambda\mu}\) is the length and \(\tau_{\lambda.\mu}\) the azimuth of side \(\lambda.\mu\), then
\[
z_\mu-z_\lambda=\mathrm{s}_{\lambda.\mu}\mathrm{e}^{\mathrm{i}\tau_{\lambda.\mu}}
\]
\noindent and
\[
\delta(z_\mu-z_\lambda)=(z_\mu-z_\lambda)(\delta\log\mathrm{s}_{\lambda.\mu}+\mathrm{i}\,.\,\delta\tau_{\lambda.\mu}),
\]
\noindent so that
\[
1)\quad\delta z_{1^*}=\Sigma(z_\mu-z_\lambda)\delta\log\mathrm{s}_{\lambda.\mu}+\mathrm{i}\Sigma(z_\mu-z_\lambda)\delta\tau_{\lambda.\mu},
\]
\noindent where the sums run over the points of the traverse. Here and in what follows the logarithm is the hyperbolic logarithm.

\par\noindent\hspace*{\parindent}For the moment, denote the angle formed by the successive sides \(\lambda.\mu\) and \(\mu.\nu\) by \(w_\mu\). Then
\[
\tau_{\mu.\nu}=\tau_{\lambda.\mu}+w_\mu\pm180^0
\]
\noindent and hence
\[
\delta\tau_{\mu.\nu}=\delta\tau_{\lambda.\mu}+\delta w_\mu;
\]
\noindent Using this equation to express each \(\delta\tau\) successively in terms of \(\delta\tau_{1.21}\), we obtain for the traverse
\[
\begin{aligned}
\Sigma(z_\mu-z_\lambda)\delta\tau_{\lambda.\mu}={}&(z_{1^*}-z_1)\delta\tau_{1.21}+(z_{1^*}-z_{21})\delta w_{21}\\
&+(z_{1^*}-z_3)\delta w_3+\ .\ .\ .+(z_{1^*}-z_{20})\delta w_{20}\\
&+(z_{1^*}-z_{21^*})\delta w_{21^*}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}\(z_{1^*}-z_1\) may, in comparison with the other differences \(z_{1^*}-z_\lambda\), be regarded
\par\clearpage
\noindent\textbf{RING OF TRIANGLES AROUND OLDENBURG.}\hfill341\par\medskip
\enlargethispage{1.5\baselineskip}
\begingroup\small\setlength{\jot}{1pt}\setlength{\abovedisplayskip}{4pt}\setlength{\belowdisplayskip}{4pt}
\setlength{\abovedisplayshortskip}{2pt}\setlength{\belowdisplayshortskip}{3pt}
\noindent as a small quantity of the first order. The first term may therefore be neglected in comparison with the others, and \(z_{1^*}\) and \(z_{21^*}\) may be replaced in the coefficients by \(z_1\) and \(z_{21}\). The figure on p.~332 also gives
\[
\begin{gathered}
w_{21}=a^0+b^0,\quad w_3=360^0-c^0,\quad w_4=d^0,\\
w_5=360^0-e^0,\quad w_6=f^0+g^0+h^0,\ \text{and so on,}\\
w_{20}=360^0-u^0,\qquad w_{21}=v^0
\end{gathered}
\]
\noindent so that
\[
\begin{aligned}
&2)\quad\Sigma(z_\mu-z_\lambda)\delta\tau_{\lambda.\mu}=(z_1-z_{21})(\delta a^0+\delta b^0+\delta v^0)\\
&-(z_1-z_3)\delta c^0+(z_1-z_4)\delta d^0-(z_1-z_5)\delta e^0\\
&+(z_1-z_6)(\delta f^0+\delta g^0+\delta h^0)\!+\ .\ .\ .-(z_1-z_{20})\delta u^0.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}The first sum in equation (1) can also be rearranged.

\par\noindent\hspace*{\parindent}From
\[
\begin{aligned}
\frac{\mathrm{s}_{21.3}}{\mathrm{s}_{1.21}}&=\frac{\sin b'}{\sin b''}\,.\,\frac{\sin a'}{\sin a''}\\[7pt]
\frac{\mathrm{s}_{3.4}}{\mathrm{s}_{21.3}}&=\frac{\sin c'}{\sin c''}\\[5pt]
&\text{and so on.}
\end{aligned}
\]
\noindent it follows that
\[
\begin{aligned}
\delta\log\mathrm{s}_{21.3}={}&\delta\log\mathrm{s}_{1.21}+\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''\\
&+\operatorname{cotang}b'\,.\,\delta b'-\operatorname{cotang}b''\,.\,\delta b''\\
\delta\log\mathrm{s}_{3.4}={}&\delta\log\mathrm{s}_{21.3}+\operatorname{cotang}c'\,.\,\delta c'-\operatorname{cotang}c''\,.\,\delta c''\\
&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\\
&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\\
\delta\log\mathrm{s}_{20.21^*}={}&\delta\log\mathrm{s}_{19.20}+\operatorname{cotang}u'\,.\,\delta u'-\operatorname{cotang}u''\,.\,\delta u''\\
\delta\log\mathrm{s}_{21^*.1^*}={}&\delta\log\mathrm{s}_{20.21^*}+\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}It follows that
\[
\begin{aligned}
&\Sigma(z_\mu-z_\lambda)\delta\log\mathrm{s}_{\lambda.\mu}=(z_{1^*}-z_1)\delta\log\mathrm{s}_{1.21}\\
&+(z_{1^*}-z_{21})\bigl(\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''\\
&\qquad+\operatorname{cotang}b'\,.\,\delta b'-\operatorname{cotang}b''\,.\,\delta b''\bigr)\\
&+(z_{1^*}-z_3)(\operatorname{cotang}c'\,.\,\delta c'-\operatorname{cotang}c''\,.\,\delta c'')+\ .\ .\ .\\
&+(z_{1^*}-z_{20})(\operatorname{cotang}u'\,.\,\delta u'-\operatorname{cotang}u''\,.\,\delta u'')\\
&+(z_{1^*}-z_{21^*})(\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''),
\end{aligned}
\]
\noindent or, again replacing \(z_{1^*}\) and \(z_{21^*}\) by \(z_1\) and \(z_{21}\) as before,
\[
\begin{aligned}
&3)\quad\Sigma(z_\mu-z_\lambda)\delta\log\mathrm{s}_{\lambda.\mu}=\\
&\quad(z_1-z_{21})\bigl(\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''\\
&\qquad+\operatorname{cotang}b'\,.\,\delta b'-\operatorname{cotang}b''\,.\,\delta b''\\
&\qquad+\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''\bigr)\\
&+(z_1-z_3)(\operatorname{cotang}c'\,.\,\delta c'-\operatorname{cotang}c''\,.\,\delta c'')\\
&+(z_1-z_4)(\operatorname{cotang}d'\,.\,\delta d'-\operatorname{cotang}d''\,.\,\delta d'')+\ .\ .\ .\\
&+(z_1-z_{20})(\operatorname{cotang}u'\,.\,\delta u'-\operatorname{cotang}u''\,.\,\delta u'').
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Thus, when the angle corrections are given in seconds of arc, equation (1) yields
\[
4)\quad\GaussOldenburgLeftBrace{\begin{aligned}
&206265\,.\,\delta z_{1^*}=\\
&\quad(z_1-z_{21})\bigl\{\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''\\
&\qquad+\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''\\
&\qquad+\operatorname{cotang}b'\,.\,\delta b'-\operatorname{cotang}b''\,.\,\delta b''\\
&\qquad+\mathrm{i}(\delta v^0+\delta a^0+\delta b^0)\bigr\}\\
&+(z_1-z_3)\{\operatorname{cotang}c'\,.\,\delta c'-\operatorname{cotang}c''\,.\,\delta c''-\mathrm{i}\,.\,\delta c^0\}\\
&+(z_1-z_4)\{\operatorname{cotang}d'\,.\,\delta d'-\operatorname{cotang}d''\,.\,\delta d''+\mathrm{i}\,.\,\delta d^0\}\\
&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\\
&+(z_1-z_{20})\{\operatorname{cotang}u'\,.\,\delta u'-\operatorname{cotang}u''\,.\,\delta u''-\mathrm{i}\,.\,\delta u^0\}.
\end{aligned}}
\]
\par\noindent\hspace*{\parindent}For points 1 and \(1^*\) to coincide, we must set
\[
z_{1^*}+\delta z_{1^*}-z_1=0,\qquad \delta z_{1^*}=z_1-z_{1^*}=-\delta z_1
\]
\noindent if the prefixed \(\delta\) denotes a correction to be applied with positive sign.
\par\endgroup
\clearpage
\noindent342\hfill{\small\textbf{REMARKS.\quad RING OF TRIANGLES AROUND OLDENBURG.}}\par\medskip

\par\noindent\hspace*{\parindent}The side equation 1) on p.~336 is the condition that the value of side \(\mathrm{s}_{1.21}\) is recovered when the calculation is carried through the ring system. We have
\[
\frac{\mathrm{s}_{1^*.21^*}}{\mathrm{s}_{1.21}}=\frac{\sin a'}{\sin a''}\,.\,\frac{\sin b'}{\sin b''}\ .\ .\ .\frac{\sin v'}{\sin v''},
\]
\noindent hence
\[
\begin{aligned}
&\delta\log\mathrm{s}_{1^*.21^*}=-\delta\log\mathrm{s}_{1.21}=-\frac{\delta z_1-\delta z_{21}}{z_1-z_{21}}\\
&\quad=\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''+\ .\ .\ .\\
&\quad+\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}For Briggs's logarithm, and if the corrections \(\delta a',\ \delta a''\), etc. are to be obtained in seconds of arc, the left-hand side of this equation must be multiplied by \(\frac{206265}{\mathrm{Mod.}}\).

\par\noindent\hspace*{\parindent}In formulas 1) and 2) on pp.~336 and 337, the original has
\[
\frac{\delta(1-21)}{1-21}\ \text{and}\ \delta1\qquad\text{in place of}\quad-\frac{\delta(1-21)}{1-21}\ \text{and}\ -\delta1.
\]
\par\noindent\hspace*{\parindent}In 1834, according to the »Generalbericht über die mitteleuropäische Gradmessung für das Jahr 1865«, pp.~22/23, \textsc{Gauss} communicated to Oldenburg's survey director v.~\textsc{Schrenck} the 21 spheroidal triangles of the ring around Oldenburg, adjusted to \(180^0+\text{Excess}\). In a letter of 3~August 1835, \textsc{Gauss} wrote as follows, according to the same Generalbericht, pp.~23/24.

\par\noindent\hspace*{\parindent}»As for the relative accuracy of the triangles, you are mistaken, Sir, in contrasting triangles 2--8 [in the figure on p.~332 these are triangles \(q,\ p,\ o,\ n,\ m,\ l,\ k\)] with the remaining triangles 9--21 and 1 [in the figure \(i\) to \(a\), \(v\) to \(r\)]. The proper comparison is that 3--16 [in the figure \(p\) to \(b\)] are \textls[120]{much} less accurate than 17--21 [\(a,\ v,\ u,\ t,\ s\)], 1 [\(r\)] and 2 [\(q\)]. I measured these last 7 triangles myself with 12-inch theodolites, taking the greatest care, using heliotrope light for every target, and taking all possible care to ensure the stability of the observing stations, 3 of which were at ground level. By contrast, the 14 other triangles were measured for a different purpose, with a less powerful instrument (an 8-inch theodolite), in much less time, without heliotrope light and sometimes at very unfavourable stations, such as the towers of Twistringen and Asendorf and perhaps some of the other towers as well. Thus, since I consider the first 7 triangles to have been measured as precisely as the state of the art permits, I would assign the 14 remaining triangles only \(\frac{1}{3}\) of that accuracy, or only \(\frac{1}{9}\) of that weight.«

\par\noindent\hspace*{\parindent}If the sum of the angles of the heptagon 4. 6. 10. 12. 16. 19. 21 is formed from the angles communicated by \textsc{Gauss} to v.~\textsc{Schrenck}, then, according to the Generalbericht (p.~24), the closure error is \(14\overset{\prime\prime}{,}900\).
\begin{flushright}\textsc{Krüger.}\end{flushright}
\begin{center}\rule{.26\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{40mm}
\begin{center}
{\Large\bfseries ON THE\par\medskip HANOVER TRIANGULATION.}
\end{center}
\clearpage\null\clearpage
\begin{center}
[I.]\par\medskip
{\Large\bfseries CORRESPONDENCE}\par\medskip
{\bfseries ON THE HANOVER TRIANGULATION.}\par\bigskip
[1.]\par\medskip
\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 5~July 1816.
\end{center}

\par\noindent\hspace*{\parindent}First of all, my heartfelt congratulations on the splendid undertaking on such a grand scale that you announce to me in your last letter. This arc measurement in the royal Danish states will in itself tell us a great deal about the shape of the Earth. I have no doubt, however, that it will be possible in the future to extend your measurements southward through the Kingdom of Hanover. At the moment I cannot yet raise such a proposal in Hanover, since astronomy itself still needs so much support. But I am convinced that our government, which is also glad to support the sciences, will before long follow the glorious example of your excellent king. We would then already have a respectable meridian arc of \(6\frac{1}{2}\) degrees, and it would also be easy to link these operations to the Bavarian triangles. The latter were certainly measured with the greatest care, and it is regrettable that they are being withheld from publication.

\par\noindent\hspace*{\parindent}I have devised my own method of treating the measured triangles in the calculation, but it would take far too long to explain in a letter. If I have yet to publish it by the time you have measured your triangles, I shall discuss it with you in detail. Indeed, I offer to undertake the calculation of the principal triangles myself.
\par\medskip\noindent IX.\hfill44
\clearpage
\noindent346\hfill{\small\textbf{CORRESPONDENCE WITH SCHUMACHER.}}\par\medskip

\par\noindent\hspace*{\parindent}I have only one slight doubt about the second part of your undertaking, the measurement of a degree of longitude. My impression was that the lands of the Danish monarchy could be described as rather \textls[120]{flat}, or at least that they have no high mountains. If that assumption is sound and it consequently compels you to use an intermediate point, or even \textls[120]{several}, to determine the difference in astronomical longitude, some slight uncertainty will always attach to that determination, however skilled your assistants and however good your equipment.

\par\noindent\hspace*{\parindent}You have a great advantage in the fact that Denmark has already been surveyed trigonometrically. The measured angles themselves, of course, fall far short of what is needed for an arc measurement. It is those earlier operations that will make it much easier for you to choose your stations. Finding the stations would be the most disagreeable part of a similar undertaking for me, precisely because it wastes so much time. I have gone to great lengths (with similar future operations in mind) to obtain the angles measured by \textsc{Epailly} in Hanover, but without success.

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad An interesting problem occurred to me, namely
\begin{quote}
\noindent»\textbf{in general}, to project (map) a given surface onto another (given) surface in such a way that the image is similar to the original in the smallest parts.«
\end{quote}
\par\noindent\hspace*{\parindent}A special case is when the first surface is a sphere and the second a plane. Here the stereographic and Mercator projections are particular solutions. What one seeks, however, is the \textls[120]{general} solution for every kind of surface, encompassing all particular solutions.

\par\noindent\hspace*{\parindent}I understand that \textsc{Monge} and \textsc{Poinsot} have already worked on this in the Journal philomathique (as \textsc{Burckhardt} wrote to \textsc{Lindenau}). But since I do not know precisely \textls[120]{where}, I have not yet been able to look it up and therefore do not know whether those gentlemen's solutions correspond exactly to my idea and exhaust the subject. If they do not, this would seem to me a suitable prize question for a society to set someday.\quad.\ .\ .\ .\ .\ .

\clearpage
\noindent\textbf{ON THE HANOVER TRIANGULATION.}\hfill347
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 10 September 1818.\end{center}

I hasten to tell you that our minister, \textsc{Arnswaldt}, has charged me
with carrying out in Lüneburg the measurements needed to link a Hanover
triangulation with yours and making the necessary
arrangements with you. He also gives me reason to hope that
the extension itself will probably come to pass before long, and
I am glad that it can now be secured by the operations to be carried out
in Lüneburg.\ .\ .\ .\ .\ .\ .

\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 20 May 1820.\end{center}
\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont[\textsuperscript{*})]}}
\long\def\@makefntext#1{\parindent1.5em\noindent[\textsuperscript{*})\ #1]}
\makeatother
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ In this uncertainty\footnote{About \textsc{Schumacher}'s whereabouts.} I am addressing this letter to Copenhagen,
and I earnestly hope that it reaches you, and reaches you \textls[120]{soon}. Its
purpose is to bring you the news that, following a letter
from Count \textsc{von Münster} in London in reply to my letter of a year ago,
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont[\textsuperscript{**})]}}
\long\def\@makefntext#1{\parindent1.5em\noindent[\textsuperscript{**})\ #1]}
\makeatother
which you kindly saw to for me\footnote{Printed in Vol. IV, pp.~482/483.},
\begin{quote}
»the King has approved the extension of the arc measurement through the Kingdom
of Hanover«.
\end{quote}
\par\medskip
.\ .\ .\ .\ .\ .
\endgroup

\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 4 March 1821.\end{center}

.\ .\ .\ .\ .\ .\ I had originally intended to start from Hamburg and thus
to measure from north to south. Unfortunately, since I have been held up so badly by the
reluctance to write and the unreliability of all the instrument makers I have dealings
with, and since I still have none of the necessary
equipment in hand, the difficulties arising from this
would be much greater if I followed that plan. This and
\textls[120]{several other important} reasons compel and induce me
to adopt the opposite plan, measuring from south to north.\ .\ .\ .\ .\ .\ .
\par
\makeatletter
\insert\footins{\reset@font\footnotesize\hsize\columnwidth\parindent0pt
\smallskip\hbox to\hsize{\hfil44\textsuperscript{*}}\par}
\makeatother

\clearpage
\noindent348\hfill\textbf{CORRESPONDENCE WITH SCHUMACHER.}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Wulfsode, 18 September 1822.\end{center}

.\ .\ .\ .\ .\ .\ As far as one can judge from a preliminary inspection of the terrain,
it would not be impossible to measure \textls[120]{the entire line} from Breithorn to Eschede
[Scharnhorst] (11220 metres long) directly. What a splendid
baseline this would be!\ .\ .\ .\ .\ .\ .

\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad [Göttingen, January 1825.]\end{center}

.\ .\ .\ .\ .\ .\ If I count all the larger and smaller cuttings through the woods from the years
1821---1824, from those where perhaps a dozen trees
were felled to the largest, there may have been about 16 or 17 cuttings.
The very largest in extent was in the Becklinger
Holz, near the road from Bergen to Soltau.\ .\ .\ .\ .\ .\ .

\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Dangast, 1 hour from Varel, 20 June 1825.\end{center}

.\ .\ .\ .\ .\ .\ My own practice [with the heliotrope] is to draw a circle through the tips
of the three feet, taking its centre as the target point.
On my two newest heliotropes the centre itself is also marked by a
spike, which is very convenient.\ .\ .\ .\ .\ .\ .

\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 14 January 1829.\end{center}

Since we still know little about whether the figure of the Earth departs from the figure
of the mean ellipsoid in longer or shorter undulations,
I am in any case of the opinion that it is best always to take the mean
ellipsoid as the basis.

If, however, I am unwilling to reject outright the occasional use of an
osculating ellipsoid as the basis, I can regard it as admissible only
where there are means of determining an osculating ellipsoid,
i.e. one whose curvature, \textls[120]{both} in the direction of the meridian
and in the direction perpendicular to it, comes as close as possible to
that of the actual figure. But this can be achieved only by combining \textls[120]{measurements}
in both directions (arc measurements in latitude and longitude).\ .\ .\ .\ .\ .\ .

\clearpage
\noindent\textbf{ON THE HANOVER TRIANGULATION.}\hfill349
\par\medskip
\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont\textsuperscript{*})}}
\makeatother
If a meridian is not actually elliptical, one can indeed
calculate an ellipse that fits two portions of an arc, and
for all I care one may call this an osculating ellipse. But
rotating this ellipse about \textls[120]{its} minor axis\footnote{\hspace{.25em}All that can be said of it is that it is parallel to the Earth's axis without coinciding with it. Indeed, it will generally be far from it.} produces no surface that
can properly be called an osculating ellipsoid. In other words, there is
no relation at all between the actual value of a degree of longitude and the degree of longitude
calculated on the [ellipsoid obtained] by rotating that osculating ellipse.
Anyone who confuses the two is liable to make
the greatest errors.\ .\ .\ .\ .\ .\ .
\endgroup
\begin{center}\rule{.26\linewidth}{.4pt}\end{center}

\begin{center}
[2.]\par\medskip
\textsc{Gauss} to \textsc{Bessel}.\quad Göttingen, 26~December 1821.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Last summer was spent mostly on preparations for triangulation and on triangulation itself.\quad.\ .\ .\ .\quad The angles at the observatory, the meridian mark, the Hohehagen, the Hils and the Brocken have been measured. Only at the last point did the measurement of the angle between the \textls[120]{Inselsberg} and other points fail, because the extraordinarily bad weather while the heliotrope was there made almost all observation impossible.
The direction could be measured only once, for half an hour and with poor results, which do not agree well with other earlier and equally poor measurements, in which the instrument was aimed once at the house and once at \textsc{Encke}'s sextant auxiliary heliotrope 3 minutes before sunset.

\par\noindent\hspace*{\parindent}Having only one heliotrope at my disposal held things up enormously.
While I was on the Hils, the heliotrope had to be moved from Lichtenberg successively to the meridian mark, the Brelingerberg and the Deister. Similarly, while I was on the Brocken it went from Lichtenberg to the Hils, the Hohehagen and the Inselsberg.
Thus very few of the angles could be measured directly. At these two
\par\clearpage
\noindent350\hfill{\small\textbf{CORRESPONDENCE WITH BESSEL.}}\par\medskip
\noindent stations I had selected several other points that were visible in their own right, and I always measured whatever could be measured at the time.
I see from volume 4 of the Base du système métrique that the French did the same in Spain, but they did not combine the measurements correctly.
When I resume my triangulation next year, it will go better because I shall have two more heliotropes.
I always carried my sextant, which was fitted out as an auxiliary heliotrope, with me and used it to send telegraphic signals.
It works excellently, except that the auxiliary heliotrope is limited to angular separations below about \(138^{0}\), so I could not always use it at every time of day. Next year I would as a rule keep one of the heliotropes with me for this purpose.

\par\noindent\hspace*{\parindent}The greatest distance at which the heliotrope light has been seen with the naked eye is from the Brocken to the Hohehagen, where the telegraphic signals I sent from the Brocken were seen in this way. The distance is \(9\frac{1}{3}\) geographical miles, but favourable circumstances are probably required.
At distances of up to 6 miles, I saw the heliotrope light easily with the naked eye whenever circumstances were even moderately favourable (despite the loss of light when using the lorgnette). I likewise saw the heliotrope light from the Hils to the Brocken (\(7\frac{1}{2}\) miles) in the morning hours.
The mirror area is \(2\frac{1}{2}\) square inches. For the two new heliotropes I have used \(6\frac{1}{4}\) square inches. The light can easily be reduced, but at great distances there may be occasions when the stronger light is welcome. On one day, for example, the light from the Brelingerberg to the Hils got through only briefly, \textls[120]{although} (or, more accurately, \textls[120]{because}) the sky was completely cloudless.
On such days the atmosphere is as a rule least transparent. I remember one such day when the heliotrope light from the Deister was quite easy to see but could not be used, because none of the other objects could be seen, not even Einbeck, just over a mile away.

\par\noindent\hspace*{\parindent}Heliotrope light has a very substantial advantage over every other signal, and I have often made interesting observations on this point. The greater the magnification, the better one sees the heliotrope light, but the worse one sees terrestrial signals (at great distances), because with the latter it is chiefly their \textls[120]{faintness} that prevents them from being seen. Of Hanover I have,
\par\clearpage
\noindent{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill351\par\medskip
\noindent for example, never been able to see a trace from the Brocken, even though I knew its exact position in elevation and azimuth.
On the day I received the faint heliotrope light from the Inselsberg (\textls[120]{solely} the fault of the weather, for with reasonably favourable air the light of a heliotrope with a mirror area of \(2\frac{1}{2}\) square inches would still have been more than bright enough), I could still see it quite well through the telescope of the theodolite, but could discern no trace of the mountain's outline through it. My assistant, on the other hand, could see that outline quite tolerably in a very poor telescope with low magnification, but could only rarely see the heliotrope light through it.
This is easily explained. Even at the greatest magnification the heliotrope light remains a point and its light is always the same, but the greater the magnification, the darker the background, etc.

\par\noindent\hspace*{\parindent}I built only two large signals, on the Hohehagen and the Hils, and I would probably have dispensed with them too if my heliotrope had been completed six weeks earlier.
From the Brocken, the Hils signal is seen against a nearby dark background. In the whole month I spent on the Brocken, I managed to \textls[120]{see} it at all only twice, and saw it well enough to have measured an angle for only about two minutes. The Hohehagen signal is seen against the more distant hills near Cassel. It was visible more often and could be observed a couple of times, although if I had not sent the heliotrope there I still would not have obtained all my angle measurements.
Apart from poor visibility, expense and the time they take, the signal towers have another very unfortunate drawback. They tempt people to acts of wanton destruction.
Unfortunately, my Hohehagen signal was recently almost completely vandalised, and I shall be glad if I can just find the point again with sufficient precision.

\begin{center}
\textsc{Gauss} to \textsc{Bessel}.\quad Göttingen, 15~November 1822.
\end{center}

\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont\textsuperscript{*})}}
\long\def\@makefntext#1{\parindent1.5em\noindent\textsuperscript{*})\ #1}
\makeatother
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad I already knew of the extraordinary difficulties of carrying a network of triangles through the Lüneburg Heath from \textsc{Epailly}'s report. He declares it outright impossible, and in order to connect the southern part of
\par\clearpage
\noindent352\hfill{\small\textbf{CORRESPONDENCE WITH BESSEL.}}\par\medskip
\noindent Hanover with Hamburg, he carried his triangles via Bremen, down the Weser and back up the Elbe.
And yet he had great advantages over me. He always observed from the tops of his signal towers, where he could far more easily obtain a wider view than I could, having measured everywhere at ground level. In cutting through the woods he had far less need to consider preserving the trees. He had free transport, free labor everywhere, etc., whereas I have to pay for everything without exception in cash, and often see the costs go very, very far beyond what I had expected. He had an entire brigade of engineers to assist him, etc.
These considerations made me undertake my first reconnaissance trip with some apprehension (toward the end of April).
At first things actually went better than I had expected. I found that Garssen and Falkenberg could be connected directly with Deister and Lichtenberg, but in investigating how the triangles could be carried farther north from those two points as far as Lüneburg, I found the terrain so unyielding that I several times doubted whether a successful outcome was possible and feared that I would have to give up the whole undertaking.
The land flat everywhere, no commanding points, woods everywhere, partly in large forests, such as the Hassel, the Lüsing, the Becklinger Holz, etc., partly in countless smaller enclosed stands of trees interposed like squares on a chessboard.
My assistant's attempts to find anything usable on the western side were quite unsuccessful. I myself finally succeeded after the most arduous attempts in establishing two triangles, 9.~10.~12 [Falkenberg-Hauselberg-Wulfsode] and 10.~12.~13 [Hauselberg-Wulfsode-Wilsede], in what one might call the heart of the heath. At the same time, however, I became convinced that \textls[120]{this} sort of work would soon prove too much for me, so I put off any further search for a way to link these triangles to those farther south and to continue them farther north until a later time, when I would have more assistants (I had taken only one officer on the first trip) and all my instruments with me.
I therefore began the actual measurements at Lichtenberg in mid-June, and my hopes have since been fairly well fulfilled.
Since it was found quite impossible to connect Garssen with Hauselberg by cutting a sight line through the woods, a point still farther north, 14 [Scharnhorst],
\par\clearpage
\noindent{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill353\par\medskip
\noindent was found after a long search and offered more hope.
Later, however, this proved absolutely impossible, since the forest between 10 [Hauselberg] and 14 [Scharnhorst] lay on ground that was too high, or rather not low enough, and I had to count myself fortunate to find yet another point, Breithorn, with which I finally succeeded.
Meanwhile, the line 9.~13 [Falkenberg-Wilsede] had also been opened by a very substantial clearing, and thus 10 [Hauselberg] could have been omitted altogether if 11 [Breithorn] had been known earlier.
However, I retained the former point, and I consider it an exceedingly valuable advantage that my system includes three quadrilaterals in which all six directions were actually measured both ways.
After all the angles in each triangle had first been duly adjusted to the proper sum, only very small modifications, mostly below \(0^{\prime\prime}{,}1\), were needed to bring these three quadrilaterals into full agreement.
It would be desirable to have \textls[120]{such} checks for every survey.
There are surveys in which the sums of the three angles agree admirably everywhere, yet such a check shows that some angles are certainly wrong by \(2^{\prime\prime}\) to \(3^{\prime\prime}\).
Indeed, the check by means of the sum of the angles is within everyone's reach. The check by means of diagonals is less so, however easy it may be for a mathematician, and one cannot help suspecting that the former check may sometimes have served to \textls[120]{select} the observations to some extent, if not to falsify them (one notices a tendency toward this even in \textsc{Delambre}).
Fortunately, the Timpenberg was also found north of Wulfsode, and can be connected directly with Hamburg. The attempt to cut a sight line from Timpenberg to Lüneburg failed because the ground in between did not dip sufficiently.
The directions from 10 to 11 and from 11 to 14 required large clearings.
I always made it a rule to keep the calculations abreast of all the measurements as I obtained them (down to the very last line). Only in this way was it possible to carry out all the clearings with the utmost precision, so that not a single tree was felled needlessly, or to establish as early as possible that a clearing was impossible.
For example, I knew in advance the exact angle of depression at which 14 [Scharnhorst] would have to appear at 10 [Hauselberg] or 20 [Lüneburg at 19 [Timpenberg]. In the first
\par\smallskip\noindent{\footnotesize IX.}\hfill{\footnotesize45}\par
\clearpage
\noindent354\hfill{\small\textbf{CORRESPONDENCE WITH BESSEL.}}\par\medskip
\noindent case the ground was already too high in front of the woods, in the second after a narrow gap had been cut for 2000 paces.
From Wilsede I have fixed another point [Nindorf], 3000 meters north of Timpenberg, which has direct lines of sight to 20 [Lüneburg], 21 [Lauenburg], 23 [Hamburg] and can probably be connected with 19 [Timpenberg], but the entire stretch to it must be cleared.
At Timpenberg I have so far made only provisional measurements of the angles between 12 [Wulfsode], 13 [Wilsede], 23 [Hamburg]. All the points farther south have been completed, as has Wilsede.
Scharnhorst was the last place I visited. This point could be connected directly with Lichtenberg and Deister by cutting a few easy sight lines, which would make Garssen dispensable, but it would have been impossible to ascertain the usefulness of that point at the outset.
This point, like several others, is quite an inconspicuous spot, which one would never suppose to be of such value.
In many directions, for example from Lichtenberg to Garssen and from Lichtenberg to Falkenberg, the line passes so close above the intervening obstacles that with ordinary refraction [the target point] rises only \textls[120]{a few arcseconds} above them and only occasionally reached \(30^{\prime\prime}\) to \(40^{\prime\prime}\). From Falkenberg to Wulfsode and vice versa, with weaker refraction \textls[120]{no} light came through, and the light always rose into view only in the later hours of the afternoon.
From Lichtenberg itself I seldom saw anything on the Falkenberg and vice versa. The heliotrope light almost always hung in the open sky (distance 85542 meters). Despite the great distance, the measurements agree just as well, or rather almost better, than at quite short distances of 10000 meters, where the heliotrope light is still almost too strong even though the mirror was covered except for an opening of a few square millimeters.
To save time, even at distances of 3 to 4 to 5 miles, I often sighted on my stone pedestals themselves, which were \(3\frac{1}{2}\) feet high.
This made the measurements somewhat less accurate here and there than if I had used heliotrope light alone, but in that case I would not have got nearly so far this year.
The greatest error in the sum of the three angles this year was \(1^{\prime\prime}{,}76\), also the greatest \textls[120]{overall}\footnote{In 19 triangles.} after the one
\par\clearpage
\noindent{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill355\par\medskip
\noindent in triangle 4.~5.~6 [Hohehagen-Hils-Brocken], where it amounts to \(3^{\prime\prime}{,}7\) and is chiefly attributable to the difficulty of sighting on the Brockenhaus tower, which in sunshine can never be bisected properly owing to its phase.
I would gladly measure the angles of this triangle again if time allowed.
This year I often had three heliotropes in operation at once, one of them tended by my son. It is indeed a magnificent sight.
The notice on heliotropes given by a certain \textsc{Schubach} in the [Astronomischen] Jahrbuch 1825 is based on an error and has nothing in common with my heliotropes. They are ingenious instruments whose design cost me \textls[120]{a very great deal} of trouble at first, but now, I believe, leave nothing to be desired.
I have had specimens of both designs, which are quite different from one another, made here for General \textsc{Müffling}. \textsc{Gerling} has also received two. Perhaps I will soon be able to give illustrations of them in \textsc{Schumacher}'s Astronomischen Nachrichten.
For signaling, and to show the heliotropes at the opposite stations the direction initially when the distances were great, I often used a large mirror one foot square, which was steered in yet another way.
According to my assistants' description, the sight of it was most magnificent. As far as four miles away it sometimes \textls[120]{hurt} the naked eye to look at it for long. --- But enough of this for now.

\par\noindent\hspace*{\parindent}I was pleased to see your way of treating geodetic observations in \textsc{Schumacher}'s Astronomischen Nachrichten.
You know that this subject occupied me many years ago.
Since it is hard to add anything to your work, if our paths had met, that publication would have made my own work superfluous.
But the way I have treated this subject differs from yours through and through, and so in publishing my measurements in the future I will also develop my theoretical work in detail.
I hope to be able to offer some unexpected things in it.
But these investigations are connected with a rich, almost inexhaustibly rich field, and on this as on so many other occasions I often feel with deep regret how my external circumstances prevent me from undertaking theoretical work of broad scope.
For such work to flourish fully, one must be able to devote oneself entirely to it and not
\par\smallskip\noindent\hfill{\footnotesize45\textsuperscript{*}}\par
\clearpage
\noindent356\hfill{\small\textbf{CORRESPONDENCE WITH BESSEL.}}\par\medskip
\noindent be hindered every hour by such disparate tasks as giving lectures, all the petty details of observing and computing the observations, etc.\ etc.\ .\ .\ .\ .\ .\ .

\par\noindent\hspace*{\parindent}The exertions in the hot summer have often been extremely taxing for me, at times so much so that I thought I would succumb to them.
Another great hardship in working on the desolate Lüneburg Heath is that often one can find only poor lodgings, and even those only miles from the place of work.
In cool weather, which suits my constitution better, I was generally in tolerably good health, and at present I cannot complain about how I feel.\ .\ .\ .\ .\ .\ .

\par\noindent\hspace*{\parindent}You can see from the above report what is still needed to complete my triangulation, but I cannot yet make a definite plan for next summer. Much will also depend on \textsc{Schumacher}'s cooperation.
It would be \textls[120]{possible} for me, if I confine myself to what is indispensable, to finish the triangles in April and May and then return here, perhaps to measure with the zenith sector here in July and at a point farther north (Celle, Harburg, Hamburg?) in August.
But if I do not need to spare expense, I may devote the whole summer to the triangulation to bring everything as close to perfection as possible.

\par\noindent\hspace*{\parindent}A few days ago I received a universal instrument from Munich which I had ordered two years ago chiefly for measuring azimuths.
Meanwhile, according to my provisional reduction, the azimuth derived from my transit instrument and carried over to Hamburg seems to differ by less than \(1^{\prime\prime}{,}5\) from the one \textsc{Schumacher} reported to me (he has also made a provisional measurement of the angle between Lüneburg and Wilsede, from where I had heliotrope light sent to him), and an azimuth measurement on my part at other points thus seems fairly superfluous.
Whether I will see reason to measure the altitudes of the pole at several points with the universal instrument will become apparent once I have used it for a while.
It is well made, but seems to me rather awkward to use, particularly for a nearsighted eye, which cannot get close enough to read the setting circles.
In any case, doing much observing with it must be very tiring.
All my hori-
\par\clearpage
\noindent{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill357\par\medskip
\noindent zontal angles were measured with a 12-inch theodolite, which is an excellent instrument.
Last winter I made only a few measurements with the zenith sector, more or less by way of trial. It is far inferior to \textsc{Reichenbach}'s meridian circle in optical power and ease of use.

\par\noindent\hspace*{\parindent}My arc measurement as such can scarcely yield a very important result on its own, but I do not know when \textsc{Schumacher}'s may be expected to be complete.
As far as I know, he has carried his triangles only about one third of the total length so far, and the zenith-sector measurements at Skagen were made only by his assistant \textsc{Caroc}.
I do not yet know the exact length of his baseline (about 6000 meters). He meant to connect it to Hamburg only this autumn, but in his last letter he makes no mention of it.
I could, of course, measure a baseline myself, and the line from Breithorn to Scharnhorst seems to present no insurmountable obstacles along its entire length (11220 meters).
But even apart from the great expense, I confess I shrink from such exceedingly tedious work.
I have always been able to find something of interest in my trigonometrical measurements, since reducing them each day always provided some amusement\footnote{My practice in observing was always to measure whatever could be measured well at the time, regardless of whether it was an angle directly belonging to a triangle. At some stations I used a few auxiliary points so as not to be idle even when only one heliotrope was shining. The French have done something similar in Spain, as I see, but adjusted the measurements quite incorrectly.}.
In addition, whenever the opportunity arose I took intersecting sights on all visible objects to be of use to the geography of the region, and I must say that I grew so fond of this business with its daily adjustments that noticing a new church tower and working out and computing its position probably gave me just as much pleasure as observing a new celestial object.
(In the eyes of God it probably comes to the same thing in the end whether we have fixed the position of a church tower to within a foot or that of a star to within an arcsecond.)
But in measuring a baseline, once it is under way, I see absolutely nothing to engage or entertain the mind, and in strenuous daily work that may last two months one must sustain oneself solely with the thought
\par\clearpage
\noindent358\hfill{\small\textbf{CORRESPONDENCE WITH BESSEL.}}\par\medskip
\noindent that it simply \textls[120]{must} be done sometime in order to have a number in the end.

\par\noindent\hspace*{\parindent}The great accuracy of measuring horizontal angles by heliotrope light over the most immense distances, and the accuracy with which absolute azimuths can be measured with universal instruments, lead me to believe that it would now be possible to carry out a arc measurement in longitude with great advantage in suitable terrain by basing the difference in longitude on the convergence of the meridians instead of on time determination.
From the Pyrenees one can see Mont Ventoux, from there the Alps, from the Alps as far as Styria, from there as far as Hungary, etc.
Admittedly the accuracy here does not increase as the total length of the arc, as it does with a meridian arc (the geodetic part proper can be regarded as error-free in that case). Thus, if one imagines sections of roughly equal size, the accuracy increases as the number of sections for a degree of latitude, and likewise for a degree of longitude if the difference in longitude of the endpoints is observed astronomically, for instance by occultations of stars, but with the convergence of the meridians it increases only as the square root of the number of sections (approximately). Still, I believe that with \textls[120]{very large} sections this procedure gives greater accuracy than can be obtained, for example, by seeking the difference in longitude from gunpowder signals by means of \textls[120]{time determination}.
This procedure would be most advantageous in northern regions if there are very long lines of sight there.
Might such lines of sight be found in Norway and Sweden, or in some parts of Russia?

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad I am still at work on the adjustment, which I unfortunately did once entirely in vain, as an incorrect table from one station had been entered through an oversight.
In my treatment, every angle measured, for example, at Wilsede, in a sense affects all the others as far as Göttingen.
I will give you some results in the future.
According to a provisional calculation, taking Göttingen to be at \(51^{0}\,31^{\prime}\,48^{\prime\prime}{,}7\), Hamburg falls at \(53^{0}\,33^{\prime}\,1^{\prime\prime}{,}76\), and \(0^{0}\,2^{\prime}\,2^{\prime\prime}{,}97\) east of Göttingen, with the absolute value provisionally based on \textsc{Zach}'s baseline.
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .
\endgroup

\par\clearpage
\noindent{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill359\par\medskip
\begin{center}
\textsc{Gauss} to \textsc{Bessel}.\quad Göttingen, 5~November 1823.
\end{center}
\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont[\textsuperscript{*})]}}
\long\def\@makefntext#1{\parindent1.5em\noindent[\textsuperscript{*})\ #1}
\makeatother

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad I have spent part of the year completing the remaining portion of my trigonometrical measurements in the north: from Timpenberg, Nindorf, and Lüneburg as far as Hamburg. Then I also made a preliminary reconnaissance of the area lying farther west, toward Bremen, since our government wishes the measurements to be extended farther west, as far as the Dutch border and the junction with \textsc{Krayenhoff}'s triangles. Finally I visited the Brocken and Hohehagen once more, partly because the angles of the triangle Hohehagen-Hils-Brocken had been measured under very unfavorable conditions in 1821, and partly because the connection of the Brocken with the Inselsberg, which had failed then, still had to be made, as did the connection to the Hessian triangulation point Meisner.
I have achieved these aims \textls[120]{for the most part} to my satisfaction. I would have liked to visit the Hils once more, too, in order to measure the angle there more accurately, but the lateness of the season prevented me.
Apart from this circumstance, I can now consider the triangulation for the arc measurement complete, insofar as it falls within my remit.
No further astronomical observations have been made beyond those needed for the orientation of my first triangle side.
It is still very uncertain, incidentally, whether \textls[120]{I} will carry out the above-mentioned plan to extend the measurements westward.
There is much in its favor and perhaps even more against it, even apart from the fact that a change in my external circumstances might yet become possible\footnote{This concerned the appointment to Berlin.]}.\par

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad In the past few days I have carefully adjusted the system of my principal triangles, so that the sum of the angles in each individual triangle and the ratios of the sides in the crossed quadrilaterals and pentagons agree exactly, all without arbitrariness, selection, or exclusion, and all with the rigor of the calculus of probabilities.
There are 26 triangles in all, in which I observed every angle myself.
\par\clearpage
\noindent360\hfill{\small\textbf{CORRESPONDENCE WITH BESSEL.}}\par\medskip
\noindent The greatest sum of the errors is \(2^{\prime\prime}{,}2\) in a triangle where sighting along one side was very difficult. The next greatest is \(1^{\prime\prime}{,}8\).
None of the 76 directions involved was changed by a full arcsecond in the adjustment. The greatest change amounts to \(0^{\prime\prime}{,}813\), on the side from Nindorf to Hamburg mentioned above.
What, according to my new theory of probability, I call the mean error is \(0^{\prime\prime}{,}48\) for the directions.
\par\endgroup

\begin{center}
\textsc{Gauss} to \textsc{Bessel}.\quad Göttingen, 20~November 1824.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad I have visited 12 stations this year and carried the triangles as far as the Weser (the farthest point is on the Garlster Heide between Osterholz and Vegesack).
At first I always left the third vertices for later, and when I left Bremen after the middle of August, I still had 6 places to visit.
Things went tolerably well at all of them, but at the last, the Wilseder Berg, the bad weather plagued me so much that even after a three-week stay I did not finish quite to my satisfaction. In the end I had to set a deadline and returned to Göttingen at the end of October.

\par\noindent\hspace*{\parindent}I reserve for a future letter a more detailed account of the outcome of the measurements, the great difficulties I had to contend with (one of them, the incessant burning of the moors, will still be fresh in your own memory), and some interesting phenomena that appeared in the course of the work.\quad\mbox{.\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} to \textsc{Bessel}.\quad Göttingen, 12~March 1826.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad I spent most of last summer on my measurements in the Bremen and Oldenburg regions.\quad.\ .\ .\ .\ .\ .

\par\noindent\hspace*{\parindent}As for my measurements, I have completed the trigonometrical part, at least in the literal sense. My side Varel-Jever joins \textsc{Krayenhoff}'s triangles.
Whether they are really finished, however, I do not yet know myself.
My angle measurements at Jever show \textls[120]{quite enormous} differences from \textsc{Krayenhoff}'s, reaching \(15^{\prime\prime}\).
Their source
\par\clearpage
\noindent{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill361\par\medskip
\noindent I cannot specify with certainty.
I vouch for my own angles to within an arcsecond.
The differences could be explained if I were entitled to assume that \textsc{Krayenhoff}'s center of the station lies one meter from mine (I observed one floor lower).
The information I received from \textsc{Krayenhoff} is unsatisfactory as regards centering, but in general it shows that his angle measurements in that region come nowhere near mine in precision.
He used an inferior instrument in East Frisia. Of many series of angles he always kept only those that seemed to fit best (without specifying by how much the others deviated), and even among those retained at Jever there are differences of \(4^{\prime\prime}\).
Under these circumstances I do not think it advisable to extend my measurements farther in East Frisia.
His measurements farther south are better, and a connection of my triangles through the Osnabrück region to Bentheim could undoubtedly give more reliable results.
But the uncertain state of my health has so far discouraged me from proposing operations of this kind, which would still require a campaign of a year or a year and a half, and scarcely anything substantial can be done in this regard this summer.\quad.\ .\ .\ .\ .\ .

\begin{center}
\textsc{Gauss} to \textsc{Bessel}.\quad Göttingen, 20~November 1826.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Working through the material for the projected work on my measurements takes up much of my time.
The calculations for my principal triangles, comprising 33 points, were in fact finished long ago, but much work is needed to compute the many secondary points located by intersection, which are important for the geography of a considerable part of northern Germany, since they have so far either not been computed at all or have been computed only provisionally.
My list now contains about 250 points, all from the more northerly part of my measurements.
Since my triangles are connected through those of Electoral Hesse to those of Bavaria and Württemberg, and \textsc{Bohnenberger} has also kindly sent me the latter (as \textsc{Eckhardt} has those of Darmstadt), I am very much vexed that all my efforts to obtain the Bavarian ones
\par\smallskip\noindent{\footnotesize IX.}\hfill{\footnotesize46}\par
\clearpage
\noindent362\hfill{\small\textbf{CORRESPONDENCE WITH BESSEL.}}\par\medskip
\noindent have so far been in vain. \textsc{Schumacher} told me that \textsc{Soldner} had said to him that the reason the commission in Munich had not granted my request to have them sent to me was that it supposed that I wanted to do calculations on these triangles!
I have had the same experience with the Austrian ones.
General \textsc{von Müffling} ought also to make public his triangles east of Seeberg, which connect Berlin and extend across Silesia.

\par\noindent\hspace*{\parindent}The far more extensive theoretical part causes me still greater difficulty, as it reaches into other parts of mathematics in so many ways.
I see no other remedy here than to detach several large principal portions from the work, so that they can be developed independently and in proper detail.
In a sense I have already made a start on this in my paper on the mapping of surfaces while preserving similarity of the smallest parts. A second treatise, which I presented to the royal society a few months ago and which will, I hope, soon be printed, contains the principles and methods for adjusting the measurements (incidentally, one can also see indirectly from it how far \textsc{Krayenhoff}'s measurements fall short of the accuracy wrongly attributed to them).
Perhaps I will first prepare a third treatise, which will develop various new theorems on curved surfaces, shortest lines, the representation of curved surfaces in the plane, etc.
If all these subjects had had to be included in my projected work, I would either have had to dispatch some things without treating them thoroughly or to give the work a very motley appearance.\ .\ .\ .\ .\ .\ .

\begin{center}
\textsc{Gauss} to \textsc{Bessel}.\quad Göttingen, 1~April 1827.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad This spring I intend to measure the amplitude of the arc between
Göttingen and Altona with the zenith sector, and I myself am eager
to see the result. A series of observations made with the meridian circles at the beginning of
1824 gave \(2^{0}\,1^{\prime}\,58^{\prime\prime}\). The altitudes of the pole, taking mine as I adopt it from the
best observations and \textsc{Schumacher}'s as he gives it, yield
more like 1 or \(1\frac{1}{2}\) arcseconds less. The geodetic measurements, however,
assuming the uniform shape of the Earth and \textsc{Walbeck}'s dimen-
\par\clearpage
\noindent{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill363\par\medskip
\noindent sions, give 4 or 5 arcseconds more. Almost exactly the same value as this
last result is given by the exactly simultaneous zenith distances of zenith stars
that \textsc{Nehus} in Altona and I here observed with the meridian circle, with
the zero point determined by collimators. \textsc{Nehus} is now here to help me
with the sector observations. He has brought a \textsc{Repsold} suspended colli\-%
mator, but so far I consider the method of finding the nadir point by
mercury reflection considerably more accurate. I think, however, that the former method
can still be improved.\quad.\ .\ .\ .\ .\ .

\begin{center}
\textsc{Gauss} to \textsc{Bessel}.\quad Göttingen, 9~April 1830.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ Since May 1829 the trigonometrical measurements have taken up far more of my time, although on this occasion I took no direct part in the work in the field.
Even at this hour I have not quite finished processing last year's measurements (though, thank God, I have nearly done so), and I have no help with the work.
Still, I have derived much pleasure from the way my son carried out his part of this work, which turned out entirely to my satisfaction.
Quite by himself he carried a large network of triangles from the Weser to the Dutch border (through the Osnabrück region, also touching on Prussian territory several times, on which occasions the authorities there offered him very generous assistance), by which about 250 other points were fixed in addition to the principal points.
The trigonometrical measurements made in the Principality of Hildesheim --- by another officer --- are likewise as good as finished, so that all the plane-table sheets (53, of which about a quarter have already been surveyed) can be provided with fixed points.\ .\ .\ .\ .\ .\ .

\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\par\smallskip\noindent\hfill{\footnotesize 46\textsuperscript{*}}\par

\clearpage
\noindent\makebox[0pt][l]{364}\hfill{\small\textbf{CORRESPONDENCE WITH BOHNENBERGER.}}\hfill\null\par\medskip

\begin{center}
[3].\\
\textsc{Gauss} to \textsc{Bohnenberger}.\quad Göttingen, 16~November 1823.
\end{center}

\par\noindent\hspace*{\parindent}I was pleased to learn something of your measurements from your letter, and nothing would please me more than if this reply were to prompt you to send me a somewhat fuller account of them.

\par\noindent\hspace*{\parindent}To begin with the heliotropes, I have had two quite different kinds made, based on quite different principles, but I find the second design the most advantageous.\ .\ .\ .\ .\ .\quad The small outlay [for the heliotropes] is saved many times over because, wherever the terrain otherwise permits, one can use the largest triangles and start work everywhere at once without first having to erect signals, which cost so much time and money. This is the least of the advantages, however, since the measurements can thereby attain a precision one can seldom count on with signals and church towers.
My worst triangles (relatively speaking) are those in which towers were the targets.
So much for the heliotropes.

\par\noindent\hspace*{\parindent}As for the measurements themselves, there is nothing I want more than to establish the connection with yours soon.
I have now connected my triangles with those of Electoral Hesse, and the enclosed drawing will give you an idea of the connection~[\textsuperscript{*})].
Only part of the Hessian triangles have actually been measured so far, but enough to connect all the points as far as Feldberg with mine, at least provisionally.
You know my triangles farther north from \textsc{Schumacher}'s Astronomischen Nachrichten, I, no.~24. The northern points added this year will be of no interest to you, at least for the moment.

\par\noindent\hspace*{\parindent}I now suppose that by way of this connection and of the Darmstadt and Bavarian triangles my measurements are linked to yours, but I have \textls[120]{none at all} of the latter yet and only some fragmentary data for the former.
If you have fuller data, you would greatly oblige me by communicating them, as well as the data for your own triangles.
I would only ask to receive the angles reduced to the centres but without adjustment for errors~\textsuperscript{**}).
I would like to compute everything
\par\smallskip\noindent\rule{.24\textwidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{1.5em}[\textsuperscript{*}) The copy of the original in the Gauss Archive is unaccompanied by a drawing.]\par
\noindent\hspace*{1.5em}\textsuperscript{**}) If need be, without any further results of the computations.\par
}
\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{365}\par\medskip
\noindent by a uniform method.
I am all the more eager for the connection with Tübingen, Mannheim, and München because, \textls[120]{between ourselves}, the first measurements by \textsc{Schumacher} in Altona, where he has set up a fine little observatory with a \textsc{Reichenbach} meridian circle exactly like mine and those of \textsc{Soldner} and \textsc{Bessel}, gave an altitude of the pole differing by \(5^{\prime\prime}\) from the one transferred from Göttingen through the triangles.
In the computation I used the dimensions of the Earth that \textsc{Walbeck} derived from the full set of good arc measurements, with a flattening of \(\frac{1}{302{,}78}\).
Otherwise my methods of computation differ so completely from the ones in use that I cannot give you an idea of them in a letter.
Once my measurements are complete, I intend to develop these methods into a larger work and explain them by applying them to the Hanover measurements and those connected with them.
Our government is inclined to extend the Hanover measurements farther west, which would connect them with \textsc{Krayenhoff}'s and through those with the French and English ones.
\textsc{Krayenhoff}'s measurements, as you know, have been printed. The same should be done with all good triangulations. The large triangles belong, in a sense, to the entire educated world, present and future, all the more as they gradually become more closely interconnected.
\textsc{Müffling}'s triangles are already linked to the French arc measurement through \textsc{Tranchot}'s triangles. The latter, however, have not been printed and so are as good as nonexistent for the public, and General \textsc{von Müffling} himself has them only in an inadequate form (presumably the fatal chord angles already adjusted to \(180^{0}\)).
Unfortunately, I find people so disinclined to share information. I have gone to great lengths through official diplomatic and unofficial private channels to obtain from Paris the measurements \textsc{Epailly} made in Hanover in 1804 and 1805, but have received nothing but evasions, a bare list of station names, and a drawing of the triangles, apart from 2 or 3 numerical data that my measurements show to be decidedly grossly incorrect.
Let us make an exception.
I repeat my request that you send me your measurements and that you kindly share what you have of others' measurements connected with ours, insofar as I cannot obtain it directly, and I am happy to offer to reciprocate.
\par\clearpage
\noindent\makebox[0pt][l]{366}\hfill{\small\textbf{CORRESPONDENCE WITH BOHNENBERGER.}}\hfill\null\par\medskip
\noindent How splendid it would be if all the measurements extending across Europe, from Scotland to the Banat and from Copenhagen to Genua and Formentera, could one day be brought into a single connected system.
I would gladly do what I can to prepare the way for it, but when one is past the midpoint of one's life, the sooner one starts on so extensive a subject the better.

\par\noindent\hspace*{\parindent}\textsc{Gerling}'s measurements were made with a 12-inch \textsc{Ertel} theodolite exactly like mine and \textsc{Schumacher}'s\textsuperscript{*}).
In my measurements I have found that what I call the \textls[120]{mean} error in my paper in the latest Göttingen Commentationes, »Theoria combinationis observationum etc.«, is about \(=\frac{3\mathord{\overset{\prime\prime}{,}}5}{\surd n}\), \(n=\) the number of repetitions, when good and \textls[120]{less good} measurements from several stations are reckoned together.
With a very firm setup, very favourable (i.e.\ unshimmering) air, and exclusively heliotropic targets, however, it is considerably smaller.
All my measurements to date give 76 principal directions (38 forward and 38 in reverse), and the adjustment for errors showed the \textls[120]{mean} error of a principal direction to be \(=0\mathord{\overset{\prime\prime}{,}}47\).
They form a total of 26 triangles in which I measured all the angles, including several that form crossed quadrilaterals and pentagons. The adjustment was made without arbitrary decisions, without selection, and without exclusions, on strict principles of the calculus of probabilities, so that in the end everything fits together exactly.
Such crossed quadrilaterals would provide an excellent test for some surveys in which the sums of the angles are found to agree excellently everywhere, so that a triangle seldom fails to close by much over \(1^{\prime\prime}\). Yet that test (which is less within everyone's reach than computing a spherical excess), when it can be applied, sometimes shows quite conclusively that individual angles contain errors of \(2^{\prime\prime}\), \(3^{\prime\prime}\), or more.
The largest error in the sum of the unadjusted angles in my 26 triangles was \(2\mathord{\overset{\prime\prime}{,}}2\), where one direction went to the Michaelisthurm in Hamburg, which was very hard to sight and not entirely free from phase effects in sunshine. The next largest was \(1\mathord{\overset{\prime\prime}{,}}8\) in a triangle in which one direction also went to an extremely hard-to-see
\par\smallskip\noindent\rule{.24\textwidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{1.5em}\textsuperscript{*}) He also has 3 heliotropes of the second design, made by Mr.~\textsc{Rumpf}.\par}
\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{367}\par\medskip
\noindent non-heliotropic target.
I had wished to visit the station in the latter case once more and take the direction by heliotrope light, but could no longer get to it this year.
The large triangle Hohehagen-Brocken-Inselsberg is not included among the 26. The angle on Inselsberg was measured by \textsc{Gerling}, and the weather was very unfavourable for my measurements on Brocken, so that I could sight Inselsberg only 15 times (1823). Combined with the 15 sightings of 1821, which differ from them by less than \(1^{\prime\prime}\), they nevertheless give an excellent closure for this large triangle. --- In a country like Württemberg or Electoral Hesse, where there are so many high points, surveying is a pleasure and the largest triangles are easy to find.
It is the same in the southern part of Hanover.
But in the north, on the Lüneburg Heath, I have had unspeakable difficulties, and a reconnaissance undertaken last summer westward towards Bremen has so far yielded nothing to suggest even passably good triangles are possible.
High scaffolds could well overcome the difficulties, but I am apprehensive about the great cost in money and time, and even more about the loss of stability in the setup.
Farther south it would presumably be easier to get through the Osnabrück region to Bentheim, but most of the measurements would then have to extend across foreign territory.

\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\begin{center}
[4].\\
\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 13~January 1821.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad If all the external circumstances turn out to be more favourable during the actual survey than they have appeared so far, I believe I could well enjoy the work, and then I would also be very glad to undertake an extension of the triangulation to the west if I were charged with it.
A connection with \textsc{Krayenhoff}'s triangles is certainly desirable, but where are they to be found?
I do not know whether they have been printed anywhere, and my poor success with \textsc{Epailly}'s triangles leaves me quite discouraged.
Even \textsc{Laplace}, to whom I
\par\clearpage
\noindent368\hfill{\small\textbf{CORRESPONDENCE WITH OLBERS.}}\par\medskip
\noindent wrote about 9 weeks ago, has not replied at all.
In my opinion, all well-measured triangles of the 1st order should be regarded as something to which the entire public has a claim, and the whole of Europe should gradually be covered with such triangles.
Some years ago I worked out a method of my own for handling such measurements as efficiently as possible, since I find everything I have read about it utterly worthless.
For example, many mathematicians have gone to great lengths over the problem of computing longitude and latitude from distances from the meridian and the perpendicular, taking into account the elliptical shape of the Earth, while, as far as I know, no one has first asked

\par\noindent\hspace*{\parindent}1.\ how those distances, understood as they usually are, can be obtained from the survey with equal precision, since it appears that most people perform this computation as if in the plane or give altogether incorrect or unusable rules for it,

\par\noindent\hspace*{\parindent}2.\ whether it is expedient at all to use \textls[120]{distances understood in this way}, since it is certain that deriving them from the triangles with sufficient precision can be done only by extremely laborious calculations, just as passing back from them to the longitudes and latitudes also takes considerable effort.
The whole thing would simply be “putting the cart before the horse.”
“If anything useful is to be placed \textls[120]{between} the triangles and the longitudes and latitudes, it must be something quite different from those coordinates as ordinarily understood.”
I cannot explain in detail here how this is done in my theory. I will only remark that what I put between the triangles and the longitudes and latitudes \textls[120]{are the coordinates 1)~with which every point can most conveniently be represented in a plane}.
These coordinates are obtained very readily and easily from the measured triangles, without requiring very precise knowledge of the flattening of the Earth, and 2)~the longitude and latitude in turn follow from them just as easily, although one must of course know the flattening.
I intend to make this theory known with my future survey results, if I do not do so sooner, and for now I ask you to keep these ideas I have sketched to yourself.
I would very much like to apply them to the Hanover triangles and to all the others that can be connected with them
\par\clearpage
\noindent{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill369\par\medskip
\noindent and thus give a \textls[120]{Description géométrique} of a large part of Europe, if I were given adequate support through the sharing of results.
But!!

\par\noindent\hspace*{\parindent}Mr.~v.\ \textsc{Müffling} did send me his 15 triangles from the Rhine to Seeberg.
I have already connected Göttingen provisionally, though of course only very roughly.
For in 1812 I measured, on Hanstein, the angles between Göttingen, Brocken, and the Boineburg (the 2nd \textsc{Müffling} point). The position of Hanstein relative to Göttingen follows approximately from my angle measurements around here. The angles are admittedly uncertain by several minutes, but I believe the resulting placement of Göttingen is probably reliable to within about 100 metres.
The resulting difference in longitude between the Göttingen and Seeberg observatories is \mbox{3\textsuperscript{m}8\rlap{\textsuperscript{s}},7} in time, which agrees very closely with the astronomical determinations.
Thus, if Paris is \mbox{33\textsuperscript{m}35\textsuperscript{s}} west of Seeberg, it would be \mbox{30\textsuperscript{m}26\rlap{\textsuperscript{s}},3} west of Göttingen.
The new observatory lies \mbox{1\rlap{\textsuperscript{s}},9} east of the old one, which I formerly always placed \mbox{30\textsuperscript{m}23\(\tfrac{1}{2}\)\textsuperscript{s}} from Paris.

\begin{center}
\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 18~April 1822.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad All my computations are based on the following dimensions of the Earth
\[
\begin{array}{@{}r@{\;}c@{\;}l@{\;}c@{}}
a & = & 3\,271\,821 & \text{[toises]} \\
b & = & 3\,261\,011 & \text{»} \\
\text{Flatt.} & = & \tfrac{1}{302{,}68}.\;\text{[\textsuperscript{*})]} &
\end{array}
\]
I had actually intended to adopt \textsc{Walbeck}'s result exactly, \(\frac{1}{302{,}78}\).
Through a slip of the pen, however, I had long ago used the former value as the basis for calculating various auxiliary tables. I considered it all the less worthwhile to redo them on that account, since the difference is far below the accuracy attainable from all the arc measurements.

\begin{center}
\textsc{Gauss} to \textsc{Olbers}.\quad Zeven, 4~July 1824.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad The prospects for making further progress are extremely poor.
It will not be feasible to bypass Bremen as I had previously hoped, since
\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{2.75em}[\textsuperscript{*}) See the letters to \textsc{Olbers} of 6~July 1824, p.~320, note, and of 1~March 1827, p.~378.]\par}
\par\smallskip\noindent{\footnotesize IX.}\hfill{\footnotesize47}\par
\clearpage
\noindent370\hfill{\small\textbf{CORRESPONDENCE WITH OLBERS.}}\par\medskip
\noindent Weierberg cannot be connected with Brüttendorf.
But there is \textls[120]{nothing at all} else satisfactory that can be connected with Brüttendorf to the northwest or north.
\textsc{Müller}'s reconnaissance from Bremervörde to Osterholz has yielded absolutely \textls[120]{no} result.
The only point would be near Wentel, but it would probably give an angle of only about \(12^{0}\) at Bremen, one of \(46^{0}\) at Brüttendorf, and one of \(122^{0}\) at Wentel, p[raeterpro]pter, and I have no idea yet whether the sacrifice I would make by using so poor a triangle
\par
\begin{center}
\begin{tikzpicture}[x=.0075cm,y=-.0075cm,line cap=round,line join=round]
\coordinate (Bremen) at (228,231);
\coordinate (Wentel) at (490,77);
\coordinate (Bruettendorf) at (571,97);
\coordinate (Bottel) at (470,349);
\draw[line width=1.2pt]
  (Bremen) -- (320,175) -- (400,126) -- (Wentel)
  -- (503,78) -- (530,85) -- (Bruettendorf) -- cycle;
\draw[line width=1.05pt]
  (Wentel) -- (488,83)
  (487,96) -- (486,102)
  (486,113) -- (484,145)
  (483,155) -- (482,162)
  (481,177) -- (481,184)
  (480,197) -- (480,207)
  (478,220) -- (478,230)
  (477,247) -- (476,258)
  (475,272) -- (475,284)
  (473,298) -- (473,311)
  (473,323) -- (471,345);
\draw[line width=1.05pt]
  (Bruettendorf) -- (560,109)
  (557,121) -- (554,126)
  (551,138) -- (547,145)
  (541,160) -- (539,164)
  (535,176) -- (532,182)
  (527,193) -- (524,202)
  (521,210) -- (517,220)
  (513,233) -- (509,241)
  (504,256) -- (501,261)
  (496,275) -- (492,284)
  (488,294) -- (483,306)
  (480,318) -- (471,345);
\draw[line width=.75pt,fill=white] (Bottel) ellipse [x radius=.36mm,y radius=.30mm];
\node[font=\small\bfseries\itshape,inner sep=0pt,anchor=east] at (204,229) {Bremen};
\node[font=\small\bfseries\itshape,inner sep=0pt,anchor=south] at (503,61) {W.};
\node[font=\small\bfseries\itshape,inner sep=0pt,anchor=west] at (584,92) {Brüttendorf};
\node[font=\small\bfseries\itshape,inner sep=0pt,anchor=north] at (475,365) {Bottel};
\end{tikzpicture}
\end{center}
\noindent (which would be somewhat improved if Wentel could also be connected with Bottel) would be offset by a reasonably good prospect northwest of Wentel.
In the end I may therefore still have to include Steinberg in order to go around Bremen on the southeast, or else regard Bremen merely as a projecting tongue and seek the connection with \textsc{Krayenhoff} northward by way of Stade or southward by way of Osnabrück.
Pursuing the former option \textls[120]{alone} is also somewhat questionable because of the exceedingly poor quality of the northeastern \textsc{Krayenhoff} triangles (about which I wrote to you once before).
I should very much like to have your view on this .\ .\ .\ .\ .\ .

\begin{center}
\textsc{Gauss} to \textsc{Olbers}.\quad Zeven, 8~July 1824.
\end{center}

\par\noindent\hspace*{\parindent}I duly received your last two kind letters .\ .\ .\ .\ .\ .

\par\noindent\hspace*{\parindent}The first has quite disheartened me about all my measurements.
By rejecting the Bremen-Brüttendorf-Wentel triangle \textls[120]{because the
angle at Bremen is too acute}, you thereby also condemn what seems to be
the only possible way of getting around Bremen on the other side, for in the
Bremen-Bottel-Steinberg triangle the angle at Bremen will be much more
acute still. You do add, with your usual kindness, that in the case of that
triangle the accuracy would not suffer appreciably
\par\clearpage
\noindent{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill371\par\medskip
\noindent\textls[120]{on that account}, because I take such care to make my measurements precise.
But that reason, whose truth I shall leave open for now, can \textls[120]{not} reassure me
in the slightest.
My principle is that one should always observe as accurately as one can.
The degree of accuracy of the observations, no matter how high or low it
may be, always determines in turn the degree of accuracy one may require
of the results. And in my opinion the accuracy of the observations cannot
make an intrinsically bad triangle good. Otherwise it would at least have
been superfluous to measure the other good triangles with the same precision.
At best, such precision can then bring the whole system back on a par with
other intrinsically much poorer surveys.

\par\noindent\hspace*{\parindent}Up to now I have held it to be mere prejudice to consider triangles
with very small angles detrimental to \textls[120]{accuracy}, provided that the sides
opposite the acute angles do not serve as transition sides. I have considered
such triangles with small angles less satisfactory \textls[120]{only} because they
do not take one very far at a single step, and therefore require more time and
expense than if one can advance a long way in one step. Even this reason
falls away altogether if locating and preparing a large triangle takes perhaps
twice as long as measuring two triangles together that reach the same place,
one of which has a very acute angle. Even so, I have not acted entirely on
this principle. I have never adopted a triangle with a small angle until I had
exhausted \textls[120]{almost all} possibilities of avoiding it (except for the one that would
have led to poor measurements themselves, i.e.\ \textsc{Zach}'s high towers).
I had no expectation of thereby gaining anything in \textls[120]{accuracy}.
My motive was the perhaps pardonable wish to give the system as much beauty
and completeness of form as possible in addition to its intrinsic merit.

\par\noindent\hspace*{\parindent}But what I wrote about this in an earlier letter has failed to convince
\textls[120]{you}, and you require the precision of the measurements to make up for
the harm to accuracy that would otherwise arise from the acute angle, which
in my view is \textls[120]{impossible}. I am thus quite at a loss about my former view
\par\smallskip\noindent\hfill{\footnotesize 47\textsuperscript{*}}\par
\clearpage
\noindent372\hfill{\small\textbf{CORRESPONDENCE WITH OLBERS.}}\par\medskip
\noindent and doubtful whether it was not quite wrong, and at any rate I cannot
hope to convince others that it is right. As for the Bremen-Brüttendorf-Wentel
triangle in particular, I myself would have been very reluctant to choose it
because it is not \textls[120]{beautiful} and does not take one very far at one step.
As regards \textls[120]{accuracy}, however (quite apart from how accurate the angle
measurements themselves are), taking its angles as \(12^{0},46^{0},122^{0}\), I
would have put it \textls[120]{entirely} on a par with another whose angles were
\(76^{0},46^{0},58^{0}\).

\begin{center}
\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 19~February 1825.
\end{center}

\par\noindent\hspace*{\parindent}I am sending you my complete list of heights[\textsuperscript{*})].
A small change of \(\pm\,2{,}7\) feet has been made for Hamburg, since \textsc{Schumacher}
gives me the difference in height between the ball and the windows of the
chamber, which I formerly took to be 47,9 feet from \textsc{Benzenberg}'s
copper[plate engraving], as 53,3 from \textsc{Sonnin}'s copper[plate engraving].
For the time being I have therefore put the ball (my target) 2,7 higher
and the windows 2,7 [feet] lower than before.
This also places \textsc{Schumacher}'s barometer 2,7 [feet] lower than
before, hence \(-\,357{,}8\) [feet] relative to Göttingen and \(+\,70{,}4\)
[feet] \(= 11{,}73\) toises relative to your barometer.
The difference from your barometric determination is therefore now quite insignificant.
This will still be modified somewhat, however, since at some stations I also used the
floor of the lantern as a target, and \textsc{Schumacher} has not told me how far
it is below the ball. In any event, the relative heights of the three points
really ought to be measured properly by trigonometry (from a nearby station).

\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{2.75em}[\textsuperscript{*}) The original of this list is preserved among Gauss’s papers. The following is appended to it:]\par
\noindent\hspace*{2.75em}“The heights at the principal points, except for Göttingen, Lüneburg, and Hamburg,
for which the particulars are noted separately, always refer to the surface on which the repeating circle stood.
At most places this is a stone masonry pedestal 3\(\tfrac{1}{2}\) feet above the ground,
sometimes a couple of inches more, sometimes less.
Only at the meridian mark is this height somewhat greater, namely 5 feet”.\par
}

\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{373}\par\medskip
\begin{center}
\GaussNewcommand{\arraystretch}{1.2}
Relative Heights.\par\medskip
\begin{tabular}{|r|p{.70\linewidth}|c@{\hspace{.35em}}r|}
\hline
   & & \multicolumn{2}{c|}{Paris feet} \\
 1 & Göttingen, observatory, floor & & \(0\phantom{{,}0}\) \\
 2 & N. meridian mark (top of pedestal) & \(+\) & \(201{,}0\) \\
 3 & Hohehagen (top of pedestal) & \(+\) & \(1072{,}6\) \\
 4 & Hils (P.) & \(+\) & \(841{,}2\) \\
 5 & Brockenhaus (marble table on the tower) & \(+\) & \(3061{,}7\) \\
 6 & Lichtenberg (P.) & \(+\) & \(274{,}1\) \\
 7 & Deister, Calenberg (P.) & \(+\) & \(468{,}2\) \\
 8 & Garssen (P.) & \(-\) & \(242{,}5\) \\
 9 & Falkenberg (P.) & \(-\) & \(15{,}5\) \\
10 & Scharnhorst (P.) & \(-\) & \(190{,}6\) \\
11 & Breithorn (P.) & \(-\) & \(109{,}0\) \\
12 & Hauselberg (P.) & \(-\) & \(109{,}2\) \\
13 & Wulfsode (P.) & \(-\) & \(158{,}5\) \\
14 & Timpenberg (P.) & \(-\) & \(120{,}1\) \\
15 & Nindorf (P.) & \(-\) & \(120{,}0\) \\
16 & Lüneburg, Michaelis, floor of the lantern & \(-\) & \(243{,}2\) \\
17 & \hspace*{1.5em}\makebox[4.45em][l]{---}\makebox[3.15em][l]{---}ball & \(-\) & \(178{,}6\) \\
18 & \hspace*{1.5em}\makebox[4.45em][l]{---}\makebox[3.15em][l]{---}tip & \(-\) & \(168{,}3\) \\
19 & \hspace*{1.5em}\makebox[3.15em][l]{---}Johannis, ball & \(-\) & \(109{,}5\) \\
20 & \hspace*{1.5em}\makebox[4.45em][l]{---}\makebox[2.95em][l]{---}tip & \(-\) & \(101{,}4\) \\
21 & \hspace*{1.5em}\makebox[3.15em][l]{---}Nicolai, ball & \(-\) & \(199{,}3\) \\
22 & \hspace*{1.5em}\makebox[4.3em][l]{---}\makebox[2.4em][l]{---}tip & \(-\) & \(188{,}4\) \\
23 & \hspace*{1.5em}\makebox[2.95em][l]{---}Lamberti, ball & \(-\) & \(215{,}7\) \\
24 & \hspace*{1.5em}\makebox[4.45em][l]{---}\makebox[2.95em][l]{---}tip & \(-\) & \(207{,}7\) \\
25 & \hspace*{1.5em}\makebox[2.95em][l]{---}Highest point on Kalkberg & \(-\) & \(291{,}6\) \\
26 & \hspace*{1.5em}\makebox[2.95em][l]{---}Site just outside the N.W. gate & \(-\) & \(393{,}1\) \\
27 & Lüne, convent tower, ball & \(-\) & \(331{,}2\) \\
28 & \hspace*{.55em}\makebox[4.45em][l]{---}\makebox[3.9em][l]{---}tip & \(-\) & \(325{,}0\) \\
29 & Hamburg, Michaelisthurm, ball & \(-\) & \(31{,}2\) \\
\end{tabular}
\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{374}\hfill{\small\textbf{CORRESPONDENCE WITH OLBERS.}}\hfill\null\par\medskip

\begin{center}
\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|r|p{.70\linewidth}|c@{\hspace{.35em}}r|}
\hline
 & & \multicolumn{2}{c|}{Paris feet} \\
30 & Hamburg, Michaelisthurm, windows of the upper chamber & \(-\) & \(84{,}5\) \\
31 & Wilsede (P.) & \(+\) & \(45{,}8\) \\
32 & Elmhorst (P.) & \(-\) & \(202{,}9\) \\
33 & Litberg (P.) & \(-\) & \(278{,}1\) \\
34 & Bullerberg (P.) & \(-\) & \(315{,}7\) \\
35 & Bottel (P.) & \(-\) & \(318{,}5\) \\
36 & Steinberg (P.) & \(-\) & \(257{,}9\) \\
37 & Brüttendorf (P.) & \(-\) & \(326{,}3\) \\
38 & Zeven, church tower, floor of the lantern & \(-\) & \(347{,}0\) \\
39 & \hspace*{.6em}\makebox[5.05em][l]{---}\makebox[4.1em][l]{---}ball & \(-\) & \(323{,}8\) \\
40 & \hspace*{.6em}\makebox[5.05em][l]{---}\makebox[4.1em][l]{---}tip & \(-\) & \(316{,}8\) \\
41 & \hspace*{.6em}\makebox[3em][l]{---}Garden by the post house, near the Aue & \(-\) & \(430{,}5\) \\
42 & \hspace*{.6em}\makebox[3em][l]{---}Site in the field at the southern entrance to\newline\hspace*{4.65em}the village & \raisebox{-\normalbaselineskip}[0pt][0pt]{\(-\)} & \raisebox{-\normalbaselineskip}[0pt][0pt]{\(419{,}4\)} \\
43 & Bremen, Ansgarius, floor of the lantern & \(-\) & \(227{,}7\) \\
44 & \hspace*{1.2em}\makebox[5em][l]{---}\makebox[3.4em][l]{---}ball & \(-\) & \(172{,}1\) \\
45 & \hspace*{1.2em}\makebox[5em][l]{---}\makebox[3.4em][l]{---}tip & \(-\) & \(156{,}6\) \\
46 & \hspace*{1.2em}\makebox[3em][l]{---}Liebenfrauen, ball & \(-\) & \(215{,}4\) \\
47 & \hspace*{1.2em}\makebox[3em][l]{---}Cathedral, ball & \(-\) & \(244{,}2\) \\
48 & \hspace*{1.2em}\makebox[3.6em][l]{---}\makebox[2.15em][l]{---}tip & \(-\) & \(232{,}4\) \\
49 & \hspace*{1.2em}\makebox[3em][l]{---}Martini, ball & \(-\) & \(281{,}7\) \\
50 & \hspace*{1.2em}\makebox[3em][l]{---}Gymnasium, ball & \(-\) & \(315{,}9\) \\
51 & \hspace*{1.2em}\makebox[3em][l]{---}Street pavement at Domhof near the old\newline\hspace*{5.25em}museum & \raisebox{-\normalbaselineskip}[0pt][0pt]{\(-\)} & \raisebox{-\normalbaselineskip}[0pt][0pt]{\(453{,}8\)} \\
52 & \hspace*{1.2em}\makebox[3em][l]{---}Windmühlenberg by the Herdner Gate & \(-\) & \(443{,}3\) \\
53 & \hspace*{1.2em}\makebox[3em][l]{---}Garden by Dr.~\textsc{Olbers}'s house & \(-\) & \(452{,}7\) \\
54 & \hspace*{1.2em}\makebox[3em][l]{---}Floor in Dr.~\textsc{Olbers}'s observatory & \(-\) & \(430{,}7\) \\
55 & \hspace*{1.2em}\makebox[3em][l]{---}Barometer cistern, at the same place & \(-\) & \(428{,}2\) \\
56 & Brillit (P.) & \(-\) & \(342{,}2\) \\
57 & Garlster Haide (P.) & \(-\) & \(328{,}7\) \\
\end{tabular}
\end{center}

\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont \textbf{375}}\par\medskip

\begin{center}
\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 25~February 1825.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Now a few more words about geodetic levelling.
I am myself \textls[120]{quite clear} on the matter, but I do not know whether I can explain myself so briefly and still bring you to agree with me at once.

\par\noindent\hspace*{\parindent}I have always thought that the expression “local attraction” was very ill chosen and could easily give rise to mistaken views.
One should say that the directions of gravity do not follow the course they would take on a uniform spheroid.
The direction of gravity is the combined result of the attraction of all the constituents of the body of the Earth (and of centrifugal force), and given its irregular composition with respect to density and the unevenness of its surface, that direction cannot be the same as it would be on a regular spheroid.
Yet \textls[120]{whatever the composition may be}, through any point it is always possible to pass a surface that goes all the way around the Earth and to which the direction of gravity is \textls[120]{exactly} perpendicular, and the surface of a continuous liquid at rest would represent it.
\textbf{This} is the surface called a level surface (couche de niveau). To the points of \textls[120]{this} surface \textls[120]{we assign the same height}, without concerning ourselves in the least with whether or how much they deviate from an elliptic spheroid, and the heights above this surface are given both by the barometer and by trigonometric measurement, so that the two must always agree.
Here it is merely assumed\textsuperscript{*}) that the direction of gravity changes along each triangle side according to the law of continuity (though perhaps faster or more slowly than on the elliptic spheroid), and this assumption can give rise to a slight error only if at one of the triangulation stations there is a \textls[120]{genuine} local attraction that is merely local and confined to a small area

\par\smallskip\noindent\rule{.24\textwidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{.06\linewidth}\textsuperscript{*}) And of course it is also assumed that all zenith distances are measured reciprocally, as is the case in my survey \textls[120]{without exception}.
For \textls[120]{one-sided} measurements your remark is entirely justified, since the amplitude must then be calculated spheroidally.\par
}

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont \textbf{376}}\hfill{\small\textbf{CORRESPONDENCE WITH OLBERS.}}\hfill\null\par\medskip
\noindent (outside which it is imperceptible).
Yet I am convinced that, with at most the exception of the Brocken, no \textls[120]{such} local attraction occurs anywhere within the whole extent of my triangles and \textsc{Schumacher}'s.\ \mbox{.\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 9~October 1825.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad In recent days, with a view to my future work on Higher Geodesy, I have begun to put my thoughts in some order on a (very) small part of the subject of curved surfaces.
I am coming to see, however, that the distinctive character of my entire treatment obliges me, for the sake of coherence, to \textls[120]{start a long way back}, so that I must even begin by setting out my view of the radii of curvature of plane curves.
This has left me almost wondering whether it would be more advisable first to work out separately a part of this theory that is purely geometrical (in analytical form) and combines new and familiar material in a new form, perhaps detaching it from the work and putting it into our Commentationen as one or two papers.
For the present, however, I can leave the form of publication undecided, and in the meantime I shall continue putting it on paper.
\par\nobreak\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\par

\begin{center}
\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 2~April 1826.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad As for my survey, there is little I can decide \textls[120]{on my own}.
My \textls[120]{commission} is essentially complete as far as the trigonometric part is concerned, and I thought that, if \textsc{Schumacher} is willing to give me \textls[120]{adequate} support, I would make the zenith-sector observations in late summer.
The precarious state of my health deters me from proposing more extensive trigonometric measurements. In the meantime, \textls[120]{between ourselves}, I recently wrote to \textsc{Münster} to say that I was willing to devote my efforts to them in the future as well, should such measurements be requested.

\par\noindent\hspace*{\parindent}My theoretical work, with its \textls[120]{very} wide scope, unfortunately still has many gaps. The easiest way out for me would be if I
\par\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont \textbf{377}}\par\medskip
\noindent allowed myself to include all my computational procedures when publishing my measurements, but reserved their \textls[120]{derivation} from more fundamental principles for an entirely separate work in happier times to come.
Then there would be no difficulty anywhere.
For the present I shall undertake the precise adjustment of my 32 points, which give 51 triangles and 146 directions.
I have completed the adjustment of the heights (a very much easier task) in the past few days.\quad\mbox{.\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 14~January 1827.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad I believe I told you before that I have found it quite impracticable to make the work I intend to publish on my measurements entirely self-contained in theoretical respects as well, unless I first treat at least a large part of the theory separately elsewhere.
Explaining the grounds for my operations will already make for a bulky work, but, if I may put it this way, the \textls[120]{grounds} for the \textls[120]{grounds} cannot go into the work itself without making it quite a patchwork and still leaving it unsatisfactory.
I have therefore decided first to develop various theoretical subjects in separate papers, since only in this way can I work out these important new chapters of mathematics with a certain degree of completeness.
In a sense my prize essay on the transformation of surfaces is the first of these papers. I submitted the second to the royal Society a few months ago as Supplementum theoriae combinationis observationum etc.
It contains the principles that must be applied as the basis for the \textls[120]{adjustment} of the observations, and even a few examples from \textsc{Krayenhoff}'s measurements and my own.\newline
\mbox{.\ .\ .\ .\ .\ .}\par

\begin{center}
\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 1~March 1827.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad I have finished my paper, or perhaps more properly my first paper, on curved surfaces, but I shall not yet submit it to the Society, since in any event no volume
\par\smallskip\noindent\hspace*{0.03\linewidth}{\footnotesize\textbf{IX.}}\hfill{\footnotesize48}\hspace*{0.14\linewidth}\par
\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 378}\hfill{\small\textbf{CORRESPONDENCE WITH OLBERS.}}\hfill\null\par\medskip
\noindent will come out by the Easter fair.
Printing has not yet begun on the two papers I submitted in 1825 and 1826, on biquadratic residues and Suppl.\ theor.\ combin.\ observ.
The paper on curved surfaces really contains only a couple of propositions for \textls[120]{direct} use in my future work on the survey, namely 1)~what is required to calculate the excess of the sum of the 3 angles over \(180^{0}\) in a triangle whose sides are shortest lines on a \textls[120]{non}-spherical surface, and 2)~how in this case the excess must be distributed \textls[120]{unequally} among the three angles so that their sines become proportional to the opposite sides.
In practice this is quite unimportant, since even in the largest triangles that can be measured on Earth this inequality in the distribution is imperceptible. The dignity of science nevertheless demands that the nature of this inequality be clearly understood.
And so here, as on many other occasions, one may indeed exclaim Tantae molis erat! at the effort of getting that far. ---
More important than the solution of these 2 problems, however, is that the paper establishes several general principles from which the solution of a great many important problems can later be derived in a more specialized investigation.

\par\noindent\hspace*{\parindent}I return once more to the subject mentioned at the beginning of this letter.
I have based all my auxiliary tables and calculations on \textsc{Walbeck}'s flattening of \(\frac{1}{302{,}78}\), but I believe that all the arc measurements made so far, if their data were taken into account \textls[120]{in full}, would show that \textsc{Sabine}'s flattening of \(\scriptstyle\frac{1}{2\mkern5mu 8\mkern5mu 9}\) could be reconciled with them almost as well, and it seems to me that all existing arc measurements still cover far too small an extent to confine the flattening within narrower limits.
What is certain is that the Earth is an irregular body. The altitudes of the pole at different places (leaving errors of observation entirely aside) always vary by several arcseconds (perhaps quite a few arcseconds here and there) around the values one \textls[120]{calculates} on the assumption of some regular ellipsoid, and likewise the actual pendulum lengths vary around the calculated ones (the \textls[120]{mean} variation in the pendulum lengths is perhaps \(\scriptstyle\frac{1}{3\mkern7mu 0}\) of an English line).
But for that very reason arc measurements of small extent can contribute little to our knowledge of the mean figure of the Earth. In particular, I consider the Lapland
\par\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont \textbf{379}}\par\medskip
\noindent arc far too small.
This makes it all the more important, I think, that all precise triangulations in Europe should gradually be linked into a single whole.
I now have hopes of receiving the Bavarian triangles.
Once all the European observatories from Åbo to Palermo and from Nicolajef to Dublin are linked by triangles, so that their relative positions are determined with all the accuracy that the finest geodetic measurements can afford, it will be possible, i.e.\ it will be possible for our descendants, to judge everything with much greater \mbox{certainty.\ .\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 14~June 1830.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad I intend to devote the time I have left this summer for my own work to continuing my paper on biquadratic residues, to bring this work, whose earliest beginnings date back to 1805, closer to completion.
It will require at least two more substantial papers. For now, however, I shall stop at one and devote the first leisure I have after that to a different subject again, probably the theoretical methods of higher geodesy.
For quite some time it has been my fate always to take up work in which one cannot proceed \textls[120]{quickly} with the exposition.\quad\mbox{.\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 2~September 1837.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad \textsc{Gerling}, who has now completed his trigonometric measurements in Hesse, has now undertaken a further operation to determine the difference in longitude between Göttingen and Mannheim.
Signals are given on two mountains, Meisner and Feldberg. Those from the former are visible at my observatory, those from the latter at the Mannheim observatory, but both at once on an intermediate mountain near Marburg, where \textsc{Gerling} observes with a \textsc{Kessel} chronometer.
The signals are gunpowder signals by night and
\par\smallskip\noindent\hfill{\footnotesize 48\textsuperscript{*}}\hspace*{.12\linewidth}\par
\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont \textbf{380}}\hfill{\small\textbf{CORRESPONDENCE WITH GERLING.}}\hfill\null\par\medskip
\noindent heliotropic ones by day.
The weather is unfavourable. Quite a number of signals of both kinds have already been observed here, but according to his last letter \textsc{Gerling} had still seen almost nothing from the Feldberg.\ \mbox{.\ .\ .\ .\ .\ .}

\begin{center}\rule{.24\linewidth}{.4pt}\end{center}

\begin{center}
[5.]
\end{center}
\begin{center}
\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 5~October 1821.
\end{center}

\par\noindent\hspace*{\parindent}My hearty congratulations on the task you have undertaken.
I am glad it has come into your hands, since you will make it your duty to carry out the entire triangulation network with all possible care.
I consider this most desirable, and I always regret it when people, even at the stage of first-order triangles, are so sparing with their efforts that they resolve to use only as much precision as is absolutely necessary for the ultimate purpose.
The \textls[120]{most precise} knowledge of the relative positions of the most interesting points in a country can be useful in many respects, quite apart from the fact that it provides the best foundation for a detailed survey.
It would surely be of the utmost importance for the greater part of Europe to be covered entirely by a single network, and we shall get there by degrees. Each state should make it a point of honour to do its share so well that it is worthy of a place beside the best.

\par\noindent\hspace*{\parindent}I should think you would do well to choose the Meisner as a triangulation point too. You will be able to connect it \textls[120]{directly} to at least 5 of my triangulation points and probably to as many of \textsc{Müffling}'s besides.
I shall gladly lend a hand and, if it can be arranged at all, make the observations towards it from my side.
Heliotropes make such work extraordinarily easy, and no further preparations are needed on the Meisner beyond setting up a stone pedestal about \(1\frac{3}{4}\) feet square and rising 3 feet above the ground for the heliotrope and theodolite, and perhaps felling a few trees if a
\par\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont \textbf{381}}\par\medskip
\noindent completely unobstructed view cannot otherwise be obtained.\quad\mbox{.\ .\ .\ .\ .}\quad I have received no communication at all from Hanover concerning your triangulation. I have therefore left out the Köterberg, which would otherwise have served admirably for an accurate connection to the Hercules.
Meanwhile, I have carefully measured the direction of the Hohehagen-Hercules line relative to the other lines there.\\
\mbox{.\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 21~February 1822.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad If the connections to the Göttingen observatory and to the Inselsberg cannot be made from one spot on the Meisner, you can now use \textls[120]{both} spots.
It adds very little work, for according to the principles of probability theory, if you measure at both points the angles between the objects visible from both, you need only repeat the measurements half as often at each point as you would have done if you had used only one station.
You will have no difficulty determining the relative positions of the two points with the greatest precision and yet without needless \mbox{effort.\quad.\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 7~November 1822.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad At very shallow incidence, where it eventually becomes impossible to direct the beam, I have always had double reflection used with the \textls[120]{most splendid} success, feeding the heliotrope with a hand mirror set up in a suitable place on the ground instead of with the sun itself.
I recommend that you try this technique yourself.\quad\mbox{.\ .\ .\ .\ .\ .}

\par\noindent\hspace*{\parindent}Surveying in mountainous country is a pleasure, and the greater the distances, the greater the pleasure. With heliotropes there is no limit at all to those distances.
My \textls[120]{large} mirror, 1 square foot, had even penetrated the dense smoke from a moorland fire, a pall covering several square miles, from Lichtenberg to Falkenberg, nearly 12 miles. The smoke, to be sure, was too dense for the tiny heliotrope mirrors.\quad\mbox{.\ .\ .\ .\ .\ .}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont \textbf{382}}\hfill{\small\textbf{CORRESPONDENCE WITH GERLING.}}\hfill\null\par\medskip
\begin{center}
\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 27~July 1823.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad I have had \textsc{Repsold} make me another new eyepiece for my theodolite, with spider threads of almost incredible fineness, \(29^{\prime\prime}\) apart.
(Those in \textsc{Ertel}'s eyepiece, which are already quite fine but much thicker than those just mentioned, are \(36^{\prime\prime}\) apart.)
This arrangement is extremely advantageous in observing distant \textls[120]{faint} terrestrial objects. Unfortunately I received it only post festum.
The Hamburg tower, which almost always looked very faint from Nindorf, Timpenberg and Lüneburg because of the smoky haze in the air, gave me a great deal of trouble, as did the Lüneburg tower from Hamburg. On the whole the measurements in those parts are not quite as precise as the earlier ones, partly because of the incessant swaying of the towers.
The Michaelis-Thurm in Hamburg was never still all the time I was there. Its horizontal pendulum-like oscillations often exceed \(\frac{1}{2}\) arcminute.
Of all my triangulation points, this tower proved by far the worst as a station and (apart from the Brocken) also as a target.
\textsc{Repsold} also makes new bubble levels of extraordinary perfection, which he fills with naphtha instead of spirit of wine.
They come to rest much more quickly than the others.

\begingroup
\GaussNewcommand{\GerlingSeconds}[2]{#1\makebox[.42em][c]{,\makebox[0pt][r]{\textsuperscript{s}}}#2}
\begin{center}
\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 11~August 1823.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .\quad Your} wording, \textls[120]{if} I wished to sight from the Brocken on heliotrope light and did not prefer the little house, etc., seems to point to some misunderstanding of the reasons why I might go up the Brocken a second time.
Determining the direction to the Inselsberg precisely is indeed a principal objective, and there can be no question of sighting on the house at this distance, given how low and irregular it is.
Heliotrope light from the Inselsberg to the Brocken is therefore naturally the conditio sine qua non for my going there.
\par\noindent\hspace*{\parindent}This one reason alone, however, would still not justify my visiting again.
My 1821 measurements of the angles to my
\par\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 383}\par\medskip
\noindent own principal points had come out too scanty and not quite worthy of the whole enterprise, with the itinerant heliotrope and the unfavourable weather. I therefore wanted to repeat them by stationing heliotropes simultaneously at the points, and later to return once more to the Hohehagen and the Hils as well.
\par\noindent\hspace*{\parindent}Much as I would be delighted to send light for light from the Brocken and the Hohehagen to the Inselsberg, I am unable to spare you one of my heliotropes for this. If I had to cover the Hohehagen, the Hils, and perhaps Lichtenberg with a single itinerant heliotrope, I would get no further than in 1821.
\par\noindent\hspace*{\parindent}I can see several ways of getting around this:
\par\noindent\hspace*{\parindent}1) If you arrive at the Inselsberg and I at the Brocken at the same time and we send light to each other, with my assistant under orders to send you light from the Hohehagen from time to time and yours to send me light from the Meisner, then, with the benefit of the kind of weather often seen at the beginning of September, I can finish on the Brocken in a few days, perhaps in three. I can leave the assistant there with the heliotrope (he will continually send you light at the Inselsberg, as will the one on the Hohehagen), hurry to the Hohehagen, signal my arrival to you, and complete the work there relating to the Inselsberg in another few days (weather permitting). You can then dispose of your Inselsberg heliotrope as you please.
You will then receive light from the Hohehagen \textls[120]{continuously} for as long as I am there and, if you still need it, now and then once I am on the Hils.
\par\noindent\hspace*{\parindent}With regard to this plan, everything will therefore depend on whether you consider the connection with the Brocken and the Hanoverian triangles important enough to postpone stationing heliotropes on the Knill and the Milseburg until that plan has been carried out.
\par\noindent\hspace*{\parindent}2) Although I would prefer the course indicated above, since it establishes the connection between the measurements most completely, you could \textls[120]{if necessary} release the Inselsberg heliotrope earlier, as soon as I leave the Brocken, which can be made known by signals.
For the Hohehagen–Inselsberg direction, I would then have to be content with what I obtained in 1821 using \textsc{Encke}'s helio-
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 384}\hfill{\small\textbf{CORRESPONDENCE WITH GERLING.}}\hfill\null\par\medskip
\noindent trope.
It goes without saying that you would have to determine the position of the new stone and the heliotrope site relative to the \textls[120]{house} as precisely as possible.
I repeat, however, that it would be better if I could obtain the angle from the Inselsberg to the Brocken directly on the Hohehagen.
\par\noindent\hspace*{\parindent}3) The best course of all would probably be for you to obtain a third heliotrope at once.
The gains in accuracy and time that you would derive from it in future would surely more than outweigh the small expense.
This would be all the easier now because \textsc{Rumpf} happens to have a new heliotrope ready.
He made one for \textsc{Schumacher} (and has already sent it) and on that occasion made two at once, since, as he says, it is easier to work that way.
The second is therefore still available at present, though there is no doubt that he will easily find another opportunity to sell it.
(I have already received several enquiries from abroad.)
I have asked Mr.~\textsc{Rumpf} to make this heliotrope completely ready for shipment and to refrain from giving it to anyone else until you have made known your decision about it.
If you are interested in it, perhaps the safest and quickest course would be to have it sent to the Meisner or have it picked up.
\par\noindent\hspace*{\parindent}4) I could also set out for the Brocken somewhat earlier than you set out for the Inselsberg. You would therefore have to try to obtain the direction to the Inselsberg from the Milseburg before all others, so that, from the day to be agreed on when I arrive on the Brocken, your assistant sends me light from the Inselsberg to the Brocken continuously.
You would then need to keep your heliotrope on the Inselsberg for a shorter time after your own arrival.
\par\noindent\hspace*{\parindent}But if all this should prove incompatible with your plans, I would have to give up the entire expedition, at least for this year (in which case I ask you to let me know as soon as possible, so that my assistants and I can make our arrangements accordingly). I also do not know whether I would be able to make arrangements next year to the same extent as I can this time.
This time, that is, I offer to leave the starting time entirely up to you.
Just tell me precisely the \textls[120]{day} from which you will reliably send me light from the Inselsberg to the Brocken.
I shall definitely be there on that day, and in cases 1,
\par\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 385}\par\medskip
\noindent 2, 3 I shall also send you heliotrope light at once. In case 4, I shall do so as soon as your light gives the single attention signal, timed by ordinary clock beats of \GerlingSeconds{0}{4}, namely:
\par\smallskip
{\centering
\begin{tikzpicture}[x=.0074cm,y=.0074cm,inner sep=0pt,outer sep=0pt,line width=.65pt]
\node[font=\small,anchor=base] at (0,60) {0};
\node[font=\small,anchor=base] at (210,60) {\GerlingSeconds{0}{4}};
\node[font=\small,anchor=base] at (440,60) {\GerlingSeconds{0}{8}};
\node[font=\small,anchor=base] at (650,60) {\GerlingSeconds{1}{2}};
\node[font=\small,anchor=base] at (880,60) {\GerlingSeconds{1}{6}};
\node[font=\small,anchor=base] at (1090,60) {\GerlingSeconds{2}{0}};
\draw (0,0)--(210,0) (0,-15)--(0,15) (210,-15)--(210,15);
\draw (440,0)--(650,0) (440,-15)--(440,15) (650,-15)--(650,15);
\draw (880,0)--(1090,0) (880,-15)--(880,15) (1090,-15)--(1090,15);
\node[anchor=base west] at (1130,-15) {etc.};
\end{tikzpicture}\par}
\par\noindent\hspace*{\parindent}I should point out, however, that the mirror must always be covered quite completely and should remain covered somewhat longer than it is open. I mean as follows:
\par\smallskip
{\centering
\begin{tikzpicture}[x=.0074cm,y=.0074cm,inner sep=0pt,outer sep=0pt,line width=.65pt]
\node[font=\small,anchor=base] at (0,70) {0};
\node[font=\small,anchor=base] at (210,70) {\GerlingSeconds{0}{4}};
\node[font=\small,anchor=base] at (440,70) {\GerlingSeconds{0}{8}};
\node[font=\small,anchor=base] at (650,70) {\GerlingSeconds{1}{2}};
\node[font=\small,anchor=base] at (880,70) {\GerlingSeconds{1}{6}};
\node[font=\small,anchor=base] at (1090,70) {\GerlingSeconds{2}{0}};
\draw (0,0)--(245,0) (0,-15)--(0,15) (245,-15)--(245,15);
\draw (440,0)--(685,0) (440,-15)--(440,15) (685,-15)--(685,15);
\draw (880,0)--(1125,0) (880,-15)--(880,15) (1125,-15)--(1125,15);
\draw (0,15)--(0,52) (210,20)--(210,52) (440,15)--(440,52) (650,20)--(650,52) (880,15)--(880,52) (1090,20)--(1090,52);
\node[anchor=base west] at (1160,-1) {etc.};
\end{tikzpicture}\par}
\par\noindent\hspace*{\parindent}I give other signals using numbers, for example the number 3, according to the following scheme:
\par\noindent\hspace*{\parindent}\textls[120]{I} give an indefinite number of attention signals until\\
\hspace*{\parindent}\textls[120]{you} reply with the same signals and continue until\\
\hspace*{\parindent}\textls[120]{I} stop, at which point you stop too and \textls[120]{pay attention}.
We may then wait about \(\frac{1}{4}\) minute.
I then give the signal itself as follows:
\par\smallskip
{\centering
\begin{tikzpicture}[x=.0074cm,y=.0074cm,inner sep=0pt,outer sep=0pt,line width=.65pt]
\node[font=\small,anchor=base] at (360,60) {0};
\node[font=\small,anchor=base] at (575,60) {\GerlingSeconds{1}{6}};
\node[font=\small,anchor=base] at (730,60) {\GerlingSeconds{2}{0}};
\node[font=\small,anchor=base] at (953,60) {\GerlingSeconds{3}{6}};
\node[font=\small,anchor=base] at (1105,60) {\GerlingSeconds{4}{0}};
\node[font=\small,anchor=base] at (1327,60) {\GerlingSeconds{5}{6}};
\node[font=\small,anchor=base] at (1482,60) {\GerlingSeconds{6}{0}};
\node[font=\small,anchor=base] at (1704,60) {\GerlingSeconds{7}{6}};
\draw (365,0)--(575,0) (365,-15)--(365,15) (575,-15)--(575,15);
\draw (735,0)--(953,0) (735,-15)--(735,15) (953,-15)--(953,15);
\draw (1110,0)--(1322,0) (1110,-15)--(1110,15) (1322,-15)--(1322,15);
\draw (1482,0)--(1690,0) (1482,-15)--(1482,15) (1690,-15)--(1690,15);
\node[anchor=base west] at (55,-78) {\mbox{.\ .\ .\ .}};
\node[anchor=base] at (255,-78) {open};
\node[anchor=base] at (465,-78) {covered};
\node[anchor=base] at (670,-78) {open};
\node[anchor=base] at (1025,-78) {open};
\node[anchor=base] at (1400,-78) {open};
\node[anchor=base] at (1790,-78) {open};
\node[anchor=base west] at (1880,-78) {\mbox{.\ .\ .\ .}};
\node[anchor=base] at (670,-160) {No.~1};
\node[anchor=base] at (1025,-160) {No.~2};
\node[anchor=base] at (1400,-160) {No.~3};
\end{tikzpicture}\par}
\par\noindent\hspace*{\parindent}If the number is set \(=n\), the following alternate:
\par\smallskip
{\centering
\begin{tabular}{@{}r@{\quad}c@{\quad}l@{}}
 & \(n+1\) & times covered, for 4 beats,\\
with & \(n\) & times open, for 1 beat (in effect \(n\) flashes);
\end{tabular}\par}
\smallskip\noindent before and after, open, as specified, for a virtually indefinite time.
\par\noindent\hspace*{\parindent}You then repeat the same manoeuvre in reverse. Except when there has been a \textls[120]{long} interruption, however, you do so without waiting for my reply to your attention signal. Instead, after giving it about 10 to 20 times, you pause (open) for \(\frac{1}{4}\) minute and give the signal.
\par\noindent\hspace*{\parindent}Double signals, e.g.~\(3\,.\,3\), are announced by a double attention signal (\GerlingSeconds{0}{8} open and \GerlingSeconds{0}{8} covered). After the first number has been given, the mirror is left open for about 5 to \(10^{\mathrm{s}}\), and then the second number is given, thus:
\par\smallskip\noindent\hspace*{.035\linewidth}{\scriptsize IX.}\hfill{\normalsize49}\hspace*{.14\linewidth}\par
\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 386}\hfill{\small\textbf{CORRESPONDENCE WITH GERLING.}}\hfill\null\par\medskip
{\centering
\begin{tikzpicture}[x=.0074cm,y=.0074cm,inner sep=0pt,outer sep=0pt,line width=.65pt]
\node[font=\small,anchor=base] at (540,60) {\GerlingSeconds{6}{0}};
\node[font=\small,anchor=base] at (697,60) {\GerlingSeconds{7}{6}};
\node[font=\small,anchor=base] at (922,60) {\GerlingSeconds{12}{0}};
\node[font=\small,anchor=base] at (1078,60) {\GerlingSeconds{13}{6}};
\node[font=\small,anchor=base] at (1248,60) {\GerlingSeconds{14}{0}};
\node[font=\small,anchor=base] at (1405,60) {\GerlingSeconds{15}{6}};
\node[font=\small,anchor=base] at (1580,60) {\GerlingSeconds{16}{0}};
\node[font=\small,anchor=base] at (1736,60) {\GerlingSeconds{17}{6}};
\node[font=\small,anchor=base] at (1886,60) {\GerlingSeconds{18}{0}};
\node[font=\small,anchor=base] at (2041,60) {\GerlingSeconds{19}{6}};
\draw (516,0)--(728,0) (516,-15)--(516,15) (728,-15)--(728,15);
\draw (904,0)--(1115,0) (904,-15)--(904,15) (1115,-15)--(1115,15);
\draw (1221,0)--(1435,0) (1221,-15)--(1221,15) (1435,-15)--(1435,15);
\draw (1544,0)--(1756,0) (1544,-15)--(1544,15) (1756,-15)--(1756,15);
\draw (1846,0)--(2058,0) (1846,-15)--(1846,15) (2058,-15)--(2058,15);
\node[anchor=base west] at (20,-8) {\mbox{.\ .\ .\ .\ .\ .\ .\ .}};
\draw[line width=.45pt] (20,-35) .. controls (60,-52) and (90,-40) .. (125,-40) .. controls (139,-40) and (144,-47) .. (147,-49) .. controls (152,-43) and (165,-39) .. (178,-39) .. controls (210,-40) and (230,-48) .. (263,-36);
\node[anchor=base west] at (20,-100) {as before};
\node[anchor=base west] at (340,-100) {No.~3};
\node[anchor=base] at (1167,-100) {1\textsuperscript{*}};
\node[anchor=base] at (1486,-100) {2\textsuperscript{*}};
\node[anchor=base] at (1800,-100) {3\textsuperscript{*}};
\node[anchor=base west] at (2110,-8) {\mbox{.\ .\ .\ .\ .\ .}};
\node[anchor=base] at (2195,-100) {open};
\end{tikzpicture}\par}
\par\noindent\hspace*{\parindent}As I have said, I leave the starting day up to you.
I must only be told early enough to have at least 4 to 5 days after receiving your letter to send orders to my assistants in Hanover (for all the work is now at a standstill), so that they too are in place at the right time.
\par\noindent\hspace*{\parindent}There is one more circumstance I must mention.
The assistants on the Hohehagen and the Meisner and, when I am on the Hohehagen, possibly the one on the Brocken, have to send light in 2 directions, thus alternately.
\par\noindent\hspace*{\parindent}They will divide the time equally, giving 1 hour or 2 to one and then to the other.
But it will be well for such assistants, whenever they intend to switch, to announce it about 5 minutes in advance by means of an attention signal lasting \(\frac{1}{2}\) minute, so that [t]he [observer] does not risk being left in the middle of a series of observations by the sudden interruption and can first bring it to a proper close.
While I am on the Hohehagen, your assistant could perhaps also send me light occasionally from the Meisner.
Meanwhile I shall probably be able to sight on the stone itself once I know where it stands, \textls[120]{if} it is coloured \textls[120]{black} (with tar), as I ask that it be.
But in that case the assistant must not stand right next to the stone.
So instruct him to keep a dozen paces to one side of the direction to the Hohehagen, especially \textls[120]{whenever} the sun is not shining and, when it is shining, each time as soon as the heliotrope has been set.
Perhaps you could also instruct him to send light to Göttingen once before then.
From the 18th of this month a watch will be kept daily between 2 and \(2\frac{1}{2}\) o'clock, and receipt of light will be indicated by a reply.
But I fear that your assistant will have difficulty finding the direction.
If I knew the spot, I would solicit his light with my own.
So far, however, I cannot see anything resembling a stone on the summit through the telescope.
The highest part of the Meisner is visible here as a (vertically) narrow strip and as a bare patch showing above the trees.
\par\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 387}\par\medskip
\par\noindent\hspace*{\parindent}In case No.~4 you would announce your arrival on the Inselsberg to the assistant on the Hohehagen by sending light once.
It lies \(98^{0}\,28^{\prime}\) to the left of the Seeberg Observatory.
\par\noindent\hspace*{\parindent}I leave it to you whether you also wish to have light sent to me there from the Meisner once more when I am on the Hils.
It would in any case contribute to the complete connection.
I meant to call for it myself, since by then I shall know the spot precisely enough.
\par\noindent\hspace*{\parindent}If possible, the heliotrope light should be exactly in line with the triangulation point as seen from the spot where I myself am measuring at the time. If that is impracticable, e.g. on the Brocken, the deviation will of course be measured precisely.
\par\noindent\hspace*{\parindent}At the Hercules I sighted on the head from the Hohehagen. From the Brocken, the Hercules was bisected only 4 times, and I sighted on the whole station, or more precisely on the whole pyramidal top of the octagon. --- The Knill is invisible from the Hohehagen, but I suspect that Amöneburg is visible, perhaps also \mbox{Hohelohr.\quad.\ .\ .\ .\ .\ .}
\par
\endgroup

\begingroup
\GaussNewcommand{\GerlingSeptSeconds}[2]{#1\makebox[.42em][c]{,\makebox[0pt][r]{\textsuperscript{s}}}#2}
\begin{center}
\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 1~September 1823.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .\quad I} have merely described my method of telegraphing to you. The numerical signals have no fixed, permanent values, any more than \(a\) and \(x,y,z\) have in algebra. The meanings are always agreed on beforehand for such circumstances as can be anticipated.
I am concerned, however, that telegraphing would be very uncertain, at least with the Meisner heliotrope, for it seems to me that it must be very poorly adjusted.
Particularly in the hour from 2---3\textsuperscript{h} (when the other objects are usually shimmering too strongly for any usable measurement)\textsuperscript{*}), I have invariably found that the light suddenly cuts out at its brightest, then remains completely invisible for a while, gradually reappears as the tiniest point, and only at last reaches full brilliance. Unfortunately, it \textls[120]{retains} that brilliance only for a short time (sometimes only \(\frac{1}{4}\) minute). Under such circumstances, there can be no question of reliable telegraphing.
\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\nobreak
{\footnotesize\noindent\hspace*{\parindent}\textsuperscript{*}) Between 6 and 7\textsuperscript{h}, that is, I watched it less often because I did not want to lose any time for measurement.\par}
\smallskip\noindent\hfill{\small49\textsuperscript{*}}\hspace*{.123\linewidth}\par
\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 388}\hfill{\small\textbf{CORRESPONDENCE WITH GERLING.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}In 1822 I had a similar case with the oldest heliotrope, then on the Deister, whose adjustment had presumably suffered from rough transport.
I got around the problem at the time with a temporary remedy.
We made repeated trials. I first indicated to Lieutenant \textsc{Hartmann}, by a particular signal, \textls[120]{that} the trials were to be made.
He then let the image of the sun pass through the crosshairs many times at different heights,
\par\vspace{.7cm}
{\centering
\begin{tikzpicture}[x=.0074cm,y=-.0074cm,line width=.8pt,line cap=round,line join=round]
\draw (103,151) .. controls (103,118) and (130,91) .. (164,92) .. controls (197,92) and (224,119) .. (225,151) .. controls (225,184) and (196,211) .. (162,211) .. controls (129,209) and (103,184) .. (103,151) -- cycle;
\draw (50,151)--(163,152)--(269,152);
\draw (164,39)--(163,151)--(161,259);
\draw (515,181) .. controls (515,146) and (540,119) .. (576,120) .. controls (610,120) and (637,146) .. (637,180) .. controls (638,213) and (609,240) .. (574,241) .. controls (540,240) and (515,214) .. (515,181) -- cycle;
\draw (468,154)--(575,154)--(678,154);
\draw (576,45)--(575,154)--(574,262);
\draw (922,123) .. controls (921,89) and (949,62) .. (983,63) .. controls (1017,62) and (1043,90) .. (1043,123) .. controls (1044,157) and (1016,183) .. (983,183) .. controls (949,184) and (922,157) .. (922,123) -- cycle;
\draw (874,153)--(983,153)--(1091,153);
\draw (983,48)--(983,153)--(982,260);
\end{tikzpicture}\par}
\vspace{.7cm}\noindent and I indicated to him the moment when I first saw his light at full strength by opening my heliotrope, and the end of the light at full strength by covering it.
It goes without saying that the sun was always nearly centred on the crosshairs of my heliotrope during this operation, to make quite sure that my light reached him at full strength.
So 3 people were needed on my side: one to keep the heliotrope nearly centred, a second to observe the heliotrope on the other side through the telescope (the distance was \(8\frac{1}{2}\) miles), and a third to uncover or cover the heliotrope mirror as the second called out (simply by stepping in front of it).
I would very much like to do this with you as well.
The 3-fold attention signal (\GerlingSeptSeconds{1}{2} covered, \GerlingSeptSeconds{1}{2} open, \GerlingSeptSeconds{1}{2} covered, etc.\ etc.) could indicate the intention to make the trial (which one makes only when there is little danger of cloud cover). The first to give the signal is the one who wants to test the other's heliotrope.
Since it is easy to preach to the learned, I need hardly add anything about how to make use of the trials.
With a similar angular setting, this method is almost as good as an actual adjustment, since the person with the heliotrope that was tested knows how to let the sun's image pass through and whether to reset the instrument \textls[120]{before} the sun has passed out of view or after it has already partly passed out of view, etc.
Hopefully the \textls[120]{new} heliotrope will be well adjusted.
\par\noindent\hspace*{\parindent}What you write to me about the \textls[120]{difference} between your signalling and mine is not quite clear to me.
What seems to me absolutely essential
\par\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 389}\par\medskip
\noindent is that the attention signal must first be \textls[120]{answered} before the actual signal is given. But whether the former and the latter signals are observed with a separate telescope or, if none is available, with the heliotrope telescope amounts, I think, to the same thing.
\par\noindent\hspace*{\parindent}I have often changed my method of signalling. The one I wrote to you about seems to me the most suitable.
Unfortunately, I neglected to make a copy for myself, and even now I can no longer recall it quite exactly from memory alone.
So please be so kind as to have this passage of my letter \mbox{copied for me.\quad.\ .\ .\ .\ .\ .}
\par
\endgroup

\begin{center}
\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 5~September 1823.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad I definitely want you to put the heliotrope [on the
Inselsberg] exactly in line with the theodolite site and to pitch the tent
as symmetrically as possible. If you could give the side facing the
Brocken a dark colour, so much the better. I
\textls[120]{hope} that the heliotrope there will far outshine the tent. But I
did have a case in 1822 when the \textls[120]{white} tent in Scharnhorst made my
observations in Garssen unusable for an entire day. It should be noted,
though, that first the tent turned its sunlit southern side towards me,
and second the heliotrope light was very weak. Neither condition
applies here. Still, as a precaution I would like the heliotrope
\textls[120]{not to be placed off-centre}, since otherwise the tent could contribute
slightly to distorting the angle. I suspect that if, for example, the
tent is \(\frac{1}{40}\) as bright as the heliotrope and the latter is far enough away for
the separation to be \(4^{\prime\prime}\), the angle will be distorted by \(0\mathord{\ooalign{\hfil\(\vphantom{0}^{\prime\prime}\)\hfil\cr\hfil\({,}\)\hfil\cr}}1\).\\*
\mbox{.\ .\ .\ .\ .\ .}\par

\begin{center}
\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 3~October 1823.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Allow me a few further \mbox{remarks.\quad\mbox{.\ .\ .\ .\ .\ .}}
\par\noindent\hspace*{\parindent}1) When comparing two points, I always start with the one
I most fear might fail.
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 390}\hfill{\small\textbf{CORRESPONDENCE WITH GERLING.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}2) If the second point is a heliotrope light and there is less than the greatest confidence
that it will hold, I take readings more often than usual. When the risk
was extremely slight, I sometimes took more than 10, i.e.\ 15,
or even 20 measurements before reading again. One always puts a great deal
at risk in doing this, however. If there is considerable fear that the second
point may fail, I may take a reading after the third or even the second observation, or with
every observation. The same applies if the first point is absent for rather a long
time.
\par\noindent\hspace*{\parindent}3) If I am in the middle of a series of observations in which the first point
has been bisected, I like to have someone look through a hand-held telescope before I release
the alidade to see whether the second point is visible. But if it fails
after the alidade has already been released and does not reappear, the
measurement is not lost for that reason. If need be, I then bisect a third point
and so obtain mixed angles. On my visit to the Brocken this time,
however, this happened only once, when I took 2 times
(Ilefeld-Hohehagen) \(+\) 2 times (Ilefeld-Hils). Such mixed angles are used in the
system just as well as pure ones and wholly pro rata. In 1821 I had
many mixed angles, less often thereafter. At most stations, therefore, I have
auxiliary directions in addition to the principal directions, particularly in
1821, when I had only one heliotrope. I like to choose pointed towers for
auxiliary directions, ones that are reasonably close and, if possible,
reasonably close to the horizontal plane. This last condition could of course
not be met on the Brocken. Huyseburg lies \(1^{0}\,37^{\prime}\), Hüttenrode \(1^{0}\,54^{\prime}\), and a pole
on the Wurmberg that I had erected in 1821 and replaced in 1823
(though at a somewhat different spot) \(2^{0}\,13^{\prime}\) below the horizon.
\par

\begin{center}
\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 19~July 1827.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Although the weather was less favourable to my astronomical work
than I had wished, I nevertheless believe I have determined the amplitude
of the arc between the observatories at Göttingen
and Altona to within a very small fraction of an arcsecond. I used
a very large number of stars and
made some 900 observations in all. There remains a difference of
\par\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 391}\par\medskip
\noindent \(5^{\prime\prime}\) from the calculation based on the triangles using \textsc{Walbeck}'s dimensions of the Earth,
and so it would have been very interesting to have another point
in between. With the sector it was impossible under the prevailing circumstances.
But perhaps we shall observe together in Celle at some future time, with a transit
instrument to be set up in the prime vertical, with \textsc{Schumacher} observing
beforehand in Altona and me afterwards in \mbox{Göttingen.\quad\mbox{.\ .\ .\ .\ .\ .}}\quad Before my
journey I was also sent all the Bavarian triangles,
which are linked to mine by \mbox{yours.\quad\mbox{.\ .\ .\ .\ .\ .}}
\par

\begin{center}
\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 12~September 1838.
\end{center}
\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad As for the difference in longitude with Paris, I have never myself compiled the results that \textsc{Triesnecker}, \textsc{Wurm}, and others have obtained from stellar occultations, etc. You yourself are therefore just as well placed as I am to determine \textls[120]{this} result. On the other hand, from the differences in longitude between Jever and Göttingen and likewise between Bentheim and Göttingen, as they followed from my trigonometric measurements and my son's, respectively, and from those of Jever and Bentheim with Paris as given by \textsc{Krayenhoff}, I derived the difference in longitude between Göttingen and Paris that you will find given in \textsc{Harding}'s ephemerides. I have done no new calculation on this account. A complete adjustment of all the triangles that form a ring around the Oldenburg territory would produce a change for Jever, though only a very small one. Jever could even be left out altogether and Emden and Onstwedde used instead, as \textsc{Hartmann}'s measurements reached those places. In any case the change in the final result would be quite insignificant, and I have thus far thought it all the less worth making a new calculation because \textsc{Krayenhoff}'s measurements are, as you can see from my Supplem. theor. comb., much poorer than their reputation.
\par\noindent\hspace*{\parindent}You could obtain a third determination from Altona, whose difference from Göttingen has been determined trigonometrically (see Breitenunterschied [Art.~19]), just as the difference from Greenwich has been determined chronometrically. But I have made no compilation of the relevant data myself and must therefore leave this to you.\quad\mbox{.\ .\ .\ .\ .\ .}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 392}\hfill{\small\textbf{CORRESPONDENCE WITH GERLING.}}\hfill\null\par\medskip
\begin{center}
\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 14~November 1838.
\end{center}
\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad You must kindly excuse my having given no further answer to your penultimate letter. I could think of scarcely anything to add to what I communicated in my last letter [of 12~September].
\par\noindent\hspace*{\parindent}As for facts, I really have nothing to add except to refer you to \textsc{Lindenau-Bohnenberger}'s journal, volume IV, p.~119, where you will find the relative position of the old and new observatories here already given. I might add the following two remarks.
\par\noindent\hspace*{\parindent}1) The difference in longitude is given in \textls[120]{time}.
\par\noindent\hspace*{\parindent}2) The position of the new observatory in the passage cited refers to the centre of the rotunda. If I am not mistaken, I previously communicated to you its position relative to the midpoint of the axis of \textsc{Reichenbach}'s meridian circle. If, however, you wish to calculate precisely the position of the latter point relative to the centre of the old observatory, I transcribe the following from my list of coordinates for that purpose:
\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrr@{}}
Centre of the dome & \(-3{,}104\) & \(-7{,}324\)\\
Midpoint of the axis of \textsc{Reichenbach}'s meridian circle & \(0\) & \(0\)\\
Centre of the old observatory & \(-193{,}54\) & \(+541{,}9\).
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}The unit is the metre. In the first number, \(+\) means south, and in the second, \(+\) means west.
\par\noindent\hspace*{\parindent}If you now ask \textls[120]{my} opinion on the \textls[120]{reduction value} to use in expressing your longitudes relative to Paris, I can only say that I regard it as a matter of very little consequence, provided you also state \textls[120]{which} number you took as your basis. Indeed, whatever you choose, the latitude in this respect, or the extent of the leeway, remains
\par\noindent\hspace*{\parindent}\hangindent=2.8em\hangafter=1 A.\quad \textls[120]{extremely} insignificant for any practical purpose, e.g. drawing maps.
\par\noindent\hspace*{\parindent}\hangindent=2.8em\hangafter=1 B.\quad twenty or fifty times greater than all the \textls[120]{relative} differences among all your determinations.

\par\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 393}\par\medskip
\par\noindent\hspace*{\parindent}Since the latter really constitute the \textls[120]{essence of your work}, this seems to me sufficient justification for the opinion expressed above.
\par\noindent\hspace*{\parindent}In your penultimate letter you speak of the discrepancies in the difference in longitude between Paris and Göttingen obtained by different routes, which amount to as much as \(\frac{3}{4}\) of a second in time, as very considerable. I would not call them that.
\par\noindent\hspace*{\parindent}Indeed, in this connection you seem to me to have entirely overlooked what I worked out on p.~73 [*)] of my paper on the difference in latitude between Göttingen and Altona. If one found geodetically, by two different routes between two points not excessively far apart, differences in longitude that differed by 11 seconds of arc, that would be an enormous error, showing that exceptionally poor observations had crept in or that the calculations had been poorly done.
\par\noindent\hspace*{\parindent}But Paris and Göttingen are very far apart indeed. I believe the measurements of \textsc{Delambre} and \textsc{Krayenhoff} bear no comparison with ours in accuracy, and they were also computed by quite different methods and with quite different elements. I would therefore not be surprised if the difference in longitude thus found differed by some seconds of arc from another also found geodetically, but by a route through, for example, Strassburg, Mannheim, etc.
\par\noindent\hspace*{\parindent}Yet \textls[120]{that} is not at issue here at all. The issue is the difference between the astronomically determined longitudes, which on closer examination mean something \textls[120]{quite different} from geodetic longitudes. The former refer to the progression of the positions of the vertical lines and of the planes drawn through them parallel to the Earth's axis. The latter refer to distances on the surface of the Earth, which \textls[120]{is no ellipsoid at all}, although an ellipsoid can be considered a kind of approximation to it.
\par\noindent\hspace*{\parindent}Given the innumerable known discrepancies between geodetic and astronomical determinations of latitude, one must expect differences of the same order in longitude everywhere. A difference
\par\vfill
\noindent\rule{.22\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[*) Pp.~49/50 of this volume.]\par}
\medskip\noindent{\small IX.}\hfill 50\hspace*{1.5em}\par

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 394}\hfill{\footnotesize\textbf{CORRESPONDENCE WITH GERLING, ON THE HANOVER TRIANGULATION.}}\hfill\null\par\medskip
\noindent of \(11^{\prime\prime}\), even between two places \textls[120]{much} nearer to one another than Göttingen and Paris, is essentially nothing. There would be absolutely nothing remarkable if even one twice as great were found between Göttingen and Marburg.
\par\noindent\hspace*{\parindent}Do not overlook, then, that the discrepancies you found might very well be entirely correct even if \textls[120]{all} the observations were perfect and absolutely free from error (which they are not). There is \textls[120]{no reason at all} to expect that
\par\noindent\hspace*{\parindent}1) the difference between Göttingen and Paris computed from geodetic measurements on the assumption of particular dimensions of the ellipsoid,
\par\noindent\hspace*{\parindent}2) the one found from astronomical observations,
\par\noindent\hspace*{\parindent}3) the one found by a combination of methods, namely geodetically between Göttingen and Altona and astronomically between Altona-Greenwich-Paris,
\par\noindent should agree with one another, since these three numbers really mean quite different things.
\par\noindent\hspace*{\parindent}If in a future publication of the results of my measurements I should give some of them in the form of differences in latitude and longitude, I will certainly not express the latter with respect to Paris, which does not concern me at all. But if for any reason you think it advisable to communicate yours in such a form, I repeat that I consider it quite immaterial which reduction value you use, so long as the reader is left in no doubt that the fractions of a second appearing in the values can make no claim to exact significance in themselves. They serve only as a means of recovering any desired difference between any two of your numbers with such precision that none of the precision of your measurements themselves is lost. Without wishing to anticipate your decision, I would, on the assumption just stated, take as the basis the number that has come out, taliter qualiter, of the existing geodetic connection between Göttingen and Paris, since the astronomical longitudes, which mean something quite different, are really entirely out of the question here.\quad\mbox{.\ .\ .\ .\ .\ .}
\begin{center}\rule{.12\linewidth}{.4pt}\end{center}

\par\clearpage
\noindent\null\hfill{\footnotesize\textbf{REMARKS. CORRESPONDENCE ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 395}\par\medskip
\begin{center}\textbf{REMARKS.}\end{center}
\begingroup\small
\par\noindent\hspace*{\parindent}The preceding letters have been printed from the originals.
\par\noindent\hspace*{\parindent}Attached to the letter to \textsc{Bessel} of 26~December 1821, pp.~349/351, was a sketch showing the 5 triangles from the side Hohehagen-Inselsberg to the side Hils-Lichtenberg (see the figure on p.~299) and also the sight lines from Hils towards Deister and Brelingerberg. Brelingerberg, north of Hanover, and Wohlenberg, northwest of Braunschweig, were considered as triangulation stations in the reconnaissance of 1821. At the start of work the following year, however, the former was found unsuitable, and the latter was left out as superfluous. The letter to \textsc{Bessel} of 15~November 1822, pp.~351/358, probably also had a map.
\par\noindent\hspace*{\parindent}Regarding the letters to \textsc{Olbers} of 4 and 8~July 1824, pp.~369/372, it should also be noted that the point Wentel mentioned in them was not included in the system.
\par\noindent\hspace*{\parindent}As \textsc{Gauss}'s report on the work in 1824 to the Hanoverian ministry puts it, »a very good system of triangles had been formed as far as Bremen more quickly than the great difficulties had given reason to hope.« »But the prospects for extending the triangles further now became all the gloomier.\ \mbox{.\ .\ .\ .}\quad After all attempts to connect a new triangulation station to Brüttendorf failed, one expedient remained, namely to include Steinberg in the system of triangles.« But no new triangle could be joined to the side Bremen-Steinberg either. »Without a fortunate circumstance that had just arisen, the prospects for continuing the measurements would have been very poor, since all possibilities now seemed exhausted.« The fortunate circumstance mentioned was \textsc{Gauss}'s discovery from the Ansgariusthurm in Bremen that the tip of the tower at Zeven was still just visible from there. The visibility of Bremen from Zeven had previously gone unnoticed because of peat smoke. Zeven could also be connected not only with Bremen but with the preceding points, Steinberg, Wilsede, and Litberg. The chain of triangles could then be extended from Bremen-Zeven. (See the extract from \textsc{Gauss}'s report on the work in 1825 given later, as well as the letter to \textsc{Olbers} from July 1825, which also follows.)
\par\noindent\hspace*{\parindent}The numerical signals transmitted by heliotrope mentioned in the letter to \textsc{Gerling} of 11~August 1823, pp.~385/386, had prearranged meanings, some of which varied from station to station (according to some brief notes in the observation and calculation books for the arc measurement). (See also the beginning of the letter to \textsc{Gerling} of 1~September 1823, p.~387.) For example, according to one record, 1 meant: things are going well as they are, 2: dim the light, 3: stop for today, 1\,.\,1: depart for the next point.
\par\noindent\hspace*{\parindent}The following letters to \textsc{Schumacher} also concern the arc measurement work in the years 1821/1825: 6 and 30~May, 11~July, 29~September, and 24~October 1821; 10~May, 10~June, 6 and 30~August, 6, 18, 24, and 29~September, 8~October, and 10~November 1822; 8 and 18~June, 23~July, early August, 21~August, 18~September, and 23~October 1823; 24~June, 1~July, 27~September, 17~October, 28~November 1824, and January 1825; 29~April, 14, 20, and 26~June, 11 and 15~July, and 14~August 1825. (See Briefwechsel \textsc{Gauss-Schumacher}, first volume, pp.~229/245, pp.~265/291, pp.~311/325, pp.~334/336, pp.~397/413, pp.~426/430. Second volume, pp.~1/3, pp.~14/31.)
\par\noindent\hspace*{\parindent}The often-mentioned triangulation of the Electorate of Hanover by French engineer-geographers under Lieutenant Colonel \textsc{Epailly} took place in 1804 and 1805 during the French occupation. It was intended to provide the data for the cartographic survey. In early 1821 \textsc{Gauss} received the table of \textsc{Epailly}'s triangles, together with a report by \textsc{Epailly} on his work, from the French Ministry of War through \textsc{Laplace}'s intercession.
\par\noindent\hfill\textsc{Krüger}.\par
\endgroup
\begin{center}\rule{.12\linewidth}{.4pt}\end{center}
\vfill\noindent\hfill 50\textsuperscript{*}\hspace*{1.5em}\par

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 396}\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\null\par\medskip
\begin{center}
{\large\textbf{PUBLICATIONS}}\par\bigskip
{\large\textbf{ON THE HANOVER TRIANGULATION.}}\par\medskip
[II.]\par\bigskip
\rule{.74\linewidth}{.4pt}\\[-.5ex]
{\small Astronomische Nachrichten, volume I, no.~7, February 1822, pp.~105---106.}\\[-.5ex]
\rule{.74\linewidth}{.4pt}
\end{center}
\par\noindent\hspace*{\parindent}\{It is well known that the Hanoverian government is continuing the arc measurement begun by His Majesty the King of Denmark, that eminent patron of the sciences, which extends in latitude from the northernmost point of Jutland to the southernmost boundary of Lauenburg, and has entrusted the work to Court Councillor \textsc{Gauss} in Göttingen. Our common triangles are Hamburg-Hohenhorn-Lüneburg and Hohenhorn-Lauenburg-Lüneburg. In these triangles the angle at Hamburg was observed by me alone, and the angles at Lüneburg jointly by Court Councillor \textsc{Gauss} and me (the difference between our measurements was under \(0^{\prime\prime}{,}3\)). The angles at Hohenhorn and Lauenburg were measured at the same time (1818) by Captain v.~\textsc{Caroc}. Last year the Court Councillor began his triangles at the southern boundary, and the extract from his letter that I give here contains a brief account of this.
\par\noindent\hfill\textit{S}[\textit{chumacher}].\}\par
\begin{center}Extract from a letter by Court Councillor and Knight \textsc{Gauss}.\end{center}
\par\noindent\hspace*{\parindent}I have the pleasure of showing you the state of my triangulation on the small map enclosed. The heavy lines indicate directions based on measurements already made, and the dotted lines indicate planned directions. I unfortunately have reason to fear that Brelingerberg is visible from neither Wohlenberg nor Lichtenberg (I myself have been to none of the 3 places). In general, forming large triangles in the Lüneburg Heath will be very difficult.

\par\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 397}\par\medskip
\par\noindent\hspace*{\parindent}Brelingerberg, Deister, Lichtenberg, and Inselsberg have been made visible by heliotrope light, and at the Brocken station so have Hohehagen and Hils, since the signals erected there were only rarely observable, or rather only rarely even possible to \textls[120]{see} (the latter for only a few minutes). With the heliotrope all difficulty disappears.
\par\noindent\hspace*{\parindent}I am now having two others made (of the new design), one of which will soon be finished. I believe I already told you in my last letter that the telegraphic signals I gave from the Brocken using the sextant heliotrope were seen on Hohehagen (distance \(70000\) metres \(=9\frac{1}{3}\) geographical miles) \textls[120]{with the naked eye}. My eldest son Joseph can already set up and aim the earlier heliotrope quite well. With the new one it will probably be a little easier still.
\par\noindent\hspace*{\parindent}The direction from Hils to Hanover has likewise been measured with the utmost precision. Hanover, however, will probably not become a principal triangulation station, since there is only a very limited view to the N.E. from there and Wohlenberg in particular cannot be seen. Moreover, major alterations would first have to be made to the tower there if a theodolite were to be set up on it. Deister will still command an extensive view in all directions, and perhaps even Falkenberg will still be visible there.
\begin{center}
\rule{.74\linewidth}{.4pt}\\[-.5ex]
{\small Astronomische Nachrichten, volume I, no.~24, December 1822, pp.~441---444.}\\[-.5ex]
\rule{.74\linewidth}{.4pt}\par\medskip
Extract from a letter from Court Councillor \textsc{Gauss} to the editor.\\
Göttingen 1822, Nov.~10.
\end{center}
\par\noindent\hspace*{\parindent}Since in the \(7^{\text{th}}\) issue of Astronomische Nachrichten you reported on the state of my triangulation at the close of 1821, I am taking care to send you a brief report on the current state of the operations.
\par\noindent\hspace*{\parindent}Last year the five stations Göttingen, the meridian mark, Hohehagen, Hils, and Brocken were completed, and four points marked out for the further continua-

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 398}\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\null\par\medskip
\noindent tion of operations, namely Lichtenberg, Deister, Wohlenberg, and Brelingerberg. I began this year's work with a reconnaissance trip in the Lüneburg Heath. I considered it all the more necessary because I already knew from the reports of Colonel \textsc{Epailly} the great difficulties of forming a network of triangles in this flat country, which has no appreciable elevations and is covered throughout with woodland in a checkerboard pattern. In 1804 and 1805 he had found these difficulties insurmountable, so he made the connection between Hamburg and southern Hanover by means of a series of triangles along the Weser to its mouth and then back up the Elbe.
\par\noindent\hspace*{\parindent}I found Brelingerberg, which had been sighted from Hils in 1821, \textls[120]{unusable}, as it could not be connected to Lichtenberg and Wohlenberg, but also \textls[120]{superfluous}, like Wohlenberg, because both the site near Garssen and Falkenberg could be connected directly to Lichtenberg. I pass over the great difficulties I had to contend with in extending the triangles farther from Garssen and Falkenberg. These difficulties have now been overcome, and the structure of the network affords many checks, which have turned out to my greatest satisfaction. I will mention only that all my triangulation stations lie at ground level. A stone pedestal of masonry some \(3\frac{1}{2}\)---4 feet high serves to set up the heliotrope and the theodolite. Several lines, in particular those from Falkenberg to Wilsede, from Hauselberg to Breithorn, from Breithorn to Scharnhorst, and from Scharnhorst [to Garssen], required substantial clearings through the woods. Determining the direction of these clearings precisely in advance required elaborate preparations.
\par\noindent\hspace*{\parindent}In the course of the summer I fully completed the stations Lichtenberg, Deister, Garssen, Falkenberg, Hauselberg, Breithorn, Wulfsode, Wilsede, and Scharnhorst, and also made preliminary measurements of the relevant angles on Timpenberg. Thus Hamburg is already provisionally connected, and so is Lüneburg, since you have made a preliminary measurement of the angle between Wilsede and Lüneburg from the Michaelisthurm in Hamburg. Here are some preliminary results, whose absolute scale is provisionally based on von \textsc{Zach}'s baseline near

\par\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 399}\par\medskip
\noindent Gotha, to which I connected my survey by means of the side from Inselsberg to Brocken.
\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lrrr@{\qquad}rrrl@{}}
 & \multicolumn{3}{c}{\kern-10pt Latitude\kern10pt} & \multicolumn{4}{c}{\kern-5pt\shortstack{Longitude from\\Göttingen}\kern5pt}\\[-1.5ex]
 & \multicolumn{3}{c}{\kern-10pt\(\overbrace{\hphantom{53\quad33\quad31{,}4}}\)\kern10pt} & \multicolumn{4}{c}{\kern-5pt\(\overbrace{\hphantom{0\quad27\quad29{,}5\quad\text{E.}}}\)\kern5pt}\\[-1.2ex]
Hamburg, Michaelisthurm & \(53^\circ\) & \(33'\) & \(1^{\prime\prime}{,}8\) & \(0^\circ\) & \(2'\) & \(3^{\prime\prime}{,}0\) & E.\\
Lüneburg, Michaelisthurm & 53 & 15 & \(5{,}5\) & 0 & 27 & \(29{,}5\) & \multicolumn{1}{c}{»}\\
Celle, southern castle tower & 52 & 37 & \(31{,}4\) & 0 & 8 & \(4{,}9\) & \multicolumn{1}{c}{»}\\
Göttingen observatory, site & & & & & & &\\
\quad of \textsc{Reichenbach}'s & & & & & & &\\
\quad meridian circle & 51 & 31 & \(48{,}7\) & & 0 & &
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}The orientation of my system of triangles is taken from my meridian mark. Transferred to Hamburg, it differs by only \(1^{\prime\prime}{,}4\) from the azimuths you communicated to me. To determine the absolute lengths of the lines more precisely, I am only waiting for you to send me the length of your baseline and the triangles that connect it to your principal points. It appears that the one triangle side of mine, Breithorn-Scharnhorst, could be measured directly without insurmountable difficulties.
\par\noindent\hspace*{\parindent}To connect my triangles with yours in a convenient way, I had wished and hoped to link Timpenberg directly to Lüneburg. An attempt was made to cut a clearing, but after it had been carried a considerable distance, the intervening terrain proved too high, and this direct connection therefore had to be abandoned. However, one more point has been established from Wilsede that can be connected directly to Hamburg, Lüneburg, and Lauenburg and most likely to Timpenberg by means of a clearing. The rest must be left to next year's work. No one who has not worked in similar conditions has any idea of the great difficulties of operating in such wooded, flat terrain.
\par\noindent\hspace*{\parindent}The accompanying map, drawn at a scale of \(\frac{1}{2000000}\), will give you a clearer idea of what has been accomplished. Only after the other work was completed did it become apparent that the point Scharnhorst could, by means of two clearings that would not be very difficult to cut, be connected directly

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 400}\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\null\par\medskip
\noindent to Lichtenberg and Deister. Had it been possible to find this site earlier and determine its suitability and position, Garssen could have been omitted altogether. Perhaps I shall still measure the angles of the triangle Scharnhorst-Deister-Lichtenberg next year.
\par\noindent\hspace*{\parindent}This year, besides the heliotrope used in 1821, I have had two others of the new design in operation, as well as another heliotrope apparatus, which I always carried with me to give my assistants orders by telegraph. I need scarcely tell you that the account of the design of heliotropes given by Mr.~\textsc{Schubach} in the Astron. Jahrbuch for 1825 rests entirely on an error and has nothing in common with \textls[120]{my} heliotropes. Mr.~\textsc{Rumpf} has already made seven heliotropes, of which two are intended for the Prussian triangulation and two for the Hessian triangulation. Drawings of both designs are at your disposal on request.
\begin{center}\rule{.12\linewidth}{.4pt}\end{center}
\begin{center}\textbf{REMARKS.}\end{center}
\begingroup\small
\par\noindent\hspace*{\parindent}The heavy lines on the triangulation map accompanying the first article in volume I, no.~7, of Astronomische Nachrichten show in the south the triangles from the side Hohehagen-Inselsberg to the side Hils-Lichtenberg (see the figure on p.~299) and the sight lines from Hils to Deister and Brelingerberg, and in the north the two triangles Lüneburg-Hamburg-Hohenhorn and Lüneburg-Hohenhorn-Lauenburg. Dotted lines mark the triangle Lichtenberg-Deister-Wohlenberg, the directions between the points Deister, Brelingerberg, Falkenberg, and Wilsede, and the directions Wilsede-Lüneburg and Wilsede-Hamburg. The line Hils-Northern meridian mark is missing from this map, presumably by oversight.
\par\noindent\hspace*{\parindent}The triangulation map attached to the second article shows the triangles of the Hanoverian arc measurement proper, that is, those shown in the figure on p.~299 from Inselsberg to Hamburg, extending to the sides Falkenberg-Wilsede and Wilsede-Hamburg. The point Nindorf and its connections are still missing from it, whereas it includes the connecting triangles between the points Lüneburg, Wilsede, Hamburg, and Hohenhorn, as well as the two Danish points Syk and Lauenburg.
\par\noindent\hspace*{\parindent}Besides these two communications on the Hanover triangulation, \textsc{Gauss} published another 2 papers from 1821 on the »Heliotrop« (which follow later), and an article from 1823, »Beobachtete und berechnete Triangulirung im Hannoverschen, Braunschweigschen und Lüneburgschen« (also given later).
\par\noindent\hfill\textsc{Krüger}.\par
\endgroup
\begin{center}\rule{.16\linewidth}{.4pt}\end{center}

\par\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 401}\par
\vspace*{4\baselineskip}
\begin{center}
{\large III.}\par\medskip
{\LARGE\textls[150]{POSTHUMOUS PAPERS}}\par\smallskip
{\large ON THE HANOVER TRIANGULATION.}
\end{center}
\vspace{2\baselineskip}
\begin{center}
[1.]\par\smallskip
{\large [Plan and Opening of the Work on the Trigonometric Surveys\\
in Hanover.]}\par\medskip
\textls[120]{Plan of the Work.}\par\smallskip
Eight Sections.
\end{center}

\noindent
\begin{tabular*}{\linewidth}{@{}r@{\enspace}l@{\extracolsep{\fill}}r@{\hspace{3.6em}}}
1) & On the arrangements and methods used in the surveys & \\
   & in general & \makebox[0pt][r]{about\enspace}40\makebox[0pt][l]{\enspace pages}\\
2) & Measurement of the angles of the principal triangles & 60\\
3) & Minor reductions of the angle measurements & 12\\
4) & Adjustment of the measurements & 24\\
5) & First method of computing the triangles, as represented & \\
   & on the spheroid & 36\\
6) & Second method of computation, as represented in the plane & 60\\
7) & Secondary points & 24\\
8) & Height measurements & 20\\
\multicolumn{3}{@{}r@{}}{A total of about 276 pages}\\
\multicolumn{3}{@{}r@{}}{or \GaussIXMathCopy{34 1/2}{\(34\tfrac{1}{2}\)} sheets.}
\end{tabular*}\par\medskip

\noindent\hspace*{\parindent}The first section is to deal with the following subjects: immediate purpose
of the surveys; distinctive features of the terrain; target points; observation stations;
instruments; method of observation; baseline; provisional computation of the points.
\par\smallskip
\noindent\hspace*{.031\linewidth}{\footnotesize IX.}\hfill{\small 51}\hspace*{.128\linewidth}\par

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 402}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par
\vspace{2.5\baselineskip}
\begin{center}
{\large\textls[120]{The Trigonometric Surveys in the Kingdom of Hanover.}}\par\medskip
\rule{.12\linewidth}{.4pt}\par\medskip
{\large\textls[120]{Introduction.}}
\end{center}

\par\noindent\hspace*{\parindent}The first occasion for the trigonometric surveys I carried out in the Kingdom
of Hanover in the years 1821---1825 was provided by the arc measurement
undertaken in the Danish states by Councillor of State \textsc{Schumacher}.
While the northern tip of Jutland was bound to be its natural endpoint,
it could be extended southward, reaching its limit only at the Mediterranean Sea. Such an extension
would first have to cross the Kingdom of Hanover over a stretch of more
than two degrees of latitude. At the kingdom's southern border, the Göttingen
Observatory afforded the opportunity for the most precise and convenient
astronomical determinations. Our enlightened government could hardly fail
to recognize the scientific importance of such an undertaking and the firm
foundation it was bound to provide for the geography of the kingdom
and for future, more extensive trigonometric surveys. I was therefore
commissioned in 1820 to carry out this continuation of the Danish arc measurement
through the Kingdom of Hanover.

\par\noindent\hspace*{\parindent}The trigonometric part of this work began at the southern end in the
summer of 1821 and was completed in the summer of 1823 with the measurements
on Michaelisthurm in Hamburg.

\par\noindent\hspace*{\parindent}In the meantime a trigonometric survey of the neighboring Electorate
of Hesse had been begun under the direction of Professor \textsc{Gerling}. The
principal triangles were to be measured with exceptionally good equipment
and with all attainable accuracy. Connecting them with the Hanoverian
triangles was therefore all the more important, since it would bring the latter
into connection with the Bavarian triangles, and the triangle measurements
carried out in various parts of Europe, by being linked into a single whole, would, in a higher
\par\clearpage

\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 403}\par\medskip
\noindent scientific context, become many times as valuable. That connection
between the Hanoverian and Electoral Hessian surveys was made in late 1823.
The latter have remained unfinished since then, although as much as was needed
for a bare connection of the Hanoverian with the Bavarian triangles, namely the
measurement of at least two angles in all the triangles needed for the connection,
was completed in 1823.

\par\noindent\hspace*{\parindent}Once at least a preliminary link between the northern and southern German
surveys had thus been achieved, it had to seem doubly important to establish
a link also with the great interconnected survey systems in the west. My
original commission was therefore extended to have me carry out a connection
from my arc-measurement triangles to \textsc{Krayenhoff}'s surveys as well. For
that purpose, in the years 1824 and 1825 I established a new system of triangles
from Hamburg to Jever. This established the connection with the Dutch, French,
and English triangles, so that all the great surveys extending across the most
cultivated part of all Europe are already in place.

\par\noindent\hspace*{\parindent}Since the Danish arc measurement had meanwhile remained unfinished,
I considered it necessary to arrange the astronomical part of my undertaking
so that the Hanoverian arc measurement could also stand on its own as a
complete whole.

\par\noindent\hspace*{\parindent}The Göttingen Observatory, itself a principal triangle station in the system
and the point from which all the triangle sides received their orientation,
naturally formed the southern endpoint. A circumstance unique of its kind
also made the choice of the northern endpoint a certainty: the observatory
that Professor \textsc{Schumacher} had meanwhile established in Altona lies almost
exactly on the meridian of the Göttingen Observatory. In 1827 I used the
\textsc{Ramsden} zenith sector at both places to observe 43 stars. I have already
published those observations, the difference in latitude derived from them, and
the other results in a work that appeared in 1828.

\par\noindent\hspace*{\parindent}To the trigonometric part of my undertaking the present work is
\par\smallskip
\noindent\hfill{\small 51\textsuperscript{*}}\hspace*{.122\linewidth}\par\clearpage

\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 404}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\noindent devoted. I considered it necessary for two reasons to give the account
all the detail it requires.

\par\noindent\hspace*{\parindent}In an \textls[120]{isolated} measurement of a meridian arc of moderate extent
\textls[120]{that is and is meant to be nothing more than that}, one can regard the
trigonometric part as subordinate to some degree. The accuracy attainable in
the astronomical observations falls far short of the accuracy attainable in
the trigonometric part, so it is less imperative to attain the highest degree
of accuracy in the latter.

\par\noindent\hspace*{\parindent}In a trigonometric survey of a country, on the other hand, it is advisable
for several reasons to determine the relative positions of the principal points
as accurately as the state of the art and the circumstances permit. In countless
cases this makes it possible to obtain sufficiently accurate derived determinations
of secondary points with extremely little work and by methods that would
otherwise yield wildly inaccurate results. When such a trigonometric survey
stands in isolation, a fuller publication of its constituent parts is admittedly
of no general interest. But the more the trigonometric surveys carried out in
different parts of Europe are connected with each other and gradually approach
one great whole, the more the individual parts take on the character of a
precious common possession of lasting value for all time, and the more
important it becomes to preserve all their essential details so fully that their
reliability can always be tested both as a whole and in detail.

\par\noindent\hspace*{\parindent}A second reason for going into detail was the distinctive character
of the methods I used, both in the measurements themselves and in processing
them to obtain results. Some of these methods differ entirely from those
usually employed, and describing them was to be a principal purpose of this
work. Combining a general account of this method with its continuous application
to an extensive survey system is undoubtedly the best means of showing
its nature in its true light and making it easier for those who wish to use it
in similar surveys in the future to do so.
\par\clearpage

\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 405}\par\medskip
\begin{center}
\textls[120]{First Section.}\par\smallskip
General Arrangement of the Surveys.\par\medskip
1.
\end{center}

\par\noindent\hspace*{\parindent}The southern and northern parts of the region from Göttingen to Hamburg
differ greatly in character. The former is mountainous, with the summits
mostly wooded to a greater or lesser degree. Most towns and villages are
situated so that their towers afford a wide view in at most one direction,
if at all. The northern part, by contrast, is flat and broken in many places by
woodland, which makes it very difficult and often quite impracticable to use
isolated low rises. In most of this stretch there are no towns or villages at all
with towers suitable as triangle stations.

\begin{center}
2.
\end{center}

\par\noindent\hspace*{\parindent}Under these circumstances it could be foreseen that we could count on
hardly any natural triangle stations. At most of the stations we would have
to build dedicated signal towers or consider other artificial means of making
them visible.

\par\noindent\hspace*{\parindent}A principal consideration in this regard is the size intended for the
individual triangles. Clearly, in a very large-scale survey, covering a whole
continent, for example, it would generally be most advantageous for the
accuracy of the whole to make the triangles as large as possible. The same
applies to a survey of smaller extent insofar as it is regarded as a constituent
part of such a larger system. This claim, however, holds only on the assumption
that the angles in the largest triangles can be measured with the same precision
as those in small triangles, or at least with no appreciably lower precision.
This condition certainly does not hold when church towers or artificial
signal towers are used, and the moments at which such objects at very great
distances permit the greatest precision and certainty in the measurements
are extremely rare.

\begin{center}
\rule{.24\linewidth}{.4pt}
\end{center}
\clearpage

\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 406}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par
\vspace{2\baselineskip}
\begin{center}
[2.]\par\smallskip
{\large [Extracts from Reports on the Triangulation to the Hanoverian\\
Cabinet Ministry.]}
\end{center}
\bigskip
\begin{center}
[From a report dated 7~January 1822 »über die Arbeiten im Jahre 1821«.]
\end{center}

\par\noindent\hspace*{\parindent}Of the many operations that go into an arc measurement, forming the
network of triangles and measuring the angles is the one that requires by far
the most time and work. For the Hanoverian arc measurement this network
must connect with the Danish surveys in the north near Hamburg. In the south,
the Göttingen Observatory is indeed the true natural endpoint of the arc measurement
itself, but to make it possible to extend it farther south, it is also essential
to connect it with the foreign surveys that touch the Kingdom of Hanover
on the southern side. These include the surveys commissioned by the Royal
Prussian Government and carried out with great care, and a large triangulation
is now also contemplated in Electoral Hesse, to be carried out with all attainable
accuracy.

\par\noindent\hspace*{\parindent}The Prussian surveys just mentioned were communicated to me last
winter as far as they had then progressed. I also had the opportunity to obtain
a portion of the measurements made by the French Colonel \textsc{Epailly}
in 1804 and the following years in Hanover, especially in its southern part.
Having these and some other resources at my disposal could make the initial
selection of the triangle stations easier. I also considered that some of the
small difficulties and complications inseparable from the beginning of such
operations could always be dealt with more quickly and easily near Göttingen.
These considerations led me to begin the triangulation \textls[120]{on the southern side}.

\par\noindent\hspace*{\parindent}As early as 1820 I had made suitable arrangements to procure the
necessary instruments\textperiodcentered{} here I mention only
\par\clearpage

\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 407}\par\medskip
\noindent those directly concerned with the geodetic part of the arc measurement.
For the actual angle measurements I had ordered a twelve-inch theodolite
from \textsc{Reichenbach} (whose workshop his former foreman \textsc{Ertel} has now
taken over entirely). Its completion and delivery had been promised for the
spring of 1821. I already had a smaller theodolite made by the English instrument
maker \textsc{Troughton}, which Professor \textsc{Schumacher} had kindly obtained for me.

\par\noindent\hspace*{\parindent}The means of making the triangle stations visible at very great distances
required special provision. As it was my intention, and was of the utmost
importance, to choose the largest possible triangles, the character of the
region through which they were to run left no hope of using many church
towers as triangle stations. Specially constructed signal towers have hitherto
been the most common means used in such cases. In practice, however, there
are frequent cases in which even this means proves inadequate. Such signal
towers, like church towers, are always very difficult to see and much more
difficult to observe at great distances where they are not silhouetted against
the sky, and especially where they are seen against a nearby dark-colored
background\textsuperscript{*}). For these and other reasons, other observers have often
made their angle observations at night, some exclusively so, having the distant
triangle stations made visible by means of large \textsc{Argand} lamps with very
precisely parabolic reflectors. These night observations do, of course, present
other great difficulties and inconveniences in turn. Particularly with very
large triangles, a successful observation must usually be bought, as it were,
at the price of many fruitless \mbox{attempts.\enspace\mbox{.\ .\ .\ .}}\quad Although I
was therefore disinclined to use this method of observation exclusively,
especially since my physical strength would hardly have been equal to the
hardships of continually spending the night on mountains that are mostly
high and difficult to reach, I nevertheless had to,

\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}\textsuperscript{*}) My own experience last summer repeatedly confirmed this.
For example, during my entire stay of more than four weeks on the Brocken, I was able to see the signal tower built
on the Hils, \(7\tfrac{1}{2}\) miles away, only once or twice for a few minutes, and the church towers of Hanover,
12 miles away, not a single time, although the direction was precisely known.\par}
\clearpage

\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 408}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\noindent since no other means was yet known, be prepared in advance to use
it at least in some individual cases. I had therefore provisionally ordered three
such lamps from \textsc{Repsold} in Hamburg and from \textsc{Körner} in Jena. I received
these lamps in May 1821, and their performance in the various trials conducted
with them at suitable distances did indeed meet my expectations.

\par\noindent\hspace*{\parindent}With all the great difficulties mentioned in forming large triangles in
mind from the experience of others, even before I had acquired experience
of my own, I looked for an entirely new means of overcoming them.
Theoretical investigations had convinced me that sunlight reflected by even
very small plane mirrors had sufficient power to be visible at the greatest
distances and could be observed far more easily and accurately than any towers
and signals, even more readily than several \textsc{Argand} lamps combined at night.
Putting this idea to use required a special apparatus or instrument to direct
the reflected sunlight continuously, with the utmost accuracy and certainty,
toward any given point, however distant. Although I had already worked out
the essentials of the design for this purpose in full, it was difficult to have
the instrument made, especially if this had to be done by an instrument maker
elsewhere. That would have deprived me of the advantage of ongoing oral
consultation on particular technical difficulties and would at least have delayed
completion considerably. This difficulty was, however, close to being resolved
when our skilled inspector \textsc{Rumpf}, who had been away for much of the winter,
returned to Göttingen around Easter and shortly afterward undertook to build
such an \mbox{instrument.\enspace\mbox{.\ .\ .\ .\ .\ .}}

\par\noindent\hspace*{\parindent}A particularly essential and important circumstance in the Hanoverian
arc measurement is that the first triangle sides running out from the observatory
here can be oriented with the greatest accuracy by means of the observatory's
own fixed meridian instruments. Originally, however, the observatory's view
in the direction of the meridian was clear neither to the north nor to the south.
Had this defect been impossible to remedy, that most important advantage would
have been entirely
\par\clearpage

\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 409}\par\medskip
\noindent lost, and the defect would also have remained forever a fundamental
error in the choice of the observatory site. Fortunately, one half of this difficulty
had already been overcome. In the autumn of 1820 I had already opened up
the view to the north, which had previously been blocked by the gardens
outside Göttingen, and had a provisional meridian mark set up on a hill
near Weende. The difficulties on the south side of the meridian were far greater.
There a dense, tall forest three hours away limited the view. This obstacle
had to be overcome if \mbox{possible.\enspace\mbox{.\ .\ .\ .\ .\ .}}

\par\noindent\hspace*{\parindent}During this time Inspector \textsc{Rumpf} had already been working diligently
on the instrument mentioned above, which I shall henceforth call by the name
given to it, heliotrope. Before it was finished, however, I had hit on the idea
of adapting a simple reflecting sextant to serve as a kind of auxiliary heliotrope,
admittedly far less perfect than that instrument itself, yet also usable when
handled skillfully. Trials already conducted with it at distances of nearly
2 miles confirmed the enormous power of reflected sunlight to a degree that
almost exceeded my \mbox{expectations.\enspace\mbox{.\ .\ .\ .\ .\ .}}
\par\bigskip

\begin{center}
[From a report dated 31~January 1823 »über die Arbeiten der Gradmessung im Jahre 1822«.]
\end{center}

\par\noindent\hspace*{\parindent}In 1821 the triangulation, the most extensive part of the whole undertaking,
was begun, and the measurements at five triangle stations were completed,
namely at the Göttingen Observatory, at the meridian mark, on the Hohehagen,
the Hils, and the Brocken. To continue the work, four further points farther
north were selected, namely Lichtenberg, the Deister, the Wohlenberg in the
district of Gifhorn, and a hill near Brelingen in the bailiwick of Bissendorf.
I myself had not yet visited these points, however, and it remained doubtful
whether some of them would qualify as triangle stations. That had to be settled
before a plan for the first work of 1822 could be drawn up.

\par\smallskip
\noindent\hspace*{.030\linewidth}{\footnotesize IX.}\hfill{\small 52}\hspace*{.137\linewidth}\par
\clearpage

\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 410}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}But this was only the smallest part of the necessary preliminary
investigations. The operations were now approaching the Lüneburg Heath,
an entirely flat region where the lack of commanding points and the almost
countless larger and smaller woods covering it like a chessboard make the
formation of triangles of any substantial size extraordinarily difficult. I already
knew of these difficulties from the reports of the French Colonel \textsc{Epailly},
who had directed the French surveys in the Electorate of Hanover in 1804
and 1805. This engineer had judged the difficulties of the terrain so great
that he declared it impossible to form a triangle system from the Aller to
the Elbe. He therefore made the connection by an enormous detour, namely
by triangles along the Weser as far as its mouth and then back up the Elbe
to Hamburg. This procedure might be acceptable at most as a makeshift in
a land survey and could never be admissible in an arc measurement.

\par\noindent\hspace*{\parindent}These circumstances made a reconnaissance journey necessary before
the actual surveying operations began. This journey, on which Captain
\textsc{Müller} was the only one of my three assistants I took with me, occupied me
from 28~April to 1~June. I pass over the details of the laborious investigations
here and give only their principal results.

\par\noindent\hspace*{\parindent}The Brelingerberg was found unsuitable for making the connection. This
was more than made up for by the fortunate discovery that two new points
farther north, a high field near Garssen and the Falkenberg, the former almost
one mile northeast of Celle and the latter one mile northwest of Bergen, could
both be connected directly with Lichtenberg and with the Deister. This made
the Wohlenberg superfluous, and the initial surveying operations were now definitely and
securely determined. As for proceeding farther north, I indeed found the difficulties
as great as I had expected, yet I also managed to establish, as it were in the
heart of the heath, the feasibility of two good triangles between the four
points Falkenberg, Hauselberg (in the bailiwick of Hermannsburg), Wulfsode
(in the district of Ebstorf), and Wilsede (on the far southwestern boundary of
the district of Winsen an der Luhe). It

\par\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 411}\par\medskip
\noindent also became apparent that Falkenberg could be connected to Wilsede by
cutting a sightline through the Becklinger Holz, and there was hope that
the two points Hauselberg and Garssen could be connected by way of one or a few
intermediate points and by cutting several sightlines through the woods that
separate them. But as regards such cuts, without which it is altogether
impossible to get through in these parts, I thought I must set myself two rules:
first, to avoid all the finer kinds of timber (such as oak woods) as far as
at all possible, and second, to determine the direction of the cuts
\textls[120]{in advance} with the \textls[120]{utmost precision}, so that they would be as
narrow as possible and there would be no need to fell a single tree unnecessarily.
To achieve this, however, very precise measurements had to be made first, some
of which had to be ingeniously arranged and combined. These could be carried
out accurately and with the least possible expenditure of time only once the
principal measurements themselves had advanced into this area, and I may say
here in advance that I subsequently achieved these aims to my fullest
satisfaction.

I used the time between my return from the reconnaissance trip and the actual
start of the surveying operations to get the instruments fully ready for use,
make all the necessary preparations, and give Captain \textsc{Müller} and
Lieutenant \textsc{Hartmann} the instructions needed to coordinate the operations
perfectly. On 16~June I set out for Lichtenberg, the first triangulation station
to be taken up this year, where my son had already gone ahead with some of the
instruments.

The actual surveying work lasted four months this year, namely until the middle
of October, and during that time work was completed at \textls[120]{nine}
principal triangulation stations: in 1821 only five could be taken up in a period not
much shorter. This much more rapid progress is chiefly due to the increased
number of assistants and heliotropes, but still more important is the resulting
gain in the accuracy of the measurements themselves.\quad\mbox{.\ .\ .\ .\ .\ .}

The purpose of the triangulation, as part of the arc measurement, is to connect
the Göttingen observatory through a continuous system of triangles with the \mbox{Dan-}
\par\smallskip\noindent\hfill\makebox[0.18\linewidth][l]{52\textsuperscript{*}}\par
\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 412}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\noindent ish triangles. To this end it was most advantageous to make the triangles
as large as possible and generally to choose triangulation stations at the
highest sites, which afford the widest view. For the most part these points in
themselves are of no immediate interest for the geography of the kingdom. In
addition to my main objective, however, I have everywhere sought to make my
operations as useful as possible for that geography. I carefully determined the
positions of all places visible from more than one principal triangulation
station, some with an accuracy equal to that of the positions of the principal
stations. Among them I name the towns of Hannover, Braunschweig, Celle, Lüneburg,
Neustadt am Rübenberge, and Burgdorf. The number of villages whose positions I
determined is very large. The way has been opened to extend this harvest over a
larger part of the kingdom, or over the whole of it.\quad\mbox{.\ .\ .\ .\ .\ .}

\bigskip
\begin{center}
[From the report of 16~February 1825 »über die im Jahre 1824\par
ausgeführten trigonometrischen Arbeiten.«]
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Results: The report and the accompanying map show that the work
of 1824 offers several connections from the triangles of the earlier years as
far as Bremen. The simplest [comprising the triangles Wilsede-Falkenberg-Elmhorst,
Wilsede-Elmhorst-Litberg, Wilsede-Litberg-Hamburg, Wilsede-Litberg-Zeven,
Wilsede-Zeven-Steinberg, and Zeven-Steinberg-Bremen\,*)] is drawn with heavy
solid lines, and two new triangles [Zeven-Bremen-Brillit and Brillit-Bremen-Garlste]
are also attached to the side Bremen-Zeven. Had it been possible to find that
simplest system at the outset, the other triangles drawn with fine solid lines
[with Bullerberg, Bottel, and Brüttendorf as vertices] could indeed have been
dispensed with entirely. But the report shows how many difficulties had to be
overcome before the plan for that system could be worked out, and it would
likewise have been quite impracticable to cut the various necessary sightlines
precisely and quickly without first having acquired
\par\vfill\noindent\rule{0.25\linewidth}{0.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[*) See the sketch of the triangles on p.~299].\par}
\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 413}\par\medskip
\noindent a very accurate knowledge of the positions of the sites.
In the present mathematical state of higher geodesy, moreover, even the latter
triangles, those drawn with fine lines, are by no means to be considered
superfluous. Indeed, taking them into account according to quite definite
principles must help increase the precision of the final results.\quad\mbox{.\ .\ .\ .\ .\ .}

Finally, it is also of great importance that the three triangles between the
five points Falkenberg, Elmhorst, Wilsede, Litberg, Hamburg have provided a new
connection from the southern triangles in the Kingdom of Hanover as far as
Hamburg. It is preferable to the earlier, far more complicated one [via
Hauselberg, Wulfsode, Timpenberg, Nindorf, and Lüneburg] and will therefore,
according to the principles indicated above, double the accuracy of the
results.\quad\mbox{.\ .\ .\ .\ .\ .}

\bigskip
\begin{center}
[From the report of 21~November 1827, »betreffend die weitere Ausdehnung\par
der Gradmessungsarbeiten.«]
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad In 1821---1823, 11000 thalers were spent on measuring the chain of
triangles as far as Hamburg, and in 1824, 1825 about 7000 thalers on the chain
of triangles extending westward from there as far as Ostfriesland. From these
costs, however, one must deduct the expenditure on acquiring instruments and
bringing the English zenith sector from Altona to Göttingen, which may have
amounted to between 2500 and 3000 thalers, so that the costs of the triangulation
proper may have been about 15000 thalers. Now, according to the overview map,
the parts of the country still untouched, taken together, seem to be not much
larger than the area already covered by triangles. For all my uncertainty about
the difficulties of the terrain, it is scarcely likely that they could be
greater than those I had to contend with especially in 1822 and 1824. If I
further point out that the operations whose main purpose is to improve the
geography of the country, even when carried out to a standard worthy of the
undertaking, do not require \textls[120]{the} degree of extreme precision in
measurement demanded by an arc measurement proper, then it seems
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 414}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\noindent that there are grounds for hoping the extension of the triangulation
over the parts of the kingdom still untouched can be paid for with a smaller
sum, perhaps with 12000 thalers\,*).

To make such a triangulation as useful as possible for improving the geography,
one must go beyond laying out networks of principal triangles of the first
order over the parts of the country in question and combine this work with
determining the positions of as many secondary points as possible, especially
those that allow precise determinations and usually last for centuries, hence
especially church towers. I made this consideration a duty even in the earlier
surveys, although it had to remain subordinate to the main objective, and the
number of points determined in those surveys already exceeds 500.\quad\mbox{.\ .\ .\ .\ .\ .}

This statement in numbers of the positions of a large number of fixed points
(namely how far north or south, west or east of any chosen starting point,
e.g.\ the Göttingen observatory), \textls[120]{accurate to within a few feet},
must be regarded as the principal topographical result of the operations. It
retains its value for centuries, since the majority of the points remain even
if some are lost over time, and any changes that may arise as a result can
readily be made good. It provides a sound basis for all detailed surveys: all
the uncertainties that make surveys without such fixed reference points more
difficult, distort them, and make it impossible to combine them into an error-free
whole, disappear completely. This puts careless workers under a strict and
unavoidable check. Each plane-table sheet is worked on independently of the
others, so no error propagates to other sheets. Finally, all the individual
sheets fit together of their own accord to form a precisely oriented and
everywhere consistent whole. It is clear that the great costs invariably
entailed by detailed surveys of considerable extent must be greatly reduced
by such a reliable procedure, but this reliable procedure is not the only thing
\par\vfill\noindent\rule{0.25\linewidth}{0.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}*) The costs required in the current year 1827 do not enter into this reckoning, as they relate to the purely astronomical part of the arc measurement.\par}
\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 415}\par\medskip
\noindent that speeds up the work. It is also very important in this regard
that the use of the measuring chain thereby becomes almost entirely superfluous
and is needed only in exceptional cases, since the triangulation already
provides the baselines of itself, and with a precision that the ordinary chain
could not achieve at all.

But even where detailed surveys already exist, as in most of the administrative
districts of the kingdom as it formerly stood, the fixed points provide the
means to correct the errors that arose in putting them together. In this way,
even maps based on imperfect surveying methods, if otherwise good in their
fine detail, can be reworked into representations that meet higher demands.

As for the measures to make the triangulations as useful as possible for
improving the geography, a distinction must accordingly be made between the
surveys already carried out and those that may in future be extended over
other parts of the country.

For the latter, obtaining precise positions for as many fixed points as
possible will have to be treated as a main objective from the outset.

In the surveys already carried out, on the other hand, this consideration
was indeed regarded as subordinate. Yet since, as already mentioned, I always
kept it in view to the extent possible without impeding the main undertaking,
the northern and southern regions must again be distinguished here as regards
the results.

In the northern (larger) half, i.e.\ roughly from the town of Hildesheim to
the sea, and hence in the flat part of the country, the yield in the respect
mentioned has been so abundant that little or nothing is left to be desired.\quad\mbox{.\ .\ .\ .\ .\ .}

In the southernmost part of the kingdom, on the other hand, the number of
church towers whose positions have been precisely determined is much smaller,
since, partly because of the size of the triangles and partly because of the
mountainous character of the country, only a few towers could be seen from
more than one principal triangulation station at the same time. To improve the geography of
the kingdom, and particularly to provide a similarly sound basis for a detailed
survey of the southern parts of the Hildesheim territory and the Eichsfeld,
it would therefore \mbox{cer-}
\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 416}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\noindent tainly be important to subdivide the large southern triangles into
several smaller ones and to obtain a sound and sufficient basis for those
surveys by making measurements at new intermediate stations. I could make no
allowance for the costs of \textls[120]{these} operations in the above estimate. Estimating
them would be, if anything, more difficult still, but in any case they can only be
small compared with the costs of new large triangulations in the parts of the
country still untouched.

I need hardly remark that in future it will be desirable to make the results
for the positions of all the points precisely determined \textls[120]{public},
once they form a coherent whole. This goes without saying in any case for the
strictly scientific part of the measurements made so far.\quad\mbox{.\ .\ .\ .\ .\ .}

\bigskip
\begin{center}
[From the report of 26~June 1828, »die Fortsetzung der Gradmessungs-\par
arbeiten betreffend.«]
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Since the detailed survey of the parts of the country still
unsurveyed is to be based on the trigonometrical operations, and the two
undertakings will depend on one another with regard to the funds to be used,
a rough estimate of the total costs was needed first. According to a note
communicated to me by Privy Cabinet Councillor \textsc{Hoppenstedt}, the area
of the parts of the country to be surveyed in detail would amount to about
144 square miles. The costs of the detailed survey by General Staff officers
are estimated at 200---250 thalers for each square mile, to which about 21
thalers would have to be added for the cost of making 4 copies of the map.
Thus, if the total were reckoned at 250 thalers per square mile, these costs
would amount to about 36000 thalers and consequently to nearly 50000 thalers
including the costs of triangulation in the parts of the country still untouched
by the arc measurement. One or a couple of thousand thalers might have to be
added for the operations needed to establish, within the large southern
triangles of the arc measurement, a sufficiently large number
\par
\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 417}\par\medskip
\noindent of fixed points for the detailed survey, a matter on which I already
gave a fuller account in the submission lodged in November of last year. Thus,
if 5000 thalers can actually be spent on these undertakings annually (which will
depend on the continuous availability of the personnel as well as on the funds),
a period of about 10 years would be needed to complete the work in full.

According to an earlier estimate of my own, though perhaps a less reliable one,
the area of the parts of the country to be surveyed in detail would be 173
square miles. On that basis the estimated cost would be about 7000 thalers
higher and the work would take 1 to 2 years longer. Likewise, if the allotted
5000 thalers are to be taken solely as the maximum for each year, with no
assumption that they are actually to be spent every year or on average, the
duration of the whole undertaking would be proportionately longer.

As regards the distribution of the trigonometrical work over the individual
years, to complete it more quickly as the basis for the detailed survey it
might be advisable at first to spend the larger part of the funds on it and the
smaller on the detailed survey, perhaps in the ratio of \GaussIXMathCopy{2/3}{\(\frac{2}{3}\)} to
\GaussIXMathCopy{1/3}{\(\frac{1}{3}\)}. The latter would then be assured of all the more rapid progress
in later years, when a sound basis is available everywhere, when the workers
have gradually gained more and more practice, and when the funds can be spent
on it alone. As regards the order in which the trigonometrical work is to be
carried out, as things stand there is no further reason to prefer one operation
to another beyond the need to ensure that the concurrent detailed survey is
always supplied with a sufficient stock of reliably determined points so that
it is never in danger of coming to a standstill for want of them. A more
specific determination might well be, \textls[120]{for the present}, in some
respects impracticable, in others unnecessary, and in still others not even
advisable, since a certain degree of freedom to work on whatever is most
appropriate in the circumstances at any given time can only promote faster
and better progress.
\par\noindent\mbox{.\ .\ .\ .\ .\ .}\par
\medskip\noindent\hspace*{0.03\linewidth}{\footnotesize IX.}\hfill\makebox[0.18\linewidth][l]{53}\par

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 418}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

\begin{center}
A historical report\\
on the surveys partly carried out and partly directed by Court Councillor \textsc{Gauss}\\
in the Kingdom of Hanover.
\end{center}

\par\noindent\hspace*{\parindent}The various surveys of which I am to give a brief historical account here are closely connected, though their purposes and character differ. The clearest way to present them will be to arrange them in the chronological order of the commissions under which I undertook them.

\par\medskip
\begin{center}
I.\quad The Hanover arc measurement.
\end{center}

\par\noindent\hspace*{\parindent}By a rescript of 30 June 1820 I was commissioned to carry out an arc measurement through the Kingdom of Hanover, as an extension or continuation of a similar undertaking begun shortly before in the Danish territories. By that term one means those operations, partly astronomical and partly trigonometrical, by which the magnitude of a degree of the meridian is determined in a known unit of length (foot, toise, etc.). For this purpose one chooses two points on the same meridian that are sufficiently far apart, determines the length of the arc between them in feet, etc., by a network of triangles carried between them, and finds the number of degrees, minutes and seconds corresponding to the same arc by astronomical observations at the endpoints. From this one then infers the length of one degree.

\par\noindent\hspace*{\parindent}It follows that an arc measurement, \textls[120]{as such}, has a purely scientific aim, to contribute to mathematical knowledge of the proportions of the terrestrial spheroid. To meet the demands of the century, such knowledge requires much greater precision and many more arc measurements than formerly had to suffice. It also follows that an arc measurement consists of two very different parts, one trigonometrical and the other astronomical. Without going into further detail here, I will only remark that I brought the trigonometrical part (comprising 25 principal triangles from Göttingen to Hamburg) in 1821, 1822, 1823, and the astronomical part in 1827,

\par\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 419}\par\medskip

\noindent to full completion, and that the latter and the final results were made known in a work I published in 1828, »Bestimmung des Breitenunterschiedes zwischen den Sternwarten von Göttingen und Altona durch Beobachtungen am \textsc{Ramsden}schen Zenithsector«. The Göttingen and Altona observatories, which by a singular play of chance lie on precisely the same meridian, are the endpoints of the measured meridian arc, whose total curvature is somewhat more than two degrees.

\begin{center}
II.\quad Trigonometrical connection of the arc-measurement triangles\\
with the triangles of the royal Dutch surveys.
\end{center}

\par\noindent\hspace*{\parindent}The immediate scientific purpose of this extension of the trigonometrical work, assigned to me by a rescript of 8 March 1824, was to connect the Hanover arc measurement with the French and English ones. These latter, as is well known, are connected to one another, and the carefully measured triangles in the Netherlands join the French triangles. During the period in which East Frisia was united with Holland, these triangles had been carried as far as the eastern boundary of that principality, and farther south as far as Bentheim. I thus had the choice of two routes by which to achieve the intended purpose, either from the northernmost triangles of the arc measurement through Bremen to Jever, or from the middle triangles through Westphalia to Bentheim. The former route was preferred, among other reasons, because in that way a connection with the North Sea could also be obtained, and with it the determination of the absolute elevations of all the triangulation stations above sea level. I carried out this triangulation in 1824 and 1825, bringing the total number of principal triangles to 38[\textsuperscript{*})].

\par\medskip
\par\noindent\hspace*{\parindent}I have a few remarks to add about these trigonometrical measurements of 1821---1825, as they differ in several respects from similar work previously carried out in other countries.

\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) The number of independent triangles of the arc measurement between Göttingen and Hamburg is 21, and the total number of independent triangles of the arc measurement and its continuation to Jever (excluding the triangle Hohehagen-Brocken-Inselsberg) is 42. Cf. p. 297.]\par}

\par\smallskip\noindent\hfill{\footnotesize 53\textsuperscript{*}}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 420}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

\par\noindent\hspace*{\parindent}1) The use of the \textls[120]{heliotropes} I first introduced made special signal towers unnecessary, made it possible to use triangles of a size previously impracticable, and allowed a precision of measurement unattainable without that aid.

\par\noindent\hspace*{\parindent}2) In carrying out the measurements I did not restrict myself to what was necessary for the immediate purpose (which, as already noted, was primarily scientific). I also sought to make the measurements as productive for the geography of the country as possible without impairing that immediate purpose. Most of the towers in the area covered by the triangulation stations have therefore been located with great precision. These include the towers of the towns lying along the chain of triangles, such as Göttingen, Hildesheim, Wolfenbüttel, Braunschweig, Hannover, Celle, Lüneburg, Harburg, Hamburg, Buxtehude, Stade, Verden, Bremen, Oldenburg, Varel, Jever, and those of many hundreds of smaller localities, as the overview maps accompanying my reports on each year's work show. Fixed control points and a basis have thus been obtained for all future detailed surveys in the districts concerned, giving these determinations lasting value.

\par\noindent\hspace*{\parindent}3) Finally, by a method of my own I have put these results into a form that offers substantial advantages for the further use just described.

\begin{center}
III.\quad Trigonometrical survey of the districts\\
not covered by the measurements of 1821---1825.
\end{center}

\par\noindent\hspace*{\parindent}The work carried out in 1821---1825, though not primarily intended for this purpose, included an actual trigonometrical survey of a very considerable part of the Kingdom of Hanover. The generally acknowledged advantages of an accurate trigonometrical survey of the country made it desirable to go farther. By a rescript of 28 April 1828[\textsuperscript{*})] I was commissioned to direct the further extension of the trigonometrical survey to all districts not yet covered by the earlier work.

\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) The rescript in the Gauss archive is dated 14 April.]\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 421}\par\medskip

\par\noindent\hspace*{\parindent}At the same time a detailed survey was ordered, to cover all the districts that had not yet been included in the plane-table survey of the former Electorate of Hanover conducted in the eighties of the previous century. Colonel \textsc{Prott} was charged with direct supervision of this detailed survey. The work is directly connected with the trigonometrical survey in that the results of the latter provide the basis and fixed control points for the plane-table work. The ease and reliability that the plane-table work gains in this way had already been demonstrated a year earlier in some preliminary detailed surveys in the Hildesheim region, even though the work then was carried out by officers who had previously been unfamiliar with the method.

\par\noindent\hspace*{\parindent}What I have to say here about the trigonometrical survey placed under my direction concerns the personnel engaged in it, the extent of the measurements completed so far, and finally the measurements still outstanding.

\begin{center}
A.\quad The personnel.
\end{center}

\par\noindent\hspace*{\parindent}A trigonometrical survey requires two entirely different kinds of work, taking the measurements at the relevant sites in the field, and processing them into results by combination and calculation at the desk. I have hitherto undertaken the second part of the work entirely myself and entrusted the first to the artillery officers who served as my assistants in 1821---1825. They had thus had the opportunity to become familiar both with the handling of the instruments and with the spirit and distinctive features of my procedure. These officers were Captain \textsc{Müller}, then First Lieutenant \textsc{Hartmann}, and my eldest son, now First Lieutenant in the artillery regiment. Lieutenant \textsc{Hartmann}, who in 1831 left military service for a post at the higher trade school in Hannover with the titular rank of captain, died in 1834.

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 422}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

\begin{center}
B.\quad Measurements of the principal triangles completed so far.
\end{center}

\par\noindent\hspace*{\parindent}Had the three officers named been able to devote themselves exclusively and without interruption to this work throughout the suitable season each year, it would long since have been completed. But various impediments, due partly to the officers' duties and partly to other external circumstances, meant that in some years they could work on it only for a shorter period and in others could do nothing at all. In addition to the already mentioned death of Captain \textsc{Hartmann}, the ongoing detailed survey also continued to require special preparatory measurements, especially in districts where the church towers are more widely scattered. For these tasks only one or another of those officers could be used, and his time was then taken away from the main undertaking. The following is a summary of what has so far been accomplished in each year.

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1828}The work began in late summer. Captain \textsc{Müller} and Lieutenant \textsc{Gauss} completed most of the trigonometrical survey of Eichsfeld, while Lieutenant \textsc{Hartmann} took preparatory measurements for the detailed survey in the district of Hunnesrück and part of the Hildesheim region.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1829.}\enspace Lieutenant \textsc{Gauss} first made a few supplementary measurements in Eichsfeld. He devoted most of the year, however, to triangulation in Westphalia, where he carried out a system of triangles from the Weser to Bentheim. Captain \textsc{Müller} had been able to participate only briefly in the same undertaking, as he was called away from the survey by other assignments shortly after it began. Lieutenant \textsc{Hartmann}'s work in that year consisted of preparatory measurements for the detailed survey, first in the Hildesheim region, then in the districts of Uchte, Freudenberg and Auburg.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1830.}\enspace Trigonometrical survey of the eastern part of the Lüneburg region by Captain \textsc{Müller} and Lieutenant \textsc{Gauss}. Extension to East Frisia of the chain of triangles measured through Westphalia the previous year, by Lieutenant \textsc{Hartmann}.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1831}Only a short time could be devoted to the work. Lieutenant \textsc{Gauss}\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 423}\par\medskip

{\leftskip=.075\linewidth\noindent completed the measurements in the Lüneburg region, Lieutenant \textsc{Hartmann} those in East Frisia. Captain \textsc{Müller} took no part at all.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1832}The measurements were suspended altogether.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1833.}\enspace Triangulation of the district along the Weser from the vicinity of Nienburg to Holzminden by Captain \textsc{Müller} and Lieutenant \textsc{Gauss}. Triangulation of the Harz by Captain \textsc{Hartmann}.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1834}Only Lieutenant \textsc{Gauss} could devote even a very short time to the work, partly to make preparatory measurements for the detailed survey in the Osnabrück region and partly to supplement the previous year's measurements on the Weser.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1835.}\enspace This year again only Lieutenant \textsc{Gauss} could be spared for a short time to take further preparatory measurements in the Osnabrück region, this time with the assistance of Dr. \textsc{Goldschmidt}, observer at the Göttingen observatory.\par}

{\leftskip=.075\linewidth\noindent In the two following years only Captain \textsc{Müller} could devote himself to the measurements, namely\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1836}to the triangulation of the district on the upper Weser between Uslar, Göttingen and Münden,\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1837}to further preparations for the detailed survey in the Osnabrück region.\par}

{\leftskip=.075\linewidth\noindent In addition, Captain \textsc{Müller} carried out a preliminary reconnaissance of the Aller district that year for a future trigonometrical survey of it.\par}

\begin{center}
C.\quad Measurements of principal triangles still outstanding.
\end{center}

\par\noindent\hspace*{\parindent}The trigonometrical surveys enumerated so far are all connected with one another. To cover the \textls[120]{whole} kingdom and form a whole complete in its essentials, all that is still needed is the trigonometrical survey of two larger districts, namely, first, the area to the right and left of the Aller, and second, the northern part of the Bremen region. As already mentioned, a preliminary reconnaissance has been made in the first of these districts.

\par\noindent\hspace*{\parindent}In work of this kind it is impossible to determine in advance with any precision the time and expense required, since the rate of progress depends on many circumstances, some

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 424}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

\noindent not known exactly in advance and some accidental (for example particular difficulties of the terrain or the state of the weather). It may nevertheless be assumed with some probability that if Captain \textsc{Müller} is to devote himself to these measurements alone, he could complete them entirely or for the most part in two summers.

\par\medskip
\par\noindent\hspace*{\parindent}The final results proper of the trigonometrical measurements themselves are the \textls[120]{numbers} that fix with the greatest precision the positions of the objects determined (mostly church towers) and therefore retain lasting value. Once the work is fully completed, they can be arranged in order and deposited in several copies for greater security, one of them perhaps at the observatory. Whether they should also be published in print will then depend on a decision by higher authority. I cannot leave unmentioned, however, that \textsc{Papen}'s map of the kingdom, which equals the most accomplished works of its kind in every respect and of which 22 sheets (thus one third of the whole) have already appeared, owes its accuracy to those results. All the results obtained so far are available for this purpose to Lieutenant \textsc{Gauss}, who has undertaken to graduate that map and plot all the fundamental positions on it precisely.

\par\medskip
\par\noindent\hspace*{\parindent}In conclusion I wish to add something about the preparatory measurements for the detailed survey. Their date of completion cannot be determined in advance at all, because by the nature of the work they necessarily have to continue almost as long as the detailed survey itself. For in districts where the church towers determined by the principal triangulation are too far apart and too few in number to provide enough fixed control points for each plane-table sheet, special signal stakes must be set up and their positions determined by smaller triangles. But there is no way to protect such signal stakes so securely that one can count with certainty on their remaining in place for many years. Although the loss of a single signal stake here or there might not render the work useless,

\par\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 425}\par\medskip

\noindent the disappearance of several before their use in the plane-table survey would mean the loss of all the work spent in determining their positions. Such preparatory operations must therefore be undertaken at most one or a few years before the district in question comes up for detailed survey.

\par\noindent\hspace*{\parindent}The detailed survey itself, incidentally, is complete in the Hildesheim region, Eichsfeld, the district of Hunnesrück and the districts of Freudenberg, Uchte and Auburg, and is already fairly far advanced in the Principality of Osnabrück. Only Colonel \textsc{Prott}, however, can give a more exact and complete account of it, as the work is within his remit.

\par\noindent\hspace*{\parindent}Göttingen, 8 February 1838.

\par\medskip
\begin{center}
[From the report of 5 July 1840 »über die trigonometrischen\\
Vermessungen« in 1839.]
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad In assessing the systems of triangles one must bear in mind that the original intention was not a general survey of the country, but at first only an arc measurement from Göttingen to Holstein, and then, initially, an extension of the system of triangles to join the \textsc{Krayenhoff} triangles as far as East Frisia. In keeping with \textls[120]{these} purposes, the triangles from Inselsberg to Jever that I myself measured in 1821---1825 were \mbox{chosen.\enspace\mbox{.\ .\ .\ .}}\quad The remaining triangles, added later, appear as branches of those principal triangles. As a result of this manner of formation, the system as a whole does not everywhere appear as a rounded whole cast in one piece, to the extent that it would have done if such a consideration had had to be taken into account from the outset. But the actual purpose, namely the precise fixing of the principal points in the country as a whole that are suited to this use, has been achieved just as \mbox{well.\enspace\mbox{.\ .\ .\ .\ .\ .}}

\par\medskip
\begin{center}
[From a report, December 1844, »über die im Jahre 1844 ausgeführten\\
trigonometrischen Messungen.«]
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad I take the liberty of adding a few words about all the measurements of the past years.

\par\smallskip\noindent\hspace*{.03\linewidth}{\footnotesize IX.}\hfill{\footnotesize 54}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 426}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Each year after the measurements have been processed, the results [i.e. the coordinates] have been entered in lists. There are sixteen such partial lists, containing altogether somewhat more than 3000 determinations. The number of points itself may, however, be smaller by about one seventh, since many points that could be determined more precisely or reliably in a later year when new data became available appear in more than one list. There can be few church towers in the whole kingdom left undetermined.

\par\noindent\hspace*{\parindent}There is no need to explain further here that these lists have formed the basis of all detailed surveys made over the past 16 or 17 years and of \textsc{Papen}'s maps. But it is of great importance that these numbers, which retain their value as long as the objects exist, cannot be lost. The lists mentioned are kept at the observatory. Lieutenant \textsc{Gauss}, who entered all the fundamental points on \textsc{Papen}'s maps, has copies of them as well. For greater security and ease of use I have now begun to combine the partial lists into one, which will accordingly contain about 2600 points.

\par\noindent\hspace*{\parindent}It might be considered advisable later to publish this list or an extract from it in print. For the present, however, I would still consider this premature for several reasons.

\par\noindent\hspace*{\parindent}First, because a \textls[120]{scientifically} adequate exposition of the significance and full range of uses of these numbers can be given only gradually, in connection with the development of my own mathematical theories, which I intend to present in a series of separate papers (perhaps three or four). The first of these has already been printed[\textsuperscript{*})] as part of the forthcoming volume of the Denkschriften of the local Society of Sciences and has also been put on sale separately. I shall follow it with the others in turn as soon as possible.

\par\noindent\hspace*{\parindent}Second, because the numbers in the list, though sufficiently, indeed more than sufficiently precise for any practical use, still allow some refinement and correction when the various measurements are merged into one system that meets the strictest

\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) Untersuchungen über Gegenstände der höhern Geodäsie. Erste Abhandlung. Presented to the Royal Society on 23 October 1843. Volume IV, pp. 259/300.]\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 427}\par\medskip

\noindent theoretical requirements, even if the changes are in themselves very slight.

\par\noindent\hspace*{\parindent}Third, because I would like to give the position of the most important points, particularly the church towers in towns, in another form besides their coordinates, namely by geographic latitude and longitude. This transformation always requires considerable time and so can be carried out only \mbox{gradually.\quad\mbox{.\ .\ .\ .\ .\ .}}

\par\medskip
\begin{center}
[3.]\\
{\large Principal triangulation stations of the Hanover surveys.}
\end{center}

\par\smallskip
{\centering
\setlength{\tabcolsep}{0pt}
\GaussNewcommand{\GaussIXCoordinate}[7]{%
  \makebox[\linewidth][c]{%
    \makebox[1.8em][r]{\(#1\)\makebox[0pt][l]{\(\vphantom{0}#5\)}}%
    \hspace{.2em}\makebox[1.35em][r]{\(#2\)\makebox[0pt][l]{\(\vphantom{0}#6\)}}%
    \hspace{.2em}\makebox[1.55em][r]{\(#3\)\makebox[0pt][l]{\(\vphantom{0}#7\)}}%
    \( {,}#4 \)%
  }%
}
\begin{tabular}{@{\vrule width .8pt}p{.34\linewidth}|p{.23\linewidth}|p{.27\linewidth}@{\vrule width .8pt}}
\noalign{\hrule height .8pt}
\rule[-1.0\baselineskip]{0pt}{2.6\baselineskip}\makebox[\linewidth][c]{Triangulation station} &
\makebox[\linewidth][c]{Latitude} &
\makebox[\linewidth][c]{Long.\ from Gött.\ merid.} \\
\hline
\multicolumn{1}{@{\vrule width .8pt}c|}{\rule{0pt}{.45\baselineskip}} &
& \\
\hspace*{.6em}Inselsberg, Hess. tri. pt. & \GaussIXCoordinate{50}{51}{8}{619}{^{0}}{^{\prime}}{^{\prime\prime}} & \GaussIXCoordinate{-0}{31}{24}{311}{^{0}}{^{\prime}}{^{\prime\prime}} \\
\hspace*{.6em}Hohehagen & \GaussIXCoordinate{51}{28}{31}{234}{}{}{} & \GaussIXCoordinate{+0}{10}{45}{143}{}{}{} \\
\hspace*{.6em}Göttingen Observatory & \GaussIXCoordinate{51}{31}{48}{028}{}{}{} & \makebox[\linewidth][c]{\(0\)} \\
\hspace*{.6em}Meridian mark & \GaussIXCoordinate{51}{34}{30}{309}{}{}{} & \GaussIXCoordinate{-0}{0}{0}{007}{}{}{} \\
\hspace*{.6em}Brocken & \GaussIXCoordinate{51}{48}{1}{849}{}{}{} & \GaussIXCoordinate{-0}{40}{23}{071}{}{}{} \\
\hspace*{.6em}Hils & \GaussIXCoordinate{51}{53}{53}{000}{}{}{} & \GaussIXCoordinate{+0}{6}{41}{152}{}{}{} \\
\hspace*{.6em}Lichtenberg & \GaussIXCoordinate{52}{7}{22}{020}{}{}{} & \GaussIXCoordinate{-0}{20}{33}{348}{}{}{} \\
\hspace*{.6em}Deister & \GaussIXCoordinate{52}{14}{5}{778}{}{}{} & \GaussIXCoordinate{+0}{20}{35}{702}{}{}{} \\
\hspace*{.6em}Garssen & \GaussIXCoordinate{52}{39}{40}{397}{}{}{} & \GaussIXCoordinate{-0}{12}{19}{154}{}{}{} \\
\hspace*{.6em}Scharnhorst & \GaussIXCoordinate{52}{43}{43}{000}{}{}{} & \GaussIXCoordinate{-0}{19}{1}{620}{}{}{} \\
\hspace*{.6em}Breithorn & \GaussIXCoordinate{52}{49}{45}{985}{}{}{} & \GaussIXCoordinate{-0}{19}{11}{230}{}{}{} \\
\hspace*{.6em}Falkenberg & \GaussIXCoordinate{52}{50}{52}{481}{}{}{} & \GaussIXCoordinate{+0}{4}{34}{858}{}{}{} \\
\hspace*{.6em}Hauselberg & \GaussIXCoordinate{52}{51}{36}{513}{}{}{} & \GaussIXCoordinate{-0}{14}{28}{226}{}{}{} \\
\hspace*{.6em}Elmhorst & \GaussIXCoordinate{52}{59}{42}{886}{}{}{} & \GaussIXCoordinate{+0}{18}{24}{543}{}{}{} \\
\hspace*{.6em}Steinberg & \GaussIXCoordinate{52}{59}{54}{987}{}{}{} & \GaussIXCoordinate{+0}{40}{7}{347}{}{}{} \\
\hspace*{.6em}Bottel & \GaussIXCoordinate{53}{2}{22}{919}{}{}{} & \GaussIXCoordinate{+0}{39}{22}{916}{}{}{} \\
\hspace*{.6em}Wulfsode & \GaussIXCoordinate{53}{4}{15}{113}{}{}{} & \GaussIXCoordinate{-0}{17}{48}{837}{}{}{} \\
\hspace*{.6em}Bremen, Ansgar. Tower & \GaussIXCoordinate{53}{4}{48}{867}{}{}{} & \GaussIXCoordinate{-1}{8}{22}{781}{}{}{} \\
\multicolumn{1}{@{\vrule width .8pt}c|}{\rule{0pt}{.45\baselineskip}} &
& \\
\end{tabular}\par
}

\par\smallskip\noindent\hfill{\footnotesize 54\textsuperscript{*}}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 428}\hfill{\small\textbf{POSTHUMOUS PAPERS. ON THE HANOVER TRIANGULATION.}}\hfill\null\par\medskip
\begin{center}
\begingroup\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|rrr|rrrr|}
\hline
\multicolumn{1}{|c|}{Triangulation station}&\multicolumn{3}{c|}{Latitude}&\multicolumn{4}{c|}{Long. from Gött. merid.}\\\hline
Timpenberg&$53^\circ$&$7'$&$22''{,}103$&$-$&$0^\circ$&$19'$&$35''{,}387$\\
Nindorf&53&8&56,063&$-$&0&20&32,170\\
Bullerberg&53&9&47,220&$+$&0&31&45,928\\
Wilsede&53&10&9,647&$+$&0&0&11,329\\
Lüneburg, Mich. tower&53&15&4,641&$-$&0&27&29,462\\
Brüttendorf&53&15&57,245&$+$&0&40&42,934\\
Garlste&53&15&58,486&$+$&1&13&37,091\\
Zeven&53&17&55,135&$+$&0&39&43,446\\
Litberg&53&23&20,206&$+$&0&19&45,061\\
Varel&53&23&56,979&$+$&1&48&24,812\\
Brillit&53&24&47,035&$+$&0&57&0,384\\
Hamburg, Mich. tower&53&33&0,900&$-$&0&2&8,755\\
Bremerlehe&53&34&7,239&$+$&1&21&2,134\\
Jever&53&34&26,427&$+$&2&2&26,615\\
Langwarden&53&36&20,450&$+$&1&38&7,093\\
\end{tabular}\endgroup
\end{center}
\par\noindent\hspace*{\parindent}The entry for the Göttingen Observatory refers to the theodolite station, which lies on the meridian through the centre of the axis of \textsc{Reichenbach}'s meridian circle, but 5,507 m farther north.

\par\noindent\hspace*{\parindent}The latitude of the axis of the meridian circle has been taken as $=51^\circ31'47''{,}85$ on the basis of the observations given in my »Bestimmung des Breitenunterschiedes u. s. w.« In the spring of 1828 I made new and still more numerous observations. Their final reduction can only be carried out after the division errors of the particular graduations to which the observations referred have been determined with the utmost precision, although it can already be foreseen that the result will differ from the one above by at most a few tenths of an arcsecond.

\par\noindent\hspace*{\parindent}\textsc{Walbeck}'s dimensions of the Earth were still used as the basis for calculating the above latitudes and longitudes.
\begin{center}\rule{2.6cm}{0.4pt}\end{center}

\par\clearpage
\noindent\null\hfill{\small\textbf{REMARKS. ON THE HANOVER TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 429}\par\medskip
\begin{center}\textbf{REMARKS.}\end{center}
\begingroup\small
\par\noindent\hspace*{\parindent}The plan of the work on the trigonometric measurements in Hanover that \textsc{Gauss} intended to write is on a small slip of paper. The introduction and the unfinished first section are taken from 2 sheets that had been folded together in book form. It is unclear when \textsc{Gauss} began drafting them. The remark on the Electoral Hessian measurements at the top of p. 403, however, shows that this must have been before 1835 (since in that year work on the Electoral Hessian triangulation, which had been suspended since the spring of 1824, was resumed. \textsc{Gerling}, Beiträge zur Geographie Kurhessens etc. pp. V and VIII). Of the reports to the Hanoverian Cabinet Ministry, the first two, dating from 1820 and 1821 and dealing with the instruments required and the preparations for the arc measurement, have already been printed (in extracts) in vol. IV, pp. 485/486 and pp. 487/489. In all, the Gauss Archive holds about 40 reports on the progress of the triangulation work, most of them very lengthy and detailed and some with overview maps. Extracts from some of them on the general part of the triangulation are given under [2]. The original records of the official correspondence on the arc measurement and the land survey are also in the Gauss Archive. Including the reports on the work, about 90 documents are in \textsc{Gauss}'s hand.

\par\noindent\hspace*{\parindent}In 1816 \textsc{Schumacher} had been commissioned by King \textsc{Friedrich} VI of Denmark to measure an arc on the meridian from Skagen to Lauenburg and an arc on the parallel from Copenhagen to the west coast of Jutland. The meridian arc to be measured extended over $4\frac12^\circ$. Extending the arc through Hanover, which would bring its length to $6\frac12^\circ$, was an idea \textsc{Schumacher} immediately put to \textsc{Gauss}. Although \textsc{Gauss} was keenly interested in the »splendid great undertaking«, he felt that he could not yet raise the matter with the Hanoverian government (see p. 345), probably because his observatory had only recently been completed and its equipment still called for expenditure. It was then \textsc{Schumacher} who approached Minister \textsc{von Arnswaldt} in Hanover in person in July 1817 and secured an initial request to \textsc{Gauss} for a »Memoire« on extending the Danish meridian arc measurement through Hanover. When \textsc{Schumacher} measured his southernmost triangles in 1818, he asked \textsc{Gauss} to make connecting observations in Lüneburg, whose Michaelisthurm was visible from the Danish triangulation stations Hamburg (Michaelisthurm), Hohenhorn, and Lauenburg. \textsc{Gauss} was reluctant, however, to seek permission from his government because a decision on the Hanoverian arc measurement had yet to be made. In a letter to \textsc{Schumacher} of 12 August 1818 he says:

\par\noindent\hspace*{\parindent}»As early as last autumn, immediately after receiving your notes, I prepared a Memoire on your arc measurement and brought out as clearly as possible the manifold advantages of extending it through Hanover in the future, so I can think of nothing further to add. I sent in this Memoire, but nothing further has come of it to date. Of all the difficult arts, that of pressing one's case is the one for which I --- to my great disadvantage, of course --- have the least talent and am least suited. In the prevailing circumstances, therefore, I can hardly return to the matter quaestionis in writing.«

\par\noindent\hspace*{\parindent}\textsc{Schumacher} again approached Minister \textsc{von Arnswaldt}, and \textsc{Gauss} was commissioned to make the measurements at Lüneburg needed to link the Hanoverian and Danish triangulations (see the top of p. 347). \textsc{Gauss} made them jointly with \textsc{Schumacher} in the first half of October 1818. On that occasion a sunlit window in the Michaelisthurm at Hamburg, which interfered with his observations, also gave him the first idea for the heliotrope that he invented in the autumn of 1820.

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 430}\hfill\textbf{REMARKS.}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}Still no decision had been made on carrying out a Hanoverian triangulation. In a letter to \textsc{Schumacher} of 25 November 1818, \textsc{Gauss} says:

\par\noindent\hspace*{\parindent}»I sent the report on my journey [to Lüneburg] to Hanover some time ago, setting out in it the need to order a larger theodolite in good time. I have received no answer so far. I cannot press the matter further, nor do I \textls[120]{wish} to, since I can only expect to enjoy a task at all if people take it up \textls[120]{willingly}. Otherwise, and if all sorts of restrictive considerations had to be taken into account, I would take no pleasure in it. I shall therefore wait quietly to see what comes of it.«

\par\noindent\hspace*{\parindent}\textsc{Schumacher} now used his stay in England in April 1819, where he meant to collect the \textsc{Ramsden} zenith sector used for the English triangulation and lent to him for his astronomical measurements, to win the support of influential figures in London, such as Sir \textsc{Joseph Banks}, for the Hanoverian arc measurement. He also induced the Danish envoy to take the matter up with Count \textsc{Münster}, the minister for Hanoverian affairs in London. At \textsc{Schumacher}'s suggestion, \textsc{Gauss} then addressed two reports to Count \textsc{Münster} and \textsc{v. Arnswaldt}. Both are printed in vol. IV, the former on pp. 482/483, the latter on pp. 484/485. It was also through the mediation of \textsc{Schumacher}, who again made representations to \textsc{v. Arnswaldt} in Hanover in June 1819, that \textsc{Gauss} was able to take part in the observations with the zenith sector in Lauenburg in late June and early July 1819. The following year \textsc{Gauss} wished to attend the baseline measurement in Holstein. On 18 January 1820 he wrote to \textsc{Schumacher}: »It would give me great pleasure if it were possible for me once again to spend a few weeks in your company and working with you this year. But it would depend in part on when you would be back in those parts, and I confess I am somewhat concerned about making a nuisance of myself if I apply in Hanover for the third time to make a journey that can only appear to bear some relation to a \textls[120]{possible}, but perhaps still far-off, operation in our kingdom.«\enspace .\ .\ .\ .\enspace In the same letter, referring to \textsc{Schumacher}'s request to \textsc{Gauss} for a review of the Danish arc measurement, he goes on to say:

\par\noindent\hspace*{\parindent}»Please communicate to me the \textls[120]{results} (even if only provisional as yet) of the sector observations that you make in Copenhagen in January and February of this year, principally those for which I can still make corresponding observations here, either with \textsc{Reichenbach}'s circle or, if the new clamp arms should unexpectedly be delayed into February, for the time being with \textsc{Repsold}'s. I shall then publish these results in our Gelehrten Anzeigen and take the opportunity to give a proper account of your arc measurement as a whole. For the reason given above I must ask you to send me a concise outline of its main points, all the more so as there may be one circumstance or another that you would prefer to leave unmentioned for now. A few weeks earlier or later will surely make no difference. That the whole thing should appear as \textls[120]{uncontrived} as possible matters to \textls[120]{me} too, because I would by no means want to give the impression that I was trying in this roundabout way to remind our government of the matter. For as willing as I am to carry the triangles on to Göttingen, etc., if the requisite means are provided in an appropriate manner, it is the interest of science alone, and quite apart from any interest of my own. Personally, I see it as a sacrifice, which, on the condition just stated, I am very glad to make.«

\par\noindent\hspace*{\parindent}At \textsc{Schumacher}'s instigation the Danish Ministry of Foreign Affairs was instructed by its king to ask the Hanoverian government for \textsc{Gauss}'s presence at the Braak baseline meas-\par

\clearpage
\noindent\null\hfill\textbf{ON THE HANOVER TRIANGULATION.}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 431}\par\medskip
\noindent urement. On his participation (see also vol. IV, pp. 486/487), which including travel lasted from 12 September to 25 October 1820, there is a report to the Cabinet Ministry dated 1 November 1820, which states:

\par\noindent\hspace*{\parindent}»During my stay in Holstein I made the agreed observations, measurements, and experiments jointly with Professor \textsc{Schumacher}. I then attended part of the baseline measurement and finally made all the arrangements and preparations for continuing the arc measurement on our side.\enspace .\ .\ .\ .\enspace The apparatus made by \textsc{Repsold} in Hamburg for this baseline measurement surpasses in accuracy, sturdiness, and suitability every other apparatus used on similar occasions.«

\par\noindent\hspace*{\parindent}On 9 May 1820 the Cabinet order of \textsc{Georg} IV, King of Great Britain etc. and Hanover, was finally issued to the Ministry, entrusting \textsc{Gauss} with »the continuation of the Danish arc measurement« through Hanover (see p. 347). The Ministry notified \textsc{Gauss} of it under date of 30 June 1820 (see p. 418). The measurements for the arc measurement were carried out by \textsc{Gauss} during 1821, 1822, and 1823.

\par\noindent\hspace*{\parindent}The Danish-Hanoverian meridian arc was capable of considerable extension southwards. It could be carried as far as the island of Elba, extending over about $16^\circ$ (see p. 402). The Hanoverian arc measurement was linked through Brocken and Inselsberg to the triangles of the Prussian General Staff. Along the side Hohehagen-Inselsberg lay the Electoral Hessian triangles, the measurement of which had been entrusted to \textsc{Gerling} in 1822. South of these, in Hesse-Darmstadt, Württemberg, Bavaria, and Austria, geodetic operations were partly in progress and partly planned. Separate from this system of triangles was the great Anglo-French arc on the meridian of Paris, which continued along the east coast of Spain to the island of Formentera (see p. 419). To the north, the French arc was joined by the triangles measured in 1801--1811 by Lieutenant General \textsc{von Krayenhoff} in Belgium, the Netherlands, East Frisia, and Oldenburg (Précis historique des opérations géodésiques et astronomiques, faites en Hollande etc. La Haye 1815). In its southeastern part, between Nederweert and Nimwegen, \textsc{Krayenhoff}'s network of triangles was joined to \textsc{Tranchot}'s, which in turn was joined on the side Nürburg-Fleckert to \textsc{Müffling}'s chain of triangles »from Berlin to the Rhine«. Nothing, however, had been published about the latter two networks (see p. 365), nor was anything published later. Moreover, \textsc{Tranchot}'s triangles were intended only as the basis for a map. The resulting cross-connection between the two great triangulation systems could therefore not be considered adequate. In a memorandum to the Bremen Senate, which it forwarded to the Hanoverian government, \textsc{Olbers} proposed towards the end of 1823, probably in agreement with \textsc{Gauss}, to link the Danish-Hanoverian arc from the sides Hamburg-Wilsede and Wilsede-Falkenberg through Bremen and Oldenburg to \textsc{Krayenhoff}'s side Varel-Jever and thereby to the Anglo-French arc measurement. In a fuller statement of 7 January 1824, held in the Gauss Archive along with \textsc{Olbers}'s memorandum, \textsc{Gauss} declared his agreement with extending the arc measurement to Jever. Its execution was then ordered by a rescript from Count \textsc{Münster} of 15 February 1824 and entrusted to him by the Cabinet Ministry on 8 March of that year (see p. 419). The connection could also have been made farther south to \textsc{Krayenhoff}'s side Bentheim-Kirchhesepe. Although the more northerly route was shorter but presented greater difficulties of terrain, \textsc{Gauss} preferred it because the triangles on that route could be connected to the North Sea, allowing the relative heights of his triangulation stations to be converted to absolute heights above sea level (see p. 419). As further justification for extending the arc measurement to Varel-Jever, \textsc{Gauss} states the following in the
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 432}\hfill\textbf{REMARKS.}\hfill\null\par\medskip
\noindent aforementioned report of 7 January 1824: »Insofar as such a connection, running across from east to west, passes for the most part through Hanoverian territory, the advantage it would afford the geography of the kingdom is equally clear. It is now generally recognised that an accurate land survey is impossible without proper triangulation. Detailed measurements alone can never be combined with certainty into an undistorted whole. But even apart from the incomparably greater accuracy, a detailed survey based on a sound prior triangulation gains such ease, simplicity, reliability, and scope for checking every part of its entire plan and execution that half the time and expense is saved. The arc-measurement triangles already span a very considerable part of the kingdom. Connecting triangles running across it would nearly double the area covered.«

\par\noindent\hspace*{\parindent}The observations for the extension of the arc measurement to Jever took place in 1824 and 1825.

\par\noindent\hspace*{\parindent}The side Varel-Jever linked the survey to \textsc{Krayenhoff}'s triangles. Their northern portion proved very inaccurate, however, as a direct check by remeasuring angles at Jever showed and an adjustment by \textsc{Gauss}, Suppl. theor. comb. Art. 23, confirmed (see the letters to \textsc{Bessel} of 12 March and 20 November 1826, pp. 360/362, to \textsc{Olbers} of 4 July 1824, p. 370, and 14 May 1826, pp. 321/322, and to \textsc{Gerling} of 12 September and 14 November 1838, pp. 391 and 393). This connection between the two great meridian arcs was therefore also of little value. On the return journey from the measurements, in late July 1825, \textsc{Gauss} therefore (as he relates in his report of 11 March 1827 on the trigonometric work in 1825) consulted \textsc{Olbers} in Bremen on how this might be remedied. As the southern triangles of \textsc{Krayenhoff}'s network were more accurate than the northern ones (see p. 361), \textsc{Olbers} proposed »starting a new series of triangles running southwest from Bremen through the Osnabrück territory, establishing a new connection to \textsc{Krayenhoff}'s triangles at Bentheim. He added the assurance that the Bremen Senate, out of interest in scientific undertakings, would gladly make the assistant \textsc{Klüver} [whom the city of Bremen had already assigned to \textsc{Gauss} the previous year to assist with the measurements] available for the remainder of the year for this purpose«. \textsc{Gauss} hesitated to accept this proposal, however, as it »would have exceeded his commission«, and moreover »the terrain from Bremen to Bentheim was quite unknown to him«. This connection, from the side Bremen-Steinberg to the side Kirchhesepe-Bentheim, was later carried out in 1829 by his son, Lieutenant \textsc{Joseph Gauss} (see the letter to \textsc{Bessel} of 9 April 1830, p. 363, and also p. 422), though with lower accuracy (see p. 342). The plan that still remained (according to the report on the work in 1824) to join the island of Helgoland to the triangulation in collaboration with \textsc{Schumacher}, via Wangeroog, Neuwerk, and a Danish triangulation station on the Schleswig-Holstein coast, was never carried out. The island's difference in longitude with Greenwich, Altona, and Bremen had been determined chronometrically in 1824 (see vol. VI, pp. 455/459). A proposed new connection between the Danish and Hanoverian arc measurements via the side Litberg-Hamburg likewise never materialised.

\par\noindent\hspace*{\parindent}In the spring of 1827 \textsc{Gauss} observed the difference in latitude between Göttingen and Altona with the \textsc{Ramsden} zenith sector, which the English government had lent to him as well, assisted by the Danish engineer lieutenant \textsc{v. Nehus}. On the occasion of his return of the zenith sector to England, Captain \textsc{Müller} addressed a memorandum of 3 October 1827 to Count \textsc{Münster}, proposing that the triangulation be extended over the whole Kingdom of Hanover and reporting that \textsc{Gauss} was willing to direct the work if his health permitted. \textsc{Gauss} had already offered to do so in a letter to \textsc{Münster} (according to the letter to \textsc{Olbers} of 2 April 1826, p. 376). On 8 November \textsc{Gauss} was then invited by the

\par\clearpage
\noindent\null\hfill\textbf{ON THE HANOVER TRIANGULATION.}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 433}\par\medskip
\noindent Ministry to submit proposals to that effect. On the basis of his report, given in extracts on pp. 413/416, a Cabinet order from King \textsc{Georg} IV to the Ministry on 25 March 1828 commanded it »to continue and complete the triangulation so as to use it to improve the geography of the country and to draw up accurate maps«. The Ministry communicated the commission to direct the land survey to \textsc{Gauss} by a rescript of 14 April 1828.

\par\noindent\hspace*{\parindent}The preparation of the historical report given on pp. 418/425 was probably prompted by the separation of England and Hanover in 1837.
\par\bigskip
\par\noindent\hspace*{\parindent}According to the observation books, the measurements made by \textsc{Gauss} himself were distributed among the individual stations as follows.

\par\noindent\hspace*{\parindent}In 1821 observations were made at the Göttingen Observatory from 24 June to 13 July, at the northern meridian mark from 13 to 17 July, on Hohehagen from 19 to 29 July, on Hils from 7 to 27 August, and on the Brocken from 2 to 23 September.

\par\noindent\hspace*{\parindent}In 1822 measurements were made at Lichtenberg from 18 June to 4 July, on Deister from 6 to 16 July, at Garssen from 18 July to 3 August, at Falkenberg from 5 August to 6 September, at Hauselberg from 7 to 12 September, at Breithorn from 13 to 16 September, at Wulfsode from 18 to 21 and on 23 and 24 September, at Timpenberg on 22 September, at Wilsede from 26 September to 7 October, and at Scharnhorst (Eschede) from 10 to 13 October.

\par\noindent\hspace*{\parindent}In 1823 observations were made at Timpenberg from 30 May to 2 June, at Nindorf from 3 to 10 June, at Lüneburg from 11 to 24 June, and at Hamburg from 27 June to 11 July. Some measurements were made at Blankenese on 13 July (probably because, according to a letter to \textsc{Schumacher} of 20 July 1823, \textsc{Gauss} was considering »isolating the triangulation system altogether from the inconvenient and unreliable Michaelis station in Hamburg«), at Altona on 14 July, and on the Ägydius tower in Hanover on 19 July. Further observations were made at the Göttingen Observatory from 22 August to 3 September, on the Brocken from 13 to 27 September, and on Hohehagen from 5 to 16 October.

\par\noindent\hspace*{\parindent}The measurements in 1824 took place at Falkenberg from 21 to 23 May, at Elmhorst from 24 May to 5 June, at Bullerberg from 7 to 18 June, at Bottel (Everser Feld) from 19 to 24 June, at Brüttendorf from 28 June to 10 July, at Bremen from 13 July to 20 August, at Garlste (Langeberg) from 23 to 25 August, at Brillit from 27 to 29 August, at Zeven from 30 August to 15 September, at Steinberg from 17 to 24 September, at Bottel on 25 September, at Litberg from 26 September to 3 October, and at Wilsede from 5 to 24 October.

\par\noindent\hspace*{\parindent}In 1825 \textsc{Gauss} made observations at Brüttendorf on 25 April, at Zeven from 28 April to 10 May, at Bremen from 12 to 22 May, at Garlste from 28 May to 5 June, at Bremerlehe from 7 to 13 June, at Varel from 15 to 26 June, at Langwarden from 27 June to 12 July, at Jever from 14 to 19 July, at Brillit from 25 July to 2 August, and at Zeven on 4 and 5 August.

\par\noindent\hspace*{\parindent}The preceding list gives only the duration of observations. It does not give the length of the stays at the stations.

\par\noindent\hspace*{\parindent}On Inselsberg the measurements were made in 1821 by \textsc{Encke} and in 1823 by \textsc{Gerling}.

\par\noindent\hspace*{\parindent}\textsc{Gauss} took no personal part in the fieldwork for the Hanoverian land survey, which lasted from 1828 to 1844. He made observations at the Hohehagen station on a single occasion, 7 September 1828. The measurements were made by the assistants in the arc measurement: Captain (later Major) \textsc{Müller}, Lieutenant (later Captain) \textsc{Hartmann}, and Lieutenant (later Building Councillor) \textsc{Joseph Gauss}. They were seconded to this work only for a few summer months at a time, insofar as they could be spared from their military duties. \textsc{Hartmann} died as early as 1834, and \textsc{Müller} in 1843. The reduction of the observations
\par\medskip\noindent\makebox[0pt][l]{IX.}\makebox[.86\linewidth][r]{55}\par

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 434}\hfill\textbf{REMARKS. ON THE HANOVER TRIANGULATION.}\hfill\null\par\medskip
\noindent had been undertaken by \textsc{Gauss} alone, as already stated on p. 241. His son \textsc{Joseph} helped him for only 2 months in the winter of 1830/1831. The computations were not completed until 1848. On 15 March 1848 \textsc{Gauss} sent the Ministry of the Interior 35 notebooks containing the station observations, partly in copies, 6 notebooks with station sketches, and 1 notebook containing the general coordinate list. These notebooks are now in the Gauss Archive. The accompanying letter is printed in extract in vol. IV, p. 481.

\par\noindent\hspace*{\parindent}This consignment also included, on a separate sheet, the list of geographical positions of the principal triangulation stations given under [3]. As can be seen from a notebook of observations and calculations for the arc measurement, latitude and longitude were transferred from point to point by the formulas on pp. 80/81.

\par\noindent\hspace*{\parindent}The number of points established by the arc measurement and the land survey, in part by drawing on measurements in neighbouring states, is 2578. Their plane rectangular coordinates are given in the general coordinate list. The partial coordinate lists add duplicate determinations of 411 of these points. See vol. IV, pp. 415/449. Over 500 points were determined by \textsc{Gauss} himself (see p. 414).
\par\bigskip
\par\noindent\hspace*{\parindent}It should also be mentioned that in 1803 \textsc{Gauss} had on his own initiative considered surveying the Duchy of Braunschweig and made angular measurements for this purpose. He wrote to \textsc{Olbers} on 8 April 1803:

\par\noindent\hspace*{\parindent}.\ .\ .\ .\enspace »I have a plan to cover the whole country with a triangulation network someday, for which my present measurements are only preliminary practice.«\enspace .\ .\ .\ .

\par\noindent\hspace*{\parindent}In the same year he also took part in observations of gunpowder signals for longitude determinations and in latitude determinations for the trigonometric and astronomical survey of Thuringia directed by \textsc{v. Zach} (Monatliche Correspondenz, vol. X, p. 302). For the survey of Westphalia that had taken place shortly before under the Prussian Major General \textsc{von Lecoq}, he supplied calculations of astronomical determinations. In \textsc{Lecoq}'s article Über die trigonometrische Aufnahme in Westphalen (Monatliche Correspondenz, vol. VIII, p. 139), it says: »In the astronomical part Dr \textsc{Gauss} was of great service to me. His calculations and letters contributed much to my instruction.«
\par\bigskip
\par\noindent\hspace*{\parindent}A map from \textsc{Papen}'s Topographischer Atlas des Königreichs Hannover und Herzogthums Braunschweig served as the model for the facing overview map of the principal Hanoverian triangles. On the reverse of that map. which \textsc{Gauss} had added to the last consignment of 15 March 1848, he remarked: »In the colouring, the triangle side from Hohehagen to Köterberg was marked by mistake as belonging to the principal system VI, although that connection was made only in the Prussian cadastral survey. The side Köterberg-Hils should have been coloured as the southern boundary of system VI instead. Apart from this minor point, I find that this well-arranged overview map faithfully depicts the principal triangles and their connections with the measurements in the neighbouring states.« The original of the triangulation map was devised by Lieutenant J. \textsc{Gauss}. The stated error has been corrected in the facing overview map. The missing side Brüttendorf-Litberg was also drawn in, and the side Steinberg-Bottel, which the model shows as observed from one end, was drawn as a solid line. Furthermore, as can be seen from a report and map by \textsc{Gauss} from 1843, the original incorrectly showed the \textsc{Krayenhoff} quadrilateral Emden-Pilsum-Hage-Aurich as part of the East Frisian network. The sides Hage-Baltrum and Langeoog-Esens were also missing from that network.\hfill\textsc{Krüger}.
\begin{center}\rule{2.6cm}{0.4pt}\end{center}
\par\endgroup

\clearpage
\begingroup
\edef\HannoverPageWidth{\the\pdfpagewidth}
\edef\HannoverPageHeight{\the\pdfpageheight}
\newgeometry{layoutwidth=420mm,layoutheight=594mm,margin=20mm}
\pdfpagewidth=420mm\relax
\pdfpageheight=594mm\relax
\begin{landscape}
\thispagestyle{empty}
\begingroup
\definecolor{HannoverHaupt}{RGB}{190,94,93}
\definecolor{HannoverWest}{RGB}{77,123,147}
\definecolor{HannoverOst}{RGB}{82,74,53}
\definecolor{HannoverBremen}{RGB}{205,182,76}
\definecolor{HannoverLueneburg}{RGB}{86,119,76}
\definecolor{HannoverMittel}{RGB}{200,104,64}
\definecolor{HannoverEichs}{RGB}{75,66,52}
\definecolor{HannoverHarz}{RGB}{77,111,134}
\definecolor{HannoverOber}{RGB}{167,147,111}
\definecolor{HannoverAller}{RGB}{163,92,91}
\begin{center}

\end{center}
\endgroup
\end{landscape}
\restoregeometry
\pdfpagewidth=\HannoverPageWidth\relax
\pdfpageheight=\HannoverPageHeight\relax
\endgroup

\clearpage\null\vspace*{5.7cm}
\begin{center}{\fontsize{24}{30}\selectfont HEIGHT MEASUREMENTS.}\end{center}
\par\vspace*{11.2cm}\noindent\makebox[.86\linewidth][r]{55\textsuperscript{*}}\par
\clearpage\null
\clearpage
\vspace*{1.5cm}
\begin{center}
{\large\textbf{[The refraction coefficient from the height measurements in the Hanoverian arc measurement.]}}\par\bigskip
\begin{tabular}{c}\hline
\textbf{Astronomisches Jahrbuch für das Jahr 1826.\quad Berlin 1823.\quad pp. 89--92.}\\\hline
\end{tabular}\par\bigskip
{\large [1.]}\par\medskip
{\large Observed and computed triangulation in the Hanover, Braunschweig, and Lüneburg territories, sent in by Court Councillor and Knight \textsc{Gauss} in Göttingen under date of 22 January 1823.}
\end{center}
\par\noindent\hspace*{\parindent}Although my triangulation is still unfinished, I can already compute it provisionally by means of its connection to von \textsc{Zach}'s baseline, and the following geographical determinations will already have all the accuracy that could be desired.
\begin{center}
\begingroup\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{l|rrr|rrrr}
&\multicolumn{3}{c|}{Latitude}&\multicolumn{4}{c}{\shortstack{[E.] longitude\\from Göttingen}}\\
Seeberg Observatory&$50^\circ$&$56'$&$6''{,}7$&$+$&$0^\circ$&$47'$&$19''{,}2$\\
Göttingen, new observatory&51&31&48,7&\multicolumn{4}{c}{0}\\
\quad---\quad Site of the old observatory&51&31&55,0&$-$&0&0&28,1\\
Brockenhaus tower&51&48&2,7&$+$&0&40&22,9\\
Hildesheim, tower 1&52&9&11,9&$+$&0&0&27,1\\
\quad---\qquad\quad---\quad 2&52&9&16,7&$+$&0&0&3,5\\
\quad---\qquad\quad---\quad 3&52&9&19,4&$+$&0&0&29,4\\
Braunschweig, Martin tower&52&15&51,5&$+$&0&34&24,6\\
\qquad---\qquad Petrus tower&52&16&4,4&$+$&0&34&22,6\\
\qquad---\qquad Catharinen tower&52&16&9,3&$+$&0&34&57,9\\
\qquad---\qquad Andreas tower&52&16&10,8&$+$&0&34&37,8\\
\end{tabular}\endgroup
\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 438}\hfill{\small\textbf{HEIGHT MEASUREMENTS.}}\hfill\null\par\medskip
\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|rrr|rrrr}
&\multicolumn{3}{c|}{Latitude}&\multicolumn{4}{c}{\shortstack{[E.] longitude\\from Göttingen}}\\
Hannover, Ägydius tower & \(52^\circ\)&\(22'\)&\(16^{\prime\prime}{,}4\)&\(-\)&\(0^\circ\)&\(12'\)&\(13^{\prime\prime}{,}8\)\\
\quad---\quad Neustädter tower &52&22&\(22{,}6\)&\(-\)&0&12&\(52{,}8\)\\
\quad---\quad Markt tower &52&22&\(24{,}8\)&\(-\)&0&12&\(28{,}4\)\\
\quad---\quad Kreuz tower &52&22&\(30{,}7\)&\(-\)&0&12&\(37{,}8\)\\
Neustadt am Rübenberge &52&30&\(21{,}8\)&\(-\)&0&28&\(53{,}7\)\\
Celle, south castle tower &52&37&\(31{,}4\)&\(+\)&0&8&\(4{,}9\)\\
\quad---\quad north castle tower &52&37&\(32{,}9\)&\(+\)&0&8&\(4{,}0\)\\
\quad---\quad tower of the town church &52&37&\(34{,}2\)&\(+\)&0&8&\(16{,}6\)\\
Lüneburg, Johannis tower &53&14&\(59{,}2\)&\(+\)&0&28&\(11{,}7\)\\
\quad---\quad Michaelisthurm &53&15&\(5{,}5\)&\(+\)&0&27&\(29{,}5\)\\
Hamburg, Michaelisthurm &53&33&\(1{,}8\)&\(+\)&0&2&\(3{,}0\)
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}I cannot give the names of the three Hildesheim towers at the moment.
The first is what is called a roof turret, the second is a lantern, and the third is needle-shaped.
All these determinations take as their origin the site of the \textsc{Reichenbach}
meridian circle in the Göttingen observatory, and the calculations are based on the
dimensions of the terrestrial spheroid found by \textsc{Walbeck}. For the latitude of
the Brockenhaus, von \textsc{Zach}'s astronomical determination differs by \(10''\)
(his observing site was a little to the south of the tower). This skilful observer
attributes the discrepancy solely to the imperfection of the \textsc{Lenoir} circle
he used. I leave the matter open, but am rather inclined to think that the large
mass of the Harz mountains still lying south of the Brocken, whereas flat country
begins immediately to the north, has some part in it. It would certainly be
interesting if new astronomical observations were made in future with a more
perfect instrument on the Brocken or at its northern foot.
\par\medskip\noindent\hspace*{\parindent}At each of my triangulation points I measured the zenith distances of all the other
points connected to it with a 12-inch repeating circle, so that their relative
heights follow with great precision. Before publishing them, however, I should
first like to establish, by a more reliable

\par\clearpage
\noindent\null\hfill{\small\textbf{HEIGHT MEASUREMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 439}\par\medskip
\noindent connection with sea level than has been made so far, the absolute heights above it.
I can, however, give you all my results so far for terrestrial refraction in the
following table. I would only remark that by refraction I mean the difference between
the directions of the ray of light at its two endpoints. What some astronomers call
refraction is really only half the refraction.
\begin{center}
\GaussNewcommand{\arraystretch}{1.16}
\begin{tabular}{|l|r|r|r|}\hline
\multicolumn{1}{|c|}{Endpoints}&\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\Curvature of\\the terrestrial\\arc}}&\multicolumn{1}{c|}{\shortstack{Observed\\refraction}}&\multicolumn{1}{c|}{Ratio}\\\hline
Lichtenberg-Falkenberg &\(2767^{\prime\prime}{,}2\)&\(+345^{\prime\prime}{,}3\)&\(+0{,}1248\)\\
Deister-Falkenberg &\(2282{,}7\)&\(330{,}5\)&\(0{,}1448\)\\
Hohehagen-Brocken &\(2235{,}3\)&\(325{,}6\)&\(0{,}1457\)\\
Lichtenberg-Garssen &\(1961{,}7\)&\(252{,}0\)&\(0{,}1285\)\\
Deister-Garssen &\(1950{,}4\)&\(240{,}5\)&\(0{,}1233\)\\
Hils-Brocken &\(1779{,}1\)&\(292{,}6\)&\(0{,}1645\)\\
Lichtenberg-Deister &\(1597{,}2\)&\(252{,}6\)&\(0{,}1581\)\\
Hohehagen-Hils &\(1529{,}3\)&\(243{,}5\)&\(0{,}1592\)\\
Breithorn-Wilsede &\(1409{,}5\)&\(153{,}6\)&\(0{,}1090\)\\
Brocken-Lichtenberg &\(1372{,}5\)&\(185{,}2\)&\(0{,}1350\)\\
Hils-Deister &\(1316{,}8\)&\(175{,}3\)&\(0{,}1331\)\\
Hils-Lichtenberg &\(1291{,}1\)&\(187{,}1\)&\(0{,}1450\)\\
Hauselberg-Wilsede &\(1232{,}5\)&\(137{,}2\)&\(0{,}1113\)\\
Meridian mark-Hils &\(1188{,}9\)&\(187{,}0\)&\(0{,}1573\)\\
Falkenberg-Wilsede &\(1168{,}0\)&\(150{,}7\)&\(0{,}1290\)\\
Falkenberg-Wulfsode &\(1139{,}9\)&\(132{,}1\)&\(0{,}1159\)\\
Falkenberg-Scharnhorst &\(958{,}3\)&\(122{,}4\)&\(0{,}1277\)\\
Garssen-Falkenberg &\(910{,}0\)&\(78{,}3\)&\(0{,}0861\)\\
Falkenberg-Breithorn &\(884{,}0\)&\(109{,}2\)&\(0{,}1235\)\\
Hauselberg-Wulfsode &\(770{,}1\)&\(56{,}1\)&\(0{,}0728\)\\
Wulfsode-Wilsede &\(738{,}9\)&\(+84{,}6\)&\(+0{,}1146\)
\end{tabular}
\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 440}\hfill{\small\textbf{CORRESPONDENCE.}}\hfill\null\par\medskip
\begin{center}
\GaussNewcommand{\arraystretch}{1.16}
\begin{tabular}{|l|r|r|r|}\hline
\multicolumn{1}{|c|}{Endpoints}&\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\Curvature of\\the terrestrial\\arc}}&\multicolumn{1}{c|}{\shortstack{Observed\\refraction}}&\multicolumn{1}{c|}{Ratio}\\\hline
Falkenberg-Hauselberg &\(691^{\prime\prime}{,}7\)&\(+87^{\prime\prime}{,}4\)&\(+0{,}1264\)\\
Meridian mark-Hohehagen &\(538{,}6\)&\(111{,}9\)&\(0{,}2078\)\\
Observatory-Hohehagen &\(447{,}0\)&\(54{,}3\)&\(0{,}1215\)\\
Scharnhorst-Breithorn &\(363{,}0\)&\(11{,}2\)&\(0{,}0309\)\\
Garssen-Scharnhorst &\(343{,}9\)&\(+20{,}6\)&\(+0{,}0599\)\\
Breithorn-Hauselberg &\(203{,}6\)&\(-23{,}2\)&\(-0{,}1141\)\\
Observatory-Meridian mark &\(162{,}3\)&\(+36{,}8\)&\(+0{,}2265\)
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}The mean of all the determinations, taking the lengths of the lines into account,
would be \(0{,}1306\). One sees that the anomalies are much greater at small distances
than at large ones.
\par\noindent\hspace*{\parindent}On sunny summer days, in my experience, the refraction of light passing close
above the Earth's surface in flat country is usually negative in the morning and early
afternoon hours. The air is then always shimmering so strongly that very precise measurements
are impossible. The heliotrope light is then often a comet-shaped disc, sometimes as much as
a minute of arc in diameter. As the air gradually becomes more favourable in the afternoon, the disc
grows more and more concentrated and finally becomes a fine, intensely bright point like a
fixed star.
\begin{center}
[2.]\par\medskip
[The coefficient of refraction derived from the height measurements of 1824.]\par\bigskip
\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 28~November 1824.
\end{center}
\par\noindent\hspace*{\parindent}Only today am I able to communicate to you the result for terrestrial refraction
from my measurements this year. To obtain the amplitudes precisely, I first had to
determine the longitudes and latitudes of my triangulation points, and to do that I
first had to calculate all the triangles after adjusting the angles.

\par\clearpage
\noindent\null\hfill{\small\textbf{HEIGHT MEASUREMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 441}\par\medskip
\par\noindent\hspace*{\parindent}The whole system of this year's measurements comprises 29 lines. Two of these, however,
already belong to the work of 1822 and 1823 as far as the measurements of the reciprocal
zenith distances are concerned (namely Falkenberg-Wilsede and Wilsede-Hamburg).
On two lines the zenith distance was measured in one direction \textls[120]{only} (there was no
measurement at all from Bremen to Bottel or from Brüttendorf to Zeven). On two others
it was also measured in one direction only in the sense that, for lack of time, the
theodolite alone was used for the measurement from the other end (namely from Bottel
to Steinberg and from Wilsede to Bullerberg\textsuperscript{*}\,). Finally, on the Litberg-Hamburg
line\textsuperscript{**} the target in Hamburg was the ball, whose height above the windows of
the chamber I do not yet know exactly. This leaves 22 lines on which the reciprocal
zenith distances were fully measured, i.e. with the 12-inch circle and with at least
20 repetitions, and on which heliotrope light was the target \textls[120]{without exception}.
The sum of the 22 curvatures (amplitudes) is \(6^\circ15'49^{\prime\prime}844\) (the largest,
from Wilsede to Steinberg, is \(26'4^{\prime\prime}{,}883\)), while the sum of the 22 refractions
is \(55'32^{\prime\prime}{,}329\). Thus the mean ratio is as 1 to
\[0{,}14778.\]
\par\noindent\hspace*{\parindent}The mean of the 22 individual quotients is \(0{,}14499\). I prefer the former result
because the quotient fluctuates much more for \textls[120]{small} arcs than for larger ones.
I have already noted elsewhere that by refraction I mean the difference between the
directions at the two endpoints. Most writers, on the other hand, call half that
difference refraction, namely the angles that the tangents to the light ray's path
at the two endpoints make with the chord. Under that definition, then, this year's
measurements give \(0{,}07389\). All my measurements from 1821---1823 that were usable for
this purpose had given, for 34 lines, a sum of the curvatures of \(10^\circ8'14^{\prime\prime}{,}249\),
a sum of the refractions \(=1^\circ17'43^{\prime\prime}{,}670\), and thus a ratio as 1 to \(0{,}12779\).
The longest line among them is Lichtenberg-Falkenberg, whose curvature is
\(46'7^{\prime\prime}{,}250\). One would be quite mistaken in supposing that the larger
quotient of 1824 was peculiar to the flatter districts. In fact the measurements
of 1823, which belong to equally flat districts, give an even smaller result than
all those of
\par\medskip\noindent\hspace*{0.03\linewidth}{\footnotesize IX.}\hfill\makebox[0.18\linewidth][l]{56}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 442}\hfill{\small\textbf{CORRESPONDENCE.}}\hfill\null\par\medskip
\noindent 1821---1823. I have, however, no doubt at all about the source of the difference.
In the years 1821---1823 I measured almost all the zenith distances in the morning,
at noon, or soon after noon, since I considered those measurements a secondary matter.
As a rule I devoted to them only the hours when visibility was insufficient for the
theodolite measurements. On \textls[120]{sunny days} in flat country these are invariably
the hours just mentioned, and on sunny days the refraction is then invariably smaller
than somewhat later in the afternoon, when the images become steadier and sharper.
In 1824, however, the great majority of my lines ran so close above intervening
obstacles that in the morning no light at all could get through on very many of
them. With few exceptions I therefore gave up morning measurements of the principal
directions altogether. The zenith distances in 1824 were therefore \textls[120]{all}
measured in the afternoon in already more favourable air, though never shortly before
sunset, when in all my experience the refraction becomes considerably greater still.
They were mostly measured in the afternoon from 3 to 4 o'clock\textsuperscript{*}), and I
tried, as far as practicable, to measure the reciprocal zenith distances on each
line under approximately the same atmospheric conditions.
\par\noindent\hspace*{\parindent}If you would like to have all my \(22+34=56\) results individually, they are gladly
at your disposal. For the excluded lines marked \textsuperscript{* **} above, the values are
\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrr}
& Curvatures & Refractions & Quotient\\
{}[Wilsede-Bullerberg]\textsuperscript{*} &\(18'56^{\prime\prime}{,}002\)&\(2'42^{\prime\prime}{,}975\)&\(0{,}14346\)\\
{}[Litberg-Hamburg]\textsuperscript{**} &\(16\phantom{' }14{,}047\)&\(2\phantom{' }49{,}295\)&\(0{,}17380\)\\\cline{2-4}
\multicolumn{1}{r}{Total}&\(35'10^{\prime\prime}{,}049\)&\(5'32^{\prime\prime}{,}270\)&\(0{,}15747\),
\end{tabular}
\end{center}
\noindent taking, for \textsuperscript{**}, the height of the ball in Hamburg above the windows
to be \(=15{,}558\,\mathrm{m}\). You would oblige me by determining these relative heights,
and the height of your barometer in Altona relative to the two points above,
more accurately.\quad\mbox{.\ .\ .\ .\ .\ .}
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\noindent\hspace*{\parindent}*) As long as the days were still longer. Later, gradually somewhat earlier.
In October the air usually had little shimmer left by \(1\frac{1}{2}\) or 2 o'clock.\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{HEIGHT MEASUREMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 443}\par\medskip
\begin{center}
[3].\par\medskip
[The coefficient of refraction from the height measurements in the arc measurement\par
and its extension as far as Jever.]\par\bigskip
\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 27~December 1846.
\end{center}
\par\noindent\hspace*{\parindent}\textsc{Bessel} mentions [in a paper he left behind] my result for terrestrial refraction.
He thinks the reason I find a smaller coefficient than other astronomers is that I
observed only on sunny days, while they observed on both sunny and overcast days
without distinction. This statement is incorrect in several respects. First, the
factual claim does not hold without qualification. That paper was presumably written
before the book on the Prussian arc measurement. In the latter, p.~197, \textsc{Bessel} also
cites other results \textls[120]{between} which mine, as he gives it, falls. Moreover,
\textsc{Bessel} knew only the result of my measurements of 1821 and 1822, as printed in the
Jahrbuch for 1826. The later years give progressively larger coefficients, namely
\begin{center}
\begin{tabular}{r@{\ .\ .\ .\ }l}
1823&\(0{,}14125\)\\
1824&\(0{,}14778\)\\
1825&\(0{,}15826\).
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}The mean result for all 5 years, from a number of sides of triangles whose total
length is 290 geographical miles, is \(0{,}13974\), which is greater than the result of
\textsc{Bessel}'s own observations. I can, however, readily explain that progression.
It is inaccurate to say that refraction is smaller on sunny days than on overcast
ones. The [reason] is instead that on sunny days refraction depends to a high degree
\textls[120]{on the time of day}, incomparably more than on overcast days. Refraction is
smallest at noon and during the morning and afternoon hours nearest noon. It increases
continuously with extraordinary regularity in the later afternoon hours, and towards
sunset it is certainly at least as large as on overcast days and more likely larger.
The time of least refraction is also when the air is least favourable for precise
\par\medskip\noindent\null\hfill\makebox[0.18\linewidth][l]{56\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 444}\hfill{\small\textbf{CORRESPONDENCE.\quad HEIGHT MEASUREMENTS.}}\hfill\null\par\medskip
\noindent observations. Since I regarded height measurements as a secondary matter, in the
first years I devoted to them chiefly the hours least favourable for the more precise
horizontal angle measurements, in particular the morning and midday hours. In the
following years I made less and less use of the morning hours and finally almost
stopped using them, so that I often measured zenith distances fairly late in the
afternoon as well. I attach very little weight to the reason \textsc{Bessel} gives for the
larger results obtained by the French astronomers, namely that \textsc{Borda} circles
give zenith distances that are too small. It could have only a very slight effect.
Moreover, my own measurements were also made with a \textsc{Borda} circle.
\begin{center}\rule{.16\linewidth}{.4pt}\end{center}
\begin{center}\textbf{REMARKS.}\end{center}
\begingroup\small
\par\noindent\hspace*{\parindent}With regard to the first part of the paper from \textsc{Bode}'s Astronomisches Jahrbuch,
the final values of the geographical positions have already been given on pp.~427/428.
The last of the two preceding letters to \textsc{Schumacher} was printed from the original,
and the first from a copy made from the original. Its numerical values could be
checked against the entries in one of \textsc{Gauss}'s handbooks. According to that
handbook, the values given for the Lichtenberg-Deister line in the table on p.~439
are to be replaced, in order, by \(1566{,}9\), \(222{,}3\), and \(0{,}1419\).
The height observations during the 5 years of the arc measurement yielded (according to
various entries in \textsc{Gauss}'s handbook) the following results for deriving the
coefficient of refraction:
\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{|l|r|r|r|r|}\hline
\multicolumn{1}{|c|}{\shortstack{Year of\\observations}}&\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\Number\\of lines}}&\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\Sum of the\\curvatures}}&\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\Sum of the\\refractions}}&\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\Coefficient of\\refraction}}\\\hline
1821 and 1822 (as far as Wulfsode-Wilsede)&28&\(33203^{\prime\prime}{,}272\)&\(4309^{\prime\prime}{,}986\)&\(0{,}12981\)\\
1823 (as far as Wilsede-Nindorf)&4&\(1778{,}089\)&\(178{,}572\)&\(0{,}12643\)\\
\phantom{1823 }(as far as Hamburg)&5&\(6105{,}219\)&\(862{,}415\)&\(0{,}14126\)\\
1824 (as far as Brillit-Garlste)&22&\(22549{,}844\)&\(3332{,}329\)&\(0{,}14778\)\\
1825 (as far as Varel-Jever)&8&\(7763{,}012\)&\(1228{,}541\)&\(0{,}15826\)\\\hline
\multicolumn{1}{|r|}{Total}&67&\(71399{,}436\)&\(9911{,}843\)&\(0{,}13882\)
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}\textsc{Gauss} appears to have excluded the results of the first 4 lines of 1823 when
forming the mean on p.~443. In that case the coefficient of refraction is \(0{,}13980\).
\par\noindent\hfill\textsc{Krüger}.\par
\endgroup
\begin{center}\rule{.2\linewidth}{.4pt}\end{center}

\par\clearpage
\noindent\null\hfill{\small\textbf{POSTHUMOUS PAPERS.\quad HEIGHT MEASUREMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 445}\par
\vspace*{2.4cm}
\begin{center}{\Large\textbf{\textls[140]{POSTHUMOUS PAPERS.}}}\par\vspace{1.3cm}
Terrestrial refraction.\par\medskip
[1.]
\end{center}
\par\noindent\hspace*{\parindent}It is assumed that the path of the light ray stays in a single plane and that
the directions of gravity at the various points of that path meet at a single
point \(C\). It is also assumed that the changes in direction along the path
are proportional to the changes in the angle at \(C\).
\par\noindent\hspace*{\parindent}Let \(P\) and \(P'\) be two [successive] points on the light ray's curve,
\(90^\circ+u\) the angle between \(PP'\) and \(PC\), and \(PC=r\). Let \(A\) be the
initial point of that line and \(B\) the endpoint. Let \(\theta\) be the angle
between \(CP\) and \(CA\), and \(n\mathrm{d}\theta\) the change in direction.
Finally, let \(a\) and \(b\) be the values of \(r\) at \(A\) and \(B\), and
\(\alpha\) and \(\beta\) the values of \(u\) at those points, i.e. \(\alpha\) the
elevation at which \(B\) appears from \(A\), and \(\beta\) the depression at
which \(A\) appears from \(B\).
\par\noindent\hspace*{\parindent}We have
\[u=\alpha+(1-n)\theta\]
\[\mathrm{d}r=r\mathrm{d}\theta.\operatorname{tang}u=r\mathrm{d}\theta.\operatorname{tang}(\alpha+(1-n)\theta)\]
\noindent [or]
\[\log r=-\tfrac{1}{1-n}\log\cos(\alpha+(1-n)\theta)+\mathrm{const.}\]
\[\tfrac{\mathrm{const.}}{r^{1-n}}=\cos(\alpha+(1-n)\theta).\]
\par\noindent\hspace*{\parindent}Consequently [since at \(r=a,\quad\theta=0\)]
\[\tfrac{a^{1-n}\cos\alpha}{r^{1-n}}=\cos(\alpha+(1-n)\theta).\]

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 446}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\begingroup
\setlength{\abovedisplayskip}{4pt}\setlength{\belowdisplayskip}{4pt}
\setlength{\abovedisplayshortskip}{2pt}\setlength{\belowdisplayshortskip}{2pt}
\par\noindent\hspace*{\parindent}If, then, at \(B\)
\[\theta=t\quad[\text{and }r=b],\]
\noindent then
\[\beta=\alpha+(1-n)t\]
\noindent [and]
\[\tfrac{a^{1-n}\cos\alpha}{b^{1-n}}=\cos\beta,\]
\noindent [so that]
\[\tfrac{\cos\alpha-\cos\beta}{\cos\alpha+\cos\beta}=\operatorname{tang}\tfrac12(\beta-\alpha)\operatorname{tang}\tfrac12(\beta+\alpha)=\tfrac{b^{1-n}-a^{1-n}}{b^{1-n}+a^{1-n}}.\]
\par\noindent\hspace*{\parindent}Set
\[\begin{aligned}\tfrac12(b+a)&=R+k\\b-a&=h,\end{aligned}\]
\noindent so
\[\begin{aligned}b&=R+k+\tfrac12h\\a&=R+k-\tfrac12h;\end{aligned}\]
\noindent [then:]
\[\operatorname{tang}\tfrac12(\beta-\alpha)\operatorname{tang}\tfrac12(\beta+\alpha)=\frac{\left(1+\tfrac{h}{2(R+k)}\right)^{1-n}-\left(1-\tfrac{h}{2(R+k)}\right)^{1-n}}{\left(1+\tfrac{h}{2(R+k)}\right)^{1-n}+\left(1-\tfrac{h}{2(R+k)}\right)^{1-n}},\]
\noindent or, to sufficient accuracy,
\[=\tfrac{(1-n)h}{2(R+k)}.\]
\par\noindent\hspace*{\parindent}Putting \(AB=\Delta\) for the length of the arc projected onto sea level gives
\[\Delta=Rt.\]
\par\noindent\hspace*{\parindent}Furthermore,
\[\text{I.}\hspace{3cm}\beta-\alpha=(1-n)t;\]
\noindent hence
\[\begin{aligned}
(1-n)h&=2(R+k)\operatorname{tang}\tfrac12(\beta-\alpha)\operatorname{tang}\tfrac12(\beta+\alpha)\\
&=\tfrac{\operatorname{tang}\frac12(\beta-\alpha)}{\frac12(\beta-\alpha)}.(R+k)(\beta-\alpha)\operatorname{tang}\tfrac12(\beta+\alpha),\\
h&=\tfrac{\operatorname{tang}\frac12(\beta-\alpha)}{\frac12(\beta-\alpha)}.\tfrac{R+k}{R}.\Delta.\operatorname{tang}\tfrac12(\beta+\alpha),
\end{aligned}\]
\noindent which may also be written
\[\text{II.}\hspace{3cm}h=\tfrac{R+k}{R}.\Delta.\operatorname{tang}\tfrac12(\beta+\alpha)\]
\par\noindent\hspace*{\parindent}When \(\alpha\) and \(\beta\) are both known, \(n\) follows from I and \(h\) from II.
\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{HEIGHT MEASUREMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 447}\par\medskip
\begingroup
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\begin{center}
[2.]\par\medskip
\begin{tabular}{l@{\ }l}
Depression of the horizon\ .\ .\ .\ .\ .\ .\ .&\(\delta\)\\
Radius of the Earth\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .&\(R\)\\
Height of the eye\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .&\(h\)\\
Amplitude of the terrestrial arc\ .\ .\ .\ .\ .\ .&\(v\)\\
Total refraction\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .&\(\varepsilon v\).
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}[If we set]
\[R+h=r\]
\noindent [then:]
\[r^{1-\varepsilon}\cos(1-\varepsilon)v=R^{1-\varepsilon}.\]
\par\noindent\hspace*{\parindent}Hence [since \(\delta=(1-\varepsilon)v\), we have:]
\[\left(\tfrac{R+h}{R}\right)^{1-\varepsilon}.\cos\delta=1\]
\noindent [or]
\[\begin{aligned}
2\sin\tfrac12\delta^2&=1-\left(\tfrac{R}{R+h}\right)^{1-\varepsilon}\\
&=\tfrac{h}{R}(1-\varepsilon)-\tfrac{hh}{RR}\tfrac{(1-\varepsilon)(2-\varepsilon)}{2}\ .\ .\ .\ .
\end{aligned}\]
\par\noindent\hspace*{\parindent}If the path of the light is taken to be a circular arc, then
\[\begin{aligned}
\tfrac{R+h}{R}\left[=\tfrac{\sin(v-\delta)}{\sin v-\sin\delta}=\tfrac{\cos\frac12(v-\delta)}{\cos\frac12(v+\delta)}\right]\\
=\frac{\cos\tfrac{\varepsilon}{2-2\varepsilon}.\delta}{\cos\tfrac{2-\varepsilon}{2-2\varepsilon}.\delta}.
\end{aligned}\]
\begin{center}[3.]\end{center}
\par\noindent\hspace*{\parindent}\(A,\ B\)\ .\ .\ .\ .\ Heights of two points where the reciprocal depressions
\(a,\ b\) are observed.
\par\noindent\hspace*{\parindent}\(R\)\ .\ .\ .\ .\ Radius of curvature [of the Earth's sphere]; \(r\)\ .\ .\ .\ .\ Distance.
\begin{center}\(\mu\)\ .\ .\ .\ .\ Coefficient of refraction.\end{center}
\par\noindent\hspace*{\parindent}[Let \(v\) be the central angle corresponding to the distance \(r\), and \(\gamma\)
the central angle corresponding to the light ray. Then we have
\endgroup

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 448}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\begingroup
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\[
v-\gamma=a+b,
\]
\noindent or, setting \(\gamma=\mu v\),
\[
v(1-\mu)=a+b.
\]
\par\noindent\hspace*{\parindent}Since
\[
Rv=r
\]
\noindent holds, it follows that:]
\[
(1-\mu)r=R(a+b).
\]
\par\noindent\hspace*{\parindent}[Moreover, to a close approximation,
\[
\begin{aligned}
A-B&=(2R+A+B)\operatorname{tang}\tfrac12(a-b)\mathbin{.}\operatorname{tang}\tfrac12v,\\
\tfrac{A-B}{2R}&=\tfrac12(a-b)\mathbin{.}\tfrac12\tfrac rR
\end{aligned}
\]
\noindent or]
\[
(a-b)r=2(A-B).
\]
\par\noindent\hspace*{\parindent}Thus if \(b=0\) and \(B=0\), [it follows that]
\[
\begin{aligned}
(1-\mu)r&=Ra\\
ar&=2A;\\
A&=\tfrac{aaR}{2(1-\mu)},\\
(1-\mu)rr&=2AR.
\end{aligned}
\]
\[
\begin{array}{@{}r@{\ }l@{\quad}l@{\quad}r@{\ }l@{\ }l@{}}
\text{[For }\mu=] & 0{,}12 & \text{[we have]} & r= & 3804\,\surd A & \text{[metres]}\\
 &0{,}13&&&3826\,\surd A&\\
 &0{,}14&&&3848\,\surd A&\\
 &0{,}15&&&3870\,\surd A&\\
 &0{,}16&&&3893\,\surd A.&
\end{array}
\]
\par\medskip
\begin{center}
[4.]\par\smallskip
[Formula for calculating heights.]
\end{center}
\par\noindent\hspace*{\parindent}To calculate the heights as accurately as possible, the following formula must be used:
\[
h'-h=\tfrac12(a'-a)\,{}^3\!\surd(\sec a\sec a')\mathbin{.}\{r+\tfrac12(h+h')c\}.
\]
\par\noindent\hspace*{\parindent}Here \(a\) and \(a'\) denote the angles of elevation; \(h\) and \(h'\) the heights above
sea level; \(r\) the distance reduced to sea level; \(c\) the curvature.
\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{HEIGHT MEASUREMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 449}\par\medskip
\begin{center}
[5.]\par\smallskip
[Adjustment of the heights of the principal triangulation points.]
\end{center}
\par\noindent\hspace*{\parindent}[The height measurements were carried out between 1821 and 1825 in the course of the
angle measurements for the arc measurement, using a \textsc{Borda} circle.
They give the height differences between the endpoints of 71 triangle sides
(no height measurements were made along the sides Bremen-Bottel and Hamburg-Lüneburg or at or towards the triangulation point
Inselsberg), from which adjustment is to yield
the height differences between 32 triangulation points.
\par\noindent\hspace*{\parindent}For this purpose the following approximate values are initially assumed
for the heights of the triangulation points.]
\par\medskip
{\centering
\setlength{\tabcolsep}{.85em}
\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{|r|l|r||r|l|r|}
\noalign{\hrule height .8pt}
\multicolumn{1}{|c|}{\small No.}&\multicolumn{1}{c|}{\small Station}&
\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Assumed\\\small height\\[3pt]\small (metres)}}&
\multicolumn{1}{c|}{\small No.}&\multicolumn{1}{c|}{\small Station}&
\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\\small Assumed\\\small height\\[3pt]\small (metres)}}\\[2pt]
\hline
1 & Langwarden & 24,726 & 17 & Lüneburg & 76,832\\
2 & Jever & 33,419 & 18 & Nindorf & 116,707\\
3 & Varel & 38,776 & 19 & Timpenberg & 117,140\\
4 & Bremerlehe & 25,756 & 20 & Wulfsode & 104,510\\
5 & Garlste & 50,590 & 21 & Hauselberg & 120,443\\
6 & Brillit & 44,584 & 22 & Breithorn & 120,499\\
7 & Bremen & 82,882 & 23 & Falkenberg & 150,805\\
8 & Zeven & 44,820 & 24 & Scharnhorst & 93,957\\
9 & Steinberg & 72,336 & 25 & Garssen & 77,079\\
10 & Brüttendorf & 49,631 & 26 & Deister & 307,912\\
11 & Litberg & 65,536 & 27 & Lichtenberg & 244,879\\
12 & Wilsede & 170,876 & 28 & Brocken & 1150,368\\
13 & Bottel & 52,441 & 29 & Hils & 429,082\\
14 & Bullerberg & 53,310 & 30 & Hohehagen & 504,260\\
15 & Hamburg & 129,370 & 31 & Meridianzeichen & 221,112\\
16 & Elmhorst & 89,990 & 32 & Göttingen & 155,836\\[4pt]
\end{tabular}\par}
\par\smallskip\noindent\hspace*{.03\linewidth}{\footnotesize IX.}\hfill{\footnotesize 57}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 450}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}[Corrections must now be added to the assumed values for the heights.
They are denoted by \((i)\), where \(i\) is the number of the triangulation point.
Using the height corrections along a chain of lines
running from Langwarden to Göttingen, these corrections can be expressed in terms of new corrections
\(a,\ b,\ c\ .\ .\ .\). For example, the correction for triangulation point
\(20=(20)=(12)+t=(8)+l+t=(6)+g+l+t\)
\par\noindent\hfill \(=(4)+e+g+l+t=(1)+c+e+g+l+t.\)]
\par\medskip
{\centering
\setlength{\tabcolsep}{.57em}
\begin{tabular}{|r|l||r|l||r|l||r|l|}
\noalign{\hrule height .8pt}
\multicolumn{1}{|c|}{\shortstack{\small Triangle\\\small point}}&
\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Corr. to\\\small assumed\\\small height}}&
\multicolumn{1}{c|}{\shortstack{\small Triangle\\\small point}}&
\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Corr. to\\\small assumed\\\small height}}&
\multicolumn{1}{c|}{\shortstack{\small Triangle\\\small point}}&
\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Corr. to\\\small assumed\\\small height}}&
\multicolumn{1}{c|}{\shortstack{\small Triangle\\\small point}}&
\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\\small Corr. to\\\small assumed\\\small height}}\\[3pt]
\hline
1 & \((1)\) & 9 & \((8)+h\) & 17 & \((12)+q\) & 25 & \((23)+y\)\\
2 & \((1)+a\) & 10 & \((8)+i\) & 18 & \((12)+r\) & 26 & \((23)+z\)\\
3 & \((1)+b\) & 11 & \((8)+k\) & 19 & \((12)+s\) & 27 & \((23)+\alpha\)\\
4 & \((1)+c\) & 12 & \((8)+l\) & 20 & \((12)+t\) & 28 & \((27)+\beta\)\\
5 & \((4)+d\) & 13 & \((12)+m\) & 21 & \((12)+u\) & 29 & \((27)+\gamma\)\\
6 & \((4)+e\) & 14 & \((12)+n\) & 22 & \((12)+v\) & 30 & \((29)+\delta\)\\
7 & \((6)+f\) & 15 & \((12)+o\) & 23 & \((12)+w\) & 31 & \((29)+\varepsilon\)\\
8 & \((6)+g\) & 16 & \((12)+p\) & 24 & \((23)+x\) & 32 & \((31)+\zeta\)\\
\end{tabular}\par}

\par\medskip
\par\noindent\hspace*{\parindent}[The following values for the height differences between the endpoints
of the triangle sides were derived from the height measurements themselves.]

\par\medskip
{\centering
\setlength{\tabcolsep}{.24em}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{|c|r||c|r||c|r||c|r|}
\noalign{\hrule height .8pt}
\multicolumn{1}{|c|}{\shortstack{\small Triangle\\\small side}}&\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Observed\\\small height diff.\\[2pt]\small (metres)}}&
\multicolumn{1}{c|}{\shortstack{\small Triangle\\\small side}}&\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Observed\\\small height diff.\\[2pt]\small (metres)}}&
\multicolumn{1}{c|}{\shortstack{\small Triangle\\\small side}}&\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Observed\\\small height diff.\\[2pt]\small (metres)}}&
\multicolumn{1}{c|}{\shortstack{\small Triangle\\\small side}}&\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\\small Observed\\\small height diff.\\[2pt]\small (metres)}}\\[2pt]
\hline
\(1\ .\ 2\) & \(+7{,}165\) & \(7\ .\ 8\) & \(-40{,}175\) & \(10\ .\ 14\) & \(+2{,}764\) & \(12\ .\ 21\) & \(-49{,}371\)\\
\(1\ .\ 3\) & \(+15{,}460\) & \(7\ .\ 9\) & \(-9{,}680\) & \(11\ .\ 12\) & \(+105{,}997\) & \(12\ .\ 22\) & \(-50{,}216\)\\
\(1\ .\ 4\) & \(+1{,}147\) & \(7\ .\ 10\) & \(-32{,}720\) & \(11\ .\ 15\) & \(+64{,}170\) & \(12\ .\ 23\) & \(-20{,}216\)\\
\(2\ .\ 3\) & \(+3{,}829\) & \(8\ .\ 9\) & \(+28{,}309\) & \(11\ .\ 16\) & \(+23{,}830\) & \(13\ .\ 14\) & \(+0{,}767\)\\
\(3\ .\ 4\) & \(-13{,}764\) & \(8\ .\ 10\) & \(+3{,}012\) & \(12\ .\ 13\) & \(-117{,}063\) & \(14\ .\ 16\) & \(+35{,}994\)\\
\(3\ .\ 5\) & \(+12{,}441\) & \(8\ .\ 11\) & \(+19{,}950\) & \(12\ .\ 14\) & \(-117{,}233\) & \(15\ .\ 18\) & \(-13{,}614\)\\
\(4\ .\ 5\) & \(+26{,}921\) & \(8\ .\ 12\) & \(+126{,}432\) & \(12\ .\ 15\) & \(-41{,}959\) & \(15\ .\ 19\) & \(-11{,}395\)\\
\(4\ .\ 6\) & \(+16{,}112\) & \(9\ .\ 12\) & \(+102{,}028\) & \(12\ .\ 16\) & \(-80{,}116\) & \(16\ .\ 23\) & \(+60{,}280\)\\
\(5\ .\ 6\) & \(-4{,}760\) & \(9\ .\ 13\) & \(-21{,}725\) & \(12\ .\ 17\) & \(-93{,}862\) & \(17\ .\ 18\) & \(+40{,}056\)\\
\(5\ .\ 7\) & \(+33{,}760\) & \(10\ .\ 11\) & \(+17{,}039\) & \(12\ .\ 18\) & \(-54{,}149\) & \(18\ .\ 19\) & \(-0{,}320\)\\
\(6\ .\ 7\) & \(+36{,}112\) & \(10\ .\ 12\) & \(+119{,}407\) & \(12\ .\ 19\) & \(-54{,}110\) & \(19\ .\ 20\) & \(-12{,}925\)\\
\(6\ .\ 8\) & \(+0{,}953\) & \(10\ .\ 13\) & \(+3{,}163\) & \(12\ .\ 20\) & \(-66{,}611\) & \(20\ .\ 21\) & \(+16{,}157\)\\
\end{tabular}\end{adjustbox}\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{HEIGHT MEASUREMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 451}\par\medskip

\par\medskip
{\centering
\setlength{\tabcolsep}{.24em}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{|c|r||c|r||c|r||c|r|}
\noalign{\hrule height .8pt}
\multicolumn{1}{|c|}{\shortstack{\small Triangle\\\small side}}&\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Observed\\\small height diff.\\[2pt]\small (metres)}}&
\multicolumn{1}{c|}{\shortstack{\small Triangle\\\small side}}&\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Observed\\\small height diff.\\[2pt]\small (metres)}}&
\multicolumn{1}{c|}{\shortstack{\small Triangle\\\small side}}&\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Observed\\\small height diff.\\[2pt]\small (metres)}}&
\multicolumn{1}{c|}{\shortstack{\small Triangle\\\small side}}&\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\\small Observed\\\small height diff.\\[2pt]\small (metres)}}\\[2pt]
\hline
\(20\ .\ 23\) & \(+45{,}529\) & \(23\ .\ 25\) & \(-73{,}042\) & \(26\ .\ 27\) & \(-64{,}712\) & \(29\ .\ 30\) & \(+76{,}108\)\\
\(21\ .\ 22\) & \(-0{,}489\) & \(23\ .\ 26\) & \(+156{,}588\) & \(26\ .\ 29\) & \(+120{,}811\) & \(29\ .\ 31\) & \(-206{,}580\)\\
\(21\ .\ 23\) & \(+32{,}189\) & \(23\ .\ 27\) & \(+94{,}387\) & \(27\ .\ 28\) & \(+904{,}843\) & \(30\ .\ 31\) & \(-283{,}596\)\\
\(22\ .\ 23\) & \(+28{,}984\) & \(24\ .\ 25\) & \(-17{,}355\) & \(27\ .\ 29\) & \(+185{,}210\) & \(30\ .\ 32\) & \(-349{,}366\)\\
\(22\ .\ 24\) & \(-25{,}602\) & \(25\ .\ 26\) & \(+229{,}312\) & \(28\ .\ 29\) & \(-719{,}612\) & \(31\ .\ 32\) & \(-64{,}334\)\\
\(23\ .\ 24\) & \(-58{,}265\) & \(25\ .\ 27\) & \(+169{,}527\) & \(28\ .\ 30\) & \(-648{,}427\) &  & \\
\end{tabular}\end{adjustbox}\par}
\par\medskip
\par\noindent\hspace*{\parindent}[The error equations can now be obtained using these 3 tables.
For example, the height observation along side \(1\ .\ 2\), with \(v_{1.2}\)
denoting the observational error, gives
\[
\begin{aligned}
+7{,}165+v_{1.2}&=+33{,}419+(2)-24{,}726-(1)\\
v_{1.2}&=+1{,}528+a,
\end{aligned}
\]
\noindent and along side \(11\ .\ 15\):
\[
\begin{aligned}
+64{,}170+v_{11.15}&=+63{,}834+(12)+o-(8)-k\\
v_{11.15}&=-0{,}336-k+l+o.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}The error equations are:]
\[
\begin{aligned}
\makebox[0pt][r]{[}v_{1.2}&=+1{,}528+a &\qquad \makebox[0pt][r]{[}v_{7.8}&=+2{,}113-f+g\\
v_{1.3}&=-1{,}410+b &\qquad v_{7.9}&=-0{,}866-f+g+h\\
v_{1.4}&=-0{,}117+c &\qquad v_{7.10}&=-0{,}531-f+g+i\\
v_{2.3}&=+1{,}528-a+b &\qquad v_{8.9}&=-0{,}793+h\\
v_{3.4}&=+0{,}744-b+c &\qquad v_{8.10}&=+1{,}799+i\\
v_{3.5}&=-0{,}627-b+c+d &\qquad v_{8.11}&=+0{,}766+k\\
v_{4.5}&=-2{,}087+d &\qquad v_{8.12}&=-0{,}376+l\\
v_{4.6}&=+2{,}716+e &\qquad v_{9.12}&=-3{,}488-h+l\\
v_{5.6}&=-1{,}246-d+e &\qquad v_{9.13}&=+1{,}830-h+l+m\\
v_{5.7}&=-1{,}468-d+e+f &\qquad v_{10.11}&=-1{,}134-i+k\\
v_{6.7}&=+2{,}186+f &\qquad v_{10.12}&=+1{,}838-i+l\\
v_{6.8}&=]-0{,}717+g &\qquad v_{10.13}&=]-0{,}353-i+l+m\\
\end{aligned}
\]
\par\smallskip\noindent\hfill{\footnotesize 57\textsuperscript{*}}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 452}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\[
\begin{aligned}
\makebox[0pt][r]{[}v_{10.14}&=+0{,}915-i+l+n &\qquad \makebox[0pt][r]{[}v_{20.23}&=+0{,}766-t+w\\
v_{11.12}&=-0{,}657-k+l &\qquad v_{21.22}&=+0{,}545-u+v\\
v_{11.15}&=-0{,}336-k+l+o &\qquad v_{21.23}&=-1{,}827-u+w\\
v_{11.16}&=+0{,}624-k+l+p &\qquad v_{22.23}&=+1{,}322-v+w\\
v_{12.13}&=-1{,}372+m &\qquad v_{22.24}&=-0{,}940-v+w+x\\
v_{12.14}&=-0{,}333+n &\qquad v_{23.24}&=+1{,}417+x\\
v_{12.15}&=+0{,}453+o &\qquad v_{23.25}&=-0{,}684+y\\
v_{12.16}&=-0{,}770+p &\qquad v_{23.26}&=+0{,}519+z\\
v_{12.17}&=-0{,}182+q &\qquad v_{23.27}&=-0{,}313+\alpha\\
v_{12.18}&=-0{,}020+r &\qquad v_{24.25}&=+0{,}477-x+y\\
v_{12.19}&=+0{,}374+s &\qquad v_{25.26}&=+1{,}521-y+z\\
v_{12.20}&=+0{,}245+t &\qquad v_{25.27}&=-1{,}727-y+\alpha\\
v_{12.21}&=-1{,}062+u &\qquad v_{26.27}&=+1{,}679-z+\alpha\\
v_{12.22}&=-0{,}161+v &\qquad v_{26.29}&=+0{,}359-z+\alpha+\gamma\\
v_{12.23}&=+0{,}145+w &\qquad v_{27.28}&=+0{,}646+\beta\\
v_{13.14}&=+0{,}102-m+n &\qquad v_{27.29}&=-1{,}007+\gamma\\
v_{14.16}&=+0{,}686-n+p &\qquad v_{28.29}&=-1{,}674-\beta+\gamma\\
v_{15.18}&=+0{,}951-o+r &\qquad v_{28.30}&=+2{,}319-\beta+\gamma+\delta\\
v_{15\;19}&=-0{,}835-o+s &\qquad v_{29.30}&=-0{,}930+\delta\\
v_{16.23}&=+0{,}535-p+w &\qquad v_{29.31}&=-1{,}390+\varepsilon\\
v_{17.18}&=-0{,}181-q+r &\qquad v_{30.31}&=+0{,}448-\delta+\varepsilon\\
v_{18.19}&=+0{,}753-r+s &\qquad v_{30.32}&=+0{,}942-\delta+\varepsilon+\zeta\\
v_{19.20}&=+0{,}295-s+t &\qquad v_{31.32}&=]-0{,}942+\zeta.\\
v_{20.21}&=]-0{,}224-t+u &\qquad &\\
\end{aligned}
\]
\par\medskip
\par\noindent\hspace*{\parindent}[This gives, if the weights of the error equations are all
taken to be 1, the following normal equations, in which
the constants are expressed in units of the third decimal place.]

\par\clearpage
\noindent\null\hfill{\small\textbf{HEIGHT MEASUREMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 453}\par\medskip
{\setlength{\tabcolsep}{0pt}
\GaussNewcommand{\arraystretch}{1.25}
\GaussNewcommand{\GaussIXNormalTerm}[1]{\makebox[1.95em][r]{\(#1\)}}
\par\noindent
\begin{tabular}{@{}r*{14}{r}@{}}
\([0=\) & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+2a} & \GaussIXNormalTerm{-b} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+1} & \GaussIXNormalTerm{-a} & \GaussIXNormalTerm{+4b} & \GaussIXNormalTerm{-2c} & \GaussIXNormalTerm{-d} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-2b} & \GaussIXNormalTerm{+3c} & \GaussIXNormalTerm{+d} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-b} & \GaussIXNormalTerm{+c} & \GaussIXNormalTerm{+4d} & \GaussIXNormalTerm{-2e} & \GaussIXNormalTerm{-f} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+2} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-2d} & \GaussIXNormalTerm{+3e} & \GaussIXNormalTerm{+f} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+2} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-d} & \GaussIXNormalTerm{+e} & \GaussIXNormalTerm{+5f} & \GaussIXNormalTerm{-3g} & \GaussIXNormalTerm{-h} & \GaussIXNormalTerm{-i} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-3f} & \GaussIXNormalTerm{+4g} & \GaussIXNormalTerm{+h} & \GaussIXNormalTerm{+i} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-f} & \GaussIXNormalTerm{+g} & \GaussIXNormalTerm{+4h} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-2l} & \GaussIXNormalTerm{-m} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+2} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-f} & \GaussIXNormalTerm{+g} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+6i} & \GaussIXNormalTerm{-k} & \GaussIXNormalTerm{-3l} & \GaussIXNormalTerm{-m} & \GaussIXNormalTerm{-n}\\
\end{tabular}\par\smallskip
\par\noindent
\begin{tabular}{@{}r*{16}{r}@{}}
\(0=\) & \GaussIXNormalTerm{+1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-i} & \GaussIXNormalTerm{+5k} & \GaussIXNormalTerm{-3l} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-o} & \GaussIXNormalTerm{-p} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-3} & \GaussIXNormalTerm{-2h} & \GaussIXNormalTerm{-3i} & \GaussIXNormalTerm{-3k} & \GaussIXNormalTerm{+9l} & \GaussIXNormalTerm{+2m} & \GaussIXNormalTerm{+n} & \GaussIXNormalTerm{+o} & \GaussIXNormalTerm{+p} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+3} & \GaussIXNormalTerm{-h} & \GaussIXNormalTerm{-i} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+2l} & \GaussIXNormalTerm{+4m} & \GaussIXNormalTerm{-n} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-2} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-i} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+l} & \GaussIXNormalTerm{-m} & \GaussIXNormalTerm{+4n} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-p} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-k} & \GaussIXNormalTerm{+l} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+4o} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-r} & \GaussIXNormalTerm{-s} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+5} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-k} & \GaussIXNormalTerm{+l} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-n} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+4p} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-w}\\
\(0=\) & \GaussIXNormalTerm{-1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+2q} & \GaussIXNormalTerm{-r} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-3} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-o} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-q} & \GaussIXNormalTerm{+4r} & \GaussIXNormalTerm{-s} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-3} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-o} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-r} & \GaussIXNormalTerm{+4s} & \GaussIXNormalTerm{-t} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-2} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-s} & \GaussIXNormalTerm{+4t} & \GaussIXNormalTerm{-u} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-w}\\
\(0=\) & \GaussIXNormalTerm{-4} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-t} & \GaussIXNormalTerm{+4u} & \GaussIXNormalTerm{-v} & \GaussIXNormalTerm{-w}\\
\end{tabular}\par\smallskip
\par\noindent
\begin{tabular}{@{}r*{13}{r}@{}}
\(0=\) & \GaussIXNormalTerm{+2} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-u} & \GaussIXNormalTerm{+4v} & \GaussIXNormalTerm{-2w} & \GaussIXNormalTerm{-x} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+1} & \GaussIXNormalTerm{-p} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-t} & \GaussIXNormalTerm{-u} & \GaussIXNormalTerm{-2v} & \GaussIXNormalTerm{+6w} & \GaussIXNormalTerm{+x} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-v} & \GaussIXNormalTerm{+w} & \GaussIXNormalTerm{+3x} & \GaussIXNormalTerm{-y} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-x} & \GaussIXNormalTerm{+4y} & \GaussIXNormalTerm{-z} & \GaussIXNormalTerm{-\alpha}\\
\end{tabular}\par\smallskip
\par\noindent
\begin{tabular}{@{}r*{9}{r}@{}}
\(0=\) & \GaussIXNormalTerm{+2} & \GaussIXNormalTerm{-y} & \GaussIXNormalTerm{+4z} & \GaussIXNormalTerm{-2\alpha} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-\gamma} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-2} & \GaussIXNormalTerm{-y} & \GaussIXNormalTerm{-2z} & \GaussIXNormalTerm{+4\alpha} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+\gamma} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+3\beta} & \GaussIXNormalTerm{-2\gamma} & \GaussIXNormalTerm{-\delta} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-3} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-z} & \GaussIXNormalTerm{+\alpha} & \GaussIXNormalTerm{-2\beta} & \GaussIXNormalTerm{+4\gamma} & \GaussIXNormalTerm{+\delta} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-\beta} & \GaussIXNormalTerm{+\gamma} & \GaussIXNormalTerm{+4\delta} & \GaussIXNormalTerm{-2\varepsilon} & \GaussIXNormalTerm{-\zeta}\\
\(0=\) & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-2\delta} & \GaussIXNormalTerm{+3\varepsilon} & \GaussIXNormalTerm{+\zeta}\\
\(0=\)\makebox[0pt][l]{]} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-\delta} & \GaussIXNormalTerm{+\varepsilon} & \GaussIXNormalTerm{+2\zeta.}\\
\end{tabular}\par
}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 454}\hfill{\small\textbf{POSTHUMOUS PAPERS.\quad HEIGHT MEASUREMENTS.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}The following corrections can still be applied:
\[
\begin{aligned}
f&=-0{,}001 & l&=-0{,}001 & q&=+0{,}001 & t&=+0{,}001\\
i&=-0{,}001 & m&=-0{,}001 & r&=+0{,}001 & u&=+0{,}001\\
k&=-0{,}001 & p&=-0{,}001 & s&=+0{,}001 & [\gamma&=+0{,}001].
\end{aligned}
\]
\par\noindent\hspace*{\parindent}[Accordingly, the following corrections must still be added to the assumed heights of the
triangulation points (Table I), if at the same time
\((1)=0\) is set:
\[
\begin{aligned}
(1)&=\phantom{-}0 & (9)&=\phantom{-}0 & (17)&=\phantom{-}0 & (25)&=-0{,}001\\
(2)&=\phantom{-}0 & (10)&=-0{,}001 & (18)&=\phantom{-}0 & (26)&=-0{,}001\\
(3)&=\phantom{-}0 & (11)&=-0{,}001 & (19)&=\phantom{-}0 & (27)&=-0{,}001\\
(4)&=\phantom{-}0 & (12)&=-0{,}001 & (20)&=\phantom{-}0 & (28)&=-0{,}001\\
(5)&=\phantom{-}0 & (13)&=-0{,}002 & (21)&=\phantom{-}0 & (29)&=\phantom{-}0\\
(6)&=\phantom{-}0 & (14)&=-0{,}001 & (22)&=-0{,}001 & (30)&=\phantom{-}0\\
(7)&=-0{,}001 & (15)&=-0{,}001 & (23)&=-0{,}001 & (31)&=\phantom{-}0\\
(8)&=\phantom{-}0 & (16)&=-0{,}002 & (24)&=-0{,}001 & (32)&=\phantom{-}0\quad.]
\end{aligned}
\]
\par\medskip
\begin{center}\rule{.18\linewidth}{.4pt}\end{center}
\par\bigskip
\begin{center}\small\textbf{REMARKS.}\end{center}
\begingroup
\footnotesize
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\par\noindent\hspace*{\parindent}Note [1] is on a separate leaf.
A scribal error was corrected in its formula II) and in the immediately preceding formula for \(h\).
In place of \(\Delta\), the original has \(t\) in both instances.
\par\noindent\hspace*{\parindent}Notes [2] and [4] are taken from 2 notebooks, and Note [3] from a
calculation notebook for the Hanover arc measurement.
\par\noindent\hspace*{\parindent}The formulas in Art. [2] follow directly from the derivations
in Art. [1]. From the formula at the top of p. 446,
\[
\left(\tfrac ab\right)^{1-n}\mathbin{.}\cos\alpha
=\left(\tfrac{a}{a+h}\right)^{1-n}\mathbin{.}\cos\alpha
=\cos(\alpha+(1-n)t)
\]
\noindent it follows for \(\alpha=0\) that:
\[
\left(\tfrac{a}{a+h}\right)^{1-n}=\cos(1-n)t.
\]
\par\noindent\hspace*{\parindent}Writing \(R\) for \(a\), \(v\) for \(t\) and
\(\varepsilon\) for the coefficient of refraction \(n\), one obtains from this,
since \(v-\varepsilon v=\delta\):
\[
\left(\tfrac{R}{R+h}\right)^{1-\varepsilon}=\cos\delta.
\]
\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{REMARKS.\quad HEIGHT MEASUREMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 455}\par\medskip
\begingroup
\footnotesize
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\par\noindent\hspace*{\parindent}In place of the formula given in Art. [2] for
\(\dfrac{R+h}{R}\), the original had:
\[
\frac{R+h}{R}=
\frac{\cos\dfrac{2-\varepsilon}{2-2\varepsilon}\mathbin{.}\delta}
     {\cos\dfrac{\varepsilon}{2-2\varepsilon}\mathbin{.}\delta}.
\]
\par\noindent\hspace*{\parindent}The formula for \(h'-h\) in Art. [4], which \textsc{Gauss} used to
calculate the height differences between his southern principal triangulation points,
likewise assumes the Earth to be spherical over the length of the light ray
in question. Let \(M\) be its centre and \(R\) its radius,
with \(PM=R+h\) and \(P'M=R+h'\); let \(z\) be the zenith distance of the light ray
from \(P'\) at \(P\) and \(z'\) the zenith distance from \(P\) at \(P'\); let the corresponding
angles of refraction be \(\delta z\) and \(\delta z'\).
\par\noindent\hspace*{\parindent}If one sets
\[
z+\delta z=90^{0}+a\quad\text{and}\quad z'+\delta z'=90^{0}+a',
\]
\noindent then in triangle \(PMP'\):
\[
h'-h=(2R+h+h')\operatorname{tang}\tfrac12(a'-a)\operatorname{tang}\tfrac12(a'+a),
\]
\noindent or, since for small angles \(\operatorname{tang}x=x\,{}^3\!\surd\sec x^2\) approximately,
\[
h'-h=(R+\tfrac12(h+h'))c\mathbin{.}\tfrac12(a'-a)
(\sec\tfrac12(a'-a)\sec\tfrac12(a'+a))^{\frac23},
\]
\noindent where the angle is \(PMP'=c=a'+a\).
\par\noindent\hspace*{\parindent}Because \(Rc=r\), and because for small angles
\[
(\sec\tfrac12(a'-a)\sec\tfrac12(a'+a))^2
=1+\tfrac12(a'a'+aa)=\sec a\sec a'
\]
\noindent also holds, it follows that:
\[
h'-h=\tfrac12(a'-a)(\sec a\sec a')^{\frac13}(r+\tfrac12(h+h')c).
\]
\par\noindent\hspace*{\parindent}\textsc{Gauss} took the refraction angles
\(\delta z\) and \(\delta z'\) to be equal in calculating the height differences.
In most cases, the formula used for this calculation was
\[
h'-h=s\operatorname{tang}\tfrac12(z'-z)
\]
\noindent in which \(s\) denotes the triangle side.
\par\noindent\hspace*{\parindent}The tables in Note [5] on the adjustment of the heights of the
triangulation points were compiled from entries on one page of the notebook entitled:
»Aufsätze, Notizen und Rechnungen, zur Mathematik gehörig«;
the column headings were added. The completion of this
adjustment was announced by \textsc{Gauss} in his letter to \textsc{Olbers} of
2 April 1826 (p. 377). The approximate values used (in the first table)
agree almost exactly with the adjusted values, probably because
an adjustment had already been carried out. Likewise, in the adjustments of the
station observations one frequently finds that \textsc{Gauss}, after completing an
adjustment, set up the error and normal equations once again
(see the station adjustments for Brillit and Wilsede, pp. 265/270).
Several scribal errors have been corrected in the error equations on pp. 451/452.
\par\noindent\hspace*{\parindent}Substituting the values of the corrections into these error equations
gives the mean error of an adjusted height difference
\[
=\surd\frac{100{,}3719}{71-31}=\pm1{,}584\,\text{m}.
\]
\par\noindent\hspace*{\parindent}It should also be mentioned that the angles of elevation were generally obtained from
20 repetitions.
\par\noindent\hspace*{\parindent}The heights reported in the letter to \textsc{Olbers} of 19 February 1825, pp. 373/374,
are preliminary values.\hfill\textsc{Krüger.}\par
\endgroup
\par\medskip
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 456}\hfill{\small\textbf{HEIGHT MEASUREMENTS.}}\hfill\null\par\medskip
\vspace*{.23\textheight}
\begin{center}
[Tables for barometric height measurement.]
\par\bigskip
{\footnotesize
\begin{tabular}{c}
\hline
Astronomisches Jahrbuch für das Jahr 1818.\quad Berlin 1815.\quad pp. 169---172.\\
\hline
\end{tabular}}
\end{center}
\par\noindent\hspace*{\parindent}Measuring heights with a barometer is admittedly no astronomical subject,
yet there will be no reader of the Yearbook to whom it is not also of interest,
and so I believe they will welcome my presenting a small table for this purpose
that I calculated some time ago for my own use. To \textls[120]{me}, it is
more convenient than all the extensive auxiliary tables; it reproduces
\textsc{Laplace}'s expression with complete rigour. On other occasions too, for example in the case of aberration,
nutation and corresponding solar altitudes, the newly devised tables, which in conjunction with
tables of logarithms give the desired result as conveniently as possible, have been well received; I hope
the same will be true of the present tables, which one can easily copy onto
the blank leaf of the table of logarithms one is accustomed to using.
\begin{center}Table I.\end{center}

{\centering
\setlength{\tabcolsep}{.75em}
\begin{tabular}{@{\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt}}
\noalign{\hrule height .8pt}
\rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)} & \rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)} & \rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)} & \rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)}\\
\hline
\rule{0pt}{1.35\baselineskip}\(-10^{0}\) & \(4{,}25337\) & \(-5^{0}\) & \(4{,}25892\) & \(0^{0}\) & \(4{,}26439\) & \(+5^{0}\) & \(4{,}26980\)\\
\(-9\) & \(4{,}25448\) & \(-4\) & \(4{,}26002\) & \(+1\) & \(4{,}26548\) & \(+6\) & \(4{,}27087\)\\
\(-8\) & \(4{,}25560\) & \(-3\) & \(4{,}26111\) & \(+2\) & \(4{,}26658\) & \(+7\) & \(4{,}27195\)\\
\(-7\) & \(4{,}25671\) & \(-2\) & \(4{,}26220\) & \(+3\) & \(4{,}26765\) & \(+8\) & \(4{,}27301\)\\
\(-6\) & \(4{,}25781\) & \(-1\) & \(4{,}26330\) & \(+4\) & \(4{,}26872\) & \(+9\) & \(4{,}27408\)\\
\(-5\) & \(4{,}25892\) & \(0\) & \(4{,}26439\) & \(+5\) & \(4{,}26980\) & \(+10\) & \(4{,}27514\)\\
\end{tabular}\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{HEIGHT MEASUREMENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 457}\par\medskip

{\centering
\setlength{\tabcolsep}{.75em}
\begin{tabular}{@{\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt}}
\noalign{\hrule height .8pt}
\rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)} & \rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)} & \rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)} & \rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)}\\
\hline
\rule{0pt}{1.35\baselineskip}\(+10^{0}\) & \(4{,}27514\) & \(+20^{0}\) & \(4{,}28564\) & \(+30^{0}\) & \(4{,}29588\) & \(+40^{0}\) & \(4{,}30589\)\\
\(11\) & \(4{,}27620\) & \(21\) & \(4{,}28667\) & \(31\) & \(4{,}29689\) & \(41\) & \(4{,}30688\)\\
\(12\) & \(4{,}27726\) & \(22\) & \(4{,}28770\) & \(32\) & \(4{,}29790\) & \(42\) & \(4{,}30787\)\\
\(13\) & \(4{,}27832\) & \(23\) & \(4{,}28874\) & \(33\) & \(4{,}29891\) & \(43\) & \(4{,}30885\)\\
\(14\) & \(4{,}27937\) & \(24\) & \(4{,}28976\) & \(34\) & \(4{,}29991\) & \(44\) & \(4{,}30984\)\\
\(15\) & \(4{,}28042\) & \(25\) & \(4{,}29079\) & \(35\) & \(4{,}30092\) & \(45\) & \(4{,}31082\)\\
\(16\) & \(4{,}28147\) & \(26\) & \(4{,}29181\) & \(36\) & \(4{,}30192\) & \(46\) & \(4{,}31179\)\\
\(17\) & \(4{,}28251\) & \(27\) & \(4{,}29283\) & \(37\) & \(4{,}30291\) & \(47\) & \(4{,}31277\)\\
\(18\) & \(4{,}28356\) & \(28\) & \(4{,}29385\) & \(38\) & \(4{,}30391\) & \(48\) & \(4{,}31374\)\\
\(19\) & \(4{,}28460\) & \(29\) & \(4{,}29487\) & \(39\) & \(4{,}30490\) & \(49\) & \(4{,}31471\)\\
\(20\) & \(4{,}28564\) & \(30\) & \(4{,}29588\) & \(40\) & \(4{,}30589\) & \(50\) & \(4{,}31568\)\\
\end{tabular}\par}
\par\bigskip
\begin{center}
Table II.\par\medskip
Correction to \(A\).\quad Argument: the altitude of the pole.
\end{center}
{\centering
\setlength{\tabcolsep}{.85em}
\begin{tabular}{r|r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r|r}
P. alt. & \makebox[1.7em][c]{\(+\)} & &
P. alt. & \makebox[1.7em][c]{\(+\)} & &
P. alt. & \makebox[1.7em][c]{\(+\)} & \\[4pt]
\(0^{0}\) & \(124\) & \(90^{0}\) & \(15^{0}\) & \(107\) & \(75^{0}\) & \(30^{0}\) & \(62\) & \(60^{0}\)\\
\(1\) & \(123\) & \(89\) & \(16\) & \(105\) & \(74\) & \(31\) & \(58\) & \(59\)\\
\(2\) & \(123\) & \(88\) & \(17\) & \(102\) & \(73\) & \(32\) & \(54\) & \(58\)\\
\(3\) & \(123\) & \(87\) & \(18\) & \(100\) & \(72\) & \(33\) & \(50\) & \(57\)\\
\(4\) & \(122\) & \(86\) & \(19\) & \(.97\) & \(71\) & \(34\) & \(46\) & \(56\)\\
\(5\) & \(122\) & \(85\) & \(20\) & \(95\) & \(70\) & \(35\) & \(42\) & \(55\)\\
\(6\) & \(121\) & \(84\) & \(21\) & \(92\) & \(69\) & \(36\) & \(38\) & \(54\)\\
\(7\) & \(120\) & \(83\) & \(22\) & \(89\) & \(68\) & \(37\) & \(34\) & \(53\)\\
\(8\) & \(119\) & \(82\) & \(23\) & \(86\) & \(67\) & \(38\) & \(30\) & \(52\)\\
\(9\) & \(118\) & \(81\) & \(24\) & \(83\) & \(66\) & \(39\) & \(26\) & \(51\)\\
\(10\) & \(116\) & \(80\) & \(25\) & \(79\) & \(65\) & \(40\) & \(21\) & \(50\)\\
\(11\) & \(115\) & \(79\) & \(26\) & \(76\) & \(64\) & \(41\) & \(17\) & \(49\)\\
\(12\) & \(113\) & \(78\) & \(27\) & \(73\) & \(63\) & \(42\) & \(13\) & \(48\)\\
\(13\) & \(111\) & \(77\) & \(28\) & \(69\) & \(62\) & \(43\) & \(9\) & \(47\)\\
\(14\) & \(109\) & \(76\) & \(29\) & \(65\) & \(61\) & \(44\) & \(4\) & \(46\)\\
\(15\) & \(107\) & \(75\) & \(30\) & \(62\) & \(60\) & \(45\) & \(0\) & \(45\)\\
\rule{0pt}{1.35\baselineskip} & \makebox[1.7em][c]{\(-\)} & P. alt &
& \makebox[1.7em][c]{\(-\)} & P. alt. &
& \makebox[1.7em][c]{\(-\)} & P. alt.\\
\end{tabular}\par}
\par\bigskip\noindent\hspace*{.03\linewidth}{\footnotesize IX.}\hfill{\footnotesize 58}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 458}\hfill{\small\textbf{HEIGHT MEASUREMENTS.}}\hfill\null\par\medskip
\begin{center}
{\large Table III.}\par\medskip
\begingroup\setlength{\tabcolsep}{12pt}\GaussNewcommand{\arraystretch}{1.05}
\begin{tabular}{r|r@{\hspace{12pt}\vrule width .9pt\hspace{12pt}}r|r@{\hspace{12pt}\vrule width .9pt\hspace{12pt}}r|r}
&$+$&&$+$&&$+$\\
1,9&1&2,8&4&3,4&17\\
2,3&1&2,9&5&3,5&22\\
2,4&2&3,0&7&3,6&27\\
2,5&2&3,1&9&3,7&34\\
2,6&3&3,2&11&3,8&43\\
2,7&3&3,3&14&3,9&54\\
2,8&4&3,4&17&&\\
\end{tabular}\endgroup
\par\bigskip\bigskip
{\large Use of the Tables.}
\end{center}
\par\noindent\hspace*{\parindent}$t$, $t'$ temperature of the air; $T$, $T'$ temperature of the mercury (on the Réaumur scale); $b$, $b'$ barometer reading (in \textls[120]{any} unit of measure).

\par\noindent\hspace*{\parindent}Reduce $\log b$ and $\log b'$ by $10T$, $10T'$, respectively (regarded as units in the $5^{\mathrm{th}}$ decimal place), and subtract the logarithms thus corrected from one another; let the difference be $=u$. Add $\log u$ and $A$, after correcting the latter, if deemed necessary, by the second table (which, like the third, gives units in the $5^{\mathrm{th}}$ decimal place); let the sum be $=v$; this quantity receives a further small correction from Table III, of which $v$ itself is the argument. The $v$ thus corrected is the logarithm of the difference in height in metres. If the difference is wanted in toises, add another $9{,}71018$ to the logarithm.
\par\medskip
\noindent\hspace*{.5em}\begin{tabular}{l@{\quad}l@{\quad}l@{\quad}l@{\quad}l}
Example.&$t=15^\circ{,}3,$&$T=14{,}9,$&$b=735{,}581\,\mathrm{mm},$&altitude of the pole $=45^\circ$.\\
&$t'=3{,}2,$&$T'=7{,}8,$&$b'=537{,}203$&
\end{tabular}
\par\noindent\hspace*{1.5cm}\begingroup\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{r@{\ }c@{\ }r@{\quad}c@{\ }r@{\ }l}
$\log b$&$=$&$2{,}86663$&Corr.&$-149$&\\
$\log b'$&$=$&$2{,}73014$&»&$-78$&\\\cline{2-3}\cline{5-5}
&&$0{,}13649$&»&$-71$&\qquad .\\
$u$&$=$&$0{,}13578$&&&\\\cline{2-3}
$\log u$&$=$&$9{,}13284$&&&\\
$A$&$=$&$4{,}28408$&&&\\
Corr.&$=$&$0$&&&\\\cline{2-3}
$v$&$=$&$3{,}41692$&Corr.&$+18$&$.\ .\ .\ .\ 3{,}41710=\log2612{,}8\,\mathrm{m}.$
\end{tabular}\endgroup
\begin{center}\rule{3.5cm}{.4pt}\end{center}

\clearpage\null\vspace*{6.7cm}
\begin{center}{\fontsize{24}{30}\selectfont\textls[160]{HELIOTROPE.}}\end{center}
\par\vspace*{11cm}\noindent\makebox[.86\linewidth][r]{58\textsuperscript{*}}\par
\clearpage\null
\clearpage\vspace*{2.7cm}
\begin{center}
\begin{tabular}{c}\hline
\small\textbf{Göttingische gelehrte Anzeigen.\quad No. 126.\quad 9 August 1821.\quad pp. 1249--1254.}\\\hline
\end{tabular}\par\bigskip
{\large [On the Heliotrope.]}
\end{center}
\par\noindent\hspace*{\parindent}Those familiar with higher geodesy know the difficulties of obtaining suitable targets for forming \textls[120]{large} triangles. In some regions there are no tall church towers in suitable positions, and the existing towers often do not offer the desired conditions for setting up the instruments and centring the measured angles. Nor are they always built as regularly as one would wish for the utmost precision. Specially built signal towers, apart from the expense in money and time of building them, resemble church towers in that they are difficult to see and sight on at considerable distances where they stand out against a nearby dark background, and if given a light colour, they show a variable and highly detrimental phase according to how the sun lights them. Indeed, even the most perfect signal towers, blackened and silhouetted against the sky, are not entirely free of a troublesome phase at \textls[120]{very} great distances when one sees a sunlit side and a side in shadow at the same time. Measurements at night with \textsc{Argand} lamps are indeed free of these errors, but have other inconveniences, particularly on mountains that are difficult to reach, which are too obvious to need discussion here.

\par\noindent\hspace*{\parindent}These considerations led Court Councillor \textsc{Gauss}, for the

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 462}\hfill{\small\textbf{HELIOTROPE.}}\hfill\null\par\medskip
\noindent arc measurement to be carried out in the Kingdom of Hanover by royal command, to devise a new aid which could be used to advantage in large-scale triangulation, if only alongside the one just mentioned. Its success has far surpassed even his expectations.

\par\noindent\hspace*{\parindent}An investigation based on photometric considerations had already convinced him that sunlight reflected by even a very small plane mirror must still be strong enough, at the greatest distances that could occur in triangulation, to provide a superb target. To put this idea to use, an instrument had to be devised by means of which sunlight could be directed precisely in any required direction wherever needed. At the same time, it had to be possible to set up and operate the instrument easily anywhere, and the centre of the reflecting mirror had to remain absolutely stationary throughout the movements required to follow the moving sun, as it were. An instrument that \textls[120]{directs sunlight} in any desired direction, perfectly and in the way indicated, would seem most aptly to bear the name \textls[120]{heliotrope}, at least as aptly as two well-known products of the plant and mineral kingdoms.

\par\noindent\hspace*{\parindent}Further reflection on the subject led Court Councillor \textsc{Gauss} to two entirely different designs for a heliotrope. Our skilful Inspector \textsc{Rumpf} has already made an excellent instrument according to one design, and the same craftsman is now working on a second according to the other. A complete description, which would be unsuitable for these pages, will be given elsewhere. --- In order to make actual trials of the strength of reflected sunlight before the heliotrope just mentioned was finished, Court Councillor \textsc{Gauss} hit upon a third idea by which any reflecting sextant can be made into a fairly good heliotrope, or indeed used as a heliotrope with nothing added if it can be mounted on a good stand. Court Councillor \textsc{Gauss} had Inspector \textsc{Rumpf} attach a third plane mirror to the large mirror of a sextant so that its

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROPE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 463}\par\medskip
\noindent plane is perpendicular to the plane of the sextant and makes with the plane of the large mirror an angle equal to the complement of the angle between the line of sight (which, if necessary, must first be established by fitting fine crosshairs) and the plane of the small mirror. As soon as such a sextant is placed as if to measure the angular distance of an object from the centre (or indeed, if everything is well made and adjusted, from any point) of the sun's disc, whichever of the two is seen directly, the third mirror reflects the sunlight towards the object. If such a sextant is mounted on a good stand, someone with a little practice can readily send the reflected sunlight continuously to the desired point. If there is no third mirror, the large mirror itself can take its place by quickly advancing the alidade by the angle mentioned above (or nominally by twice that angle on the graduated arc) while keeping the plane completely fixed. This latter method can plainly produce only intermittent reflection; but with due care and a few small tricks that would take too long to describe here, a practised hand can keep the sunlight reflected towards the specified point for two minutes or more at a time. Both of these latter methods plainly have the small imperfection that, so long as the stand remains fixed, the centre of the reflecting mirror is not absolutely stationary. In most cases, however, this will hardly matter at all, and if necessary one could easily make small adjustments continuously or allow for it in the calculations. Its applicability is of course also restricted to the angular distance of the sun from the object permitted by the length of the graduated arc of the sextant.

\par\noindent\hspace*{\parindent}Before reporting the outcome of the trials made with the heliotrope, we note that all the mirrors used for reflection are 2 inches wide and $1\frac14$ inches high. Experience has confirmed what Court Councillor \textsc{Gauss} had already calculated on photometric grounds, namely that in even moderately favourable circumstances larger dimensions would be quite unnecessary, at least for geodetic use. With the second design mentioned above, however, one can
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 464}\hfill{\small\textbf{HELIOTROPE.}}\hfill\null\par\medskip
\noindent also have a larger mirror fitted at will without otherwise increasing the dimensions of the instrument.
\begin{center}
\begin{tikzpicture}[x=.007cm,y=-.007cm,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (2030,910);
\draw[line width=.65pt] (655,75) circle[radius=.238cm];
\fill (655,75) circle[radius=.0301cm];
\draw[line width=.45pt] (702,125)--(1165,750);
\draw[line width=.45pt] (78,750)--(1165,750)--(1976,740);
\draw[line width=.65pt] (644,735)--(977,735)--(979,740)--(979,760)--(975,765)--(646,766)--(641,760)--(641,741)--cycle;
\draw[line width=.65pt] (608,743)--(641,741)--(642,759)--(610,759)--(606,754)--cycle;
\draw[line width=.5pt] (877,618)--(1413,858);
\draw[line width=.5pt] (1234,607)--(1102,868);
\draw[line width=.5pt,dash pattern=on 0pt off 2.7pt] (884,634)--(1403,867);
\draw[line width=.5pt,dash pattern=on 0pt off 2.7pt] (1239,618)--(1116,867);
\end{tikzpicture}
\end{center}
\par\noindent\hspace*{\parindent}At the distance from the local observatory to the Hohehagen, a principal triangulation point of the arc measurement (nearly 2 geographical miles), the light from both the heliotrope itself and the sextant adapted as a heliotrope was splendidly visible to the naked eye when the sun shone brightly. In the telescope of the theodolite it was really too strong, whereas the reflected light from a bright cloud alone provided the finest target imaginable. Of course, the reflected sunlight itself can easily be dimmed as desired by covering part of the mirror.

\par\noindent\hspace*{\parindent}At the distance from the Hils (another principal triangulation point) to the observatory's meridian mark, very nearly 5 geographical miles, the light from both instruments was likewise still splendidly visible to the naked eye, like a beautiful little star, and provided a superb target in the telescope of the theodolite. At times in misty air, when not a trace of either the ridge of the Hils or the signal tower built there could be seen through the telescope of the theodolite, the heliotrope light seemed to float like a magnificent star in the blue sky.

\par\noindent\hspace*{\parindent}The most important trials were made only in the last few days. Professor \textsc{Encke}, director of the Seeberg Observatory, had come here at the invitation of Court Councillor \textsc{Gauss} to learn how to use the reflecting sextant as a heliotrope without a third mirror, and to learn the

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROPE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 465}\par\medskip
\noindent little tricks required. He then went to the Inselsberg while Court Councillor \textsc{Gauss} began the measurements on the Hohehagen. The former sent sunlight at intervals to the Hohehagen with the sextant used as a heliotrope (distance 85000 metres or $11\frac12$ geographical miles), from which the sunlight was directed towards the Inselsberg with the heliotrope proper. The trials and observations continued from 19 to 29 July under alternately unfavourable and favourable conditions and had the best outcome one could wish for. The heliotrope light gave both observers the finest targets imaginable. It often appeared like a beautiful little star when the outline of the mountain could scarcely be seen, or could not be seen at all, through the same telescope. Sometimes one observer was in fog and rain while the heliotrope light from the other side shone through strongly. Indeed, on several occasions several of those present on the Hohehagen who had exceptionally sharp eyesight believed they could make out the point of light on the Inselsberg with the naked eye. We may add that the angular measurements themselves, which were made using the heliotrope light, gave a degree of agreement on both sides that could not have been expected from any other signal at so great a distance except under especially favourable circumstances.

\par\noindent\hspace*{\parindent}These experiences already establish beyond doubt that, when heliotrope light is used, there will be no limits to the size of the triangles that can be formed beyond those imposed by the curvature of the Earth.

\par\noindent\hspace*{\parindent}As the needs of higher geodesy prompted the development of this instrument, we confine ourselves here to recounting the above experiences, without pursuing for now the obvious prospect of a future and perhaps even more important use of a means capable of reaching so powerfully across distance for telegraphic signalling in war and peace.
\par\vfill\noindent\makebox[0pt][l]{IX.}\makebox[.86\linewidth][r]{59}\par

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 466}\hfill{\small\textbf{HELIOTROPE.}}\hfill\null\par\bigskip\bigskip
\begin{center}
\begin{tabular}{c}\hline
\small\textbf{Astronomisches Jahrbuch für das Jahr 1825.\quad Berlin 1822.\quad pp. 103 and 104.}\\\hline
\end{tabular}\par\bigskip
{\large Invention of a Heliotrope,\\
by Court Councillor and Knight \textsc{Gauss} in Göttingen,\\
submitted under date of 26 December 1821.}
\end{center}
\par\noindent\hspace*{\parindent}You will excuse my long silence when I tell you that I was away for most of the year and even travelled to Altona late in the autumn to take delivery of \textsc{Ramsden}'s zenith sector, returning here only recently.

\par\noindent\hspace*{\parindent}In my triangulation, in which I have so far measured the angles at five triangulation points, I have sought to make the triangles as large as possible. You will have read the report on the new aid I have used for this purpose, the \textls[120]{heliotrope}, and on the first large-scale trials with it, in No. 126 of the local gelehrte Anzeigen. Since then I have used it continually, both as a target in measuring angles and, with no less success, for telegraphic signalling. The powerful effect of sunlight reflected from a mirror 2 inches wide and $1\frac14$ inches high, which was seen at distances of 5, 6, $7\frac12$, and even once $9\frac13$ geographical miles with the \textls[120]{naked eye}, usually astonishes those who experience it for the first time and have not been prepared for it by theoretical calculation. When the air is at all favourable, the size of the triangle sides is now limited only by the curvature of the Earth, especially if one gives the mirrors somewhat larger dimensions, as I have done with two newly made heliotropes of entirely different design.
\begin{center}\rule{3.5cm}{.4pt}\end{center}

\par\clearpage
\noindent\null\hfill{\small\textbf{CORRESPONDENCE.\quad HELIOTROPE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 467}\par
\vspace*{4.2cm}
\begin{center}{\fontsize{19}{24}\selectfont\textls[80]{CORRESPONDENCE.}}\end{center}
\vspace*{1.5cm}
\begin{center}{\large\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 1 July 1821.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Meanwhile, what mattered to me at first was simply to gain some experience of the strength of the light from the mirrors themselves. I first tried various things. I fastened a mirror to the cover of a theodolite telescope and sought, by means of azimuths and altitudes laboriously calculated in advance, to give the mirror the right position to cast the light in a particular direction. This failed completely, however. The cover, which moved rather stiffly, could not reliably be brought back to the same position every time. Differences of $20'$ remained, making this method quite unusable unless the mirror could be fastened more solidly to the telescope so that the latter stayed open. In the meantime, annoyance at the wasted effort led me to another idea, which succeeded completely. The reflecting sextant alone, on a good stand, does what is required, though not as well as a proper sun mirror. If the angle that the line of sight (which, if there is none already, must first be established by a thread or crosshairs) makes with the small mirror is $=90^\circ-a$, and if the image of the sun and the object towards which the light is to be cast are brought into contact in the usual way as if to measure the angle --- regardless of whether the former or the latter is seen directly ---, one need only advance the alidade by $a$ (or nominally by $2a$) while keeping the plane fixed to achieve the desired result. With a little practice one can readily set it so that the coincidence
\par\medskip\noindent\makebox[.86\linewidth][r]{59\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 468}\hfill{\small\textbf{CORRESPONDENCE.}}\hfill\null\par\medskip
\noindent would not occur until a few minutes later. If one then reads the scale and advances the alidade quickly, one can contrive to give the observer at the place towards which the light is thrown its full brilliance for more than 2 minutes. Clearly the effort is incomparably less if a third mirror is mounted directly on the large mirror, perpendicular to the plane of the sextant, at the inclination $a$. This turns the sextant into a complete sun mirror. It is markedly inferior only because the small telescope with only half the light does not reach very great distances and because the third mirror does not remain stationary when the sextant moves on its stand. I do, however, intend to have such a third mirror fitted to my sextant for return signals.

\par\noindent\hspace*{\parindent}The small trials made so far have gone as follows. \textls[120]{First}, merely on the observatory terrace, at a distance of 60 metres, the light was such that one could not look at it even for an instant without pain. \textls[120]{Second}, a little farther down, at a distance of 150 metres, looking at it for just a few seconds was painful to the eye. I made only these two trials myself, since I have as yet no one who could set up the instrument and I therefore had to do it myself. (It would be better to train someone else to do it were the stand not so imperfectly balanced that it must be handled with an extremely light touch if the trials are to succeed at all. Once there is a third mirror, this difficulty clearly disappears.) In the following trials, the observations were made in part by Professor \textsc{Ulrich}, who now holds an appointment here, and in part by Lieutenant \textsc{Hartmann}.

\par\noindent\hspace*{\parindent}In the \textls[120]{third} trial the distance was 300 metres. Professor \textsc{Ulrich} described the light as magnificent and as tiring to the eye when looked at steadily.

\par\noindent\hspace*{\parindent}The day before yesterday, \textls[120]{a fourth trial}, at a distance of 2000 metres. Professor \textsc{Ulrich} again called the light magnificent and compared it with 3 times the brilliance of Venus as it appears at night at its finest. His companion, he said, could hardly express his astonishment that such brilliance could be produced.

\par\noindent\hspace*{\parindent}Yesterday, \textls[120]{a fifth trial}, at the site of the future \textls[120]{south-}

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROPE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 469}\par\medskip
\noindent\textls[120]{ern} meridian mark, where I had to have a passage cut through a considerable stretch of woodland, at a distance of 11890 metres. Lieutenant \textsc{Hartmann} again calls the light \textls[120]{magnificent} and thinks that it probably equalled Venus in the evening twilight in intensity but was, as he put it, more \textls[120]{offensive} to the eye. It goes without saying that all these observations were made with the naked eye. A workman whom he had with him was so startled at the first flash that he cried fire. In the theodolite telescope the crosshair appeared completely severed at that sharp point of light.

\par\noindent\hspace*{\parindent}The mirror on my sextant measures exactly 2 Paris inches in width and $1\frac14$ inches in height. The mirror on the heliotrope made by \textsc{Rumpf} has nearly the same dimensions.

\par\noindent\hspace*{\parindent}I thought you might welcome news of these results. Until I have carried out further trials on a somewhat larger scale with the actual sun mirror, I would prefer that nothing of this get out.

\par\noindent\hspace*{\parindent}I now have every hope that this device will serve even at the greatest distances in my system of triangles. I believe that if the sun mirrors are built according to the second design indicated in my last letter, and the mirror is made sufficiently large, then the only limits henceforth on the lengths of the triangle sides will be those set by the spherical shape of the Earth.

\par\noindent\hspace*{\parindent}Perhaps these ideas can also find important applications in other respects, for example as signals for astronomical determinations of longitude, since this light can always be concealed and made to reappear in an instant. Perhaps they might even be used for other telegraphic signalling, at least when the sun shines somewhat steadily, if agreed meanings are assigned to precisely measured intervals between the light's appearances and disappearances.

\par\noindent\hspace*{\parindent}My Hohehagen signal was finished yesterday. I intend still this week (if \textsc{Rumpf} keeps his word) to complete both the difficult adjustment of the sun mirror and the measurement here of the angle Hohehagen-meridian mark, and then to set out for the Hohehagen.\enspace .\ .\ .\ .\ .\ .

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 470}\hfill{\small\textbf{CORRESPONDENCE.}}\hfill\null\par\bigskip
\begin{center}{\large\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 11 July 1821.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Perhaps a notice on my new instrument, which I would like to name the heliotrope, could serve as the opening contribution[\textsuperscript{*})]. I hope that this way of observing can become of the greatest importance to higher geodesy. At short distances (up to 2 miles), you could imagine no finer target than light reflected from a bright cloud. I hope reflected sunlight will provide the finest target at the very greatest distances.\enspace .\ .\ .\ .\ .\ .
\par\bigskip
\begin{center}{\large\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 8 November 1821.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace \textsc{Zach} has translated the article on the heliotrope in the Göttingischen gelehrten Anzeigen in his journal[\textsuperscript{**})]. There are several inaccuracies in the translation, however. One of the two new heliotropes is now finished. It gives a magnificent effect, but we have great difficulty getting good mirrors. Those we have had so far are extremely poor, which detracts little or nothing from the effect itself but makes adjustment very difficult. Yesterday I made a trial with moonlight. At a distance of about 250 metres, small though it was, it produced an exceedingly beautiful effect, a light like that of Venus (at night, when it is high) but many times more brilliant. I have developed telegraphing to a fair degree and can, if need be, give several thousand different signals.\enspace .\ .\ .\ .\ .\ .
\par\bigskip
\begin{center}{\large\textsc{Gauss} to \textsc{Schumacher}.\quad Steinkrug am Deister, 10 July 1822.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace This year I have 3 heliotropes proper and another heliotrope apparatus in operation. Two of the former are always working in the distance. It is a splendid thing (a luxury) to measure angles between two heliotrope lights on fine evenings, and the agreement of the results is then often quite admirable.\enspace .\ .\ .\ .\ .\ .
\par\medskip\noindent\rule{4cm}{.4pt}\par
\begingroup\footnotesize
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textsc{Schumacher} had asked for a contribution to the Astronomischen Nachrichten.]\par
\noindent\hspace*{\parindent}[\textsuperscript{**}) Correspondance astronomique, géographique, etc. du Baron \textsc{de Zach}.\quad Vol. V.\quad 1821, pp. 374/382.]\par
\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROPE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 471}\par\bigskip
\begin{center}{\large\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 15 January 1827.}\end{center}
\par\noindent\hspace*{\parindent}I return herewith the paper on the adjustment of heliotropes[\textsuperscript{*})]. Only as to the $3^{\mathrm{rd}}$ method for the $7^{\mathrm{th}}$ adjustment, if I remember rightly, did I actually have something different in mind from what is said here. I meant to set a sextant so that its mirrors are exactly parallel, with the index at the \textls[120]{true} zero point and, what really matters here, with the mirrors duly adjusted to be perpendicular to the plane of the sextant. One then holds the sextant so as to see directly the image of a bright, sharply defined object reflected in mirror component I (fixed stars of the first magnitude or a sufficiently distant heliotrope light would be better than the Sun), and to see the image from mirror component II by reflection in the two sextant mirrors, thus in effect after three reflections. Only one image should be seen. I admit, however, that I have never used this method myself. Its applicability also depends on the dimensions of the heliotrope and sextant. The distance between the centres of I and II must be somewhat smaller than the distance from the centre of the large sextant mirror to the axis of the telescope. So by all means leave it as it is
\begin{center}
\begin{tikzpicture}[x=.008cm,y=-.008cm,line cap=round,line join=round]
\path[use as bounding box] (50,0) rectangle (970,475);
\draw[line width=.45pt,dash pattern=on 4pt off 3pt] (330,18)--(150,283)--(500,283)--(415,410)--(575,410);
\draw[line width=.45pt,dash pattern=on 4pt off 3pt] (485,42)--(240,410)--(415,410);
\draw[line width=.65pt] (130,251)--(173,315) (218,380)--(263,440) (478,250)--(522,311) (395,373)--(442,440);
\node[font=\itshape,anchor=east] at (122,280) {II};
\node[font=\itshape,anchor=east] at (194,414) {I};
\node[font=\itshape,anchor=west] at (535,247) {Lg.\ sext.-mir.};
\draw[line width=.65pt] (580,389)--(824,387)..controls (841,387) and (843,397)..(843,411)..controls (843,425) and (837,429)..(825,428)--(579,429)..controls (569,426) and (569,393)..(580,389);
\draw[line width=.55pt] (579,389)..controls (587,399) and (587,418)..(579,429);
\draw[line width=.65pt] (878,371)..controls (870,361) and (870,340)..(876,334)..controls (894,330) and (938,359)..(950,374);
\draw[line width=.55pt] (881,344)..controls (897,348) and (903,360)..(931,373);
\draw[line width=.65pt] (879,373)..controls (892,376) and (916,387)..(937,397)..controls (919,414) and (907,427)..(880,437)..controls (874,443) and (877,453)..(882,454)..controls (910,451) and (929,461)..(947,463);
\draw[line width=.55pt] (884,379)..controls (897,392) and (898,413)..(883,432);
\draw[line width=.55pt] (878,376)..controls (868,388) and (870,419)..(882,433);
\draw[line width=.55pt] (891,422)..controls (906,420) and (918,415)..(928,405);
\end{tikzpicture}
\end{center}
\noindent written, especially since each reader can easily supply the necessary precautions. For instance, it is best to set the mirror system so that the Sun is approximately in the plane to which the mirror axis is perpendicular. If some time elapses between the measurements on the two mirror components (more than a few seconds, which a skilful observer can probably avoid), one must allow for it.\enspace .\ .\ .\ .\ .\ .
\par\medskip\noindent\rule{4cm}{.4pt}\par
\begingroup\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) See the following paper.]\par\endgroup
\begin{center}\rule{3.5cm}{.4pt}\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 472}\hfill{\small\textbf{HELIOTROPE.}}\hfill\null\par
\vspace*{4.4cm}
\begin{center}
\begin{tabular}{c}\hline
\small\textbf{Astronomische Nachrichten, Vol. V, No. 116, February 1827, pp. 329--334.}\\\hline
\end{tabular}\par\bigskip
{\large The Adjustment of the Heliotrope.}
\end{center}
\par\noindent\hspace*{\parindent}The complete adjustment of the heliotrope requires eight operations in all.
\par\noindent\hangindent=1.8em\hangafter=1\hspace*{1em}1.\ 2.\quad The optical axis of the telescope is made parallel to its axis of rotation by means of the adjusting screws $E$ and $F$ (Fig. 1).
\par\noindent\hangindent=1.8em\hangafter=1\hspace*{1em}3.\quad The mirror axis $AB$ is set perpendicular to the axis of rotation of the telescope by means of the screws $CC$ (Fig. 1) on one arm of the fork that carries the mirror axis.
\par\noindent\hangindent=1.8em\hangafter=1\hspace*{1em}4.\ 5.\ 6.\quad The planes of the three mirrors (the smaller mirror and the two components of the larger one) are set parallel to the mirror axis by means of the screws $G$, $H$, $I$ (Fig. 2).
\par\noindent\hangindent=1.8em\hangafter=1\hspace*{1em}7.\quad Component II of the larger mirror is brought into a plane parallel to component I by means of the screw $K$ (Fig. 2).
\par\noindent\hangindent=1.8em\hangafter=1\hspace*{1em}8.\quad The small mirror must be set by means of the screw at its tail so that the plane of the mirror is perpendicular to the planes of both components of the large one.
\par\noindent\hspace*{\parindent}I pass over adjustments 1 and 2 as generally known.

\par\noindent\hspace*{\parindent}To carry out adjustment 3 entirely independently, I set the heliotrope on a firm pedestal, set the mirror axis $AB$ (Fig. 3) vertical with the stem $AD$ pointing down, and turn this stem until it is parallel to the axis of the telescope on the eyepiece side\textsuperscript{*}). All this by eye alone. From the stem $AD$ I suspend a not overly sensitive
\par\medskip\noindent\rule{4cm}{.4pt}\par
\begingroup\footnotesize\noindent\hspace*{\parindent}\textsuperscript{*}) This can also be done the other way around, mutatis mutandis.\par\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROPE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 473}\par\medskip
\noindent spirit level, and bring the bubble \textls[120]{nearly} to centre by altering the length of the wires on which it hangs, then \textls[120]{exactly} to centre by means of the foot screws. I then turn the stem $180^\circ$ about the mirror axis, carefully lift out the telescope, and put it back in the opposite position (Fig. 4). The adjustment is unnecessary if the bubble again comes to centre. Otherwise half of the deflection is corrected at the foot screws and the other half at the screws $CC$ (Fig. 1). Returning to the previous position shows whether the division was made correctly. I pass over the precautions required in this procedure, since anyone will discover them without instruction and I subsequently used the procedure either not at all or only for the first rough adjustment\textsuperscript{*}).

\par\noindent\hspace*{\parindent}A procedure I have used for adjustments 4, 5, and 6 rests on the principle that a plane $ab$ (Fig. 5), by a half-turn about an axis $AB$ parallel to it, is brought from its initial position $ab$ into the parallel but opposite position $cd$. If the axis and the plane are not parallel, however, as in Fig. 6, the two positions $ab$ and $cd$ will not be parallel either. To test this on a mirror I set up two telescopes $M$, $N$ (Fig. 7) fitted with crosshairs, so that distinct objects $O$, $P$ appear on their optical axes and so that these axes nearly intersect, or lie nearly in one plane. Having removed the fork from the telescope and fixed it to a small box or board, I place the mirror to be tested on a table close to the intersection of the optical axes, so that the axis of rotation $AB$ lies approximately in their plane and bisects the angle between them. I then set the mirror $L$ perpendicular to that plane and, by small turns and gentle taps both on the mirror itself and on the box, make the image of $O$, reflected in the mirror, appear on the optical axis of $M$. I then turn the mirror $180^\circ$ about its axis and see whether in this position (Fig. 8) the image of $P$ appears on the optical axis of $N$. If this cannot be achieved by turning the mirror about the axis $AB$ alone, then one half must be corrected at the box and the
\par\medskip\noindent\rule{4cm}{.4pt}\par
\begingroup\footnotesize\noindent\hspace*{\parindent}\textsuperscript{*}) The applicability of this method moreover depends on one condition\rlap{\hspace{.05em}\raisebox{2ex}{.}}, that the cylindrical extensions by which the telescope rests in the bearings are of exactly the same thickness. Careful attention has been paid to this in the instruments made by Mr. \textsc{Rumpf}.\par\endgroup
\par\medskip\noindent\makebox[0pt][l]{\small IX.}\makebox[.86\linewidth][r]{60}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 474}\hfill{\small\textbf{HELIOTROPE.}}\hfill\null\par\medskip
\noindent other half by adjusting the position of the mirror relative to its axis. The objects $O$, $P$ need not be far away provided the mirror sits close to its axis. I placed them at a distance of about 70--80 feet.

\par\noindent\hspace*{\parindent}Several means are available for making adjustment 7. The simplest, which also provides sufficient accuracy, is to look at a straight line approximately parallel to the mirror axis in the two halves of the large mirror. It must appear as a straight line there, which the naked eye can judge with great accuracy.\ \raisebox{.55ex}{.}\ I used the facade of the observatory for this. --- A second method is to observe a fine object (a heliotrope light) with a telescope with a large objective (a comet seeker) in both mirrors at once, and adjust component II until only one image is seen. Clearly this also gives adjustment 6 if 5 has already been made. --- A third method is to take the altitudes of the Sun with a sextant using the two components of the large mirror as artificial horizons. The altitudes must be equal once the adjustment is made. --- A fourth method will present itself directly.

\par\noindent\hspace*{\parindent}For making the $8^{\mathrm{th}}$ adjustment, I have found the following procedure best. I set up the heliotrope and an auxiliary telescope with crosshairs so that the optical axis of the latter is parallel to that of the heliotrope telescope, in the same vertical plane and higher by about half the distance between the centres of the two components of the large mirror (Fig. 9). I do this by pointing the heliotrope at a clearly visible distant object, taking out the telescope, and putting it back in the reverse position once the auxiliary telescope at the specified height has been pointed at the same object. The mirror axis is then set vertical, with component I uppermost. By turning the mirror system, and the telescope as well if necessary, I make an object appear by reflection in the small mirror on the optical axis of the heliotrope telescope. If the same object appears by reflection in component I of the large mirror on the optical axis of the auxiliary telescope, the plane of the small mirror makes a right angle with that of component I. Otherwise the tail screw is used to make the necessary

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROPE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 475}\par\medskip
\noindent correction. Adjustment 7 can then also be tested in the same way by turning the heliotrope telescope $180^\circ$ about its axis so that component II comes uppermost. Objects on the other side must clearly be chosen for this.

\par\noindent\hspace*{\parindent}The methods described so far are all independent of one another, with the sole restriction that 7 must be carried out after 6 because touching the screw $I$ would affect adjustment 7. For adjustment 3, however, if 4 has already been made, or for both at once, I have used a procedure based on the principle that a surface turned about an axis perpendicular to it always remains in the same plane. Hence, if the small mirror is set perpendicular to the axis of the heliotrope telescope (which can be done in either of two ways, by turning the reflecting surface \textls[120]{toward} or \textls[120]{away from} the telescope), the image of any object must remain stationary in this mirror while the telescope is turned about its axis. I therefore set the small mirror perpendicular to the axis of the telescope, initially by eye, with the reflecting surface facing away from the objective (Fig. 10). I make the setting more exact by first judging with the naked eye whether the image of an object to one side stays motionless as the telescope is turned about its axis. I then set up an auxiliary telescope with crosshairs, with the mirror axis vertical, so that the image of some object to one side, reflected in the small mirror, appears on the optical axis of the auxiliary telescope, and so that this axis is directed nearly at the centre of the small mirror. I now give the heliotrope telescope a half-turn about its axis and see whether the reflected image has remained on the optical axis of the auxiliary telescope. If it has not, half the deviation to the left or right is corrected by turning the mirror system, and half the deviation upward or downward at the screws $CC$ (Fig. 1). The auxiliary telescope\textsuperscript{*}) is pointed again so that the reflected image appears exactly on the optical axis. A further half-turn of the heliotrope telescope about its axis will then show whether the division was made correctly. The plane of the small mirror $ab$ (Fig. 11) is thus now exactly perpendicular to the axis of the telescope,
\par\medskip\noindent\rule{4cm}{.4pt}\par
\begingroup\footnotesize\noindent\hspace*{\parindent}\textsuperscript{*}) Or the heliotrope, though this cannot be done conveniently without assistants.\par\endgroup
\par\medskip\noindent\makebox[.86\linewidth][r]{60\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 476}\hfill{\small\textbf{HELIOTROPE.}}\hfill\null\par\medskip
\noindent so that if adjustment 4 has already been made, 3 is also exact. If, however, the plane of the small mirror is not parallel to the axis $AB$ (Fig. 11), it cannot be brought into an opposite position perpendicular to the axis of the telescope by turning the mirror system. At the greatest deviation it will differ from that position by twice its inclination to the mirror axis (Fig. 12). Repeat the previous experiment in this position, taking an object in a direction that makes an obtuse angle with the axis of the telescope (Fig. 13). If the mirror is now set so that the reflected image, which initially appeared on the optical axis with the mirror axis vertical, appears neither to the right nor to the left after a half-turn about the telescope axis, then, provided it is also neither higher nor lower, adjustments 3 and 4 are both exact. Otherwise, $\frac14$ of the difference is corrected at the screw $CC$ (Fig. 1) and $\frac14$ at the screw $G$. The auxiliary telescope is then pointed again at the reflected image. After a half-turn of the heliotrope telescope about its axis, check whether the image has remained on the optical axis. If a further correction is needed, it is advisable to repeat the test with the mirror in the first position. The objects need not be far away for this, provided the reticle of the auxiliary telescope is set for the distance.
\par\vspace{2.5cm}\begin{center}\rule{3.5cm}{.4pt}\end{center}

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROPE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 477}\par\bigskip
\begin{center}
\begin{tikzpicture}[x=.0062cm,y=-.0062cm,line cap=round,line join=round,line width=.45pt,
  every node/.style={font=\fontsize{9}{10}\selectfont\itshape,inner sep=0pt},
  ray/.style={line width=.45pt,dash pattern=on 1pt off 1.7pt},
  caption/.style={font=\fontsize{11}{12}\selectfont\bfseries\itshape}]
\path[use as bounding box] (30,415) rectangle (2735,3560);
\draw[line width=1pt] (35,422)--(2726,418)--(2730,3546)--(58,3560)--cycle;
\begin{scope}[shift={(110,500)}]
\draw (95,98)--(248,109)--(248,352)--(150,351)
 (100,94)--(258,105)--(258,357)--(150,357)
 (103,107)--(208,146)--(208,306)--(101,293)--cycle;
\draw (98,295)..controls (112,319) and (190,344)..(216,325)--(216,150)--(208,146)
 (98,295)..controls (123,315) and (184,327)..(208,306);
\draw (106,174)--(141,187)--(182,183)--(184,234)--(133,243)--(106,233)--cycle
 (141,187)--(139,236) (106,181)--(132,194)--(132,236)
 (181,184)..controls (197,193) and (202,227)..(185,239)--(133,243);
\draw (154,67)--(154,100) (158,84)--(338,55)--(341,61)--(158,91)
 (154,351)--(154,378) (154,387)--(154,399);
\draw (155,87) ellipse[x radius=1.8pt,y radius=.8pt]
 (156,381) ellipse[x radius=2.2pt,y radius=.8pt]
 (157,401) ellipse[x radius=2.2pt,y radius=.6pt];
\draw (132,345) circle[radius=.8pt] (257,344) circle[radius=.8pt];
\node at (151,39) {$A$}; \node at (359,80) {$D$}; \node at (153,432) {$B$};
\node at (101,348) {$c$}; \node at (283,349) {$c$};
\draw (253,190)--(253,254) (260,188)--(260,255)
 (266,192)--(278,191)--(278,252)--(266,254)--cycle
 (280,196)--(296,195)--(296,246)--(280,248)--cycle
 (297,201)--(307,203)--(307,239)--(297,244)--cycle;
\draw (307,203)--(670,205)--(677,213)--(677,237)--(670,241)--(306,237)
 (308,233)--(669,236)
 (673,204)--(690,185)--(719,190)--(716,240)--(694,259)--(677,242)
 (691,190)--(691,247) (698,188)--(698,250) (710,190)--(710,243);
\draw (273,260)--(698,266)--(715,256)--(731,195)--(742,195)--(733,276)--(724,293)--(267,290)--(267,254)
 (274,270)--(707,275)--(719,265) (276,283)--(713,285)
 (731,203)--(749,203)--(749,249)--(728,249)
 (750,207)--(763,207)--(763,246)--(750,246)
 (765,210)--(791,211)--(791,245)--(765,245)
 (791,211)--(823,210)--(823,246)--(791,245)
 (810,211)--(810,246) (816,219)--(827,219) (816,239)--(827,239);
\draw (753,167)--(750,531);
\fill (753,166) circle[radius=1pt] (750,531) circle[radius=.7pt];
\node at (811,177) {$E$}; \node at (808,282) {$F$};
\draw (486,265) ellipse[x radius=8.5pt,y radius=1.9pt];
\draw (453,282)--(470,310)--(513,311)--(528,283)
 (470,310)--(470,327)--(513,328)--(513,311)
 (466,334)--(519,334)--(519,340)--(466,340)--cycle
 (474,341)--(474,567) (512,342)--(511,568)
 (463,585)--(463,665)--(476,679)--(516,682)--(520,589);
\draw (492,577) ellipse[x radius=5.1pt,y radius=1.6pt];
\draw (465,675)--(465,695)--(478,705)--(514,705)--(518,681)
 (464,663)--(264,701)--(268,726)--(466,681)
 (269,708)--(463,670)
 (518,672)--(631,786)--(631,821)--(516,705)
 (521,681)--(634,798)
 (520,654)--(541,600)--(549,620)--(550,588)
 (522,666)--(556,621)--(558,591);
\draw (259,677) ellipse[x radius=4.4pt,y radius=2.6pt]
 (539,555) ellipse[x radius=4.9pt,y radius=2.5pt]
 (644,770) ellipse[x radius=4pt,y radius=2.5pt];
\draw (236,682)..controls (240,704) and (276,711)..(283,683)
 (251,704)--(251,746)--(271,746)--(271,705)
 (257,746)--(257,754)--(265,754)--(265,747)
 (517,560)..controls (520,583) and (556,590)..(566,562)
 (533,580)--(533,591)--(553,592)--(553,581)
 (545,592)--(545,615)--(558,622)--(558,590)
 (621,773)..controls (623,795) and (658,803)..(667,776)
 (632,790)--(632,835)--(656,837)--(656,791)
 (637,836)--(637,847)--(647,848)--(648,836);
\node[caption] at (410,790) {Fig. 1.};
\draw (858,365)--(1075,404)--(1083,706)--(858,684)--cycle
 (864,363)--(1083,399)--(1086,706)--(1083,706)
 (870,380)--(1063,417)--(1065,490)--(870,464)--cycle
 (868,591)--(1065,614)--(1065,695)--(866,675)--cycle
 (880,521)--(968,483)--(1048,502)--(1049,553)--(889,625)--(877,620)--cycle
 (884,528)--(884,618)
 (883,510)..controls (901,468) and (939,465)..(969,481)
 (1066,500)--(1066,606)--(1022,599);
\draw (879,422) circle[radius=1pt] (1050,420) circle[radius=.7pt]
 (972,500) circle[radius=.8pt] (960,681) circle[radius=.8pt];
\node at (907,427) {$K$}; \node at (1025,437) {$J$};
\node at (969,533) {$G$}; \node at (993,653) {$H$};
\node at (1112,450) {II}; \node at (1111,644) {I};
\node[caption] at (979,776) {Fig. 2.};
\end{scope}
\begin{scope}[shift={(1310,600)}]
\draw (61,115)--(122,116)--(123,230)--(63,225)--cycle
 (67,120)--(115,122)--(116,225) (72,128)--(112,128)--(112,218)--(73,220)
 (53,158)--(94,159)--(94,185)--(53,184)--cycle
 (69,88)--(69,116) (61,96)--(77,96) (61,105)--(77,105)
 (69,225)--(69,248) (48,247)--(242,247) (48,252)--(239,252);
\draw (47,247) circle[radius=.8pt] (242,245) circle[radius=1pt];
\draw (127,252)--(127,270) (220,253)--(220,269)
 (121,270)--(233,270)--(233,285)--(121,285)--cycle
 (127,276)..controls (159,284) and (190,281)..(226,277);
\node at (68,285) {$A$}; \node at (78,57) {$B$}; \node at (265,248) {$D$};
\draw (125,155)--(134,155)--(134,199)--(125,199)--cycle
 (136,159)--(146,159)--(146,195)--(136,195)--cycle
 (148,162)--(159,164)--(159,189)--(148,193)--cycle
 (159,164)--(529,165)--(529,185)--(159,185)
 (132,194)--(132,215)--(547,214)--(547,193)
 (143,204)--(540,205) (290,203)--(294,190)--(304,191)
 (530,158)--(543,157)--(543,192)--(530,192)--cycle
 (545,160)--(558,161)--(558,190)--(545,190)--cycle
 (559,163)--(571,165)--(571,185)--(559,188)--cycle
 (571,165)--(596,164)--(596,179)--(571,184)
 (554,55)--(554,218);
\fill (554,55) circle[radius=1pt];
\draw (318,216)--(370,216)--(370,227)--(318,227)--cycle
 (326,227)--(326,510) (361,227)--(361,510)
 (318,511)--(370,511)--(370,588)
 (318,511)--(318,587)--(128,605)--(128,617)--(342,599)--(545,619)--(548,607)--(368,588)
 (130,610)--(340,591)--(545,612)
 (132,591)--(132,628) (123,597)--(141,597)
 (544,592)--(544,629) (535,598)--(553,598);
\draw (132,597) ellipse[x radius=1.7pt,y radius=.5pt]
 (544,598) ellipse[x radius=1.6pt,y radius=.5pt];
\node[caption] at (337,83) {Fig. 3.};
\draw (644,165)--(658,165)--(658,183)--(644,184)--cycle
 (659,160)--(674,161)--(674,188)--(659,187)--cycle
 (676,158)--(690,159)--(690,191)--(676,191)--cycle
 (691,161)--(704,161)--(704,188)--(691,188)--cycle
 (705,163)--(715,163)--(715,186)--(705,188)--cycle
 (715,163)--(1087,164)--(1086,187)--(715,185)
 (1089,159)--(1100,159)--(1100,192)--(1089,191)--cycle
 (1103,155)--(1115,155)--(1115,196)--(1103,195)--cycle
 (1117,154)--(1129,155)--(1129,198)--(1117,198)--cycle
 (702,205)--(1125,210) (696,192)--(696,215)--(1129,216)--(1129,200)
 (686,60)--(686,214);
\fill (686,60) circle[radius=.8pt];
\draw (1129,119)--(1184,119)--(1184,229)--(1129,228)--cycle
 (1137,126)--(1174,127)--(1174,220)--(1137,219)--cycle
 (1146,160)--(1196,160)--(1196,185)--(1146,184)--cycle
 (1172,96)--(1172,120) (1164,104)--(1180,104) (1163,112)--(1180,112)
 (1172,230)--(1172,253) (1155,250)--(1357,246) (1156,255)--(1355,252);
\draw (1155,250) circle[radius=.8pt] (1357,246) circle[radius=.8pt];
\draw (1228,254)--(1228,269) (1330,253)--(1330,269)
 (1221,269)--(1337,269)--(1337,285)--(1221,285)--cycle
 (1228,275)..controls (1265,286) and (1305,280)..(1332,275);
\node at (1173,300) {$A$}; \node at (1183,57) {$B$}; \node at (1386,217) {$D$};
\draw (882,218)--(934,218)--(934,226)--(882,226)--cycle
 (890,225)--(890,515) (924,225)--(924,515)
 (881,516)--(934,516)--(934,598)
 (881,516)--(881,598)--(704,615)--(704,628)--(906,606)--(1115,630)--(1115,620)--(934,598)
 (706,622)--(906,598)--(1114,624)
 (705,596)--(705,637) (696,603)--(714,603)
 (1109,597)--(1109,639) (1100,604)--(1118,604);
\draw (705,603) ellipse[x radius=1.6pt,y radius=.5pt]
 (1109,604) ellipse[x radius=1.6pt,y radius=.5pt];
\node[caption] at (918,98) {Fig. 4.};
\end{scope}
\begin{scope}[shift={(70,1470)}]
\draw (309,78)--(307,483) (275,160)--(273,382)--(261,382) (349,164)--(349,382);
\node at (313,47) {$A$}; \node at (310,516) {$B$};
\node at (275,137) {$a$}; \node at (266,408) {$b$};
\node at (358,135) {$c$}; \node at (362,408) {$d$};
\node[caption] at (126,257) {Fig. 5.};
\draw (313,584)--(315,1002) (192,680)--(262,902) (422,680)--(369,909);
\node at (354,587) {$A$}; \node at (315,1033) {$B$};
\node at (228,663) {$a$}; \node at (280,912) {$b$};
\node at (452,661) {$c$}; \node at (405,912) {$d$};
\node[caption] at (103,795) {Fig. 6.};
\end{scope}
\begin{scope}[shift={(650,1450)}]
\node at (38,40) {$\ast$}; \node at (705,55) {$\ast$};
\node at (38,80) {$O$}; \node at (739,64) {$P$};
\draw[ray] (48,50)--(469,446) (696,65)--(320,451);
\draw (255,523)--(320,451)--(329,459)--(264,531)--cycle
 (312,448)--(324,443)--(333,452)--(329,462)--cycle
 (255,523)--(253,530)--(258,534)--(264,531)
 (469,446)--(541,511)--(533,521)--(461,455)--cycle
 (464,441)--(474,444)--(477,453)--(468,462)--(459,452)--cycle
 (541,511)--(545,518)--(540,524)--(533,521);
\node at (216,497) {$M$}; \node at (583,501) {$N$};
\node[caption] at (405,165) {Fig. 7.};
\node at (82,584) {$\ast$}; \node at (710,563) {$\ast$};
\node at (138,582) {$O$}; \node at (654,568) {$P$};
\draw[ray] (92,594)--(481,975) (701,575)--(315,970);
\draw (244,1045)--(315,970)--(325,979)--(254,1053)--cycle
 (309,970)--(319,965)--(329,974)--(322,984)--cycle
 (244,1045)--(242,1050)--(247,1056)--(254,1053)
 (481,975)--(552,1045)--(543,1054)--(472,984)--cycle
 (476,970)--(486,975)--(490,983)--(480,990)--(469,981)--cycle
 (552,1045)--(556,1051)--(550,1057)--(543,1054);
\node at (195,1044) {$M$}; \node at (607,1036) {$N$};
\node[caption] at (394,743) {Fig. 8.};
\end{scope}
\begin{scope}[shift={(1380,1820)}]
\node at (47,250) {$\ast$}; \draw[ray] (84,249)--(459,250);
\draw (459,245)--(475,245)--(475,269)--(459,269)--cycle
 (470,243)--(711,242)--(711,270)--(470,268)
 (477,249)--(705,248) (477,262)--(705,263)
 (707,237)--(718,238)--(718,275)--(707,274)--cycle
 (718,228)--(752,231)--(752,280)--(716,280)--cycle
 (725,235)--(747,236)--(747,274)--(725,274)--cycle
 (736,237)--(736,272) (720,245)--(741,245)--(741,260)--(720,260)--cycle
 (736,215)--(736,229) (728,222)--(743,222)
 (736,280)--(736,304) (728,287)--(744,287) (731,296)--(741,296);
\draw (568,272)--(577,286)--(602,287)--(612,273)
 (579,290)--(579,422) (602,290)--(602,422)
 (573,422)--(605,422)--(605,452)--(698,475)--(693,484)--(592,458)--(484,482)--(487,472)--(574,453)--cycle
 (487,477)--(592,451)--(693,478)
 (487,460)--(487,483) (479,464)--(495,464)
 (688,458)--(688,484) (680,463)--(696,463);
\draw (829,232)--(842,232)--(842,248)--(829,248)--cycle
 (841,233)--(1088,231)--(1088,247)--(841,247)
 (1088,231)--(1097,235)--(1097,244)--(1088,247)
 (1097,236)--(1115,236)--(1115,244)--(1097,244)
 (1115,229)--(1115,251) (1119,229)--(1119,251)
 (961,265)--(978,249)--(956,249)--(943,259);
\draw (945,273) circle[radius=2.5pt] (945,273) circle[radius=.65pt];
\draw (938,287)--(938,389)--(935,391)--(935,423)--(852,461)--(848,466)--(859,469)--(947,432)--(1035,468)--(1040,463)--(958,424)--(958,391)--(952,389)--(952,287)
 (935,391)--(958,391) (938,423)--(947,428)--(958,424);
\node[caption] at (763,76) {Fig. 9.};
\end{scope}
\begin{scope}[shift={(55,2710)}]
\node at (40,98) {$\ast$};
\draw[ray] (50,110)--(332,511) (336,505)--(393,434);
\draw (390,430)--(505,255)--(514,261)--(399,436)--cycle
 (499,254)--(503,249)--(517,258)--(514,264)--cycle
 (386,430)--(390,424)--(403,433)--(400,440)--cycle;
\draw (308,501)--(360,504)--(360,531)--(308,528)--cycle
 (313,505)--(324,505)--(324,525)--(313,525)--cycle
 (327,505)--(340,505)--(340,527)--(327,526)--cycle
 (344,507)--(355,507)--(355,528)--(344,528)--cycle
 (327,508)--(339,524) (339,508)--(327,523)
 (309,519)--(360,522)
 (298,518)--(298,541)--(366,542)--(367,518)
 (303,536)--(361,538) (308,547)--(359,548)--(359,555)--(308,554)--cycle
 (317,557)--(350,558)--(350,563)--(317,563)--cycle
 (325,563)--(325,765) (345,563)--(345,764);
\draw (325,665)--(222,664)--(222,674)--(325,676)
 (347,651)--(390,583)--(399,590)--(347,668)
 (347,695)--(384,766)--(393,763)--(347,680);
\draw (214,669) circle[radius=1.8pt] (395,573) circle[radius=2.5pt];
\draw (377,770)..controls (377,765) and (397,765)..(397,770)--(397,780)..controls (389,786) and (380,785)..(377,779)--cycle
 (322,766)--(348,766)--(348,777)--(322,777)--cycle
 (311,779)--(357,779)--(357,789)--(311,789)--cycle
 (322,792)--(347,792)--(347,800)--(322,800)--cycle
 (330,806)--(345,806)--(345,815)--(330,815)--cycle;
\node[caption] at (330,278) {Fig. 10.};
\end{scope}
\begin{scope}[shift={(790,2630)}]
\draw (125,164)--(403,49) (202,107)--(318,111);
\node at (82,192) {$A$}; \node at (448,44) {$B$};
\node at (202,80) {$a$}; \node at (347,112) {$b$};
\draw[ray] (262,112)--(263,229) (264,333)--(264,915);
\node[caption] at (246,280) {Fig. 11.};
\node[rotate=90] at (238,647) {Telescope axis};
\draw (799,161)--(1080,45) (899,141)--(981,64);
\node at (778,196) {$A$}; \node at (1118,33) {$B$};
\node at (891,170) {$a$}; \node at (998,38) {$b$};
\draw[ray] (944,108)--(943,220) (943,330)--(940,915);
\node[caption] at (951,282) {Fig. 12.};
\node[rotate=90] at (916,664) {Telescope axis};
\end{scope}
\begin{scope}[shift={(2000,2490)}]
\draw[ray] (385,137)--(80,795) (438,157)--(471,231) (480,254)--(497,292);
\node at (80,796) {$\ast$};
\draw (370,82)--(370,100)--(438,100)--(438,82)
 (379,67)--(430,68)--(430,94)--(379,94)--cycle
 (383,70)--(392,70)--(392,91)--(383,91)--cycle
 (397,70)--(410,70)--(410,92)--(397,92)--cycle
 (397,81)--(410,82)
 (416,71)--(425,72)--(425,93)--(416,92)--cycle
 (382,104)--(426,104)--(426,115)--(382,115)--cycle
 (389,117)--(421,117)--(421,125)--(389,125)--cycle
 (399,125)--(399,323) (415,125)--(415,323)
 (399,200)--(358,120)--(366,116)--(399,181)
 (415,234)--(523,241)--(523,251)--(415,244)
 (399,246)--(342,317)--(350,324)--(399,265);
\draw (355,113) circle[radius=1.9pt] (533,245) circle[radius=2.1pt]
 (335,326) circle[radius=2.5pt];
\draw (388,326)--(425,326)--(425,338)--(388,338)--cycle
 (381,340)--(428,340)--(428,350)--(381,350)--cycle
 (398,354)--(415,354)--(415,367)--(398,367)--cycle
 (500,298)--(588,515)--(600,510)--(512,293)--cycle
 (495,293)--(498,285)--(513,289)--(518,298)--(507,303)--cycle
 (586,513)--(589,520)--(603,515)--(600,508);
\node[caption] at (410,502) {Fig. 13.};
\end{scope}
\end{tikzpicture}
\end{center}

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 478}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par
\vspace*{32mm}
\begin{center}
{\Large\bfseries POSTHUMOUS PAPERS.}\par\vspace{15mm}
[1.]\par\medskip
\textbf{Effect of imperfect adjustment of the first heliotrope.}
\end{center}
For greater simplicity, we assume that the axis is horizontal and points
toward azimuth 0, and that the luminous point likewise lies on the horizon at
azimuth $A$. The errors are now of two kinds:

\noindent I. With regard to azimuth.
\begin{list}{}{\setlength{\leftmargin}{9mm}\setlength{\labelwidth}{6mm}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}\setlength{\topsep}{3pt}}
\item[1.] If the reticle is too far to the right by $\alpha$,
the light is reflected not to azimuth 0 but to azimuth
$-\alpha$. Thus the effect $=-\alpha$
\item[2.] If the mirror is rotated forward by $\beta$ from its
position perpendicular to the guide rod, the resulting
effect is\hfill $=+2\beta$
\item[3.] If the axis of the sleeve is too far from the telescope
axis, in the ratio $(1+\gamma):1$, the effect is\hfill $=+206265.\gamma.\operatorname{tg}\frac12 A$
\end{list}
\noindent II. With regard to altitude.
\begin{list}{}{\setlength{\leftmargin}{9mm}\setlength{\labelwidth}{6mm}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}\setlength{\topsep}{3pt}}
\item[4.] If the mirror is directed upward by $\delta$
(the screw is tightened too much):\hfill $+2\delta\cos\frac12 A$
\item[5.] The bottom of the mirror axis is inclined too far
forward by $\varepsilon$:\hfill $+2\varepsilon\cos\frac12 A^2$
\item[6.] The bottom of the mirror axis is too far to the right by $\zeta$:\hfill $+\zeta\sin A$
\end{list}

\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROPE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 479}\par\medskip
\begin{list}{}{\setlength{\leftmargin}{9mm}\setlength{\labelwidth}{6mm}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[7.] The bottom of the telescope axis is too far forward by $\eta$,
but the optical axis can still become parallel to the
principal axis:\hfill $+2\eta\sin\frac12 A^2$
\item[8.] The reticle is too high by $\theta$:\hfill $+\theta$
\end{list}
\noindent One item remains to be added for the azimuth\par
\hspace*{9mm}Effect of parallax $\pi$:\hfill $-\pi\sin A.$
\begin{center}\textbf{For the second heliotrope.}\end{center}
For the azimuth, only the inclination of the two mirrors to one another
comes into consideration. If the small mirror is rotated too far forward by
$\alpha$, the image is reflected toward $-2\alpha$.
\begin{center}
[2.]\par\medskip
\textbf{On adjusting the heliotrope.}
\end{center}
1. An essential requirement for adjusting the heliotrope is a pair of
tripods, at least one of which is adjustable in height, to which one can
easily and accurately give any required difference in height.\ .\ .\ .\ .\ .\ .

2. The simplest way to determine the locus of the reflected image of a
stationary object while the mirror fixed to an axis rotates about that axis
is as follows:

Let $A$ be the intersection of the mirror \textls[120]{surface} with the axis of rotation,
and $B$ a point on the normal to the mirror surface, on the back side of
the mirror, with $AB$ arbitrary. Thus $B$ is fixed relative to the mirror,
but as the mirror rotates it describes a circle in space, in the same sense
as any other point fixed relative to the mirror, for instance the midpoint
of one of the four sides of its rectangular outline. The centre $C$ of that circle lies
on the axis of rotation, and $AC=AB\cos\theta$, where $90^\circ-\theta$ is
the inclination of the mirror to the axis of rotation. The reflected image
$P$ of a point $D$ fixed in space can now be found by drawing through $D$ a
parallel to $AB$ and extending it if necessary until $AP=AD$. The hitherto
arbitrary $AB$ can be taken of such a length that $AC=AE$ when $DE$ is drawn
perpendicular to the axis of rotation $AE$.

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 480}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par
\begin{center}
\begin{tikzpicture}[x=12mm,y=12mm,line width=.45pt,every node/.style={font=\small,inner sep=1pt}]
\draw (0,0)--(0,5)--(4.8,4)--(0,3)--cycle;
\draw (0,4)--(4.8,4)--(4.8,.7)--(0,.7);
\draw (0,1.4)--(3.3,.7)--(0,0);
\draw (1.9,4.604)--(1.9,.297);
\draw (.7,3.146) .. controls (1.05,3.55) and (1.48,3.83) .. (1.9,4) .. controls (2.40,4.23) and (2.95,4.40) .. (3.38,4.296);
\draw[dashed] (3.38,4.296) .. controls (3.9,4.32) and (4.4,4.16) .. (4.8,4);
\draw[densely dashed] (3.10,.32)--(3.50,1.08) (3.10,1.08)--(3.50,.32) (3.3,.32)--(3.3,1.08);
\foreach \q in {(0,5),(0,3),(0,1.4),(0,0)} \draw[fill=white] \q circle (.045);
\node[left] at (0,5) {$b$}; \node[left] at (0,4) {$c$};
\node[left] at (0,3) {$b'$}; \node[left] at (0,1.4) {$B$};
\node[left] at (0,.7) {$C$}; \node[left] at (0,0) {$B'$};
\node[above] at (1.9,4.604) {$b$}; \node[above left] at (1.9,4) {$c$};
\node[below left] at (1.9,3.396) {$b'$};
\node[above left] at (1.9,.997) {$B$}; \node[left] at (1.9,.7) {$C$};
\node[below] at (1.9,.297) {$B'$};
\node[above] at (3.38,4.296) {$P$}; \node[below] at (.7,3.146) {$P'$};
\node[right] at (4.8,4) {$D$}; \node[right] at (4.8,.7) {$E$};
\node[right] at (3.45,.7) {$A$};
\node[above left] at (3.12,1.08) {$n'$}; \node[above right] at (3.5,1.08) {$m$};
\node[below left] at (3.12,.32) {$n$}; \node[below right] at (3.5,.32) {$m'$};
\node[left] at (-.5,.7) {\textit{before}};
\node[below] at (1.9,-.14) {\textit{now}};
\end{tikzpicture}
\end{center}
If one then draws $Dc$ parallel to $AC$ and $Cc$ parallel to $ED$, then $Dc=2AC$,
$Ac=AD$, so $c$ lies on the surface of a sphere of radius $AD$ described about
$A$. If one passes a plane through $c$ perpendicular to $Dc$ and in that plane
uses radius $cb=2CB$ to draw about $c$ a circle $bb'$, then $PP'$ lies on the
surface of the right cone with vertex $D$, axis $Dc$, sides $Db$, $Db'$, and
opening angle $bDb'=BAB'=2\theta$. On the sphere itself the path of $P$ is
admittedly no spherical ellipse\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{By a spherical ellipse I mean a curve on the surface of a sphere whose every central projection is an ellipse; for the curve at issue here, by contrast, a stereographic projection is an ellipse.}\endgroup,\ .
but differs very little from one. The diameter whose extension contains $D$
is exactly $=4\theta$; the one perpendicular to it is very nearly
$2\theta.\frac{cD}{Ac}=4\theta.\frac{AE}{AD}$. This image rotates about its
centre in the same sense as $b$ about its own centre $c$ for an observer within
the region $DcC$, or as a point $m$ or $n$ for an observer in front of the
mirror. This agreement in the sense of rotation holds whether one views the
image with the unaided eye or through an inverting telescope.

3. It is now easy to use these propositions to set the small mirror
perpendicular to the axis of rotation, whether this is required with the
mirror facing away from the telescope or toward it.

A very rough approximation, e.g.\ to within 5--10 degrees, can be made by eye
without further measures. Then set the telescope so that the

\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROPE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 481}\par\medskip
\noindent mirror axis stands vertical by eye, and look at the image of a suitable
object with the unaided eye. If the image does not remain still when the
telescope is turned, one must \textls[120]{turn away} the vertical side of
the mirror that moves in the same direction as the image, i.e.\ the rising side
if the image rises, the falling side if it falls. Repeat this, each time
starting with the side of the mirror nearly vertical, until the unaided eye
no longer detects any movement of the image.

Now repeat this operation with a telescope set up opposite the mirror. If
the error is still large enough for the image to leave the field of view
during the rotation, the telescope must be rotated at the same time and
if necessary moved along with its tripod. To judge in advance roughly how
much and in which sense the auxiliary telescope must be turned and moved,
one must first distinguish appropriately, once and for all, the senses of
the two possible rotations.

I call a rotation positive if the threads of a screw cut in the usual way
move away from an observer imagined to be on the axis of the screw. Thus
such a rotation turns a screw into its nut or tightens the nut. In a rotation
about a vertical axis, with the observer assumed to be above what is rotated,
the positive motion thus follows the sense of the daily motion of the sun
in the northern hemisphere. For a rotation about a horizontal axis the
motion follows the order Left, Up, Right, Down: L.O.R.U,
O.R.U.L, R.U.L.O, U.L.O.R; negative would be L.U.R.O, U.R.O.L, R.O.L.U,
O.L.U.R.

The general rule is now as follows.

Let $e$ be the inclination to the mirror plane of the straight line toward
the object and $p$ a small rotation of the telescope about its axis (with the
positive sense judged from the observer's position in front of the mirror,
thus on the eyepiece side of the heliotrope telescope when the mirror is to
remain facing the telescope, and vice versa in the opposite case). If the
image \textls[120]{rises} by $h$ under this rotation when viewed with the
unaided eye, or falls by the same amount when viewed through the auxiliary
telescope, then for adjustment the necessary rotation has magnitude
\vfill\noindent IX.\hfill61

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 482}\hfill{\small\textbf{POSTHUMOUS PAPERS.\quad HELIOTROPE.}}\hfill\null\par
\[
\frac{h}{\sin e\sin p}
\]
\[
\left.\begin{aligned}
&\text{1) the mirror about the mirror axis}\\
&\text{2) the auxiliary telescope by the same amount about that axis}
\end{aligned}\right\}\ \text{as viewed from above.}
\]
The latter movement is effected by rotating the alidade of the telescope
about the vertical axis of the theodolite (when the auxiliary telescope is
mounted on one) and also by a displacement of
\[
\frac{h}{4\sin e\sin p}\times\delta,
\]
where $\delta$ denotes the distance between the mirror axis and the theodolite axis.

Moreover, $h$ is easy to estimate if the radius of the field of view is known.
For the small theodolite the diameter is $=58'$. In practice a calculation
will never be needed. It will suffice to determine in advance only the sense
of the required rotations.

4. Of the other operations involved in adjusting the heliotrope, only one
need be mentioned here, namely the one that puts the heliotrope telescope
and the auxiliary telescope in parallel positions facing in opposite directions,
with the distance between the parallels equal to half the distance between
the centres of the large mirrors. Formerly this was done by first pointing
the heliotrope telescope at an object and returning it to the bearings the
other way round, but before replacing it pointing the auxiliary telescope
at the same object at a suitable height.

I now change the procedure as follows. I first point the auxiliary telescope
at an object, then point the heliotrope telescope directly back at the auxiliary telescope, as shown
by the coincidence of the crosshairs with their respective images in the
other telescope. Finally, I raise the auxiliary telescope, which must be on a
movable tripod, by the specified distance between the parallels and, if
necessary, aim it precisely at the same object again by sighting over the
heliotrope telescope. If the object is near, it must offer two targets whose
difference in height equals the specified distance. One aims the auxiliary
telescope at the lower or upper point according as it is in its lower or
higher position.
\begin{center}\rule{30mm}{.4pt}\end{center}

\clearpage
\noindent\null\hfill{\small\textbf{REMARKS.\quad HELIOTROPE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 483}\par
\vspace*{28mm}
\begin{center}\textbf{REMARKS.}\end{center}
\begingroup\small
Note [1], p.~478, on adjusting the heliotrope is taken from a handbook. Note
[2], p.~479, dated 2~May 1843, is taken from several loose sheets. For the
heliotrope, see, besides the preceding reprints from the Göttinger gelehrten Anzeigen, the Astronomischen Jahrbuch,
the Astronomischen Nachrichten and the letters to \textsc{Olbers} and \textsc{Schumacher} printed here, the letters
printed earlier to \textsc{Bessel} of 26~December 1821 and 15~November 1822,
and to \textsc{Gerling} of 7~November 1822, 11~August, 1~and 5~September 1823, as well as the two publications
on the Hanover triangulation in the Astronomischen Nachrichten and the report to the Hanoverian Cabinet
Ministry for 1821 (pp.~349/351, 355, 381, 382/389, 397, 400 and 407/409).

At the beginning of October 1818, \textsc{Gauss}, together with \textsc{Schumacher}, had made connecting observations
to the latter's southern triangulation stations from Lüneburg (cf.\ p.~396). His observations
are entered in a logbook of the observatory. With the measurements for the angle Hamburg-Hohenhorn he remarked:

``Hamburg difficult to see; the western window lit by the sun interfered with sighting.''

Later \textsc{Gauss} added:

``N.B. This experience first gave occasion to the invention of the heliotrope in the autumn of 1820.''

Of the two heliotrope designs, \textsc{Gauss} preferred the second, according to a letter to \textsc{Schumacher}
of 30~March 1823 (cf.\ also the beginning of the letter to \textsc{Bohnenberger}, p.~364), ``because
it is more convenient to use, the adjustment is somewhat simpler, and the larger mirror surface (which can
easily be reduced by covering it if necessary) is welcome in some cases; the second heliotrope is also
somewhat cheaper.''\ (The latter cost 125, the heliotrope of the first design
145 thalers in convention currency.) The heliotrope of the second design is depicted on the plate on p.~477. A description of the heliotrope
of the first and older design was given by \textsc{Poggendorff} in his Annalen der Physik
und Chemie, volume XVII 1829, p.~83, and by \textsc{Helmert} in the Bericht über die wissenschaftlichen Apparate
auf der Londoner internationalen Ausstellung 1876, pp.~169/170. A circular disk capable of rotating about its
horizontal diameter $AB$ carries at its centre $C$ a vertical axis about
which the telescope $HD$ can rotate. In a sleeve $E$ between $C$ and the
eyepiece end $H$, at distance $CE=CA$, this telescope receives the stem $AG$
of a mirror $F$. The mirror is perpendicular to that stem and rotates about an axis
normal to the disk at $A$ when the telescope rotates about the axis at $C$.
Since the angle $CAE=\frac12 DCA$, it follows that
\par\endgroup
\begin{center}
\begin{tikzpicture}[x=14mm,y=14mm,line width=.45pt,every node/.style={font=\small,inner sep=1pt}]
\draw (0,0) circle (1);
\draw (-1,0)--(1,0);
\draw[<-] (-1.25,.83)--(1.18,-.79);
\draw (-1,0)--(1.21,-.65);
\draw[line width=.8pt] (-1.08,-.29)--(-.92,.23);
\draw[densely dashed,->] (-1,0)--(-2.18,0);
\draw[densely dashed] (-2,.67)--(-1,0);
\draw[->] (-1.62,.42)--(-1.37,.25);
\node[above right] at (-1.25,.83) {$D$};
\node[above right] at (-1,0) {$A$};
\node[above] at (0,0) {$C$}; \node[right] at (1,0) {$B$};
\node[above left] at (.83,-.55) {$E$};
\node[below left] at (-1.08,-.20) {$F$};
\node[above right] at (1.21,-.65) {$G$};
\node[below] at (1.18,-.79) {$H$};
\end{tikzpicture}
\end{center}
\vfill\noindent\hfill61*

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 484}\hfill{\small\textbf{REMARKS.\quad HELIOTROPE.}}\hfill\null\par\medskip
\begingroup\small
\noindent when the telescope $HD$ is pointed at the sun, the mirror $F$ will reflect the light in the direction
$CA$. To bring the object to which light is to be sent into this direction, the instrument, whose horizontal
axis $AB$ is supported by a column rising from a tripod, is set up so that the object appears in the
telescope $HD$ when the latter is parallel to the axis $BA$.
To keep the mirror from obstructing this observation, it was fastened to a ring.

In 1821 \textsc{Gauss} had only one heliotrope in use (cf.\ pp.~349 and 390), in 1822 and 1823 he had 3 each
year (cf.\ pp.~355 and 470), and in 1824 and 1825 he had 4 each year (according to the work reports).
To operate them, in addition to the three regular assistants for the arc measurement (\textsc{Müller}, \textsc{Hartmann} and
\textsc{J.~Gauss}), he had two others at his disposal in 1824 (the student \textsc{Klüver}, who was supplied by the city of Bremen,
and the student \textsc{Baumann}), and only one assistant (\textsc{Klüver}) in 1825.
\par\hfill\textsc{Krüger.}\par\endgroup
\vspace{20mm}
\begin{center}\rule{40mm}{.4pt}\end{center}

\clearpage
\vspace*{40mm}
\begin{center}{\Large\bfseries MEASUREMENT ERRORS.}\end{center}
\clearpage\null\clearpage
\vspace*{14mm}
\begin{center}
{\Large\bfseries POSTHUMOUS PAPERS AND CORRESPONDENCE.}\par\vspace{10mm}
[On the instruments required for the country's triangulation.]
\end{center}
.\ .\ .\ .\ .\ .\ In an extensive trigonometrical survey, instruments of different ranks
for measuring angles indeed have to be used for the various operations. The rank
is determined by the greater or lesser precision attainable with each instrument,
which depends less on the degree of perfection of its workmanship than on the
dimensions of the instrument. Many gradations might be made here, but I limit
myself to a ranking in 3 classes.

The theodolites of 12 inches diameter made in Munich can be used for the
finest angular measurements on the Earth. I assign to the second rank the
repeating theodolites of 8 inches diameter from the \textsc{Reichenbach-Ertel}
workshop. These serve for secondary measurements. For still more subordinate
measurements and for reconnaissance, still smaller theodolites of the third
rank suffice, and if need be the repetitions can be omitted.

A theodolite of the first rank \textls[120]{could} indeed be used for
\textls[120]{all} operations, even subordinate ones. The reason this is not generally done is partly
to spare the larger instruments, partly because they are by nature more
difficult to transport and require far more preparations when set up.

In the arc measurement proper, which initially served a purely scientific
purpose, I used only one first-rank theodolite and a

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 488}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\noindent couple of third-rank ones for reconnaissance. I took sole responsibility for all the measurements with the former.

\par\noindent\hspace*{\parindent}In the new undertaking, which concerns the geography of the country more directly and requires a great many secondary and tertiary measurements, several theodolites of the second and third ranks will therefore also be in constant use. Captain \textsc{Müller} used a second-rank theodolite (which the observatory has owned since 1813) last summer, in fact making his first practice observations with it. Lieutenant \textsc{Hartmann} himself owns another (though it is not entirely satisfactory), with which he made his measurements last year. My son used an English third-rank theodolite, which was likewise not particularly good and frequently went out of adjustment. If another second-rank instrument had been available, he could have used it to advantage.

\par\noindent\hspace*{\parindent}I had already ordered a more suitable third-rank theodolite in Munich in the spring of 1828. It arrived in the autumn, cost only a very small sum, and will nevertheless be much more useful for subordinate work and for reconnaissance than the English one mentioned above. Captain \textsc{Müller} acquired a similar one at the same time through my intervention. Reconnaissance work is therefore adequately provided for as long as the staff is not increased.

\par\noindent\hspace*{\parindent}For measurements of the second rank, however, there have so far been far too few instruments available. I therefore ordered another 8-inch theodolite as early as the autumn, and delivery has at least been promised for April of this year.

\par\noindent\hspace*{\parindent}As for the first-rank measurements, which I have taken entirely upon myself so far, I hope it will later be possible to train the other officers gradually in such finer work as well. It will then be most desirable and beneficial to the work if at least two suitable instruments can be used for it. Besides ordering the 8-inch theodolite last autumn, I would therefore have placed an order for a 12-inch one at the same time, had I not already had the prospect of obtaining such a 12-inch theodolite by other means,

\par\clearpage
\noindent\null\hfill{\small\textbf{MEASUREMENT ERRORS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 489}\par\medskip
\noindent without drawing on the funds for the survey. I knew, namely, that there was a wish to obtain such an instrument for the General Staff Academy. After making several inquiries about this with Mr. \textsc{Ertel} in Munich, I did in fact order such a 12-inch theodolite in Munich at the request of Lieutenant Colonel \textsc{Prott}. It will hopefully be completed in the course of the summer and then be of use in the hands of Captain \textsc{Müller} once he has had the necessary practice.

\par\noindent\hspace*{\parindent}The Munich prices for instruments of this kind are, incidentally, extremely moderate. The 12-inch theodolite, which I have used since 1822 for all the angular measurements in the arc measurement, cost only 800 gulden (light gold). The 8-inch instrument mentioned above (admittedly \textls[120]{somewhat} worn over the 16 years but still very useful) cost 400 gulden at the time. The two of similar dimensions now on order for the General Staff Academy and the trigonometric survey, respectively, will each be considerably less expensive, since I specified a simpler design in several respects (without compromising the \textls[120]{essential point}).

\par\noindent\hspace*{\parindent}In a very large undertaking it is certainly very advantageous to be able to employ a substantial number of theodolites, for quicker progress and proper coordination and thus even with regard to the overall costs. According to a private report, 160 theodolites will be in use in France next summer. Given our small country and the limited staff available for the trigonometric measurements who have already gained some practice, however, I believe we can make do for the present at least with the instruments we have and those now being made. Furthermore, as I had the honour of telling you in person, a trigonometric survey is also planned in the Duchy of Brunswick, for which I have already ordered a 12-inch theodolite. It will probably be possible to arrange these surveys so that they fit together and support one another to their mutual advantage.
\begin{center}\rule{3.5cm}{.4pt}\end{center}
\noindent\makebox[0pt][l]{\small IX.}\makebox[.86\linewidth][r]{62}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 490}\hfill{\small\textbf{CORRESPONDENCE.}}\hfill\null\par\bigskip
\begin{center}{\large [On Measurement Errors.]}\par\bigskip
{\large\textsc{Gauss} to \textsc{Olbers}.\quad Gnarrenburg, July 1825.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace I look back with some dissatisfaction on my 5 years of measurements. As I near the end of them, I find myself in much the same situation and with much the same feelings as many, perhaps most people may have about their life on earth as they approach its end. I feel that there might have been much more satisfaction if I could have begun again with the experience I had gathered, which had come to maturity and clarity only late, with fresh strength and with the appreciation I had acquired of many things. As regards the measurements, I am now convinced of the following.

\par\noindent\hspace*{\parindent}1) A theodolite built like mine gives all angles too small, on average by an amount that is indeed very small but, given the instrument's excellence in other respects, can still be specified very precisely if one observes \textls[120]{only under favourable} conditions. This amount is almost independent of the magnitude of the angles. It almost seems that the \textls[120]{first} turn is chiefly responsible for it, the pivot having been held to some degree, as if by suction. The amount may of course increase as the instrument wears. My measurements at Jever, designed ex professo to determine this amount as well, give $0\overset{\prime\prime}{,}4$, and I do not believe this figure is off by $0\overset{\prime\prime}{,}1$. Unfortunately, my earlier measurements offer no means of determining it so conclusively. Although I suspected the existence of this source of error from the very beginning, I thought it too small to be treated otherwise than as $=0$. Had I been conducting a survey of the country instead of an arc measurement and thus had more frequent opportunity for a Gyrus horizontis, I would undoubtedly have given up this view sooner. Next winter I shall try to determine the amount for each year as well as I can. I am now convinced that if, first, this amount is always taken into account, if, second, all measuring is suspended when the circumstances are unfavourable, and if, third, the other two circumstances still to be mentioned are heeded, then measurements on heliotrope light can attain an almost incredible precision from which I

\par\clearpage
\noindent\null\hfill{\small\textbf{MEASUREMENT ERRORS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 491}\par\medskip
\noindent now unfortunately remain much further removed. An analysis of the measurements made in Göttingen in 1823 gives me the above amount $=0\overset{\prime\prime}{,}140$, though only with a weight of 47 repetitions. Even then the probable error is only almost exactly $\pm0\overset{\prime\prime}{,}140$, so that one can wager 1 to 1 that the amount lies within the limits $0$ and $+0\overset{\prime\prime}{,}28$. The measurements on the Timpenberg in 1823 gave the amount $+0\overset{\prime\prime}{,}070$ with weight 28. If they may be combined, the value for 1823 would be
\[
+0\overset{\prime\prime}{,}114\ \text{with weight }75.
\]
\par\noindent\hspace*{\parindent}I shall work through all the stations in turn and then take the effect into account in the calculation.

\par\noindent\hspace*{\parindent}2) One should observe only under favourable conditions, when the air does not shimmer, no wind shakes the instrument, and the mounting is quite solid. Admittedly there will then often be weeks in which one cannot observe at all, and rarely will one observe for more than 1--2 hours on any one day, high mountain stations perhaps excepted. On the other hand, 50 such measurements are worth more than 500 made under unfavourable conditions. \textls[120]{Our} instruments, if their excellence is \textls[120]{fully} put to use, are actually too good for the usual state of the atmosphere. The errors from shimmer in the air are ten times as great as the unavoidable ones due to the instrument. The same probably applies to astronomical observations.

\par\noindent\hspace*{\parindent}3) Whenever possible, the heliotrope lights should appear completely unobstructed. Where that is impossible, one should sight \textls[120]{never between the threads}, but always on one of them. Otherwise the bias of the bisection can produce an error that acts in the same direction and may rise to $1\frac12$ to $2''$. I have always suspected that such an error could arise, but without the experience at Langwarden I would never have believed it was so large. I often sighted \textls[120]{on} the thread in the past, though almost only where the light appeared unobstructed, and in that case I never found a marked difference. I therefore abandoned that way of observing --- which I \textls[120]{now} regret --- because it was much more troublesome for me, and I believed, certainly with good reason in \textls[120]{general}, that I could not sight as precisely on the threads as between them.

\par\noindent\hspace*{\parindent}4) Even so, I am convinced that instances of lateral refraction
\par\medskip\noindent\makebox[.86\linewidth][r]{62\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 492}\hfill{\small\textbf{CORRESPONDENCE.}}\hfill\null\par\medskip
\noindent do occur, acting in a constant direction at the time of day suitable for observing, when the light passes close by trees, etc. The circumstances listed above under 1) to 3) are not strong enough in several triangles to explain the large anomalies in the sum of the angles. In the triangle Garlste-Lehe-Varel, for example, where the sum of the errors is $4\overset{\prime\prime}{,}9$, they could hardly account for more than $1\frac12$ to $2''$, and the remainder is still much too large to be ascribed to irregular measurement errors. Much to my displeasure, such a lateral refraction certainly also occurs on the side Brillit-Lehe, with the effect that here too the angles come out too small. The very costly cut through the trees originally went too far to the left. It was widened a little more so that Lehe became visible here, but so close to the right-hand wall that there is certainly lateral refraction. I shall try to have some projecting branches with dense foliage located and removed. It is uncertain, however, whether they will be found, and even then the line of sight will still pass very close to the right-hand wall. Unfortunately the angle at Lehe has in any event very probably been strongly affected by this already, and I would be reluctant to go back there unless it were possible to make Bremervörde, which is said to be visible at Lehe, visible at Brillit and at Zeven. Unfortunately, besides fruit trees, a farmhouse also appears to stand in the direction Brillit-Bremervörde, though I do not yet know this for certain, since I still have no means of specifying the azimuth with any confidence. Otherwise I am sure this new connection would shed a great deal of new light. The angle at Brillit between Zeven and Bremen seems likely to improve by $2''$, i.e. to increase, bringing the sum of the errors from $4\frac12{}''$ down to
\begin{center}
\begin{tikzpicture}[x=.0055cm,y=-.0055cm,line width=.55pt,line cap=round,line join=round,
 every node/.style={font=\small\itshape,inner sep=1pt}]
\path[use as bounding box] (0,0) rectangle (930,700);
\coordinate (Lehe) at (168,78); \coordinate (Voerde) at (541,136);
\coordinate (Brillit) at (452,239); \coordinate (Zeven) at (658,364);
\coordinate (Garlste) at (267,416); \coordinate (Bremen) at (340,626);
\draw (Lehe)--(Voerde)--(Zeven)--(Bremen)--(Garlste)--(Lehe)
 (Lehe)--(Brillit)--(Zeven) (Voerde)--(Brillit)--(Garlste) (Brillit)--(Bremen);
\foreach \v in {Lehe,Voerde,Brillit,Zeven,Garlste,Bremen}
 \draw[fill=white] (\v) circle[radius=1.4pt];
\node[anchor=south west] at (178,70) {Bremerlehe};
\node[anchor=south west] at (558,148) {Bremervörde.};
\node[anchor=east] at (434,240) {Brillit};
\node[anchor=west] at (676,354) {Zeven};
\node[anchor=east] at (246,439) {Garlste};
\node[anchor=north west] at (330,638) {Bremen};
\end{tikzpicture}
\end{center}
\noindent $2\frac12{}''$. But this remainder, too, certainly cannot be ascribed entirely to measure-

\par\clearpage
\noindent\null\hfill{\small\textbf{MEASUREMENT ERRORS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 493}\par\medskip
\noindent ment errors. In Bremen in particular, error 1) above is almost completely eliminated by measuring forwards and backwards, and the manner of sighting can also have little effect, since, given the considerable distance and the usual invisibility of the towers, the lights appeared virtually unobstructed.\par
\noindent .\ .\ .\ .\ .\ .
\begin{center}{\large\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 14 August 1825.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Significant anomalies in my measurements have caused me great trouble this summer. I am now convinced that strong lateral refractions can occur in flat country when the light passes very close over or beside woodland and that in the hours suitable for measuring they always act in one direction. But it is just as certain that they have combined with other sources of error that I have now fairly well traced. The following two in particular.\quad 1) Sighting heliotrope light \textls[120]{between} the threads, especially when the light is faint, is unsuitable if it is not unobstructed but is, for example, off centre in the lantern of a tower that is itself fairly clearly visible. Constant errors of more than $2''$ can thus arise. Since becoming convinced of this, I have always sighted \textls[120]{on} one thread in such cases and have thereby obtained a considerable reduction in some of the anomalies.\quad 2) Theodolites built like ours decidedly give all angles too small, and the mean value of the error (which seems to depend little on the magnitude of the angle) can be determined very precisely, but may keep increasing as the instrument wears. At Brillit I found $0\overset{\prime\prime}{,}723$, with a probable error that will be under $0\overset{\prime\prime}{,}1$. At Jever I had only about $0\overset{\prime\prime}{,}5$. I am not yet sure whether the main source of the error lies in the graduated-circle clamp (particularly the ball), in the sleeve that carries the lower telescope, or in the screw that holds the sleeve against the base of the instrument. The last of these is fairly worn on my instrument, and to make some trials I am now having the graduated-circle clamp attached directly to the base of the instrument, in which case I shall remove the lower telescope altogether. I consider it not only useless where one has a solid mounting but detrimental, inasmuch as its sleeve, which serves as an intermediate part in fastening the

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 494}\hfill{\small\textbf{CORRESPONDENCE.}}\hfill\null\par\medskip
\noindent graduated circle to the base, multiplies the risk of the graduated circle moving when it is assumed to be fixed. I would have liked very much to speak to you at some length about these matters and to exchange my experiences and views with yours.
\par\bigskip
\begin{center}{\large\textsc{Gauss} to \textsc{Bessel}.\quad Göttingen, 29 October 1843.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace This concerns a finding that has often troubled me, namely that theodolites built to \textsc{Reichenbach}'s design tend to give all angles too small. Perhaps you have had similar experiences, which I would gladly compare with my own.

\par\noindent\hspace*{\parindent}For my angular measurements in the arc measurement from 1821 to 1823 and for the subsequent extension of my triangles in 1824 and 1825, I used two different 12-inch theodolites (verniers reading to $4''$, magnification about 35 times). The one, which \textsc{Schumacher} lent me, was made by \textsc{Reichenbach} himself and I used it only in 1821. The other, made by \textsc{Ertel}, was exactly like it and belongs to the observatory. I used it from 1822 to 1825. I did not notice the phenomenon at all with the first instrument, or with the second in the first three years or in early 1825. It was only in the latter half of the measurements that I noticed it, on a small scale, to be sure, but so distinctly that there could be no doubt about it. An explanation, at least of the principal source, is indeed close at hand. For brevity I call the two objects $A$, $B$ and assume that $B$ lies to the right of $A$ and that the first sighting is always at $A$ and the second at $B$. After taking a reading and setting the instrument on $A$, one unclamps the alidade and moves it to reach $B$. The assumption that the circle itself remains \textls[120]{absolutely} fixed during this motion is precarious, however. If there is the slightest play, imperceptible in itself, the turning of the alidade will carry the circle round a little in the same direction (from left to right). The difference of the readings will therefore give too small an angle. No matter how many repetitions there are, the final result will always remain too small.

\par\noindent\hspace*{\parindent}Once I had recognised this, I adopted the expedient (at Jever) of always adding to a number of repetitions made in the usual way

\par\clearpage
\noindent\null\hfill{\small\textbf{MEASUREMENT ERRORS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 495}\par\medskip
\noindent an equal number in which I\ \raisebox{1.5ex}{\scriptsize.}\ moved the alidade from right to left through the supplement to $360^\circ$. All the angles now invariably came out larger than before, and the difference, averaging about 2 arcseconds, seemed to depend either not at all, or at least not perceptibly, on the magnitude of the angles. The mean of the two results could therefore be taken as the true value of the angle, and indeed all the results obtained in this manner, at this station as well as at the others, were entirely satisfactory. Thus the theodolite in its condition at that time appeared to give all angles measured in the usual way about one arcsecond too small.

\par\noindent\hspace*{\parindent}The motion of the entire circle from the first reading to the first\linebreak
sighting, and subsequently from the \begin{tabular}[c]{@{}c@{}}2.\\4.\\6.\end{tabular}\ etc. to the \begin{tabular}[c]{@{}c@{}}3.\\5.\\7.\end{tabular}\ etc. sighting, was always from\linebreak
right to left (through the angle $<180^\circ$). It is at least conceivable that an effect in a constant direction may occur here too. If part of the play is in the adjusting screws, nuts or balls, a slight shift of the reading may also occur while the whole circle is turning, owing to the friction of the alidade pivot on the springs supporting it from below. This would have exactly the opposite effect and would thus help to increase the angles. I assumed, however, that this effect was imperceptible. It would take a very great deal of time to settle the matter a posteriori. I need hardly mention that I \textls[120]{always} made sure the adjusting screws did not turn too freely.

\par\noindent\hspace*{\parindent}It must undoubtedly be due to play somewhere, but it is hard to ascertain \textls[120]{where} chiefly. I subsequently had this theodolite modified to remove any play that could conceivably occur in the turning motion by which the check telescope is moved. I discarded the check telescope altogether, as it is wholly useless with a firm mounting, and had the arm bearing the circle clamp fastened directly to the base with strong angle brackets. However, too few measurements have been made with the instrument \textls[120]{after} this change for its effect to be judged with certainty.

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 496}\hfill{\small\textbf{CORRESPONDENCE.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}For the later measurements from 1828 to 1843 my officers used three other theodolites.
\par\noindent\hspace*{\parindent}1) \textsc{Hartmann} used an 8-inch \textsc{Reichenbach} theodolite, which the observatory had owned since 1813.
\par\noindent\hspace*{\parindent}2) \textsc{Müller} used a 12-inch \textsc{Ertel} theodolite belonging to the Hanoverian General Staff (I procured it), very similar to the one above but without a vertical circle or a check telescope.
\par\noindent\hspace*{\parindent}3) My son used an 8-inch \textsc{Ertel} theodolite, also without a vertical circle or a check telescope but with a telescope of exactly the same power as No. 2. The vernier in this one reads to $10''$.

\par\noindent\hspace*{\parindent}The phenomenon did not become apparent in No. 1. The instrument was used for only a couple of years, and the results for the angles were always very good indeed. The telescope has weaker optical power, but \textsc{Hartmann} always fitted another, more powerful telescope of his own. I mention this circumstance only to explain why \textls[120]{this} theodolite was no longer used afterwards.

\par\noindent\hspace*{\parindent}I am writing about No. 2 from memory alone and cannot say exactly at this moment \textls[120]{when} the phenomenon began to appear. If I am not mistaken, there was no particular trace of it in the first years, but in later years it was unmistakable and at least twice as large as in the instrument I used. That theodolite was often taken apart and cleaned and, if I recall correctly, was also fitted with new adjusting screws by \textsc{Hohnbaum} in Hanover, without eliminating the error. I always strongly recommended the above-mentioned remedy to the late \textsc{Müller}, but I do not think he always applied it consistently.

\par\noindent\hspace*{\parindent}With No. 3 my son made \textls[120]{very} extensive measurements in the years 1829, 1830, 1831, 1833. The angles (incidentally, \textls[120]{all} combinations between all principal directions are generally measured at every station, as you can also see from \textsc{Gerling}'s work) always agreed to my complete satisfaction, at least as well as or almost better than \textsc{Müller}'s with No. 2, and the error at any rate did not appear to any appreciable degree.

\par\noindent\hspace*{\parindent}From 1834 this theodolite was used for about 5 or 6 years at the magnetic observatory, and later at times by \textsc{Goldschmidt} for angular measure-

\par\clearpage
\noindent\null\hfill{\small\textbf{MEASUREMENT ERRORS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 497}\par\medskip
\noindent ments, but these were of too minor a nature for the above error to have come into question.

\par\noindent\hspace*{\parindent}My son used this same theodolite No. 3 again last summer for principal angles. At the stations where most of the angles were measured (towers in Hamburg and Stade), the circumstances were extremely unfavourable in many respects. Nevertheless, the presence of that negative error, now probably amounting to 3 to $4''$, was quite unmistakable. The theodolite had been cleaned and inspected here before being sent out, and no play whatever had been noticed. My son found, however, that the end of the circle's adjusting screw was fairly worn, so the observations of the first days, when this had gone unnoticed, were discarded. Later the use of this part of the screw was carefully avoided, and no play could be detected in it. I shall now have the theodolite brought back here and try to see whether modifications can remedy the error or at least its effect. I shall have new clamp jaws made. I have yet to decide whether to have entirely new screws made with their fittings, for fear of going from bad to worse. Since you yourself have received a small theodolite from \textsc{Meyerstein}, I ask you to examine precisely \textls[120]{this} part of the work with great care and tell me your findings in confidence. I also have an idea for a remedy that will admittedly leave the error (a hidden looseness) in place but may, I hope, render it harmless.

\par\noindent\hspace*{\parindent}As you know, the pivot of the alidade and the bushing for that pivot, which is itself the pivot of the graduated circle, are each supported from below on separate springs. I intend to have these springs modified so that their tension can be increased or decreased easily and instantly at will. During the measurements the tensions are then to be alternated systematically, so that when the alidade is turned, the springs supporting its pivot are under strong tension and the springs supporting the bushing are under almost none, and the reverse when the whole circle is turned. \textsc{Meyerstein} thinks that he can arrange such a change quite suitably, and I expect a great deal from it. The only pity is
\par\medskip\noindent\makebox[0pt][l]{\small IX.}\makebox[.86\linewidth][r]{63}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 498}\hfill{\small\textbf{CORRESPONDENCE.}}\hfill\null\par\medskip
\noindent that at my observatory no really suitable setup can be obtained for such trial measurements, that few suitable objects are visible, and finally that winter is unfavourable to my very sensitive constitution. I will at least try what is within my powers, however.

\par\noindent\hspace*{\parindent}If you should happen to have had similar experiences yourself and undertaken various related trials as a result, you would much oblige me by communicating them. It is indeed a vital question for theodolites of this construction. In \textsc{Borda} circles the error cannot occur at all by virtue of the principle of construction. There is no reason why moving the alidade should displace the lower telescope \textls[120]{relative to the graduated} circle, and moving the whole circle likewise does not displace the alidade relative to the graduated circle. Theodolites can be built on the same principle, but then they are quite different instruments from \textsc{Reichenbach}'s. Unless I am mistaken, \textsc{Schumacher} has one of this kind by \textsc{Gambey} (in which case the lower telescope plays a quite different role), but I do not know the details of the arrangement.\enspace .\ .\ .\ .\ .\ .

\par\noindent\hspace*{\parindent}It is striking how things put down on paper make a different impression from the one they make when one only thinks them through. On looking over the preceding lines again quickly, it seems to me that one circumstance must appear more important to an impartial reader who has had no experience of his own than I myself have hitherto thought it. This is that \textls[120]{at first} none of the theodolites showed the phenomenon at all, or at least not perceptibly. Some kind of \textls[120]{wear} must therefore be at work, and I will probably have new screws, nuts, and balls made in any case, even though, as I said, no play can be detected in these parts individually. I will try, however, whether a \textls[120]{much more powerful} telescope might already reveal something of such play in individual parts.

\par\bigskip
\begin{center}{\large\textsc{Gauss} to \textsc{Bessel}.\quad Göttingen, 15 August 1844.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace The subject on which I last corresponded with you, namely the tendency of repeating \textls[120]{theodolites} to give angles

\par\clearpage
\noindent\null\hfill{\small\textbf{MEASUREMENT ERRORS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 499}\par\medskip
\noindent that are too small, continued to trouble me greatly last winter. The cause can only be that the circle does not remain absolutely fixed during those manipulations of the alidade in which it is assumed to remain fixed. The alterations I had made have, however, proved very effective, both in the extremely numerous trial measurements I made myself from January through March and in the actual use my son continues to make of the instrument. Some of last year's results were so poor that they had to be discarded altogether, whereas this year's are all as good as can be expected from an instrument of this size. The main alteration is that the alidade pivot and its bushing (which in turn forms the pivot of the graduated circle) are each supported by a spring so arranged that either supporting spring can be tensioned or slackened independently of the other at will and at once (wholly or in part). In use there is then a constant \textls[120]{systematic} alternation between the states of these springs, so that, counting everything, 19 operations are required for each repetition (including the reading). Yet one learns the sequence of these operations so mechanically that one can work almost as quickly as with the usual arrangement.
\par\bigskip
\begin{center}\rule{2.6cm}{.4pt}\end{center}
\vspace{1.2cm}
{\small
\begin{center}REMARKS.\end{center}
\par\noindent\hspace*{\parindent}The note on the instruments used in the Hanover arc measurement and land survey, and on those still required for the latter, is taken from a report by \textsc{Gauss} of 21 March 1829 to Privy Cabinet Councillor \textsc{Hoppenstedt}, held in the Gauss archive.
\par\noindent\hspace*{\parindent}In connection with the preceding letters to \textsc{Olbers}, \textsc{Schumacher}, and \textsc{Bessel}, printed from the originals, compare the station adjustment for Brillit, pp. 265/267, and a remark by Professor \textsc{Goldschmidt}, p. 289.
\par\noindent\hfill\textsc{Krüger.}\hspace*{1em}\par}
\vspace{1cm}
\begin{center}\rule{3.5cm}{.4pt}\end{center}
\par\medskip\noindent\makebox[.86\linewidth][r]{63\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 500}\hfill{\small\textbf{CORRESPONDENCE.}}\hfill\null\par
\vspace*{3.2cm}
\begin{center}
{\LARGE CORRESPONDENCE AND POSTHUMOUS PAPERS.}\par
\vspace{1.5cm}
{\large [Calculation of the mean reading error including graduation error\par in the theodolite.]}\par
\bigskip\bigskip
{\large [1.]}\par\medskip
{\large\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 17 April 1844.}
\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace I must reserve for another occasion writing to you about another check on theodolite observations by calculation (the purpose of which is to determine the mean error of the \textls[120]{readings}, including the graduation error). I made these calculations 19 years ago already, and they gave me much pleasure. For \textls[120]{every} complete set of readings that occurred I calculated $a-b+c-d=l$, where (omitting the degrees) $a$, $b$, $c$, $d$ denote the 4 readings. This $l$ ought (\textls[120]{despite} the eccentricity, indeed despite any variation in eccentricity) to be \textls[120]{constant}. It varies only as a result of errors of reading and graduation. If we put the mean value from very many, $n$, readings $=\lambda$ (which can be found with great precision for a given theodolite from many observations and ought to be invariable), and put $\frac{\Sigma(l-\lambda)^2}{n-1}=kk$, then $\frac12k$ is the mean error to which one is liable in reading one index, and $\frac14k$ the mean error to which one is liable in taking the mean of all 4 indices. Now I find the latter, or $\frac14k$, from complete sets of readings:

\par\clearpage
\noindent\null\hfill{\small\textbf{MEASUREMENT ERRORS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 501}\par\medskip
\begin{center}
\begingroup\GaussNewcommand{\arraystretch}{1.3}\setlength{\tabcolsep}{11pt}
\begin{tabular}{@{\vrule width .8pt\hspace{11pt}}c|c|c@{\hspace{11pt}\vrule width .8pt}}
\noalign{\hrule height .8pt}
[Year & No. of readings & Mean error]\\[4pt]
\hline
1821 & \makebox[2.4em][r]{410} & \makebox[3em][r]{$1\overset{\prime\prime}{,}25$}\\[7pt]
1822 & \makebox[2.4em][r]{717} & \makebox[3em][r]{$1{,}57$}\\
1823 & \makebox[2.4em][r]{449} & \makebox[3em][r]{$1{,}61$}\\
1824 & \makebox[2.4em][r]{843} & \makebox[3em][r]{$1{,}60$}\\
1825 & \makebox[2.4em][r]{609} & \makebox[3em][r]{$1{,}55$}\\
\hline
1822---1825 & \makebox[2.4em][r]{2618} & \makebox[3em][r]{$1{,}58$}\\
\end{tabular}
\endgroup
\end{center}
\par\noindent\hspace*{\parindent}The very close agreement among the years 1822---1825 already suggests that the divergent value for 1821 is not accidental. Indeed, the graduation lines on \textsc{Schumacher}'s theodolite were a little finer than on my own. His dated from the time when \textsc{Reichenbach} still had the workshop himself. Mine was ordered from \textsc{Reichenbach}, but was made by \textsc{Ertel} under his supervision. On my 8-inch instrument (of 1829) the graduation is also appreciably less fine than on the 8-inch instrument by \textsc{Reichenbach} that I acquired in 1813. The former, however, has a \textls[120]{much} better .telescope.

\par\noindent\hspace*{\parindent}I see that after all I have now written to you about the most essential points of this subject, and so merely note, for completeness, a substantial shortcut to that calculation. For $\Sigma l=n\lambda$, hence
\[
\Sigma(l-\lambda)^2=\Sigma ll-2n\lambda\lambda+n\lambda\lambda=\Sigma ll-n\lambda\lambda
\left[=\Sigma ll-\frac{(\Sigma l)^2}{n}\right],
\]
\noindent hence
\[
k=\frac{\Sigma ll}{n-1}-\frac{n}{n-1}\lambda\lambda
\left[=\frac{\Sigma ll}{n-1}-\frac{(\Sigma l)^2}{n(n-1)}\right].
\]
\par\bigskip\bigskip
\begin{center}{\large [2.]}\end{center}
\par\noindent\hspace*{\parindent}To ascertain the errors arising from graduation and reading, all complete sets of readings on the theodolite, 449 in number [from the year 1823], were analysed as follows.

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 502}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}Sum of the readings at the first and third indices minus the sum of the readings at the second and fourth $=l$.
\[
\begin{aligned}
\Sigma l&=+133\\
\Sigma ll&=\phantom{+}18521,
\end{aligned}
\]
\noindent hence the mean value of $l=\left[\frac{133}{449}=\right]+0\overset{\prime\prime}{,}30=\lambda$;
\[
\text{mean value of }(l-\lambda)^2=
\left[\frac{1}{448}\left(18521-\frac{133^2}{449}\right)=\right]41{,}254.
\]
\par\noindent\hspace*{\parindent}Thus the mean error with one vernier, including graduation error:
\[
\left[\frac{\sqrt{41{,}254}}{2}=\right]\pm3\overset{\prime\prime}{,}211.
\]
\par\noindent\hspace*{\parindent}On \textsc{Schumacher}'s theodolite, 410 readings from 1821 gave
\[
\begin{aligned}
\Sigma l&=-1896\\
\Sigma ll&=\phantom{-}18982.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mean value of $l=-4\overset{\prime\prime}{,}62=\lambda$.
\par\noindent\hspace*{\parindent}Mean value of $(l-\lambda)^2=24{,}97$.
\par\noindent\hspace*{\parindent}Mean reading error of one vernier including graduation error $=\pm2\overset{\prime\prime}{,}499$.
\par\bigskip\bigskip
\par\noindent\hspace*{\parindent}In 1822 the theodolite gave, from 717 readings,
\[
\begin{aligned}
\Sigma l&=+212\\
\Sigma ll&=\phantom{+}28433.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mean value of $l=+0\overset{\prime\prime}{,}30=\lambda$.
\par\noindent\hspace*{\parindent}Mean value of $(l-\lambda)^2=39{,}623$.
\par\noindent\hspace*{\parindent}Mean reading error with one vernier including graduation error $=\pm3\overset{\prime\prime}{,}147$.
\par\bigskip\bigskip
\par\noindent\hspace*{\parindent}This result agrees so closely with that of 1823 that we can combine the two. Thus from 1166 readings we have:

\par\clearpage
\noindent\null\hfill{\small\textbf{MEASUREMENT ERRORS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 503}\par\medskip
\[
\begin{aligned}
\Sigma l&=+345\\
\Sigma ll&=\phantom{+}46954\\
\lambda&=+0\overset{\prime\prime}{,}296.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mean value of $(l-\lambda)^2=40{,}216$.
\par\noindent\hspace*{\parindent}Mean error with one vernier $=\pm3\overset{\prime\prime}{,}1708$.
\par\noindent\hspace*{\parindent}The frequencies of the individual values of $l$, disregarding the sign, were as follows:
\begin{center}
\begingroup\GaussNewcommand{\arraystretch}{1.15}\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{\vrule width .8pt\hspace{10pt}}c|c@{\hspace{10pt}\vrule width .8pt\hspace{10pt}}c|c@{\hspace{10pt}\vrule width .8pt\hspace{10pt}}c|c@{\hspace{10pt}\vrule width .8pt}}
\noalign{\hrule height .8pt}
\makebox[0pt][l]{$[$}\makebox[2em]{$l$} & Count & \makebox[2em]{$l$} & Count & \makebox[2em]{$l$} & Count $]$\\[4pt]
\hline
\makebox[.6em][r]{0}\rlap{$''$} & \makebox[1.8em][r]{45} & \makebox[1.2em][r]{6}\rlap{$''$} & \makebox[1.8em][r]{133} & \makebox[1.2em][r]{11}\rlap{$''$} & \makebox[1.2em][r]{38}\\
\makebox[.6em][r]{1} & \makebox[1.8em][r]{106} & \makebox[1.2em][r]{7} & \makebox[1.8em][r]{104} & \makebox[1.2em][r]{12} & \makebox[1.2em][r]{24}\\
\makebox[.6em][r]{2} & \makebox[1.8em][r]{108} & \makebox[1.2em][r]{8} & \makebox[1.8em][r]{82} & \makebox[1.2em][r]{13} & \makebox[1.2em][r]{15}\\
\makebox[.6em][r]{3} & \makebox[1.8em][r]{123} & \makebox[1.2em][r]{9} & \makebox[1.8em][r]{84} & \makebox[1.2em][r]{14} & \makebox[1.2em][r]{9}\\
\makebox[.6em][r]{4} & \makebox[1.8em][r]{113} & \makebox[1.2em][r]{10} & \makebox[1.8em][r]{52} & \makebox[1.2em][r]{15} & \makebox[1.2em][r]{4}\\
\makebox[.6em][r]{5} & \makebox[1.8em][r]{126} &  &  &  & \\
\end{tabular}
\endgroup
\end{center}
\par\noindent\hspace*{\parindent}In 1824 the theodolite gave, from 843 readings,
\[
\begin{aligned}
\Sigma l&=+104\\
\Sigma ll&=\phantom{+}34506\\
\lambda&=+0\overset{\prime\prime}{,}12.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mean value of $(l-\lambda)^2=40{,}966$.
\par\noindent\hspace*{\parindent}Mean error with one vernier including graduation error $=\pm3\overset{\prime\prime}{,}200$.
\par\noindent\hspace*{\parindent}Thus from all 3 years [1822---1824], 2009 readings,
\[
\begin{aligned}
\Sigma l&=+449\\
\Sigma ll&=\phantom{+}81460\\
\lambda&=+0\overset{\prime\prime}{,}2235.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mean value of $(l-\lambda)^2=40{,}518$.
\par\noindent\hspace*{\parindent}Mean error of one vernier $=\pm3\overset{\prime\prime}{,}1827$. The frequencies of the individual values of $l$, disregarding the sign, were as follows:

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 504}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\begin{center}
\begingroup\GaussNewcommand{\arraystretch}{1.15}\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{\vrule width .8pt\hspace{10pt}}c|c@{\hspace{10pt}\vrule width .8pt\hspace{10pt}}c|c@{\hspace{10pt}\vrule width .8pt\hspace{10pt}}c|c@{\hspace{10pt}\vrule width .8pt}}
\noalign{\hrule height .8pt}
\makebox[0pt][l]{$[$}\makebox[2em]{$l$} & Count & \makebox[2em]{$l$} & Count & \makebox[2em]{$l$} & Count $]$\\[4pt]
\hline
\makebox[.6em][r]{0}\rlap{$''$} & \makebox[1.8em][r]{80} & \makebox[1.2em][r]{7}\rlap{$''$} & \makebox[1.8em][r]{191} & \makebox[1.2em][r]{14}\rlap{$''$} & \makebox[1.2em][r]{13}\\
\makebox[.6em][r]{1} & \makebox[1.8em][r]{182} & \makebox[1.2em][r]{8} & \makebox[1.8em][r]{155} & \makebox[1.2em][r]{15} & \makebox[1.2em][r]{6}\\
\makebox[.6em][r]{2} & \makebox[1.8em][r]{185} & \makebox[1.2em][r]{9} & \makebox[1.8em][r]{138} & \makebox[1.2em][r]{16} & \makebox[1.2em][r]{1}\\
\makebox[.6em][r]{3} & \makebox[1.8em][r]{195} & \makebox[1.2em][r]{10} & \makebox[1.8em][r]{101} & \makebox[1.2em][r]{17} & \makebox[1.2em][r]{1}\\
\makebox[.6em][r]{4} & \makebox[1.8em][r]{205} & \makebox[1.2em][r]{11} & \makebox[1.8em][r]{63} & \makebox[1.2em][r]{18} & \makebox[1.2em][r]{---}\\
\makebox[.6em][r]{5} & \makebox[1.8em][r]{217} & \makebox[1.2em][r]{12} & \makebox[1.8em][r]{38} & \makebox[1.2em][r]{19} & \makebox[1.2em][r]{1}\\
\makebox[.6em][r]{6} & \makebox[1.8em][r]{214} & \makebox[1.2em][r]{13} & \makebox[1.8em][r]{23} &  & \\
\end{tabular}
\endgroup
\end{center}
\begin{center}\rule{3.5cm}{.4pt}\end{center}
\par\bigskip
\par\noindent\hspace*{\parindent}On the [\textsc{Borda}] circle, in [1823], 46 complete sets of readings were taken. The results were
\[
\begin{aligned}
\Sigma l&=-174\\
\Sigma ll&=\phantom{-}1534\\
\lambda&=-3\overset{\prime\prime}{,}78.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mean value of $(l-\lambda)^2=19{,}46$.
\par\noindent\hspace*{\parindent}Mean reading error of one vernier including graduation error $=\pm2\overset{\prime\prime}{,}206$.
\par\noindent\hspace*{\parindent}In 1821 the circle gave, with 92 readings,
\[
\begin{aligned}
\Sigma l&=-650\\
\Sigma ll&=\phantom{-}11578\\
\lambda&=-7\overset{\prime\prime}{,}07.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mean value of $(l-\lambda)^2=76{,}767$.
\par\noindent\hspace*{\parindent}Mean reading error of one vernier including graduation error $=\pm4\overset{\prime\prime}{,}381$.
\par\noindent\hspace*{\parindent}In 1822, 137 readings were taken on the circle. These gave
\[
\begin{aligned}
\Sigma l&=-543\\
\Sigma ll&=\phantom{-}6155\\
\lambda&=-3\overset{\prime\prime}{,}96.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mean value of $(l-\lambda)^2=29{,}432$.

\par\clearpage
\noindent\null\hfill{\small\textbf{MEASUREMENT ERRORS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 505}\par\medskip
\par\noindent\hspace*{\parindent}Mean reading error with one vernier including graduation error $=\pm2\overset{\prime\prime}{,}713$.
\par\noindent\hspace*{\parindent}If one allows oneself to combine the measurements of 1822 and 1823, one obtains [with 183 readings]
\[
\begin{aligned}
\Sigma l&=-717\\
\Sigma ll&=\phantom{-}7689\\
\lambda&=-3\overset{\prime\prime}{,}92.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mean value of $(l-\lambda)^2=\left[26{,}812.\right.$
\par\noindent\hspace*{\parindent}Mean reading error with one vernier including graduation error $=\pm2\overset{\prime\prime}{,}589.]$
\par\bigskip\bigskip
\begin{center}\rule{2.6cm}{.4pt}\end{center}
\vspace{1.5cm}
{\small
\begin{center}REMARKS.\end{center}
\par\noindent\hspace*{\parindent}The preceding letter to \textsc{Gerling}, Art. [1], was printed from the original. Art. [2] was taken from an observation notebook for the Hanover arc measurement.
\par\noindent\hfill\textsc{Krüger.}\hspace*{1em}\par}
\vspace{2cm}
\begin{center}\rule{3.5cm}{.4pt}\end{center}

\vfill
\noindent IX.\hfill 64\hspace*{1cm}\par

\par\clearpage
\null

\par\clearpage
\vspace*{4cm}
\begin{center}
{\fontsize{22}{30}\selectfont
REDUCTION OF OBLIQUE\par
ANGLES TO THE HORIZON.\par
OBSERVATIONS BY REPETITION.\par}
\end{center}
\vspace{8.2cm}
\noindent\makebox[.86\linewidth][r]{64\textsuperscript{*}}\par

\par\clearpage\null\clearpage
\begin{center}
{\Large\textbf{\textls[160]{POSTHUMOUS PAPERS.}}}\par\bigskip
{\large [Reduction of oblique angles to the horizon.]}\par\bigskip
{[}1.]\par\medskip
{\large Reduction to the horizon.}
\end{center}
\[
\begin{array}{ll}
{[}A\ .\ .\ .\ .\ .\ .\ .&\text{oblique angle}\\
A+x\ .\ .\ .\ .&\text{horizontal angle}\\
h,\,h'\ .\ .\ .\ .\ .&\text{elevations.}
\end{array}
\]
\noindent Set]
\[
\begin{gathered}
\tfrac12(A+h+h')=s\\
\tfrac12(h+h')=\sigma,\qquad\tfrac12(h-h')=\delta;
\end{gathered}
\]
\noindent [then]
\[
\begin{aligned}
\operatorname{tang}\tfrac12(A+x)
&=\sqrt{\frac{\sin(\frac12A+\delta)\sin(\frac12A-\delta)}{\cos(\frac12A+\sigma)\cos(\frac12A-\sigma)}}\\
&=\sqrt{\frac{\sin(s-h)\sin(s-h')}{\cos s\cos(A-s)}}.
\end{aligned}
\]
\begin{center}[2.]\par\medskip
{\large Reduction of oblique angles to the horizon.}\end{center}
\[
\begin{array}{ll}
A\ .\ .\ .\ .\ .\ .&\text{oblique angle}\\
x\ .\ .\ .\ .\ .\ .&\text{correction}\\
h,\,h'\ .\ .\ .\ .&\text{elevations}
\end{array}
\]
\[
\frac{\operatorname{tang}\frac12A}{4\,.\,206265}(h+h')^2=M,\qquad
\frac{\operatorname{cotang}\frac12A}{4\,.\,206265}(h-h')^2=N.
\]
\noindent Approximate value $x=M-N$.

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 510}\hfill{\small\textbf{POSTHUMOUS PAPERS.}}\hfill\null\par\medskip
\[
\begin{aligned}
\sec\tfrac12x^{\frac13}\,.\,\frac{\sin(A+x)}{\sin(A+\frac12x)}&=\alpha\\[4pt]
\frac{\operatorname{tang}\frac12(A+x)}{\operatorname{tang}\frac12A}&=\beta\\[4pt]
\left(\sec\frac{h+h'}2\right)^{\frac23}&=\mu\\[4pt]
\left(\sec\frac{h-h'}2\right)^{\frac23}&=\nu.
\end{aligned}
\]
\noindent The corrected value is $\displaystyle x=\frac{\alpha\beta M}{\mu}-\frac{\alpha N}{\beta\nu}$.
\begin{center}Example.\end{center}
\noindent Oblique angle measured between Clausberg and Geismar
\[
A=105^\circ27'0\overset{\prime\prime}{,}78,\qquad
\tfrac12A=52^\circ43'30\overset{\prime\prime}{,}39;
\]
\[
\begin{array}{r@{\;}c@{\;}r@{\;}r@{\;}r@{\;}c@{\;}r}
h&=&2^\circ&19'&39\overset{\prime\prime}{,}75&=&8379\overset{\prime\prime}{,}75\\
h'&=&1&4&3{,}17&=&3843{,}17.
\end{array}
\]
\noindent\begin{minipage}[t]{.31\linewidth}\centering
$\begin{array}{r@{\ }r}
h+h'\ .\ .\ .\ .\ .&\underline{4{,}087175}\\
{[}(h+h')^2\ .\ .\ .&8{,}174350\\
\frac{\operatorname{tang}\frac12A}{4\,.\,206265}]\ .\ .\ .&\underline{4{,}202072}\\
M\ .\ .\ .\ .\ .\ .\ .&2{,}376422\\[3pt]
\beta\ .\ .\ .\ .\ .\ .\ .\ .&+477\\
1:\mu\ .\ .\ .\ .\ .\ .&-127\\
\alpha\ .\ .\ .\ .\ .\ .\ .\ .&\underline{-\phantom{1}64}\\
&2{,}376708\\[3pt]
&238\overset{\prime\prime}{,}07
\end{array}$
\end{minipage}\hfill
\begin{minipage}[t]{.31\linewidth}\centering
$\begin{array}{r@{\ }r}
h-h'\ .\ .\ .\ .\ .&\underline{3{,}656728}\\
{[}(h-h')^2\ .\ .\ .&7{,}313456\\
\frac{\operatorname{cotang}\frac12A}{4\,.\,206265}]\ .\ .\ .&\underline{3{,}964958}\\
N\ .\ .\ .\ .\ .\ .\ .&1{,}278414\\[3pt]
1:\beta\ .\ .\ .\ .\ .\ .&-477\\
\makebox[0pt][r]{$-$\qquad}1:\nu\ .\ .\ .\ .\ .\ .&-\phantom{1}17\\
\alpha\ .\ .\ .\ .\ .\ .\ .\ .&\underline{-\phantom{1}64}\\
&1{,}277856\\[3pt]
&18\overset{\prime\prime}{,}96
\end{array}$
\end{minipage}\hfill
\begin{minipage}[t]{.34\linewidth}\centering
$\begin{array}{r@{\ }r}
{[}1:4\,.\,206265]\ .\ .\ .&4{,}083515\\
\operatorname{tang}\tfrac12A\ .\ .\ .\ .\ .\ .\ .&0{,}118557\\
\operatorname{tang}\tfrac12(A+x)\ .\ .\ .&\underline{0{,}119034}\\
{[}\sqrt[3]{\sec\tfrac12x}\ .\ .\ .\ .\ .\ .\ .&0{,}000000\\
\sin(A+x)\ .\ .\ .\ .\ .&9{,}983887\\
\sin(A+\tfrac12x)\ .\ .&\underline{9{,}983951]}\\
M=&237\overset{\prime\prime}{,}91\\
N=&\underline{18{,}99}\\
M-N=&218{,}92
\end{array}$
\end{minipage}
\[
x=+219\overset{\prime\prime}{,}11.\hspace*{.36\linewidth}
\]
\noindent Horizontal angle $=105^\circ30'39\overset{\prime\prime}{,}89$.

\par\clearpage
\noindent\null\hfill{\small\textbf{REDUCTION OF OBLIQUE ANGLES TO THE HORIZON.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 511}\par\bigskip
\begin{center}[3].\par\medskip
{\large Reduction of an oblique angle to the horizon.}\end{center}
\noindent [Let]
\[
\begin{array}{ll}
\alpha\ \text{and}\ \beta\ .\ .\ .\ .\ .\ .&\text{elevations expressed in arcseconds}\\
A\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .&\text{[measured] angular distance}\\
A'=A+r\ .\ .\ .\ .&\text{horizontal angular distance.}
\end{array}
\]
\noindent [Then]
\[
2\sin\tfrac12r=\frac{\sin\frac12(\alpha+\beta)^2\operatorname{tang}\frac12A-\sin\frac12(\alpha-\beta)^2\operatorname{cotang}\frac12A}{\cos\alpha\cos\beta}\,.\,\frac{\sin A}{\sin(A+\frac12r)}.
\]
\noindent [Since the approximation
\[
\sin\tfrac12u=\frac{u''}{2\,.\,206265}\sqrt[3]{\cos\tfrac12u}
\]
\noindent holds, the following scheme can be used to calculate $r$.]
\[
\begin{array}{r@{\ }l}
\mathrm C\log\cos\alpha=&\\
\mathrm C\log\cos\beta=&\\
\log\mathrm{const}=[\log\frac1{4\,.\,206265}=&\underline{4{,}083\,5149-10]}\\
{[}\log c=]&
\end{array}
\]
\noindent\begin{minipage}[t]{.49\linewidth}\centering
$\begin{array}{r@{\ }l}
\log\operatorname{tang}\tfrac12A=&\\
2\log(\alpha+\beta)=&\\
\tfrac23\log\cos\tfrac12(\alpha+\beta)=&\underline{\hspace{2.7cm}}\\
\log a=&\\
a=&
\end{array}$
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}\centering
$\begin{array}{r@{\ }l}
\log\operatorname{cotang}\tfrac12A=&\\
2\log(\alpha-\beta)=&\\
\tfrac23\log\cos\tfrac12(\alpha-\beta)=&\underline{\hspace{2.2cm}}\\
\log b=&\\
b=&
\end{array}$
\end{minipage}
\par\bigskip
\noindent\begin{minipage}[t]{.34\linewidth}\centering $a-b=$\end{minipage}\hfill
\begin{minipage}[t]{.65\linewidth}\raggedleft
$\begin{array}{r@{\ }l}
\log(a-b)=&\\
{[}\log c=]&\\
\mathrm{Corr.}=\left[\log\left\{\sec\tfrac12r^{\frac13}\,.\,\frac{\sin A}{\sin(A+\frac12r)}\right\}=\right]&\underline{\hspace{1.8cm}}\\
\log r=&\\
r=&
\end{array}$
\end{minipage}
\begin{center}\vspace{1cm}\rule{2.7cm}{.4pt}\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 512}\hfill{\small\textbf{REMARKS.}}\hfill\null\par\bigskip
\begingroup\small
\begin{center}\vspace{2cm}\textbf{REMARKS.}\end{center}
\par\noindent\hspace*{\parindent}Note [1] is found in a journal of the observatory, II 1813--1817, note [2] on the last page of a table of logarithms, and note [3] on the last page of \textsc{Gauss}'s copy of »G. F. \textsc{Röslers} Handbuch der praktischen Astronomie für Anfänger und Liebhaber, Erster Theil. Tübingen 1788.«
\par\noindent\hspace*{\parindent}In [2] the original gives the expression for $\alpha$
\[
\alpha=\sec x^{\frac13}\,.\,\frac{\sin(A+x)}{\sin(A+\frac12x)},
\]
\noindent which should read as given above. A few small errors in the numerical example have been corrected.
\par\noindent\hspace*{\parindent}The formula underlying note [2] can be derived as follows. Let $A$ be the oblique angle, $A+x$ the corresponding horizontal angle, and $h$ and $h'$ the elevation angles, so that $90^\circ-h$ and $90^\circ-h'$ are the zenith distances. Then
\[
\begin{aligned}
\text{1)}\quad\cos A&=\sin h\sin h'+\cos h\cos h'\cos(A+x)\\
&=\sin h\sin h'\{\cos\tfrac12(A+x)^2+\sin\tfrac12(A+x)^2\}\\
&\qquad+\cos h\cos h'\{\cos\tfrac12(A+x)^2-\sin\tfrac12(A+x)^2\}\\
&=\cos\tfrac12(A+x)^2\cos(h-h')-\sin\tfrac12(A+x)^2\cos(h+h');
\end{aligned}
\]
\noindent and subtracting from this
\[
\cos(A+x)=\cos\tfrac12(A+x)^2-\sin\tfrac12(A+x)^2,
\]
\noindent gives the equation
\[
\sin\tfrac12x\sin(A+\tfrac12x)=-\cos\tfrac12(A+x)^2\sin\tfrac12(h-h')^2+\sin\tfrac12(A+x)^2\sin\tfrac12(h+h')^2
\]
\noindent or
\[
\text{2)}\quad\sin\tfrac12x\,.\,\frac{\sin(A+\frac12x)}{\sin(A+x)}
=\tfrac12\operatorname{tang}\tfrac12(A+x)\sin\tfrac12(h+h')^2-\tfrac12\operatorname{cotang}\tfrac12(A+x)\sin\tfrac12(h-h')^2.
\]
\par\noindent\hspace*{\parindent}Thus, to a first approximation, if $x$, $h$ and $h'$ are expressed in arcseconds and we set $\rho=\frac1{206265}$, we obtain
\[
\begin{aligned}
x&=\tfrac14\rho(h+h')^2\operatorname{tang}\tfrac12A-\tfrac14\rho(h-h')^2\operatorname{cotang}\tfrac12A\\
\text{3)}\qquad&=M-N.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Since, for small angles, the approximation
\[
\sin u=\rho\,.\,u''\cos u^{\frac13}
\]
\par\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{REDUCTION OF OBLIQUE ANGLES TO THE HORIZON.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 513}\par\medskip
\begingroup\small
\noindent holds, equation (2) gives the more accurate approximation
\[
\text{4)}\quad x=\left(\sec\frac x2\right)^{\frac13}\,.\,\frac{\sin(A+x)}{\sin(A+\frac12x)}
\GaussOldenburgBracePair{\tfrac14\rho\frac{(h+h')^2}{\left(\sec\frac{h+h'}2\right)^{\frac23}}\operatorname{tang}\tfrac12(A+x)
-\tfrac14\rho\frac{(h-h')^2}{\left(\sec\frac{h-h'}2\right)^{\frac23}}\operatorname{cotang}\tfrac12(A+x)}
\]
\noindent or, with the notation at the top of p. 510,
\[
x=\alpha\left\{\frac{\beta M}{\mu}-\frac N{\beta\nu}\right\}.
\]
\par\bigskip\noindent\hspace*{\parindent}The formula in note [3] is a little more convenient to use, since it requires less indirect calculation. It can be derived as follows. By equation (1),
\[
\cos(A+x)=\frac{\cos A-\sin h\sin h'}{\cos h\cos h'};
\]
\noindent hence
\[
\begin{aligned}
\cos(A+x)-\cos A=\frac1{\cos h\cos h'}\bigl\{&(\cos\tfrac12A^2-\sin\tfrac12A^2)(1-\cos h\cos h')\\
&-(\cos\tfrac12A^2+\sin\tfrac12A^2)\sin h\sin h'\bigr\}
\end{aligned}
\]
\noindent or
\[
-\sin(A+\tfrac12x)\sin\tfrac12x=\frac1{\cos h\cos h'}\{\cos\tfrac12A^2\sin\tfrac12(h-h')^2-\sin\tfrac12A^2\sin\tfrac12(h+h')^2\}
\]
\noindent or
\[
\text{5)}\quad\sin\tfrac12x\frac{\sin(A+\frac12x)}{\sin A}
=\frac1{2\cos h\cos h'}\{\operatorname{tang}\tfrac12A\sin\tfrac12(h+h')^2-\operatorname{cotang}\tfrac12A\sin\tfrac12(h-h')^2\}.
\]
\par\noindent\hspace*{\parindent}Putting $\sin u=\rho\,.\,u''\cos u^{\frac13}$ again gives
\[
\text{6)}\quad x=\frac{\rho\left(\sec\frac x2\right)^{\frac13}}{4\cos h\cos h'}\,.\,\frac{\sin A}{\sin(A+\frac12x)}
\GaussOldenburgBracePair{\frac{(h+h')^2}{\left(\sec\frac{h+h'}2\right)^{\frac23}}\operatorname{tang}\tfrac12A
-\frac{(h-h')^2}{\left(\sec\frac{h-h'}2\right)^{\frac23}}\operatorname{cotang}\tfrac12A}
\]
\noindent or, if we also put
\[
\text{7)}\qquad\alpha'=\left(\sec\frac x2\right)^{\frac13}\,.\,\frac{\sin A}{\sin(A+\frac12x)}
\]
\noindent and, as before,
\[
\begin{gathered}
M=\rho\left(\frac{h+h'}2\right)^2\operatorname{tang}\tfrac12A,\qquad N=\rho\left(\frac{h-h'}2\right)^2\operatorname{cotang}\tfrac12A\\
\mu=]\sqrt[3]{\left(\sec\frac{h+h'}2\right)^2},\qquad\nu=\sqrt[3]{\left(\sec\frac{h-h'}2\right)^2}
\end{gathered}
\]
\noindent we obtain
\[
\text{8)}\qquad x=\frac{\alpha'}{\cos h\cos h'}\left\{\frac M\mu-\frac N\nu\right\}.
\]
\begin{flushright}\textsc{Krüger.}\end{flushright}
\par\endgroup
\begin{center}\rule{3.5cm}{.4pt}\end{center}
\noindent\makebox[0pt][l]{\small IX.}\makebox[.86\linewidth][r]{65}\par

\par\clearpage
\begin{center}
{\Large POSTHUMOUS PAPERS AND CORRESPONDENCE.}\par\vspace{1cm}
{\large [Observations by repetition.]}\par\bigskip
{[}1.]
\end{center}
\[
\frac{\text{Probable error of reading}}{\text{Probable error of pointing}}=\frac1k.
\]
\noindent [Let $A$, $B$, $C$,\ .\ .\ .\ be the equally spaced readings.]
\begin{center}Most probable result\end{center}
\noindent from observations
\[
\begin{array}{c@{\qquad\qquad}l}
3&\dfrac{(kk+3)(D-A)+(C-B)}{3kk+10}\\[10pt]
4&\dfrac{(kk+2)(E-A)+(D-B)}{4kk+10}\\[10pt]
5&\dfrac{(k^4+5kk+5)(F-A)+(kk+3)(E-B)+(D-C)}{5k^4+28kk+35}\\[10pt]
6&\dfrac{(k^4+4kk+3)(G-A)+(kk+2)(F-B)+(E-C)}{6k^4+28kk+28}.
\end{array}
\]
\par\noindent\hspace*{\parindent}The coefficients form a recurring series with scale $kk+2$, $-1$.
\par\bigskip\noindent\hspace*{\parindent}If readings are taken only at the beginning and after the first, $(n-1)^{\text{th}}$, and $n^{\text{th}}$ observations [and these readings are $A$, $B$, $Y$, $Z$], then the most probable result
\[
=\frac{((n-2)kk+n)(Z-A)+(n-2)(Y-B)}{n(n-2)kk+nn+(n-2)^2}.
\]
\par\noindent\hspace*{\parindent}Probable error
\[
=\sqrt{\frac{(n-2)k^4+(2n-2)kk+2}{(nn-2n)k^4+(2nn-4n+4)kk}}.
\]

\par\clearpage
\noindent\null\hfill{\fontsize{8.2}{10}\selectfont\textbf{POSTHUMOUS PAPERS AND CORRESPONDENCE.\quad OBSERVATIONS BY REPETITION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 515}\par\medskip
\par\noindent\hspace*{\parindent}The probable .error when readings are taken \textls[120]{only} at the beginning and end is
\[
\sqrt{\frac{nkk+2}{nnkk}};
\]
\noindent by \textsc{Svanberg}'s method,
\[
\frac{60+6(n(n+2)+2)kk}{5n(n+1)(n+2)kk}.
\]
\begin{center}\vspace{.7cm}[2.]\par\bigskip
{\large\textsc{Gauss} to \textsc{Bessel}.\quad Göttingen, 27 January 1819.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace I am now considering some further additions to my theory of least squares. One point concerns the treatment of observations made with repeating instruments. \textsc{Laplace} has recently published a paper on this and, among other things, criticized \textsc{Svanberg}'s procedure. Yet what \textsc{Laplace} says of \textsc{Svanberg}, »c’est un nouvel exemple des illusions auxquelles on est exposé dans ces recherches délicates«, might in a certain sense be applied to that great geometer himself. The procedure of taking the whole arc traversed and simply dividing it by $n$ (which \textsc{Laplace} defends) agrees with the theory of probability only if the reading (and graduation) errors are negligible in comparison with the pointing errors, especially if the number of observations is not very large. \textsc{Laplace} completely ignored \textls[120]{the former} errors. It is very remarkable that if, conversely, the pointing errors are negligible in comparison with the reading and graduation errors, the procedure in accordance with the theory of probability is exactly the same as \textsc{Svanberg}'s. It seems that \textsc{Svanberg} had only the latter errors in mind (which in French instruments may well considerably exceed the pointing errors). If both kinds of error are considered to coexist, the problem seems very difficult, but approached in the right way it is extremely simple and elementary, as you will no doubt see at once. Yet, like Columbus's egg, this way of proceeding may well fail to occur to everyone immediately. I observe more generally that some astronomers, for example \textsc{Lindenau} and \textsc{Littrow}, apply the method
\par\medskip\noindent\makebox[.86\linewidth][r]{65\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 516}\hfill{\small\textbf{CORRESPONDENCE.\quad OBSERVATIONS BY REPETITION.}}\hfill\null\par\medskip
\noindent of least squares without always doing so in its true spirit. For this reason it seems to me that there may be some merit in developing several points of this theory separately. For 12 observations, when the graduation errors are 3 times as large as the pointing errors, the weight of the result is
\[
\begin{array}{l@{\;}c@{\;}l}
\text{by \textsc{Laplace}'s method}&=&4{,}80\\
\text{by \textsc{Svanberg}'s method}&=&7{,}00\\
\text{by the rigorous method}&=&7{,}08,
\end{array}
\]
\noindent with the weight from one observation \textls[120]{without} reading error set $=1$.
\par\noindent\hspace*{\parindent}Merely including the first and eleventh readings would raise the weight under the correct method to 6,26.\ .\ .\ .\ .\ .\ .
\begin{center}\rule{2.7cm}{.4pt}\end{center}
\begingroup\small
\begin{center}\textbf{REMARKS.}\end{center}
\par\noindent\hspace*{\parindent}The note on observations by repetition is written on the last leaf of \textsc{Gauss}'s copy of \textsc{Laplace}'s »Deuxième supplément à la théorie analytique des probabilités, Février 1818«. The letter to \textsc{Bessel} excerpted under [2], printed from the original, also refers to this paper. A theory of observations by repetition, for both equally and unequally spaced readings, was published in 1834 by \textsc{Bessel} (Astronomische Nachrichten, vol. XI, no. 256, pp. 269 ff.).
\par\noindent\hspace*{\parindent}Let the weight of a reading error be 1 and that of a single sighting error be $p$. If readings are taken at regular intervals of $r$ repetitions, then the error equal to the sum of the sighting errors between 2 successive readings has weight $\frac{p}{2r}$. \textsc{Gauss} puts $\dfrac{p}{2r}=\dfrac1{kk}$.
\par\noindent\hspace*{\parindent}Let $x$ denote the angle sought, so that $rx$ is obtained from each set of 2 successive readings. Let the readings themselves be $l_0$, $l_1$,\ldots, $l_n$. Further, let $\mu_1$, $\mu_2$, $\mu_3$,\ldots\ be a sequence of numbers obtained from the recurrence formula
\[
-\mu_{i-1}+g\mu_i-\mu_{i+1}=0,\qquad g=\frac{2r}p+2=kk+2
\]
\noindent subject to the conditions $\mu_0=0$ and $\mu_1=1$. Thus
\[
\begin{array}{r@{\;}c@{\;}l@{\;}c@{\;}l}
\mu_1&=&1&&\\
\mu_2&=&g&=&kk+2\\
\mu_3&=&gg-1&=&k^4+4kk+3\\
\mu_4&=&g^3-2g&=&k^6+6k^4+10kk+4\\
\multicolumn{5}{c}{\text{etc.}}
\end{array}
\]
\par\noindent\hspace*{\parindent}The $\mu$ can be computed directly from the formula
\[
k\sqrt{kk+4}\,.\,\mu_i=u^i-u^{-i};\qquad u=\tfrac12(kk+2+k\sqrt{kk+4}).
\]
\par\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{REMARKS.\quad OBSERVATIONS BY REPETITION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 517}\par\medskip
\begingroup\small
\par\noindent\hspace*{\parindent}If the number of readings is $n=2m$, then in general (according to \textsc{Andrae} and \textsc{Zachariae}, Den danske Gradmaaling, vol. II, 1872, pp. 296 ff.)
\[
x=\frac2p\,.\,\frac{\displaystyle\sum_{\lambda=0}^{m-1}\mu_{m-\lambda}(l_{n-\lambda}-l_\lambda)}{n\mu_{m+1}-(n+2)\mu_m}
\]
\noindent or equivalently
\[
rx=\frac{\displaystyle\sum_{\lambda=0}^{m-1}\mu_{m-\lambda}(l_{n-\lambda}-l_\lambda)}{\dfrac1{kk}\{(nkk+n-2)\mu_m-n\mu_{m-1}\}}.
\]
\par\noindent\hspace*{\parindent}The reciprocal weight of $x$ is
\[
\frac1P=\frac2{pr}\,.\,\frac{\mu_{m+1}-\mu_m}{n\mu_{m+1}-(n+2)\mu_m}
=\frac{kk}{rr}\left(\frac1n+\frac1n\,.\,\frac{2\mu_{\frac n2}}{(nkk+n-2)\mu_{\frac n2}-n\mu_{\frac n2-1}}\right).
\]
\par\noindent\hspace*{\parindent}Thus if we set
\[
(nkk+n-2)\mu_m-n\mu_{m-1}=kkM,
\]
\noindent then
\[
\frac1P=\frac{kk}{rr}\left(\frac1n+\frac{2\mu_m}{nkkM}\right)
=\frac1{rrM}((kk+1)\mu_m-\mu_{m-1})=\frac1{rrM}(\mu_{m+1}-\mu_m).
\]
\par\noindent\hspace*{\parindent}And if the number of readings is $n=2m+1$, then
\[
x=\frac2p\,.\,\frac{\displaystyle\sum_{\lambda=0}^{m}(\mu_{m-\lambda+1}+\mu_{m-\lambda})(l_{n-\lambda}-l_\lambda)}{n\mu_{m+2}-2\mu_{m+1}-(n+2)\mu_m}
\]
\noindent or
\[
rx=\frac{\displaystyle\sum_{\lambda=0}^{m}(\mu_{m-\lambda+1}+\mu_{m-\lambda})(l_{n-\lambda}-l_\lambda)}{\dfrac1{kk}\{(nkk+2n-2)\mu_{m+1}-2(n+1)\mu_m\}}.
\]
\par\noindent\hspace*{\parindent}Here the reciprocal weight of $x$ is
\[
\begin{aligned}
\frac1P&=\frac2{pr}\,.\,\frac{\mu_{m+2}-\mu_m}{n\mu_{m+2}-2\mu_{m+1}-(n+2)\mu_m}\\
&=\frac{kk}{rr}\left(\frac1n+\frac1n\,.\,\frac{2(\mu_{\frac{n+1}2}+\mu_{\frac{n-1}2})}{(nkk+2n-2)\mu_{\frac{n+1}2}-2(n+1)\mu_{\frac{n-1}2}}\right).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Thus if we set
\[
(nkk+2n-2)\mu_{m+1}-2(n+1)\mu_m=kkN
\]
\noindent then
\[
\frac1P=\frac{kk}{rr}\left(\frac1n+\frac{2(\mu_{m+1}+\mu_m)}{nkkN}\right)
=\frac1{rrN}((kk+2)\mu_{m+1}-2\mu_m)=\frac1{rrN}(\mu_{m+2}-\mu_m).
\]
\par\noindent\hspace*{\parindent}Writing $A$, $B$, $C$,\ldots\ in place of $l_0$, $l_1$, $l_2$,\ldots, we obtain for $n=4$ and 6, and for $n=3$ and 5, the results listed on p. 514, which therefore apply to the $r$-fold angle. The $\mu$, and hence the coefficients in the numerator of the expression for the $r$-fold angle when $n$ is even, are the coefficients of the expansion of the fraction $\dfrac1{1-(kk+2)y+yy}$ into a series in ascending powers of $y$. If $n$ is odd, the coefficients in the numerator of the fraction giving the $r$-fold angle are those of the series obtained by expanding $\dfrac{1+y}{1-(kk+2)y+yy}$.
\par\endgroup

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 518}\hfill{\small\textbf{REMARKS.}}\hfill\null\par\medskip

For the reciprocal weights, the formulas above give
\[
\begin{alignedat}{3}
 \text{for }n&=4\quad&
 \frac{1}{P}&=\frac{1}{rr}\left(\tfrac14g-\tfrac14\frac{3g+2}{2g+1}\right)&
 &=\frac{kk}{rr}\left(\tfrac14+\tfrac14\frac{kk+2}{kk(2kk+5)}\right)\\
 n&=6&
 \frac{1}{P}&=\frac{1}{rr}\left(\tfrac16g-\tfrac16\frac{5gg+4g-3}{3gg+2g-2}\right)&
 &=\frac{kk}{rr}\left(\tfrac16+\tfrac16\frac{k^4+4kk+3}{kk(3k^4+14kk+14)}\right)\\
 n&=3&
 \frac{1}{P}&=\frac{1}{rr}\left(\tfrac13g-\tfrac23\frac{2g+3}{3g+4}\right)&
 &=\frac{kk}{rr}\left(\tfrac13+\tfrac23\frac{kk+3}{kk(3kk+10)}\right)\\
 n&=5&
 \frac{1}{P}&=\frac{1}{rr}\left(\tfrac15g-\tfrac25\frac{4gg+7g}{5gg+8g-1}\right)&
 &=\frac{kk}{rr}\left(\tfrac15+\tfrac25\frac{k^4+5kk+5}{kk(5k^4+28kk+35)}\right).
\end{alignedat}
\]
\textsc{Gauss}, on the other hand, states in the preceding note: »Probable error of the result, taking the probable error of a reading $=1$:
\[
 \surd\bigl((kk+1)c^{(n)}-c^{(n-1)}\bigr)
 =k\left\delimiter"270370\relax\vphantom{\frac{1}{n}}\right.\!
 \left(\frac{1}{n}+\frac{2c^{(n)}}{nkk}\right).
\]
\indent Also, if the coefficients are denoted by $c^{(n)}$, $c^{(n-1)}$, etc., we have
\[
 (nkk+(n-2))c^{(n)}-nc^{(n-1)}=kk.\text{«}
\]

If readings are taken at the beginning and after the $1^{\text{st}}$, $(n-1)^{\text{th}}$ and $n^{\text{th}}$ observations, the value of the angle and its reciprocal weight may be derived as follows.

Let\par
\noindent
\begin{tabular}{@{}c@{\quad}p{.80\linewidth}@{}}
 $v_0$, $v_1$, $v_{n-1}$, $v_n$ & be the errors of the readings $A$, $B$, $Y$, $Z$;\\
 $\delta_1$, $\delta_{n-1}$, $\delta_n$ & be the sums of the sighting errors between the readings $A$ and $B$, $B$ and $Y$, $Y$ and $Z$;\\
 $x$ & be the value sought for the angle.
\end{tabular}\par

Let the weight of a reading error be $1$ as before, and let the weight of a single sighting error be $p$. The weights of $\delta_1$, $\delta_{n-1}$, $\delta_n$ are accordingly $\dfrac{p}{2}$, $\dfrac{p}{2(n-2)}$, $\dfrac{p}{2}$, since $\delta_1$ and $\delta_n$ each arise from $2$ settings, and $\delta_{n-1}$ from $n-2$ settings. Now put $\dfrac{p}{2}=\dfrac{1}{kk}$.

The errors satisfy the equations
\[
\makebox[\linewidth]{\hspace*{\parindent}\makebox[0pt][l]{\small 1)}\hfill
\(\displaystyle
 \begin{aligned}
  \delta_1 &= -A+B-x-v_0+v_1\\
  \delta_{n-1} &= -B+Y-(n-2)x-v_1+v_{n-1}\\
  \delta_n &= -Y+Z-x-v_{n-1}+v_n.
 \end{aligned}
\)\hfill\hspace*{\parindent}}
\]
\indent It is necessary that
\[
\makebox[\linewidth]{\hspace*{\parindent}\makebox[0pt][l]{\small 2)}\hfill
\(\displaystyle
 v_0v_0+v_1v_1+v_{n-1}v_{n-1}+v_nv_n+
 \frac{1}{kk}\left(\delta_1\delta_1+
 \frac{1}{n-2}\delta_{n-1}\delta_{n-1}+\delta_n\delta_n\right)=\min.
\)\hfill\hspace*{\parindent}}
\]
hold.

Writing for the moment
\[
 -A+B=L_1,\qquad -B+Y=L_2,\qquad -Y+Z=L_3,
\]
the normal equations, after multiplying at the same time by $kk$, are
{\small
\[
\begin{array}{@{}l@{\;}r@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{}}
 & L_1+L_2+L_3 &=& nx & +v_0 & * & * & -v_n\\
 & \multicolumn{1}{l@{\;}}{L_1} &=& +x & +(kk+1)v_0 & -v_1 & * & *\\
 \text{3)} & -L_1+\dfrac{1}{n-2}L_2 &=& * & -v_0 &
  +\left(kk+1+\dfrac{1}{n-2}\right)v_1 & -\dfrac{1}{n-2}v_{n-1} & *\\[3pt]
 & -\dfrac{1}{n-2}L_2+L_3 &=& * & * &
  -\dfrac{1}{n-2}v_1 & +\left(kk+1+\dfrac{1}{n-2}\right)v_{n-1} & -v_n\\[3pt]
 & -L_3 &=& -x & * & * & -v_{n-1} & +(kk+1)v_n.
\end{array}
\]
}

\par\clearpage
\noindent\null\hfill{\small\textbf{OBSERVATIONS BY REPETITION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 519}\par\medskip

Adding the last $4$ equations gives
\[
 v_0+v_1+v_{n-1}+v_n=0;
\]
and the second and fifth equations therefore give
\[
 L_1-L_3=(kk+2)(v_0+v_n)=-(kk+2)(v_1+v_{n-1}).
\]

The first normal equation gives
\[
 \delta_1+\delta_{n-1}+\delta_n=0.
\]

Subtracting the fifth equation from the second and the fourth from the third gives
\[
\begin{array}{@{}l@{\;}r@{\;}r@{\;}c@{\;}c@{\;}r@{\;}l@{}}
 L_1 && +L_3 &=& 2x & +(1+kk)(v_0-v_n) & -\hphantom{\dfrac{kk(n-2)+n}{n-2}}(v_1-v_{n-1})\\
 -L_1 & +\dfrac{2}{n-2}L_2 & -L_3 &=& * & -(v_0-v_n) & +\dfrac{kk(n-2)+n}{n-2}(v_1-v_{n-1}),
\end{array}
\]
from which it follows that
\[
 (kk(n-2)+2)(L_1+L_3)+2L_2=2(kk(n-2)+n)x+
 (k^2(n-2)+2kk(n-1)+2)(v_0-v_n).
\]

Eliminating $v_0-v_n$ from the first of equations 3) by means of this equation, and at the same time substituting the values for the $L$'s, gives
\[
 x=\frac{((n-2)kk+n)(Z-A)+(n-2)(Y-B)}{n(n-2)kk+2nn-4n+4}.
\]

To obtain the reciprocal weight of $x$, replace the constants in equations 3) (because the original normal equations have been multiplied by $kk$) with $kk$, $0$, $0$, $0$, $0$, in that order. The resulting value of $x$ gives the reciprocal weight. We obtain
\[
 \frac{1}{P}=\frac{(n-2)k^4+2(n-1)kk+2}{n(n-2)kk+2nn-4n+4}.
\]

If, on the other hand, as \textsc{Gauss} did in the last formula on p.~514 and in the two following formulas on p.~515, the weight of the sighting errors belonging to one observation is set $=1$ and the weight of a reading error $=kk$, then another factor of $kk$ must be included in the denominator of the preceding expression.

For $n=12$ and $kk=\frac19$, for example, the weight of the value of the angle then becomes
\[
 P=\frac{\frac19\left\{12.10.\frac19+2.144-4.12+4\right\}}{10.\frac{1}{81}+2.11.\frac19+2}
 =6{,}26.
\]

If, however, a reading had been taken after each observation, then according to pp.~516/517, for $kk=\frac19$ we would first have
\[
 \mu_1=1,\qquad \mu_2=2{,}111,\qquad \mu_3=3{,}457,\qquad
 \mu_4=5{,}187,\qquad \mu_5=7{,}493,\qquad \mu_6=10{,}631;
\]
and, further, with $n=12$,
\[
 (nkk+n-2)\mu_m-n\mu_{m-1}=30{,}574=kkM.
\]

Since in this case the expression for the reciprocal weight must also be divided by $kk$, and since in addition $r=1$, this gives
\[
 \frac{1}{P}=\frac{1}{n}+\frac{2\mu_m}{nkkM}
\]
or

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 520}\hfill{\small\textbf{REMARKS.\quad OBSERVATIONS BY REPETITION.}}\hfill\null\par\medskip
\[
 P=\frac{12kkM}{kkM+2\mu_6}=\frac{12.30{,}574}{51{,}836}=7{,}08.
\]
\indent Compare the end of the letter to \textsc{Bessel}, p.~516.

If readings are taken only at the beginning and after the $n^{\text{th}}$ observation, then, either directly as before or by setting $n=2m+1=1$ in the general formula on p.~517, we find for the reciprocal weight of $x=\dfrac{Z-A}{n}$:
\[
 \frac{1}{P}=\frac{nkk+2}{nn}.
\]

Here the weight of a reading error is set $=1$, and the weight of the total pointing error is set $=\dfrac{1}{nkk}$.

\textsc{Svanberg}'s method (Exposition des opérations faites en Laponie, pour la détermination d'un arc du méridien, en 1801, 1802 et 1803, Stockholm 1805, p.~29/33) consists in forming, to derive the value $x$ of the angle from $(n+1)$ readings $l_0$, $l_1$, \ldots, $l_n$, all possible differences $l_i-l_k=(i-k)x$, $i>k$. Their sum gives
\[
 \frac{n(n+1)(n+2)}{1.2.3}x=\sum_{i=0}^{n}(2i-n)l_i.
\]

As \textsc{Gauss} notes in the preceding letter to \textsc{Bessel}, the same result is obtained by setting the pointing errors, $\delta$, equal to zero. In fact, this value of $x$ also follows from the error equations
\[
 l_0+v_0=u,\quad l_1+v_1=u+x,\quad l_2+v_2=u+2x,\quad \ldots,\quad l_n+v_n=u+nx,
\]
where $u$ denotes the distance from the origin of the graduations to the first reading position.\par
\hfill\textsc{Krüger.}\hspace*{\parindent}\par

\vspace{2.5cm}
\begin{center}\rule{4cm}{.4pt}\end{center}

\par\clearpage
\vspace*{.11\textheight}
\begin{center}
 {\Large REMARKS ON THE NINTH VOLUME.}\par
 \vspace{1em}
 \rule{1.5cm}{.4pt}
\end{center}
\vspace{1em}

The present ninth volume of \textsc{Gauss}'s works was edited by Mr. L.~\textsc{Krüger} in Potsdam, with the assistance of Mr. A.~\textsc{Börsch} in examining the material. It contains both reprints of the geodetic writings published by \textsc{Gauss} for which there was no room in Volume IV and an edition of the posthumous geodetic papers.

The geodetic notes left by \textsc{Gauss} concern almost exclusively the \textit{Hanoverian arc measurement} and questions prompted by it and by its predecessor, the Danish arc measurement. Mr. L.~\textsc{Krüger} undertook the laborious task of arranging into a coherent whole the contents of the disconnected leaves among the posthumous papers on which \textsc{Gauss} developed the \textit{projection method for the Hanoverian arc measurement}, as well as the records concerning the \textit{triangulation} itself. A collection of all the important publications, official reports, and passages from letters on the subject gives a detailed account of the \textit{progress of the work on the arc measurement and the subsequent land survey}. For details, see the editor's remarks appended to the various notes. An overview of the principal parts of this volume may also be found in the »Bericht über den Stand der Herausgabe von \textsc{Gauss}' Werken« presented by the undersigned in April 1902 (Nachrichten der K.~Gesellschaft der Wissenschaften zu Göttingen. Geschäftliche Mittheilungen 1902, Heft 1).

As with Volume VIII, the general editorship was in the hands of Mr. M.~\textsc{Brendel}. The excerpts from the posthumous papers are printed as closely as possible to the originals. As in the earlier volumes, the spellings that \textsc{Gauss} appeared to have used most frequently were chosen and retained throughout the volume. As before, the editor's insertions in the original text are marked by square brackets [] or mentioned specifically in the remarks, and reprints of notes and passages from letters that do not originate with \textsc{Gauss} are placed in braces \{\}.

The passages from letters were printed from the originals wherever these survive. The source of the notes printed from the posthumous papers is given, along with other editorial information, in the remarks to the individual sections.\par
\hfill F.~\textsc{Klein.}\hspace*{\parindent}\par

\begin{center}\rule{4cm}{.4pt}\end{center}
\noindent\makebox[0pt][l]{\small IX.}\makebox[.86\linewidth][r]{66}\par

\par\clearpage
\begingroup
\small
\newcount\IXContentsDot
\ifdefined\IXContentsLabel\else\newsavebox{\IXContentsLabel}\fi
\ifdefined\IXContentsAvailable\else\newlength\IXContentsAvailable\fi
\ifdefined\IXContentsPeriod\else\newlength\IXContentsPeriod\fi
\settowidth{\IXContentsPeriod}{.}
\GaussNewcommand{\IXContentsFit}[2]{%
  \sbox{\IXContentsLabel}{#2}%
  \ifdim\wd\IXContentsLabel>#1\relax
    \resizebox{#1}{!}{\usebox{\IXContentsLabel}}%
  \else
    \usebox{\IXContentsLabel}%
  \fi
}
\GaussNewcommand{\IXContentsEntry}[5]{%
  \par\noindent\hbox to \linewidth{%
    \setlength{\IXContentsAvailable}{\dimexpr\linewidth-#1-4.15em\relax}%
    \ifnum#3>0\relax
      \addtolength{\IXContentsAvailable}{\dimexpr-.9em-\IXContentsPeriod*#3\relax}%
    \fi
    \hspace*{#1}\strut\IXContentsFit{\IXContentsAvailable}{#2}%
    \ifnum#3>0\relax
      \hskip.35em
      \IXContentsDot=0\relax
      \loop\ifnum\IXContentsDot<#3\relax
        \hfil.\advance\IXContentsDot by 1\relax
      \repeat
      \hskip.55em
    \fi
    \hfil\makebox[2.35em][c]{#4}\makebox[1.8em][r]{#5}%
  }\par
}
\GaussNewcommand{\IXContentsText}[2]{%
  \par\noindent\hspace*{#1}\strut\IXContentsFit{\dimexpr\linewidth-#1\relax}{#2}\par
}
\GaussNewcommand{\IXContentsHeading}[1]{%
  \par\medskip\noindent\makebox[\linewidth][c]{\IXContentsFit{\linewidth}{#1}}\par\smallskip
}

\vspace*{.11\textheight}
\begin{center}
 {\Large\textls[200]{CONTENTS.}}\par
 \vspace{1em}
 {\large GAUSS'S WORKS, VOLUME IX.\\
 GEODESY.\quad CONTINUATION OF VOLUME IV.}\par
 \vspace{1em}
 \rule{1.5cm}{.4pt}
\end{center}
\vspace{1em}
\begin{center}
 DETERMINATION OF THE DIFFERENCE IN LATITUDE BETWEEN THE OBSERVATORIES\\
 OF GÖTTINGEN AND ALTONA BY OBSERVATIONS\\
 WITH RAMSDEN'S ZENITH SECTOR.
\end{center}
\IXContentsEntry{1.8em}{Introduction}{29}{Page}{5}
\IXContentsEntry{1.8em}{The observed stars}{24}{—}{8}
\IXContentsEntry{1.8em}{The observations}{26}{—}{10}
\IXContentsText{1.8em}{Results}
\IXContentsText{3.6em}{Simplest combination of the observations to determine the difference in latitude,}
\IXContentsEntry{5.4em}{Art.~1}{28}{—}{29}
\IXContentsEntry{3.6em}{Accuracy of the observations, Art.~2}{17}{—}{30}
\IXContentsEntry{3.6em}{Collimation error, Art.~3}{23}{—}{31}
\IXContentsEntry{3.6em}{Absolutely most advantageous combination of the observations, Art.~4—7}{7}{—}{32}
\IXContentsEntry{3.6em}{Allowance for irregular errors of graduation, Art.~8—11}{8}{—}{36}
\IXContentsEntry{3.6em}{Locations of the observing sites, Art.~12}{18}{—}{40}
\IXContentsText{3.6em}{Determination of the absolute altitude of the pole at Göttingen Observatory from observations of the}
\IXContentsEntry{5.4em}{Pole Star with \textsc{Reichenbach}'s meridian circle, Art.~13—17}{7}{—}{40}
\IXContentsEntry{3.6em}{Final result of the Hanoverian arc measurement, Art.~18—20}{11}{—}{47}
\IXContentsText{3.6em}{Comparison of the declinations of the observed zenith stars with \textsc{Bradley}'s and}
\IXContentsEntry{5.4em}{\textsc{Piazzi}'s determinations, Art.~21}{19}{—}{50}
\IXContentsEntry{1.8em}{Determination of the latitude of Seeberg Observatory}{18}{—}{52}
\IXContentsEntry{1.8em}{Supplement to Art.~20, p.~48}{24}{—}{56}
\IXContentsText{0pt}{\textit{Notice.}}
\IXContentsText{1.8em}{Determination of the difference in latitude between the observatories of Göttingen and Altona}
\IXContentsEntry{3.6em}{by observations with \textsc{Ramsden}'s zenith sector}{12}{—}{59}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{63}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONTENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 523}\par\medskip

\IXContentsHeading{EARTH ELLIPSOID AND GEODESIC.}
\IXContentsText{0pt}{\textit{Posthumous papers.}}
\IXContentsEntry{1.8em}{The Earth ellipsoid}{27}{Page}{67}
\IXContentsEntry{1.8em}{Equation of the vertical plane of the ellipsoid of revolution}{15}{—}{70}
\IXContentsEntry{1.8em}{Equation of the ellipsoid of revolution relative to a tangent plane}{6}{—}{70}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{71}
\IXContentsEntry{1.8em}{Foundation of my theory of the geodesic}{15}{—}{72}
\IXContentsEntry{1.8em}{Shortest line on the spheroid}{21}{—}{74}
\IXContentsEntry{1.8em}{Geodesic}{26}{—}{78}
\IXContentsEntry{1.8em}{Geodetic transfer of latitude, longitude and azimuth}{12}{—}{80}
\IXContentsEntry{1.8em}{Geodetic transfer on the sphere}{19}{—}{88}
\IXContentsText{1.8em}{Calculation of the linear length of the geodesic and its azimuths from the}
\IXContentsEntry{3.6em}{geographic coordinates}{23}{—}{89}
\IXContentsEntry{1.8em}{Perfectly exact formulas for a triangle on the elliptic spheroid}{6}{—}{92}
\IXContentsText{1.8em}{Transfer of geographic position by means of the chord and the azimuth of the}
\IXContentsEntry{3.6em}{vertical section}{28}{—}{93}
\IXContentsEntry{1.8em}{The difference between the geodetic and the observed azimuth}{6}{—}{94}
\IXContentsEntry{1.8em}{Reduction of the astronomical azimuth to the geodetic azimuth}{11}{—}{95}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{96}
\IXContentsText{0pt}{\textit{Correspondence.}}
\IXContentsEntry{1.8em}{Change in the altitude of the pole with height: \textsc{Gauss} to J.~J. \textsc{Baeyer} 1853 June 22}{6}{—}{99}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{102}
\IXContentsText{0pt}{\textit{Posthumous papers.}}
\IXContentsEntry{1.8em}{Reduction of spherical triangle angles $A$, $B$, $C$ to chord angles $\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{C}$}{3}{—}{103}
\IXContentsText{1.8em}{Condition for 3 points on the surface of a sphere to lie}
\IXContentsEntry{3.6em}{on a great circle}{29}{—}{103}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{104}

\IXContentsHeading{CONFORMAL DOUBLE PROJECTION OF THE SPHEROID ONTO THE SPHERE AND THE PLANE.}
\IXContentsText{0pt}{\textit{Posthumous papers.}}
\IXContentsEntry{1.8em}{Mapping the elliptic spheroid onto the sphere}{15}{—}{107}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{115}
\IXContentsEntry{1.8em}{Stereographic projection of the sphere onto the plane}{14}{—}{117}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{121}
\IXContentsEntry{1.8em}{Mapping the sphere onto the plane by \textsc{Mercator}'s projection}{8}{—}{123}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{132}
\medskip
\IXContentsEntry{1.8em}{Stereographic representation of the spheroid in the plane}{12}{—}{133}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{134}

\vspace{1.7cm}
\noindent\makebox[.86\linewidth][r]{66\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 524}\hfill{\small\textbf{CONTENTS.}}\hfill\null\par\medskip

\IXContentsHeading{CONFORMAL MAPPING OF THE SPHEROID ONTO THE CONICAL SURFACE.}
\IXContentsText{0pt}{\textit{Posthumous papers.}}
\IXContentsEntry{1.8em}{On the second representation of the spheroid, referred to a parallel of latitude}{6}{Page}{137}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{140}

\IXContentsHeading{CONFORMAL MAPPING OF THE SPHEROID IN THE PLANE}
\noindent\makebox[\linewidth][c]{(PROJECTION METHOD OF THE HANOVERIAN LAND SURVEY).}\par\smallskip
\IXContentsText{0pt}{\textit{Posthumous papers.}}
\IXContentsEntry{1.8em}{Calculation of geographic latitude and longitude from plane rectangular coordinates}{0}{—}{143}
\IXContentsEntry{1.8em}{Calculation of meridian convergence from plane rectangular coordinates}{4}{—}{146}
\IXContentsEntry{1.8em}{Formulas for the numerical calculation of longitude, latitude and meridian convergence}{4}{—}{148}
\IXContentsEntry{1.8em}{Calculation of the scale factor $n$}{17}{—}{152}
\IXContentsEntry{1.8em}{Relations between $x$, $y$ and $\xi$, $\lambda$}{20}{—}{155}
\IXContentsEntry{1.8em}{Calculation of plane rectangular coordinates from geographic latitude and longitude}{0}{—}{156}
\IXContentsEntry{1.8em}{Calculation of meridian convergence from geographic coordinates}{7}{—}{158}
\IXContentsEntry{1.8em}{Reduction of the azimuth on the spheroid to the azimuth in plano}{6}{—}{159}
\IXContentsText{1.8em}{The difference between the projection of the geodesic and the straight line}
\IXContentsText{3.6em}{joining its endpoints in the conformal mapping of a curved surface}
\IXContentsEntry{3.6em}{in the plane}{29}{—}{162}
\IXContentsEntry{1.8em}{On the transformation of coordinates}{20}{—}{168}
\IXContentsEntry{1.8em}{Series relating $\varphi$, $\psi$ and $\omega$}{22}{—}{171}
\IXContentsEntry{1.8em}{On calculating $\log\cos\varphi$}{22}{—}{180}
\IXContentsEntry{1.8em}{Calculation of $\log(1-ee\sin\varphi^2)$, $\log\frac{(1-ee\sin\varphi^2)^2}{aa(1-ee)}$ and $\frac{a\cos\varphi}{\surd(1-ee\sin\varphi^2)}$}{7}{—}{181}
\IXContentsEntry{1.8em}{Numerical values of the coefficients in the series relating $\varphi$, $\psi$ and $\omega$}{6}{—}{182}
\IXContentsText{1.8em}{Calculation of plane rectangular coordinates from geographic coordinates by}
\IXContentsEntry{3.6em}{means of the series relating $\varphi$, $\psi$ and $\omega$}{17}{—}{185}
\IXContentsEntry{1.8em}{Calculation of longitude and latitude from plane coordinates}{10}{—}{191}
\IXContentsEntry{1.8em}{Representation of the spheroid's surface in the plane}{11}{—}{193}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{195}
\IXContentsText{0pt}{\textit{Correspondence.}}
\IXContentsText{1.8em}{On the formulas for the Hanoverian land survey:}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} to \textsc{Schumacher} 1830 April 18}{7}{—}{205}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} to \textsc{Schumacher} 1830 April 30}{7}{—}{212}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} to \textsc{Schumacher} 1831 May 17}{7}{—}{213}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} to \textsc{Schumacher} 1831 June 25}{7}{—}{215}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} to \textsc{Schumacher} 1838 Dec.~9}{7}{—}{217}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{218}

\IXContentsHeading{TRIGONOMETRIC POINT DETERMINATION.}
\IXContentsText{0pt}{\textit{Posthumous papers.}}
\IXContentsText{1.8em}{Final result for the position of a point in a plane fixed}
\IXContentsEntry{3.6em}{by intersection from three known points}{27}{—}{221}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONTENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 525}\par\medskip

\IXContentsText{1.8em}{Determination of the position of a point $P^\circ$ from the positions of three others, $P$, $P'$, $P''$, at which it is}
\IXContentsEntry{3.6em}{observed}{27}{Page}{223}
\IXContentsEntry{1.8em}{Adjustment of three intersections}{23}{—}{224}
\IXContentsEntry{1.8em}{On the adjustment of three intersections}{21}{—}{226}
\IXContentsText{1.8em}{Determination of a subsidiary point (Scheessel) from observations at principal triangulation points}
\IXContentsEntry{3.6em}{(Litberg, Wilsede, Bottel, Bullerberg and Brüttendorf)}{12}{—}{228}
\IXContentsText{0pt}{\textit{Treatise.}}
\IXContentsEntry{1.8em}{Application of probability theory to a problem of practical geometry}{1}{—}{231}
\IXContentsText{0pt}{\textit{Posthumous papers.}}
\IXContentsText{1.8em}{Determination of the position of point $X$ by observing the angles $\alpha$ and $\beta$ between}
\IXContentsEntry{3.6em}{3 given points $A$, $B$, $C$}{21}{—}{238}
\IXContentsEntry{1.8em}{Orientation of the plane table}{23}{—}{239}
\IXContentsEntry{1.8em}{Problem of practical geometry}{20}{—}{239}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{240}

\IXContentsHeading{ADJUSTMENT OF SIMPLE FIGURES.}
\IXContentsText{0pt}{\textit{Posthumous papers.}}
\IXContentsEntry{1.8em}{Adjustment of a quadrilateral}{23}{—}{245}
\IXContentsEntry{1.8em}{Equation relating the sides and diagonals of a quadrilateral}{10}{—}{248}
\IXContentsText{0pt}{\textit{Correspondence.}}
\IXContentsText{1.8em}{On the choice of the condition equation from the side ratios:}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} to \textsc{Gerling} 1824 Feb.~11}{8}{—}{249}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} to \textsc{Gerling} 1840 Jan.~19}{9}{—}{250}
\IXContentsText{0pt}{\textit{Posthumous papers.}}
\IXContentsEntry{1.8em}{On the adjustment of the angles in the quadrilateral}{18}{—}{254}
\IXContentsEntry{1.8em}{Quadrilateral between 4 points 1.~2.~3.~4}{19}{—}{257}
\IXContentsEntry{1.8em}{Adjustment of a polygon}{23}{—}{257}
\IXContentsEntry{1.8em}{Weight of height determinations}{21}{—}{258}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{259}

\IXContentsHeading{STATION ADJUSTMENTS.}
\IXContentsText{0pt}{\textit{Posthumous papers.}}
\IXContentsText{1.8em}{Station adjustment for Zeven from all the measurements of 1824 and 1825 (excluding those}
\IXContentsEntry{3.6em}{of 4 and 5 August)}{23}{—}{263}
\IXContentsEntry{1.8em}{Station adjustment for Brillit}{22}{—}{265}
\IXContentsEntry{1.8em}{Wilsede from all the measurements of 1822 and 1824}{12}{—}{267}
\IXContentsEntry{1.8em}{Adjustment of the angles measured on the Windberg}{12}{—}{271}
\IXContentsEntry{1.8em}{Observations on Breithorn 1822}{20}{—}{274}
\IXContentsText{0pt}{\textit{Correspondence.}}
\IXContentsEntry{1.8em}{\rlap{On station adjustments:}\hspace{.32\linewidth}\textsc{Gauss} to \textsc{Gerling} 1823 Dec.~26}{10}{—}{278}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} to \textsc{Schumacher} 1827 Dec.~22}{8}{—}{281}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} to \textsc{Schumacher} 1828 Jan.~7}{9}{—}{285}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{287}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 526}\hfill{\small\textbf{CONTENTS.}}\hfill\null\par\medskip

\IXContentsHeading{ON NETWORK ADJUSTMENT.}
\IXContentsText{0pt}{\textit{Posthumous papers.}}
\IXContentsEntry{1.8em}{Number of condition equations in a system of triangles}{11}{Page}{297}
\IXContentsEntry{1.8em}{The 33 principal triangulation points and their connections}{14}{—}{297}
\IXContentsEntry{1.8em}{Compilation of the observed triangles and their discrepancies}{8}{—}{300}
\IXContentsEntry{1.8em}{Normal equations corresponding to the angle equations}{11}{—}{302}
\IXContentsEntry{1.8em}{Condition equations of the second kind}{19}{—}{304}
\IXContentsEntry{1.8em}{Normal equations corresponding to the side equations}{12}{—}{311}
\IXContentsEntry{1.8em}{The corrections}{26}{—}{312}
\IXContentsEntry{1.8em}{Adjusted values}{26}{—}{314}
\IXContentsEntry{1.8em}{Azimuths of the sides of the spheroidal and plane triangle systems}{5}{—}{317}
\IXContentsText{0pt}{\textit{Correspondence.}}
\IXContentsEntry{1.8em}{\textsc{Gauss} to \textsc{Olbers} 1823 Nov.~2}{22}{—}{319}
\IXContentsEntry{1.8em}{\textsc{Gauss} to \textsc{Olbers} 1824 July 6}{22}{—}{320}
\IXContentsEntry{1.8em}{\textsc{Gauss} to \textsc{Olbers} 1826 May 14}{22}{—}{320}
\IXContentsEntry{1.8em}{\textsc{Gauss} to \textsc{Gerling} 1837 May 2}{22}{—}{323}
\IXContentsEntry{1.8em}{\textsc{Gauss} to \textsc{Gerling} 1838 June 5}{21}{—}{323}
\IXContentsEntry{1.8em}{\textsc{Gauss} to \textsc{Gerling} 1838 Nov.~14}{21}{—}{326}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{327}

\IXContentsHeading{RING OF TRIANGLES AROUND OLDENBURG.}
\IXContentsText{0pt}{\textit{Posthumous papers.}}
\IXContentsEntry{1.8em}{On the adjustment of the ring of triangles surrounding the territory of Oldenburg}{8}{—}{331}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{340}

\IXContentsHeading{ON THE HANOVER TRIANGULATION.}
\IXContentsText{0pt}{\textit{Correspondence.}}
\IXContentsText{1.8em}{\textsc{Gauss} to \textsc{Schumacher}: 1816 July 5, 1818 Sept.~10, 1820 May 20, 1821 Mar.~4, 1822 Sept.~18,}
\IXContentsEntry{3.6em}{1825 January, 1825 June 20, 1829 Jan.~14}{17}{—}{345}
\IXContentsText{1.8em}{\textsc{Gauss} to \textsc{Bessel}: 1821 Dec.~26, 1822 Nov.~15, 1823 Nov.~5, 1824 Nov.~20, 1826 Mar.~12,}
\IXContentsEntry{3.6em}{1826 Nov.~20, 1827 April 1, 1830 April 9}{16}{—}{349}
\IXContentsEntry{1.8em}{\textsc{Gauss} to \textsc{Bohnenberger}: 1823 Nov.~16}{18}{—}{364}
\IXContentsText{1.8em}{\textsc{Gauss} to \textsc{Olbers}: 1821 Jan.~13, 1822 April 18, 1824 July 4, 1824 July 8, 1825 Feb.~19,}
\IXContentsText{3.6em}{1825 Feb.~25, 1825 Oct.~9, 1826 April 2, 1827 Jan.~14, 1827 Mar.~1, 1830 June 14,}
\IXContentsEntry{3.6em}{1837 Sept.~2}{27}{—}{367}
\IXContentsText{1.8em}{\textsc{Gauss} to \textsc{Gerling}: 1821 Oct.~5, 1822 Feb.~21, 1822 Nov.~7, 1823 July 27, 1823 Aug.~11,}
\IXContentsEntry{3.6em}{1823 Sept.~1, 1823 Sept.~5, 1823 Oct.~3, 1827 July 19, 1838 Sept.~12, 1838 Nov.~14}{2}{—}{380}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{395}
\IXContentsText{0pt}{\textit{Publications.}}
\IXContentsEntry{1.8em}{Extract from a letter by Court Councillor and Knight \textsc{Gauss}}{10}{—}{396}
\IXContentsEntry{1.8em}{Extract. from a letter by Court Councillor \textsc{Gauss}}{13}{—}{397}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{400}
\IXContentsText{0pt}{\textit{Posthumous papers.}}
\IXContentsText{1.8em}{Plan and opening of the work on the trigonometric surveys in Hanover.}
\IXContentsEntry{3.6em}{Plan of the work}{25}{—}{401}

\par\clearpage
\noindent\null\hfill{\small\textbf{CONTENTS.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 527}\par\medskip

\IXContentsEntry{3.6em}{Introduction}{28}{Page}{402}
\IXContentsEntry{3.6em}{First Section.\quad General arrangement of the surveys}{9}{—}{405}
\IXContentsText{1.8em}{Extracts from reports on the triangulation to the Hanoverian Cabinet Ministry.}
\IXContentsEntry{3.6em}{From a report of 7 January 1822 on the work in 1821}{5}{—}{406}
\IXContentsText{3.6em}{From a report of 31 January 1823 on the arc measurement work in}
\IXContentsEntry{5.4em}{1822}{28}{—}{409}
\IXContentsText{3.6em}{From the report of 16 February 1825 on the trigonometrical work}
\IXContentsEntry{5.4em}{carried out in 1824}{23}{—}{412}
\IXContentsText{3.6em}{From the report of 21 November 1827 on the further extension of the}
\IXContentsEntry{5.4em}{arc measurement work}{24}{—}{413}
\IXContentsEntry{3.6em}{From the report of 26 June 1828 on the continuation of the arc measurement work}{0}{—}{416}
\IXContentsText{3.6em}{Historical report on the surveys partly carried out and partly directed}
\IXContentsEntry{5.4em}{by Court Councillor \textsc{Gauss} in the Kingdom of Hanover}{14}{—}{418}
\IXContentsText{3.6em}{From the report of 5 July 1840 on the trigonometrical surveys in}
\IXContentsEntry{5.4em}{1839}{28}{—}{425}
\IXContentsText{3.6em}{From a report of December 1844 on the trigonometrical measurements}
\IXContentsEntry{5.4em}{carried out in 1844}{22}{—}{425}
\IXContentsEntry{1.8em}{Geographic coordinates of the principal triangulation points of the Hanoverian measurements}{3}{—}{427}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{429}

\bigskip
\IXContentsHeading{HEIGHT MEASUREMENTS.}
\IXContentsText{0pt}{\textit{Publication and correspondence.}}
\IXContentsText{1.8em}{The refraction coefficient from the height measurements in the Hanoverian arc measurement.}
\IXContentsText{3.6em}{Observed and computed triangulation in the Hanover, Braunschweig, and}
\IXContentsEntry{5.4em}{Lüneburg territories}{24}{—}{437}
\IXContentsText{3.6em}{The coefficient of refraction derived from the height measurements of 1824: \textsc{Gauss} to}
\IXContentsEntry{5.4em}{\textsc{Schumacher} 1824 Nov.~28}{20}{—}{440}
\IXContentsText{3.6em}{The coefficient of refraction from the height measurements of the arc measurement and}
\IXContentsEntry{5.4em}{its continuation to Jever: \textsc{Gauss} to \textsc{Schumacher} 1846 Dec.~27}{8}{—}{443}
\IXContentsEntry{3.6em}{Remarks}{26}{—}{444}
\IXContentsText{0pt}{\textit{Posthumous papers.}}
\IXContentsEntry{1.8em}{Terrestrial refraction}{25}{—}{445}
\IXContentsEntry{1.8em}{Formula for calculating heights}{22}{—}{448}
\IXContentsEntry{1.8em}{Adjustment of the heights of the principal triangulation points}{15}{—}{449}
\IXContentsEntry{1.8em}{Remarks}{28}{—}{454}
\IXContentsText{0pt}{\textit{Publication.}}
\IXContentsEntry{1.8em}{Table for barometric height measurement}{19}{—}{456}

\bigskip
\IXContentsHeading{HELIOTROPE.}
\IXContentsText{0pt}{\textit{Publications.}}
\IXContentsEntry{1.8em}{On the Heliotrope}{26}{—}{461}
\IXContentsEntry{1.8em}{Invention of a Heliotrope}{23}{—}{466}
\endgroup

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 528}\hfill{\small\textbf{CONTENTS.}}\hfill\null\par\medskip
\begingroup
\fontsize{8.5}{11.5}\selectfont
\setlength{\parindent}{0pt}
\noindent\textit{Correspondence.}\par
\noindent\hbox to\linewidth{\hspace*{2em}\makebox[11em][l]{On the heliotrope:}\relax \textsc{Gauss} to \textsc{Olbers} {\fontsize{7.5}{9}\selectfont\textls[60]{1821}} July {\fontsize{7.5}{9}\selectfont\textls[60]{1}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{Page}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{467}}}}\par
\noindent\hbox to\linewidth{\hspace*{13em}\textsc{Gauss} to \textsc{Schumacher} {\fontsize{7.5}{9}\selectfont\textls[60]{1821}} July {\fontsize{7.5}{9}\selectfont\textls[60]{11}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{470}}}}\par
\noindent\hbox to\linewidth{\hspace*{13em}\textsc{Gauss} to \textsc{Schumacher} {\fontsize{7.5}{9}\selectfont\textls[60]{1821}} Nov. {\fontsize{7.5}{9}\selectfont\textls[60]{8}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{470}}}}\par
\noindent\hbox to\linewidth{\hspace*{13em}\textsc{Gauss} to \textsc{Schumacher} {\fontsize{7.5}{9}\selectfont\textls[60]{1822}} July {\fontsize{7.5}{9}\selectfont\textls[60]{10}}\hfill.\rlap{\hspace{.25em}.}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{470}}}}\par
\noindent\hbox to\linewidth{\hspace*{13em}\textsc{Gauss} to \textsc{Schumacher} {\fontsize{7.5}{9}\selectfont\textls[60]{1827}} Jan. {\fontsize{7.5}{9}\selectfont\textls[60]{15}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{471}}}}\par
\noindent\textit{Publication.}\par
\noindent\hbox to\linewidth{\hspace*{2em}The adjustment of the heliotrope\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{472}}}}\par
\noindent\textit{Posthumous papers.}\par
\noindent\hbox to\linewidth{\hspace*{2em}Effect of imperfect adjustment of the first heliotrope\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{478}}}}\par
\noindent\hbox to\linewidth{\hspace*{21.5em}for the second heliotrope\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{479}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}On adjusting the heliotrope\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{479}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Remarks\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{483}}}}\par
\par\bigskip\begin{center}MEASUREMENT ERRORS.\end{center}
\noindent\textit{Posthumous papers and correspondence.}\par
\noindent\hbox to\linewidth{\hspace*{2em}On the instruments required for the country's triangulation\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{487}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}\makebox[11.5em][l]{On measurement errors}\relax \textsc{Gauss} to \textsc{Olbers} {\fontsize{7.5}{9}\selectfont\textls[60]{1825}} July\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{490}}}}\par
\noindent\hbox to\linewidth{\hspace*{13.5em}\textsc{Gauss} to \textsc{Schumacher} {\fontsize{7.5}{9}\selectfont\textls[60]{1825}} August {\fontsize{7.5}{9}\selectfont\textls[60]{14}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{493}}}}\par
\noindent\hbox to\linewidth{\hspace*{13.5em}\textsc{Gauss} to \textsc{Bessel} {\fontsize{7.5}{9}\selectfont\textls[60]{1843}} Oct. {\fontsize{7.5}{9}\selectfont\textls[60]{29}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{494}}}}\par
\noindent\hbox to\linewidth{\hspace*{13.5em}\textsc{Gauss} to \textsc{Bessel} {\fontsize{7.5}{9}\selectfont\textls[60]{1844}} August {\fontsize{7.5}{9}\selectfont\textls[60]{15}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{498}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Remarks\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{499}}}}\par
\noindent\textit{Correspondence.}\par
\noindent\hspace*{2em}Calculation of the mean reading error, including the graduation error\par
\noindent\hbox to\linewidth{\hspace*{4.5em}on the theodolite: \textsc{Gauss} to \textsc{Gerling} {\fontsize{7.5}{9}\selectfont\textls[60]{1844}} April {\fontsize{7.5}{9}\selectfont\textls[60]{17}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{500}}}}\par
\noindent\textit{Posthumous papers.}\par
\noindent\hbox to\linewidth{\hspace*{2em}Calculation of the mean reading error with the theodolite and the \textsc{Borda} circle {\fontsize{7.5}{9}\selectfont\textls[60]{1821---1824}}\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{501}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Remarks\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{505}}}}\par
\par\bigskip\begin{center}REDUCTION OF OBLIQUE ANGLES TO THE HORIZON.\quad OBSERVATIONS BY REPETITION.\end{center}
\noindent\textit{Posthumous papers.}\par
\noindent\hbox to\linewidth{\hspace*{2em}Reduction of oblique angles to the horizon\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{509}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Remarks\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{512}}}}\par
\noindent\textit{Posthumous papers and correspondence.}\par
\noindent\hbox to\linewidth{\hspace*{2em}Observations by repetition\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{514}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}On errors in observations by repetition\enspace \textsc{Gauss} to \textsc{Bessel} {\fontsize{7.5}{9}\selectfont\textls[60]{1819}} Jan. {\fontsize{7.5}{9}\selectfont\textls[60]{27}}\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{515}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Remarks\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{516}}}}\par
\begin{center}\rule{2cm}{.3pt}\end{center}
\noindent\hbox to\linewidth{\hspace*{0pt}\textit{Remarks on the ninth volume}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{521}}}}\par
\vspace{1.3cm}
\begin{center}
\rule{4cm}{.4pt}\par\bigskip
{\fontsize{7.5}{9}\selectfont Göttingen, printed at the Dieterichsche Univ.-Buchdruckerei (W. Fr. Kaestner).}
\end{center}
\endgroup

\par\clearpage
\thispagestyle{empty}\null

\par\clearpage
\thispagestyle{empty}
\begin{tikzpicture}[remember picture,overlay]
\draw[line width=.7pt] ([xshift=8mm,yshift=-9mm]current page.north west) rectangle ([xshift=-8mm,yshift=9mm]current page.south east);
\draw[line width=.35pt] ([xshift=16mm,yshift=-17mm]current page.north west) rectangle ([xshift=-16mm,yshift=17mm]current page.south east);
\end{tikzpicture}
\begingroup
\fontsize{9}{12}\selectfont
\vspace*{1.3cm}
\begin{center}
{\fontsize{18}{22}\selectfont\textls[90]{C. F. GAUSS WERKE}}\par\bigskip
{\fontsize{11}{14}\selectfont EDITED BY THE ROYAL SOCIETY OF SCIENCES\par
AT GÖTTINGEN.}\par\medskip
{\fontsize{10}{13}\selectfont DISTRIBUTED ON COMMISSION BY B. G. TEUBNER IN LEIPZIG.}\par\medskip
\rule{3cm}{.3pt}\par\bigskip
{\fontsize{13}{16}\selectfont A.\quad EDITION ON PRINTING PAPER.}
\end{center}
\noindent
\begin{tabular}{@{}l@{\hspace{1em}}r@{\hspace{.8em}}p{.83\linewidth}@{}}
Vol. & I. & DISQUISITIONES ARITHMETICAE. Second printing. {\fontsize{8}{10}\selectfont 1870.} Price Mk. {\fontsize{8}{10}\selectfont 20.---.}\\
& II. & HÖHERE ARITHMETIK. Second printing. {\fontsize{8}{10}\selectfont 1876.} Price Mk. {\fontsize{8}{10}\selectfont 20.---.}\\
& & Nachträge zum ersten Abdruck des zweiten Bandes. {\fontsize{8}{10}\selectfont 1876.} Price Mk. {\fontsize{8}{10}\selectfont 2.---.}\\
& III. & ANALYSIS. Second printing. {\fontsize{8}{10}\selectfont 1876.} Price Mk. {\fontsize{8}{10}\selectfont 20.---.}\\
& IV. & WAHRSCHEINLICHKEITSRECHNUNG UND GEOMETRIE. Second printing. {\fontsize{8}{10}\selectfont 1880.}\newline Price Mk. {\fontsize{8}{10}\selectfont 25.---.}\\
& V. & MATHEMATISCHE PHYSIK. Second printing. {\fontsize{8}{10}\selectfont 1877.} Price Mk. {\fontsize{8}{10}\selectfont 25.---.}\\
& VI. & ASTRONOMISCHE ABHANDLUNGEN UND AUFSÄTZE. {\fontsize{8}{10}\selectfont 1874.} Price Mk. {\fontsize{8}{10}\selectfont 33.---.}\\
& VIII. & ARITHMETIK, ANALYSIS, WAHRSCHEINLICHKEITSRECHNUNG, GEOMETRIE.\newline (Nachträge zu Band I---IV.) {\fontsize{8}{10}\selectfont 1900.} Price Mk. {\fontsize{8}{10}\selectfont 24.---.}\\
& IX. & GEODÄSIE. (Fortsetzung von Band IV.) {\fontsize{8}{10}\selectfont 1903.} Price Mk. {\fontsize{8}{10}\selectfont 26.---.}
\end{tabular}
\par\medskip\noindent Volumes VII and X and a general index are in preparation.
\begin{center}
{\fontsize{13}{16}\selectfont\mbox{\llap{\raisebox{.4ex}{\fontsize{5}{6}\selectfont,}\hspace{2.5em}}B.\quad EDITION ON WRITING PAPER.}}
\end{center}
\noindent Volumes I---VI (sold only as a complete set). Price Mk. {\fontsize{8}{10}\selectfont 180.---.}\par
\noindent Vol. VIII. Price Mk. {\fontsize{8}{10}\selectfont 30.---.}\par
\noindent Vol. IX. Price Mk. {\fontsize{8}{10}\selectfont 32.---.}\par
\begin{center}\rule{3cm}{.3pt}\end{center}
\par\noindent\hspace*{\parindent}{\fontsize{11}{14}\selectfont Reports on the progress of the edition of \textsc{Gauss}'s works are published annually, beginning in 1898, in the Nachrichten der Kgl. Gesellschaft der Wissenschaften zu Göttingen (geschäftliche Mitteilungen).\par}
\vfill
\begin{center}
\rule{8cm}{.3pt}\par\bigskip
{\fontsize{14}{18}\selectfont\textls[400]{GÖTTINGEN}}\par\bigskip
{\fontsize{8}{11}\selectfont\textbf{PRINTED AT THE DIETERICHSCHE UNIVERSITÄTS-BUCHDRUCKEREI}}\par\medskip
{\fontsize{8}{11}\selectfont\textbf{W. FR. KAESTNER.}}\par\bigskip
\rule{8cm}{.3pt}
\end{center}
\endgroup

\clearpage
\hypertarget{gaussix-sources}{}
\section*{Sources and textual notes}

\subsection*{Historical edition and contributors}

\noindent Carl Friedrich Gauss, \textit{Werke. Neunter Band}. Issued by the Königliche Gesellschaft der Wissenschaften zu Göttingen. In commission with B. G. Teubner, Leipzig, 1903. Felix Klein served as an editor of the collected works and signed the closing \textit{Bemerkungen zum neunten Bande} as F. Klein. \href{https://gdz.sub.uni-goettingen.de/id/PPN23601515X}{Göttinger Digitalisierungszentrum catalogue}. \href{https://lbezone.hkust.edu.hk/rse/?p=13258}{HKUST Library catalogue}.

Carl Friedrich Gauss's mathematical papers, manuscripts, and correspondence form the body of the volume. In his remarks on p.~521, Klein credits L. Krüger with preparing Volume IX and A. Börsch with helping to examine the material. M. Brendel directed the general editorial work, as in Volume VIII. The historical remarks retain their signatures, including those of Krüger and the joint signatures of Krüger and Börsch. Hartmann is credited in the station observations. H. C. Schumacher wrote the introduction to the first published Hanover report. The remarks on station adjustments quote Goldschmidt's \textit{Geodätischer Calcül nach Gauss}. Lieutenant J. Gauss devised the Hanover triangulation map. Krüger's accompanying historical note identifies the editorial corrections to that map.

The historical editors identify additions in square brackets or in the remarks, and enclose excerpts of notes and letters by other authors in braces. Klein's account of these conventions is on p.~521.

The title lettering and arrangement follow the 1903 Göttingen copy. The unsigned vignette is documented on the \href{https://gdz.sub.uni-goettingen.de/id/PPN235993352}{1863 title leaf of \textit{Werke} I}. The image here is the matching vignette from the second printing of \textit{Werke} I (1870), \href{https://commons.wikimedia.org/wiki/File:Gauss,_Carl_Friedrich_-_Vignette_-_von_Werke_(1870)_(page_9_crop).jpg}{Wikimedia Commons, revision 1179960952}. \href{https://creativecommons.org/publicdomain/mark/1.0/}{Public Domain Mark 1.0}. The historical text, formulas, tables, and mathematical diagrams are set in editable LaTeX with modern fonts and spacing. The drawings follow the printed labels and connections, with approximate geometry where noted below. The edition reproduces the historical preliminaries and their three blank versos. The modern digitizer's cover, library stamps, and manuscript accession marks belong to individual copies.

\subsection*{Contents of Volume IX}

\noindent Page numbers below are those of the 1903 edition, including the contextual positions of unnumbered leaves. The final blank leaf and publisher's advertisement follow p.~528. The historical table of contents retains its original page references.

\paragraph{The latitude difference between Göttingen and Altona (pp.~1--64).}
\textit{Bestimmung des Breitenunterschiedes zwischen den Sternwarten von Göttingen und Altona durch Beobachtungen am Ramsdenschen Zenithsector} contains the title, contents and introduction, the catalogue of 43 stars, and the observation series. The results give the weighting formulas, collimation errors, residuals, statistical reductions, direct and reflected observations, and star comparisons. The Seeberg observations comprise sixty results. The \textit{Zusatz} lists twenty-five survey localities, and the \textit{Anzeige} includes historical remarks.

\paragraph{The Earth Ellipsoid and the Geodesic Line (pp.~65--98).}
The title leaf and its blank verso precede three posthumous articles on the ellipsoid with their numerical calculations and remarks, followed by Articles [1]--[13] on the geodesic line. These contain auxiliary tables, two 61-row tables, worked calculations, mathematical diagrams, and the historical remarks on pp.~96--98.

\paragraph{Latitude and spherical trigonometry (pp.~99--104).}
The letter to J. J. Baeyer on the variation of latitude with height occupies pp.~99--102, with a diagram and historical remarks. Two further posthumous notes concern the angles of spherical triangles and points on a great circle, with a diagram and remarks signed by Krüger and Börsch.

\paragraph{Conformal Double Projection (pp.~105--122).}
\textit{Conforme Doppelprojection des Sphäroids auf die Kugel und die Ebene} opens with a title leaf and blank verso. Articles [1]--[10] on transferring the ellipsoid to the sphere include a numerical table and historical remarks. The stereographic projection of the sphere onto the plane follows, with its remarks.

\paragraph{Mercator Projection and the stereographic representation of the spheroid (pp.~123--134).}
Articles [1]--[8] on Mercator projection include a numerical table and remarks signed by Krüger and Börsch. The stereographic representation of the spheroid in the plane contains formulas and the historical remarks on pp.~133--134.

\paragraph{Conformal Projection of the Spheroid onto a Cone (pp.~135--140).}
The title leaf and blank verso precede the posthumous text, its formulas and two numerical tables, and the historical remarks.

\paragraph{Conformal Mapping of the Spheroid in the Plane (pp.~141--204).}
The title leaf and blank verso precede the posthumous Articles [1]--[32] and historical remarks. These include coordinate transformations, logarithmic and curvature formulas, numerical tables, and the worked calculation for Varel.

\paragraph{On the Formulas for the Hanover Land Survey (pp.~205--218).}
The letters to Schumacher are dated 18 April 1830, 30 April 1830, 17 May 1831, 25 June 1831, and 9 December 1838. They include auxiliary tables and calculations for Neuwerk. The historical remarks are signed by Krüger and Börsch.

\paragraph{Trigonometrical Point Determination (pp.~219--242).}
The title leaf and blank verso precede Articles [1]--[9] and historical remarks with diagrams, tables, the Goldschmidt quotation, and the credit to Krüger.

\paragraph{Adjustment of Simple Figures (pp.~243--260).}
The title leaf and blank verso precede Articles [1]--[7], the letters of 11 February 1824 and 19 January 1840, and remarks signed by Krüger. The articles include diagrams, formulas, and tables.

\paragraph{Station Adjustments (pp.~261--293).}
The title leaf and blank verso precede the observations and normal equations for Zeven, Brillit, Wilsede, and Windberg, with the historical credit to Hartmann. They are followed by the Breithorn observations of 13--16 September 1822, the letter to Gerling of 26 December 1823, and those to Schumacher of 22 December 1827 and 7 January 1828. The tables, triangle drawing, and historical notes are followed by Krüger's remarks, which quote Goldschmidt's \textit{Geodätischer Calcül nach Gauss}.

\subsubsection*{On Network Adjustment (pp.~294--328)}
The title leaf and adjoining blanks precede the condition-count formulas [1], the 33 connection-list entries and network with 75 edges [2], and the 51 observed-triangle groups with their concluding relations [3]. Article [4] contains 51 numbered equations. Article [5] contains the introduction and twelve worked cases I--XII. Article [6] gives the relation table, correction expressions, and twelve normal equations. Article [7] gives the 150 direction corrections and concluding text. Article [8] gives 51 triangle groups and the Hamburg--Hohenhorn connection table. Article [9] gives 150 azimuth and reduction rows. Article [10] comprises excerpts of Gauss's letters to Olbers of 2 November 1823, 6 July 1824, and 14 May 1826, and to Gerling of 2 May 1837, 5 June 1838, and 14 November 1838. It includes the historical footnotes, the six-point triangulation diagram and quadrilateral ring diagram, and Krüger's historical remarks.

\paragraph{Ring of Triangles Around Oldenburg (pp.~329--342).}
The title leaf, blank verso, and opening paragraph precede 84 preliminary table rows in 21 station groups, a triangulation diagram with 21 numbered vertices and 42 edges, the 22 angle-sum errors, condition examples, 22 normal equations and correlates, and the discussion of corrections. The triangle overview gives 63 rows of angles and side logarithms. The coordinate table has 23 coordinate rows and two difference rows. The second adjustment gives the formulas with six direction relations, 77 coefficient pairs, and their explanation. Krüger's historical remarks quote Gauss's letter to v.~Schrenck of 3 August 1835. The historical adjustment itself remains unfinished.

\paragraph{On the Hanover Triangulation (pp.~343--434 and the foldout).}
The title leaf and blank verso precede the correspondence. Section [1] comprises eight excerpts of letters to Schumacher between 5 July 1816 and 14 January 1829 and three historical footnotes. Section [2] comprises eight excerpts of letters to Bessel of 26 December 1821, 15 November 1822, 5 November 1823, 20 November 1824, 12 March 1826, 20 November 1826, 1 April 1827, and 9 April 1830, with three historical footnotes. Section [3] contains the letter to Bohnenberger of 16 November 1823 and its three historical footnotes. Section [4] contains twelve excerpts of letters to Olbers dated 13 January 1821, 18 April 1822, 4 July 1824, 8 July 1824, 19 February 1825, 25 February 1825, 9 October 1825, 2 April 1826, 14 January 1827, 1 March 1827, 14 June 1830, and 2 September 1837. Three historical footnotes, the Bremen--W.--Brüttendorf--Bottel triangulation diagram, and the 57-row \textit{Relative Höhen} table accompany these excerpts. Section [5] contains eleven excerpts of letters to Gerling dated 5 October 1821, 21 February 1822, 7 November 1822, 27 July 1823, 11 August 1823, 1 September 1823, 5 September 1823, 3 October 1823, 19 July 1827, 12 September 1838, and 14 November 1838, with four heliotrope signalling diagrams, three optical diagrams, a coordinate table, a historical footnote, and remarks signed by Krüger.

Section [II.] contains the published reports of 1821 and 1822, Schumacher's introduction, the coordinate table, and the historical remarks. Section [III.1] gives the plan of the work, its introduction, and the beginning of its first section. Section [III.2] contains excerpts from the reports of 7 January 1822, 31 January 1823, 16 February 1825, 21 November 1827, and 26 June 1828, the historical report of 8 February 1838, and excerpts dated 5 July 1840 and December 1844. Section [III.3] contains the complete thirty-three-row coordinate table and Krüger's historical remarks. The editable foldout depicts the triangulation networks, geographical outlines, legends, and scale.

\paragraph{Height Measurements (pp.~435--458).}
The title leaf and blank verso precede three texts on refraction [1]--[3], including the letters to Schumacher of 28 November 1824 and 27 December 1846 and the historical editorial note. The posthumous text on terrestrial refraction and height adjustment includes 71 error equations, 31 normal equations, station corrections, and Krüger's remarks. Three tables accompany the instructions for barometric height measurement.

\paragraph{The Heliotrope (pp.~459--484).}
The title leaf and blank verso precede the article in the \textit{Göttingische gelehrte Anzeigen} of 9 August 1821, with an optical diagram, and the contribution to the \textit{Astronomisches Jahrbuch} submitted on 26 December 1821. The letter to Olbers is dated 1 July 1821. The four letters to Schumacher are dated 11 July 1821, 8 November 1821, 10 July 1822, and 15 January 1827, with their notes and drawing. The article on adjusting the heliotrope includes a thirteen-figure plate. Two posthumous notes include formulas and a geometric drawing. Krüger's historical remarks give a diagram of the first construction.

\paragraph{Measurement Errors (pp.~485--506).}
The title leaf and blank verso precede the text on surveying instruments, the letters on measurement errors to Olbers (July 1825), Schumacher (14 August 1825), Bessel (29 October 1843 and 15 August 1844), and Gerling (17 April 1844), and the observation calculations. Krüger signed the historical remarks.

\paragraph{Reduction of Oblique Angles to the Horizon. Observations by Repetition. (pp.~507--520).}
The title leaf and blank verso precede three notes on the reduction of oblique angles to the horizon, a worked example, the calculation scheme, and the historical remarks. The texts on observations by repetition include the letter to Bessel of 27 January 1819, the recurrence and error formulas, and the historical remarks signed by Krüger.

\paragraph{Remarks on the Ninth Volume and Contents (pp.~521--528).}
F. Klein signed the historical remarks on the ninth volume. The original contents, final blank leaf, and publisher's advertisement close the volume.

\subsection*{Source copies and map}

The translation is based on the original-language AI transcription of Volume IX dated 11 November 2026, \texttt{gauss-werke-ix-1-528-latex.zip}. The same day's revision 106 was also consulted.

The digitized Göttingen copy of the 1903 edition (PPN23601515X) is the principal source. The Google Books copy at the Internet Archive and the HKUST Library copy are comparison witnesses. SUB Göttingen separately digitized the unfolded Hanover map, \textit{Übersicht der gemessenen Dreieckssysteme}. The Göttingen volume PDF omits the map. The Google volume shows folded strips.

\noindent\href{https://gdz.sub.uni-goettingen.de/download/pdf/PPN23601515X/PPN23601515X.pdf}{Principal source scan, Göttinger Digitalisierungszentrum}. \href{https://archive.org/details/carlfriedrichga01gausgoog}{Google Books copy, Internet Archive}. \href{https://lbezone.hkust.edu.hk/rse/?p=13258}{Comparison copy, HKUST Library}. \href{https://webdoc.sub.gwdg.de/ebook/e/2005/gausscd/html/kapitel_landv_karte.htm}{Hanover foldout map, SUB Göttingen}.

The blank leaves within pp.~1--528 occupy pp.~2, 4, 66, 106, 136, 142, 220, 244, 262, 294, 296, 330, 344, 436, 460, 486, 506, and 508. The historical title leaves, final unnumbered blank leaf, and publisher's advertisement are included.

\subsection*{Textual and graphical readings}

The quoted spellings are from the historical copies. The notes also describe the rendition of mathematical signs and figures in this edition.

The HKUST copy clarifies faint delimiters or small notation on pp.~53--54, 57--58, 60, 64, 69--72, 76--77, 80, 82, 86, 98, 102, 109--112, 119, 125, 129, 132, 138, 144, 152--162, 171, 195--199, 201--202, and 212. It also supports the network and connection list on pp.~298--299, both \(\tfrac13\,\text{Excess}\) table headings on pp.~304--305, and the damaged letter in \textit{20-maliger} on p.~441.

\noindent\href{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v9/pg00220.jpg}{HKUST, p.~212}. \href{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v9/pg00312.jpg}{HKUST, p.~304}. \href{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v9/pg00313.jpg}{HKUST, p.~305}. \href{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v9/pg00451.jpg}{HKUST, p.~441}.

The two low marks in the running head on page 6 and the trailing mark
after 54,24 in the page 18 observation table follow the principal copy. Their functions are uncertain. The star designation on page 9 uses the
same qualified kappa variant discussed below. The colon at \textit{Altona} on page 12 and \textit{Jun} without a period on page 15 follow the principal text.

The principal copy's separate point after \(\beta'\) in the weighting
formula on page 30 is retained. Its function is uncertain. The differing
latitude values on pages 38 and 39 follow the printed text without correction.
The signature on page 35 is supplied from the Google and HKUST copies.

The separate point before \textit{den} on page 51 follows the principal copy, with uncertain function. The gathering signature on that page follows the Google copy. The compact cross-shaped Greek designation in star row 8 is represented by a kappa variant. The exact historical typeform is uncertain. Numerical and geographical spellings in the Seeberg and survey tables follow the printed text, including unreduced seconds.

Faint citation delimiters on pages 64 and 71, small digits on page 69,
formula delimiters and the outer square on page 70, and a faint
parenthesis on page 72 follow the clearer HKUST copy. The separate point
before the final logarithm on page 69 follows the principal copy. Its function remains uncertain. The auxiliary table on page 77 preserves
the printed blank cells and abbreviated values. Diagrams on pages 73
and 75 preserve their labelled connections with approximate geometry.

The clipped rightmost column of the table on page 82 follows the HKUST
copy. The flattening values on pages 82 and 84 differ from those on
pages 83 and 87, as printed. The separate points on pages 84, 88, 93 and
94 and the raised point in the formula ending on page 91 are retained
without assigning them an additional mathematical function. A faint
closing parenthesis on page 86 and the fourth power on page 98 follow
the clearer HKUST copy. The diagrams on pages 100 and 103 use approximate
geometry while preserving their labelled connections and crossings.

The page range 30--32 cited on page 102 and small notation on pages
109--112 follow the clearer HKUST copy. The separate point before the
denominator on page 113 follows the principal copy. Its function is uncertain. The vertical stroke after cos on page 119 is present in the
principal, Google and HKUST copies. Its function remains uncertain.
Unclassified peripheral ink on pages 112, 117--118 and 120--121 is not
represented as additional mathematical characters.

The lowered point beneath 2345.09 on page 126 is retained separately
from the digits. Its function is uncertain. The short stroke near 8504.24
is unclassified. A faint closing parenthesis on page 129 follows the
clearer HKUST copy. That copy also clarifies the denominator 45360 and
delimiters on page 132 and the series on page 138.
On page 139 the gaps in 6,709 8436 473 and 1180 553 follow the principal
copy. Google has points at those positions. The separate point before
860 in the lower table follows the principal and is absent from Google.
The separate points on pages 138--140 are retained with uncertain functions.
Unclassified peripheral ink on pages 132, 137 and 140 is not represented
as additional mathematical characters.

Faint closing parentheses on page 144 follow the clearer HKUST copy. Those in the first \(\log\) hyp \(D\) formula on page 147 follow Google.
On page 160 the point after 89,437 follows the principal copy and is absent
from Google and HKUST. The two marks before 109 on page 161 and the
raised quote-like mark before 89 on page 162 are retained with uncertain
functions. The table value 788 on page 162 and denominator 5040 on
page 171 follow the clearer comparison witnesses. The separate points
on pages 163, 167, 169--171 follow the principal copy. Their functions are uncertain. Unclassified peripheral ink on pages 144, 147--150 and
166 is not represented as additional mathematical characters.

On page 195 the comma after \textit{zugefügt worden} follows the principal copy. Google and HKUST have a semicolon. On page 197 the period after the first
displayed 3,418 9411.803 follows the principal copy. The comparison copies have a comma.
The small coefficient on page 195 and cramped notation on pages 196--199
and 201--202 are supported by the clearer HKUST copy. The unclassified
isolated marks on pages 192 and 198 and in the otherwise blank degree cell
of the page 210 table are not represented as additional characters.
The separate points in the calculation field on page 203, after Es and
beside the first longitude equation on page 208, and above the minus
in formula 6) on page 209 follow the principal copy. Their functions are uncertain.

On page 212 the exponent 2 in the denominator of \(F\) follows the clearer
HKUST copy. The upper and lower marks between 434 and 2945 in \(k\)
follow the principal copy. Their functions remain uncertain. The separate
short stroke after the comma following \textit{gebrauchen} on page 225 follows
the principal copy and is absent from Google. Its textual status is uncertain.

On page 233 the principal semicolon after \textit{scheint} differs from the counterpart comma. The raised comma-like mark by the title on page 239 has uncertain function.
On page 242 the principal period after \textit{sein} differs from the counterpart colon.
Its point before \textit{Rechnungen} and the raised point before \textit{eine} on page 249 are
retained with uncertain function. The obscured text on page 250 of the Google copy follows the principal copy.
The principal scan clips the right-hand part of the system on page 270. The complete Google copy supplies that portion and the sideways orientation.
Unreadable areas of Google page 254 follow the principal copy. Separate marks
on pages 254--257, 260, 263--264 and 268--269 follow the principal copy. Their functions remain uncertain. The repeated e headings on page 265 are retained.

The separate marks beside the formulas on pages 272--273, the folios
on pages 274 and 276, the value 253 on page 276, the footnote on
page 278 and the two prose/display positions on page 281 follow the
principal copy. Their functions and physical origins are uncertain.
The closing rule on page 277 occurs in the Google copy alone.
On page 286 the first item has a comma after I in the principal copy. The comparison copy has a point. The inferior logarithmic marks on
page 287 are represented by \(n\). Their exact printed type is uncertain.
The separate marks on pages 292 and 297 and in the Wilsede row on
page 298 follow the principal copy. Their functions are uncertain.
The first Wilsede leader is comma-shaped in the principal copy and
point-shaped in HKUST. On page 300 the triangle 20 sum has a point
in 0.545, whereas Google has a comma. The separate point in triangle 8
and the dash below the middle table follow the principal positions.
The upper point above the comma in triangle 48 on page 301 follows
the principal copy. Isolated marks on pages 283, 293 and 301 occur in the comparison copies alone. Unidentified peripheral ink on pages 282--285
is not represented as additional characters. The page 299 network
preserves the printed incidences and labels with approximate geometry.

On p.~444 the principal copy reads \textit{Nach diesem}, referring to the handbook, and puts the subsequent reference to that handbook in parentheses. The rotation abbreviations on pp.~481--482 retain the German initials L (\textit{links}), O (\textit{oben}), R (\textit{rechts}), and U (\textit{unten}).

The signature on page 465 and the terminal rule on page 466 follow the
Google comparison copy and are absent from the principal scan.
The isolated points on pages 473, 474 and 480 follow the principal copy. Their function is uncertain. The plate labels on page 477 retain the
printed J and lower-case c, differing from the prose references I and CC.
The principal copy has a semicolon after Müller on page 489, where Google has a comma. The raised point on page 495 follows the principal copy and is absent from Google.
The terminal point after \textit{Bremervörde} in the page 492 diagram is uncertain
in the principal copy and dot-like in Google. The irregular ink attached
to the readable word \textit{Ich} on page 495 is not reproduced as an additional sign.
The separate points before \textit{Fernrohr} on page 501 and \textit{Fehler} on page 515
follow the principal copy and are absent from Google. Their function is uncertain.
The signature IX. / 64 on page 505 follows Google and is absent from the
principal scan. Faint parentheses on page 512 follow the readable comparison
copy. The bracket-like mark between the equals sign and cube root in the
definition of \(\mu\) on page 513 is represented by \texttt{]}. Its function is uncertain.
Irregular peripheral ink near \textit{Aus} and the final exponent on page 516 is
not represented as additional text.
On page 519 the exponent 2 in the elimination equation and exponent 4
in the reciprocal-weight numerator follow the principal copy. The Google superscripts are filled. The date 18 September 1822 on page 526 follows
the principal copy. Google appears to read 19. The separate point after
\textit{Auszug} on page 526 is retained. Unidentified peripheral ink near the
heading on page 521, \textit{Azimuth} on page 524 and \textit{an Olbers} on page 526 is
not represented as additional characters. On page 528 the principal copy prints \textit{Uber Messungsfehler} with unaccented \textit{Uber}, and gives \textit{Messungsfehler} and \textit{Repetitionsbeobachtungen} without colons. The extra point in
the 1822 Juli 10 leader and comma-shaped mark before heading B. in the
advertisement are retained with uncertain functions. The advertisement follows the principal final leaf. It has no counterpart in the Google copy.

The unfolded Hanover map follows the separate SUB Göttingen copy. Its geometry, stroke weights, and colour-band offsets approximate the printed drawing. Overprinted contour centre lines at Pugelatz, Fuhrenberg, and the ray to Inselsberg cannot be distinguished throughout. The obscured portions remain open.

The quotation from Gauss's letter to v.~Schrenck of 3 August 1835 also appears in the \textit{General-Bericht über die mitteleuropäische Gradmessung für das Jahr 1865}. Berlin, Georg Reimer, 1866, pp.~23--24.\par
\noindent\href{https://books.google.com/books?id=VBNDAAAAcAAJ\&pg=PA24}{Earlier printing of the letter, Google Books}.

\clearpage
\endgroup
\clearpage
\markboth{}{}
\renewcommand{\EdPrefix}{de-}
\pdfbookmark[-1]{Part III. Modern German translation}{de-edition}
\hypertarget{part-de}{}\zlabel{part-de}
\begingroup
\pdfglyphtounicode{tfm:lmex10/parenleftbig}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightbig}{0029}
\pdfglyphtounicode{tfm:lmex10/braceleftbig}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightbig}{007D}
\pdfglyphtounicode{tfm:lmex10/summationdisplay}{2211}
\pdfglyphtounicode{tfm:lmex10/bracketleftBig}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketleftbig}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightBig}{005D}
\pdfglyphtounicode{tfm:lmex10/parenleftBig}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightBig}{0029}
\pdfglyphtounicode{tfm:lmex10/parenleftbigg}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightbigg}{0029}
\pdfglyphtounicode{tfm:lmex10/parenleftBigg}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightBigg}{0029}
\pdfglyphtounicode{tfm:lmex10/bracketrightbig}{005D}
\pdfglyphtounicode{tfm:lmex10/bracketleftbigg}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightbigg}{005D}
\pdfglyphtounicode{tfm:lmex10/bracketleftBigg}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightBigg}{005D}
\pdfglyphtounicode{tfm:lmex10/braceleftBig}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightBig}{007D}
\pdfglyphtounicode{tfm:lmex10/braceleftbigg}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightbigg}{007D}
\pdfglyphtounicode{tfm:lmex10/braceleftBigg}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightBigg}{007D}
\pdfglyphtounicode{tfm:eufm10/A}{D835 DD04}
\pdfglyphtounicode{tfm:eufm10/B}{D835 DD05}
\pdfglyphtounicode{tfm:eufm10/C}{212D}
\pdfglyphtounicode{tfm:eufm10/D}{D835 DD07}
\pdfglyphtounicode{tfm:eufm10/E}{D835 DD08}
\pdfglyphtounicode{tfm:eufm10/F}{D835 DD09}
\pdfglyphtounicode{tfm:eufm10/x}{D835 DD35}
\pdfglyphtounicode{tfm:eufm10/Y}{D835 DD1C}
\pdfglyphtounicode{tfm:eufm10/Z}{2128}
\pdfglyphtounicode{tfm:lmex10/radicalBig}{221A}
\pdfglyphtounicode{tfm:lmex10/radicalbig}{221A}
\pdfglyphtounicode{tfm:lmex10/radicalBigg}{221A}
\pdfglyphtounicode{tfm:lmex10/radicalbigg}{221A}
\pdfglyphtounicode{tfm:lmex10/integraltext}{222B}
\pdfglyphtounicode{tfm:lmex10/integraldisplay}{222B}
\newbox\GaussOldenburgBraceBody
\newbox\GaussOldenburgBraceMeasure
\GaussNewcommand{\GaussOldenburgMarkedBrace}[3]{%
  \pdfliteral direct{/Span << /ActualText <FEFF#1> >> BDC}%
  \hbox{$\nulldelimiterspace=0pt\relax
    \displaystyle\left#2\copy\GaussOldenburgBraceMeasure\right#3$}%
  \pdfliteral direct{EMC}%
}
\GaussNewcommand{\GaussOldenburgBraceAssembly}[2]{%
  \mathinner{\hbox{%
    \mathsurround=0pt\relax
    \setbox\GaussOldenburgBraceBody=\hbox{$\displaystyle#1$}%
    \setbox\GaussOldenburgBraceMeasure=\hbox{}%
    \ht\GaussOldenburgBraceMeasure=\ht\GaussOldenburgBraceBody
    \dp\GaussOldenburgBraceMeasure=\dp\GaussOldenburgBraceBody
    \GaussOldenburgMarkedBrace{007B}{\{}{.}%
    \copy\GaussOldenburgBraceBody
    #2%
  }}%
}
\GaussNewcommand{\GaussOldenburgBracePair}[1]{%
  \GaussOldenburgBraceAssembly{#1}{\GaussOldenburgMarkedBrace{007D}{.}{\}}}%
}
\GaussNewcommand{\GaussOldenburgLeftBrace}[1]{%
  \GaussOldenburgBraceAssembly{#1}{\kern\nulldelimiterspace}%
}
\GaussNewcommand{\GaussRightBrace}[1]{%
  \mathinner{\hbox{%
    \mathsurround=0pt\relax
    \setbox\GaussOldenburgBraceBody=\hbox{$\displaystyle#1$}%
    \setbox\GaussOldenburgBraceMeasure=\hbox{}%
    \ht\GaussOldenburgBraceMeasure=\ht\GaussOldenburgBraceBody
    \dp\GaussOldenburgBraceMeasure=\dp\GaussOldenburgBraceBody
    \kern\nulldelimiterspace
    \copy\GaussOldenburgBraceBody
    \GaussOldenburgMarkedBrace{007D}{.}{\}}%
  }}%
}
\GaussNewcommand{\GaussSquareBracketPair}[1]{%
  \mathinner{\hbox{%
    \mathsurround=0pt\relax
    \setbox\GaussOldenburgBraceBody=\hbox{$\displaystyle#1$}%
    \setbox\GaussOldenburgBraceMeasure=\hbox{}%
    \ht\GaussOldenburgBraceMeasure=\ht\GaussOldenburgBraceBody
    \dp\GaussOldenburgBraceMeasure=\dp\GaussOldenburgBraceBody
    \GaussOldenburgMarkedBrace{005B}{[}{.}%
    \copy\GaussOldenburgBraceBody
    \GaussOldenburgMarkedBrace{005D}{.}{]}%
  }}%
}
\pagestyle{empty}
\setlength{\parindent}{1.5em}
\GaussNewcommand{\GaussIXMathCopy}[2]{%
  \pdfliteral direct{/Span << /ActualText (#1) >> BDC}#2\pdfliteral direct{EMC}%
}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\begin{center}
{\Large Carl Friedrich Gauss\par}\medskip
{\LARGE Werke, Band IX\par}\bigskip
{\large Geodätische Schriften\par}\medskip
Übertragung in modernes Deutsch\par
\end{center}
\section*{Zu dieser Übersetzung}
\noindent Carl Friedrich Gauss, \textit{Werke}, Band IX, \textit{Geodäsie. Fortsetzung von Band IV}. Die Königliche Gesellschaft der Wissenschaften zu Göttingen gab die historische Ausgabe 1903 heraus. Sie erschien in Kommission bei B. G. Teubner in Leipzig. L. Krüger bearbeitete den Band mit Unterstützung von A. Börsch. M. Brendel leitete die allgemeine Redaktion.

Diese Übertragung ins heutige Deutsch umfasst den historischen Vorspann und S.~1--528 mit der hannoverschen Faltkarte und der Verlagsanzeige. OpenAI GPT-6.1 Sol (Ultra) fertigte die KI-Übersetzung und den Satz auf Grundlage der editierbaren Transkription der Ausgabe von 1903 an. Die Urheberschaft der historischen Texte, der Anmerkungen und der Abbildungen ist im Band ausgewiesen, soweit sie bekannt ist.

\noindent\hyperlink{gaussix-sources}{Quellen und Textanmerkungen}

\begingroup
\clearpage\thispagestyle{empty}
\noindent\makebox[\linewidth][c]{%
\begin{tikzpicture}
\draw[line width=.65pt] (0,0) rectangle (\textwidth,224mm);
\draw[line width=.3pt] (6mm,6mm) rectangle (\textwidth-6mm,218mm);
\node[anchor=north,inner sep=0pt,text width=\dimexpr\textwidth-16mm\relax,align=center] at (.5\textwidth,197mm) {%
{\Large\bfseries CARL FRIEDRICH GAUSS}\par\vspace{12mm}
{\Huge\bfseries WERKE}\par\vspace{16mm}
{\large\textls[200]{NEUNTER BAND}}\par\vspace{17mm}
{\footnotesize HERAUSGEGEBEN}\par\vspace{8mm}
{\scriptsize VON DER}\par\vspace{9mm}
{\normalsize\bfseries KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN}\par\vspace{7mm}
{\scriptsize ZU}\par\vspace{6mm}
{\large\textls[180]{GÖTTINGEN}}\par\vspace{28mm}
{\small IN KOMMISSION BEI B. G. TEUBNER IN LEIPZIG}\par\vspace{3mm}
{\small 1903.}};
\end{tikzpicture}}\par
\clearpage\null
\clearpage\thispagestyle{empty}
\vspace*{76mm}
\begin{center}
{\Large CARL FRIEDRICH GAUSS WERKE}\par\vspace{12mm}
{\large BAND IX.}
\end{center}
\clearpage\null
\clearpage\thispagestyle{empty}
\begin{center}
\vspace*{10mm}
{\Large CARL FRIEDRICH GAUSS}\par\vspace{10mm}
{\Huge\bfseries WERKE}\par\vspace{14mm}
{\large\textls[200]{NEUNTER BAND.}}\par\vspace{11mm}
\includegraphics[trim=12bp 14bp 14bp 27bp,clip,width=44mm]{de_gauss_title_vignette_1870.jpg}\par\vspace{18mm}
{\footnotesize HERAUSGEGEBEN}\par\vspace{3mm}
{\scriptsize VON DER}\par\vspace{3mm}
{\small KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN}\par\vspace{3mm}
{\scriptsize ZU}\par\vspace{4mm}
{\large\textls[180]{GÖTTINGEN.}}\par\vspace{3mm}
{\small IN KOMMISSION BEI B. G. TEUBNER IN LEIPZIG.}\par\vspace{3mm}
{\small 1903.}
\end{center}
\clearpage\null
\endgroup

\clearpage
\begin{center}
{\Large BESTIMMUNG}\par\vspace{8mm}
{\small DES}\par\vspace{8mm}
{\LARGE\textls[100]{BREITENUNTERSCHIEDS}}\par\vspace{8mm}
{\small ZWISCHEN DEN}\par\vspace{7mm}
{\large STERNWARTEN VON GÖTTINGEN UND ALTONA}\par\vspace{7mm}
{\small DURCH}\par\vspace{7mm}
{\normalsize BEOBACHTUNGEN MIT DEM RAMSDENSCHEN ZENITSEKTOR}\par\vspace{7mm}
{\small VON}\par\vspace{7mm}
{\large\textls[100]{CARL FRIEDRICH GAUSS,}}\par\smallskip
{\scriptsize
RITTER DES GUELPHEN- UND DANNEBROG-ORDENS; KÖNIGLICH GROSSBRITANNISCH-HANNOVERSCHER HOFRAT;\\
PROFESSOR DER ASTRONOMIE UND DIREKTOR DER STERNWARTE IN GÖTTINGEN;\\
MITGLIED DER AKADEMIEN UND SOZIETÄTEN VON BERLIN, KOPENHAGEN, EDINBURGH, GÖTTINGEN,
LONDON, MÜNCHEN, NEAPEL, PARIS, PETERSBURG UND STOCKHOLM SOWIE DER
AMERIKANISCHEN, ITALIENISCHEN, KURLÄNDISCHEN, LONDONER ASTRONOMISCHEN U. A.
}\par\vspace{15mm}
\rule{.35\textwidth}{.4pt}\par\medskip
{\large\textls[170]{GÖTTINGEN,}}\par\medskip
BEI VANDENHOECK UND RUPRECHT.\par\medskip
1828.
\end{center}
\vfill\noindent IX.\hfill 1\par

\clearpage
\null

\clearpage
\begin{center}
{\LARGE\textls[170]{INHALT.}}\par\medskip
\rule{.09\textwidth}{.4pt}
\end{center}
\noindent Einleitung\dotfill S.\quad 5\par
\noindent\makebox[8mm][r]{I.}\quad Die beobachteten Sterne.\dotfill \quotedblbase\quad 8\par
\noindent\makebox[8mm][r]{II.}\quad Die Beobachtungen\dotfill \quotedblbase\quad 10\par
\noindent\makebox[8mm][r]{III.}\quad Ergebnisse\dotfill \quotedblbase\quad 29\par
\noindent\hspace*{12mm}\begin{minipage}{\dimexpr\textwidth-24mm\relax}
Einfachste Kombination der Beobachtungen zur Bestimmung des Breitenunterschieds, Art.\ 1.
Genauigkeit der Beobachtungen, Art.\ 2. Kollimationsfehler, Art.\ 3.
Absolut vorteilhafteste Kombination der Beobachtungen, Art.\ 4---7.
Berücksichtigung der unregelmäßigen Teilungsfehler, Art.\ 8---11. Lage der Beobachtungsplätze, Art.\ 12.
Bestimmung der absoluten Polhöhe der Göttinger Sternwarte aus Beobachtungen des Polarsterns
am \textsc{Reichenbach}schen Meridiankreis, Art.\ 13---17. Endergebnis der hannoverschen
Gradmessung, Art.\ 18---20. Vergleich der Deklinationen der beobachteten Zenitsterne mit den
Bestimmungen von \textsc{Bradley} und \textsc{Piazzi}, Art.\ 21.
\end{minipage}\par
\noindent\makebox[8mm][r]{IV.}\quad Breitenbestimmung der Sternwarte Seeberg\dotfill \quotedblbase\quad 52\par
\noindent Zusatz zu [Art.\ 20] S.\ 48\dotfill \quotedblbase\quad 56\par
\begin{center}\rule{.23\textwidth}{.4pt}\end{center}
\vfill\begin{flushright}$1^{\ast}$\end{flushright}

\clearpage
\null

\clearpage
\vspace*{12mm}
\begin{center}
{\large BESTIMMUNG DES BREITENUNTERSCHIEDS}\par\medskip
{\small ZWISCHEN}\par\medskip
{\large DEN STERNWARTEN VON GÖTTINGEN UND ALTONA\\
DURCH BEOBACHTUNGEN\\
MIT DEM RAMSDENSCHEN ZENITSEKTOR.}\par\medskip
\rule{.12\textwidth}{.4pt}\par\bigskip
{\large EINLEITUNG.}
\end{center}

Durch die Dreieckskette, die ich in den Jahren 1821---1824 durch das Königreich Hannover
entlang des Göttinger Meridians geführt habe, sind die Sternwarten von Göttingen und Altona
mit größter Genauigkeit trigonometrisch miteinander verbunden. Diese Messungen werden
später ausführlich veröffentlicht. Hier sei nur bemerkt, dass die absoluten Größen
auf der von Herrn Professor \textsc{Schumacher} in Holstein mit äußerster Genauigkeit
gemessenen Basis beruhen, mit der das Dreieckssystem durch die Seite Hamburg-Hohenhorn
verbunden ist. Die Orientierung stützt sich auf die Beobachtungen mit dem Göttinger
Passagenfernrohr, da die Sternwarte und das nördliche Meridianzeichen selbst Dreieckspunkte
sind. Die Sternwarten von Göttingen und Altona liegen durch einen merkwürdigen Zufall
bis auf weniger als eine Hausbreite auf demselben Meridian. Obwohl die absoluten Polhöhen
durch Beobachtungen mit fest aufgestellten Meridianinstrumenten bestimmt sind, war es
doch wichtig, den Breitenunterschied noch auf eine andere Weise mit ein und demselben
Instrument zu bestimmen, und ich hatte das Glück,

\clearpage
\noindent\makebox[10mm][l]{6}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES\,\quotedblbase\,BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\par
\noindent dazu den ausgezeichneten Zenitsektor von \textsc{Ramsden} verwenden zu können,
der bekanntlich bei der englischen Gradmessung einem ähnlichen Zweck gedient hat.
Die Beobachtungen, die ich damit im Frühjahr 1827 angestellt habe, und ihre Ergebnisse
sind der Hauptgegenstand dieser Schrift.

Wenn viele Sterne nacheinander zu beobachten sind, lassen sich die Beobachtungen mit diesem
Instrument kaum ohne die Hilfe eines geübten Assistenten ausführen. Herr Professor
\textsc{Schumacher} hatte daher die Güte, Herrn Ingenieurleutnant von
\textsc{Nehus}[\textsuperscript{*})] mit Genehmigung Seiner Majestät des Königs von Dänemark
für die Beobachtungen an beiden Orten damit zu beauftragen. Dieser sehr geschickte Beobachter
übernahm fortlaufend das Ablesen der Mikrometerschraube und das Einstellen des Lotfadens.
Ich selbst beobachtete die Durchgänge an den Meridianfäden und stellte den zum Meridian
senkrechten Faden auf die Sterne ein. Nur in den beiden ersten Beobachtungsnächten in Altona
übernahm ein anderer Assistent jene Aufgabe. Deshalb habe ich diese Beobachtungen nicht
aufgenommen, zumal die Erfahrung bestätigte, dass verschiedene Personen die Halbierung
der Punkte durch den Lotfaden unterschiedlich einschätzten.

Das Instrument ist durch die ausführliche Beschreibung von \textsc{Mudge} hinreichend
bekannt. In Göttingen konnte es in der Sternwarte selbst unter dem östlichen Meridianspalt
aufgestellt werden. In Altona war das nicht möglich. Daher wurde es im Garten von Herrn
Professor \textsc{Schumacher}, in dem die dortige Sternwarte selbst steht, unter demselben
Beobachtungszelt aufgestellt, das \textsc{Mudge} in England benutzt hatte. Die Stabilität der
Aufstellung auf eingerammten Pfählen ließ nichts zu wünschen übrig. Die Nivellierung der
Vertikalachse wurde täglich überprüft, und gewöhnlich war fast nichts zu ändern. Dasselbe
gilt für die Horizontalachse.

Um die Ebene des Teilkreises in den Meridian zu bringen, wurde in Göttingen das südliche
Meridianzeichen benutzt. Es steht zwar im Meridian des westlichen Spalts, doch ließ sich sein
Azimut am Standort des Sektors mit größter Genauigkeit berechnen. In Altona ließ sich kein
ähnliches Verfahren anwenden. Dort wurde der Teilkreis zunächst mithilfe der bekannten
absoluten Zeit anhand eines kulminierenden Sterns sehr nahe in den

\vfill\noindent\rule{.24\textwidth}{.4pt}\par
{\footnotesize\noindent [\textsuperscript{*}) Handschriftliche Bemerkung:] \textsc{Nehus} starb am 17. April 1844 an zurückgetretener Grippe.\par}

\clearpage
\noindent\mbox{}\hfill EINLEITUNG.\hfill 7\par
\noindent Meridian gebracht. Durch Beobachtung mehrerer Sterne über die ganze Ausdehnung
des Teilkreises ließ sich dann leicht die noch nötige kleine Korrektur der Einstellung
bestimmen. Wie bereits erwähnt, wurden jede Nacht auch die Durchgänge der am Sektor
kulminierenden Sterne an den Meridianfäden beobachtet, und die Rektaszensionen der Sterne
waren bekannt. Damit ließ sich die richtige Ausrichtung im Meridian fortwährend zuverlässig
überprüfen. Nur einmal war eine geringfügige Nachstellung nötig. In der Regel wechselte
von einer Nacht zur nächsten die Stellung des Teilkreises zwischen Ost und West. Nur gegen
Ende der Beobachtungen wurde von dieser Regel gelegentlich abgewichen, um die Zahl der
Beobachtungen auf beide Lagen annähernd gleich zu verteilen. Dann wurde der Sektor in
einer Nacht einmal oder mehrmals gewendet.

Die Anzeigen des Barometers sowie des Innen- und Außenthermometers wurden jede Nacht
mindestens dreimal aufgezeichnet, zu Beginn, in der Mitte und am Ende der Beobachtungen.
Nach dem Vorbild von \textsc{Mudge} wurde ebenso der Temperaturunterschied zwischen dem
oberen und unteren Ende des Sektors aufgezeichnet, da er den Teilkreis und den Radius
in ungleichem Verhältnis verändert. Dass im Übrigen jede weitere durch die Bauart des
Instruments vorgeschriebene Vorsichtsmaßnahme sorgfältig beachtet wurde, braucht wohl
nicht eigens erwähnt zu werden. Dazu gehörte etwa, das Wassergefäß, in das das Lot hängt,
ausreichend gefüllt zu halten und möglichst dieselben Gewindegänge der Mikrometerschraube
zu benutzen. Bei jedem Stern wurde der Lotfaden unabhängig von der vorhergehenden Einstellung
neu auf den oberen Punkt (den Mittelpunkt des Gradbogens) eingestellt. Die Einstellung
auf den nächsten Teilungspunkt (oder die beiden nächsten) wurde in der Regel mehrmals
wiederholt. Aus den verschiedenen Ablesungen der Mikrometerschraube, die meistens bis auf
wenige Dezimalbruchteile einer Sekunde übereinstimmten, wurde der Mittelwert gebildet.

\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{18mm}
\begin{center}
{\large I.}\par\medskip
{\Large DIE BEOBACHTETEN STERNE.}
\end{center}

Anfangs hatte ich 38 Sterne in für die Beobachtung geeigneten Lagen ausgewählt.
Gegen Ende der Beobachtungen in Göttingen fügte ich noch fünf weitere hinzu, weil ich
befürchtete, ungünstiges Wetter könnte den Abschluss der Beobachtungen in Altona so weit
verzögern, dass ein beträchtlicher Teil der zuerst ausgewählten Sterne wegen ihrer dann
tagsüber eintretenden Kulmination nicht oft genug beobachtet werden könnte. Diese Befürchtung
bestätigte sich jedoch nur in geringem Maße, und nur ein einziger Stern wurde in Altona bloß
einseitig beobachtet. Ich gebe hier die mittlere Stellung dieser Sterne, reduziert auf den
Anfang des Jahres 1827. Die Deklinationen sind die Ergebnisse der Beobachtungen mit dem
Zenitsektor selbst. Die Rektaszensionen, deren genaueste Bestimmung für den vorliegenden
Zweck unwesentlich ist, beruhen meist nur auf einer einmaligen Beobachtung am Meridiankreis,
deren Reduktion Herr \textsc{von Heiligenstein} freundlicherweise berechnet hat.
Der Bequemlichkeit halber bezeichne ich die Sterne mit fortlaufenden Nummern. Nr.\ 8, 13, 15
und 31 sind Doppelsterne. Beim ersten wurde stets der nachfolgende Stern eingestellt, bei
den beiden folgenden die Mitte. Bei Nr.\ 31 ist der Begleitstern so lichtschwach, dass er
im Fernrohr des Sektors selbst bei versuchsweise verdunkeltem Gesichtsfeld stets unsichtbar
blieb. Herr Professor \textsc{Schumacher} bemerkte ihn dagegen im lichtstärkeren Fernrohr
des \textsc{Reichenbach}schen Meridiankreises sofort, obwohl uns damals nicht bekannt war,
dass andere Astronomen diesen Stern bereits als Doppelstern erkannt hatten.

\clearpage
\noindent\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDS USW.\quad I.\quad DIE BEOBACHTETEN STERNE.}\makebox[10mm][r]{9}\par
\begin{center}
\begin{minipage}[t]{.49\textwidth}\centering
{\scriptsize\setlength{\tabcolsep}{1.2pt}\GaussNewcommand{\arraystretch}{1.2}\begin{tabular}{r|l|rrr|rrr|}
\multicolumn{2}{c|}{Bezeichnung}&\multicolumn{3}{c|}{Rektasz. 1827}&\multicolumn{3}{c|}{Dekl. 1827}\\\hline
1&24 Canum&$13^{\mathrm h}$&$27^{\mathrm m}$&$22^{\mathrm s}{,}39$&$49^\circ$&$54'$&$11''{,}62$\\
2&83 Ursae&&$34$&$9{,}77$&$55$&$33$&$34{,}98$\\
3&$\eta$ Ursae&&$40$&$42{,}86$&$50$&$10$&$46{,}20$\\
4&86 Ursae&&$47$&$28{,}48$&$54$&$34$&$55{,}55$\\
5&&&$50$&$45{,}55$&$55$&$25$&$59{,}22$\\
6&P. 13. 289&&$55$&$19{,}44$&$46$&$35$&$39{,}14$\\
7&13 Bootis&$14$&$1$&$49{,}02$&$50$&$16$&$43{,}44$\\
8&$\varkappa$ Bootis seq.&&$7$&$16{,}93$&$52$&$36$&$7{,}47$\\
9&P. 14. 56&&$12$&$5{,}39$&$56$&$13$&$36{,}51$\\
10&$\theta$ Bootis&&$19$&$18{,}40$&$52$&$39$&$12{,}05$\\
11&P. 14. 131&&$27$&$50{,}42$&$53$&$39$&$33{,}02$\\
12&P. 14. 164&&$35$&$24{,}18$&$52$&$58$&$55{,}66$\\
13&39 Bootis med.&&$43$&$48{,}37$&$49$&$26$&$9{,}46$\\
14&P. 14. 235&&$50$&$38{,}71$&$50$&$20$&$22{,}49$\\
15&44 Bootis med.&&$58$&$5{,}30$&$48$&$19$&$52{,}47$\\
16&&$15$&$7$&$8{,}12$&$49$&$13$&$46{,}68$\\
17&P. 15. 39&&$10$&$33{,}95$&$51$&$34$&$53{,}72$\\
18&&&$15$&$0{,}55$&$52$&$35$&$5{,}87$\\
19&&&$21$&$50{,}88$&$54$&$37$&$34{,}87$\\
20&&&$30$&$42{,}13$&$54$&$29$&$54{,}30$\\
21&&&$38$&$9{,}07$&$52$&$54$&$37{,}09$\\
22&&&$42$&$14{,}32$&$46$&$16$&$4{,}70$\\
\end{tabular}}\end{minipage}\hfill
\begin{minipage}[t]{.49\textwidth}\centering
{\scriptsize\setlength{\tabcolsep}{1.2pt}\GaussNewcommand{\arraystretch}{1.2}\begin{tabular}{r|l|rrr|rrr}
\multicolumn{2}{c|}{Bezeichnung}&\multicolumn{3}{c|}{Rektasz. 1827}&\multicolumn{3}{c|}{Dekl. 1827}\\\hline
23&&$15^{\mathrm h}$&$48^{\mathrm m}$&$16^{\mathrm s}{,}24$&$56^\circ$&$20'$&$27''{,}00$\\
24&&&$54$&$10{,}23$&$50$&$22$&$39{,}41$\\
25&$\theta$ Draconis&&$58$&$39{,}70$&$59$&$1$&$47{,}14$\\
26&&$16$&$4$&$24{,}06$&$50$&$38$&$13{,}12$\\
27&P. 16. 33&&$7$&$24{,}92$&$46$&$20$&$17{,}04$\\
28&P. 16. 56&&$11$&$34{,}31$&$53$&$40$&$13{,}41$\\
29&&&$16$&$2{,}19$&$52$&$27$&$11{,}06$\\
30&&&$20$&$38{,}75$&$55$&$36$&$4{,}73$\\
31&&&$26$&$34{,}90$&$45$&$58$&$5{,}85$\\
32&16 Draconis&&$32$&$6{,}42$&$53$&$15$&$3{,}64$\\
33&&&$37$&$53{,}85$&$50$&$16$&$13{,}67$\\
34&&&$42$&$1{,}51$&$57$&$5$&$37{,}79$\\
35&&&$45$&$2{,}26$&$46$&$56$&$48{,}53$\\
36&P. 16. 253&&$49$&$21{,}51$&$46$&$49$&$22{,}01$\\
37&P. 16. 291&&$56$&$11{,}73$&$56$&$56$&$42{,}35$\\
38&P. 16. 310&$17$&$0$&$15{,}10$&$49$&$2$&$47{,}09$\\
39&P. 17. 20&&$4$&$23{,}12$&$58$&$29$&$49{,}33$\\
40&P. 17. 38&&$8$&$1{,}46$&$56$&$52$&$21{,}74$\\
41&74 Herculis&&$15$&$28{,}30$&$46$&$24$&$52{,}90$\\
42&P. 17. 120&&$20$&$53{,}56$&$57$&$10$&$13{,}11$\\
43&$\beta$ Draconis&&$26$&$31{,}90$&$52$&$25$&$57{,}91$\\
&&&&&&&\\
\end{tabular}}\end{minipage}
\end{center}
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{18mm}
\begin{center}
{\large II.}\par\medskip
{\Large DIE BEOBACHTUNGEN.}
\end{center}

Ein vollständiger Abdruck des Tagebuchs in seiner ursprünglichen Form hätte den Umfang
dieser Schrift mehr als verdoppelt und schien mir überflüssig. Ich gebe daher die
Beobachtungen sogleich nach Sternen geordnet wieder.

Die erste Spalte enthält die Zenitdistanzen, wie sie das Instrument geliefert hat,
das heißt die bloße Reduktion der Ablesung. Nördliche Zenitdistanzen gelten als positiv,
südliche als negativ.

Die zweite Spalte gibt die gemeinsame Wirkung der Refraktion und der ungleichen Ausdehnung
des Instruments infolge des Temperaturunterschieds zwischen dem oberen und dem unteren Teil
an. Die größten vorgekommenen Unterschiede waren $+1^\circ{,}2$ Réaum.\ (das obere
Thermometer zeigte mehr an) und $-0^\circ{,}6$. Um ein unverfälschtes Ergebnis zur
Beurteilung der gegenseitigen Übereinstimmung der Beobachtungen zu erhalten, habe ich die
Mühe nicht gescheut, den Betrag für jede einzelne Beobachtung zu berechnen. Dabei habe ich
einige kleine, sich leicht anbietende Rechenvorteile genutzt.

Die dritte Spalte enthält die Reduktion auf den mittleren Ort zu Jahresbeginn wegen
Aberration, Nutation und Präzession. Bei einigen Sternen kommt noch die Eigenbewegung hinzu.
Für die jährliche Eigenbewegung in Deklination wurde nämlich angenommen:
\begin{center}
\begin{tabular}{@{}lr@{\quad}c@{\quad}l@{}}
für&10&.\ .\ .\ .\ .\ .\ .&$-0''{,}42$\\
&25&.\ .\ .\ .\ .\ .\ .&$+0{,}33$\\
&37&.\ .\ .\ .\ .\ .\ .&$+0{,}38$.
\end{tabular}
\end{center}

\clearpage
\noindent\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDS USW.\quad II.\quad DIE BEOBACHTUNGEN.}\makebox[10mm][r]{11}\par
\noindent Bei den beiden ersten Sternen steht die Eigenbewegung seit Langem fest. Bei Nr.\ 37
zeigt sie sich beim Vergleich mit der Bestimmung von \textsc{Piazzi} so, dass sie nicht zu
bezweifeln ist, sofern diese Bestimmung richtig ist\textsuperscript{*}). Der Berechnung
der Aberration, Nutation und Präzession liegen die wertvollen Tafeln von \textsc{Baily}
zugrunde. Nach ihnen wurde für jeden Stern mit Unterstützung der Herren von
\textsc{Nehus} und \textsc{Petersen} eine Ephemeride in Abständen von zehn Tagen berechnet
und darin unter Berücksichtigung der zweiten Differenzen interpoliert.

Die vierte Spalte enthält schließlich die Summe der ersten drei, also die wahre,
nur noch mit dem Kollimationsfehler behaftete Zenitdistanz für die mittlere Stellung
zu Beginn des Jahres 1827, wie sie sich aus jeder einzelnen Beobachtung ergibt.

\medskip\noindent\rule{.24\textwidth}{.4pt}\par
{\footnotesize
\noindent\textsuperscript{*}) Die Richtigkeit der auf 8 Beobachtungen beruhenden Bestimmung
dieses Sterns durch \textsc{Piazzi} wird durch die enge Übereinstimmung mit der Angabe in der
älteren Ausgabe seines Verzeichnisses von 1803 bestätigt, die auf 6 Beobachtungen beruhte.
Die genaue Größe der Eigenbewegung bleibt dennoch etwas ungewiss, weil das Jahr, das dem
Mittel der Beobachtungen entspricht, unbekannt ist. Es ist bemerkenswert, eine derart
beträchtliche Eigenbewegung bei einem Stern 7.\ Größe zu finden. Auch Nr.\ 11 scheint in
dieser Hinsicht die Aufmerksamkeit der Astronomen zu verdienen.\par}
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\begingroup
\setlength{\arraycolsep}{2.2pt}
\setlength{\tabcolsep}{0pt}
\GaussNewcommand{\arraystretch}{1.00}
\def\ixStar#1{\par\noindent\hfill{\normalsize\textls[80]{#1}}\hfill\null\par\smallskip}
\footnotesize

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 12}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

\vspace*{.19\textheight}
\ixStar{1.\quad (24 Canum Venaticorum)}
\noindent
\par\medskip

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 14}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

\noindent%
\par\medskip
\ixStar{8.\quad (\(\kappa\) Bootis, nachfolgender Stern)}
\noindent%
\par\medskip

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 16}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

\ixStar{11.\quad (Piazzi 14.131)}
\noindent%
\par\medskip
\noindent\textbf{IX.}\hfill 3\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 18}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

\ixStar{16.}
\noindent%
\par\medskip
\noindent\hfill \(3^{*}\)\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 20}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

\ixStar{21.}
\noindent%
\par\medskip

\par
\endgroup

\clearpage
\noindent\makebox[10mm][l]{22}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\par
\begin{center}26.\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}\hfill\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Teilkreis West.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}\hfill\begin{minipage}[t]{.495\textwidth}\centering Altona. Teilkreis West.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}27.\quad (Piazzi 16.33)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}\hfill\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Teilkreis West.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}\hfill\begin{minipage}[t]{.495\textwidth}\centering Altona. Teilkreis West.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}28.\quad (Piazzi 16.56)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}\hfill\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Teilkreis West.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\clearpage
\noindent\mbox{}\hfill II.\quad DIE BEOBACHTUNGEN.\hfill 23\par

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}\hfill\begin{minipage}[t]{.495\textwidth}\centering Altona. Teilkreis West.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}29.\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}30.\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\clearpage
\noindent\makebox[10mm][l]{24}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\par
\begin{center}31.\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}32.\quad (16 Draconis)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}33.\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\clearpage
\noindent\mbox{}\hfill II.\quad DIE BEOBACHTUNGEN.\hfill 25\par

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\noindent IX.\hfill 4\par

\clearpage
\noindent\makebox[10mm][l]{26}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\par
\begin{center}36.\quad (Piazzi 16.253)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}37.\quad (Piazzi 16.291)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}

\clearpage
\noindent\mbox{}\hfill II.\quad DIE BEOBACHTUNGEN.\hfill 27\par

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}41.\quad (74 Herculis)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{flushright}$4^{\ast}$\end{flushright}

\clearpage
\noindent\makebox[10mm][l]{28}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDS ETC.\quad II. DIE BEOBACHTUNGEN.}\par

\noindent\begin{minipage}[t]{.495\textwidth}\centering Altona. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}43.\quad ($\beta$ Draconis)\end{center}

\noindent\begin{minipage}[t]{.495\textwidth}\centering Göttingen. Teilkreis Ost.\par\smallskip
{\scriptsize\setlength{\tabcolsep}{1pt}\GaussNewcommand{\arraystretch}{1.2}%
}\end{minipage}
\par\vspace{4mm}
\begin{center}\rule{.23\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{18mm}
\begin{center}
{\large III.}\par\medskip
{\Large ERGEBNISSE.}\par\medskip
\rule{.09\textwidth}{.4pt}\par\bigskip
1.
\end{center}

Die einfachste Art, aus den Beobachtungen ein Ergebnis für den
Breitenunterschied der Beobachtungsorte zu gewinnen, besteht darin, jeden Stern
für sich zu betrachten. Sind bei östlicher bzw.\ westlicher Lage des Teilkreis
die beobachteten Zenitdistanzen in Göttingen $a$ und $a'$, in Altona $b$ und $b'$, so
ist der Breitenunterschied $=\frac12(a+a')-\frac12(b+b')$. Man erhält daher so
viele Ergebnisse, wie Sterne vollständig beobachtet wurden. Bei unseren Beobachtungen sind es
42, da nur Nr.\ 5 entfällt, der in Altona nur bei einer Lage des Teilkreis beobachtet wurde.

Wären die Beobachtungen, auf denen die Bestimmungen $a$, $a'$, $b$, $b'$ beruhen,
für alle Sterne gleich zahlreich, so wären alle einzelnen Ergebnisse
für den Breitenunterschied als gleich zuverlässig anzusehen. Daher wäre das
einfache arithmetische Mittel das wahrscheinlichste Endergebnis. Bei
unseren Beobachtungen ist die Anzahl unterschiedlich. Den Ergebnissen müssen
daher je nach Anzahl der Beobachtungen unterschiedliche
Gewichte zugewiesen werden.

Wenn man sich erlaubt, die Fehler aller einzelnen Beobachtungen als
voneinander unabhängig zu betrachten, das Gewicht einer einzelnen Beobachtung
als Einheit annimmt und die Anzahl der Beobachtungen, die zu
den Bestimmungen $a$, $a'$, $b$, $b'$ beigetragen haben, mit $\alpha$, $\alpha'$, $\beta$, $\beta'$ bezeichnet, so
lässt sich aus bekannten Gründen das Gewicht des Ergebnisses $\frac12a+\frac12a'-\frac12b-\frac12b'$

\clearpage
\noindent\makebox[10mm][l]{30}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\par

\noindent durch
\[
\frac{4}{\dfrac1\alpha+\dfrac1{\alpha'}+\dfrac1\beta+\dfrac1{\beta'\mathord{\text{\raisebox{.3ex}{.}}}}}
\]
ausdrücken. Unsere 42 Ergebnisse mit ihren Gewichten lauten demnach
wie folgt:

\begin{center}
{\small\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.05}
\begin{tabular}{r|c|c||r|c|c}
Stern& Breitenunterschied& Gewicht& Stern& Breitenunterschied& Gewicht\\
\cline{1-3}\cline{4-6}
$1$&$2^\circ0'56''{,}65$&$4{,}44$&$23$&$2^\circ0'56''{,}45$&$5{,}71$\\
$2$&$57{,}07$&$5{,}51$&$24$&$56{,}53$&$5{,}71$\\
$3$&$57{,}36$&$6{,}22$&$25$&$56{,}71$&$6{,}00$\\
$4$&$55{,}85$&$4{,}80$&$26$&$57{,}88$&$6{,}00$\\
$6$&$57{,}81$&$3{,}69$&$27$&$57{,}17$&$2{,}61$\\
$7$&$56{,}11$&$5{,}71$&$28$&$56{,}39$&$5{,}71$\\
$8$&$56{,}03$&$6{,}46$&$29$&$55{,}51$&$4{,}00$\\
$9$&$56{,}07$&$3{,}78$&$30$&$56{,}37$&$5{,}71$\\
$10$&$55{,}46$&$6{,}46$&$31$&$57{,}11$&$5{,}71$\\
$11$&$55{,}35$&$5{,}27$&$32$&$55{,}78$&$6{,}00$\\
$12$&$56{,}05$&$5{,}27$&$33$&$56{,}31$&$5{,}45$\\
$13$&$57{,}78$&$5{,}45$&$34$&$57{,}19$&$6{,}00$\\
$14$&$57{,}19$&$5{,}92$&$35$&$56{,}06$&$5{,}00$\\
$15$&$56{,}65$&$5{,}71$&$36$&$57{,}48$&$5{,}45$\\
$16$&$55{,}85$&$5{,}00$&$37$&$57{,}24$&$5{,}71$\\
$17$&$55{,}92$&$6{,}13$&$38$&$56{,}62$&$5{,}45$\\
$18$&$55{,}78$&$5{,}92$&$39$&$58{,}57$&$2{,}18$\\
$19$&$56{,}40$&$5{,}64$&$40$&$55{,}75$&$2{,}67$\\
$20$&$56{,}24$&$5{,}45$&$41$&$56{,}61$&$3{,}24$\\
$21$&$55{,}48$&$5{,}33$&$42$&$56{,}64$&$2{,}76$\\
$22$&$56{,}59$&$5{,}33$&$43$&$56{,}82$&$2{,}86$\\
\end{tabular}}
\end{center}

Der Mittelwert dieser 42 Bestimmungen ergibt sich unter Berücksichtigung
der unterschiedlichen Gewichte zu
\[
2^\circ0'56''{,}52
\]
und das Gewicht dieses Ergebnisses ist $=213{,}42$.

\begin{center}2.\end{center}

Wenn $n$ verschiedene Bestimmungen einer Größe die Werte $A$, $A'$, $A''$
usw.\ mit den Gewichten $p$, $p'$, $p''$ usw.\ ergeben haben und $A^\ast$ den unter
Berücksichtigung der Gewichte berechneten Mittelwert und $M$ die Summe
\[
p(A-A^\ast)^2+p'(A'-A^\ast)^2+p''(A''-A^\ast)^2+\text{usw.}
\]
bezeichnen, so liefert nach dem allgemeineren Lehrsatz in der Theoria Combinationis
Observationum, Art.\ 38,

\clearpage
\noindent\mbox{}\hfill III.\quad ERGEBNISSE.\hfill 31\par
\[
\sqrt{\frac{M}{n-1}}
\]
einen Näherungswert für den mittleren Fehler einer Beobachtung derselben
Art mit dem Gewicht $=1$. Wendet man diese Regel auf
unseren Fall an, so erhält man $M=103{,}4126$ und damit den mittleren Fehler einer Beobachtung
\[
\sqrt{\frac{103{,}41}{41}}=1''{,}5882.
\]

Den mittleren Fehler, mit dem bei unserem Ergebnis für den Breitenunterschied
zu rechnen ist, erhält man, indem man den mittleren Fehler einer Beobachtung
durch die Quadratwurzel aus dem Gewicht dieses Ergebnisses teilt. Nach dem obigen
Wert ist dieser Fehler $=0''{,}1087$.

\begin{center}3.\end{center}

Aus den Beobachtungen jedes Sterns ergibt sich der Kollimationsfehler des Instruments
in Göttingen $=\frac12(a'-a)$ mit dem Gewicht $\dfrac{4\alpha\alpha'}{\alpha+\alpha'}$ und in
Altona $=\frac12(b'-b)$ mit dem Gewicht $\dfrac{4\beta\beta'}{\beta+\beta'}$. Die folgende Tabelle enthält diese
Werte.

\begin{center}
{\small\setlength{\tabcolsep}{10pt}\GaussNewcommand{\arraystretch}{1.05}
\begin{tabular}{r||c|c||c|c}
Stern&\multicolumn{2}{c||}{\textls[120]{Göttingen.}}&\multicolumn{2}{c}{\textls[120]{Altona.}}\\
&Koll. F.&Gewicht&Koll. F.&Gewicht\\
\hline
$1$&$3''{,}77$&$8{,}89$&$1''{,}58$&$8{,}89$\\
$2$&$3{,}44$&$12{,}92$&$1{,}19$&$9{,}60$\\
$3$&$3{,}69$&$12{,}92$&$1{,}65$&$12{,}00$\\
$4$&$3{,}76$&$12{,}00$&$0{,}91$&$8{,}00$\\
$5$&$3{,}73$&$12{,}00$&\textemdash&\textemdash\\
$6$&$3{,}46$&$12{,}00$&$2{,}35$&$5{,}33$\\
$7$&$4{,}10$&$12{,}00$&$1{,}69$&$10{,}91$\\
$8$&$4{,}10$&$14{,}00$&$0{,}90$&$12{,}00$\\
$9$&$3{,}75$&$12{,}92$&$1{,}99$&$4{,}00$\\
$10$&$3{,}99$&$14{,}00$&$1{,}26$&$12{,}00$\\
$11$&$3{,}19$&$12{,}92$&$1{,}39$&$8{,}89$\\
$12$&$3{,}06$&$12{,}92$&$0{,}87$&$8{,}89$\\
$13$&$3{,}48$&$12{,}00$&$2{,}04$&$10{,}00$\\
$14$&$3{,}67$&$12{,}92$&$1{,}30$&$10{,}91$\\
$15$&$3{,}87$&$12{,}00$&$1{,}36$&$10{,}91$\\
$16$&$3{,}50$&$10{,}00$&$1{,}77$&$10{,}00$\\
$17$&$3{,}53$&$14{,}00$&$0{,}74$&$10{,}91$\\
$18$&$3{,}63$&$12{,}92$&$0{,}68$&$10{,}91$\\
$19$&$3{,}42$&$11{,}67$&$1{,}38$&$10{,}91$\\
$20$&$3{,}66$&$10{,}91$&$0{,}84$&$10{,}91$\\
$21$&$3{,}45$&$9{,}60$&$1{,}26$&$12{,}00$\\
$22$&$3{,}10$&$9{,}60$&$2{,}96$&$12{,}00$\\
$23$&$4{,}49$&$10{,}91$&$1{,}42$&$12{,}00$\\
\end{tabular}}
\end{center}

\begingroup
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\def\ixrad{\mathord{\vcenter{\hbox{\Large\(\surd\)}}}}
\def\ixangle#1#2#3{%
  \makebox[1.95em][r]{\(#1\)}%
  \makebox[1.45em][r]{\(#2\)}%
  \makebox[3.10em][r]{\(#3\)}}
\def\ixobsCount#1#2{\makebox[.8em][r]{#1}\enspace\makebox[2.6em][c]{#2}}
\def\ixobs#1#2#3#4#5#6#7#8#9{%
  #1 & \(\left\{\begin{array}{@{}l@{\enspace}l@{}}
  \text{Direkt}&\ixangle{#2}{#3}{#4}\\
  \text{Reflektiert}&\ixangle{#5}{#6}{#7}
  \end{array}\right.\) &
  \begin{tabular}{@{}l@{}}#8\\#9\end{tabular}}

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 32}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

{\small
\setlength{\arraycolsep}{.85em}
\[
\begin{array}{r||r|r||r|r}
\smash{\raisebox{-.7ex}{Stern}}&
\multicolumn{2}{c||}{\text{\normalsize\textls[100]{Göttingen.}}}&
\multicolumn{2}{c}{\text{\normalsize\textls[100]{Altona.}}}\\
&\text{Koll. F.}&\text{Gewicht}&\text{Koll. F.}&\text{Gewicht}\\
\hline
24&3''{,}93&10{,}91&1''{,}21&12{,}00\\
25&3{,}88&12{,}00&0{,}83&12{,}00\\
26&3{,}54&12{,}00&0{,}76&12{,}00\\
27&4{,}44&4{,}00&1{,}97&7{,}50\\
28&3{,}27&10{,}91&0{,}95&12{,}00\\
29&3{,}89&6{,}00&1{,}15&12{,}00\\
30&4{,}54&10{,}91&1{,}70&12{,}00\\
31&4{,}52&10{,}91&1{,}73&12{,}00\\
32&3{,}26&12{,}00&1{,}13&12{,}00\\
33&3{,}49&10{,}91&1{,}11&10{,}91\\
34&4{,}58&12{,}00&1{,}66&12{,}00\\
35&3{,}61&10{,}00&1{,}37&10{,}00\\
36&4{,}33&12{,}00&1{,}34&10{,}00\\
37&3{,}97&12{,}00&1{,}91&10{,}91\\
38&3{,}52&12{,}00&1{,}56&10{,}00\\
39&4{,}16&3{,}00&1{,}45&8{,}00\\
40&5{,}04&4{,}80&1{,}02&6{,}00\\
41&3{,}46&4{,}80&1{,}75&10{,}00\\
42&3{,}84&4{,}00&2{,}45&8{,}89\\
43&4{,}40&4{,}00&1{,}01&10{,}00
\end{array}
\]
\par
}

Die Mittelwerte sind folgende:
\begin{center}
\begin{tabular}{@{}l@{\qquad}r@{\enspace}l@{}}
Kollimationsfehler in Göttingen & \(3''{,}75\) & mit dem Gewicht \(455{,}17\)\\
Kollimationsfehler in Altona & \(1{,}40\) & mit dem Gewicht \(432{,}18\).
\end{tabular}
\end{center}

Dass sich der Kollimationsfehler tatsächlich verändert hat, ist offensichtlich,
und es besteht kein Zweifel, dass dies während des Transports geschehen ist,
obwohl er mit aller möglichen Vorsicht durchgeführt wurde.

\begin{center}\textbf{4.}\end{center}

Obwohl man sich mit dem für den Breitenunterschied gefundenen
Ergebnis völlig zufriedengeben kann, ist es doch zumindest in theoretischer
Hinsicht sinnvoll, darauf hinzuweisen, dass die im 1. Art. angewandte
Kombination der Beobachtungen noch nicht die vorteilhafteste ist,
sofern nicht an jedem Ort jeder Stern in der einen Lage des Sektors ebenso
oft beobachtet wurde wie in der anderen. Tatsächlich hat die Bestimmung der
wahren Zenitdistanz in Göttingen durch die Formel \(\tfrac12(a+a')\) das Gewicht
\(\dfrac{4\alpha\alpha'}{\alpha+\alpha'}\). Wäre nun der Kollimationsfehler in Göttingen genau
bekannt und \(=f\),
so würde die Bestimmung der wahren Zenitdistanz dort durch die Formel
\[
\frac{\alpha(a+f)+\alpha'(a'-f)}{\alpha+\alpha'}
\]

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{III.\quad ERGEBNISSE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 33}\par\medskip

\noindent das Gewicht \(\alpha+\alpha'=\dfrac{4\alpha\alpha'}{\alpha+\alpha'}+
\dfrac{(\alpha-\alpha')^2}{\alpha+\alpha'}\) haben, d.\ h. ein größeres als nach der
anderen Methode, sooft \(\alpha\) und \(\alpha'\) ungleich sind. Ebenso verhält es sich mit
der wahren Zenitdistanz in Altona, und auf diese Weise würden selbst
Beobachtungen in nur einer Lage (wie die von Nr. 5) zur Steigerung der
Genauigkeit beitragen, wenn auch nur geringfügig. Die Kollimationsfehler
an beiden Orten sind zwar nicht mit \textls[100]{absoluter} Genauigkeit bekannt,
doch man überzeugt sich leicht, dass die Verwendung der für sie gefundenen
Mittelwerte das Gewicht nur ganz unbedeutend vermindert.

\begin{center}\textbf{5.}\end{center}

Will man jedoch ein reines Ergebnis erhalten, das den Anforderungen der
strengen Theorie vollständig genügt, so muss man die Bestimmung des
Breitenunterschieds, der Kollimationsfehler und der wahren Zenitdistanzen der
einzelnen Sterne an einem der beiden Orte als ein einziges Problem behandeln. Dabei
müssen diese unbekannten Größen (in unserem Fall 46 an der Zahl) aus allen
durch sie bestimmten beobachteten Größen (171) mithilfe ebenso vieler
Gleichungen abgeleitet werden, indem diese nach den Regeln der
Wahrscheinlichkeitsrechnung kombiniert werden. Setzt man die Kollimationsfehler
in Göttingen und Altona \(=f\) und \(g\), den Breitenunterschied \(=h\), die
wahre Zenitdistanz eines Sterns in Göttingen \(=k\), so ergeben sich aus den
Beobachtungen dieses Sterns die vier Gleichungen mit den Gewichten \(\alpha,\alpha',\beta,\beta'\):
\[
\begin{aligned}
a&=k-f\\
a'&=k+f\\
b&=k-g-h\\
b'&=k+g-h.
\end{aligned}
\]

Es ist kaum nötig, daran zu erinnern, dass es zur Erleichterung der Rechnung
vorteilhafter ist, statt jener unbekannten Größen die noch erforderlichen
Korrekturen einzuführen, die an den bereits recht genau bestimmten Werten
anzubringen sind. Bezeichnen die Zeichen \(f^0,g^0,h^0,k^0\) diese Näherungswerte,
so kann man annehmen
\[
k^0=\frac{\alpha(a+f^0)+\alpha'(a'-f^0)+\beta(b+g^0+h^0)+\beta'(b'-g^0+h^0)}
{\alpha+\alpha'+\beta+\beta'}.
\]

Bei Befolgung dieser Regel (die man bei Anwendung der Methode
\par\smallskip
\noindent\textbf{IX.}\hfill 5\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 34}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

\noindent der kleinsten Quadrate auf auch nur etwas komplizierte Fälle niemals
aus den Augen verlieren sollte) und Verwendung einer geeigneten \textls[100]{indirekten}
Lösungsmethode wird eine Arbeit, die ohne diese Regel und bei direkter
Elimination unerträglich langwierig wäre, zu einem leichten Spiel.

\begin{center}\textbf{6.}\end{center}

Aus dieser Rechnung, die hier nicht ausführlich dargestellt werden muss,
ergibt sich, dass die früheren Bestimmungen keine merkliche Korrektur erfahren.
Die Korrektur des Breitenunterschieds ist \(=-0''{,}014\),
die Korrektur des Kollimationsfehlers in Göttingen \(=+0''{,}012\), die
Korrektur des Kollimationsfehlers in Altona \(=-0''{,}014\). Daraus folgen die neuen
Bestimmungen
\begin{center}
\begin{tabular}{@{}l@{\quad}r@{\enspace}c@{\enspace}l@{}}
Breitenunterschied & \(2^\circ0'56''{,}51\), & Gewicht & \(=217{,}67\)\\
Kollimationsfehler in Göttingen & \(3{,}76\) & » & \(\phantom{=}457{,}03\)\\
Kollimationsfehler in Altona & \(1{,}39\) & » & \(\phantom{=}437{,}64\).
\end{tabular}
\end{center}

Die Änderungen der nach der Regel des vorhergehenden Artikels
zugrunde gelegten wahren Zenitdistanzen der einzelnen Sterne in Göttingen
liegen ebenfalls fast alle unter \(0''{,}01\). Die sich ergebenden Werte hier
aufzuführen, wäre überflüssig, da aus diesen Werten die oben
mitgeteilten Deklinationen der Sterne unter der Annahme abgeleitet wurden,
dass die Polhöhe des Beobachtungsorts \(51^\circ31'47''{,}92\) beträgt. Dagegen geben wir hier die
Unterschiede an, die nach Einsetzen der gefundenen Werte in die
171 Gleichungen übrig bleiben.

{\small
\[
\begin{array}{@{}c|c||c|c||c|c||c|c@{}}
\text{Stern}&\text{Unterschied}&\text{Stern}&\text{Unterschied}&
\text{Stern}&\text{Unterschied}&\text{Stern}&\text{Unterschied}\\[.8ex]
1&+0''{,}07&5&+0''{,}03&9&-0''{,}06&13&+0''{,}87\\
&+0{,}09&&-0{,}03&&-0{,}09&&+0{,}30\\
&-0{,}26&&\text{—}&&-0{,}23&&-1{,}35\\
&+0{,}13&&-0{,}03&&+0{,}97&&-0{,}04\\
2&+0{,}56&6&+0{,}62&10&-0{,}71&14&+0{,}40\\
&-0{,}08&&+0{,}03&&-0{,}25&&+0{,}21\\
&-0{,}12&&-1{,}95&&+0{,}70&&-0{,}29\\
&-0{,}53&&-0{,}02&&+0{,}44&&-0{,}48\\
3&+0{,}48&7&-0{,}52&11&+0{,}12&15&-0{,}04\\
&+0{,}34&&+0{,}16&&-1{,}03&&+0{,}19\\
&-0{,}70&&-0{,}08&&+0{,}72&&-0{,}04\\
&-0{,}18&&+0{,}52&&+0{,}71&&-0{,}11\\
4&-0{,}35&8&-0{,}56&12&+0{,}52&16&-0{,}07\\
&-0{,}35&&+0{,}12&&-0{,}87&&-0{,}60\\
&+0{,}79&&+0{,}76&&+0{,}80&&-0{,}05\\
&-0{,}17&&-0{,}23&&-0{,}24&&+0{,}72
\end{array}
\]
\par
}

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{III.\quad ERGEBNISSE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 35}\par\medskip

{\small
\[
\begin{array}{@{}c|c||c|c||c|c||c|c@{}}
\text{Stern}&\text{Unterschied}&\text{Stern}&\text{Unterschied}&
\text{Stern}&\text{Unterschied}&\text{Stern}&\text{Unterschied}\\[.8ex]
17&-0''{,}06&24&-0''{,}17&31&-0''{,}41&38&+0''{,}30\\
&-0{,}52&&+0{,}18&&+1{,}11&&-0{,}19\\
&+0{,}96&&+0{,}16&&-0{,}59&&-0{,}24\\
&-0{,}35&&-0{,}20&&+0{,}09&&+0{,}11\\
18&-0{,}23&25&-0{,}03&32&+0{,}14&39&+0{,}90\\
&-0{,}49&&+0{,}22&&-0{,}87&&+1{,}71\\
&+1{,}09&&+0{,}46&&+0{,}63&&-0{,}82\\
&-0{,}34&&-0{,}67&&+0{,}11&&-0{,}69\\
19&+0{,}32&26&+0{,}90&33&+0{,}19&40&-1{,}81\\
&-0{,}36&&+0{,}46&&-0{,}35&&+0{,}75\\
&+0{,}10&&-0{,}06&&+0{,}41&&+0{,}60\\
&+0{,}08&&-1{,}32&&-0{,}16&&-0{,}14\\
20&-0{,}06&27&-0{,}14&34&-0{,}48&41&+0{,}39\\
&-0{,}26&&+1{,}22&&+1{,}17&&-0{,}21\\
&+0{,}66&&-0{,}71&&-0{,}62&&-0{,}38\\
&-0{,}44&&+0{,}46&&-0{,}07&&+0{,}35\\
21&-0{,}22&28&+0{,}46&35&-0{,}08&42&+0{,}09\\
&-0{,}85&&-0{,}53&&-0{,}37&&+0{,}25\\
&+0{,}63&&+0{,}52&&+0{,}25&&-1{,}02\\
&+0{,}37&&-0{,}36&&+0{,}21&&+1{,}11\\
22&+0{,}77&29&-0{,}80&36&-0{,}14&43&-0{,}42\\
&-0{,}55&&-0{,}53&&+1{,}02&&+0{,}86\\
&-1{,}55&&+0{,}58&&-0{,}47&&+0{,}29\\
&+1{,}60&&+0{,}10&&-0{,}58&&-0{,}47\\
23&-0{,}80&30&-0{,}83&37&+0{,}11&&\\
&+0{,}67&&+0{,}74&&+0{,}54&&\\
&-0{,}03&&-0{,}21&&-0{,}93&&\\
&+0{,}03&&+0{,}42&&+0{,}11&&
\end{array}
\]
\par
}

\begin{center}\textbf{7.}\end{center}

Die Summe der Produkte aus den Quadraten dieser 171 Unterschiede und
der jeweils entsprechenden Anzahl der Beobachtungen ist \(=292{,}8249\). Nach
dem bereits angeführten Lehrsatz (Theoria Comb. Observ. Art. 38) gilt als
Näherungswert des mittleren Fehlers einer einzelnen Beobachtung die
Quadratwurzel aus dem Bruch, dessen Zähler jene Summe und dessen Nenner
der Überschuss der Anzahl der verglichenen Beobachtungsdaten über die Anzahl
der daraus nach der Methode der kleinsten Quadrate abgeleiteten unbekannten
Größen ist, in unserem Fall \(171-46=125\). Daraus ergibt sich der mittlere Fehler
\(=1''{,}5308\), der sich von dem im 2. Art. gefundenen nur wenig unterscheidet.
Der im Endergebnis für den Breitenunterschied zu erwartende mittlere Fehler
wäre demnach
\[
=\frac{1''{,}5308}{\surd 217{,}67}=0''{,}1038.
\]
\par\vfill
\noindent\hfill \(5^{*}\)\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 36}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

\begin{center}\textbf{8.}\end{center}

Bei den bisherigen Rechnungen wurde vorausgesetzt, dass sich alle Fehler
der verschiedenen Beobachtungen als völlig unabhängig voneinander oder
als rein zufällig betrachten lassen. Diese Voraussetzung ist aber offenbar
nicht ganz richtig, da sich alle \(\alpha\) Beobachtungen, die zur Bestimmung
eines \(a\) beigetragen haben, aufgrund der Bauart des Instruments auf ein und
denselben Teilungspunkt beziehen. Sie enthalten daher außer den eigentlichen
rein zufälligen Beobachtungsfehlern auch den Fehler der Teilung an diesem
Punkt. Dasselbe gilt für \(a'\), \(b\) und \(b'\). Die Teilungsfehler sind ihrerseits
unbekannte Größen, die in Bezug auf die einzelnen 171 Beobachtungsergebnisse
auch als rein zufällig und voneinander unabhängig betrachtet werden können,
da sich die wenigen Fälle vernachlässigen lassen, in denen sich mehrere
dieser Ergebnisse auf denselben Teilungspunkt bezogen. Dieser Umstand
erfordert eine Änderung der obigen Rechnungen,
obwohl sich die Ergebnisse für praktische
Zwecke letztlich gar nicht ändern.

Bezeichnet man den eigentlichen mittleren Beobachtungsfehler, der nur
auf Zufallsursachen unter Ausschluss der Teilungsfehler zurückgeht, mit \(m\),
und den mittleren Teilungsfehler mit \(\mu\), so ist der gesamte mittlere
Beobachtungsfehler \(=\surd(mm+\mu\mu)\) zu setzen und der mittlere Fehler eines
Mittelwerts aus \(\alpha\) Beobachtungen, die sich auf denselben Teilungspunkt beziehen,
\[
=\ixrad\left(\frac{mm}{\alpha}+\mu\mu\right),
\]
\noindent oder wenn wir \(\mu\mu=mm\theta\) setzen,
\[
=m\ixrad\left(\frac1\alpha+\theta\right).
\]

Wenn wir also das Gewicht einer Beobachtung \textls[100]{ohne Teilungsfehler}
als Einheit annehmen, wird das Gewicht von \(a\) nun
\[
=\frac{\alpha}{1+\alpha\theta}
\]
\noindent sein, und entsprechend die Gewichte von \(a'\), \(b\), \(b'\) in dieser Reihenfolge
\[
=\frac{\alpha'}{1+\alpha'\theta},\qquad
\frac{\beta}{1+\beta\theta},\qquad
\frac{\beta'}{1+\beta'\theta}.
\]
Bei der ersten Kombinationsmethode wird man daher das Gewicht des
\par

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{III.\quad ERGEBNISSE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 37}\par\medskip

\noindent Ergebnisses für den Breitenunterschied aus den Beobachtungen eines Sterns,
wenn man den vorigen Ausdruck
\[
\frac4{\dfrac1\alpha+\dfrac1{\alpha'}+\dfrac1\beta+\dfrac1{\beta'}}=p
\]
\noindent setzt, jetzt
\[
=\frac p{1+p\theta}
\]
\noindent ansetzen und mit diesen Gewichten den Mittelwert aus den 42 Bestimmungen
bilden. Bei der zweiten Kombinationsmethode hingegen braucht man nur
jeder der 171 Gleichungen ein Gewicht zuzuordnen, das durch eine der
Formeln \(\dfrac{\alpha}{1+\alpha\theta}\) und\ so\ weiter bestimmt wird.

Offenbar können sich das Endergebnis selbst und der darin zu erwartende
mittlere Fehler nur dadurch ändern, dass die neuen Gewichte den früheren
nicht proportional sind. Bei der vorigen Methode wurden lediglich die
Ergebnisse der längeren Beobachtungsreihen etwas zu stark gewichtet. Die
Berücksichtigung der Teilungsfehler gleicht ihre Gewichte einander umso
mehr an, je größer die angenommenen Teilungsfehler sind. Bei Beobachtungen
mit einem Instrument, dessen Teilungsfehler
die eigentlichen Beobachtungsfehler bei Weitem überwögen,
könnte man daher nur alle Bestimmungen als gleich
zuverlässig betrachten.

\begin{center}\textbf{9.}\end{center}

Die beschriebenen Methoden bieten also keinerlei Schwierigkeiten, sobald
der Koeffizient \(\theta\) bekannt ist. Einen Näherungswert dafür, auf den
es hier begreiflicherweise nur ankommt, kann man auf indirektem
Wege ermitteln.

Wir bemerken zunächst, dass die Beobachtungen selbst ein Mittel bieten,
den eigentlichen mittleren Beobachtungsfehler \(m\) sehr zuverlässig zu
bestimmen. Tatsächlich zeigt er sich unabhängig vom Teilungsfehler in den
Unterschieden zwischen den \textls[100]{einzelnen} Werten, aus denen jedes
\(a\) (oder \(a'\), \(b\), \(b'\)) als Mittelwert gebildet ist, oder in ihren Abweichungen
von diesem Mittelwert. Wäre \(\alpha\) sehr groß, so ließe sich die Summe der Quadrate
dieser Abweichungen der einzelnen Werte von \(a\) vom Mittelwert als eine ge-
\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 38}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

\noindent näherte Bestimmung von \((\alpha-1)mm\) ansehen. Eine solche einzelne
Bestimmung kann in unserem Fall, in dem \(\alpha\) nie größer als 7 ist, vom
richtigen Wert stark abweichen. Die Summe aller 171 Teilsummen
(für alle \(a\), \(a'\), \(b\), \(b'\) und für alle Sterne) darf aber nach den Grundsätzen
der Wahrscheinlichkeitsrechnung nur wenig abweichen von
\[
(\Sigma(\alpha-1)+\Sigma(\alpha'-1)+\Sigma(\beta-1)+\Sigma(\beta'-1))mm,
\]
\noindent in unserem Fall von \(728mm\). Wir haben für die Summe
der 171 Teilsummen
\[
=844{,}50
\]
\noindent gefunden, woraus sich für \(m\) der sehr zuverlässige Wert
\[
=1''{,}0770
\]
\noindent ergibt, der deutlich kleiner ist als der im 2. und 7. Artikel gefundene. Damit
bestätigt sich der Einfluss der Teilungsfehler vollständig. Wegen dieses Einflusses
konnten die früher berechneten Zahlen kein reines Ergebnis liefern.

\begin{center}\textbf{10.}\end{center}

Solange der mittlere Teilungsfehler nicht direkt bekannt ist, kann man
\(\theta\) nun indirekt so bestimmen, dass bei Anwendung
der ersten Methode nach dem Verfahren des Art. 2 oder bei Anwendung
der zweiten Methode nach dem Verfahren des Art. 7 der mittlere Fehler
einer Beobachtung, deren Gewicht als Einheit angenommen wurde, wieder
dem gefundenen Wert von \(m\) gleich ist.

Es schien sich jedoch nicht zu lohnen, solche Versuche so lange zu
wiederholen, bis eine vollkommene Übereinstimmung erreicht wäre.
Nachdem sich aus anderen Überlegungen ergeben hatte, dass der endgültige
Wert von \(\theta\) nur wenig von \(0{,}2\) abweichen könnte, schien es hinreichend,
diesen Wert allein der ersten Kombinationsmethode zugrunde zu legen.
Daraus ergab sich
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{}}
Breitenunterschied & \(=2^\circ0'56''{,}50\)\\
Gewicht dieser Bestimmung & \(=104{,}29\)\\
\multicolumn{2}{@{}l@{}}{Mittlerer Fehler einer Beobachtung mit Einheitsgewicht,}
\end{tabular}
\end{center}
\[
=1''{,}131
\]

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{III.\quad ERGEBNISSE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 39}\par\medskip

\noindent und daher der im obigen Endergebnis zu erwartende mittlere Fehler
\[
=0''{,}1108.
\]

Die Anwendung der zweiten Kombinationsmethode mit demselben Wert
von \(\theta\) hätte vermutlich eine noch bessere Übereinstimmung mit dem obigen
Wert von \(m\) ergeben, das Endergebnis für den Breitenunterschied
vielleicht um \(0''{,}01\) vermindert und das Gewicht dieser Bestimmung gewiss
ein wenig vergrößert. Es schien aber die Mühe nicht wert, die Rechnung
deshalb erneut durchzuführen. Man kann sich also an den gefundenen
Breitenunterschied \(2^\circ5'56''50\) halten und annehmen, dass sein Fehler wahrscheinlich
innerhalb der Grenzen \(\pm0''{,}07\) liegt.

\begin{center}\textbf{11.}\end{center}

Wenn wir den obigen Wert von \(\theta\) beibehalten, ergibt sich der mittlere
Teilungsfehler \(=m\surd\theta=0''{,}48\), sodass man den sogenannten wahrscheinlichen
Teilungsfehler der einzelnen Punkte \(=0''{,}32\) setzen kann. Offenbar
bezieht sich dies aber nur auf die unregelmäßigen Teilungsfehler, also auf
die Abweichungen der einzelnen Punkte von einer gedachten gleichförmigen
Teilung, die diesen Punkten so genau wie möglich angepasst ist. Deren
\textls[100]{absolute} Richtigkeit konnte hier eigentlich gar nicht in Betracht kommen.
Mit anderen Worten, das für den Breitenunterschied gefundene Ergebnis bezieht
sich mit der ihm zugeschriebenen Genauigkeit streng genommen nur auf mittlere
Sektorgrade und bleibt von deren absoluter Richtigkeit abhängig.
Das Instrument selbst bietet dem Astronomen kein unabhängiges Mittel,
\textls[100]{diese} zu prüfen. Bedenkt man jedoch, dass der Instrumentenmacher die Endpunkte
des Bogens mit äußerster Sorgfalt festgelegt hat und es hier nur um
einen kleinen Teil des gesamten Bogens geht, so wird man zugeben müssen,
dass diese Ursache die Unsicherheit des gefundenen Breitenunterschieds
nur sehr geringfügig vergrößern kann. Eine gewisse Kontrolle der absoluten
Richtigkeit der Teilung bieten auch die von mir am \textsc{Reichenbach}schen
Meridiankreis beobachteten Zenitdistanzen derselben 43 Sterne.
Ihre Unterschiede zu den am Sektor beobachteten Zenitdistanzen zeigen
bei einer Anordnung nach den Deklinationen
keine Spur von Regelmäßigkeit.

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 40}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

\begin{center}\textbf{12.}\end{center}

Der Mittelpunkt des Sektors in Göttingen lag \(1{,}060\) Toisen
nördlich und \(7{,}595\) Toisen östlich vom Zentrum der Achse des \textsc{Reichenbach}schen
Meridiankreises. In Altona dagegen lag der Mittelpunkt des Sektors \(13{,}511\)
Toisen südlich und \(2{,}578\) westlich vom Mittelpunkt des dortigen
Meridiankreises. Die Reduktion des Breitenunterschieds zwischen den Standorten der
Sektoren auf den zwischen den Standorten der Meridiankreise beträgt daher für Göttingen \(0''{,}07\) und für Altona \(0''{,}85\).
Daraus ergibt sich der Breitenunterschied der Sternwarten von Göttingen und Altona
in Bezug auf die Standorte der \textsc{Reichenbach}schen Meridiankreise
\[
=2^\circ0'57''{,}42.
\]

\begin{center}\textbf{13.}\end{center}

Die absolute Polhöhe, die den oben angegebenen, aus den Zenitdistanzen
abgeleiteten Deklinationen der Sterne zugrunde liegt, beruht auf 89
Beobachtungen des Polarsterns am \textsc{Reichenbach}schen Meridiankreis, in beiden
Kulminationen, direkt und von einer Wasseroberfläche reflektiert. Da die
Beobachtungen aus dem Jahr 1824, die den größten Teil ausmachen, bisher noch nicht
veröffentlicht wurden, stelle ich hier sämtliche Beobachtungen zusammen
und bemerke nur, dass die direkte Einstellung meistens beim Erreichen des
zweiten, vierten (mittleren) und sechsten Fadens vorgenommen wurde, die Einstellung
des reflektierten Bildes dagegen beim Erreichen des ersten, dritten, fünften und
siebten Fadens. Angegeben ist hier der Mittelwert dieser auf den Zeitpunkt der
Kulmination reduzierten Zenitdistanzen, der nach \textsc{Bessel}s Tafeln nur um
die Refraktion korrigiert wurde, also noch den Kollimationsfehler und die Wirkung
der Biegung des Fernrohrs enthält.

\begin{center}
\textls[100]{Zenitdistanzen des Polarsterns.}\par\smallskip
1820.\quad Kreis im Osten.\par\smallskip
\GaussNewcommand{\arraystretch}{1.12}%
\begin{tabular}{@{}r@{\enspace}l|l@{}}
\ixobs{Mai 13. Untere Kulm.}{319^\circ}{50'}{20''{,}73}{220}{5}{3{,}94}{\ixobsCount{3}{Beob.}}{\ixobsCount{4}{»}}\\[.6ex]
\ixobs{13. Obere Kulm.}{323}{8}{41{,}51}{216}{46}{44{,}31}{\ixobsCount{1}{»}}{\ixobsCount{1}{»}}
\end{tabular}
\end{center}

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{III.\quad ERGEBNISSE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 41}\par\medskip

\begin{center}
1824.\quad Kreis im Osten.\par\smallskip
\GaussNewcommand{\arraystretch}{1.18}%
\begin{tabular}{@{}r@{\enspace}l|l@{}}
\ixobs{Apr, 20. Obere Kulm.}{323^\circ}{7'}{52''{,}62}{216}{48}{54{,}93}{\ixobsCount{1}{Beob.}}{\ixobsCount{2}{»}}\\[.7ex]
\ixobs{21. Untere Kulm.}{319}{52}{30{,}27}{220}{4}{19{,}32}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{21. Obere Kulm.}{323}{7}{54{,}16}{216}{48}{54{,}21}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{25. Untere Kulm.}{319}{52}{30{,}03}{220}{4}{21{,}10}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{27. Obere Kulm.}{323}{7}{55{,}70}{216}{48}{52{,}93}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{28. Obere Kulm.}{323}{7}{55{,}40}{216}{48}{52{,}22}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{29. Untere Kulm.}{319}{52}{29{,}17}{220}{4}{21{,}34}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{Mai 1. Untere Kulm.}{319}{52}{28{,}59}{220}{4}{22{,}62}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{1. Obere Kulm.}{323}{7}{57{,}22}{216}{48}{51{,}66}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\
\multicolumn{2}{@{}c|}{\rule{0pt}{3.3ex}Kreis im Westen.}&\\[.5ex]
\ixobs{Mai 2. Untere Kulm.}{40^\circ}{4'}{20''{,}00}{139}{52}{27{,}15}{\ixobsCount{3}{Beob.}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{8. Obere Kulm.}{36}{48}{49{,}32}{143}{7}{57{,}63}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}\\[.7ex]
\ixobs{9. Untere Kulm.}{40}{4}{22{,}93}{139}{52}{25{,}68}{\ixobsCount{3}{»}}{\ixobsCount{4}{»}}
\end{tabular}
\end{center}

Die Änderungen der Deklination des Polarsterns ergeben sich aus \textsc{Bessel}s
Tafeln wie folgt:
\par\smallskip
\noindent\textbf{IX.}\hfill 6\hspace{.12\textwidth}\par
\par
\endgroup

\clearpage
\noindent\makebox[10mm][l]{42}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\par
1820 von der unteren Kulmination des 13. Mai an gerechnet:
\begin{center}Mai 13.\quad Obere Kulm.\ $-0''{,}10$;\end{center}
1824 von der oberen Kulmination des 20. April an gerechnet:
\[
\begin{array}{rl|r}
\text{Apr.}&21.\ \text{U. K.}&-0''{,}13\\
&21.\ \text{O. K.}&-0{,}26\\
&25.\ \text{U. K.}&-1{,}29\\
&27.\ \text{O. K.}&-2{,}04\\
&28.\ \text{O. K.}&-2{,}32\\
&29.\ \text{U. K.}&-2{,}45\\
\text{Mai}&1.\ \text{U. K.}&-2{,}93\\
&1.\ \text{O. K.}&-3{,}03\\
&2.\ \text{U. K.}&-3{,}14\\
&8.\ \text{O. K.}&-4{,}64\\
&9.\ \text{U. K.}&-4{,}77
\end{array}
\]
\begin{center}14.\end{center}
Bezeichnet man die Durchbiegung des Fernrohrs, das heißt die durch die Einwirkung der Schwerkraft auf sämtliche miteinander verbundenen Bestandteile des Instruments verursachte Lageänderung der auf die Ebene des geteilten Kreises projizierten optischen Achse gegenüber der Teilung, bei horizontaler optischer Achse mit $f$ und bei vertikaler mit $g$, und setzt voraus, dass diese Durchbiegung der Schwerkraft proportional ist (was angesichts der äußerst geringen Größe der gesamten Wirkung unbedenklich scheint), so wird die Durchbiegung bei einer Neigung $z$ der optischen Achse durch $f\sin z+g\cos z$ ausgedrückt. Dabei ist für den Kollimationsfehler $=e$ und die abgelesene Zenitdistanz $=z$ die wahre Zenitdistanz
\[
=z-e+f\sin(z-e)+g\cos(z-e)
\]
anzusetzen. Wäre das Fernrohr vollkommen symmetrisch, so würde $g$ ganz wegfallen. Da aber kein von Menschenhand gefertigter Gegenstand absolut vollkommen ist und überdies die Ausgleichsgewichte die vollkommene Symmetrie bereits in gewissem Maße stören, scheint es durchaus vernünftig, die Möglichkeit eines ein oder zwei Zehntel einer Sekunde betragenden

\clearpage
\noindent\mbox{}\hfill III.\quad ERGEBNISSE.\hfill 43\par
\noindent Wertes von $g$ zuzulassen. Wenn man die Rechnung auf einzelne Zehntel oder gar Hundertstel einer Sekunde genau führt, wäre es inkonsequent, den zweiten Teil der Durchbiegung unberücksichtigt zu lassen, soweit er berücksichtigt werden kann.
\begin{center}15.\end{center}
Die Ergänzung der halben Differenz zwischen der direkt und der durch Reflexion gemessenen Zenitdistanz zu $90^\circ$ ergibt die vom Kollimationsfehler und vom ersten Teil der Durchbiegung befreite Zenitdistanz. Sie enthält also nur noch den zweiten Teil der Durchbiegung, und zwar mit entgegengesetztem Vorzeichen, [je] nachdem der Kreis im Osten oder im Westen steht. Offenbar bezieht sich diese Zenitdistanz auf die Vertikale an der Stelle, an der die optische Achse das Wassergefäß trifft. Diese Vertikale ist für beide Kulminationen des Polarsterns unmerklich verschieden und liegt um $0''{,}05$ weiter nördlich als die Achse des Kreises. Diese Kombination ist für unseren Zweck auch insofern besser geeignet, als sie ohne die Voraussetzung auskommt, dass der Kollimationsfehler während der ganzen Dauer der Beobachtungen von 1824 unverändert blieb. Setzt man die Zahl der direkten Beobachtungen $=\alpha$ und die der Reflexionsbeobachtungen $=\beta$, so ist das Gewicht jener Bestimmung $=\dfrac{4\alpha\beta}{\alpha+\beta}$, sofern man die Beobachtungsfehler als rein zufällig und voneinander unabhängig ansieht.
\begin{center}16.\end{center}
Bezeichnen wir nun mit
\begin{quote}
\begin{tabular}{@{}l@{\quad}p{.84\textwidth}@{}}
$\varphi$&die Polhöhe am Standort des Wassergefäßes\\
$\delta$&die Deklination des Polarsterns bei der unteren Kulmination am 13. Mai 1820\\
$\delta'$&die Deklination bei der oberen Kulmination am 20. April 1824,
\end{tabular}
\end{quote}
so geben uns die Beobachtungen folgende Bestimmungen:
\begin{center}
\begin{tabular}{lllcll}
\multicolumn{6}{l}{für $\delta+\varphi-0{,}765g$}\\
\quad1820&Mai 13&$\ldots\,\ldotp$&$139^\circ52'38''{,}40$&Gewicht&$6{,}86$\\
\multicolumn{6}{l}{für $\delta-\varphi+0{,}800g$}\\
\quad1820&Mai 13&$\ldots\,\ldotp$&$36^\circ49'\phantom0 1''{,}50$&Gewicht&$2{,}00$
\end{tabular}
\end{center}
\noindent\hfill $6^*$\par

\clearpage
\noindent\makebox[10mm][l]{44}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\par
\begin{center}
\begin{tabular}{rrrc rr r c r}
\multicolumn{9}{l}{für $\delta'+\varphi-0{,}765g$}\\
1824&Apr.&21&$\ldots\,\ldotp$&$139^\circ$&$54'$&$5''{,}61$&Gewicht&$6{,}86$\\
&&25&$\ldots\,\ldotp$&139&54&$5{,}76$&»&$6{,}86$\\
&&29&$\ldots\,\ldotp$&139&54&$6{,}36$&»&$6{,}86$\\
&Mai&1&$\ldots\,\ldotp$&139&54&$5{,}91$&»&$6{,}86$\\
\multicolumn{9}{l}{für $\delta'-\varphi+0{,}800g$}\\
1824&Apr.&20&$\ldots\,\ldotp$&$36^\circ$&$50'$&$31''{,}15$&Gewicht&$2{,}67$\\
&&21&$\ldots\,\ldotp$&36&50&$30{,}29$&»&$6{,}86$\\
&&27&$\ldots\,\ldotp$&36&50&$30{,}65$&»&$6{,}86$\\
&&28&$\ldots\,\ldotp$&36&50&$30{,}73$&»&$6{,}86$\\
&Mai&1&$\ldots\,\ldotp$&36&50&$30{,}25$&»&$6{,}86$\\
\multicolumn{9}{l}{für $\delta'+\varphi+0{,}765g$}\\
1824&Mai&2&$\ldots\,\ldotp$&$139^\circ$&$54'$&$6''{,}71$&Gewicht&$6{,}86$\\
&&9&$\ldots\,\ldotp$&139&54&$6{,}15$&»&$6{,}86$\\
\multicolumn{9}{l}{für $\delta'-\varphi-0{,}800g$}\\
1824&Mai&8&$\ldots\,\ldotp$&$36^\circ$&$50'$&$30''{,}48$&Gewicht&$6{,}86$.
\end{tabular}
\end{center}
Wir erhalten demnach zur Bestimmung der vier unbekannten Größen $\delta$, $\delta'$, $\varphi$, $g$ die sechs Gleichungen
\[
\begin{array}{rclrrrcr}
\delta+\varphi-0{,}765g&=&139^\circ&52'&38''{,}40&&\text{Gewicht}&6{,}86\\
\delta-\varphi+0{,}800g&=&36&49&1{,}50&&\text{»}&2{,}00\\
\delta'+\varphi-0{,}765g&=&139&54&5{,}91&&\text{»}&27{,}43\\
\delta'-\varphi+0{,}800g&=&36&50&30{,}54&&\text{»}&30{,}10\\
\delta'+\varphi+0{,}765g&=&139&54&6{,}43&&\text{»}&13{,}71\\
\delta'-\varphi-0{,}800g&=&36&50&30{,}48&&\text{»}&6{,}86.
\end{array}
\]
woraus sich nach der Methode der kleinsten Quadrate\textsuperscript{*)} folgende Werte ergeben:
\[
\begin{array}{rcrrr}
\delta&=&88^\circ&20'&50''{,}33\\
\delta'&=&88&22&18{,}28\\
\varphi&=&51&31&47{,}90\\
g&=&\multicolumn{3}{r}{+\ 0{,}17.}
\end{array}
\]
Das Gewicht der Bestimmung von $\varphi$ beträgt dabei $=60{,}8$.
\par\noindent\rule{.25\textwidth}{.4pt}\par
{\footnotesize *) Hier etwas bequemer nach dem Verfahren in Supplem.\ Theor.\ Comb.\ Observ.\par}

\clearpage
\noindent\mbox{}\hfill III.\quad ERGEBNISSE.\hfill 45\par
Um einen ungefähren Maßstab für die Genauigkeit der Beobachtungen zu gewinnen, setzen wir diese Werte in die vierzehn Gleichungen ein, aus denen die vorherigen sechs zusammengefasst worden waren. Es bleiben dann folgende Fehler übrig:
\begin{center}
\begin{tabular}{r|c}
Fehler&Gewicht der Gleichung\\\hline
$-0''{,}30$&$6{,}86$\\
$+1{,}07$&$2{,}00$\\
$+0{,}44$&$6{,}86$\\
$+0{,}29$&$6{,}86$\\
$-0{,}31$&$6{,}86$\\
$+0{,}14$&$6{,}86$\\
$-0{,}63$&$2{,}67$\\
$+0{,}23$&$6{,}86$\\
$-0{,}13$&$6{,}86$\\
$-0{,}21$&$6{,}86$\\
$+0{,}27$&$6{,}86$\\
$-0{,}40$&$6{,}86$\\
$+0{,}16$&$6{,}86$\\
$-0{,}24$&$6{,}86$
\end{tabular}
\end{center}
Die Summe der Produkte aus den Quadraten dieser Fehler und den Gewichten ist $=9{,}6154$. Somit ergibt sich als Näherungswert für den mittleren Fehler einer Beobachtung
\[
=\sqrt{\frac{9{,}6154}{10}}=0''{,}981.
\]
Der im Endergebnis für die Polhöhe zu befürchtende mittlere Fehler ist demnach, soweit er von unregelmäßig wirkenden Ursachen herrührt,
\[
=\frac{0''{,}981}{\sqrt{60{,}8}}=0''{,}126.
\]
Die Unsicherheit des Ergebnisses muss allerdings etwas größer sein, da die Annahme, dass sämtliche Beobachtungsfehler ohne erkennbare Ordnung und voneinander unabhängig auftreten, nicht ganz richtig ist. Bei gleichartigen Beobach-

\clearpage
\noindent\makebox[10mm][l]{46}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\par
\noindent tungen zu einer Kulmination und bei gleichartigen Kulminationen an mehreren Tagen liegt nämlich annähernd dasselbe Ableseergebnis zugrunde. Bei der Ablesung mit Nonien kommen zwar fast immer andere Teilstriche zum Tragen, sodass deren unregelmäßige Teilungsfehler bei unserem Verfahren im mittleren Fehler einer Beobachtung $0''{,}981$ enthalten sind. Dennoch ist es natürlich, dass in den verschiedenen Bereichen des Teilkreises unterschiedliche Durchschnittsfehler vorherrschen müssen. Sie sind jedenfalls sehr klein. Im Jahr 1826 habe ich mit vier ausgezeichneten Mikroskopen von \textsc{Repsold} 30 Teilstriche von 12 zu 12 Grad mit äußerster Sorgfalt geprüft. Dabei wurde jeder Teilstrich in wechselnden Kombinationen fast 200-mal eingestellt. Das Ergebnis ist, dass der Mittelwert der Fehler zweier diametral gegenüberliegender Teilstriche, $A$ und $A+180^\circ$, soweit sich noch eine gewisse Regelmäßigkeit erkennen lässt, möglichst genau durch die Formel
\[
-1''{,}23\cos(2A-28^\circ28')-0''{,}22\cos(4A-47^\circ56')
\]
dargestellt wird. Die dann verbleibenden Fehler erscheinen regellos, und die Quadratwurzel aus dem Mittelwert ihrer Quadrate ist $=0''{,}32$. Ich hatte mir vorgenommen, diese Prüfung auf die doppelte Anzahl von Teilstrichen auszudehnen. Angesichts der Geringfügigkeit der Ergebnisse scheint die Untersuchung jedoch den großen Zeitaufwand, den sie erfordern würde, nicht zu rechtfertigen. Der erste Teil des regelmäßigen Fehlers $-1''{,}23\cos(2A-28^\circ28')$ fällt selbstverständlich von selbst weg, wenn man, wie bei den obigen Beobachtungen stets geschehen, alle vier Nonien abliest. Er liefert hingegen eine tatsächliche Korrektur, falls man die Teilung nur an zwei gegenüberliegenden Stellen abliest, wie ich es jetzt immer tue, seit ich anstelle der Nonien zwei \textsc{Repsold}sche Mikroskope verwende und dadurch erheblich an Ablesegenauigkeit gewonnen habe.
\begin{center}17.\end{center}
Zieht man es vor, $g=0$ vorauszusetzen, so fällt die Polhöhe um $0''{,}07$ kleiner aus, und das Gewicht dieser Bestimmung beträgt $=84{,}1$. Weitere, an anderer Stelle anzuführende Beobachtungen scheinen übrigens den obigen

\clearpage
\noindent\mbox{}\hfill III.\quad ERGEBNISSE.\hfill 47\par
\noindent Wert von $g$ im Vorzeichen und sehr annähernd auch in der Größe zu bestätigen, reichen aber noch nicht aus, um eine so heikle Frage zu entscheiden.

Den Koeffizienten $f$ kann man aus den vorliegenden Beobachtungen nur unter der Voraussetzung bestimmen, dass der Kollimationsfehler während der Beobachtungen von 1824 unverändert blieb. Lässt man diese Voraussetzung zu, so hat man 28 Gleichungen, deren sachgerechte Behandlung
\[
\begin{array}{rcll}
\varphi&=&51^\circ31'47''{,}89&\text{mit dem Gewicht }60{,}9\\
f&=&\phantom{51^\circ31'}+\ 0{,}76&\\
g&=&\phantom{51^\circ31'}+\ 0{,}23&
\end{array}
\]
ergibt. Da man den Kollimationsfehler heute durch Einstellen des Fernrohrs auf den Nadirpunkt zu jeder Stunde mit erstaunlicher Genauigkeit ohne Umlegen bestimmen kann\textsuperscript{*)}, behalte ich mir eine weitere Prüfung dieser Frage vor.
\begin{center}18.\end{center}
Unter dem Vorbehalt einer durch weitere künftige Untersuchungen noch zu ermittelnden Korrektur, die wohl kaum eine halbe Sekunde erreichen kann, setze ich daher die Polhöhe an
\begin{center}
\begin{tabular}{p{.72\textwidth}r}
in Göttingen&\\
\quad am Standort des Wassergefäßes bei den Beobachtungen des Polarsterns&$51^\circ31'47''{,}90$\\
\quad am Standort des \textsc{Reichenbach}schen Meridiankreises&$47{,}85$\\
\quad am Standort des Zenitsektors&$47{,}92$\\
\multicolumn{2}{p{.94\textwidth}}{\quad\quad (Letztere wurde der Reduktion der Deklinationen der Zenitsterne zugrunde gelegt)}\\
in Altona&\\
\quad am Standort des Zenitsektors&$53^\circ32'44''{,}42$\\
\quad am Standort des Meridiankreises&$45{,}27$.
\end{tabular}
\end{center}
\par\noindent\rule{.25\textwidth}{.4pt}\par
{\footnotesize *) Ich benutze dieses unschätzbare Mittel, dessen Durchführbarkeit \textsc{Bohnenberger} als Erster gezeigt hat, seit zwei Jahren ständig.\par}

\clearpage
\noindent\makebox[10mm][l]{48}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\par
\begin{center}19.\end{center}
Nach der trigonometrischen Verbindung der Sternwarten von Göttingen und Altona liegt letztere
\[
\begin{array}{rl}
115163{,}725&\text{Toisen nördlich}\\
7{,}211&\text{Toisen westlich}
\end{array}
\]
von der ersteren. Diese Zahlen beziehen sich auf die Standorte der Meridiankreise. Sie beruhen auf dem Wert der Dreiecksseite Hamburg-Hohenhorn von $13841{,}815$ Toisen, der wiederum auf der von Herrn\ Prof.\ \textsc{Schumacher} im Jahr 1820 in Holstein gemessenen Basis beruht. Da aber der Vergleich der dabei verwendeten Messstangen mit der Normaltoise noch nicht \textls[150]{endgültig} abgeschlossen ist, wird sich die obige Entfernung künftig noch im selben Verhältnis ändern wie die Basis selbst. Diese Änderung kann jedenfalls nur sehr gering sein. Die mittlere Länge eines Breitengrades zwischen beiden Sternwarten ergibt sich demnach zu
\[
=57127{,}2\text{ Toisen},
\]
merklich größer, als man nach den mittleren Werten der in Frankreich und England gemessenen Grade hätte erwarten können.
\begin{center}20.\end{center}
Die hannoversche Gradmessung liefert also einen weiteren Beitrag zur Bestätigung der nicht mehr zu bezweifelnden Tatsache, dass die Erdoberfläche keine ganz regelmäßige Gestalt hat. Die Anomalien in den Teilabschnitten der französischen und der englischen Gradmessung haben diese Unregelmäßigkeit bereits belegt. Noch stärkere Belege dafür haben die Anomalien bei den Polhöhen mehrerer Orte in Italien geliefert. Bei der hannoverschen Gradmessung zeigt sich neben der Anomalie zwischen Göttingen und Altona eine noch beträchtlich stärkere an einem dazwischenliegenden Dreieckspunkt, dem Brocken. Berechnet man meine Dreiecke so, als lägen sie auf der Oberfläche eines elliptischen Sphäroids, dessen Abmessungen \textsc{Walbeck} aus der Gesamtheit der bisherigen Gradmessungen abgeleitet hat und das nach unserem besten heutigen Wissen der wirklichen Gestalt

\clearpage
\noindent\mbox{}\hfill III.\quad ERGEBNISSE.\hfill 49\par
\noindent\textls[150]{im Ganzen} am nächsten kommt (Abplattung $\dfrac1{302{,}78}$, der dreihundertsechzigste Teil des Erdmeridians $=57009{,}758$ Toisen), und geht man dabei von der Polhöhe Göttingens $=51^\circ31'47''{,}85$ aus, so erhält man die Breite
\[
\begin{array}{lcrrr}
\text{des Brockens}&=&51^\circ&48'&1''{,}85\\
\text{von Altona}&=&53&32&50{,}79.
\end{array}
\]
Während nun die astronomischen Beobachtungen für Altona eine um $5''{,}52$ \textls[150]{kleinere} Polhöhe ergeben haben, ergibt sich aus den von Herrn\ von \textsc{Zach} auf dem Brocken angestellten Beobachtungen für diesen Punkt eine um $10\text{—}11''$ \textls[150]{größere}\textsuperscript{*)} Polhöhe. Von diesem Unterschied kann jedenfalls nur ein kleiner Teil dem Instrument und den bei der Rechnung verwendeten Deklinationen zugeschrieben werden. Vergliche man den Breitenunterschied zwischen Altona und dem Brocken mit der Krümmung, die dem am besten an die Erde im Ganzen angepassten Sphäroid entspricht, so ergäbe sich daher eine Abweichung von $16''$.

Unseres Erachtens betrachtet man diese Frage aus dem falschen Blickwinkel, wenn man bei solchen Erscheinungen stets nur von lokalen Ablenkungen der Lotlinie spricht und sie damit gleichsam als einzelne Ausnahmen ansieht. Was wir im geometrischen Sinn die Erdoberfläche nennen, ist genau die Fläche, welche die Richtung der Schwerkraft überall senkrecht schneidet und von der die Oberfläche des Weltmeers einen Teil bildet. Die Richtung der Schwerkraft an jedem Punkt wird durch die Gestalt des festen Teils der Erde und seine ungleichmäßige Dichte bestimmt. An der äußeren Kruste der Erde, über die allein wir etwas wissen, erweisen sich diese Gestalt und Dichte als höchst unregelmäßig. Die Unregelmäßigkeit der Dichte kann sich durchaus noch ziemlich weit unter die äußere Kruste erstrecken und entzieht sich ganz unseren Berechnungen, für die fast alle Daten fehlen. Die geometrische Oberfläche ist das Produkt der Gesamtwirkung dieser ungleich verteilten Elemente. Wenn sich eindeutige Belege für die Unregelmäßigkeit finden, sollte man sich weniger darüber wundern, als vielmehr darüber, dass sie nicht noch größer ist.
\par\noindent\rule{.25\textwidth}{.4pt}\par
{\footnotesize *) Monatl.\ Corresp.\ B.\ X.\ S.\ 203. An einer Stelle, die etwa $0''{,}5$ südlicher liegt als der Dreieckspunkt, ermittelte dieser geschickte Beobachter aus 188 Beobachtungen von $\alpha$ Aquilae $51^\circ48'12''{,}12$. Aus Sonnenbeobachtungen ermittelte er $51^\circ48'11''{,}17$.\par}
\noindent IX.\hfill 7\par

\clearpage
\noindent\makebox[10mm][l]{50}\parbox[t]{\dimexpr\textwidth-10mm\relax}{\centering\scriptsize BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\par
\noindent Ließe sich bei den astronomischen Beobachtungen eine zehn- oder hundertmal größere Genauigkeit als heute erreichen, so würden sie diese Unregelmäßigkeit zweifellos überall nachweisen.

Bei dieser Sachlage hindert uns jedoch nichts, die Erde im Ganzen als ein elliptisches Rotationssphäroid zu betrachten, von dem die wirkliche (geometrische) Oberfläche überall in bald stärkeren, bald schwächeren, bald kürzeren, bald längeren Wellen abweicht. Könnte man die ganze Erde gleichsam mit einem einzigen trigonometrischen Netz umspannen und daraus die gegenseitige Lage aller Punkte berechnen, so wäre das ideale Rotationssphäroid jenes, auf dem die berechneten Richtungen der Vertikalen möglichst gut mit den astronomischen Beobachtungen übereinstimmten. Auch wenn wir von diesem unerreichbaren Ideal stets weit entfernt bleiben werden, besteht doch kein Zweifel, dass die kommenden Jahrhunderte die mathematische Kenntnis der Erdgestalt erheblich voranbringen können. Die Vermehrung der Gradmessungen ist aber eigentlich nur der Anfang. Sie liefert nur einzelne Ergebnisse für eine kleine Anzahl von Punkten auf voneinander getrennten Linien. Wie viel ergiebiger wird die Ausbeute sein, wenn die in verschiedenen Ländern mit sorgfältig ausgewählten Hilfsmitteln ausgeführten trigonometrischen Arbeiten miteinander verknüpft und zu einem einzigen großen System zusammengeführt werden. Vielleicht ist die Aussicht, dass eines Tages alle Sternwarten Europas trigonometrisch miteinander verbunden sein werden, keine bloße Wunschvorstellung. Schon jetzt bestehen solche Verbindungen von Schottland bis zum Adriatischen Meer und von Formentera bis Fünen, auch wenn sie bisher nur teilweise öffentlich bekannt gemacht worden sind. Möge doch dieser letzte Umstand mehr Beachtung finden als bisher, und mögen die kostbaren Materialien, die der wissenschaftlichen Welt gehören sollten, ihr weder vorenthalten noch gar der Gefahr ausgesetzt werden, verloren zu gehen!
\begin{center}21.\end{center}
Ein nicht uninteressantes Ergebnis liefert auch der Vergleich der aus den Sektorbeobachtungen gewonnenen Sterndeklinationen mit älteren Bestimmungen, soweit solche vorliegen. Von unseren 43 Sternen finden sich

\clearpage
\noindent\mbox{}\hfill III.\quad ERGEBNISSE.\hfill 51\par
\noindent 27 im Katalog von \textsc{Piazzi} und 13 in \textsc{Bessel}s \textsc{Bradley}-Katalog. Es folgt der Vergleich unserer Bestimmungen (1827) mit \raisebox{.3ex}{.}denen von \textsc{Bradley} (1755) und \textsc{Piazzi} (1800), reduziert nach \textsc{Bessel}s neuer Bestimmung der Präzession. Positive Vorzeichen bedeuten nach unserer Bestimmung eine weiter nördliche Stellung.
\begin{center}
{\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|l|r|r||r|l|r|r}
\multicolumn{2}{c|}{Bezeichnung}&\textsc{Bradley}&\textsc{Piazzi}&\multicolumn{2}{c|}{Bezeichnung}&\textsc{Bradley}&\textsc{Piazzi}\\\cline{1-4}\cline{5-8}
1&24 Canum&$+0''{,}2$&$+1''{,}1$&17&P.\ 15.39&—&$-0''{,}7$\\
2&83 Ursae&$-1{,}5$&$-2{,}0$&25&$\theta$ Draconis&$+23''{,}5$&$+8{,}6$\\
3&$\eta$ Ursae&$-2{,}4$&$-2{,}3$&27&P.\ 16.33&—&$-2{,}6$\\
4&86 Ursae&$-5{,}4$&$-0{,}8$&28&P.\ 16.56&—&$-2{,}6$\\
6&P.\ 13.289&—&$-1{,}3$&32&16 Draconis&$+1{,}2$&$-3{,}7$\\
7&13 Bootis&$+1{,}4$&$+2{,}4$&36&P.\ 16.253&—&$-2{,}1$\\
8&$\varkappa$ Bootis sq.&$-2{,}9$&$-2{,}2$&37&P.\ 16.291&—&$+10{,}3$\\
9&P.\ 14.56&—&$-0{,}4$&38&P.\ 16.310&—&$-4{,}9$\\
10&$\theta$ Bootis&$-30{,}6$&$-10{,}8$&39&P.\ 17.20&—&$-3{,}0$\\
11&P.\ 14.131&—&$+7{,}4$&40&P.\ 17.38&—&$-2{,}9$\\
12&P.\ 14.164&—&$+0{,}1$&41&74 Herculis&$+1{,}7$&$+0{,}7$\\
13&39 Bootis med.&$+4{,}8$&$+2{,}7$&42&P.\ 17.120&—&$-2{,}1$\\
14&P.\ 14.235&—&$-5{,}0$&43&$\beta$ Draconis&$-0{,}5$&$-1{,}5$\\
15&44 Bootis med.&$+1{,}9$&$+1{,}1$&&&&
\end{tabular}}
\end{center}
\vspace{14mm}
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\noindent\hfill $7^*$\par

\begingroup
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}

\par\clearpage

\vspace*{.19\textheight}
\begin{center}
{\large IV.}\par\medskip
{\Large BREITENBESTIMMUNG\\DER STERNWARTE SEEBERG.}
\end{center}

Gleichzeitig mit meinen Beobachtungen in Göttingen und Altona wurden
dieselben Sterne auf meine Aufforderung auch von Herrn \textsc{Hansen}, dem Direktor
der Sternwarte Seeberg bei Gotha, mit dem dortigen zweifüßigen \textsc{Ertel}schen
Meridiankreis beobachtet. Der sich daraus ergebende Breitenunterschied zwischen
dieser und der Göttinger Sternwarte ist umso interessanter, als die Seeberger
Sternwarte durch einige unter der Leitung von Generalleutnant \textsc{von Müffling}
gemessene Dreiecke mit dem hannoverschen Dreieckssystem verbunden ist.

Der Kreis wurde während der Beobachtungen einige Male umgelegt. Unabhängig davon
wurde der Kollimationsfehler jeden Tag, meistens zweimal täglich, durch Einstellung
auf den Nadirpunkt bestimmt. Dieses bereits oben erwähnte Verfahren hatte Herr
\textsc{Hansen} im Herbst 1826 an der hiesigen Sternwarte praktisch kennengelernt.
Abgelesen wurde mit Mikroskopen statt mit Nonien. Die folgende Übersicht enthält
die Hauptergebnisse dieser Beobachtungen. Die erste Spalte gibt die Bezeichnung des
Sterns an, die zweite die Lage des Kreises, die dritte die Anzahl der Beobachtungen,
die vierte die von mir auf den Anfang des Jahres 1827 reduzierte Zenitdistanz
(nördliche mit positivem Vorzeichen), die fünfte die Breite, die sich aus den oben
auf S.~9 mitgeteilten Deklinationen ergibt.

\par\clearpage
\noindent\makebox[12mm][l]{}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDS ETC.\quad IV. BREITENBESTIMMUNG VON SEEBERG.}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 53}\par\medskip

{\small
\setlength{\arraycolsep}{3.2pt}
\GaussNewcommand{\arraystretch}{1.06}
\[
\begin{array}{@{}r|c|c|r@{\;}r@{\;}r|r||r|c|c|r@{\;}r@{\;}r|r@{}}
1&\text{Ost}&5&-1^\circ&1'&53''{,}14&50^\circ56'4''{,}76&
16&\text{Ost}&5&-1^\circ&42'&19''{,}87&50^\circ56'6''{,}55\\
&\text{West}&4&&&52{,}80&4{,}42&&\text{West}&5&&&17{,}05&3{,}73\\
2&\text{Ost}&5&+4&37&29{,}41&5{,}57&17&\text{Ost}&5&+0&38&48{,}22&5{,}50\\
&\text{West}&6&&&30{,}86&4{,}12&&\text{West}&5&&&48{,}79&4{,}93\\
3&\text{Ost}&5&-0&45&19{,}00&5{,}20&18&\text{Ost}&5&+1&38&59{,}63&6{,}24\\
&\text{West}&7&&&17{,}70&3{,}90&&\text{West}&6&&&61{,}51&4{,}36\\
4&\text{Ost}&6&+3&38&50{,}38&5{,}17&19&\text{West}&2&+3&41&30{,}38&4{,}49\\
&\text{West}&6&&&51{,}05&4{,}50&20&\text{Ost}&1&+3&33&50{,}19&4{,}11\\
5&\text{Ost}&6&+4&29&54{,}35&4{,}87&&\text{West}&1&&&47{,}87&6{,}43\\
&\text{West}&6&&&54{,}30&4{,}92&21&\text{Ost}&1&+1&58&31{,}74&5{,}35\\
6&\text{Ost}&6&-4&20&26{,}87&6{,}01&&\text{West}&1&&&32{,}90&4{,}19\\
&\text{West}&4&&&25{,}92&5{,}06&22&\text{Ost}&1&-4&39&61{,}37&6{,}07\\
7&\text{Ost}&6&-0&39&22{,}12&5{,}56&&\text{West}&1&&&58{,}90&3{,}60\\
&\text{West}&4&&&20{,}70&4{,}14&23&\text{Ost}&1&+5&24&21{,}09&5{,}91\\
8&\text{Ost}&5&+1&40&1{,}41&6{,}06&&\text{West}&1&&&22{,}88&4{,}12\\
&\text{West}&4&&&3{,}24&4{,}23&24&\text{West}&1&-0&33&26{,}54&5{,}95\\
9&\text{Ost}&5&+5&17&29{,}69&6{,}82&25&\text{West}&1&+8&5&40{,}64&6{,}50\\
&\text{West}&4&&&33{,}72&2{,}79&26&\text{West}&1&-0&17&51{,}91&5{,}03\\
10&\text{Ost}&5&+1&43&6{,}51&5{,}54&27&\text{West}&1&-4&35&46{,}53&3{,}57\\
&\text{West}&5&&&8{,}63&3{,}42&28&\text{West}&1&+2&44&9{,}48&3{,}93\\
11&\text{Ost}&5&+2&43&27{,}76&5{,}26&29&\text{West}&1&+1&31&5{,}78&5{,}28\\
&\text{West}&4&&&28{,}89&4{,}13&30&\text{West}&2&+4&40&0{,}22&4{,}51\\
12&\text{Ost}&5&+2&2&48{,}89&6{,}77&31&\text{West}&1&-4&57&58{,}28&4{,}13\\
&\text{West}&3&&&50{,}29&5{,}37&32&\text{West}&1&+2&18&59{,}76&3{,}88\\
13&\text{Ost}&5&-1&29&56{,}73&6{,}19&33&\text{West}&1&-0&39&51{,}61&5{,}28\\
&\text{West}&5&&&56{,}64&6{,}10&34&\text{West}&1&+6&9&34{,}85&2{,}94\\
14&\text{Ost}&5&-0&35&42{,}51&5{,}00&35&\text{West}&1&-3&59&15{,}56&4{,}09\\
&\text{West}&3&&&42{,}84&5{,}33&36&\text{West}&2&-4&6&42{,}83&4{,}84\\
15&\text{Ost}&5&-2&36&14{,}46&6{,}93&37&\text{West}&1&+6&0&36{,}97&5{,}38\\
&\text{West}&4&&&12{,}88&5{,}35&38&\text{West}&1&-1&53&16{,}75&3{,}84
\end{array}
\]
\par
}

Diese sechzig Ergebnisse für die Breite sind freilich unterschiedlich zuverlässig.
Um die ihnen zuzuweisenden Gewichte ohne Willkür angeben zu können, müsste man das
Verhältnis des mittleren eigentlichen Beobachtungsfehlers zum mittleren Teilungsfehler
kennen. Ist dieses Verhältnis wie \(1\) zu \(\surd\theta\), so ist, wenn man die
geringe verbleibende Unsicherheit der Deklinationen außer Acht lässt,
\[
\frac n{1+n\theta}
\]
\noindent das Gewicht einer Bestimmung, die auf \(n\) Beobachtungen am selben
Teilstrich beruht.

Nimmt man statt dieses Gewichts schlechthin \(n\) an, so wird das Mittel
aus den 206 Beobachtungen
\[
=50^\circ56'5''{,}16.
\]

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 54}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{}\par\medskip

Die Beobachtungen lassen indessen erkennen, dass die Teilungsfehler beträchtlich
größer sein müssen als am \textsc{Ramsden}schen Zenitsektor, während die eigentlichen
Beobachtungsfehler vielleicht sogar noch etwas kleiner sind. Bei jenem Verfahren
werden die Bestimmungen, die auf einer größeren Anzahl von Beobachtungen beruhen,
gegenüber denen, denen nur eine oder zwei Beobachtungen zugrunde liegen, also
viel zu stark bevorzugt.

Will man jedoch den Einfluss der Teilungsfehler berücksichtigen, muss man auch
beachten, dass jede Bestimmung des Kollimationsfehlers einen konstanten Fehler
enthält, der von den Fehlern der dabei beteiligten Teilstriche abhängt. Dieser
Fehler wirkt sich offensichtlich auf die Polhöhe in entgegengesetzter Richtung
aus, je nachdem, ob sich der Kreis östlich oder westlich befindet. Man muss daher
die Beobachtungen für die verschiedenen Lagen des Kreises voneinander trennen,
aus jeder Reihe unter Anwendung des Gewichts \(\dfrac n{1+n\theta}\) für jede
Bestimmung das Mittel berechnen und zuletzt aus diesen beiden Mitteln das
einfache arithmetische Mittel nehmen.

Da \(\theta\) nicht genau bekannt ist, wurde diese Rechnung unter den drei
Annahmen \(\theta=0\), \(\theta=1\), \(\theta=\infty\) durchgeführt. Daraus
ergab sich für die Polhöhe:
\begin{center}
\GaussNewcommand{\arraystretch}{1.18}%
\begin{tabular}{c|c|c|c}
&\(\theta=0\)&\(\theta=1\)&\(\theta=\infty\)\\
\hline
Kreis Ost & \(50^\circ56'5''{,}75\) & \(50^\circ56'5''{,}69\) & \(50^\circ56'5''{,}71\)\\
Kreis West & \hfill \(4{,}62\) & \hfill \(4{,}65\) & \hfill \(4{,}65\)\\
\hline
Polhöhe & \(50\enspace56\enspace5{,}18\) & \(50\enspace56\enspace5{,}17\) & \(50\enspace56\enspace5{,}18\)
\end{tabular}
\end{center}

Man sieht also, dass sich das erste Ergebnis durch die Berücksichtigung der
strengeren Grundsätze gar nicht merklich ändert und man sich an die Zahl
\(50^\circ56'5''{,}17\) halten kann.

Die Biegung des Fernrohrs ist bei diesen Rechnungen noch nicht berücksichtigt.
Nach Angabe von Herrn \textsc{Hansen} ist sie am Horizont \(=1''{,}00\) und
ist von der beobachteten Zenitdistanz abzuziehen, also in unserer Schreibweise
\(f=-1''{,}00\). Berücksichtigt man diese Biegung, so fällt die aus den nördlich
des Zenits kulminierenden Sternen ermittelte Polhöhe etwas größer aus, die aus
den südlichen kleiner. Da jene etwas über-
\par

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\textbf{IV.\quad BREITENBESTIMMUNG DER STERNWARTE SEEBERG.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 55}\par\medskip

\noindent wiegen, erhöht sich das mittlere Ergebnis um \(0''{,}02\). Der zweite
Teil der Biegung, also die Biegung bei vertikaler Stellung, lässt sich, da alle
hier vorkommenden Zenitdistanzen klein sind, als konstante Änderung des
Kollimationsfehlers auffassen. Er fällt daher bei unserem Verfahren ebenso
von selbst weg wie die Teilungsfehler der Teilstriche, die bei der Bestimmung
des Kollimationsfehlers beteiligt sind.

Wir erhalten demnach aus diesen Beobachtungen als endgültigen Wert für die Polhöhe
\[
50^\circ56'5''{,}19.
\]

Die erwähnte trigonometrische Verbindung der beiden Sternwarten ergibt, wenn
man sie mit den oben angegebenen Dimensionen des Erdsphäroids berechnet, den
Breitenunterschied
\[
35'41''{,}86,
\]
\noindent und somit zusammen mit der oben bestimmten Polhöhe von Göttingen die
der Seeberger Sternwarte
\[
=50^\circ56'5''{,}99.
\]

Diese bezieht sich auf den Dreieckspunkt, nämlich den Mittelpunkt der Achse
des Mittagsfernrohrs. Der Mittelpunkt der Achse des Meridiankreises liegt
\(1{,}168\) Toisen oder \(0''{,}07\) im Bogen weiter südlich. Die Polhöhe des
letzteren Punktes ist also, aus Göttingen über die trigonometrische Verbindung abgeleitet,
\[
=50^\circ56'5''{,}92
\]
\noindent also um \(0''{,}73\) größer als nach den astronomischen Beobachtungen.

Für den Längenunterschied ergeben sich aus der trigonometrischen Verbindung
übrigens \(47'9''{,}20\) im Bogen oder \(3^{\mathrm m}8^{\mathrm s}{,}61\) in Zeit,
was sehr gut mit dem aus astronomischen Beobachtungen bekannten Wert übereinstimmt.
Schließlich ergibt sich aus jenen Messungen für das Azimut der Dreiecksseite
Seeberg---südliches Meridianzeichen bei Schwabhausen \(4''{,}6\) westlich.
Auch dies kann als gute Übereinstimmung gelten, wenn man die beträchtliche
Zahl der Zwischenpunkte, die Unterschiede in den Angaben einiger Winkel der
preußischen Messung und die Ungewissheit berücksichtigt, ob der Dreieckspunkt
genau im Meridian lag.

\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\par\clearpage

\vspace*{.055\textheight}
\begin{center}{\Large ZUSATZ ZU [ART. 20] S. 48.}\end{center}

\textsc{Walbeck}s Bestimmung der Dimensionen des Erdsphäroids findet sich in einer
kleinen Abhandlung: \textit{De forma et magnitudine telluris, ex dimensis
arcubus meridiani, definiendis}, von der aber nur die ersten beiden Bogen im
Druck erschienen sind (Åbo, 1819). \textsc{Walbeck} hat die peruanische, die beiden
ostindischen, die französische, die englische und die neuere lappländische Gradmessung
in seine Berechnung einbezogen und ist meines Wissens bisher der Einzige, der diese
Aufgabe nach richtigen, von Willkür freien Grundsätzen ausgeführt hat. Er hat jedoch
bei jeder einzelnen Gradmessung nur den ganzen Bogen oder die an den Endpunkten
beobachteten Polhöhen in Betracht gezogen, ohne die bei mehreren Messungen
vorhandenen Zwischenpunkte zu berücksichtigen. In der Rechnung ist er bei der
ersten Potenz der Abplattung stehen geblieben.

Ich habe deshalb Herrn Dr. \textsc{Schmidt}, der sich bereits durch mehrere Arbeiten
einen guten Namen gemacht hatte, vor Kurzem zu einer neuen Berechnung sämtlicher
Gradmessungen veranlasst. Er hat sie während des Drucks der letzten Bogen dieser
Schrift vollendet. Dabei hat er sowohl die höheren Potenzen der Abplattung als
auch die an allen Zwischenpunkten beobachteten Polhöhen berücksichtigt, außerdem
die hannoversche Gradmessung einbezogen und nach dem oben auf S.~50 angedeuteten
Prinzip dasjenige Ellipsoid bestimmt, auf dem die astronomisch beobachteten
Polhöhen möglichst wenig geändert werden müssen, um mit den geodätischen
Messungen vollständig übereinzustimmen, d.\ h. auf dem die Summe der Quadrate
der dazu erforderlichen Änderungen ein Minimum wird. Das Ergebnis dieser
Rechnung ist:
\par

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\textbf{BESTIMMUNG DES BREITENUNTERSCHIEDS ETC.\quad ZUSATZ.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 57}\par\medskip

\begin{center}
\begin{tabular}{@{}l@{\quad}l@{}}
\makebox[.62\linewidth][s]{Abplattung\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}
& \(\dfrac1{298{,}39}\)\\
\makebox[.62\linewidth][s]{Dreihundertsechzigster Teil des Erdmeridians\hfill .}
& \(57010{,}35\) Toisen.
\end{tabular}
\end{center}

Die folgende Übersicht zeigt die beobachteten Polhöhen an den 25 Punkten der
sieben Gradmessungen und die kleinsten Änderungen, die für ihre vollständige
Übereinstimmung mit den ermittelten Erddimensionen erforderlich sind:
\[
\GaussNewcommand{\arraystretch}{1.38}
\begin{array}{@{}l@{\quad}|r@{\enspace}r@{\enspace}r|l@{}}
\multicolumn{5}{c}{\textit{Peruanische Messung.}}\\[.3ex]
\text{Tarqui}&-3^\circ&4'&30''{,}83&+2''{,}05\\
\text{Cotchesqui}&+0&2&37{,}83&-2{,}05\\[.8ex]
\multicolumn{5}{c}{\textit{Erste ostindische Messung.}}\\[.3ex]
\text{Trivandeporum}&+11&44&52{,}59&-0{,}48\\
\text{Paudree}&13&19&49{,}02&+0{,}47\\[.8ex]
\multicolumn{5}{c}{\textit{Zweite ostindische Messung.}}\\[.3ex]
\text{Punnae}&8&9&38{,}39&-1{,}43\\
\text{Putchapolliam}&10&59&48{,}93&-1{,}18\\
\text{Dodagoontah}&12&59&59{,}91&+3{,}37\\
\text{Namthabad}&15&6&0{,}64&-0{,}77\\[.8ex]
\multicolumn{5}{c}{\textit{Französische Messung.}}\\[.3ex]
\text{Formentera}&38&39&56{,}11&+3{,}95\\
\text{Montjouy}&41&21&45{,}45&+2{,}81\\
\text{Barcelona}&41&22&47{,}16&+1{,}07\\
\text{Perpignan}&42&41&58{,}01&-3{,}67\\
\text{Carcassonne}&43&12&54{,}31&-0{,}96\\
\text{Evaux}&46&10&42{,}19&-6{,}14\\
\text{Pantheon}&48&50&48{,}94&-0{,}17\\
\text{Dünkirchen}&51&2&8{,}74&+3{,}12\\[.8ex]
\multicolumn{5}{c}{\textit{Englische Messung.}}\\[.3ex]
\text{Dunnose}&50&37&7{,}81&-1{,}73\\
\text{Greenwich}&51&28&39{,}60&+1{,}00\\
\text{Blenheim}&51&50&27{,}50&+3{,}02\\
\text{Arburyhill}&52&13&27{,}79&+1{,}80\\
\text{Clifton}&53&27&31{,}59&-4{,}07
\end{array}
\]
\noindent\textbf{IX.}\hfill 8\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 58}\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\textbf{BESTIMMUNG DES BREITENUNTERSCHIEDS ETC.\quad ZUSATZ.}}\makebox[12mm][r]{}\par\medskip

\[
\GaussNewcommand{\arraystretch}{1.38}
\begin{array}{@{}l@{\quad}|r@{\enspace}r@{\enspace}r|l@{}}
\multicolumn{5}{c}{\textit{Hannoversche Messung.}}\\[.3ex]
\text{Göttingen}&51^\circ&31'&47''{,}85&-2''{,}65\\
\text{Altona}&53&32&45{,}27&+2{,}66\\[.8ex]
\multicolumn{5}{c}{\textit{Schwedische Messung.}}\\[.3ex]
\text{Mallörn}&65&31&31{,}06&+1{,}40\\
\text{Pahtavara}&67&8&51{,}41&-1{,}40
\end{array}
\]

Die Zahlen in der letzten Spalte sind keineswegs als Fehler der astronomischen
Beobachtungen zu verstehen. Sie sind die algebraische Summe dieser Fehler und
der Unregelmäßigkeiten in der Richtung der Vertikalen. Behandelt man diese
Gesamtabweichungen nach denselben Regeln wie die zufälligen Fehler, so ergibt
sich die mittlere Abweichung \(3''{,}18\) und damit der mittlere zu erwartende Fehler
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{}}
\makebox[.64\linewidth][s]{in dem Nenner der Abplattung\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}
& \(12{,}5\) Einheiten\\
in dem Wert des dreihundertsechzigsten Teils &\\
\makebox[.64\linewidth][r]{des Erdmeridians} & \(5{,}0\) Toisen.
\end{tabular}
\end{center}

Der sogenannte wahrscheinliche Fehler lässt sich also auf 8 Einheiten beim
Nenner der Abplattung und auf 3 Toisen beim mittleren Breitengrad schätzen.
Damit ist der Grad der Genauigkeit bestimmt, den man der Ermittlung der
Dimensionen des Erdsphäroids durch alle bisherigen Breitengradmessungen
zuschreiben darf. Dies ist als wichtiges Ergebnis dieser verdienstvollen
Arbeit von Herrn Dr. \textsc{Schmidt} anzusehen, die an anderer Stelle ausführlich
bekannt gemacht werden soll.

\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\par\clearpage

\vspace*{.075\textheight}
\begin{center}{\LARGE A\,N\,Z\,E\,I\,G\,E.}\end{center}
\vspace{.045\textheight}
\begin{center}
\rule{.52\textwidth}{.4pt}\\[-.2ex]
{\small Göttingische gelehrte Anzeigen.\enspace 16. Juni 1828.}\\[-.2ex]
\rule{.52\textwidth}{.4pt}
\end{center}

Bei Vandenhoeck und Ruprecht: \textit{Bestimmung des Breitenunterschiedes
zwischen den Sternwarten von Göttingen und Altona durch Beobachtungen am}
\textsc{Ramsden}\textit{schen Zenithsector, von} \textsc{Carl Friedrich Gauss}.
1828. 84 Seiten in 4.

Die Messungen, die der Verfasser dieser Schrift in den vergangenen Jahren im
Königreich Hannover ausgeführt hat, hatten zunächst den Zweck, die von Herrn
Professor \textsc{Schumacher} in den dänischen Staaten unternommene Gradmessung um
zwei Grad weiter nach Süden auszudehnen. Eine Dreieckskette von der südlichen
Grenze des Königreichs Hannover bis Hamburg wurde in den Jahren 1821---1823
vollendet und mit dem dänischen Dreieckssystem verbunden. Um daraus ein
eigenständiges Ergebnis als Gradmessung gewinnen zu können, war noch die
astronomische Bestimmung der Krümmung des ganzen Meridianbogens erforderlich.
Sie musste jedoch bis zum Jahr 1827 zurückgestellt werden, weil das
Dreieckssystem in den folgenden Jahren auf höheren Befehl erweitert wurde,
um es an die \textsc{Krayenhoff}schen Dreiecke anzuschließen. Da die Veröffentlichung
der trigonometrischen Arbeiten aus mehreren hier nicht anzuführenden Gründen
einem größeren Werk vorbehalten bleibt, hat Hofrat \textsc{Gauss} den astronomischen
Teil der Gradmessung nun gleich als eigenständiges Werk herausgegeben, damit
das Endergebnis sofort den übrigen Gradmessungen beigefügt und verwendet
werden kann.

Günstiger gelegene Endpunkte als diejenigen, die sich hier von selbst anboten,
hätte man sich gar nicht wünschen können. Es sind die
\par\smallskip
\noindent\hfill \(8^{*}\)\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 60}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{ANZEIGE.}}\makebox[12mm][r]{}\par\medskip

\noindent Sternwarten von Göttingen und Altona, beide mit ausgezeichneten
Instrumenten ausgerüstet und beide durch ein einzigartiges Spiel des Zufalls
so genau auf ein und demselben Meridian gelegen, dass man bestimmte Orte in
den Sternwarten angeben muss, um einen Unterschied feststellen zu können.
Bezogen auf die Mittelpunkte der Achsen der \textsc{Reichenbach}schen Meridiankreise
liegt nämlich die Altonaer Sternwarte nur \(7\tfrac12\) Toisen weiter westlich.

Die Ausdehnung des Himmelsbogens, der dem Stück des Erdmeridians zwischen diesen
beiden Sternwarten entspricht, ergibt sich zwar schon aus ihren absoluten
Polhöhen, zu deren Bestimmung die fortgesetzten Beobachtungen immer neue Beiträge
liefern. Dennoch war es von großer Bedeutung, den Breitenunterschied noch auf
eine andere Weise mit ein und demselben erstklassigen Instrument zu bestimmen.
Hofrat \textsc{Gauss} konnte dafür den ausgezeichneten \textsc{Ramsden}schen
Zenitsektor benutzen, der für ähnliche Arbeiten bei der englischen Gradmessung
verwendet und bekanntlich von \textsc{Mudge} ausführlich beschrieben wurde.

Das Werk gliedert sich in vier Abschnitte. Im ersten werden die beobachteten
Sterne aufgeführt. Charakteristisch für die neuere Beobachtungskunst ist, dass
bei wichtigen Anlässen die Zahl der Beobachtungen stark erhöht wird. So lässt
sich der Einfluss der Unvollkommenheit der Sinne und der Instrumente (denn
absolut vollkommen \textls[100]{kann} keines sein) sowie der unvermeidlichen
äußeren Störquellen auf einen sehr kleinen Teil seiner sonstigen Größe
herabsetzen, auch wenn es unmöglich ist, ihn ganz zu beseitigen. Dieses Ziel
lässt sich nur erreichen, indem man die einzelnen Fehlerquellen bei einer
großen Zahl von Beobachtungen auf vielfältige Weise zur Wirkung kommen lässt.
Insbesondere können daher die unregelmäßigen Teilungsfehler eines nicht
wiederholenden Instruments nur durch die Beobachtung einer beträchtlichen
Anzahl von Sternen mit unterschiedlichen Deklinationen möglichst gut
ausgeglichen werden. Der Verfasser wählte deshalb 43 Sterne in geeigneten
Lagen zur Beobachtung aus, von denen einige noch in keinem Sternverzeichnis
aufgeführt sind.

Der zweite Abschnitt behandelt die Beobachtungen selbst, die in Göttingen
von Anfang April bis Mitte Mai und danach in Altona im Juni angestellt wurden
und deren Anzahl sich auf 900
\par

\par\clearpage
\noindent\makebox[12mm][l]{}\parbox[t]{\dimexpr\linewidth-24mm\relax}{\centering\scriptsize\bfseries BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN GÖTTINGEN UND ALTONA.}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 61}\par\medskip

\noindent beläuft. Sie sind alle einzeln aufgeführt, gleich nach Sternen
geordnet und mit ihren Reduktionen auf die mittlere Stellung für den Anfang des
Jahres 1827. Die ursprüngliche Form des Tagebuchs erschien dem Verfasser
unnötig und hätte den Umfang des Werks verdoppelt.

Der dritte Abschnitt entwickelt die Ergebnisse aus den Beobachtungen. Das
Hauptergebnis ist der Breitenunterschied zwischen den beiden Sternwarten, der
für die Standorte der Meridiankreise nach mehreren von verschiedenen
Gesichtspunkten ausgehenden Kombinationen auf \(2^\circ0'57''{,}42\) festgesetzt
wird. Dabei bleibt nur eine wahrscheinliche Unsicherheit von \(0''{,}07\).
Bemerkenswert ist die aus den Beobachtungen ganz deutlich hervorgehende
Änderung des Kollimationsfehlers. Dieser betrug bei den Beobachtungen in
Göttingen \(3''{,}76\), bei denen in Altona \(1''{,}39\) und muss sich während
des mit größter Vorsicht durchgeführten Transports geändert haben. Diese
Tatsache ist besonders wichtig für die Einschätzung des Vertrauens, das die
ältere lappländische Gradmessung verdient. Ihr ist mit Recht vorgeworfen
worden, dass der Zenitsektor an den einzelnen Beobachtungsorten nicht
umgewendet wurde. Dass der Kollimationsfehler bei ihr gleich blieb, wird durch
das, was dazu neuerdings in einer sonst sehr schätzenswerten Abhandlung
vorgebracht wurde, keineswegs zufriedenstellend begründet. Man findet hier
ferner die Beobachtungen des Verfassers aus den Jahren 1820 und 1824, die zur
Bestimmung der absoluten Polhöhe der Göttinger Sternwarte dienen, den Vergleich
des Ergebnisses für den Breitengrad aus der hannoverschen Gradmessung mit
den Dimensionen des Erdsphäroids, die \textsc{Walbeck} 1819 aus sämtlichen
zuverlässigen früheren Gradmessungen abgeleitet hat, die Ansichten des
Verfassers zu den Unregelmäßigkeiten der Erdfigur überhaupt und schließlich
den Vergleich der Deklinationen der Zenitsterne aus den vorliegenden
Beobachtungen mit den Bestimmungen von \textsc{Bradley} und \textsc{Piazzi}.
Bemerkenswert ist bei einem der kleineren Sterne (\textsc{Piazzi} 16. 291)
eine Differenz von \(10''{,}3\) gegenüber \textsc{Piazzi}s Katalog. Nach den vom
Verfasser vorgebrachten Gründen ist darin eine Eigenbewegung unverkennbar.

Der vierte Abschnitt enthält die Bestimmung der Breite der Sternwarte
Seeberg aus den Beobachtungen, die der Leiter dieser Sternwarte,
\par
\par
\endgroup

\clearpage
\noindent\makebox[2em][l]{62}\parbox{\dimexpr\linewidth-4em\relax}{\centering\small ANZEIGE.\quad BESTIMMUNG DES BREITENUNTERSCHIEDS ETC.}\hfill\mbox{}\par
\noindent Herr \textsc{Hansen}, nach Absprache mit dem Verfasser gleichzeitig mit diesem an
denselben Zenitsternen mit dem Meridiankreis von \textsc{Ertel} angestellt hat. Das auf
206 Beobachtungen gegründete Ergebnis gewinnt zusätzlich an Interesse, weil die Seeberger
Sternwarte durch die unter der Leitung von Generalleutnant von \textsc{Müffling} gemessenen
Dreiecke mit dem hannoverschen Dreieckssystem verbunden ist.

Zum Schluss wird noch das Ergebnis einer neuen Berechnung aller bisherigen zuverlässigen
Gradmessungen mitgeteilt, die Herr Dr.\ \textsc{Schmidt} auf Veranlassung des Verfassers
ausgeführt hat. Sie folgt ähnlichen Prinzipien wie die zuvor erwähnte Arbeit von \textsc{Walbeck},
rechnet aber genauer, berücksichtigt \textls[150]{sämtliche} in den einzelnen Gradmessungen
vorkommenden astronomischen Punkte (über die Endpunkte hinaus) und bezieht die Ergebnisse der
hannoverschen Gradmessung aus dem vorliegenden Werk ein. Diese Bestimmung der Dimensionen des
Erdellipsoids kann als die zuverlässigste Folgerung gelten, die sich bisher aus sämtlichen
Breitengradmessungen ziehen lässt. Es ist außerdem von Interesse zu sehen, wie sich unsere
Vorstellungen davon, welcher Grad an Genauigkeit auf diesem Weg bisher erreichbar ist, nach
bestimmten Prinzipien festlegen lassen.
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{14mm}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
{\small
Im Originaldruck des Breitenunterschieds, der auch anhand des noch erhaltenen Manuskripts von
\textsc{Gauss} überprüft werden konnte, fanden sich in den Zahlenangaben einige kleine
Ungenauigkeiten, die nur zum Teil berichtigt wurden.

Im vorstehenden Abdruck wurde auf S.\ 9 die Angabe des Originals geändert für
\begin{center}
\par\noindent\begin{tabular}{ccccccl}
die&Deklination&des&Sterns&26:&$50^\circ28'13''{,}12$&in $50^\circ38'13''{,}12$\\
»&»&»&»&40:&$56\quad42\quad21{,}84$&» $56\quad52\quad21{,}74$,
\end{tabular}
\end{center}
da sonst die auf S.\ 22 und 27 mitgeteilten Beobachtungswerte für diese Sterne mit den nach
der Ausgleichung verbleibenden Fehlern auf S.\ 35 nicht übereinstimmen.

Im II.\ Kapitel, den Beobachtungen, wurden vereinzelt kleine Änderungen von 1 bis 2 Hundertstel
Sekunden an den Endwerten vorgenommen, um sie mit den Beobachtungswerten und den Reduktionen
in Übereinstimmung zu bringen. Voraussetzung war, dass die in die spätere Rechnung eingehenden
mittleren Endwerte dadurch unverändert blieben. Die folgenden Stellen mussten unberichtigt bleiben.
\par\noindent\begin{tabular}{@{}p{.065\linewidth}p{.91\linewidth}@{}}
S.\ 21&Bei Stern 25 ($\theta$ Draconis), Altona. Teilkreis West. 16.\ Juni, ergibt sich aus dem
Beobachtungswert und den beiden Reduktionen ein um $1''$ größerer Endwert als angegeben.\\
S.\ 22&Bei Stern 26, Altona. Teilkreis Ost. 27.\ Juni, ergibt sich aus dem Beobachtungswert und den
Reduktionen der Endwert $\ldots\ 34''{,}98$ statt $\ldots\ 34''{,}89$. Der letztere Wert wurde
jedoch bei der Mittelbildung verwendet.\\
S.\ 26&Bei Stern 36, Göttingen. Teilkreis West, ist das Mittel der Endwerte $\ldots\ 21''{,}14$.
Für die Rechnung wurde der angegebene Wert $\ldots\ 21''{,}13$ verwendet.\\
S.\ 27&Bei Stern 40, Altona. Teilkreis West. 22.\ Juni, ist der aus dem Beobachtungswert und den
Reduktionen abgeleitete Endwert um $0''{,}10$ größer als dort angegeben.
\end{tabular}

Im III.\ Kapitel, Ergebnisse, wurden die folgenden Änderungen vorgenommen.
\par\noindent\begin{tabular}{@{}p{.065\linewidth}p{.91\linewidth}@{}}
S.\ 30&Der Breitenunterschied aus den Beobachtungen des Sterns 39, für den im Original
$2^\circ0'58''{,}51$ steht, wurde in $\ldots\ 58''{,}57$ geändert, wie sich aus den Werten von
S.\ 27 ergibt. Der angegebene Mittelwert für den Breitenunterschied auf S.\ 30 bleibt davon
unberührt. Das Gewicht des Ergebnisses ist, wie angegeben, $213{,}42$. Im Original steht
dafür $213{,}41$.\\
S.\ 34&In Art.\ 6, Z.\ 8 v.\ o., wurde die Angabe des Originals für die Korrektur des
Kollimationsfehlers in Göttingen von $-0''{,}012$ in $+0''{,}012$ geändert, entsprechend den
Werten $3''{,}75$ auf S.\ 32, Z.\ 2 v.\ o., und $3''{,}76$ auf S.\ 34, Z.\ 12 v.\ o.
Die Nachrechnung hat die Richtigkeit des $+$-Zeichens bestätigt.
\end{tabular}\par
}

\clearpage
\noindent\makebox[2em][l]{64}\parbox{\dimexpr\linewidth-4em\relax}{\centering\small BEMERKUNGEN.\quad BESTIMMUNG DES BREITENUNTERSCHIEDS ETC.}\hfill\mbox{}\par
{\small
\par\noindent\begin{tabular}{@{}p{.065\linewidth}p{.91\linewidth}@{}}
S.\ 45&In der Fehlerspalte der Tabelle
\end{tabular}
\begin{center}
\par\noindent\begin{tabular}{llllll}
der erste&Wert&$-0''{,}31$&des Originals&in&$-0''{,}30$,\\
der letzte&»&$-0{,}23$&»\quad »&»&$-0{,}24$;
\end{tabular}
\end{center}
\begin{quote}
Außerdem wurde die Summe der Produkte aus den Quadraten der Fehler und den Gewichten,
für die im Original zweimal $9{,}6184$ angegeben ist, in $9{,}6154$ geändert.
\end{quote}
Die folgende Angabe blieb unverändert.
\par\noindent\begin{tabular}{@{}p{.065\linewidth}p{.91\linewidth}@{}}
S.\ 31&Bei Stern 9, Altona, das Gewicht des Kollimationsfehlers von $4{,}00$. Nach der Anzahl der
Beobachtungen auf S.\ 15 muss es $5{,}33$ betragen. Der Wert $4{,}00$ wurde beibehalten, weil mit ihm
das Endergebnis auf S.\ 32 abgeleitet wurde.
\end{tabular}

Ferner ist zu Art.\ 7, S.\ 35, Folgendes zu bemerken. Die Summe der Produkte aus den Quadraten
der in Art.\ 6 aufgeführten Unterschiede und der entsprechenden Anzahl der Beobachtungen ist dort
mit $292{,}8249$ angegeben. Da diese Summe den aus ihr abgeleiteten mittleren
Fehler einer Beobachtung von $1''{,}5308$ nicht genau ergab, wurden die Werte nachgerechnet.
Die Nachrechnung ergab anstelle des ersten Werts $291{,}8422$ und damit als mittleren Fehler
einer Beobachtung $\pm1''{,}5280$ sowie als mittleren Fehler des Breitenunterschieds
$\pm0''{,}1036$ anstelle der $\pm0''{,}1038$ des Originals.

Schließlich wurde im IV.\ Kapitel in der Tabelle auf S.\ 53 bei Stern 31 der im Original
angegebene Wert der Zenitdistanz von $+4^\circ48'58''{,}28$ in $+4^\circ57'58''{,}28$ geändert.
Der letztere Wert ergibt sich rückwärts aus der nebenstehenden Breite und der auf S.\ 9
aufgeführten Deklination des Sterns.

Die von \textsc{Gauss} in der Anzeige der Bestimmung des Breitenunterschieds etc., S.\ 61,
erwähnte Abhandlung zur lappländischen Gradmessung ist wahrscheinlich die von
O.\ A.\ \textsc{Rosenberger}, Über die, auf Veranstaltung der französischen Academie, während
der Jahre 1736 und 1737 in Schweden vorgenommene Gradmessung. (Astr.\ Nachr.\ Sechster Band,
1828. S.\ 1--32).
\par\hfill\textsc{Krüger, Börsch.}\par
}
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{45mm}
\begin{center}
{\Huge ERDELLIPSOID}\par\vspace{10mm}
{\large UND}\par\vspace{10mm}
{\Huge GEODÄTISCHE LINIE.}
\end{center}
\clearpage
\null
\clearpage
\begin{center}
{\Large\textls[180]{NACHLASS.}}\par\vspace{12mm}
[1.]\par
Das [Erd]ellipsoid.
\end{center}
Es sei $a$ die große, $b$ die kleine Halbachse. Für einen Ort sei $\varphi$ die astronomische
Polhöhe, $\varphi'$ die sogenannte verbesserte Polhöhe [und $\psi$ die reduzierte Polhöhe].
Der Abstand vom Mittelpunkt sei $r$, von der Erdachse $x$, vom Äquator $y$.

Da nach der Gleichung der Ellipse $\dfrac{xx}{aa}+\dfrac{yy}{bb}=1$ gilt, kann man
\[
x=r\cos\varphi'=a\cos\psi,\qquad y=r\sin\varphi'=b\sin\psi
\]
setzen. Bezeichnet man mit $s$ den elliptischen Bogen zwischen dem Ort und dem Äquator, so gilt
\[
-\sin\varphi\cdot\mathrm ds=\mathrm dx,\qquad\cos\varphi\cdot\mathrm ds=\mathrm dy,
\]
also
\[
\sin\varphi\cdot\mathrm ds=a\sin\psi\cdot\mathrm d\psi,\qquad\cos\varphi\cdot\mathrm ds=b\cos\psi\cdot\mathrm d\psi.
\]
Hieraus folgt
\[
\operatorname{tang}\psi=\frac ba\operatorname{tang}\varphi,\qquad\operatorname{tang}\varphi'=\frac{bb}{aa}\operatorname{tang}\varphi.
\]
Ferner
\[
\begin{aligned}
\cos\psi&=\frac{a\cos\varphi}{\sqrt{(aa\cos\varphi^2+bb\sin\varphi^2)}}=\sqrt{\frac{\cos\varphi\cos\varphi'}{\cos(\varphi-\varphi')}},\quad&\cos\varphi'&=\frac{aa\cos\varphi}{\sqrt{(a^4\cos\varphi^2+b^4\sin\varphi^2)}}\\
\sin\psi&=\frac{b\sin\varphi}{\sqrt{(aa\cos\varphi^2+bb\sin\varphi^2)}}=\sqrt{\frac{\sin\varphi\sin\varphi'}{\cos(\varphi-\varphi')}},&\sin\varphi'&=\frac{bb\sin\varphi}{\sqrt{(a^4\cos\varphi^2+b^4\sin\varphi^2)}}
\end{aligned}
\]
\[
r=\sqrt{\frac{a^4\cos\varphi^2+b^4\sin\varphi^2}{aa\cos\varphi^2+bb\sin\varphi^2}}=a\sqrt{\frac{\cos\varphi}{\cos\varphi'\cos(\varphi-\varphi')}}=b\sqrt{\frac{\sin\varphi}{\sin\varphi'\cos(\varphi-\varphi')}}
\]
\noindent\hfill $9^*$\par

\clearpage
\noindent 68\hfill NACHLASS.\hfill\mbox{}\par
\[
\frac{a\,\mathrm d\psi}{\cos\psi^2}=\frac{b\,\mathrm d\varphi}{\cos\varphi^2},\quad\text{also}\quad\frac{\mathrm ds}{\mathrm d\varphi}=\frac{bb\cos\psi^3}{a\cos\varphi^3}=\frac{aa\sin\psi^3}{b\sin\varphi^3}=\frac{aabb}{(aa\cos\varphi^2+bb\sin\varphi^2)^{\frac32}}
\]
\[
ee=1-\frac{bb}{aa}.
\]
Ist ein Quadrant des Erdmeridians $=Q$, so ist ein Quadrant des Äquators [vgl.\ Band IV, S.\ 330]
\[
\begin{aligned}
&=Q\cdot(1+\tfrac14ee+\tfrac7{64}e^4+\tfrac{15}{256}e^6+\tfrac{579}{16384}e^8+\tfrac{1515}{65536}e^{10}+\ldots)\\
&=Q:(1-\tfrac14ee-\tfrac3{64}e^4-\tfrac5{256}e^6-\tfrac{175}{16384}e^8-\tfrac{441}{65536}e^{10}-\ldots).
\end{aligned}
\]
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
Für die Abplattung $\tfrac1{310}$ ist $e=\dfrac{\sqrt{619}}{310}$, $\log e=8{,}9044836$
\[
\begin{array}{l@{\quad}l@{\quad}l}
ee\ldots\ 7{,}808\,9672&e^4\ldots\,\ldotp\ 5{,}617\,9344&e^6\ldots\,\ldotp\,\ldotp\ 3{,}426\,9016\\[4pt]
\tfrac14\ldots\,\ldotp\ 9{,}397\,9400&\tfrac7{64}\ldots\ 9{,}038\,9180&\tfrac{15}{256}\ldots\ 8{,}767\,8513
\end{array}
\]
Quadr.\ des Äqu.\ [wenn $Q=10\,000\,000$ Meter angesetzt wird:]
\[
\begin{array}{r@{\quad}c@{\quad}r}
10\,016\,103^{\mathrm m}{,}015&&\\
45{,}379&&\\
0{,}157&&\\\cline{1-1}
10\,016\,148^{\mathrm m}{,}551&\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&7{,}000\,7008\\
&\left[\dfrac\pi2\right]\ldots&0{,}196\,1199\\\cline{3-3}
&\log a=&6{,}804\,5809.
\end{array}
\]
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\[
\text{Abplattung}=\omega,\qquad b=a(1-\omega),\qquad ee=(2-\omega)\omega.
\]
\[
e=\sin E,\qquad\frac{1-\sqrt{(1-ee)}}{1+\sqrt{(1-ee)}}=\operatorname{tang}\tfrac12E^2.
\]
Für $\omega=\dfrac1{302{,}68}$ [ist]
\[
E=4^\circ39'31''{,}355,\qquad\operatorname{tang}\tfrac12E\ldots\ 8{,}609\,3534
\]
\[
\begin{array}{l@{\quad}l@{\quad}l}
ee\ldots\ 7{,}819\,3287&e^4\ldots\,\ldotp\ 5{,}638\,6574&e^6\ldots\,\ldotp\ 3{,}457\,9861\\[4pt]
\tfrac14\ldots\ 9{,}397\,9400&\tfrac7{64}\ldots\ 9{,}038\,9180&\tfrac{15}{256}\ldotp\,\ldotp\ 8{,}767\,8513
\end{array}
\]
[Für $Q=10000000$ Meter ist mithin der Quadrant des Äquators:]

\clearpage
\noindent\mbox{}\hfill DAS ERDELLIPSOID.\hfill 69\par
\[
\begin{array}{r@{\quad}c@{\quad}r}
10\,016\,491^{\mathrm m}{,}8250&&\\
47{,}5954&&\\
0{,}1682&&\\\cline{1-1}
10\,016\,539^{\mathrm m}{,}5886&\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&7{,}000\,7177\,118\\
&\left[\dfrac\pi2\right]\ldots&0{,}196\,1198\,770\\\cline{3-3}
\multicolumn{2}{r}{\log a\text{ (in Metern)}=}&6{,}804\,5978\,348
\end{array}
\]
[Da der] Meridianquadrant $=5130878{,}3$ Toisen [ist, so ist]
\[
\log a\text{ (in Toisen)}=6{,}514\,7893\,106.
\]
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
Zahlen, das Erdsphäroid betreffend.
\[
\text{Abplattung}=\frac1{302{,}78},\quad ee=\frac{604{,}56}{(302{,}78)^2},\quad\log ee=7{,}81918\,50399{\scriptstyle45}.
\]
[Der Umfang des Meridians ist $=$] Peripherie des Äquators mal
\[
\begin{aligned}
\bigg(1-\tfrac14ee&-\frac{1.3}{4.16}e^4-\frac{1.3.15}{4.16.36}e^6-\frac{1.3.15.35}{4.16.36.64}e^8-\frac{1.3.15.35.63}{4.16.36.64.100}e^{10}\\
&\bigg[-\frac{1.3.15.35.63.99}{4.16.36.64.100.144}e^{12}-\frac{1.3.15.35.63.99.143}{4.16.36.64.100.144.196}e^{14}\bigg]-\ldots\bigg).
\end{aligned}
\]
\[
\begin{array}{rcl}
\tfrac14ee&=&\multicolumn{1}{r}{0{,}00164\,86370\,23537\,4099}\\[3pt]
\tfrac3{64}e^4&=&\multicolumn{1}{r}{20385\,03026\,5312}\\[3pt]
\tfrac5{256}e^6&=&\multicolumn{1}{r}{56\,01252\,6094}\\[3pt]
\tfrac{175}{16384}e^8&=&\multicolumn{1}{r}{20200\,3209}\\[3pt]
\tfrac{441}{65536}e^{10}&=&\multicolumn{1}{r}{83\,9236}\\[3pt]
\tfrac{4851}{1048576}e^{12}&=&\multicolumn{1}{r}{3805}\\[3pt]
\left[\tfrac{693693}{205520896}e^{14}\right]&=&\multicolumn{1}{r}{18}\\\cline{3-3}
&&0{,}00165\,06811\,48101\,1773\\[3pt]
\text{Summe der Reihe}&=&0{,}99834\,93188\,51898\,8227
\end{array}
\]
\[
\begin{array}{rcl}
\text{Logarithm.}&\ldots&9{,}99928\,25259{\scriptstyle92}\\
\dfrac{20\,000\,000}{\pi}&\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&6{,}80388\,01229{\scriptstyle70}\\\cline{3-3}
\text{\raisebox{.5ex}{.}}\quad\log a&=&6{,}80459\,75969{\scriptstyle78}.
\end{array}
\]

\clearpage
\noindent 70\hfill NACHLASS.\hfill\mbox{}\par
\begin{center}[2.]\par
[Gleichung der Vertikalebene des Rotationsellipsoids.]\end{center}
Für die Orte im Schnitt der Oberfläche des Ellipsoids mit einer Ebene, die bei der Länge $0$
und der Polhöhe $\varphi^0$ senkrecht auf der Oberfläche steht und den nördlichen Teil des
dortigen Meridians unter dem Winkel $\zeta^0$ schneidet, lautet die Bedingungsgleichung
\[
\frac{\cos\varphi\cos\lambda\sin\varphi^0}{\sqrt{(1-ee\sin\varphi^2)}}+\frac{\cos\varphi\sin\lambda\operatorname{cotang}\zeta^0}{\sqrt{(1-ee\sin\varphi^2)}}-\frac{(1-ee)\sin\varphi\cos\varphi^0}{\sqrt{(1-ee\sin\varphi^2)}}=\frac{ee\cos\varphi^0\sin\varphi^0}{\sqrt{(1-ee\sin\varphi^{0^2})}}
\]
oder einfacher
\[
\cos\varphi\cos\lambda\sin\varphi^0+\cos\varphi\sin\lambda\operatorname{cotang}\zeta^0-(1-ee)\sin\varphi\cos\varphi^0=ee\cos\varphi^0\sin\varphi^0\sqrt{\frac{1-ee\sin\varphi^2}{1-ee\sin\varphi^{0^2}}}.
\]
\begin{center}[3.]\end{center}
Gleichung des [Rotations]ellipsoids in Bezug auf eine Tangentialebene:
\[
xx(1-ee\sin\varphi^2)+yy(1-ee)+xzee\sin2\varphi+zz(1-ee\cos\varphi^2)-\frac{2bbz}{a\sqrt{(1-ee\sin\varphi^2)}}=0.
\]
[Die $x$-Achse ist Tangente an die Meridianellipse und nach Süden positiv. Die $z$-Achse
fällt mit der Richtung der Normalen zusammen und ist zum Inneren des Ellipsoids hin positiv.]

[Man hat auch:]
\[
\left(\frac{x\sin\varphi-z\cos\varphi}{a}\right)^2+\left(\frac{x\cos\varphi+z\sin\varphi}{b}\right)^2+\frac{yy}{aa}=\frac{2z}{a\sqrt{(1-ee\sin\varphi^2)}}.
\]
[Setzt man]
\[
\begin{aligned}
x&=s\cos\delta\cos\theta\\
y&=s\cos\delta\sin\theta\\
z&=s\sin\delta,
\end{aligned}
\]
[wobei $\delta$ der Depressionswinkel und $\theta$ das Azimut ist, so ergibt sich]
\[
s\left(1+\frac{ee}{1-ee}(\cos\varphi\cos\theta\cos\delta+\sin\varphi\sin\delta)\right)^2\sqrt{(1-ee\sin\varphi^2)}=2a\sin\delta.
\]
[Näherungsweise gilt]
\[
\sin\lambda=\frac{s\cos\delta\sin\theta\sqrt{(1-ee\sin\varphi^2)}}{a\cos\varphi}.
\]
\begin{center}\rule{.18\textwidth}{.4pt}\end{center}

\clearpage
\noindent\mbox{}\hfill DAS ERDELLIPSOID.\hfill 71\par
\vspace{12mm}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
{\small
Die Notiz [1] stammt aus einem Notizbuch. Die zugehörigen Zahlenwerte fanden sich in zwei
anderen Notizbüchern. Die Zahlen zum Ellipsoid sind auf der letzten Seite von \textsc{Gauss}' Exemplar
der »Mathematischen Abhandlungen von Dr.\ H.\ F.\ \textsc{Scherk}. Berlin, 1825« eingetragen.
Der Abplattungswert $\tfrac1{310}$ war der Wert, den General von \textsc{Müffling} den preußischen
Vermessungen zugrunde legte. Wie aus dem Brief an \textsc{Olbers} vom 18.\ April 1822 hervorgeht,
hat \textsc{Gauss} zu Beginn seiner Gradmessungsarbeiten aus Versehen anstelle des Werts von
\textsc{Walbeck} die Abplattung $\dfrac1{302{,}68}$ verwendet. Tatsächlich finden sich mehrere
Tabellen und Rechnungen, die darauf beruhen. \textsc{Gauss} wollte diesen Wert zunächst
beibehalten, entschloss sich später aber (siehe den Brief von \textsc{Gauss} an \textsc{Olbers}
vom 1.\ März 1827), zu \textsc{Walbeck}s Wert $\dfrac1{302{,}78}$ überzugehen. Dieser liegt
also der Berechnung der Messungen von \textsc{Gauss} zugrunde. Die Länge des Meridianquadranten
beträgt nach \textsc{Walbeck} $5130878{,}22$ Toisen (Dissertatio de forma et magnitudine telluris
ex dimensis arcubus meridiani definiendis. Aboae, 1819).

[2] und der erste Teil von [3] stammen aus demselben Notizbuch wie [1]. Der zweite Teil von
[3] fand sich auf einem einzelnen Blatt.
\par\hfill\textsc{Krüger, Börsch.}\par
}
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}

\begingroup
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\def\ixrad{\mathord{\vcenter{\hbox{\Large\(\surd\)}}}}
\def\ixeq#1#2{%
  \par\noindent\hspace{.06\linewidth}%
  \makebox[.10\linewidth][l]{#1}%
  \makebox[.68\linewidth][c]{\(\displaystyle #2\)}\par\smallskip}
\def\ixmathdots#1{\mathinner{\ifcase#1\or.\or.\,.\or.\,.\,.\or.\,.\,.\,.\or.\,.\,.\,.\,.\fi}}
\def\ixpoints#1{\(\ixmathdots{#1}\)}

\par\clearpage

\vspace*{.10\textheight}
\begin{center}{\LARGE N\,A\,C\,H\,L\,A\,S\,S.}\end{center}
\vspace{.05\textheight}
\begin{center}
[1.]\\[.5ex]
Begründung meiner Theorie der geodätischen Linie.
\end{center}

[Es bezeichne]
\begin{quote}
\(\varphi\) Polhöhe, \(\lambda\) Länge, \(\zeta\) [von Norden nach Osten gezähltes] Azimut, \(s\) Länge
[einer geodätischen Linie. Ferner sei \(a\) die große Halbachse und \(e\) die
Exzentrizität der Meridianellipse].
\end{quote}

Aus bekannten Gründen hat man [wenn \(r\) der Radius des Parallelkreises ist]
\[
r\sin\zeta=\text{const.},
\]
\noindent also
\[
\frac{1-ee\sin\varphi^2}{\cos\varphi^2\sin\zeta^2}=\text{const.}
\]
Man setze
\[
\operatorname{cotang}\zeta=t,
\]
\noindent so ist
\[
\frac{(1-ee+ee\cos\varphi^2)(1+tt)}{\cos\varphi^2}
=\text{const.}=
\frac{(1-ee+ee\cos\varphi'{}^2)(1+t't')}{\cos\varphi'{}^2},
\]
\noindent oder nach Subtraktion von \(ee\)
\[
\frac{1-ee+(1-ee\sin\varphi^2)tt}{\cos\varphi^2}
=\frac{1-ee+(1-ee\sin\varphi'{}^2)t't'}{\cos\varphi'{}^2}.
\]
Setzt man also
\[
\ixrad\frac{1-ee\sin\varphi^2}{1-ee}\,.\,\operatorname{cotang}\zeta
=\operatorname{cotang}R,
\]
\noindent so wird
\[
\cos\varphi\sin R=\cos\varphi'\sin R'=\text{const.}
\]

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{GEODÄTISCHE LINIE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 73}\par\medskip

Man schreibe
\[
\ixrad\frac{1-ee\sin\varphi^2}{1-ee}=A,
\]
\noindent so ist
\ixeq{1)}{\operatorname{tang}\zeta=A\operatorname{tang}R}
\ixeq{2)}{\sin H=\cos\varphi\sin R}
\ixeq{3)}{\cos R=\cos\zeta\ixrad\frac{1-ee\cos H^2}{1-ee}}
\ixeq{\(3^{*})\)}{\sin R=\sin\zeta\ixrad\frac{1-ee\cos H^2}{1-ee\sin\varphi^2}}
\noindent\hfill
\begin{tikzpicture}[x=.145mm,y=-.145mm,line width=.44pt]
\draw (0,95) .. controls (47,53) and (102,13) .. (159,0)
  .. controls (171,35) and (172,76) .. (167,110)
  .. controls (104,110) and (54,107) .. (0,95) -- cycle;
\node[font=\scriptsize,inner sep=1pt] at (79,21) {\(Q\)};
\node[font=\scriptsize,inner sep=1pt] at (146,15) {\(R\)};
\node[font=\scriptsize,inner sep=1pt] at (180,48) {\(\varphi\)};
\node[font=\scriptsize,inner sep=1pt] at (58,90) {\(90^\circ-H\)};
\node[font=\scriptsize,inner sep=1pt] at (149,96) {\(90^\circ\)};
\node[font=\scriptsize,inner sep=1pt] at (96,118) {\(P\)};
\end{tikzpicture}\hfill\null\par
\ixeq{4)}{\operatorname{tang}P=\sin\varphi\operatorname{tang}R}
\ixeq{5)}{\operatorname{tang}Q=\frac{\operatorname{tang}\varphi}{\cos R}}
\ixeq{6)}{\operatorname{tang}H=\frac{\sin P}{\operatorname{tang}\varphi}.}
[Nun ist
\[
\begin{aligned}
\mathrm ds\,.\,\cos\zeta
&=\mathrm ds\,.\,\cos R\ixrad\frac{1-ee}{1-ee\cos H^2}
=\frac{a(1-ee)}{(1-ee\sin\varphi^2)^{\frac32}}\mathrm d\varphi\\
\mathrm ds\,.\,\sin\zeta
&=\mathrm ds\,.\,\sin R\ixrad\frac{1-ee\sin\varphi^2}{1-ee\cos H^2}
=\frac{a\cos\varphi}{(1-ee\sin\varphi^2)^{\frac12}}\mathrm d\lambda.
\end{aligned}
\]
\noindent Da aber
\[
\begin{aligned}
\cos R\,.\,\mathrm dQ&=\mathrm d\varphi\\
\sin R\,.\,\mathrm dQ&=\cos\varphi\,.\,\mathrm dP
\end{aligned}
\]
\noindent ist, so wird]
\[
\begin{aligned}
\frac{\mathrm ds}{a\,\mathrm dQ}
&=\frac{\surd(1-ee)\surd(1-ee\cos H^2)}
{(1-ee\sin\varphi^2)^{\frac32}}\\
\frac{\mathrm ds}{a\,\mathrm dQ}
&=\frac{\surd(1-ee\cos H^2)}{1-ee\sin\varphi^2}\frac{\mathrm d\lambda}{\mathrm dP},
\end{aligned}
\]
\noindent [also]
\par\smallskip
\noindent\textbf{IX.}\hfill 10\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 74}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{NACHLASS.}}\makebox[12mm][r]{}\par\medskip

\[
[\mathrm d\lambda=\ixrad\frac{1-ee}{1-ee\sin\varphi^2}\,.\,\mathrm dP
=\ixrad\frac{1-ee}{1-ee\sin\varphi^2}\,.\,\frac{\sin H}{\cos\varphi^2}\mathrm dQ
\]
\noindent oder wegen \(\sin\varphi=\cos H\sin Q\)]
\[
\mathrm ds=\frac{a\surd(1-ee)\surd(1-ee\cos H^2)}
{(1-ee\cos H^2\sin Q^2)^{\frac32}}\mathrm dQ
\]
\[
\left[\mathrm d\lambda=\frac{\surd(1-ee)\,.\,\sin H}
{(1-\cos H^2\sin Q^2)\surd(1-ee\cos H^2\sin Q^2)}\mathrm dQ\right].
\]

\bigskip
\begin{center}
[2.]\\[.5ex]
Kürzeste Linie auf dem Sphäroid.
\end{center}

\(\zeta\) Azimut, von Norden nach Osten gezählt.

Es sei
\[
\frac{\cos\varphi\sin\zeta}{\surd(1-ee\sin\varphi^2)}=\cos I,
\]
\noindent was konstant ist,
\[
\frac{\operatorname{tang}I}{\surd(1-ee)}=\operatorname{tang}i
\]
\noindent [\(i\) hat hier dieselbe Bedeutung wie vorher \(90^\circ-H\)]
\[
\frac{\operatorname{tang}\varphi}{\operatorname{tang}i}=\sin P,\qquad
\left[\frac{\sin\varphi}{\sin i}=\sin Q\right],
\]
\noindent so ist:
\[
\begin{aligned}
\cos P\sin I&=\cos\zeta\\
\cos P\sin i&=\cos R\\
\cos R&=\frac{\cos\zeta\surd(1-ee\sin i^2)}{\surd(1-ee)}\\
\sin R&=\frac{\sin\zeta\surd(1-ee\sin i^2)}{\surd(1-ee\sin\varphi^2)}\\
\operatorname{tang}R&=\frac{\operatorname{tang}\zeta\surd(1-ee)}{\surd(1-ee\sin\varphi^2)},
\end{aligned}
\]
\[
\begin{aligned}
\mathrm d\lambda&=\mathrm dP\ixrad\frac{1-ee}{1-ee\sin\varphi^2}\\
\mathrm ds&=a\,\mathrm dQ\frac{1-ee}{(1-ee\cos I^2)^{\frac12}(1-ee\sin\varphi^2)^{\frac32}}\\
&=a\,\mathrm dQ\frac{\surd(1-ee)\surd(1-ee\sin i^2)}
{(1-ee\sin\varphi^2)^{\frac32}}.
\end{aligned}
\]

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{GEODÄTISCHE LINIE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 75}\par\medskip

\noindent [Da]
\[
\mathrm d\zeta=\mathrm ds\frac{\sin\zeta(1-ee\sin\varphi^2)^{\frac12}\operatorname{tang}\varphi}{a}
[=\mathrm d\lambda\,.\,\sin\varphi]
\]
\noindent [ist, so wird auch]
\[
\mathrm d\zeta=\mathrm dP\,.\,\sin\varphi\ixrad\frac{1-ee}{1-ee\sin\varphi^2}
\]
\noindent [oder wegen \(\mathrm dP\,.\,\sin\varphi=\mathrm dR\)]
\[
\mathrm d\zeta=\mathrm dR\ixrad\frac{1-ee}{1-ee\sin\varphi^2}.
\]
Man setze
\[
\ixrad\frac{1-ee\sin\varphi^2}{1-ee}=A
\]
\[
\frac{a\cos R}{\cos\zeta\surd(1-ee)}
=\frac a{\surd(1-ee)\surd(1-ee\cos I^2)}=\text{const.}=B,
\]
\noindent [so ist:]
\[
\begin{aligned}
\frac{\operatorname{tang}\zeta}{A}&=\operatorname{tang}R\\
\mathrm dQ&=\frac{A^3}{B}\mathrm ds\\
\mathrm d\lambda&=\frac{\mathrm dP}A\\
\mathrm d\zeta&=\frac{\mathrm dR}A.
\end{aligned}
\]

Zur indirekten Bestimmung von \(\varphi'-\varphi\), \(R'-R\) und \(\Delta P\) sind die folgenden
Formeln sehr bequem. Der Kürze halber wird
\[
\varphi^{*}=\tfrac12(\varphi+\varphi'),\qquad R^{*}=\tfrac12(R+R')
\]
\noindent geschrieben.

\noindent\hfill
\begin{tikzpicture}[x=.129mm,y=-.129mm,line width=.45pt]
\draw (16,225) .. controls (1,166) and (15,59) .. (72,22)
  .. controls (95,5) and (115,0) .. (134,1)
  .. controls (96,31) and (85,98) .. (97,148);
\draw (0,226) .. controls (31,189) and (74,143) .. (119,115);
\node[font=\scriptsize,inner sep=1pt] at (80,38) {\(\Delta P\)};
\node[font=\scriptsize,inner sep=1pt,anchor=west] at (112,53) {\(90^\circ-\varphi'\)};
\node[font=\scriptsize,inner sep=1pt,anchor=east] at (15,93) {\(90^\circ-\varphi\)};
\node[font=\scriptsize,inner sep=1pt] at (111,103) {\(R'\)};
\node[font=\scriptsize,inner sep=1pt] at (23,180) {\(R\)};
\node[font=\scriptsize,inner sep=1pt] at (67,184) {\(\Delta Q\)};
\end{tikzpicture}\hfill\null\par
\[
\begin{aligned}
\varphi'-\varphi&=\alpha\,.\,\Delta Q\cos R^{*}\\
R'-R&=\beta\,.\,\Delta Q\sin R^{*}\operatorname{tang}\varphi^{*}\\
\Delta P&=\gamma\,.\,\frac{\Delta Q\sin R^{*}}{\cos\varphi^{*}}
\end{aligned}
\]
\noindent\hfill \(10^{*}\)\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 76}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{NACHLASS.}}\makebox[12mm][r]{}\par\medskip

\[
\begin{array}{@{}l@{\qquad}l@{}}
\begin{aligned}[t]
\log\alpha&=\frac{\mathrm{III}+2\mathrm{IV}}3\\[.4ex]
\log\beta&=\frac{\mathrm{III}+2\mathrm I}3\\[.4ex]
\log\gamma&=\frac{\mathrm{IV}-\mathrm I}3=\frac{\mathrm{III}-\mathrm{II}}3
\end{aligned}
&
\begin{array}[t]{@{}r@{\;}l@{}}
\mathrm{I}&=\log\sec\tfrac12\Delta Q\\
\mathrm{II}&=\log\sec\tfrac12(\varphi'-\varphi)\\
\mathrm{III}&=\log\sec\tfrac12(R'-R)\\
\mathrm{IV}&=\log\sec\tfrac12\Delta P\\
\multicolumn{2}{@{}l@{}}{\text{und zur Kontrolle: }\mathrm I+\mathrm{III}=\mathrm{II}+\mathrm{IV}.}
\end{array}
\end{array}
\]

\begin{center}Beispiel.\end{center}
[Gegeben sind \(\varphi\), \(\Delta s\) und \(\zeta\). Die Azimute sind in diesem Beispiel
von Süden nach Osten gezählt. Die Rechnung bezieht sich auf ein Ellipsoid, dessen
Abplattung \(\frac1{302{,}68}\) ist.]

\[
\begin{array}{@{}l@{\quad}r@{\;}l@{\quad}r@{\;}l@{\quad}r@{\;}l@{}}
\text{Kirchhesepe}&\varphi=&52^\circ\,37'\,32''{,}228&
\zeta=&284^\circ\,54'\,46''{,}185&R=&284^\circ\,55'\,48''{,}901\\
\text{Queckenberg}&\varphi'=&52\quad32\quad23{,}593&
\zeta'=&285\quad19\quad35{,}649&R'=&285\quad20\quad40{,}189\\
\cline{2-3}\cline{6-7}
&\varphi^*=&52\quad34\quad57{,}910&&&R^*=&285\qquad8\quad14{,}545
\end{array}
\]

{\small
\[
\GaussNewcommand{\arraystretch}{1.16}
\begin{array}{@{}l@{\;}r@{\qquad}l@{\;}r@{\qquad}l@{\;}r@{}}
A\ \ldotp\,\ldotp\,\ldotp&0{,}000\,5306.81&
{[}\log a=&6{,}804\,5978&
\Delta Q\ \ldotp\,\ldotp\,\ldotp\,\ldotp&3{,}072\,5772\\
A'\ \ldotp\,\ldotp\,\ldotp&0{,}000\,5327.56&
\log\rho=&4{,}685\,5749]&
\cos R^*\ \ldotp\,\ldotp&9{,}416\,8638\\
\cline{6-6}
\operatorname{tang}\zeta\ \ldotp\,\ldotp&0{,}574\,5975_n&
\cos\zeta\ \ldotp\,\ldotp\,\ldotp&9{,}410\,5228&&2{,}489\,4410\\
1:A\ \ldotp\,\ldotp\,\ldotp&-5307&
\cos R\ \ldotp\,\ldotp\,\ldotp&9{,}411\,0183&
\alpha\ \ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&+40\\
\cline{2-2}\cline{4-4}
\operatorname{tang}R\ \ldotp\,\ldotp&0{,}574\,0668_n&&-4955&
\multicolumn{2}{r}{-(\varphi'-\varphi)=308''{,}635}\\
\cline{5-6}\noalign{\vskip .45pt}\cline{5-6}
&&\dfrac{\surd(1-ee)}{a\rho}\ \ldotp\,\ldotp&8{,}508\,3901&
\Delta Q\ \ldotp\,\ldotp\,\ldotp\,\ldotp&3{,}072\,5772\\
\cline{4-4}
\mathrm I=&0{,}000\,0018&
1:B\ \ldotp\,\ldotp\,\ldotp\,\ldotp&8{,}507\,8946&
\sin R^*\ \ldotp\,\ldotp&9{,}984\,6634_n\\
\cline{6-6}
\mathrm{II}=&1&
{A^{*}}^3\ \ldotp\,\ldotp\,\ldotp\,\ldotp&+15952&&3{,}057\,2406_n\\
\cline{4-4}
\mathrm{III}=&29&&8{,}509\,4898&
\operatorname{tang}\varphi^*\ \ldotp\,\ldotp&0{,}116\,3188\\
\mathrm{IV}=&45&
\Delta s\ \ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&4{,}563\,0874&
\cos\varphi^*\ \ldotp\,\ldotp&9{,}783\,6284\\
\cline{4-4}\cline{6-6}
&&\Delta Q\ \ldotp\,\ldotp\,\ldotp\,\ldotp&3{,}072\,5772&&3{,}173\,5594_n\\
&&&&\beta\ \ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&+22\\[1ex]
&&&&\multicolumn{2}{r}{R'-R=1491''{,}288}\\
\cline{5-6}\noalign{\vskip .45pt}\cline{5-6}
&&R'-R\ \ldotp\,\ldotp&3{,}173\,5616&&3{,}273\,6122\\
&&\Delta P\ \ldotp\,\ldotp\,\ldotp\,\ldotp&3{,}273\,6131&
\gamma\ \ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&+9\\
&&1:A^*\ \ldotp\,\ldotp\,\ldotp&-5317&
\multicolumn{2}{r}{\Delta P=1877''{,}643}\\
\cline{4-4}\cline{5-6}\noalign{\vskip .45pt}\cline{5-6}
&&\multicolumn{2}{r}{\zeta'-\zeta=1489''{,}464}&&\\
\cline{3-4}\noalign{\vskip .45pt}\cline{3-4}
&&\lambda=&1875''{,}346&&\\
&&=&31'\,15''{,}346&&\\
\cline{3-4}\noalign{\vskip .45pt}\cline{3-4}
\end{array}
\]
\par
}

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{GEODÄTISCHE LINIE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 77}\par\medskip

Alle diese Vorschriften lassen sich durch viel einfachere ersetzen,
wenn man die wahren Azimute beibehält und veränderte Polhöhen \(\psi\) einführt,
sodass \(\operatorname{tang}\psi=\surd(1-ee)\,.\,\operatorname{tang}\varphi\) gilt.

\begin{center}
Hilfstafel für \(\mathrm C\,.\log\surd(1-ee\sin\varphi^2)\);
\(\mathrm C\,.\log\surd(1-ee)=14372.073\)\\
{[in Einheiten der 7. Dezimalstelle].}
\end{center}

\noindent\hfill
{\small\setlength{\tabcolsep}{4.5pt}\GaussNewcommand{\arraystretch}{1.12}%
\begin{tabular}{@{}rr|r||rr|r||rr|r||rr|r@{}}
\hline
\(48^\circ\)&\(0'\)&7925.420&\(50^\circ\)&\(0'\)&8422.342&\(52^\circ\)&\(0'\)&8913.294&\(54^\circ\)&\(0'\)&9395.884\\
&4&42.053&&4&&&4&29.528&&4&\\
&8&58.683&&8&55.284&&8&45.753&&8&9427.701\\
&12&75.309&&12&71.745&&12&61.969&&12&\\
&16&7991.932&&16&8488.200&&16&78.175&&16&59.469\\
\hline
&20&8008.550&&20&8504.648&&20&8994.371&&20&\\
&24&25.163&&24&21.088&&24&9010.558&&24&9491.188\\
&28&41.772&&28&37.521&&28&26.735&&28&\\
&32&58.376&&32&53.947&&32&42.902&&32&9522.856\\
&36&74.976&&36&70.366&&36&59.059&&36&\\
\hline
&40&8091.571&&40&8586.777&&40&75.205&&40&54.474\\
&44&8108.162&&44&8603.180&&44&9091.341&&44&\\
&48&24.748&&48&19.576&&48&9107.467&&48&9586.042\\
&52&41.329&&52&35.964&&52&23.583&&52&9601.806\\
&56&57.904&&56&52.344&&56&39.688&&56&17.557\\
\hline
49&0&74.475&51&0&68.716&53&0&55.783&55&0&33.296\\
&4&8191.040&&4&8685.080&&4&71.868&&4&49.022\\
&8&8207.599&&8&8701.436&&8&9187.941&&8&64.734\\
&12&24.154&&12&17.784&&12&9204.004&&12&80.433\\
&16&40.703&&16&34.124&&16&20.056&&16&9696.119\\
\hline
&20&57.246&&20&50.455&&20&36.097&&20&9711.791\\
&24&73.783&&24&66.778&&24&52.127&&24&27.450\\
&28&8290.315&&28&83.092&&28&68.146&&28&9743.095\\
&32&8306.840&&32&8799.398&&32&9284.154&&&\\
&36&23.360&&36&8815.695&&36&9300.150&&&\\
\hline
&40&39.876&&40&31.984&&40&16.135&&&\\
&44&56.385&&44&48.264&&44&32.108&&&\\
&48&&&48&64.535&&48&&&&\\
&52&8389.374&&52&80.797&&52&64.019&&&\\
&56&&&56&8897.050&&56&&&&\\
\hline
50&0&8422.342&52&0&8913.294&54&0&9395.884&&&
\end{tabular}}\hfill\null\par

\begin{center}
[Dieser Tafel liegt die Abplattung \(\frac1{302{,}68}\) zugrunde.]
\end{center}

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 78}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{NACHLASS.}}\makebox[12mm][r]{}\par\medskip

\begin{center}
[3.]\\[.5ex]
Geodätische Linie.
\end{center}
\begin{quote}
\noindent \(\varphi\) \ixpoints{4} Breite\\
{[}\(\psi\) \ixpoints{4} reduzierte Breite]\\
\(\lambda\) \ixpoints{4} Länge\\
\(\left.
\begin{array}{@{}l@{}}
\zeta\ \text{\ixpoints{4} [von Süden nach Osten gezähltes] Azimut}\\
s\ \text{\ixpoints{4} Länge}
\end{array}
\right\}\ \text{[der geodätischen Linie]}\)\\
{[}\(a\) \ixpoints{4} große Halbachse\\
\(e\) \ixpoints{4} Exzentrizität].
\end{quote}
\[
\begin{aligned}
\surd(1-ee)\,.\,\operatorname{tang}\varphi&=\operatorname{tang}\psi\\
\frac{\cos\varphi}{\surd(1-ee\sin\varphi^2)}&=\cos\psi\\
\sin\varphi\ixrad\frac{1-ee}{1-ee\sin\varphi^2}&=\sin\psi\\
(1-ee\sin\varphi^2)(1-ee\cos\psi^2)&=1-ee\\
\frac{\mathrm d\varphi}{\sin\varphi\cos\varphi}
&=\frac{\mathrm d\psi}{\sin\psi\cos\psi}\\
\frac{\surd(1-ee)}{1-ee\sin\varphi^2}\mathrm d\varphi&=\mathrm d\psi.
\end{aligned}
\]
\noindent [Es ist]
\[
\begin{aligned}
\frac{\cos\varphi\sin\zeta}{\surd(1-ee\sin\varphi^2)}&=\cos I=\text{const.}\\
\mathrm d\lambda
\left[=\mathrm ds\,.\,\sin\zeta\frac{\surd(1-ee\sin\varphi^2)}{a\cos\varphi}\right]
&=\frac{\mathrm ds\,.\,\sin\zeta}{a\cos\psi}\\
-\mathrm d\varphi
&=\mathrm ds\,.\,\cos\zeta\frac{(1-ee\sin\varphi^2)^{\frac32}}{a(1-ee)}\\
-\mathrm d\psi&=\frac{\mathrm ds\,.\,\cos\zeta}{a\surd(1-ee\cos\psi^2)}.
\end{aligned}
\]
Es sei
\[
\mathrm d\sigma=\frac{\mathrm ds}{a\surd(1-ee\cos\psi^2)},\qquad
\mathrm dl=\frac{\mathrm d\lambda}{\surd(1-ee\cos\psi^2)},
\]
\noindent so wird
\[
\mathrm dl=\frac{\mathrm d\sigma\,.\,\sin\zeta}{\cos\psi},\qquad
-\mathrm d\psi=\mathrm d\sigma\,.\,\cos\zeta.
\]
\noindent [Da]
\ixeq{1)}{\cos\psi\sin\zeta=\cos I,}
\noindent [so ist]
\par

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{GEODÄTISCHE LINIE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 79}\par\medskip

\[
\begin{aligned}
\mathrm d\sigma
&=-\frac{\mathrm d\psi\,.\,\cos\psi}{\surd(\cos\psi^2-\cos I^2)}
=-\frac{\mathrm d\sin\psi}{\surd(\sin I^2-\sin\psi^2)}\\
\sigma&=\operatorname{arc\,cos}\frac{\sin\psi}{\sin I}+\text{const.}
\end{aligned}
\]
\noindent Setzt man die Konstante \(=0\), so erhält man
\ixeq{2)}{\sin\psi=\cos\sigma\sin I}
\noindent [und daher]
\ixeq{3)}{\operatorname{cotang}I=\operatorname{tang}\zeta\sin\sigma.}
\noindent [Weiter ist]
\[
\begin{aligned}
\mathrm dl&=-\frac{\mathrm d\psi}{\cos\psi}\operatorname{tang}\zeta
=-\frac{\mathrm d\psi\,.\,\cos I}{\cos\psi\surd(\cos\psi^2-\cos I^2)}\\
&=-\frac{\operatorname{cotang}I\,.\,\mathrm d\operatorname{tang}\psi}
{\surd(1-\operatorname{cotang}I^2\operatorname{tang}\psi^2)}.\\
l&=\operatorname{arc\,cos}(\operatorname{cotang}I\operatorname{tang}\psi)+\text{const.}
\end{aligned}
\]
\noindent Setzt man also die Konstante \(=0\), so erhält man
\ixeq{4)}{\operatorname{tang}\psi=\operatorname{tang}I\cos l,}
\noindent [folglich]
\ixeq{5)}{\sin\sigma=\sin l\cos\psi}
\ixeq{6)}{\operatorname{tang}l=\frac{\operatorname{tang}\sigma}{\cos I}.}
\noindent [Mithin wird]
\ixeq{7)}{\mathrm dl=\frac{\cos I}{\cos\psi^2}\mathrm d\sigma
=\frac{\cos l^2}{\cos\sigma^2\cos I}\mathrm d\sigma.}

\noindent Das Integral \(\int\mathrm ds\) erhält man leicht aus 2 und das Integral \(\int\mathrm d\lambda\)
aus 2 und 7, nämlich
\[
\begin{gathered}
{[}\mathrm d\lambda=(1-ee\cos\psi^2)^{\frac12}\mathrm dl
=(1-\tfrac12 ee\cos\psi^2-\tfrac18e^4\cos\psi^4-\ldots)\mathrm dl]\\
\mathrm d\lambda=\mathrm dl-\tfrac12ee\cos I\,.\,\mathrm d\sigma
\{1+\tfrac14 ee(1-\cos\sigma^2\sin I^2)+\text{etc.}\}\\
\left[\frac{\mathrm ds}a=\mathrm d\sigma-\tfrac12ee(1-\cos\sigma^2\sin I^2)\mathrm d\sigma
\{1+\tfrac14 ee(1-\cos\sigma^2\sin I^2)+\text{etc.}\}\right].
\end{gathered}
\]

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 80}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{NACHLASS.}}\makebox[12mm][r]{}\par\medskip

\bigskip
\begin{center}
[Geodätische Übertragung von Breite, Länge und Azimut.]\\[.8ex]
{[4.]}
\end{center}
[Es bezeichne \(\rho\) die Länge des Bogens von einer Sekunde in Einheiten des
Radius, \(M\) den Modul des gewählten Logarithmensystems, ferner \(a\) die
große Halbachse der Meridianellipse des Rotationsellipsoids und \(e\) deren
Exzentrizität. Weiter sei
\[
\begin{alignedat}{2}
\tfrac1{12}M\rho\rho&=\mu &\qquad \frac{\mu}{1-ee}&=E\\
\frac1{a\rho(1-ee)}&=A &\qquad \frac{M}{12aa(1-ee)}&=F\\
\frac1{a\rho}&=B &\qquad \frac{Mee}{12aa(1-ee)}&=G\\
\frac{\mu}{2(1-ee)}&=C &\qquad \tfrac32 ee\mu&=H\\
\frac{\mu(1-ee)}2&=D &\qquad \tfrac52 ee\mu&=I]
\end{alignedat}
\]
\[
\begin{aligned}
\frac1{1-ee\sin\varphi^2}&=QQ\\
\frac A{Q^3}&=A'\\
\frac BQ&=B'\\[.5ex]
C(1-3ee+2ee\sin\varphi^2)&=C'\\
DQ^4(1-8ee\sin\varphi^2)&=D'\\[.5ex]
\frac E{QQ}&=E'\\
\frac F{QQ}&=F'\\
\frac{G\sin\varphi^2}{QQ}&=G'\\[.5ex]
HQ^4(1-(2-4ee)\sin\varphi^2-3ee\sin\varphi^4)&=H'\\
IQ^4\left(1+\frac{2-12ee}{5}\sin\varphi^2+ee\sin\varphi^4\right)&=I'.
\end{aligned}
\]
\noindent [Sind \(\Delta\varphi\), \(\Delta\zeta\), \(\Delta\lambda\) die Breiten-, Azimut- und Längendifferenzen
des Anfangs- und Endpunkts der geodätischen Linie \(s\) sowie \(\varphi\) und \(\zeta\)
die arithmetischen Mittel der Breiten und Azimute an beiden Punkten, so gilt:]
\par

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{GEODÄTISCHE LINIE.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 81}\par\medskip

\[
\begin{alignedat}{2}
\Delta\varphi&=A'\,.\,s\cos\zeta
&\,.\,\text{Zahl}\log&(E'\Delta\lambda^2+C'\Delta\zeta^2-H'\Delta\varphi^2)\\
\Delta\zeta&=B'\,.\,s\sin\zeta\operatorname{tang}\varphi
&\,.\,\text{Zahl}\log&(F'ss+C'\Delta\zeta^2+I'\Delta\varphi^2)\\
\Delta\lambda&=B'\,.\,s\frac{\sin\zeta}{\cos\varphi}
&\,.\,\text{Zahl}\log&(G'ss+C'\Delta\zeta^2-D'\Delta\varphi^2).
\end{alignedat}
\]
\noindent [Die Koeffizienten \(A'\), \(B'\), \(C'\), \(D'\) usw. haben als Argument \(\varphi\).]

\begin{center}
[Beispiel.]\\[.5ex]
{[Übertragung der geografischen Koordinaten von Göttingen, Sternwarte, 1,
zum Hauptdreieckspunkt Hohehagen, 3. Die Azimute sind hier
von Süden nach Westen gezählt. Die Länge ist nach Westen positiv.]}
\end{center}
\[
\begin{array}{@{}r@{\;}l@{\qquad}r@{\;}l@{}}
51^\circ\,31'\,48''{,}1782&=\varphi_1&64^\circ\phantom{0}\,1'\,17''{,}5880&=\zeta_1\\
51\quad28\quad31{,}3844&=\varphi_3&243\quad52\quad52{,}6744&=\zeta_3\\
\hline
51\quad30\qquad9{,}7813&=\varphi&63\quad57\qquad5{,}1312&=\zeta\\
-3\quad16{,}7938&=\Delta\varphi&-8\quad24{,}9136&=\Delta\zeta
\end{array}
\]

{\small
\[
\GaussNewcommand{\arraystretch}{1.1}
\begin{array}{@{}l@{\;}r@{\qquad}l@{\;}r@{\qquad}r@{}}
s\ \ixmathdots{5}&4{,}141\,3507&&&\\
A'\ \ixmathdots{5}&8{,}510\,0643&&&\\
B'\ \ixmathdots{5}&8{,}508\,9486&&&\\
\cline{2-2}
A's\ \ixmathdots{4}&2{,}651\,4150&B's\ \ixmathdots{5}&2{,}650\,2993&\\
\cos\zeta\ \ixmathdots{3}&9{,}642\,5960&\sin\zeta\ \ixmathdots{4}&9{,}953\,4804&\\
\cline{2-2}\cline{4-4}
&2{,}294\,0110&&2{,}603\,7797&\\
&+5&\operatorname{tang}\varphi\ \ixmathdots{3}&0{,}099\,4371&\\
\multicolumn{2}{r}{-\Delta\varphi=196''{,}7938}&
\cos\varphi\ \ixmathdots{4}&9{,}794\,1237&\\
\cline{1-2}\cline{4-4}\noalign{\vskip .45pt}\cline{1-2}
&&&2{,}703\,2168&2{,}809\,6560\\
&&&+3&+1\\
&&\multicolumn{2}{r}{-\Delta\zeta=504''{,}9136}&
\Delta\lambda=645''{,}1431\\
\cline{3-4}\cline{5-5}\noalign{\vskip .45pt}\cline{3-4}\cline{5-5}
\end{array}
\]
\[
\begin{array}{@{}l@{\quad}l@{\quad}l@{\quad}l@{}}
ss\ \ixmathdots{4}\ 8{,}28270&
\Delta\varphi^2\ \ixmathdots{3}\ 4{,}58802&
\Delta\zeta^2\ \ixmathdots{3}\ 5{,}40643&
\Delta\lambda^2\ \ixmathdots{3}\ 5{,}61931\\
\hline
F'\ \ixmathdots{4}\ 1{,}95052&
-D'\ \ixmathdots{3}\ 4{,}61510_n&
C'\ \ixmathdots{4}\ 4{,}62648&
E'\ \ixmathdots{4}\ 4{,}93087\\
G'\ \ixmathdots{4}\ 9{,}55683&
\phantom{-}I'\ \ixmathdots{3}\ 3{,}24304&&\\
&-H'\ \ixmathdots{3}\ 2{,}26361&&
\end{array}
\]
\[
\begin{alignedat}{3}
-H'\Delta\varphi^2&=0.000
&\qquad F'ss&=1.711
&\qquad G'ss&=\phantom{-}0.007\\
C'\Delta\zeta^2&=1.079
&\qquad I'\Delta\varphi^2&=0.007
&\qquad -D'\Delta\varphi^2&=-0.160\\
E'\Delta\lambda^2&=3.550
&\qquad C'\Delta\zeta^2&=1.079
&\qquad C'\Delta\zeta^2&=\phantom{-}1.079
\end{alignedat}
\]
\par
}
\noindent\textbf{IX.}\hfill 11\hspace{.12\textwidth}\par
\par
\endgroup

\begingroup
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\clearpage
\noindent\makebox[12mm][l]{82}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Nachlass.}}\makebox[12mm][r]{}\par\medskip
\begin{center}
\begingroup\fontsize{7.5}{9.0}\selectfont
\setlength{\tabcolsep}{1.8pt}\GaussNewcommand{\arraystretch}{1.03}
\begin{tabular}{r|r|r|r|r|r|r|r|r|r}\hline
\(51^\circ\)&\shortstack{\([\log A'\)\\\(8{,}510\ldotp\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log B'\)\\\(8{,}5089\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log10^7.F'\)\\\(1{,}9505.-10\)}&
\shortstack{\(\log10^7.G'\)\\\(9{,}5\ldotp\ldotp\ldotp\ldotp-20\)}&
\shortstack{\(\log10^7.D'\)\\\(4{,}61\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log10^7.I'\)\\\(3{,}24\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log(-10^7.H')\)\\\(2{,}2\ldotp\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log10^7.C'\)\\\(4{,}626\ldotp\ldotp-10\)}&
\shortstack{\(\log10^7.E'\)\\\(4{,}9308.-10]\)}\\\hline\hline
\(0'\) & \(8{,}510\,1012\) & \(8{,}508\,9610\) & \(1{,}95055\) & \(9{,}55074\) & \(4{,}61525\) & \(3{,}24181\) & \(2{,}22778\) & \(4{,}62643\) & \(4{,}93089\) \\
\(1\) & \(8{,}510\,1000\) & \(05\) &  & \(094\) & \(25\) & \(85\) & \(2{,}22902\) & \(4{,}62643\) &  \\
\(2\) & \(8{,}510\,0988\) & \(8{,}508\,9601\) &  & \(115\) & \(24\) & \(89\) & \(2{,}23025\) & \(4{,}62644\) &  \\
\(3\) & \(76\) & \(8{,}508\,9597\) & \(1{,}95055\) & \(135\) & \(24\) & \(93\) & \(148\) &  &  \\
\(4\) & \(63\) & \(93\) & \(1{,}95054\) & \(155\) & \(23\) & \(3{,}24197\) & \(271\) &  &  \\
\(5\) & \(8{,}510\,0951\) & \(8{,}508\,9589\) &  & \(9{,}55176\) & \(4{,}61523\) & \(3{,}24201\) & \(2{,}23394\) &  &  \\
\hline
\(6\) & \(8{,}510\,0939\) & \(8{,}508\,9585\) &  & \(9{,}55196\) & \(4{,}61522\) & \(3{,}24206\) & \(2{,}23516\) &  &  \\
\(7\) & \(27\) & \(81\) &  & \(216\) & \(22\) & \(10\) & \(637\) & \(4{,}62644\) &  \\
\(8\) & \(14\) & \(77\) &  & \(236\) & \(21\) & \(14\) & \(759\) & \(4{,}62645\) &  \\
\(9\) & \(8{,}510\,0902\) & \(73\) &  & \(257\) & \(21\) & \(18\) & \(2{,}23880\) &  & \(4{,}93089\) \\
\(10\) & \(8{,}510\,0890\) & \(8{,}508\,9569\) &  & \(9{,}55277\) & \(4{,}61520\) & \(3{,}24222\) & \(2{,}24000\) &  & \(4{,}93088\) \\
\hline
\(11\) & \(8{,}510\,0878\) & \(8{,}508\,9565\) &  & \(9{,}55297\) & \(4{,}61520\) & \(3{,}24226\) & \(2{,}24121\) &  &  \\
\(12\) & \(65\) & \(60\) &  & \(318\) & \(19\) & \(30\) & \(241\) &  &  \\
\(13\) & \(53\) & \(56\) &  & \(338\) & \(19\) & \(34\) & \(360\) & \(4{,}62645\) &  \\
\(14\) & \(41\) & \(52\) &  & \(358\) & \(18\) & \(38\) & \(480\) & \(4{,}62646\) &  \\
\(15\) & \(8{,}510\,0829\) & \(8{,}508\,9548\) &  & \(9{,}55378\) & \(4{,}61518\) & \(3{,}24242\) & \(2{,}24599\) &  &  \\
\hline
\(16\) & \(8{,}510\,0816\) & \(8{,}508\,9544\) & \(1{,}95054\) & \(9{,}55398\) & \(4{,}61517\) & \(3{,}24246\) & \(2{,}24717\) &  &  \\
\(17\) & \(8{,}510\,0804\) & \(40\) & \(1{,}95053\) & \(419\) & \(17\) & \(50\) & \(836\) &  &  \\
\(18\) & \(8{,}510\,0792\) & \(36\) &  & \(439\) & \(16\) & \(55\) & \(2{,}24953\) &  &  \\
\(19\) & \(80\) & \(32\) &  & \(459\) & \(16\) & \(59\) & \(2{,}25071\) & \(4{,}62646\) &  \\
\(20\) & \(8{,}510\,0767\) & \(8{,}508\,9528\) &  & \(9{,}55479\) & \(4{,}61515\) & \(3{,}24263\) & \(2{,}25188\) & \(4{,}62647\) &  \\
\hline
\(21\) & \(8{,}510\,0755\) & \(8{,}508\,9524\) &  & \(9{,}55499\) & \(4{,}61515\) & \(3{,}24267\) & \(2{,}25305\) &  &  \\
\(22\) & \(43\) & \(20\) &  & \(519\) & \(14\) & \(71\) & \(422\) &  & \(4{,}93088\) \\
\(23\) & \(31\) & \(16\) &  & \(539\) & \(14\) & \(75\) & \(538\) &  & \(4{,}93087\) \\
\(24\) & \(18\) & \(11\) &  & \(559\) & \(13\) & \(79\) & \(654\) &  &  \\
\(25\) & \(8{,}510\,0706\) & \(8{,}508\,9507\) &  & \(9{,}55580\) & \(4{,}61513\) & \(3{,}24283\) & \(2{,}25770\) & \(4{,}62647\) &  \\
\hline
\(26\) & \(8{,}510\,0694\) & \(8{,}508\,9503\) &  & \(9{,}55600\) & \(4{,}61512\) & \(3{,}24287\) & \(2{,}25885\) & \(4{,}62648\) &  \\
\(27\) & \(81\) & \(8{,}508\,9499\) &  & \(620\) & \(12\) & \(91\) & \(2{,}26000\) &  &  \\
\(28\) & \(69\) & \(95\) & \(1{,}95053\) & \(640\) & \(11\) & \(95\) & \(115\) &  &  \\
\(29\) & \(57\) & \(91\) & \(1{,}95052\) & \(660\) & \(11\) & \(3{,}24299\) & \(229\) &  &  \\
\(30\) & \(8{,}510\,0645\) & \(8{,}508\,9487\) &  & \(9{,}55680\) & \(4{,}61510\) & \(3{,}24303\) & \(2{,}26343\) &  &  \\
\hline
\(31\) & \(8{,}510\,0633\) & \(8{,}508\,9483\) &  & \(9{,}55700\) & \(4{,}61509\) & \(3{,}24307\) & \(2{,}26457\) & \(4{,}62648\) &  \\
\(32\) & \(21\) & \(79\) &  & \(720\) & \(09\) & \(11\) & \(570\) & \(4{,}62649\) &  \\
\(33\) & \(8{,}510\,0608\) & \(75\) &  & \(740\) & \(08\) & \(16\) & \(684\) &  &  \\
\(34\) & \(8{,}510\,0596\) & \(71\) &  & \(760\) & \(08\) & \(20\) & \(796\) &  & \(4{,}93087\) \\
\(35\) & \(8{,}510\,0584\) & \(8{,}508\,9467\) &  & \(9{,}55780\) & \(4{,}61507\) & \(3{,}24324\) & \(2{,}26909\) &  & \(4{,}93086\) \\
\hline
\(36\) & \(8{,}510\,0572\) & \(8{,}508\,9463\) &  & \(9{,}55800\) & \(4{,}61507\) & \(3{,}24328\) & \(2{,}27021\) &  &  \\
\(37\) & \(59\) & \(59\) &  & \(820\) & \(06\) & \(32\) & \(133\) & \(4{,}62649\) &  \\
\(38\) & \(47\) & \(54\) &  & \(839\) & \(06\) & \(36\) & \(245\) & \(4{,}62650\) &  \\
\(39\) & \(35\) & \(50\) &  & \(859\) & \(05\) & \(40\) & \(356\) &  &  \\
\(40\) & \(8{,}510\,0523\) & \(8{,}508\,9446\) & \(1{,}95052\) & \(9{,}55879\) & \(4{,}61505\) & \(3{,}24344\) & \(2{,}27467\) &  &  \\
\hline
\(41\) & \(8{,}510\,0511\) & \(8{,}508\,9442\) & \(1{,}95051\) & \(9{,}55899\) & \(4{,}61504\) & \(3{,}24348\) & \(2{,}27578\) &  &  \\
\(42\) & \(8{,}510\,0498\) & \(38\) &  & \(919\) & \(04\) & \(52\) & \(688\) &  &  \\
\(43\) & \(86\) & \(34\) &  & \(939\) & \(03\) & \(56\) & \(798\) & \(4{,}62650\) &  \\
\(44\) & \(74\) & \(30\) &  & \(959\) & \(03\) & \(60\) & \(2{,}27908\) & \(4{,}62651\) &  \\
\(45\) & \(8{,}510\,0462\) & \(8{,}508\,9426\) &  & \(9{,}55979\) & \(4{,}61502\) & \(3{,}24364\) & \(2{,}28018\) &  &  \\
\hline
\(46\) & \(8{,}510\,0450\) & \(8{,}508\,9422\) &  & \(9{,}55999\) & \(4{,}61502\) & \(3{,}24368\) & \(2{,}28127\) &  & \(4{,}93086\) \\
\(47\) & \(37\) & \(18\) &  & \(9{,}56018\) & \(01\) & \(72\) & \(236\) &  & \(4{,}93085\) \\
\(48\) & \(25\) & \(14\) &  & \(038\) & \(01\) & \(76\) & \(344\) &  &  \\
\(49\) & \(13\) & \(10\) &  & \(058\) & \(00\) & \(80\) & \(453\) & \(4{,}62651\) &  \\
\(50\) & \(8{,}510\,0401\) & \(8{,}508\,9406\) &  & \(9{,}56078\) & \(4{,}61500\) & \(3{,}24384\) & \(2{,}28561\) & \(4{,}62652\) &  \\
\hline
\(51\) & \(8{,}510\,0389\) & \(8{,}508\,9402\) &  & \(9{,}56098\) & \(4{,}61499\) & \(3{,}24388\) & \(2{,}28669\) &  &  \\
\(52\) & \(76\) & \(8{,}508\,9398\) &  & \(117\) & \(99\) & \(93\) & \(776\) &  &  \\
\(53\) & \(64\) & \(93\) & \(1{,}95051\) & \(137\) & \(98\) & \(3{,}24397\) & \(884\) &  &  \\
\(54\) & \(52\) & \(89\) & \(1{,}95050\) & \(157\) & \(98\) & \(3{,}24401\) & \(2{,}28990\) &  &  \\
\(55\) & \(8{,}510\,0340\) & \(8{,}508\,9385\) &  & \(9{,}56176\) & \(4{,}61497\) & \(3{,}24405\) & \(2{,}29097\) & \(4{,}62652\) &  \\
\hline
\(56\) & \(8{,}510\,0328\) & \(8{,}508\,9381\) &  & \(9{,}56196\) & \(4{,}61497\) & \(3{,}24409\) & \(2{,}29204\) & \(4{,}62653\) &  \\
\(57\) & \(15\) & \(77\) &  & \(216\) & \(96\) & \(13\) & \(310\) &  &  \\
\(58\) & \(8{,}510\,0303\) & \(73\) &  & \(236\) & \(96\) & \(17\) & \(416\) &  &  \\
\(59\) & \(8{,}510\,0291\) & \(69\) &  & \(255\) & \(95\) & \(21\) & \(521\) &  & \(4{,}93085\) \\
\(60\) & \(8{,}510\,0279\) & \(8{,}508\,9365\) & \(1{,}95050\) & \(9{,}56275\) & \(4{,}61495\) & \(3{,}24425\) & \(2{,}29627\) & \(4{,}62653\) & \(4{,}93084\) \\
\end{tabular}
\endgroup
\end{center}
\noindent[Bei der Berechnung dieser Tabelle wurde der Abplattungswert \(\frac1{302{,}78}\) verwendet.]

\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Geodätische Linie.}}\makebox[12mm][r]{83}\par\medskip
\begin{center}[5.]\end{center}
Das Ergebnis der neuen Methode für die kürzeste Linie auf dem Sphäroid
lautet [wenn das Azimut von Süden nach Westen und die Länge nach Osten positiv gezählt werden]:
\begingroup\small
\[
\begin{array}{@{}lcl@{}}
\displaystyle A=\frac{206\,265(1-ee\sin\varphi^2)^{\frac32}}{a(1-ee)}
&\text{[Logarithmus:]}&8{,}512\,7017.130-10-\tfrac32\mathrm{C}.\log(1-ee\sin\varphi^2)\\[2ex]
\displaystyle B=\frac{206\,265(1-ee\sin\varphi^2)^{\frac12}}a
&\text{»}&8{,}509\,8272.984-10-\tfrac12\mathrm{C}.\log(1-ee\sin\varphi^2)\\[2ex]
\displaystyle\alpha=\frac{\mathrm{Mod}.10^7}{24.206\,265^2}
&\text{»}&4{,}628\,7228.053-10\\[2ex]
\displaystyle\beta=\alpha.\frac{1-ee\sin\varphi^2}{1-ee}
&\text{»}&4{,}631\,5972.199-10-\mathrm{C}.\log(1-ee\sin\varphi^2)\\[2ex]
\displaystyle\gamma=\frac\beta{aa}.206\,265^2
&\text{»}&1{,}651\,2518.167-10-\mathrm{C}.\log(1-ee\sin\varphi^2)\\[2ex]
\displaystyle\delta=\frac{\alpha(1-ee)}{(1-ee\sin\varphi^2)^2}
&\text{»}&4{,}625\,8483.907-10+2\mathrm{C}.\log(1-ee\sin\varphi^2).
\end{array}
\]
\endgroup
\noindent[\(\alpha,\beta,\gamma,\delta\) werden in Einheiten der 7. Dezimalstelle angegeben.
\(A\) und \(B\) wurden im vorherigen Artikel mit \(A'\) und \(B'\) bezeichnet.
Bei den Zahlenwerten wurden die Abplattung \(\frac1{302{,}68}\) und der entsprechende Wert
\[
\log(1-ee)=9{,}997\,1255.854
\]
\noindent verwendet.]
\[
\begin{aligned}
\log a&=6{,}804\,5978.348\\
\log206\,264{,}806\ldotp\ldotp&=5{,}314\,4251.332.
\end{aligned}
\]
\[
\begin{array}{rcl@{\qquad}l}
\mathrm I&=&\alpha.\delta\zeta^2&\log(1)=\mathrm I+2\mathrm{II}\\
\mathrm{II}&=&\beta.\delta\lambda^2&\log(2)=\mathrm I+2\mathrm{III}\\
\mathrm{III}&=&\gamma.ss&\log(3)=\mathrm{II}-\mathrm{III}=\mathrm I-\mathrm{IV}\\
\mathrm{IV}&=&\delta.\delta\varphi^2&\text{Näherungsweise }\mathrm I+\mathrm{III}=\mathrm{II}+\mathrm{IV}.
\end{array}
\]
\[
\begin{aligned}
\Delta\varphi&=-(1)A.s\cos\zeta\\
\Delta\zeta&=-(2)B.s\sin\zeta\operatorname{tang}\varphi\\
\Delta\lambda&=-\frac{(3)B.s\sin\zeta}{\cos\varphi}.
\end{aligned}
\]
Bei diesen Rechnungen sind für \(\zeta\) und \(\varphi\) die Mittelwerte der an den
beiden Punkten geltenden Werte zugrunde zu legen. [Die Koeffizienten
\(A,B,\alpha,\beta,\gamma,\delta\) gehören zu diesem mittleren \(\varphi\). Die Größe
\(\varepsilon=\rho.\frac{AB}{2}=\frac{206265(1-ee\sin\varphi^2)^2}{2aa(1-ee)}\)
in der Tabelle auf S.~84 dient zur Berechnung des Exzesses.]
\par\smallskip\noindent\hfill\(11^*\)\hspace{.12\textwidth}\par

\clearpage
\noindent\makebox[12mm][l]{84}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Nachlass.}}\makebox[12mm][r]{}\par\medskip
\begin{center}
\begingroup\fontsize{8}{9.3}\selectfont
\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.03}
\begin{tabular}{r||r|r|r|r|r|r}\hline
\(50^\circ\)&\shortstack{\([\log A\)\\\(8{,}5101\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log B\)\\\(8{,}5089\ldotp\ldotp\ldotp-10\)}&
\shortstack{\(\log\beta\)\\\(4{,}629\ldotp\ldotp-10\)}&
\shortstack{\(\log\gamma\)\\\(1{,}6495.-10\)}&
\shortstack{\(\log\delta\)\\\(4{,}629\ldotp\ldotp-10\)}&
\shortstack{\(\log\varepsilon\)\\\(1{,}403\ldotp\ldotp-10]\)}\\\hline\hline
\(0'\) & \(8{,}510\,1751\) & \(8{,}508\,9856\) & \(4{,}62991\) & \(1{,}64957\) & \(4{,}62922\) & \(1{,}40371\) \\
\(1\) & \(39\) & \(52\) &  &  &  & \(1{,}40370\) \\
\(2\) & \(27\) & \(48\) &  & \(1{,}64957\) &  &  \\
\(3\) & \(14\) & \(43\) &  & \(1{,}64956\) &  &  \\
\(4\) & \(8{,}510\,1702\) & \(39\) &  &  & \(4{,}62922\) &  \\
\(5\) & \(8{,}510\,1690\) & \(8{,}508\,9835\) &  &  & \(4{,}62923\) &  \\
\hline
\(6\) & \(77\) & \(8{,}508\,9831\) &  &  &  & \(1{,}40370\) \\
\(7\) & \(65\) & \(27\) &  &  &  & \(1{,}40369\) \\
\(8\) & \(53\) & \(23\) & \(4{,}62991\) &  &  &  \\
\(9\) & \(40\) & \(19\) & \(4{,}62990\) &  &  &  \\
\(10\) & \(28\) & \(8{,}508\,9815\) &  &  & \(4{,}62923\) &  \\
\hline
\(11\) & \(15\) & \(8{,}508\,9811\) &  &  & \(4{,}62924\) &  \\
\(12\) & \(8{,}510\,1603\) & \(06\) &  &  &  & \(1{,}40369\) \\
\(13\) & \(8{,}510\,1591\) & \(8{,}508\,9802\) &  &  &  & \(1{,}40368\) \\
\(14\) & \(78\) & \(8{,}508\,9798\) &  &  &  &  \\
\(15\) & \(66\) & \(8{,}508\,9794\) &  & \(1{,}64956\) &  &  \\
\hline
\(16\) & \(54\) & \(8{,}508\,9790\) &  & \(1{,}64955\) & \(4{,}62924\) &  \\
\(17\) & \(41\) & \(86\) &  &  & \(4{,}62925\) &  \\
\(18\) & \(29\) & \(82\) &  & \raisebox{.6ex}{.} &  & \(1{,}40368\) \\
\(19\) & \(17\) & \(78\) &  &  &  & \(1{,}40367\) \\
\(20\) & \(8{,}510\,1504\) & \(8{,}508\,9774\) &  &  &  &  \\
\hline
\(21\) & \(8{,}510\,1492\) & \(8{,}508\,9769\) & \(4{,}62990\) &  &  &  \\
\(22\) & \(80\) & \(65\) & \(4{,}62989\) &  & \(4{,}62925\) &  \\
\(23\) & \(67\) & \(61\) &  &  & \(4{,}62926\) &  \\
\(24\) & \(55\) & \(57\) &  &  &  & \(1{,}40367\) \\
\(25\) & \(43\) & \(8{,}508\,9753\) &  &  &  & \(1{,}40366\) \\
\hline
\(26\) & \(31\) & \(8{,}508\,9749\) &  &  &  &  \\
\(27\) & \(18\) & \(45\) &  & \(1{,}64955\) &  &  \\
\(28\) & \(8{,}510\,1406\) & \(41\) &  & \(1{,}64954\) &  &  \\
\(29\) & \(8{,}510\,1394\) & \(37\) &  &  & \(4{,}62926\) &  \\
\(30\) & \(81\) & \(8{,}508\,9732\) &  &  & \(4{,}62927\) & \(1{,}40366\) \\
\hline
\(31\) & \(69\) & \(8{,}508\,9728\) &  &  &  & \(1{,}40365\) \\
\(32\) & \(57\) & \(24\) &  &  &  &  \\
\(33\) & \(44\) & \(20\) & \(4{,}62989\) &  &  &  \\
\(34\) & \(32\) & \(16\) & \(4{,}62988\) &  &  &  \\
\(35\) & \(20\) & \(8{,}508\,9712\) &  &  & \(4{,}62927\) &  \\
\hline
\(36\) & \(8{,}510\,1307\) & \(8{,}508\,9708\) &  &  & \(4{,}62928\) & \(1{,}40365\) \\
\(37\) & \(8{,}510\,1295\) & \(04\) &  &  &  & \(1{,}40364\) \\
\(38\) & \(83\) & \(8{,}508\,9700\) &  &  &  &  \\
\(39\) & \(70\) & \(8{,}508\,9696\) &  & \(1{,}64954\) &  &  \\
\(40\) & \(58\) & \(8{,}508\,9691\) &  & \(1{,}64953\) &  &  \\
\hline
\(41\) & \(46\) & \(8{,}508\,9687\) &  &  & \(4{,}62928\) &  \\
\(42\) & \(34\) & \(83\) &  &  & \(4{,}62929\) & \(1{,}40364\) \\
\(43\) & \(21\) & \(79\) &  &  &  & \(1{,}40363\) \\
\(44\) & \(8{,}510\,1209\) & \(75\) &  &  &  &  \\
\(45\) & \(8{,}510\,1197\) & \(8{,}508\,9671\) & \(4{,}62988\) &  &  &  \\
\hline
\(46\) & \(84\) & \(8{,}508\,9667\) & \(4{,}62987\) &  &  &  \\
\(47\) & \(72\) & \(63\) &  &  & \(4{,}62929\) &  \\
\(48\) & \(60\) & \(59\) &  &  & \(4{,}62930\) &  \\
\(49\) & \(48\) & \(55\) &  &  &  & \(1{,}40363\) \\
\(50\) & \(35\) & \(8{,}508\,9650\) &  &  &  & \(1{,}40362\) \\
\hline
\(51\) & \(23\) & \(8{,}508\,9646\) &  & \(1{,}64953\) &  &  \\
\(52\) & \(8{,}510\,1111\) & \(42\) &  & \(1{,}64952\) &  &  \\
\(53\) & \(8{,}510\,1098\) & \(38\) &  &  & \(4{,}62930\) &  \\
\(54\) & \(86\) & \(34\) &  &  & \(4{,}62931\) &  \\
\(55\) & \(74\) & \(8{,}508\,9630\) &  &  &  & \(1{,}40362\) \\
\hline
\(56\) & \(62\) & \(8{,}508\,9626\) &  &  &  & \(1{,}40361\) \\
\(57\) & \(49\) & \(22\) & \(4{,}62987\) &  &  &  \\
\(58\) & \(37\) & \(18\) & \(4{,}62986\) &  & \(4{,}62931\) &  \\
\(59\) & \(25\) & \(14\) &  &  & \(4{,}62932\) &  \\
\(60\) & \(8{,}510\,1012\) & \(8{,}508\,9610\) & \(4{,}62986\) & \(1{,}64952\) & \(4{,}62932\) & \(1{,}40361\) \\
\end{tabular}
\endgroup
\end{center}
\noindent[Bei der Berechnung dieser Tabelle wurde der Abplattungswert \(\frac1{302{,}78}\) verwendet.]

\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Geodätische Linie.}}\makebox[12mm][r]{85}\par\medskip
\begin{center}[6.]\end{center}
Das Vorstehende [Art.~4 und 5] ist die indirekte Lösung. Die direkte Lösung
erhält man folgendermaßen:
\[
\begin{aligned}
\surd(1-ee).\operatorname{tang}\varphi&=\operatorname{tang}\psi\\
\surd(1-ee\sin\varphi^2)&=\frac{\cos\varphi}{\cos\psi}
=\sqrt{\frac{1-ee}{1-ee\cos\psi^2}}\\
S&=\frac sa\sqrt{\frac{1-ee\sin\varphi^2}{1-ee}}
\end{aligned}
\]
\noindent[wobei \(s\) die lineare Länge der kürzesten Linie auf dem Ellipsoid ist].
(Eigentlich sollte man hier anstelle von \(\varphi\) den Wert \(\tfrac12(\varphi+\varphi')\) verwenden).
Man löse das sphärische Dreieck mit den nachstehenden Seiten und Winkeln:
\[
\begin{array}{c|c}
\text{Seiten}&\text{Winkel}\\\hline
90^\circ-\psi&\zeta'\\
90^\circ-\psi'&180^\circ-\zeta\\
S&L
\end{array}
\]
\noindent[Vgl. Band IV, S.~286 ff.] Meine Formeln ergeben hier
\[
\begin{aligned}
\sin\tfrac12\zeta\sin(45^\circ-\tfrac12\psi-\tfrac12S)
&=\sin\tfrac12(\zeta'-L)\sin(45^\circ-\tfrac12\psi')\\
\cos\tfrac12\zeta\sin(45^\circ-\tfrac12\psi+\tfrac12S)
&=\cos\tfrac12(\zeta'-L)\sin(45^\circ+\tfrac12\psi')\\
\sin\tfrac12\zeta\cos(45^\circ-\tfrac12\psi-\tfrac12S)
&=\sin\tfrac12(\zeta'+L)\cos(45^\circ-\tfrac12\psi')\\
\cos\tfrac12\zeta\cos(45^\circ-\tfrac12\psi+\tfrac12S)
&=\cos\tfrac12(\zeta'+L)\cos(45^\circ+\tfrac12\psi'),
\end{aligned}
\]
\noindent und dann gilt
\[
\operatorname{tang}\varphi'=\frac{\operatorname{tang}\psi'}{\surd(1-ee)}
\qquad\text{[und näherungsweise]}\qquad
\begin{aligned}
\varphi-\varphi'&=(\psi-\psi')\frac{1-ee\sin\varphi^{*2}}{\surd(1-ee)}\\
&=(\psi-\psi')\frac{\surd(1-ee)}{1-ee\cos\psi^{*2}}
\end{aligned}
\]
\[
\lambda=L\surd(1-ee\cos\psi^{*2})
=L\sqrt{\frac{1-ee}{1-ee\sin\varphi^{*2}}}
\]
\[
[\varphi^*=\tfrac12(\varphi+\varphi'),\qquad
\psi^*=\tfrac12(\psi+\psi').
\]
\noindent\(\zeta\) wird von Süden nach Westen und \(\zeta'\) von Norden nach Osten gezählt. \(\lambda\) und \(L\) sind nach Westen positiv].

Vorteilhafter sind hier jedoch die folgenden Formeln:
\[
\begin{aligned}
\sin\psi'&=\sin\psi\cos S-\cos\psi\sin S\cos\zeta\\
\cos\psi'\cos\zeta'&=\sin\psi\sin S+\cos\psi\cos S\cos\zeta\\
\cos\psi'\sin\zeta'&=\cos\psi\sin\zeta.
\end{aligned}
\]

\clearpage
\noindent\makebox[12mm][l]{86}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Nachlass.}}\makebox[12mm][r]{}\par\medskip
Also
\[
\operatorname{cotang}\zeta'=\cos S\operatorname{cotang}\zeta
+\frac{\surd(1-ee).\operatorname{tang}\varphi\sin S}{\sin\zeta}
\]
\noindent oder näherungsweise:
\[
\operatorname{cotang}\zeta'=\operatorname{cotang}\zeta
\left(1-\frac{ss}{2aa}.\frac{1-ee\sin\varphi^2}{1-ee}\right)
\left(1+\frac{\operatorname{tang}\varphi}{\cos\zeta}.\frac sa\surd(1-ee\sin\varphi^2)\right).
\]
\noindent Ferner gilt
\[
\begin{aligned}
\cos\psi'\cos L&=\cos\psi\cos S+\sin\psi\sin S\cos\zeta\\
\cos\psi'\sin L&=\sin S\sin\zeta.
\end{aligned}
\]
\noindent Näherungsweise bis zur \(2^{\text{ten}}\) Ordnung
\[
L=\frac{S\sin\zeta}{\cos\varphi}
-\frac{SS\operatorname{tang}\psi}{\cos\psi}\cos\zeta\sin\zeta.
\]
Das obige Problem lässt sich auch so lösen:
\[
\begin{array}{r@{\qquad}l}
1)&\operatorname{tang}\psi=\surd(1-ee).\operatorname{tang}\varphi\\[1ex]
2)&\operatorname{tang}u=\operatorname{tang}S\cos\zeta\\[1ex]
3)&\displaystyle\operatorname{tang}L=\frac{\sin u\operatorname{tang}\zeta}{\cos(\psi-u)}
=\frac{\operatorname{tang}S\sin p}{\cos(\psi-u)}\\[1.5ex]
4)&\operatorname{tang}\psi'=\operatorname{tang}(\psi-u)\cos L\\[1ex]
5)&\displaystyle\operatorname{tang}\varphi'=\frac{\operatorname{tang}\psi'}{\surd(1-ee)}\\[1.5ex]
6)&\operatorname{tang}p=\operatorname{tang}\zeta\cos S\\[1ex]
7)&\operatorname{tang}q=\operatorname{tang}(\psi-u)\sin\zeta\sin S=\operatorname{tang}L\sin\psi'\\[1ex]
8)&p-q=\zeta'\\[1ex]
9)&\displaystyle\lambda=L\sqrt{\frac{1-ee}{1-ee\sin\varphi^2}}.
\end{array}
\]
Setzt man
\[
\operatorname{tang}(\psi-u)=\surd(1-ee).\operatorname{tang}(\varphi-w),
\]
\noindent so gilt mit hinreichender Genauigkeit
\[
w=(4)A.s\cos\zeta,
\]
\begingroup\small
\[
\left[A=\frac{(1-ee\sin\varphi^2)^{\frac32}}{a(1-ee)}\quad\text{und}\right]
\quad\begin{aligned}
\log(4)&=\tfrac13\frac{ss}{aa}.\frac{1-ee\sin\varphi^2}{1-ee}
-\tfrac13ww\frac{1-ee}{(1-ee\sin\varphi^2)^2}\\
&=\mu-\nu.
\end{aligned}
\]
\endgroup

\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Geodätische Linie.}}\makebox[12mm][r]{87}\par\medskip
\noindent[Ferner gilt näherungsweise]
\[
p=\zeta-\tfrac12(5).\frac{1-ee\sin\varphi^2}{1-ee}\frac{ss}{aa}\cos\zeta\sin\zeta
\]
\[\log(5)=\tfrac54\mu-\tfrac32\nu.\]
\begin{center}[7.]\\[.5ex]\textbf{Musterrechnung.}\end{center}
\noindent[Übertragung der geografischen Koordinaten von Mannheim nach Seeberg.]

[Hierbei wurde der Abplattungswert \(\frac1{302,68}\) verwendet.

1. Anwendung. der Formeln aus Art.~5.]
\begingroup\small
\[
\begin{array}{lrlrl}
\text{Mannheim}&\varphi=&49^\circ29'12'',930&\zeta=224^\circ18'2'',100&\log s=5,358\,6482\\
\text{Seeberg}&\varphi'=&50\quad56\quad5,514&\zeta'=226\quad2\quad41,480&\Delta\lambda=2^\circ16'10'',868\\\cline{2-4}
&\varphi^*=&50\quad12\quad39,222&\zeta^*=225\quad10\quad21,790&
\end{array}
\]
\noindent\begin{minipage}[t]{.28\linewidth}\vspace{0pt}\centering
\begin{adjustbox}{max width=\linewidth}\(\begin{array}{l@{\;}r}
s\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&5,358\,6482\\
A\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&8,510\,1594\\
\cos\zeta^*\ldotp\,\ldotp\,\ldotp&9,848\,1718_n\\\cline{2-2}
&3,716\,9794_n\\
(1)\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&737
\end{array}\)\end{adjustbox}
\par\vspace{3.7ex}
\(\begin{aligned}
\Delta\varphi&=5212'',584\\
\Delta\zeta&=6279,380\\
\Delta\lambda&=8170,868
\end{aligned}\)
\end{minipage}\hfill
\begin{minipage}[t]{.317\linewidth}\vspace{0pt}\centering
\begin{adjustbox}{max width=\linewidth}\(\begin{array}{l@{\;}r}
s\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&5,358\,6482\\
B\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&8,508\,9799\\
\sin\zeta^*\ldotp\,\ldotp\,\ldotp\,\ldotp&9,850\,7902_n\\\cline{2-2}
&3,718\,4183_n\\
\operatorname{tang}\varphi^*\ldotp\,\ldotp&0,079\,4351\\
\cos\varphi^*\ldotp\,\ldotp\,\ldotp&9,806\,1553\\\cline{2-2}
&3,797\,8534_n\\
(2)\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&633\\
&3,912\,2630_n\\
(3)\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&52
\end{array}\)\end{adjustbox}
\end{minipage}\hfill
\begin{minipage}[t]{.387\linewidth}\vspace{0pt}\centering
\(\begin{array}{lr@{\quad}lr}
\alpha\ldotp\,\ldotp\,\ldotp\,\ldotp&4,62872&\beta\ldotp\,\ldotp\,\ldotp\,\ldotp&4,62990\\
\delta\zeta^2\ldotp\,\ldotp\,\ldotp&7,59571&\delta\lambda^2\ldotp\,\ldotp\,\ldotp&7,82453\\
\mathrm{I}=&167.66&\mathrm{II}=&284.73\\
2\mathrm{II}=&569.46&&\\
2\mathrm{III}=&465.46&&\\
\gamma\ldotp\,\ldotp\,\ldotp\,\ldotp&1,64955&\delta\ldotp\,\ldotp\,\ldotp\,\ldotp&4,62924\\
ss\ldotp\,\ldotp\,\ldotp&0,71730&\delta\varphi^2\ldotp\,\ldotp&7,43396\\
\mathrm{III}=&232.73&\mathrm{IV}=&115.66
\end{array}\)
\end{minipage}
\par\medskip
[2. Anwendung der Formeln aus Art.~6.]\quad Direkte Methode.
\par\medskip
\noindent\begin{minipage}[t]{.34\linewidth}\vspace{0pt}\centering
\(\begin{array}{lr}
\operatorname{tang}\varphi\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&0,068\,3004\\
\sqrt{1-ee}\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&-1\,4372\\\cline{2-2}
\operatorname{tang}\psi\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&0,066\,8632
\end{array}\)
\par\vspace{7ex}
\(\varphi-\psi=5'37'',206\)
\end{minipage}\hfill
\begin{minipage}[t]{.64\linewidth}\vspace{0pt}\centering
oder genauer: \(\displaystyle\frac{1-\sqrt{1-ee}}{1+\sqrt{1-ee}}\sin(\varphi+\psi)=\sin(\varphi-\psi)\)
\par\medskip
\(\begin{array}{lr}
\displaystyle\frac1\rho.\frac{1-\sqrt{1-ee}}{1+\sqrt{1-ee}}\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&2,533\,1319\\[1.3ex]
\sin(\varphi+\psi)\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&9,994\,7628\\
&+2\\\cline{2-2}
\varphi-\psi\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&2,527\,8949
\end{array}\)
\end{minipage}
\par\endgroup

\clearpage
\noindent\makebox[12mm][l]{88}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Nachlass.}}\makebox[12mm][r]{}\par\medskip
\begingroup\small
\noindent\begin{minipage}[t]{.52\linewidth}\vspace{0pt}\centering
\(\begin{array}{rcl}
\psi&=&49^\circ23'35'',724\\
90^\circ-\psi&=&40\quad36\quad24,276\\
45^\circ-\tfrac12\psi&=&20\quad18\quad12,138\\
\tfrac12S&=&1\quad1\quad38,582\\
45^\circ-\tfrac12\psi-\tfrac12S=\mathrm{I}&=&19^\circ16'33'',556\\
45^\circ-\tfrac12\psi+\tfrac12S=\mathrm{II}&=&21\quad19\quad50,720\\
\tfrac12\zeta&=&112\quad9\quad1,050
\end{array}\)
\end{minipage}\hfill
\begin{minipage}[t]{.46\linewidth}\vspace{0pt}\centering
\(\begin{array}{lr}
1:\sqrt{1-ee}\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&0,001\,4372.07\\
1:\sqrt{1-ee\sin\varphi^{*2}}\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&8474.43\\\cline{2-2}
&0,000\,5897.64\\
a\rho\ldotp\,\ldotp\,\ldotp\,\ldotp&1,490\,1727.02\\
&1,489\,5829\\
s\ldotp\,\ldotp\,\ldotp\,\ldotp&5,358\,6482\\\cline{2-2}
S\ldotp\,\ldotp\,\ldotp\,\ldotp&3,869\,0653\\
\multicolumn2c{S=7397'',164}
\end{array}\)
\end{minipage}
\par\medskip
\noindent\begin{minipage}[t]{.65\linewidth}\vspace{0pt}\centering
\(\begin{array}{lr@{\quad}lr}
\sin\mathrm{I}\ldotp\,\ldotp&9,518\,6703&\sin\mathrm{II}\ldotp\,\ldotp&9,560\,8046\\
\sin\tfrac12\zeta\ldotp\,\ldotp&9,966\,7039&\cos\tfrac12\zeta\ldotp\,\ldotp&9,576\,3844_n\\
\cos\mathrm{I}\ldotp\,\ldotp&9,974\,9441&\cos\mathrm{II}\ldotp\,\ldotp&9,969\,1810\\\hline
\sin\tfrac12\zeta\sin\mathrm{I}\ldotp\,\ldotp&9,485\,3742&\sin\tfrac12\zeta\cos\mathrm{I}\ldotp\,\ldotp&9,941\,6480\\
\cos\tfrac12\zeta\sin\mathrm{II}\ldotp\,\ldotp&9,137\,1890_n&\cos\tfrac12\zeta\cos\mathrm{II}\ldotp\,\ldotp&9,545\,5654_n\\
\sin\tfrac12(\zeta'-L)\ldotp\,\ldotp&9,960\,1922&\sin\tfrac12(\zeta'+L)\ldotp\,\ldotp&9,967\,5138
\end{array}\)
\par\vspace{2.7ex}
\(\begin{array}{lr@{\quad}lr}
\sin(45^\circ-\tfrac12\psi')\ldotp\,\ldotp&9,525\,1820&\cos(45^\circ-\tfrac12\psi')\ldotp\,\ldotp&9,974\,1342
\end{array}\)
\par\smallskip
\(\psi'=50^\circ50'31'',424\)
\par\smallskip
\noindent\begin{minipage}[t]{.45\linewidth}\vspace{0pt}\centering
\(\begin{array}{lr}
\operatorname{tang}\psi'\ldotp\,\ldotp\,\ldotp&0,089\,1844\\
\sqrt{1-ee}\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&+1\,4372\\\cline{2-2}
&0,090\,6216
\end{array}\)
\par\vspace{3ex}
\(\underline{\underline{\varphi'=50^\circ56'5'',536}}\)
\end{minipage}\hfill
\begin{minipage}[t]{.53\linewidth}\vspace{0pt}\centering
\(\begin{array}{lr}
\displaystyle\frac1\rho.\frac{1-\sqrt{1-ee}}{1+\sqrt{1-ee}}\ldotp\,\ldotp&2,533\,1319\\[1.2ex]
\sin(\varphi'+\psi')\ldotp\,\ldotp\,\ldotp&9,990\,7603\\
&+2\\\cline{2-2}
&2,523\,8924
\end{array}\)
\par\smallskip
\(\varphi'-\psi'=334'',112\)
\end{minipage}
\end{minipage}\hfill
\begin{minipage}[t]{.33\linewidth}\vspace{0pt}\centering
\(\begin{array}{rcl}
\tfrac12(\zeta'-L)&=&114^\circ9'31'',723\\
\tfrac12(\zeta'+L)&=&111\quad53\quad9,737\\\cline{3-3}
\mathord{\raisebox{-.2ex}{.}}\,\zeta'&=&226\quad2\quad41,460\\\cline{1-3}\noalign{\vskip .45pt}\cline{1-3}
-L&=&2\quad16\quad21,986\\
&=&8181'',986
\end{array}\)
\par\smallskip
\(\begin{array}{lr}
L\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&3,912\,8588_n\\[1.3ex]
\displaystyle\sqrt{\frac{1-ee}{1-ee\sin\varphi^{*2}}}\ldotp\,\ldotp\,\ldotp&-5898\\\cline{2-2}
\lambda\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&3,912\,2690_n
\end{array}\)
\par\smallskip
\(\underline{\underline{-\lambda=8170'',883}}\)
\end{minipage}
\par\medskip
Daraus ergeben sich die Abweichungen von den Ergebnissen der vorherigen Methode
\[
\begin{array}{lr}
\text{beim Azimut}&-0'',020\\
\text{bei der Länge}&+0,015\\
\text{bei der Polhöhe}&+0,022.
\end{array}
\]
\endgroup
\begin{center}[8.]\\[.5ex][Geodätische Übertragung auf der Kugel.]\end{center}
[Für die Kugel gilt näherungsweise, wenn \(R\) den Bogen des Großkreises
geteilt durch den Radius bezeichnet]

\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Geodätische Linie.}}\makebox[12mm][r]{89}\par\medskip
\[
\begin{aligned}
\Delta\varphi&=R\cos\zeta\frac{\sin\tfrac12R}{\tfrac12R}.
\frac{\tfrac12\Delta\varphi}{\sin\tfrac12\Delta\varphi}\sec\tfrac12\Delta\lambda\\[1ex]
\Delta\zeta&=R\sin\zeta\operatorname{tang}\varphi\frac{\tfrac12\Delta\zeta}{\sin\tfrac12\Delta\zeta}.
\frac{\operatorname{tang}\tfrac12R}{\tfrac12R}\\[1ex]
\Delta\lambda&=R\frac{\sin\zeta}{\cos\varphi}.\frac{\sin\tfrac12R}{\tfrac12R}.
\frac{\tfrac12\Delta\lambda}{\sin\tfrac12\Delta\lambda}
\end{aligned}
\]
\noindent[wobei \(\zeta\) und \(\varphi\) wieder die Mittelwerte der Azimute und Breiten
des Großkreises an den Endpunkten bezeichnen].
\begin{center}[9.]\\[1ex]
[Berechnung der linearen Länge der geodätischen Linie und ihrer Azimute\\
aus den geografischen Koordinaten.]
\end{center}
[Es bezeichne
\begin{center}
\begin{tabular}{r@{\quad}p{.87\linewidth}}
\(r\)&die lineare Länge der geodätischen Linie auf einer Rotationsfläche\\
\(\varphi_1\)&die geografische Breite des Anfangspunkts\\
\(\varphi_1+t\)&die geografische Breite des Endpunkts\\
\(N\)&das südwestliche Azimut des Endpunkts am Anfangspunkt\\
\(M\)&das nordöstliche Azimut des Anfangspunkts am Endpunkt\\
\(\lambda\)&den Längenunterschied.
\end{tabular}
\end{center}
\noindent\(\lambda\) gilt als positiv, wenn der Endpunkt westlich des Anfangspunkts liegt.]
\[
\begin{aligned}
dr&=\surd(ppdt^2+\pi\pi d\lambda^2)\\
p&=a+bt+\tfrac12ctt+\tfrac16dt^3+\ldots\\
\pi&=\alpha+\beta t+\tfrac12\gamma tt+\tfrac16\delta t^3+\ldots.
\end{aligned}
\]
\noindent[Nach den Disqu. gen. c. superf. curv., Art.~22, Band IV, S.~249, gilt:]
\[
\begin{aligned}
\frac{\partial r}{\partial t}&=-p\cos M&
m\frac{\partial N}{\partial\lambda}&=\pi\cos M\\
\frac{\partial r}{\partial\lambda}&=\pi\sin M=\alpha\sin N&
m\frac{\partial N}{\partial t}&=p\sin M.
\end{aligned}
\]
[Aus der Gleichung
\[
\left(\frac1p\frac{\partial rr}{\partial t}\right)^2+
\left(\frac1\pi\frac{\partial rr}{\partial\lambda}\right)^2=4rr
\]
\noindent folgt:]
\par\vfill\noindent IX.\hfill12

\clearpage
\noindent\makebox[12mm][l]{90}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Nachlass.}}\makebox[12mm][r]{}\par\medskip
\begingroup\small
\[
\begin{aligned}
rr={}&aatt+\alpha\alpha\lambda\lambda+abt^3+\alpha\beta t\lambda\lambda\\
&+(\tfrac13ac+\tfrac14bb)t^4+
\left(\tfrac16\frac{b\alpha\beta}{a}+\tfrac13\alpha\gamma\right)tt\lambda\lambda
-\tfrac1{12}\frac{\alpha\alpha\beta\beta}{aa}\lambda^4\ldots
\end{aligned}
\]
\noindent[und hieraus folgt, da
\[
-r\cos M=\frac1{2p}\frac{\partial rr}{\partial t}\quad\text{und}\quad
r\sin M=\frac1{2\pi}\frac{\partial rr}{\partial\lambda}
\]
\noindent gilt:]
\[
\begin{aligned}
-r\cos M&=at+\tfrac12btt+\tfrac12\frac{\alpha\beta}{a}\lambda\lambda+\tfrac16ct^3
+\left(\tfrac13\frac{\alpha\gamma}{a}-\tfrac13\frac{b\alpha\beta}{aa}\right)t\lambda\lambda\ldots\\[1ex]
r\sin M&=\alpha\lambda\qquad\ast\qquad
+\left(\tfrac16\frac{b\beta}{a}-\tfrac16\gamma\right)tt\lambda
-\tfrac16\frac{\alpha\beta\beta}{aa}\lambda^3\ldots.
\end{aligned}
\]
\noindent[Aus den Gleichungen
\[
\begin{aligned}
r\cos N&=-\frac1p r\cos M\frac{\partial(r\cos N)}{\partial t}
+\frac1\pi r\sin M\frac{\partial(r\cos N)}{\partial\lambda}\\[1ex]
r\sin N&=-\frac1p r\cos M\frac{\partial(r\sin N)}{\partial t}
+\frac1\pi r\sin M\frac{\partial(r\sin N)}{\partial\lambda}\\
&=\frac{r\pi}{\alpha}\sin M
\end{aligned}
\]
\noindent ergibt sich weiter:]
\[
\begin{aligned}
-r\cos N&=at+\tfrac12btt-\tfrac12\frac{\alpha\beta}{a}\lambda\lambda+\tfrac16ct^3
+\left(\tfrac16\frac{b\alpha\beta}{aa}-\tfrac16\frac{\alpha\gamma}{a}-\tfrac12\frac{\beta\beta}{a}\right)t\lambda\lambda\ldots\\[1ex]
r\sin N&=\alpha\lambda\qquad+\beta t\lambda\qquad
+\left(\tfrac16\frac{b\beta}{a}+\tfrac13\gamma\right)tt\lambda
-\tfrac16\frac{\alpha\beta\beta}{aa}\lambda^3\ldots
\end{aligned}
\]
[Ferner gilt:]
\[
\begin{aligned}
-\cos M\frac{\partial p}{\partial\lambda}+p\sin M\frac{\partial M}{\partial\lambda}
&=\sin M\frac{\partial\pi}{\partial t}+\pi\cos M\frac{\partial M}{\partial t}\\[1ex]
p\sin M\frac{\partial N}{\partial\lambda}&=\pi\cos M\frac{\partial N}{\partial t},
\end{aligned}
\]
\noindent[Da hier \(\frac{\partial p}{\partial\lambda}=0\) gilt, folgt für
\[N-M=\Delta\]
\noindent die Gleichung:]
\[
\pi r\cos M\frac{\partial\Delta}{\partial t}
-pr\sin M\frac{\partial\Delta}{\partial\lambda}=r\sin M\frac{\partial\pi}{\partial t}
\]
\noindent[oder]
\begingroup\footnotesize
\[
\begin{aligned}
&(\alpha+\beta t+\tfrac12\gamma tt\ldots)
\left(at+\tfrac12btt+\tfrac12\frac{\alpha\beta}{a}\lambda\lambda+\tfrac16ct^3+
\left(\tfrac13\frac{\alpha\gamma}{a}-\tfrac13\frac{b\alpha\beta}{aa}\right)t\lambda\lambda\ldots\right)\frac{\partial\Delta}{\partial t}\\[1ex]
&+(a+bt+\tfrac12ctt\ldots)
\left(\alpha\lambda\qquad\ast\qquad+
\left(\tfrac16\frac{b\beta}{a}-\tfrac16\gamma\right)tt\lambda-\tfrac16\frac{\alpha\beta\beta}{aa}\lambda^3\ldots\right)\frac{\partial\Delta}{\partial\lambda}\\[1ex]
&=-(\beta+\gamma t+\tfrac12\delta tt\ldots)
\left(\alpha\lambda\qquad\ast\qquad+
\left(\tfrac16\frac{b\beta}{a}-\tfrac16\gamma\right)tt\lambda-\tfrac16\frac{\alpha\beta\beta}{aa}\lambda^3\ldots\right)
\end{aligned}
\]
\endgroup\endgroup

\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\textsc{Geodätische Linie.}}\makebox[12mm][r]{91}\par\medskip
\begingroup\small
\noindent[oder]
\begingroup\footnotesize
\[
\begin{aligned}
&\left\{1+\frac\beta\alpha t+\left(\tfrac23\frac\gamma\alpha-\tfrac16\frac{b\beta}{a\alpha}\right)tt
+\tfrac16\frac{\beta\beta}{aa}\lambda\lambda\ldots\right\}\\[1ex]
&\quad\left\{at+\tfrac12btt+\tfrac12\frac{\alpha\beta}{a}\lambda\lambda+\tfrac16ct^3+
\left(\tfrac13\frac{\alpha\gamma}{a}-\tfrac13\frac{b\alpha\beta}{aa}\right)t\lambda\lambda\ldots\right\}\frac{\partial\Delta}{\partial t}
+(a+bt+\tfrac12ctt\ldots)\lambda\frac{\partial\Delta}{\partial\lambda}\\[1ex]
&\hfill=-(\beta+\gamma t+\tfrac12\delta tt\ldots)\lambda,
\end{aligned}
\]
\endgroup
\noindent[woraus folgt:]
\[
\begin{aligned}
-\Delta={}&\frac\beta a\lambda+\frac{a\gamma-b\beta}{2aa}t\lambda+
\left(\tfrac16\frac\delta a-\tfrac14\frac{b\gamma}{aa}-\tfrac16\frac{c\beta}{aa}
-\tfrac16\frac{\beta\gamma}{a\alpha}+\tfrac14\frac{bb\beta}{a^3}+\tfrac16\frac{b\beta\beta}{aa\alpha}\right)tt\lambda\\[1ex]
&\hfill-\frac{\alpha\beta(a\gamma-b\beta)}{12a^4}\lambda^3\ldots.
\end{aligned}
\]
\noindent[Setzt man
\[\frac{M+N}{2}=A,\]
\noindent also \(M=A-\tfrac12\Delta\) und \(N=A+\tfrac12\Delta\), so erhält man zunächst:]
\[
\begin{aligned}
r\cos A\sin\tfrac12\Delta&=\tfrac12\beta t\lambda+\tfrac14\gamma tt\lambda\ldots\\[1ex]
-r\sin A\sin\tfrac12\Delta&=\tfrac12\frac{\alpha\beta}{a}\lambda\lambda+
\left(\tfrac14\frac{\alpha\gamma}{a}+\tfrac14\frac{\beta\beta}{a}-\tfrac14\frac{b\alpha\beta}{aa}\right)t\lambda\lambda\ldotp\ldotp:\\[1ex]
-r\cos A\cos\tfrac12\Delta&=at+\tfrac12btt+\tfrac16ct^3+
\left(\tfrac1{12}\frac{\alpha\gamma}{a}-\tfrac14\frac{\beta\beta}{a}-\tfrac1{12}\frac{b\alpha\beta}{aa}\right)t\lambda\lambda\ldots\\[1ex]
r\sin A\cos\tfrac12\Delta&=\alpha\lambda+\tfrac12\beta t\lambda+
\left(\tfrac16\frac{b\beta}{a}+\tfrac1{12}\gamma\right)tt\lambda-\tfrac16\frac{\alpha\beta\beta}{aa}\lambda^3\ldots,
\end{aligned}
\]
\noindent[somit]
\[
\begin{aligned}
-r\cos A&=at+\tfrac12btt+\tfrac16ct^3+
\left(\tfrac1{12}\frac{\alpha\gamma}{a}-\tfrac18\frac{\beta\beta}{a}-\tfrac1{12}\frac{b\alpha\beta}{aa}\right)t\lambda\lambda\ldots\\[1ex]
r\sin A&=\alpha\lambda+\tfrac12\beta t\lambda+
\left(\tfrac16\frac{b\beta}{a}+\tfrac1{12}\gamma\right)tt\lambda-\tfrac1{24}\frac{\alpha\beta\beta}{aa}\lambda^3\ldots.
\end{aligned}
\]
[Drückt man die Koeffizienten \(a,b,c\ldots,\ \alpha,\beta,\gamma\ldots,\) zum Argument
\(\varphi_1\) durch die Werte \(a',b',c'\ldots,\ \alpha',\beta',\gamma'\ldots,\) zum Argument
\(\varphi_1+\tfrac12t\) aus, setzt man also
\(a=a'-\tfrac12b't+\tfrac18c'tt-\tfrac1{48}d't^3\ldots\)
usw., so ergibt sich:]
\[
\begin{aligned}
-r\cos A&=a't+\tfrac1{24}c't^3+
\left(\tfrac1{12}\frac{\alpha'\gamma'}{a'}-\tfrac18\frac{\beta'\beta'}{a'}-\tfrac1{12}\frac{b'\alpha'\beta'}{a'a'}\right)t\lambda\lambda\ldots\\[1ex]
r\sin A&=\alpha'\lambda+
\left(\tfrac16\frac{b'\beta'}{a'}-\tfrac1{24}\gamma'\right)tt\lambda
-\tfrac1{24}\frac{\alpha'\beta'\beta'}{a'a'}\lambda^3\ldots\\[1ex]
-\Delta&=\frac{\beta'}{a'}\lambda+
\left(\tfrac1{24}\frac{\delta'}{a'}-\tfrac1{24}\frac{c'\beta'}{a'a'}-\tfrac16\frac{\beta'\gamma'}{a'\alpha'}
+\tfrac16\frac{b'\beta'\beta'}{a'a'\alpha'}\right)tt\lambda
-\frac{\alpha'\beta'(a'\gamma'-b'\beta')}{12{a'}^4}\lambda^3\ldots.
\end{aligned}
\]
[Für das abgeplattete Rotationsellipsoid gilt, wenn zur Abkürzung
\par\vfill\hfill12*\par
\endgroup
\endgroup

\clearpage
\noindent 92\hfill NACHLASS.\hfill\mbox{}\par
\[
\begin{aligned}
\varphi_1+\tfrac12t&=\varphi\\
\sqrt{(1-ee\sin\varphi^2)}&=k
\end{aligned}
\]
gesetzt wird und $a_0$ die große Halbachse bezeichnet:
\[
\begin{aligned}
a'&=\frac{a_0(1-ee)}{k^3}\\
b'&=a'\cdot\frac{3ee\sin\varphi\cos\varphi}{kk}\\
c'&=a'\cdot\frac{3ee}{k^4}(1-(2-4ee)\sin\varphi^2-3ee\sin\varphi^4)
\end{aligned}
\]
und
\[
\begin{aligned}
\alpha'&=\frac{a_0\cos\varphi}{k}\quad\bigg]\\
-\beta'&=a'\sin\varphi\\
-\gamma'&=a'\cos\varphi+b'\sin\varphi\\
-\delta'&=-a'\sin\varphi+2b'\cos\varphi+c'\sin\varphi.
\end{aligned}
\]
[Damit ergibt sich:
\[
\begin{aligned}
-r\cos A&=a't\{1+\tfrac1{24}\tfrac{c'}{a'}tt-(\tfrac1{12}\tfrac{a'}{\alpha'}\cos\varphi+\tfrac18\sin\varphi^2)\lambda\lambda\}\\
r\sin A&=\alpha'\lambda\{1+(\tfrac1{24}\tfrac{a'}{\alpha'}\cos\varphi-\tfrac18\tfrac{b'}{\alpha'}\sin\varphi)tt-\tfrac1{24}\sin\varphi^2\cdot\lambda\lambda\}\\
\Delta&=\lambda\sin\varphi\{1+(-\tfrac1{24}+\tfrac16\tfrac{a'}{\alpha'}\cos\varphi+\tfrac1{12}\tfrac{b'}{a'}\operatorname{cotang}\varphi)tt+\tfrac1{12}\tfrac{\alpha'}{a'}\cos\varphi\cdot\lambda\lambda\}
\end{aligned}
\]
oder
\[
\begin{aligned}
-r\cos A&=\frac{a_0(1-ee)}{k^3}t\bigg\{1+\frac{ee}{8k^4}(1-(2-4ee)\sin\varphi^2-3ee\sin\varphi^4)tt\\
&\hspace{20mm}-\frac{1}{24(1-ee)}(2+(1-5ee)\sin\varphi^2+2ee\sin\varphi^4)\lambda\lambda\bigg\}\\
r\sin A&=\frac{a_0\cos\varphi}{k}\lambda\{1+\frac{1}{24k^4}(1-ee)(1-10ee\sin\varphi^2)tt-\tfrac1{24}\sin\varphi^2\cdot\lambda\lambda\}\\
\Delta&=\lambda\sin\varphi\{1+\frac{1}{24kk}(3+2ee-5ee\sin\varphi^2)tt+\frac{kk}{12(1-ee)}\cos\varphi^2\cdot\lambda\lambda\}.]
\end{aligned}
\]
\begin{center}[10.]\end{center}
Vollkommen genaue Formeln für ein Dreieck auf dem elliptischen Sphäroid.
\begin{quote}
$\varphi,\varphi'$ Polhöhen; $L,L+\lambda$ Längen zweier Orte $P,P'$\\
$a$ Radius des Erdäquators; $e$ Exzentrizität
\end{quote}

\clearpage
\noindent\mbox{}\hfill GEODÄTISCHE LINIE.\hfill 93\par
\begin{quote}
$A,A'$ Azimute [von Norden nach Osten gezählt] [der Vertikalschnitte] der Orte $P'$ bzw.\ $P$ in $P$ bzw.\ $P'$\\
$h,h'$ Höhen derselben Orte über dem Niveau\\
$K$ Sehne zwischen den beiden auf das Niveau projizierten Orten
\end{quote}
\[
\rho=(1-ee\sin\varphi^2)^{-\frac12},\quad\rho'=(1-ee\sin\varphi^{\prime2})^{-\frac12}.
\]
[Man bilde ein] sphärisches Dreieck [dessen]
\begin{center}
\begin{tabular}{cc}
Seiten&Winkel\\
$90^\circ-\varphi$&$360^\circ-B'$\\
$90^\circ-\varphi'$&$B$\\
$\Delta$&$\lambda$
\end{tabular}
\end{center}
[Dann ist]
\[
\begin{aligned}
\operatorname{cotang}B&=\operatorname{cotang}A+\frac{\cos\varphi}{\cos\varphi'\sin\lambda}\cdot\frac{ee(\rho'\sin\varphi'-\rho\sin\varphi)}{\rho'+\dfrac{h'}a}\\
\operatorname{cotang}B'&=\operatorname{cotang}A'+\frac{\cos\varphi'}{\cos\varphi\sin\lambda}\cdot\frac{ee(\rho'\sin\varphi'-\rho\sin\varphi)}{\rho+\dfrac ha}.
\end{aligned}
\]
[Ferner ist]
\[
K=a\sqrt{\{2-2\rho\rho'(\cos\varphi\cos\varphi'\cos\lambda+(1-ee)\sin\varphi\sin\varphi)-ee(1-ee)(\rho'\sin\varphi'-\rho\sin\varphi)^2\}}.
\]
\begin{center}[11.]\end{center}
\begin{center}[Übertragung der geografischen Lage mithilfe der Sehne und des Azimuts des Vertikalschnitts.]\end{center}
\begin{quote}
$\varphi$ Polhöhe eines Ortes $p$; $x=\cos\varphi$, $y=\sin\varphi$, $\rho=\dfrac1{\sqrt{(1-ee\sin\varphi^2)}}$\\
Dasselbe für den Beobachtungsort $P$: $\Phi,X,Y,\mathrm P$\\
$\lambda$ Längenunterschied der Orte $p$ und $P$, positiv, wenn $P$ westlich [von $p$ liegt]\\
$K$ Sehne\\
$\delta$ Depression von $P$ in $p$\\
$A$ Azimut [von Süden nach Westen gezählt] [der Vertikalebene in $p$ nach $P$].
\end{quote}
\[
\begin{aligned}
\mathrm PX\cos\lambda-\rho x&=\frac Ka y\mathop{\dot{\mathrm c}\mathrm{os}}\delta\cos A-\frac Ka x\sin\delta\\
\mathrm PX\sin\lambda&=\frac Ka\cos\delta\sin A\\
(1-ee)(\mathrm PY-\rho y)&=-\frac Ka x\cos\delta\cos A-\frac Ka y\sin\delta.
\end{aligned}
\]

\clearpage
\noindent 94\hfill NACHLASS.\hfill\mbox{}\par
\begin{center}[12.]\end{center}
\begin{center}[Der Unterschied zwischen dem geodätischen und dem beobachteten Azimut.]\end{center}
Ist $V=0$ die Gleichung einer Fläche, deren Punkte die Koordinaten $x,y,z$ haben, wobei $V$ eine gegebene Funktion von $x,y,z$ ist, und gilt ferner $\mathrm ds=\sqrt{(\mathrm dx^2+\mathrm dy^2+\mathrm dz^2)}$, so gilt, wenn man $\mathrm ds$ als konstant betrachtet, für die kürzeste Linie auf dieser Fläche
\[
\frac{\mathrm ddx}{\dfrac{\mathrm dV}{\mathrm dx}}=\frac{\mathrm ddy}{\dfrac{\mathrm dV}{\mathrm dy}}=\frac{\mathrm ddz}{\dfrac{\mathrm dV}{\mathrm dz}}.
\]
Ich nehme an, dass im Ursprung der Koordinaten die $x,y$-Ebene zugleich Tangentialebene der Fläche ist und dass die kürzeste Linie von diesem Punkt ausgeht.

Setzt man dann den Krümmungsradius in der Ebene der $x,z$ gleich $R$, den\textperiodcentered\ Krümmungsradius in der Ebene der $y,z$ gleich $R'$ und nimmt an, dass dies die jeweiligen extremalen Krümmungsradien sind, so gilt
\[
V=z+\frac{xx}{2R}+\frac{yy}{2R'}+\ldots\ [=0],
\]
[und wenn] ferner das Azimut der kürzesten Linie im Ursprung der Koordinaten gleich $\zeta$ gesetzt wird:
\[
\begin{array}{rclcl}
x=&s\cos\zeta&*&-s^3\dfrac{\cos\zeta}{6R}\left(\dfrac{\cos\zeta^2}{R}+\dfrac{\sin\zeta^2}{R'}\right)\ldots\\[4pt]
y=&s\sin\zeta&*&-s^3\dfrac{\sin\zeta}{6R'}\left(\dfrac{\cos\zeta^2}{R}+\dfrac{\sin\zeta^2}{R'}\right)\ldots\\[4pt]
z=&*&\multicolumn{2}{l}{-ss\left(\dfrac{\cos\zeta^2}{2R}+\dfrac{\sin\zeta^2}{2R'}\right)-\ldots\ .}
\end{array}
\]
Beim Ellipsoid setzen wir
\[
\begin{aligned}
\frac1R&=\sqrt{(aa\cos\varphi^2+bb\sin\varphi^2)}\cdot\left(\frac{\cos\varphi^2}{bb}+\frac{\sin\varphi^2}{aa}\right)=\frac{(1-ee\sin\varphi^2)^{\frac32}}{a(1-ee)}\\
\frac1{R'}&=\sqrt{(aa\cos\varphi^2+bb\sin\varphi^2)}\cdot\left(\frac{\cos\varphi^2}{aa}+\frac{\sin\varphi^2}{aa}\right)=\frac{(1-ee\sin\varphi^2)^{\frac12}}a\\
\frac1\rho&=\frac1a\left(1+\frac{ee}{1-ee}\cos\varphi^2\cos\zeta^2\right)\sqrt{(1-ee\sin\varphi^2)}.
\end{aligned}
\]
[Auf dem Rotationsellipsoid ist, wenn das] beobachtete Azimut $=\mathfrak Z$,

\clearpage
\noindent\mbox{}\hfill GEODÄTISCHE LINIE.\hfill 95\par
\[
\zeta=\mathfrak Z-\tfrac1{12}\frac{ss}{aa}\sin2\zeta\frac{ee\cos\varphi^2(1-ee\sin\varphi^2)}{1-ee}\left(1+\frac{ee\cos\varphi^2}{1-ee}\cos\zeta^2\right).
\]
Allgemein [wird], wenn
\[
z=axx+2bxy+cyy+ex^3+3fxxy+3gxyy+hy^3+\ldots
\]
[und $\theta$ der Winkel ist, den die geodätische Linie mit der $x$-Achse bildet,]
\[
\begin{array}{rcll}
x=&s\cos\theta&*&-\tfrac23s^3(a\cos\theta+b\sin\theta)(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2)\ldots\\
y=&s\sin\theta&*&-\tfrac23s^3(b\cos\theta+c\sin\theta)(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2)\ldots\\
z=&*&\multicolumn{2}{l}{ss(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2)}\\
&&&+s^3(e\cos\theta^3+3f\cos\theta^2\sin\theta+3g\cos\theta\sin\theta^2+h\sin\theta^3)\ldots\ .
\end{array}
\]
[Hieraus folgt für das Bogenelement $\sigma$ der einer beliebigen Kurve auf der Fläche
\[
\mathrm d\sigma^2=\mathrm ds^2+mm\,\mathrm d\theta^2]
\]
\[
m=s+\tfrac23s^3(bb-ac)\ldots\ .
\]
\begin{center}[13.]\end{center}
\begin{center}[Reduktion des astronomischen Azimuts auf das geodätische.]\end{center}
Die Korrektur des beobachteten Azimuts $\theta$ wegen der Höhe $h$ des Objekts wird [näherungsweise]
\[
\begin{aligned}
P&=\frac h{2a\rho}\frac{ee}{1-ee}\sin2\theta\cos\varphi^2\sqrt{(1-ee\sin\varphi^2)}\\
&=\tfrac12B\frac{ee}{1-ee}h\cos\varphi^2\sin2\theta
\end{aligned}
\]
[$\log B$ ist aus der Tabelle auf S.\ 84 zu entnehmen].

Korrektur [des beobachteten Azimuts auf das Azimut] der kürzesten Linie:
\[
-\tfrac1{12}\frac{ss}{aa\rho}\sin2\theta\frac{ee\cos\varphi^2(1-ee\sin\varphi^2)}{1-ee}=-Q
\]
\[
\left[\rho=\frac1{206\,264{,}8\ldots}\right].
\]
[Also ist näherungsweise]
\[
Q=\tfrac16\frac{ss}{ha}P.
\]
\begin{center}\rule{.18\textwidth}{.4pt}\end{center}

\clearpage
\noindent 96\hfill BEMERKUNGEN.\hfill\mbox{}\par
\vspace{12mm}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
{\small
Die Notizen [1] und [3] fanden sich auf einzelnen Blättern. Sie sind wahrscheinlich, ebenso wie [2], am Ende des zweiten Jahrzehnts des vergangenen Jahrhunderts entstanden. [2] ist einem Notizbuch entnommen. Die im Beispiel erwähnten Punkte Kirchhesepe und Queckenberg gehören zur hannoverschen Landesvermessung. Im Beispiel selbst sind einige Rechenungenauigkeiten berichtigt worden, wodurch die Position von Queckenberg von dem von \textsc{Gauss} erhaltenen Wert etwas abweicht.

Die Formeln zur indirekten Bestimmung von $\varphi'-\varphi$, $R'-R$ und $\Delta P$ unter [2] erhält man leicht aus den Gleichungen von \textsc{Gauss}:
\[
\begin{aligned}
\cos R^*\sin\tfrac12\Delta Q&=\sin\tfrac12(\varphi'-\varphi)\cos\tfrac12\Delta P\\
\cos\tfrac12(R'-R)\cos\tfrac12\Delta Q&=\cos\tfrac12(\varphi'-\varphi)\cos\tfrac12\Delta P\\
\sin R^*\sin\tfrac12\Delta Q&=\cos\varphi^*\sin\tfrac12\Delta P\\
\sin\tfrac12(R'-R)\cos\tfrac12\Delta Q&=\sin\varphi^*\sin\tfrac12\Delta P,
\end{aligned}
\]
wenn man berücksichtigt, dass für kleine Winkel näherungsweise
\[
\sin x=x\cos x^{\frac13},\qquad\operatorname{tang}x=x\sec x^{\frac13}
\]
ist. Aus der ersten Gleichung folgt
\[
\varphi'-\varphi=\frac{\cos R^*}{\cos\tfrac12\Delta P}\left(\frac{\cos\tfrac12\Delta Q}{\cos\tfrac12(\varphi'-\varphi)}\right)^{\frac13}\Delta Q,
\]
und daher mithilfe der zweiten Gleichung:
\[
\varphi'-\varphi=\cos R^*\cdot\Delta Q(\sec\tfrac12(R'-R)\sec\tfrac12\Delta P^2)^{\frac13}.
\]
$R'-R$ ergibt sich aus der 4. und 3. Gleichung:
\[
\begin{aligned}
\sin\tfrac12(R'-R)&=\operatorname{tang}\varphi^*\sin R^*\operatorname{tang}\tfrac12\Delta Q\\
R'-R&=\operatorname{tang}\varphi^*\sin R^*\cdot\Delta Q(\sec\tfrac12(R'-R)\sec\tfrac12\Delta Q^2)^{\frac13}.
\end{aligned}
\]
Die angegebenen Werte für $\Delta P$ findet man aus der 3. Gleichung und aus der 3. und 2. Gleichung.

Die Schlussformel für $\mathrm d\lambda$ in der Notiz [3] lautet im Original
\[
\mathrm d\lambda=\mathrm dl-\tfrac12\frac{ee}{\cos I}\cdot\mathrm d\sigma\{1-\tfrac12ee(1-\cos\sigma^2\sin I^2)+etc.\}.
\]
Die Formeln unter [4] waren von \textsc{Gauss} auf der letzten Seite seines Exemplars der »Mathematischen Abhandlungen von Dr.\ H.\ F.\ \textsc{Scherk}, Berlin, 1825« eingetragen worden. Die zugehörige Tabelle, die sich über $47^\circ$--$55^\circ$ erstreckt und von der S.\ 82 eine Probe gibt, befand sich auf losen Blättern. Für $\log(-H)$ ist noch eine auf 7 Stellen berechnete Tabelle für dasselbe Intervall vorhanden. Wahrscheinlich sind diese Formeln zur geodätischen Übertragung, die vielleicht durch ein besonderes Verfahren erhalten wurden, vor den etwas einfacheren der »Untersuchungen über Gegenstände der höhern Geodäsie«, Art.\ 23--25 oder Art.\ 30--33,
\par}

\clearpage
\noindent\mbox{}\hfill GEODÄTISCHE LINIE.\hfill 97\par
{\small
\noindent entstanden. Man erhält aus ihnen die letzteren, wenn man berücksichtigt, dass für die Glieder in den Klammern
\[
\begin{aligned}
(1-ee\sin\varphi^2)\frac{ss}{aa}+\Delta\zeta^2&=\left(\frac{1-ee}{1-ee\sin\varphi^2}\right)^2\Delta\varphi^2+\Delta\lambda^2\\
\Delta\zeta^2&=\Delta\lambda^2\sin\varphi^2,
\end{aligned}
\]
also
\[
\frac{1-3ee+2ee\sin\varphi^2}{24(1-ee)}\Delta\zeta^2=\tfrac1{24}\Delta\zeta^2-\frac{ee\sin\varphi^2(1-ee\sin\varphi^2)ss}{12(1-ee)aa}+\frac{ee(1-ee)\sin\varphi^2}{12(1-ee\sin\varphi^2)^2}\Delta\varphi^2
\]
und
\[
\frac{1-ee\sin\varphi^2}{12(1-ee)}\Delta\lambda^2=\tfrac1{12}\Delta\zeta^2+\frac{1-ee\sin\varphi^2}{12(1-ee)}\frac{ss}{aa}-\frac{1-ee}{12(1-ee\sin\varphi^2)^2}\Delta\varphi^2
\]
ist. Hierbei ist auf $\Delta\varphi$, $\Delta\lambda$, $\Delta\zeta$ der Faktor $\rho=\dfrac1{206\,265}$ anzuwenden.

Die Formeln [4] wurden von \textsc{Gauss} zur Berechnung der geodätischen Positionen seiner Hauptdreieckspunkte benutzt. Breite, Länge und Azimut wurden von der Göttinger Sternwarte aus von Punkt zu Punkt übertragen. Das den Formeln beigefügte Beispiel ist diesen Rechnungen entnommen, die sich auf den letzten Seiten eines Beobachtungs- und Rechnungshefts für die Gradmessung aus dem Jahr 1825 befinden. Die Bezeichnungen sind im Beispiel hinzugefügt worden.

Die unter [5] mitgeteilten Formeln, die einem Notizbuch entstammen, sind Annäherungen an die Formeln [4]. Zu ihnen gehört eine von $50^\circ$ bis $54^\circ$ reichende Tabelle, die auf dem Abplattungswert $\dfrac1{302{,}78}$ beruht und in einem eigenen Heft enthalten ist. Die Tabelle auf S.\ 84 gibt eine Probe davon.

Bei der Notiz [6] hat \textsc{Gauss} in der Formel für $\log\operatorname{hyp}(4)$ als zweites Glied $\tfrac12ww\dfrac{(1-ee\sin\varphi^2)^2}{1-ee}$, während es, wie angegeben, $\tfrac12ww\dfrac{1-ee}{(1-ee\sin\varphi^2)^2}$ heißen muss. Ferner lautet seine Formel für $\log\operatorname{hyp}(5)$: $\log(5)=\tfrac12\mu-\tfrac34\nu$.

In den Beispielen [7], die sich im selben Notizbuch wie [5] und [6] befinden, sind die Bezeichnungen für die Zahlenwerte hinzugefügt und außerdem einige kleine Rechenfehler berichtigt worden.

[8] ist einem einzelnen Blatt entnommen.

Die Notiz [9] fand sich auf einem abgerissenen Zettel. Teilweise waren die Formeln durcheinandergeschrieben. In den Schlussformeln mit mittleren Argumenten sind den Konstanten die Striche hinzugefügt worden. Nach der Schrift zu urteilen, stammt diese Herleitung aus einer späteren Zeit als die vorherigen Notizen.

Bei den Formeln unter [10] zur Berechnung der Sehne und der Azimute der beiden Vertikalschnitte aus den geografischen Positionen zweier Punkte hat \textsc{Gauss} in der Formel für $K$ das Glied
\[
-ee(1-ee)(\rho'\sin\varphi'-\rho\sin\varphi)^2
\]
nicht. In den Formeln unter [11] steht im Original, einem Notizbuch, das auch die vorhergehende Notiz enthält, immer $K$ anstelle von $\dfrac Ka$ und in der letzten Formel $-Kx\cos\delta$ anstelle von $-\dfrac Ka x\cos\delta\cos A$.

Die Entwicklung von $x,y,z$ nach Potenzen von $s$ im allgemeineren Fall der Notiz [12], die einem anderen Notizbuch entnommen ist, erfolgt mithilfe der Differentialgleichungen der kürzesten Linie. Wegen
\[
z=axx+2bxy+cyy+\ldots
\]
lauten diese
\[
\begin{aligned}
-\frac{\mathrm ddx}{\mathrm ds^2}&=(2ax+2by+3exx+\ldots)\frac{\mathrm ddz}{\mathrm ds^2}\\
-\frac{\mathrm ddy}{\mathrm ds^2}&=(2bx+2cy+3fxx+\ldots)\frac{\mathrm ddz}{\mathrm ds^2}.
\end{aligned}
\]
\par}
\noindent IX.\hfill 13\par

\clearpage
\noindent 98\hfill BEMERKUNGEN.\quad GEODÄTISCHE LINIE.\hfill\mbox{}\par
{\small
\noindent Also ist für den Anfangspunkt
\[
\left(\frac{\mathrm ddx}{\mathrm ds^2}\right)_1=0,\qquad\left(\frac{\mathrm ddy}{\mathrm ds^2}\right)_1=0;
\]
da außerdem für diesen
\[
\left(\frac{\mathrm dx}{\mathrm ds}\right)_1=\cos\theta,\quad\text{\raisebox{1.2ex}{,}}\quad\left(\frac{\mathrm dy}{\mathrm ds}\right)_1=\sin\theta
\]
ist, so wird mithin zunächst
\[
x=s\cos\theta+\tfrac16s^3(\ldots),\qquad y=s\sin\theta+\tfrac16s^3(\ldots),
\]
und daher
\[
z=ss(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2)+s^3(e\cos\theta^3+3f\cos\theta^2\sin\theta+3g\cos\theta\sin\theta^2+h\sin\theta^3)+\ldots\ .
\]
Aus den Differentialgleichungen folgt jetzt weiter für den Anfangspunkt
\[
\begin{aligned}
\left(\frac{\mathrm d^3x}{\mathrm ds^3}\right)_1&=-4(a\cos\theta+b\sin\theta)(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2)\\
\left(\frac{\mathrm d^3y}{\mathrm ds^3}\right)_1&=-4(b\cos\theta+c\sin\theta)(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2),
\end{aligned}
\]
womit man die angegebenen Reihen für $x$ und $y$ erhält. Die Differenz zwischen dem geodätischen und dem beobachteten Azimut ergibt sich aus der Gleichung:
\[
\text{\raisebox{-.6ex}{.}}\quad\operatorname{tang}(\theta-Z)=\frac{x\sin\theta-y\cos\theta}{x\cos\theta+y\sin\theta}
\]
oder
\[
\theta-Z=\tfrac23ss(\tfrac12(c-a)\sin2\theta+b\cos2\theta)(a\cos\theta^2+2b\cos\theta\sin\theta+c\sin\theta^2)+s^4(\ldots),
\]
aus der für
\[
\theta=\zeta,\quad Z=\mathfrak Z\quad\text{und}\quad a=\frac1{2R},\quad b=0,\quad c=\frac1{2R'},\quad\frac{\cos\zeta^2}{R}+\frac{\sin\zeta^2}{R'}=\frac1\rho
\]
und mit den Werten von $R,R',\rho$ für das Rotationsellipsoid auf S.\ 94 die auf S.\ 95 angegebene Formel hervorgeht. Auch die Notiz [12] dürfte aus der Zeit um 1820 stammen.

Zur Notiz [13], die sich auf einem einzelnen Blatt befindet, ist der Brief an \textsc{Olbers} vom 14. Mai 1826 zu vergleichen. Die Schlussformel lautet bei \textsc{Gauss} $Q=\tfrac16\dfrac{ss}{h\rho}P$, weil \textsc{Gauss} in der Formel \textsuperscript{.}für $-Q$ versehentlich $\dfrac{ss}{a\rho}$ anstelle von $\dfrac{ss}{aa\rho}$ geschrieben und in der Formel für $P$ den Faktor $\dfrac1\rho$ weg-\\
\textsuperscript{.}gelassen hatte.\hfill\textsc{Krüger, Börsch.}\par
}
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\clearpage
\begin{center}
{\Large BRIEFWECHSEL.}\par\vspace{10mm}
{\large [Änderung der Polhöhe mit der Höhe.]}\par\vspace{8mm}
\textsc{Gauss} an \textsc{J. J. Baeyer}.\quad Göttingen, 22. Juni 1853.
\end{center}
Ich habe Ihnen noch meinen verbindlichsten Dank für Ihr gütiges Schreiben vom 19. Mai und für die interessanten Mitteilungen über die Verbindung der verschiedenen Dreieckssysteme abzustatten. Dass dieser Dank etwas verspätet ist, muss ich damit entschuldigen, dass ich auf die in Ihrem Brief gestellte Frage nicht gleich eine angemessene Antwort geben konnte. Ich erinnerte mich nicht, sie irgendwo berührt gefunden zu haben, und an einigen Stellen, an denen man wohl ein Eingehen darauf hätte erwarten können, fand sich nichts. Es blieb mir also nichts übrig, als zunächst selbst eine Untersuchung darüber anzustellen. Dabei kam ich bald zu der Überzeugung, dass hier mit bloßen Aperçus nichts auszurichten ist, sondern eine tiefer gehende Untersuchung unerlässlich ist.

Was ich hierzu zunächst bemerken möchte, erläutere ich anhand der beigefügten Figur, die man sich in der Meridianebene des Punktes $A$ denken muss. Dabei ist $DAE$ ein Teil der Erdoberfläche (d.\ h.\ ihres Schnittes mit der Meridianebene), $AB$ stellt (in beliebigem Maßstab) die Gravitation in $A$ dar (d.\ h.\ die Anziehung zum Erdkörper hin), $BC$, parallel zum Erdäquator, im selben Maßstab die Zentrifugalkraft, also $AC$ die Schwere.

Auf der Verlängerung der Geraden $CA$ nach oben sei ein zweiter Punkt $a$. Dort stelle $ab$ (weiterhin im vorigen Maßstab) die Richtung und Größe der
\par\noindent\hfill $13^{*}$\par

\clearpage
\noindent 100\hfill BRIEFWECHSEL.\hfill\mbox{}\par
\noindent Gravitation dar, $bc$ parallel zu $BC$ die Zentrifugalkraft, also $ac$ die Schwere in $a$. Sie bemerken ganz richtig, dass $ab<AB$, hingegen $bc>BC$.
\begin{center}
\begin{tikzpicture}[x=.007cm,y=-.007cm,line width=.45pt]
\coordinate (a) at (398,80);
\coordinate (b) at (320,248);
\coordinate (c) at (426,197);
\coordinate (A) at (395,563);
\coordinate (B) at (293,716);
\coordinate (C) at (395,669);
\draw (a)--(A)--(C);
\draw (a)--(b)--(c)--cycle;
\draw (A)--(B)--(C);
\draw (143,614) .. controls (216,583) and (318,563) .. (A)
 .. controls (478,563) and (578,586) .. (637,614);
\node[anchor=south west,inner sep=1pt] at (a) {$a$};
\node[anchor=east,inner sep=3pt] at (b) {$b$};
\node[anchor=west,inner sep=3pt] at (c) {$c$};
\node[anchor=south west,inner sep=2pt] at (A) {$A$};
\node[anchor=east,inner sep=3pt] at (B) {$B$};
\node[anchor=west,inner sep=3pt] at (C) {$C$};
\node[anchor=south,inner sep=3pt] at (143,614) {$D$};
\node[anchor=south,inner sep=3pt] at (637,614) {$E$};
\end{tikzpicture}
\end{center}
Doch dies ist \textls[150]{nicht ausreichend}, um die Verschiedenheit der in $A$ und $a$ beobachteten Richtung der Schwere (Lotlinie) gegenüber dem Äquator zu beurteilen, da man nicht berechtigt ist anzunehmen, dass $ab$ zu $AB$ parallel ist. Tatsächlich ist der Unterschied zwischen den Richtungen von $ab$ und $AB$ von derselben Ordnung wie der Unterschied zwischen den Winkeln $BAC$ und $bac$, der sich aus den beiden von Ihnen angeführten Ursachen ergibt. Auf den ersten Blick wäre man geneigt zu vermuten, dass sich die beiden Geraden $AB$ und $ab$, nach beiden Seiten unbegrenzt verlängert, nicht oben, sondern unten schneiden müssten. In diesem Fall würde diese dritte Ursache im selben Sinne wirken, nämlich die Polhöhe in $a$ größer zu machen als in $A$. Eine tiefer gehende Untersuchung zeigt jedoch, dass diese Vermutung falsch ist und dass $ab$ mit $aAC$ einen größeren und keinen kleineren Winkel bildet als $AB$ mit $AC$. Daher wirkt diese dritte Ursache den ersten beiden \textls[150]{entgegen}, und es kommt auf die Größenverhältnisse an, um sicher festzustellen, ob die Polhöhe in $a$ nicht sogar kleiner wird als in $A$.

Für eine solche Untersuchung fehlte mir damals die Zeit, ganz abgesehen von meinem ungünstigen Gesundheitszustand. Sobald es mir jedoch möglich war, führte ich die Untersuchung für den Fall durch, dass die Erde als homogen betrachtet wird. Das Ergebnis war, dass die Polhöhe in $a$ um
\[
206\,265''\cdot\frac s{a_0}\sin2\varphi\cdot K
\]
größer ist als in $A$, wobei $a_0$ den Radius des Äquators, $s$ die Höhe $Aa$

\clearpage
\noindent\mbox{}\hfill ÄNDERUNG DER POLHÖHE MIT DER HÖHE.\hfill 101\par
\noindent in der obigen Figur, $\varphi$ die Polhöhe in $A$ und $K$ einen Koeffizienten bezeichnet, der unter der Annahme der Homogenität einfach gleich der Abplattung $=\theta$ wird, im Übrigen aber nur bis zur ersten Ordnung der Abplattung genau ist, was hier jedenfalls vollkommen ausreicht. Ich bemerke noch, dass man sich dieses $K$ aus drei Teilen zusammengesetzt denken kann: $+\tfrac25\theta$, weil $bc>BC$, $+\tfrac45\theta$, weil $ab<AB$, und $-\tfrac15\theta$, weil $ab$ und $AB$ nicht parallel sind. Ich wollte Ihnen dieses Ergebnis jedoch nicht gleich mitteilen, weil ich die Untersuchung von der Annahme der Homogenität der Erde unabhängig machen wollte. Ganz unabhängig von jeder Annahme lässt sich natürlich kein Ergebnis erhalten. Meiner weiteren Untersuchung sollte aber keine andere Annahme zugrunde liegen als diejenige, der (in der einen oder anderen Form) der berühmte Lehrsatz von \textsc{Clairaut}
\[
\tfrac52\frac hg=\theta+\frac{g'-g}g
\]
zugrunde liegt, wobei $g$ und $g'$ die Schwere am Äquator und am Pol und $h$ die Zentrifugalkraft am Äquator bezeichnen. Die Gültigkeit dieses Lehrsatzes hängt nämlich davon ab, dass man sich entweder den Erdkörper aus ähnlichen Schichten zusammengesetzt vorstellt (die Dichte ist in allen Punkten einer Schicht dieselbe, kann aber von Schicht zu Schicht beliebig verschieden sein), oder lediglich annimmt, die Erde sei ein elliptisches Sphäroid, oder drittens auch nur, dass die Zunahme der Pendellänge vom Äquator zum Pol dem Quadrat des Sinus der Polhöhe proportional sei. In allen Fällen bleiben Größen zweiter Ordnung der Abplattung unberücksichtigt.

Diese weitere Untersuchung habe ich jetzt ebenfalls durchgeführt, freilich nicht gerade in der Form eines Ergebnisses, das aus den genannten drei Teilen zusammengesetzt ist, die sich aber doch darin wiederfinden lassen. Diese drei Teile verhalten sich hier jedoch nicht mehr wie die Zahlen $+2$, $+4$, $-1$, sondern die dritte wird einem komplizierteren Ausdruck entsprechen. Das Endergebnis ist aber merkwürdigerweise sehr einfach, nämlich
\[
K=\frac{g'-g}g,
\]
was also den vorangehenden Spezialfall einschließt, da bekanntlich bei homogenem Aufbau des Erdkörpers

\begingroup
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 102}\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\textbf{BRIEFWECHSEL.\quad ÄNDERUNG DER POLHÖHE MIT DER HÖHE.}}\makebox[12mm][r]{}\par\medskip

\[
\theta=\frac{g'-g}{g}=\tfrac54\frac hg
\]
\noindent gilt (die \textsc{Newton}sche Abplattung).

Bei dieser neuen umfassenden Form wird, wenn ich mit \textsc{Sabine}
\[
\frac{g'-g}{g}=\frac1{192{,}7}
\]
\noindent setze, die Polhöhe in \(a\)
\[
=\varphi+1070''\,.\,\frac{s}{a_0}\sin 2\varphi.
\]

Für die höchsten Berge in Schlesien also nur etwa \(\tfrac14\) Sekunde. Ich muss
Ihnen indessen offen gestehen, dass ich die ganze Untersuchung nur als
eine theoretische Kuriosität betrachten kann, der jede praktische Bedeutung
fehlt. Sie hätte eine solche nur dann, wenn auf der glatten Erdoberfläche
\(DAE\) eine dünne, hohe Säule \(Aa\) errichtet wäre, an deren Spitze
wie an ihrem Fuß man die Polhöhe beobachten könnte. In Wirklichkeit, wenn
\(a\) etwa auf einem hohen Berg liegt, ist zunächst einmal der Punkt \(A\) gar
nicht zugänglich. Und selbst wenn man ihn erreichen und den Unterschied in der
Richtung der Lotlinie in \(A\) und \(a\) durch Messungen genau bestimmen
könnte, wäre man doch nicht berechtigt, die obige Formel als Darstellung
dieses Unterschieds anzusehen, da die Anziehungskräfte der oberhalb des
Niveaus von \(A\) liegenden Bestandteile des Erdkörpers viel größere und
rechnerisch nicht erfassbare Unterschiede in den Endergebnissen
für die Schwere in \(A\) und \(a\) hervorrufen werden.

Ich habe mich zu diesem Gegenstand im Allgemeinen in meiner Schrift
von 1828 über den Breitenunterschied von Göttingen und Altona, S.~73 [vgl.\
diesen Band, S.~49], bereits so geäußert, dass ich jetzt nichts Besseres
darüber zu sagen weiß.

\begin{center}\rule{.18\textwidth}{.4pt}\end{center}
{\small
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
Der vorstehende Brief, von dem eine Abschrift im Gauss-Archiv vorliegt, ist abgedruckt in den
»Protocollen der Verhandlungen der permanenten Commission der europäischen Gradmessung vom 23. bis
29. September 1869 in Florenz«. (Als Manuskript gedruckt.) S.~30---32.
\par\hfill\textsc{Krüger, Börsch.}\hspace{.06\textwidth}\par
}
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\par\clearpage

\vspace*{.09\textheight}
\begin{center}{\LARGE N\,A\,C\,H\,L\,A\,S\,S.}\end{center}
\vspace{.05\textheight}
\begin{center}
[1.]\\[.5ex]
Reduktion der sphärischen Dreieckswinkel \(A,B,C\) auf die Sehnenwinkel\\
\(\mathfrak{A},\mathfrak{B},\mathfrak{C}\).
\end{center}

\noindent\begin{minipage}[t]{.65\textwidth}
\setlength{\parindent}{1.5em}
\indent Man beschreibe um das Dreieck einen Kreis.\\
Also die 3 Vierecke das Maß [der Korrekturen].

Man mache
\[
\frac{a}{\sin A}=\frac{b}{\sin B}=\frac{c}{\sin C}=\nu
\]
\[
\nu a\cos A=\alpha,\quad \nu b\cos B=\beta,\quad \nu c\cos C=\gamma.
\]
\noindent Dann sind die Reduktionen
\[
\frac{\beta+\gamma}{8},\quad
\frac{\alpha+\gamma}{8},\quad
\frac{\alpha+\beta}{8}.
\]
\end{minipage}\hfill
\begin{minipage}[t]{.33\textwidth}
\vspace{0pt}\centering
\begin{tikzpicture}[x=1.55cm,y=1.55cm,line width=.45pt]
\coordinate (A) at (-.01,1.39);
\coordinate (B) at (-1.298,-.50);
\coordinate (C) at (1.298,-.50);
\coordinate (O) at (.005,0);
\path (A)--(B) coordinate[pos=.52] (AB);
\path (A)--(C) coordinate[pos=.514] (AC);
\path (B)--(C) coordinate[pos=.502] (BC);
\draw (0,0) circle[radius=1.39];
\draw (A)--(B)--(C)--cycle;
\draw (AB)--(O)--(AC) (O)--(BC);
\node[above,inner sep=1pt] at (A) {\(A\)};
\node[left,inner sep=1.5pt] at (B) {\(B\)};
\node[right,inner sep=1.5pt] at (C) {\(C\)};
\node[font=\scriptsize,inner sep=0pt] at (-.035,.32) {\(180^\circ-\mathfrak A\)};
\node[font=\scriptsize,inner sep=0pt] at (-.46,-.11) {\(180^\circ-\mathfrak B\)};
\node[font=\scriptsize,inner sep=0pt] at (.45,-.11) {\(180^\circ-\mathfrak C\)};
\end{tikzpicture}
\end{minipage}
\par\bigskip

\begin{center}
[2.]\\[.5ex]
{[Bedingung dafür, dass 3 Punkte auf der Oberfläche einer Kugel}\\
auf einem Großkreis liegen.]
\end{center}

Die Bedingung dafür, dass drei Punkte auf der Oberfläche einer Kugel mit den jeweiligen Längen und
Breiten
\[
\begin{array}{l}
L,\ B\\
L',\ B'\\
L'',\ B''
\end{array}
\]
\noindent auf einem Großkreis liegen, lautet
\[
\operatorname{tang}B\sin(L'-L'')+\operatorname{tang}B'\sin(L''-L)+
\operatorname{tang}B''\sin(L-L')=0.
\]

\begin{center}\rule{.18\textwidth}{.4pt}\end{center}

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 104}\makebox[\dimexpr\linewidth-24mm\relax][c]{\scriptsize\textbf{BEMERKUNGEN.\quad REDUKTION DER SPHÄRISCHEN DREIECKSWINKEL ETC.}}\makebox[12mm][r]{}\par\medskip

\vspace*{.11\textheight}
{\small
\begin{center}\textbf{BEMERKUNGEN.}\end{center}

Die Notiz [1] ist in ein Rechnungsheft für die hannoversche Gradmessung eingetragen. \textsc{Gauss} hat
hier als Werte der Korrekturen \(\frac{\beta+\gamma}{4}\), \(\frac{\alpha+\gamma}{4}\), \(\frac{\alpha+\beta}{4}\) angegeben. Die Reduktion von \(A\) auf \(\mathfrak A\) kann man
aus der Gleichung
\[
\cos\mathfrak A=\sin\frac b{2r}\sin\frac c{2r}
+\cos\frac b{2r}\cos\frac c{2r}\cos A,\quad (r=\text{Radius der Kugel})
\]
\noindent erhalten, deren Entwicklung zunächst
\[
A-\mathfrak A=\frac1{4rr}\,.\,\frac{bc}{\sin A}
-\frac1{8rr}(bb+cc)\operatorname{cotang}A\ldots
\]
\noindent liefert. Beschränkt man sich auf die Glieder zweiter Ordnung, so kann man
\[
bb+cc=aa+2bc\cos A
\]
\noindent setzen. Damit ergibt sich
\[
A-\mathfrak A=\frac1{8rr}(2bc\sin A-aa\operatorname{cotang}A)
=\frac1{8rr}(bb\operatorname{cotang}B+cc\operatorname{cotang}C).
\]
\noindent Zu demselben Ergebnis gelangt man, wenn man bedenkt, dass \(A-\mathfrak A\) gleich dem Exzess des sphärischen
Vierecks ist, dessen Eckpunkte der Pol des Dreiecks, die Fußpunkte der Lote von diesem auf die Seiten
\(b\) und \(c\) und der Punkt \(A\) sind.

Die Notiz [2] befindet sich auf dem letzten Blatt des \textsc{Gauss}schen Exemplars der »Analytischen
Trigonometrie von G. S. \textsc{Klügel}. Braunschweig 1770«. Nach einer Vorlesung, die \textsc{Gauss}
unter dem Titel »Anleitung zur höhern Geodäsie« hielt und von der eine Nachschrift vorliegt, beruht die Ableitung
der in [2] angegebenen Bedingungsgleichung darauf, dass aus
\[
\begin{aligned}
m&=n\sin(\varphi-\Phi)\\
m'&=n\sin(\varphi'-\Phi)\\
m''&=n\sin(\varphi''-\Phi)
\end{aligned}
\]
\noindent die Gleichung
\[
m\sin(\varphi'-\varphi'')+m'\sin(\varphi''-\varphi)+m''\sin(\varphi-\varphi')=0
\]
\noindent folgt. Bezeichnet nun \(i\) den Neigungswinkel der Ebene des Großkreises gegen die Äquatorebene und
werden die Längen \(L-L_0\), \(L'-L_0\), \(L''-L_0\) von dem Meridian an gezählt, der durch die Schnittlinie beider Ebenen verläuft,
so gilt
\[
\begin{aligned}
\operatorname{tang}B&=\operatorname{tang}i\sin(L-L_0)\\
\operatorname{tang}B'&=\operatorname{tang}i\sin(L'-L_0)\\
\operatorname{tang}B''&=\operatorname{tang}i\sin(L''-L_0).
\end{aligned}
\]
\par\hfill\textsc{Krüger, Börsch.}\hspace{.06\textwidth}\par
}
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\par\clearpage

\thispagestyle{empty}
\vspace*{\fill}
\begin{center}
\LARGE
KONFORME DOPPELPROJEKTION\\[.5ex]
DES SPHÄROIDS AUF DIE KUGEL\\[.5ex]
UND DIE EBENE.
\end{center}
\vspace*{\fill}

\par\clearpage

\thispagestyle{empty}
\null

\par\clearpage

\vspace*{.11\textheight}
\begin{center}{\LARGE N\,A\,C\,H\,L\,A\,S\,S.}\end{center}
\vspace{.05\textheight}
\begin{center}
[I.]\par\bigskip
{\Large DAS ELLIPTISCHE SPHÄROID\\
{[AUF DIE KUGEL ÜBERTRAGEN].}}\par\bigskip
\rule{.09\textwidth}{.4pt}\par\bigskip
[1.]
\end{center}

Die erste Aufgabe besteht darin, die Oberfläche des Ellipsoids auf
die Kugeloberfläche abzubilden.

[Es sei]
\[
\begin{array}{l@{\;\ldotp\;\ldotp\;\ldotp\;\ldotp\;}l}
\varphi & \text{Polhöhe auf dem Sphäroid}\\
\psi & \text{entsprechende Polhöhe auf der Kugel}\\
e & \text{Exzentrizität}\\
a & \text{Äquatorradius.}
\end{array}
\]
\noindent [Dann gilt (vgl.\ Band IV, Art.~13, S.~207 und folgende).]
\[
\frac{\mathrm d\psi}{\cos\psi}
=\frac{(1-ee)\,\mathrm d\varphi}{\cos\varphi(1-ee\sin\varphi^2)}
\]
\noindent oder
\[
\operatorname{tang}(45^\circ+\tfrac12\psi)
=\operatorname{tang}(45^\circ+\tfrac12\varphi)
\left(\frac{1-e\sin\varphi}{1+e\sin\varphi}\right)^{\frac12 e}\,.\,\text{Konst.}
\]

\noindent Jede unendlich kleine Figur auf der Kugel ist so der entsprechenden
Figur auf dem Sphäroid ähnlich und ihr gleich, wenn man den Radius der Kugel
\(r=\frac{a\cos\varphi}{\cos\psi\surd(1-ee\sin\varphi^2)}\) setzt. Soll \(r\) für \(\varphi=P\)
ein Maximum erreichen, so setzt man den konstanten Multiplikator
\(=\bigl(\frac{1+e\sin P}{1-e\sin P}\bigr)^{\frac12 e}\), wodurch auf diesem Breitenkreis
auch \(\psi=P\) gilt. Genau dort erreicht man dann die vollkommenste Gleich-
\par\smallskip
\noindent\hfill \(14^{*}\)\hspace{.12\textwidth}\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 108}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{NACHLASS.}}\makebox[12mm][r]{}\par\medskip

\noindent heit der Figuren, wenn man den Radius der Kugel
\(=\frac a{\surd(1-ee\sin P^2)}\) setzt. Für andere Breitenkreise verhalten sich dann die linearen Abmessungen
auf dem Sphäroid zu denen auf der Kugel wie
\[
\frac{\cos\varphi\surd(1-ee\sin P^2)}{\cos\psi\surd(1-ee\sin\varphi^2)}:1=1:n.
\]

\noindent [Hieraus folgt
\[
\frac{\mathrm d\log n}{\mathrm d\psi}=\Big]
\frac{\mathrm dn}{n\,\mathrm d\psi}=\frac{\sin\varphi-\sin\psi}{\cos\psi}.
\]

\noindent Ein Stück der geodätischen Linie wird hier auf der Kugel durch einen
kleinen Kreis dargestellt. Setzt man seinen Radius \(=R\), so gilt
\[
\operatorname{cotang} R=\frac{\sin\varphi-\sin\psi}{\cos\psi}\sin\zeta
\left[=\frac{\mathrm d\log n}{\mathrm d\psi}\sin\zeta\right],
\]
\noindent [wobei] \(\zeta\) [das] Azimut [der geodätischen Linie bedeutet].

[Die Darstellung ist] nach Süden konkav, wenn \(\sin\varphi>\sin\psi\) gilt.

\bigskip
\begin{center}[2.]\end{center}
Es sei
\[
\begin{aligned}
\sin\varphi&=s\\
\sin\psi&=\sigma,
\end{aligned}
\]
\noindent [also]
\[
\begin{aligned}
\frac{\mathrm ds}{\mathrm d\sigma}
&=\frac{(1-eess)(1-ss)}{(1-ee)(1-\sigma\sigma)}
=\frac{1-(1+ee)ss+ees^4}{(1-ee)(1-\sigma\sigma)}\\
\frac{\mathrm{dd}s}{\mathrm d\sigma^2}
&=\frac{(1-eess)(1-ss)}{(1-ee)^2(1-\sigma\sigma)^2}
\{(2-2ee)\sigma-(2+2ee)s+4ees^3\}
\end{aligned}
\]
\noindent\hfill usw.\hfill\null\par

\noindent Für [\(\varphi=\)] \(\psi=P\) ergeben sich diese Werte:
\[
\begin{aligned}
\frac{\mathrm ds}{\mathrm d\sigma}
&=\frac{1-ee\sin P^2}{1-ee}\\
\frac{\mathrm{dd}s}{\mathrm d\sigma^2}
&=-\frac{4ee}{(1-ee)^2}(1-ee\sin P^2)\sin P\\
\mathopen{\Big[}\frac{\mathrm d^3s}{\mathrm d\sigma^3}
&=-2ee\frac{1-ee\sin P^2}{(1-ee)^3\cos P^2}
\{3-ee-(3+13ee)\sin P^2+14ee\sin P^4\}\Big].
\end{aligned}
\]
\noindent Folglich
\[
\sin\varphi=\sin P+\frac{1-ee\sin P^2}{1-ee}(\sin\psi-\sin P)
-\frac{2ee}{(1-ee)^2}(1-ee\sin P^2)\sin P(\sin\psi-\sin P)^2-\ldots
\]

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\textbf{KONFORME PROJEKTION DES SPHÄROIDS AUF DIE KUGEL.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 109}\par\medskip

\noindent [oder]
\[
\begin{gathered}
\sin\varphi-\sin\psi=\frac{ee\cos P^2}{1-ee}(\sin\psi-\sin P)
-\frac{2ee}{(1-ee)^2}(1-ee\sin P^2)\sin P(\sin\psi-\sin P)^2\\
-\left[\frac{ee}{3(1-ee)^3}\,.\,\frac{1-ee\sin P^2}{\cos P^2}
\{3-ee-(3+13ee)\sin P^2+14ee\sin P^4\}(\sin\psi-\sin P)^3\right]\ldots.
\end{gathered}
\]
\noindent Ferner gilt
\[
\cos\psi^2=\cos P^2-2\sin P(\sin\psi-\sin P)-[(\sin\psi-\sin P)^2].
\]
\noindent Also
\[
\begin{aligned}
&\frac{\mathrm d\log n}{\mathrm d\sin\psi}
\left[=\frac{\sin\varphi-\sin\psi}{\cos\psi^2}\right]\\
&=\frac{ee}{1-ee}(\sin\psi-\sin P)-\frac{2e^4\sin P}{(1-ee)^2}(\sin\psi-\sin P)^2
-\frac{e^4(5-ee(3+14\sin P^2))}{3(1-ee)^3}(\sin\psi-\sin P)^3\ldots
\end{aligned}
\]
\noindent und
\[
\begin{aligned}
\log n
&=\frac{ee}{2(1-ee)}(\sin\psi-\sin P)^2
-\frac{2e^4\sin P}{3(1-ee)^2}(\sin\psi-\sin P)^3\ldots\\
&=\alpha(\sin\psi-\sin P)^2-\beta(\sin\psi-\sin P)^3\ldots.
\end{aligned}
\]
\noindent [Für den Abplattungswert \(\frac1{303{,}45..}\) und \(P=51^\circ31'48''{,}70\) gilt]
\[
\begin{array}{@{}r@{\quad}l@{}}
\makebox[25mm][s]{\(\displaystyle\frac{ee}{1-ee}\)\hfill .\hfill .\hfill .\hfill .\hfill .}
&7{,}821\,0885\\[.7ex]
\makebox[25mm][s]{\(\displaystyle\frac{\mathrm{Mod.}}2\)\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}
&9{,}336\,7543\\[.7ex]\hline
\log\alpha=&7{,}157\,8428\\[.5ex]
\makebox[25mm][s]{\(\displaystyle\frac{ee}{1-ee}\)\hfill .\hfill .\hfill .\hfill .\hfill .}
&7{,}821\,0885\\[.7ex]
\makebox[25mm][s]{\(\tfrac43\)\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}
&0{,}124\,9387\\
\makebox[25mm][s]{\(\sin P\)\hfill .\hfill .\hfill .\hfill .\hfill .}
&9{,}893\,7263\\\hline
\log\beta=&4{,}997\,5963
\end{array}
\]
\noindent [also für briggsche Logarithmen]
\[
\log n=0{,}001\,4382.78(\sin\psi-\sin P)^2-0{,}000\,0099.45(\sin\psi-\sin P)^3\ldots.
\]

\begin{center}[3.]\end{center}
Ferner gilt
\[
\begin{aligned}
\frac{\mathrm ds}{\mathrm d\psi}
&=\frac{1-(1+ee)ss+ees^4}{(1-ee)\surd(1-\sigma\sigma)},\\
\frac{\mathrm{dd}s}{\mathrm d\psi^2}
&=\frac{(1-ss)(1-eess)}{(1-ee)^2(1-\sigma\sigma)}
\{(1-ee)\sigma-2(1+ee)s+4ees^3\}
\end{aligned}
\]
\noindent\hfill usw.\hfill\null\par

\par\clearpage
\noindent\makebox[12mm][l]{\fontsize{13}{16}\selectfont 110}\makebox[\dimexpr\linewidth-24mm\relax][c]{\small\textbf{NACHLASS.}}\makebox[12mm][r]{}\par\medskip

\noindent Also für [\(\varphi=\)] \(\psi=P\):
\[
\begin{aligned}
\frac{\mathrm ds}{\mathrm d\psi}
&=\frac{(1-ee\sin P^2)\cos P}{1-ee}\\
\frac{\mathrm{dd}s}{\mathrm d\psi^2}
&=-\frac{(1-ee\sin P^2)\sin P}{(1-ee)^2}(1+3ee-4ee\sin P^2)\\
\mathopen{\Big[}\frac{\mathrm d^3s}{\mathrm d\psi^3}
&=-\frac{(1-ee\sin P^2)\cos P}{(1-ee)^3}
\{1+4ee-e^4-(18ee+14e^4)\sin P^2+28e^4\sin P^4\},
\end{aligned}
\]
\noindent folglich]
\[
\begin{gathered}
\sin\varphi=\sin P+\frac{(1-ee\sin P^2)\cos P}{1-ee}(\psi-P)
-\frac{(1-ee\sin P^2)\sin P}{2(1-ee)^2}(1+3ee-4ee\sin P^2)(\psi-P)^2\\
-\left[\frac{(1-ee\sin P^2)\cos P}{6(1-ee)^3}
\{1+4ee-e^4-(18ee+14e^4)\sin P^2+28e^4\sin P^4\}(\psi-P)^3\right]\ldots.
\end{gathered}
\]
\noindent [Da]
\[
\sin\psi=\sin P+\cos P\,.\,(\psi-P)-\tfrac12\sin P\,.\,(\psi-P)^2
-[\tfrac16\cos P\,.\,(\psi-P)^3]\ldots
\]
\noindent [ist, so wird]
\[
\begin{aligned}
\sin\varphi-\sin\psi&=\frac{ee\cos P^3}{1-ee}(\psi-P)\\
&\quad-\frac{ee}{2(1-ee)^2}\sin P\{5-ee-(5+3ee)\sin P^2+4ee\sin P^4\}(\psi-P)^2\\
&\quad-\Big[\frac{ee}{6(1-ee)^3}\cos P\{7-4ee+e^4-(19+18ee-e^4)\sin P^2\\
&\qquad\qquad\qquad+(46ee+14e^4)\sin P^4-28e^4\sin P^6\}(\psi-P)^3\Big]\ldots.
\end{aligned}
\]
\noindent [Mit]
\[
\cos\psi=\cos P-\sin P\,.\,(\psi-P)-[\tfrac12\cos P\,.\,(\psi-P)^2]\ldots
\]
\noindent [folgt daher]
\[
\begin{aligned}
&\frac{\mathrm d\log n}{\mathrm d\psi}
\left[=\frac{\sin\varphi-\sin\psi}{\cos\psi}\right]\\
&\quad=\frac{ee}{1-ee}\cos P^2\,.\,(\psi-P)
-\tfrac12\frac{ee}{1-ee}\sin P\cos P
\left(3+4\frac{ee}{1-ee}\cos P^2\right)(\psi-P)^2\\
&\qquad-\Big\{\frac{ee}{1-ee}(\tfrac23\cos P^2-\tfrac12\sin P^2)
-\left(\frac{ee}{1-ee}\right)^2(4\sin P^2-\tfrac53\cos P^2)\cos P^2\\
&\qquad\qquad\qquad-\left(\frac{ee}{1-ee}\right)^3
(4\sin P^2-\tfrac23\cos P^2)\cos P^4\Big\}(\psi-P)^3\ldots.
\end{aligned}
\]

\par\clearpage
\noindent\makebox[12mm][l]{}\makebox[\dimexpr\linewidth-24mm\relax][c]{\footnotesize\textbf{KONFORME PROJEKTION DES SPHÄROIDS AUF DIE KUGEL.}}\makebox[12mm][r]{\fontsize{13}{16}\selectfont 111}\par\medskip

\begin{center}[4.]\end{center}
[Man setze
\[
\psi-P=\frac{x\surd(1-ee\sin P^2)}a
\]
\noindent und]
\[
\frac{ee}{1-ee}=h;
\]
\noindent \(x\) [sei] nach Süden positiv.\quad [Dann ergibt sich]
\[
\begin{aligned}
\log n&=\tfrac12h\cos P^2\,\frac{xx(1-ee\sin P^2)}{aa}\\
&\quad+\tfrac12h\sin P\cos P(1+\tfrac43h\cos P^2)
\frac{x^3(1-ee\sin P^2)^{\frac32}}{a^3}\\
&\quad-\{h(\tfrac16\cos P^2-\tfrac18\sin P^2)
-hh(\sin P^2-\tfrac5{12}\cos P^2)\cos P^2\\
&\qquad\qquad-h^3(\sin P^2-\tfrac16\cos P^2)\cos P^4\}
\frac{x^4(1-ee\sin P^2)^2}{a^4}
\end{aligned}
\]
\noindent\hfill usw.\hfill\null\par

\bigskip
\begin{center}[5.]\end{center}
[Ist \(\xi\) der \(x\) entsprechende Wert auf dem Sphäroid, so gilt
\[
\frac{\mathrm d\xi}{\mathrm dx}=\frac1n=1-\log n+\tfrac12(\log n)^2\ldots,
\]
\noindent also, wenn zusätzlich]
\[
r=\frac a{\surd(1-ee\sin P^2)}
\]
\noindent [gesetzt wird:]
\[
\xi=x-\alpha x^3-\beta x^4+\gamma x^5\ldots;
\]
\[
\begin{aligned}
\alpha&=\frac{h\cos P^2}{6rr}\\
\beta&=\frac{h\sin P\cos P}{8r^3}(1+\tfrac43h\cos P^2)\\
\gamma&=\frac1{r^4}\{h(\tfrac1{30}\cos P^2-\tfrac1{40}\sin P^2)
-hh(\tfrac15\sin P^2-\tfrac{13}{120}\cos P^2)\cos P^2\\
&\qquad\qquad-h^3(\tfrac15\sin P^2-\tfrac1{30}\cos P^2)\cos P^4\}.
\end{aligned}
\]
\par
\endgroup

\begingroup
\clearpage
\noindent112\hfill\textsc{Nachlass.}\hfill\mbox{}\par\bigskip
\begin{center}[6.]\end{center}
Zur Berechnung [von $\psi$ oder $\varphi$] kann auch Folgendes dienen, wenn
\[
\varphi=P+\delta
\]
gesetzt wird:
\[
\begin{aligned}
\psi&=P+\frac{1-ee}{1-ee\sin P^2}\delta+\tfrac34\frac{ee(1-ee)\sin2P}{(1-ee\sin P^2)^2}\delta\delta+\text{ etc.}\\[5pt]
&=\varphi-\frac{ee\cos P^2}{1-ee\sin P^2}\delta+\tfrac34\frac{ee(1-ee)\sin2P}{(1-ee\sin P^2)^2}\delta\delta+\text{ etc.};
\end{aligned}
\]
[wenn]
\[
\psi=P+\varepsilon
\]
gesetzt wird:
\[
\varphi=\psi+\frac{ee\cos P^2}{1-ee\sin P^2}\varepsilon-\tfrac34\frac{ee(1-ee\sin P^2)\sin2P}{(1-ee)^2}\varepsilon\varepsilon-\text{ etc.}
\]
\bigskip
\begin{center}[7.]\end{center}
[Setzt man]
\[
\begin{aligned}
e\sin\varphi&=\sin u\\
e\sin P&=\sin U,
\end{aligned}
\]
[so ist auch]
\[
\psi=\varphi-\cos\tfrac12(\varphi+\psi).Ae\log\frac{\operatorname{tang}(45^\circ+\frac12u)}{\operatorname{tang}(45^\circ+\frac12U)}\ldots,
\]
wo
\[
A=\frac{206\,265}{\mathrm{Mod.}}.
\]
[Für den Abplattungswert $\dfrac1{302{,}68}$ ist] $\log Ae=4{,}586\,3052$.

In sehr guter Näherung [ist]
\[
\varphi=\psi+\frac{ee}{1-ee}(\psi-P)\cos(\tfrac14P+\tfrac34\psi)^2,
\]
genauer
\[
\varphi=\psi+\frac{ee}{1-ee}(\psi-P)\cos(\tfrac14P+\tfrac34\varphi)^2,
\]
noch genauer
\[
\varphi=\psi+\frac{ee(\varphi-P)\sqrt[3]{(\cos\frac12(\varphi-P))}.\cos\frac12(\varphi+P)\cos\frac12(\varphi+\psi)}{1-ee\sin\frac12(P+\varphi)^2},
\]
oder noch genauer, wenn der Nenner $=1-ee\sin P\sin\varphi$ [gesetzt wird].
\clearpage
\noindent\mbox{}\hfill{\small\textsc{Konforme Projektion des Sphäroids auf die Kugel.}}\hfill113\par\bigskip
\begin{center}[8.]\end{center}
Wenn
\[
\begin{aligned}
\operatorname{tang}(45^\circ+\tfrac12\psi)&=\operatorname{tang}(45^\circ+\tfrac12\varphi)\left(\frac{1-e\sin\varphi}{1+e\sin\varphi}\right)^{\frac12e}.\left(\frac{1+e\sin P}{1-e\sin P}\right)^{\frac12e}\\
&=\operatorname{tang}(45^\circ+\tfrac12\varphi).e^u
\end{aligned}
\]
gesetzt wird, so ist
\begingroup\footnotesize
\[
\frac{\mathrm d\psi}{\mathrm du}=\left[\cos\psi=\frac{2\operatorname{tang}(45^\circ+\frac12\psi)}{1+\operatorname{tang}(45^\circ+\frac12\psi)^2}=\right]
\frac{\cos\varphi}{1+\sin\varphi.u+\frac12uu+\frac16\sin\varphi.u^3+\frac1{24}u^4+\frac1{120}\sin\varphi.u^5+\cdots}
\]
\par\endgroup
und daraus
\[
\psi=\varphi+\cos\varphi.u-\tfrac12\cos\varphi\sin\varphi.uu-\tfrac16\cos\varphi\cos2\varphi.u^3\ldots.
\]
[Ferner folgt aus
\[
\mathrm du=-\frac{ee\cos\varphi}{1-ee\sin\varphi^2}\mathrm d\varphi=-ee(1+ee\sin\varphi^2+e^4\sin\varphi^4+\cdots)\mathrm d\sin\varphi:\,]
\]
\[
-u=ee(\sin\varphi-\sin P)+\tfrac13e^4(\sin\varphi^3-\sin P^3)+\tfrac15e^6(\sin\varphi^5-\sin P^5)+\cdots
\]
oder, $\sin\varphi=\sin P+x=\sigma$ gesetzt,
\begingroup\small
\[
\begin{aligned}
u&=-eex-\tfrac13e^4(3x\sigma\sigma-3xx\sigma+x^3)-\tfrac15e^6(5x\sigma^4-10xx\sigma^3+10x^3\sigma\sigma-5x^4\sigma+x^5)\ldots\\
&=-\frac{eex}{1-ee\sigma\sigma}-\ldots.
\end{aligned}
\]
\par\endgroup
[Es ist]
\begingroup\small
\[
\begin{aligned}
\frac{\cos\varphi}{\cos\psi}\bigg[&=\frac{1+\operatorname{tang}(45^\circ+\frac12\psi)^2}{.\,2\operatorname{tang}(45^\circ+\frac12\psi)}\cos\varphi=\cos iu+\sin\varphi\frac{\sin iu}{i}\bigg]\\
&=1+\sin\varphi.u+\tfrac12uu+\tfrac16\sin\varphi.u^3+\tfrac1{24}u^4+\tfrac1{120}\sin\varphi.u^5+\cdots,
\end{aligned}
\]
\[
\log\frac{\cos\varphi}{\cos\psi}=\sin\varphi.u+\tfrac12\cos\varphi^2.uu-\tfrac13\cos\varphi^2\sin\varphi.u^3-\cdots
\]
\par\endgroup
[und]
\begingroup\footnotesize
\[
\sin\psi=\GaussSquareBracketPair{\frac{\operatorname{tang}(45^\circ+\frac12\psi)^2-1}{\operatorname{tang}(45^\circ+\frac12\psi)^2+1}=\frac{\sin\varphi\cos iu+\dfrac{\sin iu}{i}}{\cos iu+\sin\varphi\dfrac{\sin iu}{i}}=}
\frac{\sin\varphi+u+\frac12\sin\varphi.uu+\frac16u^3+\cdots}{1+\sin\varphi.u+\frac12uu+\frac16\sin\varphi.u^3+\cdots},
\]
\[
\sin\varphi-\sin\psi=\GaussSquareBracketPair{-\frac{\cos\varphi^2\dfrac{\sin iu}{i}}{\cos iu+\sin\varphi\dfrac{\sin iu}{i}}=}-\cos\varphi^2.
\frac{u+\frac16u^3+\frac1{120}u^5+\cdots}{1+\sin\varphi.u+\frac12uu+\frac16\sin\varphi.u^3+\cdots},
\]
\[
\frac{\sin\varphi-\sin\psi}{\cos\psi}=\left[-\cos\varphi\frac{\sin iu}{i}=\right]-\cos\varphi.(u+\tfrac16u^3+\tfrac1{120}u^5+\cdots)\left[=\frac{\mathrm d\log n}{\mathrm d\psi}\right].
\]
\par\endgroup
\vfill\noindent{\footnotesize IX.}\hfill15\hspace*{2cm}\par
\clearpage
\noindent114\hfill\textsc{Nachlass.}\hfill\mbox{}\par\bigskip
\begin{center}[9.]\end{center}
[Für $P$ (Göttingen) $=51^\circ31'48''{,}70$ und mit dem Abplattungswert $\dfrac1{302{,}68}$ ergibt sich:]
\begin{center}
\begingroup\GaussNewcommand{\arraystretch}{1.45}\setlength{\tabcolsep}{12pt}
\begin{tabular}[t]{|r|r|r|}
\hline
$\varphi$&$\psi-\varphi$&\\\hline\hline
$48^\circ\ 0'$&$+36''{,}365$&\raisebox{-.7\baselineskip}{\small$1{,}888$}\\
$10$&$34{,}477$&\raisebox{-.7\baselineskip}{\small$1{,}870$}\\
$20$&$32{,}607$&\raisebox{-.7\baselineskip}{\small$1{,}854$}\\
$30$&$30{,}753$&\raisebox{-.7\baselineskip}{\small$1{,}837$}\\
$40$&$28{,}916$&\raisebox{-.7\baselineskip}{\small$1{,}820$}\\
$50$&$27{,}096$&\raisebox{-.7\baselineskip}{\small$1{,}803$}\\
$49\quad0$&$25{,}293$&\raisebox{-.7\baselineskip}{\small$1{,}786$}\\
$10$&$23{,}507$&\raisebox{-.7\baselineskip}{\small$1{,}770$}\\
$20$&$21{,}737$&\raisebox{-.7\baselineskip}{\small$1{,}752$}\\
$30$&$19{,}985$&\raisebox{-.7\baselineskip}{\small$1{,}736$}\\
$40$&$18{,}249$&\raisebox{-.7\baselineskip}{\small$1{,}718$}\\
$50$&$16{,}531$&\raisebox{-.7\baselineskip}{\small$1{,}702$}\\
$50\quad0$&$14{,}829$&\raisebox{-.7\baselineskip}{\small$1{,}684$}\\
$10$&$13{,}145$&\raisebox{-.7\baselineskip}{\small$1{,}668$}\\
$20$&$11{,}477$&\raisebox{-.7\baselineskip}{\small$1{,}650$}\\
$30$&$9{,}827$&\raisebox{-.7\baselineskip}{\small$1{,}634$}\\
$40$&$8{,}193$&\raisebox{-.7\baselineskip}{\small$1{,}616$}\\
$50$&$6{,}577$&\raisebox{-.7\baselineskip}{\small$1{,}600$}\\
$51\quad0$&$4{,}977$&\raisebox{-.7\baselineskip}{\small$1{,}583$}\\
$10$&$3{,}394$&\raisebox{-.7\baselineskip}{\small$1{,}566$}\\
$20$&$1{,}828$&\raisebox{-.7\baselineskip}{\small$1{,}549$}\\
$30$&$+0{,}279$&\raisebox{-.7\baselineskip}{\small$1{,}532$}\\
$40$&$-1{,}253$&\raisebox{-.7\baselineskip}{\small$1{,}516$}\\
$50$&$2{,}769$&\raisebox{-.7\baselineskip}{\small$1{,}499$}\\
$52\quad0$&$4{,}268$&
\end{tabular}\qquad
\begin{tabular}[t]{|r|r|r|}
\hline
$\varphi$&$\psi-\varphi$&\\\hline\hline
$52^\circ\ 0'$&$-4''{,}268$&\raisebox{-.7\baselineskip}{\small$1{,}482$}\\
$10$&$5{,}750$&\raisebox{-.7\baselineskip}{\small$1{,}465$}\\
$20$&$7{,}215$&\raisebox{-.7\baselineskip}{\small$1{,}449$}\\
$30$&$8{,}664$&\raisebox{-.7\baselineskip}{\small$1{,}432$}\\
$40$&$10{,}096$&\raisebox{-.7\baselineskip}{\small$1{,}415$}\\
$50$&$11{,}511$&\raisebox{-.7\baselineskip}{\small$1{,}399$}\\
$53\quad0$&$12{,}910$&\raisebox{-.7\baselineskip}{\small$1{,}382$}\\
$10$&$14{,}292$&\raisebox{-.7\baselineskip}{\small$1{,}364$}\\
$20$&$15{,}656$&\raisebox{-.7\baselineskip}{\small$1{,}348$}\\
$30$&$17{,}004$&\raisebox{-.7\baselineskip}{\small$1{,}331$}\\
$40$&$18{,}335$&\raisebox{-.7\baselineskip}{\small$1{,}315$}\\
$50$&$19{,}650$&\raisebox{-.7\baselineskip}{\small$1{,}298$}\\
$54\quad0$&$20{,}948$&\raisebox{-.7\baselineskip}{\small$1{,}282$}\\
$10$&$22{,}230$&\raisebox{-.7\baselineskip}{\small$1{,}265$}\\
$20$&$23{,}495$&\raisebox{-.7\baselineskip}{\small$1{,}248$}\\
$30$&$24{,}743$&\raisebox{-.7\baselineskip}{\small$1{,}232$}\\
$40$&$25{,}975$&\raisebox{-.7\baselineskip}{\small$1{,}215$}\\
$50$&$27{,}190$&\raisebox{-.7\baselineskip}{\small$1{,}198$}\\
$55\quad0$&$-28{,}388$&
\end{tabular}
\par\endgroup
\end{center}
\clearpage
\noindent\mbox{}\hfill{\small\textsc{Konforme Projektion des Sphäroids auf die Kugel.}}\hfill115\par\bigskip
\begin{center}[10.]\end{center}
Die Korrekturen der berechneten Azimute [auf der Kugel] wegen der Elliptizität sind, [wenn]
\[
\begin{array}{rccl}
\text{beim ersten Punkt:}&(\varphi-\psi)\sin\zeta&=&a\\
\text{in der Mitte:}&\text{»}&=&b\\
\text{beim zweiten Punkt:}&\text{»}&=&c
\end{array}
\]
[und]
\[
s=\text{ganzer Bogen [sowie $\zeta$ dessen südwestliches Azimut ist],}
\]
\[
\begin{array}{rl}
\text{am ersten Punkt:}&(\tfrac13b+\tfrac16a)s\\
\text{»\quad zweiten\quad »\quad :}&-(\tfrac13b+\tfrac16c)s.
\end{array}
\]
Zum \textls[120]{beobachteten} [Azimut] kommt [also] hinzu
\[
\begin{array}{rl}
\text{[am ersten Punkt:]}&-(\tfrac13b+\tfrac16a)s\\
\text{[ »\quad zweiten\quad »\quad :]}&+(\tfrac13b+\tfrac16c)s.
\end{array}
\]
\begin{center}\rule{.18\textwidth}{.4pt}\par\vspace{12mm}\textsc{Bemerkungen.}\end{center}
\begingroup\small
Die vorstehenden Formeln für die konforme Übertragung des Erdellipsoids auf die Kugel und im Wesentlichen auch die unter [II] und [III] folgenden Übertragungsformeln von der Kugel auf die Ebene sind zur selben Zeit entstanden wie die Formeln zur konformen Darstellung des Ellipsoids in der Ebene, die dann bei der hannoverschen Gradmessung und Landesvermessung verwendet wurden. Sie dürften demnach gegen Ende des zweiten Jahrzehnts des vorigen Jahrhunderts entstanden sein. Die Übertragung des Rotationsellipsoids auf die Kugel, wie sie hier gegeben ist und auf Art.~13 der »Allgemeinen Auflösung der Aufgabe, die Theile einer gegebenen Fläche auf einer andern gegebenen Fläche so abzubilden etc.« beruht, wurde später durch die in den »Untersuchungen über Gegenstände der höhern Geodäsie, 1844« mitgeteilte zweite Darstellung abgelöst, die --- wie \textsc{Gauss} selbst sagt (Band IV, S.~262) --- für geodätische Anwendungen noch viel besser geeignet ist.

Die Aufzeichnungen [1], [6], [10] sowie [1], S.~117, bei der stereografischen Projektion und [1], S.~123, bei der Mercatorprojektion folgen in demselben Notizbuch unmittelbar aufeinander.

Die Notizen [2], [3], [7], [8] und [9] finden sich verstreut zwischen Formeln zur konformen Darstellung des Erdellipsoids in der Ebene in einem anderen Notizbuch; [4] und [5] stehen auf einzelnen Blättern zwischen Zahlenrechnungen.
\par\endgroup
\vfill\hfill$15^*$\hspace*{2cm}\par
\clearpage
\noindent116\hfill{\footnotesize\textsc{Bemerkungen.\quad Konforme Projektion des Sphäroids auf die Kugel.}}\par\medskip
\begingroup\small
In [3] ist im Original in der Formel für $\dfrac{\mathrm d\log n}{\mathrm d\psi}$ in dem mit $(\psi-P)^3$ multiplizierten Glied $\tfrac23\cos P^2+\tfrac12\sin P^2$ anstelle von $\tfrac23\cos P^2-\tfrac12\sin P^2$ angegeben; dementsprechend steht auch in der Formel für $\log n$ unter [4] im letzten Glied $\tfrac16\cos P^2+\tfrac18\sin P^2$ anstelle von $\tfrac16\cos P^2-\tfrac18\sin P^2$ und in dem Ausdruck für $\gamma$ unter [5] $\tfrac1{30}\cos P^2+\tfrac1{40}\sin P^2$ anstelle von $\tfrac1{30}\cos P^2-\tfrac1{40}\sin P^2$.

In den Formeln für $\psi$ und $\varphi$ unter [6] hat \textsc{Gauss} in den letzten Gliedern anstelle des Faktors $\tfrac34$ den Faktor $\tfrac14$; bei der Formel $\psi=\varphi-(1)\delta+(2)\delta\delta$ des Beispiels auf S.~119 ist daher (und auch wegen eines kleinen Rechenfehlers) $\log(2)=1{,}86733-10$, wie im Original angegeben, durch $\log(2)=2{,}35885-10$ ersetzt worden.

Die Unterschiede $\psi_1$ und $\psi_2$ zwischen den Azimuten des Bildes der geodätischen Linie des Sphäroids und den Azimuten des größten Kreises auf der Kugel, Art.~[10], ergeben sich nach Band IV, S.~278 u.~f., aus den Gleichungen:
\[
\begin{aligned}
\psi_1&=\tfrac12l_1s+\tfrac16\lambda ss\ldots\\
\psi_2&=-\tfrac12l_1s-\tfrac13\lambda ss\ldots\\
&=-\tfrac12l_2s+\tfrac16\lambda ss\ldots;
\end{aligned}
\]
$l_1$ und $l_2$ sind die Werte von $l=\dfrac{\mathrm dn}{n\,\mathrm d\psi}\sin\zeta$ am Anfangs- und Endpunkt der geodätischen Linie. Ist $l_m$ der Wert von $l$ in der Mitte, so ist
\[
l_m=l_1+\lambda\frac s2\ldots=l_2-\lambda\frac s2\ldots.
\]
Also wird
\[
\psi_1=(\tfrac16l_1+\tfrac13l_m)s\ldots,\qquad\psi_2=-(\tfrac16l_2+\tfrac13l_m)s\ldots.
\]
Nach [1], S.~108, ist $l=\dfrac{\sin\varphi-\sin\psi}{\cos\psi}\sin\zeta=(\varphi-\psi)\sin\zeta-\ldots.$\par
\noindent\hfill\textsc{Krüger, Börsch.}\par
\par\endgroup
\vfill\begin{center}\rule{.24\textwidth}{.4pt}\end{center}
\clearpage
\begin{center}
[II.]\par\bigskip
{\large [STEREOGRAFISCHE PROJEKTION DER KUGEL\\AUF DIE EBENE.]}\par\bigskip
\rule{.1\textwidth}{.4pt}\par\bigskip
[1.]
\end{center}
Wird nun die Kugel durch \textls[110]{stereografische} Projektion auf die Ebene abgebildet, so ergibt sich die Lage des Ortes, dessen Abszisse und Ordinate $x$, $y$ [sind], wie folgt. Man setze
\[
\begin{aligned}
2r\operatorname{tang}(45^\circ-\tfrac12P)+x&=A\cos\alpha&\qquad y&=A\sin\alpha\\
2r\operatorname{tang}(45^\circ+\tfrac12P)-x&=B\cos\beta&y&=B\sin\beta.
\end{aligned}
\]
[$x$ ist nach Süden positiv. $P$ ist die geografische Breite des Zentralpunkts. Sind $n$ und $s$ die Projektionen der beiden Pole und ist $q$ die Projektion eines beliebigen Punkts mit der Breite $\psi$ und der Länge $\lambda$, so gilt $nq=A$ und $sq=B$; $\alpha$ und $\beta$ sind die Winkel, die $A$ und $B$ mit der $x$-Achse bilden.] Dann ist die Länge des Ortes $=\alpha+\beta$ [und zwar wächst die Länge mit $y$]; und die Breite ergibt sich aus
\[
\operatorname{tang}(45^\circ+\tfrac12\psi)=\frac BA\operatorname{tang}(45^\circ-\tfrac12P).
\]
[Ferner ist]
\[
x+y\operatorname{tang}\tfrac12(\alpha-\beta)=2r\operatorname{tang}\tfrac12(P-\psi).
\]
[Die] Neigung des Meridians des Ortes gegen die Abszissenachse [ist] $\alpha-\beta$.
\begin{center}Beispiel.\end{center}
Es sei $P$ [Marseille] $=43^\circ17'50''{,}1$; [die Koordinaten der] Insel Planier [sind]:
\[
x=+5628{,}56\ \text{Tois.}\qquad y=+5679{,}67\ \text{Tois.}
\]
\clearpage
\noindent118\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
[Für die Berechnung von $r$ ist der Abplattungswert $\tfrac1{310}$, vgl. S.~68, verwendet worden.]
\begin{center}
\begingroup\fontsize{8}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.4}
\begin{tabular}{@{}r@{ }r@{\quad}r@{ }r@{\quad}l@{}}
$a\ \text{(in Toisen)} .\,.\,.\,.\,.\,.$&$6{,}514\,7609$&$y.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$3{,}754\,3231$&\\
$\sqrt{(1-ee\sin P^2)}.\,.\,.\,.$&$\underline{9{,}999\,3412}$&$A\cos\alpha.\,.\,.\,.\,.\,.$&$6{,}452\,5266$&$\alpha=6'53''{,}258$\\
$r.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$6{,}515\,4197$&$B\cos\beta.\,.\,.\,.\,.\,.$&$7{,}181\,0749$&$\underline{\beta=1\ 17{,}210}$\\\cline{3-4}
$2r.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$6{,}816\,4497$&$\dfrac BA.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$0{,}728\,5474$&$\lambda=8'10''{,}468$\\
$\operatorname{tang}(45^\circ+\tfrac12P).\,.\,.\,.$&$0{,}364\,7863$&$\operatorname{tang}(45^\circ+\tfrac12P).\,.\,.$&$\underline{0{,}364\,7863}$&\\
$2r\operatorname{tang}(45^\circ-\tfrac12P)=$&$2\,829\,199$&$\operatorname{tang}(45^\circ+\tfrac12\psi).\,.\,.$&$0{,}363\,7611$&\\
$2r\operatorname{tang}(45^\circ+\tfrac12P)=$&$15\,178\,749$&$45^\circ+\tfrac12\psi=$&$66^\circ35'57''{,}71$&\\
$x=$&$5628{,}56$&$\psi=$&$43\ 11\ 55{,}42.$&
\end{tabular}\par\endgroup
\end{center}
Für die Umkehraufgabe dient die Formel
\[
x+iy=2r\frac{\cos\frac12\lambda\sin\frac12(P-\psi)-i\sin\frac12\lambda\cos\frac12(P+\psi)}{\cos\frac12\lambda\cos\frac12(P-\psi)+i\sin\frac12\lambda\sin\frac12(P+\psi)}.
\]
[Dabei ist $\lambda$ nach Osten positiv. Wie vorher ist $x$ nach Süden, $y$ dagegen nach Westen positiv. Ist das nordöstliche Azimut des durch den Anfangspunkt und den Ort $(\psi,\lambda)$ verlaufenden größten Kreises am Anfangspunkt $=T$ und am Ort $=T'$, so ist
\[
\begin{aligned}
\cos\tfrac12(T'+T)\sin\tfrac12\Delta&=\sin\tfrac12(\psi-P)\cos\tfrac12\lambda\\
\sin\tfrac12(T'+T)\sin\tfrac12\Delta&=\cos\tfrac12(\psi+P)\sin\tfrac12\lambda\\
\cos\tfrac12(T'-T)\cos\tfrac12\Delta&=\cos\tfrac12(\psi-P)\cos\tfrac12\lambda\\
\sin\tfrac12(T'-T)\cos\tfrac12\Delta&=\sin\tfrac12(\psi+P)\sin\tfrac12\lambda.
\end{aligned}
\]
Damit wird
\[
x+iy=-2re^{iT}\operatorname{tang}\tfrac12\Delta,
\]
also
\[
x=-2r\operatorname{tang}\frac\Delta2\cos T\qquad y=-2r\operatorname{tang}\frac\Delta2\sin T.\,]
\]
\begin{center}[Beispiel.]\end{center}
\[
\begin{array}{rcl@{\qquad}rl}
\text{Göttingen:}&P=&51^\circ31'55''&\text{Länge}=&27^\circ35'45''\\
\text{Brocken:}&\varphi=&51\ 48\ 12&&\underline{28\ 17\ 1}\\
&&&\lambda=&+41'16''
\end{array}
\]
[Zunächst hat man nach [7], S.~112, und für den Abplattungswert $\tfrac1{310}$]
\clearpage
\noindent\mbox{}\hfill{\small\textsc{Stereografische Projektion der Kugel auf die Ebene.}}\hfill119\par\medskip
\begin{center}
\begingroup\fontsize{8}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.4}
\begin{tabular}{@{}r@{ }r@{\quad}r@{ }r@{\quad}l@{}}
$\sin P.\,.\,.$&$9{,}893\,7368$&$\sin\varphi.\,.\,.$&$9{,}895\,3633$&[Man hat auch:]\\
$e.\,.\,.\,.\,.\,.$&$8{,}904\,4836$&$e.\,.\,.\,.\,.\,.$&$8{,}904\,4836$&$\varphi=P+\delta$\\
$U=$&$3^\circ36'9''{,}755$&$u=$&$3^\circ36'58''{,}484$&$\psi=\varphi-(1)\delta+(2)\delta\delta$\\
$\operatorname{tang}(45^\circ+\tfrac12U).\,.\,.$&$0{,}027\,3261$&&&$(1).\,.\,. 7{,}39837-10$\\
$\operatorname{tang}(45^\circ+\tfrac12u).\,.\,.\,.$&$\underline{0{,}027\,4289}$&&&$(2).\,.\,. 2{,}35885-10$\\
&$0{,}000\,1028$&$1028.\,.\,.\,.\,.\,.\,.\,.$&$3{,}01199$&\\
&&$e.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$8{,}90448$&$[\delta=977''$\\
&&$\dfrac{206\,265}{\mathrm{Mod.}\,10^7}\cos\varphi.\,.\,.$&$\underline{8{,}46788}$&$\psi=\varphi-2''{,}42]$\\
&&$\varphi-\psi.\,.\,.\,.\,.\,.\,.\,.$&$0{,}38435$&\\
&&\multicolumn{2}{c}{$\varphi-\psi=2''{,}42$}&$\psi=51^\circ48'9''{,}58$
\end{tabular}\par\endgroup
\end{center}
\begin{center}
\begingroup\fontsize{8}{11}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.4}
\begin{tabular}{@{}r@{ }r@{\quad}r@{ }r@{\quad}l@{}}
$\sin\tfrac12(\psi-P).\,.\,.\,.$&$7{,}37336$&$\cos\tfrac12(\psi+P).\,.\,.\,.$&$9{,}79255$&$\tfrac12(T'+T)=57^\circ36'\ 0''$\\
$\cos\tfrac12\lambda.\,.\,.\,.\,.\,.\,.\,.$&$9{,}99999$&$\sin\tfrac12\lambda.\,.\,.\,.\,.\,.\,.\,.\,.$&$7{,}77829$&$\tfrac12(T'-T)=\phantom{5}0\ 16\ 11$\\
$\cos\tfrac12(\psi-P).\,.\,.$&$0{,}00000$&$\sin\tfrac12(\psi+P).\,.\,.\,.$&$9{,}89455$&$T=57\ 19\ 49$\\\cline{1-2}\cline{3-4}
$\sin\tfrac12\lambda\cos\tfrac12(\psi+P).\,.$&$7{,}57084$&$\sin\tfrac12\lambda\sin\tfrac12(\psi+P).\,.$&$7{,}67284$&\\
$\cos\tfrac12\lambda\sin\tfrac12(\psi-P).\,.$&$\underline{7{,}37335}$&$\cos\mathord{|}\tfrac12\lambda\cos\tfrac12(\psi-P).\,.$&$\underline{9{,}99999}$&\\
$[\operatorname{tang}\tfrac12(T'+T).\,.\,.\,.$&$0{,}19749$&$\operatorname{tang}\tfrac12(T'-T).\,.\,.\,.\,.$&$7{,}67285]$&\\
$\sin\tfrac12(T'+T).\,.\,.\,.\,.\,.$&$9{,}92651$&$\cos\tfrac12(T'-T).\,.\,.\,.\,.$&$0{,}00000$&\\
$\sin\tfrac12\Delta.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$7{,}64433$&$\cos\tfrac12\Delta.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$9{,}99999$&
\end{tabular}\par\endgroup
\end{center}
\begin{center}
\begingroup\small\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{r@{ }r@{\qquad}l}
$2a.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$7{,}105\,6109$&\\
$\cos U.\,.\,.\,.\,.\,.\,.$&$\underline{9{,}999\,1408}$&\\
$2r.\,.\,.\,.\,.\,.\,.\,.\,.\,.$&$7{,}106\,4701$&\\
$\operatorname{tang}\tfrac12\Delta.\,.\,.\,.\,.$&$\underline{7{,}64434}$&\\
$2r\operatorname{tang}\tfrac12\Delta.\,.\,.$&$4{,}75081$&$56339\ \mathrm m=\sqrt{(xx+yy)}$\\
$\cos T.\,.\,.\,.\,.\,.\,.$&$9{,}73223$&$-30411\ \text{»}=x$\\
$\sin T.\,.\,.\,.\,.\,.\,.\,.$&$9{,}92521$&$-47427\ \text{»}=y.$
\end{tabular}\par\endgroup
\end{center}
Der doppelte Hilfswinkel des Nenners [nämlich $\tfrac12(T'-T)$] ergibt die Konvergenz der Meridiane oder den obigen Winkel $\alpha-\beta$, hier $32'22''$.

Schließlich ergibt sich die Korrektur des Azimuts des Ortes $x'$, $y'$, vom Ort $x$, $y$ aus gesehen und geradlinig berechnet, aus der Formel:
\[
\operatorname{tang}\mathrm{Corr.}=\frac{x'y-xy'}{4rr+xx'+yy'}\quad\text{genau}\quad=\frac{\dfrac{2rd}{\operatorname{tang}\frac12\delta}\sin\mathrm{Corr.}}{\dfrac{2rd}{\operatorname{tang}\frac12\delta}\cos\mathrm{Corr.}},
\]
\clearpage
\noindent120\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
wenn
\[
\begin{array}{rcccl}
d&\text{die}&\text{Entfernung}&\text{in der Ebene}&\\
\delta&\text{»}&\text{»}&\text{auf der Kugel}&\text{[ist].}
\end{array}
\]
\bigskip
\begin{center}
[2.]\par\medskip
Die stereografische Projektion auf den Horizont eines Ortes,\\dessen Polhöhe $B$ [und dessen] Länge $0$ [ist].
\end{center}
Die Polhöhe des abzubildenden Ortes [sei] $\beta$, [seine] Länge $\lambda$. [Dann ist]
\[
\begin{aligned}
\text{seine Projektion, nördlich:}\quad&\frac{\sin\beta\cos B-\cos\beta\sin B\cos\lambda}{1+\sin B\sin\beta+\cos B\cos\beta\cos\lambda}=y\\[6pt]
\text{östlich:}\quad&\frac{\cos\beta\sin\lambda}{1+\sin B\sin\beta+\cos B\cos\beta\cos\lambda}=x
\end{aligned}
\]
[wenn der Durchmesser der Kugel $=1$ angenommen wird].

Oder
\[
x=\frac{\cos\beta\sin\lambda}{1+\cos\frac12\lambda^2\cos(\beta-B)-\sin\frac12\lambda^2\cos(\beta+B)}
\]
\[
\begin{aligned}
y&=\frac{\cos\frac12\lambda^2\sin(\beta-B)+\sin\frac12\lambda^2\sin(\beta+B)}{1+\cos\frac12\lambda^2\cos(\beta-B)-\sin\frac12\lambda^2\cos(\beta+B)}\\[6pt]
&=\frac{\dfrac1{\cos B}(\sin B+\sin\beta)}{\mathrm{Denomin.}}-\operatorname{tang}B.
\end{aligned}
\]
Der gemeinsame Nenner [ist auch]
\[
=2\cos\tfrac12\lambda^2\cos\tfrac12(\beta-B)^2+2\sin\tfrac12\lambda^2\sin\tfrac12(\beta+B)^2.
\]
1) Die Meridiane werden zu Kreisen mit dem Radius $\dfrac1{\sin\lambda\cos B}$ und dem Mittelpunkt:
\[
\begin{aligned}
y&=-\operatorname{tang}B\\
x&=\frac1{\cos B\operatorname{tang}\lambda}.
\end{aligned}
\]
\bigskip
2) Die Parallelkreise werden zu Kreisen mit dem Radius
\[
\tfrac12\operatorname{cotang}\tfrac12(\beta+B)-\tfrac12\operatorname{tang}\tfrac12(\beta-B)
\]
und dem Mittelpunkt:
\[
\begin{aligned}
y&=\tfrac12\operatorname{cotang}\tfrac12(\beta+B)+\tfrac12\operatorname{tang}\tfrac12(\beta-B)\\
x&=0.
\end{aligned}
\]
\clearpage
\noindent\mbox{}\hfill{\small\textsc{Stereografische Projektion der Kugel auf die Ebene.}}\hfill121\par\bigskip
\begin{center}[3.]\end{center}
[Es sei]
\[
\begin{gathered}
\left.\begin{array}{ll}
2p\, .\, .\, .\, .&\text{Polardistanz}\\
\lambda\, .\, .\, .\, .\, .&\text{Länge}
\end{array}\right\}\ \text{[eines beliebigen Punktes auf der Kugel]}\\[5pt]
2q\, .\, .\, .\, .\ \text{Polardistanz des Zentralpunkts;}
\end{gathered}
\]
[Ferner sei in der Ebene die $x$-Achse das Bild des Anfangsmeridians; ihre positive Richtung weist nach Süden. Die Ordinate $y$ hat dasselbe Vorzeichen wie $\lambda$.

Wenn der Durchmesser der Kugel $=1$ ist, so wird]
\[
x+iy=\frac{\operatorname{tang}p(\cos\lambda+i\sin\lambda)-\operatorname{tang}q}{1+\operatorname{tang}q\operatorname{tang}p(\cos\lambda+i\sin\lambda)}.
\]
[Man setze]
\[
\begin{aligned}
\cos\lambda\operatorname{tang}p-\operatorname{tang}q&=a\cos A\\
\sin\lambda\operatorname{tang}p&=a\sin A\\
1+\operatorname{tang}q\operatorname{tang}p\cos\lambda&=b\cos B\\
\operatorname{tang}q\operatorname{tang}p\sin\lambda&=b\sin B.
\end{aligned}
\]
[Dann wird]
\[
x+iy=\frac ab\{\cos(A-B)+i\sin(A-B)\}.
\]
Noch einfacher
\[
x+iy=\frac{\sin(p-q)\cos\frac12\lambda+i\sin(p+q)\sin\frac12\lambda}{\cos(p-q)\cos\frac12\lambda-i\cos(p+q)\sin\frac12\lambda}.
\]
\begin{center}\rule{.18\textwidth}{.4pt}\par\vspace{10mm}\textsc{Bemerkungen.}\end{center}
\begingroup\small
Wie schon auf S.~115 erwähnt, ist die Notiz [1] in einem Notizbuch enthalten; in den Zahlenbeispielen wurden die Bezeichnungen ergänzt und einige kleine Rechenungenauigkeiten beseitigt. Die Azimutreduktion am Schluss dieser Notiz lässt sich wie folgt herleiten. Es sei $x$ nach Süden positiv, und $y$ habe dasselbe Vorzeichen wie $\lambda$. Dann ist
\[
x=-2r\operatorname{tang}\frac\Delta2\cos T=-\rho\cos T,\qquad y=2r\operatorname{tang}\frac\Delta2\sin T=\rho\sin T,
\]
wobei also $\Delta$ der Großkreisbogen ist, der den abzubildenden Punkt mit dem Zentralpunkt verbindet, und
\par\endgroup
\vfill\noindent{\footnotesize IX.}\hfill16\hspace*{2cm}\par
\endgroup

\begingroup
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 122}\hfill{\fontsize{8}{10}\selectfont\textbf{BEMERKUNGEN.\quad STEREOGRAFISCHE PROJEKTION DER KUGEL AUF DIE EBENE.}}\hfill\null\par\medskip

{\small
\noindent \(T\) den Azimut von \(\Delta\) bezeichnet. Ist nun \(\zeta_1\) der Winkel zwischen
\(\Delta_1\) und dem Großkreisbogen \(\delta\), der \((\Delta_1,T_1)\) und
\((\Delta_2,T_2)\) verbindet, und \(z_1\) der Winkel zwischen \(\rho_1\) und \(d\),
so ist \(-(\zeta_1-z_1)\) die Reduktion des sphärischen auf den ebenen Azimut.
Beim Übergang von der positiven \(x\)-Achse zur positiven \(y\)-Achse wächst dabei
der Azimut. Setzt man nun zum Beispiel in die Gleichung
\[
\sin(\zeta_1-z_1)=\sin z_1(\sin\zeta_1\operatorname{cotang}z_1-\cos\zeta_1):
\]
\[
\begin{alignedat}{2}
\sin z_1&=\frac1{2r\operatorname{tang}\dfrac{\Delta_1}2\,.\,d}(x_1y_2-x_2y_1),
&\qquad\operatorname{cotang}z_1&=\frac{\rho_1-\rho_2\cos(T_2-T_1)}{\rho_2\sin(T_2-T_1)}\\
\sin\zeta_1&=\frac{\sin(T_2-T_1)\sin\Delta_2}{\sin\delta},
&\cos\zeta_1&=\frac{\cos\Delta_2-\cos\delta\cos\Delta_1}{\sin\delta\sin T_1},
\end{alignedat}
\]
\noindent so erhält man mit
\(\sin\Delta_1\sin\Delta_2\cos(T_2-T_1)=\cos\delta-\cos\Delta_1\cos\Delta_2\):
\[
-\sin(\zeta_1-z_1)=\frac1{2rd}\operatorname{tang}\frac{\delta}2\,.\,(x_2y_1-x_1y_2).
\]
Die Notiz [2] hat \textsc{Gauss} auf das letzte Blatt seines Exemplars des
»Lehrbegriffs der gesammten Mathematik. Aufgesetzt von \textsc{Wencesl.\ Joh.\ Gust.\
Karsten} etc. Der siebente Theil: Die Optik und Perspectiv. Greifswald, 1775«
eingetragen. \textsc{Gauss} hat sie mit der Überschrift »ad pag.\ 718« versehen.
\par\noindent [3] findet sich auf dem letzten Blatt des \textsc{Gauss}schen Exemplars
der »Beyträge zum Gebrauche der Mathematik etc. von \textsc{J.\ H.\ Lambert.}
Dritter Theil. Berlin, 1772.«
\par
\noindent\hfill\textsc{Krüger, Börsch.}\hspace*{.06\linewidth}\par}
\vspace{2\baselineskip}
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}

\par\clearpage

\thispagestyle{empty}
\vspace*{4\baselineskip}
\begin{center}
{\large [III.]}\par\bigskip
{\Large [ÜBERTRAGUNG DER KUGEL AUF DIE EBENE\\
DURCH MERCATORS PROJEKTION.]}\par\bigskip
\rule{.09\linewidth}{.4pt}\par\bigskip
[1.]
\end{center}
Erstreckt sich die Vermessung hauptsächlich entlang des Meridians und nur
wenig nach Osten und Westen, so ist \textsc{Mercators} Projektion zweckmäßiger,
wenn der Meridian als Hauptkreis betrachtet wird.

Die Hauptaufgaben sind hier die folgenden.

[Es sei
\begin{quote}
\setlength{\tabcolsep}{0pt}
\begin{tabular}{@{}lp{.82\linewidth}@{}}
\(r\)\enspace.\,.\,.\,.\,.\,. & Radius der Kugel\\
\(P\)\enspace.\,.\,.\,.\,. & geografische Breite des Anfangspunkts auf dem Hauptmeridian\\
\(\psi,\lambda\)\,.\,.\,.\,. & geografische Breite und Länge eines beliebigen Punkts der
Kugeloberfläche, dessen rechtwinklige sphärische Koordinaten \(X,Y\) sind\\
\(x,y\)\enspace.\,.\,. & rechtwinklige Koordinaten des entsprechenden Punkts in der Ebene.
\(x\) ist nach Süden positiv, \(y\) wächst mit dem Längenunterschied \(\lambda\).
\quad \(X=\frac xr,\ \operatorname{tang}(45^\circ+\tfrac12Y)=e^{\frac yr}\).]
\end{tabular}
\end{quote}
I.\quad Korrektur der berechneten Linienrichtung:
\[
\frac{(x'-x)(y'+2y)}{6rr}.
\]
\noindent\hfill \(16^{*}\)\hspace*{.14\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 124}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

II.\quad Wahre Entfernung:
\[
\surd\left\{\left((x'-x)^2+(y'-y)^2\right)
 \left(1-\tfrac16\frac{yy+yy'+y'y'}{rr}\right)\right\}.
\]
III.\quad Geografische Lage:
\[
\begin{aligned}
\operatorname{tang}\lambda&=\frac{y\left(1+\dfrac{yy}{6rr}\right)}{r\cos\left(P-\dfrac xr\right)}\\
\operatorname{tang}\text{Meridiankonv.}
 &=\frac yr\left(1-\frac{yy}{3rr}\right)\operatorname{tang}\left(P-\frac xr\right)\\
\sin\text{Meridiankonv.}&=\sin\lambda\sin\left(P-\frac xr\right)\\
\operatorname{tang}\tfrac12\left(P-\frac xr-\psi\right)
 &=\tfrac12\frac yr\left(1-\frac{yy}{12rr}\right)\operatorname{tang}\tfrac12
 \text{Meridiankonv.}
\end{aligned}
\]
IV.\quad Die Umkehraufgabe:
\[
\begin{aligned}
y&=r\sin\lambda\cos\psi\,.\,\left(1+\frac{yy}{3rr}\right)\\
\sin\text{Meridiankonv.}&=\frac yr\left(1+\frac{yy}{6rr}\right)\operatorname{tang}\psi\\
 &=\sin\lambda\sin\psi\,.\,\left(1+\frac{yy}{2rr}\right)\\
\operatorname{tang}\text{Meridiankonv.}&=\operatorname{tang}\lambda\sin\psi.
\end{aligned}
\]

\begin{center}[2.]\end{center}
Konvergenz der Meridiane \(=c\).
\[
\begin{aligned}
\operatorname{tang}Y&=\frac yr+\tfrac16\left(\frac yr\right)^3+
 \tfrac1{120}\left(\frac yr\right)^5\ldots\\
\sec Y&=1+\tfrac12\frac{yy}{rr}+\tfrac1{24}\left(\frac yr\right)^4\ldots\\
\sin Y&=\frac yr-\tfrac13\left(\frac yr\right)^3+
 \left[\tfrac2{15}\left(\frac yr\right)^5\right]\ldots\\
\operatorname{tang}\lambda&=
 \frac{\dfrac yr+\tfrac16\left(\dfrac yr\right)^3+\tfrac1{120}\left(\dfrac yr\right)^5\ldots}
 {\cos\left(P-\dfrac xr\right)}\\
\operatorname{tang}c&=\operatorname{tang}\left(P-\frac xr\right)\,.\,
 \left(\frac yr-\tfrac13\left(\frac yr\right)^3+\tfrac2{15}\left(\frac yr\right)^5\ldots\right)\\
\sin c&=\sin\lambda\sin\left(P-\frac xr\right).
\end{aligned}
\]
\noindent [Setzt man]
\[
P-\frac xr-\psi=R,
\]

\par\clearpage
\noindent\null\hfill{\fontsize{8}{10}\selectfont\textbf{ÜBERTRAGUNG DER KUGEL AUF DIE EBENE DURCH MERCATORS PROJEKTION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 125}\par\medskip

\noindent [so ergibt sich]
\[
\begin{aligned}
\sin\tfrac12R
 &=\frac{\sin\tfrac12 c}{\cos\tfrac12\lambda}\,.\,\tfrac12\frac yr
 \left(1-\tfrac5{24}\frac{yy}{rr}+\tfrac{121}{1920}\left(\frac yr\right)^4\ldots\right)\\
\cos\tfrac12R
 &=\frac{\cos\tfrac12 c}{\cos\tfrac12\lambda}
 \left(1-\tfrac18\frac{yy}{rr}+\tfrac{17}{384}\left(\frac yr\right)^4\ldots\right)\\
\operatorname{tang}\tfrac12R
 &=\operatorname{tang}\tfrac12c\,.\,\tfrac12\frac yr
 \left(1-\tfrac1{12}\frac{yy}{rr}+\tfrac1{120}\left(\frac yr\right)^4\ldots\right)\\
 &=\operatorname{tang}\tfrac12Y^2\operatorname{tang}\left(P-\frac xr-\tfrac12R\right)\\
\sin R&=\frac{\sin c}{\cos\tfrac12\lambda^2}\,.\,\tfrac12\frac yr
 \left(1-\tfrac13\frac{yy}{rr}+\tfrac2{15}\left(\frac yr\right)^4\ldots\right)\\
 &=\tfrac12\frac{\sin c\operatorname{tang}c}{\cos\tfrac12\lambda^2}
 \operatorname{cotang}\left(P-\frac xr\right)\\
 &=\operatorname{tang}\tfrac12\lambda\operatorname{tang}c\cos\left(P-\frac xr\right)\\
 &=\frac{\sin\tfrac12\lambda^2\sin2\left(P-\dfrac xr\right)}{\cos c}\\
 &=\tfrac12\left(\frac{yy}{rr}\ldots\right)\operatorname{tang}\left(P-\frac xr\right)
\end{aligned}
\]
\[
R=\tfrac12\frac{yy}{rr}\operatorname{tang}\left(P-\frac xr\right)
 -\left(\frac yr\right)^4\left(\tfrac18\operatorname{tang}\left(P-\frac xr\right)^2+\tfrac5{24}\right)\ldots;
\]
\noindent [für \(r=1\) gilt]
\[
\frac{\partial R}{\partial y}=
\frac{\sin(P-x)\,.\,(y-\tfrac13y^3+\tfrac2{15}y^5\ldots)}
{\surd(\cos(P-x)^2+yy+\tfrac13y^4+\tfrac2{45}y^6\ldots)}.
\]

\begin{center}
[3.]\par\medskip
Hilfstafel für \(\log\sec Y\).
\end{center}
Für \(r=1\) ergibt sich [der Logarithmus des Maßstabsfaktors]
\[
\log\sec Y=\tfrac12 yy-\tfrac1{12}y^4+\tfrac1{45}y^6-\tfrac{17}{2520}y^8\ldots.
\]
Beim Wert von \(r\) für Göttingen [mit \(P=51^\circ31^{\prime}48^{\prime\prime}{,}70\)
und der Abplattung \(\frac1{302{,}68}\) ergibt sich aus
\(r=\frac a{\surd(1-ee\sin P^2)}\): \(\log r=6{,}805\,4777\)] lauten
die [Briggs'schen] Logarithmen der Koeffizienten auf 7 Dezimalstellen:
\[
2{,}725\,7989-10\qquad 8{,}336\,6923-30\qquad
4{,}151\,7056-40\qquad 0{,}023\,0111-50.
\]
[Damit wurde die Tabelle auf der nächsten Seite berechnet.]

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 126}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\vspace{2.4\baselineskip}
{\small
\setlength{\tabcolsep}{6pt}
\GaussNewcommand{\arraystretch}{1.12}
\noindent\makebox[\linewidth][c]{%
\begin{tabular}{|r|r|r||r|r|r||r|r|r|}
\hline
\multicolumn{1}{|c|}{\llap{[\hspace{1.15em}}\(y\)} & \raisebox{0pt}[\dimexpr\height+2pt\relax]{\shortstack{\(\log\sec Y\)\\in Einh.\\d. 7. Dez.}} &
\multicolumn{1}{c||}{diff.} &
\multicolumn{1}{c|}{\(y\)} & \raisebox{0pt}[\dimexpr\height+2pt\relax]{\shortstack{\(\log\sec Y\)\\in Einh.\\d. 7. Dez.}} &
\multicolumn{1}{c||}{diff.} &
\multicolumn{1}{c|}{\(y\)} & \raisebox{0pt}[\dimexpr\height+2pt\relax]{\shortstack{\(\log\sec Y\)\\in Einh.\\d. 7. Dez.}} &
\multicolumn{1}{c|}{diff.\rlap{\hspace{.85em}]}} \\
\hline
\rule{0pt}{.5em}&&&&&&&&\\[-.6ex]
\multicolumn{1}{|c|}{0} & \multicolumn{1}{c|}{0} & \raisebox{-6.7pt}[0pt][0pt]{5.32} & 250\,000 & 3323.29 & \raisebox{-6.7pt}[0pt][0pt]{271.10} & 500\,000 & 13283.00 & \raisebox{-6.7pt}[0pt][0pt]{536.06} \\
10\,000 & 5.32 & \raisebox{-6.7pt}[0pt][0pt]{15.95} & 260\,000 & 3594.39 & \raisebox{-6.7pt}[0pt][0pt]{281.73} & 510\,000 & 13819.06 & \raisebox{-6.7pt}[0pt][0pt]{546.64} \\
20\,000 & 21.27 & \raisebox{-6.7pt}[0pt][0pt]{26.60} & 270\,000 & 3876.12 & \raisebox{-6.7pt}[0pt][0pt]{292.34} & 520\,000 & 14365.70 & \raisebox{-6.7pt}[0pt][0pt]{557.20} \\
30\,000 & 47.87 & \raisebox{-6.7pt}[0pt][0pt]{37.23} & 280\,000 & 4168.46 & \raisebox{-6.7pt}[0pt][0pt]{302.96} & 530\,000 & 14922.90 & \raisebox{-6.7pt}[0pt][0pt]{567.77} \\
40\,000 & 85.10 & \raisebox{-6.7pt}[0pt][0pt]{47.86} & 290\,000 & 4471.42 & \raisebox{-6.7pt}[0pt][0pt]{313.58} & 540\,000 & 15490.67 & \raisebox{-6.7pt}[0pt][0pt]{578.33} \\
50\,000 & 132.96 & \raisebox{-6.7pt}[0pt][0pt]{58.51} & 300\,000 & 4785.00 & \raisebox{-6.7pt}[0pt][0pt]{324.19} & 550\,000 & 16069.00 & \raisebox{-6.7pt}[0pt][0pt]{588.88} \\
\cline{1-2}\cline{4-5}\cline{7-8}
60\,000 & 191.47 & \raisebox{-6.7pt}[0pt][0pt]{69.14} & 310\,000 & 5109.19 & \raisebox{-6.7pt}[0pt][0pt]{334.80} & 560\,000 & 16657.88 & \raisebox{-6.7pt}[0pt][0pt]{599.44} \\
70\,000 & 260.61 & \raisebox{-6.7pt}[0pt][0pt]{79.77} & 320\,000 & 5443.99 & \raisebox{-6.7pt}[0pt][0pt]{345.41} & 570\,000 & 17257.32 & \raisebox{-6.7pt}[0pt][0pt]{610.00} \\
80\,000 & 340.38 & \raisebox{-6.7pt}[0pt][0pt]{90.41} & 330\,000 & 5789.40 & \raisebox{-6.7pt}[0pt][0pt]{356.02} & 580\,000 & 17867.32 & \raisebox{-6.7pt}[0pt][0pt]{620.55} \\
90\,000 & 430.79 & \raisebox{-6.7pt}[0pt][0pt]{101.05} & 340\,000 & 6145.42 & \raisebox{-6.7pt}[0pt][0pt]{366.63} & 590\,000 & 18487.87 & \raisebox{-6.7pt}[0pt][0pt]{631.09} \\
100\,000 & 531.84 & \raisebox{-6.7pt}[0pt][0pt]{111.69} & 350\,000 & 6512.05 & \raisebox{-6.7pt}[0pt][0pt]{377.24} & 600\,000 & 19118.96 & \raisebox{-6.7pt}[0pt][0pt]{641.63} \\
\cline{1-2}\cline{4-5}\cline{7-8}
110\,000 & 643.53 & \raisebox{-6.7pt}[0pt][0pt]{122.31} & 360\,000 & 6889.29 & \raisebox{-6.7pt}[0pt][0pt]{387.83} & 610\,000 & 19760.59 & \raisebox{-6.7pt}[0pt][0pt]{652.18} \\
120\,000 & 765.84 & \raisebox{-6.7pt}[0pt][0pt]{132.95} & 370\,000 & 7277.12 & \raisebox{-6.7pt}[0pt][0pt]{398.45} & 620\,000 & 20412.77 & \raisebox{-6.7pt}[0pt][0pt]{662.71} \\
130\,000 & 898.79 & \raisebox{-6.7pt}[0pt][0pt]{143.58} & 380\,000 & 7675.57 & \raisebox{-6.7pt}[0pt][0pt]{409.04} & 630\,000 & 21075.48 & \raisebox{-6.7pt}[0pt][0pt]{673.25} \\
140\,000 & 1042.37 & \raisebox{-6.7pt}[0pt][0pt]{154.21} & 390\,000 & 8084.61 & \raisebox{-6.7pt}[0pt][0pt]{419.63} & 640\,000 & 21748.73 & \raisebox{-6.7pt}[0pt][0pt]{683.78} \\
150\,000 & 1196.58 & \raisebox{-6.7pt}[0pt][0pt]{164.84} & 400\,000 & 8504.24 & \raisebox{-6.7pt}[0pt][0pt]{430.23} & 650\,000 & 22432.51 & \raisebox{-6.7pt}[0pt][0pt]{694.31} \\
\cline{1-2}\cline{4-5}\cline{7-8}
160\,000 & 1361.42 & \raisebox{-6.7pt}[0pt][0pt]{175.48} & 410\,000 & 8934.47 & \raisebox{-6.7pt}[0pt][0pt]{440.83} & 660\,000 & 23126.82 & \raisebox{-6.7pt}[0pt][0pt]{704.83} \\
170\,000 & 1536.90 & \raisebox{-6.7pt}[0pt][0pt]{186.10} & 420\,000 & 9375.30 & \raisebox{-6.7pt}[0pt][0pt]{451.42} & 670\,000 & 23831.65 & \raisebox{-6.7pt}[0pt][0pt]{715.36} \\
180\,000 & 1723.00 & \raisebox{-6.7pt}[0pt][0pt]{196.74} & 430\,000 & 9826.72 & \raisebox{-6.7pt}[0pt][0pt]{462.00} & 680\,000 & 24547.01 & \raisebox{-6.7pt}[0pt][0pt]{725.88} \\
190\,000 & 1919.74 & \raisebox{-6.7pt}[0pt][0pt]{207.36} & 440\,000 & 10288.72 & \raisebox{-6.7pt}[0pt][0pt]{472.59} & 690\,000 & 25272.89 & \raisebox{-6.7pt}[0pt][0pt]{736.38} \\
200\,000 & 2127.10 & \raisebox{-6.7pt}[0pt][0pt]{217.99} & 450\,000 & 10761.31 & \raisebox{-6.7pt}[0pt][0pt]{483.18} & 700\,000 & 26009.27 & \raisebox{-6.7pt}[0pt][0pt]{746.90} \\
\cline{1-2}\cline{4-5}\cline{7-8}
210\,000 & 2345.09\llap{\raisebox{-.85ex}[0pt][0pt]{.}} & \raisebox{-6.7pt}[0pt][0pt]{228.61} & 460\,000 & 11244.49 & \raisebox{-6.7pt}[0pt][0pt]{493.76} & 710\,000 & 26756.17 & \raisebox{-6.7pt}[0pt][0pt]{757.40} \\
220\,000 & 2573.70 & \raisebox{-6.7pt}[0pt][0pt]{239.24} & 470\,000 & 11738.25 & \raisebox{-6.7pt}[0pt][0pt]{504.34} & 720\,000 & 27513.57 & \raisebox{-6.7pt}[0pt][0pt]{767.91} \\
230\,000 & 2812.94 & \raisebox{-6.7pt}[0pt][0pt]{249.86} & 480\,000 & 12242.59 & \raisebox{-6.7pt}[0pt][0pt]{514.92} & 730\,000 & 28281.48 & \raisebox{-6.7pt}[0pt][0pt]{778.41} \\
240\,000 & 3062.80 & \raisebox{-6.7pt}[0pt][0pt]{260.49} & 490\,000 & 12757.51 & \raisebox{-6.7pt}[0pt][0pt]{525.49} & 740\,000 & 29059.89 & \raisebox{-6.7pt}[0pt][0pt]{788.90} \\
250\,000 & 3323.29 &  & 500\,000 & 13283.00 &  & 750\,000 & 29848.79 &  \\
\end{tabular}%
}\par}
\par\clearpage
\noindent\null\hfill{\fontsize{8}{10}\selectfont\textbf{ÜBERTRAGUNG DER KUGEL AUF DIE EBENE DURCH MERCATORS PROJEKTION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 127}\par\medskip

\begin{center}[4.]\end{center}
[Ist der] Radius [der Kugel] \(=1\), [so gilt]
\[
\begin{aligned}
y&=\log\operatorname{tang}(45^\circ+\tfrac12Y)\\
\operatorname{tang}\tfrac12iy&=i\operatorname{tang}\tfrac12Y\\
\cos\tfrac12iy&=\frac{\cos\tfrac12Y}{\surd\cos Y}=\cos\tfrac12Y\surd\cos iy\\
\sin iy&=i\operatorname{tang}Y\\
\operatorname{tang}iy&=i\sin Y\\
\cos iy&=\frac1{\cos Y}=\text{Maßstabsfaktor.}
\end{aligned}
\]

\begin{center}[5.]\end{center}
[Es sei \(Q\) die Polhöhe an einem beliebigen Punkt der Kugeloberfläche
mit der Ordinate \(Y\) und \(Q^{*}\) die Polhöhe am Fußpunkt von \(Y\).
Ferner sei \(c\) die Meridiankonvergenz. Dann gilt:]
\[
\begin{aligned}
\operatorname{tang}\lambda&=\frac{\sin iy}{i\cos Q^{*}}=\frac{\operatorname{tang}c}{\sin Q}\\
\sin\lambda&=\frac{\operatorname{tang}iy}{i\cos Q}=\frac{\sin c}{\sin Q^{*}}\\
\operatorname{tang}c&=\frac{\operatorname{tang}iy}{i}\operatorname{tang} Q^{*}\\
\sin c&=\sin\lambda\sin Q^{*}\\
\cos c&=\cos\lambda\cos iy\\
\operatorname{tang}\tfrac12(Q^{*}-Q)&=\operatorname{tang}\tfrac12c
 \frac{\operatorname{tang}\tfrac12iy}{i}.
\end{aligned}
\]

\begin{center}[6.]\end{center}
Um aus
\[
\operatorname{tang}iy\,[=i\sin Y]
\]
\noindent \(y\) zu bestimmen, setze man
\[
\sin Y=\operatorname{tang}(Y-\delta);
\]
\noindent dann gilt [näherungsweise]
\[
y=\frac{\sin Y}{\cos(Y-\tfrac1{15}\delta)^{\frac23}}.
\]

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 128}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

[Denn setzt man \(\sin Y=s\), so gilt:]
\[
\begin{aligned}
Y&=s+\tfrac16s^3+\tfrac3{40}s^5+\tfrac5{112}s^7\ldots\\
Y-\delta&=s-\tfrac13s^3+\tfrac15s^5-\tfrac17s^7\ldots,
\end{aligned}
\]
\noindent also
\[
\begin{aligned}
Y-\tfrac1{15}\delta&=s+\tfrac2{15}s^3+\tfrac1{12}s^5+\tfrac9{280}s^7\ldots\\
\cos(Y-\tfrac1{15}\delta)&=1-\tfrac12ss-\tfrac{11}{120}s^4-\tfrac{257}{3600}s^6\ldots\\
\cos(Y-\tfrac1{15}\delta)^{-\frac23}&=1+\tfrac13ss+\tfrac15s^4+\tfrac{649}{4050}s^6\ldots,
\end{aligned}
\]
\noindent [und somit
\[
\frac{\sin Y}{\cos(Y-\tfrac1{15}\delta)^{\frac23}}
=\sin Y+\tfrac13\sin Y^3+\tfrac15\sin Y^5+\tfrac{649}{4050}\sin Y^7\ldots.
\]
\noindent Genau gilt
\[
y=\sin Y+\tfrac13\sin Y^3+\tfrac15\sin Y^5+\tfrac17\sin Y^7\ldots\mathclose{]}.
\]
\medskip
Zur Herleitung von \(\log y\) aus \(\log\sin Y\) [ergibt die letzte Gleichung]
\[
\log y=\log\sin Y+\tfrac13\sin Y^2+\tfrac{13}{90}\sin Y^4+
 \tfrac{251}{2835}\sin Y^6\ldots.
\]

\begin{center}
[7.]\par\medskip
\textsc{Mercators} Projektion.
\end{center}
\begin{quote}
\setlength{\tabcolsep}{0pt}
\begin{tabular}{@{}lp{.83\linewidth}@{}}
\(x,x'\)\,.\,.\,.\,.\,. &
\makebox[5.6em][l]{Abszissen}\raisebox{-.5\baselineskip}[0pt][0pt]{\(\left.\vphantom{\begin{matrix}x\\x\end{matrix}}\right\}\)}
\raisebox{-.5\baselineskip}[0pt][0pt]{\enspace[zweier Punkte in der Ebene]}\\
\(y,y'\)\,.\,.\,.\,.\,. & \makebox[5.6em][l]{Ordinaten}\\
\(Y,Y'\)\,.\,.\,.\,. & den Ordinaten entsprechende Bögen [auf der Kugel]\\
\(D\)\,.\,.\,.\,.\,.\,.\,. & Entfernung der beiden Punkte [auf der Kugel]\\
{[}\(d\)\,.\,.\,.\,.\,.\,.\,.\,. & Entfernung der beiden Punkte in der Ebene]\\
\(A,A'\)\,.\,.\,.\,. & Neigungswinkel von \(D\) oder von den Tangenten an seinen beiden
Endpunkten zur Abszissenlinie
\end{tabular}

Radius [der Kugel] \(=1\).
\end{quote}
Bei der Darstellung der Kugeloberfläche in der Ebene nach \textsc{Mercators}
Projektion gelten die folgenden Beziehungen:
\[
\begin{aligned}
\sin\tfrac12(A+A')\sin\tfrac12D&=\cos\tfrac12(x'-x)\sin\tfrac12(Y'-Y)\\
\cos\tfrac12(A+A')\sin\tfrac12D&=\sin\tfrac12(x'-x)\cos\tfrac12(Y'+Y)\\
\sin\tfrac12(A-A')\cos\tfrac12D&=\sin\tfrac12(x'-x)\sin\tfrac12(Y'+Y)\\
\cos\tfrac12(A-A')\cos\tfrac12D&=\cos\tfrac12(x'-x)\cos\tfrac12(Y'-Y)
\end{aligned}
\]

\par\clearpage
\noindent\null\hfill{\fontsize{8}{10}\selectfont\textbf{ÜBERTRAGUNG DER KUGEL AUF DIE EBENE DURCH MERCATORS PROJEKTION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 129}\par\medskip

\noindent [oder, da
\[
\sin\tfrac12Y=\frac1i\frac{\sin\frac{iy}2}{\surd\cos iy},\qquad
\cos\tfrac12Y=\frac{\cos\frac{iy}2}{\surd\cos iy}\quad\text{gilt,]}
\]
\[
\begin{aligned}
i\sin\tfrac12(A+A')\sin\tfrac12D\,.\,\surd(\cos iy'\cos iy)
 &=\cos\tfrac12(x'-x)\sin\tfrac12 i(y'-y)\\
\cos\tfrac12(A+A')\sin\tfrac12D\,.\,\surd(\cos iy'\cos iy)
 &=\sin\tfrac12(x'-x)\cos\tfrac12 i(y'-y)\\
i\sin\tfrac12(A-A')\cos\tfrac12D\,.\,\surd(\cos iy'\cos iy)
 &=\sin\tfrac12(x'-x)\sin\tfrac12 i(y'+y)\\
\cos\tfrac12(A-A')\cos\tfrac12D\,.\,\surd(\cos iy'\cos iy)
 &=\cos\tfrac12(x'-x)\cos\tfrac12 i(y'+y);
\end{aligned}
\]
\noindent [und daraus]
\[
\begin{aligned}
\operatorname{tang}\tfrac12(A+A')&=
\frac{\operatorname{tang}\tfrac12 i(y'-y)}{i\operatorname{tang}\tfrac12(x'-x)}\\
\operatorname{tang}\tfrac12(A-A')&=\frac1i\operatorname{tang}\tfrac12(x'-x)
 \operatorname{tang}\tfrac12 i(y'+y).
\end{aligned}
\]
\noindent [Da]
\[
\log\operatorname{tang}u=\log u+\tfrac13uu+\tfrac7{90}u^4+\tfrac{62}{2835}u^6\ldots
\]
\noindent [gilt, ergibt sich zunächst
\[
\log\operatorname{tang}\tfrac12(A+A')=\log\operatorname{tang}\alpha
 -\tfrac1{12}dd-\tfrac7{1440}d^4\cos2\alpha
 -\tfrac{31}{725760}(5+3\cos4\alpha)\ldots,
\]
\noindent wobei]
\[
\begin{aligned}
x'-x&=d\cos\alpha\\
y'-y&=d\sin\alpha
\end{aligned}
\]
\noindent [gesetzt wird].

Wenn nun
\[
\log\operatorname{tang}(t+G)=\log\operatorname{tang}t+g
\]
\noindent [gilt], so folgt
\[
\begin{aligned}
\frac{\mathrm dG}{\mathrm dg}&=\tfrac12\sin2(t+G)\\
\frac{\mathrm d\mathrm dG}{\mathrm dg^2}&=\tfrac14\sin4(t+G)\\
\frac{\mathrm d^3G}{\mathrm dg^3}&=\tfrac14\sin6(t+G)-\tfrac14\sin2(t+G)
\end{aligned}
\]
\centerline{usw.,}
\medskip
\noindent [folglich]
\[
\begin{aligned}
G&=\tfrac12g\sin2t+\tfrac18gg\sin4t+\tfrac1{24}g^3(\sin6t-\sin2t)\ldots\\
 &=\tfrac12g\sin2t(1+\tfrac12g\cos2t+\tfrac16gg\cos4t\ldots).
\end{aligned}
\]
\noindent\textsc{ix.}\hfill 17\hspace*{.13\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 130}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

Daraus ergibt sich [wenn
\[
G=\tfrac12(A+A')-\alpha,\qquad t=\alpha,\qquad
g=-\tfrac1{12}dd-\tfrac7{1440}d^4\cos2\alpha-\ldots
\]
\noindent gesetzt wird:]
\[
\begin{aligned}
\tfrac12(A+A')&=\alpha-\tfrac1{24}dd\sin2\alpha-\tfrac1{2880}d^4\sin4\alpha
 -\tfrac1{181440}d^6\sin6\alpha\ldots\\
 &=\alpha-\tfrac1{12}(x'-x)(y'-y)
 -\tfrac1{720}(x'-x)(y'-y)((x'-x)^2-(y'-y)^2)\ldots.
\end{aligned}
\]
Aus
\[
\operatorname{tang}u=\operatorname{tang}v\frac{\operatorname{tang}iw}{i}
\]
\noindent folgt
\[
u=vw\{1+\tfrac13(vv-ww)+\tfrac2{45}(3vv-ww)(vv-3ww)\ldots\},
\]
\noindent [somit ergibt sich für \(u=\tfrac12(A-A')\), \(v=\tfrac12(x'-x)\),
\(w=\tfrac12(y'+y)\):]
\[
\tfrac12(A-A')=\tfrac14(x'-x)(y'+y)
 +\tfrac1{48}(x'-x)(y'+y)((x'-x)^2-(y'+y)^2)\ldots.
\]
\noindent [Wird]
\[
\begin{aligned}
x'-x&=a\\
y'-y&=b\\
y'+y&=c
\end{aligned}
\]
\noindent [gesetzt, so gilt auch]
\[
\begin{aligned}
\tfrac12(A+A')&=\alpha-\tfrac1{12}ab-\tfrac1{720}ab(aa-bb)\ldots\\
\tfrac12(A-A')&=\tfrac14ac-\tfrac1{48}ac(cc-aa)\ldots\\
A&=\alpha+\frac{2y+y'}6a-\tfrac1{720}a(15c^3-b^3)+\tfrac1{720}a^3(15c-b)\ldots\\
\mathopen{[}A'&=\alpha-\frac{y+2y'}6a+\tfrac1{720}a(15c^3+b^3)
 -\tfrac1{720}a^3(15c+b)\ldots\mathclose{]}.
\end{aligned}
\]

\begin{center}
[8.]\par\medskip
Reduktion der Hilfskugel auf die Ebene.
\end{center}
[Setzt man
\[
e^{\frac12i(x'-x)}=\xi,
\]
\noindent so folgt aus den zuerst aufgeführten Gleichungen in Abschnitt 7 unten auf S.\ 128:]
\[
\sin\tfrac12D\,.\,e^{\frac12i(A+A')}
 =\frac{\xi\xi-1}{2i\xi}\cos\tfrac12(Y'+Y)
 +\frac{i(\xi\xi+1)}{2\xi}\sin\tfrac12(Y'-Y)
\]

\par\clearpage
\noindent\null\hfill{\fontsize{8}{10}\selectfont\textbf{ÜBERTRAGUNG DER KUGEL AUF DIE EBENE DURCH MERCATORS PROJEKTION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 131}\par\medskip

\noindent [oder, wenn
\[
Y'=90^\circ-p',\qquad Y=90^\circ-p
\]
\noindent gesetzt wird,]
\[
\begin{aligned}
\sin\tfrac12D\,.\,e^{\frac12i(A+A')}
 &=-\tfrac12i\xi\{\sin\tfrac12(p+p')-\sin\tfrac12(p-p')\}\\
 &\quad+\tfrac12i\xi^{-1}\{\sin\tfrac12(p+p')+\sin\tfrac12(p-p')\}\\
 &=-i\xi\cos\tfrac12p\sin\tfrac12p'+i\xi^{-1}\sin\tfrac12p\cos\tfrac12p'
\end{aligned}
\]
\noindent [oder, wegen]
\[
e^y=\operatorname{cotang}\tfrac12p,
\]
\[
\begin{aligned}
\sin\tfrac12D\,.\,e^{\frac12i(A+A')}
 &=\frac{-i\xi}{\surd\{(1+e^{2y'})(1+e^{-2y})\}}
 +\frac{i\xi^{-1}}{\surd\{(1+e^{-2y'})(1+e^{2y})\}}\\
 &=\frac{-i\xi\,.\,e^{\frac12(y-y')}+i\xi^{-1}\,.\,e^{\frac12(y'-y)}}
 {\surd\{(e^y+e^{-y})(e^{y'}+e^{-y'})\}}\\
 &=\frac{-ie^{\frac12(y-y')+\frac12i(x'-x)}
 +ie^{-\{\frac12(y-y')+\frac12i(x'-x)\}}}{\surd\{(e^y+e^{-y})(e^{y'}+e^{-y'})\}}\\
 &=\frac{2\sin\{\tfrac12(x'-x)+\tfrac12i(y'-y)\}}
 {\surd\{(e^y+e^{-y})(e^{y'}+e^{-y'})\}}.
\end{aligned}
\]
\noindent [Ebenso gilt]
\[
\begin{aligned}
\cos\tfrac12D\,.\,e^{\frac12i(A-A')}
 &=\frac{\xi\xi+1}{2\xi}\cos\tfrac12(Y'-Y)
 +\frac{\xi\xi-1}{2\xi}\sin\tfrac12(Y'+Y)\\
 &=\frac{\xi\xi+1}{2\xi}\cos\tfrac12(p-p')
 +\frac{\xi\xi-1}{2\xi}\cos\tfrac12(p+p')\\
 &=\xi\cos\tfrac12p\cos\tfrac12p'
 +\xi^{-1}\sin\tfrac12p\sin\tfrac12p'\\
 &=\frac{\xi}{\surd\{(1+e^{-2y})(1+e^{-2y'})\}}
 +\frac{\xi^{-1}}{\surd\{(1+e^{2y})(1+e^{2y'})\}}\\
 &=\frac{\xi e^{\frac12(y+y')}+\xi^{-1}e^{-\frac12(y+y')}}
 {\surd\{(e^y+e^{-y})(e^{y'}+e^{-y'})\}}\\
 &=\frac{e^{\frac12(y+y')+\frac12i(x'-x)}
 +e^{-\{\frac12(y+y')+\frac12i(x'-x)\}}}{\surd\{(e^y+e^{-y})(e^{y'}+e^{-y'})\}}\\
 &=\frac{2\cos i\{\tfrac12(y+y')+\tfrac12i(x'-x)\}}
 {\surd\{(e^y+e^{-y})(e^{y'}+e^{-y'})\}}.
\end{aligned}
\]
\noindent [Man setze im einen Fall]
\[
\begin{aligned}
x'-x&=\delta\cos\alpha\\
y'-y&=\delta\sin\alpha,
\end{aligned}
\]
\noindent\hfill \(17^{*}\)\hspace*{.13\linewidth}\par
\endgroup

\begingroup
\clearpage
\noindent132\hfill{\small\textsc{Nachlass.\quad Übertragung der Kugel auf die Ebene etc.}}\hfill\mbox{}\par\medskip
\begingroup\small
[im anderen Fall]
\[
\begin{aligned}
x'-x&=\varepsilon\sin\beta\\
y'+y&=\varepsilon\cos\beta,
\end{aligned}
\]
[dann ergibt sich, da $\tfrac12(e^y+e^{-y})=\cos iy=\sec Y$ ist:]
\[
\begin{aligned}
\sin\tfrac12D.e^{\frac12i(A+A')}&=\frac{\sin\{\frac12\delta(\cos\alpha+i\sin\alpha)\}}{\sqrt{(\sec Y\sec Y')}}\\[5pt]
\cos\tfrac12D.e^{\frac12i(A-A')}&=\frac{\cos\{\frac12i\varepsilon(\cos\beta+i\sin\beta)\}}{\sqrt{(\sec Y\sec Y')}}.
\end{aligned}
\]
[Nun gilt]
\[
\begin{aligned}
\log\sin u&=\log u-\tfrac16uu-\tfrac1{180}u^4-\tfrac1{2835}u^6\ldots\\
\log\cos u&=\phantom{\log u}-\tfrac12uu-\tfrac1{12}u^4-\tfrac1{45}u^6\ldots,
\end{aligned}
\]
[folglich ergibt sich für $u=\tfrac12\delta e^{i\alpha}$ beziehungsweise $\tfrac12i\varepsilon e^{i\beta}$:]
\[
\begin{aligned}
\tfrac12(A+A')&=\alpha-\tfrac1{24}\delta\delta\sin2\alpha-\tfrac1{2880}\delta^4\sin4\alpha-\tfrac1{181440}\delta^6\sin6\alpha\ldots\\
\tfrac12(A-A')&=\phantom{\alpha-}\tfrac18\varepsilon\varepsilon\sin2\beta-\tfrac1{192}\varepsilon^4\sin4\beta+\tfrac1{2880}\varepsilon^6\sin6\beta\ldots,
\end{aligned}
\]
\[
\begin{aligned}
\log\sin\tfrac12D&=\log\tfrac12\delta-\tfrac1{24}\delta\delta\cos2\alpha-\tfrac1{2880}\delta^4\cos4\alpha-[\tfrac1{181440}\delta^6\cos6\alpha]\ldots\\
&\hspace{6em}-\tfrac12\log(\sec Y\sec Y')\\
\log\cos\tfrac12D&=\hspace{4em}\tfrac18\varepsilon\varepsilon\cos2\beta-\tfrac1{192}\varepsilon^4\cos4\beta+[\tfrac1{2880}\varepsilon^6\cos6\beta]\ldots\\
&\hspace{6em}-\tfrac12\log(\sec Y\sec Y').
\end{aligned}
\]
\begin{center}\rule{.18\textwidth}{.4pt}\par\medskip\textsc{Bemerkungen.}\end{center}
\begingroup\footnotesize
[1] ist, wie bereits auf S.~115 erwähnt, einem Notizbuch entnommen. Die Notiz [2] stammt aus einem anderen Notizbuch. Die Formeln für $R$ und $\dfrac{\partial R}{\partial y}$ sind dort berichtigt worden. Bei \textsc{Gauss} lauten sie:
\[
R=\tfrac12yy\operatorname{tang}\left(P-\frac xr\right)-\left(\tfrac14\operatorname{tang}\left(P-\frac xr\right)^2+\tfrac5{24}\right)y^4-\text{etc.}
\]
\[
\frac{\partial R}{\partial y}=\frac{\sin(P-x).(y+\tfrac16y^3+\tfrac1{120}y^5\ldots)}{\sqrt{(\cos(P-x)^2+2yy+\tfrac23y^4+\tfrac4{45}y^6\ldots)}}.
\]
Die Tafel [3] und die Notizen [4], [5], [6] und [8] sind verschiedenen Einzelblättern entnommen, auf denen sie zwischen Zahlenrechnungen aus den frühen 1820er-Jahren stehen. Die Notiz [7] wurde aus Aufzeichnungen in zwei Notizbüchern und auf einem einzelnen Zettel zusammengestellt. Ihre beiden Formeln für $\tfrac12(A+A')$ oben auf S.~130 wurden geändert. Im Original lauten sie:
\[
\begin{aligned}
\tfrac12(A+A')&=\alpha-\tfrac1{24}dd\sin2\alpha-\tfrac1{1440}d^4\sin4\alpha-\tfrac1{45360}.\tfrac1{64}d^6(2387\sin2\alpha+1039\sin6\alpha)\\
&=\alpha-\tfrac1{12}(x'-x)(y'-y)-\tfrac1{360}(x'-x)(y'-y)((x'-x)^2-(y'-y)^2).
\end{aligned}
\]
\hfill\textsc{Krüger, Börsch.}\par
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}
\par\endgroup\par\endgroup
\clearpage
\begin{center}
{\large STEREOGRAFISCHE DARSTELLUNG DES SPHÄROIDS\\{}[IN DER EBENE].}
\end{center}
\vspace{12mm}
\begin{center}
\begin{tabular}{@{}l@{ }l@{}}
$a\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .$&Große Halbachse\\[3pt]
$\varepsilon\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .$&Exzentrizität\\[3pt]
$90^\circ-W\, .\, .\, .\, .\, .$&Polhöhe des ersten Zentralorts\\[3pt]
$90^\circ-w\, .\, .\, .\, .\, .$&Polhöhe eines beliebigen Orts\\[3pt]
$\lambda\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .\, .$&dessen westliche Länge\\[3pt]
$x+iy=t\, .\, .\, .$&[ebene] Koordinaten jenes Orts
\end{tabular}
\end{center}
\[
\left(\frac{1+\varepsilon\cos w}{1-\varepsilon\cos w}\right)^{\frac12\varepsilon}=\mathrm f(w),\qquad
\frac{2a}{\sqrt{(1-\varepsilon\varepsilon\cos w^2)}}=\mathrm F(w).
\]
\[
\begin{aligned}
\operatorname{tang}\tfrac12w&=b\\
\operatorname{tang}\tfrac12W&=B\\
\frac{e^{i\lambda}\mathrm f(w)}{\mathrm f(W)}&=h
\end{aligned}
\]
\[
\begin{array}{r@{\qquad}l}
1)&\displaystyle t=\frac{bh-B}{1+bhB}.\mathrm F(W).
\end{array}
\]
$x'+iy'=t'$ Koordinaten desselben Orts in Bezug auf den zweiten Zentralort;

$b^0$, $h^0$ haben dieselbe Bedeutung wie zuvor, jetzt in Bezug auf den zweiten Zentralort $[(90^\circ-w^0,\lambda^0)$, also $b^0=\operatorname{tang}\tfrac12w^0$, $h^0=\dfrac{e^{i\lambda^0}\mathrm f(w^0)}{\mathrm f(W)}]$.
\[
\begin{array}{r@{\quad}l}
2)&\displaystyle t'=\GaussSquareBracketPair{\mathrm F(w^0)\frac{\dfrac{bh}{h^0}-b^0}{1+\dfrac{bhb^0}{h^0}}=}
\mathrm F(w^0)\frac{1+b^0Bh^0}{b^0-Bh^0}.
\frac{t-\dfrac{b^0h^0-B}{1+b^0Bh^0}\mathrm F(W)}{t+\dfrac{h^0+b^0B}{b^0-Bh^0}\mathrm F(W)}.
\end{array}
\]
Vergrößerungsverhältnis:
\[
\sqrt{\frac{1-\varepsilon\varepsilon\cos w^2}{1-\varepsilon\varepsilon\cos W^2}}.
\frac{1+\dfrac{xx+yy}{(\mathrm F(W))^2}}{\cos\tfrac12w^2.\dfrac{\mathrm F(W)}{\mathrm f(w)}+\sin\tfrac12w^2.\dfrac{\mathrm F(w)}{\mathrm f(W)}}.
\]
\clearpage
\noindent134\hfill{\footnotesize\textsc{Nachlass.\quad Stereographische Darstellung des Sphäroids in der Ebene.}}\par\medskip
NB. Wenn man das Sphäroid schließlich stereografisch in der Ebene darstellen will, braucht man es nicht nach dem Verfahren auf S.~22 auf die Kugel zu übertragen. Dieses liefert
\[
x=A\operatorname{tang}\tfrac12(W-U)
\]
und lässt keine allgemeine Tafel für $U$ zu. Es genügt das Verfahren auf S.~21, bei dem $x$ die Form
\[
x=A'+B'\operatorname{tang}\tfrac12(W^*-U).
\]
erhält. Hier kann dann die allgemeine Tafel für $U$ verwendet werden.
\begin{center}\rule{.18\textwidth}{.4pt}\par\bigskip\textsc{Bemerkungen.}\end{center}
\begingroup\small
Die oben angeführten Seitenzahlen (21 und 22) beziehen sich auf die »Allgemeine Auflösung der Aufgabe: Die Theile einer gegebenen Fläche etc.«, die 1825 in Heft 3 der von H.~C.~\textsc{Schumacher} herausgegebenen »Astronomischen Abhandlungen« erschien. Gemeint ist Art.~13 dieser Abhandlung, Bd.~IV, S.~207 ff. Die obige Notiz selbst, die einem Einzelblatt entnommen ist, schließt an Art.~12, Bd.~IV, S.~206, an. Nach dieser Notiz wird die konforme Darstellung der Oberfläche des Sphäroids in der Ebene durch die Gleichung
\[
x+iy=\mathrm f\left(\lambda+i\log\left\{\operatorname{cotang}\tfrac12w\left(\frac{1-\varepsilon\cos w}{1+\varepsilon\cos w}\right)^{\frac12\varepsilon}\right\}\right)=\mathrm f(v)
\]
vermittelt. Für die stereografische Projektion ist aber
\[
\mathrm f(v)=k\operatorname{tang}(\operatorname{arc\,tang}e^{iv}-\tfrac12W)=k\frac{e^{iv}-\operatorname{tang}\tfrac12W}{1+e^{iv}\operatorname{tang}\tfrac12W}
\]
zu setzen, wobei $90^\circ-W$ die Breite des Punkts bezeichnet, der dem Augenpunkt diametral gegenüberliegt, also die Breite des Koordinatenursprungs. Für die Kugel gilt, wenn $2q$ und $2p$ die Komplemente der Breiten des Zentralorts und eines beliebigen Punkts sind, nach Notiz [3] auf S.~121:
\[
x+iy=k\frac{e^{iv}-\operatorname{tang}q}{1+e^{iv}\operatorname{tang}q},\qquad e^{iv}=e^{i\lambda}\operatorname{tang}p.
\]
\hfill\textsc{Krüger, Börsch.}\par
\begin{center}\rule{.24\textwidth}{.4pt}\end{center}
\par\endgroup
\clearpage
\null\vfill
\begin{center}
{\LARGE KONFORME ÜBERTRAGUNG\\[8pt]DES SPHÄROIDS\\[8pt]AUF DEN KEGELMANTEL.}
\end{center}
\vfill\null
\clearpage
\null
\clearpage
\begin{center}
{\LARGE\textls[180]{NACHLASS.}}\par\vspace{13mm}
{\large [KONFORME ÜBERTRAGUNG DES SPHÄROIDS\\AUF DEN KEGELMANTEL.]}
\end{center}
Zur zweiten Darstellungsart des Sphäroids, auf einen Parallelkreis bezogen.
\begin{center}
\begin{tabular}{@{}l@{ }p{.72\textwidth}@{}}
$P\, .\, .\, .\, .$&Breite des Hauptparallelkreises\\[3pt]
$m\, .\, .\, .\, .$&Vergrößerungsverhältnis\\[3pt]
$\lambda\, .\, .\, .\, .\, .$&Länge eines beliebigen Punkts\\[3pt]
$\varphi\, .\, .\, .\, .$&dessen Breite\\[3pt]
$x,y\, .\, .$&Koordinaten seiner Darstellung in der Ebene [nach der Abwicklung des Kegelmantels auf die Ebene]\\
&\hspace{3em}$x=r\cos\Theta$, $y=r\sin\Theta$\\[3pt]
$R\, .\, .\, .\, .$&Wert von $r$ für $\varphi=P$
\end{tabular}
\end{center}
\[
\begin{aligned}
\mu&=\sin P\\
e\sin\varphi&=\sin u\\
e\sin P&=\sin U.
\end{aligned}
\]
\[
\begin{aligned}
\Theta&=\mu\lambda\\[4pt]
R&=\frac{a\cos P}{\mu\sqrt{(1-ee\sin P^2)}}=\frac{a\cos P}{\mu\cos U}=\frac{a}{\cos U\operatorname{tang}P}\\[5pt]
\frac rm&=\frac{a\cos\varphi}{\mu\sqrt{(1-ee\sin\varphi^2)}}=\frac{a\cos\varphi}{\mu\cos u}\\[5pt]
\frac{\mathrm dr}{r}&=-\frac{\mu(1-ee)\mathrm d\varphi}{(1-ee\sin\varphi^2)\cos\varphi}\\[5pt]
\frac{\mathrm dm}{m}&=\frac{\sin\varphi-\mu}{\cos\varphi}.\frac{1-ee}{1-ee\sin\varphi^2}\mathrm d\varphi=\frac{\mathrm dr}{r}\left(1-\frac{\sin\varphi}{\mu}\right)\\[5pt]
k&=\frac{a\operatorname{tang}(45^\circ+\frac12P)^\mu}{\cos U\operatorname{tang}(45^\circ+\frac12U)^{\mu e}\operatorname{tang}P}
\end{aligned}
\]
\vfill\noindent{\footnotesize IX.}\hfill18\hspace*{2cm}\par
\clearpage
\noindent138\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\[
\begin{aligned}
r&=k\operatorname{tang}(45^\circ-\tfrac12\varphi)^\mu.\left(\frac{1+e\sin\varphi}{1-e\sin\varphi}\right)^{\frac12\mu e}\\
&=k\operatorname{tang}(45^\circ-\tfrac12\varphi)^\mu.\operatorname{tang}(45^\circ+\tfrac12u)^{\mu e}.
\end{aligned}
\]
Ist $\zeta$ das Azimut eines Elements einer geodätischen Linie gegenüber dem ersten Meridian, so ergibt sich
\[
\mathrm d\zeta=\left(1-\frac{\sin\varphi}{\mu}\right)\mathrm d\Theta=6q\,\mathrm d\Theta.
\]
Sind $q^0$, $q'$ die Werte von $q$ an den Endpunkten einer Geraden in der Ebene, deren Azimut $=Z$ ist, und $\zeta^0$ und $\zeta'$ die Azimute der geodätischen Linie an denselben Endpunkten, [ferner] $\Theta^0$, $\Theta'$ die [zu diesen gehörenden] Werte von $\Theta$, so ergibt sich
\[
Z=\zeta^0+(2q^0+q')(\Theta'-\Theta^0)=180^\circ+\zeta'+(q^0+2q')(\Theta^0-\Theta').
\]
Für $6q$ erhält man die folgenden Reihen, wenn man
\[
\log\operatorname{hyp}\frac rR=\rho\quad\text{und}\quad r=R(1+\delta)
\]
setzt:
\begingroup\footnotesize
\[
\begin{aligned}
{[}6q={]}&\frac{(1-ee\mu\mu)(1-\mu\mu)}{(1-ee)\mu\mu}\rho+\frac{(1+ee-2ee\mu\mu)(1-ee\mu\mu)(1-\mu\mu)}{(1-ee)^2\mu\mu}\rho\rho\\
&-\frac{(1+ee-3(1+4ee+e^4)\mu\mu+15ee(1+ee)\mu^4-14e^4\mu^6)(1-ee\mu\mu)(1-\mu\mu)}{3(1-ee)^3\mu^4}\rho^3\ldots\\[5pt]
=&\frac{(1-ee\mu\mu)(1-\mu\mu)}{(1-ee)\mu\mu}\delta+\frac{(1+3ee-4ee\mu\mu)(1-ee\mu\mu)(1-\mu\mu)}{2(1-ee)^2\mu\mu}\delta\delta\qquad\qquad .\\
&-\frac{(1+ee-(1+10ee+7e^4)\mu\mu+(9ee+21e^4)\mu^4-14e^4\mu^6)(1-ee\mu\mu)(1-\mu\mu)}{3(1-ee)^3\mu^4}\delta^3\ldots.
\end{aligned}
\]
\par\endgroup
Am bequemsten setzt man $q=\alpha(r-R)\sqrt r$ (wohl ebenso bequem $q=\alpha'r\log\frac rR$) und $\log m=\dfrac{\beta(r-R)^2}{\sqrt[3]r}$ und gibt die Logarithmen von $\alpha$ [und $\beta$] in einer Tafel an.

Für die Abplattung $=\dfrac1{302{,}78}$, d.~h. für das Achsenverhältnis $=\dfrac{301{,}78}{302{,}78}$, ergibt sich [vgl. S.~69]
\[
\begin{aligned}
\log ee&=7{,}819\,1850\,399\\
\log\sqrt{(1-ee)}&=9{,}998\,5632\,696\\
\log a&=6{,}804\,5975\,970.
\end{aligned}
\]
[Mit diesen Werten und für $P$ (Göttingen) $=51^\circ31'48''{,}7$ wurden die beiden folgenden Tabellen berechnet.]
\clearpage
\noindent\mbox{}\hfill{\small\textsc{Konforme Übertragung des Sphäroids auf den Kegelmantel.}}\hfill139\par\bigskip
\begin{center}
\begingroup\fontsize{6.7}{8.4}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{|r|r|r|r|r|r|r|r|}
\hline
$\varphi$&\shortstack{$\log m$\\(Ein-\\heiten d.\\7. Dezim.)}&$\log r$&\raisebox{0pt}[\dimexpr\height+2pt\relax]{\shortstack{$\log\dfrac1{\sqrt{(1-ee\sin\varphi^2)}}$\\(Einheiten d.\\7. Dezimalstelle)}}&\shortstack{$r$\\\\(Meter)}&$6q=1-\dfrac{\sin\varphi}{\sin P}$&$\log\alpha$&$\log\beta$\\\hline\hline
&&&&&&$-20$&$-20$\\[-3pt]
$47^\circ58'20''$&$8149.362$&$6{,}738\,2224.191$&$7915.864$&$547\,2961{,}838$&$0{,}051\,2376.087$&$8{,}964\,7419$&$7{,}962\,0287$\\
$48\ 25\ 0$&$6258.626$&$6{,}734\,2772.859$&$8026.658$&$542\,3470{,}546$&$0{,}044\,6331.717$&$8{,}964\,7802$&$7{,}962\,0627$\\
$48\ 51\ 40$&$4612.904$&$6{,}730\,2973.085$&$8137.252$&$537\,3993{,}625$&$0{,}038\,0862.194$&$8{,}964\,8096$&$7{,}962\,0902$\\
$49\ 18\ 20$&$3214.161$&$6{,}726\,2816.265$&$8247.620$&$532\,4534{,}268$&$0{,}031\,5971.467$&$8{,}964\,8304$&$7{,}962\,1111$\\
$49\ 45\ 0$&$2064.452$&$6{,}722\,2293.517$&$8357.734$&$527\,5083{,}660$&$0{,}025\,1663.435$&$8{,}964\,8430$&$7{,}962\,1257$\\
$50\ 11\ 40$&$1165.907$&$6{,}718\,1395.670$&$8467.569$&$522\,5640{,}957$&$0{,}018\,7941.974$&$8{,}964\,8476$&$7{,}962\,1336$\\
$50\ 38\ 20$&$520.757$&$6{,}714\,0113.250$&$8577.096$&$517\,6203{,}297$&$0{,}012\,4810.908$&$8{,}964\,8441$&$7{,}962\,1351$\\
$51\ 5\ 0$&$131.317$&$6{,}709\,8436\ 473$&$8686.291$&$512\,6767{,}793$&$0{,}006\,2274.051$&$8{,}964\,8333$&$7{,}962\,1302$\\
$51\ 31\ 40$&$0.004$&$6{,}705\,6355.223$&$8795.127$&$507\,7331{,}533$&$\underline{0{,}000\,0335.151}$&$8{,}964\,8152$&$7{,}962\,1188$\\
$51\ 58\ 20$&$129.337$&$6{,}701\,3859.037$&$8903.578$&$502\,7891{,}575$&$0{,}006\,1002.053$&$8{,}964\,7900$&$7{,}962\,1007$\\
$52\ 25\ 0$&$521.942$&$6{,}697\,0937.094$&$9011.617$&$497\,8444{,}952$&$0{,}012\,1733.878$&$8{,}964\,7581$&$7{,}962\,0761$\\
$52\ 51\ 40$&$1180\ 553$&$6{,}692\,7578.194$&$9119.218$&$492\,8988{,}664$&$0{,}018\,1856.670$&$8{,}964\,7202$&$7{,}962\,0460$\\
$53\ 18\ 20$&$2108.021$&$6{,}688\,3770.740$&$9226.356$&$487\,9519{,}681$&$0{,}024\,1366.806$&$8{,}964\,6761$&$7{,}962\,0107$\\
$53\ 45\ 0$&$3307.317$&$6{,}683\,9502.712$&$9333.004$&$483\,0034{,}926$&$0{,}030\,0260.713$&$8{,}964\,6263$&$7{,}961\,9676$\\
$54\ 11\ 40$&$4781.541$&$6{,}679\,4761.666$&$9439.136$&$478\,0531{,}307$&$0{,}035\,8534.839$&$8{,}964\,5713$&$7{,}961\,9186$\\
$54\ 38\ 20$&$6533.927$&$6{,}674\,9534.689$&$9544.727$&$473\,1005{,}674$&$0{,}041\,6155.684$&$8{,}964\,5115$&$7{,}961\,8636$\\
$55\ 5\ 0$&$8567.844$&$6{,}670\,3808.390$&$9649.754$&$468\,1454{,}848$&$0{,}047\,3209.773$&$8{,}964\,4470$&$7{,}961\,8019$\\[8pt]
$51\ 31\ 48{,}7$&$0$&$6{,}705\,6125.281$&$8795.718$&$507\,7062{,}715$&$0$&$8{,}964\,8150$&$7{,}962\,1184$\\
\end{tabular}\par\endgroup
\end{center}
\noindent\makebox[0pt][r]{.\hspace{2.5em}}[In der Spalte für $6q$ sind die Werte unterhalb des Strichs negativ.]
\vspace{12mm}
\begin{center}
\begingroup\fontsize{6.7}{8.4}\selectfont\setlength{\tabcolsep}{1.6pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{|r|r|r||r|r|r||r|r|r||r|r|r|}
\hline
$\log r$&$\log\alpha$&$\log\beta$&$\log r$&$\log\alpha$&$\log\beta$&$\log r$&$\log\alpha$&$\log\beta$&$\log r$&$\log\alpha$&$\log\beta$\\\hline\hline
&$-20$&$-20$&&$-20$&$-20$&&$-20$&$-20$&&$-20$&$-20$\\[-3pt]
$6{,}670$&$8{,}964\,4414$&$7{,}961\,7965$&$6{,}687$&$8{,}964\,6612$&$7{,}961\,9980$&$6{,}704$&$8{,}964\,8063$&$7{,}962\,1126$&$6{,}721$&$8{,}964\,8449$&$7{,}962\,1288$\\
$6{,}671$&$559$&$7{,}961\,8106$&$6{,}688$&$721$&$7{,}962\,0073$&$6{,}705$&$119$&$165$&$6{,}722$&$434$&$263$\\
$6{,}672$&$702$&$244$&$6{,}689$&$827$&$161$&$6{,}706$&$170$&$200$&$6{,}723$&$413$&$235$\\
$6{,}673$&$844$&$381$&$6{,}690$&$8{,}964\,6930$&$245$&$6{,}707$&$219$&$232$&$6{,}724$&$386$&$201$\\
$6{,}674$&$8{,}964\,4984$&$514$&$6{,}691$&$8{,}964\,7031$&$326$&$6{,}708$&$263$&$260$&$6{,}725$&$354$&$164$\\
$6{,}675$&$8{,}964\,5121$&$642$&$6{,}692$&$130$&$404$&$6{,}709$&$303$&$284$&$6{,}726$&$316$&$123$\\
$6{,}676$&$257$&$769$&$6{,}693$&$225$&$478$&$6{,}710$&$338$&$305$&$6{,}727$&$273$&$079$\\
$6{,}677$&$391$&$7{,}961\,8892$&$6{,}694$&$316$&$552$&$6{,}711$&$370$&$321$&$6{,}728$&$226$&$7{,}962\,1030$\\
$6{,}678$&$522$&$7{,}961\,9012$&$6{,}695$&$405$&$622$&$6{,}712$&$399$&$336$&$6{,}729$&$173$&$7{,}962\,0977$\\
$6{,}679$&$652$&$131$&$6{,}696$&$491$&$690$&$6{,}713$&$423$&$345$&$6{,}730$&$114$&$920$\\
$6{,}680$&$780$&$246$&$6{,}697$&$573$&$755$&$6{,}714$&$441$&$351$&$6{,}731$&$8{,}964\,8051$&$\raisebox{-.3ex}{.}\;860$\\
$6{,}681$&$8{,}964\,5905$&$359$&$6{,}698$&$653$&$818$&$6{,}715$&$454$&$353$&$6{,}732$&$8{,}964\,7981$&$795$\\
$6{,}682$&$8{,}964\,6028$&$469$&$6{,}699$&$729$&$877$&$6{,}716$&$463$&$351$&$6{,}733$&$906$&$725$\\
$6{,}683$&$150$&$576$&$6{,}700$&$803$&$934$&$6{,}717$&$465$&$346$&$6{,}734$&$826$&$649$\\
$6{,}684$&$269$&$681$&$6{,}701$&$874$&$7{,}962\,0987$&$6{,}718$&$466$&$337$&$6{,}735$&$739$&$567$\\
$6{,}685$&$386$&$784$&$6{,}702$&$8{,}964\,7941$&$7{,}962\,1037$&$6{,}719$&$464$&$325$&$6{,}736$&$647$&$478$\\
$6{,}686$&$500$&$884$&$6{,}703$&$8{,}964\,8004$&$083$&$6{,}720$&$458$&$309$&$6{,}737$&$547$&$382$\\
$6{,}687$&$8{,}964\,6612$&$7{,}961\,9980$&$6{,}704$&$8{,}964\,8063$&$7{,}962\,1126$&$6{,}721$&$8{,}964\,8449$&$7{,}962\,1288$&$6{,}738$&$8{,}964\,7442$&$7{,}962\,0280$\\
\end{tabular}\par\endgroup
\end{center}
\vfill\hfill$18^*$\hspace*{2cm}\par
\clearpage
\noindent140\hfill{\footnotesize\textsc{Bemerkungen.\quad Konforme Übertragung des Sphäroids auf den Kegelmantel.}}\par\bigskip
\begin{center}\textsc{Bemerkungen.}\end{center}
\begingroup\small
Die vorstehende Aufzeichnung ist zusammen mit den beiden Tabellen einem Notizbuch entnommen. Sie dürfte aus dem Jahr 1823 oder 1824 stammen.

In den beiden Formeln für $6q$ wurden die Ausdrücke für die Glieder dritter Ordnung geändert. Bei \textsc{Gauss} lauten sie
\begingroup\footnotesize
\[
-\frac{(1+ee-3(1+4ee+e^4)\mu\mu+15(1+ee)(1+ee)\mu^4-14e^4\mu^6)(1-ee\mu\mu)(1-\mu\mu)}{3(1-ee)^3\mu^4}\rho^3\qquad .
\]
\par\endgroup
und
\begingroup\footnotesize
\[
-\frac{(1+ee-(1+6ee+7e^4)\mu\mu+(9ee+21e^4)\mu^4-14e^4\mu^6)(1-ee\mu\mu)(1-\mu\mu)}{3(1-ee)^3\mu^4}\delta^3.
\]
\par\endgroup
In der ersten Tabelle wurden die Überschriften der einzelnen Spalten hinzugefügt.

Für die geodätische Linie gilt
\[
\frac{\cos\varphi\sin A}{\sqrt{(1-ee\sin\varphi^2)}}=\text{const};\qquad(A=\text{Azimut})
\]
daher gilt wegen
\[
\frac rm=\frac{a\cos\varphi}{\mu\sqrt{(1-ee\sin\varphi^2)}},
\]
\[
\frac rm\sin A=\text{const.}
\]
Differenziert man diese Gleichung, so ergibt sich:
\[
\operatorname{cotang}A.\mathrm dA=\frac{\mathrm dm}{m}-\frac{\mathrm dr}{r}=-\frac{\sin\varphi}{\mu}.\frac{\mathrm dr}{r}
\]
oder, da $\operatorname{cotang}A=\dfrac{\mathrm dr}{r\,\mathrm d\Theta}$ und $A=\zeta-\Theta$ gilt:
\[
\mathrm d\zeta=\left(1-\frac{\sin\varphi}{\mu}\right)\mathrm d\Theta.
\]
Die Azimutreduktion $\zeta^0-Z$ erhält man nach Band IV, S.~278, aus der Gleichung
\[
\zeta^0-Z=(\tfrac13l^0+\tfrac16l')s\ldots,
\]
wobei $l^0$ und $l'$ hier die Werte von $l=-\dfrac{\mathrm dm}{m\,\mathrm dr}\sin\zeta=-\dfrac{6q}{r}\sin\zeta$ an den Endpunkten sind. Setzt man für $\dfrac{\sin\zeta}{r}$ einen mittleren Wert $=\dfrac{\Theta'-\Theta^0}{s}$ an, so ergibt sich:
\[
\zeta^0-Z=-(2q^0+q')(\Theta'-\Theta^0).
\]
\hfill\textsc{Krüger, Börsch.}\par
\par\endgroup
\vfill\begin{center}\rule{.24\textwidth}{.4pt}\end{center}
\clearpage
\null\vfill
\begin{center}
{\LARGE KONFORME ABBILDUNG\\[8pt]DES SPHÄROIDS IN DER EBENE.}\par\bigskip
{\Large (PROJEKTIONSMETHODE\\DER HANNOVERSCHEN LANDESVERMESSUNG.)}
\end{center}
\vfill\null
\endgroup

\par\clearpage\null\thispagestyle{empty}\clearpage
\begin{center}
{\Large\textbf{NACHLASS.}}\par\medskip
{\large\textbf{[KONFORME ABBILDUNG DES SPHÄROIDS\\IN DER EBENE.]}}\par\smallskip
\rule{18mm}{.4pt}\par\medskip
[1.]\par\smallskip
[Berechnung der geografischen Breite und Länge aus den ebenen rechtwinkligen Koordinaten.]
\end{center}
[Bei der konformen Übertragung der Sphäroidfläche auf die Ebene wird ein Meridian, der Hauptmeridian, durch eine Gerade, die \(x\)-Achse, dargestellt. Jeder Abschnitt auf der Abszissenachse ist dem Teil des Hauptmeridians gleich, dessen Bild er ist.

Es sei \(a\) die große Halbachse und \(e\) die Exzentrizität der Meridianellipse. Einem Punkt auf der Ellipsoidfläche, dessen Breite \(\Phi\) und dessen Länge \(\lambda\) ist, sollen in der Ebene die rechtwinkligen Koordinaten \(x,y\) entsprechen. Zum Schnittpunkt des Parallelkreises von der Breite \(\Phi\) mit dem Hauptmeridian gehöre die Abszisse \(\xi\), und zum Endpunkt der Abszisse \(x\) die Breite \(\varphi\). \(\xi\) und \(x\) sind also zugleich die entsprechenden Meridianbögen, vom Äquator an gemessen.]

Es sei ein Linienelement
\[=\sqrt{\{\mathrm d\Phi^2+(\Theta(\Phi))^2\mathrm d\lambda^2\}};\]
\noindent man setze
\[\int\frac{\mathrm d\Phi}{\Theta(\Phi)}=\mathrm f(\xi),\]

\par\clearpage
\noindent144\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\noindent so wird
\[\mathrm f(x+iy)=\mathrm f(\xi)+i\lambda=\mathrm F(\Phi)+i\lambda.\]
[Für das Sphäroid ist
\[
\begin{aligned}
\mathrm ds^2&=\frac{aa(1-ee)^2}{(1-ee\sin\Phi^2)^3}\mathrm d\Phi^2+\frac{aa\cos\Phi^2}{1-ee\sin\Phi^2}\mathrm d\lambda^2\\
&=\frac{aa(1-ee)^2}{(1-ee\sin\Phi^2)^3}\GaussOldenburgBracePair{\mathrm d\Phi^2+\left(\frac{(1-ee\sin\Phi^2)\cos\Phi}{1-ee}\right)^2\mathrm d\lambda^2}.
\end{aligned}
\]
Entwickelt man \(\mathrm f(x+iy)\) nach Potenzen von \(iy\), so ergibt sich:
\[
\begin{aligned}
\mathrm f(\xi)=\mathrm F(\Phi)&=\mathrm f(x)-\tfrac12yy\mathrm f''(x)+\tfrac1{24}y^4\mathrm f^{\mathrm{IV}}(x)-\ldots\\
\lambda&=y\mathrm f'(x)-\tfrac16y^3\mathrm f'''(x)+\tfrac1{120}y^5\mathrm f^{\mathrm V}(x)-\ldots.
\end{aligned}
\]
Für \(y=0\) ist \(\Phi=\varphi\), also]
\[\mathrm F(\varphi)=\mathrm f(x).\]
[Da \(\dfrac1{\Theta(\varphi)}=\mathrm F'(\varphi)\), so ist]
\[\mathrm F'(\varphi)=\frac{1-ee}{(1-ee\sin\varphi^2)\cos\varphi}.\]
[\(x\) wächst mit \(\varphi\), also]
\[\mathrm dx=\frac{a(1-ee)\mathrm d\varphi}{(1-ee\sin\varphi^2)^{\frac32}},\]
\noindent[mithin wird]
\[\mathrm f'(x)=\frac{(1-ee\sin\varphi^2)^{\frac12}}{a\cos\varphi},\]
\noindent[und weiter]
\[
\begin{aligned}
\mathrm f''(x)&=\frac{(1-ee\sin\varphi^2)\sin\varphi}{aa\cos\varphi^2}\\
\mathrm f'''(x)&=\frac{(1-ee\sin\varphi^2)^{\frac32}}{a^3(1-ee)\cos\varphi^3}\{1+(1-3ee)\sin\varphi^2+ee\sin\varphi^4\}\\
&\left[=\frac{(1-ee\sin\varphi^2)^{\frac32}}{a^3(1-ee)\cos\varphi^3}\{(1-ee)(2-\cos\varphi^2)+ee\cos\varphi^4\}\right]\\
\mathrm f^{\mathrm{IV}}(x)&=\frac{(1-ee\sin\varphi^2)^2\sin\varphi}{a^4(1-ee)^2\cos\varphi^4}\{5-9ee+(1-4ee+15e^4)\sin\varphi^2\\
&\hspace{32mm}+(ee-13e^4)\sin\varphi^4+4e^4\sin\varphi^6\}\\
&\left[=\frac{(1-ee\sin\varphi^2)^2\sin\varphi}{a^4(1-ee)^2\cos\varphi^4}\{(1-ee)^2(6-\cos\varphi^2)+ee(1-ee)\cos\varphi^4-4e^4\cos\varphi^6\}\right]
\end{aligned}
\]
{\centering usw.\par}
[Das Gesetz der Differentiation ist das folgende.]

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill145\par\medskip
Man setze
\[\frac{\sqrt{(1-ee\sin\varphi^2)}}{a\cos\varphi}=t,\qquad[\sin\varphi=s]\]
\noindent und
\[\mathrm f^n(x)=t^nu,\]
\noindent so ist
\[\mathrm f^{n+1}(x)=t^{n+1}\left\{nus+\frac{\partial u}{\partial s}.\frac{(1-ss)(1-eess)}{1-ee}\right\}\]
\noindent oder, wenn man die Potenzen von \(ee\) vernachlässigt,
\[\mathrm f^{n+1}(x)=t^{n+1}\left\{nus+\frac{\partial u}{\partial s}(1-ss)(1+ee(1-ss))\right\}.\]
So findet man für
\[
\begin{array}{c|c}
n&u\\\hline
1&1\\2&s\\3&1+ss+ee(1-ss)^2\\4&5s+s^3+ee(1-ss)^2s
\end{array}
\]
[Die Substitution der Werte von \(\mathrm f'(x)\) und \(\mathrm f'''(x)\) in der Gleichung für \(\lambda\) gibt:]
\[
\lambda=\frac{(1-ee\sin\varphi^2)^{\frac12}}{a\cos\varphi}y-\frac{(1-ee\sin\varphi^2)^{\frac32}}{6a^3(1-ee)\cos\varphi^3}(2(1-ee)-(1-ee)\cos\varphi^2+ee\cos\varphi^4)y^3\ldots
\]
[Setzt man]
\[\mathrm F(\Phi)=\mathrm F(\varphi)+\omega,\]
\noindent[wo also
\[\omega=-\tfrac12yy\mathrm f''(x)+\tfrac1{24}y^4\mathrm f^{\mathrm{IV}}(x)\ldots\]
\noindent ist, so wird]
\[\begin{aligned}\Phi&=\mathrm G\{\mathrm F(\varphi)+\omega\}\\&=\varphi+A\omega+B\omega\omega+C\omega^3+\ldots,\end{aligned}\]
\noindent[wobei]
\[A=\left[\frac{\mathrm d\varphi}{\mathrm dF}=\right]\frac{(1-ee\sin\varphi^2)\cos\varphi}{1-ee}.\]
[Wenn
\[-\mathrm F'(\varphi)=\frac{\partial\omega}{\partial\varphi}\]
\noindent gesetzt wird, so ist aber]
\[
\begin{aligned}
&1+\frac{\partial A}{\partial\varphi}.\omega+\frac{\partial B}{\partial\varphi}.\omega\omega+\frac{\partial C}{\partial\varphi}.\omega^3\ldots\\
&=A\mathrm F'+2B\mathrm F'.\omega+[3C\mathrm F'.\omega\omega+4D\mathrm F'.\omega^3+]\ldots;
\end{aligned}
\]
\noindent{\small IX.\hfill19}\par

\par\clearpage
\noindent146\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\noindent[daraus folgt:]
\[
\begin{array}{cc}
A\mathrm F'=1&2B=AA'\\2B\mathrm F'=A'&3C=AB'\\3C\mathrm F'=B'&4D=AC'\\\text{etc.}&\text{etc.}
\end{array}
\]
\[
\begin{aligned}
A'&=-\frac{\sin\varphi}{1-ee}(1+2ee-3ee\sin\varphi^2)\\
B&=-\frac{1-ee\sin\varphi^2}{2(1-ee)^2}\sin\varphi\cos\varphi(1+2ee-3ee\sin\varphi^2).
\end{aligned}
\]
[Wird in der Gleichung \(\Phi=\varphi+A\omega+B\omega\omega+\ldots\) für \(\omega\) der Wert eingesetzt, so ist zunächst
\[\Phi=\varphi-\tfrac12A\mathrm f''(x).yy+\left(\tfrac1{24}A\mathrm f^{\mathrm{IV}}(x)+\tfrac14B(\mathrm f''(x))^2\right)y^4\ldots;\]
\noindent mit den obigen Werten für \(A\) und \(B\) und den Werten von \(\mathrm f''(x)\) und \(\mathrm f^{\mathrm{IV}}(x)\), S.~144, erhält man daher:]
\[
\begin{aligned}
\Phi={}&\varphi-\frac{(1-ee\sin\varphi^2)^2\operatorname{tang}\varphi}{2aa(1-ee)}yy\\
&+\frac{(1-ee\sin\varphi^2)^3\sin\varphi}{24a^4(1-ee)^3\cos\varphi^3}\{5-9ee-(2+7ee-21e^4)\sin\varphi^2\\
&\hspace{45mm}+(10ee-22e^4)\sin\varphi^4+4e^4\sin\varphi^6\}y^4\ldots
\end{aligned}
\]
\noindent[oder]
\[
\begin{aligned}
\Phi={}&\varphi-\frac{(1-ee\sin\varphi^2)^2\operatorname{tang}\varphi}{2aa(1-ee)}yy\\
&+\frac{(1-ee\sin\varphi^2)^3\sin\varphi}{24a^4(1-ee)^3\cos\varphi^3}\{3(1-ee)^2+(2-11ee)(1-ee)\cos\varphi^2\\
&\hspace{45mm}+10ee(1-ee)\cos\varphi^4-4e^4\cos\varphi^6\}y^4\ldots
\end{aligned}
\]
[Wenn \(\Phi=\varphi-z\) gesetzt wird, so ist
\[\log\operatorname{hyp}\sin\Phi=\log\operatorname{hyp}\sin\varphi-\frac1{\operatorname{tang}\varphi}z-\tfrac12\frac1{\sin\varphi^2}zz\ldots;\]
\noindent mithin:]
\[
\begin{aligned}
\log\operatorname{hyp}\sin\Phi={}&\log\operatorname{hyp}\sin\varphi-\frac{(1-ee\sin\varphi^2)^2}{2aa(1-ee)}yy\\
&+\frac{(1-ee\sin\varphi^2)^3}{12a^4(1-ee)^2}\left\{1-7ee+5ee\cos\varphi^2-\frac{2e^4}{1-ee}\cos\varphi^4\right\}y^4\ldots.
\end{aligned}
\]
{\centering [2.]\par
[Berechnung der Meridiankonvergenz aus den ebenen rechtwinkligen Koordinaten.]\par}
[Die Meridiankonvergenz \(c\) ist der Winkel, den das Bild des Meridians mit der Parallelen zur \(x\)-Achse bildet. \(x\) sei nach Norden positiv, dann ist:
\[\operatorname{tang}c=-\frac{\mathrm dy}{\mathrm dx}.\]

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill147\par\medskip
Aus der Gleichung, die in der Ebene den Meridian von der Länge \(\lambda\) darstellt:
\[\lambda=\operatorname{const.}=y\mathrm f'(x)-\tfrac16y^3\mathrm f'''(x)\ldots,\]
\noindent folgt aber
\[\frac{\mathrm dy}{\mathrm dx}=-\frac{y\mathrm f''(x)-\tfrac16y^3\mathrm f^{\mathrm{IV}}(x)\ldots}{\mathrm f'(x)-\tfrac12yy\mathrm f'''(x)\ldots},\]
\noindent also ist:]
\[
\begin{aligned}
\operatorname{tang}c&=\frac{y\mathrm f''(x)-\tfrac16y^3\mathrm f^{\mathrm{IV}}(x)\ldots}{\mathrm f'(x)-\tfrac12yy\mathrm f'''(x)\ldots}\\
&\left[=y\frac{\mathrm f''(x)}{\mathrm f'(x)}\left\{1-yy\left(\tfrac16\frac{\mathrm f^{\mathrm{IV}}(x)}{\mathrm f''(x)}-\tfrac12\frac{\mathrm f'''(x)}{\mathrm f'(x)}\right)\ldots\right\}. \right.
\end{aligned}
\]
Daher wird nach S.~144]
\[\operatorname{tang}c=D.\frac{\sqrt{(1-ee\sin\varphi^2)}}a y\operatorname{tang}\varphi,\]
\noindent wo
\[
\begin{aligned}
\log\operatorname{hyp}D&=\left(-\tfrac16\frac{\mathrm f^{\mathrm{IV}}(x)}{\mathrm f''(x)}+\tfrac12\frac{\mathrm f'''(x)}{\mathrm f'(x)}\right)yy\ldots\\
&=-\tfrac13yy\frac{(1-ee\sin\varphi^2)^2}{aa(1-ee)^2}(1-3ee+2ee\sin\varphi^2)\ldots
\end{aligned}
\]
\noindent[oder näherungsweise]
\[=-\tfrac13\frac{yy}{aa}(1-ee).\]
[Ferner hat man:]
\[c=y\frac{\mathrm f''(x)}{\mathrm f'(x)}-\tfrac16y^3\left\{\frac{\mathrm f^{\mathrm{IV}}(x)}{\mathrm f'(x)}-\frac{3\mathrm f''(x)\mathrm f'''(x)}{(\mathrm f'(x))^2}+2\left(\frac{\mathrm f''(x)}{\mathrm f'(x)}\right)^3\right\}\ldots\]
\noindent[oder, wenn
\[\frac{\mathrm f''(x)}{\mathrm f'(x)}=\mathrm h(x)\]
\noindent gesetzt wird,
\[c=y\mathrm h(x)-\tfrac16y^3\mathrm h''(x)\ldots].\]
\[
\begin{aligned}
\mathrm h(x)&=\frac{(1-ee\sin\varphi^2)^{\frac12}\sin\varphi}{a\cos\varphi}\\
\mathrm h'(x)&=\frac{1-ee\sin\varphi^2}{aa(1-ee)\cos\varphi^2}\{1-2ee\sin\varphi^2+ee\sin\varphi^4\}\\
{[}\mathrm h''(x)&=\frac{2(1-ee\sin\varphi^2)^{\frac32}\sin\varphi}{a^3(1-ee)^2\cos\varphi^3}\{1-3ee+(2ee+4e^4)\sin\varphi^2\\
&\hspace{37mm}-(ee+5e^4)\sin\varphi^4+2e^4\sin\varphi^6\}\\
&=\frac{2(1-ee\sin\varphi^2)^{\frac32}\sin\varphi}{a^3(1-ee)^2\cos\varphi^3}\{(1-ee)^2-ee(1-ee)\cos\varphi^4-2e^4\cos\varphi^6\}].
\end{aligned}
\]
\noindent\hfill{\small19*}\par

\par\clearpage
\noindent148\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
Also ist:
\[
\begin{aligned}
c={}&\frac{\sqrt{(1-ee\sin\varphi^2)}}a\operatorname{tang}\varphi.y\\
&-\tfrac13\frac{(1-ee\sin\varphi^2)^{\frac32}\sin\varphi}{a^3(1-ee)^2\cos\varphi^3}\{1-3ee+(2ee+4e^4)\sin\varphi^2\\
&\hspace{44mm}-(ee+5e^4)\sin\varphi^4+2e^4\sin\varphi^6\}y^3\ldots
\end{aligned}
\]
\noindent[oder]
\[
\begin{aligned}
c={}&\frac{\sqrt{(1-ee\sin\varphi^2)}}a\operatorname{tang}\varphi.y\\
&-\tfrac13\frac{(1-ee\sin\varphi^2)^{\frac32}\sin\varphi}{a^3(1-ee)^2\cos\varphi^3}\{(1-ee)^2\quad *\quad-ee(1-ee)\cos\varphi^4-2e^4\cos\varphi^6\}y^3\ldots.
\end{aligned}
\]
[Man hat auch, wenn man \(\lambda\) einführt:]
\[c=\lambda\sin\varphi-\frac{(1-ee\sin\varphi^2)^{\frac32}\operatorname{tang}\varphi}{6a^3(1-ee)^2}\{(1-ee)^2-3ee(1-ee)\cos\varphi^2-4e^4\cos\varphi^4\}y^3\ldots.\]
\medskip
{\centering [3.]\par}
Zur numerischen Berechnung sind folgende Formeln am bequemsten. Es sei
\[
\begin{aligned}
L&=\frac{(1-ee\sin\varphi^2)^{\frac12}y}{a\rho\cos\varphi}\\
M&=\frac{(1-ee\sin\varphi^2)^2\operatorname{tang}\varphi.yy}{2aa(1-ee)\rho}\\
N&=\frac{(1-ee\sin\varphi^2)^{\frac12}}{a\rho}\operatorname{tang}\varphi.y.
\end{aligned}
\]
Dann ist
\[
\begin{aligned}
\log\lambda&=\log L-A.LL\\
\log(\varphi-\Phi)&=\log M-B.LL\\
\log c&=\log N-C.LL,
\end{aligned}
\]
\noindent wo die Logarithmen von \(A,B,C\) am bequemsten aus einer besonderen Tafel mit dem Argument \(\varphi\) genommen werden.

Zur Berechnung dieser Tafel dienen die Formeln:
\[
\begin{aligned}
A&=H\left\{0{,}75-\tfrac14\cos2\varphi+\frac{ee}{2(1-ee)}\cos\varphi^4\right\}\\
B&=H\left\{0{,}75+\frac{2-11ee}{4(1-ee)}\cos\varphi^2+\frac{5ee}{2(1-ee)}\cos\varphi^4-\frac{e^4}{(1-ee)^2}\cos\varphi^6\right\}\\
C&=H\left\{1-\frac{ee}{1-ee}\cos\varphi^4-\frac{2e^4}{(1-ee)^2}\cos\varphi^6\right\},
\end{aligned}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill149\par\medskip
\noindent wo
\[H=\tfrac13k\rho\rho.10^7,\qquad\log H=5{,}531\,8128-10\]
[\(k=\) Modul der Briggs'schen Logarithmen und \(\rho=\dfrac1{206264{,}8\ldots}\)

Die Korrekturen \(A.LL,B.LL,C.LL\) werden in Einheiten der 7.~Dezimalstelle erhalten. \(\lambda,\varphi-\Phi\) und \(c\) erhält man in Bogensekunden.

Der nachfolgenden Tabelle für die Logarithmen von \(A,B,C\) liegt der Abplattungswert \(\frac1{302{,}68}\) zugrunde].
\begin{center}
\begingroup\scriptsize\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}[t]{|r|r|r|r|}\hline
\(\varphi\)&\(\log A\)&\(\log B\)&\(\log C\)\\\hline\hline
&\(-10\)&\(-10\)&\(-10\)\\
\(50^\circ\;0'\)&\(5{,}431\,6218\)&\(5{,}510\,4149\)&\(5{,}531\,3175\)\\
\(3\)&\(8555\)&\(2206\)&\(95\)\\
\(6\)&\(5{,}432\,0889\)&\(0263\)&\(5{,}531\,3216\)\\
\(9\)&\(3222\)&\(5{,}509\,8319\)&\(36\)\\
\(12\)&\(5552\)&\(6376\)&\(57\)\\
\(15\)&\(7881\)&\(4432\)&\(77\)\\
\hline
\(18\)&\(5{,}433\,0208\)&\(2488\)&\(97\)\\
\(21\)&\(2532\)&\(0544\)&\(5{,}531\,3318\)\\
\(24\)&\(4854\)&\(5{,}508\,8600\)&\(38\)\\
\(27\)&\(7174\)&\(6656\)&\(59\)\\
\(30\)&\(9494\)&\(4712\)&\(79\)\\
\hline
\(33\)&\(5{,}434\,1810\)&\(2768\)&\(99\)\\
\(36\)&\(4124\)&\(0823\)&\(5{,}531\,3419\)\\
\(39\)&\(6438\)&\(5{,}507\,8878\)&\(39\)\\
\(42\)&\(8748\)&\(6934\)&\(59\)\\
\(45\)&\(5{,}435\,1057\)&\(4989\)&\(79\)\\
\hline
\(48\)&\(3364\)&\(3044\)&\(99\)\\
\(51\)&\(5668\)&\(1100\)&\(5{,}531\,3519\)\\
\(54\)&\(7971\)&\(5{,}506\,9155\)&\(38\)\\
\(57\)&\(5{,}436\,0271\)&\(7210\)&\(58\)\\
\(51\quad0\)&\(2570\)&\(5265\)&\(78\)\\
\hline
\(3\)&\(4867\)&\(3320\)&\(98\)\\
\(6\)&\(7161\)&\(1375\)&\(5{,}531\,3617\)\\
\(9\)&\(9454\)&\(5{,}505\,9430\)&\(37\)\\
\(12\)&\(5{,}437\,1745\)&\(7485\)&\(56\)\\
\(15\)&\(4033\)&\(5540\)&\(76\)\\
\hline
\(18\)&\(6319\)&\(3595\)&\(95\)\\
\(21\)&\(8604\)&\(1650\)&\(5{,}531\,3714\)\\
\(24\)&\(5{,}438\,0886\)&\(5{,}504\,9704\)&\(34\)\\
\(27\)&\(3166\)&\(7759\)&\(53\)\\
\(30\)&\(5444\)&\(5814\)&\(72\)\\
\hline
\(33\)&\(7720\)&\(3869\)&\(91\)\\
\(36\)&\(9994\)&\(1924\)&\(5{,}531\,3810\)\\
\(39\)&\(5{,}439\,2266\)&\(5{,}503\,9979\)&\(30\)\\
\(42\)&\(4535\)&\(8034\)&\(49\)\\
\(45\)&\(6803\)&\(6089\)&\(68\)\\
\hline\end{tabular}
\hfill
\begin{tabular}[t]{|r|r|r|r|}\hline
\(\varphi\)&\(\log A\)&\(\log B\)&\(\log C\)\\\hline\hline
&\(-10\)&\(-10\)&\(-10\)\\
\(51^\circ45'\)&\(5{,}439\,6803\)&\(5{,}503\,6089\)&\(5{,}531\,3868\)\\
\(48\)&\(9068\)&\(4144\)&\(87\)\\
\(51\)&\(5{,}440\,1332\)&\(2199\)&\(5{,}531\,3906\)\\
\(54\)&\(3593\)&\(0254\)&\(24\)\\
\(57\)&\(5852\)&\(5{,}502\,8310\)&\(43\)\\
\(52\quad0\)&\(8109\)&\(6365\)&\(62\)\\
\hline
\(3\)&\(5{,}441\,0364\)&\(4420\)&\(81\)\\
\(6\)&\(2616\)&\(2476\)&\(99\)\\
\(9\)&\(4867\)&\(0531\)&\(5{,}531\,4018\)\\
\(12\)&\(7115\)&\(5{,}501\,8587\)&\(36\)\\
\(15\)&\(9361\)&\(6643\)&\(55\)\\
\hline
\(18\)&\(5{,}442\,1605\)&\(4699\)&\(73\)\\
\(21\)&\(3847\)&\(2755\)&\(91\)\\
\(24\)&\(6087\)&\(0812\)&\(5{,}531\,4110\)\\
\(27\)&\(8325\)&\(5{,}500\,8868\)&\(28\)\\
\(30\)&\(5{,}443\,0560\)&\(6925\)&\(46\)\\
\hline
\(33\)&\(2793\)&\(4982\)&\(64\)\\
\(36\)&\(5024\)&\(3039\)&\(82\)\\
\(39\)&\(7254\)&\(1096\)&\(5{,}531\,4200\)\\
\(42\)&\(9480\)&\(5{,}499\,9153\)&\(18\)\\
\(45\)&\(5{,}444\,1705\)&\(7211\)&\(36\)\\
\hline
\(48\)&\(3927\)&\(5269\)&\(54\)\\
\(51\)&\(6148\)&\(3327\)&\(72\)\\
\(54\)&\(8366\)&\(1384\)&\(89\)\\
\(57\)&\(5{,}445\,0581\)&\(5{,}498\,9443\)&\(5{,}531\,4307\)\\
\(53\quad0\)&\(2795\)&\(7501\)&\(25\)\\
\hline
\(3\)&\(5006\)&\(5560\)&\(43\)\\
\(6\)&\(7215\)&\(3618\)&\(60\)\\
\(9\)&\(9422\)&\(1677\)&\(78\)\\
\(12\)&\(5{,}446\,1627\)&\(5{,}497\,9737\)&\(95\)\\
\(15\)&\(3829\)&\(7796\)&\(5{,}531\,4413\)\\
\hline
\(18\)&\(6029\)&\(5856\)&\(30\)\\
\(21\)&\(8227\)&\(3916\)&\(48\)\\
\(24\)&\(5{,}447\,0423\)&\(1976\)&\(65\)\\
\(27\)&\(2617\)&\(0036\)&\(83\)\\
\(30\)&\(4808\)&\(5{,}496\,8097\)&\(5{,}531\,4500\)\\
\hline\end{tabular}
\hfill
\begin{tabular}[t]{|r|r|r|r|}\hline
\(\varphi\)&\(\log A\)&\(\log B\)&\(\log C\)\\\hline\hline
&\(-10\)&\(-10\)&\(-10\)\\
\(53^\circ30'\)&\(5{,}447\,4808\)&\(5{,}496\,8097\)&\(5{,}531\,4500\)\\
\(33\)&\(6997\)&\(6158\)&\(17\)\\
\(36\)&\(9184\)&\(4219\)&\(34\)\\
\(39\)&\(5{,}448\,1369\)&\(2281\)&\(51\)\\
\(42\)&\(3551\)&\(0343\)&\(68\)\\
\(45\)&\(5731\)&\(5{,}495\,8405\)&\(85\)\\
\hline
\(48\)&\(7909\)&\(6468\)&\(5{,}531\,4602\)\\
\(51\)&\(5{,}449\,0084\)&\(4530\)&\(19\)\\
\(54\)&\(2258\)&\(2594\)&\(35\)\\
\(57\)&\(4428\)&\(0657\)&\(52\)\\
\(54\quad0\)&\(6597\)&\(5{,}494\,8721\)&\(5{,}531\,4669\)\\
\hline
\(3\)&\(8763\)&\(6785\)&\(86\)\\
\(6\)&\(5{,}450\,0927\)&\(4850\)&\(5{,}531\,4702\)\\
\(9\)&\(3089\)&\(2915\)&\(19\)\\
\(12\)&\(5248\)&\(0980\)&\(35\)\\
\(15\)&\(7405\)&\(5{,}493\,9046\)&\(52\)\\
\hline
\(18\)&\(9560\)&\(7112\)&\(68\)\\
\(21\)&\(5{,}451\,1712\)&\(5179\)&\(84\)\\
\(24\)&\(3863\)&\(3245\)&\(5{,}531\,4801\)\\
\(27\)&\(6010\)&\(1313\)&\(17\)\\
\(30\)&\(8156\)&\(5{,}492\,9380\)&\(33\)\\
\hline
\(33\)&\(5{,}452\,0299\)&\(7448\)&\(49\)\\
\(36\)&\(2440\)&\(5516\)&\(65\)\\
\(39\)&\(4579\)&\(3585\)&\(81\)\\
\(42\)&\(6715\)&\(1654\)&\(97\)\\
\(45\)&\(8849\)&\(5{,}491\,9724\)&\(5{,}531\,4913\)\\
\hline
\(48\)&\(5{,}453\,0981\)&\(7794\)&\(29\)\\
\(51\)&\(3110\)&\(5865\)&\(45\)\\
\(54\)&\(5237\)&\(3936\)&\(60\)\\
\(57\)&\(7362\)&\(2007\)&\(76\)\\
\(55\quad0\)&\(9484\)&\(0079\)&\(92\)\\
\hline\end{tabular}
\endgroup
\end{center}

\par\clearpage
\noindent150\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
{\centering [4.]\par}
[Es ist auch]
\[\lambda=A'\frac{\sqrt{(1-ee\sin\varphi^2)}}a.\frac y{\cos\varphi},\]
\noindent wo
\[\log\operatorname{hyp}A'=-\tfrac13cc-\tfrac16\frac{(1-ee\sin\varphi^2)^2}{aa(1-ee)}yy\ldots\]
\noindent oder
\[=-\tfrac13\lambda\lambda+\frac{1-ee}{6aa}\left(1-\frac{e^4}{(1-ee)^2}\cos\varphi^4\right)yy\ldots\]
\noindent[und näherungsweise]
\[=-\tfrac13\lambda\lambda+\frac{1-ee}{6aa}yy.\]
[Ferner ist]
\[\Phi=\varphi-B'\frac{(1-ee\sin\varphi^2)^2}{2aa(1-ee)}\operatorname{tang}\varphi.yy,\]
\noindent wo [näherungsweise]
\[
\begin{aligned}
\log\operatorname{hyp}B'&=-\tfrac14\lambda\lambda-\tfrac16\frac{yy}{aa}\\
&=-\tfrac5{12}\lambda\lambda+\tfrac16cc\\
&=-\tfrac14cc-\tfrac5{12}\frac{yy}{aa}.
\end{aligned}
\]
Auch kann man setzen
\[c=C'\frac{\sqrt{(1-ee\sin\varphi^2)}}a\operatorname{tang}\varphi.y,\]
\noindent wo
\[
\log\operatorname{hyp}C'=-\tfrac13cc-\tfrac13\left\{\frac{1-ee\sin\varphi^2}{aa}-\frac{ee(1-ee\sin\varphi^2)\cos\varphi^2(1-ee+2ee\cos\varphi^2)}{aa(1-ee)^2}\right\}yy\ldots
\]
\noindent[oder näherungsweise
\[=-\tfrac13cc-\tfrac13\frac{1-ee}{aa}yy].\]

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill151\par\medskip
{\centering [5.]\par}
Wenn die Lage der Punkte durch Koordinaten \(x,y\) dargestellt wird, wobei die erste Koordinate im Meridian gleichförmig wächst, findet man die Breite \(\Phi\) des Orts, die Konvergenz seines Meridians \(c\) und seine Länge \(\lambda\) auf folgende Art.

Es sei \(\varphi\) die zur Abszisse \(x\) im Meridian gehörige Breite,
\[
\begin{aligned}
q&=\operatorname{Kompl.}\log\sqrt{(1-ee\sin\varphi^2)}\\
E&=\frac{1-ee}{6aa}.k.10^7\\
H&=\frac{k.10^7}{3.206265^2}.
\end{aligned}
\]
[\(k\) Modul der Briggs'schen Logarithmen
\[
\begin{aligned}
\log B&=\log\frac{206264{,}8\ldotp\ldotp}a-q,\qquad\log A=\log\frac{206264{,}8\ldotp\ldotp}{a(1-ee)}-3q\\
\log C&=\log\frac{206264{,}8\ldotp\ldotp}{2aa(1-ee)}-4q.
\end{aligned}
\]
Für den Abplattungswert \(\frac1{302{,}68}\) ist:]
\[
\begin{aligned}
\log E&=2{,}24756\,29768-10,\qquad\log H=5{,}53181\,27903-10\\
\log B&=8{,}50982\,72984-10-q\\
\log C&=\log\frac{AB}{2.206264{,}8\ldotp\ldotp}=1{,}40707\,38825-10-4q.
\end{aligned}
\]
[Zur Berechnung von \(A\) und \(B\) lässt sich direkt die Tabelle von S.~84 benutzen, oder man kann \(q\) aus der Tabelle von S.~77 entnehmen.]
\[
\begin{aligned}
c&=(1)By\operatorname{tang}\varphi&\log(1)&=-2Eyy-Hcc\\
\lambda&=(2)B\frac y{\cos\varphi}&\log(2)&=+Eyy-H\lambda\lambda\\
\Phi&=\varphi-(3)Cyy\operatorname{tang}\varphi&\log(3)&=-\tfrac34H\lambda\lambda-Eyy\\
&&&=-\tfrac54H\lambda\lambda+\tfrac12Hcc\\
&&&=-\tfrac34Hcc-\tfrac52Eyy.
\end{aligned}
\]
[\(\log(1),\log(2),\log(3)\) werden in Einheiten der 7.~Dezimalstelle erhalten. \(c,\lambda,\Phi-\varphi\) ergeben sich in Bogensekunden.]

\begingroup
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 152}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\begin{center}
[Berechnung des Vergrößerungsverhältnisses \(n\).]\par\medskip
[6.]
\end{center}
[\(n\) ist das Verhältnis eines Linienelements in der Ebene zum entsprechenden
Element auf dem Ellipsoid.]

Es sei
\[
\begin{aligned}
f'(x)&=a\\
f''(x)&=b\\
f'''(x)&=c\\
f^{\mathrm{IV}}(x)&=d
\end{aligned}
\]
\centerline{usw.}
\medskip
[Man setze
\[
\xi=x-w,
\]
\noindent dann folgt aus
\[
f(x+iy)=f(x-w)+i\lambda:\mathclose{]}
\]
\[
f(x)-\tfrac12byy+\tfrac1{24}dy^4-\tfrac1{720}fy^6\ldots
=f(x)-aw+\tfrac12bww-\tfrac16cw^3\ldots.
\]
[Setzt man]
\[
at=\tfrac12byy-\tfrac1{24}dy^4+\tfrac1{720}fy^6\ldots,
\]
\noindent [so ist]
\[
t=w-\frac b{2a}ww+\frac c{6a}w^3\ldots
\]
\noindent [oder umgekehrt]
\[
w=t+\frac b{2a}tt+\left(\frac{bb}{2aa}-\frac c{6a}\right)t^3\ldots;
\]
\noindent [mithin wird]
\[
w=\frac b{2a}yy+\left(\frac{b^3}{8a^3}-\frac d{24a}\right)y^4
+\left(\frac{b^5}{16a^5}-\frac{b^3c}{48a^4}-\frac{bbd}{48a^3}+\frac f{720a}\right)y^6\ldots
\]
\noindent [und]
\[
\xi=x-\frac b{2a}yy+\frac{aad-3b^3}{24a^3}y^4
-\frac{a^4f-15aabbd-15ab^3c+45b^5}{720a^5}y^6\ldots.
\]
[Da
\[
\begin{aligned}
f'(\xi)&=f'(x)-wf''(x)+\tfrac12wwf'''(x)-\tfrac16w^3f^{\mathrm{IV}}(x)+\ldots\\
&=a-bw+\tfrac12cww-\tfrac16dw^3+\ldots
\end{aligned}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 153}\par\medskip

\noindent ist, so wird]
\[
\begin{aligned}
f'(\xi)=a\biggl\{1-\tfrac12\frac{bb}{aa}yy
 &+\left(\tfrac1{24}\frac{bd}{aa}+\tfrac18\frac{bbc}{a^3}-\tfrac18\frac{b^4}{a^4}\right)y^4\\
 &-\left(\tfrac1{720}\frac{bf}{aa}+\tfrac1{48}\frac{bcd}{a^3}
 -\tfrac1{12}\frac{b^4c}{a^5}+\tfrac1{16}\frac{b^6}{a^6}\right)y^6\ldots\biggr\}.
\end{aligned}
\]
[Nach S.\ 144 ist
\[
\begin{aligned}
f(\xi)&=f(x)-\tfrac12byy+\tfrac1{24}dy^4\ldots\\
\lambda&=ay-\tfrac16cy^3+\tfrac1{120}ey^5\ldots;
\end{aligned}
\]
\noindent setzt man
\[
\begin{aligned}
\frac{\partial f(\xi)}{\partial x}={]}&\ a\left(1-\tfrac12\frac ca yy+\tfrac1{24}\frac ea y^4\ldots\right)=u\\
\left[\frac{\partial\lambda}{\partial x}={}\right]&\ a\left(\frac ba y-\tfrac16\frac da y^3+\tfrac1{120}\frac fa y^5\ldots\right)=v,
\end{aligned}
\]
\noindent [so ist]
\[
\begin{aligned}
\frac{u}{f'(\xi)}&=\frac{\cos c}{n}=1+\left(-\tfrac12\frac ca+\tfrac12\frac{bb}{aa}\right)yy\\
 &\quad+\left(\tfrac1{24}\frac ea-\tfrac1{24}\frac{bd}{aa}-\tfrac38\frac{bbc}{a^3}
 +\tfrac38\frac{b^4}{a^4}\right)y^4\ldots\\
\frac{v}{f'(\xi)}&=\frac{\sin c}{n}=\frac ba y
-\left(\tfrac16\frac da-\tfrac12\frac{b^3}{a^3}\right)y^3\ldots,
\end{aligned}
\]
\noindent [wobei \(c\) wieder die Meridiankonvergenz bezeichnet. Daraus ergibt sich]
\[
\frac1{nn}=1+\left(-\frac ca+2\frac{bb}{aa}\right)yy
+\left(\tfrac1{12}\frac ea-\tfrac5{12}\frac{bd}{aa}+\tfrac14\frac{cc}{aa}
-\tfrac54\frac{bbc}{a^3}+2\frac{b^4}{a^4}\right)y^4\ldots
\]
\noindent [und]
\[
2\log n=\left(\frac ca-2\frac{bb}{aa}\right)yy
+\left(-\tfrac1{12}\frac ea+\tfrac5{12}\frac{bd}{aa}+\tfrac14\frac{cc}{aa}
-\tfrac34\frac{bbc}{a^3}\right)y^4\ldots.
\]
\noindent [Der Logarithmus ist hier wie in den folgenden Artikeln der hyperbolische Logarithmus.]

\begin{center}[7.]\end{center}
[Es ist auch]
\[
\log n-ic=\log f'(\xi)-\log f'(x+iy),
\]
\noindent [mithin]
\[
\log n=\log f'(\xi)-\text{Realteil }\log f'(x+iy).
\]
[Nun ist]
\[
\log f'(\xi)=\log a-\frac{bb}{2aa}yy+\frac{aabd+3abbc-6b^4}{24a^4}y^4\ldots,
\]
\[
[f'(x+iy)=a\left(1+i\frac ba y-\tfrac12\frac ca yy-\tfrac16i\frac da y^3
+\tfrac1{24}\frac ea y^4\ldots\right)
\]
\noindent\textsc{ix.}\hfill 20\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 154}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\[
\begin{aligned}
\log f'(x+iy)=\log a
 &+\tfrac12\left(\frac{bb}{aa}-\frac ca\right)yy
 +\left(\frac{ae-4bd+3cc}{24aa}-\frac{(bb-ac)^2}{4a^4}\right)y^4\ldots\\
 &+i\left(\frac ba y-\left(\tfrac16\frac da-\tfrac12\frac{bc}{aa}
 +\tfrac13\frac{b^3}{a^3}\right)y^3\ldots\right)\mathclose{]}
\end{aligned}
\]
\[
\text{Realteil }\log f'(x+iy)=\log a+\frac{bb-ac}{2aa}yy
+\frac{a^3e-4aabd-3aacc+12abbc-6b^4}{24a^4}y^4\ldots.
\]
\noindent Also
\[
\begin{aligned}
\log n&=\frac{ac-2bb}{2aa}yy-\frac{aae-5abd-3acc+9bbc}{24a^3}y^4\ldots
 \quad\text{[vgl. S.\ 153;}\\
c&=\frac ba y-\frac{aad-3abc+2b^3}{6a^3}y^3\ldots,
 \quad\text{vgl. S.\ 147.}
\end{aligned}
\]
\noindent Setzt man in die erste Gleichung für \(a=f'(x)\), \(b=f''(x)\) usw. die
Werte von S.\ 144 ein, so erhält man]
\[
\begin{aligned}
\log n={}&\frac{(1-ee\sin\varphi^2)^2}{2aa(1-ee)}yy\\
 &-\frac{(1-ee\sin\varphi^2)^3}{12a^4(1-ee)^3}
 \{1-3ee+(ee+15e^4)\sin\varphi^2-14e^4\sin\varphi^4\}y^4\ldots
\end{aligned}
\]
\noindent [wobei \(a\) wieder die große Halbachse und \(e\) die Exzentrizität bezeichnet].

\begin{center}[8.]\end{center}
Oder setzt man
\[
\begin{aligned}
\frac1{f'(x)}&=\theta(x)=\alpha=\frac1a\\
\theta'(x)&=\beta=-\frac b{aa}=-\sin\varphi\\
\theta''(x)&=\gamma=\frac{2bb-ac}{a^3}\\
\theta'''(x)&=\delta=\frac{-6b^3+6abc-aad}{a^4}\\
\theta^{\mathrm{IV}}(x)&=\varepsilon
=\frac{24b^4-36abbc+6aacc+8aabd-a^3e}{a^5}\qquad\text{usw.,}
\end{aligned}
\]
\noindent [so wird]
\[
\begin{aligned}
\log n&=-\frac{\gamma}{2\alpha}yy+
 \frac{\alpha\alpha\varepsilon-3\alpha\beta\delta-3\alpha\gamma\gamma+3\beta\beta\gamma}{24\alpha^3}
 y^4\ldots,\\
n&=1-\frac{\gamma}{2\alpha}yy+
 \frac{\alpha\alpha\varepsilon-3\alpha\beta\delta+3\beta\beta\gamma}{24\alpha^3}
 y^4\ldots.
\end{aligned}
\]

\begin{center}[9.]\end{center}
Man hat auch [wenn man \(\dfrac{1}{f'(\xi)}=\theta(\xi)\) setzt]
\[
\frac{\partial\partial\log n}{\partial x^2}+\frac{\partial\partial\log n}{\partial y^2}
=-\frac{\theta''(\xi)}{nn\theta(\xi)}.
\]
Ist nun
\[
\frac{\theta''(\xi)}{\theta(\xi)}=-A-Byy-Cy^4-\ldots,
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 155}\par\medskip

\noindent so ist \(\left[\dfrac{\partial A}{\partial x}=A',
\dfrac{\partial A'}{\partial x}=A'',\ \text{usw. gesetzt}\right]\)
\[
\begin{aligned}
\log n={}&\tfrac12Ayy+\tfrac1{12}(B-AA-\tfrac12 A'')y^4\\
 &+\bigl(\tfrac1{30}C-\tfrac1{360}B''-\tfrac7{180}AB+\tfrac1{45}A^3
 +\tfrac1{180}A'A'+\tfrac1{120}AA''+\tfrac1{720}A^{\mathrm{IV}}\bigr)y^6\ldots.
\end{aligned}
\]

\begin{center}[10.]\end{center}
[Es ist]
\[
\begin{gathered}
\log n=N\\
\frac{\partial\partial N}{\partial x^2}+\frac{\partial\partial N}{\partial y^2}
=\frac{(1-ee\sin\Phi^2)^2}{aann(1-ee)}
\end{gathered}
\]
\noindent oder
\[
\frac{n\partial\partial n}{\partial x^2}+\frac{n\partial\partial n}{\partial y^2}
-\left(\frac{\partial n}{\partial x}\right)^2-\left(\frac{\partial n}{\partial y}\right)^2
=\frac{(1-ee\sin\Phi^2)^2}{aa(1-ee)}.
\]

\begin{center}
[Beziehungen zwischen \(x,y\) und \(\xi,\lambda\).]\par\medskip
[11.]
\end{center}
[Die Umkehrung der Reihen für \(\xi\) und \(\lambda\) in Art.\ 6 ergibt Folgendes, da nach Art.\ 8
\[
a=\frac1\alpha,\quad b=-\frac{\beta}{\alpha\alpha},\quad
c=-\frac{\gamma}{\alpha\alpha}+\frac{2\beta\beta}{\alpha^3},\quad
d=-\frac{\delta}{\alpha\alpha}+\frac{6\beta\gamma}{\alpha^3}
-\frac{6\beta^3}{\alpha^4},\quad\text{usw. ist,]}
\]
\[
\begin{aligned}
x&=\xi-\tfrac12\alpha\beta\lambda\lambda
+\tfrac1{24}(\alpha^3\delta-2\alpha\alpha\beta\gamma-5\alpha\beta^3)\lambda^4\ldots\\
y&=\alpha\lambda-\tfrac16(\alpha\alpha\gamma-2\alpha\beta\beta)\lambda^3\ldots.
\end{aligned}
\]

\begin{center}[12.]\end{center}
Setzt man
\[
\int\mathrm e^{-\vartheta(t)}\,\mathrm dt=f(t),\qquad
\text{[also nach Art.\ 8: }\theta(t)=\mathrm e^{\vartheta(t)}\text{]}
\]
\noindent und
\[
\begin{array}{l@{\quad}l@{\quad}l}
\vartheta'(x)=\alpha_1&\text{[so gilt]:}&f''(x)=(-\alpha_1)f'(x)\\
\vartheta''(x)=\beta_1&&f'''(x)=(\alpha_1\alpha_1-\beta_1)f'(x)\\
\vartheta'''(x)=\gamma_1&&
 f^{\mathrm{IV}}(x)=(-\alpha_1^3+3\alpha_1\beta_1-\gamma_1)f'(x)\\
\vartheta^{\mathrm{IV}}(x)=\delta_1&&
 f^{\mathrm V}(x)=(\alpha_1^4-6\alpha_1\alpha_1\beta_1+4\alpha_1\gamma_1
 +3\beta_1\beta_1-\delta_1)f'(x)\\
\mathopen{[}\vartheta^{\mathrm V}(x)=\varepsilon_1&&
 f^{\mathrm{VI}}(x)=(-\alpha_1^5+10\alpha_1^3\beta_1-10\alpha_1\alpha_1\gamma_1
 -15\alpha_1\beta_1\beta_1+5\alpha_1\delta_1\\
&&\multicolumn{1}{r}{{}+10\beta_1\gamma_1-\varepsilon_1)f'(x)]}\\
\qquad\text{usw.}&&\multicolumn{1}{c}{\text{usw.,}}
\end{array}
\]
\noindent\hfill \(20^{*}\)\hspace*{.17\linewidth}\par
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 156}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\noindent [und die Reihen für \(\xi\) und \(\lambda\) in Art.\ 6 gehen über in]
\[
\begin{aligned}
\xi&=x+\tfrac12\alpha_1yy+
  (\tfrac1{12}\alpha_1^3+\tfrac18\alpha_1\beta_1-\tfrac1{24}\gamma_1)y^4\\
 &\quad+(\tfrac1{45}\alpha_1^5+\tfrac5{72}\alpha_1^3\beta_1
 -\tfrac1{144}\alpha_1\alpha_1\gamma_1+\tfrac1{48}\alpha_1\beta_1\beta_1
 -\tfrac1{144}\alpha_1\delta_1-\tfrac1{72}\beta_1\gamma_1
 +\tfrac1{720}\varepsilon_1)y^6\ldots\\
\lambda&=yf'(x)\{1-\tfrac16(\alpha_1\alpha_1-\beta_1)yy+
  \tfrac1{120}(\alpha_1^4-6\alpha_1\alpha_1\beta_1+4\alpha_1\gamma_1
  +3\beta_1\beta_1-\delta_1)y^4\ldots\}.
\end{aligned}
\]

\begin{center}
[13.]\par\medskip
[Berechnung der ebenen rechtwinkligen Koordinaten aus der geografischen Breite und Länge.]
\end{center}
Bei der umgekehrten Aufgabe [die Koordinaten \(x,y\) aus der Breite \(\Phi\) und
der Länge \(\lambda\) zu berechnen] bezeichnen wir mit \(\mathrm g\) die Umkehrfunktion
von \(f\), sodass \(\mathrm g(f(x))=x\) ist, und setzen \(\mathrm F(\Phi)=\mathrm F\).

Man hat dann
\[
\begin{aligned}
\mathopen{[}x+iy&=\mathrm g(\mathrm F+i\lambda)\\
x&=\mathrm g(\mathrm F)-\frac{\lambda\lambda}{2}\mathrm g''(\mathrm F)
 +\frac{\lambda^4}{24}\mathrm g^{\mathrm{IV}}(\mathrm F)\ldots\\
y&=\lambda\mathrm g'(\mathrm F)-\frac{\lambda^3}{6}\mathrm g'''(\mathrm F)
 +\frac{\lambda^5}{120}\mathrm g^{\mathrm V}(\mathrm F)\ldots]\\
\mathrm g(\mathrm F)&=\mathrm X,
\end{aligned}
\]
\noindent [wenn \(\mathrm X\) nun die Abszisse bezeichnet, die zum Schnittpunkt des
Breitenkreises \(\Phi\) mit dem Hauptmeridian gehört. Nach Art.\ 1 ist daher
\(f(\mathrm X)=\mathrm F(\Phi)\), also
\(\dfrac{\mathrm d\mathrm X}{\mathrm d\mathrm F}=\dfrac1{f'(\mathrm X)}\). Damit ergibt sich]
\[
\begin{gathered}
\mathrm g'(\mathrm F)=\frac1{f'(\mathrm X)}=\frac{ac}{p}=h,\\
c=\cos\Phi,\qquad s=\sin\Phi,\qquad p=\surd(1-ee\sin\Phi^2)
\end{gathered}
\]
[\(a\) große Halbachse und \(e\) Exzentrizität].

Für die weitere Differentiation [gilt nach S.\ 144]
\[
\frac{\mathrm d\Phi}{\mathrm d\mathrm F}=\frac{ppc}{1-ee}
 \left[=c+\delta c^3;\qquad\frac{ee}{1-ee}=\delta\right]
\]
\noindent oder, wenn man die höheren Potenzen von \(ee\) vernachlässigt,
\(\dfrac{\mathrm d\Phi}{\mathrm d\mathrm F}=c+eec^3\). Mithin

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 157}\par\medskip

\[
\begin{aligned}
\frac{\mathrm ds}{\mathrm d\mathrm F}
 &=\frac{pp(1-ss)}{1-ee}\left[=cc+\delta c^4,\qquad
 \frac{\mathrm dc}{\mathrm d\mathrm F}=-\frac{ppsc}{1-ee}=-s(c+\delta c^3)\right];\\
\frac{\mathrm dh}{\mathrm d\mathrm F}&=-sh.
\end{aligned}
\]
Gilt also \(\mathrm g^n(\mathrm F)=hu\), wobei \(u\) eine rationale Funktion von \(c\) ist, so ergibt sich
\[
\left[\mathrm g^{n+1}(\mathrm F)=-sh\left\{u+\frac{\mathrm du}{\mathrm dc}(c+\delta c^3)\right\}\right.
\]
\noindent und, wenn man die höheren Potenzen von \(ee\) vernachlässigt,]
\[
\mathrm g^{n+1}(\mathrm F)=-sh\left\{u+\frac{\mathrm du}{\mathrm dc}(c+eec^3)\right\};
\]
\noindent ist aber
\[
\mathrm g^n\mathrm F=shu,
\]
\noindent wobei \(u\) eine rationale Funktion von \(c\) ist, so ergibt sich
\[
\left[\mathrm g^{n+1}(\mathrm F)=-h\left\{u(1-2cc-\delta c^4)
 +\frac{\mathrm du}{\mathrm dc}(1-cc)(c+\delta c^3)\right\}\right.
\]
\noindent und, wenn man die höheren Potenzen von \(ee\) vernachlässigt,]
\[
\mathrm g^{n+1}(\mathrm F)=-h\left\{u(1-2cc-eec^4)
 +\frac{\mathrm du}{\mathrm dc}(1-cc)(c+eec^3)\right\}.
\]
Bezeichnet man [also] der Kürze halber
\(\dfrac{ee}{1-ee}=\dfrac{2\omega-1}{(\omega-1)^2}\) mit \(\delta\),
[wobei \(\omega\) die Abplattung ist,] so ergeben sich die aufeinanderfolgenden Ableitungen
\[
\begin{aligned}
\mathopen{[}\mathrm g'(\mathrm F)&=\phantom{+}h\\
\mathrm g''(\mathrm F)&=-hs\\
\mathrm g'''(\mathrm F)&=+h(1-2cc-\delta c^4)\\
\mathrm g^{\mathrm{IV}}(\mathrm F)&=-hs(1-6cc-9\delta c^4-4\delta\delta c^6)\\
\mathrm g^{\mathrm V}(\mathrm F)&={]}+h(1-20cc+(24-58\delta)c^4+(72\delta-64\delta\delta)c^6
 +(77\delta\delta-24\delta^3)c^8+28\delta^3c^{10})
\end{aligned}
\]
\centerline{usw.}
\medskip

Folglich [wenn nun sowohl \(x\) als auch \(\mathrm X\) von einem bestimmten Ausgangspunkt
an nach Süden positiv gezählt werden und \(y\) dasselbe Vorzeichen wie \(\lambda\) hat]
\[
\begin{aligned}
x&=\mathrm X-\frac{asc}{2\surd(1-eess)}\lambda\lambda
 +\frac{asc}{24\surd(1-eess)}(1-6cc-9\delta c^4-4\delta\delta c^6)\lambda^4\ldots\\
y&=\frac{ac}{\surd(1-eess)}\lambda
 -\frac{ac}{6\surd(1-eess)}(1-2cc-\delta c^4)\lambda^3\\
 &\quad+\frac{ac}{120\surd(1-eess)}(1-20cc+(24-58\delta)c^4\ldots)\lambda^5\ldots
\end{aligned}
\]

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 158}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\noindent [oder auch]
\[
\begin{aligned}
x&=\mathrm X-\frac{asc}{2p}\lambda\lambda-\frac{asc}{24p(1-ee)^2}
 (5-ee-(6+6ee)ss+(9ee+3e^4)s^4-4e^4s^6)\lambda^4\ldots\\
y&=\frac{ac}{p}\lambda+\frac{ac}{6p(1-ee)}(1-2ss+ees^4)\lambda^3\ldots
\end{aligned}
\]
\noindent [oder]
\[
y=\frac{ac}{p}\sin\lambda+\frac{ac^3}{3p(1-ee)}
 (1-\tfrac12ee-\tfrac12eess)\sin\lambda^3\ldots,
\]
\noindent wofür man auch schreiben kann [wenn die höheren Potenzen von \(ee\) vernachlässigt werden]
\[
y=\frac{ac}{p}\sin\lambda+\frac{ac^3}{3\surd(1-ee)}\sin\lambda^3.
\]
[Vernachlässigt man dieselben Terme, so ergibt sich]
\[
\begin{aligned}
x&=\mathrm X-\frac{2asc}{p}\sin\tfrac12\lambda^2
 \left(1+cc(2+3eecc)\sin\tfrac12\lambda^2\right)\\
 &=\mathrm X-\frac{2asc}{p}\sin\tfrac12\lambda^2
 \left(1+2cc\frac{p^3}{(1-ee)^{\frac32}}\sin\tfrac12\lambda^2\right).
\end{aligned}
\]

\begin{center}
[14.]\par\medskip
Berechnung der Meridiankonvergenz aus den geografischen Koordinaten.
\end{center}
[Die Meridiankonvergenz \(c\) ist auch gleich dem Winkel, den im Punkt \(\Phi,\lambda\)
der Meridian mit der Kurve bildet, deren Abbildung in der Ebene eine Parallele
zur \(x\)-Achse ist. Dann gilt
\[
\begin{aligned}
\operatorname{tang}c&=\frac{-\lambda\mathrm g''(\mathrm F)+\tfrac16\lambda^3\mathrm g^{\mathrm{IV}}(\mathrm F)\ldots}
 {\mathrm g'(\mathrm F)-\tfrac12\lambda\lambda\mathrm g'''(\mathrm F)\ldots}\\
 &=-\lambda\frac{\mathrm g''(\mathrm F)}{\mathrm g'(\mathrm F)}
 +\tfrac16\lambda^3\left(\frac{\mathrm g^{\mathrm{IV}}(\mathrm F)}{\mathrm g'(\mathrm F)}
 -3\frac{\mathrm g''(\mathrm F)\mathrm g'''(\mathrm F)}{(\mathrm g'(\mathrm F))^2}\right)\ldots\mathclose{]}\\
\operatorname{tang}c&=\lambda\sin\Phi+\tfrac13\lambda^3\sin\Phi
 (1+3\delta\cos\Phi^4+2\delta\delta\cos\Phi^6)\ldots
\end{aligned}
\]
\noindent [oder]
\[
\begin{aligned}
\operatorname{tang}c&=\operatorname{tang}\lambda\sin\Phi
 \left\{1+\tfrac13\operatorname{tang}\lambda^2\cos\Phi^4\,.\,ee
 \frac{3-ee-2ee\sin\Phi^2}{(1-ee)^2}\ldots\right\}\\
 &=\operatorname{tang}\lambda\sin\Phi
 \left\{1+\tfrac13\operatorname{tang}\lambda^2\cos\Phi^4\,.\,ee
 \frac{3(1-ee)+2ee\cos\Phi^2}{(1-ee)^2}\ldots\right\}
\end{aligned}
\]
\noindent [oder auch]
\[
c=\lambda\sin\Phi+\tfrac13\lambda^3\sin\Phi\cos\Phi^2
 (1+3\delta\cos\Phi^2+2\delta\delta\cos\Phi^4)\ldots.
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 159}\par\medskip

\begin{center}
[15.]\par\medskip
[Reduktion des sphäroidischen Azimuts auf das ebene Azimut.]
\end{center}
Die Korrektur der beobachteten Azimute ist
\[
-\alpha(x'-x)\eta+\beta(x'-x)\eta^3+\gamma(y'-y)\eta\eta,
\]
\noindent wo \(\eta=\tfrac13(y'+2y)\).

[\(x,y\) sind die ebenen Koordinaten des Beobachtungspunkts, \(x'y'\) die
Koordinaten des Punkts, zu dem das Azimut bestimmt wird. Die \(x\)-Achse ist
dabei nach Süden, die \(y\)-Achse nach Westen positiv.]
\[
\begin{aligned}
\alpha&=\frac1{2aa(1-ee)qq}\\
\beta&=\frac{1-3ee+(ee+15e^4)\sin\varphi^2-14e^4\sin\varphi^4}{6a^4(1-ee)^3q^3}\\
\gamma&=\frac{ee\sin2\Phi}{2a^3(1-ee)^2q^{\frac52}}\\
\mathopen{[}q&=\frac1{1-ee\sin\varphi^2},
\end{aligned}
\]
\noindent oder in Bogensekunden und für Briggs'sche Logarithmen]
\[
\alpha=\frac{\mathfrak A}{qq},\qquad
\beta=\frac{\mathfrak B}{q^3}\{1+\mathfrak C\sin\varphi^2-\mathfrak D\sin\varphi^4\},\qquad
\gamma=\frac{\mathfrak E\sin2\Phi}{q^{\frac52}}
\]
\[
\begin{alignedat}{2}
{[}\mathfrak A&=\frac1{2aa(1-ee)\rho}
 &\qquad \log\mathfrak A&=1{,}407\,0739-10\\
\mathfrak B&=\frac{1-3ee}{6a^4(1-ee)^3\rho}
 &\log\mathfrak B&=7{,}317\,8248-30\\
\mathfrak C&=\frac{ee+15e^4}{1-3ee}
 &\log\mathfrak C&=7{,}868\,9880-10\\
\mathfrak D&=\frac{14e^4}{1-3ee}
 &\log\mathfrak D&=6{,}793\,4664-10\\
\mathfrak E&=\frac{ee}{2a^3(1-ee)\rho}
 &\log\mathfrak E&=2{,}424\,6792-20\\
\rho&=\frac1{206264{,}8..}\mathclose{]},
\end{alignedat}
\]
\noindent [wobei der Abplattungswert \(\dfrac1{302{,}68}\) verwendet wurde.
\(\alpha,\beta,\gamma\) gehören zum Argument
\(\tfrac13(x'+2x)=x+\tfrac13(x'-x)\)].

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 160}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\begin{center}
\(\left[\text{Tabelle für }\log\frac{1}{1-ee\sin\varphi^2}=\log q.\right]\)
\end{center}
{\footnotesize
\setlength{\tabcolsep}{4pt}
\GaussNewcommand{\arraystretch}{1.03}
\noindent\makebox[\linewidth][c]{%
\begin{tabular}{|l|r|r|r||l|r|r|r|}
\hline
\multicolumn{1}{|c|}{\rule{0pt}{18pt}\shortstack{\(x\)\\(Meter)}} & \(\log\dfrac{10^7}{1-ee\sin\varphi^2}\) & \multicolumn{2}{c||}{Diff.}
 & \multicolumn{1}{c|}{\shortstack{\(x\)\\(Meter)}} & \(\log\dfrac{10^7}{1-ee\sin\varphi^2}\) & \multicolumn{2}{c|}{Diff.} \\[.5ex]
\cline{1-4}\cline{5-8}
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{800}\,000 & 14014,096 & \raisebox{-5pt}[0pt][0pt]{90,289} &  & \makebox[1.15em][r]{}\makebox[1.65em][r]{0} & 17597,264 & \raisebox{-5pt}[0pt][0pt]{87,869} & 129 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{78} & 104,385 & \raisebox{-5pt}[0pt][0pt]{90,298} & 9 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{2} & 685,133 & \raisebox{-5pt}[0pt][0pt]{87,737} & 132 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{76} & 194,683 & \raisebox{-5pt}[0pt][0pt]{90,303} & 5 & \makebox[1.15em][r]{}\makebox[1.65em][r]{4} & 772,870 & \raisebox{-5pt}[0pt][0pt]{87,601} & 136 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{74} & 284,986 & \raisebox{-5pt}[0pt][0pt]{90,304} & 1 & \makebox[1.15em][r]{}\makebox[1.65em][r]{6} & 860,471 & \raisebox{-5pt}[0pt][0pt]{87,461} & 140 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{72} & 375,290 & \raisebox{-5pt}[0pt][0pt]{90,302} & 2 & \makebox[1.15em][r]{}\makebox[1.65em][r]{8} & 17947,932 & \raisebox{-5pt}[0pt][0pt]{87,319} & 142 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{700}\,000 & 465,592 & \raisebox{-5pt}[0pt][0pt]{90,296} & 6 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{100}\,000 & 18035,251 & \raisebox{-5pt}[0pt][0pt]{87,173} & 146 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{68} & 555,888 & \raisebox{-5pt}[0pt][0pt]{90,287} & 9 & \makebox[1.15em][r]{}\makebox[1.65em][r]{12} & 122,424 & \raisebox{-5pt}[0pt][0pt]{87,023} & 150 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{66} & 646,175 & \raisebox{-5pt}[0pt][0pt]{90,273} & 14 & \makebox[1.15em][r]{}\makebox[1.65em][r]{14} & 209,447 & \raisebox{-5pt}[0pt][0pt]{86,870} & 153 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{64} & 736,448 & \raisebox{-5pt}[0pt][0pt]{90,257} & 16 & \makebox[1.15em][r]{}\makebox[1.65em][r]{16} & 296,317 & \raisebox{-5pt}[0pt][0pt]{86,713} & 157 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{62} & 826,705 & \raisebox{-5pt}[0pt][0pt]{90,237} & 20 & \makebox[1.15em][r]{}\makebox[1.65em][r]{18} & 383,030 & \raisebox{-5pt}[0pt][0pt]{86,554} & 159 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{600}\,000 & 14916,942 & \raisebox{-5pt}[0pt][0pt]{90,214} & 23 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{200}\,000 & 469,584 & \raisebox{-5pt}[0pt][0pt]{86,391} & 163 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{58} & 15007,156 & \raisebox{-5pt}[0pt][0pt]{90,187} & 27 & \makebox[1.15em][r]{}\makebox[1.65em][r]{22} & 555,975 & \raisebox{-5pt}[0pt][0pt]{86,224} & 167 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{56} & 097,343 & \raisebox{-5pt}[0pt][0pt]{90,156} & 31 & \makebox[1.15em][r]{}\makebox[1.65em][r]{24} & 642,199 & \raisebox{-5pt}[0pt][0pt]{86,054} & 170 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{54} & 187,499 & \raisebox{-5pt}[0pt][0pt]{90,122} & 34 & \makebox[1.15em][r]{}\makebox[1.65em][r]{26} & 728,253 & \raisebox{-5pt}[0pt][0pt]{85,881} & 173 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{52} & 277,621 & \raisebox{-5pt}[0pt][0pt]{90,085} & 37 & \makebox[1.15em][r]{}\makebox[1.65em][r]{28} & 814,134 & \raisebox{-5pt}[0pt][0pt]{85,704} & 177 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{500}\,000 & 367,706 & \raisebox{-5pt}[0pt][0pt]{90,043} & 42 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{300}\,000 & 899,838 & \raisebox{-5pt}[0pt][0pt]{85,525} & 179 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{48} & 457,749 & \raisebox{-5pt}[0pt][0pt]{89,999} & 44 & \makebox[1.15em][r]{}\makebox[1.65em][r]{32} & 18985,363 & \raisebox{-5pt}[0pt][0pt]{85,341} & 184 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{46} & 547,748 & \raisebox{-5pt}[0pt][0pt]{89,950} & 49 & \makebox[1.15em][r]{}\makebox[1.65em][r]{34} & 19070,704 & \raisebox{-5pt}[0pt][0pt]{85,155} & 186 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{44} & 637,698 & \raisebox{-5pt}[0pt][0pt]{89,898} & 52 & \makebox[1.15em][r]{}\makebox[1.65em][r]{36} & 155,859 & \raisebox{-5pt}[0pt][0pt]{84,964} & 191 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{42} & 727,596 & \raisebox{-5pt}[0pt][0pt]{89,843} & 55 & \makebox[1.15em][r]{}\makebox[1.65em][r]{38} & 240,823 & \raisebox{-5pt}[0pt][0pt]{84,771} & 193 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{400}\,000 & 817,439 & \raisebox{-5pt}[0pt][0pt]{89,784} & 59 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{400}\,000 & 325,594 & \raisebox{-5pt}[0pt][0pt]{84,574} & 197 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{38} & 907,223 & \raisebox{-5pt}[0pt][0pt]{89,722} & 62 & \makebox[1.15em][r]{}\makebox[1.65em][r]{42} & 410,168 & \raisebox{-5pt}[0pt][0pt]{84,374} & 200 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{36} & 15996,945 & \raisebox{-5pt}[0pt][0pt]{89,656} & 66 & \makebox[1.15em][r]{}\makebox[1.65em][r]{44} & 494,542 & \raisebox{-5pt}[0pt][0pt]{84,171} & 203 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{34} & 16086,601 & \raisebox{-5pt}[0pt][0pt]{89,587} & 69 & \makebox[1.15em][r]{}\makebox[1.65em][r]{46} & 578,713 & \raisebox{-5pt}[0pt][0pt]{83,964} & 207 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{32} & 176,188 & \raisebox{-5pt}[0pt][0pt]{89,514} & 73 & \makebox[1.15em][r]{}\makebox[1.65em][r]{48} & 662,677 & \raisebox{-5pt}[0pt][0pt]{83,754} & 210 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{300}\,000 & 265,702 & \raisebox{-5pt}[0pt][0pt]{89,437\rlap{.}} & 77 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{500}\,000 & 746,431 & \raisebox{-5pt}[0pt][0pt]{83,540} & 214 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{28} & 355,139 & \raisebox{-5pt}[0pt][0pt]{89,357} & 80 & \makebox[1.15em][r]{}\makebox[1.65em][r]{52} & 829,971 & \raisebox{-5pt}[0pt][0pt]{83,324} & 216 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{26} & 444,496 & \raisebox{-5pt}[0pt][0pt]{89,274} & 83 & \makebox[1.15em][r]{}\makebox[1.65em][r]{54} & 913,295 & \raisebox{-5pt}[0pt][0pt]{83,104} & 220 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{24} & 533,770 & \raisebox{-5pt}[0pt][0pt]{89,187} & 87 & \makebox[1.15em][r]{}\makebox[1.65em][r]{56} & 19996,399 & \raisebox{-5pt}[0pt][0pt]{82,881} & 223 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{22} & 622,957 & \raisebox{-5pt}[0pt][0pt]{89,096} & 91 & \makebox[1.15em][r]{}\makebox[1.65em][r]{58} & 20079,280 & \raisebox{-5pt}[0pt][0pt]{82,655} & 226 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{200}\,000 & 712,053 & \raisebox{-5pt}[0pt][0pt]{89,002} & 94 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{600}\,000 & 161,935 & \raisebox{-5pt}[0pt][0pt]{82,425} & 230 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{18} & 801,055 & \raisebox{-5pt}[0pt][0pt]{88,905} & 97 & \makebox[1.15em][r]{}\makebox[1.65em][r]{62} & 244,360 & \raisebox{-5pt}[0pt][0pt]{82,193} & 232 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{16} & 889,960 & \raisebox{-5pt}[0pt][0pt]{88,803} & 102 & \makebox[1.15em][r]{}\makebox[1.65em][r]{64} & 326,553 & \raisebox{-5pt}[0pt][0pt]{81,957} & 236 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{14} & 16978,763 & \raisebox{-5pt}[0pt][0pt]{88,699} & 104 & \makebox[1.15em][r]{}\makebox[1.65em][r]{66} & 408,510 & \raisebox{-5pt}[0pt][0pt]{81,717} & 240 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{12} & 17067,462 & \raisebox{-5pt}[0pt][0pt]{88,591} & 108 & \makebox[1.15em][r]{}\makebox[1.65em][r]{68} & 490,227 & \raisebox{-5pt}[0pt][0pt]{81,474} & 243 \\
\makebox[1.15em][r]{$+$}\makebox[1.65em][r]{100}\,000 & 156,053 & \raisebox{-5pt}[0pt][0pt]{88,479} & 112 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{700}\,000 & 571,701 & \raisebox{-5pt}[0pt][0pt]{81,230} & 244 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{8} & 244,532 & \raisebox{-5pt}[0pt][0pt]{88,364} & 115 & \makebox[1.15em][r]{}\makebox[1.65em][r]{72} & 652,931 & \raisebox{-5pt}[0pt][0pt]{80,980} & 250 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{6} & 332,896 & \raisebox{-5pt}[0pt][0pt]{88,246} & 118 & \makebox[1.15em][r]{}\makebox[1.65em][r]{74} & 733,911 & \raisebox{-5pt}[0pt][0pt]{80,728} & 252 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{4} & 421,142 & \raisebox{-5pt}[0pt][0pt]{88,124} & 122 & \makebox[1.15em][r]{}\makebox[1.65em][r]{76} & 814,639 & \raisebox{-5pt}[0pt][0pt]{80,473} & 255 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{2} & 509,266 & \raisebox{-5pt}[0pt][0pt]{87,998} & 126 & \makebox[1.15em][r]{}\makebox[1.65em][r]{78} & 895,112 & \raisebox{-5pt}[0pt][0pt]{80,214} & 259 \\
\makebox[1.15em][r]{}\makebox[1.65em][r]{0} & 17597,264 &  & 129 & \makebox[1.15em][r]{$-$}\makebox[1.65em][r]{800}\,000 & 20975,326 &  &  \\
\end{tabular}%
}\par}
\begin{center}
[Die Tabelle ist mit dem Abplattungswert \(\frac1{302{,}68}\) berechnet. Der
Ausgangspunkt für die \(x\)-Koordinaten hat die Breite
\(\varphi=51^\circ31^{\prime}48^{\prime\prime}{,}70\).]
\end{center}
\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 161}\par\medskip

\begin{center}
[Tabelle zur Berechnung der Azimutkorrektur.]
\end{center}
{\scriptsize
\setlength{\tabcolsep}{1.6pt}
\GaussNewcommand{\arraystretch}{1.08}
\noindent\makebox[\linewidth][c]{%
\begin{tabular}{|r|r|r|r|r||r|r|r|r|r|}
\hline
\multicolumn{1}{|c|}{\rule{0pt}{18pt}\shortstack{\(x\)\\(Meter)}} & \multicolumn{1}{c|}{\(\varphi\)} & \multicolumn{1}{c|}{\shortstack{\(\log\alpha\)\\\( 1{,}\ldots.-10\)}} & \multicolumn{1}{c|}{\shortstack{\(\log\beta\)\\\( 7{,}\ldots.-30\)}} & \multicolumn{1}{c||}{\shortstack{\(\log\gamma\)\\\( 2{,}\ldots.-20\)}} &
\multicolumn{1}{c|}{\shortstack{\(x\)\\(Meter)}} & \multicolumn{1}{c|}{\(\varphi\)} & \multicolumn{1}{c|}{\shortstack{\(\log\alpha\)\\\( 1{,}\ldots.-10\)}} & \multicolumn{1}{c|}{\shortstack{\(\log\beta\)\\\( 7{,}\ldots.-30\)}} & \multicolumn{1}{c|}{\shortstack{\(\log\gamma\)\\\( 2{,}\ldots.-20\)}} \\[.65ex]
\cline{1-5}\cline{6-10}
\rule{0pt}{1.5em}&&&&&&&&&\\
$+800\,000$ & \makebox[1.8em][r]{$44^\circ$}\makebox[1.5em][r]{$20^{\prime}$}\makebox[3.3em][r]{$1^{\prime\prime}{,}546$} & 1,404\,2711 & 7,31511 & 2,42106 & $+300\,000$ & \makebox[1.8em][r]{$48^\circ$}\makebox[1.5em][r]{$49^{\prime}$}\makebox[3.3em][r]{$57^{\prime\prime}{,}275$} & 1,403\,8208 & 7,31467 & 2,41671 \\
$790\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$25$}\makebox[3.3em][r]{$25{,}585$} & 621 & 10 & 108 & $290\,000$ & \makebox[1.8em][r]{$48$}\makebox[1.5em][r]{$55$}\makebox[3.3em][r]{$21{,}061$} & 118 & 66 & 652 \\
$780\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$30$}\makebox[3.3em][r]{$49{,}618$} & 530 & 09 & \makebox[0pt][r]{\(\mathord{{}^{\prime}_{.}}\)\,}109 & $280\,000$ & \makebox[1.8em][r]{$49$}\makebox[1.5em][r]{$0$}\makebox[3.3em][r]{$44{,}843$} & 1,403\,8029 & 65 & 633 \\
$770\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$36$}\makebox[3.3em][r]{$13{,}646$} & 440 & 09 & 110 & $270\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$6$}\makebox[3.3em][r]{$8{,}619$} & 1,403\,7939 & 64 & 611 \\
$760\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$41$}\makebox[3.3em][r]{$37{,}669$} & 350 & 08 & 111 & $260\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$11$}\makebox[3.3em][r]{$32{,}390$} & 850 & 63 & 590 \\
\cline{1-5}\cline{6-10}
$+750\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$47$}\makebox[3.3em][r]{$1{,}687$} & 259 & 07 & 111 & $+250\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$16$}\makebox[3.3em][r]{$56{,}157$} & 761 & 62 & 569 \\
$740\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$52$}\makebox[3.3em][r]{$25{,}700$} & 169 & 06 & 110 & $240\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$22$}\makebox[3.3em][r]{$19{,}918$} & 671 & 61 & 547 \\
$730\,000$ & \makebox[1.8em][r]{$44$}\makebox[1.5em][r]{$57$}\makebox[3.3em][r]{$49{,}708$} & 1,404\,2079 & 05 & 110 & $230\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$27$}\makebox[3.3em][r]{$43{,}674$} & 582 & 60 & 525 \\
$720\,000$ & \makebox[1.8em][r]{$45$}\makebox[1.5em][r]{$3$}\makebox[3.3em][r]{$13{,}710$} & 1,404\,1988 & 04 & 108 & $220\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$33$}\makebox[3.3em][r]{$7{,}426$} & 493 & 59 & 502 \\
$710\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$8$}\makebox[3.3em][r]{$37{,}708$} & 898 & 03 & 107 & $210\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$38$}\makebox[3.3em][r]{$31{,}172$} & 404 & 58 & 479 \\
\cline{1-5}\cline{6-10}
$+700\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$14$}\makebox[3.3em][r]{$1{,}701$} & 808 & 02 & 105 & $+200\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$43$}\makebox[3.3em][r]{$54{,}914$} & 315 & 58 & 455 \\
$690\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$19$}\makebox[3.3em][r]{$25{,}689$} & 718 & 01 & 102 & $190\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$49$}\makebox[3.3em][r]{$18{,}650$} & 226 & 57 & 431 \\
$680\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$24$}\makebox[3.3em][r]{$49{,}671$} & 627 & 00 & 099 & $180\,000$ & \makebox[1.8em][r]{$49$}\makebox[1.5em][r]{$54$}\makebox[3.3em][r]{$42{,}381$} & 137 & 56 & 406 \\
$670\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$30$}\makebox[3.3em][r]{$13{,}649$} & 537 & 7,31500 & 096 & $170\,000$ & \makebox[1.8em][r]{$50$}\makebox[1.5em][r]{$0$}\makebox[3.3em][r]{$6{,}108$} & 1,403\,7048 & 55 & 381 \\
$660\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$35$}\makebox[3.3em][r]{$37{,}621$} & 447 & 7,31499 & 092 & $160\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$5$}\makebox[3.3em][r]{$29{,}829$} & 1,403\,6959 & 54 & 356 \\
\cline{1-5}\cline{6-10}
$+650\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$41$}\makebox[3.3em][r]{$1{,}589$} & 356 & 98 & 088 & $+150\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$10$}\makebox[3.3em][r]{$53{,}546$} & 870 & 53 & 330 \\
$640\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$46$}\makebox[3.3em][r]{$25{,}551$} & 266 & 97 & 084 & $140\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$16$}\makebox[3.3em][r]{$17{,}258$} & 781 & 52 & 304 \\
$630\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$51$}\makebox[3.3em][r]{$49{,}509$} & 176 & 96 & 079 & $130\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$21$}\makebox[3.3em][r]{$40{,}964$} & 693 & 51 & 277 \\
$620\,000$ & \makebox[1.8em][r]{$45$}\makebox[1.5em][r]{$57$}\makebox[3.3em][r]{$13{,}461$} & 1,404\,1086 & 95 & 073 & $120\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$27$}\makebox[3.3em][r]{$4{,}666$} & 604 & 51 & 250 \\
$610\,000$ & \makebox[1.8em][r]{$46$}\makebox[1.5em][r]{$2$}\makebox[3.3em][r]{$37{,}408$} & 1,404\,0995 & 94 & 067 & $110\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$32$}\makebox[3.3em][r]{$28{,}362$} & 515 & 50 & 223 \\
\cline{1-5}\cline{6-10}
$+600\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$8$}\makebox[3.3em][r]{$1{,}350$} & 905 & 93 & 061 & $+100\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$37$}\makebox[3.3em][r]{$52{,}054$} & 427 & 49 & 195 \\
$590\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$13$}\makebox[3.3em][r]{$25{,}288$} & 815 & 92 & 054 & $90\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$43$}\makebox[3.3em][r]{$15{,}741$} & 338 & 48 & 166 \\
$580\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$18$}\makebox[3.3em][r]{$49{,}220$} & 725 & 92 & 047 & $80\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$48$}\makebox[3.3em][r]{$39{,}423$} & 250 & 47 & 137 \\
$570\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$24$}\makebox[3.3em][r]{$13{,}147$} & 634 & 91 & 039 & $70\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$54$}\makebox[3.3em][r]{$3{,}100$} & 162 & 46 & 108 \\
$560\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$29$}\makebox[3.3em][r]{$37{,}069$} & 544 & 90 & 031 & $60\,000$ & \makebox[1.8em][r]{$50$}\makebox[1.5em][r]{$59$}\makebox[3.3em][r]{$26{,}772$} & 1,403\,6073 & 45 & 078 \\
\cline{1-5}\cline{6-10}
$+550\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$35$}\makebox[3.3em][r]{$0{,}986$} & 454 & 89 & 023 & $+50\,000$ & \makebox[1.8em][r]{$51$}\makebox[1.5em][r]{$4$}\makebox[3.3em][r]{$50{,}439$} & 1,403\,5985 & 44 & 048 \\
$540\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$40$}\makebox[3.3em][r]{$24{,}898$} & 364 & 88 & 014 & $40\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$10$}\makebox[3.3em][r]{$14{,}101$} & 897 & 43 & 2,41017 \\
$530\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$45$}\makebox[3.3em][r]{$48{,}805$} & 274 & 87 & 2,42005 & $30\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$15$}\makebox[3.3em][r]{$37{,}758$} & 809 & 43 & 2,40986 \\
$520\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$51$}\makebox[3.3em][r]{$12{,}707$} & 184 & 86 & 2,41995 & $20\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$21$}\makebox[3.3em][r]{$1{,}410$} & 720 & 42 & 954 \\
$510\,000$ & \makebox[1.8em][r]{$46$}\makebox[1.5em][r]{$56$}\makebox[3.3em][r]{$36{,}603$} & 094 & 85 & 985 & $+10\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$26$}\makebox[3.3em][r]{$25{,}058$} & 632 & 41 & 922 \\
\cline{1-5}\cline{6-10}
$+500\,000$ & \makebox[1.8em][r]{$47$}\makebox[1.5em][r]{$2$}\makebox[3.3em][r]{$0{,}495$} & 1,404\,0004 & 84 & 974 & $0$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$31$}\makebox[3.3em][r]{$48{,}700$} & 544 & 40 & 890 \\
$490\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$7$}\makebox[3.3em][r]{$24{,}382$} & 1,403\,9914 & 83 & 963 & $-10\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$37$}\makebox[3.3em][r]{$12{,}337$} & 457 & 39 & 857 \\
$480\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$12$}\makebox[3.3em][r]{$48{,}264$} & 824 & 83 & 952 & $20\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$42$}\makebox[3.3em][r]{$35{,}970$} & 369 & 38 & 823 \\
$470\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$18$}\makebox[3.3em][r]{$12{,}140$} & 733 & 82 & 940 & $30\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$47$}\makebox[3.3em][r]{$59{,}598$} & 281 & 37 & 790 \\
$460\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$23$}\makebox[3.3em][r]{$36{,}012$} & 644 & 81 & 927 & $40\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$53$}\makebox[3.3em][r]{$23{,}221$} & 193 & 36 & 755 \\
\cline{1-5}\cline{6-10}
$+450\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$28$}\makebox[3.3em][r]{$59{,}879$} & 554 & 80 & 915 & $-50\,000$ & \makebox[1.8em][r]{$51$}\makebox[1.5em][r]{$58$}\makebox[3.3em][r]{$46{,}838$} & 106 & 36 & 721 \\
$440\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$34$}\makebox[3.3em][r]{$23{,}740$} & 464 & 79 & 902 & $60\,000$ & \makebox[1.8em][r]{$52$}\makebox[1.5em][r]{$4$}\makebox[3.3em][r]{$10{,}451$} & 1,403\,5018 & 35 & 685 \\
$430\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$39$}\makebox[3.3em][r]{$47{,}597$} & 374 & 78 & 888 & $70\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$9$}\makebox[3.3em][r]{$34{,}059$} & 1,403\,4931 & 34 & 650 \\
$420\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$45$}\makebox[3.3em][r]{$11{,}448$} & 284 & 77 & 874 & $80\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$14$}\makebox[3.3em][r]{$57{,}663$} & 843 & 33 & 614 \\
$410\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$50$}\makebox[3.3em][r]{$35{,}295$} & 194 & 76 & 859 & $90\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$20$}\makebox[3.3em][r]{$21{,}261$} & 756 & 32 & 577 \\
\cline{1-5}\cline{6-10}
$+400\,000$ & \makebox[1.8em][r]{$47$}\makebox[1.5em][r]{$55$}\makebox[3.3em][r]{$59{,}136$} & 104 & 75 & 844 & $-100\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$25$}\makebox[3.3em][r]{$44{,}855$} & 668 & 31 & 540 \\
$390\,000$ & \makebox[1.8em][r]{$48$}\makebox[1.5em][r]{$1$}\makebox[3.3em][r]{$22{,}973$} & 1,403\,9014 & 75 & 829 & $110\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$31$}\makebox[3.3em][r]{$8{,}443$} & 581 & 30 & 503 \\
$380\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$6$}\makebox[3.3em][r]{$46{,}804$} & 1,403\,8925 & 74 & 813 & $120\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$36$}\makebox[3.3em][r]{$32{,}027$} & 494 & 29 & 465 \\
$370\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$12$}\makebox[3.3em][r]{$10{,}631$} & 835 & 73 & 797 & $130\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$41$}\makebox[3.3em][r]{$55{,}606$} & 407 & 29 & 426 \\
$360\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$17$}\makebox[3.3em][r]{$34{,}452$} & 745 & 72 & 780 & $140\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$47$}\makebox[3.3em][r]{$19{,}180$} & 320 & 28 & 387 \\
\cline{1-5}\cline{6-10}
$+350\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$22$}\makebox[3.3em][r]{$58{,}268$} & 655 & 71 & 763 & $-150\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$52$}\makebox[3.3em][r]{$42{,}749$} & 233 & 27 & 348 \\
$340\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$28$}\makebox[3.3em][r]{$22{,}080$} & 566 & 70 & 746 & $160\,000$ & \makebox[1.8em][r]{$52$}\makebox[1.5em][r]{$58$}\makebox[3.3em][r]{$6{,}313$} & 146 & 26 & 308 \\
$330\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$33$}\makebox[3.3em][r]{$45{,}886$} & 476 & 69 & 728 & $170\,000$ & \makebox[1.8em][r]{$53$}\makebox[1.5em][r]{$3$}\makebox[3.3em][r]{$29{,}872$} & 1,403\,4060 & 25 & 268 \\
$320\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$39$}\makebox[3.3em][r]{$9{,}687$} & 387 & 68 & 710 & $180\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$8$}\makebox[3.3em][r]{$53{,}427$} & 1,403\,3973 & 24 & 227 \\
$310\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$44$}\makebox[3.3em][r]{$33{,}484$} & 297 & 67 & 693 & $190\,000$ & \makebox[1.8em][r]{}\makebox[1.5em][r]{$14$}\makebox[3.3em][r]{$16{,}977$} & 886 & 23 & 186 \\
\cline{1-5}\cline{6-10}
$+300\,000$ & \makebox[1.8em][r]{$48$}\makebox[1.5em][r]{$49$}\makebox[3.3em][r]{$57{,}275$} & 1,403\,8208 & 7,31467 & 2,41671 & $-200\,000$ & \makebox[1.8em][r]{$53$}\makebox[1.5em][r]{$19$}\makebox[3.3em][r]{$40{,}521$} & 1,403\,3800 & 7,31422 & 2,40145 \\
\end{tabular}%
}\par}
\medskip
\noindent\textsc{ix.}\hfill 21\hspace*{.12\linewidth}\par
\endgroup

\begingroup
\clearpage
\noindent162\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\begin{center}
\begingroup\fontsize{7.6}{9}\selectfont\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.07}
\begin{tabular}{|r|r|r|r|r||r|r|r|r|r|}
\hline
\rule{0pt}{18pt}\shortstack{$x$\\(Meter)}&$\varphi$&\shortstack{$\log\alpha$\\$1{,}....-10$}&\shortstack{$\log\beta$\\$7{,}....-30$}&\shortstack{$\log\gamma$\\$2{,}....-20$}&\shortstack{$x$\\(Meter)}&$\varphi$&\shortstack{$\log\alpha$\\$1{,}....-10$}&\shortstack{$\log\beta$\\$7{,}....-30$}&\shortstack{$\log\gamma$\\$2{,}....-20$}\\\hline
$-200\,000$&$53^\circ19'40''{,}521$&$1{,}4033800$&$7{,}31422$&$2{,}40145$&$-500\,000$&$56^\circ1'24''{,}643$&$1{,}4031246$&$7{,}31397$&$2{,}38676$\\
$210\,000$&$25\ 4{,}061$&$713$&$22$&$103$&$510\,000$&$6\ 48{,}041$&$163$&$96$&$620$\\
$220\,000$&$30\ 27{,}597$&$627$&$21$&$060$&$520\,000$&$12\ 11{,}434$&$1{,}4031079$&$95$&$563$\\
$230\,000$&$35\ 51{,}127$&$541$&$20$&$2{,}40017$&$530\,000$&$17\ 34{,}822$&$1{,}4030996$&$94$&$506$\\
$240\,000$&$41\ 14{,}653$&$455$&$19$&$2{,}39974$&$540\,000$&$22\ 58{,}205$&$912$&$93$&$448$\\
\hline
$-250\,000$&$46\ 38{,}173$&$369$&$18$&$930$&$-550\,000$&$28\ 21{,}584$&$829$&$92$&$389$\\
$260\,000$&$52\ 1{,}689$&$282$&$17$&$885$&$560\,000$&$33\ 44{,}958$&$746$&$92$&$330$\\
$270\,000$&$53\ 57\ 25{,}200$&$197$&$16$&$840$&$570\,000$&$39\ 8{,}329$&$663$&$91$&$271$\\
$280\,000$&$54\ 2\ 48{,}707$&$111$&$15$&$795$&$580\,000$&$44\ 31{,}693$&$580$&$90$&$211$\\
$290\,000$&$8\ 12{,}208$&$1{,}4033025$&$15$&$749$&$590\,000$&$49\ 55{,}053$&$498$&$\raisebox{.6ex}{\tiny\textquoteleft}89$&$150$\\
\hline
$-300\,000$&$13\ 35{,}705$&$1{,}4032939$&$14$&$703$&$-600\,000$&$56\ 55\ 18{,}409$&$415$&$88$&$089$\\
$310\,000$&$18\ 59{,}197$&$854$&$13$&$656$&$610\,000$&$57\ 0\ 41{,}760$&$333$&$87$&$2{,}38028$\\
$320\,000$&$24\ 22{,}684$&$768$&$12$&$609$&$620\,000$&$6\ 5{,}106$&$250$&$87$&$2{,}37966$\\
$330\,000$&$29\ 46{,}167$&$683$&$11$&$561$&$630\,000$&$11\ 28{,}448$&$168$&$86$&$904$\\
$340\,000$&$35\ 9{,}644$&$598$&$10$&$513$&$640\,000$&$16\ 51{,}785$&$086$&$85$&$841$\\
\hline
$-350\,000$&$40\ 33{,}117$&$512$&$09$&$464$&$-650\,000$&$22\ 15{,}118$&$1{,}4030004$&$84$&$777$\\
$360\,000$&$45\ 56{,}585$&$427$&$09$&$415$&$660\,000$&$27\ 38{,}446$&$1{,}4029922$&$83$&$713$\\
$370\,000$&$51\ 20{,}049$&$342$&$08$&$366$&$670\,000$&$33\ 1{,}770$&$840$&$83$&$648$\\
$380\,000$&$54\ 56\ 43{,}508$&$257$&$07$&$316$&$680\,000$&$38\ 25{,}089$&$759$&$82$&$583$\\
$390\,000$&$55\ 2\ 6{,}961$&$173$&$06$&$265$&$690\,000$&$43\ 48{,}403$&$677$&$81$&$518$\\
\hline
$-400\,000$&$7\ 30{,}411$&$088$&$05$&$214$&$-700\,000$&$49\ 11{,}713$&$596$&$80$&$452$\\
$410\,000$&$12\ 53{,}855$&$1{,}4032003$&$04$&$162$&$710\,000$&$54\ 35{,}018$&$514$&$79$&$385$\\
$420\,000$&$18\ 17{,}295$&$1{,}4031919$&$03$&$110$&$720\,000$&$57\ 59\ 58{,}319$&$433$&$78$&$318$\\
$430\,000$&$23\ 40{,}730$&$834$&$03$&$058$&$730\,000$&$58\ 5\ 21{,}615$&$352$&$78$&$250$\\
$440\,000$&$29\ 4{,}160$&$750$&$02$&$2{,}39005$&$740\,000$&$10\ 44{,}907$&$271$&$77$&$182$\\
\hline
$-450\,000$&$34\ 27{,}586$&$666$&$01$&$2{,}38951$&$-750\,000$&$16\ 8{,}194$&$190$&$76$&$113$\\
$460\,000$&$39\ 51{,}007$&$582$&$7{,}31400$&$897$&$760\,000$&$21\ 31{,}476$&$110$&$75$&$2{,}37044$\\
$470\,000$&$45\ 14{,}423$&$498$&$7{,}31399$&$843$&$770\,000$&$26\ 54{,}755$&$1{,}4029029$&$74$&$2{,}36974$\\
$480\,000$&$50\ 37{,}834$&$414$&$98$&$788$&$780\,000$&$32\ 18{,}028$&$1{,}4028949$&$73$&$904$\\
$490\,000$&$55\ 56\ 1{,}241$&$330$&$98$&$732$&$790\,000$&$37\ 41{,}297$&$869$&$73$&$833$\\
\hline
$-500\,000$&$56\ 1\ 24{,}643$&$1{,}4031246$&$7{,}31397$&$2{,}38676$&$-800\,000$&$58\ 43\ 4{,}562$&$1{,}4028788$&$7{,}31372$&$2{,}36762$\\
\end{tabular}\par\endgroup
\end{center}
[Dieser Tabelle liegt der Abplattungswert $\frac1{302{,}68}$ zugrunde. Die Werte von $x$ sind um $-26{,}264\,\mathrm m$ zu korrigieren, wenn für Göttingen $\varphi=51^\circ31'47''{,}85$ statt $51^\circ31'48''{,}70$ angenommen wird.]
\bigskip
\begin{center}
[Der Unterschied zwischen der Projektion der geodätischen Linie\\und der ihre Endpunkte verbindenden Geraden bei der konformen Abbildung\\einer gekrümmten Fläche in der Ebene.]\par\medskip
[16.]
\end{center}
Ein sehr fruchtbares Prinzip für die allgemeine Theorie der gekrümmten Flächen ist das folgende.

Die einzelnen Punkte der gekrümmten Fläche werden auf beliebige Weise durch zwei veränderliche Größen $p$, $q$ [dargestellt]. Alle Punkte,
\clearpage
\noindent\mbox{}\hfill\textsc{Konforme Abbildung des Sphäroids in der Ebene.}\hfill163\par\medskip
\noindent für die $q$ konstant ist, bilden also auf der Fläche eine Linie. Ihr Element sei $\mathrm du=t\,\mathrm dp$, wobei $t$ eine Funktion von $p$ und $q$ sein wird.

Zu dem beliebigen Punkt der gekrümmten Fläche, der durch $p$, $q$ bestimmt wird, werde nun eine kürzeste Linie gezogen, entweder von einem festen Punkt aus oder senkrecht zu einer gegebenen Linie. Ihre Länge $r$ wird also selbst eine Funktion von $p$ und $q$ sein. Ist nun $\varphi$ der Winkel, den das Element von $r$ mit dem Element $\mathrm du$ bildet, so gilt
\[
\frac{\partial r}{\partial p}=t\cos\varphi.
\]
Eine kürzeste Linie auf der gekrümmten Fläche werde nun bei der elementähnlichen Abbildung in der Ebene durch die Kurve dargestellt, deren Punkte durch $R$, den Abstand vom Anfangspunkt, [und] $\theta$, die Richtung, bestimmt werden. Das [reziproke] Vergrößerungsverhältnis sei $n^*$, d.~h., einander entsprechende Elemente in der Ebene und auf der Fläche verhalten sich wie $1$ zu $n^*$.

Es sei ferner
\[
\begin{aligned}
n^*&=N+aR+bRR+cR^3+\ldots\\
\rlap{\hspace{-1.4em}\raisebox{.7ex}{.}}\log n^*&=\log N+\alpha R+\beta RR+\gamma R^3+\ldots,
\end{aligned}
\]
wobei $a$, $b$, $c$, $\ldots$ und $\alpha$, $\beta$, $\gamma$, $\ldots$ Funktionen von $\theta$ bezeichnen.

Man hat dann [$\mathrm dn^*=n^*\mathrm d\log n^*$ oder]
\[
(a+2bR+3cRR\ldots)=(N+aR+bRR\ldots)(\alpha+2\beta R+3\gamma RR\ldots)
\]
[und hieraus]
\[
\begin{aligned}
a&=N\alpha\\
2b&=2N\beta+a\alpha\\
3c&=3N\gamma+2a\beta+b\alpha
\end{aligned}
\]
\begin{center}etc.\end{center}
[oder]
\[
\begin{aligned}
a&=N\alpha\\
b&=N\beta+\tfrac12N\alpha\alpha\\
c&=N\gamma+N\alpha\beta+\tfrac16N\alpha^3
\end{aligned}
\]
\begin{center}etc.\end{center}
\vfill\hfill$21^*$\hspace*{2cm}\par
\clearpage
\noindent164\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\begingroup\small
Man hat nun nach obigem
\[
\begin{gathered}
\frac{\partial r}{\partial R}=n^*\cos\varphi\\
\frac{\partial r}{R\partial\theta}=-n^*\sin\varphi,\\
\left(\frac{\partial r}{\partial R}\right)^2+\left(\frac{\partial r}{R\partial\theta}\right)^2={n^*}^2;
\end{gathered}
\]
[ferner ist
\[
m\frac{\partial(\theta+\psi)}{\partial R}=n^*\sin\varphi,\qquad m\frac{\partial(\theta+\psi)}{R\partial\theta}=n^*\cos\varphi,
\]
wobei $m\,\mathrm d(\theta+\psi)$ das Element der Kurve mit konstantem $r$ bezeichnet. Hieraus folgt
\[
\frac{\partial(\theta+\psi)}{\partial R}\cos\varphi-\frac{\partial(\theta+\psi)}{R\partial\theta}\sin\varphi=0
\]
oder]
\[
\frac{\partial(\theta+\psi)}{\partial R}.\frac{\partial r}{\partial R}+\frac{\partial(\theta+\psi)}{R\partial\theta}.\frac{\partial r}{R\partial\theta}=0.
\]
[$\psi$ und $\varphi$ bezeichnen die Winkel, die das Bild der geodätischen Linie in der Ebene mit $R$ am Anfangs- bzw. am Endpunkt bildet.]

Man findet hieraus, wenn man
\[
\frac{\partial a}{\partial\theta}=a',\qquad\frac{\partial b}{\partial\theta}=b',\ \text{usw.;}\qquad
\frac{\partial a'}{\partial\theta}=a'',\qquad\frac{\partial b'}{\partial\theta}=b'',\ \text{usw.}
\]
setzt und bemerkt, dass $a''=-a$ [ist, weil $a$ die Form $C_1\cos\theta+C_2\sin\theta$ hat]:
\[
\begin{aligned}
r&=NR+\tfrac12aRR+\left(\tfrac13b-\frac{a'a'}{24N}\right)R^3+\left(\tfrac14c-\frac{a'b'}{24N}+\frac{aa'a'}{48NN}\right)R^4\ldots;\\
n^*\cos\varphi&=N+aR+\left(b-\frac{a'a'}{8N}\right)RR+\left(c-\frac{a'b'}{6N}+\frac{aa'a'}{12NN}\right)R^3\ldots\\
-n^*\sin\varphi&=\tfrac12a'R+\left(\tfrac13b'+\frac{aa'}{12N}\right)RR
+\left(\tfrac14c'+\frac{ab'}{24N}-\frac{a'b''}{24N}+\frac{{a'}^3}{48NN}-\frac{aaa'}{24NN}\right)R^3\ldots.
\end{aligned}
\]
Also
\[
\begin{aligned}
-\sin\varphi&=\frac{a'}{2N}R+\left(\frac{b'}{3N}-\frac{5aa'}{12NN}\right)RR\ldots\\
-\varphi&=\frac{a'}{2N}R+\left(\frac{b'}{3N}-\frac{5aa'}{12NN}\right)RR\ldots\\
&=\tfrac12\alpha'R+\left(\tfrac13\beta'-\tfrac1{12}\alpha\alpha'\right)RR\ldots.
\end{aligned}
\]
Es findet sich ferner aus obiger partieller Differentialgleichung
\[
\begin{aligned}
-\psi&=\frac{a'}{2N}R+\left(\frac{b'}{6N}-\frac{aa'}{12NN}\right)RR\ldots\\
&=\tfrac12\alpha'R+\left(\tfrac16\beta'+\tfrac1{12}\alpha\alpha'\right)RR\ldots.
\end{aligned}
\]
Wenn die Lage der Punkte in der Ebene durch $x$, $y$ ausgedrückt wird, wobei $x=R\cos\theta$, $y=R\sin\theta$, sei
\par\endgroup
\clearpage
\noindent\mbox{}\hfill\textsc{Konforme Abbildung des Sphäroids in der Ebene.}\hfill165\par\medskip
\begingroup\small
\[
\log n^*=\log N-Ax-By-\tfrac12Cxx-Dxy-\tfrac12Eyy\ldots,
\]
daraus folgt
\[
\begin{array}{rl@{\qquad}rl}
\alpha R&=-Ax-By&\alpha'R&=Ay-Bx\\
\beta RR&=-\tfrac12Cxx-Dxy-\tfrac12Eyy&\beta'RR&=(C-E)xy-D(xx-yy)\\
&\text{etc.}&&\text{etc.}
\end{array}
\]
\[
\begin{aligned}
\varphi&=+\tfrac12Bx+(\tfrac13D+\tfrac1{12}AB)(xx-yy)\\
&\qquad-\tfrac12Ay+(-\tfrac13C+\tfrac13E-\tfrac1{12}AA+\tfrac1{12}BB)xy\ldots\\
\psi&=+\tfrac12Bx+(\tfrac16D-\tfrac1{12}AB)(xx-yy)\\
&\qquad-\tfrac12Ay+(-\tfrac16C+\tfrac16E+\tfrac1{12}AA-\tfrac1{12}BB)xy\ldots;\\[5pt]
r&=N\left(R+\tfrac12\alpha RR+(\tfrac13\beta+\tfrac16\alpha\alpha-\tfrac1{24}\alpha'\alpha')R^3\ldots\right)\\
\log r&=\log NR+\tfrac12\alpha R+\left(\tfrac13\beta+\tfrac1{24}(\alpha\alpha-\alpha'\alpha')\right)RR\ldots\\
&=\log N^0R+\left(\tfrac1{12}\beta+\tfrac1{24}(\alpha\alpha-\alpha'\alpha')\right)RR\ldots\\
&=\log N^0R-\tfrac1{24}(C+BB-AA)xx\\
&\qquad\qquad-\tfrac1{12}(D-2AB)xy\\
&\qquad\qquad-\tfrac1{24}(E+AA-BB)yy
\end{aligned}
\]
\begin{center}etc.,\end{center}
wobei $N^0$ der Wert von $n^*$ für den Mittelpunkt der Geraden ist [also $\log N^0=\log N+\tfrac12\alpha R+\tfrac14\beta RR+\ldots$ gilt].

Es sei nun
\[
\begin{aligned}
\mathopen{[}\log n=]\log\frac1{n^*}&=(e+e'x+e''xx+\ldots)(Y+y)^2\\
&\quad+(f+f'x+f''xx+\ldots)(Y+y)^4\\
&\quad+(g+g'x+g''xx+\ldots)(Y+y)^6
\end{aligned}
\]
\begin{center}etc.,\end{center}
wobei die zweite Koordinate [am Anfangspunkt] $=Y$ [ist]. Dann gilt
\[
\begin{aligned}
-\log N&=eYY+fY^4+gY^6\ldots\\
A&=e'YY+f'Y^4+g'Y^6\ldots\\
B&=2eY+4fY^3+6gY^5\ldots\\
\tfrac12C&=e''YY+f''Y^4+g''Y^6\ldots\\
D&=2e'Y+4f'Y^3+6g'Y^5\ldots\\
\tfrac12E&=e+6fYY+15gY^4\ldots
\end{aligned}
\]
\begin{center}etc.\end{center}
\par\endgroup
\clearpage
\noindent166\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
Bei der Abbildung der Kugelfläche mit dem Radius $h$ ist $n^*$ von $x$ unabhängig, und
\[
\begin{aligned}
\frac1{n^*}&=1+\tfrac12\frac{(Y+y)^2}{hh}+\tfrac1{24}\frac{(Y+y)^4}{h^4}\ldots\\
\log\frac1{n^*}&=\tfrac12\frac{(Y+y)^2}{hh}-\tfrac1{12}\frac{(Y+y)^4}{h^4}\ldots.
\end{aligned}
\]
Also [ist]
\[
A=C=D=0
\]
[und]
\[
B=\frac{Y}{hh}-\tfrac13\frac{Y^3}{h^4}\ldots.
\]
Das Glied $\tfrac1{12}BBxy$ [in $\varphi$ und $\psi$] kann also nicht größer als $\tfrac1{24}\frac{YY}{h^4}RR$ werden, also für $R=\lambda.100000\,\mathrm m$, $Y=\mu.400000\,\mathrm m$ [nicht größer als] $\lambda\lambda.\mu\mu.0''{,}008$.

Für $\varphi$ und $\psi$ werden die Glieder [auch beim Sphäroid im Wesentlichen] durch die Formel $\tfrac12Bx-\tfrac12Ay$ erfasst, wenn man in den beiden Fällen die Werte von $B$ und $A$ an den Punkten der Geraden nimmt, die um $\frac23$ bzw. $\frac13$ ihrer Länge vom Anfangspunkt entfernt sind. Diese Werte sind oben [Art.~15] mit hinreichender Genauigkeit angegeben.

[Sind $A_{\frac23}$, $B_{\frac23}$ und $A_{\frac13}$, $B_{\frac13}$ die gerade bezeichneten Werte von $A$ und $B$, so gilt
\[
\begin{aligned}
\varphi&=\tfrac12B_{\frac23}.x-\tfrac12A_{\frac23}.y+\tfrac13(Dx-Cy)x+\tfrac1{12}(Ax+By)(Bx-Ay)\ldots\\
\psi&=\tfrac12B_{\frac13}.x-\tfrac12A_{\frac13}.y+\tfrac16(Dx-Cy)x+\tfrac1{12}(Ax+By)(-Bx+Ay)\ldots.]
\end{aligned}
\]
\begin{center}[17.]\end{center}
Die Verallgemeinerung der obigen Grundsätze führt zu folgender Behandlung.

Es seien $p$, $q$ zwei veränderliche Größen, die die verschiedenen Punkte der gekrümmten Fläche bestimmen. Die Länge der kürzesten Linie heiße $r$, ihre Richtung am Anfang werde durch $\psi$ bezeichnet. Schließlich sei $\int\rho\,\mathrm d\psi$ die Länge der Linie mit konstantem $r$ und $\mathrm ds$ [das] Element einer Linie auf der gekrümmten Fläche, das allgemein durch $\sqrt{(A\,\mathrm dp^2+2B\,\mathrm dp\mathrm dq+C\,\mathrm dq^2)}$ ausgedrückt werde.

Man setze
\[
\begin{aligned}
\mathrm dr&=g\,\mathrm dp+h\,\mathrm dq\\
\rho\,\mathrm d\psi&=G\,\mathrm dp+H\,\mathrm dq.
\end{aligned}
\]
\clearpage
\noindent\mbox{}\hfill\textsc{Konforme Abbildung des Sphäroids in der Ebene.}\hfill167\par\medskip
Hieraus [folgt]:
\[
\begin{aligned}
gg+GG&=A\\
gh+GH&=B\\
hh+HH&=C,
\end{aligned}
\]
also [wird]
\[
(A-gg)(C-hh)=(B-gh)^2
\]
[oder]
\[
\begin{array}{r@{\quad}l}
\mathrm I.&\begin{aligned}[t]
AC-BB&=Ahh-2Bgh+Cgg\\
&\left[=A\left(\frac{\partial r}{\partial q}\right)^2-2B\frac{\partial r}{\partial p}\frac{\partial r}{\partial q}+C\left(\frac{\partial r}{\partial p}\right)^2.\right.
\end{aligned}
\end{array}
\]
Ferner ist]
\[
\begin{aligned}
Ah-Bg&=G(Gh-Hg)\\
Bh-Cg&=H(Gh-Hg),
\end{aligned}
\]
also
\[
\frac G\rho(Cg-Bh)+\frac H\rho(Ah-Bg)=0,
\]
d.~h.
\[
\begin{array}{r@{\qquad}l}
\mathrm{II}.&\displaystyle\frac{\partial\psi}{\partial p}(Cg-Bh)+\frac{\partial\psi}{\partial q}(Ah-Bg)=0.
\end{array}
\]
Bilden die Linien mit konstantem $p$ bzw. $q$ mit den Linien mit konstantem $\psi$ die Winkel $\mathrm M$ bzw. $\mathrm N$, so gilt
\[
\begin{array}{rl@{\qquad}rl}
g&=\cos\mathrm N\sqrt A&[G&=\sin\mathrm N\sqrt A\\
h&=\cos\mathrm M\sqrt C&H&=\sin\mathrm M\sqrt C;
\end{array}
\]
\rlap{\hspace{1.2em}\raisebox{-1.1ex}{.}}mithin]
\[
B=\cos(\mathrm M-\mathrm N)\sqrt{AC}.
\]
Wenn z.~B.
\[
\begin{array}{rl@{\qquad}rl}
p&=R&x&=R\cos\theta\\
q&=\theta&y&=R\sin\theta\\
&&z&=1+tRR+uR^3\ldots
\end{array}
\]
ist, wobei $t$, $u$ Funktionen von $\theta$ sind, [so gilt]
\[
\mathrm ds=\sqrt{\{\mathrm dR^2+RR\,\mathrm d\theta^2+\mathrm dz^2\}},
\]
und
\[
A=1+\left(\frac{\partial z}{\partial R}\right)^2,\qquad
B=\frac{\partial z}{\partial R}.\frac{\partial z}{\partial\theta},\qquad
C=RR+\left(\frac{\partial z}{\partial\theta}\right)^2.
\]
[Nach Gleichung I gilt dann, wenn $t'$, $u'$, $\ldots$ die Ableitungen von $t$, $u$, $\ldots$ nach $\theta$ sind:
\clearpage
\noindent168\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\begingroup\small
\[
\begin{aligned}
&(1+t't'RR+2t'u'R^3\ldots)\left(\frac{\partial r}{\partial R}\right)^2
+(1+4ttRR+12tuR^3\ldots)\left(\frac{\partial r}{R\partial\theta}\right)^2\\
&\qquad-2(2tt'RR+(2tu'+3ut')R^3\ldots)\frac{\partial r}{\partial R}.\frac{\partial r}{R\partial\theta}\\
&\quad=1+(4tt+t't')RR+(12tu+2t'u')R^3\ldots,
\end{aligned}
\]
woraus sich ergibt:]
\[
r=R\qquad\ast\qquad+\tfrac23ttR^3+\tfrac32tuR^4\ldots.
\]
[Gleichung II ergibt damit:
\[
\begin{aligned}
&(1+(2tt+t't')RR+(6tu+2t'u')R^3\ldots)\frac{\partial\psi}{\partial R}\\
&+(-\tfrac23tt'RR-(\tfrac12tu'+\tfrac32ut')R^3\ldots)\frac{\partial\psi}{R\partial\theta}=0,
\end{aligned}
\]
folglich wird:
\[
\psi=\theta+\tfrac13tt'RR+(\tfrac12ut'+\tfrac16tu')R^3\ldots.]
\]
\bigskip
\begin{center}
Zur Transformation der Koordinaten.\par\medskip
[18.]
\end{center}
Die Grundgleichung ist
\[
\mathrm f(x+iy+\omega)-\tfrac12\mathrm f(x+iy)+\tfrac12\mathrm f(x-iy)=\mathrm f(x+\Omega).
\]
Wir schreiben
\[
\begin{aligned}
\mathrm f'(x)&=a\\
\mathrm f''(x)&=b\\
\mathrm f'''(x)&=c\\
\mathrm f^{\mathrm{IV}}(x)&=d
\end{aligned}
\]
\begin{center}etc.\end{center}
[Dann wird]
\[
\begin{aligned}
&\mathrm f(x)+a\omega+\tfrac12b(\omega\omega+2iy\omega-yy)+\tfrac16c(\omega^3+3iy\omega\omega-3yy\omega)\\
&\qquad+\tfrac1{24}d(\omega^4+4iy\omega^3-6yy\omega\omega-4iy^3\omega+y^4)\ldots\\
&\quad=\mathrm f(x)+a\Omega+\tfrac12b\Omega\Omega+\tfrac16c\Omega^3+\tfrac1{24}d\Omega^4\ldots
\end{aligned}
\]
[und hieraus]
\par\endgroup
\clearpage
\noindent\mbox{}\hfill\textsc{Konforme Abbildung des Sphäroids in der Ebene.}\hfill169\par\medskip
\begingroup\small
\[
\begin{aligned}
x+\Omega&=x-\frac b{2a}yy+\left(\frac d{24a}\mathbin{\overset{\scriptscriptstyle .}{-}}\frac{b^3}{8a^3}\right)y^4\ldots\\
&\quad+\omega\left\{1+\frac ba.iy-\left(\frac c{2a}-\frac{bb}{2aa}\right)yy-\left(\frac d{6a}-\frac{b^3}{2a^3}\right)iy^3\ldots\right\}\\
&\quad+\omega\omega\left\{\left(\frac c{2a}-\frac{bb}{aa}\right)iy-\left(\frac d{4a}-\frac{3bc}{4aa}\right)yy\ldots\right\}\\
&\quad+\omega^3\left\{\left(\frac d{6a}-\frac{bc}{aa}+\frac{b^3}{a^3}\right)iy\ldots\right\}
\end{aligned}
\]
\begin{center}etc.\end{center}
\bigskip
\begin{center}[19.]\end{center}
Die Entwicklung beruht auf folgender Aufgabe.

Wenn
\[
u-Auu-Bu^3-Cu^4-Du^5-\ldots=p+Aq+Br+Cs+Dt+\ldots,
\]
[wo $p$ von derselben Ordnung wie $u$, $q$ von der Ordnung $uu$, usw. ist,] so wird:
\[
\begin{aligned}
u&=p+A(pp+q)+AA(2p^3+2pq)+A^3(5p^4+6ppq+qq)\\
&\qquad\qquad+B(\ p^3+r)\qquad+AB(5p^4+3ppq+2pr)\\
&\qquad\qquad\qquad\qquad\qquad+C(\ p^4+s)\\
&\quad+\phantom{AA}A^4(14p^5+20p^3q+6pqq)\\
&\quad+AAB(21p^5+20p^3q+6ppr+3pqq+2qr)\\
&\quad+\phantom{A}AC(\ 6p^5+\ 4p^3q+2ps)\\
&\quad+\phantom{A}BB(\ 3p^5+3ppr)\\
&\quad+\phantom{AA}D(\ p^5+t)
\end{aligned}
\]
\begin{center}etc.\end{center}
Allgemein
\[
u=\sum A^\alpha B^\beta C^\gamma\ldots p^\pi q^\chi r^\rho s^\sigma\ldots.
\frac{\Pi(\alpha+\beta+\gamma+\ldots+\pi+\chi+\rho+\sigma+\ldots-1)}{\Pi(\alpha-\chi).\Pi(\beta-\rho).\Pi(\gamma-\sigma)\ldots\Pi\pi.\Pi\chi.\Pi\rho.\Pi\sigma\ldots},
\]
wo
\[
\alpha,\ \beta,\ \gamma,\ \ldots,\ \pi,\ \chi,\ \rho,\ \sigma,\ \ldots,\ \alpha-\chi,\ \beta-\rho,\ \gamma-\sigma,\ \ldots
\]
nichtnegative ganze Zahlen sein müssen und
\[
1+\alpha+2\beta+3\gamma+\ldots=\pi+2\chi+3\rho+4\sigma+\ldots
\]
[ist].
\par\endgroup
\vfill\noindent{\footnotesize IX.}\hfill22\hspace*{2cm}\par
\clearpage
\noindent170\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
Man hat nun
\[
u=\Omega
\]
[und]
\[
\begin{aligned}
\rlap{\hspace{-1.3em}.}p&=-z+(\omega+z)=\omega\\
q&=\phantom{z^3}-(\omega+z)^2\\
r&=z^3-(\omega+z)^3\\
s&=\phantom{z^3}-(\omega+z)^4\\
t&=z^5-(\omega+z)^5
\end{aligned}
\]
\begin{center}etc.\end{center}
\noindent\llap{\raisebox{-.4ex}{.}\,}[zu setzen]. Also
\begingroup\small
\[
\begin{aligned}
\Omega&=\omega-A(2\omega z+zz)-AA(4\omega\omega z+2\omega zz)\\
&\qquad\qquad\qquad\qquad-B(3\omega\omega z+3\omega zz)\\[5pt]
&\quad-A^3(\ 8\omega^3z\qquad\ast\qquad-4\omega z^3-z^4)\\
&\quad-AB(12\omega^3z+9\omega\omega zz\qquad\ast\qquad\ast\ )\\
&\quad-C(\ 4\omega^3z+6\omega\omega zz+4\omega z^3+z^4)\\[5pt]
&\qquad\qquad-A^4(16\omega^4z-16\omega^3zz-24\omega\omega z^3-6\omega z^4)\\
&\qquad\qquad-AAB(36\omega^4z\qquad\ast\qquad-30\omega\omega z^3-9\omega z^4)\\
&\qquad\qquad-AC(16\omega^4z+16\omega^3zz+8\omega\omega z^3+2\omega z^4)\\
&\qquad\qquad-BB(\ 9\omega^4z+9\omega^3zz\qquad\ast\qquad\ast\ )\\
&\qquad\qquad-D(\ 5\omega^4z+10\omega^3zz+10\omega\omega z^3+5\omega z^4)
\end{aligned}
\]
\begin{center}etc.\end{center}
\par\endgroup
Für die Übertragung in die vorherige Schreibweise [Art.~18] braucht nur noch gesetzt zu werden:
\[
\begin{aligned}
z&=iy\\[5pt]
A&=-\frac b{2a}\\[5pt]
B&=-\frac c{6a}\\[5pt]
C&=-\frac d{24a}\\[5pt]
D&=-\frac e{120a}
\end{aligned}
\]
\begin{center}etc.\end{center}
\clearpage
\noindent\mbox{}\hfill\textsc{Konforme Abbildung des Sphäroids in der Ebene.}\hfill171\par\medskip
\begin{center}[20.]\end{center}
Auf der Kugel [mit dem Radius $1$ gilt nach S.~144, wenn $x$ von einem beliebigen Anfangspunkt aus in südlicher Richtung positiv gezählt wird,
\[
\frac{\mathrm d\varphi}{\mathrm dx}=-1,\qquad\mathrm f'(x)=-\frac1{\cos\varphi};
\]
setzt man
\[
\sin\varphi=s,\qquad\cos\varphi=c,]\qquad\operatorname{tang}\varphi=t,
\]
[so wird mithin
\begingroup\small
\[
\begin{array}{ll@{\quad}l}
\displaystyle\rlap{\hspace{-.3em}\raisebox{1.2ex}{.}}\mathrm f''(x)=+\frac{s}{cc}&\text{und daher}&A=+\tfrac12t\\[6pt]
\displaystyle\mathrm f'''(x)=-\frac{1+ss}{c^3}&&B=-\tfrac16(1+2tt)\\[6pt]
\displaystyle\mathrm f^{\mathrm{IV}}(x)=+\frac{5s+s^3}{c^4}&&C=+\tfrac1{24}(5t+6t^3)\\[6pt]
\displaystyle\mathrm f^{\mathrm V}(x)=-\frac{5+18ss+s^4}{c^5}&&D=-\tfrac1{120}(5+28tt+24t^4)\\[6pt]
\displaystyle\mathrm f^{\mathrm{VI}}(x)=+\frac{61s+58s^3+s^5}{c^6}&&E=+\tfrac1{720}(61t+180t^3+120t^5)\\[6pt]
\displaystyle\mathrm f^{\mathrm{VII}}(x)=-\frac{61+479ss+179s^4+s^6}{c^7}\Big]&&F=-\tfrac1{5040}(61+662tt+1320t^4+720t^6)
\end{array}
\]
\begin{center}etc.;\end{center}
\par\endgroup
[folglich nach Art.~19 oder 20:]
\begingroup\footnotesize
\[
\begin{aligned}
x+\Omega&=x+\tfrac12tyy-(\tfrac5{24}t+\tfrac18t^3)y^4\ldots\\
&\quad+\omega\left\{1-\tfrac12(1+tt)yy+(\tfrac5{24}+\tfrac7{12}tt+\tfrac38t^4)y^4\ldots-i\left(ty-(\tfrac56t+\tfrac12t^3)y^3\ldots\right)\right\}\\
&\quad+\omega\omega\left\{\tfrac12tyy\ldots+i\left(\tfrac12y-(\tfrac5{12}+\tfrac14tt)y^3\ldots\right)\right\}\\
&\quad+\omega^3\left\{-(\tfrac16-\tfrac13tt)yy\ldots+i(\tfrac16ty\ldots)\right\}\\
&\quad+\omega^4\left\{\ldots-i(\tfrac1{24}y\ldots)\right\}
\end{aligned}
\]
\begin{center}etc.\end{center}
\par\endgroup
\bigskip
\begin{center}
[Reihen zwischen $\varphi$, $\psi$ und $\omega$.]\par\medskip
[21.]
\end{center}
[Zur numerischen Berechnung von $\varphi$ aus $x$, Art.~1, oder von $X$ aus $\Phi$, Art.~13, dienen die folgenden Gleichungen zwischen $\varphi$ und $\psi$.

Die Länge des elliptischen Meridianbogens, dessen große Halbachse $a$ und dessen Exzentrizität $e$ ist, vom Äquator bis zur Breite $\varphi$ sei $x$. Dann gilt]
\vfill\hfill$22^*$\hspace*{2cm}\par
\endgroup

\par\clearpage
\noindent172\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\[
\begin{aligned}
\frac{x}{a}={}&\varphi\left\{1-\frac1{2.2}ee-\frac{1.3}{2.2.4.4}e^4-\frac{1.3.3.5}{2.2.4.4.6.6}e^6-\ldots\right\}\\
&-\frac{1.3}{2.4}.ee\sin2\varphi\left\{1+\frac{1.3}{2.6}ee+\frac{1.3.3.5}{2.4.6.8}e^4+\frac{1.3.5.3.5.7}{2.4.6.6.8.10}e^6+\ldots\right\}\\
&+\frac{1.3.3.5}{2.4.6.8}.\tfrac12e^4\sin4\varphi\left\{1+\frac{3.5}{2.10}ee+\frac{3.3.5.5.7}{2.4.10.12}e^4+\frac{3.5.7.5.7.9}{2.4.6.10.12.14}e^6+\ldots\right\}\\
&-\frac{1.3.3.5.5.7}{2.4.6.8.10.12}.\tfrac13e^6\sin6\varphi\left\{1+\frac{5.7}{2.14}ee+\frac{5.7.7.9}{2.4.14.16}e^4+\frac{5.7.9.7.9.11}{2.4.6.14.16.18}e^6+\ldots\right\}
\end{aligned}
\]
{\centering etc.\par}
[oder]
\[
\begin{aligned}
&\frac{x}{a}\left\{1+\tfrac14ee+\tfrac7{64}e^4+\tfrac{15}{256}e^6+\tfrac{579}{16384}e^8+\ldots\right\}\\
&\qquad=\varphi-ee\sin2\varphi\left\{\tfrac38+\tfrac3{16}ee+\tfrac{111}{1024}e^4+[\tfrac{141}{2048}e^6+]\ldots\right\}\\
&\qquad\quad+e^4\sin4\varphi\left\{\tfrac{15}{256}+\tfrac{15}{256}ee+[\tfrac{405}{8192}e^4+]\ldots\right\}\\
&\qquad\quad-e^6\sin6\varphi\left\{\tfrac{35}{3072}+[\tfrac{35}{2048}ee+]\ldots\right\}\\
&\qquad\quad[+e^8\sin8\varphi\left\{\tfrac{315}{131072}+\ldots\right\}
\end{aligned}
\]
{\centering etc.]\par}
[Es sei nun \(\psi\) die Breite auf einer Kugel, deren Meridianquadrant dieselbe Länge wie der Meridianquadrant des Sphäroids hat, nämlich \(10\,000\,000\) Meter. Die Meridianbögen zwischen dem Äquator und den Breiten \(\varphi\) und \(\psi\) auf dem Sphäroid und auf der Kugel sollen ferner von gleicher Länge sein. Alsdann ist
\[
\psi=\frac{x\pi}{20\,000\,000}=\frac{x}{a}\left(1+\tfrac14ee+\tfrac7{64}e^4+\tfrac{15}{256}e^6+\ldots\right).
\]
Mit dem Abplattungswert \(\frac1{302{,}68}\), \(\log ee=7{,}819\,3287\), ergibt sich daher:]
\[
\begin{array}{@{}r@{\;}r@{\;}l@{\quad}l@{\;}r@{}}
\psi=\varphi-&511''{,}94191&\sin2\varphi&\log\,.\,.\,.\,.&2{,}709\,2207\\
+&0{,}52942&\sin4\varphi&&9{,}723\,80\\
-&0{,}00068&\sin6\varphi&&6{,}833\,33
\end{array}
\]
{\centering etc.\par}
Für \(\varphi\) [Göttingen] \(=51^\circ\,31'\,48''{,}7\) wird [hiernach] \(\psi=51^\circ\,23'\,29''{,}768\,245\).
[Benutzt man den Abplattungswert \(\frac1{302{,}78}\), \(\log ee=7{,}819\,1850\), so erhält man:]
\[
\begin{array}{@{}r@{\;}r@{\;}l@{\quad}l@{\;}r@{}}
\psi=\varphi-&511''{,}772\,0192&\sin2\varphi&\log\,.\,.\,.\,.&2{,}70907\,65375\\
+&0{,}529\,0745&\sin4\varphi&&9{,}72351\,68\\
-&0{,}000\,6807&\sin6\varphi&&6{,}83295\\
+&0{,}000\,0009&\sin8\varphi&&3{,}97197
\end{array}
\]
{\centering etc.\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill173\par\medskip
{\centering [22.]\par}
Wenn
\[\alpha=\beta-A\sin2\beta-B\sin4\beta-C\sin6\beta-D\sin8\beta\ldots\]
\noindent ist [worin \(A\) von der Ordnung \(ee\), \(B\) von der Ordnung \(e^4\), \(C\) von der Ordnung \(e^6\), \(D\) von der Ordnung \(e^8\), so ist bis einschließlich der achten Ordnung:]
\[
\begin{aligned}
\beta={}&\alpha+\sin2\alpha(A-AB-\tfrac12A^3)\\
&+\sin4\alpha(B+AA-2AC-4AAB-\tfrac43A^4)\\
&+\sin6\alpha(C+3AB+\tfrac32A^3)\\
&+\sin8\alpha(D+2BB+4AC+8AAB+\tfrac83A^4).
\end{aligned}
\]
[Die Umkehrung der Reihe]
\[
\begin{aligned}
\psi={}&\varphi-\sin2\varphi(\tfrac38ee+\tfrac3{16}e^4+\tfrac{111}{1024}e^6+\tfrac{141}{2048}e^8\ldots)\\
&+\sin4\varphi(\tfrac{15}{256}e^4+\tfrac{15}{256}e^6+\tfrac{405}{8192}e^8\ldots)\\
&-\sin6\varphi(\tfrac{35}{3072}e^6+\tfrac{35}{2048}e^8\ldots)\\
&+\sin8\varphi(\tfrac{315}{131072}e^8\ldots)-\text{etc.}
\end{aligned}
\]
[ist hiernach]
\[
\begin{aligned}
\varphi={}&\psi+\sin2\psi(\tfrac38ee+\tfrac3{16}e^4+\tfrac{213}{2048}e^6+\tfrac{255}{4096}e^8\ldots)\\
&+\sin4\psi(\tfrac{21}{256}e^4+\tfrac{21}{256}e^6+\tfrac{533}{8192}e^8\ldots)\\
&+\sin6\psi(\tfrac{151}{6144}e^6+\tfrac{151}{4096}e^8\ldots)\\
&+\sin8\psi(\tfrac{1097}{131072}e^8\ldots)+\text{etc.}
\end{aligned}
\]
[Da der Meridianquadrant \(=10\,000\,000\) Meter sein soll, so ist \(1\) Meter des Kugelmeridians \(=\frac{60.60.90}{10\,000\,000}\) Bogensekunden \(=0''{,}0324\). Entspricht \(\psi_0\) dem Anfangspunkt der Koordinaten, so entspricht mithin der Abszisse \(x\), wenn \(x\) nach Süden positiv ist, die geografische Breite
\[\psi=\psi_0-0''{,}0324\,x.\]
Für die Abplattung \(\frac1{302{,}68}\) ist:]
\[
\begin{array}{@{}r@{\;}r@{\;}l@{\quad}l@{\;}r@{}}
\varphi=\psi+&511''{,}94157&\sin2\psi&\log\,.\,.\,.&2{,}709\,2204\\
+&0{,}74092&\sin4\psi&&9{,}869\,77\\
+&0{,}00147&\sin6\psi&&7{,}167\,21
\end{array}
\]
{\centering etc.\par}

\par\clearpage
\noindent174\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
{\centering [23.]\par}
Es finde zwischen der wahren Breite \(\varphi\) und der fingierten \(\omega\) folgende Relation statt
\[
\frac{\mathrm d\omega}{\cos\omega}=\frac{\mathrm d\varphi}{\cos\varphi}.\frac{1-ee}{1-ee\sin\varphi^2},
\]
\noindent woraus,
\[\sin\varphi=x,\qquad\sin\omega=y\]
\noindent gesetzt, folgt:
\[
\frac{\mathrm dy}{(1-ee)(1-yy)}=\frac{\mathrm dx}{(1-eexx)(1-xx)},
\]
\noindent also, wenn \(x\) und \(y\) zugleich verschwinden sollen,
\[
\begin{aligned}
&y+\tfrac13y^3+\tfrac15y^5+\tfrac17y^7+\tfrac19y^9\ldots\\
&\qquad=(1-ee)x+\tfrac13(1-e^4)x^3+\tfrac15(1-e^6)x^5+\tfrac17(1-e^8)x^7+\tfrac19(1-e^{10})x^9\ldots\\
&\qquad=z.
\end{aligned}
\]
Hieraus [ergibt sich] durch Umkehrung
\[
\begin{aligned}
x={}&\frac{z}{1-ee}-\frac{1+ee}{3}\left(\frac{z}{1-ee}\right)^3+\frac{2+7ee+2e^4}{15}\left(\frac{z}{1-ee}\right)^5\\
&-\frac{17+129ee+129e^4+17e^6}{315}\left(\frac{z}{1-ee}\right)^7\\
&+\frac{62+824ee+1776e^4+824e^6+62e^8}{2835}\left(\frac{z}{1-ee}\right)^9
\end{aligned}
\]
{\centering etc.\par}
Durch Substitution des Wertes von \(z\) folgt hieraus
\[
\begin{aligned}
x={}&\frac{y}{1-ee}-\frac{(3-ee)ee}{3}\left(\frac{y}{1-ee}\right)^3+\frac{(25-17ee+3e^4)e^4}{15}\left(\frac{y}{1-ee}\right)^5\\
&-\frac{(1008-1039ee+368e^4-45e^6)e^6}{315}\left(\frac{y}{1-ee}\right)^7\\
&+\frac{(18621-25758ee+13708e^4-3338e^6+315e^8)e^8}{2835}\left(\frac{y}{1-ee}\right)^9
\end{aligned}
\]
{\centering etc.\par}
Setzt man
\[\frac{ee}{1-ee}=\delta,\]

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill175\par\medskip
\noindent so verwandelt sich dieser Ausdruck in folgenden:
\[
\begin{aligned}
x=(1+\delta)\biggl\{y&-\frac{3\delta+2\delta\delta}{3}y^3+\frac{25\delta\delta+33\delta^3+11\delta^4}{15}y^5\\
&-\frac{1008\delta^3+1985\delta^4+1314\delta^5+292\delta^6}{315}y^7\\
&+\frac{18621\delta^4+48726\delta^5+48160\delta^6+21288\delta^7+3548\delta^8}{2835}y^9\text{ etc.}\biggr\}.
\end{aligned}
\]
Hieraus folgt ferner
\[
\begin{aligned}
xx=(1+\delta)^2\biggl\{yy&-\frac{6\delta+4\delta\delta}{3}y^4+\frac{195\delta\delta+258\delta^3+86\delta^4}{45}y^6\\
&-\frac{3066\delta^3+6056\delta^4+4014\delta^5+892\delta^6}{315}y^8\\
&+\frac{316305\delta^4+830340\delta^5+822217\delta^6+363738\delta^7+60623\delta^8}{14175}y^{10}\text{ etc.}\biggr\}
\end{aligned}
\]
[und, indem man den daraus sich ergebenden Ausdruck für \(1-xx\) noch mit \((1-yy)(1+yy+y^4+y^6+\ldots)\) multipliziert,]
\[
\begin{aligned}
1-xx=(1-yy)\biggl\{1&-(2\delta+\delta\delta)yy+\frac{13\delta\delta+14\delta^3+4\delta^4}{3}y^4\\
&-\frac{438\delta^3+737\delta^4+430\delta^5+86\delta^6}{45}y^6\\
&+\frac{7029\delta^4+16182\delta^5+14374\delta^6+5798\delta^7+892\delta^8}{315}y^8\text{ etc.}\biggr\}.
\end{aligned}
\]
Hieraus ferner
\[
\begin{aligned}
\sqrt{\frac{1-xx}{1-yy}}=\frac{\cos\varphi}{\cos\omega}={}&1-\frac{2\delta+\delta\delta}{2}yy+\frac{40\delta\delta+44\delta^3+13\delta^4}{24}y^4\\
&-\frac{2304\delta^3+3976\delta^4+2390\delta^5+493\delta^6}{720}y^6
\end{aligned}
\]
{\centering etc.\par}
Da nun
\[
\begin{aligned}
\frac{1-ee\sin\varphi^2}{1-ee}=1+\delta\cos\varphi^2=[(1+\delta)-\delta xx={}]\,(1+\delta)\biggl\{1&-(\delta+\delta\delta)yy+\frac{6\delta\delta+10\delta^3+4\delta^4}{3}y^4\\
&-\frac{195\delta^3+453\delta^4+344\delta^5+86\delta^6}{45}y^6\text{ etc.}\biggr\},
\end{aligned}
\]
\noindent so wird
\[
\begin{aligned}
\frac{\mathrm d\varphi}{\mathrm d\omega}=(1+\delta)\biggl\{1&-\frac{4\delta+3\delta\delta}{2}yy+\frac{112\delta\delta+160\delta^3+57\delta^4}{24}y^4\\
&-\frac{8064\delta^3+16864\delta^4+11764\delta^5+2739\delta^6}{720}y^6\text{ etc.}\biggr\}.
\end{aligned}
\]
Hiernach ergibt die Integration
\[ [\varphi=\omega+c_1\sin\omega\cos\omega+c_2\sin\omega^3\cos\omega+c_3\sin\omega^5\cos\omega\ldots,\]

\par\clearpage
\noindent176\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\noindent also wird,] da
\[
\begin{gathered}
\mathrm d(\sin\omega\cos\omega)=(1-2yy)\mathrm d\omega,\qquad
\mathrm d(\sin\omega^3\cos\omega)=(3yy-4y^4)\mathrm d\omega,\\
\mathrm d(\sin\omega^5\cos\omega)=(5y^4-6y^6)\mathrm d\omega,\text{ etc.}
\end{gathered}
\]
\noindent ist,
\[
[\frac{\mathrm d\varphi}{\mathrm d\omega}=1+c_1+(-2c_1+3c_2)yy+(-4c_2+5c_3)y^3+(-6c_3+7c_4)y^4\ldots.
\]
Der Vergleich mit dem vorigen Ausdruck für \(\frac{\mathrm d\varphi}{\mathrm d\omega}\) liefert die Werte der Koeffizienten \(c_1,c_2,c_3,\ldots\) und damit]
\[
\begin{aligned}
\varphi={}&\omega+\delta\sin\omega\cos\omega-\frac{7\delta\delta+3\delta^3}{6}\sin\omega^3\cos\omega\\
&+\frac{224\delta^3+217\delta^4+57\delta^5}{120}\sin\omega^5\cos\omega\\
&-\frac{17116\delta^4+26576\delta^5+14503\delta^6+2739\delta^7}{5040}\sin\omega^7\cos\omega
\end{aligned}
\]
{\centering etc.\par}
\bigskip
{\centering [24.]\par}
Leichter ist die umgekehrte Aufgabe, [\(\omega\) aus der Gleichung
\[
\frac{\mathrm d\omega}{\mathrm d\varphi}=\sqrt{\frac{1-yy}{1-xx}}.\frac{1-ee}{1-eexx}
\]
\noindent abzuleiten,] wobei sich Folgendes ergibt:
\[
\begin{aligned}
\omega={}&\varphi-ee\sin\varphi\cos\varphi-\frac{5e^4-e^6}{6}\sin\varphi^3\cos\varphi\\
&-\frac{104e^6-45e^8+5e^{10}}{120}\sin\varphi^5\cos\varphi
-\frac{4948e^8[-3360e^{10}+777e^{12}-61e^{14}]}{5040}\sin\varphi^7\cos\varphi
\end{aligned}
\]
{\centering etc.\par}
Ferner wird, wenn \(\psi\) dem Bogen proportional ist, dieser \(=K\psi\), [wobei]
\[K=a(1-\tfrac14ee-\tfrac3{64}e^4-\tfrac5{256}e^6-\tfrac{175}{16384}e^8\ldots),\]
[und nach Art.~22]
\[
\begin{aligned}
\psi={}&\varphi-\sin\varphi\cos\varphi(\tfrac34ee+\tfrac9{64}e^4+\tfrac{13}{256}e^6+\tfrac{381}{16384}e^8\ldots)\\
&-\sin\varphi^3\cos\varphi(\tfrac{15}{32}e^4+\tfrac5{48}e^6+\tfrac{335}{8192}e^8\ldots)\\
&-\sin\varphi^5\cos\varphi(\tfrac{35}{96}e^6+\tfrac{175}{2048}e^8\ldots)\\
&-\sin\varphi^7\cos\varphi(\tfrac{315}{1024}e^8\ldots)
\end{aligned}
\]
{\centering etc.;\par}
[folglich hat man zunächst:]

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill177\par\medskip
\[
\begin{aligned}
\psi={}&\omega+\sin\varphi\cos\varphi(\tfrac14ee-\tfrac9{64}e^4-\tfrac{15}{256}e^6-\tfrac{381}{16384}e^8\ldots)\\
&+\sin\varphi^3\cos\varphi(\tfrac{35}{96}e^4-\tfrac{13}{48}e^6-\tfrac{335}{8192}e^8\ldots)\\
&+\sin\varphi^5\cos\varphi(\tfrac{211}{480}e^6-\tfrac{913}{2048}e^8\ldots)\\
&+\sin\varphi^7\cos\varphi(\tfrac{217447}{322560}e^8\ldots)
\end{aligned}
\]
{\centering etc.\par}
Hier genügt es, [nach S.~174 und 175] zu setzen:
\[
\begin{aligned}
\mathopen{[}x={}]\sin\varphi={}&\sin\omega\left\{(1+ee+e^4+e^6)-\frac{3ee+8e^4+15e^6}{3}yy+\frac{25e^4+108e^6}{15}y^4-\frac{16e^6}{5}y^6\right\}\\
\cos\varphi={}&\cos\omega\left\{1-\frac{2ee+3e^4+4e^6}{2}yy+\frac{10e^4+31e^6}{6}y^4-\frac{16e^6}{5}y^6\right\},
\end{aligned}
\]
[also]
\[
\begin{aligned}
\sin\varphi\cos\varphi=\sin\omega\cos\omega\biggl\{1+ee+e^4+e^6&-\frac{12ee+31e^4+57e^6}{6}yy\\
&+\frac{65e^4+273e^6}{15}y^4-\frac{146}{15}e^6y^6\biggr\}
\end{aligned}
\]
\[
\begin{aligned}
\sin\varphi^3\cos\varphi&=\sin\omega^3\cos\omega\biggl\{1+3ee+6e^4-\biggl[\frac{8ee+37e^4}{2}yy+\frac{38}{3}e^4y^4\biggr\}\\
\sin\varphi^5\cos\varphi&=\sin\omega^5\cos\omega\{1+5ee-6eeyy\}\\
\sin\varphi^7\cos\varphi&=\sin\omega^7\cos\omega.
\end{aligned}
\]
Damit wird:
\[
\begin{aligned}
\psi={}&\omega+\sin\omega\cos\omega(\tfrac14ee+\tfrac7{64}e^4+\tfrac{15}{256}e^6+\tfrac{579}{16384}e^8\ldots)\\
&-\sin\omega^3\cos\omega(\tfrac{13}{96}e^4+\tfrac3{16}e^6+\tfrac{1743}{8192}e^8\ldots)\\
&+\sin\omega^5\cos\omega(\tfrac{61}{480}e^6+\tfrac{10111}{30720}e^8\ldots)\\
&-\sin\omega^7\cos\omega(\tfrac{49561}{322560}e^8\ldots)
\end{aligned}
\]
{\centering etc.\par}
oder]
\[
\begin{aligned}
\psi={}&\omega+\sin2\omega(\tfrac18ee+\tfrac1{48}e^4+\tfrac7{3072}e^6-\tfrac{83}{92160}e^8\ldots)\\
&+\sin4\omega(\tfrac{13}{768}e^4+\tfrac{29}{3840}e^6+\tfrac{833}{368640}e^8\ldots)\\
&+\sin6\omega(\tfrac{61}{15360}e^6+\tfrac{221}{71680}e^8\ldots)\\
&+\sin8\omega(\tfrac{49561}{41287680}e^8\ldots)
\end{aligned}
\]
{\centering etc.\par}
[Aus der Schlussformel des Art.~23 erhält man]
\par\noindent{\small IX.}\hfill{\small23}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent178\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\[
\begin{aligned}
\varphi={}&\omega+\sin2\omega(\tfrac12\delta-\tfrac7{24}\delta\delta+\tfrac16\delta^3-\tfrac4{45}\delta^4\ldots)\\
&+\sin4\omega(\tfrac7{48}\delta\delta-\tfrac{41}{240}\delta^3+\tfrac{335}{2304}\delta^4\ldots)\\
&+\sin6\omega(\tfrac7{120}\delta^3-\tfrac{23}{224}\delta^4\ldots)\\
&+\sin8\omega(\tfrac{4279}{161280}\delta^4\ldots)
\end{aligned}
\]
{\centering etc.\par}
\[\delta=\frac{ee}{1-ee}\]
[und aus der ersten Formel dieses Artikels:]
\[
\begin{aligned}
\omega={}&\varphi-\sin2\varphi(\tfrac12ee+\tfrac5{24}e^4+\tfrac3{32}e^6+\tfrac{281}{5760}e^8\ldots)\\
&+\sin4\varphi(\tfrac5{48}e^4+\tfrac7{80}e^6+\tfrac{697}{11520}e^8\ldots)\\
&-\sin6\varphi(\tfrac{13}{480}e^6+\tfrac{461}{13440}e^8\ldots)\\
&+\sin8\varphi(\tfrac{1237}{161280}e^8\ldots)
\end{aligned}
\]
{\centering etc.\par}
\bigskip
{\centering [25.]\par}
[Setzt man
\[\tfrac14e=f,\]
\noindent also
\[f=\frac{\sqrt{2n-1}}{4n},\]
\noindent wobei \(\frac1n\) die Abplattung bedeutet, so wird [nach Art.~22 und 24]:]
\[
\begin{aligned}
\psi={}&\varphi-(6ff+48f^4+444f^6+4512f^8\ldots)\sin2\varphi\\
&+(15f^4+240f^6+3240f^8\ldots)\sin4\varphi\\
&-(\tfrac{140}{3}f^6+1120f^8\ldots)\sin6\varphi\\
&+(\tfrac{315}{2}f^8\ldots)\sin8\varphi
\end{aligned}
\]
{\centering etc.\par}
[Nach S.~172 oder 176 ist \(a(1-\tfrac14ee-\tfrac3{64}e^4\ldots)\mathrm d\psi=\mathrm dx\), daher wird]
\[
\frac{\mathrm d\psi}{\mathrm d\varphi}(1-4ff-12f^4-80f^6-700f^8\ldots)=\frac{1-16ff}{(1-16ff\sin\varphi^2)^{\frac32}},
\]
[Weiter ist]

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill179\par\medskip
\[
\begin{aligned}
\varphi={}&\psi+(6ff+48f^4+426f^6+4080f^8\ldots)\sin2\psi\\
&+(21f^4+336f^6+4264f^8\ldots)\sin4\psi\\
&+(\tfrac{302}{3}f^6+2416f^8\ldots)\sin6\psi\\
&+(\tfrac{1097}{2}f^8\ldots)\sin8\psi
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
\varphi={}&\omega+(8ff+\tfrac{160}{3}f^4+\tfrac{1024}{3}f^6+\tfrac{106496}{45}f^8\ldots)\sin2\omega\\
&+(\tfrac{112}{3}f^4+\tfrac{7424}{15}f^6+\tfrac{207616}{45}f^8\ldots)\sin4\omega\\
&+(\tfrac{3584}{15}f^6+\tfrac{165888}{35}f^8\ldots)\sin6\omega\\
&+(\tfrac{547712}{315}f^8\ldots)\sin8\omega
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
\omega={}&\varphi-(8ff+\tfrac{160}{3}f^4+384f^6+\tfrac{143872}{45}f^8\ldots)\sin2\varphi\\
&+(\tfrac{80}{3}f^4+\tfrac{1792}{5}f^6+\tfrac{178432}{45}f^8\ldots)\sin4\varphi\\
&-(\tfrac{1664}{15}f^6+\tfrac{236032}{105}f^8\ldots)\sin6\varphi\\
&+(\tfrac{158336}{315}f^8\ldots)\sin8\varphi
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
\psi={}&\omega+(2ff+\tfrac{16}{3}f^4+\tfrac{28}{3}f^6-\tfrac{2656}{45}f^8\ldots)\sin2\omega\\
&+(\tfrac{13}{3}f^4+\tfrac{464}{15}f^6+\tfrac{6664}{45}f^8\ldots)\sin4\omega\\
&+(\tfrac{244}{15}f^6+\tfrac{7072}{35}f^8\ldots)\sin6\omega\\
&+(\tfrac{49561}{630}f^8\ldots)\sin8\omega
\end{aligned}
\]
{\centering etc.\par}
[und hieraus, indem man die Formel von S.~173, oben, benutzt:]
\[
\begin{aligned}
\omega={}&\psi-(2ff+\tfrac{16}{3}f^4+14f^6-\tfrac{272}{45}f^8\ldots)\sin2\psi\\
&-(\tfrac13f^4+\tfrac{48}{5}f^6+\tfrac{4472}{45}f^8\ldots)\sin4\psi\\
&-(\tfrac{34}{15}f^6+\tfrac{4528}{105}f^8\ldots)\sin6\psi\\
&-(\tfrac{4397}{630}f^8\ldots)\sin8\psi
\end{aligned}
\]
{\centering etc.\par}
\par\noindent\null\hfill{\small23*}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent180\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
{\centering [26.]\par\medskip Zur Berechnung von \(\log\cos\varphi\).\par}
Ist
\[p=q+h\sin q,\]
\noindent so wird
\[\log\sin p=\log\sin q+h\cos q-\tfrac12hh+\tfrac13h^3\cos q-\tfrac1{12}h^4(1+2\cos q^2)\ldots.\]
[Die Logarithmen sind hier wie auch in Art.~27 hyperbolisch.]

Also,
\[h=a\cos q+b\cos3q+c\cos5q+d\cos7q\ldots\]
\noindent gesetzt,
\[
\begin{aligned}
\log\sin p={}&\log\sin q\\
&+(\tfrac12a-\tfrac14aa+\tfrac18a^3-\tfrac1{12}a^4+\tfrac18aab-\tfrac14bb\ldots)\\
&+\cos2q(\tfrac12a-\tfrac14aa+\tfrac12b-\tfrac12ab+\tfrac16a^3-\tfrac{23}{192}a^4+\tfrac38aab\ldots)\\
&+\cos4q(\tfrac12b-\tfrac12ab+\tfrac12c+\tfrac1{24}a^3-\tfrac1{24}a^4+\tfrac38aab-\tfrac12ac\ldots)\\
&+\cos6q(\tfrac12c-\tfrac1{192}a^4+\tfrac18aab-\tfrac12ac-\tfrac14bb+\tfrac12d\ldots)\\
&+\cos8q(\tfrac12d\ldots)
\end{aligned}
\]
{\centering etc.\par}
In unserem Fall ist [\(p=90^\circ-\varphi\) und \(q=90^\circ-\psi\) zu setzen. Geht man dann von der zweiten Reihe zwischen \(\varphi\) und \(\psi\) in Art.~25 aus, erhält man:]
\[
\begin{aligned}
a&=-12ff-54f^4-\frac{1144}{3}f^6-3367f^8\ldots\\
b&=\phantom{-12ff-}+42f^4+\frac{1412}{3}f^6+4793f^8\ldots\\
c&=\phantom{-12ff-54f^4}-\frac{604}{3}f^6-3735f^8\ldots\\
d&=\phantom{-12ff-54f^4-\frac{1144}{3}f^6}+1097f^8\ldots
\end{aligned}
\]
{\centering etc.\par}
Also:
\[
\begin{aligned}
\log\cos\varphi={}&\log\cos\psi-6ff-63f^4-\tfrac{2192}{3}f^6-\tfrac{18059}{2}f^8\ldots\\
&+(6ff+42f^4+\tfrac{946}{3}f^6+2450f^8\ldots)\cos2\psi\\
&+(21f^4+\tfrac{944}{3}f^6+3711f^8\ldots)\cos4\psi\\
&+(\tfrac{302}{3}f^6+2320f^8\ldots)\cos6\psi\\
&+(\tfrac{1097}{2}f^8\ldots)\cos8\psi
\end{aligned}
\]
{\centering etc.\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill181\par\medskip
{\centering [27.]\par\medskip
\(\left[\text{Berechnung von }\log(1-ee\sin\varphi^2),\quad
\log\frac{(1-ee\sin\varphi^2)^2}{aa(1-ee)}\text{ und }\frac{a\cos\varphi}{\sqrt{1-ee\sin\varphi^2}}.\right]\)\par}
Man hat ferner [wenn man berücksichtigt, dass
\[
\begin{aligned}
\sin\varphi={}&(1+3ff+15f^4+87f^6+528f^8\ldots)\sin\psi\\
&+(3ff+30f^4+264f^6+2235f^8\ldots)\sin3\psi\\
&+(15f^4+\tfrac{790}{3}f^6+3360f^8\ldots)\sin5\psi\\
&+(\tfrac{259}{3}f^6+2184f^8\ldots)\sin7\psi\\
&+(531f^8\ldots)\sin9\psi
\end{aligned}
\]
{\centering etc.\par}
\noindent wird:]
\[
\begin{aligned}
\log(1-ee\sin\varphi^2)={}&-8ff-96f^4-\tfrac{3584}{3}f^6-15424f^8\ldots\\
&+(8ff+64f^4+520f^6+4288f^8\ldots)\cos2\psi\\
&+(32f^4+512f^6+\tfrac{18944}{3}f^8\ldots)\cos4\psi\\
&+(\tfrac{488}{3}f^6+3904f^8\ldots)\cos6\psi\\
&+(\tfrac{2752}{3}f^8\ldots)\cos8\psi
\end{aligned}
\]
{\centering etc.\par}
\noindent und für den Logarithmus des Krümmungsmaßes:
\[
\begin{aligned}
-2\log a\qquad\ast\quad&-64f^4-1024f^6-14464f^8\ldots\\
&+(16ff+128f^4+1040f^6+8576f^8\ldots)\cos2\psi\\
&+(64f^4+1024f^6+\tfrac{37888}{3}f^8\ldots)\cos4\psi\\
&+(\tfrac{976}{3}f^6+7808f^8\ldots)\cos6\psi\\
&+(\tfrac{5504}{3}f^8\ldots)\cos8\psi
\end{aligned}
\]
{\centering etc.\par}
[Für das Krümmungsmaß selbst ergibt sich:]
\[
\begin{aligned}
\frac1{aa}.\frac{(1-16ff\sin\varphi^2)^2}{1-16ff}=\frac1{aa}\biggl\{1&+(16ff+128f^4+1040f^6+8576f^8\ldots)\cos2\psi\\
&+(128f^4+2048f^6+\tfrac{74752}{3}f^8\ldots)\cos4\psi\\
&+(1008f^6+24192f^8\ldots)\cos6\psi\\
&+(\tfrac{23552}{3}f^8\ldots)\cos8\psi\text{ etc.}\biggr\}
\end{aligned}
\]

\par\clearpage
\noindent182\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
Es bleibt noch, \(\frac{a\cos\varphi}{\sqrt{1-ee\sin\varphi^2}}\) zu entwickeln, was man durch die Formel \(-\int\mathrm{d}\psi.\sin\varphi\) [multipliziert mit dem Faktor \(K=a(1-4ff-12f^4-80f^6-700f^8\ldots)\)] erhält.

Daraus haben wir folgenden Wert gefunden:
\[
\begin{aligned}
\left[\frac{a\cos\varphi}{K\sqrt{1-ee\sin\varphi^2}}={}\right]
&\,(1+3ff+15f^4+87f^6+528f^8\ldots)\cos\psi\\
&+(ff+10f^4+88f^6+745f^8\ldots)\cos3\psi\\
&+\left(3f^4+\frac{158}{3}f^6+672f^8\ldots\right)\cos5\psi\\
&+\left(\frac{37}{3}f^6+312f^8\ldots\right)\cos7\psi\\
&+(59f^8\ldots)\cos9\psi
\end{aligned}
\]
{\centering etc.\par}
\bigskip
{\centering [28.]\par}
[Für \(n=302{,}78\) ist]
\[
\log ff=6{,}615\,0650.573
\]
\[
\begin{array}{@{}r@{\;}c@{\;}l@{\qquad}r@{\;}c@{\;}r@{}}
[\text{oder }\log ff\dfrac{2.10^7}{\pi}&=&3{,}418\,9451.803;&[\dfrac{2.10^7}{\pi}ff&=&2623{,}887\,3172\\[3pt]
\log f^4\quad\text{»}&=&0{,}034\,0102.376;&\text{»}\quad f^4&=&1{,}081\,4594\\
\log f^6\quad\text{»}&=&6{,}649\,0752.949-10;&\text{»}\quad f^6&=&0{,}000\,4457\\
\log f^8\quad\text{»}&=]&3{,}264\,1403.522-10;&\text{»}\quad f^8&=]&0{,}000\,0002.
\end{array}
\]
[Für die folgende Tabelle wurde jedoch angenommen]
\[
\log\frac{2.10^7}{\pi}ff=3{,}418\,9411.803;\qquad
\frac{2.10^7}{\pi}ff=2623{,}863\,1498,
\]
\noindent [dem \(n=302{,}7827\ldots\) entsprechen würde. Aufgrund dieses Werts von \(ff\) ergeben sich zwischen \(\psi,\varphi\) und \(\omega\) die folgenden Beziehungen, wenn diese Größen in Metern, also in \(10\,000\,000.\) Teilen des Quadranten gemessen werden:]
\[
\begin{aligned}
\varphi-\psi={}&15795^{\mathrm{m}}{,}278\,6227\sin2\psi\\
&+22{,}860\,7756\sin4\psi\\
&+0{,}045\,3131\sin6\psi\\
&+0{,}000\,1008\sin8\psi
\end{aligned}
\]
{\centering etc.\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill183\par\medskip
\[
\begin{aligned}
\omega-\psi={}&-5253^{\mathrm{m}}{,}500\,2000\sin2\psi\\
&-0{,}364\,7702\sin4\psi\\
&-0{,}001\,0182\sin6\psi\\
&-0{,}000\,0013\sin8\psi
\end{aligned}
\]
{\centering etc.\par}
[Mithilfe dieser beiden Gleichungen wurde die Tabelle auf S.~184 berechnet. Die übrigen Beziehungen zwischen \(\psi,\varphi\) und \(\omega\) sind:]
\[
\begin{aligned}
\psi-\omega={}&+5253^{\mathrm{m}}{,}498\,1263\sin2\omega\\
&+4{,}700\,0528\sin4\omega\\
&+0{,}007\,2875\sin6\omega\\
&+0{,}000\,0145\sin8\omega
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
\omega-\varphi={}&-21048^{\mathrm{m}}{,}753\,7173\sin2\varphi\\
&+28{,}998\,8622\sin4\varphi\\
&-0{,}049\,9078\sin6\varphi\\
&+0{,}000\,0923\sin8\varphi
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
\varphi-\omega={}&+21048^{\mathrm{m}}{,}734\,5472\sin2\omega\\
&+40{,}595\,1921\sin4\omega\\
&+0{,}107\,3684\sin6\omega\\
&+0{,}000\,3194\sin8\omega
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
\psi-\varphi={}&-15795^{\mathrm{m}}{,}286\,7250\sin2\varphi\\
&+16{,}329\,1611\sin4\varphi\\
&-0{,}021\,0061\sin6\varphi\\
&+0{,}000\,0289\sin8\varphi
\end{aligned}
\]
{\centering etc.\par}
Der Radius des Äquators [ist dabei, wenn \(ff,f^4,\ldots\) bereits in Metern ausgedrückt sind,]
\[
\frac{20\,000\,000}{\pi}+4ff+28f^4+240f^6+2316f^8+24240f^{10}+\ldots
=637\,6723{,}563\,9821\,\mathrm{m}.
\]

\par\clearpage
\noindent184\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
{\small\GaussNewcommand{\arraystretch}{.82}
\[\begin{array}{|r|r|r|r|r|r|r|}\hline
\rule{0pt}{2.1ex}\psi&\varphi&\multicolumn{2}{c|}{\text{Diff.}}&\omega&\multicolumn{2}{c|}{\text{Diff.}}\\
\rule[-3.6pt]{0pt}{3.6pt}\text{(Meter)}&\text{(Meter)}&\multicolumn{2}{c|}{}&\text{(Meter)}&\multicolumn{2}{c|}{}\\\hline\hline
\rule{0pt}{2.5ex}578\,0000&579\,5312{,}62571&&&577\,4903{,}61218&&\\
&&9987{,}75983&&&10004{,}03110&\\
579\,0000&580\,5300{,}38554&&15068&578\,4907{,}64328&&5026\\
\cline{1-2}\cline{5-5}
&&60915&&&08136&\\
580\,0000&581\,5287{,}99469&&56&579\,4911{,}72464&&21\\
&&45859&&&13157&\\
581\,0000&582\,5275{,}45328&&42&580\,4915{,}85621&&17\\
&&30817&&&18174&\\
582\,0000&583\,5262{,}76145&&31&581\,4920{,}03795&&13\\
&&15786&&&23187&\\
583\,0000&584\,5249{,}91931&&17&582\,4924{,}26982&&10\\
&&9987{,}00769&&&28197&\\
584\,0000&585\,5236{,}92700&&15004&583\,4928{,}55179&&04\\
\cline{1-2}\cline{5-5}
&&9986{,}85765&&&33201&\\
585\,0000&586\,5223{,}78465&&14990&584\,4932{,}88380&&5001\\
&&70775&&&38202&\\
586\,0000&587\,5210{,}49240&&78&585\,4937{,}26582&&4996\\
&&55797&&&43198&\\
587\,0000&588\,5197{,}05037&&63&586\,4941{,}69780&&91\\
&&40834&&&48189&\\
588\,0000&589\,5183{,}45871&&50&587\,4946{,}17969&&88\\
&&25884&&&53177&\\
589\,0000&590\,5169{,}71755&&35&588\,4950{,}71146&&83\\
\cline{1-2}\cline{5-5}
&&9986{,}10949&&&58160&\\
590\,0000&591\,5155{,}82704&&22&589\,4955{,}29306&&78\\
&&9985{,}96027&&&63138&\\
591\,0000&592\,5141{,}78731&&14908&590\,4959{,}92444&&74\\
&&81119&&&68112&\\
592\,0000&593\,5127{,}59850&&14893&591\,4964{,}60556&&69\\
&&66226&&&73081&\\
593\,0000&594\,5113{,}26076&&78&592\,4969{,}33637&&64\\
&&51348&&&78045&\\
594\,0000&595\,5098{,}77424&&64&593\,4974{,}11682&&60\\
\cline{1-2}\cline{5-5}
&&36484&&&83005&\\
595\,0000&596\,5084{,}13908&&50&594\,4978{,}94687&&55\\
&&21634&&&87960&\\
596\,0000&597\,5069{,}35542&&33&595\,4983{,}82647&&50\\
&&9985{,}06801&&&92910&\\
597\,0000&598\,5054{,}42343&&20&596\,4988{,}75557&&46\\
&&9984{,}91981&&&10004{,}97856&\\
598\,0000&599\,5039{,}34324&&14804&597\,4993{,}73413&&40\\
&&77177&&&10005{,}02796&\\
599\,0000&600\,5024{,}11501&&14788&598\,4998{,}76209&&4935\\
\cline{1-2}\cline{5-5}
&&9984{,}62389&&&10005{,}07731&\\
600\,0000&601\,5008{,}73890&&&599\,5003{,}83940&&\\
\end{array}\]
}
\begin{center}[Der Tabelle liegt der Abplattungswert \(\frac1{302{,}7827\ldots}\) zugrunde.]\end{center}

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill185\par\medskip
{\centering [29.]\par\medskip
Berechnung der [ebenen rechtwinkligen] Koordinaten [aus den geografischen\\
Koordinaten mithilfe der Reihen zwischen \(\varphi,\psi\) und \(\omega\)].\par\smallskip
Proberechnung für Varel.\par}
\[
\left.\begin{aligned}
\lambda&=1^\circ\,48'\,24''{,}7109\\
\Phi&=53^\circ\,23'\,57''{,}0322
\end{aligned}\right\}\quad
\begin{gathered}
\text{[Koordinaten von Varel. Für Göttingen wird}\\
\lambda=0\text{ angenommen.]}
\end{gathered}
\]
\[
\left[=\frac{53{,}399\,175\,611}{90}.10^7\right]=5933241{,}735\,\mathrm{m}.
\]
Daraus [indem man den Wert von \(\Phi\) in der Spalte für \(\varphi\) der vorhergehenden Tabelle aufsucht und das zugehörige \(\omega\) abliest:]
\[
\Omega=5913075{,}164\,\mathrm{m}=53^\circ\,13'\,3''{,}6353.
\]
[Man kann \(\Omega\) auch aus der Reihe für \(\omega-\varphi\), S.~183, berechnen.

Es seien nun \(x',y'\) die rechtwinkligen Koordinaten des Punktes in der Ebene, der dem Punkt \(\Omega,\lambda\) auf der Kugel mit demselben Meridianumfang wie das Sphäroid entspricht, wenn die Kugel so konform auf die Ebene abgebildet wird, dass der Meridian \(\lambda=0\) zum Hauptmeridian wird. Dabei ist also \(\mathrm{f}(x'+iy')=\int\frac{\mathrm{d}\Omega}{\cos\Omega}+i\lambda=\log\operatorname{hyp}\operatorname{tang}(45^\circ+\frac12\Omega)+i\lambda\). Zur Berechnung von \(x',y'\) kann man die Formeln für \textsc{Mercators} Projektion verwenden:
\[
\begin{gathered}
\operatorname{tang}c=\operatorname{tang}\lambda\sin\Omega\\
\sin Q=\sin\lambda\cos\Omega\\
\operatorname{tang}Q=\frac{\sin c}{\operatorname{tang}\Omega}\,]\\
\operatorname{tang}\tfrac12(x'-\Omega)=\operatorname{tang}\tfrac12c\operatorname{tang}\tfrac12Q\\
{[}x'-\Omega=\tfrac12(Q+y')\operatorname{tang}\tfrac12c\ldots\\
y'=Q+\frac{Q^3}{6rr}+\frac{Q^5}{24r^4}+\ldots,
\end{gathered}
\]
\noindent wo \(r=\frac{20\,000\,000}{\pi}\) ist].
\[
\begin{array}{@{}l@{\;}r@{\quad}l@{\;}r@{\quad}l@{\;}r@{}}
\sin\Omega\,.\,.\,.\,.&9{,}903\,5870&\cos\Omega\,.\,.\,.\,.&9{,}777\,2648&\sin c\,.\,.\,.\,.\,.&8{,}402\,3953\\
\operatorname{tang}\lambda\,.\,.\,.&8{,}498\,9469&\sin\lambda\,.\,.\,.\,.&8{,}498\,7309&\operatorname{tang}\Omega\,.\,.&0{,}126\,3223\\\cline{2-2}\cline{4-4}\cline{6-6}
\operatorname{tang}c\,.\,.\,.&8{,}402\,5339&\sin Q\,.\,.\,.\,.&8{,}275\,9957&\operatorname{tang}Q\,.\,.&8{,}276\,0730
\end{array}
\]
\[
\begin{aligned}
c&=1^\circ\,26'\,50''{,}3465\qquad
Q\,[&=1^\circ\,4'\,54''{,}4540\,]\\
&&=120199{,}197\,\mathrm{m}.
\end{aligned}
\]
\noindent{\small IX.}\hfill{\small24}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent186\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\[
\begin{array}{@{}l@{\;}r@{\qquad}l@{\;}r@{}}
[Q^3\,.\,.\,.\,.&15{,}239\,705&Q^5\,.\,.\,.\,.&25{,}3995\\
6rr\,.\,.\,.\,.&14{,}385\,912&24r^4\,.\,.&28{,}5957\\\cline{2-2}\cline{4-4}
&0{,}853\,793&&6{,}8038\\
&7{,}1416&&0{,}0006
\end{array}
\]
\[y'-Q=7{,}142\,\mathrm{m}.\]
Um \(y'\) aus \(Q\) zu erhalten, kann man auch die folgende Tabelle, Art.~30, benutzen. Man sucht den Wert von \(Q\) in der Spalte für \(x\) auf und liest das zugehörige \(y\) ab.]
\[y'=120206{,}339\,\mathrm{m}.\]
[Weiter ist]
\[
\begin{array}{@{}r@{\;}r@{\quad}l@{}}
\operatorname{tang}\tfrac12c\,.\,.\,.&8{,}101\,4346&\\
\tfrac12(Q+y')\,.\,.&5{,}079\,9145&\\\cline{2-2}
&3{,}181\,3491\,.\,.\,.\,.\,.\,.\,.\,.&1518{,}270\,\mathrm{m}\\
&&\Omega=5913075{,}164\\\cline{3-3}
&&x'=5914593{,}434\,\mathrm{m}\,[=53^\circ\,13'\,52''{,}8273].
\end{array}
\]
[Wenn nun \(x,y\) die ebenen Koordinaten sind, die dem Punkt \(\Phi,\lambda\) auf dem Sphäroid entsprechen, so ist
\[
\mathrm{f}(x+iy)=\int\frac{(1-ee)\mathrm{d}\Phi}{(1-ee\sin\Phi^2)\cos\Phi}+i\lambda
=\mathrm{f}(\psi)+i\lambda,\quad\text{oder}\quad x+iy=\mathrm{g}(\mathrm{f}(\psi)+i\lambda),
\]
\noindent wobei \(\psi\) die Länge des Meridianbogens vom Äquator bis zur Breite \(\Phi\) bezeichnet. Für \(\lambda=0\) gilt \(y=0\) und \(x=\psi\). Ferner bezeichne \(\omega\) die Länge des Meridianbogens vom Äquator bis zur Breite \(\Omega\) auf der Kugel. Für \(\lambda=0\) gilt \(y'=0\) und \(x'=\omega\). Da nun aber
\[
\mathrm{g}(\mathrm{f}(\psi))=\psi=\omega+A\sin2\omega+B\sin4\omega+C\sin6\omega+\ldots
\]
\noindent gilt, mit den Koeffizienten nach S.~179
\[
A=2ff+\frac{16}{3}f^4+\frac{28}{3}f^6-\ldots,\quad
B=\frac{13}{3}f^4+\frac{464}{15}f^6+\ldots,\quad
C=\frac{244}{15}f^6+\ldots,\text{ usw.,}
\]
\noindent folgt allgemein:
\[
\mathrm{g}(\mathrm{f}(\psi)+i\lambda)=x+iy=x'+iy'+A\sin2(x'+iy')+B\sin4(x'+iy')+C\sin6(x'+iy')\ldots
\]
Setzt man
\[\mathfrak{x}=x'+A\sin2x'+B\sin4x'+C\sin6x'+\ldots,\]

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill187\par\medskip
\noindent wobei sich \(\mathfrak{x}\) aus der vorhergehenden Tabelle, S.~184, ergibt (zum Wert von \(x'\) in der Spalte für \(\omega\) sucht man das zugehörige \(\mathfrak{x}\) in der Spalte für \(\psi\)), so ergibt sich
\[
\begin{aligned}
x-\mathfrak{x}+i(y-y')={}&-2A\sin2x'\sin iy^{\prime 2}+iA\cos2x'\frac{\sin2iy'}{i}\\
&-2B\sin4x'\sin2iy^{\prime 2}+iB\cos4x'\frac{\sin4iy'}{i}\\
&-2C\sin6x'\sin3iy^{\prime 2}+iC\cos6x'\frac{\sin6iy'}{i}
\end{aligned}
\]
{\centering etc.\par}
Man kann \(y'\) auch durch \(Q\) ersetzen. Es ist
\[\operatorname{tang}Q=\frac{\sin iy'}{i}.]\]
Setzt man \(\operatorname{tang}Q=t\), so wird
\[
\begin{aligned}
x={}&\mathfrak{x}+2A\sin2x'.tt\\
&+8B\sin4x'.(tt+t^4)
\end{aligned}
\]
{\centering etc.\par}
\[
\begin{aligned}
y={}&y'+2A\cos2x'.t\sqrt{1+tt}\\
&+4B\cos4x'.(t+2t^3)\sqrt{1+tt}
\end{aligned}
\]
{\centering etc.\par}
[Nach S.~183 gilt für den Abplattungswert \(\frac1{302{,}7827\ldots}\): \(A=5253{,}498\,1263\,\mathrm{m}\), \(B=4{,}700\,0528\,\mathrm{m}\), \(C=0{,}007\,2875\,\mathrm{m}\).

Die Berechnung von \(x,y\) soll nun mithilfe der zuerst angegebenen Formel erfolgen. Dabei gilt
\[
\log\frac{\sin i.ny'}{i}=\log ny'+\frac{k}{6}(ny')^2-\frac{k}{180}(ny')^4\ldots,\quad n=1,2,3,\ldots,
\]
\noindent wobei \(y'\) bereits durch den Kugelradius \(r\) dividiert ist. \(k\) bezeichnet den Modul der Briggs'schen Logarithmen. Die Berechnung von \(\log\frac{\sin i.ny'}{i}\) kann auch nach der Vorschrift in Art.~30 erfolgen.]
\[
\begin{array}{@{}l@{\;}r@{\qquad}l@{\;}r@{}}
A\,.\,.\,.\,.\,.\,.\,.&3{,}720\,4486&&\\
\sin2x'\,.\,.\,.&9{,}981\,8206&&\\
\cos2x'\,.\,.\,.&9{,}452\,3858_n&&\\\cline{2-2}
A\sin2x'\,.\,.\,.&3{,}702\,2692&A\cos2x'\,.\,.\,.&3{,}172\,8344_n\\
\sin iy^{\prime 2}\,.\,.\,.\,.&6{,}552\,1460_n&\dfrac{\sin2iy'}{i}\,.\,.\,.\,.&8{,}577\,1804\\\cline{4-4}
2\,.\,.\,.\,.\,.\,.\,.\,.&0{,}301\,0300&&1{,}750\,0148_n\\\cline{2-2}
&0{,}555\,4452&&
\end{array}
\]
\noindent\null\hfill{\small24*}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent188\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\[
\begin{array}{@{}l@{\;}r@{\qquad}l@{\;}r@{}}
B\,.\,.\,.\,.\,.\,.\,.&0{,}672\,1028&&\\
\sin4x'\,.\,.\,.&9{,}735\,2364_n&&\\
\cos4x'\,.\,.\,.&9{,}923\,9583_n&&\\\cline{2-2}
B\sin4x'\,.\,.\,.&0{,}407\,3392_n&B\cos4x'\,.\,.\,.&0{,}596\,0611_n\\
\sin2iy^{\prime 2}\,.\,.\,.&7{,}154\,3608_n&\dfrac{\sin4iy'}{i}\,.\,.\,.\,.&8{,}878\,5200\\\cline{4-4}
2\,.\,.\,.\,.\,.\,.\,.\,.&0{,}301\,0300&&9{,}474\,5811_n\\\cline{2-2}
&7{,}862\,7300&&\\[3pt]
C\,.\,.\,.\,.\,.\,.\,.&7{,}86258&&\\
\sin6x'\,.\,.\,.&9{,}81354_n&&\\
\cos6x'\,.\,.\,.&9{,}88032&&\\\cline{2-2}
C\sin6x'\,.\,.\,.&7{,}67612_n&C\cos6x'\,.\,.\,.&7{,}74290\\
\sin3iy^{\prime 2}\,.\,.\,.&7{,}50680_n&\dfrac{\sin6iy'}{i}\,.\,.\,.\,.&9{,}05513\\\cline{4-4}
2\,.\,.\,.\,.\,.\,.\,.\,.&0{,}30103&&6{,}79803\\\cline{2-2}
&5{,}48395&&
\end{array}
\]
[Das zu]
\[x'=5914593{,}434\,\mathrm{m}\]
\noindent [gehörige \(\mathfrak{x}\) ergibt sich, wie bereits erwähnt, aus der Tabelle auf S.~184 oder mithilfe der Reihe für \(\psi-\omega\) aus Art.~28.]
\[
\begin{array}{@{}r@{\;}r@{\qquad}r@{\;}r@{}}
\mathfrak{x}=&5919629{,}003\,\mathrm{m}&y'=&120206{,}339\,\mathrm{m}\\
+&3{,}593&-&56{,}236\\
-&0{,}007&-&0{,}298\\
-&0{,}000&+&0{,}001\\\cline{2-2}\cline{4-4}
x=&5919632{,}589\,\mathrm{m}&y=&120149{,}806\,\mathrm{m}\\
\text{Göttingen }[51^\circ\,31'\,48''{,}00]={}&5710161{,}658&&\\\cline{2-2}
\text{Varel}={}&209470{,}931\,\mathrm{m}.&&
\end{array}
\]
\bigskip
{\centering [30.]\par}
Die [folgende] Tafel dient zur Berechnung der hyperbolischen Funktionen. Bezeichnet man die Einträge der beiden Spalten mit \(x,y\), so gilt
\[i\operatorname{tang}x=\sin iy\]
\[
\log\operatorname{tang}\tfrac12(90^\circ+x)=\tfrac12k\pi y:10^7
\quad[k=\text{Modul der Briggs'schen Logarithmen}]
\]
\[\log\tfrac12k\pi:10^7=2{,}833\,9042-10.\]

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill189\par\medskip
Für größere \(y\) außerhalb der Tafel kann man setzen:
\[\log\sec\psi=\tfrac12k\pi y:10^7\]
\[\frac{\sin iy}{i}=\frac{\sin\psi^2}{2\cos\psi}=\tfrac12\operatorname{tang}\psi\sin\psi,\]
\noindent oder man sucht in meiner Logarithmentafel
\[
\begin{array}{@{}r@{\quad}|@{\quad}l@{}}
\begin{aligned}
k\pi y:10^7&=C\\[3pt]
\log\frac{\sin iy}{i}&=\tfrac12C-B-\log2\\
&=A-\tfrac12C-\log2\\
&=\tfrac12(A-B)-\log2
\end{aligned}
&\begin{aligned}
\mathopen{[}k\pi y:10^7={}]&\,B\\[3pt]
[\log\frac{\sin iy}{i}&=-A-\tfrac12B-\log2\\
&=\tfrac12B-C-\log2\\
&=]-\tfrac12(A+C)-\log2
\end{aligned}
\end{array}
\]
Man hat
\[
\begin{aligned}
y&=x+\tfrac16x^3+\tfrac1{24}x^5+\tfrac{61}{5040}x^7\ldots\\
x&=y-\tfrac16y^3+\tfrac1{24}y^5-\tfrac{61}{5040}y^7\ldots
\end{aligned}
\]
[Für die Berechnung der folgenden Tabelle sind in diesen beiden Reihen \(x\) und \(y\) durch \(\frac{x}{r}\) und \(\frac{y}{r}\) mit \(r=\frac{20\,000\,000}{\pi}\) zu ersetzen.]
{\small\GaussNewcommand{\arraystretch}{.60}
\[\begin{array}{|r|r|r|r|r|}\hline
\rule{0pt}{2.1ex}x&y&\multicolumn{3}{c|}{\text{Diff.}}\\
\rule[-3.6pt]{0pt}{3.6pt}\text{(Meter)}&\text{(Meter)}&\multicolumn{3}{c|}{}\\\hline\hline
\rule{0pt}{2.5ex}0&0&&0&\\
&&10000{,}00411&&2468\\
10\,000&10000{,}00411&&2468&\\
&&02879&&2466\\
20\,000&20000{,}03290&&4934&\\
&&07813&&2469\\
30\,000&30000{,}11103&&7403&\\
&&15216&&2467\\
40\,000&40000{,}26319&&9870&\\
&&25086&&2467\\
50\,000&50000{,}51405&&12337&\\
&&37423&&2469\\
60\,000&60000{,}88828&&14806&\\
&&52229&&2468\\
70\,000&70001{,}41057&&17274&\\
&&69503&&2467\\
80\,000&80002{,}10560&&19741&\\
&&10000{,}89244&&2470\\
90\,000&90002{,}99804&&22211&\\
&&10001{,}11455&&2467\\
100\,000&100004{,}11259&&24678&\\
\cline{1-2}
&&1{,}36133&&2471\\
110\,000&110005{,}47392&&27149&\\
&&1{,}63282&&2469\\
120\,000&120007{,}10674&&29618&\\
&&1{,}92900&&2469\\
130\,000&130009{,}03574&&32087&\\
&&2{,}24987&&2470\\
140\,000&140011{,}28561&&34557&\\
&&2{,}59544&&2472\\
150\,000&150013{,}88105&&37029&\\
&&2{,}96573&&2470\\
160\,000&160016{,}84678&&39499&\\
&&3{,}36072&&2472\\
170\,000&170020{,}20750&&41971&\\
&&3{,}78043&&2472\\
180\,000&180023{,}98793&&44443&\\
&&4{,}22486&&2472\\
190\,000&190028{,}21279&&46915&\\
&&10004{,}69401&&2474\\
200\,000&200032{,}90680&&49389&\\
\end{array}\]
}

\par\clearpage
\noindent190\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
{\footnotesize\GaussNewcommand{\arraystretch}{.63}
\[\begin{array}{|r|r|r|r|r|}\hline
\rule{0pt}{2ex}x&y&\multicolumn{3}{c|}{\text{Diff.}}\\
\rule[-3.6pt]{0pt}{3.6pt}\text{(Meter)}&\text{(Meter)}&\multicolumn{3}{c|}{}\\\hline\hline
\rule{0pt}{2.5ex}&&10004{,}69401&&2474\\
200\,000&200032{,}90680&&49389&\\
\cline{1-2}
&&5{,}18790&&2473\\
210\,000&210038{,}09470&&51862&\\
&&5{,}70652&&2475\\
220\,000&220043{,}80122&&54337&\\
&&6{,}24989&&2476\\
230\,000&230050{,}05111&&56813&\\
&&6{,}81802&&2474\\
240\,000&240056{,}86913&&59287&\\
&&7{,}41089&&2478\\
250\,000&250064{,}28002&&61765&\\
&&8{,}02854&&2477\\
260\,000&260072{,}30856&&64242&\\
&&8{,}67096&&2477\\
270\,000&270080{,}97952&&66719&\\
&&10009{,}33815&&2480\\
280\,000&280090{,}31767&&69199&\\
&&10010{,}03014&&2480\\
290\,000&290100{,}34781&&71679&\\
&&10{,}74693&&2480\\
300\,000&300111{,}09474&&74159&\\
\cline{1-2}
&&11{,}48852&&2481\\
310\,000&310122{,}58326&&76640&\\
&&12{,}25492&&2484\\
320\,000&320134{,}83818&&79124&\\
&&13{,}04616&&2484\\
330\,000&330147{,}88434&&81608&\\
&&13{,}86224&&2483\\
340\,000&340161{,}74658&&84091&\\
&&14{,}70315&&2485\\
350\,000&350176{,}44973&&86576&\\
&&15{,}56891&&2488\\
360\,000&360192{,}01864&&89064&\\
&&16{,}45955&&2488\\
370\,000&370208{,}47819&&91552&\\
&&17{,}37507&&2488\\
380\,000&380225{,}85326&&94040&\\
&&18{,}31547&&2491\\
390\,000&390244{,}16873&&96531&\\
&&19{,}28078&&2490\\
400\,000&400263{,}44951&&99021&\\
\cline{1-2}
&&20{,}27099&&2493\\
410\,000&410283{,}72050&&101514&\\
&&21{,}28613&&2494\\
420\,000&420305{,}00663&&104008&\\
&&22{,}32621&&2495\\
430\,000&430327{,}33284&&106503&\\
&&23{,}39124&&2496\\
440\,000&440350{,}72408&&108999&\\
&&24{,}48123&&2498\\
450\,000&450375{,}20531&&111497&\\
&&25{,}59620&&2499\\
460\,000&460400{,}80151&&113996&\\
&&26{,}73616&&2501\\
470\,000&470427{,}53767&&116497&\\
&&27{,}90113&&2501\\
480\,000&480455{,}43880&&118998&\\
&&29{,}09111&&2504\\
490\,000&490484{,}52991&&121502&\\
&&30{,}30613&&2504\\
500\,000&500514{,}83604&&124006&\\
\cline{1-2}
&&31{,}54619&&2508\\
510\,000&510546{,}38223&&126514&\\
&&32{,}81133&&2507\\
520\,000&520579{,}19356&&129021&\\
&&34{,}10154&&2510\\
530\,000&530613{,}29510&&131531&\\
&&35{,}41685&&2511\\
540\,000&540648{,}71195&&134042&\\
&&36{,}75727&&2513\\
550\,000&550685{,}46922&&136555&\\
&&38{,}12282&&2515\\
560\,000&560723{,}59204&&139070&\\
&&39{,}51352&&2516\\
570\,000&570763{,}10556&&141586&\\
&&40{,}92938&&2518\\
580\,000&580804{,}03494&&144104&\\
&&42{,}37042&&2521\\
590\,000&590846{,}40536&&146625&\\
&&10043{,}83667&&2521\\
600\,000&600890{,}24203&&149146&\\
\end{array}\]
}

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill191\par\medskip
{\small\GaussNewcommand{\arraystretch}{.85}
\[\begin{array}{|r|r|r|r|r|}\hline
x&y&\multicolumn{3}{c|}{\text{Diff.}}\\
\text{(Meter)}&\text{(Meter)}&\multicolumn{3}{c|}{}\\\hline\hline
&&10043{,}83667&&2521\\
600\,000&600890{,}24203&&149146&\\
\cline{1-2}
&&45{,}32813&&2524\\
610\,000&610935{,}57016&&151670&\\
&&46{,}84483&&2525\\
620\,000&620982{,}41499&&154195&\\
&&48{,}38678&&2528\\
630\,000&631030{,}80177&&156723&\\
&&10049{,}95401&&\\
640\,000&641080{,}75578&&&\\
\end{array}\]
}

\bigskip
{\centering [31.]\par\medskip
[Berechnung der Länge und Breite aus den ebenen Koordinaten.]\par}
Ist
\[p=q-h\sin q,\]
\noindent so wird [für hyperbolische Logarithmen]
\[
\begin{aligned}
\log\operatorname{tang}\tfrac12p={}&\log\operatorname{tang}\tfrac12q-h-\tfrac12hh\cos q\\
&-\tfrac16h^3(2-\sin q^2)-\tfrac1{24}h^4\cos q(6-\sin q^2)\ldots.
\end{aligned}
\]
Ist
\[h=a\cos q+b\cos3q+c\cos5q+d\cos7q+\ldots,\]
\noindent so wird
\[
\begin{aligned}
\log\operatorname{tang}\tfrac12p={}&\log\operatorname{tang}\tfrac12q\\
&-\cos q\left(a+\tfrac38aa+\tfrac14ab+\tfrac14bb+\tfrac{11}{48}a^3+\tfrac9{32}aab+\tfrac{235}{1536}a^4\ldots\right)\\
&-\cos3q\left(b+\tfrac18aa+\tfrac12ab+\tfrac14ac+\tfrac3{32}a^3+\tfrac7{16}aab+\tfrac{121}{1536}a^4\ldots\right)\\
&-\cos5q\left(c+\tfrac14ab+\tfrac18bb+\tfrac12ac+\tfrac1{96}a^3+\tfrac14aab+\tfrac9{512}a^4\ldots\right)\\
&-\cos7q\left(d+\tfrac18bb+\tfrac14ac+\tfrac1{32}aab+\tfrac1{1536}a^4\ldots\right)
\end{aligned}
\]
{\centering etc.\par}
[Man setze \(p=90^\circ+\omega\) und \(q=90^\circ+\psi\). Geht man von der letzten Reihe zwischen \(\omega\) und \(\psi\) in Art.~25 aus, so erhält man zunächst:]
\[
\begin{aligned}
a&=-4ff-10f^4-\frac{40}{3}f^6+\frac{1247}{9}f^8\ldots\\
b&=\phantom{-4ff-}\frac23f^4+\frac{44}{3}f^6+\frac{1897}{15}f^8\ldots\\
c&=\phantom{-4ff-10f^4}-\frac{68}{15}f^6-\frac{3253}{45}f^8\ldots\\
d&=\phantom{-4ff-10f^4-\frac{40}{3}f^6}+\frac{4397}{315}f^8\ldots
\end{aligned}
\]
{\centering etc.\par}

\begingroup
\csname tagsleft@true\endcsname
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 192}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

Daraus wird zuletzt abgeleitet (in unseren Zeichen)
\[
\begin{aligned}
\log\operatorname{tang}(45^\circ+\tfrac12\omega)&=\log\operatorname{tang}(45^\circ+\tfrac12\psi)\\
&\phantom{={}}-\left(4ff+4f^4-\frac43f^6-132f^8\ldots\right)\sin\psi\\
&\phantom{={}}-\left(\frac83f^4+\frac{52}3f^6+104f^8\ldots\right)\sin3\psi\\
&\phantom{={}}-\left(\frac{88}{15}f^6+\frac{232}3f^8\ldots\right)\sin5\psi\\
&\phantom{={}}-\left(\frac{400}{21}f^8\ldots\right)\sin7\psi.
\end{aligned}
\]
[Nun ist für den Abplattungswert \(\frac{1}{302{,}7827\ldots}\) nach S.\ 183:]
{\small\setlength{\arraycolsep}{1.5pt}
\[
\begin{array}{rr@{\quad}rr@{\quad}rr@{\quad}rr}
4ff={}&10495{,}452\,5992\,\mathrm m\\
4f^4={}&4{,}325\,7581\phantom{\,\mathrm m}
 & \dfrac83 f^4={}&2{,}883\,8387\,\mathrm m\\[6pt]
-\dfrac43 f^6={}&-0{,}000\,5943\phantom{\,\mathrm m}
 & \dfrac{52}3 f^6={}&0{,}007\,7258\phantom{\,\mathrm m}
 & \dfrac{88}{15}f^6={}&0{,}002\,6149\,\mathrm m\\[6pt]
-132f^8={}&-0{,}000\,0242\phantom{\,\mathrm m}
 & 104f^8={}&0{,}000\,0191\phantom{\,\mathrm m}
 & \dfrac{232}3 f^8={}&0{,}000\,0142\phantom{\,\mathrm m}
 & \dfrac{400}{21}f^8={}&0{,}000\,0035\,\mathrm m\\
 &\overline{10499{,}777\,7388}\,\mathrm m
 & &\overline{2{,}891\,5836}\,\mathrm m
 & &\overline{0{,}002\,6291}\,\mathrm m
 & &\overline{0{,}000\,0035}\,\mathrm m\\[.6ex]
\multicolumn{8}{@{}l}{\text{[oder] in Bogensekunden [(}1\,\mathrm m=0^{\prime\prime}{,}0324\text{)]}}\\[.6ex]
 &340^{\prime\prime}{,}192\,7987\phantom{\,\mathrm m}
 & &0^{\prime\prime}{,}093\,6873\phantom{\,\mathrm m}
 & &0^{\prime\prime}{,}000\,0852\phantom{\,\mathrm m}
 & &0^{\prime\prime}{,}000\,0001.\phantom{\mathrm m}
\end{array}
\]
\par}
[Da] man hat
\[
[\operatorname{tang}(45^\circ+\tfrac12(x+iy))=
\frac{\cos x+\sin iy}{\cos iy-\sin x}=
\frac{\cos iy+\sin x}{\cos x-\sin iy},
\]
\noindent so wird]
\[
\log\operatorname{tang}(45^\circ+\tfrac12(x+iy))
=\log\surd\frac{\cos iy+\sin x}{\cos iy-\sin x}
+i\operatorname{arc}\operatorname{tang}\frac{\sin iy}{i\cos x}.
\]
Entspricht \(\Omega\) also der Breite des Ortes, dessen Koordinaten \(x,y\) sind,
und ist \(\lambda\) dessen Länge, so hat man
\[
\begin{aligned}
\mathopen{[}\log\operatorname{tang}(45^\circ+\tfrac12\Omega)+i\lambda
  &=\log\operatorname{tang}(45^\circ+\tfrac12(x+iy))\\
  &\quad-D\sin(x+iy)-E\sin3(x+iy)-F\sin5(x+iy)\ldots,
\end{aligned}
\]
\noindent wo \(D,E,F,\ldots\) die Koeffizienten der Reihe für
\(\log\operatorname{tang}(45^\circ+\tfrac12\omega)\) sind. Sind \(D,E,F,\ldots\)
in Bogensekunden gegeben, so ist mithin, mit \(\rho=\tfrac{1}{206265}\) und für
Briggs'sche Logarithmen mit dem Modul \(k\):
\[
\begin{aligned}
\lambda&=\frac1\rho\operatorname{arc}\operatorname{tang}\frac{\sin iy}{i\cos x}
-D\cos x\frac{\sin iy}{i}-E\cos3x\frac{\sin3iy}{i}-\ldots\\
\log\operatorname{tang}(45^\circ+\tfrac12\Omega)
&=\log\surd\frac{\cos iy+\sin x}{\cos iy-\sin x}
-k\rho(D\sin x\cos iy+E\sin3x\cos3iy+\ldots).
\end{aligned}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 193}\par\medskip

Mit den angegebenen Werten für \(D,E,F,\ldots\) erhält man daher:]
\[
\begin{aligned}
\lambda=\frac1\rho\operatorname{arc}\operatorname{tang}\frac{\sin iy}{i\cos x}
&-340^{\prime\prime}{,}192\,7987\cos x\frac{\sin iy}{i}\\
&-\phantom{34}0^{\prime\prime}{,}093\,6873\cos3x\frac{\sin3iy}{i}\\
&-\phantom{34}0^{\prime\prime}{,}000\,0852\cos5x\frac{\sin5iy}{i}\\
&-\phantom{34}0^{\prime\prime}{,}000\,0001\cos7x\frac{\sin7iy}{i}\\
&\quad\text{etc.}
\end{aligned}
\]
\[
\begin{aligned}
\log\operatorname{tang}(45^\circ+\tfrac12\Omega)
&=\log\surd\frac{\cos iy+\sin x}{\cos iy-\sin x}\\
&\phantom{={}}-0{,}000\,716\,2824\sin x\cos iy\\
&\phantom{={}}-0{,}000\,000\,1973\sin3x\cos3iy\\
&\phantom{={}}-0{,}000\,000\,0002\sin5x\cos5iy\\
&\qquad\qquad\text{etc.}
\end{aligned}
\]
[Mithilfe der Tabelle auf S.\ 184 ergibt sich dann zu \(\Omega\) das zugehörige \(\Phi\).]

\begin{center}[32.]\end{center}

[Die Darstellung der Oberfläche des Sphäroids in der Ebene wird] durch folgende zwei Formeln ausgedrückt:
\begin{equation*}
\operatorname{cotang}\tfrac12 p\left(\frac{1-e\cos p}{1+e\cos p}\right)^{\frac12 e}
\cdot(\cos\lambda+i\sin\lambda)
=\operatorname{cotang}\tfrac12 P\left(\frac{1-e\cos P}{1+e\cos P}\right)^{\frac12 e}
\tag*{1)}
\end{equation*}
\begin{equation*}
x+iy=\int\frac{a(1-ee)\,\mathrm dP}{(1-ee\cos P^2)^{\frac32}},
\tag*{2)}
\end{equation*}
\noindent wo \(a\) und \(a\surd(1-ee)\) die beiden Halbachsen des Ellipsoids sind
[und \(p=90^\circ-\Phi\) gesetzt ist.

Setzt man
\[
\operatorname{cotang}\tfrac12 p\left(\frac{1-e\cos p}{1+e\cos p}\right)^{\frac12 e}
=\operatorname{cotang}\tfrac12 q
\]
\noindent und]
\[
\operatorname{cotang}\tfrac12 q(\cos\lambda+i\sin\lambda)=\operatorname{cotang}\tfrac12 Q,
\]
\noindent [sowie]
\[
Q=R+iS,
\]
\noindent\textsc{ix.}\hfill 25\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 194}\hfill{\small\textbf{NACHLASS.\quad KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\null\par\medskip

\noindent [so wird]
\[
\begin{aligned}
\operatorname{tang}\tfrac12 q(\cos\lambda-i\sin\lambda)&=\operatorname{tang}\tfrac12(R+iS)\\
\operatorname{tang}\tfrac12 q(\cos\lambda+i\sin\lambda)&=\operatorname{tang}\tfrac12(R-iS).
\end{aligned}
\]
[Hieraus folgt:
\[
\begin{alignedat}{2}
2\operatorname{tang}\tfrac12 q\cos\lambda&=\frac{\sin R}{\tfrac12(\cos R+\cos iS)},\qquad&
-2i\operatorname{tang}\tfrac12 q\sin\lambda&=\frac{\sin iS}{\tfrac12(\cos R+\cos iS)},\\
1-\operatorname{tang}\tfrac12 q^2&=\frac{\cos R}{\tfrac12(\cos R+\cos iS)},&
1+\operatorname{tang}\tfrac12 q^2&=\frac{\cos iS}{\tfrac12(\cos R+\cos iS)};
\end{alignedat}
\]
\noindent mithin]
\[
\begin{aligned}
\operatorname{tang} R&=\frac{2\cos\lambda\operatorname{tang}\tfrac12 q}{1-\operatorname{tang}\tfrac12 q^2}
=\cos\lambda\operatorname{tang} q\\
\operatorname{tang} iS&=-\frac{2i\sin\lambda\operatorname{tang}\tfrac12 q}{1+\operatorname{tang}\tfrac12 q^2}
=-i\sin\lambda\sin q
\end{aligned}
\]
\noindent [oder]
\[
S=\tfrac12\log\frac{1-\sin\lambda\sin q}{1+\sin\lambda\sin q}.
\]
\begin{center}\rule{.18\linewidth}{.4pt}\end{center}
\small
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{3pt}

\par\clearpage

\thispagestyle{empty}
\vspace*{1.6\baselineskip}
\begin{center}\large\textbf{BEMERKUNGEN.}\end{center}
{\small
Eine zusammenhängende Darstellung der konformen Abbildung des Sphäroids in der Ebene,
die als Projektionsmethode der hannoverschen Gradmessung und Landesvermessung diente,
hat sich im Nachlass nicht gefunden. Die vorstehenden Entwicklungen sind mithilfe der
Aufzeichnungen in zwei Notizbüchern und einer Reihe einzelner Blätter zusammengestellt
worden, die \textsc{Gauss} vielleicht als Rechenpapiere bei der Ableitung seiner Formeln benutzte.

Das Notizbuch »Den astronomischen Wissenschaften gewidmet« enthält die Formeln zur
Berechnung der geografischen Koordinaten, der Meridiankonvergenz und des
Vergrößerungsverhältnisses aus den ebenen rechtwinkligen Koordinaten. Direkt entnommen
sind ihm die Artikel [4], [9], [10], [11], ferner die Artikel über die Azimutreduktion [15]
mit der Tabelle für \(\log q\), [16], [17] und die über die Transformation der Koordinaten
[18], [19], [20]. Aus verschiedenen Stellen dieses Notizbuchs sind die Artikel [7], [13]
und [14] zusammengesetzt.

Ein zweites Notizbuch mit dem Titel »Kleine Aufsätze aus verschiedenen Theilen der
Mathematik« lieferte die Artikel [5], [26], [27] und [31]. Für [27] wurde außerdem noch
ein einzelnes Blatt benutzt.

Die Artikel [1], [2], [6], [8], [21] und [22] sind nach Aufzeichnungen des ersten
Notizbuchs und denen einzelner Blätter zusammengestellt worden.

Einzelnen Blättern entnommen sind [3] mit der dazugehörigen Tabelle, [12], [23], [29]
und [32] sowie die zweite Tabelle zu [15], die hier vollständig mitgeteilt ist, weil keine
andere vorhanden ist, die auf einem anderen Abplattungswert als \(1:302{,}68\) beruht.
Diese Tabelle befindet sich in einem besonderen Heftchen. Die Bezeichnungen der einzelnen
Spalten sind hier wie auch bei der ersten Tabelle zu [15] hinzugefügt worden.
\textsc{Gauss} hatte über die erste Spalte geschrieben: Corrige \(-26{,}264\), was,
wie bereits erwähnt, einer Verkleinerung der Ausgangsbreite um \(0^{\prime\prime}{,}85\)
entspricht. Die Tabelle zu [28], von der oben nur ein Auszug gegeben ist --- sie
erstreckt sich im Original von \(\psi=5000000\,\mathrm m\) bis \(\psi=6500000\,\mathrm m\) ---
und die Tabelle unter [30] befinden sich auf demselben Blatt.

Die Artikel [24], [25] und [28] schließlich sind nach Aufzeichnungen auf verschiedenen
Blättern zusammengesetzt.

\medskip
In den einzelnen Artikeln ist eine Anzahl von Änderungen vorgenommen worden.

\medskip
\noindent Bei [2]:\quad Anstelle der letzten Formel für \(c\) hat \textsc{Gauss} auf einem einzelnen Blatt
\[
c=\lambda\sin\varphi-
\frac{(1-ee\sin\varphi^2)^{\frac32}\operatorname{tang}\varphi}{6a^3(1-ee)^2}
\left\{1-ee+ee(3+ee)\cos\varphi^2+4e^4\cos\varphi^4\right\}y^3.
\]
\noindent »\quad [4]:\quad Bei der Formel für \(c\) fehlt bei ihm im Ausdruck für \(\log\operatorname{hyp} C'\) das Glied
\[
-\tfrac18\frac{1-ee\sin\varphi^2}{aa}yy.
\]
\noindent »\quad [7]:\quad Anstelle der ersten Formel steht im Original
\[
N+i\log\mathrm{Conv.}=\log f'(\xi)-\log f'(x+iy),\qquad N=\log n,
\]
\noindent\hspace*{3.5em}was aber wohl nur ein Schreibfehler ist.
\par}
\noindent\hfill \(25^{*}\)\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 196}\hfill{\small\textbf{BEMERKUNGEN.}}\hfill\null\par\medskip

{\small
\noindent Bei [8]:\quad Die letzte Formel, die sich auf einem einzelnen Blatt befindet, heißt dort
\[
n=1-\frac{\gamma}{2\alpha}yy+
\frac{\alpha\alpha\varepsilon-6\alpha\beta\delta+6\beta\beta\gamma}{24\alpha^3}y^4.
\]
\noindent »\quad [9]:\quad In der Formel für \(\log n\) fehlt bei \textsc{Gauss} im Koeffizienten von \(y^6\) das Glied \(\tfrac1{720}A^{\mathrm{IV}}\).

\noindent »\quad [11]:\quad Im Original steht anstelle der angegebenen Formeln für \(x\) und \(y\):
\[
\begin{aligned}
x&=\xi-\tfrac12\alpha\beta\lambda\lambda
+\tfrac1{24}(\alpha\beta^3+4\alpha\alpha\beta\gamma+\alpha^3\delta)\lambda^4\\
y&=\alpha\lambda-\tfrac16(\alpha\alpha\gamma+\alpha\beta\beta)\lambda^3.
\end{aligned}
\]
\noindent »\quad [12]:\quad Der Faktor von \(y^6\) in der Formel für \(\xi\) lautet auf einem Zettel, der mit anderen bei \textsc{Gauss}' Tod auf seinem Schreibtisch lag,
\[
\tfrac1{45}\alpha_1^5+\tfrac5{144}\alpha_1^3\beta_1
-\tfrac1{144}\alpha_1\alpha_1\gamma_1+\tfrac1{48}\alpha_1\beta_1\beta_1
+\tfrac1{72}\beta_1\gamma_1-\tfrac1{144}\alpha_1\delta_1+\tfrac1{720}\varepsilon_1.
\]
\noindent »\quad [13]:\quad Im Ausdruck für \(\mathrm g^{\mathrm V}(\mathrm F)\)
und entsprechend in der ersten Formel für \(y\) beim Faktor von \(\lambda^5\),
S.\ 157, lautet der Wert in der Klammer im Original:
\[
(1-20cc+(24-57\delta)c^4+\ldots),
\]
\noindent während es heißen muss, wie oben angegeben:
\[
(1-20cc+(24-58\delta)c^4+\ldots).
\]
\noindent »\quad [15]:\quad Anstelle von \(\log\mathfrak{B}=7{,}317\,8248-30\) hat
\textsc{Gauss} \(\log\mathfrak{B}=7{,}317\,8148-30\). Infolgedessen sind in der
zweiten Tabelle des Art.\ [15], S.\ 161 und 162, die Werte für \(\log\beta\) um
eine Einheit der letzten Stelle zu erhöhen.

\noindent »\quad [16]:\quad Der Koeffizient von \(R^3\) in der Formel für \(-n^*\sin\varphi\),
S.\ 164, lautet im Original
\[
\tfrac14c'+\frac{ab'}{24N}-\frac{a'b''}{24N}
+\frac{a^{\prime3}}{48NN}+\frac{aaa'}{24NN}.
\]
\noindent \textsc{Gauss} schreibt in der Formel für \(\log n^*\), S.\ 165 oben,
die Glieder zweiter Dimension
\[
-Cxx-2Dxy-Eyy;
\]
\noindent dazu passt aber die folgende Entwicklung nicht.

\noindent »\quad [17]:\quad Für \(r\), S.\ 168, ist im Original angegeben
\[
r=R+\tfrac23ttR^3+(\tfrac32tu-\tfrac12t^4)R^4\ldots;
\]
\noindent demzufolge lautet weiter die Differentialgleichung für \(\psi\)
\[
\begin{aligned}
&\left(1+(2tt+t't')RR+(6tu-2t^4+2t'u')R^3\ldots\right)
 \frac{\partial\psi}{\partial R}\\
&\qquad+\left(-\tfrac23tt'R-(\tfrac12tu'+\tfrac32t'u+2t't^3)RR\ldots\right)
 \frac{\partial\psi}{\partial\theta}=0,
\end{aligned}
\]
\noindent woraus sich dann ergibt:
\[
\psi=\theta+\tfrac13tt'RR+\left((\tfrac12u+\tfrac23t^3)t'+\tfrac16tu'\right)R^3\ldots.
\]
\noindent »\quad [20]:\quad \textsc{Gauss} hat in der Formel für \(x+\Omega\) im Faktor von \(\omega\)
\[
1-\tfrac12(1+tt)yy+(\tfrac5{24}-\tfrac{13}{24}tt-\tfrac{15}8t^4)y^4\ldots.
\]
\noindent »\quad [23]:\quad Im Original heißt der Koeffizient von \(y^9\) in der Formel für \(x\), S.\ 175,
\[
\frac{18621\delta^4+48826\delta^5+48160\delta^6+21288\delta^7+3548\delta^8}{2835},
\]
\noindent und dementsprechend lautet der Koeffizient von \(y^{10}\) in der Formel für \(xx\):
\[
\frac{316305\delta^4+831340\delta^5+822217\delta^6+363738\delta^7+60623\delta^8}{14175};
\]
\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 197}\par\medskip

{\small
\noindent In der darauffolgenden Formel für \(1-xx\) hat das Original als Koeffizienten von \(y^8\):
\[
\frac{7029\delta^4+16182\delta^5+21574\delta^6+5798\delta^7+892\delta^8}{315}.
\]
\noindent Bei [24]:\quad Der Faktor von \(\sin\varphi^5\cos\varphi\) in der zweiten Formel
für \(\psi\), S.\ 177 oben, heißt im Original:
\[
\tfrac{241}{480}e^6-\tfrac{3777}{30420}e^8.
\]
\noindent Als Ausdruck für \(\sin\varphi\cos\varphi\), S.\ 177, gibt \textsc{Gauss} an:
\[
\sin\omega\cos\omega\left(1+ee+e^4+e^6-\frac{12ee+25e^4+39e^6}{6}yy
+\frac{65e^4+258e^6}{15}y^4-\frac{146}{15}e^6y^6\right).
\]
\noindent Die Formel für \(\psi\), durch \(\omega\) ausgedrückt, S.\ 177 unten, lautet im Original:
\[
\begin{aligned}
\psi=\omega&+\sin2\omega\left(\frac18ee-\frac{13}{192}e^4+\frac{173}{1024}e^6
+\frac{29029}{368640}e^8\ldots\right)\\
&-\sin4\omega\left(\frac{47}{768}e^4-\frac{293}{3840}e^6+\frac{1220619}{884736}e^8\ldots\right)\\
&+\sin6\omega\left(\frac{979}{15360}e^6-\frac{4124089}{10321920}e^8\ldots\right)\\
&-\sin8\omega\left(\frac{12895751}{123863040}e^8\ldots\right).
\end{aligned}
\]
\noindent Bei \textsc{Gauss} heißt der Faktor von \(-\sin2\varphi\) in der letzten Formel,
die \(\omega\) als Funktion von \(\varphi\) liefert, S.\ 178,
\[
\tfrac12ee+\tfrac5{24}e^4+\tfrac3{32}e^6+\tfrac{281}{11520}e^8.
\]
\noindent »\quad [26]:\quad Im Original steht anstelle der ersten beiden Zeilen im Ausdruck
für \(\log\cos\varphi\):
\[
\begin{aligned}
\log\cos\varphi&=\log\cos\psi-6ff-63f^4-\frac{2192}3f^6-\frac{17559}2f^8\ldots\\
&\qquad+\left(6ff+42f^4+\frac{946}3f^6+2200f^8\ldots\right)\cos2\psi.
\end{aligned}
\]
\noindent »\quad [28]:\quad \textsc{Gauss} hat in der Formel, die \(\psi\) als Funktion
von \(\omega\) darstellt, S.\ 183,
\[
4{,}800\,0528\sin4\omega
\]
\[
\text{anstelle von }4{,}700\,0528\sin4\omega,
\]
\noindent und dementsprechend in der Rechnung bei [29], S.\ 188,
\(\log B=0{,}681\,2460\) anstelle von \(\log B=0{,}672\,1028\). Dadurch ist bei ihm
der Wert von \(y\), S.\ 188, um \(0{,}007\,\mathrm m\) kleiner als oben angegeben.

\noindent Der bei den Entwicklungen unter [28] benutzte Wert
\[
\log\frac{2\,.\,10^7}{\pi}ff=3{,}418\,9411.803.
\]
\noindent der auch der Tabelle, S.\ 184, die den Übergang von \(\psi\) zu \(\varphi\)
und \(\omega\) vermittelt, zugrunde liegt, ist wahrscheinlich durch einen Schreibfehler
bei \textsc{Gauss} entstanden. Auf einem einzelnen Blatt ist nämlich dem eben
angegebenen Wert von \(\log\frac{2\,.\,10^7}{\pi}ff\) beigefügt: \(n=302{,}78\).
Das trifft aber nicht zu, sondern zu diesem Wert der Abplattung gehört
\[
\log\frac{2\,.\,10^7}{\pi}ff=3{,}418\,9451.803.
\]
\par}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 198}\hfill{\small\textbf{BEMERKUNGEN.}}\hfill\null\par\medskip

{\small
\noindent Bei [31]:\quad In der zweiten Formel für \(\log\operatorname{tang}\tfrac12 p\), S.\ 191, steht im Original:
\[
\begin{array}{cccc@{\quad}ccc@{\quad}rcl}
\text{im}&\text{Koeffizienten}&\text{von}&-\cos q&
 \text{an}&\text{Stelle}&\text{von}&\tfrac{11}{48}a^3&:&\tfrac{11}{24}a^3\\
\text{»}&\text{»}&\text{»}&-\cos3q&
 \text{»}&\text{»}&\text{»}&\tfrac3{32}a^3&:&\tfrac3{16}a^3\\
\text{»}&\text{»}&\text{»}&-\cos5q&
 \text{»}&\text{»}&\text{»}&\tfrac1{96}a^3&:&\tfrac1{48}a^3.
\end{array}
\]
\noindent Infolgedessen heißt es bei \textsc{Gauss}:
\[
\begin{aligned}
\log\operatorname{tang}(45^\circ+\tfrac12\omega)
 &=\log\operatorname{tang}(45^\circ+\tfrac12\psi)
 -\left(4ff+4f^4+\frac{40}3f^6-22f^8\ldots\right)\sin\psi\\
 &\quad-\left(\frac83f^4+\frac{34}3f^6+59f^8\ldots\right)\sin3\psi
 -\left(\frac{98}{15}f^6+\frac{247}3f^8\ldots\right)\sin5\psi\\
 &\quad-\left(\frac{400}{21}f^8\ldots\right)\sin7\psi.
\end{aligned}
\]
\noindent Als numerische Werte der Koeffizienten dieser Reihe gibt \textsc{Gauss} an:
\[
\begin{array}{r@{\quad}l@{\quad}l@{\quad}l}
10494{,}784\,2962\,\mathrm m;&2{,}888\,891\,3195\,\mathrm m;&
0{,}002\,927\,170\,360\,\mathrm m;&0{,}000\,003\,499\,170\,05\,\mathrm m;\\
340^{\prime\prime}{,}031\,0112;&0^{\prime\prime}{,}093\,600\,078\,75;&
0^{\prime\prime}{,}000\,094\,840\,32;&0^{\prime\prime}{,}000\,000\,113\,373\,11;
\end{array}
\]
\noindent und als Schlussformeln:
\[
\begin{aligned}
\lambda={}&\operatorname{arc}\operatorname{tang}\frac{\sin iy}{i\cos x}\\
&-340^{\prime\prime}{,}031\,0112\cos x\frac{\sin iy}{i}
 -0^{\prime\prime}{,}093\,6001\cos3x\frac{\sin3iy}{i}\\
&-0^{\prime\prime}{,}000\,0948\cos5x\frac{\sin5iy}{i}
 -0^{\prime\prime}{,}000\,0001\cos7x\frac{\sin7iy}{i},
\end{aligned}
\]
\[
\begin{aligned}
\log\operatorname{tang}(45^\circ+\tfrac12\Omega)
={}&\log\surd\frac{\cos iy+\sin x}{\cos iy-\sin x}\\
&-0{,}000\,715\,9403\sin x\cos iy
 -0{,}000\,000\,1971\sin3x\cos3iy\\
&-0{,}000\,000\,0002\sin5x\cos5iy.
\end{aligned}
\]
\noindent Bei [32]:\quad Im Ausdruck für \(S\), S.\ 194, fehlt im Original der Faktor \(\tfrac12\).
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}

Zu den Formeln selbst möge noch Folgendes bemerkt werden.

Die Grundformeln der \textsc{Gauss}'schen Entwicklung, Art.\ [1], erhält man, indem man
die Ebene konform auf das Sphäroid überträgt. Die Aufgabe ist also die Umkehrung der in
Art.\ 12 der »Allgemeinen Auflösung der Aufgabe: Die Theile einer gegebnen Fläche auf einer
andern gegebnen Fläche so abzubilden, dass die Abbildung dem Abgebildeten in den kleinsten
Theilen ähnlich wird«, Bd.\ IV, S.\ 205 u.\ f., behandelten Übertragung. Es tritt aber hier
die Bedingung hinzu, dass die Strecken auf der Abszissenachse in der Ebene den entsprechenden
Bögen eines bestimmten Meridians, des Hauptmeridians, gleich sein sollen.
Sind \(x,y\) die rechtwinkligen Koordinaten eines Punktes in der Ebene, \(\Phi,\lambda\) die
geografischen Koordinaten des entsprechenden Punktes auf dem Sphäroid, so ist im Anschluss
an Art.\ 12:
\[
\omega=\mathrm dx^2+\mathrm dy^2,
\]
\noindent und die Differentialgleichung \(\omega=0\) gibt \(x\pm iy=\mathrm{const.}\)

Ferner ist
\[
\begin{aligned}
\Omega&=\frac{aa(1-ee)^2}{(1-ee\sin\Phi^2)^3}\,\mathrm d\Phi^2
 +\frac{aa\cos\Phi^2}{1-ee\sin\Phi^2}\,\mathrm d\lambda^2\\
&=\frac{aa\cos\Phi^2}{1-ee\sin\Phi^2}
\left\{\left(\frac{1-ee}{(1-ee\sin\Phi^2)\cos\Phi}\right)^2
 \mathrm d\Phi^2+\mathrm d\lambda^2\right\};
\end{aligned}
\]
\noindent die Differentialgleichung \(\Omega=0\) ergibt mithin
\[
\frac{1-ee}{(1-ee\sin\Phi^2)\cos\Phi}\,\mathrm d\Phi\pm i\,\mathrm d\lambda=0,
\]
\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 199}\par\medskip

{\small
\noindent oder wenn
\begin{equation*}
\frac{(1-ee\sin\Phi^2)\cos\Phi}{1-ee}=\Theta(\Phi)
\tag*{1)}
\end{equation*}
\noindent gesetzt wird,
\[
\frac{\mathrm d\Phi}{\Theta(\Phi)}\pm i\,\mathrm d\lambda=0,
\]
\noindent deren Integral
\[
\int\frac{\mathrm d\Phi}{\Theta(\Phi)}\pm i\lambda=\mathrm{const.},
\]
\noindent oder
\begin{equation*}
\mathrm F(\Phi)=\int\frac{\mathrm d\Phi}{\Theta(\Phi)}
=\log\operatorname{hyp}\operatorname{tang}(45^\circ+\tfrac12\Phi)
+\tfrac12 e\log\operatorname{hyp}\frac{1-e\sin\Phi}{1+e\sin\Phi}
\tag*{2)}
\end{equation*}
\noindent gesetzt:
\[
\mathrm F(\Phi)\pm i\lambda=\mathrm{const.}
\]
\noindent ist.

Zu der Breite \(\Phi\) soll der Meridianbogen \(\xi\) gehören, vom Äquator ab gerechnet,
sodass also auch
\begin{equation*}
\mathrm F(\Phi)=f(\xi)=\int\frac{\mathrm d\Phi}{\Theta(\Phi)}
\tag*{3)}
\end{equation*}
\noindent ist.

Bedeutet \(\mathfrak F\) eine willkürliche Funktion, so wird mithin die Ebene konform
auf das Ellipsoid übertragen durch die Gleichung
\[
f(\xi)+i\lambda=\mathfrak F(x+iy).
\]
Nun soll aber jede Strecke auf der Abszissenachse gleich dem entsprechenden Meridianbogen
sein. Für \(\lambda=0\) muss also \(\xi=x\) und \(y=0\) sein. Folglich wird
\[
f(x)=\mathfrak F(x).
\]
\noindent Mithin lautet die Übertragungsgleichung:
\begin{equation*}
f(\xi)+i\lambda=\mathrm F(\Phi)+i\lambda=f(x+iy).
\tag*{4)}
\end{equation*}
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}

Die Ableitung der Formeln für das Vergrößerungsverhältnis, Art.\ [6] bis [10],
kann wie folgt geschehen.

Da
\[
\begin{gathered}
\mathrm df(\xi)=\frac{\mathrm d\Phi}{\Theta(\Phi)}
=\frac{(1-ee)\,\mathrm d\Phi}{\cos\Phi(1-ee\sin\Phi^2)}\\
f'(\xi)=\frac{1-ee}{\cos\Phi(1-ee\sin\Phi^2)}
\,.\,\frac{(1-ee\sin\Phi^2)^{\frac32}}{a(1-ee)}
=\frac{\surd(1-ee\sin\Phi^2)}{a\cos\Phi},
\end{gathered}
\]
\noindent wobei \(\xi\) mit \(\Phi\) wächst, also nach Norden positiv angenommen ist, so wird
\[
\begin{aligned}
\frac1{nn}=\frac{\Omega}{\omega}
 &=\left(\frac1{f'(\xi)}\right)^2
 \frac{(\mathrm df(\xi))^2+\mathrm d\lambda^2}{\mathrm dx^2+\mathrm dy^2}
 =\left(\frac1{f'(\xi)}\right)^2
 \frac{\mathrm d(f(\xi)+i\lambda)}{\mathrm d(x+iy)}
 \,.\,\frac{\mathrm d(f(\xi)-i\lambda)}{\mathrm d(x-iy)}\\
 &=\left(\frac1{f'(\xi)}\right)^2
 \left\{\left(\frac{\partial\lambda}{\partial x}\right)^2+
 \left(\frac{\partial\lambda}{\partial y}\right)^2\right\}.
\end{aligned}
\]
Führt man die Meridiankonvergenz \(c\) ein, so ist zunächst
\(\operatorname{tang}c=-\dfrac{\mathrm dy}{\mathrm dx}\), wobei
\(\dfrac{\mathrm dy}{\mathrm dx}\) aus der Gleichung
\(\lambda=\mathrm{const.}\) erhalten wird. Mithin ist
\par}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 200}\hfill{\small\textbf{BEMERKUNGEN.}}\hfill\null\par\medskip

{\small
\[
\frac1{\cos c^2}=\frac{\left(\dfrac{\partial\lambda}{\partial x}\right)^2
 +\left(\dfrac{\partial\lambda}{\partial y}\right)^2}
 {\left(\dfrac{\partial\lambda}{\partial y}\right)^2},\qquad
\frac1{\sin c^2}=\frac{\left(\dfrac{\partial\lambda}{\partial x}\right)^2
 +\left(\dfrac{\partial\lambda}{\partial y}\right)^2}
 {\left(\dfrac{\partial\lambda}{\partial x}\right)^2},
\]
\noindent und daher
\begin{equation*}
\GaussOldenburgLeftBrace{\begin{aligned}
\frac{\partial\lambda}{\partial y}
 &=\phantom{-}\frac{\partial f(\xi)}{\partial x}=\frac1n f'(\xi)\cos c=u\\
\frac{\partial\lambda}{\partial x}
 &=-\frac{\partial f(\xi)}{\partial y}=\frac1n f'(\xi)\sin c=v.
\end{aligned}}
\tag*{1)}
\end{equation*}
Einfacher ergeben sich diese Formeln, wenn man bedenkt, dass in der Ebene
(vorausgesetzt, dass \(x\) nach Norden positiv ist und \(y\) mit \(\lambda\) wächst)
für das Bild eines Elements des Parallelkreises:
\begin{equation*}
\frac{n\,.\,a\cos\Phi}{\surd(1-ee\sin\Phi^2)}\,\mathrm d\lambda
=\frac n{f'(\xi)}\,\mathrm d\lambda=\mathrm dx\sin c+\mathrm dy\cos c
\tag*{2)}
\end{equation*}
\noindent ist.

Aus 1) erhält man:
\begin{equation*}
\frac1{nn}=\left(\frac u{f'(\xi)}\right)^2+\left(\frac v{f'(\xi)}\right)^2.
\tag*{3)}
\end{equation*}
Mithilfe dieser Formel hat \textsc{Gauss} in [6] das Vergrößerungsverhältnis berechnet.

Man hätte es noch etwas leichter durch die aus 3) folgende Formel
\begin{equation*}
\frac1{nn}=\left(\frac{\partial\xi}{\partial x}\right)^2+
\left(\frac{\partial\xi}{\partial y}\right)^2
\tag*{4)}
\end{equation*}
\noindent erhalten. Direkt findet man diese Formel, indem man für das Bild eines Elements
des Meridians ansetzt:
\[
\frac{n\,.\,a(1-ee)}{\surd(1-ee\sin\Phi^2)^3}\,\mathrm d\Phi
=n\,\mathrm d\xi=\mathrm dx\cos c-\mathrm dy\sin c,
\]
\noindent woraus folgt
\[
\frac{\partial\xi}{\partial x}=\frac1n\cos c,\qquad
\frac{\partial\xi}{\partial y}=-\frac1n\sin c.
\]
Nach 1) ist ferner
\[
\frac1{f'(\xi)}\left\{\frac{\partial f(\xi)}{\partial x}
+i\frac{\partial\lambda}{\partial x}\right\}
=\frac1n(\cos c+i\sin c)
\]
\noindent oder
\[
\frac{f'(x+iy)}{f'(\xi)}=\frac1n e^{ic},
\]
\noindent oder wenn
\[
\log n=N
\]
\noindent gesetzt wird,
\begin{equation*}
N-ic=\log f'(\xi)-\log f'(x+iy).
\tag*{5)}
\end{equation*}
Den hieraus folgenden Wert
\[
N=\log f'(\xi)-\text{Realteil von }\log f'(x+iy)
\]
\noindent erhält man auch sofort aus der zuerst angegebenen Formel auf der vorigen Seite.
Nach dieser wird
\[
n=\frac{f'(\xi)}{\surd\{f'(x+iy)f'(x-iy)\}}.
\]
Wird die Gleichung 5) zweimal nach \(x\) und \(y\) differenziert, so findet man wegen 4),
wenn man
\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 201}\par\medskip

{\small
\noindent außerdem berücksichtigt, dass
\[
\frac{\partial\partial f(\xi)}{\partial x^2}
+\frac{\partial\partial f(\xi)}{\partial y^2}=0
\]
\noindent ist:
\begin{equation*}
\frac{\partial\partial c}{\partial x^2}
+\frac{\partial\partial c}{\partial y^2}=0
\tag*{6)}
\end{equation*}
\noindent und
\begin{equation*}
\frac{\partial\partial N}{\partial x^2}
+\frac{\partial\partial N}{\partial y^2}
=\frac1{nn}\frac{f'''(\xi)f'(\xi)-2(f''(\xi))^2}{(f'(\xi))^2}
=-\frac1{nn}\frac{\theta''(\xi)}{\theta(\xi)},
\tag*{7)}
\end{equation*}
\noindent wo
\[
\theta(\xi)=\frac1{f'(\xi)}=\frac{a\cos\Phi}{\surd(1-ee\sin\Phi^2)}
\]
\noindent ist.

Da hiernach \(\theta'(\xi)=-\sin\Phi\) und
\(\theta''(\xi)=-\cos\Phi\dfrac{(1-ee\sin\Phi^2)^{\frac32}}{a(1-ee)}\) ist, da ferner
\[
r=\frac{a(1-ee)}{\surd(1-ee\sin\Phi^2)^3},\qquad
r'=\frac{a}{\surd(1-ee\sin\Phi^2)},
\]
\noindent so wird
\begin{equation*}
\frac{\partial\partial N}{\partial x^2}
+\frac{\partial\partial N}{\partial y^2}=\frac1{rr'nn}.
\tag*{8)}
\end{equation*}
\noindent Vgl.\ Band VIII, S.\ 385.
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}

Zu der in den Art.\ [15] und [16] gegebenen Azimutreduktion ist noch Folgendes zu
bemerken (vgl.\ den Brief an \textsc{Schumacher} vom 25.\ Juni 1831).
\textsc{Gauss} versteht unter dem Azimut in plano des Punktes \(x_2,y_2\) im Punkt
\(x_1,y_1\) den Winkel, den die beide Punkte verbindende gerade Linie mit der durch
\(x_1,y_1\) gezogenen Parallelen zur \(x\)-Achse bildet. Das Azimut auf dem Sphäroid ist
dagegen der Winkel, den die geodätische Linie in dem Punkt, der \(x_1,y_1\) entspricht,
mit derjenigen Kurve bildet, deren Darstellung in der Ebene eine Parallele zur
Abszissenachse ist. Ist \(x\) nach Süden positiv und bezeichnet im Punkt \((x_1y_1)\)
\(T\) das astronomische Azimut, \(t\) das Azimut auf dem Sphäroid, \(\theta\) das
Azimut in plano, \(c\) die Meridiankonvergenz und \(\psi\) den Winkel, den das Bild
der geodätischen Linie mit der Geraden durch \((x_1y_1)\) und \((x_2y_2)\) bildet, so ist
\[
T=t-c,\qquad \theta=t-\psi.
\]
Die unter [15] aufgeführten Formeln zur Reduktion des Azimuts auf dem Sphäroid auf
das Azimut in plano ergeben sich aus der in Art.\ [16], S.\ 166, abgeleiteten
Gleichung für \(\psi\), wenn darin die Glieder zweiter Ordnung vernachlässigt werden.
Dann ist
\[
\psi=\tfrac12 B_{\frac13}\,.\,(x_2-x_1)-\tfrac12 A_{\frac13}\,.\,(y_2-y_1).
\]
Die Koordinaten \(x_1,y_1\) entsprechen dem Anfangspunkt und die Koordinaten \(x_2,y_2\)
dem Endpunkt der geodätischen Linie. Um die Koeffizienten \(A_{\frac13}\) und
\(B_{\frac13}\) zu erhalten, ist \(\log n\) als Funktion der Koordinaten darzustellen.
Es sei \(x,y\) ein beliebiger Punkt, dem auf dem Ellipsoid ein Punkt mit der Breite
\(\varphi\) entspreche. Setzt man dann
\begin{equation*}
\tfrac12\frac{(1-ee\sin\varphi^2)^2}{aa(1-ee)}=\alpha
\tag*{1)}
\end{equation*}
\par}
\noindent\textsc{ix.}\hfill 26\hspace*{.12\linewidth}\par
\endgroup

\begingroup
\clearpage
\noindent202\hfill\textsc{Bemerkungen.}\hfill\mbox{}\par\medskip
\begingroup\footnotesize
\[
\begin{array}{r@{\qquad}l}
2)&\displaystyle \tfrac1{12}\frac{(1-ee\sin\varphi^2)^3}{a^4(1-ee)^3}
\{1-3ee+(ee+15e^4)\sin\varphi^2-14e^4\sin\varphi^4\}=\beta,
\end{array}
\]
so ist nach Art.~[7], S.~154:
\[
\log n=\alpha yy-\beta y^4+\cdots.
\]
Es sei $x$ nach Süden positiv, so dass
\[
\begin{array}{r@{\qquad}l}
3)&\displaystyle\frac{\partial\alpha}{\partial x}
=\frac{\partial\alpha}{\partial\varphi}.\frac{\mathrm d\varphi}{\mathrm dx}
=+\frac{ee\sin2\varphi(1-ee\sin\varphi^2)^{\frac52}}{a^3(1-ee)^2}=\gamma
\end{array}
\]
wird. Für einen Punkt $x+x'$, $y+y'$ ist mithin:
\[
\begin{aligned}
\log n&=(\alpha+\gamma x'+\cdots)(yy+2yy'+y'y')-(\beta+\cdots)(y^4+4y^3y'+\cdots)+\cdots\\
&=\alpha yy-\beta y^4+\cdots+(\gamma yy-\cdots)x'+(2\alpha y-4\beta y^3+\cdots)y'\cdots.
\end{aligned}
\]
Also ist nach [16], S.~165, mit der angegebenen Vernachlässigung:
\[
A=\gamma yy,\qquad B=2\alpha y-4\beta y^3.
\]
Folglich wird für den Punkt, dessen Koordinaten
\[
\begin{gathered}
x_1+\tfrac13(x_2-x_1)=\xi\\
y_1+\tfrac13(y_2-y_1)=\eta
\end{gathered}
\]
sind:
\[
A_{\frac13}=\gamma\eta\eta,\qquad B_{\frac13}=2\alpha\eta-4\beta\eta^3,
\]
wobei jetzt $\alpha$, $\beta$, $\gamma$ zur Abszisse $\xi$ gehören.

Damit ergibt sich aber für $\psi$:
\[
\psi=(\alpha\eta-2\beta\eta^3)(x_2-x_1)-\tfrac12\gamma\eta\eta(y_2-y_1)
\]
oder
\[
\begin{array}{r@{\qquad}l}
4)&-\psi=-\alpha\eta(x_2-x_1)+2\beta\eta^3(x_2-x_1)+\tfrac12\gamma\eta\eta(y_2-y_1).
\end{array}
\]
$\alpha$, $2\beta$, $\tfrac12\gamma$ sind dieselben Größen wie $\alpha$, $\beta$, $\gamma$ auf S.~159.
\begin{center}\rule{4cm}{.4pt}\end{center}
\bigskip
Anstelle der Formeln für die \textsc{Mercator}-Projektion bei der Übertragung der Kugelfläche in der Ebene, Art.~[29], S.~185, kann man sich auch der Formeln des Art.~[13] bedienen, wenn man in ihnen $\delta=0$ setzt. Gehört zu dem Punkt $x'$, $y'$ in der Ebene der Punkt $\Omega$, $\lambda$ auf der Kugel, so ist der Gleichung
\[
x'+iy'=\mathrm g(\mathrm F(\Omega)+i\lambda),\qquad
\mathrm F(\Omega)=\int\frac{\mathrm d\Omega}{\cos\Omega}
=\log\operatorname{hyp}\operatorname{tang}(45^\circ+\tfrac12\Omega),
\]
entsprechend, wenn jetzt $x'$ nach Norden positiv genommen wird, und wenn unter $\omega$ der Meridianbogen vom Äquator bis zur Breite $\Omega$ verstanden wird $\left(\omega=10000000.\frac{\Omega^\circ}{90^\circ}\right)$:
\[
\begin{aligned}
x'&=\omega+\frac r4\sin2\Omega.\lambda\lambda+\frac r{48}\sin2\Omega(6\cos\Omega^2-1)\lambda^4\cdots\\
y'&=r\cos\Omega.\lambda+\frac r6\cos\Omega\cos2\Omega.\lambda^3
+\frac r{120}\cos\Omega(1-20\cos\Omega^2+24\cos\Omega^4)\lambda^5\cdots;
\end{aligned}
\]
\[
r=\frac{20000000}{\pi}.
\]
\par\endgroup
\clearpage
\noindent\mbox{}\hfill\textsc{Konforme Abbildung des Sphäroids in der Ebene.}\hfill203\par\medskip
\begingroup\footnotesize
Für
\[
\begin{array}{rcl@{\qquad}rcl}
\Omega&=&53^\circ13'3''{,}6353&\lambda&=&1^\circ48'24''{,}7109=6504''{,}7109\\
2\Omega&=&106\quad26\quad7{,}2706&&&
\end{array}
\]
ist
\begin{center}
\begin{tikzpicture}[x=.007cm,y=-.007cm,every node/.style={anchor=base west,inner sep=0pt,font=\fontsize{7.5}{9}\selectfont},line width=.3pt]
\node at (0,0) {$\lambda$};
\node at (72,0) {$.$};
\node at (96,0) {$.$};
\node at (120,0) {$.$};
\node at (144,0) {$.$};
\node at (168,0) {$.$};
\node at (192,0) {$.$};
\node at (216,0) {$.$};
\node at (240,0) {$.$};
\node at (264,0) {$.$};
\node at (288,0) {$.$};
\node at (312,0) {$.$};
\node at (336,0) {$.$};
\node at (360,0) {$3{,}813\,2279\,992$};
\node at (0,70) {$1:206264{,}8$};
\node at (288,70) {$.$};
\node at (312,70) {$.$};
\node at (336,70) {$.$};
\node at (360,70) {$4{,}685\,5748\,668$};
\draw (360,82)--(650,82);
\node at (360,140) {$8{,}498\,8028\,660$};
\node at (780,0) {$r$};
\node at (837,0) {$.$};
\node at (861,0) {$.$};
\node at (885,0) {$.$};
\node at (909,0) {$.$};
\node at (933,0) {$.$};
\node at (957,0) {$.$};
\node at (981,0) {$.$};
\node at (1005,0) {$6{,}803\,8801$};
\node at (780,70) {$\lambda\lambda$};
\node at (861,70) {$.$};
\node at (885,70) {$.$};
\node at (909,70) {$.$};
\node at (933,70) {$.$};
\node at (957,70) {$.$};
\node at (981,70) {$.$};
\node at (1005,70) {$6{,}997\,6057$};
\node at (780,140) {$\frac14$};
\node at (837,140) {$.$};
\node at (861,140) {$.$};
\node at (885,140) {$.$};
\node at (909,140) {$.$};
\node at (933,140) {$.$};
\node at (957,140) {$.$};
\node at (981,140) {$.$};
\node at (1005,140) {$9{,}397\,9400$};
\node at (780,210) {$\sin2\Omega$};
\node at (933,210) {$.$};
\node at (957,210) {$.$};
\node at (981,210) {$.$};
\node at (1005,210) {$9{,}981\,8818$};
\draw (1005,224)--(1215,224);
\node at (1005,280) {$3{,}181\,3076$};
\node at (1340,0) {$r$};
\node at (1387,0) {$.$};
\node at (1411,0) {$.$};
\node at (1435,0) {$.$};
\node at (1459,0) {$.$};
\node at (1483,0) {$.$};
\node at (1507,0) {$.$};
\node at (1531,0) {$.$};
\node at (1555,0) {$6{,}80388$};
\node at (1340,70) {$\lambda^4$};
\node at (1387,70) {$.$};
\node at (1411,70) {$.$};
\node at (1435,70) {$.$};
\node at (1459,70) {$.$};
\node at (1483,70) {$.$};
\node at (1507,70) {$.$};
\node at (1531,70) {$.$};
\node at (1555,70) {$3{,}99521$};
\node at (1340,140) {$\frac1{48}$};
\node at (1411,140) {$.$};
\node at (1435,140) {$.$};
\node at (1459,140) {$.$};
\node at (1483,140) {$.$};
\node at (1507,140) {$.$};
\node at (1531,140) {$.$};
\node at (1555,140) {$8{,}31876$};
\node at (1340,210) {$\sin2\Omega$};
\node at (1483,210) {$.$};
\node at (1507,210) {$.$};
\node at (1531,210) {$.$};
\node at (1555,210) {$9{,}98188$};
\node at (1555,280) {$0{,}06115$};
\draw (1555,295)--(1720,295);
\node at (1555,350) {$9{,}16088$};
\node at (1840,0) {$6$};
\node at (1882,0) {$.$};
\node at (1906,0) {$.$};
\node at (1930,0) {$.$};
\node at (1954,0) {$.$};
\node at (1978,0) {$.$};
\node at (2002,0) {$.$};
\node at (2026,0) {$.$};
\node at (2050,0) {$0{,}77815$};
\node at (1840,70) {$\cos\Omega^2$};
\node at (1978,70) {$.$};
\node at (2002,70) {$.$};
\node at (2026,70) {$.$};
\node at (2050,70) {$9{,}55453$};
\draw (2050,84)--(2210,84);
\node at (2050,140) {$0{,}33268$};
\node at (2050,210) {$2{,}1512$};
\node at (2050,280) {$1{,}1512$};
\node at (1735.00,280) {$.$};
\node at (1757.69,280) {$.$};
\node at (1780.38,280) {$.$};
\node at (1803.08,280) {$.$};
\node at (1825.77,280) {$.$};
\node at (1848.46,280) {$.$};
\node at (1871.15,280) {$.$};
\node at (1893.85,280) {$.$};
\node at (1916.54,280) {$.$};
\node at (1939.23,280) {$.$};
\node at (1961.92,280) {$.$};
\node at (1984.62,280) {$.$};
\node at (2007.31,280) {$.$};
\node at (2030.00,280) {$.$};
\node at (1005,350) {$.$};
\node at (2070,445) {$.$};
\node at (1080,430) {$+1518{,}1250$};
\node at (1080,500) {$+\phantom{1518}0{,}1448$};
\draw (1080,518)--(1360,518);
\node at (260,570) {$\omega=5913075{,}164\ \mathrm m$};
\node at (820,570) {$x'-\omega=+1518{,}270\ \mathrm m$};
\node at (1510,570) {$x'=5914593{,}434\ \mathrm m.$};

\node at (90,660) {$r$};
\node at (136,660) {$.$};
\node at (160,660) {$.$};
\node at (184,660) {$.$};
\node at (208,660) {$.$};
\node at (232,660) {$.$};
\node at (256,660) {$.$};
\node at (280,660) {$6{,}803\,8801\,230$};
\node at (90,730) {$\lambda$};
\node at (136,730) {$.$};
\node at (160,730) {$.$};
\node at (184,730) {$.$};
\node at (208,730) {$.$};
\node at (232,730) {$.$};
\node at (256,730) {$.$};
\node at (280,730) {$8{,}498\,8028\,660$};
\node at (90,800) {$\cos\Omega$};
\node at (208,800) {$.$};
\node at (232,800) {$.$};
\node at (256,800) {$.$};
\node at (280,800) {$9{,}777\,2647\,719$};
\draw (280,818)--(580,818);
\node at (280,870) {$5{,}079\,9477\,609$};
\node at (340,940) {$120211{,}982$};
\node at (400,1010) {$-5{,}637$};
\node at (400,1080) {$-0{,}005$};
\draw (280,1098)--(580,1098);
\node at (130,1160) {$y'=+120206{,}340\ \mathrm m.$};
\node at (700,660) {$\frac16$};
\node at (752,660) {$.$};
\node at (776,660) {$.$};
\node at (800,660) {$.$};
\node at (824,660) {$.$};
\node at (848,660) {$.$};
\node at (872,660) {$.$};
\node at (896,660) {$.$};
\node at (920,660) {$9{,}22185$};
\node at (700,730) {$r$};
\node at (752,730) {$.$};
\node at (776,730) {$.$};
\node at (800,730) {$.$};
\node at (824,730) {$.$};
\node at (848,730) {$.$};
\node at (872,730) {$.$};
\node at (896,730) {$.$};
\node at (920,730) {$6{,}80388$};
\node at (700,800) {$\lambda^3$};
\node at (752,800) {$.$};
\node at (776,800) {$.$};
\node at (800,800) {$.$};
\node at (824,800) {$.$};
\node at (848,800) {$.$};
\node at (872,800) {$.$};
\node at (896,800) {$.$};
\node at (920,800) {$5{,}49641$};
\node at (700,870) {$\cos\Omega$};
\node at (824,870) {$.$};
\node at (848,870) {$.$};
\node at (872,870) {$.$};
\node at (896,870) {$.$};
\node at (920,870) {$9{,}77726$};
\node at (700,940) {$\cos2\Omega$};
\node at (848,940) {$.$};
\node at (872,940) {$.$};
\node at (896,940) {$.$};
\node at (920,940) {$9{,}45168_n$};
\draw (920,955)--(1080,955);
\node at (920,1010) {$0{,}75108_n$};
\node at (1220,660) {$20$};
\node at (1272,660) {$.$};
\node at (1296,660) {$.$};
\node at (1320,660) {$.$};
\node at (1344,660) {$.$};
\node at (1368,660) {$.$};
\node at (1392,660) {$.$};
\node at (1416,660) {$.$};
\node at (1440,660) {$1{,}30103$};
\node at (1220,730) {$\cos\Omega^2$};
\node at (1344,730) {$.$};
\node at (1368,730) {$.$};
\node at (1392,730) {$.$};
\node at (1416,730) {$.$};
\node at (1440,730) {$9{,}55453$};
\draw (1440,748)--(1600,748);
\node at (1440,800) {$0{,}85556$};
\node at (1400,870) {$+1$};
\node at (1400,940) {$-7{,}1707$};
\node at (1400,1010) {$+3{,}0851$};
\draw (1460,1025)--(1610,1025);
\node at (1400,1080) {$-3{,}0856$};
\node at (1740,660) {$24$};
\node at (1802,660) {$.$};
\node at (1826,660) {$.$};
\node at (1850,660) {$.$};
\node at (1874,660) {$.$};
\node at (1898,660) {$.$};
\node at (1922,660) {$.$};
\node at (1946,660) {$.$};
\node at (1970,660) {$1{,}38021$};
\node at (1740,730) {$\cos\Omega^4$};
\node at (1874,730) {$.$};
\node at (1898,730) {$.$};
\node at (1922,730) {$.$};
\node at (1946,730) {$.$};
\node at (1970,730) {$9{,}10906$};
\draw (1970,748)--(2130,748);
\node at (1970,800) {$0{,}48927$};
\node at (1740,870) {$1:120$};
\node at (1874,870) {$.$};
\node at (1898,870) {$.$};
\node at (1922,870) {$.$};
\node at (1946,870) {$.$};
\node at (1970,870) {$7{,}92082$};
\node at (1740,940) {$r$};
\node at (1778,940) {$.$};
\node at (1802,940) {$.$};
\node at (1826,940) {$.$};
\node at (1850,940) {$.$};
\node at (1874,940) {$.$};
\node at (1898,940) {$.$};
\node at (1922,940) {$.$};
\node at (1946,940) {$.$};
\node at (1970,940) {$6{,}80388$};
\node at (1740,1010) {$\lambda^5$};
\node at (1802,1010) {$.$};
\node at (1826,1010) {$.$};
\node at (1850,1010) {$.$};
\node at (1874,1010) {$.$};
\node at (1898,1010) {$.$};
\node at (1922,1010) {$.$};
\node at (1946,1010) {$.$};
\node at (1970,1010) {$2{,}49401$};
\node at (1970,1080) {$0{,}48934_n$};
\draw (1970,1098)--(2130,1098);
\node at (1970,1160) {$7{,}70805_n$};
\node at (1620.00,1080) {$.$};
\node at (1643.21,1080) {$.$};
\node at (1666.43,1080) {$.$};
\node at (1689.64,1080) {$.$};
\node at (1712.86,1080) {$.$};
\node at (1736.07,1080) {$.$};
\node at (1759.29,1080) {$.$};
\node at (1782.50,1080) {$.$};
\node at (1805.71,1080) {$.$};
\node at (1828.93,1080) {$.$};
\node at (1852.14,1080) {$.$};
\node at (1875.36,1080) {$.$};
\node at (1898.57,1080) {$.$};
\node at (1921.79,1080) {$.$};
\node at (1945.00,1080) {$.$};
\end{tikzpicture}
\end{center}
\begin{center}\rule{4cm}{.4pt}\end{center}
Zu Art.~[30] sei bemerkt: Die \textsc{Gauss}sche Logarithmentafel (v.~\textsc{Zachs} Monatliche Correspondenz. XXVI.~Band. Gotha 1812, S.~498---528) gibt
\[
\mathrm A=\log n,\qquad\mathrm B=\log\left(1+\frac1n\right),\qquad
\mathrm C=\log(1+n),
\]
wo $n$ eine positive Zahl bedeutet. $\mathrm A+\mathrm B=\mathrm C$.

Setzt man $\mathrm C=2\log\sec\psi=\frac{k\pi y}{10^7}$, so wird $\mathrm A=2\log\operatorname{tang}\psi$, $\mathrm B=-2\log\sin\psi$. Setzt man $\mathrm B=2\log\sec\psi=\frac{k\pi y}{10^7}$, so wird $\mathrm A=-2\log\operatorname{tang}\psi$, $\mathrm C=-2\log\sin\psi$. Damit findet man die angegebenen Werte für $\log\frac{\sin iy}{i}=\log\frac{\sin\psi^2}{2\cos\psi}$.
\begin{center}\rule{4cm}{.4pt}\end{center}
\bigskip
Die beiden Formeln unter [32] erhält man wie folgt.

Setzt man $\Phi=90^\circ-p$, so ist nach 2) und 3), S.~199, wenn der Anfangspunkt der Koordinaten einem bestimmten Punkt des Hauptmeridians entspricht:
\[
\begin{array}{r@{\qquad}l}
1)&\displaystyle\mathrm f(\xi)=\log\operatorname{hyp}
\left(\operatorname{cotang}\frac p2.\left(\frac{1-e\cos p}{1+e\cos p}\right)^{\frac12e}\right)-K,
\end{array}
\]
\par\endgroup
\vfill\noindent\hfill26\textsuperscript{$\ast$}\hspace*{2cm}
\clearpage
\noindent204\hfill\textsc{Bemerkungen. Konforme Abbildung des Sphäroids in der Ebene.}\par\medskip
\begingroup\footnotesize
wo $K$ der Wert des Logarithmus für den Anfangspunkt ist, sodass
\[
\mathrm f(\xi)+i\lambda=\log\operatorname{hyp}\left\{\operatorname{cotang}\frac p2.\left(\frac{1-e\cos p}{1+e\cos p}\right)^{\frac12e}.(\cos\lambda+i\sin\lambda)\right\}-K.
\]
Dabei ist $\xi$ auch die Länge des Meridianbogens vom Anfangspunkt bis zur Breite $90^\circ-p$, der ebenso wie die Abszissen nach Süden positiv gezählt werden soll. Mithin ist
\[
\begin{array}{r@{\qquad}l}
2)&\displaystyle\xi=\int\frac{a(1-ee)\,\mathrm dp}{\sqrt{(1-ee\cos p^2)^3}}.
\end{array}
\]
Setzt man nun
\[
\begin{array}{r@{\quad}l}
3)&\displaystyle\operatorname{cotang}\frac P2.\left(\frac{1-e\cos P}{1+e\cos P}\right)^{\frac12e}
=\operatorname{cotang}\frac p2.\left(\frac{1-e\cos p}{1+e\cos p}\right)^{\frac12e}.(\cos\lambda+i\sin\lambda),
\end{array}
\]
wobei für $\lambda=0$: $P=p$, sowie $y=0$ und $x=\xi$ ist, so wird wegen $\mathrm f(\xi)+i\lambda=\mathrm f(x+iy)$:
\[
\begin{array}{r@{\qquad}l}
4)&\displaystyle\mathrm f(x+iy)=\log\operatorname{hyp}\left(\operatorname{cotang}\frac P2.\left(\frac{1-e\cos P}{1+e\cos P}\right)^{\frac12e}\right)-K;
\end{array}
\]
folglich muss der Gleichung 2) entsprechend:
\[
\begin{array}{r@{\qquad}l}
5)&\displaystyle x+iy=\int\frac{a(1-ee)\,\mathrm dP}{\sqrt{(1-ee\cos P)^3}}
\end{array}
\]
sein.
\begin{center}\rule{4cm}{.4pt}\end{center}
\bigskip
Die Entwicklungen zu den Artikeln [1]--[15], [21] und [22] sind wahrscheinlich in der Zeit zwischen 1816 und 1820 entstanden, während die übrigen Artikel aus den Jahren 1825--1827 zu stammen scheinen.
\begin{flushright}\textsc{Krüger.}\end{flushright}
\begin{center}\rule{7cm}{.5pt}\end{center}
\par\endgroup
\clearpage
\vspace*{1.3cm}
\begin{center}
{\Large\bfseries BRIEFWECHSEL.}\par
\vspace{1.7cm}
{\large\bfseries [Über die Formeln für die hannoversche Landesvermessung.]}\par
\bigskip
\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 18.~April 1830.
\end{center}
\medskip
.\ .\ .\ .\ .\ .\ Es scheint mir bei Ihren Messungen, insofern Sie sich auf eine der beiden in meinem früheren Brief erörterten Methoden beschränken wollen, am angemessensten, wenn Sie Ihre Resultate für die Lage der einzelnen Punkte in Koordinatenform berechnen, aus denen Sie nachher für alle Punkte, für die Sie es nötig finden, die Längen und Breiten berechnen können. Bei diesem Vorgehen bedarf es nur weniger und kompakter Hilfstafeln. In der Tat können alle dann nötigen Hilfstafeln auf einer Oktavseite Platz finden. Auch ist das Charakteristische dann sehr leicht zu lernen. Es wird unter zwei Kapitel kommen.

I. Modifikationen, welche die Berechnung der Koordinaten deshalb erhalten muss, weil die Oberfläche der Erde keine Ebene ist. Dies erfordert eine kleine Abhandlung und die Ausführung eine kleine Hilfstafel.

II. Methode, um aus den gegebenen Koordinaten eines Punkts 1) dessen Länge, 2) dessen Breite, 3) die Richtung seines Meridians im Koordinatensystem zu berechnen.

Dies wird eine zweite Abhandlung und mehrere kleine Hilfstafeln erfordern. Heute will ich mit diesem Kapitel den Anfang machen.

Den Abstand eines Punktes vom Äquator, nicht in Toisen oder einem anderen ähnlichen Maß, sondern in $\frac1{90}$, $\frac1{90.60}$, $\frac1{90.60.60}$ des ganzen Erdquadranten gemessen, bezeichne ich mit $\psi$, die Breite desselben Punkts mit $\varphi$. Eine Aufgabe ist nun, $\varphi$ aus $\psi$ zu finden.
\clearpage
\noindent206\hfill\textsc{Briefwechsel.}\hfill\mbox{}\par\medskip
Ich verrichte dies durch eine Tafel, die mit dem Argument $\psi$ sogleich $\varphi-\psi$ gibt. Ich habe diese Tafel mit \textsc{Schmidts} neuester Abplattung $\frac1{297{,}732}$ von $51^\circ$ bis $56^\circ$ berechnet und teile sie Ihnen hier mit.
\begin{center}
\GaussNewcommand{\arraystretch}{1.07}
\begin{tabular}[t]{|r@{\;}r|r@{\;}r|}
\hline
\multicolumn{2}{|c|}{$\psi$}&\multicolumn{2}{c|}{$\varphi-\psi$}\\\hline\hline
$51^\circ$&$0'$&$8'$&$28''{,}78$\\\hline
&$10$&&$28{,}14$\\
&$20$&&$27{,}47$\\
&$30$&&$26{,}79$\\
&$40$&&$26{,}10$\\
&$50$&&$25{,}38$\\
$52$&$0$&$8$&$24{,}65$\\\hline
&$10$&&$23{,}90$\\
&$20$&&$23{,}13$\\
&$30$&&$22{,}35$\\
&$40$&&$21{,}55$\\
&$50$&&$20{,}73$\\
$53$&$0$&$8$&$19{,}90$\\\hline
&$10$&&$19{,}05$\\
&$20$&&$18{,}18$\\
&$30$&&$17{,}30$\\
&$40$&&$16{,}40$\\
&$50$&&$15{,}48$\\
$54$&$0$&$8$&$14{,}54$
\end{tabular}
\hspace{2cm}
\begin{tabular}[t]{|r@{\;}r|r@{\;}r|}
\hline
\multicolumn{2}{|c|}{$\psi$}&\multicolumn{2}{c|}{$\varphi-\psi$}\\\hline\hline
$54^\circ$&$0'$&$8'$&$14''{,}54$\\\hline
&$10$&&$13{,}59$\\
&$20$&&$12{,}63$\\
&$30$&&$11{,}64$\\
&$40$&&$10{,}64$\\
&$50$&&$9{,}62$\\
$55$&$0$&$8$&$8{,}59$\\\hline
&$10$&&$7{,}54$\\
&$20$&&$6{,}47$\\
&$30$&&$5{,}39$\\
&$40$&&$4{,}29$\\
&$50$&&$3{,}17$\\
$56$&$0$&$8$&$2{,}04$
\end{tabular}
\end{center}
Wollen Sie diese Tafel weiter ausdehnen oder auf mehr Dezimalstellen berechnen, so dient dazu folgende Formel:
\[
\begin{aligned}
\varphi=\psi&+520''{,}4633364\sin2\psi\\
&+0{,}7660757\sin4\psi\\
&+0{,}0015444\sin6\psi\\
&+0{,}0000035\sin8\psi.
\end{aligned}
\]
Wie man das $\psi$ für irgendeinen Punkt im Hauptmeridian aus dessen $x$ und dem Wert von $\psi$, welcher dem Anfangspunkt entspricht, $\psi^\circ$, findet, bedarf keiner Anleitung, da dies auf einem einfachen Dreisatz beruht.
\clearpage
\noindent{\small\textsc{Über die Formeln für die hannoversche Landesvermessung.}}\hfill207\par\medskip
Natürlich ist diese vorgängige Rechnung nach der Wahl der Längeneinheit mehr oder weniger zügig. Ich habe daher (und aus anderen Gründen) zu meiner Längeneinheit den 10\,000\,000.~Teil des Erdquadranten gewählt, den ich der Kürze halber Meter nenne, der aber von dem Mètre légal verschieden ist. Mein Meter beträgt nach \textsc{Schmidts} Dimensionen $443^{\mathrm{lin}}{,}29849$. Ich brauche daher nur
\[
\psi=\psi^\circ-0''{,}0324.x\ [=\psi^\circ-0'{,}00054.x]
\]
zu setzen. Wenn Sie Toisen wählen, so müssen Sie
\[
\psi=\psi^\circ-1^\circ.\frac{x}{57008{,}551}
\]
schreiben.

Das $\psi^\circ$ können Sie, wenn $\varphi^\circ$ gegeben ist, auch mithilfe obiger Hilfstafel leicht indirekt finden. Für Göttingen setze ich
\[
\psi^\circ=51^\circ23'20''{,}6082,
\]
welchem $\varphi^\circ=51^\circ31'47''{,}85$ entspricht.

Ist also z.~B. $x=-115163{,}725$ Toisen, so wird
\[
\begin{array}{r@{\quad}r@{\;}r@{\;}r}
\psi=&51^\circ&23'&20''{,}6082\\
+&2&1&12{,}4074\\\cline{2-4}
=&53&24&33{,}02
\end{array}
\]
Aus der Tafel findet man hiermit:
\[
\varphi=53^\circ32'50''{,}80.
\]
Dies ist die Breite Ihres Meridiankreises, wenn sie aus der Breite des meinigen mit \textsc{Schmidts} Erddimensionen abgeleitet wird.

Dies weicht von meiner astronomischen Bestimmung um $5''{,}53$ ab. Diese $5''{,}53$ sind die Summe der Unregelmäßigkeiten der Erdfigur in Göttingen und Altona (genauer gesagt die algebraische Differenz). Der Breite $53^\circ32'45''{,}27$ würde $\psi=53^\circ24'27''{,}48$ entsprechen, und wenn man daher jenen Unterschied gleich verteilen wollte, so könnte man auch setzen:
\[
\begin{array}{r@{\quad}r@{\;}r@{\;}r}
\text{für Göttingen: }\psi=&51^\circ&23'&17''{,}84\\
\text{für Altona: }\psi=&53&24&30{,}25.
\end{array}
\]
\clearpage
\noindent208\hfill\textsc{Briefwechsel.}\hfill\mbox{}\par\medskip
Was nun die Hauptaufgabe betrifft, so bezeichne ich die gegebenen Koordinaten [mit] $x$, $y$. Die (nach obiger Vorschrift berechnete) Breite desjenigen Punkts, dessen Koordinaten $x$ und $0$ sind, bezeichne ich mit $\varphi$, die gesuchte Länge mit $\lambda$ (vom Hauptmeridian gerechnet), die gesuchte Breite mit $\Phi$, den Winkel, welchen der Meridian des Orts mit der Linie gleicher $y$ macht (die Konvergenz der Meridiane), mit $c$.

Es\raisebox{.65ex}{.} lassen sich dann diese drei Grössen durch Reihen von folgender Form ausdrücken:
\[
\begin{aligned}
\llap{\text{\raisebox{.45ex}{.}\hspace{1em}}}\lambda&=\alpha y-\beta y^3+\gamma y^5-\text{etc.}\\
\Phi&=\varphi-\alpha'yy+\beta'y^4-\gamma'y^6+\text{etc.}\\
c&=\alpha''y-\beta''y^3+\gamma''y^5-\text{etc.},
\end{aligned}
\]
wo die Koeffizienten $\alpha$, $\alpha'$, $\alpha''$, $\beta$, etc. von $\varphi$ abhängig sind. Man hat jedoch in den Fällen, auf die ich den Gebrauch der Koordinatenmethode beschränke, nie nötig, über $y^4$ hinauszugehen. Unter dieser Voraussetzung finde ich es vorteilhafter, die Form der Reihen etwas abzuändern. Ich setze nämlich $\alpha y=l$ und mache dann:
\[
\begin{aligned}
\lambda&=\frac lA\\
\Phi&=\varphi-\frac{\alpha'yy}{B}\\
c&=\frac{\alpha''y}{C},
\end{aligned}
\]
wo $A$, $B$, $C$ nur sehr wenig größer sein werden als $1$. Die Briggs'schen Logarithmen werden nun schlechthin zu setzen sein:
\[
\begin{aligned}
\log A&=Dll\\
\log B&=Ell\\
\log C&=Fll,
\end{aligned}
\]
wo $D$, $E$, $F$ Funktionen von $\varphi$ sind, z.~B. $D=\frac{\beta k}{\alpha^3}$, wenn $k$ der Modul der Briggs'schen Logarithmen ist. Wenn man $\log A$ gleich in Einheiten der siebenten Dezimalstelle ausgedrückt verlangt, ist $D=\frac{10^7.\beta k}{\alpha^3}$ (so ist es in meiner unten kopierten Tafel zu verstehen).

Man bedarf also nur noch einer zweiten Hilfstafel, die man so einrichten könnte, dass sie mit dem Argument $\varphi$ die Logarithmen von $\alpha$, $\alpha'$, $\alpha''$, $D$, $E$ und $F$ angäbe. Es ist aber vorteilhafter, auch hier eine kleine Ab-\par
\clearpage
\noindent{\small\textsc{Über die Formeln für die hannoversche Landesvermessung.}}\hfill209\par\medskip
\noindent änderung vorzunehmen. Setzt man nämlich die Exzentrizität $=e$ und den Halbmesser des Erdäquators $=a$, so ist
\[
\begin{aligned}
\alpha&=\frac{\sqrt{(1-ee\sin\varphi^2)}}{a\cos\varphi}.206265\\
\alpha'&=\frac{(1-ee\sin\varphi^2)^2.\operatorname{tang}\varphi}{2aa(1-ee)}.206265\\
\alpha''&=\frac{\sqrt{(1-ee\sin\varphi^2)}}a.\operatorname{tang}\varphi.206265.
\end{aligned}
\]
Ich schreibe daher:
\[
\begin{aligned}
\frac{206265.\sqrt{(1-ee\sin\varphi^2)}}a&=G\\
\frac{206265.(1-ee\sin\varphi^2)^2}{2aa(1-ee)}&=H,
\end{aligned}
\]
und nehme in meine Tafel statt der Logarithmen von $\alpha$, $\alpha'$, $\alpha''$ diejenigen von $G$ und $H$ auf. Auf diese Weise erspare ich teils eine Spalte, teils erhalte ich den Vorteil, dass die Werte dieser Logarithmen sich sehr langsam ändern und ich daher in der Tafel das Argument $\varphi$ nur von $10$ zu $10$ Minuten wachsen zu lassen brauche, während eine Tafel für $\log\alpha$, etc. selbst einen unerträglich großen Umfang haben müsste, wenn sie bequem sein sollte. Die ganze Rechnung beruht daher auf den Formeln[*)]
\[
\begin{array}{r@{\qquad}l}
1)&\displaystyle l=\frac{Gy}{\cos\varphi},\\[3pt]
2)&\log A=Dll\\[3pt]
3)&\log B=Ell\\[3pt]
4)&\log C=Fll;\\[3pt]
5)&\displaystyle\lambda=\frac lA\\[3pt]
6)&\displaystyle\Phi=\varphi\mathbin{\overset{\raisebox{.15ex}{\scriptsize.}}{-}}\frac{Hyy\operatorname{tang}\varphi}{B}\\[3pt]
7)&\displaystyle c=\frac{Gy\operatorname{tang}\varphi}{C}.
\end{array}
\]
Diese Tafel habe ich von $\varphi=51^\circ$ bis $\varphi=55^\circ$ berechnet und teile sie Ihnen mit. Dabei ist jedoch zu bemerken, dass, wenn Sie eine andere Längeneinheit wählen, z.~B. Toisen, Ihr $\log G$ um den Logarithmus des Verhältnisses $\left(\text{um }\log\frac{864}{443{,}29849}\right)$ größer sein muss als der meinige und Ihr $\log H$ um das Doppelte größer. Wollen Sie etwa künftig die Tafel auch weiter
\par\medskip\noindent\rule{4cm}{.4pt}\par
{\footnotesize [*) Vgl. Art.~3, S.~148.]\par}
\vfill\noindent{\footnotesize IX.}\hfill27\hfill\mbox{}\par
\clearpage
\noindent210\hfill\textsc{Briefwechsel.}\hfill\mbox{}\par\medskip
\noindent ausdehnen, so werde ich Ihnen gern die Formeln für $D$, $E$ und $F$ mitteilen (für $G$ und $H$ sind sie schon oben angegeben).

Zur Erläuterung setze ich die Berechnung eines Beispiels her, und zwar doppelt, einmal in \textsc{Delambre}'scher Breite, das andere Mal in der Gestalt, wie ich selbst die Rechnung zu schreiben pflege, wobei alles Überflüssige weggelassen wird.\ .\ .\ .\ .\ .\ .\ .\ .\ .
\begin{center}
Zweite Hilfstafel.\par\medskip
\begingroup\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.08}
\begin{tabular}{|r@{\;}r|r|r|r|r|r|}
\hline
\multicolumn{2}{|c|}{$\varphi$}&$\log G$&$\log H$&$\log D$&$\log E$&$\log F$\\\hline\hline
&&$-10$&$-10$&$-10$&$-10$&$-10$\\
$51^\circ$&$0'$&$8{,}508\,9341$&$1{,}403\,5727$&$5{,}43626$&$5{,}50708$&$5{,}53135$\\
&$10$&$299$&$561$&$703$&$643$&$36$\\
&$20$&$258$&$395$&$779$&$578$&$36$\\
&$30$&$216$&$229$&$855$&$513$&$37$\\
&$40$&$175$&$1{,}403\,5063$&$5{,}43931$&$448$&$38$\\
&$50$&$133$&$1{,}403\,4898$&$5{,}44006$&$383$&$38$\\\hline
$52$&$0$&$8{,}508\,9092$&$1{,}403\,4733$&$5{,}44082$&$5{,}50317$&$5{,}53139$\\
&$10$&$051$&$568$&$157$&$252$&$40$\\
&$20$&$8{,}508\,9010$&$403$&$231$&$187$&$40$\\
&$30$&$8{,}508\,8969$&$239$&$306$&$122$&$41$\\
&$40$&$928$&$1{,}403\,4074$&$380$&$5{,}50057$&$41$\\
&$50$&$887$&$1{,}403\,3910$&$454$&$5{,}49992$&$42$\\\hline
$53$&$0$&$8{,}508\,8846$&$1{,}403\,3747$&$5{,}44528$&$5{,}49927$&$5{,}53143$\\
&$10$&$805$&$583$&$602$&$862$&$43$\\
&$20$&$764$&$420$&$675$&$797$&$44$\\
&$30$&$723$&$257$&$748$&$732$&$44$\\
&$40$&$683$&$1{,}403\,3095$&$821$&$667$&$45$\\
&$50$&$642$&$1{,}403\,2932$&$894$&$602$&$46$\\\hline
$54$&$0$&$8{,}508\,8602$&$1{,}403\,2770$&$5{,}44966$&$5{,}49537$&$5{,}53146$\\
&$10$&$561$&$609$&$5{,}45038$&$472$&$47$\\
&$20$&$521$&$447$&$110$&$407$&$47$\\
&$30$&$481$&$286$&$182$&$342$&$48$\\
&$40$&$440$&$1{,}403\,2125$&$253$&$278$&$48$\\
&$50$&$400$&$1{,}403\,1965$&$324$&$213$&$49$\\\hline
$55$&$0$&$8{,}508\,8360$&$1{,}403\,1805$&$5{,}45395$&$5{,}49148$&$5{,}53149$\\
\end{tabular}\par\endgroup
\end{center}
\underline{Anmerkung}. Bei früher von mir mitgeteilten Koordinaten ist die Einheit $\frac1{10000000}$ des Erdquadranten nach \textsc{Walbecks} Dimensionen. Um jene also in solche zu verwandeln, bei denen die Einheit $\frac1{10000000}$ des Erdquadranten nach \textsc{Schmidts} neuesten zugrunde liegt, müssen jene erst mit $\frac{57009738}{57008551}$ oder mit $1+\frac1{47282}$ multipliziert werden.
\clearpage
\noindent{\small\textsc{Über die Formeln für die hannoversche Landesvermessung.}}\hfill211\par\medskip
\begin{center}
Breite Musterrechnung für\\Neuwerk.\par\medskip
\begin{tikzpicture}[x=.006cm,y=-.006cm,every node/.style={anchor=base west,inner sep=0pt,font=\fontsize{8.8}{10}\selectfont},line width=.35pt]
\node at (280,60) {$x=-266575{,}038$};
\node at (940,60) {$y=+95076{,}254$};
\node at (50,330) {$\frac{54}{100000}x=-$};
\node at (460,375) {$\left\{\begin{array}{r}133{,}287\,519\\[5pt]10{,}663\,002\end{array}\right.$};
\draw (480,455) -- (825,455);
\node at (320,520) {$=-143'{,}950\,521$};
\node at (-20,610) {$-0{,}00054x=$};
\node at (490,610) {$2^\circ23'57''{,}03$};
\node at (255,695) {$\psi^\circ=$};
\node at (465,695) {$51\ \ 23\ \ 20{,}61$};
\draw (480,735) -- (825,735);
\node at (265,790) {$\psi=$};
\node at (465,790) {$53\ \ 47\ \ 17{,}64$};
\node at (165,880) {$\varphi-\psi=$};
\node at (600,880) {$8\ \ 15{,}73$};
\draw (480,915) -- (748,915);
\draw (758,915) -- (825,915);
\node at (265,970) {$\varphi=$};
\node at (465,970) {$53\ \ 55\ \ 33{,}37$};
\node at (5,1080) {$-\frac{Hyy\operatorname{tang}\varphi}{B}=$};
\node (PhiCorrection) at (465,1080) {$-\qquad31{,}40$};
\draw (480,1105) -- (825,1105);
\node at (270,1170) {$\Phi=$};
\node at (465,1170) {$53^\circ55'\ \ 1''{,}97$};
\node at (940,330) {$y$};
\node at (996,330) {$.$};
\node at (1030,330) {$.$};
\node at (1064,330) {$.$};
\node at (1098,330) {$.$};
\node at (1132,330) {$.$};
\node at (1166,330) {$.$};
\node at (1200,330) {$.$};
\node at (1240,330) {$4{,}978\,0721$};
\node at (940,420) {$G$};
\node at (1030,420) {$.$};
\node at (1064,420) {$.$};
\node at (1098,420) {$.$};
\node at (1132,420) {$.$};
\node at (1166,420) {$.$};
\node at (1200,420) {$.$};
\node at (1240,420) {$8{,}508\,8620-10$};
\node at (940,605) {$Gy$};
\node at (1064,605) {$.$};
\node at (1098,605) {$.$};
\node at (1132,605) {$.$};
\node at (1166,605) {$.$};
\node at (1200,605) {$.$};
\node at (1240,605) {$3{,}486\,9341$};
\node at (940,695) {$\cos\varphi$};
\node at (1098,695) {$.$};
\node at (1132,695) {$.$};
\node at (1166,695) {$.$};
\node at (1200,695) {$.$};
\node at (1240,695) {$9{,}769\,9904-10$};
\node at (940,880) {$A$};
\node at (996,880) {$.$};
\node at (1030,880) {$.$};
\node at (1064,880) {$.$};
\node at (1098,880) {$.$};
\node at (1132,880) {$.$};
\node at (1166,880) {$.$};
\node at (1200,880) {$.$};
\node (Aval) at (1240,880) {$0{,}000\,0764$};
\node at (940,1030) {$\lambda$};
\node at (996,1030) {$.$};
\node at (1030,1030) {$.$};
\node at (1064,1030) {$.$};
\node at (1098,1030) {$.$};
\node at (1132,1030) {$.$};
\node at (1166,1030) {$.$};
\node at (1200,1030) {$.$};
\node at (1240,1030) {$3{,}716\,8673$};
\node at (940,1325) {$yy$};
\node at (1030,1325) {$.$};
\node at (1064,1325) {$.$};
\node at (1098,1325) {$.$};
\node at (1132,1325) {$.$};
\node at (1166,1325) {$.$};
\node at (1200,1325) {$.$};
\node at (1240,1325) {$9{,}956\,1442$};
\node at (940,1415) {$\operatorname{tang}\varphi$};
\node at (1132,1415) {$.$};
\node at (1166,1415) {$.$};
\node at (1200,1415) {$.$};
\node at (1240,1415) {$0{,}137\,5588$};
\node at (940,1505) {$H$};
\node at (1030,1505) {$.$};
\node at (1064,1505) {$.$};
\node at (1098,1505) {$.$};
\node at (1132,1505) {$.$};
\node at (1166,1505) {$.$};
\node at (1200,1505) {$.$};
\node at (1240,1505) {$1{,}403\,2842-10$};
\node at (940,1690) {$B$};
\node at (996,1690) {$.$};
\node at (1030,1690) {$.$};
\node at (1064,1690) {$.$};
\node at (1098,1690) {$.$};
\node at (1132,1690) {$.$};
\node at (1166,1690) {$.$};
\node at (1200,1690) {$.$};
\node (Bval) at (1240,1690) {$0{,}000\,0850$};
\node at (940,1965) {$Gy$};
\node at (1064,1965) {$.$};
\node at (1098,1965) {$.$};
\node at (1132,1965) {$.$};
\node at (1166,1965) {$.$};
\node at (1200,1965) {$.$};
\node at (1240,1965) {$3{,}486\,9341$};
\node at (940,2055) {$\operatorname{tang}\varphi$};
\node at (1132,2055) {$.$};
\node at (1166,2055) {$.$};
\node at (1200,2055) {$.$};
\node at (1240,2055) {$0{,}137\,5588$};
\node at (940,2240) {$C$};
\node at (996,2240) {$.$};
\node at (1030,2240) {$.$};
\node at (1064,2240) {$.$};
\node at (1098,2240) {$.$};
\node at (1132,2240) {$.$};
\node at (1166,2240) {$.$};
\node at (1200,2240) {$.$};
\node (Cval) at (1240,2240) {$0{,}000\,0923$};
\node at (940,2345) {$c$};
\node at (996,2345) {$.$};
\node at (1030,2345) {$.$};
\node at (1064,2345) {$.$};
\node at (1098,2345) {$.$};
\node at (1132,2345) {$.$};
\node at (1166,2345) {$.$};
\node at (1200,2345) {$.$};
\node at (1240,2345) {$3{,}624\,4006$};
\node at (1240,790) {$3{,}716\,9437$};
\node at (1240,1595) {$1{,}496\,9872$};
\node at (1240,1785) {$1{,}496\,9022$};
\node at (1240,2145) {$3{,}624\,4929$};
\draw (1240,455) -- (1690,455);
\draw (1240,735) -- (1690,735);
\draw (1240,915) -- (1690,915);
\draw (1060,1275) -- (1550,1275);
\draw (1240,1545) -- (1660,1545);
\draw (1240,1725) -- (1550,1725);
\draw (1240,1905) -- (1550,1905);
\draw (1240,2095) -- (1550,2095);
\draw (1240,2290) -- (1550,2290);
\node at (940,1165) {$\lambda=5210''{,}355$};
\node at (995,1255) {$=1^\circ26'50''{,}355$};
\node (Zahl) at (940,1875) {$\text{Zahl}\quad=31{,}398$};
\node at (940,2440) {$c=4211''{,}149$};
\node at (995,2530) {$=1^\circ10'11''{,}15$};
\node at (1800,60) {$ll$};
\node at (1860,60) {$.$};
\node at (1894,60) {$.$};
\node at (1928,60) {$.$};
\node at (1962,60) {$.$};
\node at (1996,60) {$.$};
\node at (2030,60) {$7{,}43389$};
\node at (1800,150) {$D$};
\node at (1860,150) {$.$};
\node at (1894,150) {$.$};
\node at (1928,150) {$.$};
\node at (1962,150) {$.$};
\node at (1996,150) {$.$};
\node at (2030,150) {$5{,}44934-10$};
\node at (1800,605) {$ll$};
\node at (1860,605) {$.$};
\node at (1894,605) {$.$};
\node at (1928,605) {$.$};
\node at (1962,605) {$.$};
\node at (1996,605) {$.$};
\node at (2030,605) {$7{,}43389$};
\node at (1800,695) {$E$};
\node at (1860,695) {$.$};
\node at (1894,695) {$.$};
\node at (1928,695) {$.$};
\node at (1962,695) {$.$};
\node at (1996,695) {$.$};
\node at (2030,695) {$5{,}49566-10$};
\node at (1800,1060) {$ll$};
\node at (1860,1060) {$.$};
\node at (1894,1060) {$.$};
\node at (1928,1060) {$.$};
\node at (1962,1060) {$.$};
\node at (1996,1060) {$.$};
\node at (2030,1060) {$7{,}43389$};
\node at (1800,1150) {$F$};
\node at (1860,1150) {$.$};
\node at (1894,1150) {$.$};
\node at (1928,1150) {$.$};
\node at (1962,1150) {$.$};
\node at (1996,1150) {$.$};
\node at (2030,1150) {$5{,}53146-10$};
\node at (2030,240) {$2{,}88323$};
\node at (2030,790) {$2{,}92955$};
\node at (2030,1240) {$2{,}96535$};
\node (Dll) at (1800,420) {$Dll=764$};
\node (Ell) at (1800,880) {$Ell=850$};
\node (Fll) at (1800,1325) {$Fll=923$};
\draw (2030,195) -- (2335,195);
\draw (1800,455) -- (2350,455);
\draw (2030,735) -- (2390,735);
\draw (1800,915) -- (2350,915);
\draw (2030,1195) -- (2390,1195);
\draw ([xshift=-.5pt]Dll.base west) -- (1740,420) -- (1740,880) -- ([xshift=.5pt]Aval.base east);
\draw ([xshift=-1pt,yshift=-2pt]Ell.base west) -- (1680,990);
\draw (1680,1000) -- (1680,1690) -- ([xshift=.5pt]Bval.base east);
\draw ([xshift=-.5pt]Fll.base west) -- (1740,1325) -- (1740,2240) -- ([xshift=.5pt]Cval.base east);
\draw ([xshift=.5pt]PhiCorrection.base east) -- (880,1080) -- (880,1868);
\draw (880,1875) -- ([xshift=-.5pt]Zahl.base west);
\draw (1700,590) -- (1700,670);
\draw (1691,654) -- (1700,670) -- (1709,654);
\draw (1692,590) -- (1700,598) -- (1708,590);
\draw (1692,600) -- (1700,608) -- (1708,600);
\draw (1692,610) -- (1700,618) -- (1708,610);
\draw (1640,1230) -- (1640,1310);
\draw (1631,1294) -- (1640,1310) -- (1649,1294);
\draw (1632,1230) -- (1640,1238) -- (1648,1230);
\draw (1632,1240) -- (1640,1248) -- (1648,1240);
\draw (1632,1250) -- (1640,1258) -- (1648,1250);
\draw (1700,1710) -- (1700,1790);
\draw (1691,1774) -- (1700,1790) -- (1709,1774);
\draw (1692,1710) -- (1700,1718) -- (1708,1710);
\draw (1692,1720) -- (1700,1728) -- (1708,1720);
\draw (1692,1730) -- (1700,1738) -- (1708,1730);
\draw (845,1545) -- (845,1465);
\draw (836,1481) -- (845,1465) -- (854,1481);
\draw (837,1545) -- (845,1537) -- (853,1545);
\draw (837,1535) -- (845,1527) -- (853,1535);
\draw (837,1525) -- (845,1517) -- (853,1525);
\end{tikzpicture}
\end{center}
\vfill\hfill$27^*$\hspace*{2cm}\par
\endgroup

\par\clearpage
\noindent212\hfill\textsc{Briefwechsel.}\hfill\mbox{}\par\medskip
\begin{center}Konzise Musterrechnung.\\Neuwerk.\end{center}
\[
\begin{array}{r@{\qquad}r@{\qquad}r}
-266575{,}038&+95076{,}254&\\[8pt]
\begin{array}[t]{r}
133{,}287\,519\\10{,}663\,002\\\hline
143{,}950\,521\\2^\circ\,23'\,57''{,}03\\51\quad23\quad20{,}61\\\hline
53\quad47\quad17{,}64\\8\quad15{,}73\\\hline
53\quad55\quad33{,}37\\-31{,}40\\\hline
53^\circ\,55'\quad1''{,}97\\\hline
\end{array}&
\begin{array}[t]{r}
4{,}978\,0721\\8{,}508\,8620\\\hline
3{,}486\,9341\\9{,}769\,9904\\0{,}137\,5588\\9{,}956\,1442\\1{,}403\,2842\\\hline
3{,}716\,9437\\-764\\\hline
1{,}496\,9872\\-850\\\hline
3{,}624\,4929\\-923
\end{array}&
\begin{array}[t]{r}
7{,}43389\\\hline5{,}44934\\5{,}49566\\5{,}53146\\[8pt]
5210''{,}355\\1^\circ\,26'\,50''{,}355\\\hline
4211''{,}149\\1^\circ\,10'\,11''{,}15\\\hline
\end{array}
\end{array}
\]
\bigskip
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 30. April 1830.\end{center}
. . . . . . Ich fahre jetzt mit dem fort, was die Hilfstafeln betrifft, heute nur mit den Formeln für die übrigen drei Spalten, die bei der Berechnung der Länge, Breite und Konvergenz gebraucht werden. Ich weiß aber nicht, ob ich sie in meinem vorigen Brief mit \(D,E\) und \(F\) bezeichnet habe.

Zahlen, deren Logarithmen angesetzt werden:
\[
\begin{array}{@{}l@{\;}l@{}}
\text{Länge . . . . }[D=]&h\left(\frac34-\frac14\cos2\varphi+\frac{ee}{2(1-ee)}\cos\varphi^4\right)\\[6pt]
\text{Breite . . . . }[E=]&h\left(\frac34+\frac{2-11ee}{4(1-ee)}\cos\varphi^2+\frac{5ee}{2(1-ee)}\cos\varphi^4-\frac{e^4}{(1-ee)^2}\cos\varphi^6\right)\\[6pt]
\text{Konvergenz }[F=]&h\left(1-\frac{ee}{1-ee}\cos\varphi^4-\frac{2e^4}{(1-ee)^2}\cos\varphi^6\right).
\end{array}
\]
\[
\text{Hier ist }h=\frac{k\,.\,10^7}{3\,.\,(206265)^2};\qquad
\begin{array}{l}
k=\text{Modul}=0{,}434\rlap{\raisebox{-.5ex}{\tiny.}}^{\prime}2945\\
\log h=5{,}531\,8128-10.
\end{array}
\]

\par\clearpage
\noindent\mbox{}\hfill{\small\textsc{Über die Formeln für die Hannoversche Landesvermessung.}}\hfill213\par\medskip
Es ist zu bemerken, dass diese Formeln vollständig sind, das heißt, sie sind keine unendlichen Reihen, sondern bestehen nur aus diesen Gliedern. . . . . . .

Um Ihr Vertrauen zu \textsc{Schmidts} Rechnung zu vergrößern, bemerke ich, dass er die zwei Hauptelemente der Erddimensionen viermal berechnet hat, aber nur einmal hat er wegen eines Rechenfehlers von Neuem gerechnet. Nämlich
\begin{list}{}{\setlength{\leftmargin}{2em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item[1)] Zahlen in meiner Breitenbestimmung etc.

Diese hatten einen Rechenfehler enthalten, den er später verbesserte, daher
\item[2)] die Zahlen in seiner Geographie und in Ihren A. N.

Erst später machte ich ihn auf die Korrektur der in Ostindien gebrauchten Maßstäbe aufmerksam, daher die
\item[3)] Rechnung, deren Resultat in der Vorrede des Buches steht.

Endlich hat er seitdem eine vierte Rechnung gemacht, nicht wegen eines Rechenfehlers, sondern um die ihm erst nachher bekannt gewordenen Resultate von \textsc{Struves} Gradmessung mit unter die Daten aufzunehmen. Das Resultat
\item[4)] ist mir von ihm handschriftlich mitgeteilt und dasselbe, das meinen neuen Hilfstafeln zugrunde liegt, nämlich
\end{list}
\[
\text{Abplattung}=\frac1{297{,}732};\qquad
\frac{\text{Erdquadrant}}{90}=57008{,}551.
\]
. . . . . .
\bigskip
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 17. Mai 1831.\end{center}
. . . . . . Es gibt \textls[120]{mehrere} Wege, um aus den Breiten und Längen die Koordinaten zu berechnen, die jeder an seiner Stelle ihre eigentümlichen Vorzüge haben. Für den Fall, für den Sie solche Rechnungen benötigen, ist es am bequemsten, sich der Reihen zu bedienen, die dann so schnell konvergieren, dass sehr wenige Glieder ausreichen.

Entsprechen die Koordinaten \(x,y\) der Breite \(\varphi\) und Länge \(\lambda\), so ist die Form diese\textsuperscript{[*)]}:
\[
\begin{array}{l}
x=A-A'\lambda\lambda-A''\lambda^4-\text{etc.}\\
y=B\lambda+B'\lambda^3+\text{etc.},
\end{array}
\]
\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) Vergl. Art. 13, S. 158.]\par}

\par\clearpage
\noindent214\hfill\textsc{Briefwechsel.}\hfill\mbox{}\par\medskip
\noindent wo \(A,A',A''\), etc. und \(B,B'\), etc. Funktionen von \(\varphi\) sind, deren numerische Werte man für diejenigen runden Grade (oder halben Grade etc.) zu berechnen hat, die innerhalb der Karte vorkommen.

Zur Berechnung von \(A\) bedürfen Sie meiner Anleitung nicht, da sie lediglich von der Rektifikation eines elliptischen Bogens abhängt. Ist nämlich \(\varphi^\circ\) die Breite desjenigen Ortes, von dem aus man die Koordinaten \(x\) nach Süden zählt, \(u^\circ\) dessen wirkliche Entfernung vom Äquator und \(u\) die variable Äquatorentfernung des Parallelkreises \(\varphi\) (beide, \(u,u^\circ\), in derjenigen Einheit ausgedrückt, die man für die Koordinaten gewählt hat), so ist \(A=u^\circ-u\). Sie können dazu auch eine Ihnen schon früher mitgeteilte Hilfstafel benutzen\textsuperscript{[*)]}. Die Werte der anderen Koeffizienten können Sie nach folgenden Formeln berechnen, die \textls[120]{absolut} genau sind.
\[
\begin{aligned}
A'&=\frac{asc}{2p}\\[4pt]
A''&=\frac{asc}{24(1-ee)^2p}\bigl(5-ee-(6+6ee)ss+(9ee+3e^4)s^4-4e^4s^6\bigr)\\[4pt]
B&=\frac{ac}{p}\\[4pt]
B'&=\frac{ac}{6(1-ee)p}(1-2ss+ees^4).
\end{aligned}
\]
Wobei Folgendes zu bemerken ist.

Es bedeuten:
\begin{quote}
\(a\) den Halbmesser des Äquators, \(e\) die Exzentrizität;
\[
\GaussRightBrace{\begin{array}{l}
c=\cos\varphi\\s=\sin\varphi\\p=\surd(1-eess)
\end{array}}\ \text{Kürze halber;}
\]
\end{quote}
\noindent ferner ist für \(\lambda\) der Bogen \(57^\circ17'45''\) als Einheit angenommen. Will man also etwa zuletzt die Koordinaten von Grad zu Grad für \(\lambda\) berechnen, so empfiehlt es sich, gleich anfangs dem Koeffizienten \(B\) den Faktor \(\frac1{57{,}296}=\frac{3600}{206265}=\frac\pi{180}\) beizufügen und ebenso die Koeffizienten \(A',B',A''\) sogleich mit der zweiten, dritten, vierten Potenz von \(\frac\pi{180}\) zu multiplizieren.

Die Formeln fallen etwas einfacher aus, wenn man \(\frac{ee}{1-ee}=m\) setzt und sie danach umformt. In dieser Form habe ich sie selbst zu meinen
\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) Seite 206.]\par}

\par\clearpage
\noindent\mbox{}\hfill{\small\textsc{Über die Formeln für die Hannoversche Landesvermessung.}}\hfill215\par\medskip
\noindent Rechnungen angewandt, aber nicht aufgehoben\textsuperscript{[*)]}. Ich überlasse also die sehr kleine Arbeit jener Umformung Ihnen selbst. Indem ich \(\varphi^\circ=51^\circ31'47''{,}85\) annehme, für die Abplattung Herrn \textsc{Schmidts} letzte Bestimmung zugrunde lege und als Längeneinheit den \(10\,000\,000.\) Teil des Erdquadranten in dieser Gestalt wähle, finde ich, \(\lambda=n\) Grad gesetzt:
\[
\begin{array}{c@{\quad}l@{\qquad}l}
\varphi&x=&y=\\
51^\circ&+58947{,}1-475{,}95nn-0{,}0167n^4&70180{,}0n-0{,}737n^3\\
52^\circ&-52287{,}0-472{,}16nn-0{,}0154n^4&68660{,}7n-0{,}840n^3\\
53^\circ&-163539{,}8-467{,}79nn-0{,}0140n^4&67120{,}2n-0{,}936n^3\\
54^\circ&-274811{,}2-462{,}85nn-0{,}0127n^4&65559{,}1n-1{,}026n^3\\
55^\circ&-386100{,}9-457{,}34nn-0{,}0114n^4&63977{,}8n-1{,}109n^3.
\end{array}
\]
. . . . . .
\bigskip
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 25. Juni 1831.\end{center}
. . . . . . Was die Berechnung der Koordinaten betrifft, so kommt es auf zwei Aufgaben an, nämlich:

1) Aus der wirklichen Länge \(R\) einer kürzesten Linie auf dem Sphäroid, deren Endpunkte in der Darstellung jeweils die Koordinaten \(x,y;\ x',y'\) haben, die Entfernung [in] der Darstellung, d. i. die Größe \(r=\surd((x'-x)^2+(y'-y)^2)\) zu finden. Hier ist die Lösung der umgekehrten Aufgabe. Für alle Ihre Fälle gilt mit hinreichender Genauigkeit
\[
\log R=\log r-k\,.\,\frac{(1-ee\sin\varphi^2)^2}{2aa(1-ee)}\,.\,\frac{yy+yy'+y'y'}3.
\]
Da man dabei \(y\) und \(y'\) nicht sehr genau zu kennen braucht, reicht die vorläufige Berechnung der Koordinaten aus, die man so vornimmt, als ob alles in plano wäre. So dient die Formel auch für die Aufgabe, \(r\) aus \(R\) zu finden. \(k\) ist der Modul der Briggs'schen Logarithmen.

Zur wirklichen Berechnung setzte ich die Formel in folgende Gestalt:
\[
\log r=\log R+\{\alpha(y+y')^2+\beta(y-y')^2\}q,
\]
\noindent wo
\[
\alpha=\frac{k}{4\,.\,206265},\quad\beta=\frac{k}{12\,.\,206265},\quad q=206265\,.\,\frac{(1-ee\sin\varphi^2)^2}{2aa(1-ee)};
\]
\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) Diese Formeln findet man in Art. 13, S. 157 unten.]\par}

\par\clearpage
\noindent216\hfill\textsc{Briefwechsel.}\hfill\mbox{}\par\medskip
\noindent hier ist
\[
\begin{array}{l}
\log\alpha=3{,}72130-10\\
\log\beta=3{,}24418-10.
\end{array}
\]
Für \(q\) habe ich eine Hilfstafel, die bloß von \(x\) abzuhängen braucht und die ich Ihnen, wie ich glaube, schon einmal mitgeteilt habe\textsuperscript{[*)]}. Offenbar sind \(\alpha,\beta\) von der Maßeinheit unabhängig, aber \(q\) ist es nicht. Eine Hilfstafel dafür hängt sowohl von der Maßeinheit als auch vom Anfang der \(x\) ab. Meine müssten Sie also, wenn Sie eine andere Einheit und einen anderen Anfangspunkt brauchen, erst transformieren.

Übrigens erhalten Sie so \(\log r-\log R\) als Dezimalbruch. Wollen Sie den Wert gleich in Einheiten der 7. Dezimalstelle haben, so brauchen Sie nur \(\log\alpha=0{,}72130,\ \log\beta=0{,}24418\) anzuwenden.

2) Aus einem im Punkt \(P\) gemessenen Winkel zwischen \(PP'\) und \(PP''\) den Winkel zu finden, der ihm in der Darstellung entspricht. Auch hier tritt wieder die umgekehrte Aufgabe an die Stelle.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\normalsize]
\node at (1.8,2) {Sphäroid};\node at (9,2) {Zeichnung in plano};
\draw (0,.7) circle(.035);\node[above left] at (0,.7) {$P''$};
\draw (2.1,1.2) circle(.035);\node[above right] at (2.1,1.2) {$P$};
\draw (2.85,.25) circle(.035);\node[above right] at (2.85,.25) {$P'$};
\draw (7.1,.7) circle(.035);\node[above left] at (7.1,.7) {$p''$};
\draw (9.3,1.2) circle(.035);\node[above right] at (9.3,1.2) {$p$};
\draw (10.05,.25) circle(.035);\node[above right] at (10.05,.25) {$p'$};
\end{tikzpicture}
\end{center}
Es seien die Koordinaten von \(p,p',p''\) der Reihe nach
\[
\begin{array}{ccc}x,&x',&x'',\\y,&y',&y'',\end{array}
\]
\noindent dann ist:
\[
\begin{aligned}
P'PP''={}&p'pp''-q^*(x'-x)\left(\frac{2y+y'}3\right)\\
&+q^{**}(x''-x)\left(\frac{2y+y''}3\right).
\end{aligned}
\quad\text{(gibt das Gesuchte in Bogensekunden)}
\]
Sie können für \(q^*,q^{**}\) den Wert von \(q\) anwenden, der dem Argument \(x\) entspricht. Wollen Sie genauer vorgehen, so ist für \(q^*\) das Argument \(\frac{2x+x'}3=x+\frac13(x'-x)\) und für \(q^{**}\) das Argument \(\frac{2x+x''}3=x+\frac13(x''-x)\). Ich selbst setze immer \(\frac{2y+y'}3\) in die Form \(y+\frac13(y'-y)\), etc. Sie sehen, dass dann das ganze Verfahren darauf hinausläuft, erst jedem gemessenen Azimut (von
\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) Seite 210, wo \(H=q\) ist.]\par}

\par\clearpage
\noindent\mbox{}\hfill{\small\textsc{Über die Formeln für die Hannoversche Landesvermessung.}}\hfill217\par\medskip
\noindent \(P\) nach \(P'\)) die Korrektur \(-q(x'-x)(y+\frac13(y'-y))\) beizufügen, woraus das entsteht, was ich Azimut in plano nenne. Unter Azimut auf dem Sphäroid verstehe ich hier aber nicht das astronomische Azimut, d. i. nicht den Winkel mit dem wirklichen Meridian, sondern mit einer Linie, die dem Fundamentalmeridian parallel ist, oder strenger, mit einer Linie auf dem Sphäroid, die in der Darstellung in plano eine Parallele zur Abszissenlinie ergibt.

Azimut in plano ist also immer \(\operatorname{arc\,tang}\frac{y'-y}{x'-x}\).

Nachdem jene Korrekturen angewandt sind, hat man mit allen Winkeln so zu rechnen, als ob alles in plano wäre, und wie dann die Koordinaten zu berechnen sind, darüber bedürfen Sie keiner Vorschriften. Offenbar ist auch für diese Rechnung eine näherungsweise Kenntnis von \(x,y,x'\), etc. hinreichend, wie man sie erhält, wenn man anfangs ohne Korrektur rechnet. Will man alles bis auf \(0''{,}001\) in Übereinstimmung haben, so kann man die Rechnung nötigenfalls nachbessern, nachdem \(x,y\), etc. genauer bekannt sind.

Übrigens sehen Sie leicht, dass die obige Rechnung 1), d. i. der Übergang von \(R\) auf \(r\), nur bei einer Linie vorzunehmen ist (der Basis). Danach ist die Kenntnis der einzelnen Linien auf dem Sphäroid allgemein gesprochen ohne Interesse, es sei denn, dass man wieder zu einer neuen Basis gelangt, wo der umgekehrte Weg (von \(r\) nach \(R\)) anzuwenden ist. Ohnehin sind in allen Ihren Fällen \(R\) und \(r\) immer sehr nahe beieinander, jedenfalls hat der Unterschied auf das Zentrieren der Winkel keinen merklichen Einfluss. Im westlichsten Teil von Westfalen habe ich zwar darauf Rücksicht genommen, aber bloß zur Ehre der Rechnung, denn tatsächlich bringt es auch da nichts.
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 9. Dezember 1838.\end{center}
Die verlangte Formel ist folgende\textsuperscript{[*)]}:
\[
\begin{aligned}
\varphi={}&\psi+(6ff+48f^4+426f^6+4080f^8\ldots)\sin2\psi\\
&\quad+(21f^4+336f^6+4264f^8\ldots)\sin4\psi\\
&\qquad+\left(\frac{302}3f^6+2416f^8\ldots\right)\sin6\psi\\
&\qquad\quad+\left(\frac{1097}2f^8\ldots\right)\sin8\psi\\
&\qquad\qquad\text{etc.}
\end{aligned}
\]
\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) Vergl. Art. 25, S. 179.]\par}
\noindent{\small IX.}\hfill28\hspace*{.12\linewidth}\par

\par\clearpage
\noindent218\hfill{\footnotesize\textsc{Briefwechsel.\quad Über die Formeln für die Hannoversche Landesvermessung.}}\par\medskip
Da ich mich seit ziemlich vielen Jahren nicht mit diesen Dingen beschäftigt habe, hat es mich erst viel Suchen gekostet, bis ich die Formel wiedergefunden habe, und nachher erneutes Suchen, oder vielmehr Rechnen, um die Bedeutung des \(f\) zu ermitteln, die auf dem Blatt nicht vermerkt war. Es ist aber \(f=\frac14e\), wobei \(e\) die Exzentrizität der erzeugenden Ellipse bedeutet. Oder wenn die Abplattung \(\frac1n\) ist, d. i. \(\frac{\text{Erdachse}}{\text{Durchm. d. Äquators}}=\frac{n-1}n\), so ist \(f=\frac{\surd(2n-1)}{4n}\). Ich habe dieses \(f\) deswegen gebraucht, weil, wenn ich \(e\) gebraucht hätte, sämtliche Koeffizienten Brüche geworden wären, da sie hier größtenteils ganze Zahlen sind. Die numerische Rechnung hatte ich durchgehend mit Logarithmen auf 10 Dezimalstellen geführt.
\begin{center}\rule{3cm}{.4pt}\end{center}
\bigskip
\begin{center}\textsc{Bemerkungen.}\end{center}
\begingroup\footnotesize
Die ersten beiden und der letzte der vorstehenden Briefe sind nach den im \textsc{Gauss}-Archiv befindlichen Originalen abgedruckt, während für die Briefe vom 17. Mai und 25. Juni 1831 nach den Originalen angefertigte Kopien benutzt wurden. Im Abdruck sind einige Schreib- und kleinere Rechenfehler berichtigt worden. Der Brief vom 9. Dezember 1838 ist die Antwort auf eine Bitte \textsc{Schumachers}, ihm die Ableitung der im Brief vom 18. April 1830 gegebenen numerischen Formel für \(\varphi-\psi\) mitzuteilen. Die \textsc{Gauss}sche Angabe
\[
\varphi=\psi+520''{,}469\,3364\sin2\psi\ \text{etc.}
\]
\noindent enthält jedoch einen Rechenfehler, wie auch das noch vorhandene Blatt zeigt, das \textsc{Gauss} zur Rechnung benutzt hatte. Es muss heißen, wie S. 206 angegeben ist:
\[
\varphi=\psi+520''{,}463\,3364\sin2\psi\ \text{etc.}
\]
\noindent Dadurch wird auch die letzte Stelle in der dort gegebenen Tabelle für \(\varphi-\psi\) unsicher. Ferner erhält man für Göttingen \(\psi^\circ=51^\circ23'20''{,}6082\), S. 207, anstelle von \(\ldots20''{,}6024\), wie es im Original heißt.
\par\noindent\hfill\textsc{Krüger, Börsch.}\par
\endgroup
\vspace{1.8cm}\begin{center}\rule{4cm}{.4pt}\end{center}

\par\clearpage\thispagestyle{empty}
\null\vspace*{.23\textheight}
\begin{center}{\Large TRIGONOMETRISCHE PUNKTBESTIMMUNG.}\end{center}
\vfill\noindent\hfill28\textsuperscript{*}\hspace*{.15\linewidth}\par\vspace*{.14\textheight}

\par\clearpage\null\thispagestyle{empty}

\par\clearpage\thispagestyle{empty}
\vspace*{2.8\baselineskip}
\begin{center}{\Large\textls[160]{NACHLASS.}}\end{center}
\vspace{2\baselineskip}
\begin{center}[1.]\\[5pt]Endergebnis für den Ort eines Punktes in einer Ebene, der von drei bekannten\\aus angeschnitten ist.\end{center}
Es bedeuten \(10,20,30\) die drei beobachteten Richtungen [nach \(P\)] und \(\alpha,\beta,\gamma\) die entsprechenden Entfernungen.

Die drei einzelnen Resultate aus den Kombinationen \(2-3,\ 1-3,\ 1-2\) seien \(A,B,C\), zugleich die Winkel des durch sie gebildeten Dreiecks, und die ihnen gegenüberliegenden Seiten seien \(a,b,c\).
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line width=.6pt,font=\normalsize]
\coordinate (one) at (0,1.4);\coordinate (two) at (9.4,6.045);\coordinate (three) at (10.5,-.06);
\coordinate (B) at (4,2.8);\coordinate (C) at (7,3.85);\coordinate (A) at (5.25,2.25);\coordinate (P) at (5.44,2.86);
\draw (one)--(B)--(C);\draw (A)--(C)--(two);\draw (B)--(A)--(three);
\draw[line width=.4pt] (5.30155,3.25555)--(P)--(5.6573,2.62236) (P)--(5.1843,2.2789);
\foreach \p in {one,two,three,P}{\fill[white] (\p) circle(.045);\draw (\p) circle(.045);}
\node[above] at (one) {$1$};\node[right] at (two) {$2$};\node[right] at (three) {$3$};
\node[below] at (A) {$A$};\node[above left] at (B) {$B$};\node[right] at (C) {$C$};\node[above right] at (P) {$P$};
\node at (5.48,3.54) {$a$};\node at (6.46,2.92) {$b$};\node at (4.62,2.31) {$c$};
\node at (5.18,3.05) {$x$};\node at (5.49,2.61) {$y$};\node at (5.10,2.65) {$z$};
\end{tikzpicture}
\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 222}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

Die Lote vom gesuchten Ort auf \(a,b,c\) seien \(x,y,z\). \(S\) ist der doppelte Flächeninhalt des Dreiecks.

Dann sind
\[
 \frac{x}{\alpha},\qquad \frac{y}{\beta},\qquad \frac{z}{\gamma}
\]
\noindent die verbleibenden Fehler, also
\[
 \frac{xx}{\alpha\alpha}+\frac{yy}{\beta\beta}+\frac{zz}{\gamma\gamma}
 \quad\text{Minimum}
\]
\noindent und
\[
 ax+by+cz=S.
\]

Also sind \(x,y,z\) proportional zu den Größen \(\alpha\alpha a,\beta\beta b,\gamma\gamma c\);
\[
 x=\frac{\alpha\alpha aS}{\alpha\alpha aa+\beta\beta bb+\gamma\gamma cc},
\]
{\centering etc.\par}

\bigskip
[Bezeichnet \((ABC)\) die Fläche des Dreiecks \(ABC\) usw., so gilt
\[
\begin{aligned}
 S=2(ABC)&=(\alpha\alpha aa+\beta\beta bb+\gamma\gamma cc)k\\
 2(BPC)&=\alpha\alpha aak\\
 2(APC)&=\beta\beta bbk\\
 2(APB)&=\gamma\gamma cck,
\end{aligned}
\]
\noindent wobei \(k\) die Korrelate der Bedingungsgleichung ist. \(P\) ist der durch die Lote \(x,y,z\) bestimmte Punkt.

Folglich gilt, wenn \(A,B,C,P\) die komplexen Größen bezeichnen, denen die Eckpunkte des Dreiecks \(ABC\) und der Punkt \(P\) entsprechen:
\[
 (\alpha\alpha aa+\beta\beta bb+\gamma\gamma cc)P
 =\alpha\alpha aaA+\beta\beta bbB+\gamma\gamma ccC.]
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{TRIGONOMETRISCHE PUNKTBESTIMMUNG.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 223}\par\medskip

Daraus folgt, dass das Endergebnis*)
\[
 \frac{\alpha\alpha aaA+\beta\beta bbB+\gamma\gamma ccC}
      {\alpha\alpha aa+\beta\beta bb+\gamma\gamma cc}
\]
\noindent also ein Mittel aus den drei Teilergebnissen \(A,B,C\) ist, wenn man ihnen die Gewichte
\[
 \alpha\alpha aa,\qquad \beta\beta bb,\qquad \gamma\gamma cc
\]
\noindent beilegt, oder
\[
 \alpha\alpha\sin A^2,\qquad
 \beta\beta\sin B^2,\qquad
 \gamma\gamma\sin C^2.
\]
Offenbar ist hier \(A\) zugleich der Winkel zwischen \(20\) und \(30\) usw.

\bigskip
{\centering
[2.]\par\smallskip
Bestimmung der Lage eines Punktes \(P^0\) aus der Lage dreier anderer:\\
\(P,P',P''\), an denen dieser Punkt beobachtet wird.\par}
\smallskip
\noindent
\(A,A',A''\) \makebox[6.8em][s]{.\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .} beobachtete Azimute\\
\([\,\delta A,\delta A',\delta A''\) \makebox[5.2em][s]{.\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .\hfil .} ihre Verbesserungen]

\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize
\setlength{\abovedisplayskip}{3pt}
\setlength{\belowdisplayskip}{3pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{2pt}
\noindent\hspace*{\parindent}*) Es ist nämlich leicht zu zeigen, dass allgemein
\[
 P(ABC)=A(BPC)+B(APC)+C(APB)
\]
\noindent gilt.
\par\smallskip
{\centering
\begin{tikzpicture}[x=.72cm,y=.72cm,line width=.45pt,font=\footnotesize]
 \coordinate (A) at (0,0);
 \coordinate (B) at (1.70,1.73);
 \coordinate (C) at (3.20,.56);
 \coordinate (P) at (1.67,.85);
 \coordinate (Q) at (0.966324,0.983377);
 \coordinate (AC) at (1.650872,0.288903);
 \coordinate (BC) at (2.370863,1.206727);
 \draw (A)--(B)--(C)--cycle;
 \draw (A)--(P) (B)--(P) (P)--(C);
 \draw[dash pattern=on 2.1pt off .9pt] (Q)--(P) (P)--(BC) (P)--(AC);
 \node[inner sep=0pt] at (-.17,-.02) {\(A\)};
 \node[inner sep=0pt] at (1.87,1.96) {\(B\)};
 \node[inner sep=0pt] at (3.38,.60) {\(C\)};
 \node[inner sep=0pt] at (1.96,1.19) {\(P\)};
 \node[inner sep=0pt] at (.78,1.08) {\(Q\)};
\end{tikzpicture}\par}
Weil
\[
 Q(AB)=A(BQ)+B(AQ)
\]
\noindent [gilt, wobei \((AB)\) die Strecke \(AB\) usw. bezeichnet, folgt]
\[
 Q(ABC)=A(BQC)+B(AQC)
\]
\noindent [und
\[
 Q(ABP)=A(BQP)+B(AQP);
\]
\noindent somit
\[
 Q(APBC)=A(BPC)+B(APC).
\]
Da ferner]
\[
 P(CQ)=Q(PC)+C(PQ)
\]
\noindent [gilt, hat man auch
\[
 P(ABC)=Q(APBC)+C(APB),
\]
\noindent woraus sich die zuerst angegebene Beziehung ergibt].\par
}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 224}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\noindent
\begin{tabular}{@{}l@{\enspace}p{.65\linewidth}@{}}
 \(g,g',g''\) \makebox[11em]{\dotfill}&Gewichte [der Verbesserungen]\\
 \(A+\alpha,A'+\alpha',A''+\alpha''\) . . .&aus einer Näherungslage berechnete Azimute\\
 \(r,r',r''\) \makebox[11.5em]{\dotfill}&Entfernungen [gemäß der Näherungslage des Punktes \(P^0\)].
\end{tabular}

Man setze
\[
 r\sin(A''-A')=l,\qquad
 r'\sin(A-A'')=l',\qquad
 r''\sin(A'-A)=l'';
\]
\[
 \frac{l\alpha+l'\alpha'+l''\alpha''}
 {\frac{ll}{g}+\frac{l'l'}{g'}+\frac{l''l''}{g''}}=k.
\]

Dann sind die verbesserten Azimute:
\[
\begin{aligned}
 {[}A+\delta A={}]&\,A+\frac{lk}{g}\\
 {[}A'+\delta A'={}]&\,A'+\frac{l'k}{g'}\\
 {[}A''+\delta A''={}]&\,A''+\frac{l''k}{g''}.
\end{aligned}
\]

\medskip
{\centering
[3.]\par\smallskip
Ausgleichung dreier Schnitte.\par}
\[
\begin{array}{@{}l@{\;}l@{}}
 a+ib,a'+ib',a''+ib''&\text{die Beobachtungsstandorte}\\
 t,t',t''\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\text{die drei gemessenen Azimute}\\
 \mathrm{d}t,\mathrm{d}t',\mathrm{d}t''\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\text{ihre Korrekturen}\\
 \theta,\theta',\theta''\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\text{ihre Tangenten}\\
 x+iy\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\text{der zu bestimmende Ort}\\
 X\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&\text{Näherungswert von }x\\
 &x=X+\xi.
\end{array}
\]
{\centering Formeln.\par}
\[
\begin{array}{@{}l@{\qquad}c@{}}
 1)&
 \GaussOldenburgLeftBrace{\begin{aligned}
 Y&=b+\theta(X-a)\\
 Y'&=b'+\theta'(X-a')\\
 Y''&=b''+\theta''(X-a'')
 \end{aligned}}\\[3pt]
 2)&r=\dfrac{X-a}{\cos t},\qquad r'=\dfrac{X-a'}{\cos t'},\qquad r''=\dfrac{X-a''}{\cos t''}\\[3pt]
 3)&l=r\sin(t''-t'),\qquad l'=r'\sin(t-t''),\qquad l''=r''\sin(t'-t)
\end{array}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{TRIGONOMETRISCHE PUNKTBESTIMMUNG.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 225}\par\medskip

\[
\begin{array}{@{}l@{\qquad}c@{}}
 4)&
 \lambda=\dfrac{mlr}{\cos t},\qquad
 \lambda'=\dfrac{ml'r'}{\cos t'},\qquad
 \lambda''=\dfrac{ml''r''}{\cos t''}.
\end{array}
\]

\(m\) ist eine frei gewählte Größe. Am zweckmäßigsten wählt man sie so, dass die kleinste der drei Zahlen \(\lambda,\lambda',\lambda''\) gleich \(1\) wird.
\[
\begin{array}{@{}l@{\qquad}c@{}}
 5)&
 \GaussOldenburgLeftBrace{\begin{aligned}
 y&=Y+\theta\xi+\lambda\varphi\\
 y&=Y'+\theta'\xi+\lambda'\varphi\\
 y&=Y''+\theta''\xi+\lambda''\varphi
 \end{aligned}}
\end{array}
\]
\noindent [sind] die Gleichungen, durch deren Kombination \(y,\xi,\varphi\) bestimmt werden.
\[
\begin{array}{@{}l@{\qquad}c@{}}
 6)&\mu=206265m\varphi\\
 7)&\mathrm{d}t=\mu l,\qquad
 \mathrm{d}t'=\mu l',\qquad
 \mathrm{d}t''=\mu l''.
\end{array}
\]

\noindent [Die Gewichte der Beobachtungen werden hierbei als gleich angenommen.]

Man kann dieselben Formeln verwenden,\kern.45mm\raisebox{.08ex}{\rule{.70mm}{.18mm}} wenn man von einem Näherungswert für \(y\) ausgeht. Dann treten lediglich (abgesehen von den selbstverständlichen Vertauschungen von \(a\) mit \(b\) und von \(X\) mit \(Y\), [\(\xi\) mit \(\eta\),] \(x\) mit \(y\)) an die Stelle der Tangenten und Kosinus von \(t,t',t''\) deren Kotangenten und Sinus, und \(\mu\) muss \(=-206265m\varphi\) gesetzt werden.

\medskip
{\centering Beispiel zu Fall 2.\quad (Red. auf die Ebene bereits berücksichtigt)\par}
\[
\begin{array}{@{}l@{\quad}r@{\quad}r@{\quad}r@{\;}r@{\;}l@{}}
 &\multicolumn{1}{c}{[\,a}&\multicolumn{1}{c}{b}
 &\multicolumn{3}{c@{}}{t\,]}\\
 \text{Hamburg}&-224765{,}616\,\mathrm{m}&-2368{,}668\,\mathrm{m}&84^\circ&44'&59''{,}228\\
 \text{Horneburg}&-220411{,}663&+23705{,}056&248&7&57{,}643\\
 \text{Stade}&-230811{,}734&+30884{,}678&300&11&46{,}416\\[3pt]
 \text{York}&&Y=+17377{,}200&&&
\end{array}
\]
\[
\resizebox{\linewidth}{!}{\(\begin{array}{@{}l@{\;}l@{\quad}r@{\;}l@{\quad}r@{\;}l@{}}
 \theta[=\operatorname{cotang}t]\,.&8{,}963\,2724&&9{,}603\,5071&&9{,}764\,8676_{n}\\
 Y-b\,.\,.\,.\,.\,.\,.&4{,}295\,4762&&3{,}801\,2566_{n}&&4{,}130\,5743_{n}\\
 \sin t\,.\,.\,.\,.\,.\,.\,.\,.&9{,}998\,1741&&9{,}967\,5708_{n}&&9{,}936\,6685_{n}\\
 r\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&4{,}297\,3021&&3{,}833\,6858&&4{,}193\,9058\\
 \sin(t''-t')\,.\,.\,.&9{,}896\,91&\sin(t-t'')\,.\,.\,.&9{,}763\,38&\sin(t'-t)\,.\,.\,.&9{,}456\,33\\
 r:\sin t\,.\,.\,.\,.\,.\,.&4{,}299\,1280&&3{,}866\,1150_{n}&&4{,}257\,2373_{n}\\
 l\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&4{,}194\,21&&3{,}597\,07&&3{,}650\,24\\
 lr:\sin t\,.\,.\,.\,.\,.&8{,}493\,34&&7{,}463\,18_{n}&&7{,}907\,48_{n}\\
 m\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.&2{,}536\,82_{n}&&2{,}536\,82_{n}&&2{,}536\,82_{n}
\end{array}\)}
\]
\noindent{\small IX.}\hfill{\small 29}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 226}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\[
\begin{array}{@{}r@{\;}r@{\quad}r@{\quad}r@{}}
 a=&-224765{,}616&-220411{,}663&-230811{,}734\\
 {[}\theta(Y-b)]=&+1814{,}465&-2539{,}591&+7860{,}351\\
 \hline
 X=&-222951{,}151&-222951{,}254&-222951{,}383\\
 \theta\eta=&+0{,}09189\eta&+0{,}40134\eta&-0{,}58193\eta\\
 \lambda\varphi=&-10{,}7192\varphi&+1{,}00000\varphi&+2{,}7816\varphi.
\end{array}
\]

[Die Lösung der Gleichungen
\[
\begin{aligned}
 x&=X+\theta\eta+\lambda\varphi\\
 x&=X'+\theta'\eta+\lambda'\varphi\\
 x&=X''+\theta''\eta+\lambda''\varphi
\end{aligned}
\]
\noindent ergibt:]
\[
\begin{array}{@{}r@{\quad}l@{\quad}r@{}}
 \eta=-0{,}110,&\varphi=+0{,}01169,&x=-222951{,}286\,\mathrm{m},\\
 &\varphi\,.\,.\,.\quad 8{,}06795&y=Y+\eta=+17377{,}090\quad .\\
 \multicolumn{2}{c}{-206265m\,.\,.\,.\quad 7{,}85125}&
\end{array}
\]
\[
 \mathrm{d}t=+1''{,}298,\qquad
 \mathrm{d}t'=+0''{,}328,\qquad
 \mathrm{d}t''=+0''{,}371.
\]

Man kann die obige Methode auch so abändern, dass man
\[
 l=\frac{r}{\cos t}(\theta''-\theta'),\qquad
 l'=\frac{r'}{\cos t'}(\theta-\theta''),\qquad
 l''=\frac{r''}{\cos t''}(\theta'-\theta)
\]
\noindent setzt, wodurch sich noch mindestens ein Logarithmus einsparen lässt.

\bigskip
{\centering
[4.]\par\smallskip
[Zur Ausgleichung dreier Schnitte.]\par}
Im Allgemeinen [seien die Fehlergleichungen]
\[
\begin{aligned}
 ax+by+m&=e\\
 a'x+b'y+m'&=e'\\
 a''x+b''y+m''&=e''.
\end{aligned}
\]
\noindent \(a,b,m,a'\) usw. gegeben; \(x,y\) gesucht, sodass
\[
 ee+e'e'+e''e''=\Sigma
\]
\noindent ein Minimum wird.

Man setze

\par\clearpage
\noindent\null\hfill{\small\textbf{TRIGONOMETRISCHE PUNKTBESTIMMUNG.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 227}\par\medskip

\[
\begin{array}{@{}r@{\;=\;}l@{\qquad}r@{\;=\;}l@{}}
 a&b\theta&m&bn\\
 a'&b'\theta'&m'&b'n'\\
 a''&b''\theta''&m''&b''n'';
\end{array}
\]
\[
 (n-N)(\theta''-\theta')+(n'-N)(\theta-\theta'')+
 (n''-N)(\theta'-\theta)=h,
\]
{\centering \(N\) eine beliebige Größe;\par}
\[
 \frac{\theta''-\theta'}{b}=f,\qquad
 \frac{\theta-\theta''}{b'}=f',\qquad
 \frac{\theta'-\theta}{b''}=f'',
\]
\noindent [so folgt aus den Fehlergleichungen die Bedingungsgleichung:
\[
 fe+f'e'+f''e''=h].
\]

Dann gilt [wenn \(\Sigma\) unter dieser Bedingung minimiert wird:]
\[
\begin{array}{@{}l@{\qquad}c@{}}
 1)&\begin{gathered}
 e=fg,\qquad e'=f'g,\qquad e''=f''g\\
 g=\frac{h}{ff+f'f'+f''f''}
 \end{gathered}
\end{array}
\]
\noindent und
\[
 \Sigma=gh;
\]
\noindent [ferner erhält man aus den Fehlergleichungen:]
\[
\begin{array}{@{}l@{\qquad}c@{}}
 2)&\begin{aligned}
 (\theta''-\theta')x+(n''-n')&=\left(\frac{f''}{b''}-\frac{f'}{b'}\right)g\\
 (\theta-\theta'')x+(n-n'')&=\left(\frac{f}{b}-\frac{f''}{b''}\right)g\\
 (\theta'-\theta)x+(n'-n)&=\left(\frac{f'}{b'}-\frac{f}{b}\right)g.
 \end{aligned}
\end{array}
\]

Aus einer dieser Gleichungen wird \(x\) bestimmt.\\
\hspace*{\parindent}Schließlich ergibt sich \(y\) aus einer der folgenden Gleichungen:
\[
\begin{array}{@{}l@{\qquad}c@{}}
 3)&\begin{aligned}
 \theta x+y+n&=\frac{e}{b}=\frac{f}{b}g\\
 \theta'x+y+n'&=\frac{e'}{b'}=\frac{f'}{b'}g\\
 \theta''x+y+n''&=\frac{e''}{b''}=\frac{f''}{b''}g.
 \end{aligned}
\end{array}
\]

\medskip
Die Vorschriften für die Ausgleichung [dreier Schnitte] können [daher] auch so dargestellt werden, [da hierbei, wie aus \(y-b=(x-a)\operatorname{tang}(t+\mathrm{d}t)\) folgt, die Fehlergleichungen die Form haben
\[
 Y+\eta-b=(X+\xi-a)\left(\operatorname{tang}t+\frac{\mathrm{d}t}{206265\cos t^2}\right),
\]
\noindent\hfill{\small 29\textsuperscript{*}}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 228}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\noindent oder, wenn man \(\operatorname{tang}t=\theta\) setzt,
\[
 \frac{\mathrm{d}t}{206265}=\frac{\cos t^2}{X-a}
 \{-\theta\xi+y-(b+\theta(X-a))\} :]
\]
\[
\begin{array}{@{}c@{\qquad}r@{\qquad}l@{}}
 \ast&1)&Y=b+\theta(X-a)\\[2pt]
 \ast&2)&\rho=\dfrac{X-a}{\cos t^2}\\[4pt]
 \ast&3)&f=\rho(\theta''-\theta')\\[2pt]
 \ast&4)&\nu=\rho f\\[2pt]
 &5)&-h=(\theta''-\theta')(Y-N)+(\theta-\theta'')(Y'-N)+(\theta'-\theta)(Y''-N)\\[2pt]
 &6)&g=\dfrac{h}{ff+f'f'+f''f''}\\[4pt]
 \ast&7)&\mathfrak{Y}=Y+\nu g\\[2pt]
 &8)&y=\mathfrak{Y}+\theta\xi=\mathfrak{Y}'+\theta'\xi=\mathfrak{Y}''+\theta''\xi\\[2pt]
 \ast&9)&\mathrm{d}t=206265fg\\[2pt]
 &10)&\mathrm{d}t^2+\mathrm{d}t^{\prime 2}+\mathrm{d}t^{\prime\prime 2}=206265^2gh.
\end{array}
\]

Die mit \(\ast\) bezeichneten Formeln 1), 2), 3), 4), 7), 9) gelten jeweils für alle drei Fälle. In Formel 5) ist \(N\) beliebig. Man wählt dafür eine der Größen \(Y,Y',Y''\).

Aus zwei der Gleichungen in 8) werden \(\xi\) und \(y\) bestimmt.

\bigskip
{\centering
[5.]\par\smallskip
[Bestimmung eines Nebenpunktes (Schessel) aus den Beobachtungen an Hauptdreieckspunkten (Litberg, Wilsede, Bottel, Bullerberg und Brüttendorf).]\par}
\medskip
[Es seien \(x,y\) Näherungswerte der Koordinaten des zu bestimmenden Punktes, ferner \(a_i,b_i\) die Koordinaten der Festpunkte und \(T_i\) die auf die Ebene reduzierten Azimute an diesen Punkten. Setzt man
\[
 x-a_i=r_i\cos t_i,\qquad y-b_i=r_i\sin t_i
\]
\noindent und
\[
 -206265\,.\,\frac{y-b_i}{r_ir_i}=\alpha_i,\qquad
 206265\,.\,\frac{x-a_i}{r_ir_i}=\beta_i
\]
\[
 t_i-T_i=n_i,
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{TRIGONOMETRISCHE PUNKTBESTIMMUNG.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 229}\par\medskip

\noindent so haben die Fehlergleichungen, wenn \(\mathrm{d}x,\mathrm{d}y\) die Verbesserungen der Näherungswerte \(x,y\) sind, die Form:
\[
 v_i=n_i+\alpha_i\mathrm{d}x+\beta_i\mathrm{d}y.
\]
Ist \(p_i\) das zugehörige Gewicht, so lauten folglich die Normalgleichungen:
\[
\begin{aligned}
 {[}p\alpha\alpha]\mathrm{d}x+[p\alpha\beta]\mathrm{d}y+[p\alpha n]&=0\\
 {[}p\alpha\beta]\mathrm{d}x+[p\beta\beta]\mathrm{d}y+[p\beta n]&=0.]
\end{aligned}
\]
\[
\resizebox{\linewidth}{!}{\(\begin{array}{@{}r@{\;}l@{\quad}r@{\quad}r@{\quad}c@{\quad}c@{\quad}l@{}}
 [\,i&&\multicolumn{1}{c}{a_i}&\multicolumn{1}{c}{b_i}&
 \substack{\text{Beobachtete}\\\text{Azimute}}&
 \substack{\text{Reduktion}\\\text{auf d. Ebene}}&T_i\,]\\
 1&\text{Litberg}&-206866{,}630\,\mathrm{m}&+21895{,}743\,\mathrm{m}
 &20^\circ\,14'\,5''{,}596&-1''{,}522&[\,4''{,}074\\
 2&\text{Wilsede}&-182381{,}889&+210{,}307&90\quad34\quad52{,}1&+0{,}008&\phantom{[\,}52{,}108\\
 3&\text{Bottel}&-168158{,}341&+44014{,}670&222\quad15\quad49{,}801&+1{,}457&\phantom{[\,}51{,}258\\
 4&\text{Bullerberg}&-181819{,}664&+35400{,}829&259\quad15\quad12{,}587&+0{,}075&\phantom{[\,}12{,}662\\
 5&\text{Brüttendorf}&-193340{,}040&+45266{,}609&306\quad22\quad9{,}726&-1{,}090&\phantom{[\,}8{,}636]\\
 \cline{2-4}
 \multicolumn{2}{@{}l}{\text{Schessel:}}&x=-182691{,}501&y=+30807{,}073&&&
\end{array}\)}
\]
\[
\resizebox{\linewidth}{!}{\(\begin{array}{@{}l@{\;}l@{\quad}l@{\quad}l@{\quad}l@{\quad}l@{}}
 &\multicolumn{1}{c}{\text{Litberg}}
 &\multicolumn{1}{c}{\text{Wilsede}}
 &\multicolumn{1}{c}{\text{Bottel}}
 &\multicolumn{1}{c}{\text{Bullerberg}}
 &\multicolumn{1}{c@{}}{\text{Brüttendorf}}\\
 {[}y-b_i\,.\,.\,.\,.\,.\,.&3{,}949\,9425&4{,}485\,6742&4{,}120\,8238_{n}&3{,}662\,1679_{n}&4{,}160\,1544_{n}\\
 x-a_i\,.\,.\,.\,.\,.\,.&4{,}383\,3688&2{,}490\,8178_{n}&4{,}162\,3601_{n}&2{,}940\,4353_{n}&4{,}027\,2900\\
 \cos t_i\,.\,.\,.\,.\,.\,.\,.&9{,}972\,3342&&9{,}869\,2616_{n}&&\\
 \sin t_i\,.\,.\,.\,.\,.\,.\,.&&9{,}999\,9778&&9{,}992\,3161_{n}&9{,}905\,9100_{n}\\
 r_i\,.\,.\,.\,.\,.\,.\,.\,.\,.&4{,}411\,0346&4{,}485\,6964&4{,}293\,0985&3{,}669\,8518&4{,}254\,2444\\
 r_ir_i\,.\,.\,.\,.\,.\,.\,.\,.&8{,}822\,0692&8{,}971\,3928&8{,}586\,1970&7{,}339\,7036&8{,}508\,4888\\
 1:206265\,.\,.&4{,}685\,5749&4{,}685\,5749&4{,}685\,5749&4{,}685\,5749&4{,}685\,5749\\
 r_ir_i:206265\,.&3{,}507\,6441&3{,}656\,9677&3{,}271\,7719&2{,}025\,2785&3{,}194\,0637\\
 \alpha_i\,.\,.\,.\,.\,.\,.\,.\,.\,.&0{,}442\,30_{n}&0{,}828\,71_{n}&0{,}849\,05&1{,}636\,89&0{,}966\,09\\
 \beta_i\,.\,.\,.\,.\,.\,.\,.\,.]&0{,}875\,72&8{,}833\,85_{n}&0{,}890\,59_{n}&0{,}915\,16_{n}&0{,}833\,23
\\[2pt]
 \multicolumn{6}{@{}l@{}}{t_i=20^\circ\,14'\,4''{,}823,\quad
 90^\circ\,34'\,47''{,}151,\quad222^\circ\,15'\,51''{,}324,\quad
 259^\circ\,15'\,13''{,}643,\quad306^\circ\,22'\,9''{,}500}\\
 \hline
 [\,n_i=&+0{,}749&-4{,}957&+0{,}066&+0{,}981&+0{,}864\\
 \alpha_i\mathrm{d}x=&-2{,}769\,\mathrm{d}x&-6{,}741\,\mathrm{d}x&+7{,}064\,\mathrm{d}x&+43{,}340\,\mathrm{d}x&+9{,}249\,\mathrm{d}x\\
 \beta_i\mathrm{d}y=]&+7{,}511\,\mathrm{d}y&-0{,}068\,\mathrm{d}y&-7{,}773\,\mathrm{d}y&-8{,}225\,\mathrm{d}y&+6{,}811\,\mathrm{d}y.
\end{array}\)}
\]

[Die Fehlergleichung für Wilsede erhielt das Gewicht \(p_2=\tfrac1{25}\). Den übrigen Fehlergleichungen wurde das gleiche Gewicht \(p_i=1\) gegeben.]

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 230}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\[
\resizebox{\linewidth}{!}{\(\begin{array}{@{}r@{\;}r@{\;}r@{\quad}r@{\;}r@{\;}r@{\quad}l@{\quad}l@{}}
 p\alpha\alpha&p\alpha\beta&p\alpha n&p\beta\beta&p\beta n&pnn&&\\[1pt]
 7{,}666&-20{,}798&-2{,}074&56{,}421&+5{,}626&0{,}5610&
 \Bigl[[p\alpha\alpha]\,.\,.\,.\,.\,.\,.\,3{,}30606&\\[5pt]
 1{,}818&+0{,}018&+1{,}337&0{,}000&+0{,}014&0{,}9829&
 [p\alpha\beta]\,.\,.\,.\,.\,.\,.\,2{,}56724_{n}&
 \Biggl[\dfrac{[p\alpha\beta]}{\surd[p\alpha\alpha]}\,.\,.\,.\,.\,.\,.\,0{,}91421_{n}\\[5pt]
 49{,}900&-54{,}909&+0{,}466&60{,}420&-0{,}513&0{,}0044&
 [p\alpha n]\,.\,.\,.\,.\,.\,.\,\underline{1{,}70102}&
 \phantom{\Biggl[}\dfrac{[p\alpha n]}{\surd[p\alpha\alpha]}\,.\,.\,.\,.\,.\Biggr]\,0{,}04799\\[5pt]
 1878{,}360&-356{,}492&+42{,}517&67{,}658&-8{,}069&0{,}9624&
 \surd[p\alpha\alpha]\,.\,.\,.\,.\,1{,}65303&\\[7pt]
 85{,}542&+62{,}997&+7{,}991&46{,}394&+5{,}884&0{,}7465&
 [p\beta\beta.1]\,.\,.\,.\,.\,2{,}21360&\\[4pt]
 \cline{1-6}
 2023{,}286&-369{,}184&+50{,}237&230{,}893&+2{,}942&3{,}2572&&\\[4pt]
 &&&67{,}363&-9{,}166&1{,}2473&
 [p\beta n.1]\,.\,.\,.\,.\,\underline{1{,}08307}&
 \left[\dfrac{[p\beta n.1]}{\surd[p\beta\beta.1]}\,.\,.\,.\right]9{,}97627\\[5pt]
 \cline{4-6}
 &&&163{,}530&+12{,}108&2{,}0099&
 \surd[p\beta\beta.1]\,.\,.\,.\,1{,}10680&\\[4pt]
 \multicolumn{6}{r}{\left[\dfrac{[p\beta n.1]^2}{[p\beta\beta.1]}=\right]\underline{0{,}8965}}&
 \mathrm{d}y\,.\,.\,.\,.\,.\,.\,.\,.\,8{,}86947_{n}&\\[5pt]
 \multicolumn{6}{r}{\bigl[[pvv]=\bigr]1{,}1134}&
 \dfrac{[p\alpha\beta]}{[p\alpha\alpha]}\,.\,.\,.\,.\,.\Biggr]\,\underline{9{,}26118_{n}}&
\end{array}\)}
\]

\noindent
\begin{minipage}[t]{.55\linewidth}
 [Die Koordinaten von \textls[120]{Schessel}\\
 sind somit:
 \[
 \begin{aligned}
  x&=-182691{,}539\,\mathrm{m}\\
  y&=+\phantom{1}30806{,}999\quad .]
 \end{aligned}
 \]
\end{minipage}\hfill
\begin{minipage}[t]{.43\linewidth}
 \[
 \begin{array}{@{}r@{\;}r@{}}
  \Biggl[\dfrac{[p\alpha\beta]}{[p\alpha\alpha]}\mathrm{d}y=&+0{,}01351\\[5pt]
  \dfrac{[p\alpha n]}{[p\alpha\alpha]}=\Biggr]&+0{,}02483\\
  \cline{2-2}
  \mathrm{d}x=&-0{,}038\\
  \mathrm{d}y=&-0{,}074.
 \end{array}
 \]
\end{minipage}\par

[Die nach der Ausgleichung verbleibenden Fehler sind:]
\[
\begin{array}{@{}r@{\;}r|r|r|r|r@{}}
 [t_i-T_i=&+0{,}749&-4{,}957&+0{,}066&+0{,}981&+0{,}864\\
 \alpha_i\mathrm{d}x=&+0{,}1052&+0{,}2562&-0{,}2684&-1{,}6469&-0{,}3515\\
 \beta_i\mathrm{d}y=&-0{,}5558&+0{,}0050&+0{,}5752&+0{,}6087&-0{,}5040\\
 \hline
 v_i=]&+0{,}298&-4{,}696&+0{,}373&-0{,}057&+0{,}009.
\end{array}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{TRIGONOMETRISCHE PUNKTBESTIMMUNG.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 231}\par\medskip

\vspace*{3.6\baselineskip}
{\centering
[6.]\par\medskip
{\footnotesize
\begin{tabular}{c}
\hline
Astronomische Nachrichten. Band I. Nr. 6, S. 81—86. 1823.\\
\hline
\end{tabular}\par}
\medskip
Anwendung der Wahrscheinlichkeitsrechnung auf eine Aufgabe\\
der praktischen Geometrie.\par}
\medskip

Ihrem Wunsch entsprechend schicke ich Ihnen die Vorschriften zur Anwendung der Methode der kleinsten Quadrate auf folgende Aufgabe der praktischen Geometrie. Die Lage eines Punktes soll aus den an ihm gemessenen horizontalen Winkeln zwischen anderen Punkten von genau bekannter Lage bestimmt werden. Der Gegenstand ist zwar ganz elementar, und wer den Geist der Methode der kleinsten Quadrate kennt, kann sich die Vorschriften leicht selbst herleiten. Doch dürfte diese Aufgabe als eine der nützlichsten in der praktischen Geometrie oft auch von Personen angewandt werden, die nicht ganz in dieser Lage sind und denen die Mitteilung der Formeln daher willkommen ist.

Die Koordinaten eines der bekannten Punkte seien \(a,b\), die erste von Norden nach Süden, die zweite von Osten nach Westen positiv gezählt. Ob die Abszissenachse ein wahrer Meridian ist, spielt hier keine Rolle. Ebenso seien \(x,y\) Näherungskoordinaten des zu bestimmenden Punkts und \(\mathrm{d}x,\mathrm{d}y\) deren noch unbekannte Verbesserungen. Man bestimme \(\varphi\) und \(r\) nach den Formeln
\[
 \operatorname{tang}\varphi=\frac{b-y}{a-x},\qquad
 r=\frac{a-x}{\cos\varphi}=\frac{b-y}{\sin\varphi},
\]
\noindent indem man \(\varphi\) in dem Quadranten wählt, der \(r\) positiv macht, und setze außerdem
\[
 \alpha=\frac{206265\,.\,(b-y)}{rr},\qquad
 \beta=-\frac{206265\,.\,(a-x)}{rr}.
\]

Dann ist das Azimut des ersten Punkts, vom zweiten aus gesehen (wenn man die Richtung der Abszissenachse als \(0\) ansetzt),
\[
 =\varphi+\alpha\mathrm{d}x+\beta\mathrm{d}y,
\]
\noindent wobei die letzten beiden Terme in Bogensekunden ausgedrückt sind.

\begingroup
\clearpage
\noindent232\hfill\textsc{Trigonometrische Punktbestimmung.}\hfill\mbox{}\par\medskip
In Bezug auf einen zweiten Punkt bekannter Lage sollen $\varphi'$, $\alpha'$, $\beta'$, in Bezug auf einen dritten $\varphi''$, $\alpha''$, $\beta''$ usw. dasselbe bedeuten, was $\varphi$, $\alpha$, $\beta$ in Bezug auf den ersten bedeuten.

Sind die Winkelmessungen an dem zu bestimmenden Ort auf einmal mit einem Theodoliten ohne Repetition vorgenommen worden, indem bei unverrücktem Instrument das Fernrohr nacheinander auf die verschiedenen bekannten Punkte gerichtet wurde, so sollten, wenn $h$, $h'$, $h''$ usw. die dabei abgelesenen Winkel bezeichnen, die Ausdrücke
\[
\begin{gathered}
\varphi-h+\alpha\,\mathrm dx+\beta\,\mathrm dy\\
\varphi'-h'+\alpha'\mathrm dx+\beta'\mathrm dy\\
\varphi''-h''+\alpha''\mathrm dx+\beta''\mathrm dy\\
\text{usw.}
\end{gathered}
\]
durch Einsetzen der wahren Werte von $\mathrm dx$ und $\mathrm dy$ alle denselben Wert erhalten, wenn die Beobachtungen absolut genau wären. Setzte man also drei davon einander gleich, so würde man durch Elimination die Werte von $\mathrm dx$ und $\mathrm dy$ erhalten. Sind überhaupt nur drei bekannte Punkte beobachtet worden, so lässt sich auch nichts weiter tun. Ist ihre Anzahl größer, so werden die Fehler der Winkelmessungen am besten ausgeglichen, indem man alle obigen Ausdrücke addiert, die Summe durch die Anzahl dividiert, die Differenz zwischen diesem Quotienten und jedem einzelnen Ausdruck $=0$ setzt und diese Gleichungen nach der bekannten Vorschrift der Methode der kleinsten Quadrate behandelt.

Sind die Winkelmessungen dagegen unabhängig voneinander vorgenommen worden, so gibt jede von ihnen unmittelbar eine Gleichung zwischen den unbekannten Größen $\mathrm dx$ und $\mathrm dy$. Alle diese Gleichungen sind dann nach der Methode der kleinsten Quadrate zu kombinieren, wobei man nach Wunsch auch eine etwa ungleiche Zuverlässigkeit der Winkel berücksichtigen kann. Hätte man also z.\,B. den Winkel zwischen dem ersten und zweiten Punkt $=i$, zwischen dem zweiten und dritten $=i'$ usw. gefunden, stets von links nach rechts gerechnet, so hätte man die Gleichungen
\[
\begin{gathered}
\varphi'-\varphi-i+(\alpha'-\alpha)\mathrm dx+(\beta'-\beta)\mathrm dy=0\\
\varphi''-\varphi'-i'+(\alpha''-\alpha')\mathrm dx+(\beta''-\beta')\mathrm dy=0\\
\text{usw.}
\end{gathered}
\]

\clearpage
\noindent\mbox{}\hfill\textsc{Trigonometrische Punktbestimmung.}\hfill233\par\medskip
Haben diese Winkelmessungen die gleiche Zuverlässigkeit, so bildet man aus diesen Gleichungen zwei Normalgleichungen. Die erste erhält man, indem man die Gleichungen der Reihe nach mit den jeweiligen Koeffizienten von $\mathrm dx$ multipliziert, d.\,h. die erste mit $\alpha'-\alpha$, die zweite mit $\alpha''-\alpha'$ usw., und sie alle addiert. Die zweite erhält man auf dieselbe Weise durch Multiplikation mit den Koeffizienten von $\mathrm dy$ und anschließende Addition. Sind die Winkelmessungen dagegen von ungleicher Genauigkeit und beruht z.\,B. die erste auf $\mu$, die zweite auf $\mu'$ Repetitionen usw., so müssen die Gleichungen in beiden Fällen vor der Addition außerdem mit den jeweiligen Zahlen $\mu$, $\mu'$ usw. multipliziert werden. Aus den beiden so gefundenen Normalgleichungen werden dann $\mathrm dx$ und $\mathrm dy$ durch Elimination bestimmt. (Diese Vorschriften sind nur für diejenigen beigefügt, denen die Methode der kleinsten Quadrate noch unbekannt ist und die vielleicht auch noch daran erinnert werden müssen, dass bei diesen Multiplikationen die algebraischen Vorzeichen von $\alpha'-\alpha$ usw. sorgfältig beachtet werden müssen.) Schließlich bemerke ich noch, dass hierbei \textls[100]{nur} die Fehler der Winkelmessungen ausgeglichen werden sollen, da die Koordinaten der bekannten Punkte als \textls[100]{genau} angesehen werden.

Ich erläutere diese Vorschriften für den zweiten Fall noch anhand der mir von Ihnen mitgeteilten Winkelmessungen auf der Holkensbastion bei Kopenhagen, obwohl die zuletzt genannte Voraussetzung dabei, wie es scheint, nicht genau genug erfüllt ist. Bei so kleinen Entfernungen haben kleine Ungenauigkeiten von einigen Zehnteln eines Fußes in den gegebenen Koordinaten einen sehr viel größeren Einfluss als die Fehler in den Winkelmessungen. Man darf sich daher nicht wundern, dass nach bestmöglichem Ausgleich der Winkel Differenzen zurückbleiben, die weit über das hinausgehen, was bei den Beobachtungen der Winkel als möglich angenommen werden kann. Für den gegenwärtigen Zweck, zu dem nur ein Rechenbeispiel gegeben werden soll, kann dies jedoch gleichgültig sein.
\begin{center}
Winkel auf Holkensbastion\textsuperscript{*)}.
\end{center}
\begin{center}
\begin{tabular}{lrrr}
Friedrichsberg---Petri&$73^\circ$&$35'$&$22''{,}8$\\
Petri---Erlösersthurm&104&57&$33{,}0$
\end{tabular}
\end{center}
\vfill
\noindent\rule{4cm}{.4pt}\par
{\footnotesize *) Die Koordinaten der Punkte und die Winkel auf Holkensbastion beruhen beide auf den Messungen von Herrn Kapitän v.~\textsc{Caroc}.\quad $S$\textit{[chumacher].}\par}
\medskip\noindent{\small IX.}\hfill30\hspace*{2cm}

\clearpage
\noindent234\hfill\textsc{Trigonometrische Punktbestimmung.}\hfill\mbox{}\par\medskip
\begin{center}
\begin{tabular}{lrrr}
Erlösersthurm---Friedrichsberg&$181^\circ$&$27'$&$5''{,}0$\\
Friedrichsberg---Frauenthurm&80&37&$10{,}8$\\
Frauenthurm---Friedrichsthurm&101&11&$50{,}8$\\
Friedrichsthurm---Friedrichsberg&178&11&$1{,}5$.
\end{tabular}
\end{center}
\begin{center}
Koordinaten, von der Kopenhagener Sternwarte aus gerechnet, in Pariser Fuß.
\end{center}
\begin{center}
\begin{tabular}{lrr}
Petri&$+487{,}7$&$+1007{,}7$\\
Frauenthurm&$+710{,}0$&$+684{,}2$\\
Friedrichsberg&$+2430{,}6$&$+8335{,}0$\\
Erlösersthurm&$+2940{,}0$&$-3536{,}0$\\
Friedrichsthurm&$+3059{,}3$&$-2231{,}2$.
\end{tabular}
\end{center}
Als Näherungskoordinaten des Beobachtungsplatzes wurden angenommen:
\[
x=+2836{,}44,\qquad y=+444{,}33.
\]
Und damit ergaben sich die Azimute:
\[
\begin{array}{lrrr@{\;}l}
\text{Petri}&166^\circ&30'&42''{,}56&+19{,}92\mathrm dx+83{,}04\mathrm dy\\
\text{Frauenthurm}&173&33&50{,}54&+10{,}80\mathrm dx+95{,}78\mathrm dy\\
\text{Friedrichsberg}&92&56&39{,}46&+26{,}07\mathrm dx+\phantom01{,}34\mathrm dy\\
\text{Erlösersthurm}&271&29&25{,}38&-51{,}79\mathrm dx-\phantom01{,}35\mathrm dy\\
\text{Friedrichsthurm}&274&45&41{,}39&-76{,}56\mathrm dx-\phantom06{,}38\mathrm dy.
\end{array}
\]
Der berechnete Winkel Friedrichsberg---Petri ist daher
\[
73^\circ34'3''{,}10-6{,}15\mathrm dx+81{,}70\mathrm dy,
\]
was im Vergleich mit dem beobachteten Winkel die Gleichung
\[
-79{,}70-\phantom06{,}15\mathrm dx+\phantom081{,}70\mathrm dy=0
\]
ergibt. Ebenso erhält man die fünf anderen Gleichungen
\[
\begin{array}{r@{\;}r@{\;}r@{\;}l}
+69{,}82&-71{,}71\mathrm dx&-84{,}39\mathrm dy&=0\\
+9{,}08&+77{,}86\mathrm dx&+2{,}69\mathrm dy&=0\\
+0{,}28&-15{,}27\mathrm dx&+94{,}44\mathrm dy&=0\\
+0{,}05&-87{,}36\mathrm dx&-102{,}16\mathrm dy&=0\\
-3{,}43&+102{,}63\mathrm dx&+7{,}72\mathrm dy&=0.
\end{array}
\]
\clearpage
\noindent\mbox{}\hfill\textsc{Trigonometrische Punktbestimmung.}\hfill235\par\medskip
Aus der Verbindung dieser sechs Gleichungen erhält man, wenn man den Beobachtungen gleiche Zuverlässigkeit beimisst, die beiden Normalgleichungen
\[
\begin{aligned}
+29640\mathrm dx+14033\mathrm dy&=+\phantom04170\\
+14033\mathrm dx+33219\mathrm dy&=+12384,
\end{aligned}
\]
und daraus die Werte
\[
\mathrm dx=-0{,}04,\qquad\mathrm dy=+0{,}39,
\]
oder die verbesserten Koordinaten der Holkensbastion
\[
+2836{,}40\quad\text{und}\quad+444{,}72.
\]
Die nach dem Einsetzen dieser Werte von $\mathrm dx$ und $\mathrm dy$ zwischen den berechneten und beobachteten Winkeln verbleibenden Unterschiede sind noch viel zu groß, um den Messungen zugeschrieben werden zu können. Sie zeigen, wie oben bemerkt, dass die Koordinaten der bekannten Punkte nicht auf Zehntel eines Fußes zuverlässig waren, weshalb freilich auch die gefundene Verbesserung selbst diesmal etwas zweifelhaft bleibt.

Die dieser Rechnung zugrunde gelegten Näherungskoordinaten der Holkensbastion wurden mit der \textls[100]{direkten} Methode aus dem vierten und fünften der obigen Winkel berechnet. Obwohl diese direkte Methode als ein ziemlich erschöpfend behandelter Gegenstand anzusehen ist, führe ich sie der Vollständigkeit halber hier noch in der Form an, in der ich sie anzuwenden pflege.

Es seien $a$, $b$ die Koordinaten des ersten bekannten Punkts (man wählt ihn aus den drei bekannten nach Belieben). Die Koordinaten des zweiten seien in die Form
\[
a+R\cos E,\qquad b+R\sin E
\]
gebracht, und die des dritten in dieselbe:
\[
a+R'\cos E',\qquad b+R'\sin E'.
\]
Die gesuchten Koordinaten des Beobachtungspunkts bezeichne man durch
\[
a+\rho\cos\varepsilon,\qquad b+\rho\sin\varepsilon.
\]
Ferner sei der hier beobachtete Winkel zwischen dem ersten und zweiten
\vfill\noindent\hfill30\textsuperscript{$\ast$}\hspace*{2cm}

\clearpage
\noindent236\hfill\textsc{Trigonometrische Punktbestimmung.}\hfill\mbox{}\par\medskip
\noindent Punkt $=M$, der zwischen dem ersten und dritten $=M'$. Ich setze voraus, dass diese Winkel von links nach rechts genommen und, sofern sie dabei mehr als $180^\circ$ betragen haben, zunächst um $180^\circ$ vermindert worden sind. Das heißt, wenn ein in umgekehrter Reihenfolge genommener Winkel unter $180^\circ$ lag, wurde stattdessen sein Ergänzungswinkel zu $180^\circ$ genommen\textsuperscript{*)}. Ferner setze ich
\[
\begin{array}{rcl@{\qquad}rcl}
\frac R{\sin M}&=&n,&\frac{R'}{\sin M'}&=&n'\\[5pt]
E-M&=&N,&E'-M'&=&N'
\end{array}
\]
(wobei nötigenfalls vorher $360^\circ$ addiert wird).

Dies vorausgesetzt, hat man die beiden Gleichungen
\[
\rho=n\sin(\varepsilon-N),\qquad\rho=n'\sin(\varepsilon-N'),
\]
die, wenn man sie so schreibt,
\[
\frac1n=\frac1\rho\sin(\varepsilon-N),\qquad\frac1{n'}=\frac1\rho\sin(\varepsilon-N'),
\]
unter die Aufgabe Theor. Mot. C. C. p.~82 [**)] fallen. Eine der dort gegebenen Lösungen führt zu folgender Regel:

Ich nehme an, dass $n'$ größer als $n$ ist oder wenigstens ebenso groß. Das ist zulässig, da es beliebig ist, welchen Punkt man als den zweiten oder dritten betrachtet. Es sei
\[
\begin{gathered}
\frac n{n'}=\operatorname{tang}\zeta\\[5pt]
\frac{\operatorname{tang}\frac12(N'-N)}{\operatorname{tang}(45^\circ-\zeta)}=\operatorname{tang}\psi.
\end{gathered}
\]
Sodann wird
\[
\varepsilon=\tfrac12(N+N')+\psi,
\]
und nachdem $\varepsilon$ gefunden ist, wird $\rho$ nach einer der obigen Formeln oder besser nach beiden berechnet.

In unserem Beispiel haben wir den Frauenthurm als ersten, Friedrichsberg vorläufig als zweiten und den Friedrichsthurm als dritten Punkt betrachtet:
\vfill
\noindent\rule{4cm}{.4pt}\par
{\footnotesize
*) Damit sollen die folgenden Größen $n$, $n'$ stets positiv sein, sodass man weniger auf die algebraischen Vorzeichen achten muss.\par
[**) Band VII, Seite 100.]\par}

\clearpage
\noindent\mbox{}\hfill\textsc{Trigonometrische Punktbestimmung.}\hfill237\par\medskip
\[
\begin{array}{rcl@{\qquad}rcl}
a&=&+710{,}0&b&=&+684{,}2\\
E&=&77^\circ19'31''{,}91&E'&=&308^\circ51'45''{,}78\\
\log R&=&3{,}894\,4206&\log R'&=&3{,}573\,3549\\
M&=&99^\circ22'49''{,}20&M'&=&101^\circ11'50''{,}80\\
\multicolumn{3}{c}{\text{(gemäß obiger Anm.)}}&&&\\
N&=&337^\circ56'42''{,}71&N'&=&207^\circ39'54''{,}98\\
\log n&=&3{,}900\,2671&\log n'&=&3{,}581\,7019.
\end{array}
\]
Da hier $n>n'$ ist, vertauschen wir die Reihenfolge und setzen
\[
\begin{array}{rcl@{\qquad}rcl}
N&=&207^\circ39'54''{,}98&N'&=&337^\circ56'42''{,}71\\
\log n&=&3{,}581\,7019&\log n'&=&3{,}900\,2671.
\end{array}
\]
Danach ergeben sich ferner
\[
\zeta=25^\circ39'3''{,}49,\qquad
\psi=80^\circ45'31''{,}50,\qquad
\varepsilon=353^\circ33'50''{,}34
\]
und $\log\rho=3{,}330\,3996$, und für die Koordinaten der Holkensbastion ergeben sich $+2836{,}444$ und $+444{,}327$.
\vspace{1cm}
\begin{center}\rule{4cm}{.4pt}\end{center}

\clearpage
\noindent238\hfill\textsc{Nachlass.}\hfill\mbox{}\par
\vspace{1.5cm}
\begin{center}{\Large\textls[150]{NACHLASS.}}\end{center}
\bigskip
\begin{center}[7.]\\[5pt]
[Bestimmung der Lage des Punktes X durch Beobachtung der Winkel $\alpha$ und $\beta$ zwischen 3 gegebenen Punkten $A$, $B$, $C$.]
\end{center}
[Aus
\[
\frac{BA}{BX}.\frac{BX}{BC}.\frac{BC}{BA}=1
\]
folgt
\[
\frac{\sin XCB}{\sin BAX}=\frac{\sin C}{\sin A}=\frac{c\sin\beta}{a\sin\alpha}\,\bigg]
\]
\begin{center}
\begin{tikzpicture}[x=.75cm,y=.75cm,line width=.5pt]
\coordinate (X) at (0,0);
\coordinate (A) at (3.85,2.57);
\coordinate (B) at (7.25,.67);
\coordinate (C) at (4.68,-1.43);
\draw (X)--(A)--(B)--(C)--cycle;
\draw (X)--(B) (A)--(C);
\node[above,inner sep=2pt] at (A) {$A$};
\node[right,inner sep=2pt] at (B) {$B$};
\node[below right,inner sep=1pt] at (C) {$C$};
\node[left,inner sep=1pt] at (X) {$X$};
\node at (1.22,.40) {$\alpha$};
\node at (1.78,-.19) {$\beta$};
\node at (3.65,1.00) {$b$};
\node at (5.75,1.84) {$c$};
\node at (5.95,1.00) {$\omega$};
\node at (6.12,-.66) {$a$};
\end{tikzpicture}
\end{center}
[Setzt man
\[
\begin{gathered}
180^\circ-A=]\ \alpha+\omega=\lambda,\qquad [C=360^\circ-(A+\varepsilon),]\\
\alpha+\beta+B=\varepsilon\\[5pt]
\operatorname{tang}\varphi=\sqrt{\frac{c\sin\beta}{a\sin\alpha\cos\varepsilon}},
\end{gathered}
\]
dann ist
\[
\begin{gathered}
\operatorname{tang}\lambda=\operatorname{tang}\varepsilon\cos\varphi^2,\\
BX=\frac{c\sin\lambda}{\sin\alpha}.
\end{gathered}
\]
\clearpage
\noindent\mbox{}\hfill\textsc{Trigonometrische Punktbestimmung.}\hfill239\par\medskip
\begin{center}[8.]\\[5pt]Orientierung des Messtisches.\rlap{\hspace{.12em}\raisebox{1.15ex}{\scriptsize,}}\end{center}
Drei Orte $A$, $B$, $C$ sind auf dem M[ess]t[isch] durch $a$, $b$, $c$ dargestellt. Die geraden Linien $Aa$, $Bb$, $Cc$ schneiden einander in den Punkten $\alpha$, $\beta$, $\gamma$.

Die in $b$ auf $ab$ und in $\gamma$ auf $a\gamma$ errichteten Senkrechten schneiden einander in $e$. Die Senkrechten in $c$ auf $ac$ und in $\beta$ auf $a\beta$ schneiden einander in $f$. Man verbinde $e$ und $f$ und fälle darauf von $a$ aus das Lot $aM$. Damit ist $M$ der Standpunkt auf dem Messtisch.
\bigskip
\begin{center}[9.]\\[5pt]Aufgabe der praktischen Geometrie.\end{center}
$A$, $B$, $C$, $D$ sind vier Punkte in einer horizontalen Ebene. $B$, $C$, $D$ liegen auf einer Geraden und
\[
BC=CD.
\]
Es seien die Azimute der Linien
\[
\begin{array}{l@{\;}l}
DB\ .\ .\ .\ .&f\\
AB\ .\ .\ .\ .&f+g-\delta\\
AC\ .\ .\ .\ .&f+g-x\\
AD\ .\ .\ .\ .&f+g+\delta.
\end{array}
\]
\begin{center}
\begin{tikzpicture}[x=.65cm,y=.65cm,line width=.5pt]
\coordinate (B) at (0,0);
\coordinate (D) at (5.35,4.25);
\coordinate (C) at (2.675,2.125);
\coordinate (A) at (8.75,-1.05);
\draw (B)--(D)--(A)--cycle;
\draw (C)--(A);
\draw[->,>=stealth] (5.35,5.15)--(5.35,-4.65);
\draw[->,>=stealth] (8.75,-.42)--(8.75,-4.7);
\node[left,inner sep=2pt] at (B) {$B$};
\node[above left,inner sep=1pt] at (C) {$C$};
\node[above right,inner sep=2pt] at (D) {$D$};
\node[right,inner sep=2pt] at (A) {$A$};
\node at (1.35,.39) {$g-\delta$};
\node at (4.92,3.55) {$f$};
\node at (7.04,.57) {$\delta+x$};
\node at (6.55,-.44) {$\delta-x$};
\node at (7.52,-1.83) {$f+g-\delta$};
\end{tikzpicture}
\end{center}

\clearpage
\noindent240\hfill\textsc{Bemerkungen.}\hfill\mbox{}\par\medskip
\[
\bigg[\frac{AC}{BC}=\frac{AC}{CD}\quad\text{oder}\quad
\frac{\sin(g-\delta)}{\sin(\delta-x)}=\frac{\sin(g+\delta)}{\sin(\delta+x)}.\bigg]
\]
Sodann ist
\[
\begin{gathered}
\operatorname{tang}x=\frac{\operatorname{tang}\delta^2}{\operatorname{tang}g},\\[6pt]
\sin x=\frac{\sin\delta^2\cos(g-x)}{\sin g},
\end{gathered}
\]
oder näherungsweise
\[
x=206265''\sin\delta^2\operatorname{cotang}g.
\]
\bigskip
\begin{center}\rule{3cm}{.4pt}\\[6pt]\textsc{Bemerkungen.}\end{center}
\begingroup\footnotesize
Die Notizen [1] und [9], [3] und [4] sowie [8] wurden 3 verschiedenen Notizbüchern entnommen. [2] und [7] sind auf den letzten Seiten von Logarithmentafeln eingetragen. [5] stammt von einem Rechenblatt zur hannoverschen Gradmessung.

Die Formeln des Art.~[2], die auch in Art.~[3] verwendet werden, lassen sich wie folgt ableiten. Es seien $x$, $y$ die Koordinaten des zu bestimmenden Punktes, $x_0$, $y_0$ die Koordinaten seiner Näherungslage, $a$, $b$, $a'$, $b'$, $a''$, $b''$ die Koordinaten der Beobachtungsplätze und $r$, $r'$, $r''$ die Entfernungen dieser Plätze vom Punkt $(x_0,y_0)$. Dann erhält man durch Differenzieren der Gleichung
\[
\operatorname{tang}(A+\alpha)=\frac{y_0-b}{x_0-a},
\]
indem man $\mathrm dx_0=x-x_0$, $\mathrm dy_0=y-y_0$, $A+\alpha+\mathrm d(A+\alpha)=A+\delta A$ setzt, die Fehlergleichung:
\[
\delta A-\alpha=-\sin A.\frac{x-x_0}{r}+\cos A.\frac{y-y_0}{r}.
\]
Ebenso ergibt sich
\[
\delta A'-\alpha'=-\sin A'.\frac{x-x_0}{r'}+\cos A'.\frac{y-y_0}{r'}
\]
und
\[
\delta A''-\alpha''=-\sin A''.\frac{x-x_0}{r''}+\cos A''.\frac{y-y_0}{r''}.
\]
Eliminiert man $x-x_0$, $y-y_0$, so erhält man die Bedingungsgleichung:
\[
r\sin(A'-A'').(\delta A-\alpha)+r'\sin(A''-A).(\delta A'-\alpha')+r''\sin(A-A').(\delta A''-\alpha'')=0
\]
oder
\[
l.\delta A+l'.\delta A'+l''.\delta A''=l\alpha+l'\alpha'+l''\alpha''.
\]
Macht man nun mit Rücksicht hierauf
\[
g.\delta A^2+g'.\delta A'^2+g''.\delta A''^2\quad\text{zum Minimum},
\]
so wird
\par\endgroup

\clearpage
\noindent\mbox{}\hfill\textsc{Trigonometrische Punktbestimmung.}\hfill241\par\medskip
\begingroup\footnotesize
\[
\delta A=\frac{lk}{g},\qquad\delta A'=\frac{l'k}{g'},\qquad\delta A''=\frac{l''k}{g''};
\]
\[
k=\frac{l\alpha+l'\alpha'+l''\alpha''}{\dfrac{ll}{g}+\dfrac{l'l'}{g'}+\dfrac{l''l''}{g''}}.
\]
Danach ist
\[
y-b=(x-a)\operatorname{tang}(A+\delta A)=(x-a)\operatorname{tang}A+\frac{r.\delta A}{\cos A}
=(x-a)\operatorname{tang}A+\frac{rlk}{g\cos A}.
\]
In dem Zahlenbeispiel unter [3] sind einige kleine Fehler berichtigt worden. Dadurch weichen die hier erhaltenen Koordinatenwerte für York etwas von den im Koordinatenverzeichnis, Band IV, S.~436, angegebenen Werten ab.

Ebenso ist im Beispiel für das Vorwärtseinschneiden unter [5] ein kleines Versehen berichtigt worden. Die an den Festpunkten beobachteten Azimute und die Koordinaten sind auch in den »Abrissen u.\,s.\,w.«, Band IV, S.~454, 456 und 457, angegeben.

Zur Bestimmung von Nebenpunkten wandten \textsc{Gauss} und die ihm zugeteilten Offiziere gewöhnlich das Verfahren des Art.~[5] an. Die Rechnungen dafür führte jedoch fast ausschließlich \textsc{Gauss} in der angegebenen Weise aus. Im Arbeitsbericht für 1830 an das hannoversche Ministerium heißt es: »Bei der hiesigen trigonometrischen Vermessung habe ich bisher diesen Teil des Geschäfts [Auswertung der Messungen zur Gewinnung der Ergebnisse] ganz allein auf mich genommen. Meine Berichte über die Arbeiten von 1828 und 1829 geben eine Übersicht über den Umfang dessen, was in diesen Jahren geleistet wurde. Ohne hier auf ausführliche Einzelheiten einzugehen, muss ich doch erwähnen, dass mir die Auswertung nur dadurch möglich geworden ist, dass ich ihr meine \textls[100]{ganze} von meinen unmittelbaren Dienstgeschäften verbliebene Zeit gewidmet habe.« Und in dem am 8.~Februar 1838 erstatteten Bericht an das Ministerium sagt \textsc{Gauss}: »Zu einer trigonometrischen Messung sind zwei ganz verschiedene Arten von Arbeiten erforderlich: die Ausführung der Messungen an den betreffenden Orten im Feld und ihre Auswertung zur Gewinnung der Ergebnisse durch Kombination und Rechnung im Zimmer. Den zweiten Teil des Geschäfts habe ich bisher ganz auf mich selbst genommen.« Nur zwei Monate des Winters 1830/31 hat ihn sein Sohn, der Leutnant J.~\textsc{Gauss}, dabei unterstützt. In den letzten Jahren der hannoverschen Landesvermessung scheint auch Professor \textsc{Goldschmidt} geholfen zu haben. Einem von ihm ausgearbeiteten »geodätischen Calcül nach \textsc{Gauss}« aus dem Jahre 1835, der eine »kurze Darstellung nach privaten Mitteilungen von \textsc{Gauss}« bieten will, sind die nachstehenden Ausführungen entnommen:

»Bei der Festlegung der Nebenpunkte fangen wir damit an, diejenigen zu bestimmen, die sich allein aus den Punkten der Hauptdreiecke \textls[100]{genau} bestimmen lassen, sodass 1) die Richtungen sich nicht unter zu spitzen Winkeln schneiden und 2) man gewiss ist, dass die angeführten Azimute sich wirklich auf den fraglichen Punkt beziehen, da bei ausgedehnten Arbeiten leider nur zu häufig Namen verwechselt werden. Hat man den Punkt jedoch aus mehr als 2 Hauptpunkten bestimmt oder auf dem Punkt selbst gemessen, so kann eine solche Verwechslung kaum vorkommen. So legt man nun diese Nebenpunkte fest, indem man für genaue Ergebnisse sowohl alle Punkte der Hauptdreiecke als auch die nach und von anderen bereits bestimmten Nebenpunkten gemachten Schnitte heranzieht. Dabei entstehen 3 unbekannte Größen, die Koordinaten des Punkts und die dortige Orientierung. Man berechnet diese Elemente nun auch für die übrigen Nebenpunkte. Sollte es später für ratsam gehalten werden, neue Nebenpunkte einzuführen, weil es bei der anfänglichen Planung vielleicht übersehen wurde, dass ihre Einführung ratsam wäre, so braucht man sich doch nicht zu denjenigen Stationen zu begeben, von denen aus die neuen
\par\endgroup
\vfill\noindent{\small IX.}\hfill31\hspace*{2cm}
\endgroup

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 242}\hfill{\small\textbf{BEMERKUNGEN.\quad TRIGONOMETRISCHE PUNKTBESTIMMUNG.}}\hfill\null\par\medskip

{\small
\noindent Punkte geschnitten werden könnten. Es genügt, von diesen Punkten aus andere Punkte einzuschneiden, die bereits festgelegt sind. Es müssen jedoch mindestens 3 sein. Hat man 4 geschnitten, so hat man eine Kontrolle. Stimmen diese 4 jedoch nicht überein, was ebenfalls nicht selten ist, da es leicht zu einer Verwechslung kommen kann, so weiß man nicht, wo der Fehler liegt. Deshalb ist es besser, 5 oder mehr einzuschneiden. . . . . Überhaupt kann man nicht nachdrücklich genug empfehlen, jeden Punkt so oft wie irgend möglich einzuschneiden, selbst wenn man die Schnitte nicht nach der Methode der kleinsten Quadrate vereinigen will. Auf diese Weise ist man vor Fehlern geschützt, und auch ein Punkt, der weder Haupt- noch Nebenpunkt ist, kann, sobald er genau bestimmt ist, häufig dazu dienen, die Identität eines anderen Punkts festzustellen. Hat man nun auch für die Nebenpunkte die Koordinaten berechnet, so geht man zur Bestimmung der übrigen eingeschnittenen Punkte über. \textsc{Gauss} führt darüber, nachdem alle\\
\makebox[0pt][r]{.\enspace}Rechnungen abgeschlossen sind, das folgende Protokoll.
\[
 \overbrace{\text{\textls[120]{Krückeberg}}}^{A}
 \quad\overbrace{-71364{,}939\qquad+45842{,}386}^{B}
\]
\[
\begin{array}{@{}l@{\qquad}r@{\qquad}r@{\qquad}r@{\;}r@{\;}r@{\qquad}r@{}}
 \multicolumn{1}{c}{a}&\multicolumn{1}{c}{b}&\multicolumn{1}{c}{c}&
 \multicolumn{3}{c}{d}&\multicolumn{1}{c@{}}{e}\\
 \text{Süntel}&-70637{,}258&+37481{,}447&94^\circ&58'&27''{,}964&-0{,}885\\
 \text{Klütberg}&-63179{,}059&+41387{,}660&151&26&44{,}009&-1{,}553\\
 \text{Wittekindstein}&-80356{,}285&+71875{,}835&289&3&13{,}703&-0{,}329\\
 \text{Pagenburg}&-75427{,}470&+50454{,}707&311&22&31{,}882&+0{,}448\\
 \hline
 \multicolumn{7}{c@{}}{\text{\textls[120]{Sachsenhagen, Schloss}}\;-96486{,}713\qquad+46075{,}741}\\
 \text{Wittekindstein}&-80356{,}285&+71875{,}835&237&59&11{,}516&\\
 \text{Bergkirchen}&-99061{,}252&+47440{,}144&332&4&3{,}954.&\\
 \hline
\end{array}
\]

\(A\) ist der Ort, dessen Koordinaten bestimmt werden. Diese Koordinaten sind unter \(B\) angegeben. Unter \(a\) stehen die Namen der Orte, von denen aus \(A\) bestimmt wurde, unter \(b,c\) ihre Koordinaten, unter \(d\) das beobachtete Azimut und unter \(e\) die Differenz zwischen dem aus den Koordinaten berechneten und dem beobachteten Azimut. Diese Spalte fällt also weg, wenn wir \textls[120]{nicht mehr} Daten haben, als zur Bestimmung des fraglichen Punkts nötig sind. Die einzelnen in diesem Protokoll erfassten Punkte werden nicht eigens geordnet. Man lässt jedoch am besten etwas Platz frei, um spätere Bemerkungen und Schnitte, die man erst nach der Berechnung und Eintragung gefunden hat, nachzutragen. Im Übrigen trägt man die Punkte in der Reihenfolge in dieses Protokoll ein, in der man sie berechnet hat. In den Tabellen markiert man die Schnitte, die bereits für die Berechnung verwendet wurden, damit man leichter sieht, welche Schnitte noch nicht bearbeitet sind.«

Im Nachlass ist noch eine große Anzahl solcher Protokolle vorhanden. Im Arbeitsbericht für 1844 sagt \textsc{Gauss}: »Die Ergebnisse [Koordinaten] wurden jedes Jahr nach der Verarbeitung der Messungen in Verzeichnisse eingetragen. Es sind sechzehn solcher Teilverzeichnisse vorhanden, die zusammen etwas über 3000 Bestimmungen enthalten. Die Anzahl der Punkte selbst dürfte jedoch um etwa ein Siebtel geringer sein, da viele Punkte, die in einem späteren Jahr nach dem Hinzukommen neuer Daten genauer oder zuverlässiger bestimmt werden konnten, in mehr als einem Verzeichnis auftreten. . . . . Für größere Sicherheit und bequemere Nutzung habe ich jetzt begonnen, die Teilverzeichnisse in einem einzigen zusammenzuführen, das demnach etwa 2600 Punkte enthalten wird.« (Band IV, S. 413).

In Art. 6 des Abdrucks der aus den Astr. Nachr. übernommenen Abhandlung wurden mehrere Druck- und Rechenfehler berichtigt.\hfill\textsc{Krüger.}\par
\begin{center}\rule{4cm}{.4pt}\end{center}
}

\par\clearpage

\thispagestyle{empty}
\vspace*{.23\textheight}
{\centering
{\LARGE AUSGLEICHUNG\par}
\medskip
{\LARGE\bfseries EINFACHER FIGUREN.\par}
}
\vfill
\noindent\hfill31\textsuperscript{*}\hspace*{.15\linewidth}\par
\vspace*{.14\textheight}

\par\clearpage

\null\thispagestyle{empty}

\par\clearpage

\thispagestyle{empty}
\vspace*{3\baselineskip}
{\centering\Large\bfseries NACHLASS UND BRIEFWECHSEL.\par}
\vspace{3\baselineskip}
{\centering
[1.]\par\smallskip
Ausgleichung eines Vierecks.\par}
\begin{flushleft}
\hspace*{1.8em}\(0,1,2,3\) . . . die vier Punkte\\
\hspace*{1.8em}\(01\) . . . . . . . . sowohl Länge als Richtung der Linie \(01\)\\
\hspace*{1.8em}\(C^{01}\) usw. sind Ausgleichungen, durch die alles miteinander vereinbar wird,
\end{flushleft}
\[
 C^{01}=\left[\tfrac12(C^{01}+C^{10})+\tfrac12(C^{01}-C^{10})=\right]S^{01}+D^{01},
\]
\noindent wo
\[
 S^{01}=S^{10},\qquad D^{01}=-D^{10};
\]
{\centering usw.\par}

[Man setze]
\[
 \log\operatorname{hyp}
 \frac{\sin(30-31)\sin(10-12)\sin(20-23)}
      {\sin(32-30)\sin(13-10)\sin(21-20)}
 =\lambda^0
\]
\[
\begin{array}{@{}r@{\;=\;}l@{}}
 12\,.\,13\,.\sin(12-13)&T^0\\
 02\,.\,03\,.\sin(03-02)&T'\\
 03\,.\,13\,.\sin(30-31)&T''\\
 02\,.\,12\,.\sin(21-20)&T'''.
\end{array}
\]

Hier bezeichnen \(T^0,T',T'',T'''\) die doppelten Flächeninhalte der vier Dreiecke. Man beachte, dass immer zwei Vertauschungen zugleich vorgenommen werden müssen. So entsteht \(T'\) aus \(T^0\), wenn man \(0\) mit \(1\) und \(2\) mit \(3\) vertauscht. Es gilt [da \(T^0\) und \(T''\) das entgegengesetzte Vorzeichen von \(T'\) und \(T'''\) haben]
\[
 0=T^0+T'+T''+T'''.
\]
Ebenso entstehen \(\lambda',\lambda'',\lambda'''\) aus \(\lambda^0\).

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 246}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

Man hat dann
\[
\resizebox{\linewidth}{!}{\(\begin{aligned}
 {[}0={}&\lambda^0+\frac{\sin(13-12)}{\sin(10-12)\sin(13-10)}C^{10}
 -\operatorname{cotang}(10-12)\,.\,C^{12}
 -\operatorname{cotang}(13-10)\,.\,C^{13}\\
 &+\frac{\sin(21-23)}{\sin(20-23)\sin(21-20)}C^{20}
 -\operatorname{cotang}(21-20)\,.\,C^{21}
 -\operatorname{cotang}(20-23)\,.\,C^{23}\\
 &+\frac{\sin(32-31)}{\sin(30-31)\sin(32-30)}C^{30}
 -\operatorname{cotang}(30-31)\,.\,C^{31}
 -\operatorname{cotang}(32-30)\,.\,C^{32}
\end{aligned}\)}
\]
\noindent oder
\[
\begin{aligned}
 0={}&\lambda^0-\frac{01^2\,.\,T^0}{T''T'''}C^{10}
 -\tfrac12\frac{01^2+12^2-02^2}{T'''}C^{12}
 -\tfrac12\frac{01^2+13^2-03^2}{T''}C^{13}\\
 &-\frac{02^2\,.\,T^0}{T'T'''}C^{20}
 -\tfrac12\frac{02^2+12^2-01^2}{T'''}C^{21}
 -\tfrac12\frac{02^2+23^2-03^2}{T'}C^{23}\\
 &-\frac{03^2\,.\,T^0}{T'T''}C^{30}
 -\tfrac12\frac{03^2+13^2-01^2}{T''}C^{31}
 -\tfrac12\frac{03^2+23^2-02^2}{T'}C^{32}
\end{aligned}
\]
\noindent oder]
\[
\begin{array}{@{}r@{\;}r@{\;}l@{}}
 -T'T''T'''\lambda^0={}&-T^0T'\,.\,01^2\,.\,S^{01}&+T^0T'\,.\,01^2\,.\,D^{01}\\
 &-T^0T''\,.\,02^2\,.\,S^{02}&+T^0T''\,.\,02^2\,.\,D^{02}\\
 &-T^0T'''\,.\,03^2\,.\,S^{03}&+T^0T'''\,.\,03^2\,.\,D^{03}\\
 &-T'T'''\,.\,13^2\,.\,S^{13}&+T'T'''\,.\,(03^2-01^2)D^{13}\\
 &-T'T''\,.\,12^2\,.\,S^{21}&+T'T''\,.\,(01^2-02^2)D^{21}\\
 &-T''T'''\,.\,23^2\,.\,S^{32}&+T''T'''\,.\,(02^2-03^2)D^{32}\\
 =&\Sigma^0&+\qquad\Delta^0.
\end{array}
\]

\(\Sigma',\Sigma'',\Sigma'''\) sind identisch gleich \(\Sigma^0\). \(\lambda^0,\lambda',\lambda'',\lambda'''\) sind proportional zu \(T^0,T',T'',T'''\), wenn die Winkelsummen schon ausgeglichen sind. Dagegen müssen \(\Delta',\Delta'',\Delta'''\) zahlenmäßig gleich \(\Delta^0\) werden, wenn diese Ausgleichung beibehalten wird. In symmetrischer Form lautet dieser Wert
\[
\begin{aligned}
 \tfrac14(\Delta^0+\Delta'+\Delta''+\Delta''')=\tfrac14\bigl\{&
 T^0T'D^{01}(12^2+13^2-02^2-03^2)\\
 &+T^0T''D^{02}(12^2+23^2-01^2-03^2)\\
 &+T^0T'''D^{03}(13^2+23^2-01^2-02^2)\\
 &+T'T'''D^{13}(03^2+23^2-01^2-12^2)\\
 &+T'T''D^{21}(01^2+13^2-02^2-23^2)\\
 &+T''T'''D^{32}(02^2+12^2-03^2-13^2)\bigr\}.
\end{aligned}
\]

Jeden Ausdruck \(\Delta=H^{01}D^{01}+H^{02}D^{02}+\cdots\) bringt man in die Form, in der die Summe der Quadrate der Koeffizienten minimal wird, indem man

\par\clearpage
\noindent\null\hfill{\small\textbf{AUSGLEICHUNG EINFACHER FIGUREN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 247}\par\medskip

\noindent schreibt
\[
\begin{array}{@{}l@{\;}l@{\;}l@{}}
 \text{anstatt}&
 H^{01}\,.\,.\,.\,.\,.\,.\,.\,.&
 \tfrac14(2H^{01}-H^{20}-H^{30}+H^{21}+H^{31})\\
 \text{\quad»}&
 H^{02}\,.\,.\,.\,.\,.\,.\,.\,.&
 \tfrac14(2H^{02}-H^{10}-H^{30}+H^{12}+H^{32})\\
 \multicolumn{3}{c@{}}{\text{usw.,}}
\end{array}
\]
\noindent wo \(H^{\alpha\beta}=-H^{\beta\alpha}\).

[Addiert man nämlich zum Ausdruck für \(\Delta^0\) die 3 Winkelgleichungen, die \(T',T'',T'''\) entsprechen und bereits ausgeglichen sein sollen, nachdem man sie mit den Faktoren \(\tfrac12\mu_1,\tfrac12\mu_2,\tfrac12\mu_3\) multipliziert hat, so ändert sich \(\Delta^0\) nicht. (Die Konstante \(\lambda^0\) muss natürlich jetzt auch mit den Werten berechnet sein, die sich aus der Ausgleichung der Winkelgleichungen ergeben haben). Daher gilt auch, da die Winkelgleichungen nun lauten
\[
 \resizebox{\linewidth}{!}{\(0=-C^{02}+C^{03}-C^{23}+C^{20}-C^{30}+C^{32}
 =2(-D^{02}+D^{03}+D^{32}),\ \text{usw.:}\)}
\]
\[
\begin{aligned}
 \Delta^0={}&H^{01}D^{01}+H^{02}D^{02}+H^{03}D^{03}
             +H^{13}D^{13}+H^{21}D^{21}+H^{32}D^{32}\\
 &+\mu_1(-D^{02}+D^{03}+D^{32})+\mu_2(-D^{01}+D^{03}-D^{13})\\
 &\hspace{3.3em}+\mu_3(-D^{01}+D^{02}+D^{21}).
\end{aligned}
\]

Bestimmt man nun \(\mu_1,\mu_2,\mu_3\) so, dass die Summe der Quadrate der Koeffizienten von \(D^{01},D^{02}\) usw. minimal wird, so erhält man
\[
\begin{array}{@{}r@{\;}r@{\;}r@{\;=\;}l@{}}
 3\mu_1&+\mu_2&-\mu_3&H^{02}-H^{03}-H^{32}\\
 \mu_1&+3\mu_2&+\mu_3&H^{01}-H^{03}+H^{13}\\
 -\mu_1&+\mu_2&+3\mu_3&H^{01}-H^{02}-H^{21},
\end{array}
\]
\noindent also
\[
\begin{array}{@{}r@{\;=\;}l@{}}
 \mu_1&\tfrac14(H^{02}-H^{03}-H^{13}-H^{21}-2H^{32})\\
 \mu_2&\tfrac14(H^{01}-H^{03}+2H^{13}+H^{21}+H^{32})\\
 \mu_3&\tfrac14(H^{01}-H^{02}-H^{13}-2H^{21}-H^{32});
\end{array}
\]
\noindent damit ergibt sich:
\[
\begin{array}{@{}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}l@{}}
 4\Delta^0=&(\,2H^{01}&+H^{02}&+H^{03}&-H^{13}&+H^{21}&\ast&\,)D^{01}\\
 +(&H^{01}&+2H^{02}&+H^{03}&\ast&-H^{21}&+H^{32}&)D^{02}\\
 +(&H^{01}&+H^{02}&+2H^{03}&+H^{13}&\ast&-H^{32}&)D^{03}\\
 +(&-H^{01}&\ast&+H^{03}&+2H^{13}&-H^{21}&-H^{32}&)D^{13}\\
 +(&H^{01}&-H^{02}&\ast&-H^{13}&+2H^{21}&-H^{32}&)D^{21}\\
 +(&\ast&+H^{02}&-H^{03}&-H^{13}&-H^{21}&+2H^{32}&)D^{32}.
\end{array}
\]

Dieser Ausdruck lässt sich in den folgenden umwandeln:

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 248}\hfill{\small\textbf{NACHLASS UND BRIEFWECHSEL.}}\hfill\null\par\medskip

\[
\resizebox{\linewidth}{!}{\(\begin{array}{@{}r@{}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}r@{}l@{}}
 4\Delta^0=&\{&\ast&+02^2\,.\,T^0T''&+03^2\,.\,T^0T'''&-12^2\,.\,T'T''&-13^2\,.\,T'T'''&\ast&\}D^{01}\\
 +&\{&+01^2\,.\,T^0T'&\ast&+03^2\,.\,T^0T'''&-12^2\,.\,T'T''&\ast&-23^2\,.\,T''T'''&\}D^{02}\\
 +&\{&+01^2\,.\,T^0T'&+02^2\,.\,T^0T''&\ast&\ast&-13^2\,.\,T'T'''&-23^2\,.\,T''T'''&\}D^{03}\\
 +&\{&-01^2\,.\,T^0T'&+02^2\,.\,T^0T''&\ast&\ast&-13^2\,.\,T'T'''&+23^2\,.\,T''T'''&\}D^{21}\\
 +&\{&+01^2\,.\,T^0T'&\ast&-03^2\,.\,T^0T'''&+12^2\,.\,T'T''&\ast&-23^2\,.\,T''T'''&\}D^{13}\\
 +&\{&\ast&-02^2\,.\,T^0T''&+03^2\,.\,T^0T'''&-12^2\,.\,T'T''&+13^2\,.\,T'T'''&\ast&\}D^{32}.
\end{array}\)}
\]

Zum gleichen Wert gelangt man durch die entsprechenden Entwicklungen für \(\Delta',\Delta'',\Delta'''\). Man erkennt dies auch daran, dass bei den Vertauschungen, die \(\Delta^0\) in \(\Delta',\Delta'',\Delta'''\) überführen, die rechten Seiten der obigen und der vorhergehenden Gleichung unverändert bleiben, wenn man berücksichtigt, dass \(D^{ik}=-D^{ki}\) ist. \(\Delta^0\) geht zum Beispiel in \(\Delta'\) über, wenn man \(0\) mit \(1\), \(2\) mit \(3\) und ebenso \({}^0\) mit \({}'\) und \({}''\) mit \({}'''\) vertauscht. Wenn die Winkelgleichungen des Dreiecks vor dem Aufstellen der Seitengleichungen bereits ausgeglichen waren, gilt somit
\[
 T'T''T'''\lambda^0=T^0T''T'''\lambda'=T^0T'T'''\lambda''=T^0T'T''\lambda'''
\]
\noindent oder
\[
 \frac{\lambda^0}{T^0}=\frac{\lambda'}{T'}=\frac{\lambda''}{T''}=\frac{\lambda'''}{T'''}.\biggr]
\]

\medskip
{\centering
[2.]\par\smallskip
Gleichung zwischen den Seiten und Diagonalen eines Vierecks.\par}
Zwischen den Seiten und \(T',T'',T'''\) gelten die Gleichungen
\[
\begin{aligned}
 0={}&2\,.\,01^2\,.\,T'+(01^2+02^2-12^2)T''+(01^2+03^2-13^2)T'''\\
 0={}&(01^2+02^2-12^2)T'+2\,.\,02^2\,.\,T''+(02^2+03^2-23^2)T'''\\
 0={}&(01^2+03^2-13^2)T'+(02^2+03^2-23^2)T''+2\,.\,03^2\,.\,T'''.
\end{aligned}
\]
Schreibt man diese als
\[
\begin{aligned}
 0&=AT'+cT''+bT'''\\
 0&=cT'+BT''+aT'''\\
 0&=bT'+aT''+CT''',
\end{aligned}
\]
\noindent so erhält man
\[
 ABC+2abc=aaA+bbB+ccC,
\]
\noindent die Bedingungsgleichung zwischen den sechs Seiten.

\par\clearpage
\noindent\null\hfill{\small\textbf{AUSGLEICHUNG EINFACHER FIGUREN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 249}\par\medskip

Ausmultipliziert ergibt das
\[
\begin{aligned}
 &01^2\,.\,23^2\{02^2+03^2+12^2+13^2\}-01^4\,.\,23^2-01^2\,.\,23^4\\
 +{}&02^2\,.\,13^2\{01^2+03^2+12^2+23^2\}-02^4\,.\,13^2-02^2\,.\,13^4\\
 +{}&03^2\,.\,12^2\{01^2+02^2+13^2+23^2\}-03^4\,.\,12^2-03^2\,.\,12^4\\
 ={}&01^2\,.\,02^2\,.\,12^2+01^2\,.\,03^2\,.\,13^2+02^2\,.\,03^2\,.\,23^2+12^2\,.\,13^2\,.\,23^2.
\end{aligned}
\]

\medskip
{\centering
[3.]\par\smallskip
[Über die Wahl der Bedingungsgleichung aus den Seitenverhältnissen.]\par\smallskip
\textsc{Gauss} an \textsc{Gerling}. \quad Göttingen, 11. Februar 1824.\par}

. . . . . . \textit{Zur} Prüfung des Vierecks haben Sie eine Bedingungsgleichung mit acht Faktoren. Es ist aber nur eine mit \textls[120]{sechs} nötig, die man auf 4 verschiedene Arten schreiben kann:

\begin{center}
\begin{tikzpicture}[x=.72cm,y=.72cm,line width=.6pt,font=\footnotesize\sffamily]
 \coordinate (A) at (.416,2.599);
 \coordinate (B) at (0,0);
 \coordinate (C) at (6,.01);
 \coordinate (D) at (4.934,3.117);
 \draw (A)--(B)--(C)--(D)--cycle;
 \draw (A)--(C) (B)--(D);
 \node at (-.041,2.843) {A};
 \node at (-.467,.091) {B};
 \node at (6.447,.081) {C};
 \node at (5.279,3.401) {D};
 \node at (.619,2.132) {1};
 \node at (.355,.609) {2};
 \node at (1.035,.233) {3};
 \node at (4.66,.253) {4};
 \node at (5.54,.61) {5};
 \node at (4.75,2.63) {6};
 \node at (3.71,2.64) {7};
 \node at (1.40,2.44) {8};
\end{tikzpicture}
\end{center}
\[
\GaussRightBrace{\begin{array}{@{}l@{\;=\;}l@{}}
 \sin1\,.\sin3\,.\sin(6+7)&\sin(2+3)\,.\sin6\,.\sin8\\
 \sin3\,.\sin5\,.\sin(8+1)&\sin(4+5)\,.\sin8\,.\sin2\\
 \sin5\,.\sin7\,.\sin(2+3)&\sin(6+7)\,.\sin2\,.\sin4\\
 \sin7\,.\sin1\,.\sin(4+5)&\sin(8+1)\,.\sin4\,.\sin6.
\end{array}}\quad\text{\tikz[baseline=-.55ex,x=1mm,y=1mm,line width=.4pt]{\draw (0,1.2)--(-1.25,-.6)--(1.25,-.6)--cycle;\draw (0,-1.2)--(-1.25,.6)--(1.25,.6)--cycle;}}
\]

Am günstigsten ist es, die \(1.,2.,3.\) oder \(4.\) Form zu verwenden, je nachdem, welches der Dreiecke \(ABD,ABC,BCD,ACD\) das größte ist.

Mir ist nicht ganz klar, wie Sie sich vorgestellt haben, \raisebox{.8ex}{.}\,eine gemessene Diagonalrichtung zu verwenden\textsuperscript{[*)]}. Daraus folgt ja, dass, wenn sechs Größen \(A,B,C,D,E,F\) gemessen worden wären, zwischen ihren Korrekturen die Bedingungsgleichung
\[
 \partial A-\partial B+\partial C-\partial D+\partial E-\partial F=\text{Gegebene Größe}
\]

\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) \textsc{Gerling} glaubte, noch zwei Winkelgleichungen mit jeweils null als konstantem Glied aufstellen zu müssen, wenn in einem Viereck die eine Diagonale nur von einem Ende aus beobachtet wurde.]\par}
\noindent{\small IX.}\hfill{\small 32}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 250}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip

\noindent gelten würde und nun, weil die sechste, \(F\), \textls[120]{nicht} gemessen wurde, die Bedingungsgleichung
\[
 \partial A-\partial B+\partial C-\partial D+\partial E=0
\]
\noindent gelten müsste. Eine solche Bedingungsgleichung ist jedoch völlig unzulässig, und addiert man die beiden Gleichungen, die Sie anführen, ergibt sich sogar etwas, das in direktem Widerspruch zum Übrigen steht.

Alle Diagonaleinschnitte lassen sich nur mit \textls[120]{denjenigen} Bedingungsgleichungen berücksichtigen, die sich aus Gleichungen wie den oben mit \mbox{\tikz[baseline=-.55ex,x=1mm,y=1mm,line width=.4pt]{\draw (0,1.2)--(-1.25,-.6)--(1.25,-.6)--cycle;\draw (0,-1.2)--(-1.25,.6)--(1.25,.6)--cycle;}} bezeichneten ergeben. Es macht dabei gar keinen Unterschied, ob der Einschnitt auch in Gegenrichtung beobachtet wurde oder nicht. Nur im ersten Fall kommt noch die Bedingungsgleichung hinzu, die aus der Winkelsumme des einen Dreiecks entsteht (die aus dem anderen [Dreieck] ist dann bereits implizit in den übrigen enthalten). Im anderen [Fall] entfällt diese Gleichung.

Im Übrigen wiederhole ich, dass mit der Methode, die ich für meine Messungen bevorzugt habe, alles viel einfacher ausfällt. In meinem eigenen Hauptdreieckssystem gibt es übrigens keine solche Diagonale, die nicht auch in Gegenrichtung gemessen wurde. Die wenigen dieser Art, die an den Grenzen vorkommen, wie Hohehagen—Meisner usw., und verschiedene neue Dreieckspunkte, Syk und Hohenhorn, habe ich gar nicht in das System aufgenommen. Ich habe bisher die gesamte Ausgleichung allein auf die vollständige Messung gestützt, die anderen Punkte jedoch gewissermaßen als Nebenpunkte betrachtet, in Bezug auf die die Lage meiner Hauptpunkte als absolut genau gilt. . . . . . .

\bigskip
{\centering
\textsc{Gauss} an \textsc{Gerling}. \quad Göttingen, 19. Januar 1840.\par}
\medskip

. . . . . . Die Lektüre Ihrer schönen Schrift über Ihre \(\Delta\Delta\) hat mich veranlasst, mich noch einmal etwas in die Sache hineinzudenken, und einige Bemerkungen werden vermutlich für Sie von Interesse sein. Obwohl ich Ihnen vorausgesagt hatte, dass Sie bei der Zickzackbehandlung der Bedingungsgleichungen in zwei Gruppen nur eine langsame Konvergenz erreichen würden, war ich doch etwas verwundert, dass Sie nach einem Ihrer Briefe

\par\clearpage
\noindent\null\hfill{\small\textbf{AUSGLEICHUNG EINFACHER FIGUREN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 251}\par\medskip

\noindent 15-mal alles durchgerechnet haben (nach dem Buch 13-mal. Ich weiß nicht, wie diese Abweichung zu erklären ist). In meinem eigenen Gradmessungssystem hatte ich etwa 50 Bedingungsgleichungen der zweiten und 12 der dritten Art. Hier war die Konvergenz jedoch sehr schnell, sodass schon die dritte [Rechnung] bis auf \(\frac{1}{1000}''\) stabile Ergebnisse lieferte. Das wäre freilich ohne einen besonderen Kunstgriff nicht möglich gewesen, den Sie, wie mir scheint, \textls[120]{nicht} benutzt haben. Ob ich ihn Ihnen vor 15 Jahren gezeigt habe (in einem Ihrer Briefe beziehen Sie sich auf damalige Mitteilungen), weiß ich nicht. Ich bin aber auch unsicher, ob ich ihn damals schon selbst angewandt hatte. Meine großen Ausgleichungsrechnungen habe ich, glaube ich, Anfang 1826 durchgeführt, ich habe aber nirgends einen Zeitpunkt notiert. Ich will versuchen, Ihnen eine Vorstellung davon zu geben, obwohl eine ausführliche Herleitung eine recht umfangreiche Abhandlung ergeben könnte.

Ich nehme also an, dass die Ausgleichung nach den von den Winkelsummen abhängigen Bedingungsgleichungen schon einmal durchgeführt wurde und man nun zu den Bedingungsgleichungen aus den Seitenverhältnissen übergehen will. Der Kürze halber betrachte ich nur ein Vierpunktsystem \(0\,.\,1\,.\,2\,.\,3\). Ist von den vier \(\Delta\Delta\) \(123\) das größte, so verwenden Sie die Formel \(\frac{01}{02}\,.\,\frac{02}{03}\,.\,\frac{03}{01}=1\) (hier sind \(01\) usw. Seiten, von jetzt an bezeichne ich aber mit \(01\) den \textls[120]{Winkel}, den diese Seite mit der Nulllinie in \(0\) bildet). Jene Gleichung liefert Ihnen \textls[120]{unmittelbar} eine Bedingungsgleichung zwischen \(9\) Korrekturen, denn \(\mathrm{d}01,\mathrm{d}02,\mathrm{d}03\) kommen nicht darin vor. Hätten Sie die Formel \(\frac{10}{12}\,.\,\frac{12}{13}\,.\,\frac{13}{10}=1\) verwendet, so hätten Sie eine Bedingungsgleichung zwischen \textls[120]{9 anderen} Korrekturen erhalten, denn \(\mathrm{d}10,\mathrm{d}12,\mathrm{d}13\) hätten gefehlt. Die beiden Bedingungsgleichungen sind also nicht identisch, doch kann man die eine aus der anderen ableiten, wenn man die zum Viereck gehörenden Bedingungsgleichungen der zweiten Art hinzuzieht. Hier liegt nun ein Fall vor, der häufig vorkommt und in dem ein Rat Anwendung findet, den man nicht genug loben kann. Wenn bei einer Untersuchung die Bestandteile symmetrisch vorliegen und man auf mehr als eine Weise zum Ziel kommen kann, wobei die eine ebenso gut scheint wie die andere und man sich also in der Lage von Buridans Esel befindet, dann soll man \textls[120]{keinen dieser Wege wählen}, sondern einen anderen suchen, auf dem allen Bestandteilen das gleiche Recht zukommt. Darüber lassen sich freilich keine allgemeinen Regeln geben,
\par\smallskip
\noindent\hfill{\small 32\textsuperscript{*}}\hspace*{.12\linewidth}\par

\begingroup
\clearpage
\noindent252\hfill\textsc{Briefwechsel.}\hfill\mbox{}\par\medskip
\noindent wie das zu machen ist. Im gegenwärtigen Fall muss man darauf ausgehen, die Bedingungsgleichung
\[
\alpha\mathrm d10+\beta\mathrm d12+\gamma\mathrm d13+\delta\mathrm d20+\varepsilon\mathrm d21+\zeta\mathrm d23+\eta\mathrm d30+\theta\mathrm d31+\varkappa\mathrm d32=\lambda
\]
so abzuändern, dass alle Korrekturen darin sind; das ist nun sehr leicht getan, man braucht nur
\[
\begin{aligned}
x(\mathrm d01-\mathrm d10+\mathrm d12-\mathrm d21+\mathrm d20-\mathrm d02)&=0\\
y(\mathrm d01-\mathrm d10+\mathrm d13-\mathrm d31+\mathrm d30-\mathrm d03)&=0\\
z(\mathrm d12-\mathrm d21+\mathrm d23-\mathrm d32+\mathrm d31-\mathrm d13)&=0
\end{aligned}
\]
hinzuaddieren, indem man $x$, $y$, $z$ nach Gefallen wählt. Aber so sind wir noch um nichts besser dran, wenn wir nicht wissen, wie wir wählen sollen. Ich sage: Wählt $x$, $y$, $z$ so, dass die Summe der 12 Quadrate der Koeffizienten in der entstehenden Gleichung ein Minimum bildet, also
\[
(x+y)^2+x^2+y^2+(\alpha-x-y)^2+(\beta+x+z)^2+\text{etc.}=\text{Minimum},
\]
woraus Sie $x$, $y$, $z$ mit leichter Mühe bestimmen.

Es lässt sich beweisen (freilich wird etwas künstliche Rechnung für diesen Beweis erfordert):

I. Dass man, wenn man dieses Geschäft viermal ausführte, nämlich zweitens ausgehend von $\frac{10}{12}.\allowbreak \frac{12}{13}.\allowbreak \frac{13}{10}=1$, dann von $\frac{20}{21}.\allowbreak \frac{21}{23}.\allowbreak \frac{23}{20}=1$ und viertens von $\frac{30}{31}.\allowbreak \frac{31}{32}.\allowbreak \frac{32}{30}=1$, 4 Endgleichungen erhält, die, genau besehen, untereinander identisch sind, d.\,h. die sämtlichen 13 Teile (den absoluten mitgezählt) sind in allen proportional. Der Rat, die erste, auf das größte Dreieck gegründete Entwicklung [zu nehmen], hat bloß den Zweck, alles in den größten Zahlen zu erhalten, die wirklich jeweils den Flächen der $\Delta\Delta$ $123$, $023$, $013$, $012$ proportional sind. Ich pflege übrigens zur Sicherheit alle 4 zu entwickeln.

Bei der Form \tikz[baseline=-.4ex,x=.027cm,y=.027cm]{\coordinate (a) at (0,0);\coordinate (b) at (1,10);\coordinate (c) at (13,11);\coordinate (d) at (16,0);\draw[line width=.8pt] (a)--(b)--(c)--(d)--cycle;\draw[line width=.3pt] (a)--(c) (b)--(d);} geben zwei zueinander addiert dieselbe Summe wie die beiden anderen; bei der Form \tikz[baseline=-.4ex,x=.027cm,y=.027cm]{\coordinate (a) at (0,0);\coordinate (b) at (8,11);\coordinate (c) at (20,0);\coordinate (o) at (8,5);\coordinate (t) at (8,8.2);\draw[line width=.8pt] (a)--(b)--(c)--cycle;\draw[line width=.3pt] (a)--(o)--(t) (o)--(c);} ist eine die Summe der drei anderen. Ich addiere alle 4, natürlich so gefasst, dass eine \textls[100]{absolute} Addition stattfindet.

So wird deutlich, dass der Symmetrie ihr volles Recht widerfahren ist. Übrigens lässt sich die Arbeit hierbei noch abkürzen. Darauf gehe ich nicht ein, da sie im Vergleich zum ganzen Geschäft jedenfalls ganz unbedeutend ist.

\clearpage
\noindent\mbox{}\hfill\textsc{Ausgleichung einfacher Figuren.}\hfill253\par\medskip
II. Aber es geht nicht bloß um die Symmetrie. Existierte nur ein solches Viereck, so würde man hier den großen Vorteil gewinnen, dass die Ausgleichung in dieser Form die Ausgleichung der 4 (von denen nur 3 voneinander unabhängig sind) Bedingungsgleichungen [der 2. Art], die dieses Viereck darbietet, gar nicht stört. Gibt es mehrere solche Vierecke, die voneinander getrennt sind (keine Seite gemeinsam haben), wie es in meinem System mehrfach der Fall war, so bleibt derselbe Vorteil für alle diese bestehen. Es werden dann immer nur die Winkelsummen in den \textls[100]{angrenzenden} $\Delta\Delta$ gestört. Aber ich bin überzeugt, dass man selbst bei einem so verschränkten System wie dem Ihren auf diesem Weg eine \textls[100]{sehr bedeutend schnellere} Ausgleichung erreichen würde.

Ich glaube, es wird Ihnen Vergnügen machen, dieses Verfahren einmal auch nur auf eines Ihrer Vierecke anzuwenden. Bei 5-Ecken, 6-Ecken usw. ist es übrigens ganz analog.

Ich hatte dieses Verfahren wirklich beinahe vergessen, sodass ich es erst beim Durchsehen alter Rechnungen von 1826 wiederfand. Denn bei den späteren $\Delta\Delta$, wie auch dieses Jahr bei den Messungen im Bremischen, gehe ich etwas anders vor, da sie den großen Zeitaufwand nicht verdienen. Ich gleiche zunächst nur die Winkelsummen genau aus, worin ich eine solche Fertigkeit habe, dass ich z.\,B. für die sehr verschränkte Bremer Messung nur eine Stunde brauche. Dann gehe ich zu den Bedingungsgleichungen der 3. Art (Seitenverhältnisse) über. Ich behandle sie so, dass sie genau erfüllt werden und jene Winkelsummen dabei überhaupt \textls[100]{nicht} wieder gestört werden. Dies ergibt zwar nicht das \textls[100]{absolute Minimum} der Quadratsumme, bleibt aber jedenfalls nicht weit dahinter zurück und bringt alles in vollkommene Übereinstimmung. Bei den westfälischen Messungen habe ich das Verfahren wohl so abgeändert, dass ich das Geschäft mehrere Male durchführte. Das lässt sich so einrichten, dass man der absoluten kleinsten Quadratsumme immer näher kommt, je öfter man es wiederholt. Es ist jedoch ganz unmöglich, dieses Verfahren in aller Kürze zu beschreiben.

\clearpage
\noindent254\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\begin{center}[4.]\\[5pt]Zur Ausgleichung der Winkel im Viereck.\end{center}
Es seien die 4 Punkte $a$, $b$, $c$, $d$;
\[
\begin{array}{rlllll}
A&\text{doppelter}&\text{Inhalt}&\text{des}&\text{Dreiecks}&bcd\\
{[}B&\text{»}&\text{»}&\text{»}&\text{»}&cda\\
C&\text{»}&\text{»}&\text{»}&\text{»}&dab\\
D&\text{»}&\text{»}&\text{»}&\text{»}&abc].
\end{array}
\]
Der Winkel $bcd$ werde mit $Ac$ bezeichnet, und so die übrigen.

Man setze
\[
\begin{aligned}
\log\tfrac{\sin Bc.\sin Cd.\sin Db}{\sin Bd.\sin Cb.\sin Dc}&=\alpha\\[4pt]
\log\tfrac{\sin Cd.\sin Da.\sin Ac}{\sin Ca.\sin Dc.\sin Ad}&=\beta\\[4pt]
\log\tfrac{\sin Da.\sin Ab.\sin Bd}{\sin Db.\sin Ad.\sin Ba}&=\gamma\\[4pt]
\llap{\raisebox{-.5ex}{\text{\tiny.}}\hspace{3.5cm}}\log\tfrac{\sin Ab.\sin Bc.\sin Ca}{\sin Ac.\sin Ba.\sin Cb}&=\delta.
\end{aligned}
\]
Man hat dann [wenn die Winkelsummen in den Dreiecken bereits ausgeglichen sind:]
\[
\frac\alpha A=\frac\beta B=\frac\gamma C=\frac\delta D=\mu,
\]
\noindent[und näherungsweise nach Art. 1, indem man die Richtungsverbesserungen $C^{01}$ und $C^{10}$ usw., die jetzt mit $\partial ab$ und $\partial ba$ usw. bezeichnet werden, gleichsetzt und gleichzeitig $A$ für $-T^0$, $B$ für $T'$, $C$ für $-T''$ und $D$ für $T'''$ schreibt,]
\[
M\mu=\frac{ab^2}{CD}.\partial ab-\frac{ac^2}{BD}.\partial ac+\frac{ad^2}{BC}.\partial ad+\frac{bc^2}{AD}.\partial bc-\frac{bd^2}{AC}.\partial bd+\frac{cd^2}{AB}.\partial cd;
\]
\[
M=\frac{206265}{k},\qquad k=\text{Modul der Briggs'schen Logarithmen}
\]
\noindent\hspace*{.7cm}$\log M=5{,}676\,6408$.
\begin{center}Beispiel.\end{center}
\begin{center}
\begin{tabular}{rcccc}
Viereck:&Deister,&Lichtenberg,&Garssen,&Falkenberg.\\
&$d$&$c$&$b$&$a$
\end{tabular}
\end{center}
[Die Ausgleichung der Winkelsummen der 4 Dreiecke des Vierecks in der Ebene hatte die folgenden Werte ergeben.]

\clearpage
\noindent\mbox{}\hfill\textsc{Ausgleichung einfacher Figuren.}\hfill255\par\medskip
\[
\setlength{\arraycolsep}{2pt}
\begin{array}{l|rrr|l|rrr|l|rrr|l|rrr}
[Ab&47^\circ&18'&46''{,}567&[Ba&34^\circ&33'&59''{,}066&[Ca&57^\circ&33'&17''{,}328&[Da&22^\circ&59'&18''{,}262\\
Ac&66&1&16{,}315&Bc&55&34&13{,}347&Cb&99&14&52{,}202&Db&146&33&38{,}770\\
Ad]&66&39&57{,}118&Bd]&89&51&47{,}587&Cd]&23&11&50{,}470&Dc]&10&27&2{,}968\\ \hline
&180&0&0{,}000&&180&0&0{,}000&&180&0&0{,}000&&180&0&0{,}000
\end{array}
\]
[Die Näherungswerte der Logarithmen der Seiten sind:
\[
\begin{array}{l@{\;}r@{\qquad}l@{\;}r}
ab\ .\ .\ .&4{,}44961&bc\ .\ .\ .&4{,}78266\\
ac\ .\ .\ .&4{,}93218&bd\ .\ .\ .&4{,}78052\\
ad\ .\ .\ .&4{,}84854&cd\ .\ .\ .&4{,}68605.
\end{array}
\]
Damit ergibt sich:]
\[
\begin{array}{l@{\;}r@{\qquad}l@{\;}r@{\qquad}l@{\;}r}
\log A=&9{,}42951&\sin Cd\ .\ .\ .&9{,}595\,3854&\sin Ca\ .\ .\ .&9{,}926\,2936\\
\log B=&9{,}53459&\sin Da\ .\ .\ .&9{,}591\,6709&\sin Dc\ .\ .\ .&9{,}258\,6170\\
\log C=&9{,}22445&\sin Ac\ .\ .\ .&9{,}960\,8017&\sin Ad\ .\ .\ .&9{,}962\,9423\\ \cline{4-4}\cline{6-6}
\log D=&8{,}97346&&9{,}147\,8580&&9{,}147\,8529
\end{array}
\]
\noindent\makebox[\linewidth][c]{\hspace{.27\linewidth}$[\beta=0{,}000\,0051]$}\par\medskip
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{l@{}r|@{\quad}l@{}r@{\quad}l@{}r@{\quad}l@{}r}
[\beta.\ .\ .\ .\ .\ &4{,}70757&[ab^2\ .\ .\ .\ &8{,}89922&[ac^2\ .\ .\ .\ .\ &\rlap{\raisebox{1.5ex}{\text{\tiny.}}}9{,}86436&[ad^2\ .\ .\ .\ .\ &9{,}69708\\
B\ .\ .\ .\ .\ &\underline{9{,}53459}&CD\ .\ .\ .\ &8{,}19791&BD\ .\ .\ .\ &8{,}50805&BC\ .\ .\ .\ .\ &8{,}75904\\ \cline{4-4}\cline{6-6}\cline{8-8}
\mu\ .\ .\ .\ .\ &5{,}17298&&0{,}70131&&1{,}35631&&0{,}93804\\[5pt]
M\ .\ .\ .\ .\ &\underline{5{,}67664}&bc^2.\ .\ .\ .\ &9{,}56532&bd^2\ .\ .\ .\ .\ &9{,}56104&cd^2\ .\ .\ .\ .\ &9{,}37210\\ 
M\mu.\ .\ ]&0{,}84962&AD\ .\ .\ ]&8{,}40297&AC\ .\ .\ ]&8{,}65396&AB\ .\ .\ .\ ]&8{,}96410\\ \cline{4-4}\cline{6-6}\cline{8-8}
&&&1{,}16235&&0{,}90708&&0{,}40800
\end{array}
\]
\[
\begin{aligned}
7''{,}073={}&5{,}027\partial ab-22{,}715\partial ac+8{,}670\partial ad+14{,}533\partial bc\\
&\hspace{5.5cm}-8{,}074\partial bd+2{,}559\partial cd.
\end{aligned}
\]
[Hieraus erhält man für die Verbesserungen
\[
\partial ab=5{,}027\varkappa,\qquad\partial ac=-22{,}715\varkappa,\quad\text{usw.,}
\]
\noindent wo
\[
899{,}35\varkappa=7{,}073,
\]
\noindent also
\[
\log\varkappa=7{,}89567-10
\]
\noindent ist.]

\clearpage
\noindent256\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\[
\begin{array}{r@{\;}c@{\;}r}
\partial ab&=&+0''{,}0395\\
\partial ac&=&-0{,}1786\\
\partial ad&=&+0{,}0682.\\
\partial bc&=&+0{,}1143\\
\partial bd&=&-0{,}0635\\
\partial cd&=&+0{,}0201.
\end{array}
\]
[Die Winkelverbesserungen sind daher
\[
\begin{aligned}
\partial Ab&=-\partial bc+\partial bd=-0''{,}178\\
\partial Ac&=-\partial cd+\partial bc=+0{,}094\\
\partial Ad&=-\partial bd+\partial cd=+0{,}084
\end{aligned}
\]
\begin{center}usw.\end{center}
Mit dem gegebenen Wert der Seite $cd$ (Lichtenberg---Deister) als Ausgangswert für die Seitenberechnung ergibt sich mithin die folgende Zusammenstellung:]
\begin{center}
\GaussNewcommand{\arraystretch}{1.08}
\begin{tabular}{|l|r@{\quad}r@{\quad}r|r|r|}
\hline
\multicolumn{1}{|c|}{[ Station}&\multicolumn{3}{c|}{Winkel}&\multicolumn{1}{c|}{$\log\sin$}&\begin{tabular}{c}Log.\\der Seiten\end{tabular} ]\\ \hline\hline
Garssen&$47^\circ$&$18'$&$46''{,}389$&$9{,}866\,3270$&$4{,}686\,0451$\\
Lichtenberg&66&1&$16{,}409$&$9{,}960\,8018$&$4{,}780\,5199$\\
Deister&66&39&$57{,}202$&$9{,}962\,9424$&$4{,}782\,6605$\\[9pt]
Falkenberg&34&33&$59{,}313$&$9{,}753\,8603$&$4{,}686\,0451$\\
Lichtenberg&55&34&$13{,}148$&$9{,}916\,3595$&$4{,}848\,5443$\\
Deister&89&51&$47{,}539$&$9{,}999\,9988$&$4{,}932\,1836$\\[9pt]
Falkenberg&57&33&$17{,}357$&$9{,}926\,2937$&$4{,}780\,5199$\\
Garssen&99&14&$52{,}305$&$9{,}994\,3182$&$4{,}848\,5444$\\
Deister&23&11&$50{,}338$&$9{,}595\,3848$&$4{,}449\,6110$\\[9pt]
Falkenberg&22&59&$18{,}044$&$9{,}591\,6698$&$4{,}782\,6605$\\
Garssen&146&33&$38{,}695$&$9{,}741\,1930$&$4{,}932\,1837$\\
Lichtenberg&10&27&$3{,}261$&$9{,}258\,6204$&$4{,}449\,6111$\\[5pt]
\end{tabular}
\end{center}

\clearpage
\noindent\mbox{}\hfill\textsc{Ausgleichung einfacher Figuren.}\hfill257\rlap{\hspace{.4em}\raisebox{1.3ex}{\tiny.}}\par\medskip
\begin{center}[5.]\hspace{.5em}.\\[5pt]Viereck zwischen 4 Punkten 1. 2. 3. 4.\end{center}
Die Bedingungsgleichung wird so gebildet: Das Produkt der Lote auf die Seite $12$ aus den Punkten $3$ und $4$ sei $p'p'$ usw. Bezeichnet man nun die Richtung der Seite $12$ mit $a$ [ihre Verbesserung mit $\mathrm da=\mathrm d12$], setzt $p'p'=A$ und verfährt ebenso bei den übrigen, so gilt:
\[
0=\frac{\mathrm da}A+\frac{\mathrm db}B+\cdots
\]
\noindent[oder]
\[
\begin{aligned}
0={}&\mathrm d12-\tfrac{\sin142\sin321}{\sin314\sin132}\,\mathrm d13+\tfrac{\sin213\sin421}{\sin314\sin142}\,\mathrm d14\\
&+\tfrac{\sin213\sin421}{\sin324\sin132}\,\mathrm d23-\tfrac{\sin214\sin321}{\sin324\sin142}\,\mathrm d24
+\left\{\begin{array}{cl}
&\tfrac{\sin214\sin321}{\sin143\sin432}\,\mathrm d34\\[5pt]
\text{oder}&\tfrac{\sin213\sin421}{\sin431\sin243}\,\mathrm d34.
\end{array}\right.
\end{aligned}
\]
\bigskip
\begin{center}[6.]\\[5pt][Ausgleichung eines Polygons.]\end{center}
Schließt sich eine Anzahl von $n$ Dreiecken um einen einzigen Punkt zusammen und ist
\[
\begin{array}{rlllllll}
A&\text{Korrektur}&\text{der Summe}&\text{der Winkel}&a,a',a''&\text{im}&\text{ersten}&\text{Dreieck}\\
B&\text{»}&\text{»}&\text{»}&b,b',b''&\text{»}&\text{zweiten}&\text{»}\\
C&\text{»}&\text{»}&\text{»}&c,c',c''&\text{»}&\text{dritten}&\text{»}
\end{array}
\]
\begin{center}usw.,\end{center}
und $S$ die Korrektur der Summe der Winkel $a+b+c+\text{usw.}$ [die um den Punkt herum liegen], so korrigiert man
\[
\begin{array}{r@{\quad}l@{\;}l}
a&\text{um}&\tfrac{n-1}{3n}A-\tfrac1{3n}B-\tfrac1{3n}C-\cdots+\tfrac1nS\\[6pt]
\left.\begin{array}{r}a'\\a''\end{array}\right\}&\text{jeden um}&\tfrac{2n+1}{6n}A+\tfrac1{6n}B+\tfrac1{6n}C+\cdots-\tfrac1{2n}S
\end{array}
\]
\begin{center}usw.\end{center}
[Vorausgesetzt ist hierbei, dass man nur die Winkelgleichungen, nicht
\vfill\noindent{\small IX.}\hfill33

\clearpage
\noindent258\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\noindent aber die Seitengleichung, in Rücksicht zieht, und dass alle Winkelbeobachtungen gleiches Gewicht, 1, haben.]

Diese Vorschrift kann auch folgendermaßen formuliert werden.

1) Man verbessere zuerst jeden Winkel im ersten Dreieck um $\frac13A$, im zweiten um $\frac13B$, usw.

2) Sodann verbessere man nochmals die um den einen Punkt herum liegenden Winkel, sodass sie schließen.

3) Dann wende man noch die Hälfte dieser zweiten Korrektur mit entgegengesetztem Vorzeichen auf jeden der übrigen Winkel an.

Der mittlere noch zu befürchtende Fehler [eines jeden $a$, $b$, $c$, $\ldots$ ist gleich]
\[
m\sqrt{\frac{2n-2}{3n}}
\]
\noindent[und eines jeden $a'$, $b'$, $a''$, $b''$, $\ldots$ gleich]
\[
m\sqrt{\frac{4n-1}{6n}}.
\]
[$m$ ist der mittlere Fehler der Gewichtseinheit.]
\bigskip
\begin{center}[7.]\\[5pt]Gewicht von Höhenbestimmungen.\end{center}
Mit einem Anfangspunkt $P$ ist eine Reihe anderer [Punkte] $p$, $p'$, $p''$, $p'''$, $\ldots$ $p^{(n)}$ usf. so verbunden, dass die Höhenunterschiede $Pp$, $Pp'$, $pp'$, $pp''$, $p'p''$, $p'p'''$, $p''p'''$, $p''p^{\mathrm{IV}}$ usf., also die Unterschiede jeder Höhe zu den Höhen der beiden vorhergehenden und der beiden folgenden Punkte, mit gleicher Zuverlässigkeit beobachtet worden sind. Dann ist das Gewicht der Bestimmung des Höhenunterschieds zwischen $P$ und $p^{(n)}$ nach der Methode der kleinsten Quadrate
\[
\setlength{\arraycolsep}{7pt}
\begin{array}{r@{\;}cccccccccc}
n=&0&1&2&3&4&5&6&7&8&9\\[4pt]
\text{Gewicht:}&\frac11&\frac32&\frac88&\frac{21}{24}&\frac{55}{75}&\frac{144}{224}&\frac{377}{663}&\frac{987}{1932}&\frac{2584}{5576}&\frac{6765}{15950}.
\end{array}
\]
Die Zähler sind die Koeffizienten der Reihe aus der Entwicklung des Bruchs
\[
\frac1{1-3x+xx}
\]

\clearpage
\noindent\mbox{}\hfill\textsc{Ausgleichung einfacher Figuren.}\hfill259\par\medskip
\noindent und folglich in der Formel
\[
\tfrac15(3r^{n+1}-2r^n-2r^{-n}+3r^{-n-1})
\]
\noindent begriffen, wo
\[
\begin{gathered}
2r=3+\sqrt5\quad\text{oder}\quad r=2{,}618\,0340\\
\log r=0{,}417\,9752
\end{gathered}
\]
\noindent ist. Ebenso entstehen die Nenner aus der Entwicklung des Bruchs
\[
\tfrac{(1-x)^2}{(1+x)(1-3x+xx)^2}
\]
\noindent und werden also dargestellt durch die Formel
\[
\tfrac1{25}\{(3n+7)r^{n+1}-(2n+2)r^n-(2n+2)r^{-n}+(3n+7)r^{-n-1}+(-1)^n8\}.
\]
Der Grenzausdruck für das Gewicht wird
\[
\frac{25}{5n+5+4\sqrt5}.
\]
\begin{center}\rule{3cm}{.4pt}\end{center}
\bigskip
\begin{center}\textsc{Bemerkungen.}\end{center}
\begingroup\footnotesize
Die Notiz [1] und der größte Teil von [2] sowie die Notiz [7] befinden sich in demselben Notizbuch. [6] gehört einem anderen Notizbuch an. Das Schlussergebnis von [2] steht auf der letzten Seite in \textsc{Gauss}’ Exemplar von \textsc{Carnot}s Geometrie der Stellung, übersetzt von \textsc{Schumacher}. Erster Theil, 1810.

Wenn in einem Viereck mithilfe von 3 Winkelgleichungen die Seitengleichung so umgeformt wird, wie es unter [3] im Brief an \textsc{Gerling} vom 19. Januar 1840 angegeben ist, lässt sich leicht zeigen (vgl. II, S. 253), dass sich die durch die Ausgleichung des Vierecks ergebenden Verbesserungen aus den Verbesserungen zusammensetzen, die die Ausgleichung allein der 3 Winkelgleichungen erfordert, und den Verbesserungen, die die Ausgleichung allein der umgeformten Seitengleichung erfordert. Denn bildet man aus den Winkelgleichungen und der umgeformten Seitengleichung die Ausdrücke für die Korrelaten und damit die Normalgleichungen, so hängen die den Winkelgleichungen entsprechenden Normalgleichungen mit der Normalgleichung, die aus der umgeformten Seitengleichung entsteht, \textls[100]{nicht} zusammen. Vorausgesetzt ist dabei, dass die Faktoren, mit denen die Winkelgleichungen vor der Addition zur ursprünglichen Seitengleichung multipliziert wurden, so bestimmt werden, dass die Summe der Quadrate der Koeffizienten in der neu entstandenen Seitengleichung ein Minimum wird. Es ist hierbei nicht nötig, dass die konstanten Glieder der Winkelgleichungen, die zur Umformung der Seitengleichung benutzt werden, vorher durch Ausgleichung auf null gebracht werden. Ist aber Letzteres der
\par\endgroup
\vfill\noindent\hfill33\textsuperscript{$\ast$}\hspace*{2cm}

\clearpage
\noindent260\hfill\textsc{Bemerkungen.\quad Ausgleichung einfacher Figuren.}\hfill\mbox{}\par\medskip
\begingroup\footnotesize
\noindent Fall, so muss die Konstante der Seitengleichung natürlich mit den Werten berechnet werden, die die Ausgleichung der Winkelgleichungen geliefert hat.

Die Aufzeichnung unter [4] ist einem zur hannoverschen Gradmessung gehörenden Rechenheft entnommen. Die Seitengleichungen in der angegebenen Form wurden dort bei einer Ausgleichung der aus den Jahren 1821 bis 1823 stammenden Dreiecke bis zur Seite Hamburg-Timpenberg aufgestellt. Nachdem zuerst die Winkelsummen der Dreiecke ausgeglichen worden sind, erfolgt die Ausgleichung der abgekürzten Bedingungsgleichungen, die sich aus den Seitenverhältnissen ergeben. Die Winkelsummen der Dreiecke werden durch diese Ausgleichung nicht geändert. Auf dieses Verfahren bezieht sich wohl der Schluss des unter [3] mitgeteilten Briefs an \textsc{Gerling} vom 19. Januar 1840. Für numerische Rechnungen erhält man diese Seitengleichung ebenso bequem, wenn man die Koeffizienten ihrer Verbesserungen wie üblich entweder mithilfe logarithmischer Differenzen oder mithilfe der Kotangenswerte der zugehörigen Winkel bildet und dann die Verbesserung der Richtung $hi$ gleich der Verbesserung der Richtung $ih$ setzt.

Die erste Formel des Art. [5] befindet sich im selben Rechenheft wie [4], während die zweite Formel auf dem Vorsatzblatt einer Logarithmentafel eingetragen ist. Bezeichnet man das Produkt der Lote von den Punkten $3$ und $4$ auf die Seite $12$ mit $P_{12}$, das Produkt der Lote aus $2$ und $4$ auf $13$ mit $P_{13}$ usw. und bezeichnen $\mathrm d12$, $\mathrm d13$ usw. die Richtungsänderungen von $12$, $13$ usw., so lautet nach Art. [4] die Seitengleichung, wenn das Viereck ausgeglichen ist, in Näherungsform:
\[
\frac{\mathrm d12}{P_{12}}-\frac{\mathrm d13}{P_{13}}+\frac{\mathrm d14}{P_{14}}+\frac{\mathrm d23}{P_{23}}-\frac{\mathrm d24}{P_{24}}+\frac{\mathrm d34}{P_{34}}=0.
\]
Hieraus ergibt sich sofort die zweite Formel des Art. [5]. Im Original hat das Glied mit $\mathrm d14$ der letzteren das Minusvorzeichen, während die übrigen Glieder sämtlich positiv sind. \textsc{Gauss} hat dieser Formel jedoch hinzugefügt: »Vorbehaltlich der Vorzeichen.«

Zu der Notiz [7] sei noch folgendes bemerkt. Ist
\[
\llap{\raisebox{1ex}{\text{\tiny.}}\hspace{4cm}}-N_{i-1}+3N_i-N_{i+1}=0,
\]
\noindent wobei $N_0=0$ und $N_1=1$ ist, so wird der Kehrwert des Gewichts des Höhenunterschieds durch die Formel
\[
\frac{(5n+17)N_{n+1}-8N_n+(-1)^n8}{25N_{n+1}}
\]
\noindent erhalten, aus der, wegen $\displaystyle\lim_{n=\infty}\frac{N_n}{N_{n+1}}=\frac{3-\sqrt5}{2}$, als Grenzausdruck
\[
\frac{5n+5+4\sqrt5}{25}
\]
\noindent folgt.\hfill\textsc{Krüger.}\par
\endgroup
\vspace{1.6cm}
\begin{center}\rule{4cm}{.4pt}\end{center}

\clearpage
\null\vspace*{\stretch{4}}
\begin{center}{\LARGE STATIONSAUSGLEICHUNGEN.}\end{center}
\vspace*{\stretch{6}}
\endgroup

\par\clearpage
\null\thispagestyle{empty}

\par\clearpage
\thispagestyle{empty}
\vspace*{2.8\baselineskip}
{\centering\Large\bfseries NACHLASS UND BRIEFWECHSEL.\par}
\vspace{3.3\baselineskip}
{\centering
[1.]\par\smallskip
[Stationsausgleichung für] Zeven aus sämtlichen Messungen\\
von 1824 und 1825 (ohne die vom 4. und 5. August).\par\smallskip
[Annahme für die Azimute.]\par}
\[
\begin{array}{@{}r|l|r@{\;}r@{\;}r@{}l@{}}
 1&\text{Steinberg}&1^\circ&17'&45''{,}262&+a\\
 &\text{Brüttendorf, Zentr.}&17&21&48{,}275&\\
 2&\text{\hbox to 8.5em{\quad—\hfil Strich}}&17&21&58{,}264&+f\\
 &\text{Bremen, Zentr.}&53&26&10{,}871&\\
 3&\text{\hbox to 8.5em{\quad—\hfil Heliotrop}}&53&26&13{,}375&+b\\
 4&\text{Brillit}&124&13&47{,}128&+c\\
 5&\text{Selsingen}&152&47&56{,}646&+d\\
 6&\text{Litberg}&246&0&49{,}110&+e\\
 7&\text{Wilsede}&288&22&42{,}653&+f
\end{array}
\]
{\small
\[
\begin{array}{@{}c@{\quad}r@{\;}c@{\;}r@{\;}c@{\;}r@{\quad}r@{\;}r@{\;}r@{}}
 \Bigl[\,\substack{\text{Beobachtete}\\\text{Winkel}}&
 \multicolumn{5}{c}{\text{Anzahl der Repetitionen}}&
 \multicolumn{3}{c@{}}{\text{Beobachtungswerte}\,\Bigr]}\\[-2pt]
 &&&\multicolumn{3}{c}{\text{Kreis}}&&&\\[-3pt]
 &&&\mathit{l.}&&\mathit{r.}&&&\\
 1.3&57&=&35&+&22&52^\circ&8'&27''{,}798\\
 1.4&68&&40&&28&122&56&1{,}603\\
 1.5&9&&2&&7&151&30&11{,}417\\
 3.4&132&&70&&62&70&47&33{,}506\\
 3.5&16&&2&&14&99&21&44{,}047.\\
 4.5&12&&\ast&&12&28&34&8{,}541\\
 4.7&48&&30&&18&164&8&54{,}719\\
 6.7&45&&15&&30&42&21&53{,}578\\
 6.1&53&&29&&24&115&16&56{,}075
\end{array}
\]
}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 264}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
{\small
\[
\begin{array}{@{}c@{\quad}r@{\;}c@{\;}r@{\;}c@{\;}r@{\quad}r@{\;}r@{\;}r@{}}
 \Bigl[\,\substack{\text{Beobachtete}\\\text{Winkel}}&
 \multicolumn{5}{c}{\text{Anzahl der Repetitionen}}&
 \multicolumn{3}{c@{}}{\text{Beobachtungswerte}\,\Bigr]}\\[-2pt]
 &&&\multicolumn{3}{c}{\text{Kreis}}&&&\\[-3pt]
 &&&\mathit{l.}&&\mathit{r.}&&&\\
 6.3&2&=&2&+&\ast&167^\circ&25'&25''{,}500\\
 7.1&27&&5&&22&72&55&1{,}408\\
 7.2&20&&10&&10&88&59&15{,}611\\
 7.3&3\mathord{\cdot}&&3&&\ast&125&3&29{,}167\\
 3.4+3.1&\frac12&&\mathord{\raisebox{.4ex}{.}}\ast&&\frac12&18&39&5{,}500.
\end{array}
\]
}

{\centering [Die Ausdrücke für die Fehler der Beobachtungswerte lauten dann:]\par}
\[
\begin{array}{@{}r@{\;}l@{}}
 +0''{,}315&-a+b\\
 +0{,}263&-a+c\\
 -0{,}033&-a+d\\
 +0{,}247&-b+c\\
 -0{,}776&-b+d\\
 +0{,}977&-c+d\\
 +0{,}806&-c+f\\
 -0{,}035&-e+f\\
 +0{,}077&+a-e\\
 -1{,}235&+b-e\\
 +1{,}201&+a-f\\
 \makebox[2.4em][c]{\(\ast\)}&\quad\ast\\
 +1{,}555&+b-f\\
 +0{,}140&+a-2b+c.
\end{array}
\]

[Wenn diesen Ausdrücken die Repetitionszahlen für die zugehörigen Winkel als Gewichte zugeordnet werden, so ergeben sich die folgenden Normalgleichungen:]
\[
\begin{array}{@{}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}r@{\;}c@{\;}c@{}}
 [0=\phantom{]}&+1{,}036&+214{,}5a&-58b&-67{,}5c&-9d&-53e&-27f\\
 0=\phantom{]}&-0{,}178&-58a&+212b&-133c&-16d&-2e&-3f\\
 0=\phantom{]}&+0{,}146&-67{,}5a&-133b&+260{,}5c&-12d&\ast&-48f\\
 0=\phantom{]}&-0{,}989&-9a&-16b&-12c&+37d&\ast&\ast\\
 0=\phantom{]}&-0{,}036&-53a&-2b&\ast&\ast&+100e&-45f\\
 0=]&+0{,}021&-27a&-3b&-48c&\ast&-45e&+123f.
\end{array}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{STATIONSAUSGLEICHUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 265}\par\medskip

[Zur Lösung dient die folgende Tabelle, in der die Werte der Konstanten und der Unbekannten in Einheiten der 3. Dezimalstelle der Bogensekunde angegeben sind.]
\[
\begin{array}{c|c|c|c|c|c}
 d=+27&a=-4&b=+2&e=-2&f=-2&e=-1\\
 \hline
 +793&-65&-181&-75&-21&+32\\
 -610&-378&+46&+50&+56&+58\\
 -178&+92&-174&-174&-78&-78\\
 +10&+46&+14&+14&+14&+14\\
 -36&+176&+172&-28&+62&-38\\
 +21&+129&+123&+213&-33&+12.
\end{array}
\]
\[
\begin{array}{r|r}
 a&-4\\
 b&+2\\
 c&0\\
 d&+27\\
 e&-3\\
 f&-2.
\end{array}
\]

\medskip
{\centering
[2.]\par\smallskip
[Stationsausgleichung für] Brillit.\par\smallskip
[Annahme für die Azimute.]\par}
\[
\begin{array}{@{}r|r@{\;}r@{\;}r@{}l@{\quad}l@{}}
 1&19^\circ&41'&57''{,}982&+a&\text{Bremen, Heliotrop}\\
 2&49&19&52{,}539&+b&\text{Garlste}\\
 3&124&0&37{,}967&+c&\text{Bremerlehe, Heliotrop}\\
 4&304&13&51{,}679&+d&\text{Zeven, Heliotrop.}
\end{array}
\]
{\centering[Beobachtungstabelle.]\par}
{\small
\[
\begin{array}{c|c|rr|rr}
 \Bigl[\,\substack{\text{Gemessene}\\\text{Winkel}}&
 \substack{\text{Anzahl der}\\\text{Repetitionen}}\,\Bigr]&
 \multicolumn{2}{c|}{\substack{\text{[Kreis]}\\\mathit{l.}\qquad\mathit{r.}}}&
 \text{dir.}&\text{suppl.}\\
 \hline
 1.2&42&22&20&21&21\\
 2.3&48&24&24&24&24\\
 4.1&44&23&21&23&21\\
 4.2&40&20&20&20&20\\
 4.3&24&7&17&13&11.
\end{array}
\]
}
\noindent{\small IX.}\hfill{\small 34}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 266}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

Berücksichtigt man die konstante Korrektur der Winkel \(=x'\), ergibt sich folgende Tabelle:
\[
\begin{array}{@{}c@{\quad}c@{\quad}r@{\;}r@{\;}r@{}r@{}l@{}}
 \bigl[\,\text{Winkel}&\text{Repetitionszahl}&
 \multicolumn{4}{c@{}}{\text{Beobachtungswert}\,\bigr]}&\\
 1.2&21&29^\circ&37'&53''{,}381&+x'&\\
 &21&&&55{,}845&-x'&\\
 2.3&24&74&40&44{,}844&+x'&\\
 &24&&&46{,}021&-x'&\\
 4.1&21&75&28&5{,}631&+x'&\\
 &20&&&7{,}050&-x'&\\
 &3&&&6{,}333&+\frac13x'&\text{[*)]}\\
 4.2&15&105&6&0{,}317&+x'&\\
 &15&&&1{,}533&-x'&\\
 &10&&&0{,}450&\ast&\text{[**)]}\\
 4.3&13&179&46&45{,}962&+x'&\\
 &11&&&46{,}522&-x'.&
\end{array}
\]

[Wird] \(x'=+0''{,}723+x\) [gesetzt, so lauten die Ausdrücke für die Beobachtungsfehler der Winkel:]
\[
\begin{array}{@{}r@{\;}l@{\;}r@{}}
 +0''{,}453&-a+b&-x\\
 -0{,}565&-a+b&+x\\
 -0{,}139&-b+c&-x\\
 +0{,}130&-b+c&+x\\
 -0{,}051&+a-d&-x\\
 -0{,}024&+a-d&+x\\
 -0{,}271&+a-d&-\frac13x\\
 -0{,}180&+b-d&-x\\
 +0{,}050&+b-d&+x\\
 +0{,}410&+b-d&\ast\\
 -0{,}397&+c-d&-x\\
 +0{,}489&+c-d&+x,
\end{array}
\]
\noindent [aus denen, wenn die zugehörigen Repetitionszahlen als Gewichte angesetzt

\par\noindent\rule{4cm}{.4pt}\par
{\footnotesize
\noindent\hspace*{\parindent}[*) Im Beobachtungsbuch steht zu dieser Messung zusätzlich:] »1. und 3. [Repetition] direkt, 2. Supplement.«\par
\noindent\hspace*{\parindent}[**) Zu dieser Messung steht im Beobachtungsbuch:] »abwechselnd dir. und Suppl.; 1. 3. 5. 7. 9. direkt, 2. 4. 6. 8. 10. Supplement.«\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{STATIONSAUSGLEICHUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 267}\par\medskip

\noindent werden, sich die folgenden Normalgleichungen ergeben:]
\[
\begin{array}{@{}r@{\;}r@{\;}r@{\;}c@{\;}c@{\;}c@{\;}c@{}}
 [0=\phantom{]}&-0{,}070&+185\frac13x&-2a&\ast&-2c&+4d\\
 0=\phantom{]}&-0{,}012&-2x&+86a&-42b&\ast&-44d\\
 0=\phantom{]}&+0{,}014&\ast&-42a&+130b&-48c&-40d\\
 0=\phantom{]}&+0{,}002&-2x&\ast&-48b&+72c&-24d\\
 0=]&-0{,}004&+4x&-44a&-40b&-24c&+108d.
\end{array}
\]

[Ihre Lösung beeinflusst die dritte Dezimalstelle der Bogensekunde in den angenommenen Werten nicht mehr; damit sind diese zugleich die Ausgleichungswerte.]

Summe der [mit ihren Repetitionszahlen multiplizierten] Quadrate [der Fehler]: \(19{,}052630.\)
\[
\begin{array}{@{}r@{\quad}r@{\;=\;}l@{}}
 \text{[Mittleres Fehlerquadrat:]}&
 \frac18\,.\,19{,}052630&2{,}381579.\\
 \text{[Mittlerer Fehler der Gewichtseinheit:]}&
 \surd 2{,}381579&\pm1''{,}543236.
\end{array}
\]

[Nach der Ausgleichung ist das] Gewicht von \(x'=+0''{,}723+x\) gleich \(185{,}1624\); [daher]
\[
\begin{array}{@{}l@{\;}l@{\;=\;}l@{}}
 \text{E.\ m.}&\left[=\frac{1{,}543}{\surd 185{,}16}\right]&\pm0''{,}113\\
 \text{E.\ pr.}&[=\pm0{,}113\,.\,0{,}674\ldots]&\pm0{,}076.
\end{array}
\]

Bei den neuen Messungen in Zeven ergibt sich
\[
\begin{gathered}
 \GaussRightBrace{\begin{array}{@{}l@{\;}r@{\;}c@{\;}l@{\;}r@{}}
 \text{Bremen—Brillit}&25&\text{[Rep.]}&\text{direkt}&70^\circ\,47'\,32''{,}810\\
 &25&\text{»}&\text{Supplement}&34{,}510
 \end{array}}\;50\text{ [Rep.]}\,.\,.\;70^\circ\,47'\,33''{,}660\\[3pt]
 x=0''{,}850.
\end{gathered}
\]

\medskip
{\centering
[3.]\par\smallskip
Wilsede\par\smallskip
aus sämtlichen Messungen von 1822 und 1824.\par\smallskip
[Annahme.]\par}
\[
\begin{array}{@{}r|l|r@{\;}r@{\;}r@{}l@{}}
 1&\text{Falkenberg}&7^\circ&51'&9''{,}430&+a\\
 2&\text{Elmhorst}&46&31&36{,}382&+b\\
 3&\text{Steinberg}&67&11&27{,}430&+c\\
 4&\text{Bottel}&72&0&39{,}776&+d\\
 5&\text{Bullerberg}&89&5&3{,}816&+e
\end{array}
\]
\noindent\hfill{\small 34\textsuperscript{*}}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 268}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\[
\begin{array}{@{}r|l|r@{\;}r@{\;}r@{}l@{}}
 6&\text{Brüttendorf}&103^\circ&40'&9''{,}194&+f\\
 7&\text{Zeven}&108&22&39{,}286&+g\\
 8&\text{Litberg}&138&28&9{,}283&+h\\
 9&\text{Hamburg}&183&29&1{,}167&+i\\
 10&\text{Syk}&204&28&34{,}438&+k\\
 11&\text{Hohenhorn}&219&29&33{,}893&+l\\
 12&\text{Lüneburg}&253&20&5{,}387&+m\\
 13&\text{Nindorf}&275&29&13{,}209&+n\\
 14&\text{Timpenberg}&283&5&9{,}299&+o\\
 15&\text{Wulfsode}&298&29&57{,}926&+p\\
 16&\text{Breithorn}&330&3&15{,}798&+q\\
 17&\text{Hauselberg}&334&25&35{,}152&+r.
\end{array}
\]

\[
\begin{array}{@{}c|c|r@{\;}r@{\;}r|l@{}}
 \Bigl[\,\substack{\text{Beobachtete}\\\text{Winkel}}&
 \text{Gewichte}&\multicolumn{3}{c|}{\text{Beobachtungswerte}}&
 \multicolumn{1}{c@{}}{\text{Fehlerausdrücke}\,\Bigr]}\\
 \hline
 1.5&7&81^\circ&13'&53''{,}429&+0''{,}957-a+e\\
 1.6&20&95&49&0{,}287&-0{,}523-a+f\\
 2.3&40&20&39&50{,}369&+0{,}679-b+c\\
 2.6&8&57&8&33{,}469&-0{,}657-b+f\\
 2.7&29&61&51&3{,}103&\mathord{\raisebox{.55ex}{.}}-0{,}199-b+g\\
 2.8&68&91&56&33{,}140&-0{,}239-b+h\\
 2.9&3&136&57&24{,}167&+0{,}618-b+i\\
 3.6&10&36&28&41{,}225&+0{,}539-c+f\\
 3.7&11&41&11&10{,}773&+1{,}083-c+g\\
 3.8&11&71&16&42{,}455&-0{,}602-c+h\\
 3.9&12&116&17&32{,}417&+1{,}320-c+i\\
 4.5&15&17&4&23{,}800&+0{,}240-d+e\\
 4.6&20&31&39&29{,}687&-0{,}269-d+f\\
 4.7&5&36&21&59{,}300&+0{,}210-d+g\\
 5.6&20&14&35&4{,}863&+0{,}515-e+f\\
 6.7&18&4&42&30{,}458&-0{,}366-f+g\\
 6.8&50&34&48&0{,}125&-0{,}036-f+h\\
 7.8&41&30&5&30{,}067&-0{,}070-g+h\\
 8.9&30&45&0&52{,}592&-0{,}708-h+i
\end{array}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{STATIONSAUSGLEICHUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 269}\par\medskip

\[
\begin{array}{@{}c|c|r@{\;}r@{\;}r|l@{}}
 \Bigl[\,\substack{\text{Beobachtete}\\\text{Winkel}}&
 \text{Gewichte}&\multicolumn{3}{c|}{\text{Beobachtungswerte}}&
 \multicolumn{1}{c@{}}{\text{Fehlerausdrücke}\,\Bigr]}\\
 \hline
 8.12&10&114^\circ&51'&56''{,}275&-0''{,}171-h+m\\
 9.10&30&\mathord{\raisebox{.55ex}{.}}20&59&33{,}575&-0{,}304-i+k\\
 9.11&50&36&0&32{,}745&-0{,}019-i+l\\
 9.12&58&69&51&3{,}840&+0{,}380-i+m\\
 9.17&20&150&56&34{,}762&-0{,}777-i+r\\
 10.11&20&15&0&59{,}912&-0{,}457-k+l\\
 11.17&21&114&56&1{,}738&-0{,}479-l+r\\
 12.13&30&22&9&7{,}983&-0{,}161-m+n\\
 12.14&15&29&45&3{,}917&-0{,}005-m+o\\
 12.15&2&45&9&52{,}875&-0{,}336-m+p\\
 12.17&27&81&5&29{,}213&+0{,}552-m+r\\
 12.1&20&114&31&3{,}413&+0{,}630-m+a\\
 12.4&12&178&40&34{,}521&-0{,}132-m+d\\
 13.14&4&7&35&56{,}812&-0{,}722-n+o\\
 13.16&20&54&34&2{,}687&-0{,}098-n+q\\
 14.15&72&15&24&48{,}837&-0{,}210-o+p\\
 14.16&52&46&58&6{,}423&+0{,}076-o+q\\
 14.17&21&51&20&25{,}464&+0{,}389-o+r\\
 15.16&54&31&33&17{,}733&+0{,}139-p+q\\
 15.17&52&35&55&37{,}356&-0{,}130-p+r\\
 15.1&38&69&21&11{,}941&-0{,}437-p+a\\
 16.17&10&4&22&18{,}400&+0{,}954-q+r\\
 17.1&55&33&25&34{,}273&+0{,}005-r+a\\
 (2.3)+(2.7)&\frac12&82&30&55{,}250&-1{,}298-2b+c+g\\[2pt]
 (2.7)+(6.7)&\frac12&66&33&34{,}000&-1{,}004-b-f+2g\\[2pt]
 (6.8)+9(7.8)&\frac{1}{10}&305&37&28{,}000&+2{,}062-f-9g+10h\\[2pt]
 (6.4)+3(6.8)&\frac14&72&44&27{,}500&+3{,}349+d-4f+3h.
\end{array}
\]

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 270}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\noindent\hfil
\rotatebox{-90}{%
\begin{minipage}{.88\textheight}
[Unter Berücksichtigung der zugehörigen Gewichte entsprechen den Fehlerausdrücken die folgenden Normalgleichungen:]
\begin{center}
\resizebox{\linewidth}{!}{%
\(\begin{array}{@{}rr*{17}{@{\;}r}@{}}
 [0=\phantom{]}&+0{,}030&+140a&\ast&\ast&\ast&-7e&-20f&\ast&\ast&\ast&\ast&\ast&-20m&\ast&\ast&-38p&\ast&-55r\\
 0=\phantom{]}&+0{,}065&\ast&+150{,}5b&-41c&\ast&\ast&-7{,}5f&-31g&-68h&-3i&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}010&\ast&-41b&+84{,}5c&\ast&\ast&-10f&-10{,}5g&-11h&-12i&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}016.75&\ast&\ast&\ast&+52{,}25d&-15e&-21f&-5g&+0{,}75h&\ast&\ast&\ast&-12m&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}001&-7a&\ast&\ast&-15d&+42e&-20f&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}071.2&-20a&-7{,}5b&-10c&-21d&-20e&+150{,}6f&-18{,}1g&-54h&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}034.8&\ast&-31b&-10{,}5c&-5d&\ast&-18{,}1f&+114{,}6g&-50h&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}020.25&\ast&-68b&-11c&+0{,}75d&\ast&-54f&-50g&+222{,}25h&-30i&\ast&\ast&-10m&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&+0{,}024&\ast&-3b&-12c&\ast&\ast&\ast&\ast&-30h&+203i&-30k&-50l&-58m&\ast&\ast&\ast&\ast&-20r\\
 0=\phantom{]}&+0{,}020&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-30i&+50k&-20l&\ast&\ast&\ast&\ast&\ast&\ast\\
 0=\phantom{]}&-0{,}031&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-50i&-20k&+91l&\ast&\ast&\ast&\ast&\ast&-21r\\
 0=\phantom{]}&-0{,}013&-20a&\ast&\ast&-12d&\ast&\ast&\ast&-10h&-58i&\ast&\ast&+174m&-30n&-15o&-2p&\ast&-27r\\
 0=\phantom{]}&+0{,}018&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-30m&+54n&-4o&\ast&-20q&\ast\\
 0=\phantom{]}&+0{,}036&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-15m&-4n&+164o&-72p&-52q&-21r\\
 0=\phantom{]}&+0{,}068&-38a&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-2m&\ast&-72o&+218p&-54q&-52r\\
 0=\phantom{]}&-0{,}042&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-20n&-52o&-54p&+136q&-10r\\
 0=]&-0{,}021&-55a&\ast&\ast&\ast&\ast&\ast&\ast&\ast&-20i&\ast&-21l&-27m&\ast&-21o&-52p&-10q&+206r.
\end{array}\)%
}
\end{center}
[Die Lösung dieser Normalgleichungen beeinflusst das Tausendstel einer Bogensekunde in den angenommenen Azimuten nicht mehr.\\
Mittlerer Fehler eines einmal gemessenen Winkels \(=\)] \(\pm2''{,}5106.\)
\end{minipage}%
}\hfil\par

\par\clearpage
\noindent\null\hfill{\small\textbf{STATIONSAUSGLEICHUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 271}\par\medskip

\vspace*{2.8\baselineskip}
{\centering
[4.]\par\medskip
\{Ausgleichung der auf dem \textls[120]{Windberg} gemessenen Winkel\\
{[}von Art.-Lt. F. \textsc{Hartmann}].\par}
\[
\begin{array}{@{}r@{\enspace}l@{\;}r@{\;}r@{\;}r@{}l@{}}
 &\text{Zielpunkte}&\multicolumn{4}{c@{}}{\text{[Annahme]}}\\
 1&\text{\hbox to 12em{Kirchhesepe\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&37^\circ&1'&38''{,}0&\\
 2&\text{\hbox to 12em{Kloster ter Apel\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&91&23&46{,}2&+a\\
 3&\text{\hbox to 12em{Onstwedde\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&119&22&52{,}6&+b\\
 4&\text{\hbox to 12em{Leer\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&174&5&30{,}3&+c\\
 5&\text{\hbox to 12em{Bassel\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&205&42&28{,}0&+d\\
 6&\text{\hbox to 12em{Molbergen\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&276&35&42{,}5&+e\\
 7&\text{\hbox to 12em{Queckenberg, Signal\hfil.\hfil.\hfil.\hfil.}}&339&44&55{,}9&+f.
\end{array}
\]
\[
\begin{array}{@{}c@{\quad}r@{\;}r@{\;}r@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\quad}r@{\;}r@{\;}r@{}}
 [\text{Winkel}&\multicolumn{3}{c}{\text{Annahme}}&&&&&&&&
 \multicolumn{3}{c@{}}{\text{Beobachtung}] }\\
 1.2&54^\circ&22'&8''{,}2&+a&&&&&&=&54^\circ&22'&7''{,}575\\
 1.3&82&21&14{,}6&\ast&+b&&&&&=&82&21&13{,}925\\
 1.4&137&3&52{,}3&\ast&\ast&+c&&&&=&137&3&52{,}650\\
 1.5&168&40&50{,}0&\ast&\ast&\ast&+d&&&=&168&40&49{,}575\\
 6.1&120&25&55{,}5&\ast&\ast&\ast&\ast&-e&&=&120&25&55{,}400\\
 7.1&57&16&42{,}1&\ast&\ast&\ast&\ast&\ast&-f&=&57&16&41{,}900\\[5pt]
 2.3&27&59&6{,}4&-a&+b&&&&&=&27&59&6{,}237\\
 2.4&82&41&44{,}1&-a&\ast&+c&&&&=&82&41&45{,}100\\
 2.5&114&18&41{,}8&-a&\ast&\ast&+d&&&=&114&18&41{,}465\\
 2.6&185&11&56{,}3&-a&\ast&\ast&\ast&+e&&=&185&11&55{,}500\\
 7.2&111&38&50{,}3&+a&\ast&\ast&\ast&\ast&-f&=&111&38&51{,}240\\[5pt]
 3.4&54&42&37{,}7&\ast&-b&+c&&&&=&54&42&37{,}625\\
 3.5&86&19&35{,}4&\ast&-b&\ast&+d&&&=&86&19&36{,}900\\
 3.6&157&12&49{,}9&\ast&-b&\ast&\ast&+e&&=&157&12&50{,}350\\
 7.3&139&37&56{,}7&\ast&+b&\ast&\ast&\ast&-f&=&139&37&58{,}450
\end{array}
\]

\begingroup
\clearpage
\noindent272\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{c@{\quad}rrr@{\quad}rrrrrr@{\;}c@{\;}rrr}
4\,.\,5&31^\circ&36'&57''{,}7&\ast&\ast&-c&+d&&&=&31^\circ&36'&56''{,}275\\
4\,.\,6&102&30&12{,}2&\ast&\ast&-c&\ast&+e&&=&102&30&13{,}050\\
4\,.\,7&165&39&25{,}6&\ast&\ast&-c&\ast&\ast&+f&=&165&39&26{,}450\\[7pt]
5\,.\,6&70&53&14{,}5&\ast&\ast&\ast&-d&+e&&=&70&53&14{,}900\\
5\,.\,7&134&2&27{,}9&\ast&\ast&\ast&-d&\ast&+f&=&134&2&29{,}475\\[7pt]
6\,.\,7&63&9&13{,}4&\ast&\ast&\ast&\ast&-e&+f&=&63&9&13{,}255.
\end{array}
\]
\begin{center}[Fehlerausdrücke für die beobachteten Winkel:]\end{center}
\[
\GaussNewcommand{\arraystretch}{1.15}
\begin{array}{rrrrrrr}
+0''{,}625&+a&&&&&\\
+0{,}675&\ast&+b&&&&\\
-0{,}350&\ast&\ast&+c&&&\\
+0{,}425&\ast&\ast&\ast&+d&&\\
+0{,}100&\ast&\ast&\ast&\ast&-e&\\
+0{,}200&\ast&\ast&\ast&\ast&\ast&-f\\[7pt]
+0{,}163&-a&+b&&&&\\
-1{,}000&-a&\ast&+c&&&\\
+0{,}335&-a&\ast&\ast&+d&&\\
\llap{\raisebox{-.6ex}{\text{\tiny.}}\hspace{1.3cm}}+0{,}800&-a&\ast&\ast&\ast&+e&\\
-0{,}940&+a&\ast&\ast&\ast&\ast&-f\\[7pt]
+0{,}075&\ast&-b&+c&&&\\
-1{,}500&\ast&-b&\ast&+d&&\\
-0{,}450&\ast&-b&\ast&\ast&+e&\\
-1{,}750&\ast&+b&\ast&\ast&\ast&-f\\[7pt]
+1{,}425&\ast&\ast&-c&+d&&\\
-0{,}850&\ast&\ast&-c&\ast&+e&\\
-0{,}850&\ast&\ast&-c&\ast&\ast&+f\\[7pt]
-0{,}400&\ast&\ast&\ast&-d&+e&\\
-1{,}575&\ast&\ast&\ast&-d&\ast&+f\\[7pt]
+0{,}145&\ast&\ast&\ast&\ast&-e&+f.
\end{array}
\]

\clearpage
\noindent\mbox{}\hfill\textsc{Stationsausgleichungen.}\hfill273\par\medskip
\begin{center}Normalgleichungen.\end{center}
\[
\begin{array}{r@{\;}c@{\;}rrrrrrr}
0&=&-0{,}613&+6a&-b&-c&-d&-e&-f\\
0\mathord{\cdot}&=&+0{,}963&-a&+6b&-c&-d&-e&-f\\
0&=&-1{,}000&-a&-b&+6c&-d&-e&-f\\
0&=&+2{,}660&-a&-b&-c&+6d&-e&-f\\
0&=&-1{,}145&-a&-b&-c&-d&+6e&-f\\
0&=&+0{,}210&-a&-b&-c&-d&-e&+6f
\end{array}
\]
[woraus folgt, da sich $0=+1{,}075+a+b+c+d+e+f$ ergibt:
\[
\begin{array}{r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r}
a&=&-0''{,}066&c&=&-0''{,}011&e&=&+0''{,}010\\
b&=&-0{,}291&d&=&-0{,}534&f&=&-0{,}183,
\end{array}
\]
und hiermit als mittlerer Winkelfehler: $\pm0''{,}96$].

Bemerkung. Die Winkel sind mit dem 8-zölligen alten \textsc{Reichenbach}schen Theodoliten gemessen worden, ich pointierte indessen mit meinem eigenen Fernrohr von 40-maliger Vergrößerung; jeder einzelne Winkel wurde 20-mal repetiert, mit Ablesungen von 5 zu 5, und zwar wurden erst 5 vorwärts, dann 5 rückwärts gemessen. Die Hemmung des Nonienkreises und das Einstellen des Fernrohrs geschahen mit der rechten Hand (Klemme des Nonienkreises rechts). Die Beweglichkeit des Arms mit dem Versicherungsfernrohr wurde durch das Anziehen der Schrauben, die durch das Band gehen, ganz aufgehoben; die Kugel und die Mutter der Mikrometerschraube an der Klemme des Teilkreises wurden so fest zusammengepresst, dass wenigstens kein Spielraum übrig blieb; die Kugel und die Mutter der Mikrometerschraube des Nonienkreises wurden nicht ganz so stark, aber hinreichend fest geklemmt. Die Hemmung des Nonienkreises geschah mit großer Vorsicht, und er wurde nur so fest geklemmt, dass er sich durch den Schwung beim Herumführen des ganzen Instruments nicht verstellen konnte. Der vertikale Faden und die optische Achse wurden fast jeden Tag berichtigt; das Nivellement blieb nahezu durchgehend unverändert, die Aufstellung war sehr fest.\}
\vfill
\noindent{\small IX.}\hfill35

\clearpage
\noindent\llap{\raisebox{.2ex}{\tiny.}}274\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\begin{center}
[5.]\\[3pt]
[Beobachtungen auf] Breithorn [1822].\\[4pt]
Sept. 13. Nachmittags.\\[4pt]
Z[enit-]D[istanz] der Oberfläche des Hauselberg-Steins.
\end{center}
\noindent[Rep. Ables. an 4 Nonien]
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&101^\circ&41'&22''.22''.22''.24''&=&101^\circ&41'&22''{,}50\\
20&102&17&22.23.20.22&=&102&17&21{,}75
\end{array}}\quad90^\circ\ 1'\ 47''{,}9625.
\]
\begin{center}Z.-D. der Oberfläche des Escheder Steins[\textsuperscript{*})].\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&102&17&22.\ \text{etc.}&=&102&17&21{,}75\\
20&105&49&28.30.30.29&=&105&49&29{,}25
\end{array}}\quad90\ 10\ 36{,}375.
\]
\begin{center}
Theodolit. Kreis links.\\[4pt]
Eschede, Stein --- Hauselberg, Stein.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&283&13&63.59.70.65&=&283&14&4{,}25\\
10&62&35&21.24.29.19&=&62&35&23{,}25
\end{array}}\quad121\ 56\ 7{,}900.
\]
\begin{center}
Eschede, Stein --- Falkenberg, Stein (schwer von einer nahen Baumspitze zu unterscheiden).
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&62&35&21.\ \text{etc.}&=&62&35&23{,}25\\
10&278&59&39.38.47.43&=&278&59&41{,}75
\end{array}}\quad93\ 38\ 25{,}850.
\]
\begin{center}Eschede, Stein --- Hauselberg, Stein.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&278&59&39.\ \text{etc.}&=&278&59&41{,}75\\
10&58&21&15.19.20.14&=&58&21&17{,}00\\
20&197&42&39.37.39.46&=&197&42&40{,}25
\end{array}
\quad
\GaussRightBrace{\begin{array}{rrr}
121&56&9{,}525\\&&8{,}325
\end{array}}\quad121^\circ56'\,8''{,}925.
\]
\begin{center}Wilseder Signalbaum --- Hauselberg, Stein.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&197&42&39.\ \text{etc.}&=&197&42&40{,}25\\
2&142&46&40.38.37.38&=&142&46&38{,}25
\end{array}}\quad27\ 28\ 1{,}000.
\]
\vfill\noindent\rule{\textwidth}{.4pt}\par
{\footnotesize [\textsuperscript{*}) Der Punkt Eschede wird später Scharnhorst genannt.]}

\clearpage
\noindent\mbox{}\hfill\textsc{Stationsausgleichungen.}\hfill275\par\bigskip
\begin{center}
Sept. 14. Vormittags $11^{\mathrm h}$. Sehr stark flimmernde Luft.\\[4pt]
Z.-D. des Wilseder Heliotrops.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&108^\circ&47'&14''.11''.17''.17''&=&108^\circ&47'&14''{,}75\\
2&289&2&45.50.49.47&=&289&2&47{,}75\\
4&109&17&29.35.33.31&=&109&17&32{,}00\\
6&289&33&29.38.35.31&=&289&33&33{,}25
\end{array}
\quad
\GaussRightBrace{\begin{array}{rrr}
90^\circ&7'&46''{,}500\\&7&22{,}125\\&8&0{,}625
\end{array}}\quad90^\circ\ 7'\ 43''{,}083.
\]
\begin{center}Z.-D. des Escheder Heliotrops.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&289&33&29.\ \text{etc.}&=&289&33&33{,}25\\
4&290&18&29.38.33.30&=&290&18&32{,}50\\
8&291&4&5.\ 9.\ 6.\ 6&=&291&4&6{,}50\\
12&291&48&23.30.24.24&=&291&48&25{,}25
\end{array}
\quad
\GaussRightBrace{\begin{array}{rrr}
90&11&14{,}812\\&11&23{,}500\\&11&4{,}687
\end{array}}\quad90\ 11\ 14{,}333.
\]
\begin{center}
Z.-D. des Wilseder Heliotrops (von $2^{\mathrm h}$ an). Luft etwas besser.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&291&48&23.\ \text{etc.}&=&291&48&25{,}25\\
8&292&42&19.23.18.17&=&292&42&19{,}25\\
20&293&58&30.33.34.31&=&293&58&32{,}00
\end{array}
\quad
\GaussRightBrace{\begin{array}{rrr}
90&6&44{,}250\\&6&21{,}062
\end{array}}\quad90\ 6\ 30{,}337.
\]
\begin{center}
Theodolit. Kreis rechts.\\[4pt]
Wilsede [Heliotrop] --- Hauselberg, Stein.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&322&46&31.32.34.35&=&322&46&33{,}00\\
5&185&30&26.22.17.23&=&185&30&22{,}00
\end{array}}\quad27\ 27\ 14{,}200.
\]
\begin{center}Wilsede, Heliotrop --- Eschede, Stein.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&185&30&26.\ \text{etc.}&=&185&30&22{,}00\\
4&307&57&4.\ 6.10.\ 9&=&307&57&7{,}25
\end{array}}\quad149\ 23\ 18{,}6875.
\]
\begin{center}Wilsede, Heliotrop --- Hauselberg, Stein.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&307&57&4.\ \text{etc.}&=&307&57&7{,}25\\
5&170&41&6.\ 9.\ 1.\ 7&=&170&41&5{,}75
\end{array}}\quad27\ 27\ 12{,}300.
\]
\vfill\noindent\hfill35\textsuperscript{$\ast$}\hspace*{2cm}

\clearpage
\noindent276\rlap{\hspace{.12em}\raisebox{.8ex}{\tiny.}}\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\begin{center}Wilsede [Heliotrop] --- Eschede, Heliotrop.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&170^\circ&41'&6''.\ \text{etc.}&=&170^\circ&41'&5''{,}75\\
2&231&54&30.24.26.30&=&231&54&27{,}50\\
12&178&0&68.63.59.67&=&178&1&4{,}25\\
19&212&17&58.53.54.59&=&212&17&56{,}00\\
26&246&34&37.30.35.33&=&246&34&33{,}75\\
33&280&50&59.57.59.58&=&280&50&58{,}25\\
35&342&4&14.20.17.18&=&342&4&17{,}25\\
38&253\rlap{\hspace{.13em}\raisebox{.9ex}{\text{\tiny.}}}&54&20.14.19.14&=&253&54&16{,}75\\
39&104&30&60.56.51.49&=&104&30&54{,}00
\end{array}
\quad
\GaussRightBrace{\begin{array}{rrr}
149^\circ&23'&19''{,}125\\&&20{,}325\\&&18{,}321\\&&20{,}321\\
&&22{,}214\\&&20{,}500\\&&20{,}167\\&&22{,}750
\end{array}}\quad149^\circ23'\,20''{,}300.
\]
\noindent\rule{\textwidth}{.4pt}
\begin{center}
Sept. 15. Theodolit. Kreis links.\\[4pt]
Wilsede [Heliotrop] --- Eschede, Stein. Papierstreifen $0{,}0475\,\mathrm m$ westl. vom Zentr., beträgt $0''{,}873$.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&284&30&48.51.61.54&=&284&30&53{,}50\\
10&230&37&58.52.59.59&=&230&37&57{,}00
\end{array}}\quad149\ 23\ 17{,}650.
\]
\begin{center}Eschede (wie oben) --- Falkenberg, Stein.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&230&37&58.\ \text{etc.}&=&230&37&57{,}00\\
8&259&45&13.13.22.17&=&259&45&16{,}25
\end{array}}\quad93\ 38\ 24{,}906.
\]
\begin{center}Eschede (wie oben) --- Hauselberg, Stein.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&259&45&13.\ \text{etc.}&=&259&45&16{,}25\\
5&149&25&49.51.47.50&=&149&25&49{,}25
\end{array}}\quad121\ 56\ 6{,}600.
\]
\noindent\rule{\textwidth}{.4pt}
\begin{center}
Sept. 16.\\[4pt]
Z.-D. des Falkenberg-Heliotrops. Die ersten 20 [Rep.] Vorm. von $9\frac34$---$10\frac34{}^{\mathrm h}$, mit den übrigen Nachm. $2^{\mathrm h}40^{\mathrm m}$ fortgefahren.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&293&58&29.36.34.29&=&293&58&32{,}00\\
2&114&3&49.54.50.51&=&114&3&51{,}00\\
4&294&9&19.23.19.18&=&294&9&19{,}75\\
6&114&14&50.50.48.48&=&114&14&49{,}00\\
8&294&20&26.33.27.25&=&294&20&27{,}75\\
10&114&25&54.58.58.57&=&114&25&56{,}75\\
12&294&31&35.35.35.36&=&294&31&35{,}25\\
20&294&53&50.58.55.51&=&294&53&53{,}50\\
22&114&59&14.18.14.14&=&114&59&15{,}00\\
30&115&20&41.50.42.43&=&115&20&44{,}00
\end{array}
\quad
\GaussRightBrace{\begin{array}{rrr}
90&2&39{,}500\\&&44{,}375\\&&44{,}625\\&&49{,}375\\&&44{,}500\\
&&49{,}250\\&&47{,}281\\&&40{,}750\\&&41{,}125
\end{array}}\quad90\ 2\ 44{,}400.
\]

\clearpage
\noindent\mbox{}\hfill\textsc{Stationsausgleichungen.}\hfill277\par\medskip
\begin{center}
Theodolit. Kreis rechts.\\[4pt]
Falkenberg, Heliotrop --- Wilsede, Heliotrop.
\end{center}
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|rrlcrrr}
0&329^\circ&25'&48''.49''.50''.49''&=&329^\circ&25'&49''{,}00\\
1&25&10&39.46.38.40&=&25&10&40{,}75\\
2&80&55&40.35.33.29&=&80&55&34{,}25\\
5&248&10&21.10.16.16&=&248&10&15{,}75\\
9&111&9&58.53.47.46&=&111&9&51{,}00\\
19&308&38&48.47.52.52&=&308&38&49{,}75\\
27&34&38&7.\ 7.\ 4.\ 1&=&34&38&4{,}75\\
35&120&37&33.25.22.23&=&120&37&25{,}75\\
49&181&6&19.15.10.19&=&181&6&15{,}75\\
52&348&20&57.59.53.59&=&348&20&57{,}00
\end{array}
\quad
\GaussRightBrace{\begin{array}{rrr}
55^\circ&44'&51''{,}750\\&&53{,}500\\&&53{,}833\\&&53{,}812\\&&53{,}875\\
&&54{,}375\\&&55{,}125\\&&55{,}000\\&&53{,}750
\end{array}}\quad55^\circ44'\,54''{,}385.
\]
\begin{center}Falkenberg, Heliotrop --- Hauselberg, Stein.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&348&20&57.\ \text{etc.}&=&348&20&57{,}00\\
11&299&35&41.41.41.45&=&299&35&42{,}00
\end{array}}\quad28\ 17\ 42{,}275.
\]
\begin{center}Wilsede [Heliotrop] --- Hauselberg, Stein.\end{center}
\[
\setlength{\arraycolsep}{3pt}
\GaussRightBrace{\begin{array}{r|rrlcrrr}
0&299&35&41.\ \text{etc.}&=&299&35&42{,}00\\
6&134&52&30.29.21.25&=&134&52&26{,}25
\end{array}}\quad27\ 27\ 12{,}625.
\]
\medskip
\noindent\begin{minipage}[t]{.43\textwidth}
\begin{center}Einfache Winkel.\end{center}
\[
\begin{array}{rrrlr}
122^\circ&36'&6''&\text{Hauselberg, Stein}&\\
121&26&22&\text{Tempelbäume}&1\\
121&25&47&\text{---}&2\\
121&25&26&\text{---}&3\\
121&23&37&\text{---}&4\\
121&22&49&\text{---}&5\\
121&22&17&\text{---}&6\\
121&20&54&\text{---}&7
\end{array}
\]
\end{minipage}\hfill
\begin{minipage}[t]{.54\textwidth}
\vspace{2.7\baselineskip}
Mehrere wurden nicht geschnitten; teils weil es schon zu spät geworden war (die Sonne längst unter dem Horizont), teils weil die Tempelbäume nicht gut genug von den Wichelbäumen zu unterscheiden waren, zu denen vielleicht schon der eine oder andere der geschnittenen gehören mag.
\end{minipage}

\clearpage
\noindent278\hfill\textsc{Briefwechsel.}\hfill\mbox{}\par\bigskip
\begin{center}
[6.]\\[7pt]
[Über Stationsausgleichungen.]\\[14pt]
\textsc{Gauss} an \textsc{Gerling}. Göttingen, 26. Dezember 1823.
\end{center}
Mein Brief ist zu spät zur Post gekommen und wurde mir zurückgebracht. Ich öffne ihn daher wieder, um noch die praktische Anweisung zur Elimination beizufügen. Freilich gibt es dabei zahlreiche kleine Vorteile des jeweiligen Falls, die sich nur ex usu erlernen lassen.

Ich nehme Ihre Messungen auf \textls[120]{Orber-Reisig} zum Beispiel[\textsuperscript{*})].

Ich setze zuerst
\[
\begin{array}{r@{\quad}r@{\;}c@{\;}l}
\text{[Richtung nach]}&1&=&0,
\end{array}
\]
\noindent danach aus $1\,.\,3$
\[
3=77^\circ57'\,53''{,}107
\]
\begin{center}(ich ziehe dies vor, weil $1\,.\,3$ mehr Gewicht hat als $1\,.\,2$);\end{center}
\noindent dann aus
\[
\GaussRightBrace{\begin{array}{r|c|r@{\;}c@{\;}rrr}
13&1\,.\,2&2&=&26^\circ&44'&7''{,}423\\
50&2\,.\,3&2&=&&&6{,}507
\end{array}}\quad2=26^\circ44'\,6''{,}696;
\]
\noindent endlich aus
\[
\GaussRightBrace{\begin{array}{r|c|r@{\;}c@{\;}rrr}
26&1\,.\,4&4&=&136^\circ&21'&13''{,}481\\
6&2\,.\,4&4&=&&&8{,}529\\
78&3\,.\,4&4&=&&&11{,}268
\end{array}}\quad4=136^\circ21'\,11''{,}641.
\]
Um die Annäherung zunächst noch zu verbessern, ermittle ich aus

\vfill\noindent\rule{4cm}{.4pt}\par\smallskip
{\footnotesize
[\textsuperscript{*}) Die von \textsc{Gerling} mitgeteilten Winkelmessungen waren (nach einem Blatt in \textsc{Gauss}' Nachlass), wenn 1 \textls[100]{Berger Warte}, 2 \textls[100]{Johannisberg}, 3 \textls[100]{Taufstein} und 4 \textls[100]{Milseburg} bezeichnet:
\[
\begin{array}{r@{\qquad}c@{\;}c@{\;}rrr}
\text{Rep.}&\multicolumn{5}{c}{\text{Winkel}}\\
13&1\,.\,2&=&26^\circ&44'&7''{,}423\\
28&1\,.\,3&=&77&57&53{,}107\\
26&1\,.\,4&=&136&21&13{,}481\\
50&2\,.\,3&=&51&13&46{,}600\\
6&2\,.\,4&=&109&37&1{,}833\\
78\rlap{\hspace{.8em}\raisebox{.7ex}{\tiny.}}&3\,.\,4&=&58&23&18{,}161.\text{]}
\end{array}
\]
}

\clearpage
\noindent\mbox{}\hfill\textsc{Stationsausgleichungen.}\hfill279\par\medskip
\[
\GaussRightBrace{\begin{array}{r|c|r@{\;}c@{\;}r}
13&1\,.\,2&1&=&-0''{,}727\\
28&1\,.\,3&1&=&0\\
26&1\,.\,4&1&=&-1{,}840
\end{array}}\quad1=-0''{,}855.
\]
Da jede gemeinsame Änderung aller Richtungen erlaubt ist, solange es nur auf ihre relative Lage ankommt, ändere ich alle vier um $+0''{,}855$ und setze
\[
\begin{array}{r@{\;}c@{\;}rrr@{\;}l}
1&=&0^\circ&0'&0''{,}000&+a\\
2&=&26&44&7{,}551&+b\\
3&=&77&57&53{,}962&+c\\
4&=&136&21&12{,}496&+d.
\end{array}
\]
Beim indirekten Verfahren ist es sehr vorteilhaft, \textls[120]{jeder} Richtung eine Änderung zuzuweisen. Sie können sich davon leicht überzeugen, wenn Sie dasselbe Beispiel ohne diesen Kunstgriff durchrechnen, wobei Sie überdies den großen Vorteil verlieren, die Summe der konstanten Glieder $=0$ immer als Kontrolle zu haben. Jetzt stelle ich die vier Bedingungsgleichungen auf, und zwar nach diesem Schema (wenn ich das selbst anwende und die Glieder zahlreicher sind, trenne ich gewöhnlich die positiven und negativen Glieder), [wobei die Konstanten in Einheiten der dritten Dezimalstelle angesetzt sind:]
\[
\begin{array}{rr@{\quad}rr@{\quad}rr@{\quad}rr}
ab&-1664&ba&+1664&ca&+23940&da&-25610\\
ac&-23940&bc&+9450&cb&-9450&db&+18672\\
ad&+25610&bd&-18672&cd&-29094&dc&+29094.
\end{array}
\]
Die Bedingungsgleichungen sind also:
\[
\begin{array}{r@{\;}c@{\;}rrrrr}
0&=&+6&+67a&-13b&-28c&-26d\\
0&=&-7558&-13a&+69b&-50c&-6d\\
0&=&-14604&-28a&-50b&+156c&-78d\\
0&=&+22156&-26a&-6b&-78c&+110d;
\end{array}
\]
\begin{center}Summe $=0$.\end{center}
Um nun indirekt zu eliminieren, bemerke ich, dass, wenn 3 der Größen $a$, $b$, $c$, $d$ gleich 0 gesetzt werden, die vierte den größten Wert bekommt, wenn $d$ dafür gewählt wird. Natürlich muss jede Größe aus ihrer eigenen Gleichung, also $d$ aus der vierten, bestimmt werden. Ich setze also $d=-201$

\clearpage
\noindent280\hfill\textsc{Briefwechsel.}\hfill\mbox{}\par\medskip
\noindent und setze diesen Wert ein. Die konstanten Teile werden dann: $+5232$, $-6352$, $+1074$, $+46$; das Übrige bleibt dasselbe.

Jetzt lasse ich $b$ an die Reihe kommen, finde $b=+92$, setze den Wert ein und finde die konstanten Teile: $+4036$, $-4$, $-3526$, $-506$. So fahre ich fort, bis nichts mehr zu korrigieren ist. Von dieser ganzen Rechnung schreibe ich aber tatsächlich bloß folgendes Schema:
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{r|r|r|r|r|r|r|r}
&d=-201&b=+92&a=-60&c=+12&a=+5&b=-2&a=-1\\ \hline
+6&+5232&+4036&+16&-320&+15&+41&-26\\
-7558&-6352&-4&+776&+176&+111&-27&-14\\
-14604&+1074&-3526&-1846&+26&-114&-14&+14\\
+22156&+46&-506&+1054&+118&-12&0&+26.
\end{array}
\]
Da ich die Rechnung nur bis auf das nächste $2000^{\mathrm{tel}}$ [der] Bogensekunde führe, sehe ich, dass jetzt nichts mehr zu korrigieren ist. Ich sammle daher
\[
\begin{array}{r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r@{\qquad}r@{\;}c@{\;}r}
a&=&-60&b&=&+92&c&=&+12&d&=&-201\\
&&+5&&&-2&&&&&&\\
&&-1&&&&&&&&&\\ \cline{3-3}\cline{6-6}\cline{9-9}\cline{12-12}
&&-56&&&+90&&&+12&&&-201
\end{array}
\]
und füge die Correctio communis $+56$ hinzu, wodurch sich ergibt:
\[
a=0\qquad b=+146\qquad c=+68\qquad d=-145,
\]
also die Werte [der Richtungen]
\[
\begin{array}{r|rrr}
1&0^\circ&0'&0''{,}000\\
2&26&44&7{,}697\\
3&77&57&54{,}030\\
4&136&21&12{,}351.
\end{array}
\]
Fast jeden Abend mache ich eine neue Auflage des Tableaus, bei der man immer leicht nachbessern kann. Bei der Eintönigkeit des Messgeschäfts ist das immer eine angenehme Unterhaltung; man sieht dann auch immer gleich, ob sich etwas Zweifelhaftes eingeschlichen hat, was noch wünschenswert bleibt usw. Ich empfehle Ihnen, dieses Verfahren zu übernehmen. Schwerlich werden Sie je wieder direkt eliminieren, wenigstens nicht, wenn Sie mehr als 2 Unbekannte

\clearpage
\noindent\mbox{}\hfill\textsc{Stationsausgleichungen.}\hfill281\par\medskip
\noindent haben. Das indirekte Verfahren lässt sich halb im Schlaf ausführen, oder man kann dabei an andere Dinge denken.

\noindent\hspace*{1.5em}.\ .\ .\ .\ .\ .

\vspace{2cm}
\begin{center}
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 22. Dezember 1827.
\end{center}
Die Einheit in meinem Koordinatenverzeichnis ist $443{,}307885$ [Pariser] Linien; der Logarithmus zur Umrechnung in Toisen
\[
\llap{\raisebox{1.2ex}{\text{\tiny.}}\hspace{4cm}}=9{,}710\,1917.
\]
Einstweilen beruht der absolute Maßstab nur auf Ihrer Basis, oder vielmehr auf der Entfernung zwischen Hamburg und Hohenhorn, die mir \textsc{Caroc} angegeben hat, $\log=4{,}141\,1930$, wofür ich also genommen habe: $4{,}431\,0013$. Sollte sich nach der endgültigen Kalibrierung Ihrer Messstangen Ihre Basis und damit die obige Angabe der Entfernung Hamburg-Hohenhorn ändern, so werden im selben Verhältnis auch alle meine Koordinaten zu ändern sein.

Für die Art der Bearbeitung ist es wichtig, dass für jeden Beobachtungsplatz ein Tableau aufgestellt wird, in dem alle Azimute (in meinem Sinn) geordnet enthalten sind. So hat man alles, was man von den Beobachtungen braucht, bequem zur Hand, sodass man nur ausnahmsweise auf die Originalprotokolle zurückgreift, um diesen oder jenen Zweifel auszuräumen. \ .\ .\ .\ .\ Ist der Standpunkt vom Zielpunkt verschieden, so reduziere ich die Beobachtungen keineswegs auf den Zielpunkt (Zentrierung), da sie ohne diese Reduktion ebenso bequem verwendet werden können (sofern nämlich von vielen Schnitten untergeordneter Punkte die Rede ist, die ihrerseits keine Standpunkte sind).

\noindent\hfill\raisebox{.3ex}{\textbullet}\hspace*{1.2cm}\par
Die Bildung eines solchen Tableaus beruht nun wiederum auf mehreren Gesichtspunkten, zu denen sich eine Anweisung nur auf mehrere Briefe verteilen lässt, daher tun Sie vielleicht gut daran, dieses Tableau erst selbst gleichsam zu studieren und mit den Beobachtungen zu vergleichen, damit Sie mir beson-
\vfill
\noindent{\small IX.}\hfill36
\endgroup

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 282}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip

\noindent ders angeben können, worüber Sie eine Erläuterung wünschen. Diesmal bemerke ich nur, dass bei dieser Aufstellung zwei Hauptschritte nötig sind.

I.\quad Aufstellung einer Tabelle, die sich \textls[120]{bloß} aus den Messungen am Ort ergibt und daher noch nicht orientiert ist.

II.\quad Orientierung der Tabelle durch Hinzufügen einer Konstanten. Dabei bemerke ich, dass ich die erste Tabelle der Bequemlichkeit halber gern so einrichte, dass sie schon sehr nahe an der richtigen Orientierung liegt.

In die erste Tabelle braucht man nur diejenigen Richtungen einzutragen, die auf Winkelmessungen beruhen, die einander in irgendeiner Weise kontrollieren, und von den übrigen nur diejenigen, die für die absolute Orientierung nötig sein können. Im vorliegenden Fall sind erstere [die Richtungen]
\[
\GaussRightBrace{
\begin{array}{@{}r@{\enspace}l@{}}
 1&\text{Neuenfelde}\\
 2&\text{Altenwerder}\\
 3&\text{Altona, Heliotrop}\\
 4&\text{Hamburg}\\
 5&\text{Wilhelmsburg}
\end{array}
}\quad\odot
\]
und letztere [die Richtungen nach] dem Pfahl, dem Meridianpfahl und etwa nach Rönneberg. Ich hätte unter letzteren auch Harburg aufgenommen, wenn es mit Repetition eingeschnitten worden wäre.

Sämtliche Messungen, die sich auf die Punkte \(\odot\) beziehen, sind folgende*)
\[
\GaussRightBrace{
\begin{array}{@{}r@{\quad}r@{\qquad}r@{\;}r@{\;}r@{}}
 1.2&5&41^\circ&4'&39''{,}700\\
 1.3&4&45&11&31{,}400\\
 1.4&4&54&45&31{,}562\\
 1.5&5&85&36&40{,}200\\
 2.3&1&4&6&50{,}750\\
 2.5&10&44&32&2{,}275\\
 3.4&28&9&34&1{,}973\\
 3.5&2&40&25&10{,}000\\
 4.5&20&30&51&9{,}255
\end{array}
}\quad\mathrm{A}
\]

\par\smallskip\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}*) Ich habe die Mittel zum Teil etwas anders genommen als Herr \textsc{Peters}.\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{STATIONSAUSGLEICHUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 283}\par\medskip

Um Tabelle I für die Punkte \(\odot\) zu erhalten, muss zunächst eine andere, angenäherte Tabelle vorausgehen, in der die Messungen A \textls[120]{noch nicht} ausgeglichen sind. Damit sie wenigstens ungefähr orientiert ist, bemerke ich, dass meine frühere Tabelle für Altona Folgendes enthält.
\[
\begin{array}{@{}l@{\;}r@{\;}r@{\;}l@{}}
 \text{\hbox to 8.7em{Harburg\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&344^\circ&52'&54''{,}294\\
 \text{\hbox to 8.7em{Meridianpfahl\hfil.\hfil.\hfil.\hfil.}}&359&59&56{,}741.
\end{array}
\]

Für Vahrendorf ergibt sich damit Folgendes.
\[
\begin{array}{@{}l@{\quad}r@{\quad}l@{}}
 \text{aus Harburg}&
 \GaussOldenburgLeftBrace{\begin{array}{@{}r@{\;}r@{\;}r@{}}344^\circ&52'&54''{,}294\\28&41&26{,}413\end{array}}&\\[3.5pt]
 \cline{2-2}
 &13\quad34\quad20{,}707&
 \begin{array}[t]{@{}c@{}}\text{15 Beob., denen ich nur halbes}\\\text{Gewicht beilege.}\end{array}\\[5pt]
 \text{aus Meridianpfahl}&
 \GaussOldenburgLeftBrace{\begin{array}{@{}r@{\;}r@{\;}r@{}}359&59&56{,}741\\13&34&23{,}400\end{array}}&\\[3.5pt]
 \cline{2-2}
 &13\quad34\quad20{,}141&\text{43 Beob.}\\
 \cline{2-2}
 &13^\circ\;34'\;20''{,}225&\text{Mittel.}
\end{array}
\]

Vom Vahrendorfer \textls[120]{Pfahl} aus wäre das Azimut von Altona also \(193^\circ\,34'\,20''{,}225\), wenn die Erde eine Ebene wäre. Wegen der Krümmung ist jedoch eine kleine Reduktion nötig, die erst berechnet werden kann, wenn die Lage von Vahrendorf bekannt ist. Hinzu kommt die Zentrierung auf den Beobachtungsplatz, die sich ebenfalls noch nicht berechnen lässt, aber negativ ist.

(Aus Versehen hatte ich hier fälschlich [positiv] geschrieben und danach die erste Zahl gewählt. Das ist aber in Tabelle I ganz gleichgültig, da diese nur die relative Lage enthielt. Man beginnt gern mit einem Wert, der dem richtigen schon nahekommt, um später mit kleinen Zahlen zu rechnen.)

Man kann also damit beginnen, Altona \(=193^\circ\,34'\,30''{,}000\) zu setzen. Um zunächst angenäherte Werte für die übrigen Richtungen zu erhalten, gehe ich folgendermaßen vor.
\[
\begin{array}{@{}r@{\;=\;}r@{\;}r@{\;}l@{}}
 3&193^\circ&34'&30''{,}000\\
 1.3&45&11&31{,}400\\
 \hline
 1&148^\circ&22'&58''{,}600.
\end{array}
\]
\par\noindent\makebox[.86\linewidth][r]{36\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 284}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip

Dann weiter
\[
\begin{array}{@{}r@{\enspace}c@{\enspace}r@{\;}c@{\;}r@{\;}r@{\;}r@{\quad}r@{\enspace}l@{}}
 4&\text{aus}&3+3.4&=&203^\circ&8'&31''{,}973&28&\text{Mess.}\\
 &\text{»}&1+1.4&=& &&30{,}162&4&\\
 \cline{4-7}
 \multicolumn{3}{r@{\;}}{\text{Mittel: }4}&=&203^\circ&8'&31''{,}747.& &
\end{array}
\]
\indent Dann
\[
\begin{array}{@{}r@{\enspace}c@{\enspace}r@{\;}c@{\;}r@{\;}r@{\;}r@{\quad}r@{}}
 5&\text{aus}&3+3.5&=&233^\circ&59'&40''{,}000&2\\
 &\text{»}&1+1.5&=& &&38{,}800&5\\
 &\text{»}&4+4.5&=& &&41{,}002&20\\
 \cline{4-7}
 \multicolumn{3}{r@{\;}}{\text{Mittel: }5}&=&233^\circ&59'&40''{,}520.&
\end{array}
\]
\indent Schließlich
\[
\begin{array}{@{}r@{\enspace}c@{\enspace}r@{\;}c@{\;}r@{\;}r@{\;}r@{\quad}r@{}}
 2&\text{aus}&1+1.2&=&189^\circ&27'&38''{,}300&5\\
 &\text{»}&3-2.3&=& &&39{,}250&1\\
 &\text{»}&5-2.5&=& &&38{,}245&10\\
 \cline{4-7}
 \multicolumn{3}{r@{\;}}{\text{[Mittel: }2]}&=&189^\circ&27'&38''{,}325.&
\end{array}
\]

Diese Bestimmungen müssen nun nach der Methode der kleinsten Quadrate streng gegen \textls[120]{sämtliche} Messungen A ausgeglichen werden. Dabei kann eine der fünf Größen als unveränderlich gelten. Dafür wählt man am besten den Ort, der am häufigsten eingeschnitten wurde, diesmal also 4. Die übrigen vier benötigen noch Korrekturen, die ich mit \(a,b,c,d\) bezeichne. Ich schreibe also
\[
\begin{array}{@{}r@{\;=\;}r@{\;}r@{\;}r@{\;}l@{}}
 1&148^\circ&22'&58''{,}600&+a\\
 2&189&27&38{,}325&+b\\
 3&193&34&30{,}000&+c\\
 4&203&8&31{,}747&\phantom{+}*\\
 5&233&59&40{,}520&+d.
\end{array}
\]

Die 9 Messungen A ergeben nun die folgenden Bedingungsgleichungen,
\[
\begin{array}{@{}lr|r@{\;=\;}r@{\;}l||lr|r@{\;=\;}r@{\;}l@{}}
 \text{Gewicht}&5&0&+0''{,}025&-a+b&
 \text{Gewicht}&10&0&-0''{,}080&-b+d\\
 &4&0&0&-a+c&&28&0&-0{,}226&-c\\
 &4&0&+1{,}585&-a&&2&0&+0{,}520&-c+d\\
 &5&0&+1{,}720&-a+d&&20&0&-0{,}482&+d,\\
 &1&0&+0{,}925&-b+c&&&&&
\end{array}
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{STATIONSAUSGLEICHUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 285}\par\medskip

\noindent die nach der Methode der kleinsten Quadrate aufgelöst werden müssen. Dabei gibt es verschiedene Kunstgriffe von großer Bedeutung, die sich schriftlich nur sehr umständlich mitteilen lassen. Das Weitere muss ich mir für einen anderen Brief aufheben. Auch fehlt mir heute die Zeit, die endgültige Tabelle noch abzuschreiben.

.\enspace.\enspace.\enspace.\enspace.\enspace.

\vspace{1.4cm}
\begin{center}
 \textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 7. Januar 1828.
\end{center}

Ich fahre heute damit fort, Ihnen die weitere Behandlung der Vahrendorfer Messungen mitzuteilen.

Die Elimination aus den 4 Normalgleichungen liefert folgende Ergebnisse
\[
\begin{aligned}
 a&=+1''{,}061\\
 b&=+0{,}520\\
 c&=-0{,}024\\
 d&=+0{,}304
\end{aligned}
\]
und damit eine neue Tabelle der Azimute. In sie nehme ich auch den Pfahl, den Meridianpfahl und Rönneberg, Signal, auf, da die beiden letzten Richtungen ebenfalls mit Repetition gemessen wurden.
\[
\begin{array}{@{}l|r@{\;}r@{\;}l@{}}
 \text{\hbox to 11em{Pfahl\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&63^\circ&57'&32''\\
 \text{\hbox to 11em{Neuenfelde\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&148&22&59{,}661\\
 \text{\hbox to 11em{Altenwerder\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&189&27&38{,}845\\
 \text{\hbox to 11em{Altona, Heliotrop\hfil.\hfil.}}&193&34&29{,}976\\
 \text{\hbox to 11em{Hamburg\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&203&8&31{,}747\\
 \text{\hbox to 11em{Wilhelmsburg\hfil.\hfil.\hfil.\hfil.\hfil.}}&233&59&40{,}824\\
 \text{\hbox to 11em{Meridianpfahl\hfil.\hfil.\hfil.\hfil.\hfil.}}&261&12&32{,}414\\
 \text{\hbox to 11em{Rönneberg\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&278&15&23{,}322.
\end{array}
\]

Diese Tabelle ist noch nicht orientiert, liegt aber schon nahe an der richtigen Orientierung. Die genaue Orientierung erhält man hier am besten über Altona. Dazu braucht man Folgendes.

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 286}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip

\noindent
\begin{minipage}[t]{.26\linewidth}
 \vspace{0pt}
 \centering
 \begin{tikzpicture}[x=1mm,y=1mm,line width=.8pt,line cap=round]
  \coordinate (Pfahl) at (0,0);
  \coordinate (Altona) at (11.1,29.4);
  \coordinate (Standpunkt) at (11.0,1.6);
  \draw (Pfahl) -- (5.9,14.1) -- (Altona) -- (11.0,14.0) -- (Standpunkt);
  \draw (Pfahl) -- (4.7,.9) -- (10.45,1.6);
  \node[font=\footnotesize,anchor=east,inner sep=1pt] at (Pfahl) {Pfahl};
  \node[font=\footnotesize,anchor=west,inner sep=2pt] at (Altona) {Altona};
  \node[font=\footnotesize,anchor=west,inner sep=2pt] at (Standpunkt) {Standpunkt};
 \end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.71\linewidth}
 \vspace{0pt}
 \setlength{\parindent}{1.5em}
 \indent I,\quad Den Winkel in Altona zwischen den Richtungen zum Pfahl und zum Standpunkt.

 II.\quad Eine kleine Korrektur wegen der Erdkrümmung, durch die der Unterschied zwischen den Richtungen Altona-Standpunkt und Standpunkt-Altona geringfügig von \(180^\circ\) abweicht. Beide Berichtigungen können
\end{minipage}\par
\noindent aber erst berechnet werden, wenn die Lage des Standpunkts wenigstens näherungsweise bekannt ist. Man kann diese also zuerst suchen und die beiden Berichtigungen vorerst außer Betracht lassen. Dazu braucht es keine Anleitung. Sie können nach Belieben das \(\Delta\) Altona, Standpunkt, Hamburg oder Altona, Standpunkt, Rönneberg usw. dazu verwenden. Ich bemerke nur, dass zur Berechnung von I. lediglich die Entfernung Altona-Standpunkt nötig ist. Im obigen Dreieck sind dann 2 Seiten und ein Winkel bekannt. Ich finde nun
\[
\raisebox{\baselineskip}{\(\displaystyle
\GaussRightBrace{
\begin{array}{@{}l@{\;=\;}l@{}}
 \log(\text{Altona-Standpunkt})&4{,}09915\\
 \log(\text{Standpunkt-Pfahl})&0{,}16643\\
 \text{Winkel [am] Standpunkt}&129^\circ36'58''
\end{array}}
\)}
\begin{array}{@{}l@{\;}c@{\;}r@{}}
 \text{Der Winkel in Altona}&=&18''{,}551\\
 \text{und somit, da in Altona}&&\\
 \text{Azimut des Pfahls}&=&13^\circ\,34'\,20''{,}225,\\
 \cline{2-3}
 \text{ebendort}&&\\
 \text{Azimut des Standpunkts}&=&13^\circ\,34'\,1''{,}674.
\end{array}
\]

Zu II. bemerke ich, dass für diese Korrektur die angenäherten Koordinaten des Standpunkts nötig sind.

Sind die Koordinaten von Altona \(a,b\),\par
die des Standpunkts \(x,y\),\par
so ist die Korrektur \(=-A(x-a)(y+b)\),\par
\noindent wobei \(A\) eine Größe ist, die eigentlich eine Funktion von \(x\), genauer von \(\frac12(x+a)\), ist, sich aber sehr langsam ändert[*)].
\[
\begin{array}{@{}c@{\quad}l@{\quad}c@{\enspace}c@{\;=\;}l@{}}
 \text{Für}&\text{Altona}&\text{ist}&\log A&1{,}40336-10\\
 \text{»}&\text{Lysabbel}&\text{»}&\text{»}&1{,}40323-10.
\end{array}
\]
\indent Die Rechnung sieht also folgendermaßen aus.
\[
\begin{array}{@{}r@{\;=\;}r@{\qquad}r@{\;=\;}r@{\enspace}l@{}}
 a&-224495{,}3&b&+16{,}4&\\
 x&-212281{,}4&y&+2963{,}7&\text{(sind übrigens schon gute Koordinaten)}
\end{array}
\]

\par\smallskip\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) Vgl. S.~216/217, wo \(q\) für \(A\) geschrieben ist. Nimmt man \(A\) für beide Punkte als gleich an, so ist die Korrektur \(-A(x-a)\dfrac{2b+y}{3}+A(a-x)\dfrac{2y+b}{3}\).]\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{STATIONSAUSGLEICHUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 287}\par\medskip

\[
\begin{array}{@{}r@{\;=\;}r@{\qquad}l@{\enspace}l@{}}
 x-a&+12213{,}9&\log.\,.\,.\,.\,.\,.&4{,}08686\\
 y+b&+2980{,}1&\log.\,.\,.\,.\,.\,.&3{,}47423\\
 \multicolumn{2}{c}{}&\log(-A).\, .&1{,}40336_n-10\\
 \cline{3-4}
 \multicolumn{2}{c}{}&&8{,}96445_n-10.
\end{array}
\]
\[
\begin{array}{@{}r@{\quad}c@{\;}l@{}}
 \text{Zahl}&=&\qquad-0''{,}092.\\[3pt]
 \text{Azimut \textls[120]{in} Altona}&=&13^\circ\,34'\,1''{,}674\\
 &&180\\
 \cline{3-3}
 \text{Azimut \textls[120]{von} Altona}&=&193^\circ\,34'\,1''{,}582.
\end{array}
\]
\indent Die obige Tabelle benötigt zur Orientierung also eine Korrektur von \(-28''{,}394\) und sieht damit folgendermaßen aus.
\[
\begin{array}{@{}l@{\enspace}r@{\;}r@{\;}l@{}}
 \text{\hbox to 8.7em{Pfahl\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.\hfil.}}&63^\circ&57'&4''\\
 \text{\hbox to 8.7em{Neuenfelde\hfil.\hfil.\hfil.\hfil.}}&148&22&31{,}267\\
 \text{\hbox to 8.7em{Altenwerder\hfil.\hfil.\hfil.}}&189&27&10{,}451\\
 \multicolumn{4}{c}{\text{usw.}}
\end{array}
\]

\begin{center}\rule{3cm}{.4pt}\end{center}
\vspace{.8cm}
\begingroup\small
\begin{center}
 BEMERKUNGEN.
\end{center}

Eine Zusammenstellung der endgültigen Ausgleichungen von Stationsbeobachtungen, deren Ergebnisse in die Netzausgleichung eingeführt wurden, liegt nicht vor. Die Ergebnisse der Stationsausgleichungen selbst sind in Band IV, S.~449 ff., in den »Abrissen der auf den verschiedenen Stationen der Gradmessung, 1821, 1822, 1823, und deren Fortsetzung bis Jever, 1824, 1825, festgelegten Richtungen.« mitgeteilt. Doch weichen die Richtungswerte, die \textsc{Gauss} für die Netzausgleichung verwendet hat, noch geringfügig von jenen ab, wie aus der Zusammenstellung der beobachteten Winkel nach Dreiecken im folgenden Abschnitt hervorgeht. Die Abweichungen ergeben sich aus den Reduktionen wegen der Höhe des anvisierten Objekts und wegen der Abweichung der geodätischen Linie vom Vertikalschnitt (vgl. dazu den weiter unten wiedergegebenen Brief an \textsc{Olbers} vom 14. Mai 1826). Bei manchen Richtungen müssen sie aber auch auf Zentrierungsbeträge zurückgehen.

Die hier mitgeteilten Stationsausgleichungen für Zeven und Brillit, [1] und [2], sind vorläufig und stammen aus einem Notizbuch, in das \textsc{Gauss} insgesamt 8 Ausgleichungen von Stationsbeobachtungen eingetragen hatte. Anstelle der angegebenen Konstanten in der dritten und vierten Normalgleichung für Zeven hatte \textsc{Gauss} irrtümlich \(+0{,}346\) und \(-1{,}189\). Infolgedessen weicht seine Lösungstabelle von der oben angegebenen ab. Je nach Stand der Beobachtungen hat \textsc{Gauss} die Ausgleichungen mehrmals wiederholt (vgl. S.~280, unten). So ist die hier mitgeteilte Ausgleichung für die Station Wilsede, Notiz [3], die vierte. Sie stand in einem Beobachtungs- und Rechnungsheft für die hannoversche Gradmessung. Ihr Ergebnis stimmt mit der Angabe in den »Abrissen

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 288}\hfill{\small\textbf{BEMERKUNGEN.}}\hfill\null\par\medskip

\noindent etc.«, Band IV, S.~454, überein, wenn man hier die Orientierung um \(-0''{,}665\) ändert. Berechnet man nach Art.~13, S.~95, für Wilsede die Korrekturen der beobachteten Richtungen wegen der Höhe des anvisierten Objekts über dem Meeresspiegel und wegen der Abweichung der geodätischen Linie vom Vertikalschnitt, so erhält man für die Richtung nach Falkenberg (150,8 m) \(+0''{,}001\), nach Elmhorst (90,0 m) \(+0''{,}003\), für die Richtungen nach Steinberg (72,3 m), Bottel (52,4 m), Bullerberg (53,3 m), Brüttendorf (49,6 m) und Zeven (44,8 m) je \(0''{,}000\), für die Richtung nach Litberg (65,5 m) \(-0''{,}001\), nach Hamburg (144,9 m) \(0''{,}000\), nach Lüneburg (99,1 m) \(+0''{,}002\), nach Nindorf (116,7 m) \(-0''{,}001\), nach Timpenberg (117,1 m) \(-0''{,}002\), nach Wulfsode (104,5 m) \(-0''{,}003\), nach Breithorn (120,5 m) \(-0''{,}002\) und nach Hauselberg (120,4 m) \(-0''{,}002\). Die in Klammern angegebenen Höhen über dem Meeresspiegel stammen aus einem Notizbuch von \textsc{Gauss}. Bringt man diese Korrekturen an den Ausgleichungsergebnissen an, so ergeben sich die für Wilsede in die Netzausgleichung eingeführten Werte.

Sämtliche noch vorhandenen Stationsausgleichungen finden sich teils in kleinen Beobachtungs- und Rechnungsheften zur Gradmessung, teils verstreut auf losen Blättern. Die Form der Ausgleichung ist bei allen Hauptdreieckspunkten wie bei Zeven oder Wilsede, in wenigen Fällen wie bei Brillit (vgl. die Briefe an \textsc{Olbers} vom Juli 1825, an \textsc{Schumacher} vom 14. August 1825 und an \textsc{Bessel} vom 29. Oktober 1843).

Die Messungen wurden auf keinem Hauptdreieckspunkt symmetrisch angeordnet. Nur auf einigen Nebenpunkten scheinen alle Winkelkombinationen beobachtet worden zu sein. Ein Beispiel dafür geben die Beobachtungen auf dem Windberg, Notiz [4], des Artillerieleutnants F.~\textsc{Hartmann}, eines Gehilfen von \textsc{Gauss} bei der Triangulation. (Auf dem Original, einem einzelnen Blatt, hat \textsc{Hartmann} noch hinzugefügt: »Wegen Abgang der Post nicht vollständig. Den Winkel \(7.3\) will ich noch einmal messen, vielleicht hat diese Wiederholung auch auf den Winkel \(3.5\) einen günstigen Einfluss«. Nach dem Beobachtungsbuch ist sie aber nicht erfolgt.) Die Messungen auf dem Windberg fanden im Juni 1830 statt.

Wie \textsc{Gauss} beobachtet hat, zeigt der Auszug aus einem Beobachtungsheft für den Gradmessungspunkt Breithorn, Notiz [5].

Über das bei der hannoverschen Triangulation angewandte Verfahren gibt auch der folgende Auszug aus dem bereits erwähnten Heftchen »Geodätischer Calcül nach \textsc{Gauss}« von Prof. \textsc{Goldschmidt} Auskunft. Wie bereits erwähnt, hat \textsc{Goldschmidt} \textsc{Gauss} wahrscheinlich in den letzten Jahren der Landesvermessung bei den Rechnungen unterstützt. 1834 nahm er bei Leutnant \textsc{Gauss} an den Messungen für die Detailaufnahme teil.

»Bei der Triangulation selbst wählt man zuerst eine mäßige Anzahl von Punkten aus, die das aufzunehmende Gebiet so abdecken, dass sie eine weite Aussicht bieten. Von diesen \textls[120]{Hauptpunkten} wählt man nur so viele aus, wie zur Bestimmung der sogenannten Punkte zweiter Ordnung nötig sind, von denen gleich die Rede sein wird. Im Übrigen wählt man ihren Abstand so groß, wie das Gelände und die Stärke der verwendeten Fernrohre es zulassen. Auf \textls[120]{jedem} der ausgewählten Hauptdreieckspunkte schneidet man alle sichtbaren Objekte ein, die bestimmt werden sollen. Man misst aber hauptsächlich die Winkel zwischen den übrigen von dort sichtbaren Hauptpunkten mit vielfacher Repetition und ebenso die Winkel zwischen den ausgewählten Nebenpunkten und den Hauptpunkten.

Die Hauptdreieckspunkte dienen dazu, dem ganzen System Halt zu geben. Deshalb wählt man nur wenige von ihnen und setzt ihren Abstand möglichst groß an, um weniger Zwischenstationen zu haben, an denen sich die gemachten Fehler immer weiter anhäufen könnten.

Die geringe Zahl der ausgewählten Hauptdreieckspunkte würde es uns aber unmöglich machen, alle von ihnen umschlossenen Punkte genau zu bestimmen, selbst wenn das Gelände es erlaubte,

\par\clearpage
\noindent\null\hfill{\small\textbf{STATIONSAUSGLEICHUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 289}\par\medskip

\noindent alle festzulegenden Punkte anzuvisieren. Denn dabei ließe es sich nicht vermeiden, dass viele Punkte durch sehr spitze Dreiecke bestimmt werden müssten, in denen bekanntlich ein sehr kleiner Fehler bei der Winkelmessung die Lage des Punktes erheblich verändern würde. Aus diesem Grund wählt man noch eine größere Anzahl von \textls[120]{Nebenpunkten} aus.

Diese wählt man so, dass sie 1) zur Bestimmung \textls[120]{aller} festzulegenden Punkte genügen und 2) sich \textls[120]{nach Möglichkeit} von den Hauptdreieckspunkten aus mit \textls[120]{Genauigkeit} bestimmen lassen. Dabei braucht man allerdings nicht zu streng zu sein. Lässt sich ein solcher Punkt nicht von Hauptdreieckspunkten aus bestimmen, so kann man ihn von Nebenpunkten aus bestimmen. Der Orientierung halber ist es jedoch immer gut, wenigstens einen Hauptdreieckspunkt einzuschneiden. Auch von den Nebenpunkten aus schneidet man \textls[120]{alle sichtbaren} Objekte ein, die bestimmt werden sollen, die Haupt- und Nebenpunkte mit mehrfacher Repetition und Ablesung, die übrigen Punkte, die keine Standpunkte sind, notfalls nur einmal.

Das ist die allgemeine Übersicht über die Triangulation. Nun folgen einige Bemerkungen zu den Einzelheiten.\par
\noindent Beim Drehen des Alhidadenkreises dreht sich der Teilkreis stets etwas mit, wenn auch nur geringfügig. Dadurch können konstante Fehler entstehen, sodass man beim Messen von links nach rechts die Winkel immer zu klein finden würde, wenn man den Alhidadenkreis stets auf dem kürzesten Weg zum Objekt bewegt. (Bei der Auswertung der Messungen, die Leutnant \textsc{Gauss} 1833 in Westfalen vorgenommen hat, fand ich den daraus entstehenden mittleren Fehler zu etwa \(1''{,}5\), bei den Messungen von Hauptmann \textsc{Müller} zu \(3''\).) Um dies auszugleichen, führt \textsc{Gauss} den Alhidadenkreis ebenso oft auf dem kürzesten wie auf dem längsten Weg in die Richtung des zweiten Objekts.

\begin{center}
 \textls[120]{Messung der Winkel von einem Standpunkt aus.}
\end{center}

Wir wählen zuerst einige Punkte aus, deren Gestalt ein genaues Anvisieren ermöglicht. Für genaue Ergebnisse sollten es wohl mindestens 4 sein, und zur Vermeidung unnötigen Aufwands höchstens 6. Am besten sind es Hauptpunkte des Systems, die zugleich den Horizont in gleiche Teile teilen. Diese Bedingungen braucht man jedoch nicht allzu streng zu nehmen. Man misst nun die Winkel zwischen je zwei dieser Objekte und bildet dabei alle möglichen Kombinationen. Danach gleicht man die gefundenen Werte nach der Methode der kleinsten Quadrate aus. Jeden anderen festzulegenden Punkt vergleichen wir nun mit einer der so bestimmten Richtungen. Soll er genauer bestimmt werden, so geschieht dies durch mehrfache Repetition. Vielleicht vergleichen wir ihn auch mit zwei Richtungen. Liefern diese nicht dasselbe Ergebnis, so wendet man auch hier die Methode der kleinsten Quadrate an. Wie das geschieht, geben wir sogleich an.

Wir zeigen die Anwendung der Methode der kleinsten Quadrate an einem Beispiel. Vom Standpunkt \textls[120]{Hoheegge} aus wurden \textls[120]{Enegerloh} (1), \textls[120]{Dörenberg} (2), \textls[120]{Nonnenstein} (3) und \textls[120]{Hünenburg} (4) als Vergleichspunkte ausgewählt und die folgenden Winkel jeweils mit 20-facher Repetition gemessen.
\[
\begin{array}{@{}r@{\;=\;}r@{\;}r@{\;}l@{}}
 1.2&77^\circ&42'&38''{,}313\\
 1.3&162&40&2{,}500\\
 2.3&84&57&24{,}750\\
 3.4&107&59&41{,}375\\
 4.1&89&20&16{,}438\\
 4.2&167&2&53{,}025.
\end{array}
\]

Man nehme nun die Azimute der 4 Punkte 1, 2, 3, 4, beziehe sie also alle auf ein und dieselbe Grundrichtung. Ob diese wirklich der Meridian ist, spielt dabei keine Rolle, doch ist es ratsam,
\par\smallskip\noindent\makebox[0pt][l]{\small IX.}\makebox[.86\linewidth][r]{37}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 290}\hfill{\small\textbf{BEMERKUNGEN.}}\hfill\null\par\medskip

\noindent diese Richtung nahe am Meridian zu wählen, damit die spätere Korrektur für die Orientierung nicht zu groß ausfällt. Die ungefähre Richtung des Meridians lässt sich nötigenfalls immer mit der Bussole bestimmen (wie \textsc{Hartmann} es im Harz tat, wo er kein Azimut kannte). Ein Näherungswert des Azimuts von 1 ist \(41^\circ25'0''{,}0\). Wären alle Winkel, von denen 1 ein Schenkel ist, richtig gemessen, so wären die Azimute von
\[
\begin{array}{@{}r@{\;=\;}r@{\;}r@{\;}l@{}}
 2&119^\circ&7'&38''{,}313\\
 3&204&5&2{,}500\\
 4&312&4&43{,}562.
\end{array}
\]

Berechnet man beispielsweise 3 statt aus 1 und \(1.3\) aus 2 und \(2.3\), so findet man \(3=2+2.3=204^\circ5'3''{,}063\), was vom oben angegebenen Wert abweicht. Für 2, 3, 4 sind also noch Korrekturen nötig. Die Werte für 2, 3, 4 sind nur angenähert. Zur Vereinfachung der Rechnung lassen wir die Dezimalteile der Bogensekunde weg und beziehen sie in die Korrektur ein. Damit ergibt sich
\[
\begin{array}{@{}r@{\;=\;}r@{\;}r@{\;}r@{\;}l@{}}
 1&41^\circ&25'&0''{,}0&\\
 2&119&7&38{,}0&+x\\
 3&204&5&2{,}0&+y\\
 4&312&4&43{,}0&+z.
\end{array}
\]

Berechnet man daraus die Winkel, so ergibt sich Folgendes.
\[
\begin{array}{@{}r@{\;=\;}r@{\;}r@{\;}r@{\;}l|r|r@{\;}l@{\;=\;}l@{}}
 \multicolumn{5}{c}{\text{Ber.}}&
 \multicolumn{1}{c}{\text{Beob.}}&
 \multicolumn{3}{c}{\text{Beob.-Ber.}}\\
 1.2&77^\circ&42'&38''{,}0&+x&38''{,}313&-0''{,}313&+x&\varepsilon'\\
 1.3&162&40&2{,}0&+y&2{,}500&-0{,}500&+y&\varepsilon''\\
 2.3&84&57&24{,}0&-x+y&24{,}750&-0{,}750&-x+y&\varepsilon'''\\
 3.4&107&59&41{,}0&-y+z&41{,}375&-0{,}375&-y+z&\varepsilon^{\mathrm{IV}}\\
 4.1&89&20&17{,}0&-z&16{,}438&+0{,}562&-z&\varepsilon^{\mathrm{V}}\\
 4.2&167&2&55{,}0&+x-z&53{,}025&+1{,}975&+x-z&\varepsilon^{\mathrm{VI}}
\end{array}
\raisebox{-.5\baselineskip}{%
 \(\GaussRightBrace{\vphantom{\begin{array}{c}0\\0\\0\\0\\0\\0\end{array}}}\)%
 \enspace\rotatebox[origin=c]{-90}{Fehlergleichungen.}%
}
\]

Bildet man daraus nach der Methode der kleinsten Quadrate die Grundgleichungen, so erhält man
\[
\begin{array}{@{}r@{\;}r@{\;}r@{\;}r@{\;=\;}l@{}}
 +2{,}412&+3x&-y&-z&0\\
 -0{,}875&-x&+3y&-z&0\\
 -2{,}912&-x&-y&+3z&0.
\end{array}
\]

Gleichungen dieser Form lassen sich am besten folgendermaßen lösen. Addiert man sie, so erhält man
\[
 -1{,}375+x+y+z=0,
\]
und durch Addition dieser Gleichung zu jeder einzelnen Grundgleichung erhält man Folgendes.
\[
\begin{array}{@{}r@{\;}l@{\;=\;}r@{\qquad}c@{\;=\;}l@{}}
 +1{,}037&+4x&0&x&-0{,}259\\
 -2{,}250&+4y&0&y&+0{,}563\\
 -4{,}287&+4z&0&z&+1{,}072.
\end{array}
\]

Dieses einfache Eliminationsverfahren lässt sich stets auf die symmetrischen Grundgleichungen anwenden, zu denen diese Aufgabe führt, wenn alle Kombinationen der Richtungen mit gleich vielen Repetitionen gemessen wurden. Wir erhalten also die verbesserten Azimute.

\par\clearpage
\noindent\null\hfill{\small\textbf{STATIONSAUSGLEICHUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 291}\par\medskip

\[
\begin{array}{@{}l@{\quad}r@{\;}r@{\;}r@{\quad}l@{\quad}r@{\quad}r@{\;}r@{\;}r|l@{}}
 \multicolumn{6}{c}{}&\multicolumn{3}{c}{\text{Ber.}}&\multicolumn{1}{c}{\text{Ber.-Beob.}}\\
 1.&41^\circ&25'&0''{,}000&&1.2&77^\circ&42'&37''{,}741&-0''{,}572\\
 2.&119&7&37{,}741&&1.3&162&40&2{,}563&+0{,}063\\
 3.&204&5&2{,}563&&2.3&84&57&24{,}822&+0{,}072\\
 4.&312&4&44{,}072&\text{und daraus}&3.4&107&59&41{,}509&+0{,}134\\
 &&&&&4.1&89&20&15{,}928&-0{,}510\\
 &&&&&4.2&167&2&53{,}669&+0{,}644.
\end{array}
\]

Sind die Winkel mit unterschiedlicher Anzahl von Repetitionen gemessen und haben daher verschiedene Gewichte, so muss man jeden Beitrag der Fehlergleichungen für \(\varepsilon',\varepsilon'',\varepsilon''',\ldots\) zu den Grundgleichungen mit dem jeweiligen Gewicht multiplizieren, also mit der Zahl, die der Anzahl der Repetitionen proportional ist. Als Beispiel dafür nehmen wir die von [Leutnant] \textsc{Gauss} in \textls[120]{Neuenkirchen} gemessenen Winkel.

\begin{center}
 1. Dörenberg\qquad 2. Quekenberg\qquad 3. Quackenbrück\qquad 4. Mordkuhlenberg.
\end{center}

Er fand
\[
\begin{array}{@{}r@{\quad}r@{\;}r@{\;}r@{\quad}c@{\qquad}l@{\quad}r@{\;}r@{\;}r@{\;}l@{}}
 \multicolumn{4}{c}{}&\text{Gew.}&
 \multicolumn{5}{c}{\text{Azimute}}\\
 1.2&93^\circ&9'&2''{,}875&5&1.&6^\circ&25'&58''{,}000&\quad\text{[*)]}\\
 1.3&147&10&10{,}938&1&2.&99&35&0{,}875&+b\\
 2.3&54&1&4{,}125&5&3.&153&36&5{,}656&+c\\
 3.4&86&21&14{,}875&5&4.&239&57&22{,}453&+d\\
 4.1&126&28&33{,}625&5&&&&&\\[3pt]
 &\multicolumn{3}{c}{\text{Ber.-Beob.}}&\text{Gew.}&&&&&\\
 1.2&&&0''{,}000+b&5&&&&&\\
 1.3&&&-3{,}282+c&1&&&&&\\
 2.3&&&+0{,}656-b+c&5&&&&&\\
 3.4&&&+1{,}922-c+d&5&&&&&\\
 4.1&&&+1{,}922-d&5.&&&&&
\end{array}
\]

Bildet man die Grundgleichungen, indem man die Beiträge der obigen Fehlergleichungen mit ihren jeweiligen Gewichten multipliziert, so erhält man
\[
\begin{array}{@{}r@{\;}c@{\;}r@{\;}c@{\;=\;}l@{}}
 -3{,}280&+10b&-5c&*&0\\
 -9{,}612&-5b&+11c&-5d&0\\
 \multicolumn{1}{c@{\;}}{0}&*&-5c&+10d&0,
\end{array}
\]
und nun bestimmt man \(b,c,d\) nach den bekannten Regeln und verbessert damit die obigen Azimutwerte.

Hat man auf diese Weise die zwischen den Hauptrichtungen gemessenen Winkel ausgeglichen, so bestimmt man damit die übrigen Richtungen, die, wie schon gesagt, beim Einschneiden mit einer der gewählten Hauptrichtungen verbunden werden. Ist zum Beispiel ein Punkt \(A\) mit der Hauptrichtung 1, deren Azimut wir 1 nennen, dadurch verbunden, dass der Winkel \(1.A\) gemessen wurde, so ergibt sich das Azimut von \(A=1+1.A\).

\par\smallskip\noindent\rule{4cm}{.4pt}\par
{\footnotesize\noindent\hspace*{\parindent}[*) In einem Vorlesungsheft über höhere Geodäsie, das auch dieses Beispiel enthält, wird der Richtung nach 1 ebenfalls eine Verbesserung zugewiesen, sodass die Summe der Normalgleichungen null wird.]\par}
\par\smallskip\noindent\makebox[.86\linewidth][r]{37\textsuperscript{*}}\par
\endgroup

\begingroup
\GaussNewcommand{\IXarc}[1]{\overset{\frown}{#1}}
\clearpage
\noindent 292\hfill\textsc{Bemerkungen.}\hfill\mbox{}\par\medskip
\noindent Wäre dagegen $A.1$ gemessen worden, so wäre der Azimut $1-A.1$. Ist der Punkt $A$ außerdem mit einer weiteren Hauptrichtung verbunden, z.\,B. mit 2, so haben wir
\[
\begin{aligned}
A'&=1+1.A\\
A''&=2+2.A.
\end{aligned}
\]
Ergeben beide Bestimmungen denselben Wert für $A$, ist natürlich keine weitere Rechnung nötig. Andernfalls bildet man unter Berücksichtigung der unterschiedlichen Gewichte den Mittelwert aus beiden. Wäre nämlich $1.A$ $p'$-mal und $2.A$ $p''$-mal wiederholt gemessen worden, so ergäbe sich als wahrscheinlichster Wert $A=\dfrac{A'p'+A''p''}{p'+p''}$.

Die Messungen eines jeden Tages müssen ausnahmslos noch am selben Tag mit Tinte eingetragen werden. \textsc{Gauss} gibt dabei unmittelbar den Mittelwert aus allen Noniusablesungen an und lässt die einzelnen Ablesungen weg. Das Protokoll hat bei ihm folgende Form:
\begin{center}
(1833) den 21. Sept. \textls[100]{Wittekindstein.}\\
Die Luft heiter und rein.\\
Hünenburg --- Nonnenstein

\smallskip
{\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{c|c|c|c}
\multicolumn{1}{c}{(Rep.)}&
\multicolumn{1}{c}{(abgelesen)}&
\multicolumn{1}{c}{(5-facher Winkel)}&
\multicolumn{1}{c}{(aus allen sich ergebender einfacher Winkel)}\\
0 &$113^\circ\ 5'\ 19''{,}250$&&\\
5 &$341\ 18\ 40{,}725$&$228^\circ13'\,21''{,}475$&\\
10&$209\ 32\ \phantom{0}0{,}050$&$19{,}325$&\\
15&$\phantom{0}77\ 45\ 18{,}125$&$18{,}075$&\\
20&$305\ 58\ 43{,}750$&$25{,}625$&$45^\circ38'\,40''{,}225$\\
\multicolumn{4}{c}{etc.}
\end{tabular}}
\end{center}
\textsc{Gauss} nahm auch die Ausgleichung der Winkel und die Aufstellung der ersten Tabelle gleich auf den Stationen vor. Die Tabelle wird folgendermaßen aufgestellt. Nachdem eine vorläufige Orientierung festgelegt und die Hauptrichtungen ausgeglichen worden sind, werden nach der oben angegebenen Methode die Azimute sämtlicher durch Einschneiden erfasster Objekte berechnet und nach ihrer Größe geordnet. Die Tabelle hat also folgende Form:
\begin{center}
\textls[120]{Wittekindstein}\\[3pt]
\begin{tabular}{l@{\quad}r@{\;}r@{\;}r}
\multicolumn{4}{c}{\makebox[8.4cm]{.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}}\\
\textit{Deister}&270&29&$32{,}770$\\
Hattendorf&273&3&$53{,}768$\\
\textit{Pagenburg}&282&57&$28{,}391$\\
Schaumburg (kleine rote Spitze)&283&43&$54{,}766$\\
Schaumburg (höhere Spitze)&283&55&$39{,}766$\\
\multicolumn{1}{c}{etc.}&\multicolumn{3}{c}{etc.}
\end{tabular}
\end{center}
\noindent\hbox to0pt{\raisebox{.3ex}{\scriptsize--}\hss}%
\par
Die kursiv geschriebenen Punkte geben die Hauptrichtungen an.

Bei Hauptdreieckspunkten wie bei Nebenpunkten kommt es häufig vor, dass der von anderen Stationen aus anvisierte Punkt nicht als Standpunkt dienen kann, weil das Gelände die Aufstellung des Instruments an dieser Stelle nicht zulässt. In einem solchen Fall muss man das Instrument an einem geeigneten Punkt in der Nähe aufstellen und dann eine Zentrierung vornehmen, um die von den übrigen Standpunkten aus zum fraglichen Punkt bestimmten Richtungen mit den hier gemessenen Winkeln vergleichen zu können. Diese Zentrierung lässt sich auf zwei Arten vornehmen, entweder indem man die Azimute \textls[150]{zum Punkt hin} so korri-

\clearpage
\noindent\mbox{}\hfill\textsc{Stationsausgleichungen.}\hfill293\par\medskip
\noindent giert, dass sie sich auf den Standpunkt beziehen, oder indem man die vom Standpunkt aus gemessenen Winkel auf den Zielpunkt reduziert. Am einfachsten ist es übrigens, statt der gemessenen Winkel die daraus berechneten Azimute zu zentrieren. Für die Zentrierung muss man die sogenannten Zentrierungselemente kennen, d.\,h. die Entfernung des Zielpunkts vom Standpunkt und den Azimut dieser Richtung. Ist 1 der Zielpunkt, 2 der Standpunkt und $P$ der weiter entfernte Punkt, den man anvisiert hat, so gilt, wenn wir die Azimute durch ein darüber gesetztes $\frown$ und die Entfernungen durch --- bezeichnen:
\[
\begin{aligned}
\IXarc{2P}&=\IXarc{1P}+\frac{206265''\cdot\overline{21}}{\overline{2P}}\sin(\IXarc{1P}-\IXarc{12})
=\IXarc{1P}+\frac{206265''\cdot\overline{21}}{\overline{2P}}\sin(\IXarc{21}-\IXarc{1P})\\[4pt]
&=\IXarc{1P}+\frac{206265''\cdot\overline{21}}{\overline{1P}}\sin(\IXarc{2P}-\IXarc{12})
=\IXarc{1P}+\frac{206265''\cdot\overline{21}}{\overline{1P}}\sin(\IXarc{21}-\IXarc{2P}),
\end{aligned}
\]
wobei sich von selbst versteht, dass die Längen $\overline{21}$, $\overline{1P}$ oder $\overline{21}$, $\overline{2P}$ in derselben Maßeinheit gemessen sein müssen. Für diese Reduktion muss man also die Länge $\overline{1P}$ oder $\overline{2P}$ kennen. Da diese erst durch Messungen an beiden Stationen endgültig bestimmt wird, scheint man sich hier im Kreis zu bewegen. Die Korrektur $\dfrac{206265''\cdot\overline{21}}{\overline{2P}}\sin(\IXarc{1P}-\IXarc{12})$ ist jedoch stets nur sehr gering, da das Verhältnis $\dfrac{\overline{21}}{\overline{2P}}$ sehr klein ist. Eine ungefähre Kenntnis von $\overline{1P}$, die man sich jedes Mal auch ohne Kenntnis der Messungen in 2 verschaffen kann, reicht daher zur Bestimmung der Korrektur aus. ---

Die Berechnung der Zentrierungskorrektur bereitet also keine Schwierigkeiten, sobald man die Zentrierungselemente kennt. Ihre Bestimmung kann in manchen Fällen schwierig sein, und im Allgemeinen lässt sich darüber nichts sagen. Der Beobachter muss in jedem Fall selbst die zweckmäßigste Methode finden. Wir betrachten hier nur den Fall, in dem man von 1 nach 2 tatsächlich messen kann. Dann bestimmt \textsc{Gauss} den Azimut, indem er über der Mitte des Theodoliten einen feinen Gegenstand anbringt, etwa eine Stecknadel. Dann bringt er sein Auge mit dieser Stecknadel und dem Punkt 2 in eine Flucht und merkt sich den Punkt am Horizont, der dieser Richtung entspricht. Ist dort kein passender Gegenstand vorhanden, lässt er seinen Gehilfen eine Stange aufstellen. Dann misst er den Winkel zwischen einem beliebigen von 1 aus sichtbaren Hauptpunkt und dieser Stange und erhält dadurch den Azimut von 2. Es genügt übrigens in fast allen Fällen, ihn auf 2--4 Bogenminuten genau zu kennen. Lässt sich dieses Verfahren nicht anwenden, etwa weil 2 von 1 aus nicht sichtbar ist, so wählt man zwei Punkte $s$, $s'$, von denen aus 1 und 2 sichtbar sind, und visiert von diesen Punkten aus 1 und 2 an. Die Orientierung für die beiden gewählten Punkte lässt sich durch Einschneiden von 1 aus finden. Misst man nun die Entfernung $ss'$, erhält man durch eine einfache Rechnung die Lage von 1 und 2 in Bezug auf $s$, $s'$ und daraus sowohl $\overline{12}$ als auch $\IXarc{12}$.«

\medskip
In den Briefen an \textsc{Schumacher} unter [6] sind einige Schreibfehler verbessert worden.

\hfill\textsc{Krüger.}
\vfill
\begin{center}\rule{4cm}{.4pt}\end{center}

\clearpage\null
\clearpage
\vspace*{\fill}
\begin{center}{\LARGE ZUR NETZAUSGLEICHUNG.}\end{center}
\vfill
\clearpage\null
\clearpage
\begin{center}
{\Large NACHLASS UND BRIEFWECHSEL.}\\[2cm]
[1.]\\[3pt]
[Anzahl der Bedingungsgleichungen in einem Dreieckssystem.]
\end{center}
Ein System aus $p$ Punkten, die durch $l$ Linien verbunden sind, ergibt
\[
\begin{aligned}
l-p+1\quad&\text{Bedingungsgleichungen aus Winkelverhältnissen,}\\
l-2p+3\quad&\text{aus Seitenverhältnissen; zusammen also}\\
2l-3p+4.&
\end{aligned}
\]
\noindent\llap{.\hspace{1em}}\indent Bei den Messungen von 1824 ist $p=13$, $l=29$. Das ergibt 17 bzw. 6 Bedingungsgleichungen.

Für das ganze System ist $p=33$, $l=75$. Wir haben also
\begin{quote}
43 Bedingungsgleichungen der ersten,\\
12 Bedingungsgleichungen der zweiten Art.
\end{quote}
\begin{center}
[2.]\\[3pt]
Die 33 Hauptdreieckspunkte und ihre Verbindungen.
\end{center}
\noindent

\end{center}
\noindent\hfill38\textsuperscript{$\ast$}\hspace*{2.3cm}
\clearpage
\noindent300\hfill\textsc{Nachlass.}\hfill\mbox{}\par\medskip
\begin{center}
[3.]\\[4pt]
[Zusammenstellung der beobachteten Dreiecke und ihrer Winkelschlussfehler.]
\end{center}
\begin{center}
\begingroup
\fontsize{7.6}{9.2}\selectfont
\setlength{\tabcolsep}{2.1pt}
\GaussNewcommand{\arraystretch}{1.04}
%
\endgroup
\end{center}

[Zwischen den Winkelschlussfehlern der folgenden Dreiecke (ebenso zwischen den zugehörigen Normalgleichungen in Art.~4) bestehen folgende Beziehungen:
\[
%
\]
\endgroup

\clearpage
\noindent302\hfill\textbf{NACHLASS.}
\begin{center}[4.]\\[4pt]
[Normalgleichungen zu den Winkelgleichungen.]\end{center}

[Bezeichnen $(1.2)$, $(1.3)$, $(2.3)$ usw. die Verbesserungen der Richtungsbeobachtungen
$1.2$, $1.3$, $2.3$ usw., so ergeben sich für die 51 Dreiecke
die folgenden Bedingungsgleichungen:
\[
\begin{aligned}
+(1.2)-(2.1)+(2.3)-(3.2)+(3.1)-(1.3)-1{,}436&=0\\
+(2.4)-(4.2)+(4.3)-(3.4)+(3.2)-(2.3)+1{,}294&=0
\end{aligned}
\]
\begin{center}usw.\end{center}

Von diesen sind jedoch nur 43 voneinander unabhängig. Die Korrelaten
der Bedingungsgleichungen seien entsprechend den Dreiecksnummern $(1)$, $(2)$,
$(3)$ usw. Haben die Richtungen gleiche Gewichte und bleiben die
Bedingungsgleichungen aus den Seitenverhältnissen unberücksichtigt,
so gilt:
\[
\begin{aligned}
(1.2)&=-(2.1)=+(1)\\
(1.3)&=-(3.1)=-(1)\\
(2.3)&=-(3.2)=+(1)-(2)\\
(2.4)&=-(4.2)=+(2)\\
(3.4)&=-(4.3)=-(2)-(3)
\end{aligned}
\]
\begin{center}usw.\end{center}

Nur die Richtung $24.26$ (Bottel---Steinberg) hat das Gewicht $\frac14$ erhalten.
Ihre Verbesserung ist demnach
\[
(24.26)=4(36)-4(44).
\]

Setzt man diese Werte in die Bedingungsgleichungen ein, so erhält man
die Normalgleichungen:
\[
\begin{aligned}
6(1)-2(2)\qquad-1{,}436&=0\\
-2(1)+6(2)+2(3)+1{,}294&=0
\end{aligned}
\]
\begin{center}usw.\end{center}

Da hier nur die Korrelaten zu berechnen sind, können sämtliche
Gleichungen durch 2 geteilt werden. Damit ergeben sich die folgenden
Gleichungen zur Bestimmung der Korrelaten.]

\newpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill303
\begingroup
\GaussNewcommand{\arraystretch}{1.16}
\begin{longtable}{@{}r@{\quad}l@{}}
1.&$0=-0{,}718+3(1)-(2)$\\
2.&$0=+0{,}647-(1)+3(2)+(3)$\\
3.&$0=+0{,}931+(2)+3(3)-(4)-(5)$\\
4.&$0=-0{,}340-(3)+3(4)$\\
5.&$0=-0{,}331-(3)+3(5)-(6)$\\
6.&$0=-0{,}032-(5)+3(6)-(7)-(8)$\\
(7.&$0=+0{,}233.5-(6)+3(7)+(8)+(9)-(10))$\\
8.&$0=+0{,}510.5-(6)+(7)+3(8)-(9)+(10)$\\
9.&$0=-0{,}442+(7)-(8)+3(9)+(10)-(11)$\\
10.&$0=-0{,}164.5-(7)+(8)+(9)+3(10)-(11)$\\
11.&$0=+0{,}600-(9)-(10)+3(11)-(12)$\\
12.&$0=-0{,}164-(11)+3(12)-(13)-(14)$\\
(13.&$0=-0{,}684-(12)+3(13)+(14)-(15)-(16)-(19))$\\
14.&$0=-0{,}569.5-(12)+(13)+3(14)+(16)+(17)-(18)+(19)$\\
(15.&$0=+0{,}886.5-(13)+3(15)+(16)-(17)+(20))$\\
16.&$0=+0{,}521-(13)+(14)+(15)+3(16)+(17)-(18)-(19)-(20)$\\
17.&$0=-0{,}740.5+(14)-(15)+(16)+3(17)-(18)+(20)-(21)$\\
18.&$0=-0{,}918.5-(14)-(16)-(17)+3(18)-(27)-(28)$\\
19.&$0=-0{,}406.5-(13)+(14)-(16)+3(19)+(20)$\\
20.&$0=-0{,}375+(15)-(16)+(17)+(19)+3(20)-(21)$\\
21.&$0=-0{,}672-(17)-(20)+3(21)-(22)-(23)$\\
22.&$0=+0{,}752.5-(21)+3(22)+(23)-(24)-(25)+(38)$\\
23.&$0=-0{,}228-(21)+(22)+3(23)+(25)+(26)-(29)-(38)$\\
24.&$0=+0{,}660-(22)+3(24)+(25)-(26)+(39)$\\
25.&$0=+0{,}108-(22)+(23)+(24)+3(25)+(26)-(29)+(38)-(39)$\\
26.&$0=-0{,}688.5+(23)-(24)+(25)+3(26)-(29)+(39)$\\
27.&$0=-1{,}577.5-(18)+3(27)+(28)-(29)+(30)+(31)$\\
28.&$0=-0{,}914-(18)+(27)+3(28)-(32)+(33)$\\
29.&$0=-0{,}600.5-(23)-(25)-(26)-(27)+3(29)-(30)-(31)$\\
30.&$0=-0{,}378+(27)-(29)+3(30)+(31)-(32)-(34)+(35)-(40)$\\
31.&$0=-0{,}900+(27)-(29)+(30)+3(31)-(35)-(37)+(40)$\\
32.&$0=+0{,}290-(28)-(30)+3(32)-(33)+(34)-(35)-(41)$\\
33.&$0=+0{,}061.5+(28)-(32)+3(33)+(34)-(36)-(41)$\\
(34.&$0=-0{,}179-(30)+(32)+(33)+3(34)-(35)-(36)+(41)-(42))$\\
\end{longtable}
\endgroup
\newpage
\noindent304\hfill\textbf{NACHLASS.}
\begingroup
\GaussNewcommand{\arraystretch}{1.16}
\begin{longtable}{@{}r@{\quad}l@{}}
(35.&$0=-0{,}270.5+(30)-(31)-(32)-(34)+3(35)+(37)+(40)-(43))$\\
36.&$0=-0{,}533.5-(33)-(34)+\frac92(36)+(37)-\frac52(44)$\\
37.&$0=-0{,}891-(31)+(35)+(36)+3(37)-(45)$\\
(38.&$0=+1{,}088+(22)-(23)+(25)+3(38)-(39))$\\
(39.&$0=-0{,}136+(24)-(25)+(26)-(38)+3(39))$\\
40.&$0=-0{,}792.5-(30)+(31)+(35)+3(40)-(43)$\\
41.&$0=-0{,}530.5-(32)-(33)+(34)+3(41)-(42)$\\
42.&$0=+0{,}684.5-(34)-(41)+3(42)-(43)-(44)$\\
43.&$0=+1{,}421-(35)-(40)-(42)+3(43)+(45)-(46)$\\
(44.&$0=-1{,}819-\frac52(36)-(42)+\frac92(44)+(45))$\\
45.&$0=+0{,}194.5-(37)+(43)+(44)+3(45)-(46)$\\
46.&$0=-1{,}470.5-(43)-(45)+3(46)-(47)$\\
47.&$0=-0{,}137.5-(46)+3(47)-(48)$\\
48.&$0=-0{,}649.5-(47)+3(48)-(49)$\\
49.&$0=-2{,}460-(48)+3(49)-(50)$\\
50.&$0=-0{,}774.5-(49)+3(50)-(51)$\\
51.&$0=+0{,}020-(50)+3(51).$\\
\end{longtable}
\endgroup

[Die eingeklammerten Normalgleichungen entsprechen den 8 abhängigen
Bedingungsgleichungen. Bei der Lösung sind die Korrelaten $(7)$, $(13)$, $(15)$,
$(34)$, $(35)$, $(38)$, $(39)$, $(44)$ gleich null zu setzen.]

\par\bigskip
\begin{center}
[5.]\\[4pt]
Bedingungsgleichungen der zweiten Art.
\end{center}

[Nach der Ausgleichung der Winkelschlussfehler der Dreiecke werden die
Bedingungsgleichungen aufgestellt, die sich aus den Seitenverhältnissen ergeben.

Für das Viereck $7.\ 8.\ 10.\,.\,.\,.\,.\,.\ 9$ gilt bei Wahl von 9 als Zentralpunkt:
\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}r r@{: }r r r l@{}}
\shortstack{im\\Dreieck}&\multicolumn{2}{c}{ausgegl. Winkel}&$\frac13$ Exzess&$\log\sin$&Verbesserung\quad]\\
7 auf&$7$&$66^\circ\ 1'\ 19''{,}151$&$-2''{,}269$&$9{,}960\,8021.983$&$+9.36\{(7.9)-(7.8)\}$\\
&$8$&$66\ \ 39\ \ 58{,}666$&$-2{,}269$&$9{,}962\,9416.342$&$+9.08\{(8.7)-(8.9)\}$\\[4pt]
$9$&$10$&$22\ \ 59\ \ 17{,}428$&$-0{,}794$&$9{,}591\,6628.409$&$+49.63\{(10.7)-(10.9)\}$\\
&$7$&$10\ \ 27\ \ 3{,}217$&$-0{,}794$&$9{,}258\,6108.427$&$+114.15\{(7.9)-(7.10)\}$\\
\end{tabular}
\end{center}
\newpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill305
\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}r r@{: }r r r l@{}}
$\bigl[$\shortstack{im\\Dreieck}&\multicolumn{2}{c}{ausgegl. Winkel}&$\frac13$ Exzess&$\log\sin$&Verbesserung\quad]\\
10 auf&$8$&$23^\circ\ 11'\ 52''{,}167$&$-1''{,}415$&$9{,}595\,3867.516$&$+49.13\{(8.9)-(8.10)\}$\\
&$10$&$57\ \ 33\ \ 19{,}333$&$-1{,}415$&$9{,}926\,2943.910$&$+13.39\{(10.8)-(10.9)\}$\\
\multicolumn{3}{@{}r}{}&&$9{,}997\,8605.641$&\\
\multicolumn{3}{@{}r}{}&&$0{,}333\,0519.982$&\\
\multicolumn{3}{@{}r}{}&&$9{,}669\,0923.606$&\\
\cline{5-5}
\multicolumn{3}{@{}r}{}&&$+49.229$&\\
\multicolumn{3}{@{}r}{}&&\textnormal{(vorher $+57$) [*)]}&\\
\end{tabular}
\end{center}

[Die Seitengleichung für $7.\ 8.\ 10.\,.\,.\,.\,.\,.\ 9$ lautet daher:]
\[
\begin{aligned}
0={}&+49{,}229-9{,}36(7.8)-104{,}79(7.9)+114{,}15(7.10)\\
&-9{,}08(8.7)+58{,}21(8.9)-49{,}13(8.10)\\
&+49{,}63(10.7)-13{,}39(10.8)-36{,}24(10.9).
\end{aligned}
\]

[Diese Gleichung wird wie folgt umgeformt. Ist bei der Ausgleichung
einer Figur neben einer Anzahl von Winkelgleichungen, deren konstante Glieder
null sind, nur eine Seitengleichung zu erfüllen, so genügt die Ausgleichung
\textls[120]{einer einzigen} Gleichung. Man erhält diese Gleichung, indem man
die Winkelgleichungen mit bestimmten Faktoren multipliziert
und zur Seitengleichung addiert. Die Faktoren sind so zu bestimmen,
dass die Summe der Quadrate der Koeffizienten in der umgeformten
Seitengleichung minimal wird. Man nehme also die bereits ausgeglichenen
Winkelgleichungen der Dreiecke 7, 9, 10:
\[
\begin{aligned}
+(7.9)-(9.7)+(9.8)-(8.9)+(8.7)-(7.8)&=0\\
+(7.9)-(9.7)+(9.10)-(10.9)+(10.7)-(7.10)&=0\\
+(8.9)-(9.8)+(9.10)-(10.9)+(10.8)-(8.10)&=0,
\end{aligned}
\]
Multipliziert man sie mit $x,y,z$ und addiert sie zur obigen Seitengleichung,
so ergibt sich zunächst:
\[
\begin{aligned}
0={}&+49{,}229-(9{,}36+x)(7.8)-(104{,}79-x-y)(7.9)+(114{,}15-y)(7.10)\\
&-(9{,}08-x)(8.7)+(58{,}21-x+z)(8.9)-(49{,}13+z)(8.10)\\
&-(x+y)(9.7)+(x-z)(9.8)+(y+z)(9.10)\\
&+(49{,}63+y)(10.7)-(13{,}39-z)(10.8)-(36{,}24+y+z)(10.9),
\end{aligned}
\]
\par\smallskip
\noindent\rule{0.25\textwidth}{0.4pt}\par
{\footnotesize
[*) Der eingeklammerte Wert $+57$ ergibt sich, wenn die Seitengleichung mit den beobachteten
Winkelwerten aus Art. 3 berechnet wird.]\par}
\vfill
\noindent\textsc{IX.}\hfill39
\newpage
\noindent306\hfill\textbf{NACHLASS.}\par\medskip
\noindent und minimiert man nun die Summe der Quadrate der Koeffizienten
der Verbesserungen, so müssen
\[
\begin{aligned}
6x+2y-2z&=+162{,}7\\
2x+6y+2z&=+133{,}1\\
-2x+2y+6z&=-130{,}2
\end{aligned}
\]
gelten.] Man erhält
\[
\begin{aligned}
x&=+7{,}76\\
y&=+29{,}21\\
z&=-28{,}85,
\end{aligned}
\]
und damit die so verbesserte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{I.}\quad 0={}&+49{,}229-17{,}12(7.8)-67{,}82(7.9)+84{,}94(7.10)\\
&-1{,}32(8.7)+21{,}60(8.9)-20{,}28(8.10)\\
&-36{,}97(9.7)+36{,}61(9.8)+0{,}36(9.10)\\
&+78{,}84(10.7)-42{,}24(10.8)-36{,}60(10.9).
\end{aligned}
\]

[Im Folgenden sind nur die ursprünglichen und die umgeformten
Seitengleichungen angegeben. Die Überschrift nennt jeweils die Figur, zu der
die betreffende Seitengleichung gehört, und die Dreiecke, deren Winkelgleichungen
zu ihrer Umformung verwendet werden. Anstelle der Faktoren
$x,y,z$ stehen die Dreiecksnummern.]

\par\bigskip
\begin{center}
$10.\ 12.\ 15\ .\,.\,.\,.\,.\ 13;$ Dreiecke 13, 16, 19.
\end{center}
\[
\begin{aligned}
0={}&-52{,}512+149{,}57(10.12)-153{,}88(10.13)+4{,}31(10.15)\\
\text{\scriptsize(vorher $+25$)}\quad&+39{,}11(12.10)-79{,}64(12.13)+40{,}53(12.15)\\
&+31{,}90(15.10)+275{,}39(15.12)-307{,}29(15.13).
\end{aligned}
\]
Man erhält
\[
13=-10{,}99,\qquad16=-10{,}52,\qquad19=+69{,}91,
\]
und damit die so ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{II.}\quad 0={}&-52{,}512+138{,}58(10.12)-153{,}41(10.13)+14{,}83(10.15)\\
&+50{,}10(12.10)-160{,}54(12.13)+110{,}44(12.15)\\
&-0{,}47(13.10)+80{,}90(13.12)-80{,}43(13.15)\\
&+21{,}38(15.10)+205{,}48(15.12)-226{,}86(15.13).
\end{aligned}
\]

\newpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill307
\begin{center}
$10.\ 14.\ 15\ .\,.\,.\,.\,.\ 13;$ Dreiecke 15, 16, 20.
\end{center}
\[
\begin{aligned}
0={}&-24{,}795+19{,}85(10.13)-24{,}16(10.14)+4{,}31(10.15)\\
\text{\scriptsize(vorher $-3$)}\quad&-28{,}59(14.10)+36{,}11(14.13)-7{,}52(14.15)\\
&+31{,}90(15.10)-60{,}96(15.13)+29{,}06(15.14).
\end{aligned}
\]
Man erhält
\[
15=+2{,}02,\qquad16=-12{,}98,\qquad20=+17{,}28,
\]
und damit die so ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{III.}\quad0={}&-24{,}795+8{,}89(10.13)-26{,}18(10.14)+17{,}29(10.15)\\
&+10{,}96(13.10)+19{,}30(13.14)-30{,}26(13.15)\\
&-26{,}57(14.10)+16{,}81(14.13)+9{,}76(14.15)\\
&+18{,}92(15.10)-30{,}70(15.13)+11{,}78(15.14).
\end{aligned}
\]

\par\bigskip
\begin{center}
$15.\ 17.\ 21\ .\,.\,.\,.\,.\ 16;$ Dreiecke 22, 23, 38.
\end{center}
\[
\begin{aligned}
0={}&+244{,}621+161{,}39(15.16)-157{,}83(15.17)-3{,}56(15.21)\\
\text{\scriptsize(vorher $-136$)}\quad&-5{,}33(17.15)+26{,}82(17.16)-21{,}49(17.21)\\
&+43{,}59(21.15)-543{,}19(21.16)+499{,}60(21.17).
\end{aligned}
\]
Man erhält
\[
22=-114{,}19,\qquad23=-15{,}66,\qquad38=+214{,}69,
\]
und damit die so ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{IV.}\quad0={}&+244{,}621+31{,}54(15.16)-43{,}64(15.17)+12{,}10(15.21)\\
&+129{,}85(16.15)+100{,}50(16.17)-230{,}35(16.21)\\
&-119{,}52(17.15)-73{,}68(17.16)+193{,}20(17.21)\\
&+27{,}93(21.15)-312{,}84(21.16)+284{,}91(21.17).
\end{aligned}
\]

\par\bigskip
\begin{center}
$15.\ 18.\ 21\ .\,.\,.\,.\,.\ 17;$ Dreiecke 24, 25, 39.
\end{center}
\[
\begin{aligned}
0={}&-153{,}010+52{,}46(15.17)-51{,}72(15.18)-0{,}74(15.21)\\
\text{\scriptsize(vorher $-114$)}\quad&-25{,}59(18.15)+31{,}52(18.17)-5{,}93(18.21)\\
&+39{,}28(21.15)-114{,}35(21.17)+75{,}07(21.18).
\end{aligned}
\]
Man erhält
\[
24=-14{,}27,\qquad25=-17{,}47,\qquad39=+36{,}75,
\]
\par\smallskip\noindent\hfill$39^\ast$
\newpage
\noindent308\hfill\textbf{NACHLASS.}\par\medskip
\noindent und damit die so ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{V.}\quad0={}&-153{,}010+20{,}72(15.17)-37{,}45(15.18)+16{,}73(15.21)\\
&+31{,}74(17.15)+22{,}48(17.18)-54{,}22(17.21)\\
&-39{,}86(18.15)+9{,}04(18.17)+30{,}82(18.21)\\
&+21{,}81(21.15)-60{,}13(21.17)+38{,}32(21.18).
\end{aligned}
\]

\par\bigskip
\begin{center}
$10.\ 14.\ 16.\ 21.\ 20.\ 19\ .\,.\,.\,.\,.\ 15;$ Dreiecke 17, 21, 23, 29, 27, 18.
\end{center}
\[
\begin{aligned}
0={}&+51{,}578+27{,}57(10.14)-44{,}56(10.15)+16{,}99(10.19)\\
\text{\scriptsize(vorher $+52$)}\quad&+6{,}33(14.10)-9{,}97(14.15)+3{,}64(14.16)\\
&+2{,}06(16.14)-17{,}01(16.15)+14{,}95(16.21)\\
&-0{,}09(19.10)-18{,}72(19.15)+18{,}81(19.20)\\
&-27{,}13(20.15)+25{,}24(20.19)+1{,}89(20.21)\\
&-61{,}19(21.15)+43{,}59(21.16)+17{,}60(21.20).
\end{aligned}
\]
Man erhält
\[
\begin{gathered}
17=-7{,}40,\quad21=+2{,}09,\quad23=+10{,}93,\\
29=-5{,}71,\quad27=-3{,}16,\quad18=+3{,}63,
\end{gathered}
\]
und damit die so ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{VI.}\quad0={}&+51{,}578+20{,}17(10.14)-33{,}53(10.15)+13{,}36(10.19)\\
&+13{,}73(14.10)-19{,}46(14.15)+5{,}73(14.16)\\
&-11{,}03(15.10)+9{,}49(15.14)+8{,}84(15.16)\\
&\qquad\quad+6{,}79(15.19)+2{,}55(15.20)-16{,}64(15.21)\\
&-0{,}03(16.14)-25{,}85(16.15)+25{,}88(16.21)\\
&+3{,}54(19.10)-25{,}51(19.15)+21{,}97(19.20)\\
&-29{,}68(20.15)+22{,}08(20.19)+7{,}60(20.21)\\
&-44{,}55(21.15)+32{,}66(21.16)+11{,}89(21.20).
\end{aligned}
\]

\par\bigskip
\begin{center}
$15.\ 20.\ 23\ .\,.\,.\,.\,.\ 25;$ Dreiecke 31, 35, 40.
\end{center}
\[
\begin{aligned}
0={}&-76{,}113+36{,}33(15.20)+255{,}65(15.23)-291{,}98(15.25)\\
\text{\scriptsize(vorher $-185$)}\quad&-6{,}66(20.15)-197{,}84(20.23)+204{,}50(20.25)\\
&+1{,}36(23.15)-22{,}92(23.20)+21{,}56(23.25).
\end{aligned}
\]
Man erhält
\[
31=-19{,}16,\qquad35=+119{,}26,\qquad40=-93{,}01,
\]
\newpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill309\par\medskip
\noindent und damit die so ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{VII.}\quad0={}&-76{,}113+17{,}17(15.20)+136{,}39(15.23)-153{,}56(15.25)\\
&+12{,}50(20.15)-104{,}83(20.23)+92{,}33(20.25)\\
&+120{,}62(23.15)-115{,}93(23.20)-4{,}69(23.25)\\
&-138{,}42(25.15)+112{,}17(25.20)+26{,}25(25.23).
\end{aligned}
\]

\par\bigskip
\begin{center}
$15.\ 23.\ 24\ .\,.\,.\,.\,.\ 22;$ Dreiecke 32, 33, 41.
\end{center}
\[
\begin{aligned}
0={}&+63{,}032-149{,}58(15.22)+80{,}92(15.23)+68{,}66(15.24)\\
\text{\scriptsize(vorher $+98$)}\quad&+29{,}24(23.15)-56{,}45(23.22)+27{,}21(23.24)\\
&+25{,}29(24.15)-55{,}27(24.22)+29{,}98(24.23).
\end{aligned}
\]
Man erhält
\[
32=-18{,}79,\qquad33=+16{,}52,\qquad41=-0{,}49,
\]
und damit die so ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{VIII.}\quad0={}&+63{,}032-114{,}27(15.22)+62{,}13(15.23)+52{,}14(15.24)\\
&-35{,}31(22.15)+18{,}30(22.23)+17{,}01(22.24)\\
&+48{,}03(23.15)-74{,}75(23.22)+26{,}72(23.24)\\
&+41{,}81(24.15)-72{,}28(24.22)+30{,}47(24.23).
\end{aligned}
\]

\par\bigskip
\begin{center}
$19.\ 20.\ 23.\ 22\ .\,.\,.\,.\,.\ 15;$ Dreiecke 27, 30, 32, 28.
\end{center}
\[
\begin{aligned}
0={}&-25{,}870+16{,}89(19.15)-18{,}81(19.20)+1{,}92(19.22)\\
\text{\scriptsize(vorher $-17$)}\quad&+29{,}51(20.15)-25{,}24(20.19)-4{,}27(20.23)\\
&+1{,}39(22.15)+16{,}07(22.19)-17{,}46(22.23)\\
&-51{,}25(23.15)+22{,}01(23.20)+29{,}24(23.22).
\end{aligned}
\]
Man erhält
\[
27=+3{,}33,\quad30=+11{,}16,\quad32=-16{,}71,\quad28=-11{,}62,
\]
und damit die so ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{IX.}\quad0={}&-25{,}870+8{,}29(15.19)+14{,}49(15.20)+5{,}09(15.22)\\
&\qquad\quad-27{,}87(15.23)\\
&+8{,}60(19.15)-22{,}14(19.20)+13{,}54(19.22)\\
&+15{,}02(20.15)-21{,}91(20.19)+6{,}89(20.23)\\
&-3{,}70(22.15)+4{,}45(22.19)-0{,}75(22.23)\\
&-23{,}38(23.15)+10{,}85(23.20)+12{,}53(23.22).
\end{aligned}
\]

\newpage
\noindent310\hfill\textbf{NACHLASS.}
\begin{center}
$15.\ 25.\ 27.\ 24\ .\,.\,.\,.\,.\ 23;$ Dreiecke 35, 43, 42, 34.
\end{center}
\[
\begin{aligned}
0={}&+332{,}394-289{,}80(15.23)+255{,}65(15.25)+34{,}15(15.24)\\
\text{\scriptsize(vorher $+36$)}\quad&+5{,}70(24.15)-9{,}98(24.23)+4{,}28(24.27)\\
&+0{,}37(25.15)-29{,}27(25.23)+28{,}90(25.27)\\
&-371{,}54(27.23)+347{,}95(27.25)+23{,}59(27.24).
\end{aligned}
\]
Man erhält
\[
35=-48{,}79,\quad43=+85{,}19,\quad42=-26{,}30,\quad34=+26{,}35,
\]
und damit die so ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{X.}\quad0={}&+332{,}394-214{,}66(15.23)+7{,}80(15.24)+206{,}86(15.25)\\
&-75{,}14(23.15)+52{,}65(23.24)+133{,}98(23.25)\\
&\qquad\quad-111{,}49(23.27)\\
&+32{,}05(24.15)-62{,}63(24.23)+30{,}58(24.27)\\
&+49{,}16(25.15)-163{,}25(25.23)+114{,}09(25.27)\\
&-260{,}05(27.23)-2{,}71(27.24)+262{,}76(27.25).
\end{aligned}
\]

\par\bigskip
\begin{center}
$15.\ 23.\ 27.\ 26\ .\,.\,.\,.\,.\ 24;$ Dreiecke 34, 42, 44, 36.
\end{center}
\[
\begin{aligned}
0={}&-305{,}978+34{,}15(15.23)-283{,}83(15.24)+249{,}68(15.26)\\
\text{\scriptsize(vorher $-268$)}\quad&+6{,}24(23.15)-18{,}52(23.24)+12{,}28(23.27)\\
&+13{,}99(26.15)-16{,}19(26.24)+2{,}20(26.27)\\
&+23{,}59(27.23)-171{,}12(27.24)+147{,}53(27.26).
\end{aligned}
\]
Man erhält, [wenn man beachtet, dass die in XI und auch in der
folgenden Bedingungsgleichung XII vorkommende Verbesserung \((24.26)\) das
Gewicht \(\frac{1}{2}\) hat]
\[
34=-26{,}82,\quad42=+17{,}56,\quad44=-2{,}46,\quad36=+48{,}60,
\]
und damit die so ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{XI.}\quad0={}&-305{,}978+7{,}33(15.23)-208{,}41(15.24)+201{,}08(15.26)\\
&+33{,}06(23.15)-62{,}90(23.24)+29{,}84(23.27)\\
&-75{,}42(24.15)+44{,}38(24.23)+102{,}12\frac{(24.26)}{2}\\
&\qquad\quad-20{,}02(24.27)\\
&+62{,}59(26.15)-67{,}25(26.24)+4{,}66(26.27)\\
&+6{,}03(27.23)-151{,}10(27.24)+145{,}07(27.26).
\end{aligned}
\]

\newpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill311
\begin{center}
$23.\ 24.\ 26.\ 25\ .\,.\,.\,.\,.\ 27;$ Dreiecke 42, 44, 45, 43.
\end{center}
\[
\begin{aligned}
0={}&+10{,}719-12{,}28(23.24)+25{,}51(23.25)-13{,}23(23.27)\\
\text{\scriptsize(vorher $+39$)}\quad&-4{,}28(24.23)-0{,}79(24.26)+5{,}07(24.27)\\
&-28{,}90(25.23)+16{,}37(25.26)+12{,}53(25.27)\\
&-2{,}20(26.24)+5{,}83(26.25)-3{,}63(26.27).
\end{aligned}
\]
Man erhält
\[
42=-5{,}14,\quad44=-3{,}53,\quad45=+5{,}92,\quad43=-17{,}05,
\]
und damit die so ergänzte Bedingungsgleichung:
\[
\begin{aligned}
\mathrm{XII.}\quad0={}&+10{,}719-7{,}14(23.24)+8{,}46(23.25)-1{,}32(23.27)\\
&-9{,}42(24.23)+5{,}48\frac{(24.26)}{2}+6{,}68(24.27)\\
&-11{,}85(25.23)+10{,}45(25.26)+1{,}40(25.27)\\
&-5{,}73(26.24)+11{,}75(26.25)-6{,}02(26.27)\\
&-11{,}91(27.23)-1{,}61(27.24)+11{,}13(27.25)\\
&\qquad\quad+2{,}39(27.26).
\end{aligned}
\]

\begin{center}
\textbf{[6.]}\par\medskip
[Normalgleichungen, die den Seitengleichungen entsprechen.]
\end{center}

[Die Bedingungsgleichungen des vorhergehenden Artikels hängen durch
gemeinsame Verbesserungen wie folgt zusammen:
\begin{center}
\begin{tabular}{rcl}
I    & mit & keiner\\
II   & \guillemotright & III, VI\\
III  & \guillemotright & II, VI\\
IV   & \guillemotright & V, VI\\
V    & \guillemotright & IV, VI\\
VI   & \guillemotright & II, III, IV, V, VII, IX\\
VII  & \guillemotright & VI, VIII, IX, X, XI, XII\\
VIII & \guillemotright & VII, IX, X, XI, XII\\
IX   & \guillemotright & VI, VII, VIII, X, XI\\
X    & \guillemotright & VII, VIII, IX, XI, XII\\
XI   & \guillemotright & VII, VIII, IX, X, XII\\
XII  & \guillemotright & VII, VIII, X, XI.
\end{tabular}
\end{center}

\medskip
\noindent312\hfill\textbf{NACHLASS.}\par\medskip
Aus den 12 Bedingungsgleichungen, die sich aus den Seitenverhältnissen
ergeben, erhält man die folgenden Ausdrücke für die Verbesserungen, wenn $A$, $B$,
$\ldots$, $M$ die Korrelaten der Gleichungen I, II, $\ldots$, XII bezeichnen:
\[
\begin{array}[t]{r@{\,=\,}r}
(7\mathpunct{.}8) & -17{,}12\,A\\
(7\mathpunct{.}9) & -67{,}82\,A\\
(7\mathpunct{.}10) & +84{,}94\,A\\
(8\mathpunct{.}7) & -1{,}32\,A\\
\multicolumn{2}{c}{\text{usw.}}
\end{array}
\qquad
\begin{array}[t]{r@{\,=\,}r@{\;}r@{\;}r}
(10\mathpunct{.}12) & +138{,}58\,B & &\\
(10\mathpunct{.}13) & -153{,}41\,B & +8{,}89\,C &\\
(10\mathpunct{.}14) & \multicolumn{1}{c}{\ast} & -26{,}18\,C & +20{,}17\,F\\
(10\mathpunct{.}15) & +14{,}83\,B & +17{,}29\,C & -33{,}53\,F\\
(10\mathpunct{.}19) & \multicolumn{1}{c}{\ast} & \multicolumn{1}{c}{\ast} & +13{,}36\,F\\
\multicolumn{4}{c}{\text{usw.}}
\end{array}
\]

Setzt man diese Werte der Verbesserungen in die Bedingungsgleichungen ein,
so erhält man die Normalgleichungen:]

\begin{landscape}
\begingroup
\setlength{\arraycolsep}{2.5pt}
\GaussNewcommand{\arraystretch}{1.45}
\[
\begin{array}{r@{\;}r*{7}{r}}
0={} & +49{,}229 & +25034{,}2\,A & & & & & &\\[1em]
0={} & -52{,}512 & +190599\,B & +8690{,}5\,C & \multicolumn{1}{c}{\ast} & \multicolumn{1}{c}{\ast} & -733{,}0\,F & &\\
0={} & -24{,}795 & +8690{,}5\,B & +4994{,}7\,C & \multicolumn{1}{c}{\ast} & \multicolumn{1}{c}{\ast} & -1759{,}42\,F & &\\
0={} & +244{,}621 & \multicolumn{1}{c}{\ast} & \multicolumn{1}{c}{\ast} & +319933\,D & -31493\,E & -20702{,}3\,F & &\\
0={} & -153{,}010 & \multicolumn{1}{c}{\ast} & \multicolumn{1}{c}{\ast} & -31493\,D & +14744{,}5\,E & -1250{,}04\,F & &\\
0={} & +51{,}578 & -733{,}0\,B & -1759{,}42\,C & -20702{,}3\,D & -1250{,}04\,E & +10026{,}51\,F & -327{,}22\,G & -1542{,}13\,I
\\[1.5em]
0={} & -76{,}113 & -327{,}22\,F & +122589\,G & +14267{,}2\,H & -8163{,}9\,I & -81824\,K & +4987{,}3\,L & -350{,}74\,M\\
0={} & +63{,}032 & \multicolumn{1}{c}{\ast} & +14267{,}2\,G & +38017\,H & -4255{,}8\,I & -15700\,K & -12305{,}1\,L & -477{,}81\,M\\
0={} & -25{,}870 & -1542{,}13\,F & -8163{,}9\,G & -4255{,}8\,H & +3438{,}56\,I & +7739{,}4\,K & -977{,}22\,L & \multicolumn{1}{c}{\ast}\\
0={} & +332{,}394 & \multicolumn{1}{c}{\ast} & -81824\,G & -15700\,H & +7739{,}4\,I & +312374\,K & -19289{,}1\,L & +9819{,}25\,M\\
0={} & -305{,}978 & \multicolumn{1}{c}{\ast} & +4987{,}3\,G & -12305{,}1\,H & -977{,}22\,I & -19289{,}1\,K & +160725\,L & +1292{,}98\,M\\
0={} & +10{,}719 & \multicolumn{1}{c}{\ast} & -350{,}74\,G & -477{,}81\,H & \multicolumn{1}{c}{\ast} & +9819{,}25\,K & +1292{,}98\,L & +1020{,}37\,M.
\end{array}
\]
\endgroup
\end{landscape}

\clearpage
\begin{center}
\textbf{[7.]}\par\medskip
[Die Verbesserungen.]
\end{center}

[Die 4-mal durchgeführte abwechselnde Ausgleichung in 2 Gruppen, bei der
zuerst nur die Winkelgleichungen berücksichtigt wurden, dann nur die dadurch
geänderten Seitengleichungen, darauf erneut die verbesserten Winkelgleichungen
usw., hat die folgenden Verbesserungen geliefert:]

\medskip
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill313\par
\begin{center}
\small
\setlength{\arraycolsep}{1.5pt}
\GaussNewcommand{\arraystretch}{1.04}
$\begin{array}[t]{r@{\,=\,}r}
(1\mathpunct{.}3)&-0^{\prime\prime}{,}225\\
(1\mathpunct{.}2)&+0{,}225\\[.55em]
(2\mathpunct{.}1)&-0{,}225\\
(2\mathpunct{.}3)&+0{,}267\\
(2\mathpunct{.}4)&-0{,}042\\[.55em]
(3\mathpunct{.}4)&+0{,}337\\
(3\mathpunct{.}2)&-0{,}267\\
(3\mathpunct{.}5)&-0{,}310\\
(3\mathpunct{.}1)&+0{,}225\\
(3\mathpunct{.}6)&+0{,}015\\[.55em]
(4\mathpunct{.}3)&-0{,}337\\
(4\mathpunct{.}8)&+0{,}073\\
(4\mathpunct{.}7)&-0{,}061\\
(4\mathpunct{.}5)&+0{,}283\\
(4\mathpunct{.}2)&+0{,}042\\[.55em]
(5\mathpunct{.}6)&-0{,}015\\
(5\mathpunct{.}3)&+0{,}310\\
(5\mathpunct{.}4)&-0{,}283\\
(5\mathpunct{.}7)&-0{,}012\\[.55em]
(6\mathpunct{.}3)&-0{,}015\\
(6\mathpunct{.}5)&+0{,}015\\[.55em]
(7\mathpunct{.}4)&+0{,}061\\
(7\mathpunct{.}8)&+0{,}183\\
(7\mathpunct{.}10)&-0{,}395\\
(7\mathpunct{.}9)&+0{,}139\\
(7\mathpunct{.}5)&+0{,}012\\[.55em]
(8\mathpunct{.}10)&+0{,}176\\
(8\mathpunct{.}9)&+0{,}044\\
(8\mathpunct{.}7)&-0{,}146\\
(8\mathpunct{.}4)&-0{,}073\\[.55em]
(9\mathpunct{.}8)&-0{,}160\\
(9\mathpunct{.}10)&+0{,}212\\
(9\mathpunct{.}11)&-0{,}122\\
(9\mathpunct{.}7)&+0{,}070
\end{array}\quad
\begin{array}[t]{r@{\,=\,}r}
(10\mathpunct{.}8)&-0^{\prime\prime}{,}051\\
(10\mathpunct{.}19)&-1{,}046\\
(10\mathpunct{.}15)&+0{,}214\\
(10\mathpunct{.}14)&+0{,}542\\
(10\mathpunct{.}13)&-0{,}210\\
(10\mathpunct{.}12)&+0{,}321\\
(10\mathpunct{.}11)&+0{,}301\\
(10\mathpunct{.}9)&-0{,}140\\
(10\mathpunct{.}7)&+0{,}069\\[.55em]
(11\mathpunct{.}9)&+0{,}122\\
(11\mathpunct{.}10)&-0{,}301\\
(11\mathpunct{.}12)&+0{,}179\\[.55em]
(12\mathpunct{.}11)&-0{,}179\\
(12\mathpunct{.}10)&-0{,}312\\
(12\mathpunct{.}13)&+0{,}113\\
(12\mathpunct{.}15)&+0{,}378\\[.55em]
(13\mathpunct{.}10)&+0{,}295\\
(13\mathpunct{.}15)&-0{,}304\\
(13\mathpunct{.}14)&+0{,}125\\
(13\mathpunct{.}12)&-0{,}117\\[.55em]
(14\mathpunct{.}13)&+0{,}046\\
(14\mathpunct{.}10)&-0{,}806\\
(14\mathpunct{.}15)&+0{,}237\\
(14\mathpunct{.}16)&+0{,}525\\[.55em]
(15\mathpunct{.}10)&-0{,}020\\
(15\mathpunct{.}19)&-0{,}136\\
(15\mathpunct{.}26)&-0{,}401\\
(15\mathpunct{.}24)&-0{,}180\\
(15\mathpunct{.}22)&+0{,}399\\
(15\mathpunct{.}23)&+0{,}093\\
(15\mathpunct{.}25)&-0{,}320\\
(15\mathpunct{.}20)&+0{,}625\\
(15\mathpunct{.}21)&+0{,}318\\
(15\mathpunct{.}18)&+0{,}108\\
(15\mathpunct{.}17)&+0{,}304\\
(15\mathpunct{.}16)&-0{,}301\\
(15\mathpunct{.}14)&-0{,}131
\end{array}\quad
\begin{array}[t]{r@{\,=\,}r}
(15\mathpunct{.}12)&-0^{\prime\prime}{,}361\\
(15\mathpunct{.}13)&+0{,}001\\[.55em]
(16\mathpunct{.}14)&-0{,}528\\
(16\mathpunct{.}15)&+0{,}359\\
(16\mathpunct{.}21)&+0{,}548\\
(16\mathpunct{.}17)&-0{,}379\\[.55em]
(17\mathpunct{.}16)&+0{,}386\\
(17\mathpunct{.}15)&+0{,}225\\
(17\mathpunct{.}21)&-0{,}620\\
(17\mathpunct{.}18)&+0{,}008\\[.55em]
(18\mathpunct{.}17)&+0{,}338\\
(18\mathpunct{.}15)&-0{,}958\\
(18\mathpunct{.}21)&+0{,}620\\[.55em]
(19\mathpunct{.}22)&-0{,}207\\
(19\mathpunct{.}20)&-1{,}176\\
(19\mathpunct{.}15)&+0{,}346\\
(19\mathpunct{.}10)&+1{,}037\\[.55em]
(20\mathpunct{.}23)&+0{,}118\\
(20\mathpunct{.}25)&+0{,}448\\
(20\mathpunct{.}21)&-0{,}954\\
(20\mathpunct{.}15)&-0{,}242\\
(20\mathpunct{.}19)&+0{,}630\\[.55em]
(21\mathpunct{.}15)&+0{,}148\\
(21\mathpunct{.}20)&+0{,}946\\
(21\mathpunct{.}18)&+0{,}140\\
(21\mathpunct{.}17)&-0{,}496\\
(21\mathpunct{.}16)&-0{,}738\\[.55em]
(22\mathpunct{.}24)&-0{,}256\\
(22\mathpunct{.}23)&+0{,}152\\
(22\mathpunct{.}15)&-0{,}317\\
(22\mathpunct{.}19)&+0{,}421\\[.55em]
(23\mathpunct{.}27)&+0{,}479\\
(23\mathpunct{.}25)&-0{,}462\\
(23\mathpunct{.}20)&-0{,}048
\end{array}\quad
\begin{array}[t]{r@{\,=\,}r}
(23\mathpunct{.}15)&-0^{\prime\prime}{,}182\\
(23\mathpunct{.}22)&+0{,}013\\
(23\mathpunct{.}24)&+0{,}201\\[.55em]
(24\mathpunct{.}26)&-0{,}472\\
(24\mathpunct{.}27)&+0{,}500\\
(24\mathpunct{.}23)&-0{,}183\\
(24\mathpunct{.}22)&+0{,}282\\
(24\mathpunct{.}15)&-0{,}482\\[.55em]
(25\mathpunct{.}26)&+0{,}260\\
(25\mathpunct{.}23)&+0{,}523\\
(25\mathpunct{.}27)&-0{,}960\\
(25\mathpunct{.}28)&+0{,}648\\
(25\mathpunct{.}20)&-0{,}318\\
(25\mathpunct{.}15)&-0{,}153\\[.55em]
(26\mathpunct{.}27)&-0{,}676\\
(26\mathpunct{.}25)&-0{,}353\\
(26\mathpunct{.}24)&+0{,}097\\
(26\mathpunct{.}15)&+0{,}934\\[.55em]
(27\mathpunct{.}29)&-0{,}547\\
(27\mathpunct{.}28)&-0{,}100\\
(27\mathpunct{.}25)&+0{,}484\\
(27\mathpunct{.}23)&+0{,}068\\
(27\mathpunct{.}24)&-0{,}898\\
(27\mathpunct{.}26)&+0{,}993\\[.55em]
(28\mathpunct{.}27)&+0{,}101\\
(28\mathpunct{.}29)&-0{,}310\\
(28\mathpunct{.}30)&+0{,}857\\
(28\mathpunct{.}25)&-0{,}648\\[.55em]
(29\mathpunct{.}31)&-1{,}373\\
(29\mathpunct{.}30)&+0{,}516\\
(29\mathpunct{.}28)&+0{,}310\\
(29\mathpunct{.}27)&+0{,}547\\[.55em]
(30\mathpunct{.}31)&+0{,}570\\
(30\mathpunct{.}32)&+0{,}803\\
(30\mathpunct{.}28)&-0{,}857
\end{array}$
\end{center}
\noindent\footnotesize IX.\hfill40\normalsize

\newpage
\noindent314\hfill\textbf{NACHLASS.}\par\medskip
\begin{center}
\small
\setlength{\arraycolsep}{1.5pt}
$\begin{array}[t]{r@{\,=\,}r}
(30\mathpunct{.}29)&-0^{\prime\prime}{,}516
\end{array}\quad
\begin{array}[t]{r@{\,=\,}r}
(31\mathpunct{.}33)&-0^{\prime\prime}{,}261\\
(31\mathpunct{.}32)&-0{,}542\\
(31\mathpunct{.}30)&-0{,}570\\
(31\mathpunct{.}29)&+1{,}373
\end{array}\quad
\begin{array}[t]{r@{\,=\,}r}
(32\mathpunct{.}31)&+0^{\prime\prime}{,}542\\
(32\mathpunct{.}33)&+0{,}261\\
(32\mathpunct{.}30)&-0{,}803
\end{array}\quad
\begin{array}[t]{r@{\,=\,}r}
(33\mathpunct{.}32)&-0^{\prime\prime}{,}261\\
(33\mathpunct{.}31)&+0{,}261.
\end{array}$
\end{center}

[Für jede Station ist die Summe der Verbesserungen null. Bei Station 24
ist jedoch zu beachten, dass die Richtungsverbesserung $(24\mathpunct{.}26)$
das Gewicht $\frac{1}{4}$ hat.

Der mittlere Fehler einer Richtung beträgt demnach]
\[
\mathop{\vcenter{\hbox{\Large$\surd$}}}\nolimits\frac{31{,}332385}{55}
=\pm0^{\prime\prime}{,}7548.
\]

[Bildet man aus den Richtungsverbesserungen die Winkelverbesserungen
und korrigiert damit die beobachteten Winkelwerte aus Art.\ 3, so erhält man
die in der folgenden Tabelle zusammengestellten ausgeglichenen Dreieckswinkel.]

\begin{center}\textbf{[8.]}\par\medskip
\textbf{Ausgleichungswerte.}\end{center}
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.02}
\end{center}

[Der Anschluss an die Seite 21 (Hamburg)---Hohenhorn, deren Logarithmus
$4{,}431\,0013$ beträgt, wird durch die folgenden Dreiecke hergestellt.]

\begin{center}\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.04}
%
\end{center}

\clearpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill317
\begin{center}\textbf{[9.]}\par\medskip
\textbf{[Die Azimute der Seiten des sphäroidischen und des ebenen Dreieckssystems.]}\end{center}
\begin{center}\footnotesize\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.05}
%
\end{center}
\clearpage
\noindent318\hfill\textbf{NACHLASS UND BRIEFWECHSEL.}
\begin{center}\footnotesize\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.05}
%
\end{center}

[Zur Orientierung des Dreiecksnetzes diente das Azimut der Seite Göttingen,
Sternwarte (Theodolitstandort von 1823)---Nördliches Meridianzeichen.]
\begin{center}\rule{.23\linewidth}{.35pt}\end{center}

\clearpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill319
\begin{center}\textbf{[10.]}\par\medskip
\textbf{[Briefwechsel zur Netzausgleichung.]}\end{center}

\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 2. November 1823.\end{center}

.\ .\ .\ .\ .\ .\ Ich habe nun die mühsame Ausgleichung aller meiner
Messungen von 1821---1823 abgeschlossen, soweit sie die Hauptdreiecke betrifft.
Nun stimmen sowohl die Summen der Winkel der einzelnen Dreiecke als auch die
Verhältnisse der Seiten in den gekreuzten Vierecken und Fünfecken genau überein,
und zwar nach den strengen Prinzipien der Wahrscheinlichkeitsrechnung, sine
ira et studio, und ohne jede Willkür. Letzteres scheint sich von den Messungen
anderer Geodäten nicht sagen zu lassen. Im ganzen System gibt es 76 Richtungen,
d.\ h.\ 38, jeweils hin und zurück. Bei \textls[120]{keiner} von ihnen hat
die Ausgleichung $1^{\prime\prime}$ betragen. Die größte ist $0^{\prime\prime}{,}813$
bei der Richtung von Nindorf nach Hamburg, wo es bei der rauchartigen Atmosphäre
und der Phasenstörung immer sehr schwierig war, den Michaelisthurm anzuvisieren.
Die nächstgrößte ist $0^{\prime\prime}{,}788$ bei der Richtung von Lüneburg nach
Wilsede. Dort war der Zielpunkt zwar ein Heliotroplicht, aber die Aufstellung
auf einem hölzernen Stativ in der Turmlaterne war gewiss weniger solide als
auf Steinpostamenten, und das Gewicht des Beobachters mag je nach seiner Stellung
Einfluss auf das Instrument gehabt haben. Der \textls[120]{mittlere} Fehler
aller Richtungen im Sinne meiner Theoria Combinationis ist $0^{\prime\prime}{,}486$.

Im ganzen System ergeben sich 26 Dreiecke, in denen ich alle Winkel
gemessen habe. Der größte Fehler in der Winkelsumme beträgt jetzt $2^{\prime\prime}{,}175$
im Dreieck Nindorf-Hamburg-Timpenberg, wofür vor allem die Richtung von
Nindorf nach Hamburg verantwortlich sein dürfte. Der nächstgrößte Fehler
liegt, wie schon oben erwähnt, im Dreieck Brocken-Hohehagen-Hils. Er beträgt
$1^{\prime\prime}{,}806$, wofür jetzt noch vor allem die Richtung vom Hils zum
Brocken verantwortlich sein dürfte.
\par\medskip
.\ .\ .\ .\ .\ .

\clearpage
\noindent320\hfill\textbf{BRIEFWECHSEL.}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Zeven, 6. Juli 1824.\end{center}

\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont\textsuperscript{*})}}
\makeatother
.\ .\ .\ .\ .\ .\ Die neuen Messungen aus dem Jahr 1823 [haben] im ganzen
System einige, wenn auch sehr kleine Änderungen bewirkt\footnote{Auch habe ich meiner jetzigen Rechnung \textsc{Walbecks} Abplattung \textls[120]{genau} zugrunde gelegt, während es bei der vorigen, wie Sie wissen, durch ein Versehen zu einer, wenn auch äußerst kleinen, Abweichung kam.}.
\par\medskip
.\ .\ .\ .\ .\ .
\endgroup

\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 14. Mai 1826.\end{center}

.\ .\ .\ .\ .\ .\ Ich war beträchtliche Zeit mit der Ausgleichung meines
Winkelsystems beschäftigt. Weil ich jede Willkür ausschließen wollte, war
das eine sehr beschwerliche Arbeit, da dabei alles miteinander zusammenhängt
und sich die Messungen in Jever gewissermaßen auf die in Göttingen auswirken.
Vielleicht hat noch nie jemand eine so komplizierte Elimination ausgeführt,
bei der 55 Gleichungen ebenso viele Unbekannte enthielten. Heute bin ich
damit fertig geworden, sodass nun alle 150 Richtungen des Systems mit den
kleinstmöglichen Änderungen so ausgeglichen sind, dass sie genau miteinander
übereinstimmen. Unter den 150 sind fünf, die um mehr als $1^{\prime\prime}$ geändert
werden mussten (die größten Änderungen betragen $1^{\prime\prime}{,}373$, nämlich
Garlste-Varel und Varel-Garlste), und der sogenannte mittlere Richtungsfehler
beträgt $0^{\prime\prime}{,}755$, viel mehr, als die gute Übereinstimmung der
Messungen untereinander auf jeder Station zulässt. Daher kann ich an der
Existenz der Seitenrefraktion in den flachen Gegenden gar nicht zweifeln.
In den höheren Gegenden sind die Ausgleichungen immer viel kleiner. ---

Es war eine langweilige Arbeit, zunächst alle Messungen sorgfältig vorzubereiten,
da ich nichts vernachlässigen wollte und die kleinen Reduktionen der Konsequenz
halber überall berücksichtigt werden sollten. \textsc{Bessel} hat, soweit ich
weiß, zuerst öffentlich von der Reduktion gesprochen, die sich daraus ergibt,
dass sich der Winkel der kürzesten Linie vom Winkel der Vertikalebene
unterscheidet. Er hat dabei die Punkte nur auf der Oberfläche des Sphäroids betrachtet:
\clearpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill321\par\medskip
\noindent Meistens beträgt diese Reduktion nur ein paar Tausendstel einer
Bogensekunde. Wollte ich sie aber einmal berücksichtigen, so durfte ich eine andere
nicht übergehen, die gewöhnlich viel größer (obgleich immer noch unbedeutend)
ist. Sie rührt daher, dass die Punkte, die auf ein und derselben Vertikallinie
liegen, nicht in ein und derselben Vertikalebene erscheinen, sodass sich eine
von der Höhe abhängige Reduktion ergibt. Sie hat immer das entgegengesetzte
Vorzeichen von \textsc{Bessels} Korrektur und ist schon bei mäßigen Höhen immer
größer, oft 4-mal oder 8-mal so groß, sodass jene immer aufgehoben und
weit übertroffen wird. Der größte Betrag in meinem System ergibt sich
von Lichtenberg zum Brocken, wo er $-0^{\prime\prime}{,}041$ ausmacht. ---
Die genaue Berechnung der 51 Dreiecke selbst wird jetzt ein Leichtes sein.
\par\medskip
.\ .\ .\ .\ .\ .

Ich habe mir heute noch etwas das System der \textsc{Krayenhoff}schen
Dreiecke im Inneren von Holland angesehen. Ich sehe immer mehr, wie wenig
Grund ich habe, mich über meinen größten Richtungsfehler von $1^{\prime\prime}{,}4$
zu beunruhigen. Wenn man \textsc{Krayenhoffs} Messungen oberflächlich prüft,
also die Summen der 3 Dreieckswinkel und den Horizontschluss, findet man
überall eine so gute Übereinstimmung, dass man versucht ist, diesen Messungen
eine Genauigkeit zuzuschreiben, von der sie doch \textls[120]{sehr} weit
entfernt sind. Nichts eignet sich für die Prüfung besser als die Verbindungen
von mehr als 3 Punkten, die miteinander verknüpfte Dreiecke ergeben. Hier
findet man häufig viel größere Abweichungen.
\begin{center}
\begin{tikzpicture}[x=1.3cm,y=1.3cm,line width=.45pt,font=\small\itshape]
\coordinate (H) at (0,1.30);
\coordinate (B) at (1.97,2.91);
\coordinate (D) at (3.33,2.27);
\coordinate (R) at (3.73,.33);
\coordinate (S) at (1.48,0);
\coordinate (L) at (2.24,1.28);
\draw (H)--(B)--(D)--(R)--(S)--cycle;
\draw (L)--(H) (L)--(B) (L)--(D) (L)--(R) (L)--(S);
\foreach \p in {H,B,D,R,S,L}{\draw[fill=white] (\p) circle[radius=1.6pt];}
\node[above=2pt] at (B) {Ballum};
\node[right=2pt] at (D) {Dockum};
\node[right=2pt] at (R) {Drachten};
\node[below left=1pt] at (S) {Sneek};
\node[below left=1pt] at (H) {Harlingen};
\node[anchor=east,xshift=-.18cm,yshift=.25cm] at (L) {Leeuwarden};
\end{tikzpicture}
\end{center}
\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont[\textsuperscript{*})]}}
\GaussNewcommand{\@makefntext}[1]{\parindent1em\noindent\hbox to1.8em{\hss[\textsuperscript{*})\ }#1]}
\makeatother
\noindent Zum Beispiel ergibt das System von 6 Punkten\footnote{Vgl. Band IV,
S.\ 82/87.} für Leeuwarden einen ausgezeichneten Horizontschluss, auf
$2^{\prime\prime}{,}197$ genau. Die Winkelsummen in den 5 Dreiecken weichen
jeweils ab um
\[
\begin{array}{r}
1^{\prime\prime}{,}432\\
0{,}714\\
0{,}759\\
2{,}842\\
2{,}590,
\end{array}
\]
\endgroup
\makeatletter
\def\ps@gaussIXfortyone{\def\@oddhead{}\def\@evenhead{}\def\@oddfoot{\small IX.\hfil41}\let\@evenfoot\@oddfoot}
\makeatother
\thispagestyle{gaussIXfortyone}
\clearpage
\noindent322\hfill\textbf{BRIEFWECHSEL.}\par\medskip
\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont\textsuperscript{*})}}
\makeatother
\noindent also auch noch erträglich. Prüft man aber die Seitenverhältnisse,
so zeigt sich, dass sich die Messungen nur durch viel größere Änderungen an
den 10 Winkeln am Rand in Einklang bringen lassen. Nach der Methode der
kleinsten Quadrate müsste man sie um
$3^{\prime\prime}{,}8$, $3^{\prime\prime}{,}6$, $3^{\prime\prime}{,}6$, $3^{\prime\prime}{,}3$, $3^{\prime\prime}{,}0$, $2^{\prime\prime}{,}7$, $2^{\prime\prime}{,}7$,
$1^{\prime\prime}{,}9$, $1^{\prime\prime}{,}1$, $0^{\prime\prime}{,}8$ ändern.
Wollte man die Änderungen so klein wie möglich halten, so müsste man sie
alle 10 gleich und jede $=3^{\prime\prime}$ setzen\footnote{\textsc{Krayenhoffs} eigene Ausgleichung, die aber nicht klar dargestellt ist, sondern erst herausgesucht werden muss, enthält hier zum Teil noch viel größere Änderungen, z.\ B.\ von $6^{\prime\prime}{,}253$ an dem einen Winkel in Drachten, $5^{\prime\prime}{,}530$ an einem Winkel in Dockum usw.}.
Man sieht also, dass bei solchen Messungen die Summe der 3 Dreieckswinkel oft
um mehr als $10^{\prime\prime}$ abweichen müsste. Davon sind die angegebenen
Zahlen aber weit entfernt, und somit [ist] gewiss, dass zumindest stets nur
so \textls[120]{ausgewählt} wurde, dass \textls[120]{diese} Prüfung aufgeht.
Dadurch müssen die Winkel aber offenbar oft eher verschlechtert als
verbessert werden, und es ergibt sich ein ganz falscher Maßstab für ihre
Genauigkeit. Um die Genauigkeit von Messungen angemessen beurteilen zu können,
darf nichts willkürlich ausgeschlossen werden. Die einfachen Prüfungen
anhand der Summen der 3 Dreieckswinkel und des Horizontschlusses sind wohl
allzu verführerisch, wenn auch nicht gerade zum Verfälschen, so doch zum
Auswählen und Ausschließen, was kaum besser ist. Leider lassen andere
Messungen, wie die von \textsc{Delambre}, außer den erwähnten fast keine
Prüfungen zu. Sonst würde man wohl oft ähnliche Abweichungen finden.

Bei meinem System hatte ich die Genugtuung, dass die Prüfungen beider
Arten Abweichungen von ganz derselben Größenordnung ergeben. Dass
Seitenrefraktionen so große Auswirkungen haben wie die Abweichungen in
\textsc{Krayenhoffs} Dreiecken, bezweifle ich allerdings, da seine Seiten
immer so kurz sind, seine Stationen hoch in der Luft liegen und Holland
wohl auch viel weniger durch Wald unterteilt ist als mein nördliches Gelände.
Bei ihm ist das Licht daher wohl selten oder nie so knapp an Hindernissen
vorbeigegangen, wie es im letzteren so häufig geschah. Ich würde die
Anomalien deshalb eher den Messungen selbst zuschreiben.
\endgroup

\clearpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill323
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 2. Mai 1837.\end{center}

.\ .\ .\ .\ .\ .\ Was die Berechnung der geodätischen Messungen betrifft, so
habe ich die Elimination bei meinen eigenen Hauptdreiecken von Göttingen
bis Jever, etwa 40 Dreiecken zwischen 33 Punkten, zwar vollständig und
mit aller Strenge durchgeführt. Trotz der Kunstgriffe, die ich dabei
freilich angewandt habe, war das damals aber eine sehr beschwerliche und
langwierige Arbeit. Allein diese Kunstgriffe Ihnen ausreichend zu erklären,
würde ein kleines Buch erfordern. Um dieses auszuarbeiten, müsste ich mich
erst wieder in die Sache einarbeiten, woran ich jetzt gar nicht denken kann.

\begingroup
\def\letterfourstars{*}
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont[\textsuperscript{\letterfourstars})]}}
\GaussNewcommand{\@makefntext}[1]{\parindent1em\noindent\hbox to2em{\hss[\textsuperscript{\letterfourstars})\ }#1]}
\makeatother
Bei den später von meinem Sohn, \textsc{Hartmann} und \textsc{Müller} ausgeführten
Dreiecken in Westfalen, im Lüneburgischen, im Harz und in der Wesergegend
sowie bei denen des vergangenen Jahres habe ich die äußerste Strenge
etwas gelockert und bin so vorgegangen, dass ich
\begin{list}{}{\setlength{\leftmargin}{2.4em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{.3em}\setlength{\topsep}{.3em}}
\item[1)] die Winkelbedingungen \textls[120]{allein} berücksichtigt und danach streng ausgeglichen habe. Dann habe ich
\item[2)] zu diesen ausgeglichenen Zahlen die neue Ausgleichung gesucht, die
die Seitenverhältnisse erfordern\footnote{Vgl. S.\ 253.}.
\end{list}
\def\letterfourstars{**}
\par\noindent\hspace*{\parindent}Wenn man sich die Mühe macht, dieses Verfahren wiederholt im Wechsel
anzuwenden, bis sich die Ergebnisse stabilisieren, wie ich es bereits im
Supplementum etc.\ p.\ 28\footnote{Band IV, S.\ 77/79.} empfohlen habe, gelangt man,
wie dort bewiesen ist, zu \textls[120]{genau} denselben Ergebnissen, wie wenn man
alle Bedingungen auf einmal berücksichtigt.
\par\medskip
.\ .\ .\ .\ .\ .
\endgroup

\bigskip
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 5. Juni 1838.\end{center}

Nach einem Satz, von dem ich nicht sicher weiß, ob ich ihn Ihnen früher
schon mitgeteilt habe, muss man, wenn in einem Dreieckssystem $p$ Punkte
durch $l$ Linien verbunden sind, unabhängig davon, ob deren Richtungen
nur einseitig oder in beiden Richtungen festgelegt sind, außer den Bedin-\par
\makeatletter
\def\ps@gaussIXfortyonestar{\def\@oddhead{}\def\@evenhead{}\def\@oddfoot{\hfil41\textsuperscript{*}\hspace{2em}}\let\@evenfoot\@oddfoot}
\makeatother
\thispagestyle{gaussIXfortyonestar}
\clearpage
\noindent324\hfill\textbf{BRIEFWECHSEL.}\par\medskip
\noindent gungsgleichungen der (ersten und) zweiten Klasse [den Horizontabschlüssen
und den Winkelgleichungen] noch $l-2p+3$ voneinander unabhängige Bedingungsgleichungen
erhalten. \textls[120]{Weder mehr noch weniger.} Es kann allerdings vorkommen, dass
sich diese nicht alle in die Form der dritten Klasse [der Seitengleichungen]
bringen lassen, etwa bei einem Ring von Dreiecken.
\begin{center}
\begin{tikzpicture}[x=.58cm,y=.58cm,line width=.65pt,line cap=round,line join=round]
\coordinate (A) at (1.05,5.3);
\coordinate (B) at (5.45,5.25);
\coordinate (C) at (5.35,0.1);
\coordinate (D) at (0,0.45);
\coordinate (E) at (1.68,3.85);
\coordinate (F) at (4.25,4.02);
\coordinate (G) at (4.75,1.45);
\coordinate (H) at (1.55,1.52);
\draw (A)--(B)--(C)--(D)--cycle;
\draw (E)--(F)--(G)--(H)--cycle;
\draw (A)--(E) (A)--(F) (B)--(F) (B)--(G)
      (C)--(G) (C)--(H) (D)--(H) (D)--(E);
\end{tikzpicture}
\end{center}

Ich lasse diese Ausnahme jedoch außer Betracht, da sie bei Ihrem System
nicht berücksichtigt werden muss.

Ich zähle nun
\[
\begin{aligned}
p&=24\ \text{Punkte}\\
l&=66,\ \text{nämlich }\begin{aligned}[t]22\ &\text{einseitige Richtungen,}\\44\ &\text{konjugierte Richtungen,}\end{aligned}
\end{aligned}
\]
sodass es 21 der fraglichen Bedingungsgleichungen geben muss, und so viele
haben Sie tatsächlich. Die Unabhängigkeit lässt sich prüfen, indem man die
$p$ geeignet anordnet, wobei ich von der Reihenfolge Ihrer Zahlen
1 .\ .\ .\ .\ 112 teilweise abweichen musste, und denselben Satz wiederholt
anwendet, während man nach und nach alle $p$ Punkte hinzunimmt. Auch diese
Prüfung haben Ihre 21 Gleichungen bestanden. In \textls[120]{Ihrer}
Nummerierung gibt es einige Unstimmigkeiten. 24 und 61 fehlen, sodass sich
insgesamt (wie oben $22+2\mathbin{.}44)=110$ Richtungen ergeben, und 112
steht an der falschen Stelle.

Nach dieser Prüfung zweifle ich nicht daran, dass Sie Ihre 21 Gleichungen
unbesorgt vorlegen können.

Wenn ich richtig gezählt habe, müssen Sie außerdem 24 Bedingungsgleichungen
der $2^{\mathrm{ten}}$ Klasse haben.

Auf einen Punkt bei der Ausführung muss ich Sie noch aufmerksam machen.
Falls ich das schon früher getan habe, möge die gute Absicht meine
Vergesslichkeit entschuldigen.

Bei der Aufstellung Ihrer Tabellen weichen Sie insofern von meiner Form ab,
als Sie alle Richtungen von \textls[120]{einer von ihnen} aus zählen, während ich
von einer gewissermaßen willkürlichen, genauer gesagt einer dem System\par
\clearpage
\noindent\textbf{ZUR NETZAUSGLEICHUNG.}\hfill325\par\medskip
\noindent fremden Richtung aus zähle. Sie dürfen daher bei der Ausführung
nicht vergessen, dass sämtliche Richtungen gleich zuverlässig oder,
genauer gesagt, gleich unzuverlässig sind und dass Sie also Ihre jeweilige
0 zu den zu korrigierenden Richtungen zählen müssen. Das Ergebnis wird
stets sein, dass die Summe aller Korrekturen an einem Standpunkt $=0$ wird.

\begingroup
\def\letterfivestars{*}
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont[\textsuperscript{\letterfivestars})]}}
\GaussNewcommand{\@makefntext}[1]{\parindent1em\noindent\hbox to2.4em{\hss[\textsuperscript{\letterfivestars})\ }#1]}
\makeatother
Ich bewundere aber Ihre Unerschrockenheit, eine so große Eliminationsarbeit
zu übernehmen. Den gleichen Mut hätte ich nicht gehabt. Bei meinen 33
Punkten war die Anzahl der Bedingungsgleichungen der $3^{\mathrm{ter}}$ Klasse
[der Seitengleichungen] viel kleiner (ich glaube 7)\footnote{Es sind 12.}.
Beschränkte man sich anfangs auf die Gleichungen der $2^{\mathrm{ten}}$ Klasse
[der Winkelgleichungen], war die Elimination trotz der großen Zahl dieser
Gleichungen auf indirektem Weg leicht, und Rechenfehler waren unmöglich. Da
sämtliche Richtungen hin und zurück gemessen worden waren, ließen sich
Änderungen vornehmen, die die Arbeit sehr erleichterten und rasch zu
stabilen Ergebnissen führten. Ich fürchte, dass Letzteres bei Ihnen in
viel geringerem Maß der Fall sein wird\def\letterfivestars{**}\footnote{Vgl. S.\ 250/251.}.
Wenn Sie sich aber das Ziel einmal gesetzt haben, bleiben Ihnen als Mittel
nur Aufmerksamkeit und Geduld.

Hätte ich diese Rechnungen selbst durchführen müssen, so hätte ich die drei
Orte, an denen nicht gemessen wurde, gar nicht in das System aufgenommen,
nicht weil ich das missbillige, sondern weil ich die große Arbeit gescheut
hätte. Wenn alle nur einseitig beobachteten Richtungen ausgeschlossen
würden, wäre die Ausgleichung des Systems sehr leicht. Allerdings gewinnt
bei Ihrem Vorhaben die Sicherheit durch die vollständige Berücksichtigung
erheblich. .\ .\ .\ .\ .\ .

Die Anordnung bei den Vierecken ist im Übrigen an sich willkürlich. Nur um
diese Willkür auszuschließen, befolge ich die von Ihnen zitierte
Regel\def\letterfivestars{***}\footnote{Vgl. den Brief an \textsc{Gerling} vom 11. Februar 1824, S.\ 249. \textsc{Gerling} hatte dazu
(am 2. Juni 1838) geschrieben: »Ich habe mir über den Grund der Regel bisher nur
insofern Rechenschaft geben können, als auf diese Weise verhältnismäßig die größten
Koeffizienten zum Vorschein kommen.«}, die außer dem von Ihnen richtig
erratenen keinen weiteren Vorzug hat.
\endgroup

\clearpage
\noindent326\hfill\textbf{BRIEFWECHSEL.\quad ZUR NETZAUSGLEICHUNG.}
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 14. November 1838.\end{center}

.\ .\ .\ .\ .\ .\ Gegen die Veröffentlichung der Formeln für die Anzahl der
Bedingungsgleichungen habe ich gar nichts einzuwenden. Es ist mir aber
\textls[120]{jetzt} unmöglich, die Ausnahmefälle präzise und erschöpfend zu
bezeichnen, und ich weiß auch nicht, ob dies überhaupt \textls[120]{möglich}
sein wird, ohne die Sache eingehender zu entwickeln. S[ine] m[editatione]
dürfte es genügen zu sagen, dass es in einem System von $p$ Punkten, zwischen
denen es $l$ Verbindungslinien gibt, wenn die Richtung jeder Verbindungslinie
an \textls[120]{beiden} Endpunkten gemessen, das heißt an eine andere Richtungslinie
des Systems geknüpft ist,

$l-p+1$ voneinander unabhängige Bedingungsgleichungen aus bloßen Winkelsummen
und außerdem noch

$l-2p+3$ \textls[120]{andere} Bedingungsgleichungen geben muss, die in den
\textls[120]{gewöhnlichsten} Fällen sämtlich unter die Kategorie der im
Supplem. Theor.\ p.\ 31 unter III[\textsuperscript{*})] angeführten fallen.
\par\medskip
\noindent\rule{.24\textwidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{1.5em}[\textsuperscript{*}) Band IV, S.\ 81.]\par}
\vspace{2em}
\begin{center}\rule{.18\textwidth}{.4pt}\end{center}

\clearpage
\noindent\textbf{BEMERKUNGEN. ZUR NETZAUSGLEICHUNG.}\hfill327

\begin{center}\textbf{BEMERKUNGEN.}\end{center}

\par\noindent\hspace*{\parindent}Von der Netzausgleichung sind nur einige lose, nicht nummerierte Blätter
vorhanden. Eine vollständige Rekonstruktion bis in alle Einzelheiten anhand
dieser Blätter --- sofern sie überhaupt möglich ist --- wäre mit
aufwendigen Rechnungen verbunden.

\par\noindent\hspace*{\parindent}Direkt aus diesen Blättern übernommen sind Art.~[2], die Normalgleichungen
des Art.~[4], die Seitengleichungen in Art.~[5] und die Tabelle unter [9],
der nur die Spaltenbezeichnungen hinzugefügt wurden. Nach diesen Blättern
zusammengestellt sind Art.~[3], die Tabellen der Art.~[7] und [8] sowie die
Normalgleichungen des Art.~[6]. Die Notiz [1] stammt aus einem Beobachtungs-
und Rechnungsheft zur hannoverschen Gradmessung aus dem Jahr 1825.

\par\noindent\hspace*{\parindent}Das Ausgleichungsverfahren von \textsc{Gauss} verläuft folgendermaßen.
Nachdem aus den Winkelgleichungen nach der Methode der kleinsten Quadrate
die Normalgleichungen auf S.~303 und 304 aufgestellt worden waren, löste
\textsc{Gauss} diese (auf indirektem Weg, vgl.~S.~325) und berechnete daraus
die Verbesserungen, die \textls[120]{allein} die Dreieckswinkelgleichungen erfüllen.
Mit den zum ersten Mal verbesserten Winkelwerten wurden die 12
Seitengleichungen in der für \textsc{Gauss} charakteristischen Weise
aufgestellt, S.~304---311. Für die Figur, auf die sich die Seitengleichung
bezieht, erreicht \textsc{Gauss} mit der modifizierten Seitengleichung, dass
die Ausgleichung, sofern diese Seitengleichung nicht mit einer anderen
zusammenhängt, stets nur die Winkelsummen der angrenzenden Dreiecke
beeinflusst und nicht die der inneren Dreiecke. Vgl.~den Brief an
\textsc{Gerling} vom 19.~Januar 1840, S.~253. Aus den umgeformten
Seitengleichungen wurden die 12 Normalgleichungen auf S.~312 hergeleitet.
Ihre Lösung liefert neue Werte für die Verbesserungen der Richtungen,
die \textls[120]{allein} die Seitengleichungen erfüllen. Nach dieser
ersten Ausgleichung werden die neu entstandenen Winkelschlussfehler der Dreiecke
wieder ausgeglichen. Mit den gefundenen Verbesserungen werden erneut die
Seitengleichungen und die zugehörigen Normalgleichungen aufgestellt, die
sich jetzt von den vorherigen nur in den konstanten Gliedern unterscheiden.
Ihre Lösung liefert wiederum neue Werte der Richtungsverbesserungen.
Auf diese Weise hat \textsc{Gauss} die Ausgleichung noch zweimal
wiederholt. Wie in Supplementum theor.~comb.~observ.~Art.~19 gezeigt
wird, führt dieses Verfahren zu denselben Werten wie die Ausgleichung
sämtlicher Winkel- und Seitengleichungen in einem einzigen Schritt. Dass
die Rechnung so schnell stabile Ergebnisse geliefert hat, liegt nach
\textsc{Gauss} an der von ihm gewählten Form der Seitengleichungen, vgl.~S.~251.

\par\noindent\hspace*{\parindent}Setzte man die Verbesserungen aus Art.~[7] in alle 51 Winkelgleichungen
ein, so ergäbe sich, wie aus der Zusammenstellung in Art.~[8] ersichtlich,
bei 11 Gleichungen der Fehler $0$, bei 18 Gleichungen der Fehler
$0^{\prime\prime}{,}001$, bei 18 Gleichungen der Fehler $0^{\prime\prime}{,}002$
und bei 4 Gleichungen der Fehler $0^{\prime\prime}{,}003$.

\par\noindent\hspace*{\parindent}\textsc{Gauss} hat die von den Punkten 28 bis 33 ausgehenden Richtungen
nochmals korrigiert. Woher diese Korrekturen stammen, ist nicht ersichtlich.
Wahrscheinlich gehen sie auf eine nachträgliche Änderung der beiden in
Langwarden beobachteten Winkel um $0^{\prime\prime}{,}128$ und
$0^{\prime\prime}{,}015$ zurück. Jedenfalls sind die unter [7] mitgeteilten
Verbesserungen, die zur Ableitung der folgenden Tabellen verwendet wurden,
diejenigen, die sich aus seiner Ausgleichung ergeben haben.

\par\noindent\hspace*{\parindent}Aus den 51 Winkelschlussfehlern der Dreiecke $w_i$ erhält man für den mittleren
Richtungsfehler $m$ nach der Näherungsformel
$\displaystyle m^2=\frac{1}{6\mathbin{.}51}\sum_{1}^{51}w_i^2$:
\[
m=\pm\,0^{\prime\prime}{,}643.
\]

\clearpage
\noindent328\hfill\textbf{BEMERKUNGEN. ZUR NETZAUSGLEICHUNG.}
\par\medskip

\par\noindent\hspace*{\parindent}Beim Anschluss des Punktes Hohenhorn an das Dreiecksnetz auf S.~316
mithilfe der Figur Hohenhorn.~21.~15.~17.~18 wurden die Seitenverhältnisse
und die Winkel der Gradmessung festgehalten. Die Dreiecksseite
Hamburg--Hohenhorn diente der hannoverschen Grad- und Landesvermessung
als Basis. Vgl.~Bestimmung des Breitenunterschiedes etc., S.~48, sowie
den Brief an \textsc{Schumacher} vom 22.~Dezember 1827, S.~281.

\par\noindent\hspace*{\parindent}Zu der Tabelle in Art.~[9] ist Folgendes zu bemerken. Die Darstellung
einer Dreiecksseite $i.k$ in der Ebene bilde mit der Geraden durch ihren
Anfangs- und Endpunkt die Winkel $\psi_{i.k}$ und $\psi_{k.i}$. Bezeichnet
$T$ das astronomische Azimut, $t$ das Azimut auf dem Sphäroid, $\Theta$
das Azimut in der Ebene und $\mathrm{c}$ die Meridiankonvergenz, so gilt
(vgl.~S.~201):
\[
\begin{array}{r@{\qquad}c}
1)&t_{i.k}=T_{i.k}+c_i\\[4pt]
2)&\Theta_{i.k}=t_{i.k}-\psi_{i.k},\qquad
\Theta_{k.i}=\Theta_{i.k}\pm180^\circ,\qquad
t_{k.i}=\Theta_{k.i}+\psi_{k.i}.
\end{array}
\]

\par\noindent\hspace*{\parindent}Die Berechnung von $\psi$ erfolgt nach der Formel in Art.~15, S.~159.
Vgl.~auch S.~216/217. Diese Formel setzt ebenso wie die zur Reduktion der
sphäroidischen Dreiecksseite auf die ebene die Kenntnis angenäherter
Koordinaten der Dreieckspunkte voraus, die man durch eine vorläufige
Berechnung mit geringer Genauigkeit bestimmen muss.

\par\noindent\hspace*{\parindent}Ist also im sphäroidischen Dreiecksnetz das astronomische Azimut
\textls[120]{einer} Dreiecksseite bekannt, so kann man durch wiederholte
Anwendung der Gleichungen (2) und mithilfe der Winkel des Netzes $t$ und
$\Theta$ für alle Seiten berechnen. Für alle Punkte auf dem Hauptmeridian
gilt nun $\mathrm{c}=0$. Geht daher die Dreiecksseite $1\,.\,2$, deren
Azimut beobachtet wurde, von einem Punkt dieses Meridians aus, so gilt
\[
\begin{array}{r@{\qquad}c}
3)&t_{1.2}=T_{1.2}.
\end{array}
\]

\par\noindent\hspace*{\parindent}Zur Orientierung des hannoverschen Dreieckssystems dient die Seite
Göttingen, Theodolithplatz 1823---Nördliches Meridianzeichen. Ihr Azimut
beträgt nach Art.~[9] $T_{1.2}=t_{1.2}=5^{\prime\prime}{,}473$.
In einem Brief an \textsc{Gerling} vom 26.~Dezember 1823
(vgl.~auch \textsc{Gerling}, Beiträge zur Geographie Kurhessens etc., S.~69)
gibt \textsc{Gauss} dafür $5^{\prime\prime}{,}471$ an. Aus den Koordinaten
des Theodolithplatzes von 1823 auf der Göttinger Sternwarte,
$x=-5{,}507\,\mathrm{m}$, $y=0$, und des nördlichen Meridianzeichens,
$x=-5019{,}756\,\mathrm{m}$, $y=-0{,}133\,\mathrm{m}$, Band~IV, S.~416/417,
ergibt sich ebenfalls das Azimut $=5^{\prime\prime}{,}471$.

\par\noindent\hspace*{\parindent}Sind nun die ebenen Azimute berechnet, wie in der Tabelle unter [9]
geschehen, so kann man aus ihnen die Winkel der ebenen Dreiecke
zusammenstellen und dann, wenn die lineare Länge einer Dreiecksseite
bekannt ist, die Längen aller übrigen Dreiecksseiten berechnen. Man muss
also nur \textls[120]{einmal} eine sphäroidische Dreiecksseite auf eine ebene
reduzieren. Diese Übertragung erfolgt nach der auf S.~215 angegebenen
Formel. Wendet man sie auf alle sphäroidischen Dreiecksseiten an, so
erhält man ebenfalls die ebenen Dreiecksseiten.

\par\noindent\hspace*{\parindent}Sind aber die Seiten der ebenen Dreiecke und ihre Azimute bekannt, so
lassen sich daraus leicht nacheinander die ebenen rechtwinkligen
Koordinaten der Dreieckspunkte berechnen.

\par\noindent\hspace*{\parindent}Die auf S.~299 wiedergegebene Karte des Dreiecksnetzes, das der
Ausgleichung unterzogen wurde, ist die Kopie einer Zeichnung, die
\textsc{Gauss} beim hannoverschen Kabinettsministerium
eingereicht hat. Im Original fehlen versehentlich die Richtungen
Wilsede-Brüttendorf und Timpenberg-Hamburg. Es enthält dagegen noch
den Anschluss der Punkte Hohenhorn und Lauenburg sowie den der Punkte
Wangeroog und Neuwerk.

\par\noindent\hspace*{\parindent}Zur Ausgleichung der in den ersten Jahren der Gradmessung beobachteten
Dreiecke vgl.~die weiter unten folgenden Briefe an \textsc{Bessel} vom
5.~November 1823 und an \textsc{Bohnenberger} vom 16.~November 1823.
\hfill\textsc{Krüger.}

\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{40mm}
\begin{center}
\Large\bfseries DREIECKSKRANZ UM OLDENBURG.
\end{center}
\vfill
\noindent IX.\hfill42
\clearpage\null\clearpage
\begin{landscape}
\begin{center}
\Large\bfseries NACHLASS.
\end{center}
\begin{center}
\bfseries Zur Ausgleichung des Dreieckskranzes, der das Oldenburger Gebiet umgibt.
\end{center}
\par\noindent\hspace*{\parindent}Die ursprüngliche Tabelle ist an die Seite Zeven-Steinberg angeschlossen,
[deren] vorausgesetzter Azimut in der Ebene \(1^{0}\,17'\,40''{,}568\) und deren logDist \(4{,}523\,5878\) betragen.
In der folgenden Tabelle sind alle Azimute auf die Ebene reduziert.
\par\medskip
\begingroup
\small
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.05}
\noindent
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tabular}{r|rrr|r||}
&\multicolumn{3}{c|}{\shortstack{[Ebener\\Beobachtungsw.]}}&[1. Ausgl.]\\[4pt]
&\multicolumn{3}{c|}{\textbf{1. Zeven}}&\\[3pt]
2&\(1^{0}\)&\(17'\)&\(39''{,}871\)&\(40''{,}568\)\\
21&53&26&5,943&5,235.5\\
20&124&13&47,140&47,150.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{2. Steinberg}}&\\[3pt]
3&36&16&55,159&57,067\\
21&106&46&4,198&2,987\\
1&181&17&41,266&40,569\\[6pt]
&\multicolumn{3}{c|}{\textbf{3. Asendorf}}&\\[3pt]
5&25&49&22,245&24,092\\
4&98&13&54,829&55,023\\
21&159&2&46,795&46,682\\
2&216&16&58,976&57,068\\[6pt]
&\multicolumn{3}{c|}{\textbf{4. Twistringen}}&\\[3pt]
6&47&24&55,642&56,367.5\\
21&200&32&28,288&27,951\\
3&278&13&55,217&55,023\\
5&330&2&34,130&33,935.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{5. Knickberg}}&\\[3pt]
7&37&16&32,547&33,219.5\\
6&87&27&23,007&23,987\\
4&150&2&33,742&33,936.5\\
3&205&49&25,941&24,094
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tabular}{r|rrr|r||}
&\multicolumn{3}{c|}{\shortstack{[Ebener\\Beobachtungsw.]}}&[1. Ausgl.]\\[4pt]
&\multicolumn{3}{c|}{\textbf{\shortstack{6. Mordkuhlen-\\berg}}}&\\[3pt]
8&\(16^{0}\)&\(10'\)&\(32''{,}113\)&\(32''{,}784\)\\
9&88&47&59,913&61,059.5\\
10&160&48&58,348&59,114.5\\
4&227&24&57,094&56,368.5\\
5&267&27&24,968&23,988\\
7&332&14&35,728&34,849.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{7. Nonnenstein}}&\\[3pt]
8&73&3&40,746&40,540\\
6&152&14&33,970&34,848.5\\
5&217&16&33,892&33,219.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{8. Dörenberg}}&\\[3pt]
9&155&5&19,362&19,827\\
6&196&10&33,455&32,784\\
7&253&3&40,334&40,540\\[6pt]
&\multicolumn{3}{c|}{\textbf{9. Quekenberg}}&\\[3pt]
11&159&44&54,268&55,012.5\\
10&210&48&6,055&6,922\\
6&268&48&2,206&1,059.5\\
8&335&5&20,293&19,828
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tabular}{r|rrr|r}
&\multicolumn{3}{c|}{\shortstack{[Ebener\\Beobachtungsw.]}}&[1. Ausgl.]\\[4pt]
&\multicolumn{3}{c|}{\textbf{10. Krapendorf}}&\\[3pt]
9&\(30^{0}\)&\(48'\)&\(7''{,}788\)&\(6''{,}921\)\\
11&98&33&4,402&4,679\\
12&172&39&16,470&17,826.5\\
6&340&48&59,881&59,114.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{11. Windberg}}&\\[3pt]
13&174&6&1,682&2,017.5\\
12&214&9&23,903&24,589\\
10&278&33&4,956&4,679\\
9&339&44&55,757&55,012.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{12. Westerstede}}&\\[3pt]
11&34&9&25,276&24,590\\
13&86&4&31,500&31,113\\
14&130&8&55,475&55,597.5\\
15&178&53&40,498&41,124\\
16&223&18&2,675&4,356\\
10&352&39&19,183&17,826.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{13. Leer}}&\\[3pt]
14&186&16&22,030&21,978.5\\
12&266&4&30,726&31,113\\
11&354&6&2,354&2,018.5
\end{tabular}
\end{minipage}
\par\endgroup
\vfill\hfill\(42^{*}\)
\clearpage
\noindent332\hfill\textbf{NACHLASS.}
\par\bigskip
\begingroup
\small
\setlength{\tabcolsep}{3pt}
\GaussNewcommand{\arraystretch}{1.1}
\noindent
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tabular}{r|rrr|r||}
&\multicolumn{3}{c|}{\shortstack{[Ebener\\Beobachtungsw.]}}&[1. Ausgl.]\\[4pt]
&\multicolumn{3}{c|}{\textbf{14. Aurich}}&\\[3pt]
13&\(6^{0}\)&\(16'\)&\(21''{,}927\)&\(21''{,}978.5\)\\
15&249&39&8,645&8,716\\
12&310&8&55,720&55,597.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{15. Jever}}&\\[3pt]
14&69&39&8,787&8,716\\
17&263&59&50,022&50,186.5\\
16&322&58&6,388&6,920.5\\
12&358&53&41,751&41,125\\[6pt]
&\multicolumn{3}{c|}{\textbf{16. Varel}}&\\[3pt]
12&43&18&6,038&4,357\\
15&142&58&7,453&6,920.5\\
17&207&44&1,620&1,240\\
18&239&21&2,220&2,335.5\\
19&292&10&0,264&2,742
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tabular}{r|rrr|r||}
&\multicolumn{3}{c|}{\shortstack{[Ebener\\Beobachtungsw.]}}&[1. Ausgl.]\\[4pt]
&\multicolumn{3}{c|}{\textbf{17. Langwarden}}&\\[3pt]
16&\(27^{0}\)&\(44'\)&\(0''{,}860\)&\(1''{,}240\)\\
15&83&59&50,352&50,187.5\\
18&283&31&20,848&20,632.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{18. Bremerlehe}}&\\[3pt]
16&59&21&2,451&2,335.5\\
17&103&31&20,418&20,633.5\\
20&304&0&38,544&38,541.5\\
19&347&18&42,192&42,094.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{19. Garlste}}&\\[3pt]
16&112&10&5,220&2,742\\
18&167&18&41,997&42,094.5\\
20&229&19&45,572&46,317\\
21&345&11&48,789&50,424.5
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.32\linewidth}\centering
\begin{tabular}{r|rrr|r}
&\multicolumn{3}{c|}{\shortstack{[Ebener\\Beobachtungsw.]}}&[1. Ausgl.]\\[4pt]
&\multicolumn{3}{c|}{\textbf{20. Brillit}}&\\[3pt]
21&\(19^{0}\)&\(41'\)&\(48''{,}938\)&\(49''{,}691\)\\
19&49&19&47,063&46,318\\
18&124&0&38,541&38,543.5\\
1&304&13&47,159&47,148.5\\[6pt]
&\multicolumn{3}{c|}{\textbf{21. Bremen}}&\\[3pt]
4&20&32&27,614&27,951\\
19&165&11&52,061&50,425.5\\
20&199&41&50,445&49,692\\
1&233&26&4,528&5,235.5\\
2&286&46&1,776&2,987\\
3&339&2&46,529&46,682
\end{tabular}
\end{minipage}
\par\endgroup
\end{landscape}
\clearpage
\begin{center}
\begin{tikzpicture}[x=.0115cm,y=-.0115cm,line width=.5pt]
\coordinate (O1) at (1283,419);
\coordinate (O2) at (1286,751);
\coordinate (O3) at (1117,1005);
\coordinate (O4) at (864,992);
\coordinate (O5) at (1020,1230);
\coordinate (O6) at (582,1266);
\coordinate (O7) at (768,1582);
\coordinate (O8) at (479,1688);
\coordinate (O9) at (271,1292);
\coordinate (O10) at (454,943);
\coordinate (O11) at (108,905);
\coordinate (O12) at (381,484);
\coordinate (O13) at (55,525);
\coordinate (O14) at (70,250);
\coordinate (O15) at (351,129);
\coordinate (O16) at (512,328);
\coordinate (O17) at (622,92);
\coordinate (O18) at (814,127);
\coordinate (O19) at (903,464);
\coordinate (O20) at (1088,292);
\coordinate (O21) at (973,668);
\draw (O1)--(O2)--(O3)--(O5)--(O7)--(O8)--(O9)--(O11)--(O13)--(O14)--(O15)--(O17)--(O18)--(O20)--cycle;
\draw (O4)--(O6)--(O10)--(O12)--(O16)--(O19)--(O21)--cycle;
\draw (O21)--(O1) (O21)--(O2) (O21)--(O3) (O4)--(O3) (O4)--(O5);
\draw (O6)--(O5) (O6)--(O7) (O6)--(O8) (O6)--(O9);
\draw (O10)--(O9) (O10)--(O11) (O12)--(O11) (O12)--(O13) (O12)--(O14) (O12)--(O15);
\draw (O16)--(O15) (O16)--(O17) (O16)--(O18) (O19)--(O18) (O19)--(O20) (O21)--(O20);
\foreach \n in {1,...,21}{\draw[fill=white] (O\n) circle[radius=1.2pt];}
\node[right,font=\small\itshape] at (O1) {1};
\node[right,font=\small\itshape] at (O2) {2};
\node[right,font=\small\itshape] at (O3) {3};
\node[left,font=\small\itshape] at (O4) {4};
\node[right,font=\small\itshape] at (O5) {5};
\node[above,font=\small\itshape] at (O6) {6};
\node[below,font=\small\itshape] at (O7) {7};
\node[below,font=\small\itshape] at (O8) {8};
\node[left,font=\small\itshape] at (O9) {9};
\node[right,font=\small\itshape] at (O10) {10};
\node[left,font=\small\itshape] at (O11) {11};
\node[right,font=\small\itshape] at (O12) {12};
\node[left,font=\small\itshape] at (O13) {13};
\node[above left,font=\small\itshape] at (O14) {14};
\node[above,font=\small\itshape] at (O15) {15};
\node[below,font=\small\itshape] at (O16) {16};
\node[above,font=\small\itshape] at (O17) {17};
\node[above right,font=\small\itshape] at (O18) {18};
\node[below left,font=\small\itshape] at (O19) {19};
\node[above right,font=\small\itshape] at (O20) {20};
\node[left,font=\small\itshape] at (O21) {21};
\foreach \lab/\x/\y in {a/1174/601,b/1120/801,c/977/876,d/997/1070,e/835/1137,f/791/1370,g/610/1484,h/452/1415,i/438/1142,k/284/1057,l/313/752,m/167/632,n/168/414,o/267/291,p/418/309,q/489/194,r/629/188,s/735/299,t/943/295,u/981/472,v/1116/451}{\node[font=\large] at (\x,\y) {$\lab$};}
\node[font=\footnotesize] at (1025,649) {$a^{0}$};
\node[font=\footnotesize] at (1256,466) {$a'$};
\node[font=\footnotesize] at (1255,717) {$a''$};
\node[font=\footnotesize] at (1019,710) {$b^{0}$};
\node[font=\footnotesize] at (1247,768) {$b'$};
\node[font=\footnotesize] at (1129,948) {$b''$};
\node[font=\footnotesize] at (1081,971) {$c^{0}$};
\node[font=\footnotesize] at (967,737) {$c'$};
\node[font=\footnotesize] at (895,962) {$c''$};
\node[font=\footnotesize] at (912,1019) {$d^{0}$};
\node[font=\footnotesize] at (1081,1031) {$d'$};
\node[font=\footnotesize] at (1016,1172) {$d''$};
\node[font=\footnotesize] at (1043,353) {$u^{0}$};
\node[font=\footnotesize] at (929,463) {$u'$};
\node[font=\footnotesize] at (966,588) {$u''$};
\node[font=\footnotesize] at (1016,609) {$v^{0}$};
\node[font=\footnotesize] at (1100,333) {$v'$};
\node[font=\footnotesize] at (1236,423) {$v''$};
\end{tikzpicture}
\end{center}

\clearpage
\noindent\textbf{DREIECKSKRANZ UM OLDENBURG.}\hfill333

\par\noindent\hspace*{\parindent}Die 21 Dreiecke und das Siebeneck haben folgende Fehler der Winkelsummen.
\begin{center}
\begin{minipage}[t]{.48\linewidth}\centering
\begin{tabular}{lrl}
Dreieck&\(21.\ 1.\ 2,\)&\(a:+0''{,}388\)\\
\guillemotright&\(21.\ 2.\ 3,\)&\(b:+5{,}973\)\\
\guillemotright&\(21.\ 3.\ 4,\)&\(c:-0{,}020\)\\
\guillemotright&\(3.\ 5.\ 4,\)&\(d:+3{,}696\)\\
\guillemotright&\(4.\ 5.\ 6,\)&\(e:+0{,}121\)\\
\guillemotright&\(5.\ 7.\ 6,\)&\(f:+1{,}142\)\\
\guillemotright&\(6.\ 7.\ 8,\)&\(g:-3{,}512\)\\
\guillemotright&\(6.\ 8.\ 9,\)&\(h:-0{,}020\)\\
\guillemotright&\(6.\ 9.\ 10,\)&\(i:+2{,}493\)\\
\guillemotright&\(9.\ 11.\ 10,\)&\(k:-0{,}798\)\\
\guillemotright&\(10.\ 11.\ 12,\)&\(l:-0{,}786\)\\
\guillemotright&\(11.\ 13.\ 12,\)&\(m:+0{,}073\)
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.50\linewidth}\centering
\begin{tabular}{lrl}
Dreieck&\(12.\ 13.\ 14,\)&\(n:-1''{,}122\)\\
\guillemotright&\(12.\ 14.\ 15,\)&\(o:-0{,}866\)\\
\guillemotright&\(12.\ 15.\ 16,\)&\(p:-1{,}045\)\\
\guillemotright&\(15.\ 17.\ 16,\)&\(q:+0{,}025\)\\
\guillemotright&\(16.\ 17.\ 18,\)&\(r:-1{,}421\)\\
\guillemotright&\(16.\ 18.\ 19,\)&\(s:-4{,}920\)\\
\guillemotright&\(18.\ 20.\ 19,\)&\(t:-1{,}299\)\\
\guillemotright&\(19.\ 20.\ 21,\)&\(u:-0{,}274\)\\
\guillemotright&\(20.\ 1.\ 21,\)&\(v:-2{,}941\)\\[4pt]
\multicolumn{3}{l}{Siebeneck}\\[4pt]
\multicolumn{3}{l}{\(4.\ 6.\ 10.\ 12.\ 16.\ 19.\ 21,\quad w:+17''{,}963.\)}
\end{tabular}
\end{minipage}
\end{center}

\par\noindent\hspace*{\parindent}Hieraus ergeben sich die folgenden Bedingungsgleichungen:
\[
21\, .\,1+1\, .\,2+2\, .\,21=+0{,}388
\]
\begin{center}usw.\end{center}
\[
4\, .\,6+6\, .\,10+10\, .\,12+12\, .\,16+16\, .\,19+19\, .\,21+21\, .\,4=+17{,}963.
\]
\par\noindent\hspace*{\parindent}Hier bezeichnet \(21\, .\,1\) die an [der Richtungsbeobachtung] \(21\, .\,1\)
anzubringende Korrektur abzüglich der an \(1\, .\,21\) anzubringenden Korrektur usw.

\par\noindent\hspace*{\parindent}Bezeichnet man die Korrelaten der Bedingungsgleichungen mit den entsprechenden
Großbuchstaben \(A,B,C\) usw., so erhält man für sie die folgenden
22 Gleichungen:
\[
\begin{aligned}
-V+3A-B&=+0{,}388 & -G+3H-I&=-0{,}020\\
-A+3B-C&=+5{,}973 & -H+3I-K-W&=+2{,}493\\
-B+3C-D-W&=-0{,}020 & -I+3K-L&=-0{,}798\\
-C+3D-E&=+3{,}696 & -K+3L-M-W&=-0{,}786\\
-D+3E-F-W&=+0{,}121 & -L+3M-N&=+0{,}073\\
-E+3F-G&=+1{,}142 & -M+3N-O&=-1{,}122\\
-F+3G-H&=-3{,}512 & -N+3O-P&=-0{,}866
\end{aligned}
\]
\clearpage
\noindent334\hfill\textbf{NACHLASS.}
\[
\begin{aligned}
-O+3P-Q-W&=-1{,}045 & -T+3U-V-W&=-0{,}274\\
-P+3Q-R&=+0{,}025 & -U+3V-A&=-2{,}941\\
-Q+3R-S&=-1{,}421\\
-R+3S-T-W&=-4{,}920\\
-S+3T-U&=-1{,}299
\end{aligned}
\]
\[
-C-E-I-L-P-S-U+7W=+17{,}963,
\]
\noindent woraus sich die folgenden Werte ergeben:
\[
W=+4{,}756
\]
\[
\begin{array}{l@{\qquad}l@{\qquad}l@{\qquad}l@{\qquad}l}
A=+1{,}394&E=+3{,}305&I=+3{,}223&N=-0{,}103&R=-0{,}431\\
B=+3{,}816&F=+1{,}345&K=+1{,}489&O=+0{,}142&S=-0{,}200\\
C=+4{,}082&G=-0{,}412&L=+2{,}043&P=+1{,}394&T=-0{,}005\\
D=+3{,}694&H=+0{,}930&M=+0{,}671&Q=+0{,}329&U=+1{,}485\\
&&&&V=-0{,}021.
\end{array}
\]
\par\noindent\hspace*{\parindent}Die Korrekturdifferenzen hängen damit folgendermaßen zusammen:

\par\noindent\hspace*{\parindent}Für eine Außenseite gilt \(1\, .\,2=A\). Für eine Innenseite gilt \(21\, .\,4=W-C\). Für
eine Zwischenseite gilt \(21\, .\,1=A-V\). [Bezeichnet \((1\, .\,2)\) die Korrektur der
Richtung von 1 nach 2 usw., so gilt \(+(1\, .\,2)=-(2\, .\,1)=\frac12\times1\, .\,2=\frac12A\),
\((21\, .\,4)=-(4\, .\,21)=\frac12W-\frac12C\) usw.]

\par\noindent\hspace*{\parindent}Diese Werte wurden übrigens bereits zugrunde gelegt, um die vorstehende
Tabelle [S.\ 331/332, 1.\ Spalte], soweit dies mit 3 Dezimalstellen möglich ist,
absolut zu orientieren.

\par\noindent\hspace*{\parindent}Direkt angewandt ergeben diese Korrelaten eine neue, einmal ausgeglichene Tabelle,
[die in der ersten Zusammenstellung in der Spalte \guillemotright1. Ausgleichung\guillemotleft{}
enthalten ist. Aus ihr ergibt sich die folgende Dreiecksübersicht:]

\clearpage
\begin{center}
\begin{tabular}{|c|r|r@{\ }r@{\ }l|l|}
\hline
[Dreieck&\shortstack{Eck-\\punkt}&\multicolumn{3}{c|}{Winkel}&\(\log\mathrm{s}\quad]\)\\
\hline
&\({}^{*}21\)&\(53^{0}\)&\(19'\)&\(57''{,}751.5\)&\(4{,}523\,5878\)\\
\(a\)&1&52&8&\(24{,}667.5\)&\(4{,}516\,7105\)\\
&2&74&31&\(37{,}582\)&\(4{,}603\,3177\)\\[6pt]
&\({}^{*}21\)&52&16&\(43{,}695\)&\(4{,}490\,1366\)\\
\(b\)&2&70&29&\(5{,}920\)&\(4{,}566\,2678\)\\
&3&57&14&\(10{,}386\)&\(4{,}516\,7105\)\\[6pt]
&21&41&29&\(41{,}269\)&\(4{,}397\,5879\)\\
\(c\)&\({}^{*}3\)&60&48&\(51{,}659\)&\(4{,}517\,4043\)\\
&4&77&41&\(27{,}072\)&\(4{,}566\,2678\)\\
\end{tabular}

\medskip
\begin{tabular}{|c|r|r@{\ }r@{\ }l|l|}
\hline
[Dreieck&\shortstack{Eck-\\punkt}&\multicolumn{3}{c|}{Winkel}&\(\log\mathrm{s}\quad]\)\\
\hline
&3&\(72^{0}\)&\(24'\)&\(30''{,}931\)&\(4{,}459\,3405\)\\
\(d\)&5&55&46&\(50{,}157.5\)&\(4{,}397\,5879\)\\
&\({}^{*}4\)&51&48&\(38{,}912.5\)&\(4{,}375\,5480\)\\[6pt]
&4&77&22&\(22{,}432\)&\(4{,}640\,2697\)\\
\(e\)&\({}^{*}5\)&62&35&\(9{,}949.5\)&\(4{,}599\,1709\)\\
&6&40&2&\(27{,}619.5\)&\(4{,}459\,3405\)\\[6pt]
&5&50&10&\(50{,}767.5\)&\(4{,}568\,2778\)\\
\(f\)&7&65&1&\(58{,}371\)&\(4{,}640\,2697\)\\
&\({}^{*}6\)&64&47&\(10{,}861.5\)&\(4{,}639\,3947\)\\
\end{tabular}
\end{center}

\clearpage
\noindent\textbf{DREIECKSKRANZ UM OLDENBURG.}\hfill335
\begin{center}
\begin{tabular}{|c|r|r@{\ }r@{\ }l|l|}
\hline
[Dreieck&\shortstack{Eck-\\punkt}&\multicolumn{3}{c|}{Winkel}&\(\log\mathrm{s}\quad]\)\\
\hline
&\({}^{*}6\)&\(43^{0}\)&\(55'\)&\(57''{,}934.5\)&\(4{,}486\,4942\)\\
\(g\)&7&79&10&\(54{,}308.5\)&\(4{,}637\,4634\)\\
&8&56&53&\(7{,}756\)&\(4{,}568\,2778\)\\[6pt]
&\({}^{*}6\)&72&37&\(28{,}275.5\)&\(4{,}655\,4820\)\\
\(h\)&8&41&5&\(12{,}957\)&\(4{,}493\,4658\)\\
&9&66&17&\(18{,}768.5\)&\(4{,}637\,4634\)\\[6pt]
&6&72&0&\(58{,}055\)&\(4{,}587\,5500\)\\
\(i\)&\({}^{*}9\)&57&59&\(54{,}137.5\)&\(4{,}537\,7168\)\\
&10&49&59&\(7{,}806.5\)&\(4{,}493\,4658\)\\[6pt]
&9&51&3&\(11{,}909.5\)&\(4{,}535\,7345\)\\
\(k\)&11&61&11&\(50{,}333.5\)&\(4{,}587\,5500\)\\
&\({}^{*}10\)&67&44&\(57{,}758\)&\(4{,}611\,2986\)\\[6pt]
&10&74&6&\(13{,}147.5\)&\(4{,}697\,5200\)\\
\(l\)&\({}^{*}11\)&64&23&\(40{,}090\)&\(4{,}669\,5596\)\\
&12&41&30&\(6{,}763.5\)&\(4{,}535\,7345\)\\[6pt]
&11&40&3&\(22{,}571.5\)&\(4{,}506\,3533\)\\
\(m\)&13&88&1&\(30{,}905.5\)&\(4{,}697\,5200\)\\
&\({}^{*}12\)&51&55&\(6{,}523\)&\(4{,}593\,8266\)\\[6pt]
&\({}^{*}12\)&44&4&\(24{,}484.5\)&\(4{,}429\,4936\)\\
\(n\)&13&79&48&\(9{,}134.5\)&\(4{,}580\,2315\)\\
&14&56&7&\(26{,}381\)&\(4{,}506\,3533\)\\[6pt]
&\({}^{*}12\)&48&44&\(45{,}527.5\)&\(4{,}481\,2969\)\\
\(o\)&14&60&29&\(46{,}881.5\)&\(4{,}544\,8795\)\\
&15&70&45&\(27{,}591\)&\(4{,}580\,2315\)\\
\end{tabular}
\end{center}

\clearpage
\begin{center}
\begin{tabular}{|c|r|r@{\ }r@{\ }l|l|}
\hline
[Dreieck&\shortstack{Eck-\\punkt}&\multicolumn{3}{c|}{Winkel}&\(\log\mathrm{s}\quad]\)\\
\hline
&12&\(44^{0}\)&\(24'\)&\(23''{,}232\)&\(4{,}396\,0301\)\\
\(p\)&\({}^{*}15\)&35&55&\(34{,}204.5\)&\(4{,}319\,5384\)\\
&16&99&40&\(2{,}563.5\)&\(4{,}544\,8795\)\\[6pt]
&15&58&58&\(16{,}734\)&\(4{,}409\,0498\)\\
\(q\)&17&56&15&\(48{,}947.5\)&\(4{,}396\,0301\)\\
&\({}^{*}16\)&64&45&\(54{,}319.5\)&\(4{,}432\,5558\)\\[6pt]
&\({}^{*}16\)&31&37&\(1{,}095.5\)&\(4{,}285\,4630\)\\
\(r\)&17&104&12&\(40{,}607.5\)&\(4{,}552\,4361\)\\
&18&44&10&\(18{,}298\)&\(4{,}409\,0498\)\\[6pt]
&16&52&49&\(0{,}406.5\)&\(4{,}539\,6066\)\\
\(s\)&\({}^{*}18\)&72&2&\(20{,}241\)&\(4{,}616\,6102\)\\
&19&55&8&\(39{,}352.5\)&\(4{,}552\,4361\)\\[6pt]
&18&43&18&\(3{,}553\)&\(4{,}391\,5346\)\\
\(t\)&20&74&40&\(52{,}225.5\)&\(4{,}539\,6066\)\\
&\({}^{*}19\)&62&1&\(4{,}222.5\)&\(4{,}501\,3244\)\\[6pt]
&19&115&52&\(4{,}107.5\)&\(4{,}592\,5563\)\\
\(u\)&\({}^{*}20\)&29&37&\(56{,}627\)&\(4{,}332\,5166\)\\
&21&34&29&\(59{,}266.5\)&\(4{,}391\,5346\)\\[6pt]
&20&75&28&\(2{,}542.5\)&\(4{,}603\,3021\)\\
\(v\)&1&70&47&\(41{,}915\)&\(4{,}592\,5563\)\\
&\({}^{*}21\)&33&44&\(15{,}543.5\)&\(4{,}362\,0234\)\\
\end{tabular}
\end{center}

\clearpage
[Geht man von Punkt 1 oder 2 aus (Band IV, S.~458), kann
man nun mithilfe der Formeln
\[
x_\nu-x_\mu=\mathrm{s}_{\mu.\nu}\cos\tau_{\mu.\nu}
\qquad
y_\nu-y_\mu=\mathrm{s}_{\mu.\nu}\sin\tau_{\mu.\nu},
\]
in denen \(\tau_{\mu.\nu}\) den Azimut der Seite \(\mathrm{s}_{\mu.\nu}\) bezeichnet, die ebenen Koordinaten der
Punkte des Kranzsystems berechnen. Man erhält:]
\begin{center}
\begin{tabular}{|c|r|r|}
\hline
\shortstack{\(\Bigl[\)Dreiecks-\\punkt}&\multicolumn{1}{c|}{\shortstack{\(x\)\\(Meter)}}&\multicolumn{1}{c|}{\shortstack{\(y\quad\Bigr]\)\\(Meter)}}\\
\hline
21&\(-173074{,}708\)&\(+76350{,}926\)\\
1&\(-196973{,}309\)&\(+44130{,}578\)\\
2&\(-163594{,}034\)&\(+44884{,}912\)\\
3&\(-138675{,}054\)&\(+63178{,}019\)\\
\end{tabular}
\end{center}

\clearpage
\noindent336\hfill\textbf{NACHLASS.}
\begin{center}
\begin{tabular}{|c|r|r|}
\hline
\shortstack{\(\Bigl[\)Dreiecks-\\punkt}&\multicolumn{1}{c|}{\shortstack{\(x\)\\(Meter)}}&\multicolumn{1}{c|}{\shortstack{\(y\quad\Bigr]\)\\(Meter)}}\\
\hline
4&\(-142251{,}677\)&\(+87900{,}386\)\\
5&\(-117302{,}389\)&\(+73520{,}724\)\\
6&\(-115364{,}146\)&\(+117156{,}400\)\\
7&\(-82615{,}970\)&\(+99921{,}647\)\\
8&\(-73684{,}811\)&\(+129246{,}257\)\\
9&\(-114711{,}937\)&\(+148300{,}127\)\\
10&\(-147940{,}705\)&\(+128490{,}294\)\\
11&\(-153046{,}113\)&\(+162443{,}404\)\\
12&\(-194283{,}391\)&\(+134463{,}972\)\\
13&\(-192087{,}067\)&\(+166477{,}506\)\\
14&\(-218810{,}103\)&\(+163540{,}108\)\\
15&\(-229342{,}324\)&\(+135140{,}342\)\\
16&\(-209472{,}265\)&\(+120150{,}094\)\\
17&\(-232173{,}634\)&\(+108214{,}579\)\\
18&\(-227661{,}782\)&\(+89453{,}677\)\\
19&\(-193865{,}475\)&\(+81844{,}596\)\\
20&\(-209919{,}630\)&\(+63160{,}451\)\\
21&\(-173075{,}289\)&\(+76350{,}558\)\\
1&\(-196973{,}026\)&\(+44131{,}372\)\\[6pt]
&\multicolumn{2}{c|}{Unterschiede}\\[3pt]
21&\(-0{,}581\)&\(-0{,}368\)\\
1&\(+0{,}283\)&\(+0{,}794\)\\
\end{tabular}
\end{center}

\par Für die zweite Ausgleichung werden die folgenden Bezeichnungen verwendet.

\(m',m'',m^0\) sind die drei Winkel des Dreiecks \(m\). Dabei liegen \(m'',m'\) den Übergangsseiten jeweils gegenüber. \(m^0\) liegt dazwischen und ist in der obigen Tabelle mit einem Stern bezeichnet.

Der Kürze halber bezeichnen die Zahlen die komplexen Positionen [also ist z.~B. \(21=x_{21}+\mathrm{i}y_{21}\), wobei \(\mathrm{i}=\surd-1\)].

Es gilt
\[
\begin{aligned}
1)\quad-\frac{\delta(1-21)}{1-21}
&=\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''\\
&\quad+\operatorname{cotang}b'\,.\,\delta b'-\operatorname{cotang}b''\,.\,\delta b''\\
&\quad+\operatorname{cotang}c'\,.\,\delta c'-\operatorname{cotang}c''\,.\,\delta c''+\ .\ .\ .\\
&\quad+\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''\\
&=\mu.
\end{aligned}
\]
\clearpage
\noindent\textbf{DREIECKSKRANZ UM OLDENBURG.}\hfill337\par\medskip
\begingroup\small\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\[
\begin{aligned}
2)\quad-\delta1={}&(1-21)\GaussOldenburgBracePair{\begin{aligned}
&\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''\\
&+\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''\\
&+\operatorname{cotang}b'\,.\,\delta b'-\operatorname{cotang}b''\,.\,\delta b''\\
&+\mathrm{i}(\delta v^0+\delta a^0+\delta b^0)
\end{aligned}}\\[2pt]
&+(1-3)\{\operatorname{cotang}c'\,.\,\delta c'-\operatorname{cotang}c''\,.\,\delta c''-\mathrm{i}\,.\,\delta c^0\}\\[2pt]
&+(1-4)\{\operatorname{cotang}d'\,.\,\delta d'-\operatorname{cotang}d''\,.\,\delta d''+\mathrm{i}\,.\,\delta d^0\}\\[2pt]
&+(1-5)\{\operatorname{cotang}e'\,.\,\delta e'-\operatorname{cotang}e''\,.\,\delta e''-\mathrm{i}\,.\,\delta e^0\}\\[2pt]
&+(1-6)\GaussOldenburgBracePair{\begin{aligned}
&\operatorname{cotang}f'\,.\,\delta f'-\operatorname{cotang}f''\,.\,\delta f''\\
&+\operatorname{cotang}g'\,.\,\delta g'-\operatorname{cotang}g''\,.\,\delta g''\\
&+\operatorname{cotang}h'\,.\,\delta h'-\operatorname{cotang}h''\,.\,\delta h''\\
&+\mathrm{i}(\delta f^0+\delta g^0+\delta h^0)
\end{aligned}}\\[2pt]
&+(1-9)\{\operatorname{cotang}i'\,.\,\delta i'-\operatorname{cotang}i''\,.\,\delta i''-\mathrm{i}\,.\,\delta i^0\}\\[2pt]
&+(1-10)\{\operatorname{cotang}k'\,.\,\delta k'-\operatorname{cotang}k''\,.\,\delta k''+\mathrm{i}\,.\,\delta k^0\}\\[2pt]
&+\ .\ .\ .\ .\ .\ .\\[2pt]
&+(1-20)\{\operatorname{cotang}u'\,.\,\delta u'-\operatorname{cotang}u''\,.\,\delta u''-\mathrm{i}\,.\,\delta u^0\}.
\end{aligned}
\]
\par\smallskip Hier gilt
\[
\begin{aligned}
\delta v'&=(20\,.\,21)-(20\,.\,1)\\
\delta v''&=(1\,.\,20)-(1\,.\,21)\\
\delta v^0&=(21\,.\,1)-(21\,.\,20)\\
\delta a'&=(1\,.\,21)-(1\,.\,2)\\
\delta a''&=(2\,.\,1)-(2\,.\,21)\\
\delta a^0&=(21\,.\,2)-(21\,.\,1)
\end{aligned}
\]
\begin{center}usw.\end{center}
\noindent[wobei wie zuvor \((1\,.\,2)\), \((1\,.\,21)\) usw. die Richtungskorrekturen bezeichnen].

Die Bedingungsgleichung aus den Seitenverhältnissen lautet demnach wie folgt [da \(\delta21=-0{,}581-\mathrm{i}\,.\,0{,}368\), \(\delta1=+0{,}283+\mathrm{i}\,.\,0{,}794\) und \(\delta\log\mathrm{s}_{1.21}=-0{,}000\,0156\), also]
\[
\begin{aligned}
\frac{+0{,}0000156}{0{,}43429\ .\ .\ .}\,.\,206265&=+7{,}4091=\mu\\[4pt]
-206265\,.\,\delta21&=+119839+\mathrm{i}\,.\,75905=\nu'\\[4pt]
-206265\,.\,\delta\;1&=-58373-\mathrm{i}\,.\,163774=\nu''.
\end{aligned}
\]
\noindent[lautet die Gleichung:]
\endgroup
\par\vfill\noindent\small IX.\hfill43\normalsize
\clearpage
\noindent338\hfill\textbf{NACHLASS.}\par\medskip
\begingroup
\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.18}
\begin{center}
\begin{tabular}{|r|l||r|l|}
\hline
[ Korr.&\multicolumn{1}{c||}{Koeffizient ]}&[ Korr.&\multicolumn{1}{c|}{Koeffizient ]}\\
\hline
\((1\,.\,2)\)&\(-(1-21)a'\)&\((12\,.\,10)\)&\(+(1-11)l''\)\\
\((1\,.\,21)\)&\(+(1-21)(v''+a')\)&\((12\,.\,11)\)&\(-(1-11)l''-(1-12)\mathrm{i}\)\\
\((1\,.\,20)\)&\(-(1-21)v''\)&\((12\,.\,15)\)&\(-(1-15)p'+(1-12)\mathrm{i}\)\\
\((2\,.\,3)\)&\(-(1-21)b'\)&\((12\,.\,16)\)&\(+(1-15)p'\)\\
\((2\,.\,21)\)&\(+(1-21)(a''+b')\)&\((13\,.\,14)\)&\(-(1-12)n'\)\\
\((2\,.\,1)\)&\(-(1-21)a''\)&\((13\,.\,12)\)&\(+(1-12)(m''+n')\)\\
\((3\,.\,5)\)&\(-(1-4)d'\)&\((13\,.\,11)\)&\(-(1-12)m''\)\\
\((3\,.\,4)\)&\(+(1-4)d'+(1-3)\mathrm{i}\)&\((14\,.\,15)\)&\(-(1-12)o'\)\\
\((3\,.\,21)\)&\(+(1-21)b''-(1-3)\mathrm{i}\)&\((14\,.\,12)\)&\(+(1-12)(n''+o')\)\\
\((3\,.\,2)\)&\(-(1-21)b''\)&\((14\,.\,13)\)&\(-(1-12)n''\)\\
\((4\,.\,21)\)&\(+(1-3)c''\)&\((15\,.\,17)\)&\(-(1-16)q'\)\\
\((4\,.\,3)\)&\(-(1-3)c''-(1-4)\mathrm{i}\)&\((15\,.\,16)\)&\(+(1-16)q'+(1-15)\mathrm{i}\)\\
\((4\,.\,5)\)&\(-(1-5)e'+(1-4)\mathrm{i}\)&\((15\,.\,12)\)&\(+(1-12)o''-(1-15)\mathrm{i}\)\\
\((4\,.\,6)\)&\(+(1-5)e'\)&\((15\,.\,14)\)&\(-(1-12)o''\)\\
\((5\,.\,7)\)&\(-(1-6)f'\)&\((16\,.\,12)\)&\(+(1-15)p''\)\\
\((5\,.\,6)\)&\(+(1-6)f'+(1-5)\mathrm{i}\)&\((16\,.\,15)\)&\(-(1-15)p''-(1-16)\mathrm{i}\)\\
\((5\,.\,4)\)&\(+(1-4)d''-(1-5)\mathrm{i}\)&\((16\,.\,18)\)&\(-(1-18)s'+(1-16)\mathrm{i}\)\\
\((5\,.\,3)\)&\(-(1-4)d''\)&\((16\,.\,19)\)&\(+(1-18)s'\)\\
\((6\,.\,4)\)&\(+(1-5)e''\)&\((17\,.\,18)\)&\(-(1-16)r'\)\\
\((6\,.\,5)\)&\(-(1-5)e''-(1-6)\mathrm{i}\)&\((17\,.\,16)\)&\(+(1-16)(q''+r')\)\\
\((6\,.\,9)\)&\(-(1-9)i'+(1-6)\mathrm{i}\)&\((17\,.\,15)\)&\(-(1-16)q''\)\\
\((6\,.\,10)\)&\(+(1-9)i'\)&\((18\,.\,20)\)&\(-(1-19)t'\)\\
\((7\,.\,8)\)&\(-(1-6)g'\)&\((18\,.\,19)\)&\(+(1-19)t'+(1-18)\mathrm{i}\)\\
\((7\,.\,6)\)&\(+(1-6)(f''+g')\)&\((18\,.\,16)\)&\(+(1-16)r''-(1-18)\mathrm{i}\)\\
\((7\,.\,5)\)&\(-(1-6)f''\)&\((18\,.\,17)\)&\(-(1-16)r''\)\\
\((8\,.\,9)\)&\(-(1-6)h'\)&\((19\,.\,16)\)&\(+(1-18)s''\)\\
\((8\,.\,6)\)&\(+(1-6)(g''+h')\)&\((19\,.\,18)\)&\(-(1-18)s''-(1-19)\mathrm{i}\)\\
\((8\,.\,7)\)&\(-(1-6)g''\)&\((19\,.\,20)\)&\(-(1-20)u'+(1-19)\mathrm{i}\)\\
\((9\,.\,11)\)&\(-(1-10)k'\)&\((19\,.\,21)\)&\(+(1-20)u'\)\\
\((9\,.\,10)\)&\(+(1-10)k'+(1-9)\mathrm{i}\)&\((20\,.\,1)\)&\(-(1-21)v'\)\\
\((9\,.\,6)\)&\(+(1-6)h''-(1-9)\mathrm{i}\)&\((20\,.\,21)\)&\(+(1-21)v'+(1-20)\mathrm{i}\)\\
\((9\,.\,8)\)&\(-(1-6)h''\)&\((20\,.\,19)\)&\(+(1-19)t''-(1-20)\mathrm{i}\)\\
\((10\,.\,6)\)&\(+(1-9)i''\)&\((20\,.\,18)\)&\(-(1-19)t''\)\\
\((10\,.\,9)\)&\(-(1-9)i''-(1-10)\mathrm{i}\)&\((21\,.\,19)\)&\(+(1-20)u''\)\\
\((10\,.\,11)\)&\(-(1-11)l'+(1-10)\mathrm{i}\)&\((21\,.\,20)\)&\(-(1-20)u''-(1-21)\mathrm{i}\)\\
\((10\,.\,12)\)&\(+(1-11)l'\)&\((21\,.\,3)\)&\(-(1-3)c'+(1-21)\mathrm{i}\)\\
\((11\,.\,13)\)&\(-(1-12)m'\)&\((21\,.\,4)\)&\(+(1-3)c'\)\\
\((11\,.\,12)\)&\(+(1-12)m'+(1-11)\mathrm{i}\)&&\\
\((11\,.\,10)\)&\(+(1-10)k''-(1-11)\mathrm{i}\)&&\\
\((11\,.\,9)\)&\(-(1-10)k''\)&&\\
\end{tabular}
\end{center}
\endgroup
\clearpage
\noindent\textbf{DREIECKSKRANZ UM OLDENBURG.}\hfill339\par\medskip
\par Diese abgekürzte Tabelle bezieht sich zunächst auf die Bedingungsgleichung für \(\nu''\). Denn \(\nu''\) ist gleich der Summe von 77 Gliedern. Das erste ist
\[
=-(1-21)\operatorname{cotang}a'\,.\,(1\,.\,2),
\]
\noindent das zweite
\[
=+(1-21)(\operatorname{cotang}v''+\operatorname{cotang}a')(1\,.\,21)
\]
\begin{center}usw.\end{center}

Die Bedingungsgleichung für \(\nu'\) erhält man, indem man überall 1 durch 21 ersetzt. Dadurch fallen die Glieder 1, 2, 3, 4, 5, 6, 10 und 70 weg.

Die Bedingungsgleichung für \(\mu\) erhält man schließlich, indem man überall den ersten Faktor (jeweils \(1-21\), \(1-3\), \(1-4\) usw.) und ebenso die Imaginärteile weglässt.

Auf der folgenden Seite stehen die 3 Bedingungsgleichungen (für \(\mu\) und die beiden Teile von \(\nu'\)) in Zahlenform samt den Logarithmen der Koeffizienten.
\begin{center}\rule{.18\linewidth}{.4pt}\end{center}
\par\vfill\noindent\hfill43\textsuperscript{*}

\clearpage
\noindent340\hfill\textbf{BEMERKUNGEN.}\hfill\mbox{}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}

\par\noindent\hspace*{\parindent}Die vorstehende unvollendete Ausgleichung ist der einzige Eintrag in einem Notizbuch mit dem Titel »Rechnungen in Beziehung auf die trigonometrischen Messungen«. Sie ist bemerkenswert, weil hier zum ersten Mal die Polygongleichungen für ein Kranzsystem aufgestellt werden. Die 3 Polygongleichungen bestehen aus der Winkelgleichung für das innere Polygon des Kranzes und den beiden Bedingungsgleichungen, die sicherstellen, dass die Koordinaten eines Punktes wieder dieselben Werte annehmen, wenn man auf einem aus Seiten des Kranzsystems gebildeten Linienzug zu ihm zurückkehrt. Diese beiden Bedingungen werden durch Gleichung 2) auf S.~337 dargestellt, die sich wie folgt herleiten lässt.

\par\noindent\hspace*{\parindent}Berechnet man vom Punkt 1 aus entlang des Linienzuges 1. 21. 3. 4. 5. 6. 9. 10. 11. 12. 15. 16. 18. 19. 20 die rechtwinkligen Koordinaten der Punkte 21 und 1, so erhält man vor der Ausgleichung im Allgemeinen Werte, die von den Ausgangswerten für 21 und 1 abweichen und den Punkten \(21^*\) und \(1^*\) entsprechen mögen. Bezeichnet man die Lage des Punktes \(k\) mit \(z_k=x_k+\mathrm{i}y_k\), so gilt
\[
\begin{aligned}
z_{1^*}-z_1={}&(z_{21}-z_1)+(z_3-z_{21})+(z_4-z_3)+\ .\ .\ .\\
&+(z_{20}-z_{19})+(z_{21^*}-z_{20})+(z_{1^*}-z_{21^*}).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Um \(z_{1^*}\) in \(z_1\) zu überführen, werden die Seiten und Winkel des Linienzuges differenziell geändert. Dabei wird der Punkt 1 als fest angenommen.
\[
\delta z_{1^*}=\delta(z_{21}-z_1)+\delta(z_3-z_{21})+\ .\ .\ .+\delta(z_{1^*}-z_{21^*}).
\]
\par\noindent\hspace*{\parindent}Ist \(\mathrm{s}_{\lambda\mu}\) die Länge und \(\tau_{\lambda.\mu}\) das Azimut der Seite \(\lambda.\mu\), so gilt
\[
z_\mu-z_\lambda=\mathrm{s}_{\lambda.\mu}\mathrm{e}^{\mathrm{i}\tau_{\lambda.\mu}}
\]
\noindent und
\[
\delta(z_\mu-z_\lambda)=(z_\mu-z_\lambda)(\delta\log\mathrm{s}_{\lambda.\mu}+\mathrm{i}\,.\,\delta\tau_{\lambda.\mu}),
\]
\noindent sodass
\[
1)\quad\delta z_{1^*}=\Sigma(z_\mu-z_\lambda)\delta\log\mathrm{s}_{\lambda.\mu}+\mathrm{i}\Sigma(z_\mu-z_\lambda)\delta\tau_{\lambda.\mu},
\]
\noindent wobei sich die Summen auf die Punkte des Linienzuges beziehen. Der Logarithmus ist hier wie auch im Folgenden der hyperbolische Logarithmus.

\par\noindent\hspace*{\parindent}Bezeichnet man den Winkel zwischen den aufeinanderfolgenden Seiten \(\lambda.\mu\) und \(\mu.\nu\) vorübergehend mit \(w_\mu\), so gilt
\[
\tau_{\mu.\nu}=\tau_{\lambda.\mu}+w_\mu\pm180^0
\]
\noindent und daher
\[
\delta\tau_{\mu.\nu}=\delta\tau_{\lambda.\mu}+\delta w_\mu;
\]
\noindent Drückt man mithilfe dieser Gleichung nacheinander alle \(\delta\tau\) durch \(\delta\tau_{1.21}\) aus, so erhält man für den Linienzug
\[
\begin{aligned}
\Sigma(z_\mu-z_\lambda)\delta\tau_{\lambda.\mu}={}&(z_{1^*}-z_1)\delta\tau_{1.21}+(z_{1^*}-z_{21})\delta w_{21}\\
&+(z_{1^*}-z_3)\delta w_3+\ .\ .\ .+(z_{1^*}-z_{20})\delta w_{20}\\
&+(z_{1^*}-z_{21^*})\delta w_{21^*}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}\(z_{1^*}-z_1\) kann gegenüber den anderen Differenzen \(z_{1^*}-z_\lambda\) als kleine Größe erster Ordnung angesehen
\par\clearpage
\noindent\textbf{DREIECKSKRANZ UM OLDENBURG.}\hfill341\par\medskip
\enlargethispage{1.5\baselineskip}
\begingroup\small\setlength{\jot}{1pt}\setlength{\abovedisplayskip}{4pt}\setlength{\belowdisplayskip}{4pt}
\setlength{\abovedisplayshortskip}{2pt}\setlength{\belowdisplayshortskip}{3pt}
\noindent werden. Daher darf man das erste Glied gegenüber den übrigen vernachlässigen und in den Koeffizienten \(z_{1^*}\) und \(z_{21^*}\) durch \(z_1\) und \(z_{21}\) ersetzen. Die Abbildung auf S.~332 liefert außerdem
\[
\begin{gathered}
w_{21}=a^0+b^0,\quad w_3=360^0-c^0,\quad w_4=d^0,\\
w_5=360^0-e^0,\quad w_6=f^0+g^0+h^0,\ \text{usw.,}\\
w_{20}=360^0-u^0,\qquad w_{21}=v^0
\end{gathered}
\]
\noindent sodass sich ergibt
\[
\begin{aligned}
&2)\quad\Sigma(z_\mu-z_\lambda)\delta\tau_{\lambda.\mu}=(z_1-z_{21})(\delta a^0+\delta b^0+\delta v^0)\\
&-(z_1-z_3)\delta c^0+(z_1-z_4)\delta d^0-(z_1-z_5)\delta e^0\\
&+(z_1-z_6)(\delta f^0+\delta g^0+\delta h^0)\!+\ .\ .\ .-(z_1-z_{20})\delta u^0.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Auch die erste Summe in Gleichung (1) lässt sich umformen.

\par\noindent\hspace*{\parindent}Aus
\[
\begin{aligned}
\frac{\mathrm{s}_{21.3}}{\mathrm{s}_{1.21}}&=\frac{\sin b'}{\sin b''}\,.\,\frac{\sin a'}{\sin a''}\\[7pt]
\frac{\mathrm{s}_{3.4}}{\mathrm{s}_{21.3}}&=\frac{\sin c'}{\sin c''}\\[5pt]
&\text{usw.}
\end{aligned}
\]
\noindent folgt
\[
\begin{aligned}
\delta\log\mathrm{s}_{21.3}={}&\delta\log\mathrm{s}_{1.21}+\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''\\
&+\operatorname{cotang}b'\,.\,\delta b'-\operatorname{cotang}b''\,.\,\delta b''\\
\delta\log\mathrm{s}_{3.4}={}&\delta\log\mathrm{s}_{21.3}+\operatorname{cotang}c'\,.\,\delta c'-\operatorname{cotang}c''\,.\,\delta c''\\
&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\\
&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\\
\delta\log\mathrm{s}_{20.21^*}={}&\delta\log\mathrm{s}_{19.20}+\operatorname{cotang}u'\,.\,\delta u'-\operatorname{cotang}u''\,.\,\delta u''\\
\delta\log\mathrm{s}_{21^*.1^*}={}&\delta\log\mathrm{s}_{20.21^*}+\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Daraus ergibt sich
\[
\begin{aligned}
&\Sigma(z_\mu-z_\lambda)\delta\log\mathrm{s}_{\lambda.\mu}=(z_{1^*}-z_1)\delta\log\mathrm{s}_{1.21}\\
&+(z_{1^*}-z_{21})\bigl(\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''\\
&\qquad+\operatorname{cotang}b'\,.\,\delta b'-\operatorname{cotang}b''\,.\,\delta b''\bigr)\\
&+(z_{1^*}-z_3)(\operatorname{cotang}c'\,.\,\delta c'-\operatorname{cotang}c''\,.\,\delta c'')+\ .\ .\ .\\
&+(z_{1^*}-z_{20})(\operatorname{cotang}u'\,.\,\delta u'-\operatorname{cotang}u''\,.\,\delta u'')\\
&+(z_{1^*}-z_{21^*})(\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''),
\end{aligned}
\]
\noindent oder, wenn man wie zuvor \(z_{1^*}\) und \(z_{21^*}\) wieder durch \(z_1\) und \(z_{21}\) ersetzt,
\[
\begin{aligned}
&3)\quad\Sigma(z_\mu-z_\lambda)\delta\log\mathrm{s}_{\lambda.\mu}=\\
&\quad(z_1-z_{21})\bigl(\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''\\
&\qquad+\operatorname{cotang}b'\,.\,\delta b'-\operatorname{cotang}b''\,.\,\delta b''\\
&\qquad+\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''\bigr)\\
&+(z_1-z_3)(\operatorname{cotang}c'\,.\,\delta c'-\operatorname{cotang}c''\,.\,\delta c'')\\
&+(z_1-z_4)(\operatorname{cotang}d'\,.\,\delta d'-\operatorname{cotang}d''\,.\,\delta d'')+\ .\ .\ .\\
&+(z_1-z_{20})(\operatorname{cotang}u'\,.\,\delta u'-\operatorname{cotang}u''\,.\,\delta u'').
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Sind die Winkelkorrekturen in Bogensekunden angegeben, so folgt aus Gleichung (1)
\[
4)\quad\GaussOldenburgLeftBrace{\begin{aligned}
&206265\,.\,\delta z_{1^*}=\\
&\quad(z_1-z_{21})\bigl\{\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''\\
&\qquad+\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''\\
&\qquad+\operatorname{cotang}b'\,.\,\delta b'-\operatorname{cotang}b''\,.\,\delta b''\\
&\qquad+\mathrm{i}(\delta v^0+\delta a^0+\delta b^0)\bigr\}\\
&+(z_1-z_3)\{\operatorname{cotang}c'\,.\,\delta c'-\operatorname{cotang}c''\,.\,\delta c''-\mathrm{i}\,.\,\delta c^0\}\\
&+(z_1-z_4)\{\operatorname{cotang}d'\,.\,\delta d'-\operatorname{cotang}d''\,.\,\delta d''+\mathrm{i}\,.\,\delta d^0\}\\
&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\\
&+(z_1-z_{20})\{\operatorname{cotang}u'\,.\,\delta u'-\operatorname{cotang}u''\,.\,\delta u''-\mathrm{i}\,.\,\delta u^0\}.
\end{aligned}}
\]
\par\noindent\hspace*{\parindent}Damit die Punkte 1 und \(1^*\) zusammenfallen, muss man
\[
z_{1^*}+\delta z_{1^*}-z_1=0,\qquad \delta z_{1^*}=z_1-z_{1^*}=-\delta z_1
\]
\noindent setzen, wenn das vorangestellte \(\delta\) eine mit positivem Vorzeichen anzubringende Korrektur bezeichnet.
\par\endgroup
\clearpage
\noindent342\hfill{\small\textbf{BEMERKUNGEN.\quad DREIECKSKRANZ UM OLDENBURG.}}\par\medskip

\par\noindent\hspace*{\parindent}Die Seitengleichung 1) auf S.~336 ist die Bedingung dafür, dass sich bei der Rechnung durch das Kranzsystem der Wert der Seite \(\mathrm{s}_{1.21}\) wieder ergibt. Es gilt
\[
\frac{\mathrm{s}_{1^*.21^*}}{\mathrm{s}_{1.21}}=\frac{\sin a'}{\sin a''}\,.\,\frac{\sin b'}{\sin b''}\ .\ .\ .\frac{\sin v'}{\sin v''},
\]
\noindent also
\[
\begin{aligned}
&\delta\log\mathrm{s}_{1^*.21^*}=-\delta\log\mathrm{s}_{1.21}=-\frac{\delta z_1-\delta z_{21}}{z_1-z_{21}}\\
&\quad=\operatorname{cotang}a'\,.\,\delta a'-\operatorname{cotang}a''\,.\,\delta a''+\ .\ .\ .\\
&\quad+\operatorname{cotang}v'\,.\,\delta v'-\operatorname{cotang}v''\,.\,\delta v''.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Verwendet man den briggschen Logarithmus und sollen die Korrekturen \(\delta a',\ \delta a''\) usw. in Bogensekunden erhalten werden, so ist die linke Seite dieser Gleichung mit \(\frac{206265}{\mathrm{Mod.}}\) zu multiplizieren.

\par\noindent\hspace*{\parindent}In den Formeln 1) und 2) auf S.~336 und 337 steht im Original
\[
\frac{\delta(1-21)}{1-21}\ \text{und}\ \delta1\qquad\text{anstelle von}\quad-\frac{\delta(1-21)}{1-21}\ \text{und}\ -\delta1.
\]
\par\noindent\hspace*{\parindent}Im Jahr 1834 teilte \textsc{Gauss} (nach dem »Generalbericht über die mitteleuropäische Gradmessung für das Jahr 1865«, S.~22/23) dem oldenburgischen Vermessungsdirektor v.~\textsc{Schrenck} die 21 sphäroidischen, auf \(180^0+\text{Exzess}\) abgestimmten Dreiecke des Kranzes um Oldenburg mit. In einem Schreiben vom 3.~August 1835 äußert sich \textsc{Gauss} dazu wie folgt (nach dem genannten Generalbericht, S.~23/24).

\par\noindent\hspace*{\parindent}»Was nun die relative Genauigkeit der Dreiecke betrifft, so irren Euer Hochwohlgeboren, wenn Sie die Dreiecke 2--8 [in der Abbildung auf S.~332 sind dies die Dreiecke \(q,\ p,\ o,\ n,\ m,\ l,\ k\)] den übrigen 9--21 und 1 [in der Abbildung \(i\) bis \(a\), \(v\) bis \(r\)] gegenüberstellen. Der richtige Vergleich lautet, dass 3--16 [in der Abbildung \(p\) bis \(b\)] \textls[120]{viel} ungenauer sind als 17--21 [\(a,\ v,\ u,\ t,\ s\)], 1 [\(r\)] und 2 [\(q\)]. Die letzten 7 Dreiecke habe ich selbst mit 12-zölligen Theodoliten und größter Sorgfalt gemessen. Dabei diente ausnahmslos Heliotroplicht als Ziel, und ich achtete so weit wie möglich auf die Festigkeit der Standpunkte, von denen 3 zu ebener Erde lagen. Die 14 anderen Dreiecke wurden dagegen zu einem anderen Zweck, mit einem schwächeren Instrument (einem 8-zölligen Theodoliten), mit viel geringerem Zeitaufwand, ohne Heliotroplicht und mitunter an sehr ungünstigen Standpunkten gemessen, etwa auf den Türmen von Twistringen und Asendorf und vielleicht auch auf einigen der anderen Türme. Da ich also die ersten 7 Dreiecke für so genau gemessen halte, wie es der Stand der Kunst erlaubt, würde ich für die 14 übrigen nur \(\frac{1}{3}\) dieser Genauigkeit oder nur \(\frac{1}{9}\) dieses Gewichts ansetzen.«

\par\noindent\hspace*{\parindent}Bildet man die Winkelsumme des Siebenecks 4. 6. 10. 12. 16. 19. 21 aus den Winkeln, die \textsc{Gauss} v.~\textsc{Schrenck} mitteilte, so beträgt der Schlussfehler nach dem Generalbericht (S.~24) \(14\overset{\prime\prime}{,}900\).
\begin{flushright}\textsc{Krüger.}\end{flushright}
\begin{center}\rule{.26\textwidth}{.4pt}\end{center}

\clearpage
\vspace*{40mm}
\begin{center}
{\Large\bfseries ZUR\par\medskip HANNOVERSCHEN TRIANGULATION.}
\end{center}
\clearpage\null\clearpage
\begin{center}
[I.]\par\medskip
{\Large\bfseries BRIEFWECHSEL}\par\medskip
{\bfseries ZUR HANNOVERSCHEN TRIANGULATION.}\par\bigskip
[1.]\par\medskip
\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 5.~Juli 1816.
\end{center}

\par\noindent\hspace*{\parindent}Vor allem meinen herzlichen Glückwunsch zu dem herrlichen, großen Unternehmen, das Sie mir in Ihrem letzten Brief ankündigen. Diese Gradmessung in den königlich dänischen Staaten wird uns schon für sich genommen wertvolle Aufschlüsse über die Gestalt der Erde geben. Ich zweifle aber keineswegs daran, dass es in Zukunft möglich sein wird, Ihre Messungen durch das Königreich Hannover nach Süden fortzusetzen. Gegenwärtig kann ich einen solchen Wunsch in Hannover noch nicht zur Sprache bringen, da die Astronomie selbst zunächst noch so großer Unterstützung bedarf. Ich bin aber überzeugt, dass unsere Regierung, die ebenfalls gern die Wissenschaften unterstützt, bald dem ruhmreichen Beispiel Ihres vortrefflichen Königs folgen wird. Wir hätten dann bereits einen beträchtlichen Meridianbogen von \(6\frac{1}{2}\) Grad und könnten diese Arbeiten dann auch leicht mit den bayerischen Dreiecken verbinden. Letztere sind gewiss mit größter Sorgfalt gemessen worden, und es ist zu bedauern, dass sie der Öffentlichkeit vorenthalten werden.

\par\noindent\hspace*{\parindent}Für die Behandlung der gemessenen Dreiecke in der Rechnung habe ich eine eigene Methode entwickelt, die für einen Brief aber viel zu umfangreich wäre. Falls ich sie bis zu dem Zeitpunkt, zu dem Sie Ihre Dreiecke gemessen haben, noch nicht veröffentlicht haben sollte, werde ich sie ausführlich mit Ihnen besprechen. Ja, ich biete Ihnen an, die Berechnung der Hauptdreiecke selbst zu übernehmen.
\par\medskip\noindent IX.\hfill44
\clearpage
\noindent346\hfill{\small\textbf{BRIEFWECHSEL MIT SCHUMACHER.}}\par\medskip

\par\noindent\hspace*{\parindent}Beim zweiten Teil Ihres Unternehmens, der Messung des Längengrades, habe ich nur einen kleinen Zweifel. Ich meinte nämlich, dass die Länder der dänischen Monarchie eher \textls[120]{flach} zu nennen sind und jedenfalls keine hohen Berge haben. Wenn diese Annahme begründet ist und Sie deshalb zur Bestimmung des astronomischen Längenunterschieds einen Zwischenpunkt oder gar \textls[120]{mehrere} heranziehen müssen, so wird dieser Bestimmung immer eine kleine Unsicherheit anhaften, selbst wenn Sie noch so geschickte Gehilfen und noch so gute Hilfsmittel haben.

\par\noindent\hspace*{\parindent}Ein großer Vorteil für Sie ist, dass Dänemark schon einmal trigonometrisch vermessen worden ist. Ich meine damit natürlich nicht die gemessenen Winkel selbst, die für eine Gradmessung längst nicht ausreichen. Vielmehr werden Ihnen jene Arbeiten die Auswahl der Stationspunkte ungemein erleichtern. Diese Suche wäre für mich bei einer ähnlichen Arbeit gerade das Unangenehmste, weil dabei so viel Zeit umsonst verloren geht. Ich habe mir viel Mühe gegeben (mit Blick auf ähnliche künftige Arbeiten), die von \textsc{Epailly} im Hannoverschen gemessenen Winkel zu erhalten, aber ohne Erfolg.

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Mir war eine interessante Aufgabe eingefallen, nämlich
\begin{quote}
\noindent»\textbf{allgemein} eine gegebene Fläche so auf eine andere (gegebene) zu projizieren (abzubilden), dass das Bild dem Original in den kleinsten Teilen ähnlich wird.«
\end{quote}
\par\noindent\hspace*{\parindent}Ein Sonderfall liegt vor, wenn die erste Fläche eine Kugel, die zweite eine Ebene ist. Hier sind die stereografische und die Mercator-Projektion partikuläre Lösungen. Gesucht ist aber für jede Art von Flächen die \textls[120]{allgemeine} Lösung, die alle partikulären Lösungen umfasst.

\par\noindent\hspace*{\parindent}Daran sollen \textsc{Monge} und \textsc{Poinsot} schon im Journal philomathique gearbeitet haben (wie \textsc{Burckhardt} an \textsc{Lindenau} geschrieben hat). Da ich aber nicht genau weiß, \textls[120]{wo}, habe ich noch nicht nachsehen können und weiß daher nicht, ob die Lösungen dieser Herren ganz meiner Idee entsprechen und die Sache erschöpfen. Andernfalls schiene mir dies einmal eine geeignete Preisfrage für eine Gesellschaft zu sein.\quad.\ .\ .\ .\ .\ .

\clearpage
\noindent\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}\hfill347
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 10. September 1818.\end{center}

Ich beeile mich, Ihnen mitzuteilen, dass ich von unserem Minister \textsc{Arnswaldt} den
Auftrag erhalten habe, die zur Verbindung einer hannoverschen Triangulation mit
der Ihrigen nötigen Messungen in Lüneburg vorzunehmen und dazu das
Nötige mit Ihnen zu vereinbaren. Er macht mir zugleich Hoffnung, dass
demnächst auch die Fortsetzung selbst wohl zustande kommen wird, und
es freut mich, dass diese nun durch die in Lüneburg vorzunehmenden Arbeiten
gesichert werden kann.\ .\ .\ .\ .\ .\ .

\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 20. Mai 1820.\end{center}
\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont[\textsuperscript{*})]}}
\long\def\@makefntext#1{\parindent1.5em\noindent[\textsuperscript{*})\ #1]}
\makeatother
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ In dieser Ungewissheit\footnote{Über \textsc{Schumachers} Aufenthalt.} adressiere ich diesen Brief nach Copenhagen
und wünsche sehnlich, dass er Sie erreicht und \textls[120]{bald} erreicht. Er
soll Ihnen nämlich die Nachricht überbringen, dass infolge eines Schreibens
des Grafen \textsc{von Münster} aus London als Antwort auf meinen vor einem Jahr
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont[\textsuperscript{**})]}}
\long\def\@makefntext#1{\parindent1.5em\noindent[\textsuperscript{**})\ #1]}
\makeatother
von Ihnen freundlicherweise besorgten Brief\footnote{Abgedruckt in Band IV, S.~482/483.},
\begin{quote}
»der König die Fortsetzung der Gradmessung durch das Königreich
Hannover genehmigt hat«.
\end{quote}
\par\medskip
.\ .\ .\ .\ .\ .
\endgroup

\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 4. März 1821.\end{center}

.\ .\ .\ .\ .\ .\ Ursprünglich wollte ich in Hamburg beginnen und so
von Norden nach Süden messen. Leider halten mich die
Schreibfaulheit und Unzuverlässigkeit aller Instrumentenbauer, mit denen ich zu tun
habe, so sehr auf, und ich habe bis jetzt noch gar nichts von den nötigen
Hilfsmitteln in Händen, dass die daraus entstehenden Schwierigkeiten
noch viel größer wären, wenn ich jenen Plan befolgte. Dieser und noch
\textls[120]{verschiedene andere wichtige} Gründe zwingen und bewegen mich
zum umgekehrten Plan, von Süden nach Norden zu messen.\ .\ .\ .\ .\ .\ .
\par
\makeatletter
\insert\footins{\reset@font\footnotesize\hsize\columnwidth\parindent0pt
\smallskip\hbox to\hsize{\hfil44\textsuperscript{*}}\par}
\makeatother

\clearpage
\noindent348\hfill\textbf{BRIEFWECHSEL MIT SCHUMACHER.}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Wulfsode, 18. September 1822.\end{center}

.\ .\ .\ .\ .\ .\ Soweit eine vorläufige Besichtigung des Geländes ein Urteil erlaubt,
wäre es nicht unmöglich, \textls[120]{die ganze Linie} von Breithorn bis Eschede
[Scharnhorst] (11220 Meter lang) unmittelbar zu messen. Welch eine herrliche
Basis wäre das!\ .\ .\ .\ .\ .\ .

\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad [Göttingen, Januar 1825.]\end{center}

.\ .\ .\ .\ .\ .\ Wenn ich alle größeren und kleineren Schneisen aus den Jahren
1821---1824 zusammenzähle, von solchen, für die vielleicht ein Dutzend Bäume
gefällt wurden, bis zu den größten, so mögen es etwa 16 oder 17 Schneisen gewesen
sein. Die allergrößte, der Ausdehnung nach, lag im Becklinger
Holz unweit der Straße von Bergen nach Soltau.\ .\ .\ .\ .\ .\ .

\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Dangast, 1 Stunde von Varel, 20. Juni 1825.\end{center}

.\ .\ .\ .\ .\ .\ Ich selbst zeichne [beim Heliotrop] gewöhnlich durch die drei Fußspitzen
einen Kreis, dessen Mittelpunkt ich als Zielpunkt betrachte.
Bei meinen beiden neuesten Heliotropen ist auch der Mittelpunkt selbst durch eine
Spitze markiert, was sehr praktisch ist.\ .\ .\ .\ .\ .\ .

\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 14. Januar 1829.\end{center}

Da wir noch wenig darüber wissen, ob die Gestalt der Erde von der Gestalt
des mittleren Ellipsoids in längeren oder in kürzeren Undulationen abweicht,
bin ich jedenfalls der Meinung, dass man am besten immer das mittlere
Ellipsoid zugrunde legt.

Wenn ich es jedoch nicht rundweg verwerfen will, gelegentlich ein
oskulierendes Ellipsoid zugrunde zu legen, so kann ich dies doch nur dort
für zulässig halten, wo man die Mittel hat, ein oskulierendes Ellipsoid zu bestimmen,
d.\ h.\ ein solches, dessen Krümmung \textls[120]{sowohl} in Richtung des Meridians
als auch in der dazu senkrechten Richtung der Krümmung der wirklichen Gestalt so nahe wie
möglich kommt. Dies lässt sich aber nur durch die Verbindung von \textls[120]{Messungen}
in beiden Richtungen erreichen (Breiten- und Längengradmessung).\ .\ .\ .\ .\ .\ .

\clearpage
\noindent\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}\hfill349
\par\medskip
\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont\textsuperscript{*})}}
\makeatother
Wenn ein Meridian nicht wirklich elliptisch ist, kann man allerdings
eine Ellipse berechnen, die sich an zwei Teilstücke eines Bogens anschließt, und
man mag diese meinetwegen eine oskulierende Ellipse nennen. Doch durch
Drehung dieser Ellipse um \textls[120]{ihre} kleine Achse\footnote{\hspace{.25em}Von ihr lässt sich nur sagen, dass sie parallel zur Erdachse ist, ohne mit ihr zusammenzufallen. In der Regel liegt sie sogar weit von ihr entfernt.} entsteht keine Fläche, die
man als oskulierendes Ellipsoid bezeichnen darf. Mit anderen Worten besteht zwischen
dem wirklichen Wert des Längengrades und demjenigen Längengrad, den man
auf dem durch Drehung jener oskulierenden Ellipse [entstandenen Ellipsoid]
berechnet, überhaupt kein Zusammenhang. Verwechselt man beide, so setzt
man sich den größten Fehlern aus.\ .\ .\ .\ .\ .\ .
\endgroup
\begin{center}\rule{.26\linewidth}{.4pt}\end{center}

\begin{center}
[2.]\par\medskip
\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 26.~Dezember 1821.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Den vergangenen Sommer habe ich größtenteils mit den Vorbereitungen zur Triangulation und der Triangulation selbst verbracht.\quad.\ .\ .\ .\quad Die Winkel an der Sternwarte, am Meridianzeichen, auf dem Hohehagen, dem Hils und dem Brocken sind gemessen. Nur am letzten Punkt ist die Messung des Winkels zwischen dem \textls[120]{Inselsberg} und anderen Punkten missglückt, weil das unerhört schlechte Wetter, solange der Heliotrop dort war, fast alle Beobachtungen unmöglich machte.
Nur einmal konnte die Richtung für eine halbe Stunde und mit dürftigem Ergebnis gemessen werden. Das Ergebnis stimmt jedoch mit anderen früheren, ebenso dürftigen Messungen nicht gut überein, bei denen einmal das Haus und das andere Mal \textsc{Enckes} Sextanten-Vizeheliotrop 3 Minuten vor Sonnenuntergang anvisiert wurde.

\par\noindent\hspace*{\parindent}Dass ich nur einen Heliotrop zur Verfügung hatte, hielt die Arbeit ungemein auf.
Während meines Aufenthalts auf dem Hils musste der Heliotrop nacheinander von Lichtenberg zum Meridianzeichen, zum Brelingerberg und zum Deister gebracht werden. Ebenso wanderte er, als ich auf dem Brocken war, von Lichtenberg zum Hils, zum Hohehagen und zum Inselsberg.
Die wenigsten Winkel konnten also unmittelbar gemessen werden. Ich hatte auf diesen beiden
\par\clearpage
\noindent350\hfill{\small\textbf{BRIEFWECHSEL MIT BESSEL.}}\par\medskip
\noindent Stationen mehrere andere, an sich sichtbare Punkte ausgewählt und maß immer, was sich gerade messen ließ.
Aus dem 4.~Band der Base du système métrique sehe ich, dass die Franzosen es in Spanien ebenso gemacht haben. Sie haben die Messungen aber nicht richtig miteinander verbunden.
Wenn ich im nächsten Jahr meine Triangulation fortsetze, wird es besser gehen, da ich zwei weitere Heliotrope haben werde.
Meinen zum Vizeheliotrop eingerichteten Sextanten habe ich immer bei mir getragen und für telegrafische Zeichen verwendet.
Das funktioniert ganz vortrefflich. Da jener Vizeheliotrop aber auf Winkelabstände unter etwa \(138^{0}\) beschränkt ist, konnte ich ihn nicht immer zu jeder Tageszeit verwenden. Im nächsten Jahr würde ich zu diesem Zweck in der Regel einen der Heliotrope bei mir behalten.

\par\noindent\hspace*{\parindent}Die größte Entfernung, auf die das Heliotroplicht mit bloßem Auge gesehen wurde, ist die vom Brocken zum Hohehagen. Dort wurden meine auf dem Brocken gegebenen telegrafischen Zeichen auf diese Weise gesehen. Die Entfernung beträgt \(9\frac{1}{3}\) geografische Meilen, doch sind dafür wohl günstige Umstände erforderlich.
Bei Entfernungen bis zu 6 Meilen habe ich das Heliotroplicht mit bloßem Auge ohne Mühe gesehen, wenn die Umstände nur einigermaßen günstig waren (trotz des Lichtverlusts beim Gebrauch der Lorgnette). Ebenso sah ich in den Vormittagsstunden das Heliotroplicht vom Hils zum Brocken (\(7\frac{1}{2}\) Meilen).
Die Spiegelfläche beträgt \(2\frac{1}{2}\) Quadratzoll, bei den beiden neuen Heliotropen habe ich \(6\frac{1}{4}\) Quadratzoll gewählt. Das Licht lässt sich leicht abschwächen, doch kann bei großen Entfernungen ein stärkeres Licht manchmal willkommen sein. So drang eines Tages das Licht vom Brelingerberg zum Hils nur kurze Zeit durch, \textls[120]{obwohl} (oder, genauer gesagt, \textls[120]{weil}) der Himmel völlig wolkenlos war.
An solchen Tagen ist die Durchsichtigkeit der Atmosphäre in der Regel am geringsten. Ich erinnere mich an einen solchen Tag, an dem das Heliotroplicht vom Deister zwar recht gut zu sehen war, aber nicht verwendet werden konnte, weil keiner der übrigen Gegenstände zu sehen war, nicht einmal das nur wenig über eine Meile entfernte Einbeck.

\par\noindent\hspace*{\parindent}Das Heliotroplicht hat einen sehr wesentlichen Vorzug vor jedem anderen Signal. Dazu habe ich oft bemerkenswerte Beobachtungen gemacht. Je stärker man vergrößert, desto besser sieht man das Heliotroplicht, irdische Signale hingegen (bei großen Entfernungen) desto schlechter. Denn bei diesen erschwert vor allem ihre \textls[120]{Blässe} das Sehen. Von Hannover habe ich
\par\clearpage
\noindent{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill351\par\medskip
\noindent z.~B.\ auf dem Brocken nie eine Spur sehen können, obwohl ich die genaue Lage nach Höhe und Azimut kannte.
An dem Tag, an dem ich das schwache Heliotroplicht vom Inselsberg empfing (\textls[120]{bloß} eine Folge des Wetters, denn bei einigermaßen günstiger Luft hätte das Heliotroplicht bei \(2\frac{1}{2}\) Quadratzoll Spiegelfläche noch mehr als hell genug sein müssen), sah ich es zwar im Fernrohr des Theodoliten noch recht gut, konnte damit aber keine Spur vom Umriss des Berges erkennen. Mein Gehilfe hingegen sah diesen Umriss in einem an sich sehr schlechten Fernrohr mit schwacher Vergrößerung einigermaßen gut, konnte damit aber nur selten das Heliotroplicht sehen.
Das lässt sich leicht erklären. Selbst bei stärkster Vergrößerung bleibt das Heliotroplicht ein Punkt, und sein Licht bleibt immer gleich, doch der Hintergrund ist umso dunkler, je stärker man vergrößert usw.

\par\noindent\hspace*{\parindent}Große Signale habe ich nur zwei gebaut, auf dem Hohehagen und dem Hils. Vermutlich wäre auch das unterblieben, wenn mein Heliotrop sechs Wochen früher fertig gewesen wäre.
Vom Brocken aus zeichnet sich das Hils-Signal vor einem nahen dunklen Hintergrund ab. Während des ganzen Monats, den ich auf dem Brocken verbrachte, habe ich es überhaupt nur zweimal \textls[120]{sehen} können und nur etwa zwei Minuten lang so gut, dass ich einen Winkel hätte messen können. Das Hohehagen-Signal zeichnet sich vor den entfernteren Casseler Bergen ab, war öfter zu sehen und auch ein paar Mal zu beobachten, obwohl ich auch meine Winkelmessung nicht vollständig hätte durchführen können, wenn ich den Heliotrop nicht dorthin geschickt hätte.
Abgesehen von der schlechten Sichtbarkeit, den Kosten und dem Zeitaufwand haben die Signaltürme noch eine sehr unglückliche Seite. Sie bieten einen Anreiz, sie aus rohem Mutwillen zu zerstören.
Leider ist mein Hohehagen-Signal seit Kurzem fast ganz verwüstet, und ich werde froh sein, wenn ich den Punkt auch nur mit hinreichender Genauigkeit wiederfinden kann.

\begin{center}
\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 15.~November 1822.
\end{center}

\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont\textsuperscript{*})}}
\long\def\@makefntext#1{\parindent1.5em\noindent\textsuperscript{*})\ #1}
\makeatother
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Die außerordentlichen Schwierigkeiten, ein Dreiecksnetz durch die Lüneburger Heide zu führen, kannte ich schon aus \textsc{Epaillys} Bericht, der dies geradezu für unmöglich erklärt und seine Dreiecke, um den südlichen Teil von
\par\clearpage
\noindent352\hfill{\small\textbf{BRIEFWECHSEL MIT BESSEL.}}\par\medskip
\noindent Hannover mit Hamburg zu verbinden, über Bremen, die Weser hinunter und so die Elbe wieder hinauf geführt hat.
Und doch hatte er mir gegenüber große Vorteile. Er beobachtete durchweg oben in seinen Signaltürmen, wo er sich viel leichter eine weitere Aussicht verschaffen konnte als ich, der überall zu ebener Erde gemessen hat. Beim Freihauen in den Wäldern musste er viel weniger auf die Schonung der Bäume Rücksicht nehmen. Überall hatte er kostenlosen Transport, Arbeiter, die ihn nichts kosteten, usw., während ich alles ohne Ausnahme mit Bargeld bezahlen muss und oft sehe, wie die Kosten sehr, sehr weit über meine Erwartungen hinausgehen. Er hatte eine ganze Brigade von Ingenieuren als Gehilfen usw.
Diese Erwägungen ließen mich meine erste Erkundungsreise (gegen Ende April) mit einer gewissen Sorge antreten.
Anfangs ging es sogar besser als erwartet. Ich fand, dass Garssen und Falkenberg sich unmittelbar mit Deister und Lichtenberg verbinden ließen. Als ich aber untersuchte, wie sich die Dreiecke von diesen beiden Punkten aus weiter nach Norden bis Lüneburg führen ließen, erwies sich das Gelände als so widerspenstig, dass ich mehrmals an einem erfolgreichen Ausgang zweifelte und fürchtete, das ganze Unternehmen aufgeben zu müssen.
Das Land überall flach, keine beherrschenden Punkte, überall Wald, teils in großen Waldgebieten wie dem Hassel, dem Lüsing, dem Becklinger Holz usw., teils in unzähligen kleineren Kämpen, die sich schachbrettartig voreinanderschieben.
Die Versuche meines Gehilfen, auf der Westseite etwas Brauchbares zu finden, blieben ganz ohne Erfolg. Mir selbst gelang es nach den beschwerlichsten Versuchen schließlich, gleichsam im Herzen der Heide zwei Dreiecke festzulegen, 9.~10.~12 [Falkenberg-Hauselberg-Wulfsode] und 10.~12.~13 [Hauselberg-Wulfsode-Wilsede]. Zugleich wurde mir jedoch klar, dass ich \textls[120]{dieser} Art von Arbeit bald nicht mehr gewachsen sein würde. Daher verschob ich die weitere Suche nach einer Möglichkeit, diese Dreiecke mit den weiter südlich gelegenen zu verbinden und nach Norden fortzuführen, auf einen späteren Zeitpunkt, zu dem ich mehr Gehilfen (auf die erste Reise hatte ich nur einen Offizier mitgenommen) und alle meine Instrumente bei mir haben würde.
Ich begann daher Mitte Juni mit den eigentlichen Messungen in Lichtenberg, und meine Hoffnung hat sich später auch weitgehend erfüllt.
Da es sich als ganz unmöglich erwies, Garssen durch das Freihauen einer Schneise mit Hauselberg zu verbinden, wurde nach langem Suchen ein noch weiter nördlich gelegener Punkt 14 [Scharnhorst]
\par\clearpage
\noindent{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill353\par\medskip
\noindent gefunden, der mehr Hoffnung bot.
Später zeigte sich jedoch, dass auch dies völlig unmöglich war, weil der Wald zwischen 10 [Hauselberg] und 14 [Scharnhorst] auf zu hohem oder vielmehr nicht tief genug gelegenem Gelände lag, und ich musste mich glücklich schätzen, noch einen anderen Punkt zu finden, Breithorn, mit dem es schließlich gelang.
Inzwischen war auch die Linie 9.~13 [Falkenberg-Wilsede] mit einer sehr großen Schneise geöffnet worden, und so hätte 10 [Hauselberg] ganz entfallen können, wenn man 11 [Breithorn] früher gekannt hätte.
Ich behielt jedoch den erstgenannten Punkt bei und halte es für einen überaus wertvollen Vorteil, dass in meinem System drei Vierecke vorkommen, in denen alle sechs Richtungen tatsächlich hin und zurück gemessen wurden.
Nachdem zuvor alle Winkel in jedem Dreieck auf die richtige Summe ausgeglichen worden waren, brauchte es nur noch sehr kleine Änderungen, meist unter \(0^{\prime\prime}{,}1\), um diese drei Vierecke vollständig in Übereinstimmung zu bringen.
Es wäre zu wünschen, dass man bei jeder Messung \textls[120]{solche} Prüfungen hätte.
Es gibt Messungen, bei denen die Summen der drei Winkel überall erstaunlich gut stimmen und eine solche Prüfung zeigt, dass manche Winkel um \(2^{\prime\prime}\) bis \(3^{\prime\prime}\) sicher falsch sind.
Tatsächlich kann jeder die Prüfung anhand der Winkelsumme vornehmen. Die Prüfung mit Hilfe der Diagonalen ist weniger leicht zugänglich, so einfach sie auch für einen Mathematiker ist. Man kann sich der Vermutung nicht erwehren, dass die erste Prüfung zuweilen dazu gedient haben mag, die Beobachtungen zwar nicht zu verfälschen, sie aber doch ein wenig \textls[120]{auszuwählen} (eine Neigung dazu bemerkt man selbst bei \textsc{Delambre}).
Nördlich von Wulfsode hat man zum Glück noch den Timpenberg gefunden, der sich unmittelbar mit Hamburg verbinden lässt. Der Versuch, eine Schneise von Timpenberg nach Lüneburg zu schlagen, ist gescheitert, weil das Gelände dazwischen nicht tief genug lag.
Die Richtungen von 10 nach 11 und von 11 nach 14 haben große Schneisen erfordert.
Ich machte es mir stets zur Regel, mit der Rechnung mit allen Messungen, so wie ich sie erhielt, Schritt zu halten (bis auf die allerletzte Zeile). Nur so war es möglich, alle Schneisen mit äußerster Genauigkeit anzulegen, sodass kein einziger Baumstamm unnötig gefällt wurde, oder möglichst früh mit Sicherheit zu erkennen, dass eine Schneise unmöglich war.
So kannte ich z.~B.\ den Tiefenwinkel genau im Voraus, unter dem 14 [Scharnhorst] in 10 [Hauselberg] oder 20 [Lüneburg in 19 [Timpenberg] erscheinen musste. Im ersten
\par\smallskip\noindent{\footnotesize IX.}\hfill{\footnotesize45}\par
\clearpage
\noindent354\hfill{\small\textbf{BRIEFWECHSEL MIT BESSEL.}}\par\medskip
\noindent Fall war schon das Gelände vor dem Wald zu hoch, im zweiten, nachdem eine schmale Schneise 2000 Schritt weit fortgeführt worden war.
Von Wilsede aus habe ich noch einen Punkt [Nindorf] 3000 Meter nördlich von Timpenberg festgelegt, der eine direkte Sichtverbindung zu 20 [Lüneburg], 21 [Lauenburg], 23 [Hamburg] hat und sich wahrscheinlich mit 19 [Timpenberg] verbinden lässt. Die ganze Strecke dorthin muss aber freigehauen werden.
Auf dem Timpenberg habe ich die Winkel zwischen 12 [Wulfsode], 13 [Wilsede], 23 [Hamburg] erst vorläufig gemessen. Alle weiter südlich gelegenen Punkte sind abgeschlossen, ebenso Wilsede.
In Scharnhorst bin ich zuletzt gewesen. Dieser Punkt ließe sich durch leicht anzulegende Schneisen unmittelbar mit Lichtenberg und Deister verbinden, wodurch Garssen entbehrlich würde. Es wäre jedoch unmöglich gewesen, die Eignung dieses Punktes zu Beginn festzustellen.
Dieser Punkt ist wie mehrere andere eine ganz unscheinbare Stelle, von der man gar nicht vermuten würde, dass sie so wertvoll ist.
In vielen Richtungen, z.~B.\ von Lichtenberg nach Garssen und von Lichtenberg nach Falkenberg, verläuft die Linie so knapp über den Hindernissen dazwischen, dass sich [der Zielpunkt] bei gewöhnlicher Refraktion nur \textls[120]{wenige Bogensekunden} darüber erhebt und nur zuweilen \(30^{\prime\prime}\) bis \(40^{\prime\prime}\) erreichte. Von Falkenberg nach Wulfsode und umgekehrt kam das Licht bei schwächerer Refraktion \textls[120]{gar nicht} herüber und stieg immer erst in den späteren Nachmittagsstunden so weit auf, dass man es sehen konnte.
Vom Lichtenberg selbst sah ich auf dem Falkenberg selten etwas und umgekehrt. Das Heliotroplicht schwebte fast immer am freien Himmel (Entfernung 85542 Meter). Trotz der großen Entfernung stimmen die Messungen ebenso gut oder vielmehr fast besser als bei ganz kleinen Entfernungen von 10000 Metern, bei denen das Heliotroplicht noch immer fast zu stark ist, obwohl der Spiegel bis auf eine Öffnung von wenigen Quadratmillimetern abgedeckt war.
Um Zeit zu sparen, habe ich häufig selbst auf Entfernungen von 3 bis 4 bis 5 Meilen meine \(3\frac{1}{2}\) Fuß hohen steinernen Sockel selbst anvisiert.
Dadurch sind die Messungen hin und wieder etwas weniger genau geworden, als wenn ich nur Heliotroplicht verwendet hätte, doch wäre ich dann in diesem Jahr bei Weitem nicht so weit gekommen.
Der größte Fehler in der Summe der drei Winkel betrug in diesem Jahr \(1^{\prime\prime}{,}76\), auch \textls[120]{überhaupt}\footnote{In 19 Dreiecken.} der größte nach dem
\par\clearpage
\noindent{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill355\par\medskip
\noindent im Dreieck 4.~5.~6 [Hohehagen-Hils-Brocken], wo er \(3^{\prime\prime}{,}7\) beträgt und hauptsächlich dem schwierigen Anvisieren des Brockenhausturms zuzuschreiben ist, der sich bei Sonnenschein wegen seiner Phase nie gut mittig anvisieren lässt.
Gern würde ich die Winkel dieses Dreiecks noch einmal nachmessen, wenn die Zeit es erlaubte.
In diesem Jahr waren bei mir oft drei Heliotrope zugleich in Betrieb, von denen mein Sohn einen bediente. Es ist tatsächlich ein prachtvoller Anblick.
Die Mitteilung, die ein gewisser \textsc{Schubach} im [Astronomischen] Jahrbuch 1825 über die Heliotrope gegeben hat, beruht auf einem Irrtum und hat mit meinen Heliotropen gar nichts gemein. Diese sind kunstvoll gebaute Instrumente, deren Konstruktion mich erst \textls[120]{sehr viel} Mühe gekostet hat, die nun aber auch, wie ich glaube, nichts zu wünschen übrig lassen.
Ich habe von beiden Bauarten, die ganz verschieden voneinander sind, hier Exemplare für General \textsc{Müffling} anfertigen lassen. Auch \textsc{Gerling} hat zwei erhalten. Vielleicht kann ich bald in \textsc{Schumachers} Astronomischen Nachrichten Abbildungen davon zeigen.
Zur Signalübermittlung und um bei großen Entfernungen den gegenüberstehenden Heliotropen zunächst die Richtung zu zeigen, benutzte ich oft einen großen Spiegel von einem Fuß im Quadrat, der wiederum anders ausgerichtet wurde.
Nach der Beschreibung meiner Gehilfen war das ein höchst prachtvoller Anblick. Noch in vier Meilen Entfernung hat es dem bloßen Auge zuweilen \textls[120]{weh}getan, lange hinzusehen. --- Doch nun genug davon.

\par\noindent\hspace*{\parindent}Ihre Art, geodätische Beobachtungen zu behandeln, habe ich mit Vergnügen in \textsc{Schumachers} Astronomischen Nachrichten gesehen.
Sie wissen, dass mich dieser Gegenstand schon vor vielen Jahren beschäftigt hat.
Da sich Ihren Arbeiten kaum etwas hinzufügen lässt, hätte jene Veröffentlichung meine eigene Arbeit überflüssig gemacht, wenn unsere Wege sich gekreuzt hätten.
Die Art, wie ich diesen Gegenstand behandelt habe, ist jedoch von der Ihren grundverschieden, und so werde ich bei der künftigen Veröffentlichung meiner Messungen auch meine theoretischen Arbeiten ausführlich entwickeln.
Ich hoffe, darin manches Unerwartete bieten zu können.
Aber diese Untersuchungen hängen mit einem reichen, fast unerschöpflich reichen Gebiet zusammen, und bei dieser wie bei so vielen anderen Gelegenheiten empfinde ich oft mit tiefer Wehmut, wie meine äußeren Verhältnisse mich an weit ausgreifenden theoretischen Arbeiten hindern.
Wenn solche Arbeiten voll gedeihen sollen, muss man sich ihnen ganz widmen können und darf nicht
\par\smallskip\noindent\hfill{\footnotesize45\textsuperscript{*}}\par
\clearpage
\noindent356\hfill{\small\textbf{BRIEFWECHSEL MIT BESSEL.}}\par\medskip
\noindent stündlich durch so verschiedenartige Arbeiten wie das Halten von Vorlesungen und all die Kleinarbeit beim Beobachten und Berechnen der Beobachtungen usw.\ usw.\ daran gehindert werden.\ .\ .\ .\ .\ .\ .

\par\noindent\hspace*{\parindent}Die Anstrengungen im heißen Sommer haben mich oft äußerst mitgenommen, zuweilen so sehr, dass ich glaubte, ihnen zu erliegen.
Auch ist es eine große Belastung bei den Arbeiten in der öden Lüneburger Heide, dass man oft nur eine schlechte Unterkunft findet und selbst diese nur meilenweit vom Arbeitspunkt entfernt.
Bei kühlem Wetter, das mir körperlich besser bekommt, fühlte ich mich im Allgemeinen immer leidlich wohl, und jetzt kann ich über mein Befinden nicht klagen.\ .\ .\ .\ .\ .\ .

\par\noindent\hspace*{\parindent}Aus dem obigen Bericht können Sie selbst ersehen, was zur Vollendung meiner Triangulation noch fehlt. Einen eigentlichen Plan für den nächsten Sommer kann ich aber jetzt noch nicht machen. Vieles wird dabei auch von \textsc{Schumachers} Mitwirkung abhängen.
Es wäre \textls[120]{möglich}, dass ich, wenn ich mich auf das Unentbehrliche beschränke, schon im April und Mai die Dreiecke abschließe und dann hierher zurückkomme. Vielleicht messe ich im Juli hier und im August an einem weiter nördlich gelegenen Punkt (Celle, Harburg, Hamburg?) mit dem Zenitsektor.
Wenn ich aber die Kosten nicht scheuen muss, könnte ich auch noch den ganzen Sommer für die Triangulation aufwenden, um alles so vollkommen wie möglich zu machen.

\par\noindent\hspace*{\parindent}Vor einigen Tagen habe ich aus München ein Universalinstrument erhalten, das ich vor zwei Jahren vor allem zur Messung von Azimuten bestellt hatte.
Nach meiner vorläufigen Reduktion scheint sich inzwischen das aus meinem Passageninstrument abgeleitete und bis Hamburg übertragene Azimut um weniger als \(1^{\prime\prime}{,}5\) von dem zu unterscheiden, das \textsc{Schumacher} mir mitgeteilt hat (er hat auch vorläufig den Winkel zwischen Lüneburg und Wilsede gemessen, von wo ich ihm Heliotroplicht zusenden ließ). Eine Azimutmessung meinerseits an anderen Punkten dürfte damit ziemlich überflüssig sein.
Ob ich Anlass sehen werde, mit dem Universalinstrument auch Polhöhen an mehreren Punkten zu messen, wird sich zeigen, wenn ich das Instrument erst eine Zeit lang benutzt habe.
Es ist gut gearbeitet, scheint mir aber nicht besonders bequem zu benutzen zu sein, vor allem für ein kurzsichtiges Auge, das zum Ablesen nicht nah genug an die Stellkreise herankommt.
Auf jeden Fall muss es sehr ermüdend sein, viel damit zu beobachten.
Meine Hori-
\par\clearpage
\noindent{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill357\par\medskip
\noindent zontalwinkel habe ich alle mit einem 12-zölligen Theodoliten gemessen, der ein ausgezeichnetes Instrument ist.
Mit dem Zenitsektor habe ich im letzten Winter nur wenige Messungen sozusagen zur Probe gemacht. In optischer Leistung und Bedienungskomfort steht er dem \textsc{Reichenbach}schen Meridiankreis weit nach.

\par\noindent\hspace*{\parindent}Meine Gradmessung als solche kann für sich genommen eigentlich kein sehr wichtiges Ergebnis liefern. Ich weiß aber nicht, wann mit der Vollendung der \textsc{Schumacher}schen zu rechnen ist.
Soweit ich weiß, hat er seine Dreiecke erst über etwa ein Drittel der ganzen Länge geführt. Auch die Zenitsektormessungen in Skagen wurden nur von seinem Gehilfen \textsc{Caroc} vorgenommen.
Die genaue Länge seiner Basis (rund 6000 Meter) kenne ich noch nicht. Erst in diesem Herbst wollte er sie mit Hamburg verbinden, in seinem letzten Brief erwähnt er aber gar nichts davon.
Ich könnte zwar selbst eine Basis messen, und die Linie von Breithorn bis Scharnhorst scheint auf ihrer ganzen Länge (11220 Meter) keine unüberwindlichen Hindernisse zu bieten.
Doch selbst abgesehen von den großen Kosten gestehe ich, dass ich vor einer so höchst langweiligen Arbeit zurückschrecke.
An meinen trigonometrischen Messungen konnte ich immer eine interessante Seite finden, da ihre tägliche Reduktion immer einige Unterhaltung bot\footnote{Meine Art zu beobachten bestand darin, immer das zu messen, was sich gerade gut messen ließ, ungeachtet dessen, ob es ein unmittelbarer Dreieckswinkel war. An manchen Stationen nahm ich einige Hilfspunkte hinzu, um auch dann nicht untätig zu sein, wenn nur ein einziger Heliotrop leuchtete. Die Franzosen haben, wie ich sehe, in Spanien etwas Ähnliches getan, die Messungen aber ganz falsch ausgeglichen.}.
Bei Gelegenheit habe ich außerdem alle sichtbaren Objekte mit sich schneidenden Visierlinien erfasst, um zur Geografie des Landes beizutragen. Ich muss sagen, dass mir diese Arbeit mit ihren täglichen Ausgleichungen so lieb wurde, dass das Bemerken eines neuen Kirchturms sowie das Ermitteln und Berechnen seiner Lage wohl ebenso viel Vergnügen machte wie das Beobachten eines neuen Gestirns.
(Vor Gott ist es am Ende wohl auch einerlei, ob wir die Lage eines Kirchturms auf einen Fuß oder die eines Sterns auf eine Bogensekunde genau bestimmt haben.)
Ist eine Basismessung aber erst einmal im Gang, so sehe ich gar nichts, was den Verstand reizen oder unterhalten könnte. Bei einer vielleicht zwei Monate dauernden anstrengenden täglichen Arbeit muss man sich allein mit dem Gedanken auf-
\par\clearpage
\noindent358\hfill{\small\textbf{BRIEFWECHSEL MIT BESSEL.}}\par\medskip
\noindent recht halten, dass es eben doch einmal geschehen \textls[120]{muss}, um am Ende eine Zahl zu haben.

\par\noindent\hspace*{\parindent}Die große Genauigkeit beim Messen horizontaler Winkel mit Heliotroplicht über ungeheure Entfernungen und die Genauigkeit, mit der sich absolute Azimute mit Universalinstrumenten messen lassen, lassen mich glauben, dass sich heutzutage in geeignetem Gelände mit großem Vorteil eine Längengradmessung durchführen ließe, bei der man den Längenunterschied nicht auf die Zeitbestimmung, sondern auf die Konvergenz der Meridiane stützt.
Von den Pyrenäen sieht man den Mont Ventoux, von dort die Alpen, von den Alpen bis in die Steiermark, von dort bis nach Ungarn usw.
Freilich wächst hierbei die Genauigkeit nicht wie beim Meridianbogen mit der gesamten Länge des Bogens (den eigentlich geodätischen Teil kann man dabei als fehlerfrei betrachten). Denkt man sich also Teilstücke von ungefähr gleicher Größe, so wächst die Genauigkeit beim Breitengrad wie die Anzahl der Teilstücke, beim Längengrad ebenfalls, wenn der Längenunterschied der Endpunkte astronomisch, z.~B.\ durch Sternbedeckungen, beobachtet wird. Bei der Konvergenz der Meridiane wächst sie hingegen nur wie die Quadratwurzel aus der Anzahl der Teilstücke (ungefähr). Doch glaube ich, dass dieses Verfahren bei \textls[120]{sehr großen} Teilstücken genauer ist, als man es z.~B.\ erreichen kann, wenn man den Längenunterschied mit Pulversignalen durch \textls[120]{Zeitbestimmung} zu ermitteln versucht.
Am vorteilhaftesten wäre dieses Verfahren in nördlichen Gegenden, wenn es dort sehr weite Sichtverbindungen gibt.
Sollten sich diese nicht in Norwegen und Schweden oder in einigen Gegenden Russlands finden lassen?

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Ich bin noch beim Ausgleichen, was ich leider schon einmal ganz umsonst gemacht habe, weil von einer Station versehentlich eine fehlerhafte Tabelle übernommen worden war.
Bei meiner Vorgehensweise wirkt sich gewissermaßen jeder etwa in Wilsede gemessene Winkel auf alle anderen bis Göttingen hin aus.
Ich werde Ihnen künftig einige Ergebnisse mitteilen.
Nach vorläufiger Rechnung liegt Hamburg, wenn man für Göttingen \(51^{0}\,31^{\prime}\,48^{\prime\prime}{,}7\) annimmt, auf \(53^{0}\,33^{\prime}\,1^{\prime\prime}{,}76\) und \(0^{0}\,2^{\prime}\,2^{\prime\prime}{,}97\) östlich von Göttingen, wobei der absolute Wert vorläufig auf \textsc{Zachs} Basis beruht.
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .
\endgroup

\par\clearpage
\noindent{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill359\par\medskip
\begin{center}
\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 5.~November 1823.
\end{center}
\begingroup
\makeatletter
\GaussNewcommand{\@makefnmark}{\hbox{\normalfont[\textsuperscript{*})]}}
\long\def\@makefntext#1{\parindent1.5em\noindent[\textsuperscript{*})\ #1}
\makeatother

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Einen Teil des Jahres habe ich damit verbracht, den noch ausstehenden Teil meiner trigonometrischen Messungen im Norden von Timpenberg, Nindorf und Lüneburg bis Hamburg abzuschließen. Dann habe ich vorläufig auch die weiter westlich gelegene Gegend in Richtung Bremen erkundet, da unsere Regierung wünscht, dass die Messungen weiter nach Westen bis zur niederländischen Grenze und zum Anschluss an die \textsc{Krayenhoff}schen Dreiecke fortgesetzt werden. Schließlich habe ich noch einmal den Brocken und den Hohehagen besucht, weil zum einen die Winkel des Dreiecks Hohehagen-Hils-Brocken im Jahr 1821 unter sehr ungünstigen Umständen gemessen worden waren und zum anderen noch die damals misslungene Verbindung des Brockens mit dem Inselsberg hergestellt werden musste. Auch der hessische Dreieckspunkt Meisner sollte noch angeschlossen werden.
Ich habe diese Ziele \textls[120]{größtenteils} zu meiner Zufriedenheit erreicht. Nur den Hils hätte ich gern auch noch einmal besucht, um den Winkel dort genauer zu messen, doch die fortgeschrittene Jahreszeit hat mich daran gehindert.
Von diesem Umstand abgesehen, kann ich jetzt die Triangulation für die Gradmessung, soweit sie in meinen Zuständigkeitsbereich fällt, als abgeschlossen betrachten.
Weitere astronomische Beobachtungen als die zur Orientierung meiner ersten Dreiecksseite sind noch nicht vorgenommen worden.
Ob \textls[120]{ich} den oben erwähnten Plan zur Fortsetzung der Messungen nach Westen noch ausführe, ist übrigens noch sehr ungewiss.
Manches spricht dafür, manches, fast noch mehr, dagegen, auch abgesehen davon, dass sich vielleicht noch die Möglichkeit einer Änderung meiner äußeren Lage ergeben könnte\footnote{Es handelte sich um die Berufung nach Berlin.]}.\par

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Ich habe das System meiner Hauptdreiecke in diesen Tagen sorgfältig ausgeglichen, sodass sowohl die Winkelsumme jedes einzelnen Dreiecks als auch die Seitenverhältnisse in den gekreuzten Vierecken und Fünfecken genau übereinstimmen, und zwar ohne jede Willkür, ohne Auswählen, ohne Ausschließen, alles nach den strengen Regeln der Wahrscheinlichkeitsrechnung.
Es sind insgesamt 26 Dreiecke, in denen ich alle Winkel selbst beobachtet habe.
\par\clearpage
\noindent360\hfill{\small\textbf{BRIEFWECHSEL MIT BESSEL.}}\par\medskip
\noindent Die größte Fehlersumme beträgt \(2^{\prime\prime}{,}2\) in einem Dreieck, bei dem das Anvisieren an einer Seite sehr schwierig war. Die nächstgrößte beträgt \(1^{\prime\prime}{,}8\).
Keine der 76 vorkommenden Richtungen wurde bei der Ausgleichung um eine ganze Bogensekunde geändert. Die größte Änderung beträgt \(0^{\prime\prime}{,}813\) bei der oben erwähnten Seite von Nindorf nach Hamburg.
Was ich nach meiner neuen Wahrscheinlichkeitstheorie den mittleren Fehler nenne, beträgt bei den Richtungen \(0^{\prime\prime}{,}48\).
\par\endgroup

\begin{center}
\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 20.~November 1824.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Ich habe in diesem Jahr 12 Stationen besucht und bin mit den Dreiecken bis an die Weser gekommen (der entfernteste Punkt liegt auf der Garlster Heide zwischen Osterholz und Vegesack).
Die dritten Eckpunkte ließ ich anfangs immer zurück, und als ich nach Mitte August Bremen verließ, hatte ich noch 6 Orte zu besuchen.
An allen ging es noch erträglich, aber am letzten, dem Wilseder Berg, quälte mich das schlechte Wetter so, dass ich trotz eines dreiwöchigen Aufenthalts nicht ganz zu meiner Zufriedenheit fertig wurde. Ich musste schließlich einen Endtermin festsetzen und kam Ende Oktober nach Göttingen zurück.

\par\noindent\hspace*{\parindent}Ich behalte mir vor, Ihnen künftig ausführlicher über das Ergebnis der Messungen, die großen Schwierigkeiten, mit denen ich zu kämpfen hatte (eine davon, das ständige Moorbrennen, wird Ihnen selbst noch im Gedächtnis sein), und einige interessante Erscheinungen zu schreiben, die sich dabei gezeigt haben.\quad.\ .\ .\ .\ .\ .

\begin{center}
\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 12.~März 1826.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Den größten Teil des vergangenen Sommers habe ich mit meinen Messungen in den Gebieten von Bremen und Oldenburg verbracht.\quad.\ .\ .\ .\ .\ .

\par\noindent\hspace*{\parindent}Was meine Messungen betrifft, so habe ich deren trigonometrischen Teil zumindest dem Buchstaben nach vollendet. Meine Seite Varel-Jever schließt sich an die \textsc{Krayenhoff}schen Dreiecke an.
Ob die Messungen aber wirklich abgeschlossen sind, weiß ich selbst noch nicht.
Meine Winkelmessungen in Jever ergeben \textls[120]{ganz enorme} Unterschiede gegenüber den \textsc{Krayenhoff}schen, die bis zu \(15^{\prime\prime}\) betragen.
Ihre Ursache
\par\clearpage
\noindent{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill361\par\medskip
\noindent kann ich nicht mit Sicherheit angeben.
Für meine eigenen Winkel bürge ich bis auf eine Bogensekunde.
Die Unterschiede ließen sich erklären, wenn ich annehmen dürfte, dass \textsc{Krayenhoffs} Stationszentrum von meinem (ich habe ein Stockwerk tiefer beobachtet) einen Meter entfernt liegt.
Die Auskünfte, die ich von \textsc{Krayenhoff} erhalten habe, sind hinsichtlich der Zentrierung unbefriedigend. Im Allgemeinen geht daraus aber hervor, dass seine Winkelmessungen in jener Gegend bei Weitem nicht die Genauigkeit meiner Messungen haben.
Er hat in Ostfriesland ein schlechteres Instrument verwendet. Von vielen Winkelreihen hat er immer nur diejenigen beibehalten, die am besten zu passen schienen (ohne anzugeben, um wie viel die anderen abwichen). Selbst unter den in Jever beibehaltenen finden sich Unterschiede von \(4^{\prime\prime}\).
Unter diesen Umständen scheint es mir nicht ratsam, meine Messungen in Ostfriesland weiter auszudehnen.
Seine weiter südlich vorgenommenen Messungen sind besser, und eine Verbindung meiner Dreiecke über das Osnabrücker Gebiet nach Bentheim könnte zweifellos zuverlässigere Ergebnisse liefern.
Der schwankende Zustand meiner Gesundheit hat mir aber bisher den Mut genommen, solche Arbeiten vorzuschlagen, die noch einen ein- oder anderthalbjährigen Feldeinsatz erfordern würden. In diesem Sommer wird sich in dieser Hinsicht kaum etwas Wesentliches tun lassen.\quad.\ .\ .\ .\ .\ .

\begin{center}
\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 20.~November 1826.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Die Aufbereitung des Materials für das geplante Werk über meine Messungen kostet mich viel Zeit.
Die Berechnung meiner Hauptdreiecke, die 33 Punkte umfassen, ist zwar längst abgeschlossen, aber die Berechnung der vielen durch Richtungsschnitte erfassten Nebenpunkte, die für die Geografie eines bedeutenden Teils Norddeutschlands wichtig sind, macht viel Arbeit, da diese bisher entweder noch gar nicht oder nur vorläufig berechnet worden waren.
Mein Verzeichnis enthält jetzt etwa 250 Punkte, alle aus dem nördlicheren Teil meiner Messungen.
Da meine Dreiecke über die kurhessischen mit den bayerischen und württembergischen zusammenhängen und \textsc{Bohnenberger} mir letztere freundlicherweise mitgeteilt hat (ebenso wie \textsc{Eckhardt} die darmstädtischen), ist es mir sehr unangenehm, dass alle meine Bemühungen, die bayerischen zu erhalten,
\par\smallskip\noindent{\footnotesize IX.}\hfill{\footnotesize46}\par
\clearpage
\noindent362\hfill{\small\textbf{BRIEFWECHSEL MIT BESSEL.}}\par\medskip
\noindent bisher vergeblich waren. \textsc{Schumacher} erzählte mir, \textsc{Soldner} habe ihm gesagt, die Kommission in München habe meine Bitte um Mitteilung deshalb nicht erfüllt, weil man annehme, dass ich zu diesen Dreiecken Berechnungen anstellen wolle!
Ebenso ist es mir mit den österreichischen ergangen.
Auch General \textsc{von Müffling} sollte doch seine Dreiecke östlich von Seeberg bekannt machen, die Berlin anschließen und sich bis über Schlesien erstrecken.

\par\noindent\hspace*{\parindent}Noch größere Schwierigkeiten bereitet mir der weit umfangreichere theoretische Teil, der so vielfach in andere Teile der Mathematik hineinreicht.
Ich sehe hier keinen anderen Ausweg, als mehrere große Hauptabschnitte aus dem Werk herauszulösen, damit sie eigenständig und in der nötigen Ausführlichkeit entwickelt werden können.
Gewissermaßen habe ich damit schon in meiner Schrift über die Abbildung der Flächen unter Erhaltung der Ähnlichkeit der kleinsten Teile begonnen. Eine zweite Abhandlung, die ich vor ein paar Monaten der königlichen Sozietät übergeben habe und die hoffentlich bald gedruckt wird, enthält die Grundsätze und Methoden zur Ausgleichung der Messungen (nebenbei lässt sich daraus indirekt auch ersehen, wie weit die \textsc{Krayenhoff}schen Messungen von der Genauigkeit entfernt sind, die man ihnen zu Unrecht zugeschrieben hat).
Vielleicht werde ich zunächst noch eine dritte Abhandlung ausarbeiten, die verschiedene neue Lehrsätze über gekrümmte Flächen, kürzeste Linien, die Darstellung gekrümmter Flächen in der Ebene usw.\ entwickeln wird.
Hätte ich all diese Gegenstände in mein geplantes Werk aufnehmen sollen, so hätte ich entweder manches oberflächlich behandeln oder dem Werk ein sehr uneinheitliches Aussehen geben müssen.\ .\ .\ .\ .\ .\ .

\begin{center}
\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 1.~April 1827.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Ich möchte in diesem Frühjahr die Amplitude des Bogens zwischen
Göttingen und Altona mit dem Zenitsektor messen und bin selbst gespannt
auf das Ergebnis. Eine Reihe von Beobachtungen, die Anfang
1824 an den Meridiankreisen vorgenommen worden waren, ergab \(2^{0}\,1^{\prime}\,58^{\prime\prime}\). Die Polhöhen, meine nach den
besten Beobachtungen angesetzt und die von \textsc{Schumacher} nach seiner eigenen Angabe, ergeben
eher 1 oder \(1\frac{1}{2}\) Bogensekunden weniger. Die geodätischen Messungen hingegen
ergeben unter der Annahme der gleichförmigen Gestalt der Erde und mit \textsc{Walbecks} Dimen-
\par\clearpage
\noindent{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill363\par\medskip
\noindent sionen 4 oder 5 Bogensekunden mehr. Fast genau ebenso viel wie dieses
letztere Ergebnis liefern die ganz gleichzeitigen Zenitdistanzen von Zenitsternen,
die ich hier und \textsc{Nehus} in Altona am Meridiankreis beobachtet haben, wobei
der Nullpunkt mit Kollimatoren bestimmt wurde. \textsc{Nehus} ist jetzt hier, um mir bei
den Sektorbeobachtungen zu helfen. Er hat einen hängenden \textsc{Repsold}schen Kolli\-%
mator mitgebracht, doch bisher halte ich die Methode, den Nadirpunkt durch
Quecksilberreflexion zu bestimmen, für bedeutend genauer. Ich denke aber, dass sich jene Methode
noch verbessern lässt.\quad\mbox{.\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 9.~April 1830.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ Seit Mai 1829 haben mir die trigonometrischen Messungen noch viel mehr Zeit geraubt, obwohl ich diesmal keinen unmittelbaren Anteil an den Arbeiten im Feld genommen habe.
Noch in dieser Stunde bin ich mit der Verarbeitung der vorjährigen Messungen nicht ganz fertig (Gott sei Dank aber beinahe), wobei ich ohne jede Hilfe auskommen muss.
Doch hat es mir viel Freude gemacht, dass mein Sohn seinen Anteil an diesen Arbeiten zu meiner größten Zufriedenheit ausgeführt hat.
Er hat ganz allein ein großes Dreiecksnetz von der Weser bis zur niederländischen Grenze geführt (über das Osnabrücker Gebiet, wobei er auch mehrfach preußisches Gebiet berührte und von den dortigen Behörden sehr großzügig unterstützt wurde), wodurch außer den Hauptpunkten noch etwa 250 weitere Punkte festgelegt sind.
Die --- von einem anderen Offizier --- im Fürstentum Hildesheim vorgenommenen trigonometrischen Messungen sind ebenfalls so gut wie abgeschlossen, sodass alle Messtischblätter (53, wovon etwa ein Viertel bereits aufgenommen ist) mit Festpunkten versehen werden können.\ .\ .\ .\ .\ .\ .

\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\par\smallskip\noindent\hfill{\footnotesize 46\textsuperscript{*}}\par

\clearpage
\noindent\makebox[0pt][l]{364}\hfill{\small\textbf{BRIEFWECHSEL MIT BOHNENBERGER.}}\hfill\null\par\medskip

\begin{center}
[3].\\
\textsc{Gauss} an \textsc{Bohnenberger}.\quad Göttingen, 16.~November 1823.
\end{center}

\par\noindent\hspace*{\parindent}Mit Vergnügen habe ich aus Ihrem Briefe einiges von Ihren Messungen erfahren, und möchte nichts lieber, als dass diese Antwort Veranlassung geben möchte, etwas Ausführlicheres darüber mitgeteilt zu erhalten.

\par\noindent\hspace*{\parindent}Was zuerst die Heliotrope betrifft, so habe ich zwei ganz verschiedene Arten anfertigen lassen, die auf ganz verschiedenen Prinzipien beruhen; die zweite Einrichtung finde ich aber am vorteilhaftesten.\ \mbox{.\ .\ .\ .\ .}\quad Durch die Möglichkeit, wo es sonst das Terrain erlaubt, die größten Dreiecke anzuwenden, überall gleich anfangen zu können, ohne erst die so viel Zeit und Geld kostenden Signale errichten zu müssen, wird die kleine Ausgabe [für die Heliotrope] vielfach erspart, obwohl dies der geringste Vorteil ist; die Messungen werden dadurch einer Schärfe fähig, auf die man bei Signalen und Kirchtürmen selten rechnen darf.
Meine schlechtesten Dreiecke (relativ gesprochen) sind die, worin Türme die Zielpunkte waren.
So viel von den Heliotropen.

\par\noindent\hspace*{\parindent}Was die Messungen selbst betrifft, so wünsche ich nichts sehnlicher, als bald die Verbindung mit Ihnen zu haben.
Ich habe jetzt meine Dreiecke mit den kurhessischen zusammengehängt, wovon beiliegende Zeichnung Ihnen einen Begriff gibt~[\textsuperscript{*})].
Zwar ist von den hessischen Dreiecken nur erst ein Teil wirklich gemessen, aber schon genug, um alle Punkte bis zum Feldberg mit den meinigen wenigstens vorläufig zu verknüpfen.
Meine nördlicher liegenden Dreiecke kennen Sie aus \textsc{Schumachers} Astronomischen Nachrichten, I.~Nr.~24, die in diesem Jahr noch dazu gekommenen nördlichen Punkte werden Sie wenigstens für den Augenblick nicht interessieren.

\par\noindent\hspace*{\parindent}Ich vermute nun, dass hierdurch und die Darmstädter und die bayerischen Dreiecke meine Messungen mit den Ihrigen verbunden sind, besitze aber von den letzteren noch \textls[120]{gar keine}, von den ersteren nur einige fragmentarische Angaben.
Sollten Sie in vollständigerem Besitze sein, so verpflichten Sie mich außerordentlich durch Mitteilung, ebenso wie von Ihren eigenen Dreiecken.
Nur wünschte ich die Winkel zwar auf die Zentren reduziert, aber ohne Fehlerausgleichung zu erhalten~\textsuperscript{**}).
Ich möchte gern alles nach gleichför-
\par\smallskip\noindent\rule{.24\textwidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{1.5em}[\textsuperscript{*}) Eine Zeichnung liegt der im Gauss-Archiv befindlichen Kopie des Originals nicht bei.]\par
\noindent\hspace*{1.5em}\textsuperscript{**}) Übrigens allenfalls ohne alle weiteren Rechnungsresultate.\par
}
\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{365}\par\medskip
\noindent miger Methode berechnen.
Die Verknüpfung mit Tübingen, Mannheim und München interessiert mich um so dringender, da, \textls[120]{im Vertrauen gesagt}, die ersten Messungen \textsc{Schumachers} in Altona, wo er eine schöne kleine Sternwarte mit einem dem meinigen, \textsc{Soldner}schen und \textsc{Bessel}schen ganz gleichen \textsc{Reichenbach}schen Meridiankreise errichtet hat, eine Polhöhe gegeben haben, die \(5^{\prime\prime}\) von der von Göttingen durch die Dreiecke übertragenen differiert.
Bei der Rechnung habe ich die Dimensionen der Erde, die \textsc{Walbeck} aus dem Ensemble aller guten Gradmessungen abgeleitet hat, gebraucht: Abpl.\ \(\frac{1}{302{,}78}\).
Übrigens aber sind meine Rechnungsmethoden so gänzlich von den sonst angewandten verschieden, dass ich in einem Briefe Ihnen keinen Begriff davon geben kann.
Ich habe die Absicht, wenn meine Messungen erst vollendet sind, diese Methoden zu einem größeren Werke zu verarbeiten und durch Anwendung auf die hannoverschen und die damit zusammenhängenden Messungen zu erklären.
Unsere Regierung ist geneigt, die hannoverschen Messungen weiter westlich auszudehnen, wodurch sie mit den \textsc{Krayenhoff}schen und dadurch mit den französischen und englischen in Zusammenhang kommen.
\textsc{Krayenhoffs} Messungen sind bekanntlich gedruckt; dies sollte mit allen guten Triangulierungen geschehen; die großen Dreiecke gehören gewissermaßen der ganzen kultivierten Mit- und Nachwelt an, um so mehr, je mehr sie nach und nach unter sich in Zusammenhang kommen.
Die \textsc{Müffling}schen Dreiecke hängen zwar mit der französischen Gradmessung auch schon durch \textsc{Tranchots} Dreiecke zusammen; allein diese sind nicht gedruckt, also für das Publikum so gut wie gar nicht vorhanden, und General \textsc{von Müffling} selbst besitzt sie nur in ungenügender Form (vermutlich die fatalen Chordenwinkel zu \(180^{0}\) schon abgeglichen).
Leider finde ich, dass die Menschen so wenig zur Kommunikation geneigt sind; ich habe mir auf offiziellem diplomatischen und auf nichtoffiziellem Privatwege viele Mühe gegeben, aus Paris die von \textsc{Epailly} 1804 und 1805 im Hannoverschen gemachten Messungen zu erhalten, aber nichts als Ausflüchte, eine bloße Namenangabe der Stationen und eine Zeichnung der Dreiecke erhalten, 2 oder 3 Zahlangaben nicht gerechnet, die, wie aus meinen Messungen folgt, entschieden grob unrichtig sind.
Lassen Sie uns eine Ausnahme davon machen.
Ich wiederhole nochmals meine Bitte um eine Mitteilung Ihrer Messungen, und um freundschaftliche Mitteilung dessen, was Sie von fremden mit den unseren zusammenhängenden haben, insofern ich es direkt nicht erhalten kann, und erbiete mich gern ad reciproca.
\par\clearpage
\noindent\makebox[0pt][l]{366}\hfill{\small\textbf{BRIEFWECHSEL MIT BOHNENBERGER.}}\hfill\null\par\medskip
\noindent Wie schön wäre es, wenn einmal alle über Europa, von Schottland bis zum Banat und von Copenhagen bis Genua und Formentera, sich erstreckenden Messungen in ein zusammenhängendes System gebracht werden könnten.
Ich möchte gern nach Kräften dazu vorbereiten, allein wenn man über die Mitte seines Lebens hinaus ist, muss man bei einem so ausgedehnten Gegenstand je eher je lieber anfangen.

\par\noindent\hspace*{\parindent}\textsc{Gerlings} Messungen sind mit einem 12-zölligen \textsc{Ertel}schen Theodoliten gemacht, ganz dem meinigen und \textsc{Schumacher}schen gleich\textsuperscript{*}).
Bei meinen Messungen habe ich gefunden, dass das, was ich in meiner Abhandlung in den neuesten Göttinger Commentationes »Theoria combinationis observationum etc.« den \textls[120]{mittleren} Fehler nenne, aus mehreren Stationen, gute und \textls[120]{weniger gute} Messungen durcheinander gerechnet, etwa \(=\frac{3\mathord{\overset{\prime\prime}{,}}5}{\surd n}\) ist, \(n=\) Anzahl der Repetitionen.
Bei sehr fester Aufstellung, sehr günstiger (d.~i.\ nicht zitternder) Luft und ausschließlich heliotropischen Zielpunkten ist er aber beträchtlich kleiner.
Meine sämtlichen Messungen geben bisher 76 Hauptrichtungen (38 hin und 38 zurück) und aus der Ausgleichung der Fehler fand sich, dass der \textls[120]{mittlere} Fehler einer Hauptrichtung \(=0\mathord{\overset{\prime\prime}{,}}47\) war.
Es bilden sich daraus zusammen 26 Dreiecke, worin alle Winkel von mir gemessen sind; darunter mehrere, die gekreuzte Vierecke und Fünfecke geben, und die Ausgleichung ist ohne Willkür, ohne Auswählen und ohne Ausschließen gemacht, nach strengen Gründen der Wahrscheinlichkeitsrechnung, so dass zuletzt alles genau zueinander passt.
Solche gekreuzte Vierecke würden bei manchen Messungen ein trefflicher Probierstein sein, wo man findet, dass die Summen der Winkel zwar überall vortrefflich passen, so dass selten ein Dreieck viel über \(1^{\prime\prime}\) fehlt, wo aber jene Prüfung (die nicht in dem Grade à la portée von jedermann ist, wie das Berechnen eines sphärischen Exzesses), wenn sie angewandt werden kann, zuweilen ganz entschieden zeigt, dass Fehler von \(2^{\prime\prime}\), \(3^{\prime\prime}\) oder darüber in einzelnen Winkeln vorhanden sind.
Der größte Fehler in der Summe der noch nicht ausgeglichenen Winkel bei meinen 26 Dreiecken war \(2\mathord{\overset{\prime\prime}{,}}2\), wo eine Richtung auf den sehr schwer zu schneidenden und bei Sonnenschein nicht ganz phasenfreien Michaelisthurm in Hamburg ging; der nächstgrößte \(1\mathord{\overset{\prime\prime}{,}}8\) in einem Dreiecke, wo auch eine Richtung auf einen äußerst schwer zu sehen-
\par\smallskip\noindent\rule{.24\textwidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{1.5em}\textsuperscript{*}) Derselbe hat auch 3 Heliotrope, von Herrn \textsc{Rumpf}, nach der zweiten Einrichtung.\par}
\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{367}\par\medskip
\noindent den nicht heliotropischen Zielpunkt ging.
Ich hatte gewünscht, die letztere betreffende Station noch einmal zu besuchen und die Richtung durch Heliotroplicht zu nehmen, konnte aber in diesem Jahre nicht mehr dazu kommen.
Das große Dreieck Hohehagen-Brocken-Inselsberg ist unter den 26 nicht begriffen, der Winkel auf dem Inselsberg ist von \textsc{Gerling} gemessen, und meinen Messungen auf dem Brocken war das Wetter sehr ungünstig, so dass ich den Inselsberg nur 15-mal habe schneiden können (1823); verbunden mit den 15 Schnitten von 1821, die weniger als \(1^{\prime\prime}\) von jenen differieren, geben sie aber doch einen vortrefflichen Schluss dieses großen Dreiecks. --- In einem Lande wie Württemberg und Kurhessen, wo es so viele hohe Punkte gibt, ist das Messen ein Vergnügen, und die größten Dreiecke leicht aufzufinden.
Ebenso im südlichen Teil des Hannoverschen.
Aber im nördlichen, der Lüneburger Heide, habe ich unsägliche Schwierigkeiten gehabt, und eine im vorigen Sommer nach Westen, gegen Bremen zu, unternommene Rekognoszierung hat noch keine Resultate für die Möglichkeit nur leidlich guter Dreiecke gegeben.
Durch hohe Gerüste ließen sich die Schwierigkeiten zwar wohl überwinden, aber ich fürchte mich vor den großen Kosten an Geld und Zeit und noch mehr vor der Einbuße solider Aufstellung.
Weiter südlich durch das Osnabrücksche nach Bentheim ließe sich vermutlich leichter durchkommen, die Messungen würden dann aber dem größten Teil nach über fremdes Gebiet gehen müssen.

\begin{center}\rule{.24\textwidth}{.4pt}\end{center}

\begin{center}
[4].\\
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 13.~Januar 1821.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Sollte es in Zukunft bei der wirklichen Messung mit allen äußeren Umständen besser gehen, als es bisher den Anschein hat, so glaube ich, dass ich wohl Freude an der Arbeit haben könnte, und dann würde ich mich auch recht gern einer Erweiterung der Triangulation nach Westen, falls sie mir aufgetragen würde, unterziehen.
Die Anschließung an die \textsc{Krayenhoff}schen Dreiecke ist allerdings wünschenswert, allein wo sind denn diese zu finden?
Ich weiß nicht, ob sie irgendwo gedruckt sind, und der schlechte Erfolg mit den \textsc{Epailly}schen Dreiecken macht mich ganz mutlos.
Auch \textsc{Laplace}, an den ich
\par\clearpage
\noindent368\hfill{\small\textbf{BRIEFWECHSEL MIT OLBERS.}}\par\medskip
\noindent vor etwa 9 Wochen geschrieben habe, hat mir gar nicht geantwortet.
Meiner Meinung nach sollten alle gut gemessenen Dreiecke 1.~Ordnung als etwas betrachtet werden, worauf das ganze Publikum Anspruch hat, und nach und nach sollte ganz Europa mit solchen Dreiecken überzogen werden.
Ich habe mir schon seit Jahren eine eigene Methode entworfen, wie solche Messungen am zweckmäßigsten behandelt werden können; denn alles, was ich darüber gelesen habe, finde ich herzlich wertlos.
So haben sich z.\ B.\ viele Mathematiker große Mühe mit der Aufgabe gegeben, aus Abständen vom Meridian und Perpendikel die Länge und Breite zu berechnen, mit Rücksicht auf die elliptische Gestalt der Erde, während, so viel ich weiß, niemand vorher gefragt hat:

\par\noindent\hspace*{\parindent}1.\ wie denn jene Abstände, so verstanden, wie man sie gewöhnlich versteht, aus der Messung mit ebenso großer Schärfe gefunden werden können; denn es scheint, dass die meisten diese Rechnung wie in der Ebene führen, oder doch ganz unrichtige oder unbrauchbare Vorschriften dafür geben;

\par\noindent\hspace*{\parindent}2.\ ob es denn überhaupt nur zweckmäßig sei, die \textls[120]{so verstandenen Abstände} zu gebrauchen, da es entschieden ist, dass, wenn man sie hinlänglich scharf aus den Dreiecken ableiten will, dies nur durch höchst beschwerliche Rechnungen geschehen kann, so wie man aus ihnen nur mit vieler Mühe wieder zu den Längen und Breiten herabsteigt.
Das Ganze würde nur ein »die Pferde hinter den Wagen spannen« sein.
»Soll etwas Brauchbares \textls[120]{zwischen} die Dreiecke und die Längen und Breiten gesetzt werden, so muss es etwas ganz anderes wie jene, so wie gewöhnlich verstanden, Koordinaten sein.«
Wie dies bei meiner Theorie geschieht, kann ich hier freilich nicht umständlich ausführen; nur so viel bemerke ich, dass das, was ich zwischen die Dreiecke und die Längen und Breiten setze, \textls[120]{diejenigen Koordinaten sind, 1)~mit denen am zweckmäßigsten jeder Punkt in einer Ebene dargestellt werden kann}.
Diese Koordinaten folgen höchst bequem und leicht aus den gemessenen Dreiecken, und ohne eine sehr genaue Kenntnis der Abplattung der Erde vorauszusetzen, und 2)~aus ihnen folgt wieder ebenso leicht die Länge und Breite, natürlich indem man die Abplattung kennen muss.
Ich habe die Absicht, diese Theorie, wo nicht früher, doch mit meinen künftigen Messungen bekannt zu machen und bitte vorerst, diese angedeuteten Ideen noch für sich zu behalten.
Sehr gern würde ich sie nicht bloß auf die hannoverschen Dreiecke, sondern auf alle anderen damit in Verbindung kommenden anwenden
\par\clearpage
\noindent{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill369\par\medskip
\noindent und so eine \textls[120]{Description géométrique} eines großen Teils von Europa geben, wenn ich durch Mitteilung gehörig unterstützt würde.
Aber!!

\par\noindent\hspace*{\parindent}Herr v.\ \textsc{Müffling} hat mir doch seine 15 Dreiecke vom Rhein bis Seeberg mitgeteilt.
Vorläufig, aber freilich nur sehr roh, habe ich bereits Göttingen angeschlossen.
Nämlich 1812 habe ich auf dem Hanstein, dessen Lage gegen Göttingen näherungsweise aus meinen Winkelmessungen in hiesiger Gegend folgt, die Winkel zwischen Göttingen, Brocken und der Boineburg (2.~\textsc{Müffling}scher Punkt) gemessen, freilich auf mehrere Minuten ungewiss; doch glaube ich, dass die Eintragung Göttingens, die hieraus folgt, wohl auf 100 Meter beinahe zuverlässig ist.
Es folgt daraus: Längenunterschied zwischen der Göttinger und Seeberger Sternwarte in Zeit \mbox{3\textsuperscript{m}8\rlap{\textsuperscript{s}},7}, was sehr nahe mit den astronomischen Bestimmungen zutrifft.
Paris wäre hiernach, wenn es \mbox{33\textsuperscript{m}35\textsuperscript{s}} westlich von Seeberg liegt, \mbox{30\textsuperscript{m}26\rlap{\textsuperscript{s}},3} westlich von Göttingen.
Die neue Sternwarte liegt \mbox{1\rlap{\textsuperscript{s}},9} östlich von der alten, die ich früher immer \mbox{30\textsuperscript{m}23\(\tfrac{1}{2}\)\textsuperscript{s}} von Paris setzte.

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 18.~April 1822.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Bei allen meinen Rechnungen liegen folgende Dimensionen der
Erde zugrunde
\[
\begin{array}{@{}r@{\;}c@{\;}l@{\;}c@{}}
a & = & 3\,271\,821 & \text{[Toisen]} \\
b & = & 3\,261\,011 & \text{»} \\
\text{Abpl.} & = & \tfrac{1}{302{,}68}.\;\text{[\textsuperscript{*})]} &
\end{array}
\]
Eigentlich hatte ich ganz \textsc{Walbecks} Resultat annehmen wollen: \(\frac{1}{302{,}78}\).
Durch einen Schreibfehler hatte ich aber jene schon vor längerer Zeit der Berechnung
von mancherlei Hilfstafeln untergelegt, und hielt es um so weniger der Mühe
wert, diese deshalb umzuarbeiten, da der Unterschied weit unter der durch
alle Gradmessungen zu erreichenden Genauigkeit liegt.

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Zeven, 4.~Juli 1824.
\end{center}

\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\quad Für weiteres Fortschreiten sind die Aussichten äußerst schlecht.
Nach meiner früheren Hoffnung Bremen zu umgehen, wird nicht tunlich sein, da
\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{2.75em}[\textsuperscript{*}) Siehe die Briefe an \textsc{Olbers} vom 6.~Juli 1824, S.~320 Anmerkung, und vom 1.~März 1827, S.~378.]\par}
\par\smallskip\noindent{\footnotesize IX.}\hfill{\footnotesize47}\par
\clearpage
\noindent370\hfill{\small\textbf{BRIEFWECHSEL MIT OLBERS.}}\par\medskip
\noindent der Weierberg mit Brüttendorf nicht zu verbinden ist.
Aber auch \textls[120]{gar nichts} anderes Brauchbares lässt sich mit Brüttendorf im Nordwesten oder Norden verbinden.
\textsc{Müllers} Rekognoszierung von Bremervörde bis Osterholz hat durchaus \textls[120]{gar kein} Resultat gegeben.
Der einzige Punkt wäre bei Wentel, der aber an Bremen wohl nur einen Winkel von etwa \(12^{0}\), an Brüttendorf einen von \(46^{0}\), an Wentel von \(122^{0}\) p[raeterpro]pter geben würde, und wo ich auch noch gar nicht weiß, ob das Opfer, was ich durch ein so schlechtes Dreieck brächte
\par
\begin{center}
\begin{tikzpicture}[x=.0075cm,y=-.0075cm,line cap=round,line join=round]
\coordinate (Bremen) at (228,231);
\coordinate (Wentel) at (490,77);
\coordinate (Bruettendorf) at (571,97);
\coordinate (Bottel) at (470,349);
\draw[line width=1.2pt]
  (Bremen) -- (320,175) -- (400,126) -- (Wentel)
  -- (503,78) -- (530,85) -- (Bruettendorf) -- cycle;
\draw[line width=1.05pt]
  (Wentel) -- (488,83)
  (487,96) -- (486,102)
  (486,113) -- (484,145)
  (483,155) -- (482,162)
  (481,177) -- (481,184)
  (480,197) -- (480,207)
  (478,220) -- (478,230)
  (477,247) -- (476,258)
  (475,272) -- (475,284)
  (473,298) -- (473,311)
  (473,323) -- (471,345);
\draw[line width=1.05pt]
  (Bruettendorf) -- (560,109)
  (557,121) -- (554,126)
  (551,138) -- (547,145)
  (541,160) -- (539,164)
  (535,176) -- (532,182)
  (527,193) -- (524,202)
  (521,210) -- (517,220)
  (513,233) -- (509,241)
  (504,256) -- (501,261)
  (496,275) -- (492,284)
  (488,294) -- (483,306)
  (480,318) -- (471,345);
\draw[line width=.75pt,fill=white] (Bottel) ellipse [x radius=.36mm,y radius=.30mm];
\node[font=\small\bfseries\itshape,inner sep=0pt,anchor=east] at (204,229) {Bremen};
\node[font=\small\bfseries\itshape,inner sep=0pt,anchor=south] at (503,61) {W.};
\node[font=\small\bfseries\itshape,inner sep=0pt,anchor=west] at (584,92) {Brüttendorf};
\node[font=\small\bfseries\itshape,inner sep=0pt,anchor=north] at (475,365) {Bottel};
\end{tikzpicture}
\end{center}
\noindent (und welches etwas gebessert würde, wenn sich Wentel zugleich mit Bottel verbinden ließe), durch eine einigermaßen brauchbare Aussicht nach Nordwesten von Wentel aus kompensiert würde.
Am Ende werde ich also doch vielleicht den Steinberg noch hinzuzuziehen müssen, um mich südöstlich um Bremen herum zu drehen, oder Bremen nur wie eine vorgeschobene Zunge betrachten und die Verbindung mit \textsc{Krayenhoff} nördlich über Stade, oder südlich über Osnabrück suchen müssen.
Das erstere \textls[120]{allein} zu tun, ist wegen der unerhört schlechten Beschaffenheit der nordöstlichen \textsc{Krayenhoff}schen Dreiecke (worüber ich Ihnen früher einmal geschrieben) auch wohl bedenklich.
Sehr wünschte ich Ihre Ansicht darüber zu haben .\ .\ .\ .\ .\ .

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Zeven, 8.~Juli 1824.
\end{center}

\par\noindent\hspace*{\parindent}Ihre beiden letzten gütigen Briefe habe ich richtig erhalten .\ .\ .\ .\ .\ .

\par\noindent\hspace*{\parindent}Der erstere hat mich hinsichtlich aller meiner Messungen sehr nieder\-%
geschlagen. Da Sie das Dreieck Bremen-Brüttendorf-Wentel \textls[120]{wegen des
zu spitzen Winkels an Bremen}, verwerfen, so brechen Sie dadurch zugleich
den Stab über die, wie es scheint, einzig mögliche Art, auf der anderen Seite
um Bremen herum zu kommen; denn in dem Dreieck Bremen-Bottel-Stein\-%
berg wird der Winkel in Bremen noch viel spitzer sein. Sie setzen zwar mit Ihrer
gewohnten Güte hinzu, dass doch bei jenem Dreieck die Genauigkeit \textls[120]{des-}
\par\clearpage
\noindent{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill371\par\medskip
\noindent\textls[120]{wegen} nicht bedeutend leiden würde, weil ich in meine Messungen eine so
große Schärfe lege. Allein dieser Grund, dessen Wahrheit ich jetzt auf sich
beruhen lassen will, kann mich durchaus im geringsten \textls[120]{nicht} beruhigen.
Nach meinem Grundsatz soll man immer, so genau man nur kann, beobachten;
der Grad der Genauigkeit in den Beobachtungen, gleichviel wie groß oder
wie klein er sein mag, bedingt immer wieder den Grad der Genauigkeit, die
man von den Resultaten fordern darf, und die Genauigkeit der Beobachtungen
kann nach meiner Meinung ein an sich schlechtes Dreieck durchaus nicht
gut machen; wenigstens wäre sonst überflüssig gewesen, die übrigen guten
Dreiecke mit derselben Schärfe zu messen. Höchstens kann dadurch dann
das ganze System wieder in Parallele mit anderen an sich viel schlechteren Mes\-%
sungen zurückkommen.

\par\noindent\hspace*{\parindent}Ich habe es bisher für ein bloßes Vorurteil gehalten, wenn man Dreiecke
mit sehr kleinen Winkeln der \textls[120]{Genauigkeit} für nachteilig hielt, insofern
die den spitzen Winkeln gegenüberliegenden Seiten keine Übergangsseiten
abgeben; ich habe solche kleinwinklige Dreiecke \textls[120]{bloß} deswegen für minder
gut gehalten, weil man damit auf einmal nicht viel weiter kommt, also mehr
Zeit und Kosten gebraucht, als wenn man auf einmal viel fortschreiten kann;
und auch dieser Grund fällt ganz weg, wenn die Aufsuchung und Instand\-%
setzung eines großen Dreiecks vielleicht doppelt so viel Zeit kostet, als die
Messung zweier Dreiecke zusammen, die eben dahin führen, und wovon das
eine einen sehr spitzen Winkel hat. Ungeachtet dessen habe ich nicht ganz
nach diesem Prinzip gehandelt, sondern ein Dreieck mit einem kleinen Winkel
nie eher adoptiert, als bis ich \textls[120]{fast alle} Möglichkeiten erschöpft hatte, es zu
vermeiden (nur diejenige Möglichkeit nicht, die zu schlechten Messungen
selbst geführt hätte, d.~i.\ \textsc{Zachs} hohe Türme); nicht weil ich geglaubt hätte;
dadurch an \textls[120]{Genauigkeit} etwas zu gewinnen, sondern aus dem wohl verzeih\-%
lichen Wunsche, dem System so viel möglich, außer dem inneren Gehalt, auch
Schönheit und Abrundung zu geben.

\par\noindent\hspace*{\parindent}Da ich nun aber \textls[120]{Sie} durch das, was ich in einem früheren Briefe
darüber schrieb, nicht überzeugt habe, sondern da Sie den Nachteil, der für
die Genauigkeit aus dem spitzen Winkel sonst entstehen würde, durch die
Schärfe der Messungen gut gemacht verlangen, was nach meiner Ansicht
\textls[120]{unmöglich} ist, so werde ich selbst in meiner bisherigen Ansicht ganz irre
\par\smallskip\noindent\hfill{\footnotesize 47\textsuperscript{*}}\par
\clearpage
\noindent372\hfill{\small\textbf{BRIEFWECHSEL MIT OLBERS.}}\par\medskip
\noindent und zweifelhaft, ob sie nicht ganz unrichtig gewesen ist, und darf wenigstens
auf keinen Fall hoffen, andere von der Richtigkeit derselben zu überzeugen. Was
namentlich das Dreieck Bremen-Brüttendorf-Wentel betrifft, so hätte ich mich
selbst sehr ungern dazu entschlossen, weil es nicht \textls[120]{schön} ist, und auf ein\-%
mal nicht viel weiter bringt; hinsichtlich der \textls[120]{Genauigkeit} aber (ganz
abgesehen davon, wie genau die Winkelmessungen an sich sind), würde ich
dasselbe, seine Winkel zu \(12^{0},46^{0},122^{0}\) angenommen, \textls[120]{vollkommen} einem
anderen gleichgestellt haben, dessen Winkel \(76^{0},46^{0},58^{0}\) gewesen wären.

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 19.~Februar 1825.
\end{center}

\par\noindent\hspace*{\parindent}Ich schicke Ihnen mein vollständiges Höhenverzeichnis[\textsuperscript{*})].
Bei Hamburg ist eine kleine Veränderung von \(\pm\,2{,}7\) Fuß vorgenommen, da \textsc{Schumacher} mir
den Höhenunterschied zwischen dem Knopf und den Fenstern des Kabinetts,
den ich früher zu 47,9 Fuß nach \textsc{Benzenbergs} Kupfer[stich] angenommen
hatte, nach \textsc{Sonnins} Kupfer[stich] zu 53,3 angibt; ich habe also einstweilen den
Knopf (meinen Zielpunkt) um 2,7 höher, die Fenster 2,7 [Fuß] tiefer gesetzt
als vorher.
Dadurch wird dann auch \textsc{Schumachers} Barometer 2,7 [Fuß] tiefer
als vorher, also gegen Göttingen \(-\,357{,}8\) [Fuß] und gegen Ihr Barometer \(+\,70{,}4\)
[Fuß] \(= 11{,}73\) Toisen.
Der Unterschied mit Ihrer Barometerbestimmung ist
also jetzt ganz unbedeutend.
Doch wird dies noch etwas modifiziert werden, da
ich auch auf einigen Stationen den Fußboden der Laterne zum Zielpunkt
gebraucht habe, dessen Tiefe unter dem Knopfe mir \textsc{Schumacher} nicht mitgeteilt hat,
und überhaupt sollte wohl die relative Höhe der drei Punkte
ordentlich trigonometrisch gemessen werden (aus einem nahen Standpunkte).

\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{2.75em}[\textsuperscript{*}) In Gauss’ Nachlass ist das Original dieses Verzeichnisses vorhanden; demselben ist das Folgende zugefügt:]\par
\noindent\hspace*{2.75em}«Die Höhen bei den Hauptpunkten beziehen sich, mit Ausnahme von Göttingen, Lüneburg und Hamburg,
wo das Nähere besonders bemerkt ist, allemal auf diejenige Fläche, auf welcher der Repetitionskreis gestanden hat.
Bei den meisten Plätzen ist dies ein aufgemauertes steinernes Postament von 3\(\tfrac{1}{2}\) Fuß Höhe über der Erde,
zuweilen ein paar Zoll mehr, zuweilen weniger.
Nur beim Meridianzeichen beträgt diese Höhe etwas mehr, nämlich 5 Fuß«.\par
}

\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{373}\par\medskip
\begin{center}
\GaussNewcommand{\arraystretch}{1.2}
Relative Höhen.\par\medskip
\begin{tabular}{|r|p{.70\linewidth}|c@{\hspace{.35em}}r|}
\hline
   & & \multicolumn{2}{c|}{Pariser Fuß} \\
 1 & Göttingen, Sternwarte, Fußboden & & \(0\phantom{{,}0}\) \\
 2 & Nördl.\ Meridianzeichen (Oberfl.\ des Postaments) & \(+\) & \(201{,}0\) \\
 3 & Hohehagen (Postamentsoberfläche) & \(+\) & \(1072{,}6\) \\
 4 & Hils (P.) & \(+\) & \(841{,}2\) \\
 5 & Brockenhaus (Marmortisch auf dem Turm) & \(+\) & \(3061{,}7\) \\
 6 & Lichtenberg (P.) & \(+\) & \(274{,}1\) \\
 7 & Deister, Calenberg (P.) & \(+\) & \(468{,}2\) \\
 8 & Garssen (P.) & \(-\) & \(242{,}5\) \\
 9 & Falkenberg (P.) & \(-\) & \(15{,}5\) \\
10 & Scharnhorst (P.) & \(-\) & \(190{,}6\) \\
11 & Breithorn (P.) & \(-\) & \(109{,}0\) \\
12 & Hauselberg (P.) & \(-\) & \(109{,}2\) \\
13 & Wulfsode (P.) & \(-\) & \(158{,}5\) \\
14 & Timpenberg (P.) & \(-\) & \(120{,}1\) \\
15 & Nindorf (P.) & \(-\) & \(120{,}0\) \\
16 & Lüneburg, Michaelis, Fußboden der Laterne & \(-\) & \(243{,}2\) \\
17 & \hspace*{1.5em}\makebox[4.45em][l]{---}\makebox[3.15em][l]{---}Knopf & \(-\) & \(178{,}6\) \\
18 & \hspace*{1.5em}\makebox[4.45em][l]{---}\makebox[3.15em][l]{---}Spitze & \(-\) & \(168{,}3\) \\
19 & \hspace*{1.5em}\makebox[3.15em][l]{---}Johannis, Knopf & \(-\) & \(109{,}5\) \\
20 & \hspace*{1.5em}\makebox[4.45em][l]{---}\makebox[2.95em][l]{---}Spitze & \(-\) & \(101{,}4\) \\
21 & \hspace*{1.5em}\makebox[3.15em][l]{---}Nicolai, Knopf & \(-\) & \(199{,}3\) \\
22 & \hspace*{1.5em}\makebox[4.3em][l]{---}\makebox[2.4em][l]{---}Spitze & \(-\) & \(188{,}4\) \\
23 & \hspace*{1.5em}\makebox[2.95em][l]{---}Lamberti, Knopf & \(-\) & \(215{,}7\) \\
24 & \hspace*{1.5em}\makebox[4.45em][l]{---}\makebox[2.95em][l]{---}Spitze & \(-\) & \(207{,}7\) \\
25 & \hspace*{1.5em}\makebox[2.95em][l]{---}Höchste Stelle des Kalkberges & \(-\) & \(291{,}6\) \\
26 & \hspace*{1.5em}\makebox[2.95em][l]{---}Platz nahe vor dem N.W.~Tor & \(-\) & \(393{,}1\) \\
27 & Lüne, Klosterturm, Knopf & \(-\) & \(331{,}2\) \\
28 & \hspace*{.55em}\makebox[4.45em][l]{---}\makebox[3.9em][l]{---}Spitze & \(-\) & \(325{,}0\) \\
29 & Hamburg, Michaelisthurm, Knopf & \(-\) & \(31{,}2\) \\
\end{tabular}
\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{374}\hfill{\small\textbf{BRIEFWECHSEL MIT OLBERS.}}\hfill\null\par\medskip

\begin{center}
\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{|r|p{.70\linewidth}|c@{\hspace{.35em}}r|}
\hline
 & & \multicolumn{2}{c|}{Pariser Fuß} \\
30 & Hamburg, Michaelisthurm, Fenster des ob.\ Kab. & \(-\) & \(84{,}5\) \\
31 & Wilsede (P.) & \(+\) & \(45{,}8\) \\
32 & Elmhorst (P.) & \(-\) & \(202{,}9\) \\
33 & Litberg (P.) & \(-\) & \(278{,}1\) \\
34 & Bullerberg (P.) & \(-\) & \(315{,}7\) \\
35 & Bottel (P.) & \(-\) & \(318{,}5\) \\
36 & Steinberg (P.) & \(-\) & \(257{,}9\) \\
37 & Brüttendorf (P.) & \(-\) & \(326{,}3\) \\
38 & Zeven, Kirchturm, Fußboden der Laterne & \(-\) & \(347{,}0\) \\
39 & \hspace*{.6em}\makebox[5.05em][l]{---}\makebox[4.1em][l]{---}Knopf & \(-\) & \(323{,}8\) \\
40 & \hspace*{.6em}\makebox[5.05em][l]{---}\makebox[4.1em][l]{---}Spitze & \(-\) & \(316{,}8\) \\
41 & \hspace*{.6em}\makebox[3em][l]{---}Garten beim Posthause, nahe der Aue & \(-\) & \(430{,}5\) \\
42 & \hspace*{.6em}\makebox[3em][l]{---}Platz auf dem Felde beim südlichen Eingang des\newline\hspace*{4.65em}Dorfs & \raisebox{-\normalbaselineskip}[0pt][0pt]{\(-\)} & \raisebox{-\normalbaselineskip}[0pt][0pt]{\(419{,}4\)} \\
43 & Bremen, Ansgarius, Fußboden der Laterne & \(-\) & \(227{,}7\) \\
44 & \hspace*{1.2em}\makebox[5em][l]{---}\makebox[3.4em][l]{---}Knopf & \(-\) & \(172{,}1\) \\
45 & \hspace*{1.2em}\makebox[5em][l]{---}\makebox[3.4em][l]{---}Spitze & \(-\) & \(156{,}6\) \\
46 & \hspace*{1.2em}\makebox[3em][l]{---}Liebenfrauen, Knopf & \(-\) & \(215{,}4\) \\
47 & \hspace*{1.2em}\makebox[3em][l]{---}Dom, Knopf & \(-\) & \(244{,}2\) \\
48 & \hspace*{1.2em}\makebox[3.6em][l]{---}\makebox[2.15em][l]{---}Spitze & \(-\) & \(232{,}4\) \\
49 & \hspace*{1.2em}\makebox[3em][l]{---}Martini, Knopf & \(-\) & \(281{,}7\) \\
50 & \hspace*{1.2em}\makebox[3em][l]{---}Gymnasium, Knopf & \(-\) & \(315{,}9\) \\
51 & \hspace*{1.2em}\makebox[3em][l]{---}Straßenpflaster am Domhof unweit des alten Mu-\newline\hspace*{5.25em}seums & \raisebox{-\normalbaselineskip}[0pt][0pt]{\(-\)} & \raisebox{-\normalbaselineskip}[0pt][0pt]{\(453{,}8\)} \\
52 & \hspace*{1.2em}\makebox[3em][l]{---}Windmühlenberg am Herdner Tor & \(-\) & \(443{,}3\) \\
53 & \hspace*{1.2em}\makebox[3em][l]{---}Garten beim Hause des Hrn.\ Dr.\ \textsc{Olbers} & \(-\) & \(452{,}7\) \\
54 & \hspace*{1.2em}\makebox[3em][l]{---}Fußboden in Hrn.\ Dr.\ \textsc{Olbers} Observ. & \(-\) & \(430{,}7\) \\
55 & \hspace*{1.2em}\makebox[3em][l]{---}Barometergefäß, daselbst & \(-\) & \(428{,}2\) \\
56 & Brillit (P.) & \(-\) & \(342{,}2\) \\
57 & Garlster Haide (P.) & \(-\) & \(328{,}7\) \\
\end{tabular}
\end{center}

\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont \textbf{375}}\par\medskip

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 25.~Februar 1825.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Jetzt noch ein paar Worte über das geodätische Nivellement.
Ich bin mir über diesen Gegenstand zwar \textls[120]{ganz im Klaren}, weiß aber nicht, ob ich mich in der Kürze so erklären kann, dass Sie mir sogleich zustimmen.

\par\noindent\hspace*{\parindent}Ich habe immer geglaubt, dass der Ausdruck »Localattraction« sehr schlecht gewählt ist und leicht falsche Vorstellungen hervorrufen kann.
Man sollte sagen, dass die Richtungen der Schwere nicht so verlaufen, wie sie bei einem gleichförmigen Sphäroid verlaufen würden.
Die Richtung der Schwere ist die Gesamtwirkung der Anziehung aller Bestandteile des Erdkörpers (und der Zentrifugalkraft), und bei seinem in Bezug auf die Dichte unregelmäßigen Aufbau und den Unebenheiten seiner Oberfläche kann sie nicht dieselbe sein wie bei einem regelmäßigen Sphäroid.
Aber \textls[120]{wie auch der Aufbau sein mag}, immer lässt sich durch jeden Punkt eine Fläche legen, die ganz um die Erde herumreicht und auf der die Richtung der Schwere \textls[120]{genau} senkrecht steht. Die Oberfläche einer zusammenhängenden ruhenden Flüssigkeit würde diese Fläche darstellen.
\textbf{Diese} Fläche ist es, die eine Horizontalfläche heißt (couche de niveau). Den Punkten \textls[120]{dieser} Fläche \textls[120]{weist man dieselbe Höhe zu}, ohne sich im Geringsten darum zu kümmern, ob oder wie weit sie von einem elliptischen Sphäroid abweichen. Die Höhen über dieser Fläche ergeben sich sowohl aus dem Barometer als auch aus der trigonometrischen Messung, sodass beide immer miteinander übereinstimmen müssen.
Dabei wird nur vorausgesetzt\textsuperscript{*}), dass sich auf jeder Dreiecksseite die Richtung der Schwere nach dem Gesetz der Stetigkeit ändert (wenn auch vielleicht schneller oder langsamer als beim elliptischen Sphäroid), und diese Voraussetzung kann nur dann einen kleinen Fehler verursachen, wenn an einer der Dreiecksstationen eine \textls[120]{echte} Lokalattraktion vorliegt, die rein örtlich und auf einen kleinen Raum beschränkt

\par\smallskip\noindent\rule{.24\textwidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{.06\linewidth}\textsuperscript{*}) Und natürlich wird auch vorausgesetzt, dass alle Zenitdistanzen reziprok gemessen werden, was bei meiner Messung \textls[120]{ohne Ausnahme} der Fall ist.
Bei \textls[120]{einseitigen} Messungen ist Ihre Bemerkung vollkommen berechtigt, da man dabei die Amplitude sphäroidisch berechnen muss.\par
}

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont \textbf{376}}\hfill{\small\textbf{BRIEFWECHSEL MIT OLBERS.}}\hfill\null\par\medskip
\noindent (außerhalb davon nicht wahrnehmbar) ist.
Ich bin aber überzeugt, dass, höchstens mit Ausnahme des Brockens, im gesamten Bereich meiner Dreiecke und der Dreiecke \textsc{Schumachers} keine \textls[120]{solche} Lokalattraktion vorkommt.\ \mbox{.\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 9.~Oktober 1825.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Im Hinblick auf mein künftiges Werk über Höhere Geodäsie habe ich in diesen Tagen angefangen, einen (sehr) kleinen Teil dessen, was die gekrümmten Flächen betrifft, in Gedanken etwas zu ordnen.
Ich sehe aber, dass ich wegen der Eigenart meiner gesamten Darstellung um des Zusammenhangs willen \textls[120]{sehr weit ausholen} muss, sodass ich sogar meine Auffassung von den Krümmungsradien ebener Kurven vorausschicken muss.
Ich frage mich inzwischen fast, ob es ratsamer wäre, einen Teil dieser Lehren, der rein geometrisch (in analytischer Form) ist und Neues mit Bekanntem in neuer Form verbindet, zunächst eigens auszuarbeiten, ihn vielleicht aus dem Werk herauszulösen und als eine oder zwei Abhandlungen in unsere Commentationen aufzunehmen.
Vorerst kann ich jedoch die Form der Veröffentlichung offenlassen und einstweilen damit fortfahren, es zu Papier zu bringen.
\par\nobreak\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\par

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 2.~April 1826.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Was meine Messungen betrifft, kann ich \textls[120]{für mich allein} wenig entscheiden.
Mein \textls[120]{Auftrag} ist, was den trigonometrischen Teil betrifft, im Grunde abgeschlossen, und ich dachte, sofern \textsc{Schumacher} mich \textls[120]{ausreichend} unterstützen will, im Spätsommer die Beobachtungen mit dem Zenitsektor vorzunehmen.
Mein schwankender Gesundheitszustand schreckt mich davor ab, weitergehende trigonometrische Messungen vorzuschlagen. Unterdessen habe ich vor Kurzem, \textls[120]{unter uns gesagt}, in einem Schreiben an \textsc{Münster} erklärt, dass ich bereit bin, auch künftig meine Kräfte dafür einzusetzen, falls solche Messungen verlangt werden sollten.

\par\noindent\hspace*{\parindent}Meine theoretischen Arbeiten haben bei ihrem so \textls[120]{sehr} großen Umfang leider noch viele Lücken. Am einfachsten wäre mir geholfen, wenn ich mir
\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont \textbf{377}}\par\medskip
\noindent erlaubte, mit der Veröffentlichung meiner Messungen zwar alle meine Rechenverfahren zu verbinden, ihre \textls[120]{Herleitung} aus den tiefer liegenden Gründen aber für ein ganz eigenständiges Werk in glücklicheren künftigen Zeiten aufzubewahren.
Dann gäbe es nirgends ein Hindernis.
Vorerst werde ich die präzise Ausgleichung meiner 32 Punkte vornehmen, die 51 Dreiecke und 146 Richtungen ergeben.
Die Höhenausgleichung (eine sehr viel leichtere Aufgabe) habe ich in diesen Tagen abgeschlossen.\quad\mbox{.\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 14.~Januar 1827.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Ich glaube, Ihnen schon früher mitgeteilt zu haben, dass ich es für ganz undurchführbar halte, das Werk, das ich künftig über meine Messungen veröffentlichen möchte, auch in theoretischer Hinsicht ganz eigenständig zu machen, wenn ich nicht wenigstens einen großen Teil der Theorie zuvor anderswo eigens behandle.
Schon die Darlegung der Gründe für mein Vorgehen wird viel Raum einnehmen, aber, wenn ich mich so ausdrücken darf, die \textls[120]{Gründe} der \textls[120]{Gründe} können nicht in das Werk selbst aufgenommen werden, ohne dass es ganz bunt zusammengewürfelt und doch unbefriedigend wird.
Ich habe mich deshalb entschlossen, verschiedene theoretische Themen zunächst in einzelnen Abhandlungen gesondert zu entwickeln. Nur so ist es auch möglich, diese bedeutenden neuen Kapitel der Mathematik mit einem gewissen Grad an Vollständigkeit auszuarbeiten.
Gewissermaßen ist meine Preisschrift über die Transformation der Flächen die erste dieser Abhandlungen. Die zweite habe ich vor einigen Monaten der k.\ Sozietät als Supplementum theoriae combinationis observationum etc. übergeben.
Sie enthält die Prinzipien, die der \textls[120]{Ausgleichung} der Beobachtungen zugrunde gelegt werden müssen, und sogar einige Beispiele aus den Messungen \textsc{Krayenhoffs} und meinen eigenen.\newline
\mbox{.\ .\ .\ .\ .\ .}\par

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 1.~März 1827.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Meine Abhandlung oder, genauer gesagt, vielleicht meine erste Abhandlung über die gekrümmten Flächen habe ich abgeschlossen. Ich werde sie der Sozietät aber noch nicht übergeben, da zur Ostermesse ohnehin kein Band
\par\smallskip\noindent\hspace*{0.03\linewidth}{\footnotesize\textbf{IX.}}\hfill{\footnotesize48}\hspace*{0.14\linewidth}\par
\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 378}\hfill{\small\textbf{BRIEFWECHSEL MIT OLBERS.}}\hfill\null\par\medskip
\noindent herauskommt.
Mit dem Druck der beiden von mir 1825 und 1826 eingereichten Abhandlungen über die biquadratischen Reste und Suppl.\ theor.\ combin.\ observ. wurde noch nicht begonnen.
Jene Abhandlung enthält für die \textls[120]{unmittelbare} Verwendung in meinem künftigen Werk über die Messung eigentlich nur ein paar Sätze, nämlich 1)~was zur Berechnung des Exzesses der Summe der 3 Winkel über \(180^{0}\) in einem Dreieck auf einer \textls[120]{nicht} sphärischen Fläche, dessen Seiten kürzeste Linien sind, erforderlich ist, und 2)~wie in diesem Fall der Exzess \textls[120]{ungleich} auf die drei Winkel verteilt werden muss, damit die Sinus proportional zu den gegenüberliegenden Seiten werden.
In der Praxis ist dies zwar ganz unwichtig, weil diese Ungleichheit in der Verteilung selbst bei den größten Dreiecken, die sich auf der Erde messen lassen, tatsächlich nicht wahrnehmbar ist. Die Würde der Wissenschaft verlangt aber, dass man die Natur dieser Ungleichheit klar begreift.
Und so kann man hier, wie so oft, durchaus ausrufen »Tantae molis erat!«, um dahin zu gelangen. ---
Wichtiger als die Lösung dieser 2 Aufgaben ist aber, dass die Abhandlung mehrere allgemeine Prinzipien begründet, aus denen später in einer spezielleren Untersuchung die Lösung vieler wichtiger Aufgaben abgeleitet werden kann.

\par\noindent\hspace*{\parindent}Ich komme noch einmal auf den zu Beginn dieses Briefes erwähnten Gegenstand zurück.
Ich habe allen meinen Hilfstafeln und Rechnungen \textsc{Walbecks} Abplattung von \(\frac{1}{302{,}78}\) zugrunde gelegt. Ich glaube aber, dass alle bisherigen Gradmessungen, wenn man ihre Daten \textls[120]{vollständig} berücksichtigte, zeigen würden, dass \textsc{Sabine}s Abplattung von \(\scriptstyle\frac{1}{2\mkern5mu 8\mkern5mu 9}\) fast ebenso gut damit vereinbar wäre, und mir scheint, dass alle bisher vorliegenden Gradmessungen noch viel zu wenig ausgedehnt sind, um die Abplattung zwischen engeren Grenzen einzuschließen.
Gewiss ist, dass die Erde ein unregelmäßiger Körper ist. Die Polhöhen der Orte (ganz abgesehen von Beobachtungsfehlern) schwanken immer mehrere Bogensekunden (vielleicht hier und da recht viele Bogensekunden) um die Werte, die man unter der Annahme irgendeines regelmäßigen Ellipsoids \textls[120]{berechnet}, und ebenso schwanken die wirklichen Pendellängen um die berechneten (die \textls[120]{mittlere} Schwankung der Pendellängen beträgt vielleicht \(\scriptstyle\frac{1}{3\mkern7mu 0}\) englische Linie).
Aber eben deshalb können Gradmessungen von geringer Ausdehnung wenig zur Kenntnis der mittleren Gestalt der Erde beitragen. Insbesondere halte ich den lappländischen
\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont \textbf{379}}\par\medskip
\noindent Bogen für viel zu klein.
Umso wichtiger scheint mir, dass nach und nach alle präzisen Triangulationen in Europa in einen einzigen Zusammenhang gebracht werden.
Ich habe jetzt die Hoffnung, dass mir die bayerischen Dreiecke mitgeteilt werden.
Wenn erst alle europäischen Sternwarten von Åbo bis Palermo und von Nicolajef bis Dublin durch Dreiecke verbunden sind, sodass ihre Lage zueinander mit aller Genauigkeit bestimmt ist, die die feinsten geodätischen Messungen ermöglichen, dann wird man, d.~i.\ dann werden unsere Nachkommen, alles mit viel größerer Sicherheit beurteilen \mbox{können.\ .\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 14.~Juni 1830.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Die Zeit, die mir in diesem Sommer für eigene Arbeit bleibt, will ich der Fortsetzung meiner Abhandlung über die biquadratischen Reste widmen, damit diese Arbeit, deren Anfänge schon auf das Jahr 1805 zurückgehen, ihrem Abschluss näher kommt.
Sie wird noch mindestens zwei umfangreiche Abhandlungen erfordern. Vorerst werde ich es aber bei einer belassen und die erste freie Zeit, die ich danach wieder habe, wieder einem anderen Gegenstand widmen, wahrscheinlich den theoretischen Methoden der höheren Geodäsie.
Es ist seit geraumer Zeit mein Schicksal, immer Arbeiten aufzunehmen, bei denen man in der Darstellung nicht \textls[120]{schnell} vorankommt.\quad\mbox{.\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 2.~September 1837.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad \textsc{Gerling}, der seine trigonometrischen Messungen in Hessen jetzt abgeschlossen hat, hat jetzt noch eine Operation angesetzt, die zur Bestimmung des Längenunterschieds zwischen Göttingen und Mannheim dienen soll.
Auf zwei Bergen, dem Meisner und dem Feldberg, werden Signale gegeben. Die vom ersten Berg sind in meiner Sternwarte sichtbar, die vom zweiten in der Mannheimer Sternwarte, beide zugleich aber auf einem dazwischenliegenden Berg bei Marburg, wo \textsc{Gerling} mit einem Chronometer von \textsc{Kessel} beobachtet.
Die Signale sind nachts Pulverzeichen und
\par\smallskip\noindent\hfill{\footnotesize 48\textsuperscript{*}}\hspace*{.12\linewidth}\par
\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont \textbf{380}}\hfill{\small\textbf{BRIEFWECHSEL MIT GERLING.}}\hfill\null\par\medskip
\noindent tagsüber heliotropische Zeichen.
Das Wetter ist nicht günstig. Hier sind bisher zwar schon recht viele Zeichen beider Arten beobachtet worden, doch \textsc{Gerling} hatte seinem letzten Brief zufolge noch fast nichts vom Feldberg her gesehen.\ \mbox{.\ .\ .\ .\ .\ .}

\begin{center}\rule{.24\linewidth}{.4pt}\end{center}

\begin{center}
[5.]
\end{center}
\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 5.~Oktober 1821.
\end{center}

\par\noindent\hspace*{\parindent}Meinen herzlichen Glückwunsch zu der Aufgabe, die Sie übernommen haben.
Es freut mich, dass sie in Ihre Hände kommt, da Sie es sich zur Pflicht machen werden, das ganze Dreiecksnetz mit aller möglichen Sorgfalt auszuführen.
Ich halte das für überaus wünschenswert und bedauere es immer, wenn man schon bei den Dreiecken erster Ordnung knauserig darauf bedacht ist, nur so viel Genauigkeit aufzuwenden, wie für den allerletzten Zweck unumgänglich nötig ist.
Die \textls[120]{genaueste} Kenntnis der relativen Lage der interessantesten Punkte eines Landes kann in vielerlei Hinsicht nützlich sein, ganz abgesehen davon, dass sich eine Detailvermessung am besten darauf stützen lässt.
Es wäre gewiss äußerst wichtig, wenn der größte Teil Europas vollständig von einem einzigen Netz überzogen wäre, und nach und nach werden wir das erreichen. Jeder Staat sollte es sich zur Ehre anrechnen, seinen Anteil daran so gut zu liefern, dass er würdig ist, neben den besten zu stehen.

\par\noindent\hspace*{\parindent}Ich glaube, Sie täten gut daran, auch den Meisner als Dreieckspunkt zu wählen. Sie werden ihn \textls[120]{unmittelbar} mit mindestens 5 meiner Dreieckspunkte verbinden können und wahrscheinlich zusätzlich mit ebenso vielen von \textsc{Müffling}.
Ich helfe Ihnen gern dabei und werde, sofern es sich irgendwie einrichten lässt, von meiner Seite aus dorthin beobachten.
Heliotrope erleichtern solche Arbeiten außerordentlich, und auf dem Meisner sind keine weiteren Vorkehrungen nötig, als dass ein steinernes Postament von etwa \(1\frac{3}{4}\) Fuß im Quadrat und 3 Fuß Höhe über dem Boden aufgestellt wird, um Heliotrop und Theodolit daraufzustellen, und dass vielleicht einige Bäume gefällt werden, falls sich sonst die
\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont \textbf{381}}\par\medskip
\noindent freie Sicht nicht vollständig erreichen lässt.\quad\mbox{.\ .\ .\ .\ .}\quad Aus Hannover ist mir keinerlei Mitteilung über Ihre Triangulation zugegangen. Ich habe daher den Köterberg ausgeschlossen, der sonst vorzüglich zum genauen Anschluss des Hercules gedient hätte.
Inzwischen habe ich die Richtung der Linie Hohehagen-Hercules zu den anderen dortigen Linien sorgfältig gemessen.\\
\mbox{.\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 21.~Februar 1822.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Wenn der Anschluss an die Göttinger Sternwarte und der an den Inselsberg nicht von einem einzigen Platz auf dem Meisner aus erfolgen können, dürfen Sie nun \textls[120]{beide} Plätze nutzen.
Der zusätzliche Aufwand ist dabei sehr gering, denn nach den Prinzipien der Wahrscheinlichkeitsrechnung brauchen Sie, sofern Sie an beiden Punkten messen, die Winkel zwischen den von beiden Punkten aus sichtbaren Objekten an jedem Punkt nur halb so oft zu wiederholen, wie Sie es bei nur einem Standpunkt getan hätten.
Die gegenseitige Lage der beiden Punkte mit größter Genauigkeit und doch ohne unnötige Mühe zu bestimmen, wird Ihnen nicht schwer \mbox{fallen.\quad.\ .\ .\ .\ .\ .}

\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 7.~November 1822.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Bei sehr flachem Einfall, bei dem sich der Strahl schließlich gar nicht mehr lenken lässt, habe ich immer mit dem \textls[120]{herrlichsten} Erfolg doppelte Reflexion einsetzen lassen, indem das Licht den Heliotropen nicht unmittelbar von der Sonne, sondern über einen an geeigneter Stelle auf dem Boden aufgestellten Handspiegel erreichte.
Ich empfehle Ihnen, diesen Kunstgriff ebenfalls anzuwenden.\quad\mbox{.\ .\ .\ .\ .\ .}

\par\noindent\hspace*{\parindent}In einem bergigen Land macht das Vermessen Freude, und zwar umso mehr, je größer die Entfernungen sind, denen beim Gebrauch der Heliotrope überhaupt keine Grenzen gesetzt sind.
Mein \textls[120]{großer} Spiegel, 1 Quadratfuß, war sogar durch den dichten Rauch des Moorbrands, der mehrere Quadratmeilen bedeckte, von Lichtenberg nach Falkenberg, fast 12 Meilen, durchgedrungen. Für die winzigen Heliotropenspiegel war dieser Rauch freilich zu dicht gewesen.\quad\mbox{.\ .\ .\ .\ .\ .}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont \textbf{382}}\hfill{\small\textbf{BRIEFWECHSEL MIT GERLING.}}\hfill\null\par\medskip
\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 27.~Juli 1823.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Ich habe mir von \textsc{Repsold} noch ein neues Okular für meinen Theodoliten anfertigen lassen, mit Spinnenfäden von fast unglaublicher Feinheit, die \(29^{\prime\prime}\) voneinander entfernt sind.
(Die Fäden im Okular von \textsc{Ertel}, die auch schon recht fein, aber viel dicker als jene sind, sind \(36^{\prime\prime}\) voneinander entfernt.)
Bei der Beobachtung entfernter \textls[120]{blasser} irdischer Gegenstände ist diese Einrichtung äußerst vorteilhaft. Leider bekam ich sie erst post festum.
Der Hamburger Turm, der wegen der vom Höhenrauch getrübten Luft von Nindorf, Timpenberg und Lüneburg aus fast immer sehr blass aussah, hat mir sehr zu schaffen gemacht, ebenso der Lüneburger Turm von Hamburg aus. Im Allgemeinen sind die Messungen in diesen Gegenden nicht ganz so präzise wie die früheren, wozu übrigens auch das ständige Schwanken der Türme beigetragen hat.
Der Michaelis-Thurm in Hamburg war, solange ich dort war, nie ruhig. Seine horizontalen, pendelartigen Schwankungen gehen oft über \(\frac{1}{2}\) Bogenminute hinaus.
Dieser Turm war von allen meinen Dreieckspunkten als Standpunkt und (vom Brocken abgesehen) auch als Zielpunkt mit Abstand der schlechteste.
\textsc{Repsold} fertigt auch neue Libellen von außerordentlicher Vollkommenheit an, die er statt mit Weingeist mit Naphtha füllt.
Sie kommen sehr viel schneller zur Ruhe als die anderen.

\begingroup
\GaussNewcommand{\GerlingSeconds}[2]{#1\makebox[.42em][c]{,\makebox[0pt][r]{\textsuperscript{s}}}#2}
\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 11.~August 1823.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .\quad Ihre} Formulierung, \textls[120]{wenn} ich vom Brocken aus das Heliotroplicht anvisieren wolle und nicht das Häuschen vorzöge usw., scheint auf ein gewisses Missverständnis der Gründe hinzudeuten, aus denen ich ein zweites Mal auf den Brocken gehen könnte.
Die genaue Bestimmung der Richtung zum Inselsberg ist in der Tat ein Hauptzweck, und davon, das Haus anzuvisieren, kann bei dieser Entfernung und seiner geringen Höhe und unregelmäßigen Gestalt gar keine Rede sein.
Heliotroplicht vom Inselsberg zum Brocken ist also natürlich die Conditio sine qua non dafür, dass ich hingehe.
\par\noindent\hspace*{\parindent}Dieser eine Grund allein würde einen erneuten Besuch jedoch noch nicht rechtfertigen.
Meine Winkelmessungen von 1821 zu meinen
\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 383}\par\medskip
\noindent eigenen Hauptpunkten waren mit dem wandernden Heliotrop und bei ungünstigem Wetter zu dürftig und des ganzen Unternehmens nicht recht würdig ausgefallen. Daher wollte ich sie wiederholen, indem ich die Punkte gleichzeitig mit Heliotropen besetze, und später auch noch einmal zum Hohehagen und zum Hils zurückkehren.
\par\noindent\hspace*{\parindent}So gern ich Ihnen nun vom Brocken und vom Hohehagen zum Inselsberg Licht für Licht schicken will, kann ich Ihnen dafür doch keinen meiner Heliotrope überlassen. Denn wenn ich den Hohehagen, den Hils und vielleicht Lichtenberg mit einem einzigen wandernden Heliotrop besetzen müsste, käme ich nicht weiter als 1821.
\par\noindent\hspace*{\parindent}Mir scheinen mehrere Wege denkbar, um hier weiterzukommen:
\par\noindent\hspace*{\parindent}1) Wenn Sie und ich gleichzeitig zum Inselsberg bzw. zum Brocken kommen und uns gegenseitig Licht schicken und mein Gehilfe die Anweisung erhält, Ihnen von Zeit zu Zeit Licht vom Hohehagen zu schicken, und der Ihre mir vom Meisner, dann kann ich bei günstigem Wetter, wie es Anfang September häufig ist, in wenigen Tagen, vielleicht in dreien, auf dem Brocken fertig werden. Ich kann den Gehilfen mit dem Heliotrop dort lassen (er schickt Ihnen fortwährend Licht zum Inselsberg, ebenso wie der Gehilfe auf dem Hohehagen), zum Hohehagen eilen, Ihnen meine Ankunft signalisieren und dort in ein paar weiteren Tagen (bei günstigem Wetter) die Arbeiten abschließen, die den Inselsberg betreffen. Dann können Sie über Ihren Inselsberg-Heliotrop nach Belieben verfügen.
Vom Hohehagen erhalten Sie dann \textls[120]{ständig} Licht, solange ich dort bin, und wenn Sie es noch brauchen, hin und wieder, sobald ich auf dem Hils bin.
\par\noindent\hspace*{\parindent}Bei diesem Plan kommt es also ganz darauf an, ob Sie die Verbindung mit dem Brocken und den hannoverschen Dreiecken für wichtig genug halten, um die Besetzung des Knills und der Milseburg mit Heliotropen aufzuschieben, bis er ausgeführt ist.
\par\noindent\hspace*{\parindent}2) Obwohl mir der oben genannte Weg am liebsten wäre, weil so die Messungen am vollständigsten miteinander verbunden werden, könnten Sie den Inselsberg-Heliotrop \textls[120]{notfalls} schon früher abgeben, nämlich sobald ich den Brocken verlasse. Das lässt sich durch Signale mitteilen.
Für die Richtung Hohehagen–Inselsberg müsste ich mich dann mit dem begnügen, was ich 1821 mit \textsc{Enckes} Helio-
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 384}\hfill{\small\textbf{BRIEFWECHSEL MIT GERLING.}}\hfill\null\par\medskip
\noindent trop erhalten habe.
Es versteht sich, dass Sie die Lage des neuen Steins und des Heliotropstandorts gegenüber dem \textls[120]{Haus} so genau wie möglich bestimmen müssten.
Ich wiederhole jedoch, dass es besser wäre, wenn ich auf dem Hohehagen den Winkel vom Inselsberg zum Brocken unmittelbar bestimmen könnte.
\par\noindent\hspace*{\parindent}3) Am besten wäre es wohl, wenn Sie sich gleich noch einen dritten Heliotrop anschafften.
Der Gewinn an Genauigkeit und Zeit, den Sie künftig dadurch hätten, würde den geringen Aufwand gewiss mehr als aufwiegen.
Das wäre jetzt umso leichter, als \textsc{Rumpf} gerade einen neuen Heliotrop fertig dastehen hat.
Er hat nämlich einen für \textsc{Schumacher} angefertigt (und bereits abgeschickt) und bei dieser Gelegenheit gleich zwei auf einmal hergestellt, weil es sich, wie er sagt, so leichter arbeiten lässt.
Der zweite ist also im Augenblick noch verfügbar, obwohl er gewiss auch sonst leicht Gelegenheit finden wird, ihn zu verkaufen.
(Bei mir sind bereits mehrere Anfragen aus dem Ausland eingegangen.)
Ich habe Herrn \textsc{Rumpf} gebeten, diesen Heliotrop ganz versandfertig zu machen und ihn niemand anderem zu geben, bevor Sie sich dazu erklärt haben.
Wenn Sie daran interessiert sind, ist es vielleicht am sichersten und schnellsten, ihn zum Meisner schicken oder ihn abholen zu lassen.
\par\noindent\hspace*{\parindent}4) Ich könnte auch etwas früher zum Brocken aufbrechen als Sie zum Inselsberg. Sie müssten dann versuchen, auf der Milseburg die Richtung zum Inselsberg vor allen anderen zu bestimmen, damit Ihr Gehilfe mir vom Inselsberg aus fortwährend Licht zum Brocken schickt, und zwar von dem noch zu vereinbarenden Tag an, an dem ich dort eintreffe.
So müssten Sie Ihren Heliotrop nach Ihrer eigenen Ankunft nur noch kürzere Zeit auf dem Inselsberg behalten.
\par\noindent\hspace*{\parindent}Sollte all dies aber mit Ihren Plänen unvereinbar sein, müsste ich auf die ganze Expedition verzichten, wenigstens für dieses Jahr (in diesem Fall bitte ich jedoch um möglichst baldige Nachricht, damit meine Gehilfen und ich uns danach richten können). Ich weiß auch nicht, ob ich mich im kommenden Jahr in demselben Maße danach richten könnte wie diesmal.
Diesmal biete ich nämlich an, Ihnen den Zeitpunkt des Beginns ganz zu überlassen.
Nennen Sie mir nur genau den \textls[120]{Tag}, von dem an Sie mir zuverlässig Licht vom Inselsberg zum Brocken schicken werden.
An diesem Tag bin ich bestimmt da, und in den Fällen 1,
\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 385}\par\medskip
\noindent 2, 3 schicke ich Ihnen auch sofort Heliotroplicht. Im Fall 4 tue ich das, sobald Ihr Licht das einfache Aufmerksamkeitszeichen nach den gewöhnlichen Uhrschlägen von \GerlingSeconds{0}{4} gibt, nämlich so:
\par\smallskip
{\centering
\begin{tikzpicture}[x=.0074cm,y=.0074cm,inner sep=0pt,outer sep=0pt,line width=.65pt]
\node[font=\small,anchor=base] at (0,60) {0};
\node[font=\small,anchor=base] at (210,60) {\GerlingSeconds{0}{4}};
\node[font=\small,anchor=base] at (440,60) {\GerlingSeconds{0}{8}};
\node[font=\small,anchor=base] at (650,60) {\GerlingSeconds{1}{2}};
\node[font=\small,anchor=base] at (880,60) {\GerlingSeconds{1}{6}};
\node[font=\small,anchor=base] at (1090,60) {\GerlingSeconds{2}{0}};
\draw (0,0)--(210,0) (0,-15)--(0,15) (210,-15)--(210,15);
\draw (440,0)--(650,0) (440,-15)--(440,15) (650,-15)--(650,15);
\draw (880,0)--(1090,0) (880,-15)--(880,15) (1090,-15)--(1090,15);
\node[anchor=base west] at (1130,-15) {etc.};
\end{tikzpicture}\par}
\par\noindent\hspace*{\parindent}Dabei merke ich jedoch an, dass der Spiegel stets ganz abgedeckt sein muss und dass die Abdeckungen eher etwas länger dauern müssen als die Öffnungen. Ich meine es so:
\par\smallskip
{\centering
\begin{tikzpicture}[x=.0074cm,y=.0074cm,inner sep=0pt,outer sep=0pt,line width=.65pt]
\node[font=\small,anchor=base] at (0,70) {0};
\node[font=\small,anchor=base] at (210,70) {\GerlingSeconds{0}{4}};
\node[font=\small,anchor=base] at (440,70) {\GerlingSeconds{0}{8}};
\node[font=\small,anchor=base] at (650,70) {\GerlingSeconds{1}{2}};
\node[font=\small,anchor=base] at (880,70) {\GerlingSeconds{1}{6}};
\node[font=\small,anchor=base] at (1090,70) {\GerlingSeconds{2}{0}};
\draw (0,0)--(245,0) (0,-15)--(0,15) (245,-15)--(245,15);
\draw (440,0)--(685,0) (440,-15)--(440,15) (685,-15)--(685,15);
\draw (880,0)--(1125,0) (880,-15)--(880,15) (1125,-15)--(1125,15);
\draw (0,15)--(0,52) (210,20)--(210,52) (440,15)--(440,52) (650,20)--(650,52) (880,15)--(880,52) (1090,20)--(1090,52);
\node[anchor=base west] at (1160,-1) {etc.};
\end{tikzpicture}\par}
\par\noindent\hspace*{\parindent}Andere Zeichen gebe ich mit Zahlen, zum Beispiel die Zahl 3, nach folgendem Schema:
\par\noindent\hspace*{\parindent}\textls[120]{Ich} gebe eine unbestimmte Zahl von Aufmerksamkeitszeichen, bis\\
\hspace*{\parindent}\textls[120]{Sie} dieselben Zeichen erwidern, und zwar so lange, bis\\
\hspace*{\parindent}\textls[120]{ich} aufhöre, woraufhin Sie auch aufhören und \textls[120]{Acht} geben.
Inzwischen kann man etwa \(\frac{1}{4}\) Minute warten.
Dann gebe ich das Zeichen selbst, und zwar so:
\par\smallskip
{\centering
\begin{tikzpicture}[x=.0074cm,y=.0074cm,inner sep=0pt,outer sep=0pt,line width=.65pt]
\node[font=\small,anchor=base] at (360,60) {0};
\node[font=\small,anchor=base] at (575,60) {\GerlingSeconds{1}{6}};
\node[font=\small,anchor=base] at (730,60) {\GerlingSeconds{2}{0}};
\node[font=\small,anchor=base] at (953,60) {\GerlingSeconds{3}{6}};
\node[font=\small,anchor=base] at (1105,60) {\GerlingSeconds{4}{0}};
\node[font=\small,anchor=base] at (1327,60) {\GerlingSeconds{5}{6}};
\node[font=\small,anchor=base] at (1482,60) {\GerlingSeconds{6}{0}};
\node[font=\small,anchor=base] at (1704,60) {\GerlingSeconds{7}{6}};
\draw (365,0)--(575,0) (365,-15)--(365,15) (575,-15)--(575,15);
\draw (735,0)--(953,0) (735,-15)--(735,15) (953,-15)--(953,15);
\draw (1110,0)--(1322,0) (1110,-15)--(1110,15) (1322,-15)--(1322,15);
\draw (1482,0)--(1690,0) (1482,-15)--(1482,15) (1690,-15)--(1690,15);
\node[anchor=base west] at (55,-78) {\mbox{.\ .\ .\ .}};
\node[anchor=base] at (255,-78) {offen};
\node[anchor=base] at (465,-78) {bedeckt};
\node[anchor=base] at (670,-78) {offen};
\node[anchor=base] at (1025,-78) {offen};
\node[anchor=base] at (1400,-78) {offen};
\node[anchor=base] at (1790,-78) {offen};
\node[anchor=base west] at (1880,-78) {\mbox{.\ .\ .\ .}};
\node[anchor=base] at (670,-160) {Nr.~1};
\node[anchor=base] at (1025,-160) {Nr.~2};
\node[anchor=base] at (1400,-160) {Nr.~3};
\end{tikzpicture}\par}
\par\noindent\hspace*{\parindent}Setzt man die Zahl also \(=n\), so wechseln sich ab:
\par\smallskip
{\centering
\begin{tabular}{@{}r@{\quad}c@{\quad}l@{}}
 & \(n+1\) & Mal bedeckt, 4 Schläge lang,\\
mit & \(n\) & Mal offen, 1 Schlag lang (gleichsam \(n\) Blitze);
\end{tabular}\par}
\smallskip\noindent vorher und nachher, wie festgelegt, gewissermaßen unbegrenzt offen.
\par\noindent\hspace*{\parindent}Danach wiederholen Sie dasselbe Manöver in umgekehrter Richtung. Sofern jedoch keine \textls[120]{lange} Unterbrechung stattgefunden hat, warten Sie nicht auf meine Erwiderung Ihres Aufmerksamkeitszeichens. Nachdem Sie es etwa 10 bis 20-mal gegeben haben, machen Sie (offen) \(\frac{1}{4}\) Minute Pause und geben das Zeichen.
\par\noindent\hspace*{\parindent}Doppelte Zeichen, z.~B. \(3\,.\,3\), werden durch ein doppeltes Aufmerksamkeitszeichen angekündigt (\GerlingSeconds{0}{8} offen und \GerlingSeconds{0}{8} geschlossen). Nachdem die erste Zahl gegeben worden ist, bleibt der Spiegel etwa 5 bis \(10^{\mathrm{s}}\) lang offen, und dann wird die zweite Zahl gegeben, also so:
\par\smallskip\noindent\hspace*{.035\linewidth}{\scriptsize IX.}\hfill{\normalsize49}\hspace*{.14\linewidth}\par
\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 386}\hfill{\small\textbf{BRIEFWECHSEL MIT GERLING.}}\hfill\null\par\medskip
{\centering
\begin{tikzpicture}[x=.0074cm,y=.0074cm,inner sep=0pt,outer sep=0pt,line width=.65pt]
\node[font=\small,anchor=base] at (540,60) {\GerlingSeconds{6}{0}};
\node[font=\small,anchor=base] at (697,60) {\GerlingSeconds{7}{6}};
\node[font=\small,anchor=base] at (922,60) {\GerlingSeconds{12}{0}};
\node[font=\small,anchor=base] at (1078,60) {\GerlingSeconds{13}{6}};
\node[font=\small,anchor=base] at (1248,60) {\GerlingSeconds{14}{0}};
\node[font=\small,anchor=base] at (1405,60) {\GerlingSeconds{15}{6}};
\node[font=\small,anchor=base] at (1580,60) {\GerlingSeconds{16}{0}};
\node[font=\small,anchor=base] at (1736,60) {\GerlingSeconds{17}{6}};
\node[font=\small,anchor=base] at (1886,60) {\GerlingSeconds{18}{0}};
\node[font=\small,anchor=base] at (2041,60) {\GerlingSeconds{19}{6}};
\draw (516,0)--(728,0) (516,-15)--(516,15) (728,-15)--(728,15);
\draw (904,0)--(1115,0) (904,-15)--(904,15) (1115,-15)--(1115,15);
\draw (1221,0)--(1435,0) (1221,-15)--(1221,15) (1435,-15)--(1435,15);
\draw (1544,0)--(1756,0) (1544,-15)--(1544,15) (1756,-15)--(1756,15);
\draw (1846,0)--(2058,0) (1846,-15)--(1846,15) (2058,-15)--(2058,15);
\node[anchor=base west] at (20,-8) {\mbox{.\ .\ .\ .\ .\ .\ .\ .}};
\draw[line width=.45pt] (20,-35) .. controls (60,-52) and (90,-40) .. (125,-40) .. controls (139,-40) and (144,-47) .. (147,-49) .. controls (152,-43) and (165,-39) .. (178,-39) .. controls (210,-40) and (230,-48) .. (263,-36);
\node[anchor=base west] at (20,-100) {wie vorher};
\node[anchor=base west] at (340,-100) {Nr.~3};
\node[anchor=base] at (1167,-100) {1\textsuperscript{*}};
\node[anchor=base] at (1486,-100) {2\textsuperscript{*}};
\node[anchor=base] at (1800,-100) {3\textsuperscript{*}};
\node[anchor=base west] at (2110,-8) {\mbox{.\ .\ .\ .\ .\ .}};
\node[anchor=base] at (2195,-100) {offen};
\end{tikzpicture}\par}
\par\noindent\hspace*{\parindent}Den Tag des Beginns überlasse ich, wie schon gesagt, Ihnen.
Ich muss nur so früh davon erfahren, dass ich nach Erhalt Ihres Briefes noch mindestens 4 bis 5 Tage Zeit habe, meinen Gehilfen in Hannover Anweisungen zu geben (denn jetzt ruhen die Arbeiten ganz), damit auch sie zur rechten Zeit vor Ort sind.
\par\noindent\hspace*{\parindent}Einen weiteren Umstand muss ich erwähnen.
Die Gehilfen auf dem Hohehagen und dem Meisner und gegebenenfalls, sobald ich auf dem Hohehagen bin, auch der Gehilfe auf dem Brocken müssen in 2 Richtungen Licht schicken, also abwechselnd.
\par\noindent\hspace*{\parindent}Sie werden die Zeit nun gleichmäßig aufteilen, einmal 1 Stunde oder 2 für den einen, dann für den anderen.
Es ist jedoch gut, wenn die Gehilfen jedes Mal, wenn sie wechseln wollen, dies etwa 5 Minuten vorher durch ein \(\frac{1}{2}\) Minute dauerndes Aufmerksamkeitszeichen ankündigen, damit [d]er [Beobachter] nicht Gefahr läuft, durch den plötzlichen Abbruch mitten in einer Beobachtungsreihe im Stich gelassen zu werden, sondern sie erst ordentlich abschließen kann.
Während ich auf dem Hohehagen bin, könnte Ihr Gehilfe mir wohl auch gelegentlich vom Meisner aus Licht schicken.
Inzwischen werde ich vermutlich auch den Stein selbst anvisieren können, sobald ich weiß, wo er steht, \textls[120]{wenn} er, worum ich bitte, \textls[120]{schwarz} gefärbt ist (mit Teer).
Doch darf der Gehilfe dann nicht unmittelbar am Stein stehen.
Weisen Sie ihn also an, sich ein Dutzend Schritte seitlich von der Richtung zum Hohehagen zu halten, und zwar vor allem \textls[120]{immer}, wenn die Sonne nicht scheint, und, wenn sie scheint, jedes Mal, sobald der Heliotrop eingestellt ist.
Vielleicht weisen Sie ihn auch an, schon vorher einmal Licht nach Göttingen zu schicken.
Vom 18.~dieses Monats an soll täglich zwischen 2 und \(2\frac{1}{2}\) Uhr Ausschau gehalten und der Empfang des Lichts durch eine Erwiderung angezeigt werden.
Ich fürchte aber, dass Ihr Gehilfe Mühe haben wird, die Richtung herauszufinden.
Wenn ich die Stelle wüsste, würde ich das Licht mit meinem eigenen herbeilocken.
Bis jetzt kann ich aber auf dem Gipfel mit dem Teleskop nichts sehen, was wie ein Stein aussieht.
Die höchste Stelle des Meisner ist von hier aus als ein (in senkrechter Richtung) schmaler Saum und als kahle Stelle oberhalb der Bäume sichtbar.
\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 387}\par\medskip
\par\noindent\hspace*{\parindent}Im Fall Nr.~4 würden Sie Ihre Ankunft auf dem Inselsberg dem Gehilfen auf dem Hohehagen dadurch mitteilen, dass Sie einmal Licht schicken.
Er liegt \(98^{0}\,28^{\prime}\) links von der Seeberger Sternwarte.
\par\noindent\hspace*{\parindent}Ich überlasse es Ihnen, ob Sie mir auch, wenn ich auf dem Hils bin, noch einmal Licht vom Meisner dorthin schicken lassen wollen.
Es würde jedenfalls zur vollständigen Verbindung beitragen.
Ich wollte das Licht schon selbst anfordern, da ich bis dahin den Standort genau genug kennen werde.
\par\noindent\hspace*{\parindent}Wenn es möglich ist, soll das Heliotroplicht von der Stelle aus, an der ich gerade selbst messe, genau in einer Linie mit dem Dreieckspunkt liegen. Geht das z.~B. auf dem Brocken nicht, wird die Abweichung natürlich genau gemessen.
\par\noindent\hspace*{\parindent}Am Hercules habe ich vom Hohehagen aus den Kopf anvisiert. Vom Brocken aus wurde der Hercules nur 4-mal mit dem Fadenkreuz eingestellt und dabei die ganze Station oder, genauer, die ganze pyramidenförmige Spitze des Oktogons anvisiert. --- Vom Hohehagen aus ist der Knill zwar unsichtbar. Ich vermute aber, dass Amöneburg sichtbar ist, vielleicht auch \mbox{Hohelohr.\quad.\ .\ .\ .\ .\ .}
\par
\endgroup

\begingroup
\GaussNewcommand{\GerlingSeptSeconds}[2]{#1\makebox[.42em][c]{,\makebox[0pt][r]{\textsuperscript{s}}}#2}
\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 1.~September 1823.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .\quad Ich} habe Ihnen nur mein Verfahren beim Telegrafieren beschrieben. Die Zahlenzeichen haben ebenso wenig bestimmte, feste Werte wie \(a\) und \(x,y,z\) in der Algebra. Ihre Bedeutungen werden immer für die Umstände, die sich im Voraus erwarten lassen, vorab vereinbart.
Ich befürchte allerdings, dass das Telegrafieren zumindest mit dem Meisner-Heliotrop sehr unzuverlässig wäre, denn er scheint mir sehr schlecht justiert zu sein.
Besonders in der Stunde von 2---3\textsuperscript{h} (in der die anderen Gegenstände gewöhnlich zu stark flimmern, um etwas Brauchbares messen zu können)\textsuperscript{*}) habe ich stets festgestellt, dass das Licht plötzlich abbricht, wenn es am hellsten leuchtet, dann eine Zeit lang ganz unsichtbar bleibt, darauf nach und nach als winziger Lichtpunkt wieder erscheint und erst zuletzt seine volle Helligkeit erreicht, sie aber leider nur kurze Zeit \textls[120]{behält} (manchmal nur \(\frac{1}{4}\) Minute). Unter solchen Umständen ist an zuverlässiges Telegrafieren nicht zu denken.
\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\nobreak
{\footnotesize\noindent\hspace*{\parindent}\textsuperscript{*}) Zwischen 6 und 7\textsuperscript{h} habe ich das Licht nämlich seltener beobachtet, weil ich keine Zeit zum Messen verlieren wollte.\par}
\smallskip\noindent\hfill{\small49\textsuperscript{*}}\hspace*{.123\linewidth}\par
\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 388}\hfill{\small\textbf{BRIEFWECHSEL MIT GERLING.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}Ich hatte 1822 einen ähnlichen Fall mit dem ältesten Heliotrop, der sich damals auf dem Deister befand und dessen Justierung vermutlich durch unsanften Transport gelitten hatte.
Ich half mir damals mit einer Behelfslösung.
Wir stellten nämlich wiederholt Versuche an, indem ich zuerst dem Leutnant \textsc{Hartmann} durch ein bestimmtes Zeichen zu verstehen gab, \textls[120]{dass} die Versuche gemacht werden sollten.
Dann ließ er das Sonnenbild wiederholt in verschiedenen Höhen durch das Fadenkreuz gehen,
\par\vspace{.7cm}
{\centering
\begin{tikzpicture}[x=.0074cm,y=-.0074cm,line width=.8pt,line cap=round,line join=round]
\draw (103,151) .. controls (103,118) and (130,91) .. (164,92) .. controls (197,92) and (224,119) .. (225,151) .. controls (225,184) and (196,211) .. (162,211) .. controls (129,209) and (103,184) .. (103,151) -- cycle;
\draw (50,151)--(163,152)--(269,152);
\draw (164,39)--(163,151)--(161,259);
\draw (515,181) .. controls (515,146) and (540,119) .. (576,120) .. controls (610,120) and (637,146) .. (637,180) .. controls (638,213) and (609,240) .. (574,241) .. controls (540,240) and (515,214) .. (515,181) -- cycle;
\draw (468,154)--(575,154)--(678,154);
\draw (576,45)--(575,154)--(574,262);
\draw (922,123) .. controls (921,89) and (949,62) .. (983,63) .. controls (1017,62) and (1043,90) .. (1043,123) .. controls (1044,157) and (1016,183) .. (983,183) .. controls (949,184) and (922,157) .. (922,123) -- cycle;
\draw (874,153)--(983,153)--(1091,153);
\draw (983,48)--(983,153)--(982,260);
\end{tikzpicture}\par}
\vspace{.7cm}\noindent und ich zeigte ihm den Augenblick, in dem ich sein Licht zum ersten Mal in voller Helligkeit sah, durch Öffnen meines Heliotrops an und das Ende der vollen Helligkeit durch Abdecken.
Es versteht sich, dass die Sonne dabei immer fast genau in der Mitte des Fadenkreuzes meines Heliotrops stand, damit ich ganz sicher sein konnte, dass mein Licht dort in voller Stärke ankam.
Auf meiner Seite waren also 3 Personen nötig: eine, die den Heliotrop immer fast genau zentriert hielt, eine zweite, die mit dem Fernrohr (die Entfernung betrug \(8\frac{1}{2}\) Meilen) den Heliotrop auf der anderen Seite beobachtete, und eine dritte, die auf den Zuruf der zweiten den Spiegel des Heliotrops freigab oder abdeckte (einfach indem sie vor ihn trat).
Das würde ich auch mit Ihnen sehr gern tun.
Das 3-fache Aufmerksamkeitszeichen (\GerlingSeptSeconds{1}{2} geschlossen, \GerlingSeptSeconds{1}{2} offen, \GerlingSeptSeconds{1}{2} geschlossen usw.\ usw.) könnte anzeigen, dass man den Versuch vorhat (den man nur macht, wenn kaum eine Abdeckung durch Wolken zu befürchten ist). Dabei gibt derjenige das Zeichen zuerst, der den Heliotrop des anderen prüfen will.
Da sich Gelehrten leicht predigen lässt, brauche ich wohl nichts darüber hinzuzufügen, wie man die Versuche nutzt.
Bei ähnlicher Winkelstellung ist dieses Mittel fast so gut wie eine wirkliche Justierung, da derjenige, der den geprüften Heliotrop hat, weiß, wie er das Sonnenbild durchlaufen lassen muss und ob er das Instrument umstellen muss, \textls[120]{bevor} die Sonne ausgetreten ist oder nachdem sie schon ein Stück weit ausgetreten ist usw.
Beim \textls[120]{neuen} Heliotrop ist die Justierung hoffentlich gut.
\par\noindent\hspace*{\parindent}Was Sie mir über den \textls[120]{Unterschied} zwischen Ihrer und meiner Art der Zeichengebung schreiben, ist mir nicht ganz klar.
Ganz wesentlich
\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 389}\par\medskip
\noindent scheint mir zu sein, dass das Aufmerksamkeitszeichen erst \textls[120]{erwidert} werden muss, bevor man das eigentliche Zeichen gibt. Ob man aber jenes und dieses Zeichen mit einem eigenen Fernrohr oder in Ermangelung eines solchen mit dem Heliotropfernrohr beobachtet, macht wohl keinen Unterschied.
\par\noindent\hspace*{\parindent}Ich habe mein Zeichenverfahren öfter geändert. Dasjenige, das ich Ihnen beschrieben habe, scheint mir am zweckmäßigsten.
Leider habe ich versäumt, mir eine Abschrift zu machen, und kann mich schon jetzt aus dem Gedächtnis allein nicht mehr ganz genau daran erinnern.
Lassen Sie mir also bitte diese Stelle meines Briefes \mbox{abschreiben.\quad.\ .\ .\ .\ .\ .}
\par
\endgroup

\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 5.~September 1823.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Ich wünsche unbedingt, dass Sie den Heliotrop [auf dem
Inselsberg] genau in einer Linie mit dem Standort des Theodoliten aufstellen und das Zelt
so symmetrisch wie möglich aufschlagen. Wenn Sie der dem Brocken
zugewandten Seite eine dunkle Farbe geben könnten, wäre es umso besser. Ich
\textls[120]{hoffe}, dass der Heliotrop dort das Zelt bei Weitem überstrahlen wird. Ich
habe aber 1822 den Fall erlebt, dass das \textls[120]{weiße} Zelt in Scharnhorst meine
Beobachtungen in Garssen einen ganzen Tag lang unbrauchbar machte. Dabei
ist allerdings zu beachten, dass das Zelt mir erstens seine von der Sonne
beleuchtete Südseite zuwandte und zweitens das Heliotroplicht sehr schwach war.
Beides entfällt hier. Vorsichtshalber möchte ich den Heliotrop dennoch
\textls[120]{nicht außermittig} aufgestellt wissen, da das Zelt sonst ein wenig dazu
beitragen könnte, den Winkel zu verfälschen. Ich vermute, dass, wenn z.~B.\ das
Zelt \(\frac{1}{40}\) so hell ist wie der Heliotrop und dieser so weit entfernt steht, dass
der Abstand \(4^{\prime\prime}\) beträgt, der Winkel um \(0\mathord{\ooalign{\hfil\(\vphantom{0}^{\prime\prime}\)\hfil\cr\hfil\({,}\)\hfil\cr}}1\) verfälscht wird.\\*
\mbox{.\ .\ .\ .\ .\ .}\par

\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 3.~Oktober 1823.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Erlauben Sie mir noch einige \mbox{Bemerkungen.\quad\mbox{.\ .\ .\ .\ .\ .}}
\par\noindent\hspace*{\parindent}1) Beim Vergleich zweier Punkte beginne ich jedes Mal mit demjenigen,
bei dem ich am meisten befürchte, dass er ausfallen könnte.
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 390}\hfill{\small\textbf{BRIEFWECHSEL MIT GERLING.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}2) Ist der zweite Punkt ein Heliotroplicht und besteht keine sehr große Zuversicht,
dass es sichtbar bleibt, lese ich öfter ab als gewöhnlich. Wo die Gefahr
nur äußerst gering war, habe ich bisweilen mehr als 10, d.~h.\ 15,
ja sogar 20 Messungen gemacht, bevor ich wieder ablas. Dabei setzt man
allerdings stets viel aufs Spiel. Wenn sehr zu befürchten ist, dass der zweite
Punkt ausfällt, lese ich schon nach der dritten, ja nach der zweiten oder sogar bei
jeder Beobachtung ab. Dasselbe gilt, wenn der erste Punkt etwas lange
ausbleibt.
\par\noindent\hspace*{\parindent}3) Bin ich mitten in einer Beobachtungsreihe, bei der der erste Punkt
schon mit dem Fadenkreuz eingestellt ist, lasse ich gern, bevor ich die Alhidade löse, mit einem
Handfernrohr nachsehen, ob der zweite Punkt sichtbar ist. Fällt er aber aus,
nachdem die Alhidade schon gelöst ist, und erscheint nicht wieder, ist die
Messung deswegen noch nicht verloren. Ich stelle dann nötigenfalls einen dritten Punkt mit dem Fadenkreuz ein
und bekomme so gemischte Winkel. Bei meinem diesmaligen Besuch auf dem Brocken
ist dieser Fall jedoch nur einmal eingetreten, als ich 2-mal
(Ilefeld-Hohehagen) \(+\) 2-mal (Ilefeld-Hils) nahm. Solche gemischten Winkel werden im
System ebenso gut und genau ihrem Anteil entsprechend verwendet wie reine Winkel. Im Jahr 1821 hatte
ich viele gemischte Winkel, später seltener. Deshalb habe ich an den
meisten Stationen neben den Hauptrichtungen auch Hilfsrichtungen, besonders im
Jahr 1821, als ich nur einen Heliotrop hatte. Für Hilfsrichtungen wähle ich
gern spitze Türme, die nicht allzu weit entfernt sind und möglichst nicht allzu stark
von der Horizontalebene abweichen. Diese letzte Bedingung ließ sich auf dem Brocken freilich
nicht erfüllen. Huyseburg liegt \(1^{0}\,37^{\prime}\), Hüttenrode \(1^{0}\,54^{\prime}\) und eine Stange
auf dem Wurmberg, die ich 1821 aufstellen und 1823 erneuern ließ
(wenn auch an einer etwas anderen Stelle), \(2^{0}\,13^{\prime}\) unter dem Horizont.
\par

\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 19.~Juli 1827.
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Obwohl das Wetter meine astronomischen Arbeiten nicht in
dem Maße begünstigt hat, wie ich es mir gewünscht hatte, glaube ich
doch, die Amplitude des Bogens zwischen den Sternwarten in Göttingen
und Altona bis auf einen sehr kleinen Bruchteil einer Bogensekunde bestimmt zu
haben. Ich habe sehr viele Sterne herangezogen und
insgesamt gegen 900 Beobachtungen gemacht. Es bleibt der Unterschied von
\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 391}\par\medskip
\noindent \(5^{\prime\prime}\) gegenüber der Berechnung aus den Dreiecken mit \textsc{Walbecks} Erddimensionen,
und es wäre daher sehr interessant gewesen, noch einen Zwischenpunkt zu
haben. Mit dem Sektor war das unter den gegebenen Umständen unmöglich.
Vielleicht beobachten wir aber künftig noch gemeinsam in Celle mit einem im ersten Vertikal
aufzustellenden Passageninstrument, ebenso wie \textsc{Schumacher}
vorher in Altona und ich nachher in \mbox{Göttingen.\quad\mbox{.\ .\ .\ .\ .\ .}}\quad Noch vor meiner
Reise habe ich auch sämtliche bayerischen Dreiecke mitgeteilt
bekommen, die durch Ihre mit meinen verknüpft \mbox{sind.\quad\mbox{.\ .\ .\ .\ .\ .}}
\par

\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 12.~September 1838.
\end{center}
\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Was den Längenunterschied zu Paris betrifft, so habe ich selbst die Ergebnisse aus Sternbedeckungen usw., die \textsc{Triesnecker}, \textsc{Wurm} u.~a. gewonnen haben, nie zusammengestellt. Sie selbst sind also ebenso gut wie ich selbst imstande, \textls[120]{dieses} Ergebnis zu ermitteln. Dagegen habe ich aus den Längenunterschieden zwischen Jever und Göttingen und ebenso zwischen Bentheim und Göttingen, wie sie sich einerseits aus meinen trigonometrischen Messungen bzw. denen meines Sohnes ergaben, und aus den Längenunterschieden von Jever und Bentheim gegenüber Paris, wie sie andererseits \textsc{Krayenhoff} angibt, den Längenunterschied zwischen Göttingen und Paris abgeleitet, den Sie in \textsc{Hardings} Ephemeriden angegeben finden. Eine neue Rechnung habe ich deshalb nicht angestellt. Bei einer vollständigen Ausgleichung aller Dreiecke, die das Oldenburgische wie ein Kranz umgeben, ergibt sich für Jever eine, allerdings nur sehr geringe, Änderung. Man könnte Jever auch ganz weglassen und stattdessen Emden und Onstwedde verwenden, bis wohin sich \textsc{Hartmanns} Messungen erstreckt haben. Die Änderung des Endergebnisses wäre jedenfalls ganz unbedeutend, und ich habe es bisher umso weniger der Mühe wert gefunden, deshalb eine neue Rechnung anzustellen, weil \textsc{Krayenhoffs} Messungen, wie Sie meinem Supplem. theor. comb. entnehmen können, doch weit schlechter sind als ihr Ruf.
\par\noindent\hspace*{\parindent}Eine dritte Bestimmung könnten Sie aus Altona gewinnen, dessen Längenunterschied gegenüber Göttingen trigonometrisch bestimmt ist (siehe Breitenunterschied [Art.~19]), ebenso wie der Unterschied gegenüber Greenwich chronometrisch bestimmt ist. Ich selbst habe die betreffenden Daten aber nicht zusammengestellt und muss das daher Ihnen überlassen.\quad\mbox{.\ .\ .\ .\ .\ .}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 392}\hfill{\small\textbf{BRIEFWECHSEL MIT GERLING.}}\hfill\null\par\medskip
\begin{center}
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 14.~November 1838.
\end{center}
\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Dass ich auf Ihren vorletzten Brief noch nicht weiter geantwortet habe, müssen Sie gütigst damit entschuldigen, dass ich dem in meinem letzten Brief [vom 12.~September] Mitgeteilten eigentlich kaum noch etwas hinzuzufügen wusste.
\par\noindent\hspace*{\parindent}An Tatsachen kann ich wirklich nur noch einen Hinweis geben. In \textsc{Lindenau-Bohnenbergers} Zeitschrift, Band IV, S.~119, finden Sie die relative Lage der alten und der neuen hiesigen Sternwarte bereits angegeben. Allenfalls kann ich die folgenden beiden Anmerkungen hinzufügen.
\par\noindent\hspace*{\parindent}1) Der Längenunterschied ist in \textls[120]{Zeit} angegeben.
\par\noindent\hspace*{\parindent}2) Die Position der neuen Sternwarte an der angegebenen Stelle bezieht sich auf das Zentrum der Rotunde, dessen Lage gegenüber der Mitte der Achse des \textsc{Reichenbach}schen Meridiankreises ich Ihnen, wenn ich mich nicht irre, bereits früher mitgeteilt habe. Wenn Sie aber die relative Lage des letzteren Punktes gegenüber dem Zentrum der alten Sternwarte selbst genau berechnen wollen, schreibe ich Ihnen dazu aus meinem Koordinatenverzeichnis Folgendes ab:
\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrr@{}}
Zentrum der Kuppel & \(-3{,}104\) & \(-7{,}324\)\\
Mitte der Achse des \textsc{Reichenbach}schen Meridiankreises & \(0\) & \(0\)\\
Mitte der alten Sternwarte & \(-193{,}54\) & \(+541{,}9\).
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}Die Einheit ist das Meter. Bei der ersten Zahl bedeutet \(+\) südlich, bei der zweiten \(+\) westlich.
\par\noindent\hspace*{\parindent}Wenn Sie nun \textls[120]{meine} Meinung über die \textls[120]{Reduktionszahl} wissen wollen, die Sie bei der Angabe Ihrer Längen gegenüber Paris verwenden sollen, so kann ich nur sagen, dass ich das für ganz unerheblich halte, sofern Sie mir zugleich mitteilen, \textls[120]{welche} Zahl Sie zugrunde gelegt haben. In der Tat bleibt die Wahlfreiheit in dieser Hinsicht, oder die Größe des Spielraums, unabhängig davon, was Sie wählen,
\par\noindent\hspace*{\parindent}\hangindent=2.8em\hangafter=1 A.\quad \textls[120]{höchst} unbedeutend für jeden praktischen Zweck, z.~B. für das Zeichnen von Karten.
\par\noindent\hspace*{\parindent}\hangindent=2.8em\hangafter=1 B.\quad zwanzig- oder fünfzigmal größer als alle \textls[120]{relativen} Differenzen zwischen all Ihren Ansätzen.

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 393}\par\medskip
\par\noindent\hspace*{\parindent}Da nun die letzteren eigentlich das \textls[120]{Wesen Ihrer Arbeit} ausmachen, scheint mir damit mein oben ausgesprochenes Urteil hinreichend gerechtfertigt.
\par\noindent\hspace*{\parindent}In Ihrem vorletzten Brief bezeichnen Sie die Abweichungen des auf verschiedenen Wegen bestimmten Längenunterschieds zwischen Paris und Göttingen, die bis zu \(\frac{3}{4}\) Zeitsekunden betragen, als sehr beträchtlich. Ich würde sie nicht so nennen.
\par\noindent\hspace*{\parindent}In der Tat scheinen Sie mir dabei ganz außer Acht gelassen zu haben, was ich in meiner Schrift über den Breitenunterschied zwischen Göttingen und Altona auf S.~73 [*)] entwickelt habe. Wenn man auf geodätischem Weg zwischen zwei nicht allzu weit auseinanderliegenden Punkten über zwei verschiedene Routen Längenunterschiede fände, die um 11 Bogensekunden voneinander abwichen, wäre das ein ganz ungeheurer Fehler. Er würde beweisen, dass ganz enorm schlechte Beobachtungen eingeflossen wären oder dass schlecht gerechnet worden wäre.
\par\noindent\hspace*{\parindent}Aber Paris und Göttingen liegen doch sehr weit auseinander. \textsc{Delambres} und \textsc{Krayenhoffs} Messungen sind, glaube ich, an Genauigkeit mit den unseren gar nicht zu vergleichen und auch nach ganz anderen Methoden und mit ganz anderen Elementen berechnet. Ich würde mich daher nicht wundern, wenn der so gefundene Längenunterschied um einige Bogensekunden von einem anderen abwiche, der ebenfalls geodätisch, aber z.~B. auf einem Weg über Strassburg, Mannheim usw. bestimmt wäre.
\par\noindent\hspace*{\parindent}Allein \textls[120]{davon} ist hier gar nicht die Rede, sondern vom Unterschied der astronomisch bestimmten Längen, die, genau betrachtet, etwas \textls[120]{ganz anderes} bedeuten als die geodätischen. Jene beziehen sich auf die fortschreitende Änderung der Lage der Lotlinien und der durch sie parallel zur Erdachse gelegten Ebenen, die anderen auf die Entfernungen auf der Erdoberfläche, die \textls[120]{gar kein Ellipsoid} ist, sondern für die ein Ellipsoid nur als eine Art Näherung angesehen werden kann.
\par\noindent\hspace*{\parindent}Angesichts der unzähligen bekannten Abweichungen zwischen geodätischer und astronomischer Bestimmung der Breite muss man bei der Länge überall mit Abweichungen derselben Größenordnung rechnen. Eine Differenz
\par\vfill
\noindent\rule{.22\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[*) S.~49/50 dieses Bandes.]\par}
\medskip\noindent{\small IX.}\hfill 50\hspace*{1.5em}\par

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 394}\hfill{\footnotesize\textbf{BRIEFWECHSEL MIT GERLING, ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\null\par\medskip
\noindent von \(11^{\prime\prime}\), selbst zwischen zwei Orten, die einander \textls[120]{viel} näher lägen als Göttingen und Paris, ist im Grunde gar nichts. Es wäre überhaupt nichts Besonderes, wenn sich zwischen Göttingen und Marburg sogar eine doppelt so große fände.
\par\noindent\hspace*{\parindent}Übersehen Sie also nicht, dass die von Ihnen gefundenen Unterschiede selbst dann sehr wohl vollkommen genau richtig sein könnten, wenn \textls[120]{alle} Beobachtungen vollkommen und absolut fehlerfrei wären (was sie nicht sind). Es gibt \textls[120]{gar keinen} Grund zu erwarten, dass
\par\noindent\hspace*{\parindent}1) der durch geodätische Messungen unter der Annahme bestimmter Ellipsoiddimensionen berechnete Unterschied zwischen Göttingen und Paris,
\par\noindent\hspace*{\parindent}2) der durch astronomische Beobachtungen gefundene,
\par\noindent\hspace*{\parindent}3) der durch eine Kombination gefundene, nämlich geodätisch zwischen Göttingen und Altona und astronomisch zwischen Altona-Greenwich-Paris,
\par\noindent miteinander übereinstimmen, da diese drei Zahlen tatsächlich ganz verschiedene Dinge bedeuten.
\par\noindent\hspace*{\parindent}Wenn ich bei einer künftigen Veröffentlichung der Ergebnisse meiner Messungen einen Teil davon in Form von Breiten- und Längenunterschieden angeben sollte, werde ich die letzteren ganz gewiss nicht auf Paris beziehen, das mich gar nichts angeht. Wenn Sie es aber aus irgendeinem Grund für ratsam halten, die Ihren in einer solchen Form mitzuteilen, wiederhole ich, dass ich es für ganz gleichgültig halte, welche Reduktionszahl Sie verwenden, sofern für den Leser klar bleibt, dass die darin enthaltenen Sekundenbruchteile für sich genommen gar keinen Anspruch auf eine genaue Bedeutung erheben können. Sie dienen nur dazu, eine beliebige Differenz zwischen zwei Ihrer Zahlen mit einer solchen Genauigkeit wiederzugewinnen, dass nichts von der Genauigkeit Ihrer Messungen selbst verloren geht. Ohne Ihnen vorgreifen zu wollen, würde ich unter der eben genannten Voraussetzung die Zahl zugrunde legen, die sich taliter qualiter aus der vorhandenen geodätischen Verbindung zwischen Göttingen und Paris ergeben hat, da die astronomischen Längen, die etwas ganz anderes bedeuten, hier eigentlich gar nicht infrage kommen.\quad\mbox{.\ .\ .\ .\ .\ .}
\begin{center}\rule{.12\linewidth}{.4pt}\end{center}

\par\clearpage
\noindent\null\hfill{\footnotesize\textbf{BEMERKUNGEN. BRIEFWECHSEL ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 395}\par\medskip
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
\par\noindent\hspace*{\parindent}Die vorstehenden Briefe wurden nach den Originalen abgedruckt.
\par\noindent\hspace*{\parindent}Dem Brief an \textsc{Bessel} vom 26.~Dezember 1821, S.~349/351, war eine Dreiecksskizze beigefügt, die die 5 Dreiecke von der Seite Hohehagen-Inselsberg bis zur Seite Hils-Lichtenberg (vgl. die Figur auf S.~299) enthält und außerdem die Visuren vom Hils zum Deister und zum Brelingerberg angibt. Der Brelingerberg, nördlich von Hannover, und der Wohlenberg, nordwestlich von Braunschweig, waren 1821 bei der Erkundung als Dreieckspunkte vorgesehen. Der erste erwies sich jedoch zu Beginn der Arbeiten im folgenden Jahr als ungeeignet, der zweite wurde als überflüssig weggelassen. Wahrscheinlich gehörte auch zu dem Brief an \textsc{Bessel} vom 15.~November 1822, S.~351/358, eine Karte.
\par\noindent\hspace*{\parindent}Zu den Briefen an \textsc{Olbers} vom 4. und 8.~Juli 1824, S.~369/372, ist noch anzumerken, dass der darin erwähnte Punkt Wentel nicht in das System aufgenommen wurde.
\par\noindent\hspace*{\parindent}Es war, wie es im Arbeitsbericht von \textsc{Gauss} für 1824 an das hannoversche Ministerium heißt, »schneller als man bei den großen Schwierigkeiten hatte hoffen können, ein sehr gutes Dreieckssystem bis Bremen gebildet.« »Doch umso trüber wurden nun die Aussichten für die weitere Fortsetzung der Dreiecke.\ \mbox{.\ .\ .\ .}\quad Nach dem Fehlschlagen aller Versuche, einen neuen Dreieckspunkt an Brüttendorf anzuschließen, blieb noch ein Behelf übrig, nämlich den Steinberg in das Dreieckssystem aufzunehmen.« Aber auch an die Seite Bremen-Steinberg ließ sich kein neues Dreieck anschließen. »Ohne einen gerade jetzt eingetretenen glücklichen Umstand hätte es um die Fortsetzung der Messungen sehr schlecht gestanden, da nun alle Möglichkeiten ausgeschöpft schienen.« Der erwähnte glückliche Umstand war die Entdeckung von \textsc{Gauss} auf dem Ansgariusthurm in Bremen, dass die Spitze des Turms von Zeven von dort aus gerade noch zu sehen war. Dass Bremen von Zeven aus sichtbar war, war früher wegen des Moorrauchs nicht bemerkt worden. Zeven ließ sich außer mit Bremen auch mit den vorhergehenden Punkten Steinberg, Wilsede und Litberg verbinden. Von Bremen-Zeven aus konnte die Dreieckskette dann fortgesetzt werden. (Vgl. dazu den später folgenden Auszug aus dem Arbeitsbericht von \textsc{Gauss} für 1825 sowie den ebenfalls noch folgenden Brief an \textsc{Olbers} aus dem Juli 1825.)
\par\noindent\hspace*{\parindent}Die im Brief an \textsc{Gerling} vom 11.~August 1823, S.~385/386, erwähnten, mit dem Heliotrop übermittelten Zahlenzeichen hatten (nach einigen kurzen Notizen in Beobachtungs- und Rechnungsheften zur Gradmessung) vorher vereinbarte, teilweise von Station zu Station wechselnde Bedeutungen (vgl. auch den Anfang des Briefs an \textsc{Gerling} vom 1.~September 1823, S.~387). Nach einer Aufzeichnung bedeutete z.~B. 1: Es geht so gut, 2: Das Licht soll abgeschwächt werden, 3: Für heute soll aufgehört werden, 1\,.\,1: Aufbruch zum nächsten Punkt.
\par\noindent\hspace*{\parindent}Auf die Gradmessungsarbeiten in den Jahren 1821/1825 beziehen sich auch die Briefe an \textsc{Schumacher} vom 6. und 30.~Mai, 11.~Juli, 29.~September und 24.~Oktober 1821; vom 10.~Mai, 10.~Juni, 6. und 30.~August, 6., 18., 24. und 29.~September, 8.~Oktober und 10.~November 1822; vom 8. und 18.~Juni, 23.~Juli, Anfang August, 21.~August, 18.~September und 23.~Oktober 1823; vom 24.~Juni, 1.~Juli, 27.~September, 17.~Oktober, 28.~November 1824 und vom Januar 1825; vom 29.~April, 14., 20. und 26.~Juni, 11. und 15.~Juli und 14.~August 1825. (Vgl. den Briefwechsel \textsc{Gauss-Schumacher}, Erster Band, S.~229/245, S.~265/291, S.~311/325, S.~334/336, S.~397/413, S.~426/430. Zweiter Band, S.~1/3, S.~14/31.)
\par\noindent\hspace*{\parindent}Die mehrfach erwähnte Triangulation des Kurfürstentums Hannover durch französische Ingenieurgeografen unter der Leitung von Oberstleutnant \textsc{Epailly} fand 1804 und 1805 während der französischen Besatzung statt. Sie sollte die Unterlagen für die kartografische Aufnahme liefern. Die Tabelle der \textsc{Epailly}schen Dreiecke nebst einem Bericht \textsc{Epaillys} über seine Arbeiten erhielt \textsc{Gauss} Anfang 1821 durch \textsc{Laplaces} Vermittlung vom französischen Kriegsministerium.
\par\noindent\hfill\textsc{Krüger}.\par
\endgroup
\begin{center}\rule{.12\linewidth}{.4pt}\end{center}
\vfill\noindent\hfill 50\textsuperscript{*}\hspace*{1.5em}\par

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 396}\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\null\par\medskip
\begin{center}
{\large\textbf{VERÖFFENTLICHUNGEN}}\par\bigskip
{\large\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\par\medskip
[II.]\par\bigskip
\rule{.74\linewidth}{.4pt}\\[-.5ex]
{\small Astronomische Nachrichten, Band I, Nr.~7, Februar 1822, S.~105---106.}\\[-.5ex]
\rule{.74\linewidth}{.4pt}
\end{center}
\par\noindent\hspace*{\parindent}\{Es ist bekannt, dass die hannoversche Regierung die von Seiner Majestät dem König von Dänemark, diesem erhabenen Förderer der Wissenschaften, begonnene Gradmessung, die sich in der Breite vom nördlichsten Punkt Jütlands bis zur südlichsten Grenze von Lauenburg erstreckt, fortsetzt und die Ausführung dieser Arbeit Herrn Hofrat \textsc{Gauss} in Göttingen übertragen hat. Unsere gemeinsamen Dreiecke sind Hamburg-Hohenhorn-Lüneburg und Hohenhorn-Lauenburg-Lüneburg. In diesen Dreiecken habe ich den Winkel in Hamburg allein beobachtet, die Winkel in Lüneburg haben Herr Hofrat \textsc{Gauss} und ich gemeinsam beobachtet (der Unterschied zwischen unseren Messungen lag unter \(0^{\prime\prime}{,}3\)). Die Winkel in Hohenhorn und Lauenburg wurden zur selben Zeit (1818) von Herrn Kapitän v.~\textsc{Caroc} gemessen. Im vergangenen Jahr hat der Herr Hofrat seine Dreiecke an der südlichen Grenze begonnen. Der Auszug aus seinem Brief, den ich hier mitteile, enthält einen kurzen Bericht darüber.
\par\noindent\hfill\textit{S}[\textit{chumacher}].\}\par
\begin{center}Auszug aus einem Brief des Herrn Hofrats und Ritters \textsc{Gauss}.\end{center}
\par\noindent\hspace*{\parindent}Ich habe das Vergnügen, Ihnen den Stand meiner Triangulation auf der beiliegenden kleinen Karte mitzuteilen. Die kräftigen Linien zeigen Richtungen an, die auf bereits vorgenommenen Messungen beruhen, die punktierten zeigen geplante Richtungen an. Ich habe leider Grund zu befürchten, dass der Brelingerberg weder vom Wohlenberg noch vom Lichtenberg aus sichtbar ist (ich selbst war an keinem der 3 Orte). Überhaupt wird es sehr schwierig sein, in der Lüneburger Heide große Dreiecke zu bilden.

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 397}\par\medskip
\par\noindent\hspace*{\parindent}Brelingerberg, Deister, Lichtenberg und Inselsberg wurden durch Heliotroplicht sichtbar gemacht, auf der Brockenstation auch Hohehagen und Hils, da die dort errichteten Signale nur selten (das letztere nur wenige Minuten), ich will nicht sagen zu beobachten, sondern auch nur zu \textls[120]{sehen} waren. Mit dem Heliotrop fällt jede Schwierigkeit weg.
\par\noindent\hspace*{\parindent}Ich lasse jetzt noch zwei weitere anfertigen (nach der neuen Bauart), von denen eines bald fertig sein wird. Dass meine mit dem Sextanten-Heliotrop auf dem Brocken gegebenen Telegrafenzeichen auf dem Hohehagen (Entfernung \(70000\) Meter \(=9\frac{1}{3}\) geografische Meilen) \textls[120]{mit bloßen Augen} gesehen wurden, habe ich Ihnen, glaube ich, bereits in meinem letzten Brief mitgeteilt. Das bisherige Heliotrop kann mein ältester Sohn Joseph schon recht gut einstellen und ausrichten. Mit dem neuen wird es wohl noch etwas leichter gehen.
\par\noindent\hspace*{\parindent}Die Richtung vom Hils auf Hannover ist zwar ebenfalls mit größter Genauigkeit gemessen worden. Hannover wird aber vermutlich kein Hauptdreieckspunkt werden, da man von dort nach NO nur eine sehr begrenzte Aussicht hat und insbesondere den Wohlenberg nicht sehen kann. Auch wären an dem dortigen Turm erst große Änderungen nötig, wenn dort ein Theodolit aufgestellt werden sollte. Der Deister wird nach allen Richtungen noch eine weite Aussicht bieten, und vielleicht wird von dort sogar noch der Falkenberg zu sehen sein.
\begin{center}
\rule{.74\linewidth}{.4pt}\\[-.5ex]
{\small Astronomische Nachrichten, Band I, Nr.~24, Dezember 1822, S.~441---444.}\\[-.5ex]
\rule{.74\linewidth}{.4pt}\par\medskip
Auszug aus einem Schreiben des Herrn Hofrats \textsc{Gauss} an den Herausgeber.\\
Göttingen 1822, Nov.~10.
\end{center}
\par\noindent\hspace*{\parindent}Da Sie im \(7.\) Heft der Astronomischen Nachrichten eine Mitteilung über den Stand meiner Triangulation am Ende des Jahres 1821 gebracht haben, versäume ich es nicht, Ihnen einen kurzen Bericht über den gegenwärtigen Stand der Arbeiten zu schicken.
\par\noindent\hspace*{\parindent}Im vergangenen Jahr wurden die fünf Stationen Göttingen, Meridianzeichen, Hohehagen, Hils und Brocken abgeschlossen und vier Punkte für die weitere Fort-

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 398}\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\null\par\medskip
\noindent setzung der Arbeiten markiert, nämlich Lichtenberg, Deister, Wohlenberg und Brelingerberg. Ich begann die Arbeiten des laufenden Jahres mit einer Erkundungsreise in die Lüneburger Heide. Ich hielt sie umso mehr für notwendig, als ich die großen Schwierigkeiten, in diesem flachen Land, das keine nennenswerten Anhöhen hat und überall schachbrettartig mit Wald bedeckt ist, ein Dreiecksnetz zu bilden, bereits aus den Berichten des Obersten \textsc{Epailly} kannte. Dieser hatte die Schwierigkeiten in den Jahren 1804 und 1805 unüberwindlich gefunden und deshalb die Verbindung zwischen Hamburg und dem südlichen Teil Hannovers mittels einer Reihe von Dreiecken entlang der Weser bis zu ihrer Mündung und dann wieder die Elbe hinauf hergestellt.
\par\noindent\hspace*{\parindent}Ich fand den Brelingerberg, der 1821 vom Hils aus angepeilt worden war, \textls[120]{unbrauchbar}, da er sich nicht mit Lichtenberg und dem Wohlenberg verbinden ließ, aber ebenso wie den Wohlenberg auch \textls[120]{überflüssig}, da sich sowohl der Platz bei Garssen als auch der Falkenberg unmittelbar mit dem Lichtenberg verbinden ließen. Ich übergehe die großen Schwierigkeiten, mit denen ich zu kämpfen hatte, um die Dreiecke von Garssen und Falkenberg aus weiterzuführen. Diese Schwierigkeiten sind jetzt überwunden, und das Netz bietet durch seinen Aufbau zahlreiche Kontrollen, die zu meiner größten Zufriedenheit ausgefallen sind. Ich bemerke nur, dass alle meine Dreieckspunkte auf ebener Erde liegen. Ein etwa \(3\frac{1}{2}\)---4 Fuß hohes gemauertes Steinpostament dient zur Aufstellung des Heliotrops und des Theodoliten. Mehrere Linien, namentlich die von Falkenberg nach Wilsede, von Hauselberg nach Breithorn, von Breithorn nach Scharnhorst und von Scharnhorst [nach Garssen], erforderten beträchtliche Schneisen durch den Wald. Die genaue Vorausbestimmung der Richtung dieser Schneisen erforderte aufwendige Vorbereitungen.
\par\noindent\hspace*{\parindent}Im Laufe des Sommers habe ich die Stationen Lichtenberg, Deister, Garssen, Falkenberg, Hauselberg, Breithorn, Wulfsode, Wilsede und Scharnhorst vollständig abgeschlossen und auf dem Timpenberg auch die betreffenden Winkel vorläufig gemessen. Damit ist Hamburg schon vorläufig angeschlossen, ebenso Lüneburg, da Sie den Winkel zwischen Wilsede und Lüneburg auf dem Michaelisthurm in Hamburg vorläufig gemessen haben. Hier einige vorläufige Ergebnisse, deren absoluter Maßstab vorläufig auf der von \textsc{Zach}schen Basis bei

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 399}\par\medskip
\noindent Gotha beruht, an die ich mich mittels der Seite vom Inselsberg zum Brocken angeschlossen habe.
\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lrrr@{\qquad}rrrl@{}}
 & \multicolumn{3}{c}{\kern-10pt Breite\kern10pt} & \multicolumn{4}{c}{\kern-5pt\shortstack{Länge von\\Göttingen}\kern5pt}\\[-1.5ex]
 & \multicolumn{3}{c}{\kern-10pt\(\overbrace{\hphantom{53\quad33\quad31{,}4}}\)\kern10pt} & \multicolumn{4}{c}{\kern-5pt\(\overbrace{\hphantom{0\quad27\quad29{,}5\quad\text{östl.}}}\)\kern5pt}\\[-1.2ex]
Hamburg, Michaelisthurm & \(53^\circ\) & \(33'\) & \(1^{\prime\prime}{,}8\) & \(0^\circ\) & \(2'\) & \(3^{\prime\prime}{,}0\) & östl.\\
Lüneburg, Michaelisthurm & 53 & 15 & \(5{,}5\) & 0 & 27 & \(29{,}5\) & \multicolumn{1}{c}{»}\\
Celle, südl. Schlossturm & 52 & 37 & \(31{,}4\) & 0 & 8 & \(4{,}9\) & \multicolumn{1}{c}{»}\\
Göttinger Sternwarte, Platz & & & & & & &\\
\quad des \textsc{Reichenbach}schen & & & & & & &\\
\quad Meridiankreises & 51 & 31 & \(48{,}7\) & & 0 & &
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}Die Orientierung meines Dreieckssystems geht von meinem Meridianzeichen aus. Auf Hamburg übertragen, weicht sie von den Azimuten, die Sie mir mitgeteilt haben, nur um \(1^{\prime\prime}{,}4\) ab. Um die absoluten Längen der Linien genauer zu bestimmen, warte ich nur noch auf die Mitteilung der Länge Ihrer Basis und der Dreiecke, die sie mit Ihren Hauptpunkten verbinden. Die eine meiner Dreiecksseiten, Breithorn-Scharnhorst, ließe sich, wie es scheint, ohne unüberwindliche Schwierigkeiten unmittelbar messen.
\par\noindent\hspace*{\parindent}Um meine Dreiecke möglichst zweckmäßig mit den Ihren zu verbinden, hatte ich gewünscht und gehofft, Timpenberg unmittelbar mit Lüneburg verbinden zu können. Man versuchte, eine Schneise zu schlagen. Nachdem sie ein beträchtliches Stück vorangetrieben worden war, zeigte sich aber, dass das dazwischenliegende Gelände nicht tief genug lag, sodass diese unmittelbare Verbindung aufgegeben werden musste. Von Wilsede aus wurde jedoch noch ein Punkt festgelegt, der sich unmittelbar mit Hamburg, Lüneburg und Lauenburg und höchstwahrscheinlich mittels einer Schneise mit Timpenberg verbinden lässt. Alles Weitere muss den Arbeiten des kommenden Jahres vorbehalten bleiben. Von den großen Schwierigkeiten, in einem solchen bewaldeten, flachen Gelände zu arbeiten, hat niemand eine Vorstellung, der nicht unter ähnlichen Umständen gearbeitet hat.
\par\noindent\hspace*{\parindent}Die beiliegende Karte, die im Maßstab \(\frac{1}{2000000}\) gezeichnet ist, wird Ihnen eine anschaulichere Vorstellung vom Erreichten geben. Erst nachdem die übrigen Arbeiten abgeschlossen waren, zeigte sich, dass der Punkt Scharnhorst mithilfe zweier nicht sehr schwierig anzulegender Schneisen unmittelbar

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 400}\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\null\par\medskip
\noindent mit Lichtenberg und dem Deister verbunden werden könnte. Hätte man diesen Platz früher ausfindig machen und seine Eignung und Lage feststellen können, hätte Garssen ganz entfallen können. Vielleicht hole ich im kommenden Jahr die Messung der Winkel des Dreiecks Scharnhorst-Deister-Lichtenberg noch nach.
\par\noindent\hspace*{\parindent}Ich hatte in diesem Jahr außer dem 1821 verwendeten Heliotrop noch zwei weitere neuer Bauart im Einsatz und daneben noch ein anderes Heliotropgerät, das ich immer bei mir trug, um meinen Gehilfen telegrafische Anweisungen zu geben. Ihnen gegenüber ist die Bemerkung überflüssig, dass der von Herrn~\textsc{Schubach} im Astron. Jahrbuch für 1825 gegebene Bericht über die Bauart der Heliotrope ganz auf einem Irrtum beruht und mit \textls[120]{meinen} Heliotropen gar nichts gemein hat. Herr \textsc{Rumpf} hat bereits sieben Heliotrope angefertigt, von denen zwei für die preußische und zwei für die hessische Triangulation bestimmt sind. Zeichnungen beider Bauarten stehen Ihnen auf Wunsch zur Verfügung.
\begin{center}\rule{.12\linewidth}{.4pt}\end{center}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
\par\noindent\hspace*{\parindent}Die dem ersten Artikel in Band I, Nr.~7, der Astronomischen Nachrichten beigegebene Dreieckskarte zeigt in kräftigen Linien im Süden die Dreiecke von der Seite Hohehagen-Inselsberg bis zur Seite Hils-Lichtenberg (vgl. die Figur auf S.~299) sowie die Visuren vom Hils zum Deister und zum Brelingerberg und im Norden die beiden Dreiecke Lüneburg-Hamburg-Hohenhorn und Lüneburg-Hohenhorn-Lauenburg. Punktierte Linien zeigen das Dreieck Lichtenberg-Deister-Wohlenberg, die Richtungen zwischen den Punkten Deister, Brelingerberg, Falkenberg und Wilsede sowie die Richtungen Wilsede-Lüneburg und Wilsede-Hamburg. Wohl aus Versehen fehlt auf dieser Karte die Linie Hils-Nördl. Meridianzeichen.
\par\noindent\hspace*{\parindent}Die dem zweiten Artikel beigefügte Dreieckskarte zeigt die Dreiecke der eigentlichen hannoverschen Gradmessung, also die in der Figur auf S.~299 dargestellten Dreiecke vom Inselsberg bis Hamburg bis zu den Seiten Falkenberg-Wilsede und Wilsede-Hamburg. Auf ihr fehlen allerdings noch der Punkt Nindorf und seine Verbindungen. Dagegen enthält sie die Anschlussdreiecke zwischen den Punkten Lüneburg, Wilsede, Hamburg und Hohenhorn und die beiden dänischen Punkte Syk und Lauenburg.
\par\noindent\hspace*{\parindent}Außer diesen beiden Mitteilungen über die hannoversche Triangulation hat \textsc{Gauss} dazu noch 2 Aufsätze aus dem Jahr 1821 über den »Heliotrop« (die später folgen) und einen Artikel aus dem Jahr 1823 veröffentlicht, »Beobachtete und berechnete Triangulirung im Hannoverschen, Braunschweigschen und Lüneburgschen« (der ebenfalls noch folgt).
\par\noindent\hfill\textsc{Krüger}.\par
\endgroup
\begin{center}\rule{.16\linewidth}{.4pt}\end{center}

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 401}\par
\vspace*{4\baselineskip}
\begin{center}
{\large III.}\par\medskip
{\LARGE\textls[150]{NACHLASS}}\par\smallskip
{\large ZUR HANNOVERSCHEN TRIANGULATION.}
\end{center}
\vspace{2\baselineskip}
\begin{center}
[1.]\par\smallskip
{\large [Plan und Anfang des Werks über die trigonometrischen Messungen\\
in Hannover.]}\par\medskip
\textls[120]{Plan des Werks.}\par\smallskip
Acht Abschnitte.
\end{center}

\noindent
\begin{tabular*}{\linewidth}{@{}r@{\enspace}l@{\extracolsep{\fill}}r@{\hspace{3.6em}}}
1) & Über die bei den Messungen angewandten Einrichtungen & \\
   & und Methoden im Allgemeinen & \makebox[0pt][r]{ungefähr\enspace}40\makebox[0pt][l]{\enspace Seiten}\\
2) & Messung der Hauptdreieckswinkel & 60\\
3) & Kleine Reduktionen der Winkelmessungen & 12\\
4) & Ausgleichung der Messungen & 24\\
5) & Erste Berechnungsart der Dreiecke, in der Darstellung & \\
   & auf dem Sphäroid & 36\\
6) & Zweite Berechnungsart, in der Darstellung in der Ebene & 60\\
7) & Nebenpunkte & 24\\
8) & Höhenmessungen & 20\\
\multicolumn{3}{@{}r@{}}{Zusammen etwa 276 Seiten}\\
\multicolumn{3}{@{}r@{}}{oder \GaussIXMathCopy{34 1/2}{\(34\tfrac{1}{2}\)} Bogen.}
\end{tabular*}\par\medskip

\noindent\hspace*{\parindent}Im ersten Abschnitt sind folgende Gegenstände zu behandeln: unmittelbarer
Zweck der Messungen; Eigenart des Geländes; Zielpunkte; Standpunkte;
Instrumente; Beobachtungsmethode; Basis; vorläufige Berechnung der Punkte.
\par\smallskip
\noindent\hspace*{.031\linewidth}{\footnotesize IX.}\hfill{\small 51}\hspace*{.128\linewidth}\par

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 402}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par
\vspace{2.5\baselineskip}
\begin{center}
{\large\textls[120]{Die trigonometrischen Messungen im Königreich Hannover.}}\par\medskip
\rule{.12\linewidth}{.4pt}\par\medskip
{\large\textls[120]{Einleitung.}}
\end{center}

\par\noindent\hspace*{\parindent}Den ersten Anlass zu den trigonometrischen Messungen, die ich in den Jahren
1821---1825 im Königreich Hannover ausführte, gab die von Herrn Etatsrat
\textsc{Schumacher} in den dänischen Staaten unternommene Gradmessung. Während
diese an der Nordspitze Jütlands ihren natürlichen Endpunkt finden musste, ließ
sie sich nach Süden ausdehnen und würde erst am Mittelmeer an ihre Grenze stoßen. Eine solche Erweiterung musste
zunächst über eine Strecke von mehr als zwei Breitengraden durch das Königreich
Hannover führen. An dessen Südgrenze bot die Göttinger Sternwarte Gelegenheit
zu den genauesten und bequemsten astronomischen Bestimmungen. Die
wissenschaftliche Bedeutung eines solchen Unternehmens und die feste Grundlage,
die dadurch die Geografie des Königreichs und künftige umfassendere
trigonometrische Messungen erhalten mussten, konnten unserer aufgeklärten
Regierung nicht entgehen. Daher erhielt ich 1820 den Auftrag, diese Fortsetzung
der dänischen Gradmessung durch das Königreich Hannover auszuführen.

\par\noindent\hspace*{\parindent}Der trigonometrische Teil dieser Arbeit wurde im Sommer 1821 am
südlichen Ende begonnen und im Sommer 1823 mit den Messungen auf dem
Michaelisthurm in Hamburg abgeschlossen.

\par\noindent\hspace*{\parindent}Inzwischen hatte im benachbarten Kurfürstentum Hessen unter der Leitung
von Herrn Professor \textsc{Gerling} eine trigonometrische Landesvermessung begonnen,
bei der die Hauptdreiecke mit ausgezeichneten Hilfsmitteln und mit aller
erreichbaren Genauigkeit gemessen werden sollten. Ihre Verbindung mit den
hannoverschen Dreiecken war daher umso wichtiger, weil diese dadurch mit den
bayerischen Dreiecken in Zusammenhang kommen mussten und die in verschiedenen
Teilen Europas ausgeführten Dreiecksmessungen durch ihre Verknüpfung zu einem
einzigen Ganzen in einem übergeordneten
\par\clearpage

\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 403}\par\medskip
\noindent wissenschaftlichen Zusammenhang ein Vielfaches ihres Werts erhalten würden.
Die Verbindung der hannoverschen und kurhessischen Messungen wurde noch
im Spätjahr 1823 ausgeführt. Letztere sind aber seitdem unvollendet geblieben,
obwohl das für eine notdürftige Verbindung der hannoverschen mit den bayerischen
Dreiecken Erforderliche, nämlich die Messung von wenigstens zwei Winkeln
in allen für die Verbindung nötigen Dreiecken, 1823 abgeschlossen wurde.

\par\noindent\hspace*{\parindent}Nachdem so eine wenigstens vorläufige Verknüpfung der nord- und
süddeutschen Messungen erreicht war, musste es doppelt wichtig erscheinen,
auch eine Verknüpfung mit den großen zusammenhängenden Messsystemen im
Westen herzustellen. Mein ursprünglicher Auftrag wurde deshalb dahingehend
erweitert, dass ich auch noch einen Anschluss meiner Gradmessungsdreiecke an
die Messungen \textsc{Krayenhoff}s herstellen sollte. Dazu legte ich in den Jahren
1824 und 1825 ein neues Dreieckssystem von Hamburg bis Jever an und stellte
so den Zusammenhang mit den niederländischen, französischen und englischen
Dreiecken her. Damit liegen tatsächlich schon jetzt alle großen Messungen vor,
die sich über den kultiviertesten Teil ganz Europas erstrecken.

\par\noindent\hspace*{\parindent}Da die dänische Gradmessung inzwischen noch unvollendet geblieben
war, hielt ich es für notwendig, den astronomischen Teil meiner Arbeit so
einzurichten, dass die hannoversche Gradmessung auch als ein abgeschlossenes
Ganzes für sich bestehen konnte.

\par\noindent\hspace*{\parindent}Die Göttinger Sternwarte, die selbst ein Hauptdreieckspunkt im System
ist und von der aus alle Dreiecksseiten ihre Orientierung erhielten, bildete von
selbst den südlichen Endpunkt. Ein in seiner Art einzigartiger Umstand ließ
auch an der Wahl des nördlichen Endpunkts keinen Zweifel: Die inzwischen in
Altona errichtete Sternwarte von Herrn Professor \textsc{Schumacher} liegt nämlich
fast genau auf dem Meridian der Göttinger Sternwarte. Die Beobachtungen,
die ich 1827 an beiden Orten mit dem \textsc{Ramsden}schen Zenitsektor an
43 Sternen angestellt habe, sowie den daraus erhaltenen Breitenunterschied und die
übrigen Ergebnisse habe ich bereits in einem 1828 erschienenen Werk veröffentlicht.

\par\noindent\hspace*{\parindent}Dem trigonometrischen Teil meiner Arbeit ist das vorliegende Werk ge-
\par\smallskip
\noindent\hfill{\small 51\textsuperscript{*}}\hspace*{.122\linewidth}\par\clearpage

\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 404}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\noindent widmet. Aus zwei Gründen hielt ich es dabei für nötig, der Darstellung
alle erforderliche Ausführlichkeit zu geben.

\par\noindent\hspace*{\parindent}Bei einer \textls[120]{isolierten} Breitengradmessung von mäßiger Ausdehnung,
\textls[120]{die nichts weiter als eine solche ist und sein soll}, kann man den
trigonometrischen Teil gewissermaßen als untergeordnet betrachten. Die
erreichbare Genauigkeit der astronomischen Beobachtungen entspricht bei
Weitem nicht der beim trigonometrischen Teil erreichbaren Genauigkeit.
Es ist also weniger unerlässlich, dabei die höchstmögliche Genauigkeit zu erreichen.

\par\noindent\hspace*{\parindent}Bei der trigonometrischen Vermessung eines Landes ist es dagegen in
mehrfacher Hinsicht ratsam, die gegenseitige Lage der Hauptpunkte so genau
zu bestimmen, wie es der Stand der Technik und die Umstände zulassen.
Dann kann man nämlich in unzähligen Fällen hinreichend genaue abgeleitete
Bestimmungen sekundärer Punkte mit äußerst geringem Aufwand und mit Methoden
gewinnen, die ohne jene Voraussetzung zu völlig unbrauchbaren Ergebnissen führen
würden. Steht eine solche trigonometrische Vermessung für sich, ist die
ausführlichere Veröffentlichung ihrer Bestandteile freilich nicht von allgemeinem
Interesse. Doch je mehr die in verschiedenen Teilen Europas ausgeführten
trigonometrischen Messungen miteinander verbunden werden und sich nach und nach
einem großen Ganzen nähern, desto mehr gewinnen die einzelnen Bestandteile
den Charakter eines kostbaren Gemeinguts von bleibendem Wert für alle Zeiten,
und desto wichtiger wird es, alle ihre wesentlichen Einzelheiten so vollständig
zu bewahren, dass ihre Zuverlässigkeit im Ganzen wie im Einzelnen stets
geprüft werden kann.

\par\noindent\hspace*{\parindent}Ein zweiter Grund für die Ausführlichkeit lag in der Eigenart der
Methoden, die ich sowohl bei den Messungen selbst als auch bei ihrer Verarbeitung
zu Ergebnissen anwandte. Sie unterscheiden sich zum Teil völlig von den
sonst üblichen Methoden, und ihre Darstellung sollte ein Hauptzweck dieses
Werks sein. Die allgemeine Darstellung dieser Methode mit ihrer fortlaufenden
Anwendung auf ein ausgedehntes Messsystem zu verbinden, ist zweifellos das
geeignetste Mittel, ihre Natur im richtigen Licht zu zeigen und denen die
Anwendung zu erleichtern, die sich ihrer künftig bei ähnlichen Messungen
bedienen wollen.
\par\clearpage

\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 405}\par\medskip
\begin{center}
\textls[120]{Erster Abschnitt.}\par\smallskip
Anordnung der Messungen im Allgemeinen.\par\medskip
1.
\end{center}

\par\noindent\hspace*{\parindent}Der Landstrich von Göttingen bis Hamburg ist im Süden und im Norden
von sehr unterschiedlicher Beschaffenheit. Der Süden ist gebirgig. Die
Berggipfel sind meist mehr oder weniger bewaldet, und die meisten Ortschaften
liegen so, dass ihre Türme entweder gar keine weite Aussicht bieten oder
höchstens in eine Richtung. Der Norden dagegen ist flach und vielfach von
Wald durchzogen, was die Nutzung einzelner niedriger Anhöhen sehr erschwert
und oft ganz unmöglich macht. Ortschaften mit Türmen, die sich als
Dreieckspunkte eignen, fehlen auf dem größten Teil dieser Strecke völlig.

\begin{center}
2.
\end{center}

\par\noindent\hspace*{\parindent}Unter diesen Umständen ließ sich voraussehen, dass man kaum mit
natürlichen Dreieckspunkten rechnen konnte und an den meisten Dreieckspunkten
entweder eigens Signaltürme errichten oder andere künstliche Mittel in Betracht
ziehen musste, um sie sichtbar zu machen.

\par\noindent\hspace*{\parindent}Eine wesentliche Frage ist dabei, wie groß die einzelnen Dreiecke sein
sollen. Bei einer sehr groß angelegten Messung, die z.~B. einen ganzen Kontinent
umfasst, wäre es für die Genauigkeit des Ganzen im Allgemeinen am günstigsten,
die Dreiecke so groß wie möglich zu machen. Dasselbe gilt für eine Messung
von kleinerem Umfang, sofern man sie als Bestandteil eines solchen größeren
Systems betrachtet. Diese Behauptung trifft jedoch nur unter der Voraussetzung
zu, dass die Winkel in den größten Dreiecken mit derselben oder zumindest
mit keiner erheblich geringeren Präzision gemessen werden können als in
kleinen Dreiecken. Diese Bedingung ist bei der Verwendung von Kirchtürmen
oder künstlichen Signaltürmen keineswegs erfüllt. Augenblicke, in denen solche
Objekte in sehr großen Entfernungen die größte Präzision und Sicherheit
bei den Messungen erlauben, sind äußerst selten.

\begin{center}
\rule{.24\linewidth}{.4pt}
\end{center}
\clearpage

\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 406}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par
\vspace{2\baselineskip}
\begin{center}
[2.]\par\smallskip
{\large [Auszüge aus Berichten über die Triangulation an das hannoversche\\
Kabinettsministerium.]}
\end{center}
\bigskip
\begin{center}
[Aus einem Bericht vom 7.~Januar 1822 »über die Arbeiten im Jahre 1821«.]
\end{center}

\par\noindent\hspace*{\parindent}Von den zahlreichen Arbeiten, die zu einer Gradmessung gehören,
nimmt die Anlage des Dreiecksnetzes zusammen mit der Messung der Winkel
bei Weitem die meiste Zeit und Arbeit in Anspruch. Bei der hannoverschen Gradmessung muss
dieses Dreiecksnetz im Norden bei Hamburg an die dänischen Messungen
anschließen. Im Süden ist zwar die Göttinger Sternwarte der eigentliche
natürliche Endpunkt der Gradmessung an sich. Damit sie sich aber weiter nach
Süden ausdehnen lässt, ist es zugleich sehr wichtig, sie an diejenigen auswärtigen
Messungen anzuschließen, die das Königreich Hannover im Süden berühren.
Dazu gehören die von der königlichen preußischen Regierung veranlassten und
mit großer Sorgfalt ausgeführten Messungen. Auch in Kurhessen ist derzeit
eine große Triangulation geplant, die mit aller erreichbaren Genauigkeit
ausgeführt werden soll.

\par\noindent\hspace*{\parindent}Die erwähnten preußischen Messungen wurden mir im vergangenen Winter
mitgeteilt, soweit sie bis dahin gediehen waren. Außerdem hatte ich Gelegenheit,
einen Teil der Messungen zu erhalten, die der französische Oberst \textsc{Epailly}
im Jahr 1804 und in den folgenden Jahren im Hannoverschen, insbesondere in
dessen südlichem Teil, vorgenommen hatte. Diese und einige weitere Hilfsmittel
konnten mir die erste Auswahl der Dreieckspunkte erleichtern. Außerdem
bedachte ich, dass sich manche kleineren Schwierigkeiten und Probleme, die
vom Beginn solcher Arbeiten nicht zu trennen sind, in der Nähe von Göttingen
immer schneller und leichter beheben ließen. Das bewog mich, mit der
Triangulation \textls[120]{auf der Südseite} zu beginnen.

\par\noindent\hspace*{\parindent}Schon 1820 hatte ich geeignete Vorbereitungen getroffen, um mir die
erforderlichen Instrumente zu beschaffen\textperiodcentered{} hier erwähne ich nur der-
\par\clearpage

\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 407}\par\medskip
\noindent jenigen, die unmittelbar den geodätischen Teil der Gradmessung betreffen.
Für die eigentlichen Winkelmessungen hatte ich bei \textsc{Reichenbach} (dessen
Werkstatt sein ehemaliger Werkmeister \textsc{Ertel} mittlerweile vollständig
übernommen hat) einen zwölfzölligen Theodoliten bestellt, dessen Fertigstellung
und Lieferung für das Frühjahr 1821 zugesagt waren. Einen kleineren
Theodoliten des englischen Instrumentenbauers \textsc{Troughton} hatte mir Professor
\textsc{Schumacher} freundlicherweise bereits besorgt.

\par\noindent\hspace*{\parindent}Die Hilfsmittel, um die Dreieckspunkte aus sehr großer Entfernung
sichtbar zu machen, erforderten besondere Vorkehrungen. Da ich die Dreiecke
so groß wie möglich wählen wollte und dies von größter Bedeutung war, ließ
die Beschaffenheit der Gegend, durch die sie verlaufen sollten, keine Hoffnung,
viele Kirchtürme als Dreieckspunkte verwenden zu können. Eigens errichtete
Signaltürme waren bisher das in solchen Fällen am häufigsten verwendete
Mittel. In der Praxis kommt es jedoch nicht selten vor, dass auch dieses Mittel
nicht ausreicht. Solche Signaltürme sind ebenso wie die Kirchtürme aus großer
Entfernung immer sehr schwer zu sehen und noch viel schwerer zu beobachten,
wenn sie sich nicht gegen den Himmel abheben, besonders wenn sie vor einem
nahen dunkelfarbigen Hintergrund erscheinen\textsuperscript{*}). Aus diesen und anderen
Gründen haben andere Beobachter die Winkel häufig bei Nacht beobachtet
(manche ausschließlich) und die entfernten Dreieckspunkte durch große
\textsc{Argand}sche Lampen mit sehr genau parabolischen Reflektoren sichtbar
machen lassen. Freilich bringen diese nächtlichen Beobachtungen wiederum
andere große Schwierigkeiten und Unannehmlichkeiten mit sich. Besonders
bei sehr großen Dreiecken muss eine gelungene Beobachtung gewöhnlich
gleichsam mit vielen vergeblichen Versuchen erkauft \mbox{werden.\enspace\mbox{.\ .\ .\ .}}\quad Obwohl
ich daher nicht dazu neigte, ausschließlich auf diese Art zu beobachten, zumal
meine körperlichen Kräfte den Beschwerden ständiger nächtlicher Aufenthalte
auf meist hohen und schwer zugänglichen Bergen wohl kaum gewachsen
gewesen wären, musste ich mich doch,

\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}\textsuperscript{*}) Meine eigenen Erfahrungen im vergangenen Sommer haben dies vielfach bestätigt.
Während meines gesamten, mehr als vierwöchigen Aufenthalts auf dem Brocken habe ich z.~B. den auf dem Hils
errichteten, \(7\tfrac{1}{2}\) Meilen entfernten Signalturm nur ein- oder zweimal für wenige Minuten sehen können.
Die Kirchtürme des 12 Meilen entfernten Hannover konnte ich kein einziges Mal sehen, obwohl die Richtung genau bekannt war.\par}
\clearpage

\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 408}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\noindent da bisher kein anderes Mittel bekannt war, von vornherein darauf
einstellen, es wenigstens in manchen Einzelfällen zu benutzen. Daher hatte ich
vorläufig drei solcher Lampen bei \textsc{Repsold} in Hamburg und bei \textsc{Körner} in
Jena bestellt. Ich erhielt diese Lampen im Mai 1821, und ihre Wirkung bei
den verschiedenen Versuchen, die ich damit in geeigneten Entfernungen
anstellte, entsprach auch meiner Erwartung.

\par\noindent\hspace*{\parindent}Die Erfahrungen anderer führten mir schon vor meinen eigenen
Erfahrungen all die genannten großen Schwierigkeiten bei der Bildung großer
Dreiecke vor Augen, und ich suchte nach einem ganz neuen Mittel, um sie zu
überwinden. Theoretische Untersuchungen hatten mich davon überzeugt, dass
das selbst von ganz kleinen Planspiegeln reflektierte Sonnenlicht stark genug ist,
um auf größte Entfernungen sichtbar zu sein, und dass es sich viel leichter und
besser beobachten lässt als alle Türme und Signale, ja sogar besser als mehrere
zusammengestellte \textsc{Argand}sche Lampen bei Nacht. Um diese Idee praktisch
nutzbar zu machen, brauchte man einen besonderen Apparat oder ein Instrument,
mit dem sich das reflektierte Sonnenlicht ununterbrochen mit größter Genauigkeit
und Sicherheit auf jeden beliebigen noch so weit entfernten Punkt lenken lässt.
Obwohl ich die Vorrichtung für diesen Zweck im Wesentlichen bereits vollständig
entworfen hatte, war es schwierig, sie anfertigen zu lassen. Das galt besonders,
wenn ein auswärtiger Instrumentenbauer die Ausführung hätte übernehmen sollen.
Dann wäre der Vorteil laufender mündlicher Beratung bei einzelnen technischen
Schwierigkeiten entfallen, und die Fertigstellung hätte sich zumindest sehr in
die Länge gezogen. Dieses Problem näherte sich jedoch seiner Lösung, als unser
geschickter Inspektor \textsc{Rumpf}, der während eines großen Teils des Winters
nicht hier gewesen war, gegen Ostern nach Göttingen zurückkehrte und kurz
darauf die Anfertigung eines solchen Instruments \mbox{übernahm.\enspace\mbox{.\ .\ .\ .\ .\ .}}

\par\noindent\hspace*{\parindent}Bei der hannoverschen Gradmessung ist es ein besonders wesentlicher und
wichtiger Umstand, dass sich die ersten von der hiesigen Sternwarte ausgehenden Dreiecksseiten
mit den fest installierten Meridianinstrumenten der Sternwarte selbst aufs
Genaueste orientieren lassen. Der Blick von der Sternwarte in Meridianrichtung
war ursprünglich weder nach Norden noch nach Süden frei. Hätte sich
dieser Mangel nicht beheben lassen, so wäre jener äußerst wichtige Vorteil
gar nicht
\par\clearpage

\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 409}\par\medskip
\noindent vorhanden gewesen, und zugleich wäre dies für immer ein grundlegender
Fehler bei der Wahl des Standorts der Sternwarte geblieben. Glücklicherweise
war die eine Hälfte dieser Schwierigkeit bereits überwunden. Den vorher durch
die Gärten vor Göttingen versperrten Blick nach Norden hatte ich schon im
Herbst 1820 geöffnet und auf einem Berg nahe Weende ein provisorisches
Meridianzeichen errichten lassen. Viel größer waren hingegen die Schwierigkeiten
auf der Südseite des Meridians, wo ein dichter, hoher, drei Stunden entfernter
Wald die Aussicht begrenzte. Dieses Hindernis musste, wenn möglich, überwunden
\mbox{werden.\enspace\mbox{.\ .\ .\ .\ .\ .}}

\par\noindent\hspace*{\parindent}In dieser Zeit hatte Inspektor \textsc{Rumpf} bereits eifrig an dem oben
erwähnten Instrument gearbeitet, das ich im Folgenden mit dem ihm gegebenen
Namen Heliotrop bezeichnen werde. Noch vor dessen Fertigstellung war ich
jedoch auf die Idee gekommen, einen einfachen Spiegelsextanten zu einer
Art Vizeheliotrop umzubauen, der zwar wesentlich weniger vollkommen als
jenes Instrument selbst, bei geschickter Handhabung aber ebenfalls brauchbar
war. Die damit bereits auf Entfernungen von beinahe 2 Meilen durchgeführten
Versuche bestätigten die enorme Stärke des reflektierten Sonnenlichts in einem
Maß, das meine Erwartung fast \mbox{übertraf.\enspace\mbox{.\ .\ .\ .\ .\ .}}
\par\bigskip

\begin{center}
[Aus einem Bericht vom 31.~Januar 1823 »über die Arbeiten der Gradmessung im Jahre 1822«.]
\end{center}

\par\noindent\hspace*{\parindent}1821 war die Triangulation als umfangreichster Teil der gesamten Arbeit
begonnen worden, und die Messungen an fünf Dreieckspunkten waren abgeschlossen,
nämlich in der Göttinger Sternwarte, beim Meridianzeichen, auf dem Hohehagen,
dem Hils und dem Brocken. Für die Fortsetzung waren vier weiter nördlich
gelegene Punkte ausgewählt worden, nämlich Lichtenberg, der Deister, der
Wohlenberg im Amt Gifhorn und ein Berg bei Brelingen in der Amtsvogtei
Bissendorf. Ich selbst hatte diese Punkte jedoch noch nicht besucht, und bei
einigen war noch fraglich, ob sie sich als Dreieckspunkte eignen würden. Dies
musste geklärt werden, bevor sich die ersten Arbeiten des Jahres 1822 planen
ließen.

\par\smallskip
\noindent\hspace*{.030\linewidth}{\footnotesize IX.}\hfill{\small 52}\hspace*{.137\linewidth}\par
\clearpage

\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 410}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}Doch das war nur der kleinste Teil der notwendigen Voruntersuchungen.
Die Arbeiten näherten sich nun der Lüneburger Heide, einem ganz flachen
Landstrich, in dem der Mangel an beherrschenden Punkten und die fast
unzähligen größeren und kleineren Waldstücke, die ihn schachbrettartig bedecken,
die Bildung einigermaßen großer Dreiecke außerordentlich erschweren. Ich
kannte diese Schwierigkeiten bereits aus den Berichten des französischen
Obersten \textsc{Epailly}, der 1804 und 1805 die französischen Messungen im
Kurfürstentum Hannover geleitet hatte. Dieser Ingenieur hatte die
Schwierigkeiten des Geländes für so groß gehalten, dass er die Bildung eines
Dreieckssystems von der Aller bis zur Elbe für unmöglich erklärt hatte. Daher
hatte er die Verbindung auf einem gewaltigen Umweg hergestellt, nämlich
durch Dreiecke entlang der Weser bis zu ihrer Mündung und dann wieder
die Elbe hinauf bis Hamburg. Ein solches Verfahren käme allenfalls als
Notbehelf bei einer Landesvermessung infrage, wäre aber bei einer
Gradmessung völlig unzulässig.

\par\noindent\hspace*{\parindent}Diese Umstände machten vor Beginn der eigentlichen Messarbeiten
eine Erkundungsreise notwendig. Diese Reise, zu der ich von meinen drei
Gehilfen nur Hauptmann \textsc{Müller} hinzuzog, beschäftigte mich vom
28.~April bis zum 1.~Juni. Ich übergehe hier die Einzelheiten der mühsamen
Untersuchungen und führe nur ihre wichtigsten Ergebnisse an.

\par\noindent\hspace*{\parindent}Der Brelingerberg erwies sich für die Verbindung als ungeeignet. Das
wurde aber mehr als aufgewogen durch die glückliche Entdeckung, dass sich
zwei neue, noch weiter nördlich gelegene Punkte, ein hoch gelegener Acker
bei Garssen und der Falkenberg, jener fast eine Meile nordöstlich von Celle,
dieser eine Meile nordwestlich von Bergen, beide unmittelbar mit Lichtenberg
und mit dem Deister verbinden ließen. Dadurch wurde der Wohlenberg
überflüssig, und die ersten Messarbeiten standen nun eindeutig und sicher
fest. Was das weitere Vordringen nach Norden betraf, so fand ich die
Schwierigkeiten tatsächlich so groß wie erwartet. Doch es war mir auch
gelungen, gleichsam im Herzen der Heide die Durchführbarkeit zweier guter
Dreiecke zwischen den vier Punkten Falkenberg, Hauselberg (in der Amtsvogtei
Hermannsburg), Wulfsode (im Amt Ebstorf) und Wilsede (an der äußersten
Südwestgrenze des Amts Winsen an der Luhe) festzustellen. Es zeigte

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 411}\par\medskip
\noindent sich ferner die Möglichkeit, den Falkenberg mit Wilsede mittels eines
Durchhaus durch das Becklinger Holz zu verbinden, und die Hoffnung, dass
die beiden Punkte Hauselberg und Garssen mittels eines oder einiger
Zwischenpunkte und einiger Durchhaue durch die Waldungen, die sie trennen,
verknüpft werden könnten. Hinsichtlich solcher Durchhaue jedoch, ohne die
in diesen Gegenden schlechterdings kein Durchkommen ist, glaubte ich mir
zwei Regeln auferlegen zu müssen: erstens, soweit irgend möglich, allen
edleren Holzarten (etwa Eichenwäldern) auszuweichen, und zweitens die Richtung
der Durchhaue \textls[120]{vorher} mit \textls[120]{äußerster Präzision} zu
bestimmen, damit sie so schmal wie möglich ausfielen und kein einziger Stamm
ohne Not gefällt werden musste. Um das zu erreichen, mussten jedoch bereits
sehr genaue Messungen vorausgehen, die zum Teil geschickt angeordnet und
kombiniert werden mussten. Diese ließen sich erst dann mit Genauigkeit und
mit dem geringstmöglichen Zeitaufwand ausführen, wenn die Hauptmessungen
selbst bis in diese Gegend vorgerückt waren. Ich darf hier vorweg bemerken,
dass ich diese Ziele später auch zu meiner vollkommensten Zufriedenheit
erreicht habe.

Die Zeit zwischen meiner Rückkehr von der Erkundungsreise und dem eigentlichen
Beginn der Messungsarbeiten nutzte ich, um die Instrumente ganz gebrauchsfertig
zu machen, alles Nötige vorzubereiten und dem Hauptmann \textsc{Müller} und
dem Leutnant \textsc{Hartmann} die Anweisungen zu geben, die für ein vollkommenes
Ineinandergreifen der Arbeiten erforderlich waren. Am 16.~Juni trat ich die
Reise nach Lichtenberg an, dem ersten in diesem Jahr zu bearbeitenden
Dreieckspunkt, wohin mein Sohn mit einem Teil der Instrumente bereits
vorausgereist war.

Die eigentlichen Messungsarbeiten haben in diesem Jahr vier Monate gedauert,
nämlich bis Mitte Oktober. Während dieser Zeit wurden die Arbeiten an
\textls[120]{neun} Hauptdreieckspunkten abgeschlossen: Im Jahr 1821 konnten in einer
nicht viel kürzeren Zeit nur fünf bearbeitet werden. Dieser so viel raschere
Fortschritt ist hauptsächlich der größeren Zahl der Gehilfen und der
Heliotrope zuzuschreiben. Noch wichtiger ist aber die dadurch erreichte
Steigerung der Genauigkeit der Messungen selbst.\quad\mbox{.\ .\ .\ .\ .\ .}

Der Zweck der Triangulation als Teil der Gradmessung ist, die Göttinger
Sternwarte durch ein zusammenhängendes System von Dreiecken mit den \mbox{däni-}
\par\smallskip\noindent\hfill\makebox[0.18\linewidth][l]{52\textsuperscript{*}}\par
\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 412}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\noindent schen Dreiecken zu verbinden. Dazu war es am vorteilhaftesten, die Dreiecke
so groß wie möglich anzulegen und die Dreieckspunkte im Allgemeinen an den
höchsten Stellen zu wählen, die die weiteste Aussicht gewähren. Diese Punkte
sind an und für sich größtenteils ohne unmittelbares Interesse für die
Geographie des Königreichs. Neben dem Hauptzweck habe ich aber überall
versucht, meine Arbeiten für diese Geographie möglichst nützlich zu machen.
Die Lage aller Orte, die von mehr als einem Hauptdreieckspunkt aus sichtbar
waren, habe ich sorgfältig bestimmt, manche mit der gleichen Genauigkeit wie
die Lage der Hauptdreieckspunkte. Ich nenne davon die Städte Hannover,
Braunschweig, Celle, Lüneburg, Neustadt am Rübenberge und Burgdorf. Die Zahl
der Dörfer, deren Lage ich bestimmt habe, ist sehr groß. Der Weg ist gebahnt,
diese Ernte auf einen größeren Teil des Königreichs oder auf das ganze
Königreich auszudehnen.\quad\mbox{.\ .\ .\ .\ .\ .}

\bigskip
\begin{center}
[Aus dem Bericht vom 16.~Februar 1825 »über die im Jahre 1824\par
ausgeführten trigonometrischen Arbeiten.«]
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Resultate: Der Bericht und die beigefügte Karte zeigen, dass
die Arbeiten des Jahres 1824 mehrere Verbindungen von den Dreiecken der
früheren Jahre bis Bremen bieten. Die einfachste [die Dreiecke
Wilsede-Falkenberg-Elmhorst, Wilsede-Elmhorst-Litberg, Wilsede-Litberg-Hamburg,
Wilsede-Litberg-Zeven, Wilsede-Zeven-Steinberg und Zeven-Steinberg-Bremen
umfassend\,*)] ist mit starken durchgezogenen Linien gezeichnet, und zwei neue
Dreiecke [Zeven-Bremen-Brillit und Brillit-Bremen-Garlste] sind noch an die
Seite Bremen-Zeven angeknüpft. Wäre es möglich gewesen, jenes einfachste
System gleich anfangs ausfindig zu machen, so hätten allerdings die anderen
mit dünnen durchgezogenen Linien gezeichneten Dreiecke [bei denen die Punkte
Bullerberg, Bottel und Brüttendorf Eckpunkte sind] ganz wegfallen können. Der
Bericht zeigt jedoch, wie viele Schwierigkeiten zu überwinden waren, ehe der
Plan dafür ermittelt werden konnte, und die präzise und schnelle Ausführung
der verschiedenen dazu erforderlichen Durchhaue wäre ebenfalls ohne vorherige
\par\vfill\noindent\rule{0.25\linewidth}{0.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[*) Siehe die Dreiecksskizze auf S.~299].\par}
\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 413}\par\medskip
\noindent sehr genaue Kenntnis der Lage der Plätze ganz undurchführbar gewesen.
Beim heutigen mathematischen Stand der höheren Geodäsie dürfen übrigens auch
die letzteren Dreiecke, die dünn gezeichneten, keineswegs als überflüssig
betrachtet werden. Vielmehr muss ihre Berücksichtigung nach ganz bestimmten
Grundsätzen dazu beitragen, die Genauigkeit der Endresultate zu erhöhen.\quad\mbox{.\ .\ .\ .\ .\ .}

Schließlich ist auch noch von großer Bedeutung, dass durch die drei Dreiecke
zwischen den fünf Punkten Falkenberg, Elmhorst, Wilsede, Litberg, Hamburg
eine neue Verbindung von den südlichen Dreiecken im Königreich Hannover bis
Hamburg erreicht worden ist, die der früheren, viel komplizierteren [über
Hauselberg, Wulfsode, Timpenberg, Nindorf und Lüneburg] vorzuziehen ist und
daher nach den zuvor angedeuteten Grundsätzen die Genauigkeit der Resultate
verdoppeln wird.\quad\mbox{.\ .\ .\ .\ .\ .}

\bigskip
\begin{center}
[Aus dem Bericht vom 21.~November 1827, »betreffend die weitere Ausdehnung\par
der Gradmessungsarbeiten.«]
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Für die Messung der Dreieckskette bis Hamburg wurden
1821---1823 11000 Taler ausgegeben und 1824, 1825 für die von dort westlich bis
Ostfriesland geführte Dreieckskette etwa 7000 Taler. Von diesen Kosten ist
aber abzuziehen, was für die Anschaffung von Instrumenten und für das Abholen
des englischen Zenitsektors von Altona nach Göttingen ausgegeben worden ist
und zwischen 2500 und 3000 Talern betragen haben mag, sodass die eigentlichen
Triangulationskosten etwa 15000 Taler betragen haben mögen. Nach der
Übersichtskarte scheint nun die Gesamtheit der noch nicht erfassten Landesteile
wohl nicht viel größer zu sein als die bereits mit Dreiecken überzogene Fläche.
Bei aller Ungewissheit über die Schwierigkeiten des Geländes ist es doch kaum
wahrscheinlich, dass sie größer sein können als diejenigen, mit denen ich
besonders 1822 und 1824 zu kämpfen hatte. Wenn ich nun außerdem bemerke, dass
die Arbeiten, deren Hauptzweck die Vervollkommnung der Landesgeographie ist,
auch bei einer angemessenen Ausführung doch nicht \textls[120]{den} Grad
äußerster Messgenauigkeit erfordern, der bei einer eigentlichen Gradmessung
verlangt wird, so scheint
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 414}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\noindent die Hoffnung nicht unbegründet, dass die Erweiterung der Triangulation
auf die noch nicht erfassten Teile des Königreichs mit einer geringeren
Summe und vielleicht mit 12000 Talern zu bestreiten sein wird\,*).

Um eine solche Triangulation für die Vervollkommnung der Geographie möglichst
nützlich zu machen, wird man sich nicht darauf beschränken dürfen, lediglich
Netze von Hauptdreiecken erster Ordnung über die betreffenden Landesteile
zu legen, sondern damit die Lagebestimmung einer möglichst großen Zahl
sekundärer Punkte verbinden müssen, namentlich solcher, die genaue
Bestimmungen zulassen und in der Regel Jahrhunderte überdauern, also
besonders der Kirchtürme. Diese Rücksicht habe ich mir schon bei den früheren
Messungen zur Pflicht gemacht, obwohl sie dem Hauptzweck untergeordnet
bleiben musste. Die Zahl der bei jenen Messungen bestimmten Punkte beträgt
schon über 500.\quad\mbox{.\ .\ .\ .\ .\ .}

Diese Angabe der Lage einer großen Zahl fester Punkte in Zahlen (also wie
weit nördlich oder südlich, westlich oder östlich von einem beliebigen
Ausgangspunkt, z.~B. der Göttinger Sternwarte), \textls[120]{bis auf wenige
Fuß genau}, muss in topographischer Hinsicht als Hauptertrag der Arbeiten
betrachtet werden. Sie behält auf Jahrhunderte ihren Wert, da die Mehrzahl der
Punkte bestehen bleibt, auch wenn im Laufe der Zeit einige verloren gehen.
Die dadurch etwa entstehenden Veränderungen lassen sich leicht ergänzen.
Sie bildet eine sichere Grundlage für alle Detailaufnahmen: Alle
Unsicherheiten, die Aufnahmen ohne solche festen Anhaltspunkte erschweren,
entstellen und ihre Vereinigung zu einem fehlerfreien Ganzen unmöglich
machen, fallen dabei ganz weg. Nachlässige Arbeiter unterliegen dadurch
einer strengen und unausweichlichen Kontrolle. Jede Messtischplatte wird
unabhängig von der anderen bearbeitet, sodass sich kein Fehler auf andere
Blätter fortpflanzt. Schließlich fügen sich alle einzelnen Blätter von selbst
zu einem genau orientierten und überall zusammenpassenden Ganzen. Es ist
einleuchtend, dass die hohen Kosten, die Detailaufnahmen von bedeutendem
Umfang immer verursachen, durch ein solches sicheres Vorgehen in hohem Maße
vermindert werden müssen. Doch ist es nicht allein dieses sichere Vorgehen,
\par\vfill\noindent\rule{0.25\linewidth}{0.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}*) Die im laufenden Jahr 1827 erforderlichen Kosten bleiben hierbei außer Betracht, da ihr Gegenstand zum rein astronomischen Teil der Gradmessung gehört.\par}
\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 415}\par\medskip
\noindent das die Arbeit beschleunigt. In dieser Hinsicht ist es auch sehr wichtig,
dass der Gebrauch der Messkette dadurch fast ganz überflüssig und nur
ausnahmsweise nötig wird, da die Triangulation die Grundlinien bereits von
selbst liefert, und zwar mit einer Genauigkeit, die die gewöhnliche Kette
gar nicht erreichen könnte.

Aber auch dort, wo bereits Detailaufnahmen vorliegen, wie bei den meisten
Ämtern des früheren Bestands des Königreichs, bieten die festen Punkte ein
Mittel, die beim Zusammensetzen entstandenen Fehler zu berichtigen. So lassen
sich selbst Karten, die auf unvollkommenen Aufnahmemethoden beruhen, wenn
sie sonst im Detail gut sind, zu Darstellungen umarbeiten, die auch höheren
Anforderungen genügen können.

Was demnach die Maßnahmen betrifft, um die Triangulationen für die
Vervollkommnung der Geographie möglichst nützlich zu machen, so sind die
bereits ausgeführten Messungen von denen zu unterscheiden, die künftig
eventuell auf andere Landesteile ausgedehnt werden.

Bei letzteren wird die genaue Lagebestimmung einer möglichst großen Zahl
fester Punkte gleich als Hauptzweck berücksichtigt werden müssen.

Bei den bereits ausgeführten Messungen hingegen ist diese Rücksicht
allerdings nur als untergeordnet betrachtet worden. Da ich sie jedoch, wie
schon erwähnt, stets im Auge behalten habe, soweit dies ohne Beeinträchtigung
der Hauptaufgabe möglich war, müssen hinsichtlich des Ergebnisses hier
erneut die nördlichen von den südlichen Gegenden unterschieden werden.

In der nördlichen (größeren) Hälfte, d.~h. etwa von der Stadt Hildesheim bis
zum Meer, also im flachen Teil des Landes, ist der Ertrag in der genannten
Hinsicht so reich gewesen, dass wenig oder nichts zu wünschen übrig bleibt.\quad\mbox{.\ .\ .\ .\ .\ .}

Im südlichsten Teil des Königreichs hingegen ist die Zahl der genau
bestimmten Kirchtürme viel kleiner, da teils wegen der Größe der Dreiecke,
teils wegen der gebirgigen Beschaffenheit des Landes nur wenige Türme von
mehr als einem Hauptdreieckspunkt aus zugleich sichtbar waren. Für die
Vervollkommnung der Geographie des Königreichs und insbesondere, um einer
Detailaufnahme der südlichen Teile des Hildesheimschen und des Eichsfeldes
ähnlich sichere Grundlagen zu verschaffen, wäre es daher \mbox{aller-}
\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 416}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\noindent dings wichtig, die großen südlichen Dreiecke noch in mehrere kleinere
zu unterteilen und durch Messungen an neu eingefügten Standpunkten sichere
und ausreichende Grundlagen für jene Aufnahmen zu gewinnen. Die Kosten \textls[120]{dieser}
Arbeiten habe ich bei der obigen Schätzung nicht berücksichtigen können:
Ihre Veranschlagung wäre fast noch schwieriger, aber auf jeden Fall können
sie im Vergleich zu den Kosten neuer großer Triangulationen in den noch
nicht erfassten Landesteilen nur gering sein.

Dass es übrigens in Zukunft wünschenswert sein wird, die Ergebnisse zur Lage
aller genau bestimmten Punkte, sobald sie ein geschlossenes Ganzes bilden,
\textls[120]{öffentlich} bekannt zu machen, brauche ich nicht zu bemerken.
Für den eigentlich rein wissenschaftlichen Teil der bisherigen Messungen
versteht sich dies ohnehin von selbst.\quad\mbox{.\ .\ .\ .\ .\ .}

\bigskip
\begin{center}
[Aus dem Bericht vom 26.~Juni 1828, »die Fortsetzung der Gradmessungs-\par
arbeiten betreffend.«]
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Da die Detailaufnahme der noch nicht vermessenen Landesteile
auf den trigonometrischen Arbeiten aufbauen soll und beide Aufgaben
hinsichtlich der einzusetzenden Geldmittel voneinander abhängen werden,
war zunächst ein ungefährer Überschlag der Gesamtkosten erforderlich. Nach
einer mir vom Geheimen Kabinettsrat \textsc{Hoppenstedt} mitgeteilten Notiz
würde der Flächeninhalt der im Detail aufzunehmenden Landesteile etwa 144
Quadratmeilen betragen. Die Kosten der Detailaufnahme durch Generalstabsoffiziere
werden auf 200---250 Taler für jede Quadratmeile geschätzt, wozu noch etwa
21 Taler für die Anfertigung von 4 Exemplaren der Karte hinzuzurechnen wären.
Würden also insgesamt 250 Taler je Quadratmeile angesetzt, so würden diese
Kosten etwa 36000 Taler und folglich einschließlich der Triangulationskosten
in den von der Gradmessung noch nicht erfassten Landesteilen gegen 50000 Taler
betragen. Hinzuzurechnen wären wohl noch ein oder ein paar Tausend Taler für
die Arbeiten, die nötig sein werden, um innerhalb der großen südlichen
Dreiecke der Gradmessung eine hinreichend große Anzahl
\par
\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 417}\par\medskip
\noindent fester Punkte für die Detailaufnahme festzulegen, worüber ich mich
bereits früher in der im November vorigen Jahres eingereichten Eingabe
ausführlicher geäußert habe. Wenn daher für diese Aufgaben jährlich
tatsächlich 5000 Taler eingesetzt werden können (was außer von den Geldmitteln
auch von der ständigen Verfügbarkeit des Personals abhängen wird), wäre bis
zum vollständigen Abschluss ungefähr ein Zeitraum von 10 Jahren erforderlich.

Nach einem von mir selbst früher angestellten, wenn auch vielleicht weniger
zuverlässigen Überschlag wäre der Flächeninhalt der im Detail aufzunehmenden
Landesteile 173 Quadratmeilen. Danach würde der veranschlagte Kostenaufwand
etwa 7000 Taler höher ausfallen und die Arbeit 1 bis 2 Jahre länger dauern.
Ebenso wäre, wenn die festgesetzten 5000 Taler nur als jeweilige Obergrenze
und nicht als Betrag zu betrachten sind, der tatsächlich jedes Jahr oder im
Durchschnitt einzusetzen ist, eine entsprechende Verlängerung der Dauer des
gesamten Vorhabens die Folge.

Was die Verteilung der trigonometrischen Arbeiten auf die einzelnen Jahre
betrifft, so dürfte es, um diese Arbeiten als Grundlage der Detailaufnahme
schneller abschließen zu können, ratsam sein, anfangs den größeren Teil der
Geldmittel für sie und den kleineren für die Detailaufnahme einzusetzen,
vielleicht im Verhältnis von \GaussIXMathCopy{2/3}{\(\frac{2}{3}\)} zu \GaussIXMathCopy{1/3}{\(\frac{1}{3}\)}. Für letztere
wäre dann in den späteren Jahren, wenn überall eine sichere Grundlage
vorhanden ist, wenn die Arbeiter nach und nach immer geübter sind und wenn
die Geldmittel allein dafür eingesetzt werden können, ein umso rascherer
Fortschritt gewiss. Was die Reihenfolge der trigonometrischen Arbeiten angeht,
besteht beim gegenwärtigen Stand der Dinge kein weiterer Grund, eine Arbeit
der anderen vorzuziehen, als dass darauf geachtet werden muss, die
gleichzeitige Detailaufnahme stets mit genügend zuverlässig bestimmten
Punkten zu versorgen, damit sie niemals aus Mangel an solchen Punkten ins
Stocken zu geraten droht. Eine genauere Festlegung dürfte
\textls[120]{für den Augenblick} teils undurchführbar, teils unnötig, teils nicht
einmal ratsam sein, weil ein gewisser Grad an Freiheit, das den jeweiligen
Umständen nach Zweckmäßigste zu bearbeiten, einem rascheren und besseren
Fortschritt nur förderlich sein kann.
\par\noindent\mbox{.\ .\ .\ .\ .\ .}\par
\medskip\noindent\hspace*{0.03\linewidth}{\footnotesize IX.}\hfill\makebox[0.18\linewidth][l]{53}\par

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 418}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\begin{center}
Historischer Bericht\\
über die von Hofrat \textsc{Gauss} teils ausgeführten, teils geleiteten\\
Messungen im Königreich Hannover.
\end{center}

\par\noindent\hspace*{\parindent}Die verschiedenen Vermessungsarbeiten, über die ich hier einen kurzen historischen Bericht zu geben habe, sind zwar eng miteinander verknüpft, haben aber unterschiedliche Zwecke und einen unterschiedlichen Charakter. Am übersichtlichsten ist es, sie in der zeitlichen Reihenfolge der Aufträge zu ordnen, aufgrund deren ich sie übernommen habe.

\par\medskip
\begin{center}
I.\quad Die hannoversche Gradmessung.
\end{center}

\par\noindent\hspace*{\parindent}Durch einen Erlass vom 30. Juni 1820 wurde ich beauftragt, eine Gradmessung durch das Königreich Hannover auszuführen, als Erweiterung oder Fortsetzung einer ähnlichen Arbeit, die kurz zuvor in den dänischen Gebieten begonnen worden war. Unter dieser Bezeichnung versteht man die teils astronomischen, teils trigonometrischen Arbeiten, mit denen die Größe eines Meridiangrades in einem bekannten Längenmaß (Fuß, Toise usw.) bestimmt wird. Dazu wählt man zwei hinreichend weit voneinander entfernte Punkte auf demselben Meridian, bestimmt die Länge des zwischen ihnen liegenden Bogens in Fuß usw. durch ein zwischen ihnen angelegtes Dreiecksnetz und ermittelt durch astronomische Beobachtungen an den Endpunkten die Anzahl der Grade, Minuten und Sekunden, die diesem Bogen entsprechen. Daraus schließt man dann auf die Länge eines Grades.

\par\noindent\hspace*{\parindent}Daraus geht hervor, dass eine Gradmessung \textls[120]{als solche} nur den rein wissenschaftlichen Zweck hat, zur mathematischen Kenntnis der Verhältnisse des Erdsphäroids beizutragen. Diese erfordert nach den Ansprüchen des Jahrhunderts eine viel größere Genauigkeit und eine viel größere Zahl von Gradmessungen, als früher genügen mussten. Ferner geht daraus hervor, dass eine Gradmessung aus zwei sehr verschiedenartigen Teilen besteht, einem trigonometrischen und einem astronomischen. Ohne hier weiter ins Einzelne zu gehen, will ich nur bemerken, dass ich den trigonometrischen Teil (der 25 Hauptdreiecke von Göttingen bis Hamburg umfasst) in den Jahren 1821, 1822, 1823 und den astronomischen im Jahr 1827

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 419}\par\medskip

\noindent ganz abgeschlossen habe und dass der letztere sowie die Endergebnisse in einem 1828 von mir herausgegebenen Werk »Bestimmung des Breitenunterschiedes zwischen den Sternwarten von Göttingen und Altona durch Beobachtungen am \textsc{Ramsden}schen Zenithsector« bekannt gemacht worden sind. Die Sternwarten von Göttingen und Altona, die durch ein einzigartiges Spiel des Zufalls genau auf demselben Meridian liegen, sind nämlich die Endpunkte des gemessenen Meridianbogens, dessen gesamte Krümmung etwas mehr als zwei Grad beträgt.

\begin{center}
II.\quad Trigonometrische Verbindung der Gradmessungsdreiecke mit den\\
Dreiecken der königlich niederländischen Vermessungen.
\end{center}

\par\noindent\hspace*{\parindent}Der unmittelbare wissenschaftliche Zweck dieser mir durch Erlass vom 8. März 1824 aufgetragenen Erweiterung der trigonometrischen Arbeiten war es, die hannoversche Gradmessung mit der französischen und der englischen zu verbinden. Diese beiden sind bekanntlich miteinander verbunden, und an die französischen Dreiecke schließen sich die mit großer Sorgfalt gemessenen Dreiecke in den Niederlanden an. In der Zeit, als Ostfriesland mit Holland vereinigt war, waren sie bis an die östliche Grenze dieses Fürstentums, weiter südlich dagegen bis nach Bentheim fortgeführt worden. Ich hatte also die Wahl zwischen zwei Wegen, auf denen sich der angestrebte Zweck erreichen ließ, nämlich entweder von den nördlichsten Dreiecken der Gradmessung über Bremen nach Jever oder von den mittleren durch Westfalen nach Bentheim. Der erste Weg wurde unter anderem deshalb vorgezogen, weil sich dadurch zugleich eine Verbindung mit der Nordsee und damit die Bestimmung der absoluten Höhen aller Dreieckspunkte über dem Meeresspiegel erreichen ließ. Diese Dreiecksmessung habe ich in den Jahren 1824 und 1825 ausgeführt und damit die Zahl aller Hauptdreiecke auf 38[\textsuperscript{*})] gebracht.

\par\medskip
\par\noindent\hspace*{\parindent}Zu diesen trigonometrischen Messungen von 1821---1825 habe ich noch einige Bemerkungen hinzuzufügen, da sie sich in mehrerer Hinsicht von ähnlichen Arbeiten unterscheiden, die früher in anderen Ländern ausgeführt wurden.

\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) Die Anzahl der unabhängigen Dreiecke der Gradmessung zwischen Göttingen und Hamburg beträgt 21, die Anzahl aller unabhängigen Dreiecke der Gradmessung und ihrer Fortsetzung nach Jever (ohne das Dreieck Hohehagen-Brocken-Inselsberg) 42. Vgl. S. 297.]\par}

\par\smallskip\noindent\hfill{\footnotesize 53\textsuperscript{*}}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 420}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\par\noindent\hspace*{\parindent}1) Durch die Anwendung der von mir zuerst eingeführten \textls[120]{Heliotrope} wurden besondere Signaltürme entbehrlich, Dreiecke von einer früher nicht praktikablen Größe möglich und eine ohne dieses Hilfsmittel unerreichbare Genauigkeit der Messungen erreichbar.

\par\noindent\hspace*{\parindent}2) Bei der Ausführung der Messungen habe ich mich nicht auf das für den unmittelbaren Zweck Erforderliche beschränkt (das, wie bereits erwähnt, zunächst nur einem wissenschaftlichen Ziel diente). Ich habe zugleich versucht, die Messungen für die Geografie des Landes so nutzbar wie möglich zu machen, ohne den unmittelbaren Zweck zu beeinträchtigen. Daher sind auch die meisten Türme im Bereich der Dreieckspunkte sehr genau festgelegt, und zwar sowohl die der Städte im Verlauf der Dreieckskette, wie Göttingen, Hildesheim, Wolfenbüttel, Braunschweig, Hannover, Celle, Lüneburg, Harburg, Hamburg, Buxtehude, Stade, Verden, Bremen, Oldenburg, Varel, Jever, als auch die vieler hundert kleinerer Ortschaften. Das zeigen die Übersichtskarten, die meinen Berichten über die Arbeiten des jeweiligen Jahres beigefügt sind. Damit sind feste Anhaltspunkte und Grundlagen für alle später in den betreffenden Landstrichen vorzunehmenden Detailaufnahmen gewonnen, und diese Bestimmungen erhalten dadurch einen bleibenden Wert.

\par\noindent\hspace*{\parindent}3) Schließlich habe ich diese Ergebnisse mit einem eigenen Verfahren in eine Form gebracht, die für die eben genannte weitere Nutzung wesentliche Vorteile bietet.

\begin{center}
III.\quad Trigonometrische Vermessung der Landesteile,\\
die von den Messungen 1821---1825 nicht erfasst wurden.
\end{center}

\par\noindent\hspace*{\parindent}Die in den Jahren 1821---1825 ausgeführten Arbeiten umfassten, obwohl sie zunächst nicht für diesen Zweck bestimmt waren, eine wirkliche trigonometrische Vermessung eines sehr beträchtlichen Teils des Königreichs Hannover. Die allgemein anerkannten Vorteile einer genauen trigonometrischen Landesvermessung ließen es wünschenswert erscheinen, darüber hinauszugehen. Durch Erlass vom 28. April 1828[\textsuperscript{*})] erhielt ich den Auftrag, die Ausdehnung der trigonometrischen Vermessung auf alle von den früheren Arbeiten noch nicht erfassten Landesteile zu leiten.

\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) Der im Gauss-Archiv befindliche Erlass ist auf den 14. April datiert.]\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 421}\par\medskip

\par\noindent\hspace*{\parindent}Gleichzeitig wurde eine Detailaufnahme angeordnet. Sie sollte alle Landesteile umfassen, die in der in den achtziger Jahren des vorigen Jahrhunderts ausgeführten Messtischaufnahme des ehemaligen Kurfürstentums Hannover noch nicht enthalten waren. Mit der unmittelbaren Leitung dieser Detailaufnahme wurde Oberst \textsc{Prott} beauftragt. Diese Arbeit steht insofern in direkter Verbindung mit der trigonometrischen Vermessung, als deren Ergebnisse die Grundlage und feste Anhaltspunkte für die Messtischarbeiten liefern. Wie sehr die Messtischarbeiten auf diese Weise an Leichtigkeit und Sicherheit gewinnen, hatte sich bereits ein Jahr zuvor bei einigen vorläufigen Detailaufnahmen im Hildesheimer Gebiet gezeigt, obwohl die Arbeiten damals von Offizieren ausgeführt wurden, denen diese Methode zuvor fremd gewesen war.

\par\noindent\hspace*{\parindent}Was ich hier über die unter meine Leitung gestellte trigonometrische Vermessung zu sagen habe, betrifft das beteiligte Personal, den Umfang der bisher abgeschlossenen und schließlich die noch ausstehenden Messungen.

\begin{center}
A.\quad Das Personal.
\end{center}

\par\noindent\hspace*{\parindent}Für eine trigonometrische Vermessung sind zwei ganz verschiedenartige Arbeiten erforderlich, nämlich die Ausführung der Messungen an den betreffenden Orten im Feld und ihre Verarbeitung zu Ergebnissen durch Kombination und Berechnung am Schreibtisch. Den zweiten Teil der Arbeit habe ich bisher ganz selbst übernommen. Den ersten habe ich den Artillerieoffizieren übertragen, die mir in den Jahren 1821---1825 als Gehilfen zur Seite standen und dabei Gelegenheit hatten, sich sowohl mit der Handhabung der Instrumente als auch mit dem Geist und den Besonderheiten meines Verfahrens vertraut zu machen. Diese Offiziere waren Hauptmann \textsc{Müller}, der damalige Premierleutnant \textsc{Hartmann} und mein ältester Sohn, gegenwärtig Premierleutnant im Artillerieregiment. Leutnant \textsc{Hartmann}, der 1831 den Militärdienst verließ, um eine Stelle an der höheren Gewerbeschule in Hannover anzutreten, und den Titularrang eines Hauptmanns hatte, starb im Jahr 1834.

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 422}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\begin{center}
B.\quad Bisher abgeschlossene Hauptdreiecksmessungen.
\end{center}

\par\noindent\hspace*{\parindent}Hätten sich die genannten drei Offiziere jedes Jahr während der ganzen geeigneten Jahreszeit ununterbrochen und ausschließlich dieser Arbeit widmen können, so wäre sie längst abgeschlossen. Verschiedene Hindernisse, die sich teils aus den Dienstverhältnissen der Offiziere, teils aus anderen äußeren Umständen ergaben, führten aber dazu, dass sie in manchen Jahren nur kürzere Zeit, in anderen gar nicht daran arbeiten konnten. Zu dem bereits erwähnten Tod des Hauptmanns \textsc{Hartmann} kam noch hinzu, dass die fortschreitende Detailaufnahme weiterhin besondere Vorbereitungsmessungen erforderte, vor allem in Gegenden, in denen die Kirchtürme weiter verstreut liegen. Dafür konnte jeweils nur einer der genannten Offiziere eingesetzt werden, dessen Zeit dann der Hauptarbeit entzogen wurde. Es folgt eine kurze Übersicht über das bisher in den einzelnen Jahren Geleistete.

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1828}wurde die Arbeit im Spätsommer begonnen. Hauptmann \textsc{Müller} und Leutnant \textsc{Gauss} schlossen die trigonometrische Vermessung des Eichsfelds größtenteils ab, während Leutnant \textsc{Hartmann} im Amt Hunnesrück und in einem Teil des Hildesheimer Gebiets Vorbereitungsmessungen für die Detailaufnahme vornahm.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1829.}\enspace Leutnant \textsc{Gauss} nahm zunächst einige Ergänzungsmessungen im Eichsfeld vor. Den größten Teil des Jahres widmete er jedoch der Triangulation in Westfalen, wo er von der Weser bis Bentheim ein Dreieckssystem ausführte. Hauptmann \textsc{Müller} hatte sich nur kurz an dieser Arbeit beteiligen können, da er bald nach Beginn wegen anderer Aufträge von der Vermessung abberufen wurde. Leutnant \textsc{Hartmann} nahm in diesem Jahr Vorbereitungsmessungen für die Detailaufnahme vor, zuerst im Hildesheimer Gebiet, danach in den Ämtern Uchte, Freudenberg und Auburg.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1830.}\enspace Trigonometrische Vermessung des östlichen Teils des Lüneburger Gebiets durch Hauptmann \textsc{Müller} und Leutnant \textsc{Gauss}. Weitere Fortführung der im Vorjahr durch Westfalen gemessenen Dreieckskette bis Ostfriesland durch Leutnant \textsc{Hartmann}.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1831}konnte den Arbeiten nur kurze Zeit gewidmet werden. Leutnant \textsc{Gauss}\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 423}\par\medskip

{\leftskip=.075\linewidth\noindent schloss die Messungen im Lüneburger Gebiet ab, Leutnant \textsc{Hartmann} die in Ostfriesland. Hauptmann \textsc{Müller} war gar nicht beteiligt.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1832}fielen die Messungen ganz aus.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1833.}\enspace Triangulation des Landstrichs längs der Weser von der Gegend um Nienburg bis Holzminden durch Hauptmann \textsc{Müller} und Leutnant \textsc{Gauss}. Triangulation des Harzes durch Hauptmann \textsc{Hartmann}.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1834}konnte allein Leutnant \textsc{Gauss} den Arbeiten eine, wenn auch sehr kurze, Zeit widmen, teils für Vorbereitungsmessungen zur Detailaufnahme im Osnabrücker Gebiet, teils zur Ergänzung der Messungen des Vorjahres an der Weser.\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1835.}\enspace Auch in diesem Jahr konnte sich nur Leutnant \textsc{Gauss} für kurze Zeit weiteren Vorbereitungsmessungen im Osnabrücker Gebiet widmen, diesmal mit Unterstützung von Dr. \textsc{Goldschmidt}, Observator an der Göttinger Sternwarte.\par}

{\leftskip=.075\linewidth\noindent In den beiden folgenden Jahren konnte sich allein Hauptmann \textsc{Müller} den Messungen widmen, und zwar\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1836}der Triangulation des Landstrichs an der Oberweser zwischen Uslar, Göttingen und Münden,\par}

{\hangindent=.075\linewidth\hangafter=1\noindent\makebox[.075\linewidth][l]{1837}weiteren Vorbereitungen für die Detailaufnahme im Osnabrücker Gebiet.\par}

{\leftskip=.075\linewidth\noindent Außerdem erkundete Hauptmann \textsc{Müller} in diesem Jahr vorläufig die Allergegend für ihre künftige trigonometrische Vermessung.\par}

\begin{center}
C.\quad Noch ausstehende Hauptdreiecksmessungen.
\end{center}

\par\noindent\hspace*{\parindent}Die bisher aufgezählten trigonometrischen Vermessungen hängen alle miteinander zusammen. Um das \textls[120]{ganze} Königreich zu erfassen und ein im Wesentlichen vollständiges Ganzes zu bilden, fehlt nur noch die trigonometrische Vermessung zweier größerer Landesteile, nämlich erstens der Gegend rechts und links der Aller und zweitens des nördlichen Teils des Bremer Gebiets. Im ersten Landesteil wurde, wie bereits erwähnt, eine vorläufige Erkundung durchgeführt.

\par\noindent\hspace*{\parindent}Bei Arbeiten dieser Art ist es unmöglich, den erforderlichen Zeit- und Kostenaufwand einigermaßen genau im Voraus zu bestimmen, da der schnellere oder langsamere Fortschritt von vielerlei Umständen abhängt, die teils im Voraus nicht

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 424}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\noindent genau bekannt, teils zufällig sind (z. B. besondere Schwierigkeiten des Geländes oder die Witterungsverhältnisse). Dennoch ist mit einiger Wahrscheinlichkeit anzunehmen, dass Hauptmann \textsc{Müller} die Messungen in zwei Sommern ganz oder doch größtenteils abschließen könnte, wenn er sich ausschließlich diesen Messungen widmen soll.

\par\medskip
\par\noindent\hspace*{\parindent}Die eigentlichen Endergebnisse der trigonometrischen Messungen selbst sind die \textls[120]{Zahlen}, die die Lage der bestimmten Objekte (größtenteils Kirchtürme) mit höchster Genauigkeit festlegen und daher einen bleibenden Wert behalten. Nach dem vollständigen Abschluss der Arbeit wird man sie ordnen und zur größeren Sicherheit in mehreren Abschriften hinterlegen können, davon etwa eine in der Sternwarte. Ob sie auch im Druck veröffentlicht werden sollen, wird dann von einer Entscheidung höherer Stelle abhängen. Ich möchte jedoch nicht unerwähnt lassen, dass die \textsc{Papen}sche Karte des Königreichs, die den vollkommensten Arbeiten dieser Art in jeder Hinsicht gleichkommt und von der bereits 22 Blätter (also ein Drittel des Ganzen) erschienen sind, ihre Genauigkeit diesen Ergebnissen verdankt. Leutnant \textsc{Gauss}, der die Gradeinteilung und die genaue Eintragung aller Grundpositionen für diese Karte übernommen hat, stehen für diesen Zweck alle bisherigen Ergebnisse zur Verfügung.

\par\medskip
\par\noindent\hspace*{\parindent}Abschließend möchte ich noch etwas über die Vorbereitungsmessungen für die Detailaufnahme hinzufügen. Ihr Abschluss lässt sich deshalb gar nicht im Voraus bestimmen, weil sie der Natur der Sache nach notwendig noch beinahe ebenso lange dauern müssen wie die Detailaufnahme selbst. Denn in Gegenden, in denen die durch die Hauptdreiecksmessungen bestimmten Kirchtürme zu weit auseinanderliegen und nicht zahlreich genug sind, um für jedes Messtischblatt genügend feste Anhaltspunkte zu liefern, müssen besondere Signalpfähle gesetzt und ihre Standorte durch kleinere Dreiecke bestimmt werden. Solche Signalpfähle lassen sich aber nicht so zuverlässig schützen, dass man mit Sicherheit damit rechnen könnte, dass sie viele Jahre bestehen bleiben. Da nun zwar nicht unbedingt durch den Verlust eines einzelnen Signalpfahls hier oder dort, wohl aber

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 425}\par\medskip

\noindent durch das Verschwinden mehrerer vor ihrer Benutzung für die Messtischaufnahme die ganze für ihre Bestimmung aufgewandte Arbeit verloren wäre, dürfen solche Vorbereitungsarbeiten immer erst höchstens ein Jahr oder ein paar Jahre vor der Detailaufnahme der betreffenden Gegend durchgeführt werden.

\par\noindent\hspace*{\parindent}Im Übrigen ist die Detailaufnahme selbst im Hildesheimer Gebiet, im Eichsfeld, im Amt Hunnesrück sowie in den Ämtern Freudenberg, Uchte und Auburg abgeschlossen. Im Fürstentum Osnabrück ist sie bereits recht weit fortgeschritten. Einen genaueren und vollständigen Bericht darüber wird aber nur Oberst \textsc{Prott} geben können, in dessen Zuständigkeitsbereich diese Arbeit fällt.

\par\noindent\hspace*{\parindent}Göttingen, 8. Februar 1838.

\par\medskip
\begin{center}
[Aus dem Bericht vom 5. Juli 1840 »über die trigonometrischen\\
Vermessungen« im Jahr 1839.]
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Bei der Beurteilung der Dreieckssysteme darf man nicht übersehen, dass ursprünglich keine allgemeine Landesvermessung beabsichtigt war, sondern zunächst nur eine Gradmessung von Göttingen bis Holstein und danach zunächst eine Erweiterung des Dreieckssystems zum Anschluss an die \textsc{Krayenhoff}schen Dreiecke bis Ostfriesland. Entsprechend \textls[120]{diesen} Zwecken wurden die von mir selbst 1821---1825 gemessenen Dreiecke vom Inselsberg bis Jever \mbox{ausgewählt.\enspace\mbox{.\ .\ .\ .}}\quad Die übrigen, die später hinzukamen, erscheinen als Abzweigungen jener Hauptdreiecke. Infolge dieser Entstehungsweise erscheint das Ganze nicht überall in dem Maße als ein abgerundetes Ganzes aus einem Guss, wie es der Fall gewesen wäre, wenn man dies von Anfang an hätte berücksichtigen müssen. Der eigentliche Zweck, nämlich die genaue Festlegung der wichtigsten dafür geeigneten Punkte im ganzen Land, ist deshalb aber nicht weniger gut \mbox{erreicht.\enspace\mbox{.\ .\ .\ .\ .\ .}}

\par\medskip
\begin{center}
[Aus einem Bericht, Dezember 1844, »über die im Jahre 1844 ausgeführten\\
trigonometrischen Messungen.«]
\end{center}

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Ich erlaube mir, noch einige Worte zu allen Messungen der vergangenen Jahre hinzuzufügen.

\par\smallskip\noindent\hspace*{.03\linewidth}{\footnotesize IX.}\hfill{\footnotesize 54}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 426}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip

\par\noindent\hspace*{\parindent}\mbox{.\ .\ .\ .\ .\ .}\quad Die Ergebnisse [d. h. die Koordinaten] wurden nach der Verarbeitung der Messungen jedes Jahr in Verzeichnisse eingetragen. Es gibt sechzehn solcher Teilverzeichnisse, die zusammen etwas mehr als 3000 Bestimmungen enthalten. Die Zahl der Punkte selbst dürfte jedoch um etwa ein Siebtel kleiner sein, da viele Punkte, die in einem späteren Jahr nach dem Hinzukommen neuer Daten genauer oder zuverlässiger bestimmt werden konnten, in mehr als einem Verzeichnis vorkommen. Im ganzen Königreich dürften nur wenige Kirchtürme unbestimmt geblieben sein.

\par\noindent\hspace*{\parindent}Dass diese Verzeichnisse die Grundlage aller seit 16 oder 17 Jahren vorgenommenen Detailaufnahmen und der \textsc{Papen}schen Karten waren, braucht hier nicht weiter ausgeführt zu werden. Von großer Bedeutung ist aber, dass diese Zahlen, die ihren Wert behalten, solange die Gegenstände bestehen, nicht verloren gehen können. Die erwähnten Verzeichnisse werden in der Sternwarte aufbewahrt. Abschriften besitzt auch Leutnant \textsc{Gauss}, der alle Stammpunkte in die \textsc{Papen}schen Karten eingetragen hat. Zur größeren Sicherheit und zur leichteren Benutzung habe ich jetzt begonnen, die Teilverzeichnisse zu einem einzigen zusammenzufassen, das demnach etwa 2600 Punkte enthalten wird.

\par\noindent\hspace*{\parindent}Später könnte es vielleicht für ratsam gehalten werden, dieses Verzeichnis oder einen Auszug daraus im Druck zu veröffentlichen. Für den Augenblick würde ich das aber aus mehreren Gründen noch für verfrüht halten.

\par\noindent\hspace*{\parindent}Erstens, weil sich eine \textls[120]{wissenschaftlich} ausreichende Darstellung der Bedeutung und der vielseitigen Verwendung dieser Zahlen nur nach und nach zusammen mit der Entwicklung meiner eigenen mathematischen Theorien geben lässt, die ich in einer Reihe einzelner Abhandlungen (etwa drei oder vier) vorlegen möchte. Die erste davon ist bereits als Teil des demnächst erscheinenden Bandes der Denkschriften der hiesigen Sozietät der Wissenschaften abgedruckt[\textsuperscript{*})] und auch einzeln in den Buchhandel gebracht worden. Die anderen werde ich nach und nach so bald wie möglich folgen lassen.

\par\noindent\hspace*{\parindent}Zweitens, weil die Zahlen des Verzeichnisses, obwohl sie für jede praktische Verwendung hinreichend, ja mehr als hinreichend genau sind, doch für die den strengsten

\par\smallskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) Untersuchungen über Gegenstände der höhern Geodäsie. Erste Abhandlung. Der Königl. Societät überreicht am 23. October 1843. Band IV, S. 259/300.]\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 427}\par\medskip

\noindent theoretischen Anforderungen entsprechende Zusammenführung der verschiedenen Messungen zu einem System noch eine gewisse, wenn auch für sich genommen sehr geringe, Verfeinerung und Nachbesserung zulassen.

\par\noindent\hspace*{\parindent}Drittens, weil ich die Lage der wichtigsten Punkte, insbesondere der Kirchtürme in Städten, neben der Angabe in Koordinaten gern auch in einer anderen Form angeben möchte, nämlich nach der geografischen Breite und Länge. Diese stets mit einem beträchtlichen Zeitaufwand verbundene Umrechnung wird sich erst nach und nach durchführen \mbox{lassen.\quad\mbox{.\ .\ .\ .\ .\ .}}

\par\medskip
\begin{center}
[3.]\\
{\large Hauptdreieckspunkte der hannoverschen Messungen.}
\end{center}

\par\smallskip
{\centering
\setlength{\tabcolsep}{0pt}
\GaussNewcommand{\GaussIXCoordinate}[7]{%
  \makebox[\linewidth][c]{%
    \makebox[1.8em][r]{\(#1\)\makebox[0pt][l]{\(\vphantom{0}#5\)}}%
    \hspace{.2em}\makebox[1.35em][r]{\(#2\)\makebox[0pt][l]{\(\vphantom{0}#6\)}}%
    \hspace{.2em}\makebox[1.55em][r]{\(#3\)\makebox[0pt][l]{\(\vphantom{0}#7\)}}%
    \( {,}#4 \)%
  }%
}
\begin{tabular}{@{\vrule width .8pt}p{.34\linewidth}|p{.23\linewidth}|p{.27\linewidth}@{\vrule width .8pt}}
\noalign{\hrule height .8pt}
\rule[-1.0\baselineskip]{0pt}{2.6\baselineskip}\makebox[\linewidth][c]{Dreieckspunkt} &
\makebox[\linewidth][c]{Breite} &
\makebox[\linewidth][c]{Länge v.\ Gött.\ Merid.} \\
\hline
\multicolumn{1}{@{\vrule width .8pt}c|}{\rule{0pt}{.45\baselineskip}} &
& \\
\hspace*{.6em}Inselsberg, hess. Dr.-P. & \GaussIXCoordinate{50}{51}{8}{619}{^{0}}{^{\prime}}{^{\prime\prime}} & \GaussIXCoordinate{-0}{31}{24}{311}{^{0}}{^{\prime}}{^{\prime\prime}} \\
\hspace*{.6em}Hohehagen & \GaussIXCoordinate{51}{28}{31}{234}{}{}{} & \GaussIXCoordinate{+0}{10}{45}{143}{}{}{} \\
\hspace*{.6em}Sternwarte in Göttingen & \GaussIXCoordinate{51}{31}{48}{028}{}{}{} & \makebox[\linewidth][c]{\(0\)} \\
\hspace*{.6em}Meridianzeichen & \GaussIXCoordinate{51}{34}{30}{309}{}{}{} & \GaussIXCoordinate{-0}{0}{0}{007}{}{}{} \\
\hspace*{.6em}Brocken & \GaussIXCoordinate{51}{48}{1}{849}{}{}{} & \GaussIXCoordinate{-0}{40}{23}{071}{}{}{} \\
\hspace*{.6em}Hils & \GaussIXCoordinate{51}{53}{53}{000}{}{}{} & \GaussIXCoordinate{+0}{6}{41}{152}{}{}{} \\
\hspace*{.6em}Lichtenberg & \GaussIXCoordinate{52}{7}{22}{020}{}{}{} & \GaussIXCoordinate{-0}{20}{33}{348}{}{}{} \\
\hspace*{.6em}Deister & \GaussIXCoordinate{52}{14}{5}{778}{}{}{} & \GaussIXCoordinate{+0}{20}{35}{702}{}{}{} \\
\hspace*{.6em}Garssen & \GaussIXCoordinate{52}{39}{40}{397}{}{}{} & \GaussIXCoordinate{-0}{12}{19}{154}{}{}{} \\
\hspace*{.6em}Scharnhorst & \GaussIXCoordinate{52}{43}{43}{000}{}{}{} & \GaussIXCoordinate{-0}{19}{1}{620}{}{}{} \\
\hspace*{.6em}Breithorn & \GaussIXCoordinate{52}{49}{45}{985}{}{}{} & \GaussIXCoordinate{-0}{19}{11}{230}{}{}{} \\
\hspace*{.6em}Falkenberg & \GaussIXCoordinate{52}{50}{52}{481}{}{}{} & \GaussIXCoordinate{+0}{4}{34}{858}{}{}{} \\
\hspace*{.6em}Hauselberg & \GaussIXCoordinate{52}{51}{36}{513}{}{}{} & \GaussIXCoordinate{-0}{14}{28}{226}{}{}{} \\
\hspace*{.6em}Elmhorst & \GaussIXCoordinate{52}{59}{42}{886}{}{}{} & \GaussIXCoordinate{+0}{18}{24}{543}{}{}{} \\
\hspace*{.6em}Steinberg & \GaussIXCoordinate{52}{59}{54}{987}{}{}{} & \GaussIXCoordinate{+0}{40}{7}{347}{}{}{} \\
\hspace*{.6em}Bottel & \GaussIXCoordinate{53}{2}{22}{919}{}{}{} & \GaussIXCoordinate{+0}{39}{22}{916}{}{}{} \\
\hspace*{.6em}Wulfsode & \GaussIXCoordinate{53}{4}{15}{113}{}{}{} & \GaussIXCoordinate{-0}{17}{48}{837}{}{}{} \\
\hspace*{.6em}Bremen, Ansgar.-Turm & \GaussIXCoordinate{53}{4}{48}{867}{}{}{} & \GaussIXCoordinate{-1}{8}{22}{781}{}{}{} \\
\multicolumn{1}{@{\vrule width .8pt}c|}{\rule{0pt}{.45\baselineskip}} &
& \\
\end{tabular}\par
}

\par\smallskip\noindent\hfill{\footnotesize 54\textsuperscript{*}}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 428}\hfill{\small\textbf{NACHLASS. ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\null\par\medskip
\begin{center}
\begingroup\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|rrr|rrrr|}
\hline
\multicolumn{1}{|c|}{Dreieckspunkt}&\multicolumn{3}{c|}{Breite}&\multicolumn{4}{c|}{Länge v. Gött. Merid.}\\\hline
Timpenberg&$53^\circ$&$7'$&$22''{,}103$&$-$&$0^\circ$&$19'$&$35''{,}387$\\
Nindorf&53&8&56,063&$-$&0&20&32,170\\
Bullerberg&53&9&47,220&$+$&0&31&45,928\\
Wilsede&53&10&9,647&$+$&0&0&11,329\\
Lüneburg, Mich.-Turm&53&15&4,641&$-$&0&27&29,462\\
Brüttendorf&53&15&57,245&$+$&0&40&42,934\\
Garlste&53&15&58,486&$+$&1&13&37,091\\
Zeven&53&17&55,135&$+$&0&39&43,446\\
Litberg&53&23&20,206&$+$&0&19&45,061\\
Varel&53&23&56,979&$+$&1&48&24,812\\
Brillit&53&24&47,035&$+$&0&57&0,384\\
Hamburg, Mich.-Turm&53&33&0,900&$-$&0&2&8,755\\
Bremerlehe&53&34&7,239&$+$&1&21&2,134\\
Jever&53&34&26,427&$+$&2&2&26,615\\
Langwarden&53&36&20,450&$+$&1&38&7,093\\
\end{tabular}\endgroup
\end{center}
\par\noindent\hspace*{\parindent}Die Angabe für die Göttinger Sternwarte bezieht sich auf den Theodolitstandpunkt. Er liegt im Meridian durch die Mitte der Achse des \textsc{Reichenbach}schen Meridiankreises, aber 5,507 m weiter nördlich.

\par\noindent\hspace*{\parindent}Die Breite der Achse des Meridiankreises ist aufgrund der in meiner »Bestimmung des Breitenunterschiedes u. s. w.« angeführten Beobachtungen $=51^\circ31'47''{,}85$ angenommen worden. Im Frühjahr 1828 habe ich neue, noch zahlreichere Beobachtungen angestellt. Ihre endgültige Berechnung kann erst erfolgen, wenn die Teilungsfehler der bestimmten Teilstriche, auf die sich die Beobachtungen bezogen, mit größter Genauigkeit bestimmt worden sind. Es lässt sich aber schon absehen, dass das Ergebnis höchstens um ein paar Zehntelbogensekunden vom obigen abweichen wird.

\par\noindent\hspace*{\parindent}Bei der Berechnung der obigen Breiten und Längen sind noch \textsc{Walbecks} Dimensionen der Erde zugrunde gelegt worden.
\begin{center}\rule{2.6cm}{0.4pt}\end{center}

\par\clearpage
\noindent\null\hfill{\small\textbf{BEMERKUNGEN. ZUR HANNOVERSCHEN TRIANGULATION.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 429}\par\medskip
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
\par\noindent\hspace*{\parindent}Der Plan zu dem von \textsc{Gauss} beabsichtigten Werk über die trigonometrischen Messungen in Hannover steht auf einem kleinen Blatt. Die Einleitung und der unvollendete erste Abschnitt dieses Werkes sind 2 Blättern entnommen, die in Buchform zusammengelegt waren. Es ist nicht ersichtlich, wann \textsc{Gauss} mit ihrer Ausarbeitung begonnen hat. Nach der Bemerkung über die kurhessischen Messungen oben auf S. 403 muss dies jedoch vor 1835 gewesen sein (denn in diesem Jahr wurden die Arbeiten für die kurhessische Triangulation, die seit dem Frühjahr 1824 eingestellt waren, wieder aufgenommen. \textsc{Gerling}, Beiträge zur Geographie Kurhessens etc. S. V und VIII). Von den Berichten an das hannoversche Kabinettsministerium sind die beiden ersten aus den Jahren 1820 und 1821 über die notwendigen Instrumente und die Vorarbeiten für die Gradmessung bereits (im Auszug) in Band IV, S. 485/486 und S. 487/489 abgedruckt. Insgesamt sind im Gauss-Archiv gegen 40 meist sehr umfangreiche und ausführliche Berichte über den Fortgang der Triangulationsarbeiten vorhanden, zum Teil mit Übersichtskarten. Auszüge aus einigen dieser Berichte, die sich auf den allgemeinen Teil der Triangulation beziehen, stehen unter [2]. Auch die Originalakten des amtlichen Schriftwechsels zur Gradmessung und zur Landesvermessung befinden sich im Gauss-Archiv. Einschließlich der Arbeitsberichte stammen etwa 90 Schriftstücke von \textsc{Gauss}' Hand.

\par\noindent\hspace*{\parindent}Im Jahr 1816 hatte \textsc{Schumacher} von König \textsc{Friedrich} VI. von Dänemark den Auftrag erhalten, eine Gradmessung auf dem Meridian von Skagen bis Lauenburg und auf dem Breitenkreis von Copenhagen bis zur Westküste Jütlands durchzuführen. Der zu messende Meridianbogen erstreckte sich über $4\frac12^\circ$. Die Fortsetzung dieses Bogens durch Hannover, wodurch er eine Länge von $6\frac12^\circ$ erreichen würde, regte \textsc{Schumacher} bei \textsc{Gauss} sofort an. \textsc{Gauss} interessierte sich zwar sehr für die »herrliche große Unternehmung«, glaubte aber bei der hannoverschen Regierung noch keine entsprechenden Wünsche äußern zu dürfen (vgl. S. 345), wohl weil der Bau seiner Sternwarte erst kurz zuvor abgeschlossen worden war und ihre Ausstattung noch Ausgaben erforderte. Da wandte sich \textsc{Schumacher} im Juli 1817 persönlich an den Minister \textsc{von Arnswaldt} in Hannover und erreichte, dass \textsc{Gauss} zunächst zu einem »Memoire« über die Fortsetzung der dänischen Breitengradmessung durch Hannover aufgefordert wurde. Als \textsc{Schumacher} 1818 seine südlichsten Dreiecke maß, bat er \textsc{Gauss}, in Lüneburg Anschlussmessungen vorzunehmen. Der dortige Michaelisthurm war von den dänischen Dreieckspunkten Hamburg (Michaelisthurm), Hohenhorn und Lauenburg aus sichtbar. \textsc{Gauss} hatte jedoch Bedenken, die Erlaubnis seiner Regierung einzuholen, weil über die Gradmessung in Hannover noch nichts beschlossen war. In einem Brief an \textsc{Schumacher} vom 12. August 1818 sagt er:

\par\noindent\hspace*{\parindent}»Schon im vergangenen Herbst, gleich nachdem ich Ihre Notizen erhalten hatte, habe ich ein Memoire über Ihre Gradmessung verfasst und die vielfältigen Vorteile, die ihre künftige Fortsetzung durch Hannover haben würde, so weit wie möglich hervorgehoben, sodass ich nun nichts mehr hinzuzufügen wüsste. Ich habe dieses Memoire eingesandt, aber bis heute ist nichts weiter darauf erfolgt. Unter allen schwierigen Künsten ist die Kunst des Drängens diejenige, für die ich --- freilich zu meinem großen Nachteil --- am wenigsten Talent habe und am wenigsten geeignet bin. Unter den gegebenen Umständen kann ich deshalb wohl nicht schriftlich auf die Sache quaestionis zurückkommen.«

\par\noindent\hspace*{\parindent}Erneut wandte sich \textsc{Schumacher} an den Minister \textsc{von Arnswaldt}, und \textsc{Gauss} erhielt den Auftrag, die zur Verbindung der hannoverschen und dänischen Triangulation notwendigen Messungen in Lüneburg vorzunehmen (vgl. S. 347 oben). Diese Messungen führte \textsc{Gauss} gemeinsam mit \textsc{Schumacher} in der ersten Hälfte des Oktobers 1818 aus. Dabei gab ihm ein von der Sonne beleuchtetes Fenster des Michaelisthurms in Hamburg, das ihn bei seinen Beobachtungen störte, auch die erste Anregung zur Erfindung des Heliotrops im Herbst 1820.

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 430}\hfill\textbf{BEMERKUNGEN.}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}Über die Durchführung einer hannoverschen Triangulation wurde aber noch immer nicht entschieden. In einem Brief an \textsc{Schumacher} vom 25. November 1818 sagt \textsc{Gauss}:

\par\noindent\hspace*{\parindent}»Den Bericht über meine Reise [nach Lüneburg] habe ich schon vor längerer Zeit nach Hannover geschickt und darin auch dargelegt, dass ein größerer Theodolit rechtzeitig bestellt werden muss. Eine Antwort habe ich bisher aber nicht erhalten. Weiter drängen kann ich nicht und \textls[120]{mag} ich nicht, denn ich kann überhaupt nur dann eine Arbeit erwarten, die mir Freude macht, wenn man sich \textls[120]{gern} darauf einlässt. Andernfalls, und wenn allerlei einengende Rücksichten zu nehmen wären, würde ich keine Freude daran haben. Ich werde also den Ausgang ruhig abwarten.«

\par\noindent\hspace*{\parindent}\textsc{Schumacher} nutzte nun seinen Aufenthalt in England im April 1819, wo er den bei der englischen Triangulation benutzten \textsc{Ramsden}schen Zenitsektor abholen wollte, der ihm für seine astronomischen Messungen geliehen worden war, um in London maßgebende Persönlichkeiten wie Sir \textsc{Joseph Banks} für die hannoversche Gradmessung zu gewinnen. Er veranlasste außerdem den dänischen Gesandten, in dieser Sache bei Graf \textsc{Münster}, dem Minister für die hannoverschen Angelegenheiten in London, Schritte zu unternehmen. Auf \textsc{Schumachers} Anregung richtete \textsc{Gauss} daraufhin zwei Berichte an Graf \textsc{Münster} und an \textsc{v. Arnswaldt}. Beide sind in Band IV abgedruckt, der erste auf S. 482/483, der zweite auf S. 484/485. Der Vermittlung \textsc{Schumachers}, der im Juni 1819 erneut bei \textsc{v. Arnswaldt} in Hannover vorstellig wurde, war es außerdem zu verdanken, dass \textsc{Gauss} Ende Juni und Anfang Juli 1819 an den Beobachtungen mit dem Zenitsektor in Lauenburg teilnehmen konnte. Im folgenden Jahr wollte \textsc{Gauss} der Basismessung in Holstein beiwohnen. Am 18. Januar 1820 schrieb er an \textsc{Schumacher}: »Es würde mir große Freude machen, wenn es möglich wäre, in diesem Jahr nochmals einige Wochen in Ihrer Gesellschaft und bei Ihren Arbeiten zu verbringen. Zum einen käme es aber darauf an, wann Sie sich wieder in jener Gegend aufhalten werden, zum anderen fürchte ich, mich lästig zu machen, wenn ich zum dritten Mal in Hannover eine Reise beantrage, die nur in einem gewissen Zusammenhang mit einer \textls[120]{möglichen}, aber vielleicht noch weit entfernten Unternehmung in unserem Königreich zu stehen scheinen muss.«\enspace .\ .\ .\ .\enspace Da \textsc{Gauss} von \textsc{Schumacher} um eine Besprechung der dänischen Gradmessung gebeten worden war, heißt es im selben Brief weiter:

\par\noindent\hspace*{\parindent}»Teilen Sie mir bitte die (wenn auch vorerst nur vorläufigen) \textls[120]{Ergebnisse} der Beobachtungen mit dem Sektor mit, die Sie im Januar und Februar dieses Jahres in Copenhagen anstellen, und zwar hauptsächlich solche, zu denen ich hier noch entsprechende Beobachtungen machen kann, entweder mit dem \textsc{Reichenbach}schen Kreis oder, falls sich das Eintreffen der neuen Klemmarme wider Erwarten bis in den Februar hinein verzögern sollte, vorerst mit dem \textsc{Repsold}schen. Ich werde diese Ergebnisse dann in unseren Gelehrten Anzeigen bekannt machen und die Gelegenheit nutzen, Ihrer Gradmessung insgesamt die gebührende Aufmerksamkeit zu schenken. Dazu muss ich Sie aber aus dem oben genannten Grund bitten, mir eine knappe Darstellung der Hauptpunkte zu schicken, umso mehr, als Sie vielleicht den einen oder anderen Umstand vorerst noch nicht erwähnt wissen möchten. Auf ein paar Wochen früher oder später wird es wohl nicht ankommen. Dass das Ganze auf eine möglichst \textls[120]{ungezwungene} Art zur Sprache kommt, ist auch \textls[120]{mir} wichtig, weil ich auf keinen Fall den Anschein erwecken möchte, als wollte ich unsere Regierung auf diesem Umweg wieder an die Sache erinnern. Denn so bereitwillig ich die Dreiecke bis Göttingen usw. fortführe, wenn die nötigen Mittel auf angemessene Weise bereitgestellt werden, liegt mir dabei allein am wissenschaftlichen Interesse. Persönlich sehe ich es vielmehr als ein Opfer an, das ich unter der oben genannten Voraussetzung aber sehr gern bringe.«

\par\noindent\hspace*{\parindent}Auf \textsc{Schumachers} Betreiben erhielt das dänische Außenministerium von seinem König den Auftrag, die hannoversche Regierung um \textsc{Gauss}' Anwesenheit bei der Braaker Basis-\par

\clearpage
\noindent\null\hfill\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 431}\par\medskip
\noindent messung zu bitten. Über seine Teilnahme (siehe auch Band IV, S. 486/487), die einschließlich der Reise vom 12. September bis zum 25. Oktober 1820 dauerte, liegt dem Kabinettsministerium ein Bericht vom 1. November 1820 vor, in dem es heißt:

\par\noindent\hspace*{\parindent}»Während meines Aufenthalts in Holstein habe ich gemeinsam mit Professor \textsc{Schumacher} die vereinbarten Beobachtungen, Messungen und Versuche angestellt. Ich habe ferner einem Teil der Basismessung beigewohnt und schließlich alle Vereinbarungen und Vorkehrungen getroffen, die unsere Fortsetzung der Gradmessung betreffen.\enspace .\ .\ .\ .\enspace Der von \textsc{Repsold} in Hamburg für diese Basismessung angefertigte Apparat übertrifft an Genauigkeit, Solidität und Zweckmäßigkeit alle anderen, die bei ähnlichen Gelegenheiten verwendet wurden.«

\par\noindent\hspace*{\parindent}Am 9. Mai 1820 erging schließlich die Kabinettsorder \textsc{Georgs} IV., des Königs von Großbritannien etc. und Hannover, an das Ministerium, die \textsc{Gauss} mit »der Fortsetzung der dänischen Gradmessung« durch Hannover betraute (vgl. S. 347). Die Mitteilung des Ministeriums an \textsc{Gauss} erfolgte unter dem Datum des 30. Juni 1820 (vgl. S. 418). Die Messungen für die Gradmessung führte \textsc{Gauss} in den Jahren 1821, 1822 und 1823 aus.

\par\noindent\hspace*{\parindent}Der dänisch-hannoversche Meridianbogen ließ sich nach Süden erheblich ausdehnen. Er konnte bis zur Insel Elba fortgeführt werden und sich über etwa $16^\circ$ erstrecken (vgl. S. 402). Über die Punkte Brocken und Inselsberg war die hannoversche Gradmessung mit den Dreiecken des preußischen Generalstabs verbunden. An die Seite Hohehagen-Inselsberg grenzten die kurhessischen Dreiecke, deren Messung 1822 \textsc{Gerling} übertragen worden war. Südlich davon waren in Hessen-Darmstadt, Württemberg, Bayern und Österreich die geodätischen Arbeiten teils im Gange, teils geplant. Getrennt von diesem Dreieckssystem bestand der große englisch-französische Bogen auf dem Meridian von Paris, der entlang der Ostküste Spaniens bis zur Insel Formentera reichte (vgl. S. 419). Im Norden schlossen sich an den französischen Bogen die 1801--1811 von Generalleutnant \textsc{von Krayenhoff} in Belgien, den Niederlanden, Ostfriesland und Oldenburg gemessenen Dreiecke an (Précis historique des opérations géodésiques et astronomiques, faites en Hollande etc. La Haye 1815). Das \textsc{Krayenhoff}sche Dreiecksnetz war zwar in seinem südöstlichen Teil zwischen Nederweert und Nimwegen mit dem \textsc{Tranchot}schen verbunden und dieses über die Seite Nürburg-Fleckert mit der \textsc{Müffling}schen Dreieckskette »von Berlin nach dem Rhein«. Über die beiden Letzteren war jedoch nichts veröffentlicht (vgl. S. 365), und auch später wurde nichts darüber veröffentlicht. Zudem sollten die \textsc{Tranchot}schen Dreiecke nur als Grundlage für eine Karte dienen. Die so hergestellte Querverbindung der beiden großen Dreieckssysteme konnte daher nicht als ausreichend gelten. In einem Promemoria an den Bremer Senat, das dieser an die hannoversche Regierung weiterleitete, schlug \textsc{Olbers} gegen Ende des Jahres 1823, wohl im Einvernehmen mit \textsc{Gauss}, vor, den dänisch-hannoverschen Bogen von den Seiten Hamburg-Wilsede und Wilsede-Falkenberg aus über Bremen und Oldenburg mit der \textsc{Krayenhoff}schen Seite Varel-Jever und dadurch mit der englisch-französischen Gradmessung zu verbinden. In einer ausführlicheren Darlegung vom 7. Januar 1824, die ebenso wie das Promemoria von \textsc{Olbers} im Gauss-Archiv liegt, erklärte \textsc{Gauss} seine Zustimmung zur Fortsetzung der Gradmessung nach Jever. Ihre Ausführung wurde dann durch ein Reskript des Grafen \textsc{Münster} vom 15. Februar 1824 angeordnet und ihm am 8. März desselben Jahres vom Kabinettsministerium übertragen (vgl. S. 419). Man hätte den Anschluss auch weiter südlich an die \textsc{Krayenhoff}sche Seite Bentheim-Kirchhesepe herstellen können. Obwohl der nördlichere Weg kürzer war, bot er größere Schwierigkeiten im Gelände als der südlichere. \textsc{Gauss} zog ihn dennoch vor, weil sich auf diesem Weg die Dreiecke mit der Nordsee verbinden ließen und sich dadurch die relativen Höhen seiner Dreieckspunkte in absolute Höhen über der Meeresoberfläche umrechnen ließen (vgl. S. 419). Als weitere Begründung für eine Fortsetzung der Gradmessung nach Varel-Jever gibt \textsc{Gauss} in dem
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 432}\hfill\textbf{BEMERKUNGEN.}\hfill\null\par\medskip
\noindent erwähnten Bericht vom 7. Januar 1824 noch Folgendes an: »Insofern eine solche Verbindung, die quer von Ost nach West verläuft, größtenteils über hannoversches Gebiet führt, liegt der Vorteil für die Geografie des Königreichs ebenso auf der Hand. Es ist jetzt allgemein anerkannt, dass eine genaue Landesvermessung ohne eine gehörige Triangulation unmöglich ist. Bloße Detailmessungen lassen sich niemals mit Sicherheit zu einem unverzerrten Ganzen verbinden. Aber auch abgesehen von der unvergleichlich größeren Genauigkeit gewinnt eine Detailaufnahme, die sich auf eine gute vorangehende Triangulation stützt, in ihrem gesamten Plan und Ablauf so sehr an Leichtigkeit, Einfachheit, Sicherheit und Überprüfbarkeit jedes einzelnen Teils, dass die Hälfte der Zeit und Kosten gespart wird. Die Gradmessungsdreiecke umspannen bereits einen sehr beträchtlichen Teil des Königreichs. Quer verlaufende Verbindungsdreiecke würden den umspannten Raum fast verdoppeln.«

\par\noindent\hspace*{\parindent}Die Beobachtungen für die Fortsetzung der Gradmessung nach Jever fanden 1824 und 1825 statt.

\par\noindent\hspace*{\parindent}Über die Seite Varel-Jever war der Anschluss an die \textsc{Krayenhoff}schen Dreiecke hergestellt. Ihr nördlicher Teil erwies sich jedoch als sehr ungenau, wie eine direkte Prüfung durch Nachmessung von Winkeln in Jever zeigte und auch eine Ausgleichung durch \textsc{Gauss}, Suppl. theor. comb. Art. 23, bestätigte (vgl. die Briefe an \textsc{Bessel} vom 12. März und 20. November 1826, S. 360/362, an \textsc{Olbers} vom 4. Juli 1824, S. 370, und vom 14. Mai 1826, S. 321/322, und an \textsc{Gerling} vom 12. September und 14. November 1838, S. 391 und S. 393). Damit war auch diese Verbindung der beiden großen Meridianbögen nur von geringem Wert. Auf der Rückreise von den Messungen Ende Juli 1825 beriet sich deshalb \textsc{Gauss} (nach seinem Bericht vom 11. März 1827 über die trigonometrischen Arbeiten im Jahr 1825) in Bremen mit \textsc{Olbers}, wie dem abzuhelfen sei. Da die südlichen \textsc{Krayenhoff}schen Dreiecke genauer waren als die nördlichen (vgl. S. 361), schlug \textsc{Olbers} vor, »eine neue Reihe von Dreiecken anzufangen, die von Bremen aus südwestwärts durch das Osnabrückische verlaufen und bei Bentheim eine neue Verbindung mit den \textsc{Krayenhoff}schen Dreiecken herstellen würden. Er fügte die Versicherung hinzu, dass der Bremer Senat aus Interesse an wissenschaftlichen Unternehmungen die Mithilfe des Gehilfen \textsc{Klüver} [den die Stadt Bremen bereits im Vorjahr \textsc{Gauss} zur Unterstützung bei den Messungen zugeteilt hatte] für den Rest des Jahres dazu gern bewilligen würde«. \textsc{Gauss} hatte jedoch Bedenken, auf diesen Vorschlag einzugehen, da er »seinen Auftrag überschritten hätte« und ihm außerdem »das Gelände von Bremen bis Bentheim ganz unbekannt war«. Diese Verbindung von der Seite Bremen-Steinberg bis zur Seite Kirchhesepe-Bentheim wurde dann später, im Jahr 1829, von seinem Sohn, dem Leutnant \textsc{Joseph Gauss}, hergestellt (vgl. den Brief an \textsc{Bessel} vom 9. April 1830, S. 363, sowie auch S. 422), allerdings mit geringerer Genauigkeit (vgl. S. 342). Das noch bestehende Vorhaben (nach dem Arbeitsbericht für 1824), gemeinsam mit \textsc{Schumacher} über Wangeroog, Neuwerk und einen dänischen Dreieckspunkt an der schleswig-holsteinischen Küste die Insel Helgoland, deren Längenunterschied gegenüber Greenwich, Altona und Bremen 1824 chronometrisch bestimmt worden war (vgl. Band VI, S. 455/459), an die Triangulation anzuschließen, wurde nicht mehr ausgeführt, ebenso wenig wie eine geplante neue Verbindung der dänischen und hannoverschen Gradmessung über die Seite Litberg-Hamburg.

\par\noindent\hspace*{\parindent}Im Frühjahr 1827 beobachtete \textsc{Gauss} den Breitenunterschied zwischen Göttingen und Altona mit dem \textsc{Ramsden}schen Zenitsektor, den die englische Regierung auch ihm geliehen hatte. Dabei unterstützte ihn der dänische Ingenieurleutnant \textsc{v. Nehus}. Als Hauptmann \textsc{Müller} den Zenitsektor nach England zurückbrachte, richtete er am 3. Oktober 1827 ein Promemoria an Graf \textsc{Münster}, in dem er die Erweiterung der Triangulation auf das ganze Königreich Hannover vorschlug. Zugleich teilte er mit, dass \textsc{Gauss} bereit sei, die Leitung der Arbeiten zu übernehmen, wenn sein Gesundheitszustand dies zuließe. Hierzu hatte sich \textsc{Gauss} schon früher in einem Schreiben an \textsc{Münster} erboten (nach dem Brief an \textsc{Olbers} vom 2. April 1826, S. 376). Am 8. November wurde \textsc{Gauss} daraufhin vom

\par\clearpage
\noindent\null\hfill\textbf{ZUR HANNOVERSCHEN TRIANGULATION.}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 433}\par\medskip
\noindent Ministerium aufgefordert, entsprechende Vorschläge zu machen. Aufgrund seines auf S. 413/416 im Auszug wiedergegebenen Berichts wurde durch eine Kabinettsorder König \textsc{Georgs} IV. vom 25. März 1828 an das Ministerium befohlen, »die Triangulation fortzusetzen und zu vervollständigen, um sie zur Verbesserung der Landesgeografie und zur Anfertigung genauer Karten zu verwenden«. Das Ministerium übermittelte \textsc{Gauss} den Auftrag, die Landesvermessung zu leiten, durch Reskript vom 14. April 1828.

\par\noindent\hspace*{\parindent}Die Entstehung des auf S. 418/425 mitgeteilten historischen Berichts ist wohl auf die Trennung Englands und Hannovers im Jahr 1837 zurückzuführen.
\par\bigskip
\par\noindent\hspace*{\parindent}Nach den Beobachtungsbüchern verteilen sich die von \textsc{Gauss} selbst ausgeführten Messungen zeitlich wie folgt auf die einzelnen Stationen.

\par\noindent\hspace*{\parindent}1821 wurde beobachtet: auf der Göttinger Sternwarte vom 24. Juni bis 13. Juli, auf dem nördlichen Meridianzeichen vom 13. bis 17. Juli, auf dem Hohehagen vom 19. bis 29. Juli, auf dem Hils vom 7. bis 27. August und auf dem Brocken vom 2. bis 23. September.

\par\noindent\hspace*{\parindent}1822 wurde gemessen: in Lichtenberg vom 18. Juni bis 4. Juli, auf dem Deister vom 6. bis 16. Juli, in Garssen vom 18. Juli bis 3. August, in Falkenberg vom 5. August bis 6. September, in Hauselberg vom 7. bis 12. September, in Breithorn vom 13. bis 16. September, in Wulfsode vom 18. bis 21. und am 23. und 24. September, in Timpenberg am 22. September, in Wilsede vom 26. September bis 7. Oktober und in Scharnhorst (Eschede) vom 10. bis 13. Oktober.

\par\noindent\hspace*{\parindent}1823 fanden die Beobachtungen statt: in Timpenberg vom 30. Mai bis 2. Juni, in Nindorf vom 3. bis 10. Juni, in Lüneburg vom 11. bis 24. Juni und in Hamburg vom 27. Juni bis 11. Juli. Einige Messungen wurden am 13. Juli in Blankenese angestellt (wohl weil \textsc{Gauss} nach einem Brief an \textsc{Schumacher} vom 20. Juli 1823 daran dachte, sein »Dreieckssystem ganz von der unbequemen und unsicheren Station Michaelis in Hamburg zu trennen«), ferner am 14. Juli in Altona und am 19. Juli auf dem Ägydiusturm in Hannover. Weitere Beobachtungen erfolgten vom 22. August bis 3. September auf der Göttinger Sternwarte, vom 13. bis 27. September auf dem Brocken und vom 5. bis 16. Oktober auf dem Hohehagen.

\par\noindent\hspace*{\parindent}Die Messungen des Jahres 1824 fanden statt: in Falkenberg vom 21. bis 23. Mai, in Elmhorst vom 24. Mai bis 5. Juni, in Bullerberg vom 7. bis 18. Juni, in Bottel (Everser Feld) vom 19. bis 24. Juni, in Brüttendorf vom 28. Juni bis 10. Juli, in Bremen vom 13. Juli bis 20. August, in Garlste (Langeberg) vom 23. bis 25. August, in Brillit vom 27. bis 29. August, in Zeven vom 30. August bis 15. September, in Steinberg vom 17. bis 24. September, in Bottel am 25. September, in Litberg vom 26. September bis 3. Oktober und in Wilsede vom 5. bis 24. Oktober.

\par\noindent\hspace*{\parindent}1825 beobachtete \textsc{Gauss}: in Brüttendorf am 25. April, in Zeven vom 28. April bis 10. Mai, in Bremen vom 12. bis 22. Mai, in Garlste vom 28. Mai bis 5. Juni, in Bremerlehe vom 7. bis 13. Juni, in Varel vom 15. bis 26. Juni, in Langwarden vom 27. Juni bis 12. Juli, in Jever vom 14. bis 19. Juli, in Brillit vom 25. Juli bis 2. August und in Zeven am 4. und 5. August.

\par\noindent\hspace*{\parindent}Die vorstehende Übersicht gibt nur die Dauer der Beobachtungen an. Die Dauer der Aufenthalte auf den Stationen geht daraus nicht hervor.

\par\noindent\hspace*{\parindent}Auf dem Inselsberg erfolgten die Messungen 1821 durch \textsc{Encke}, 1823 durch \textsc{Gerling}.

\par\noindent\hspace*{\parindent}An den Feldarbeiten für die hannoversche Landesvermessung, die von 1828 bis 1844 dauerten, nahm \textsc{Gauss} persönlich nicht teil. Nur einmal, am 7. September 1828, beobachtete er auf der Station Hohehagen. Die Messungen führten die Gehilfen bei der Gradmessung aus: Hauptmann (später Major) \textsc{Müller}, Leutnant (später Hauptmann) \textsc{Hartmann} und Leutnant (später Baurat) \textsc{Joseph Gauss}. Sie waren jedoch nicht dauerhaft für diese Aufgabe abkommandiert, sondern jeweils nur während einiger Sommermonate, soweit sie im militärischen Dienst entbehrlich waren. \textsc{Hartmann} starb bereits 1834, \textsc{Müller} 1843. Die Bearbeitung der Beobachtungen
\par\medskip\noindent\makebox[0pt][l]{IX.}\makebox[.86\linewidth][r]{55}\par

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 434}\hfill\textbf{BEMERKUNGEN. ZUR HANNOVERSCHEN TRIANGULATION.}\hfill\null\par\medskip
\noindent hatte, wie bereits auf S. 241 mitgeteilt, \textsc{Gauss} allein übernommen. Nur 2 Monate des Winters 1830/1831 unterstützte ihn dabei sein Sohn \textsc{Joseph}. Die rechnerische Bearbeitung wurde erst im Jahr 1848 abgeschlossen. Am 15. März 1848 sandte \textsc{Gauss} dem Innenministerium 35 Hefte mit den Stationsbeobachtungen, zum Teil in Abschrift, 6 Hefte mit Stationsskizzen und 1 Heft mit dem allgemeinen Koordinatenverzeichnis. Diese Hefte befinden sich jetzt im Gauss-Archiv. Das Begleitschreiben dazu ist im Auszug in Band IV, S. 481, abgedruckt.

\par\noindent\hspace*{\parindent}Dieser Sendung lag auf einem einzelnen Blatt das unter [3] wiedergegebene Verzeichnis der geografischen Positionen der Hauptdreieckspunkte bei. Wie aus einem Beobachtungs- und Rechnungsheft zur Gradmessung hervorgeht, wurden Breite und Länge nach den Formeln auf S. 80/81 von Punkt zu Punkt übertragen.

\par\noindent\hspace*{\parindent}Die Zahl der durch die Gradmessung und die Landesvermessung und zum Teil unter Heranziehung von Messungen in den Nachbarstaaten festgelegten Punkte beträgt 2578. Ihre ebenen rechtwinkligen Koordinaten sind im allgemeinen Koordinatenverzeichnis angegeben. Aus den Teilverzeichnissen kommen die Doppelbestimmungen von 411 dieser Punkte hinzu. Siehe Band IV, S. 415/449. \textsc{Gauss} selbst bestimmte über 500 Punkte (vgl. S. 414).
\par\bigskip
\par\noindent\hspace*{\parindent}Es sei noch erwähnt, dass \textsc{Gauss} 1803 aus eigenem Antrieb an eine Vermessung des Herzogtums Braunschweig gedacht und dafür Winkelmessungen ausgeführt hatte. An \textsc{Olbers} schrieb er am 8. April 1803:

\par\noindent\hspace*{\parindent}.\ .\ .\ .\enspace »Ich habe den Plan, einst das ganze Land mit einem Dreiecksnetz zu überziehen, wofür meine jetzigen Messungen nur eine Vorübung sind.«\enspace .\ .\ .\ .

\par\noindent\hspace*{\parindent}Im selben Jahr beteiligte er sich auch an Beobachtungen von Pulversignalen zur Bestimmung von Längen sowie an Breitenbestimmungen für die von \textsc{v. Zach} geleitete trigonometrische und astronomische Vermessung Thüringens (Monatliche Correspondenz, X. Band, S. 302). Für die Vermessung Westfalens, die kurz zuvor unter dem preußischen Generalmajor \textsc{von Lecoq} stattgefunden hatte, lieferte er Berechnungen astronomischer Bestimmungen. Im Aufsatz \textsc{Lecoqs}, Über die trigonometrische Aufnahme in Westphalen (Monatliche Correspondenz, VIII. Band, S. 139), heißt es: »Im astronomischen Teil ist mir Dr. \textsc{Gauss} von großem Nutzen gewesen. Seine Berechnungen und Briefe haben zu meinem Unterricht viel beigetragen.«
\par\bigskip
\par\noindent\hspace*{\parindent}Für die nebenstehende Übersichtskarte der hannoverschen Hauptdreiecke diente eine Karte aus \textsc{Papen}s Topographischem Atlas des Königreichs Hannover und Herzogthums Braunschweig als Vorlage. Auf der Rückseite dieser Karte. die \textsc{Gauss} der letzten Sendung vom 15. März 1848 beigelegt hatte, vermerkte er: »Bei der Farbgebung wurde die Dreiecksseite vom Hohehagen zum Köterberg versehentlich als Teil des Hauptsystems VI gekennzeichnet, obwohl diese Verbindung nur in der preußischen Katastervermessung hergestellt wurde. Stattdessen hätte die Seite Köterberg-Hils als südliche Begrenzung des Systems VI farbig markiert werden sollen. Abgesehen von diesem geringfügigen Umstand finde ich in dieser zweckmäßig angeordneten Übersichtskarte eine getreue Darstellung der Hauptdreiecke und ihrer Verbindungen mit den Messungen in den Nachbarstaaten.« Das Original der Dreieckskarte wurde von Leutnant J. \textsc{Gauss} entworfen. Der genannte Fehler wurde in der nebenstehenden Übersichtskarte berichtigt. Ferner wurde die fehlende Seite Brüttendorf-Litberg eingetragen und die Seite Steinberg-Bottel, die in der Vorlage als einseitig beobachtet eingezeichnet war, durchgezogen. Außerdem war im Original, wie aus einem Bericht und einer Karte von \textsc{Gauss} aus dem Jahr 1843 hervorgeht, das \textsc{Krayenhoff}sche Viereck Emden-Pilsum-Hage-Aurich fälschlich als Teil des ostfriesischen Netzes eingezeichnet worden. In diesem Netz fehlten auch die Seiten Hage-Baltrum und Langeoog-Esens.\hfill\textsc{Krüger}.
\begin{center}\rule{2.6cm}{0.4pt}\end{center}
\par\endgroup

\clearpage
\begingroup
\edef\HannoverPageWidth{\the\pdfpagewidth}
\edef\HannoverPageHeight{\the\pdfpageheight}
\newgeometry{layoutwidth=420mm,layoutheight=594mm,margin=20mm}
\pdfpagewidth=420mm\relax
\pdfpageheight=594mm\relax
\begin{landscape}
\thispagestyle{empty}
\begingroup
\definecolor{HannoverHaupt}{RGB}{190,94,93}
\definecolor{HannoverWest}{RGB}{77,123,147}
\definecolor{HannoverOst}{RGB}{82,74,53}
\definecolor{HannoverBremen}{RGB}{205,182,76}
\definecolor{HannoverLueneburg}{RGB}{86,119,76}
\definecolor{HannoverMittel}{RGB}{200,104,64}
\definecolor{HannoverEichs}{RGB}{75,66,52}
\definecolor{HannoverHarz}{RGB}{77,111,134}
\definecolor{HannoverOber}{RGB}{167,147,111}
\definecolor{HannoverAller}{RGB}{163,92,91}
\begin{center}

\end{center}
\endgroup
\end{landscape}
\restoregeometry
\pdfpagewidth=\HannoverPageWidth\relax
\pdfpageheight=\HannoverPageHeight\relax
\endgroup

\clearpage\null\vspace*{5.7cm}
\begin{center}{\fontsize{24}{30}\selectfont HÖHENMESSUNGEN.}\end{center}
\par\vspace*{11.2cm}\noindent\makebox[.86\linewidth][r]{55\textsuperscript{*}}\par
\clearpage\null
\clearpage
\vspace*{1.5cm}
\begin{center}
{\large\textbf{[Der Refraktionskoeffizient aus den Höhenmessungen bei der hannoverschen Gradmessung.]}}\par\bigskip
\begin{tabular}{c}\hline
\textbf{Astronomisches Jahrbuch für das Jahr 1826.\quad Berlin 1823.\quad S. 89--92.}\\\hline
\end{tabular}\par\bigskip
{\large [1.]}\par\medskip
{\large Beobachtete und berechnete Triangulation im Hannoverschen, Braunschweigschen und Lüneburgschen, von Herrn Hofrat und Ritter \textsc{Gauss} in Göttingen unter dem Datum des 22. Januar 1823 eingesandt.}
\end{center}
\par\noindent\hspace*{\parindent}Obwohl meine Triangulation noch nicht abgeschlossen ist, kann ich sie dank des Anschlusses an die von \textsc{Zach}sche Basis bereits vorläufig berechnen, und die folgenden geografischen Bestimmungen werden schon alle Genauigkeit besitzen, die man sich wünschen kann.
\begin{center}
\begingroup\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{l|rrr|rrrr}
&\multicolumn{3}{c|}{Breite}&\multicolumn{4}{c}{\shortstack{[Östl.] Länge\\von Göttingen}}\\
Sternwarte Seeberg&$50^\circ$&$56'$&$6''{,}7$&$+$&$0^\circ$&$47'$&$19''{,}2$\\
Göttingen, neue Sternwarte&51&31&48,7&\multicolumn{4}{c}{0}\\
\quad---\quad Platz der alten Sternwarte&51&31&55,0&$-$&0&0&28,1\\
Brockenhausturm&51&48&2,7&$+$&0&40&22,9\\
Hildesheim, Turm 1&52&9&11,9&$+$&0&0&27,1\\
\quad---\qquad\quad---\quad 2&52&9&16,7&$+$&0&0&3,5\\
\quad---\qquad\quad---\quad 3&52&9&19,4&$+$&0&0&29,4\\
Braunschweig, Martinsturm&52&15&51,5&$+$&0&34&24,6\\
\qquad---\qquad Petrusturm&52&16&4,4&$+$&0&34&22,6\\
\qquad---\qquad Catharinenturm&52&16&9,3&$+$&0&34&57,9\\
\qquad---\qquad Andreasturm&52&16&10,8&$+$&0&34&37,8\\
\end{tabular}\endgroup
\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 438}\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\null\par\medskip
\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l|rrr|rrrr}
&\multicolumn{3}{c|}{Breite}&\multicolumn{4}{c}{\shortstack{[Östl.] Länge\\von Göttingen}}\\
Hannover, Ägydiusturm & \(52^\circ\)&\(22'\)&\(16^{\prime\prime}{,}4\)&\(-\)&\(0^\circ\)&\(12'\)&\(13^{\prime\prime}{,}8\)\\
\quad---\quad Neustädterturm &52&22&\(22{,}6\)&\(-\)&0&12&\(52{,}8\)\\
\quad---\quad Marktturm &52&22&\(24{,}8\)&\(-\)&0&12&\(28{,}4\)\\
\quad---\quad Kreuzturm &52&22&\(30{,}7\)&\(-\)&0&12&\(37{,}8\)\\
Neustadt am Rübenberge &52&30&\(21{,}8\)&\(-\)&0&28&\(53{,}7\)\\
Celle, südlicher Schlossturm &52&37&\(31{,}4\)&\(+\)&0&8&\(4{,}9\)\\
\quad---\quad nördlicher Schlossturm &52&37&\(32{,}9\)&\(+\)&0&8&\(4{,}0\)\\
\quad---\quad Turm der Stadtkirche &52&37&\(34{,}2\)&\(+\)&0&8&\(16{,}6\)\\
Lüneburg, Johannisturm &53&14&\(59{,}2\)&\(+\)&0&28&\(11{,}7\)\\
\quad---\quad Michaelisthurm &53&15&\(5{,}5\)&\(+\)&0&27&\(29{,}5\)\\
Hamburg, Michaelisthurm &53&33&\(1{,}8\)&\(+\)&0&2&\(3{,}0\)
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}Die Namen der drei Hildesheimer Türme kann ich in diesem Augenblick noch nicht angeben; der erste ist ein sogenannter Dachreiter, der zweite
eine Laterne, der dritte nadelförmig. Alle diese Bestimmungen gehen von
dem Platze des \textsc{Reichenbach}schen Meridiankreises in der Göttinger Sternwarte
aus, und zur Rechnung sind die von \textsc{Walbeck} gefundenen Dimensionen des
Erdsphäroids zugrunde gelegt. Bei der Breite des Brockenhauses weicht
von \textsc{Zachs} astronomische Bestimmung um \(10''\) ab (sein Beobachtungsplatz war
noch etwas südlich vom Turm); ob dies bloß in der Unvollkommenheit des
von ihm gebrauchten \textsc{Lenoir}schen Kreises seinen Grund habe, wie dieser geschickte Beobachter glaubt, lasse ich dahingestellt sein; ich möchte aber
doch fast glauben, dass die große Menge von Harzgebirgen, welche noch
südlich vom Brocken liegt, während im Norden sogleich das flache Land anfängt, einigen Anteil daran hat, und es wäre gewiss interessant, wenn in Zukunft neue astronomische Beobachtungen mit einem vollkommeneren Instrument
auf dem Brocken oder nördlich am Fuß desselben angestellt würden.
\par\medskip\noindent\hspace*{\parindent}Da ich an jedem meiner Dreieckspunkte die Zenitdistanzen aller anderen
damit verbundenen mit einem 12-zölligen Multiplikationskreis gemessen habe,
so ergeben sich daraus ihre relativen Höhen mit großer Genauigkeit; ich
wünsche jedoch, ehe ich diese bekannt mache, erst durch eine zuverlässigere

\par\clearpage
\noindent\null\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 439}\par\medskip
\noindent Verbindung mit der Meeresfläche als bisher stattgefunden hat, die absoluten
Höhen über dieser zu erhalten. Dagegen teile ich Ihnen hier alle meine
bisher erhaltenen Resultate über die terrestrische Refraktion mit in folgendem
Tabelle, wobei ich nur bemerke, dass ich unter der Refraktion die Verschiedenheit der Richtungen des Lichtstrahls an seinen beiden Endpunkten
verstehe. Was einige Astronomen Refraktion nennen, ist eigentlich nur die
halbe Refraktion.
\begin{center}
\GaussNewcommand{\arraystretch}{1.16}
\begin{tabular}{|l|r|r|r|}\hline
\multicolumn{1}{|c|}{Endpunkte}&\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\Krümmung\\des terrestri-\\schen Bogens}}&\multicolumn{1}{c|}{\shortstack{Beobachtete\\Refraktion}}&\multicolumn{1}{c|}{Verhältnis}\\\hline
Lichtenberg-Falkenberg &\(2767^{\prime\prime}{,}2\)&\(+345^{\prime\prime}{,}3\)&\(+0{,}1248\)\\
Deister-Falkenberg &\(2282{,}7\)&\(330{,}5\)&\(0{,}1448\)\\
Hohehagen-Brocken &\(2235{,}3\)&\(325{,}6\)&\(0{,}1457\)\\
Lichtenberg-Garssen &\(1961{,}7\)&\(252{,}0\)&\(0{,}1285\)\\
Deister-Garssen &\(1950{,}4\)&\(240{,}5\)&\(0{,}1233\)\\
Hils-Brocken &\(1779{,}1\)&\(292{,}6\)&\(0{,}1645\)\\
Lichtenberg-Deister &\(1597{,}2\)&\(252{,}6\)&\(0{,}1581\)\\
Hohehagen-Hils &\(1529{,}3\)&\(243{,}5\)&\(0{,}1592\)\\
Breithorn-Wilsede &\(1409{,}5\)&\(153{,}6\)&\(0{,}1090\)\\
Brocken-Lichtenberg &\(1372{,}5\)&\(185{,}2\)&\(0{,}1350\)\\
Hils-Deister &\(1316{,}8\)&\(175{,}3\)&\(0{,}1331\)\\
Hils-Lichtenberg &\(1291{,}1\)&\(187{,}1\)&\(0{,}1450\)\\
Hauselberg-Wilsede &\(1232{,}5\)&\(137{,}2\)&\(0{,}1113\)\\
Meridianzeichen-Hils &\(1188{,}9\)&\(187{,}0\)&\(0{,}1573\)\\
Falkenberg-Wilsede &\(1168{,}0\)&\(150{,}7\)&\(0{,}1290\)\\
Falkenberg-Wulfsode &\(1139{,}9\)&\(132{,}1\)&\(0{,}1159\)\\
Falkenberg-Scharnhorst &\(958{,}3\)&\(122{,}4\)&\(0{,}1277\)\\
Garssen-Falkenberg &\(910{,}0\)&\(78{,}3\)&\(0{,}0861\)\\
Falkenberg-Breithorn &\(884{,}0\)&\(109{,}2\)&\(0{,}1235\)\\
Hauselberg-Wulfsode &\(770{,}1\)&\(56{,}1\)&\(0{,}0728\)\\
Wulfsode-Wilsede &\(738{,}9\)&\(+84{,}6\)&\(+0{,}1146\)
\end{tabular}
\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 440}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip
\begin{center}
\GaussNewcommand{\arraystretch}{1.16}
\begin{tabular}{|l|r|r|r|}\hline
\multicolumn{1}{|c|}{Endpunkte}&\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\Krümmung\\des terrestri-\\schen Bogens}}&\multicolumn{1}{c|}{\shortstack{Beobachtete\\Refraktion}}&\multicolumn{1}{c|}{Verhältnis}\\\hline
Falkenberg-Hauselberg &\(691^{\prime\prime}{,}7\)&\(+87^{\prime\prime}{,}4\)&\(+0{,}1264\)\\
Meridianzeichen-Hohehagen &\(538{,}6\)&\(111{,}9\)&\(0{,}2078\)\\
Sternwarte-Hohehagen &\(447{,}0\)&\(54{,}3\)&\(0{,}1215\)\\
Scharnhorst-Breithorn &\(363{,}0\)&\(11{,}2\)&\(0{,}0309\)\\
Garssen-Scharnhorst &\(343{,}9\)&\(+20{,}6\)&\(+0{,}0599\)\\
Breithorn-Hauselberg &\(203{,}6\)&\(-23{,}2\)&\(-0{,}1141\)\\
Sternwarte-Meridianzeichen &\(162{,}3\)&\(+36{,}8\)&\(+0{,}2265\)
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}Das Mittel aus allen Bestimmungen, mit Rücksicht auf die Länge der
Linien, wäre \(0{,}1306\). Man sieht, dass die Anomalien bei kleinen Entfernungen
viel größer sind, als bei großen.
\par\noindent\hspace*{\parindent}An sonnigen Sommertagen ist nach meinen Erfahrungen in den Vormittags- und früheren Nachmittagsstunden in flachen Gegenden die Refraktion
des Lichts, so lange es nahe über der Erdfläche wegstreicht, gewöhnlich
negativ, und die Luft ist dann immer so stark undulierend, dass sich keine sehr
scharfe Messungen machen lassen. Das Heliotroplicht ist dann öfters eine
kometenartige Scheibe, zuweilen wohl von einer Bogenminute im Durchmesser, die
sich in den Nachmittagsstunden, so wie die Luft nach und nach günstiger
wird, immer mehr konzentriert und zuletzt in ein feines Fixsternlicht von
großer Intensität übergeht.
\begin{center}
[2.]\par\medskip
[Der Refraktionskoeffizient aus den Höhenmessungen von 1824 abgeleitet.]\par\bigskip
\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 28.~November 1824.
\end{center}
\par\noindent\hspace*{\parindent}Erst heute bin ich imstande, Ihnen das Resultat, welches meine diesjährigen Messungen für die terrestrische Refraktion geben, mitzuteilen. Um
die Amplituden genau zu haben, musste ich erst die Längen und Breiten
meiner Dreieckspunkte bestimmen, und dazu mussten erst sämtliche Dreiecke nach vorheriger Ausgleichung der Winkel berechnet werden.

\par\clearpage
\noindent\null\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 441}\par\medskip
\par\noindent\hspace*{\parindent}Das ganze System meiner diesjährigen Messungen umfasst 29 Linien;
zwei davon gehören aber, was die Messung der gegenseitigen Zenitdistanzen
betrifft, schon zu den Arbeiten von 1822 und 1823 (nämlich Falkenberg-Wilsede
und Wilsede-Hamburg). Bei zwei Linien ist die Zenitdistanz \textls[120]{bloß} einseitig
gemessen (nämlich gar nicht von Bremen nach Bottel und von Brüttendorf
nach Zeven); bei zwei anderen ist sie auch insofern nur einseitig gemessen,
als bei der Messung von der anderen Seite, aus Mangel an Zeit, bloß der
Theodolit angewandt ist (nämlich von Bottel nach Steinberg und von Wilsede
nach Bullerberg\textsuperscript{*}\,). Endlich bei der Linie Litberg-Hamburg\textsuperscript{**} ist in Hamburg
der Knopf der Zielpunkt gewesen, dessen Höhe über den Fenstern des Kabinetts ich noch nicht genau kenne. Es bleiben also noch 22 Linien übrig, wo
die reziproken Zenitdistanzen vollständig gemessen sind, d.~i. mit dem 12-zölligen Kreise und unter wenigstens 20-maliger Repetition, und wo \textls[120]{ohne Ausnahme} Heliotroplicht der Zielpunkt gewesen ist. Die Summe der 22 Krümmungen (Amplituden) ist \(6^\circ15'49^{\prime\prime}844\) (die größte darunter von Wilsede nach
Steinberg \(26'4^{\prime\prime}{,}883\)); die Summe der 22 Refraktionen hingegen \(55'32^{\prime\prime}{,}329\).
Also das Mittelverhältnis wie 1 zu
\[0{,}14778.\]
\par\noindent\hspace*{\parindent}Das Mittel aus den einzelnen 22 Quotienten ist \(0{,}14499\); ich ziehe aber
jenes Resultat vor, weil bei \textls[120]{kleinen} Bogen der Quotient viel mehr schwankt
als bei größeren. Ich habe schon anderswo bemerkt, dass ich unter Refraktion
die Verschiedenheit der Richtungen an den beiden Endpunkten verstehe; die
meisten Schriftsteller nennen sonst Refraktion die Hälfte jener Verschiedenheit,
nämlich die Winkel der Tangenten am Wege des Lichtstrahls an den beiden
Endpunkten mit der Sehne. So verstanden geben also meine diesjährigen
Messungen \(0{,}07389\). Meine sämtlichen zu diesem Zweck brauchbaren Messungen von 1821---1823 hatten für 34 Linien die Summe der Krümmungen
\(10^\circ8'14^{\prime\prime}{,}249\), die Summe der Refraktionen \(=1^\circ17'43^{\prime\prime}{,}670\), also das Verhältnis wie 1 zu \(0{,}12779\) gegeben. Die größte Linie darunter ist Lichtenberg-Falkenberg, deren Krümmung \(46'7^{\prime\prime}{,}250\) beträgt. Man würde sich sehr irren,
wenn man glaubte, dass der größere Quotient von 1824 den flacheren Gegenden eigen wäre. In der Tat geben die Messungen von 1823, die ebenso
flachen Gegenden angehören, sogar noch ein kleineres Resultat, als alle von
\par\medskip\noindent\hspace*{0.03\linewidth}{\footnotesize IX.}\hfill\makebox[0.18\linewidth][l]{56}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 442}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip
\noindent 1821---1823. Ich bin vielmehr über die Quelle des Unterschiedes gar nicht
zweifelhaft. In den Jahren von 1821---1823 habe ich die Zenitdistanzen fast
alle vormittags oder mittags oder bald nach Mittag gemessen, da ich diese Messungen als etwas Untergeordnetes betrachtete und in der Regel nur die Stunden
dazu verwandte, wo das Sehen für die Theodolitmessungen nicht gut
genug war. Das sind aber an \textls[120]{sonnigen Tagen} ohne Ausnahme die genannten Stunden in flachen Gegenden, und dann ist ebenso beständig an
sonnigen Tagen die Refraktion allemal kleiner, als in den etwas späteren Nachmittagsstunden, wo die Bilder ruhiger und schärfer werden. Im Jahr 1824
gingen aber fast die meisten meiner Linien so knapp über zwischenliegende
Hindernisse weg, dass vormittags bei sehr vielen gar kein Licht herüber
konnte, und ich daher mit wenigen Ausnahmen die Vormittagsmessungen bei
Hauptrichtungen ganz aufgab. Die Zenitdistanzen sind daher 1824 \textls[120]{sämtlich} nachmittags bei schon besserer Luft gemessen, doch nie kurz vor Sonnenuntergang, wo nach allen meinen Erfahrungen die Refraktion noch bedeutend
größer wird. Meistens sind sie nachmittags von 3---4 Uhr gemessen\textsuperscript{*}), und
ich habe so viel als tunlich bei jeder Linie die Messung der gegenseitigen
Zenitdistanzen ungefähr unter gleicher Luftbeschaffenheit zu machen gesucht.
\par\noindent\hspace*{\parindent}Wenn Sie alle meine \(22+34=56\) Resultate einzeln zu haben wünschen,
so stehen sie Ihnen gern zu Diensten. Bei den ausgeschlossenen oben mit \textsuperscript{* **}
bezeichneten Linien sind übrigens
\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrr}
& die Krümmungen & die Refraktionen & Quotient\\
{}[Wilsede-Bullerberg]\textsuperscript{*} &\(18'56^{\prime\prime}{,}002\)&\(2'42^{\prime\prime}{,}975\)&\(0{,}14346\)\\
{}[Litberg-Hamburg]\textsuperscript{**} &\(16\phantom{' }14{,}047\)&\(2\phantom{' }49{,}295\)&\(0{,}17380\)\\\cline{2-4}
\multicolumn{1}{r}{Summe}&\(35'10^{\prime\prime}{,}049\)&\(5'32^{\prime\prime}{,}270\)&\(0{,}15747\),
\end{tabular}
\end{center}
\noindent indem ich für \textsuperscript{**} die Höhe des Knopfs in Hamburg über den Fenstern
\(=15{,}558\,\mathrm{m}\) annehme; durch eine genauere Bestimmung dieser relativen Höhen
und der Ihres Barometers in Altona gegen obige beiden Punkte werden Sie
mich verbinden.\quad\mbox{.\ .\ .\ .\ .\ .}
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\noindent\hspace*{\parindent}*) Solange die Tage noch länger waren; späterhin sukzessive etwas früher, im Oktober wallte in
der Regel die Luft schon um \(1\frac{1}{2}\) oder 2 Uhr nicht viel mehr.\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 443}\par\medskip
\begin{center}
[3].\par\medskip
[Der Refraktionskoeffizient aus den Höhenmessungen bei der Gradmessung\par
und ihrer Fortsetzung bis Jever.]\par\bigskip
\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 27.~Dezember 1846.
\end{center}
\par\noindent\hspace*{\parindent}\textsc{Bessel} erwähnt [in einem hinterlassenen Aufsatze] meines Resultats für
die irdische Strahlenbrechung und meint, die Ursache, warum ich den Koeffizienten kleiner finde, als andere Astronomen, sei, weil ich nur an sonnigen
Tagen beobachtet habe, die anderen aber ohne Unterschied an sonnigen und
bedeckten. Diese Äußerung ist in vielfacher Beziehung nicht richtig. Erstlich ist das Faktische nicht unbedingt gültig. Vermutlich ist jener Aufsatz
früher geschrieben, als das Buch über die preußische Gradmessung; in letzterer, S.~197, hat \textsc{Bessel} auch andere Resultate angeführt, \textls[120]{zwischen} denen
meines, wie er es angibt, liegt. Dann hat \textsc{Bessel} bloß das Resultat aus
meinen Messungen von 1821 und 1822 gekannt, wie es im Jahrbuch für 1826
gedruckt ist. Die späteren Jahre geben fortschreitend größere Koeffizienten,
nämlich
\begin{center}
\begin{tabular}{r@{\ .\ .\ .\ }l}
1823&\(0{,}14125\)\\
1824&\(0{,}14778\)\\
1825&\(0{,}15826\).
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}Das Mittelresultat aus allen 5 Jahren und zwar aus einer Anzahl von
Dreiecksseiten, deren Summe 290 geogr. Meilen beträgt, ist \(0{,}13974\), also
größer, als das Resultat aus \textsc{Bessels} eigenen Beobachtungen. Jenes Fortschreiten kann ich aber recht gut erklären. Es ist ungenau, zu sagen, dass
an sonnigen Tagen die Refraktion kleiner sei als an bedeckten. Die [Ursache]
ist vielmehr die: an sonnigen Tagen hängt die Refraktion in hohem Grade \textls[120]{von
der Tageszeit} ab, ohne allen Vergleich mehr, als an bedeckten. Mittags und
in den dem Mittag nächstgelegenen Vormittags- und Nachmittagsstunden ist die
Refraktion am kleinsten, in den späteren Nachmittagsstunden nimmt sie fortwährend mit einer außerordentlichen Regelmäßigkeit zu und gegen Sonnenuntergang ist sie gewiss nicht kleiner, sondern eher größer, als an bedeckten
Tagen. Die Zeit der kleinsten Refraktion ist zugleich die, wo die Luft feinen
\par\medskip\noindent\null\hfill\makebox[0.18\linewidth][l]{56\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 444}\hfill{\small\textbf{BRIEFWECHSEL.\quad HÖHENMESSUNGEN.}}\hfill\null\par\medskip
\noindent Beobachtungen am ungünstigsten ist. Da ich die Höhenmessungen nur wie
ein sekundäres Geschäft betrachtete, so verwandte ich darauf in den ersten
Jahren vorzugsweise die den feineren Horizontalwinkelmessungen ungünstigsten
Stunden, namentlich auch vormittags und mittags. In den folgenden Jahren
wurde die Zuziehung der Vormittagsstunden immer mehr beschränkt und hörte
zuletzt fast ganz auf, so dass häufig die Zenitdistanzen auch in ziemlich
späten Nachmittagsstunden gemessen wurden. Den von \textsc{Bessel} angeführten
Grund, woraus er die größeren von den französischen Astronomen gefundenen
Resultate erklären will, nämlich weil die \textsc{Borda}schen Kreise die Zenitdistanzen zu klein gäben, halte ich für sehr unerheblich. Es könnte daraus nur
eine sehr geringe Wirkung erfolgen; auch sind meine eigenen Messungen
ebenfalls mit einem \textsc{Borda}schen Kreise gemacht.
\begin{center}\rule{.16\linewidth}{.4pt}\end{center}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
\par\noindent\hspace*{\parindent}Zu dem ersten Teil des Aufsatzes aus \textsc{Bodes} astronomischem Jahrbuch sei bemerkt, dass die endgültigen Werte der geographischen Positionen bereits auf S.~427/428 gegeben sind. Der Abdruck des
letzten der beiden vorstehenden Briefe an \textsc{Schumacher} ist nach dem Original erfolgt, für den ersten ist
eine nach dem Original angefertigte Kopie benutzt worden. Die in ihm enthaltenen Zahlenwerte konnten
durch die Angaben eines \textsc{Gauss}schen Handbuches kontrolliert werden. Nach diesem sind die in der Tabelle,
S.~439, angegebenen Werte bei der Linie Lichtenberg-Deister der Reihe nach durch die folgenden zu ersetzen: \(1566{,}9\), \(222{,}3\), \(0{,}1419\). Die Höhenbeobachtungen während der 5 Jahre der Gradmessung haben (nach
verschiedenen Stellen des \textsc{Gauss}schen Handbuches) zur Ableitung des Refraktionskoeffizienten folgende Resultate ergeben:
\begin{center}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{|l|r|r|r|r|}\hline
\multicolumn{1}{|c|}{Jahr der Beobachtungen}&\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\Anzahl\\der Linien}}&\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\Summe der\\Krümmungen}}&\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\Summe der\\Refraktionen}}&\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\Refraktions-\\koeffizient}}\\\hline
1821 u. 1822 (bis Wulfsode-Wilsede)&28&\(33203^{\prime\prime}{,}272\)&\(4309^{\prime\prime}{,}986\)&\(0{,}12981\)\\
1823 (bis Wilsede-Nindorf)&4&\(1778{,}089\)&\(178{,}572\)&\(0{,}12643\)\\
\phantom{1823 }(bis Hamburg)&5&\(6105{,}219\)&\(862{,}415\)&\(0{,}14126\)\\
1824 (bis Brillit-Garlste)&22&\(22549{,}844\)&\(3332{,}329\)&\(0{,}14778\)\\
1825 (bis Varel-Jever)&8&\(7763{,}012\)&\(1228{,}541\)&\(0{,}15826\)\\\hline
\multicolumn{1}{|r|}{Summe}&67&\(71399{,}436\)&\(9911{,}843\)&\(0{,}13882\)
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}\textsc{Gauss} scheint die Ergebnisse der ersten 4 Linien von 1823 bei der Bildung des Mittelresultats,
S.~443, ausgeschlossen zu haben; in diesem Falle wird der Refraktionskoeffizient: \(0{,}13980\).
\par\noindent\hfill\textsc{Krüger}.\par
\endgroup
\begin{center}\rule{.2\linewidth}{.4pt}\end{center}

\par\clearpage
\noindent\null\hfill{\small\textbf{NACHLASS.\quad HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 445}\par
\vspace*{2.4cm}
\begin{center}{\Large\textbf{\textls[140]{NACHLASS.}}}\par\vspace{1.3cm}
Terrestrische Refraktion.\par\medskip
[1.]
\end{center}
\par\noindent\hspace*{\parindent}Es wird angenommen, dass der Weg des Lichtstrahls in einer einzigen Ebene
bleibt, und dass die Richtungen der Schwere an den verschiedenen Punkten
jenes Weges in einem einzigen Punkt \(C\) zusammentreffen; ebenso, dass die Veränderungen der Richtung des Weges den Veränderungen des Winkels an \(C\)
proportional sind.
\par\noindent\hspace*{\parindent}Es seien \(P\) und \(P'\) zwei [aufeinanderfolgende] Punkte der Lichtkurve;
\(90^\circ+u\) der Winkel zwischen \(PP'\) und \(PC\); \(PC=r\); \(A\) der Anfangspunkt
jener Linie, \(B\) der Endpunkt; \(\theta\) der Winkel zwischen \(CP\) und \(CA\); \(n\mathrm{d}\theta\) die
Richtungsveränderung; endlich seien \(a\) und \(b\) die Werte von \(r\) in \(A\) und \(B\),
und \(\alpha\) und \(\beta\) die Werte von \(u\) in diesen Punkten, d.~i. \(\alpha\) die Höhe, in welcher
\(B\) in \(A\) erscheint, \(\beta\) die Vertiefung, in welcher \(A\) in \(B\) erscheint.
\par\noindent\hspace*{\parindent}Man hat
\[u=\alpha+(1-n)\theta\]
\[\mathrm{d}r=r\mathrm{d}\theta.\operatorname{tang}u=r\mathrm{d}\theta.\operatorname{tang}(\alpha+(1-n)\theta)\]
\noindent [oder]
\[\log r=-\tfrac{1}{1-n}\log\cos(\alpha+(1-n)\theta)+\mathrm{const.}\]
\[\tfrac{\mathrm{const.}}{r^{1-n}}=\cos(\alpha+(1-n)\theta).\]
\par\noindent\hspace*{\parindent}Folglich [da für \(r=a,\quad\theta=0\) ist]
\[\tfrac{a^{1-n}\cos\alpha}{r^{1-n}}=\cos(\alpha+(1-n)\theta).\]

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 446}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\begingroup
\setlength{\abovedisplayskip}{4pt}\setlength{\belowdisplayskip}{4pt}
\setlength{\abovedisplayshortskip}{2pt}\setlength{\belowdisplayshortskip}{2pt}
\par\noindent\hspace*{\parindent}Ist also in \(B\)
\[\theta=t\quad[\text{und }r=b],\]
\noindent so ist
\[\beta=\alpha+(1-n)t\]
\noindent [und]
\[\tfrac{a^{1-n}\cos\alpha}{b^{1-n}}=\cos\beta,\]
\noindent [also wird]
\[\tfrac{\cos\alpha-\cos\beta}{\cos\alpha+\cos\beta}=\operatorname{tang}\tfrac12(\beta-\alpha)\operatorname{tang}\tfrac12(\beta+\alpha)=\tfrac{b^{1-n}-a^{1-n}}{b^{1-n}+a^{1-n}}.\]
\par\noindent\hspace*{\parindent}Man setze
\[\begin{aligned}\tfrac12(b+a)&=R+k\\b-a&=h,\end{aligned}\]
\noindent also
\[\begin{aligned}b&=R+k+\tfrac12h\\a&=R+k-\tfrac12h;\end{aligned}\]
\noindent [dann ist:]
\[\operatorname{tang}\tfrac12(\beta-\alpha)\operatorname{tang}\tfrac12(\beta+\alpha)=\frac{\left(1+\tfrac{h}{2(R+k)}\right)^{1-n}-\left(1-\tfrac{h}{2(R+k)}\right)^{1-n}}{\left(1+\tfrac{h}{2(R+k)}\right)^{1-n}+\left(1-\tfrac{h}{2(R+k)}\right)^{1-n}},\]
\noindent oder hinlänglich genau
\[=\tfrac{(1-n)h}{2(R+k)}.\]
\par\noindent\hspace*{\parindent}Die Länge des auf die Meeresfläche projizierten Bogens \(AB=\Delta\) gesetzt, wird
\[\Delta=Rt.\]
\par\noindent\hspace*{\parindent}Ferner ist
\[\text{I.}\hspace{3cm}\beta-\alpha=(1-n)t;\]
\noindent folglich
\[\begin{aligned}
(1-n)h&=2(R+k)\operatorname{tang}\tfrac12(\beta-\alpha)\operatorname{tang}\tfrac12(\beta+\alpha)\\
&=\tfrac{\operatorname{tang}\frac12(\beta-\alpha)}{\frac12(\beta-\alpha)}.(R+k)(\beta-\alpha)\operatorname{tang}\tfrac12(\beta+\alpha),\\
h&=\tfrac{\operatorname{tang}\frac12(\beta-\alpha)}{\frac12(\beta-\alpha)}.\tfrac{R+k}{R}.\Delta.\operatorname{tang}\tfrac12(\beta+\alpha),
\end{aligned}\]
\noindent wofür man auch
\[\text{II.}\hspace{3cm}h=\tfrac{R+k}{R}.\Delta.\operatorname{tang}\tfrac12(\beta+\alpha)\]
\noindent schreiben kann.
\par\noindent\hspace*{\parindent}Aus I findet man, wenn \(\alpha\) und \(\beta\) beide bekannt sind, \(n\); aus II \(h\).
\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 447}\par\medskip
\begingroup
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\begin{center}
[2.]\par\medskip
\begin{tabular}{l@{\ }l}
Depression des Horizonts\ .\ .\ .\ .\ .\ .\ .&\(\delta\)\\
Halbmesser der Erde\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .&\(R\)\\
Höhe des Auges\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .&\(h\)\\
Amplitude des Erdbogens\ .\ .\ .\ .\ .\ .&\(v\)\\
Ganze Refraktion\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .&\(\varepsilon v\).
\end{tabular}
\end{center}
\par\noindent\hspace*{\parindent}[Setzt man]
\[R+h=r\]
\noindent [so ist:]
\[r^{1-\varepsilon}\cos(1-\varepsilon)v=R^{1-\varepsilon}.\]
\par\noindent\hspace*{\parindent}Also [wird, da \(\delta=(1-\varepsilon)v\) ist:]
\[\left(\tfrac{R+h}{R}\right)^{1-\varepsilon}.\cos\delta=1\]
\noindent [oder]
\[\begin{aligned}
2\sin\tfrac12\delta^2&=1-\left(\tfrac{R}{R+h}\right)^{1-\varepsilon}\\
&=\tfrac{h}{R}(1-\varepsilon)-\tfrac{hh}{RR}\tfrac{(1-\varepsilon)(2-\varepsilon)}{2}\ .\ .\ .\ .
\end{aligned}\]
\par\noindent\hspace*{\parindent}Nimmt man die Bahn des Lichts wie einen Kreisbogen an, so ist
\[\begin{aligned}
\tfrac{R+h}{R}\left[=\tfrac{\sin(v-\delta)}{\sin v-\sin\delta}=\tfrac{\cos\frac12(v-\delta)}{\cos\frac12(v+\delta)}\right]\\
=\frac{\cos\tfrac{\varepsilon}{2-2\varepsilon}.\delta}{\cos\tfrac{2-\varepsilon}{2-2\varepsilon}.\delta}.
\end{aligned}\]
\begin{center}[3.]\end{center}
\par\noindent\hspace*{\parindent}\(A,\ B\)\ .\ .\ .\ .\ Höhen zweier Punkte, wo die gegenseitigen Depressionen
\(a,\ b\) beobachtet werden.
\par\noindent\hspace*{\parindent}\(R\)\ .\ .\ .\ .\ Krümmungshalbmesser [der Erdkugel]; \(r\)\ .\ .\ .\ .\ Entfernung;
\begin{center}\(\mu\)\ .\ .\ .\ .\ Refraktionskoeffizient.\end{center}
\par\noindent\hspace*{\parindent}[Es sei \(v\) der zu der Entfernung \(r\) und \(\gamma\) der zum Lichtstrahl gehörige
Zentriwinkel; dann ist
\endgroup

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 448}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\begingroup
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\[
v-\gamma=a+b,
\]
\noindent oder, wenn man \(\gamma=\mu v\) setzt,
\[
v(1-\mu)=a+b.
\]
\par\noindent\hspace*{\parindent}Da
\[
Rv=r
\]
\noindent gilt, folgt daraus:]
\[
(1-\mu)r=R(a+b).
\]
\par\noindent\hspace*{\parindent}[Ferner gilt näherungsweise
\[
\begin{aligned}
A-B&=(2R+A+B)\operatorname{tang}\tfrac12(a-b)\mathbin{.}\operatorname{tang}\tfrac12v,\\
\tfrac{A-B}{2R}&=\tfrac12(a-b)\mathbin{.}\tfrac12\tfrac rR
\end{aligned}
\]
\noindent oder]
\[
(a-b)r=2(A-B).
\]
\par\noindent\hspace*{\parindent}Gilt also \(b=0\) und \(B=0\), [so folgt]
\[
\begin{aligned}
(1-\mu)r&=Ra\\
ar&=2A;\\
A&=\tfrac{aaR}{2(1-\mu)},\\
(1-\mu)rr&=2AR.
\end{aligned}
\]
\[
\begin{array}{@{}r@{\ }l@{\quad}l@{\quad}r@{\ }l@{\ }l@{}}
\text{[Für }\mu=] & 0{,}12 & \text{[ist]} & r= & 3804\,\surd A & \text{[Meter]}\\
 &0{,}13&&&3826\,\surd A&\\
 &0{,}14&&&3848\,\surd A&\\
 &0{,}15&&&3870\,\surd A&\\
 &0{,}16&&&3893\,\surd A.&
\end{array}
\]
\par\medskip
\begin{center}
[4.]\par\smallskip
[Formel zur Höhenberechnung.]
\end{center}
\par\noindent\hspace*{\parindent}Zur möglichst genauen Berechnung der Höhen muss die folgende Formel angewandt werden:
\[
h'-h=\tfrac12(a'-a)\,{}^3\!\surd(\sec a\sec a')\mathbin{.}\{r+\tfrac12(h+h')c\}.
\]
\par\noindent\hspace*{\parindent}Hier bezeichnen \(a\) und \(a'\) die Höhenwinkel; \(h\) und \(h'\) die Höhen über dem
Meeresspiegel; \(r\) die auf den Meeresspiegel reduzierte Entfernung; \(c\) die Krümmung.
\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 449}\par\medskip
\begin{center}
[5.]\par\smallskip
[Ausgleichung der Höhen der Hauptdreieckspunkte.]
\end{center}
\par\noindent\hspace*{\parindent}[Die Höhenmessungen wurden in den Jahren 1821 bis 1825 im Zuge der
Winkelmessungen für die Gradmessung mit einem \textsc{Borda}'schen Kreis ausgeführt.
Aus ihnen ergeben sich die Höhenunterschiede der Endpunkte von 71 Dreiecksseiten
(auf den Seiten Bremen-Bottel und Hamburg-Lüneburg sowie am Dreieckspunkt
Inselsberg und in dessen Richtung fanden keine Höhenmessungen statt), aus denen durch Ausgleichung
die Höhenunterschiede von 32 Dreieckspunkten abzuleiten sind.
\par\noindent\hspace*{\parindent}Zu diesem Zweck werden für die Höhen der Dreieckspunkte zunächst die
folgenden Näherungswerte angenommen.]
\par\medskip
{\centering
\setlength{\tabcolsep}{.85em}
\GaussNewcommand{\arraystretch}{1.1}
\begin{tabular}{|r|l|r||r|l|r|}
\noalign{\hrule height .8pt}
\multicolumn{1}{|c|}{\small Nr.}&\multicolumn{1}{c|}{\small Station}&
\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Annahme\\\small für die Höhe\\[3pt]\small (Meter)}}&
\multicolumn{1}{c|}{\small Nr.}&\multicolumn{1}{c|}{\small Station}&
\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\\small Annahme\\\small für die Höhe\\[3pt]\small (Meter)}}\\[2pt]
\hline
1 & Langwarden & 24,726 & 17 & Lüneburg & 76,832\\
2 & Jever & 33,419 & 18 & Nindorf & 116,707\\
3 & Varel & 38,776 & 19 & Timpenberg & 117,140\\
4 & Bremerlehe & 25,756 & 20 & Wulfsode & 104,510\\
5 & Garlste & 50,590 & 21 & Hauselberg & 120,443\\
6 & Brillit & 44,584 & 22 & Breithorn & 120,499\\
7 & Bremen & 82,882 & 23 & Falkenberg & 150,805\\
8 & Zeven & 44,820 & 24 & Scharnhorst & 93,957\\
9 & Steinberg & 72,336 & 25 & Garssen & 77,079\\
10 & Brüttendorf & 49,631 & 26 & Deister & 307,912\\
11 & Litberg & 65,536 & 27 & Lichtenberg & 244,879\\
12 & Wilsede & 170,876 & 28 & Brocken & 1150,368\\
13 & Bottel & 52,441 & 29 & Hils & 429,082\\
14 & Bullerberg & 53,310 & 30 & Hohehagen & 504,260\\
15 & Hamburg & 129,370 & 31 & Meridianzeichen & 221,112\\
16 & Elmhorst & 89,990 & 32 & Göttingen & 155,836\\[4pt]
\end{tabular}\par}
\par\smallskip\noindent\hspace*{.03\linewidth}{\footnotesize IX.}\hfill{\footnotesize 57}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 450}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}[Den angenommenen Werten für die Höhen sind nun Korrekturen
hinzuzufügen, die mit \((i)\) bezeichnet werden, wobei \(i\) die Nummer des Dreieckspunkts
ist. Diese Korrekturen lassen sich mithilfe der Höhenkorrekturen entlang
eines von Langwarden nach Göttingen verlaufenden Linienzugs durch neue Korrekturen
\(a,\ b,\ c\ .\ .\ .\) ausdrücken. So lautet zum Beispiel die Korrektur für den Dreieckspunkt
\(20=(20)=(12)+t=(8)+l+t=(6)+g+l+t\)
\par\noindent\hfill \(=(4)+e+g+l+t=(1)+c+e+g+l+t.\)]
\par\medskip
{\centering
\setlength{\tabcolsep}{.57em}
\begin{tabular}{|r|l||r|l||r|l||r|l|}
\noalign{\hrule height .8pt}
\multicolumn{1}{|c|}{\shortstack{\small Dreiecks-\\\small punkt}}&
\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Korr. der\\\small Höhen-\\\small annahme}}&
\multicolumn{1}{c|}{\shortstack{\small Dreiecks-\\\small punkt}}&
\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Korr. der\\\small Höhen-\\\small annahme}}&
\multicolumn{1}{c|}{\shortstack{\small Dreiecks-\\\small punkt}}&
\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Korr. der\\\small Höhen-\\\small annahme}}&
\multicolumn{1}{c|}{\shortstack{\small Dreiecks-\\\small punkt}}&
\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\\small Korr. der\\\small Höhen-\\\small annahme}}\\[3pt]
\hline
1 & \((1)\) & 9 & \((8)+h\) & 17 & \((12)+q\) & 25 & \((23)+y\)\\
2 & \((1)+a\) & 10 & \((8)+i\) & 18 & \((12)+r\) & 26 & \((23)+z\)\\
3 & \((1)+b\) & 11 & \((8)+k\) & 19 & \((12)+s\) & 27 & \((23)+\alpha\)\\
4 & \((1)+c\) & 12 & \((8)+l\) & 20 & \((12)+t\) & 28 & \((27)+\beta\)\\
5 & \((4)+d\) & 13 & \((12)+m\) & 21 & \((12)+u\) & 29 & \((27)+\gamma\)\\
6 & \((4)+e\) & 14 & \((12)+n\) & 22 & \((12)+v\) & 30 & \((29)+\delta\)\\
7 & \((6)+f\) & 15 & \((12)+o\) & 23 & \((12)+w\) & 31 & \((29)+\varepsilon\)\\
8 & \((6)+g\) & 16 & \((12)+p\) & 24 & \((23)+x\) & 32 & \((31)+\zeta\)\\
\end{tabular}\par}

\par\medskip
\par\noindent\hspace*{\parindent}[Aus den Höhenmessungen selbst wurden die folgenden Werte für die
Höhenunterschiede der Endpunkte der Dreiecksseiten hergeleitet.]

\par\medskip
{\centering
\setlength{\tabcolsep}{.24em}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{|c|r||c|r||c|r||c|r|}
\noalign{\hrule height .8pt}
\multicolumn{1}{|c|}{\shortstack{\small Dreiecks-\\\small seite}}&\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Beobacht.\\\small Höhenuntersch.\\[2pt]\small (Meter)}}&
\multicolumn{1}{c|}{\shortstack{\small Dreiecks-\\\small seite}}&\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Beobacht.\\\small Höhenuntersch.\\[2pt]\small (Meter)}}&
\multicolumn{1}{c|}{\shortstack{\small Dreiecks-\\\small seite}}&\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Beobacht.\\\small Höhenuntersch.\\[2pt]\small (Meter)}}&
\multicolumn{1}{c|}{\shortstack{\small Dreiecks-\\\small seite}}&\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\\small Beobacht.\\\small Höhenuntersch.\\[2pt]\small (Meter)}}\\[2pt]
\hline
\(1\ .\ 2\) & \(+7{,}165\) & \(7\ .\ 8\) & \(-40{,}175\) & \(10\ .\ 14\) & \(+2{,}764\) & \(12\ .\ 21\) & \(-49{,}371\)\\
\(1\ .\ 3\) & \(+15{,}460\) & \(7\ .\ 9\) & \(-9{,}680\) & \(11\ .\ 12\) & \(+105{,}997\) & \(12\ .\ 22\) & \(-50{,}216\)\\
\(1\ .\ 4\) & \(+1{,}147\) & \(7\ .\ 10\) & \(-32{,}720\) & \(11\ .\ 15\) & \(+64{,}170\) & \(12\ .\ 23\) & \(-20{,}216\)\\
\(2\ .\ 3\) & \(+3{,}829\) & \(8\ .\ 9\) & \(+28{,}309\) & \(11\ .\ 16\) & \(+23{,}830\) & \(13\ .\ 14\) & \(+0{,}767\)\\
\(3\ .\ 4\) & \(-13{,}764\) & \(8\ .\ 10\) & \(+3{,}012\) & \(12\ .\ 13\) & \(-117{,}063\) & \(14\ .\ 16\) & \(+35{,}994\)\\
\(3\ .\ 5\) & \(+12{,}441\) & \(8\ .\ 11\) & \(+19{,}950\) & \(12\ .\ 14\) & \(-117{,}233\) & \(15\ .\ 18\) & \(-13{,}614\)\\
\(4\ .\ 5\) & \(+26{,}921\) & \(8\ .\ 12\) & \(+126{,}432\) & \(12\ .\ 15\) & \(-41{,}959\) & \(15\ .\ 19\) & \(-11{,}395\)\\
\(4\ .\ 6\) & \(+16{,}112\) & \(9\ .\ 12\) & \(+102{,}028\) & \(12\ .\ 16\) & \(-80{,}116\) & \(16\ .\ 23\) & \(+60{,}280\)\\
\(5\ .\ 6\) & \(-4{,}760\) & \(9\ .\ 13\) & \(-21{,}725\) & \(12\ .\ 17\) & \(-93{,}862\) & \(17\ .\ 18\) & \(+40{,}056\)\\
\(5\ .\ 7\) & \(+33{,}760\) & \(10\ .\ 11\) & \(+17{,}039\) & \(12\ .\ 18\) & \(-54{,}149\) & \(18\ .\ 19\) & \(-0{,}320\)\\
\(6\ .\ 7\) & \(+36{,}112\) & \(10\ .\ 12\) & \(+119{,}407\) & \(12\ .\ 19\) & \(-54{,}110\) & \(19\ .\ 20\) & \(-12{,}925\)\\
\(6\ .\ 8\) & \(+0{,}953\) & \(10\ .\ 13\) & \(+3{,}163\) & \(12\ .\ 20\) & \(-66{,}611\) & \(20\ .\ 21\) & \(+16{,}157\)\\
\end{tabular}\end{adjustbox}\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 451}\par\medskip

\par\medskip
{\centering
\setlength{\tabcolsep}{.24em}
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{|c|r||c|r||c|r||c|r|}
\noalign{\hrule height .8pt}
\multicolumn{1}{|c|}{\shortstack{\small Dreiecks-\\\small seite}}&\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Beobacht.\\\small Höhenuntersch.\\[2pt]\small (Meter)}}&
\multicolumn{1}{c|}{\shortstack{\small Dreiecks-\\\small seite}}&\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Beobacht.\\\small Höhenuntersch.\\[2pt]\small (Meter)}}&
\multicolumn{1}{c|}{\shortstack{\small Dreiecks-\\\small seite}}&\multicolumn{1}{c||}{\shortstack{\rule{0pt}{1pt}\\\small Beobacht.\\\small Höhenuntersch.\\[2pt]\small (Meter)}}&
\multicolumn{1}{c|}{\shortstack{\small Dreiecks-\\\small seite}}&\multicolumn{1}{c|}{\shortstack{\rule{0pt}{1pt}\\\small Beobacht.\\\small Höhenuntersch.\\[2pt]\small (Meter)}}\\[2pt]
\hline
\(20\ .\ 23\) & \(+45{,}529\) & \(23\ .\ 25\) & \(-73{,}042\) & \(26\ .\ 27\) & \(-64{,}712\) & \(29\ .\ 30\) & \(+76{,}108\)\\
\(21\ .\ 22\) & \(-0{,}489\) & \(23\ .\ 26\) & \(+156{,}588\) & \(26\ .\ 29\) & \(+120{,}811\) & \(29\ .\ 31\) & \(-206{,}580\)\\
\(21\ .\ 23\) & \(+32{,}189\) & \(23\ .\ 27\) & \(+94{,}387\) & \(27\ .\ 28\) & \(+904{,}843\) & \(30\ .\ 31\) & \(-283{,}596\)\\
\(22\ .\ 23\) & \(+28{,}984\) & \(24\ .\ 25\) & \(-17{,}355\) & \(27\ .\ 29\) & \(+185{,}210\) & \(30\ .\ 32\) & \(-349{,}366\)\\
\(22\ .\ 24\) & \(-25{,}602\) & \(25\ .\ 26\) & \(+229{,}312\) & \(28\ .\ 29\) & \(-719{,}612\) & \(31\ .\ 32\) & \(-64{,}334\)\\
\(23\ .\ 24\) & \(-58{,}265\) & \(25\ .\ 27\) & \(+169{,}527\) & \(28\ .\ 30\) & \(-648{,}427\) &  & \\
\end{tabular}\end{adjustbox}\par}
\par\medskip
\par\noindent\hspace*{\parindent}[Mithilfe dieser 3 Tabellen erhält man nun die Fehlergleichungen.
Aus der Höhenbeobachtung über der Seite \(1\ .\ 2\) erhält man zum Beispiel, wenn \(v_{1.2}\)
den Beobachtungsfehler bezeichnet,
\[
\begin{aligned}
+7{,}165+v_{1.2}&=+33{,}419+(2)-24{,}726-(1)\\
v_{1.2}&=+1{,}528+a,
\end{aligned}
\]
\noindent und über der Seite \(11\ .\ 15\):
\[
\begin{aligned}
+64{,}170+v_{11.15}&=+63{,}834+(12)+o-(8)-k\\
v_{11.15}&=-0{,}336-k+l+o.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Die Fehlergleichungen lauten:]
\[
\begin{aligned}
\makebox[0pt][r]{[}v_{1.2}&=+1{,}528+a &\qquad \makebox[0pt][r]{[}v_{7.8}&=+2{,}113-f+g\\
v_{1.3}&=-1{,}410+b &\qquad v_{7.9}&=-0{,}866-f+g+h\\
v_{1.4}&=-0{,}117+c &\qquad v_{7.10}&=-0{,}531-f+g+i\\
v_{2.3}&=+1{,}528-a+b &\qquad v_{8.9}&=-0{,}793+h\\
v_{3.4}&=+0{,}744-b+c &\qquad v_{8.10}&=+1{,}799+i\\
v_{3.5}&=-0{,}627-b+c+d &\qquad v_{8.11}&=+0{,}766+k\\
v_{4.5}&=-2{,}087+d &\qquad v_{8.12}&=-0{,}376+l\\
v_{4.6}&=+2{,}716+e &\qquad v_{9.12}&=-3{,}488-h+l\\
v_{5.6}&=-1{,}246-d+e &\qquad v_{9.13}&=+1{,}830-h+l+m\\
v_{5.7}&=-1{,}468-d+e+f &\qquad v_{10.11}&=-1{,}134-i+k\\
v_{6.7}&=+2{,}186+f &\qquad v_{10.12}&=+1{,}838-i+l\\
v_{6.8}&=]-0{,}717+g &\qquad v_{10.13}&=]-0{,}353-i+l+m\\
\end{aligned}
\]
\par\smallskip\noindent\hfill{\footnotesize 57\textsuperscript{*}}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 452}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\[
\begin{aligned}
\makebox[0pt][r]{[}v_{10.14}&=+0{,}915-i+l+n &\qquad \makebox[0pt][r]{[}v_{20.23}&=+0{,}766-t+w\\
v_{11.12}&=-0{,}657-k+l &\qquad v_{21.22}&=+0{,}545-u+v\\
v_{11.15}&=-0{,}336-k+l+o &\qquad v_{21.23}&=-1{,}827-u+w\\
v_{11.16}&=+0{,}624-k+l+p &\qquad v_{22.23}&=+1{,}322-v+w\\
v_{12.13}&=-1{,}372+m &\qquad v_{22.24}&=-0{,}940-v+w+x\\
v_{12.14}&=-0{,}333+n &\qquad v_{23.24}&=+1{,}417+x\\
v_{12.15}&=+0{,}453+o &\qquad v_{23.25}&=-0{,}684+y\\
v_{12.16}&=-0{,}770+p &\qquad v_{23.26}&=+0{,}519+z\\
v_{12.17}&=-0{,}182+q &\qquad v_{23.27}&=-0{,}313+\alpha\\
v_{12.18}&=-0{,}020+r &\qquad v_{24.25}&=+0{,}477-x+y\\
v_{12.19}&=+0{,}374+s &\qquad v_{25.26}&=+1{,}521-y+z\\
v_{12.20}&=+0{,}245+t &\qquad v_{25.27}&=-1{,}727-y+\alpha\\
v_{12.21}&=-1{,}062+u &\qquad v_{26.27}&=+1{,}679-z+\alpha\\
v_{12.22}&=-0{,}161+v &\qquad v_{26.29}&=+0{,}359-z+\alpha+\gamma\\
v_{12.23}&=+0{,}145+w &\qquad v_{27.28}&=+0{,}646+\beta\\
v_{13.14}&=+0{,}102-m+n &\qquad v_{27.29}&=-1{,}007+\gamma\\
v_{14.16}&=+0{,}686-n+p &\qquad v_{28.29}&=-1{,}674-\beta+\gamma\\
v_{15.18}&=+0{,}951-o+r &\qquad v_{28.30}&=+2{,}319-\beta+\gamma+\delta\\
v_{15\;19}&=-0{,}835-o+s &\qquad v_{29.30}&=-0{,}930+\delta\\
v_{16.23}&=+0{,}535-p+w &\qquad v_{29.31}&=-1{,}390+\varepsilon\\
v_{17.18}&=-0{,}181-q+r &\qquad v_{30.31}&=+0{,}448-\delta+\varepsilon\\
v_{18.19}&=+0{,}753-r+s &\qquad v_{30.32}&=+0{,}942-\delta+\varepsilon+\zeta\\
v_{19.20}&=+0{,}295-s+t &\qquad v_{31.32}&=]-0{,}942+\zeta.\\
v_{20.21}&=]-0{,}224-t+u &\qquad &\\
\end{aligned}
\]
\par\medskip
\par\noindent\hspace*{\parindent}[Setzt man die Gewichte der Fehlergleichungen sämtlich
gleich 1, so erhält man die folgenden Normalgleichungen, wobei
die Konstanten in Einheiten der dritten Dezimalstelle angegeben sind.]

\par\clearpage
\noindent\null\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 453}\par\medskip
{\setlength{\tabcolsep}{0pt}
\GaussNewcommand{\arraystretch}{1.25}
\GaussNewcommand{\GaussIXNormalTerm}[1]{\makebox[1.95em][r]{\(#1\)}}
\par\noindent
\begin{tabular}{@{}r*{14}{r}@{}}
\([0=\) & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+2a} & \GaussIXNormalTerm{-b} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+1} & \GaussIXNormalTerm{-a} & \GaussIXNormalTerm{+4b} & \GaussIXNormalTerm{-2c} & \GaussIXNormalTerm{-d} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-2b} & \GaussIXNormalTerm{+3c} & \GaussIXNormalTerm{+d} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-b} & \GaussIXNormalTerm{+c} & \GaussIXNormalTerm{+4d} & \GaussIXNormalTerm{-2e} & \GaussIXNormalTerm{-f} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+2} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-2d} & \GaussIXNormalTerm{+3e} & \GaussIXNormalTerm{+f} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+2} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-d} & \GaussIXNormalTerm{+e} & \GaussIXNormalTerm{+5f} & \GaussIXNormalTerm{-3g} & \GaussIXNormalTerm{-h} & \GaussIXNormalTerm{-i} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-3f} & \GaussIXNormalTerm{+4g} & \GaussIXNormalTerm{+h} & \GaussIXNormalTerm{+i} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-f} & \GaussIXNormalTerm{+g} & \GaussIXNormalTerm{+4h} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-2l} & \GaussIXNormalTerm{-m} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+2} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-f} & \GaussIXNormalTerm{+g} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+6i} & \GaussIXNormalTerm{-k} & \GaussIXNormalTerm{-3l} & \GaussIXNormalTerm{-m} & \GaussIXNormalTerm{-n}\\
\end{tabular}\par\smallskip
\par\noindent
\begin{tabular}{@{}r*{16}{r}@{}}
\(0=\) & \GaussIXNormalTerm{+1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-i} & \GaussIXNormalTerm{+5k} & \GaussIXNormalTerm{-3l} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-o} & \GaussIXNormalTerm{-p} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-3} & \GaussIXNormalTerm{-2h} & \GaussIXNormalTerm{-3i} & \GaussIXNormalTerm{-3k} & \GaussIXNormalTerm{+9l} & \GaussIXNormalTerm{+2m} & \GaussIXNormalTerm{+n} & \GaussIXNormalTerm{+o} & \GaussIXNormalTerm{+p} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+3} & \GaussIXNormalTerm{-h} & \GaussIXNormalTerm{-i} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+2l} & \GaussIXNormalTerm{+4m} & \GaussIXNormalTerm{-n} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-2} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-i} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+l} & \GaussIXNormalTerm{-m} & \GaussIXNormalTerm{+4n} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-p} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-k} & \GaussIXNormalTerm{+l} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+4o} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-r} & \GaussIXNormalTerm{-s} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+5} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-k} & \GaussIXNormalTerm{+l} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-n} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+4p} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-w}\\
\(0=\) & \GaussIXNormalTerm{-1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+2q} & \GaussIXNormalTerm{-r} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-3} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-o} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-q} & \GaussIXNormalTerm{+4r} & \GaussIXNormalTerm{-s} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-3} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-o} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-r} & \GaussIXNormalTerm{+4s} & \GaussIXNormalTerm{-t} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-2} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-s} & \GaussIXNormalTerm{+4t} & \GaussIXNormalTerm{-u} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-w}\\
\(0=\) & \GaussIXNormalTerm{-4} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-t} & \GaussIXNormalTerm{+4u} & \GaussIXNormalTerm{-v} & \GaussIXNormalTerm{-w}\\
\end{tabular}\par\smallskip
\par\noindent
\begin{tabular}{@{}r*{13}{r}@{}}
\(0=\) & \GaussIXNormalTerm{+2} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-u} & \GaussIXNormalTerm{+4v} & \GaussIXNormalTerm{-2w} & \GaussIXNormalTerm{-x} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+1} & \GaussIXNormalTerm{-p} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-t} & \GaussIXNormalTerm{-u} & \GaussIXNormalTerm{-2v} & \GaussIXNormalTerm{+6w} & \GaussIXNormalTerm{+x} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-v} & \GaussIXNormalTerm{+w} & \GaussIXNormalTerm{+3x} & \GaussIXNormalTerm{-y} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-x} & \GaussIXNormalTerm{+4y} & \GaussIXNormalTerm{-z} & \GaussIXNormalTerm{-\alpha}\\
\end{tabular}\par\smallskip
\par\noindent
\begin{tabular}{@{}r*{9}{r}@{}}
\(0=\) & \GaussIXNormalTerm{+2} & \GaussIXNormalTerm{-y} & \GaussIXNormalTerm{+4z} & \GaussIXNormalTerm{-2\alpha} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-\gamma} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-2} & \GaussIXNormalTerm{-y} & \GaussIXNormalTerm{-2z} & \GaussIXNormalTerm{+4\alpha} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+\gamma} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{+1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{+3\beta} & \GaussIXNormalTerm{-2\gamma} & \GaussIXNormalTerm{-\delta} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-3} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-z} & \GaussIXNormalTerm{+\alpha} & \GaussIXNormalTerm{-2\beta} & \GaussIXNormalTerm{+4\gamma} & \GaussIXNormalTerm{+\delta} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast}\\
\(0=\) & \GaussIXNormalTerm{-1} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-\beta} & \GaussIXNormalTerm{+\gamma} & \GaussIXNormalTerm{+4\delta} & \GaussIXNormalTerm{-2\varepsilon} & \GaussIXNormalTerm{-\zeta}\\
\(0=\) & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-2\delta} & \GaussIXNormalTerm{+3\varepsilon} & \GaussIXNormalTerm{+\zeta}\\
\(0=\)\makebox[0pt][l]{]} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{\ast} & \GaussIXNormalTerm{-\delta} & \GaussIXNormalTerm{+\varepsilon} & \GaussIXNormalTerm{+2\zeta.}\\
\end{tabular}\par
}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 454}\hfill{\small\textbf{NACHLASS.\quad HÖHENMESSUNGEN.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}Es können noch die folgenden Korrekturen angebracht werden:
\[
\begin{aligned}
f&=-0{,}001 & l&=-0{,}001 & q&=+0{,}001 & t&=+0{,}001\\
i&=-0{,}001 & m&=-0{,}001 & r&=+0{,}001 & u&=+0{,}001\\
k&=-0{,}001 & p&=-0{,}001 & s&=+0{,}001 & [\gamma&=+0{,}001].
\end{aligned}
\]
\par\noindent\hspace*{\parindent}[Demnach muss man den angenommenen Werten für die Höhen der
Dreieckspunkte (Tabelle I) noch die folgenden Korrekturen hinzufügen, wenn man zugleich
\((1)=0\) setzt:
\[
\begin{aligned}
(1)&=\phantom{-}0 & (9)&=\phantom{-}0 & (17)&=\phantom{-}0 & (25)&=-0{,}001\\
(2)&=\phantom{-}0 & (10)&=-0{,}001 & (18)&=\phantom{-}0 & (26)&=-0{,}001\\
(3)&=\phantom{-}0 & (11)&=-0{,}001 & (19)&=\phantom{-}0 & (27)&=-0{,}001\\
(4)&=\phantom{-}0 & (12)&=-0{,}001 & (20)&=\phantom{-}0 & (28)&=-0{,}001\\
(5)&=\phantom{-}0 & (13)&=-0{,}002 & (21)&=\phantom{-}0 & (29)&=\phantom{-}0\\
(6)&=\phantom{-}0 & (14)&=-0{,}001 & (22)&=-0{,}001 & (30)&=\phantom{-}0\\
(7)&=-0{,}001 & (15)&=-0{,}001 & (23)&=-0{,}001 & (31)&=\phantom{-}0\\
(8)&=\phantom{-}0 & (16)&=-0{,}002 & (24)&=-0{,}001 & (32)&=\phantom{-}0\quad.]
\end{aligned}
\]
\par\medskip
\begin{center}\rule{.18\linewidth}{.4pt}\end{center}
\par\bigskip
\begin{center}\small\textbf{BEMERKUNGEN.}\end{center}
\begingroup
\footnotesize
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\par\noindent\hspace*{\parindent}Die Notiz [1] befindet sich auf einem einzelnen Blatt.
In ihrer Formel II) und in der unmittelbar vorhergehenden Formel für \(h\)
wurde ein Schreibfehler korrigiert. Anstelle von \(\Delta\) steht im Original beide Male \(t\).
\par\noindent\hspace*{\parindent}Die Notizen [2] und [4] stammen aus 2 Handbüchern, die Notiz [3] aus einem
Rechnungsheft zur hannoverschen Gradmessung.
\par\noindent\hspace*{\parindent}Die Formeln in Art. [2] ergeben sich unmittelbar aus den Herleitungen
in Art. [1]. Aus der Formel oben auf S. 446
\[
\left(\tfrac ab\right)^{1-n}\mathbin{.}\cos\alpha
=\left(\tfrac{a}{a+h}\right)^{1-n}\mathbin{.}\cos\alpha
=\cos(\alpha+(1-n)t)
\]
\noindent folgt für \(\alpha=0\):
\[
\left(\tfrac{a}{a+h}\right)^{1-n}=\cos(1-n)t.
\]
\par\noindent\hspace*{\parindent}Schreibt man nun \(R\) für \(a\), \(v\) für \(t\) und
\(\varepsilon\) für den Refraktionskoeffizienten \(n\), so folgt hieraus,
da \(v-\varepsilon v=\delta\) gilt:
\[
\left(\tfrac{R}{R+h}\right)^{1-\varepsilon}=\cos\delta.
\]
\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{BEMERKUNGEN.\quad HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 455}\par\medskip
\begingroup
\footnotesize
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\par\noindent\hspace*{\parindent}Anstelle der in Art. [2] angegebenen Formel für
\(\dfrac{R+h}{R}\) stand im Original:
\[
\frac{R+h}{R}=
\frac{\cos\dfrac{2-\varepsilon}{2-2\varepsilon}\mathbin{.}\delta}
     {\cos\dfrac{\varepsilon}{2-2\varepsilon}\mathbin{.}\delta}.
\]
\par\noindent\hspace*{\parindent}Die Formel für \(h'-h\) in Art. [4], die \textsc{Gauss} bei der
Berechnung der Höhenunterschiede seiner südlichen Hauptdreieckspunkte verwendet hat,
setzt die Erde über die betrachtete Länge des Lichtstrahls ebenfalls
als Kugel voraus. Es sei \(M\) ihr Mittelpunkt und \(R\) ihr Radius,
ferner \(PM=R+h\) und \(P'M=R+h'\); \(z\) sei die Zenitdistanz des Lichtstrahls
von \(P'\) in \(P\) und \(z'\) die Zenitdistanz von \(P\) in \(P'\); die zugehörigen
Refraktionswinkel seien \(\delta z\) und \(\delta z'\).
\par\noindent\hspace*{\parindent}Setzt man
\[
z+\delta z=90^{0}+a\quad\text{und}\quad z'+\delta z'=90^{0}+a',
\]
\noindent so gilt im Dreieck \(PMP'\):
\[
h'-h=(2R+h+h')\operatorname{tang}\tfrac12(a'-a)\operatorname{tang}\tfrac12(a'+a),
\]
\noindent oder, da für kleine Winkel näherungsweise \(\operatorname{tang}x=x\,{}^3\!\surd\sec x^2\) gilt,
\[
h'-h=(R+\tfrac12(h+h'))c\mathbin{.}\tfrac12(a'-a)
(\sec\tfrac12(a'-a)\sec\tfrac12(a'+a))^{\frac23},
\]
\noindent wobei der Winkel \(PMP'=c=a'+a\) ist.
\par\noindent\hspace*{\parindent}Weil \(Rc=r\) ist und außerdem für kleine Winkel
\[
(\sec\tfrac12(a'-a)\sec\tfrac12(a'+a))^2
=1+\tfrac12(a'a'+aa)=\sec a\sec a'
\]
\noindent gilt, folgt hieraus:
\[
h'-h=\tfrac12(a'-a)(\sec a\sec a')^{\frac13}(r+\tfrac12(h+h')c).
\]
\par\noindent\hspace*{\parindent}\textsc{Gauss} setzte bei der Berechnung der Höhenunterschiede
die Refraktionswinkel \(\delta z\) und \(\delta z'\) gleich.
In den meisten Fällen wurde für diese Berechnung die Formel
\[
h'-h=s\operatorname{tang}\tfrac12(z'-z)
\]
\noindent verwendet, in der \(s\) die Dreiecksseite bezeichnet.
\par\noindent\hspace*{\parindent}Die Tabellen in der Notiz [5] über die Höhenausgleichung der
Dreieckspunkte wurden nach Aufzeichnungen auf einer Seite des Handbuchs mit dem Titel
»Aufsätze, Notizen und Rechnungen, zur Mathematik gehörig« zusammengestellt;
die Spaltenüberschriften wurden hinzugefügt. Den Abschluss dieser
Ausgleichung gab \textsc{Gauss} in seinem Brief an \textsc{Olbers} vom
2. April 1826 (S. 377) bekannt. Dass die verwendeten Näherungswerte (in der ersten Tabelle)
nahezu mit den ausgeglichenen Werten übereinstimmen, liegt daran, dass wahrscheinlich
bereits eine Ausgleichung vorausgegangen ist. Auch bei den Ausgleichungen der
Stationsbeobachtungen findet man häufig, dass \textsc{Gauss} nach Abschluss der
Ausgleichung die Fehler- und Normalgleichungen nochmals aufgestellt hat
(siehe die Stationsausgleichungen für Brillit und Wilsede, S. 265/270).
In den Fehlergleichungen auf S. 451/452 wurden mehrere Schreibfehler berichtigt.
\par\noindent\hspace*{\parindent}Setzt man in diese Fehlergleichungen die Werte der Korrekturen ein,
so ergibt sich der mittlere Fehler eines ausgeglichenen Höhenunterschieds
\[
=\surd\frac{100{,}3719}{71-31}=\pm1{,}584\,\text{m}.
\]
\par\noindent\hspace*{\parindent}Es sei noch erwähnt, dass die Höhenwinkel in der Regel aus
20 Wiederholungen ermittelt wurden.
\par\noindent\hspace*{\parindent}Die im Brief an \textsc{Olbers} vom 19. Februar 1825, S. 373/374,
mitgeteilten Höhenangaben sind vorläufige Werte.\par\noindent\hfill\textsc{Krüger.}\par
\endgroup
\par\medskip
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 456}\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\null\par\medskip
\vspace*{.23\textheight}
\begin{center}
[Tafeln für barometrische Höhenmessung.]
\par\bigskip
{\footnotesize
\begin{tabular}{c}
\hline
Astronomisches Jahrbuch für das Jahr 1818.\quad Berlin 1815.\quad S. 169---172.\\
\hline
\end{tabular}}
\end{center}
\par\noindent\hspace*{\parindent}Die Höhenmessung mit dem Barometer ist zwar kein astronomisches Thema,
doch wird es unter den Lesern des Jahrbuchs wohl niemanden geben, den sie nicht ebenfalls interessiert,
und so glaube ich, dass ihnen eine kleine Tafel dafür willkommen sein wird,
die ich vor einiger Zeit für meinen eigenen Gebrauch berechnet habe. Für \textls[120]{mich} ist sie
bequemer als alle umfangreichen Hilfstafeln; sie gibt den
\textsc{Laplace}'schen Ausdruck mit voller Genauigkeit wieder. Auch bei anderen Gelegenheiten, etwa bei der Aberration,
der Nutation und den korrespondierenden Sonnenhöhen, hat man die neu eingerichteten Tafeln, die in Verbindung mit
Logarithmentafeln das Gesuchte möglichst bequem liefern, mit Beifall aufgenommen; ich hoffe,
dass dies auch bei den vorliegenden Tafeln der Fall sein wird. Man kann sie leicht auf
das leere Blatt der gewohnten Logarithmentafel abschreiben.
\begin{center}Tafel I.\end{center}

{\centering
\setlength{\tabcolsep}{.75em}
\begin{tabular}{@{\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt}}
\noalign{\hrule height .8pt}
\rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)} & \rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)} & \rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)} & \rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)}\\
\hline
\rule{0pt}{1.35\baselineskip}\(-10^{0}\) & \(4{,}25337\) & \(-5^{0}\) & \(4{,}25892\) & \(0^{0}\) & \(4{,}26439\) & \(+5^{0}\) & \(4{,}26980\)\\
\(-9\) & \(4{,}25448\) & \(-4\) & \(4{,}26002\) & \(+1\) & \(4{,}26548\) & \(+6\) & \(4{,}27087\)\\
\(-8\) & \(4{,}25560\) & \(-3\) & \(4{,}26111\) & \(+2\) & \(4{,}26658\) & \(+7\) & \(4{,}27195\)\\
\(-7\) & \(4{,}25671\) & \(-2\) & \(4{,}26220\) & \(+3\) & \(4{,}26765\) & \(+8\) & \(4{,}27301\)\\
\(-6\) & \(4{,}25781\) & \(-1\) & \(4{,}26330\) & \(+4\) & \(4{,}26872\) & \(+9\) & \(4{,}27408\)\\
\(-5\) & \(4{,}25892\) & \(0\) & \(4{,}26439\) & \(+5\) & \(4{,}26980\) & \(+10\) & \(4{,}27514\)\\
\end{tabular}\par}

\par\clearpage
\noindent\null\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 457}\par\medskip

{\centering
\setlength{\tabcolsep}{.75em}
\begin{tabular}{@{\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r@{\hspace{\tabcolsep}\vrule width .8pt}}
\noalign{\hrule height .8pt}
\rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)} & \rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)} & \rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)} & \rule[-.8\baselineskip]{0pt}{2.35\baselineskip}\makebox[2.5em][c]{\(t+t'\)} & \makebox[3.6em][c]{\(A\)}\\
\hline
\rule{0pt}{1.35\baselineskip}\(+10^{0}\) & \(4{,}27514\) & \(+20^{0}\) & \(4{,}28564\) & \(+30^{0}\) & \(4{,}29588\) & \(+40^{0}\) & \(4{,}30589\)\\
\(11\) & \(4{,}27620\) & \(21\) & \(4{,}28667\) & \(31\) & \(4{,}29689\) & \(41\) & \(4{,}30688\)\\
\(12\) & \(4{,}27726\) & \(22\) & \(4{,}28770\) & \(32\) & \(4{,}29790\) & \(42\) & \(4{,}30787\)\\
\(13\) & \(4{,}27832\) & \(23\) & \(4{,}28874\) & \(33\) & \(4{,}29891\) & \(43\) & \(4{,}30885\)\\
\(14\) & \(4{,}27937\) & \(24\) & \(4{,}28976\) & \(34\) & \(4{,}29991\) & \(44\) & \(4{,}30984\)\\
\(15\) & \(4{,}28042\) & \(25\) & \(4{,}29079\) & \(35\) & \(4{,}30092\) & \(45\) & \(4{,}31082\)\\
\(16\) & \(4{,}28147\) & \(26\) & \(4{,}29181\) & \(36\) & \(4{,}30192\) & \(46\) & \(4{,}31179\)\\
\(17\) & \(4{,}28251\) & \(27\) & \(4{,}29283\) & \(37\) & \(4{,}30291\) & \(47\) & \(4{,}31277\)\\
\(18\) & \(4{,}28356\) & \(28\) & \(4{,}29385\) & \(38\) & \(4{,}30391\) & \(48\) & \(4{,}31374\)\\
\(19\) & \(4{,}28460\) & \(29\) & \(4{,}29487\) & \(39\) & \(4{,}30490\) & \(49\) & \(4{,}31471\)\\
\(20\) & \(4{,}28564\) & \(30\) & \(4{,}29588\) & \(40\) & \(4{,}30589\) & \(50\) & \(4{,}31568\)\\
\end{tabular}\par}
\par\bigskip
\begin{center}
Tafel II.\par\medskip
Korrektur von \(A\).\quad Argument: die Polhöhe.
\end{center}
{\centering
\setlength{\tabcolsep}{.85em}
\begin{tabular}{r|r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r|r@{\hspace{\tabcolsep}\vrule width .8pt\hspace{\tabcolsep}}r|r|r}
Polh. & \makebox[1.7em][c]{\(+\)} & &
Polh. & \makebox[1.7em][c]{\(+\)} & &
Polh. & \makebox[1.7em][c]{\(+\)} & \\[4pt]
\(0^{0}\) & \(124\) & \(90^{0}\) & \(15^{0}\) & \(107\) & \(75^{0}\) & \(30^{0}\) & \(62\) & \(60^{0}\)\\
\(1\) & \(123\) & \(89\) & \(16\) & \(105\) & \(74\) & \(31\) & \(58\) & \(59\)\\
\(2\) & \(123\) & \(88\) & \(17\) & \(102\) & \(73\) & \(32\) & \(54\) & \(58\)\\
\(3\) & \(123\) & \(87\) & \(18\) & \(100\) & \(72\) & \(33\) & \(50\) & \(57\)\\
\(4\) & \(122\) & \(86\) & \(19\) & \(.97\) & \(71\) & \(34\) & \(46\) & \(56\)\\
\(5\) & \(122\) & \(85\) & \(20\) & \(95\) & \(70\) & \(35\) & \(42\) & \(55\)\\
\(6\) & \(121\) & \(84\) & \(21\) & \(92\) & \(69\) & \(36\) & \(38\) & \(54\)\\
\(7\) & \(120\) & \(83\) & \(22\) & \(89\) & \(68\) & \(37\) & \(34\) & \(53\)\\
\(8\) & \(119\) & \(82\) & \(23\) & \(86\) & \(67\) & \(38\) & \(30\) & \(52\)\\
\(9\) & \(118\) & \(81\) & \(24\) & \(83\) & \(66\) & \(39\) & \(26\) & \(51\)\\
\(10\) & \(116\) & \(80\) & \(25\) & \(79\) & \(65\) & \(40\) & \(21\) & \(50\)\\
\(11\) & \(115\) & \(79\) & \(26\) & \(76\) & \(64\) & \(41\) & \(17\) & \(49\)\\
\(12\) & \(113\) & \(78\) & \(27\) & \(73\) & \(63\) & \(42\) & \(13\) & \(48\)\\
\(13\) & \(111\) & \(77\) & \(28\) & \(69\) & \(62\) & \(43\) & \(9\) & \(47\)\\
\(14\) & \(109\) & \(76\) & \(29\) & \(65\) & \(61\) & \(44\) & \(4\) & \(46\)\\
\(15\) & \(107\) & \(75\) & \(30\) & \(62\) & \(60\) & \(45\) & \(0\) & \(45\)\\
\rule{0pt}{1.35\baselineskip} & \makebox[1.7em][c]{\(-\)} & Polh &
& \makebox[1.7em][c]{\(-\)} & Polh. &
& \makebox[1.7em][c]{\(-\)} & Polh.\\
\end{tabular}\par}
\par\bigskip\noindent\hspace*{.03\linewidth}{\footnotesize IX.}\hfill{\footnotesize 58}\hspace*{.12\linewidth}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 458}\hfill{\small\textbf{HÖHENMESSUNGEN.}}\hfill\null\par\medskip
\begin{center}
{\large Tafel III.}\par\medskip
\begingroup\setlength{\tabcolsep}{12pt}\GaussNewcommand{\arraystretch}{1.05}
\begin{tabular}{r|r@{\hspace{12pt}\vrule width .9pt\hspace{12pt}}r|r@{\hspace{12pt}\vrule width .9pt\hspace{12pt}}r|r}
&$+$&&$+$&&$+$\\
1,9&1&2,8&4&3,4&17\\
2,3&1&2,9&5&3,5&22\\
2,4&2&3,0&7&3,6&27\\
2,5&2&3,1&9&3,7&34\\
2,6&3&3,2&11&3,8&43\\
2,7&3&3,3&14&3,9&54\\
2,8&4&3,4&17&&\\
\end{tabular}\endgroup
\par\bigskip\bigskip
{\large Gebrauch der Tafeln.}
\end{center}
\par\noindent\hspace*{\parindent}$t$, $t'$ Temperatur der Luft; $T$, $T'$ Temperatur des Quecksilbers (nach Réaumur); $b$, $b'$ Barometerstand (in \textls[120]{beliebiger} Maßeinheit).

\par\noindent\hspace*{\parindent}Man vermindert $\log b$ und $\log b'$ um $10T$ bzw. $10T'$ (als Einheiten der $5^{\mathrm{ten}}$ Dezimalstelle verstanden) und zieht die so korrigierten Logarithmen voneinander ab; die Differenz sei $=u$. Man addiert $\log u$ und $A$, nachdem man den letzteren Wert, falls man es für nötig hält, nach der zweiten Tafel korrigiert hat (sie gibt wie die dritte Tafel Einheiten in der $5^{\mathrm{ten}}$ Dezimalstelle an); die Summe sei $=v$. Diese Größe erhält noch eine kleine Korrektur aus Tafel III, deren Argument $v$ selbst ist. Das so korrigierte $v$ ist der Logarithmus des Höhenunterschieds in Metern. Will man den Höhenunterschied in Toisen haben, addiert man zum Logarithmus noch $9{,}71018$.
\par\medskip
\noindent\hspace*{.5em}\begin{tabular}{l@{\quad}l@{\quad}l@{\quad}l@{\quad}l}
Beispiel.&$t=15^\circ{,}3,$&$T=14{,}9,$&$b=735{,}581\,\mathrm{mm},$&Polhöhe $=45^\circ$.\\
&$t'=3{,}2,$&$T'=7{,}8,$&$b'=537{,}203$&
\end{tabular}
\par\noindent\hspace*{1.5cm}\begingroup\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{r@{\ }c@{\ }r@{\quad}c@{\ }r@{\ }l}
$\log b$&$=$&$2{,}86663$&Korr.&$-149$&\\
$\log b'$&$=$&$2{,}73014$&»&$-78$&\\\cline{2-3}\cline{5-5}
&&$0{,}13649$&»&$-71$&\qquad .\\
$u$&$=$&$0{,}13578$&&&\\\cline{2-3}
$\log u$&$=$&$9{,}13284$&&&\\
$A$&$=$&$4{,}28408$&&&\\
Korr.&$=$&$0$&&&\\\cline{2-3}
$v$&$=$&$3{,}41692$&Korr.&$+18$&$.\ .\ .\ .\ 3{,}41710=\log2612{,}8\,\mathrm{m}.$
\end{tabular}\endgroup
\begin{center}\rule{3.5cm}{.4pt}\end{center}

\clearpage\null\vspace*{6.7cm}
\begin{center}{\fontsize{24}{30}\selectfont\textls[160]{HELIOTROP.}}\end{center}
\par\vspace*{11cm}\noindent\makebox[.86\linewidth][r]{58\textsuperscript{*}}\par
\clearpage\null
\clearpage\vspace*{2.7cm}
\begin{center}
\begin{tabular}{c}\hline
\small\textbf{Göttingische gelehrte Anzeigen.\quad 126. Stück.\quad 9. August 1821.\quad S. 1249--1254.}\\\hline
\end{tabular}\par\bigskip
{\large [Über den Heliotrop.]}
\end{center}
\par\noindent\hspace*{\parindent}Wer mit der höheren Geodäsie vertraut ist, kennt die Schwierigkeiten, für die Bildung \textls[120]{großer} Dreiecke wirklich geeignete Zielpunkte zu finden. Hohe Kirchtürme stehen in manchen Gegenden nicht an geeigneten Stellen, und auch die vorhandenen Türme bieten oft nicht die gewünschten Möglichkeiten, die Instrumente aufzustellen und die gemessenen Winkel zu zentrieren. Auch sind sie häufig nicht so regelmäßig gebaut, wie es für die größtmögliche Genauigkeit wünschenswert ist. Eigens gebaute Signaltürme haben, abgesehen von dem Aufwand an Geld und Zeit für ihre Errichtung, mit den Kirchtürmen gemeinsam, dass sie sich aus beträchtlicher Entfernung schwer erkennen und anvisieren lassen, wenn sie sich vor einem nahen dunklen Hintergrund abzeichnen. Gibt man ihnen eine helle Farbe, zeigen sie je nach Sonnenbeleuchtung eine wechselnde und äußerst nachteilige Phase. Selbst die vollkommensten Signaltürme, die geschwärzt sind und sich gegen den Himmel abzeichnen, sind in \textls[120]{sehr} großen Entfernungen nicht ganz frei von einer störenden Phase, wenn man zugleich eine von der Sonne beleuchtete und eine im Schatten liegende Seitenfläche sieht. Messungen bei Nacht mithilfe von \textsc{Argand}-Lampen sind diesen Fehlern zwar nicht unterworfen, bringen dafür aber, besonders auf schwer zugänglichen Bergen, andere Unannehmlichkeiten mit sich, die zu offensichtlich sind, als dass sie hier besprochen werden müssten.

\par\noindent\hspace*{\parindent}Diese Überlegungen haben Herrn Hofrat \textsc{Gauss} veranlasst, für die

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 462}\hfill{\small\textbf{HELIOTROP.}}\hfill\null\par\medskip
\noindent auf allerhöchsten Befehl im Königreich Hannover durchzuführende Gradmessung ein neues Hilfsmittel zu entwerfen, das sich, und sei es nur neben dem genannten, bei der großräumigen Triangulation vorteilhaft einsetzen ließe. Der Erfolg hat seine Erwartungen noch weit übertroffen.

\par\noindent\hspace*{\parindent}Eine auf photometrische Überlegungen gestützte Untersuchung hatte ihn schon früher davon überzeugt, dass das von einem sehr kleinen Planspiegel reflektierte Sonnenlicht selbst in den größten bei Triangulationen vorkommenden Entfernungen noch stark genug sein müsse, um einen ausgezeichneten Zielpunkt abzugeben. Um diese Idee zu nutzen, kam es darauf an, ein Instrument zu entwerfen, mit dessen Hilfe das Sonnenlicht überall genau in jede nötige Richtung gelenkt werden kann. Zugleich musste sich ein solches Instrument überall leicht aufstellen und bedienen lassen, und der Mittelpunkt des reflektierenden Spiegels musste bei den Bewegungen, die nötig sind, um der wandernden Sonne gleichsam zu folgen, immer vollkommen in Ruhe bleiben. Für ein solches Instrument, das diese \textls[120]{Lenkung des Sonnenlichts} in jede beliebige Richtung auf die beschriebene Weise vollkommen auszuführen vermag, scheint der Name \textls[120]{Heliotrop} am besten geeignet, mindestens ebenso gut wie für zwei bekannte Produkte des Pflanzen- und Mineralreichs.

\par\noindent\hspace*{\parindent}Weitere Überlegungen zu diesem Gegenstand haben Herrn Hofrat \textsc{Gauss} zu zwei ganz unterschiedlichen Bauweisen eines Heliotrops geführt. Unser geschickter Herr Inspektor \textsc{Rumpf} hat bereits ein solches Instrument nach der einen Bauweise vorzüglich ausgeführt, und an einem zweiten nach der anderen Bauweise arbeitet derselbe Handwerker jetzt. Eine vollständige Beschreibung, die für unsere Blätter ungeeignet wäre, wird an anderer Stelle gegeben. --- Um noch vor der Fertigstellung des genannten Heliotrops wirkliche Versuche über die Stärke des reflektierten Sonnenlichts machen zu können, kam Herr Hofrat \textsc{Gauss} noch auf eine dritte Idee. Mit ihr lässt sich jeder Spiegelsextant zu einem recht vollkommenen Heliotrop umbauen, ja nötigenfalls sogar ohne jeden Zusatz als Heliotrop verwenden, wenn er nur auf ein gutes Stativ gesetzt werden kann. Herr Hofrat \textsc{Gauss} ließ nämlich Herrn Inspektor \textsc{Rumpf} am großen Spiegel eines Sextanten einen dritten Planspiegel so befestigen, dass dessen

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 463}\par\medskip
\noindent Ebene senkrecht auf der Ebene des Sextanten steht und mit der Ebene des großen Spiegels einen Winkel bildet, der den Winkel zwischen der Visierlinie (die nötigenfalls erst durch Einziehen feiner Kreuzfäden festzulegen ist) und der Ebene des kleinen Spiegels zu einem rechten Winkel ergänzt. Sobald man einen solchen Sextanten so ausrichtet, als wollte man den Winkelabstand eines Objekts vom Mittelpunkt (ja, sofern alles gut gearbeitet und justiert ist, von irgendeinem Punkt) der Sonnenscheibe messen, reflektiert der dritte Spiegel das Sonnenlicht in Richtung des Objekts, gleichgültig, welches von beiden man direkt sieht. Steht ein solcher Sextant auf einem guten Stativ, lässt sich mit etwas Übung das reflektierte Sonnenlicht ohne Unterbrechung zum gewünschten Punkt senden. Fehlt der dritte Spiegel, kann der große Spiegel selbst an seine Stelle treten, wenn man bei vollkommen unveränderter Ebene die Alhidade rasch um den zuvor genannten Winkel vorschiebt (oder nominell auf dem Gradbogen um den doppelten Winkel). Mit dieser letzten Methode lässt sich offensichtlich nur eine unterbrochene Reflexion erzielen. Doch kann man mit Übung, der nötigen Sorgfalt und ein paar kleinen Kunstgriffen, deren Beschreibung hier zu weit führen würde, das Sonnenlicht jeweils zwei Minuten und länger zum vorgegebenen Punkt reflektieren. Die beiden letzteren Methoden haben übrigens offensichtlich den kleinen Nachteil, dass der Mittelpunkt des reflektierenden Spiegels bei feststehendem Stativ nicht vollkommen in Ruhe bleibt. In den meisten Fällen wird dies jedoch so gut wie unerheblich sein. Hält man es für nötig, kann man auch leicht fortwährend etwas nachjustieren oder dies bei der Berechnung berücksichtigen. Die Anwendbarkeit ist natürlich auch auf den durch die Größe des Gradbogens am Sextanten vorgegebenen Winkelabstand der Sonne vom Objekt beschränkt.

\par\noindent\hspace*{\parindent}Bevor wir die Ergebnisse der Versuche mit dem Heliotrop anführen, sei bemerkt, dass alle zur Reflexion verwendeten Spiegel 2 Zoll breit und $1\frac14$ Zoll hoch sind. Die Erfahrung hat bestätigt, was Herr Hofrat \textsc{Gauss} schon aus photometrischen Gründen vorausberechnet hatte, nämlich dass bei einigermaßen günstigen Umständen größere Abmessungen ganz unnötig wären, wenigstens für den geodätischen Gebrauch. Bei der zweiten oben erwähnten Bauweise kann man übrigens
\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 464}\hfill{\small\textbf{HELIOTROP.}}\hfill\null\par\medskip
\noindent auch nach Belieben einen größeren Spiegel anbringen lassen, ohne sonst die Abmessungen des Instruments zu vergrößern.
\begin{center}
\begin{tikzpicture}[x=.007cm,y=-.007cm,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (2030,910);
\draw[line width=.65pt] (655,75) circle[radius=.238cm];
\fill (655,75) circle[radius=.0301cm];
\draw[line width=.45pt] (702,125)--(1165,750);
\draw[line width=.45pt] (78,750)--(1165,750)--(1976,740);
\draw[line width=.65pt] (644,735)--(977,735)--(979,740)--(979,760)--(975,765)--(646,766)--(641,760)--(641,741)--cycle;
\draw[line width=.65pt] (608,743)--(641,741)--(642,759)--(610,759)--(606,754)--cycle;
\draw[line width=.5pt] (877,618)--(1413,858);
\draw[line width=.5pt] (1234,607)--(1102,868);
\draw[line width=.5pt,dash pattern=on 0pt off 2.7pt] (884,634)--(1403,867);
\draw[line width=.5pt,dash pattern=on 0pt off 2.7pt] (1239,618)--(1116,867);
\end{tikzpicture}
\end{center}
\par\noindent\hspace*{\parindent}Über die Entfernung von der hiesigen Sternwarte zum Hohehagen, einem Hauptdreieckspunkt der Gradmessung (beinahe 2 geografische Meilen), war das Licht sowohl des eigentlichen Heliotrops als auch des zum Heliotrop umgebauten Sextanten bei hellem Sonnenschein mit bloßem Auge überaus schön zu sehen. Im Fernrohr des Theodoliten war es eigentlich zu stark, während allein das von einer hellen Wolke reflektierte Licht den schönsten denkbaren Zielpunkt ergab. Offensichtlich lässt sich das reflektierte Sonnenlicht selbst, wo man es wünscht, leicht nach Belieben abschwächen, indem man einen Teil des Spiegels abdeckt.

\par\noindent\hspace*{\parindent}Über die Entfernung vom Hils (einem anderen Hauptdreieckspunkt) zum Meridianzeichen der Sternwarte, fast 5 geografische Meilen, war das Licht beider Instrumente ebenfalls noch mit bloßem Auge ausgezeichnet zu sehen, wie ein schönes Sternchen, und bot im Fernrohr des Theodoliten einen hervorragenden Zielpunkt. Bei nebliger Luft ließ sich manchmal weder vom Bergrücken des Hils noch vom dort gebauten Signalturm im Fernrohr des Theodoliten eine Spur erkennen. Das Heliotroplicht schien dann wie ein prachtvoller Stern am blauen Himmel zu schweben.

\par\noindent\hspace*{\parindent}Die wichtigsten Versuche wurden erst in den letzten Tagen angestellt. Herr Professor \textsc{Encke}, Leiter der Seeberger Sternwarte, war auf Einladung von Herrn Hofrat \textsc{Gauss} hierhergekommen, um den Gebrauch des Spiegelsextanten ohne dritten Spiegel als Heliotrop und die dabei anzuwendenden

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 465}\par\medskip
\noindent kleinen Kunstgriffe kennenzulernen. Er begab sich dann auf den Inselsberg, während Herr Hofrat \textsc{Gauss} mit den Messungen auf dem Hohehagen begann. Ersterer sandte das Sonnenlicht mit dem als Heliotrop verwendeten Sextanten in Abständen zum Hohehagen (Entfernung 85000 Meter oder $11\frac12$ geografische Meilen), von wo es mit dem eigentlichen Heliotrop zum Inselsberg gelenkt wurde. Die Versuche und Beobachtungen wurden vom 19. bis 29. Juli unter abwechselnd ungünstigen und günstigen Bedingungen fortgesetzt und hatten den bestmöglichen Erfolg. Das Heliotroplicht lieferte beiden Beobachtern die schönsten denkbaren Zielpunkte. Häufig erschien es wie ein schönes Sternchen, während man im selben Fernrohr den Umriss des Berges kaum oder gar nicht erkennen konnte. Einer der Beobachter befand sich zuweilen in Nebel und Regen, während das Heliotroplicht von der anderen Seite kräftig hindurchdrang. Einige Male glaubten sogar mehrere Anwesende mit besonders scharfen Augen auf dem Hohehagen, den Lichtpunkt auf dem Inselsberg mit bloßem Auge erkennen zu können. Wir können noch hinzufügen, dass die auf das Heliotroplicht bezogenen Winkelmessungen selbst auf beiden Seiten so gut übereinstimmten, wie man es in einer so großen Entfernung von keinem anderen Signal außer unter ganz besonders günstigen Umständen hätte erwarten dürfen.

\par\noindent\hspace*{\parindent}Diese Erfahrungen zeigen bereits zweifelsfrei, dass bei der Verwendung von Heliotroplicht der Größe der zu bildenden Dreiecke nur noch die Grenzen gesetzt sind, die sich aus der Erdkrümmung ergeben.

\par\noindent\hspace*{\parindent}Der Bedarf der höheren Geodäsie hat den Anstoß zu diesem Instrument gegeben. Deshalb beschränken wir uns hier darauf, die genannten Erfahrungen zu schildern, ohne die naheliegende Aussicht auf einen künftigen, vielleicht noch wichtigeren Gebrauch eines so kräftig den Raum durchdringenden Mittels für die telegrafische Signalgebung in Krieg und Frieden jetzt weiterzuverfolgen.
\par\vfill\noindent\makebox[0pt][l]{IX.}\makebox[.86\linewidth][r]{59}\par

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 466}\hfill{\small\textbf{HELIOTROP.}}\hfill\null\par\bigskip\bigskip
\begin{center}
\begin{tabular}{c}\hline
\small\textbf{Astronomisches Jahrbuch für das Jahr 1825.\quad Berlin 1822.\quad S. 103 und 104.}\\\hline
\end{tabular}\par\bigskip
{\large Erfindung eines Heliotrops,\\
von Herrn Hofrat Ritter \textsc{Gauss} in Göttingen unter dem 26. Dezember 1821\\
eingesandt.}
\end{center}
\par\noindent\hspace*{\parindent}Sie werden mein langes Schweigen entschuldigen, wenn ich Ihnen sage, dass ich den größten Teil des Jahres nicht hier war und sogar noch im Spätherbst nach Altona gereist bin, um den \textsc{Ramsden}schen Zenitsektor in Empfang zu nehmen. Von dort bin ich erst vor Kurzem hierher zurückgekehrt.

\par\noindent\hspace*{\parindent}Bei meiner Triangulation, bei der ich bisher an fünf Dreieckspunkten die Winkel gemessen habe, habe ich versucht, die Dreiecke so groß wie möglich zu machen. Über das neue Hilfsmittel, das ich hierfür eingesetzt habe, den \textls[120]{Heliotrop}, und über die ersten großräumigen Versuche damit werden Sie die Nachricht in Nr. 126 der hiesigen gelehrten Anzeigen gelesen haben. Seitdem habe ich ihn ständig verwendet, sowohl als Zielpunkt bei Winkelmessungen als auch mit nicht weniger Erfolg zur telegrafischen Signalgebung. Die gewaltige Wirkung des von einem Spiegel von 2 Zoll Breite und $1\frac14$ Zoll Höhe reflektierten Sonnenlichts, das in Entfernungen von 5, 6, $7\frac12$, ja einmal sogar von $9\frac13$ geografischen Meilen mit \textls[120]{bloßem Auge} gesehen wurde, versetzt gewöhnlich diejenigen in Erstaunen, die es zum ersten Mal erleben und nicht durch theoretische Berechnung darauf vorbereitet sind. Bei einigermaßen günstiger Beschaffenheit der Luft sind der Größe der Dreiecksseiten jetzt nur noch durch die Erdkrümmung Grenzen gesetzt, zumal wenn man die Spiegel etwas größer macht, wie ich es bei zwei neu angefertigten Heliotropen ganz verschiedener Bauweise getan habe.
\begin{center}\rule{3.5cm}{.4pt}\end{center}

\par\clearpage
\noindent\null\hfill{\small\textbf{BRIEFWECHSEL.\quad HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 467}\par
\vspace*{4.2cm}
\begin{center}{\fontsize{19}{24}\selectfont\textls[80]{BRIEFWECHSEL.}}\end{center}
\vspace*{1.5cm}
\begin{center}{\large\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 1. Juli 1821.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Mir kam es inzwischen zunächst nur darauf an, einige Erfahrungen über die Strahlkraft der Spiegel selbst zu sammeln. Zuerst habe ich Verschiedenes versucht. Ich befestigte einen Spiegel am Deckel des Fernrohrs eines Theodoliten und versuchte, ihn anhand zuvor mühsam berechneter Azimute und Höhen so auszurichten, dass er das Licht in eine bestimmte Richtung warf. Das misslang jedoch völlig. Der Deckel war etwas schwergängig und ließ sich nicht zuverlässig immer wieder in dieselbe Stellung bringen. Es blieben Abweichungen von $20'$, die dieses Verfahren ganz unbrauchbar machten, sofern der Spiegel nicht fester am Fernrohr befestigt werden konnte, sodass dieses offen blieb. Der Ärger über die vergebliche Mühe brachte mich inzwischen auf eine andere Idee, die sich vollkommen bewährt hat. Schon der bloße Spiegelsextant auf einem guten Stativ leistet das Verlangte, wenn auch nicht so vollkommen wie ein eigentlicher Sonnenspiegel. Beträgt der Winkel, den die Visierlinie (die, sofern sie nicht schon vorhanden ist, erst durch einen Faden oder ein Fadenkreuz festgelegt werden muss) mit dem kleinen Spiegel bildet, $=90^\circ-a$, und sind das Sonnenbild und das Objekt, zu dem das Licht geworfen werden soll, wie üblich zur Berührung gebracht, als wollte man den Winkel messen --- gleichgültig, ob man ersteres oder letzteres direkt sieht ---, braucht man nur bei unveränderter Ebene die Alhidade um $a$ (oder nominell $2a$) vorzuschieben, um das Gewünschte zu erreichen. Mit etwas Übung lässt sich die Stellung leicht so wählen, dass jene Koinzidenz
\par\medskip\noindent\makebox[.86\linewidth][r]{59\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 468}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip
\noindent erst nach ein paar Minuten eintreten würde. Wenn man sich dann mit dem Ablesen und Weiterrücken der Alhidade beeilt, gelingt es wohl, dass der Beobachter dort, wohin das Licht geworfen wird, über 2 Minuten den vollen Glanz genießt. Offenbar ist die Mühe unvergleichlich geringer, wenn direkt am großen Spiegel, senkrecht zur Ebene des Sextanten, unter der Neigung $a$ ein dritter Spiegel befestigt ist. Dadurch wird der Sextant zu einem vollständigen Sonnenspiegel. Er steht nur deshalb deutlich zurück, weil das kleine Fernrohr mit seinem halben Licht keine sehr großen Entfernungen überbrückt und weil dieser dritte Spiegel bei Bewegungen des Sextanten auf seinem Stativ nicht in Ruhe bleibt. Ich beabsichtige jedoch, für die Gegensignale einen solchen dritten Spiegel an meinem Sextanten anbringen zu lassen.

\par\noindent\hspace*{\parindent}Die bisherigen kleinen Versuche sind so verlaufen: \textls[120]{Zuerst}, nur auf der Terrasse der Sternwarte, bei einer Entfernung von 60 Metern, war das Licht so stark, dass man es nicht einmal einen Augenblick lang ohne Schmerzen ansehen konnte. \textls[120]{Zweitens}, etwas weiter unten, bei einer Entfernung von 150 Metern, war schon ein paar Sekunden langes Hinsehen schmerzhaft für das Auge. Nur diese beiden Versuche habe ich selbst gemacht, da ich bisher niemanden habe, der das Instrument einstellen könnte, und es also selbst tun musste. (Es wäre besser, jemand anderen dafür einzuarbeiten, wenn das Stativ nicht so unvollkommen ausbalanciert wäre, dass es äußerst behutsam behandelt werden muss, damit die Versuche nicht völlig misslingen. Sobald ein dritter Spiegel vorhanden ist, entfällt diese Schwierigkeit offensichtlich.) Bei den folgenden Versuchen haben teils der jetzt hier angestellte Professor \textsc{Ulrich}, teils Leutnant \textsc{Hartmann} beobachtet.

\par\noindent\hspace*{\parindent}Beim \textls[120]{dritten} Versuch betrug die Entfernung 300 Meter. Professor \textsc{Ulrich} beschrieb das Licht als herrlich und bei längerem Hinsehen für das Auge als anstrengend.

\par\noindent\hspace*{\parindent}Vorgestern \textls[120]{ein vierter Versuch}, auf eine Entfernung von 2000 Metern. Professor \textsc{Ulrich} bezeichnete das Licht wieder als herrlich und verglich es mit dem 3-fachen Glanz der Venus, wie sie nachts erscheint, wenn sie am schönsten ist. Sein Begleiter habe gar nicht genug zeigen können, wie sehr er darüber erstaunt sei, dass ein solcher Glanz hervorgebracht werden könne.

\par\noindent\hspace*{\parindent}Gestern \textls[120]{fünfter Versuch}, am Standort des künftig zu errichtenden \textls[120]{süd-}

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 469}\par\medskip
\noindent\textls[120]{lichen} Meridianzeichens, wo ich eine Schneise durch einen beträchtlichen Wald schlagen lassen musste, bei einer Entfernung von 11890 Metern. Leutnant \textsc{Hartmann} nennt das Licht wieder \textls[120]{herrlich} und meint, dass es an Intensität wohl noch der Venus in der Abenddämmerung gleichgekommen, aber für das Auge, wie er sich ausdrückte, \textls[120]{beleidigender} gewesen sei. Selbstverständlich wurden alle diese Beobachtungen mit bloßem Auge gemacht. Ein Arbeiter, den er bei sich hatte, habe beim ersten Aufblitzen erschrocken Feuer gerufen. Im Fernrohr des Theodoliten schien der Faden an der Stelle dieses scharfen Lichtpunkts vollständig durchschnitten.

\par\noindent\hspace*{\parindent}Der Spiegel an meinem Sextanten ist genau 2 Pariser Zoll breit und $1\frac14$ Zoll hoch. Der Spiegel des von \textsc{Rumpf} angefertigten Heliotrops hat fast dieselben Abmessungen.

\par\noindent\hspace*{\parindent}Ich dachte, es würde Ihnen nicht unangenehm sein, diese Ergebnisse zu erfahren. Bis ich mit dem eigentlichen Sonnenspiegel noch einige Versuche in etwas größerem Maßstab durchgeführt habe, wäre mir lieber, wenn nichts davon nach außen dränge.

\par\noindent\hspace*{\parindent}Ich hoffe nun sehr, dass diese Vorrichtung auch bei den größten Entfernungen in meinem Dreieckssystem aushelfen wird. Ich glaube, wenn man die Sonnenspiegel nach der zweiten in meinem letzten Brief angedeuteten Anordnung ausführt und den Spiegel hinreichend groß macht, dann gelten künftig für die Länge der Dreiecksseiten nur noch die Grenzen, die die Kugelgestalt der Erde setzt.

\par\noindent\hspace*{\parindent}Vielleicht können diese Ideen auch in anderer Hinsicht noch wichtige Anwendungen finden, z. B. als Signale für astronomische Längenbestimmungen, da man das Licht jederzeit augenblicklich verdecken und wieder erscheinen lassen kann. Vielleicht eignen sie sich sogar für andere telegrafische Signale, wenigstens wenn die Sonne einigermaßen stetig scheint und den sehr genau zu messenden Zeitabständen zwischen Erscheinen und Verschwinden vereinbarte Bedeutungen zugeordnet werden.

\par\noindent\hspace*{\parindent}Mein Hohehagen-Signal ist gestern fertig geworden. Ich möchte noch diese Woche (wenn \textsc{Rumpf} Wort hält) die schwierige Justierung des Sonnenspiegels und die Messung des Winkels Hohehagen-Meridianzeichen hier abschließen und dann zum Hohehagen aufbrechen.\enspace .\ .\ .\ .\ .\ .

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 470}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\bigskip
\begin{center}{\large\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 11. Juli 1821.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Vielleicht könnte eine Mitteilung über mein neues Instrument, dem ich den Namen Heliotrop geben möchte, den Anfang[\textsuperscript{*})] machen. Ich hoffe, dass diese Beobachtungsweise für die höhere Geodäsie von größter Bedeutung werden kann. Für kurze Entfernungen (bis 2 Meilen) können Sie sich keinen schöneren Zielpunkt vorstellen als das von einer hellen Wolke reflektierte Licht. Reflektiertes Sonnenlicht, so hoffe ich, wird auf die allergrößten Entfernungen das schönste Ziel bieten.\enspace .\ .\ .\ .\ .\ .
\par\bigskip
\begin{center}{\large\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 8. November 1821.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Den Artikel über den Heliotrop in den Göttingischen gelehrten Anzeigen hat \textsc{Zach} in seiner Zeitschrift[\textsuperscript{**})] übersetzt. Die Übersetzung enthält jedoch mehrere Unrichtigkeiten. Von den beiden neuen Heliotropen ist einer jetzt fertig. Er hat eine prächtige Wirkung, nur fällt es uns sehr schwer, gute Spiegel zu bekommen. Die bisherigen sind äußerst schlecht, was zwar der Wirkung selbst wenig oder gar keinen Abbruch tut, aber die Justierung sehr erschwert. Gestern habe ich einen Versuch mit Mondlicht gemacht. In einer freilich nur kleinen Entfernung von etwa 250 Metern ergab sich eine überaus schöne Wirkung. Das Licht ähnelte dem der Venus (nachts, wenn sie hoch steht), war aber um ein Vielfaches brillanter. Das Telegrafieren habe ich ziemlich weit entwickelt. Nötigenfalls kann ich einige Tausend verschiedene Zeichen geben.\enspace .\ .\ .\ .\ .\ .
\par\bigskip
\begin{center}{\large\textsc{Gauss} an \textsc{Schumacher}.\quad Steinkrug am Deister, 10. Juli 1822.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Ich habe dieses Jahr 3 eigentliche Heliotrope und noch einen weiteren Heliotropapparat im Einsatz. Zwei von jenen sind immer in der Ferne in Betrieb. Es ist eine Pracht (a luxury), in schönen Abendstunden Winkel zwischen zwei Heliotroplichtern zu messen, und die Übereinstimmung der Ergebnisse ist dann oft ganz erstaunlich.\enspace .\ .\ .\ .\ .\ .
\par\medskip\noindent\rule{4cm}{.4pt}\par
\begingroup\footnotesize
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textsc{Schumacher} hatte um einen Beitrag für die Astronomischen Nachrichten gebeten.]\par
\noindent\hspace*{\parindent}[\textsuperscript{**}) Correspondance astronomique, géographique, etc. du Baron \textsc{de Zach}.\quad V. Band.\quad 1821, S. 374/382.]\par
\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 471}\par\bigskip
\begin{center}{\large\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 15. Januar 1827.}\end{center}
\par\noindent\hspace*{\parindent}Hiermit erhalten Sie den Aufsatz über die Justierung der Heliotrope zurück[\textsuperscript{*})]. Nur beim $3^{\mathrm{ten}}$ Verfahren zur $7^{\mathrm{ten}}$ Justierung hatte ich, wenn ich mich recht erinnere, eigentlich etwas anderes gemeint, als hier steht. Ich meinte, einen Sextanten so einzustellen, dass die Spiegel genau parallel sind, also den Index auf den \textls[120]{wahren} Nullpunkt zu stellen und, worauf es hier eigentlich ankommt, die Spiegel so zu justieren, dass sie senkrecht zur Ebene des Sextanten stehen. Hält man dann den Sextanten so, dass man das vom I. Spiegelbestandteil reflektierte Bild eines hellen, scharf begrenzten Gegenstands (Fixsterne erster Größe oder hinreichend entferntes Heliotroplicht wären besser als die Sonne) direkt sieht, das Bild vom II. Spiegelbestandteil dagegen durch die Reflexion an den beiden Spiegeln des Sextanten, also im Grunde durch dreimalige Reflexion, dann soll man nur ein Bild sehen. Ich muss jedoch zugeben, dass ich dieses Verfahren selbst nicht angewandt habe. Seine Brauchbarkeit hängt auch von den Abmessungen des Heliotrops und des Sextanten ab. Der Abstand zwischen den Mittelpunkten von I und II soll etwas kleiner sein als der Abstand des Mittelpunkts des großen Sextantenspiegels von der Achse des Fernrohrs. Sie können es also durchaus so stehen lassen, wie es
\begin{center}
\begin{tikzpicture}[x=.008cm,y=-.008cm,line cap=round,line join=round]
\path[use as bounding box] (50,0) rectangle (970,475);
\draw[line width=.45pt,dash pattern=on 4pt off 3pt] (330,18)--(150,283)--(500,283)--(415,410)--(575,410);
\draw[line width=.45pt,dash pattern=on 4pt off 3pt] (485,42)--(240,410)--(415,410);
\draw[line width=.65pt] (130,251)--(173,315) (218,380)--(263,440) (478,250)--(522,311) (395,373)--(442,440);
\node[font=\itshape,anchor=east] at (122,280) {II};
\node[font=\itshape,anchor=east] at (194,414) {I};
\node[font=\itshape,anchor=west] at (535,247) {Gr.\ Sext.-Sp.};
\draw[line width=.65pt] (580,389)--(824,387)..controls (841,387) and (843,397)..(843,411)..controls (843,425) and (837,429)..(825,428)--(579,429)..controls (569,426) and (569,393)..(580,389);
\draw[line width=.55pt] (579,389)..controls (587,399) and (587,418)..(579,429);
\draw[line width=.65pt] (878,371)..controls (870,361) and (870,340)..(876,334)..controls (894,330) and (938,359)..(950,374);
\draw[line width=.55pt] (881,344)..controls (897,348) and (903,360)..(931,373);
\draw[line width=.65pt] (879,373)..controls (892,376) and (916,387)..(937,397)..controls (919,414) and (907,427)..(880,437)..controls (874,443) and (877,453)..(882,454)..controls (910,451) and (929,461)..(947,463);
\draw[line width=.55pt] (884,379)..controls (897,392) and (898,413)..(883,432);
\draw[line width=.55pt] (878,376)..controls (868,388) and (870,419)..(882,433);
\draw[line width=.55pt] (891,422)..controls (906,420) and (918,415)..(928,405);
\end{tikzpicture}
\end{center}
\noindent geschrieben ist, zumal jeder Leser die nötigen Vorsichtsmaßnahmen leicht selbst ergänzen kann. So stellt man das Spiegelsystem am besten so ein, dass die Sonne ungefähr in der Ebene liegt, auf der die Spiegelachse senkrecht steht. Wenn zwischen den Messungen an den beiden Spiegelbestandteilen etwas Zeit verstreicht (mehr als ein paar Sekunden, was ein geübter Beobachter wohl vermeiden kann), muss man das berücksichtigen.\enspace .\ .\ .\ .\ .\ .
\par\medskip\noindent\rule{4cm}{.4pt}\par
\begingroup\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) Siehe die folgende Abhandlung.]\par\endgroup
\begin{center}\rule{3.5cm}{.4pt}\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 472}\hfill{\small\textbf{HELIOTROP.}}\hfill\null\par
\vspace*{4.4cm}
\begin{center}
\begin{tabular}{c}\hline
\small\textbf{Astronomische Nachrichten, Bd. V, Nr. 116, Februar 1827, S. 329--334.}\\\hline
\end{tabular}\par\bigskip
{\large Die Justierung des Heliotrops.}
\end{center}
\par\noindent\hspace*{\parindent}Zur vollständigen Justierung des Heliotrops sind insgesamt acht Arbeitsschritte erforderlich:
\par\noindent\hangindent=1.8em\hangafter=1\hspace*{1em}1.\ 2.\quad Die optische Achse des Fernrohrs wird mit den Justierschrauben $E$ und $F$ (Fig. 1) parallel zu dessen Drehachse eingestellt.
\par\noindent\hangindent=1.8em\hangafter=1\hspace*{1em}3.\quad Die Spiegelachse $AB$ stellt man mit den Schrauben $CC$ (Fig. 1) am einen Arm der Gabel, die diese Achse trägt, senkrecht zur Drehachse des Fernrohrs ein.
\par\noindent\hangindent=1.8em\hangafter=1\hspace*{1em}4.\ 5.\ 6.\quad Die Ebenen der drei Spiegel (des kleineren und der beiden Bestandteile des größeren) werden mit den Schrauben $G$, $H$, $I$ (Fig. 2) parallel zur Spiegelachse eingestellt.
\par\noindent\hangindent=1.8em\hangafter=1\hspace*{1em}7.\quad Mit der Schraube $K$ (Fig. 2) wird der Bestandteil II des größeren Spiegels in eine zum Bestandteil I parallele Ebene gebracht.
\par\noindent\hangindent=1.8em\hangafter=1\hspace*{1em}8.\quad Der kleine Spiegel muss mit der Schraube an seinem hinteren Ende so eingestellt werden, dass die Ebene des Spiegels senkrecht auf den Ebenen der beiden Bestandteile des großen steht.
\par\noindent\hspace*{\parindent}Die Justierungen 1 und 2 übergehe ich als allgemein bekannt.

\par\noindent\hspace*{\parindent}Um die Justierung 3 ganz selbstständig auszuführen, stelle ich den Heliotrop auf einen festen Sockel, richte die Spiegelachse $AB$ (Fig. 3) vertikal mit dem Stiel $AD$ nach unten und drehe diesen Stiel, bis er zur Okularseite\textsuperscript{*}) hin parallel zur Fernrohrachse steht. Alles nur nach Augenmaß. An den Stiel $AD$ hänge ich eine nicht zu empfind-
\par\medskip\noindent\rule{4cm}{.4pt}\par
\begingroup\footnotesize\noindent\hspace*{\parindent}\textsuperscript{*}) Dies kann auch, mutatis mutandis, umgekehrt gemacht werden.\par\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 473}\par\medskip
\noindent liche Libelle und bringe die Blase durch Änderung der Länge der Drähte, an denen die Libelle aufgehängt ist, \textls[120]{annähernd} und danach mit den Fußschrauben \textls[120]{genau} zum Einspielen. Dann drehe ich den Stiel um $180^\circ$ um die Spiegelachse, hebe das Fernrohr vorsichtig aus und lege es in der entgegengesetzten Lage wieder ein (Fig. 4). Die Justierung ist unnötig, wenn die Blase dann wieder einspielt. Andernfalls wird die eine Hälfte des Ausschlags an den Fußschrauben und die andere an den Schrauben $CC$ (Fig. 1) korrigiert. Die Rückkehr in die vorige Lage zeigt, ob die Aufteilung richtig vorgenommen wurde. Die bei diesem Verfahren nötigen Vorsichtsmaßnahmen übergehe ich, da sie jeder auch ohne Anleitung finden wird und ich das Verfahren später entweder gar nicht oder nur für die erste grobe Justierung angewandt habe\textsuperscript{*}).

\par\noindent\hspace*{\parindent}Ein Verfahren, das ich für die Justierungen 4, 5 und 6 angewandt habe, beruht auf dem Prinzip, dass eine Ebene $ab$ (Fig. 5) durch eine halbe Umdrehung um eine zu ihr parallele Achse $AB$ in eine zu ihrer ersten Lage $ab$ parallele, aber entgegengesetzte Lage $cd$ gebracht wird. Sind die Achse und die Ebene dagegen nicht parallel, wie in Fig. 6, so werden auch die beiden Lagen $ab$ und $cd$ nicht parallel sein. Um dies an einem Spiegel zu prüfen, stelle ich zwei mit Kreuzfäden versehene Fernrohre $M$, $N$ (Fig. 7) so auf, dass deutlich erkennbare Objekte $O$, $P$ auf ihren optischen Achsen erscheinen und dass diese sich annähernd schneiden oder annähernd in einer Ebene liegen. Nachdem ich die Gabel vom Fernrohr abgenommen und auf einem Kästchen oder Brett befestigt habe, stelle ich den zu prüfenden Spiegel auf einem Tisch nahe dem Schnittpunkt der optischen Achsen auf, sodass die Drehachse $AB$ ungefähr in ihrer Ebene liegt und den Winkel zwischen ihnen halbiert. Dann stelle ich den Spiegel $L$ senkrecht zu jener Ebene und sorge durch kleine Drehungen und sanfte Stöße sowohl am Spiegel selbst als auch am Kästchen dafür, dass das vom Spiegel reflektierte Bild von $O$ auf der optischen Achse von $M$ erscheint. Darauf drehe ich den Spiegel um $180^\circ$ um seine Achse und prüfe, ob in dieser Lage (Fig. 8) das Bild von $P$ auf der optischen Achse von $N$ erscheint. Lässt sich dies durch bloßes Drehen des Spiegels um die Achse $AB$ nicht erreichen, so muss die eine Hälfte am Kästchen und die
\par\medskip\noindent\rule{4cm}{.4pt}\par
\begingroup\footnotesize\noindent\hspace*{\parindent}\textsuperscript{*}) Im Übrigen beruht die Brauchbarkeit dieser Methode darauf\rlap{\hspace{.05em}\raisebox{2ex}{.}}, dass die zylindrischen Ansätze, mit denen das Fernrohr in den Lagern ruht, genau gleich dick sind. Bei den von Herrn \textsc{Rumpf} angefertigten Instrumenten wurde dies sorgfältig berücksichtigt.\par\endgroup
\par\medskip\noindent\makebox[0pt][l]{\small IX.}\makebox[.86\linewidth][r]{60}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 474}\hfill{\small\textbf{HELIOTROP.}}\hfill\null\par\medskip
\noindent andere Hälfte an der Lage des Spiegels gegenüber seiner Achse korrigiert werden. Die Objekte $O$, $P$ brauchen nicht weit entfernt zu sein, sofern der Spiegel dicht an seiner Achse sitzt. Ich habe sie in einer Entfernung von etwa 70--80 Fuß aufgestellt.

\par\noindent\hspace*{\parindent}Für die Justierung 7 lassen sich verschiedene Verfahren anwenden. Das einfachste, das auch eine hinreichende Genauigkeit bietet, besteht darin, eine zur Spiegelachse ungefähr parallele Gerade in den beiden Hälften des großen Spiegels zu betrachten. Dort muss sie als eine Gerade erscheinen, was sich schon mit bloßem Auge sehr genau beurteilen lässt.\ \raisebox{.55ex}{.}\ Ich habe dazu die Fassade der Sternwarte benutzt. --- Ein zweites Verfahren besteht darin, ein feines Objekt (Heliotroplicht) mit einem Fernrohr mit großem Objektiv (Kometensucher) gleichzeitig in beiden Spiegeln zu betrachten und den Bestandteil II zu justieren, bis man nur ein Bild sieht. Offenbar erreicht man dadurch auch die Justierung 6, wenn 5 bereits vorgenommen wurde. --- Bei einem dritten Verfahren verwendet man die beiden Bestandteile des großen Spiegels als künstliche Horizonte und misst mit einem Sextanten die Sonnenhöhen. Sie müssen gleich sein, wenn die Justierung vorgenommen ist. --- Ein viertes Verfahren wird sich gleich ergeben.

\par\noindent\hspace*{\parindent}Für die $8^{\mathrm{te}}$ Justierung habe ich folgendes Verfahren am besten gefunden. Ich stelle den Heliotrop und ein Hilfsfernrohr mit Kreuzfäden so auf, dass die optische Achse des letzteren parallel zur Achse des Heliotropfernrohrs ist und in derselben Vertikalebene um etwa den halben Abstand der Mittelpunkte der beiden Bestandteile des großen Spiegels höher liegt (Fig. 9). Dazu richte ich den Heliotrop auf ein gut sichtbares entferntes Objekt, nehme das Fernrohr heraus und lege es in umgekehrter Lage wieder ein, nachdem das Hilfsfernrohr in der angegebenen Höhe auf dasselbe Objekt gerichtet worden ist. Die Spiegelachse wird darauf senkrecht gestellt, mit dem Bestandteil I nach oben. Durch Drehen des Spiegelsystems und nötigenfalls auch des Fernrohrs wird erreicht, dass ein Objekt durch Reflexion am kleinen Spiegel auf der optischen Achse des Heliotropfernrohrs erscheint. Erscheint dasselbe Objekt durch Reflexion am Bestandteil I des großen Spiegels auf der optischen Achse des Hilfsfernrohrs, so bildet die Ebene des kleinen Spiegels mit dem des Bestandteils I einen rechten Winkel. Andernfalls wird die Abweichung an der Schraube am hinteren Spiegelende korri-

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 475}\par\medskip
\noindent giert. Die Justierung 7 kann dann auch auf dieselbe Weise geprüft werden, indem man das Heliotropfernrohr um $180^\circ$ um seine Achse dreht, sodass der Bestandteil II oben liegt. Dabei müssen offensichtlich Objekte auf der anderen Seite gewählt werden.

\par\noindent\hspace*{\parindent}Die bisher beschriebenen Verfahren sind alle voneinander unabhängig. Die einzige Einschränkung ist, dass 7 nach 6 vorgenommen werden muss, weil eine Berührung der Schraube $I$ die Justierung 7 beeinflussen würde. Für die Justierung 3, sofern 4 bereits vorgenommen worden ist, oder für beide zugleich habe ich jedoch ein Verfahren angewandt, das auf dem Prinzip beruht, dass eine Fläche, die um eine zu ihr senkrechte Achse gedreht wird, stets in derselben Ebene bleibt. Wird also der kleine Spiegel senkrecht zur Achse des Heliotropfernrohrs gestellt (was auf zwei Arten geschehen kann, indem nämlich die reflektierende Fläche dem Fernrohr \textls[120]{zu-} oder von ihm \textls[120]{abgewandt} wird), so muss das Bild jedes Objekts in diesem Spiegel in Ruhe bleiben, während man das Fernrohr um seine Achse dreht. Ich stelle deshalb den kleinen Spiegel zunächst nach Augenmaß senkrecht zur Fernrohrachse, mit der reflektierenden Fläche vom Objektiv abgewandt (Fig. 10). Zur genaueren Einstellung beurteile ich zunächst mit bloßem Auge, ob das Bild eines seitlich liegenden Gegenstands bei Drehung des Fernrohrs um seine Achse unbeweglich bleibt. Bei senkrechter Spiegelachse stelle ich dann ein Hilfsfernrohr mit Kreuzfäden so auf, dass das vom kleinen Spiegel reflektierte Bild eines seitlich liegenden Gegenstands auf der optischen Achse des Hilfsfernrohrs erscheint, und zwar so, dass diese Achse annähernd auf die Mitte des kleinen Spiegels gerichtet ist. Ich drehe jetzt das Heliotropfernrohr eine halbe Umdrehung um seine Achse und prüfe, ob das reflektierte Bild auf der optischen Achse des Hilfsfernrohrs geblieben ist. Andernfalls wird die Hälfte der Abweichung nach links oder rechts durch Drehen des Spiegelsystems, die Hälfte der Abweichung nach oben oder unten aber an den Schrauben $CC$ (Fig. 1) korrigiert. Das Hilfsfernrohr\textsuperscript{*}) wird wieder so gerichtet, dass das reflektierte Bild genau auf der optischen Achse erscheint. Eine weitere halbe Umdrehung des Heliotropfernrohrs um seine Achse zeigt dann, ob die Aufteilung richtig vorgenommen wurde. Die Ebene des kleinen Spiegels $ab$ (Fig. 11) steht also jetzt genau senkrecht zur Fernrohrachse,
\par\medskip\noindent\rule{4cm}{.4pt}\par
\begingroup\footnotesize\noindent\hspace*{\parindent}\textsuperscript{*}) Oder der Heliotrop, was sich aber ohne Gehilfen nicht leicht machen lässt.\par\endgroup
\par\medskip\noindent\makebox[.86\linewidth][r]{60\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 476}\hfill{\small\textbf{HELIOTROP.}}\hfill\null\par\medskip
\noindent sodass, wenn die Justierung 4 bereits vorgenommen ist, auch 3 genau ausgeführt ist. Ist aber die Ebene des kleinen Spiegels nicht parallel zur Achse $AB$ (Fig. 11), so lässt sich der Spiegel durch Drehen des Spiegelsystems nicht in eine entgegengesetzte, zur Fernrohrachse senkrechte Lage bringen. Vielmehr weicht er bei der größten Abweichung um das Doppelte seiner Neigung gegen die Spiegelachse von ihr ab (Fig. 12). Man wiederhole also den vorigen Versuch in dieser Lage, wobei das Objekt in einer Richtung liegen muss, die mit der Fernrohrachse einen stumpfen Winkel bildet (Fig. 13). Ist der Spiegel nun so eingestellt, dass das reflektierte Bild, das zuerst bei senkrechter Spiegelachse auf der optischen Achse erschien, nach einer halben Umdrehung um die Fernrohrachse weder rechts noch links erscheint, so sind, sofern es auch weder höher noch tiefer liegt, die Justierungen 3 und 4 beide genau ausgeführt. Andernfalls wird von der Abweichung $\frac14$ an der Schraube $CC$ (Fig. 1) und $\frac14$ an der Schraube $G$ korrigiert. Das Hilfsfernrohr wird dann wieder auf das reflektierte Bild gerichtet. Nach einer halben Umdrehung des Heliotropfernrohrs um seine Achse prüft man, ob das Bild auf der optischen Achse geblieben ist. Wenn noch etwas nachzustellen ist, empfiehlt es sich, die Prüfung in der ersten Lage des Spiegels zu wiederholen. Die Objekte brauchen dazu nicht weit entfernt zu sein, sofern das Fadensystem des Hilfsfernrohrs auf diese Entfernung eingestellt ist.
\par\vspace{2.5cm}\begin{center}\rule{3.5cm}{.4pt}\end{center}

\par\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 477}\par\bigskip
\begin{center}
\begin{tikzpicture}[x=.0062cm,y=-.0062cm,line cap=round,line join=round,line width=.45pt,
  every node/.style={font=\fontsize{9}{10}\selectfont\itshape,inner sep=0pt},
  ray/.style={line width=.45pt,dash pattern=on 1pt off 1.7pt},
  caption/.style={font=\fontsize{11}{12}\selectfont\bfseries\itshape}]
\path[use as bounding box] (30,415) rectangle (2735,3560);
\draw[line width=1pt] (35,422)--(2726,418)--(2730,3546)--(58,3560)--cycle;
\begin{scope}[shift={(110,500)}]
\draw (95,98)--(248,109)--(248,352)--(150,351)
 (100,94)--(258,105)--(258,357)--(150,357)
 (103,107)--(208,146)--(208,306)--(101,293)--cycle;
\draw (98,295)..controls (112,319) and (190,344)..(216,325)--(216,150)--(208,146)
 (98,295)..controls (123,315) and (184,327)..(208,306);
\draw (106,174)--(141,187)--(182,183)--(184,234)--(133,243)--(106,233)--cycle
 (141,187)--(139,236) (106,181)--(132,194)--(132,236)
 (181,184)..controls (197,193) and (202,227)..(185,239)--(133,243);
\draw (154,67)--(154,100) (158,84)--(338,55)--(341,61)--(158,91)
 (154,351)--(154,378) (154,387)--(154,399);
\draw (155,87) ellipse[x radius=1.8pt,y radius=.8pt]
 (156,381) ellipse[x radius=2.2pt,y radius=.8pt]
 (157,401) ellipse[x radius=2.2pt,y radius=.6pt];
\draw (132,345) circle[radius=.8pt] (257,344) circle[radius=.8pt];
\node at (151,39) {$A$}; \node at (359,80) {$D$}; \node at (153,432) {$B$};
\node at (101,348) {$c$}; \node at (283,349) {$c$};
\draw (253,190)--(253,254) (260,188)--(260,255)
 (266,192)--(278,191)--(278,252)--(266,254)--cycle
 (280,196)--(296,195)--(296,246)--(280,248)--cycle
 (297,201)--(307,203)--(307,239)--(297,244)--cycle;
\draw (307,203)--(670,205)--(677,213)--(677,237)--(670,241)--(306,237)
 (308,233)--(669,236)
 (673,204)--(690,185)--(719,190)--(716,240)--(694,259)--(677,242)
 (691,190)--(691,247) (698,188)--(698,250) (710,190)--(710,243);
\draw (273,260)--(698,266)--(715,256)--(731,195)--(742,195)--(733,276)--(724,293)--(267,290)--(267,254)
 (274,270)--(707,275)--(719,265) (276,283)--(713,285)
 (731,203)--(749,203)--(749,249)--(728,249)
 (750,207)--(763,207)--(763,246)--(750,246)
 (765,210)--(791,211)--(791,245)--(765,245)
 (791,211)--(823,210)--(823,246)--(791,245)
 (810,211)--(810,246) (816,219)--(827,219) (816,239)--(827,239);
\draw (753,167)--(750,531);
\fill (753,166) circle[radius=1pt] (750,531) circle[radius=.7pt];
\node at (811,177) {$E$}; \node at (808,282) {$F$};
\draw (486,265) ellipse[x radius=8.5pt,y radius=1.9pt];
\draw (453,282)--(470,310)--(513,311)--(528,283)
 (470,310)--(470,327)--(513,328)--(513,311)
 (466,334)--(519,334)--(519,340)--(466,340)--cycle
 (474,341)--(474,567) (512,342)--(511,568)
 (463,585)--(463,665)--(476,679)--(516,682)--(520,589);
\draw (492,577) ellipse[x radius=5.1pt,y radius=1.6pt];
\draw (465,675)--(465,695)--(478,705)--(514,705)--(518,681)
 (464,663)--(264,701)--(268,726)--(466,681)
 (269,708)--(463,670)
 (518,672)--(631,786)--(631,821)--(516,705)
 (521,681)--(634,798)
 (520,654)--(541,600)--(549,620)--(550,588)
 (522,666)--(556,621)--(558,591);
\draw (259,677) ellipse[x radius=4.4pt,y radius=2.6pt]
 (539,555) ellipse[x radius=4.9pt,y radius=2.5pt]
 (644,770) ellipse[x radius=4pt,y radius=2.5pt];
\draw (236,682)..controls (240,704) and (276,711)..(283,683)
 (251,704)--(251,746)--(271,746)--(271,705)
 (257,746)--(257,754)--(265,754)--(265,747)
 (517,560)..controls (520,583) and (556,590)..(566,562)
 (533,580)--(533,591)--(553,592)--(553,581)
 (545,592)--(545,615)--(558,622)--(558,590)
 (621,773)..controls (623,795) and (658,803)..(667,776)
 (632,790)--(632,835)--(656,837)--(656,791)
 (637,836)--(637,847)--(647,848)--(648,836);
\node[caption] at (410,790) {Fig. 1.};
\draw (858,365)--(1075,404)--(1083,706)--(858,684)--cycle
 (864,363)--(1083,399)--(1086,706)--(1083,706)
 (870,380)--(1063,417)--(1065,490)--(870,464)--cycle
 (868,591)--(1065,614)--(1065,695)--(866,675)--cycle
 (880,521)--(968,483)--(1048,502)--(1049,553)--(889,625)--(877,620)--cycle
 (884,528)--(884,618)
 (883,510)..controls (901,468) and (939,465)..(969,481)
 (1066,500)--(1066,606)--(1022,599);
\draw (879,422) circle[radius=1pt] (1050,420) circle[radius=.7pt]
 (972,500) circle[radius=.8pt] (960,681) circle[radius=.8pt];
\node at (907,427) {$K$}; \node at (1025,437) {$J$};
\node at (969,533) {$G$}; \node at (993,653) {$H$};
\node at (1112,450) {II}; \node at (1111,644) {I};
\node[caption] at (979,776) {Fig. 2.};
\end{scope}
\begin{scope}[shift={(1310,600)}]
\draw (61,115)--(122,116)--(123,230)--(63,225)--cycle
 (67,120)--(115,122)--(116,225) (72,128)--(112,128)--(112,218)--(73,220)
 (53,158)--(94,159)--(94,185)--(53,184)--cycle
 (69,88)--(69,116) (61,96)--(77,96) (61,105)--(77,105)
 (69,225)--(69,248) (48,247)--(242,247) (48,252)--(239,252);
\draw (47,247) circle[radius=.8pt] (242,245) circle[radius=1pt];
\draw (127,252)--(127,270) (220,253)--(220,269)
 (121,270)--(233,270)--(233,285)--(121,285)--cycle
 (127,276)..controls (159,284) and (190,281)..(226,277);
\node at (68,285) {$A$}; \node at (78,57) {$B$}; \node at (265,248) {$D$};
\draw (125,155)--(134,155)--(134,199)--(125,199)--cycle
 (136,159)--(146,159)--(146,195)--(136,195)--cycle
 (148,162)--(159,164)--(159,189)--(148,193)--cycle
 (159,164)--(529,165)--(529,185)--(159,185)
 (132,194)--(132,215)--(547,214)--(547,193)
 (143,204)--(540,205) (290,203)--(294,190)--(304,191)
 (530,158)--(543,157)--(543,192)--(530,192)--cycle
 (545,160)--(558,161)--(558,190)--(545,190)--cycle
 (559,163)--(571,165)--(571,185)--(559,188)--cycle
 (571,165)--(596,164)--(596,179)--(571,184)
 (554,55)--(554,218);
\fill (554,55) circle[radius=1pt];
\draw (318,216)--(370,216)--(370,227)--(318,227)--cycle
 (326,227)--(326,510) (361,227)--(361,510)
 (318,511)--(370,511)--(370,588)
 (318,511)--(318,587)--(128,605)--(128,617)--(342,599)--(545,619)--(548,607)--(368,588)
 (130,610)--(340,591)--(545,612)
 (132,591)--(132,628) (123,597)--(141,597)
 (544,592)--(544,629) (535,598)--(553,598);
\draw (132,597) ellipse[x radius=1.7pt,y radius=.5pt]
 (544,598) ellipse[x radius=1.6pt,y radius=.5pt];
\node[caption] at (337,83) {Fig. 3.};
\draw (644,165)--(658,165)--(658,183)--(644,184)--cycle
 (659,160)--(674,161)--(674,188)--(659,187)--cycle
 (676,158)--(690,159)--(690,191)--(676,191)--cycle
 (691,161)--(704,161)--(704,188)--(691,188)--cycle
 (705,163)--(715,163)--(715,186)--(705,188)--cycle
 (715,163)--(1087,164)--(1086,187)--(715,185)
 (1089,159)--(1100,159)--(1100,192)--(1089,191)--cycle
 (1103,155)--(1115,155)--(1115,196)--(1103,195)--cycle
 (1117,154)--(1129,155)--(1129,198)--(1117,198)--cycle
 (702,205)--(1125,210) (696,192)--(696,215)--(1129,216)--(1129,200)
 (686,60)--(686,214);
\fill (686,60) circle[radius=.8pt];
\draw (1129,119)--(1184,119)--(1184,229)--(1129,228)--cycle
 (1137,126)--(1174,127)--(1174,220)--(1137,219)--cycle
 (1146,160)--(1196,160)--(1196,185)--(1146,184)--cycle
 (1172,96)--(1172,120) (1164,104)--(1180,104) (1163,112)--(1180,112)
 (1172,230)--(1172,253) (1155,250)--(1357,246) (1156,255)--(1355,252);
\draw (1155,250) circle[radius=.8pt] (1357,246) circle[radius=.8pt];
\draw (1228,254)--(1228,269) (1330,253)--(1330,269)
 (1221,269)--(1337,269)--(1337,285)--(1221,285)--cycle
 (1228,275)..controls (1265,286) and (1305,280)..(1332,275);
\node at (1173,300) {$A$}; \node at (1183,57) {$B$}; \node at (1386,217) {$D$};
\draw (882,218)--(934,218)--(934,226)--(882,226)--cycle
 (890,225)--(890,515) (924,225)--(924,515)
 (881,516)--(934,516)--(934,598)
 (881,516)--(881,598)--(704,615)--(704,628)--(906,606)--(1115,630)--(1115,620)--(934,598)
 (706,622)--(906,598)--(1114,624)
 (705,596)--(705,637) (696,603)--(714,603)
 (1109,597)--(1109,639) (1100,604)--(1118,604);
\draw (705,603) ellipse[x radius=1.6pt,y radius=.5pt]
 (1109,604) ellipse[x radius=1.6pt,y radius=.5pt];
\node[caption] at (918,98) {Fig. 4.};
\end{scope}
\begin{scope}[shift={(70,1470)}]
\draw (309,78)--(307,483) (275,160)--(273,382)--(261,382) (349,164)--(349,382);
\node at (313,47) {$A$}; \node at (310,516) {$B$};
\node at (275,137) {$a$}; \node at (266,408) {$b$};
\node at (358,135) {$c$}; \node at (362,408) {$d$};
\node[caption] at (126,257) {Fig. 5.};
\draw (313,584)--(315,1002) (192,680)--(262,902) (422,680)--(369,909);
\node at (354,587) {$A$}; \node at (315,1033) {$B$};
\node at (228,663) {$a$}; \node at (280,912) {$b$};
\node at (452,661) {$c$}; \node at (405,912) {$d$};
\node[caption] at (103,795) {Fig. 6.};
\end{scope}
\begin{scope}[shift={(650,1450)}]
\node at (38,40) {$\ast$}; \node at (705,55) {$\ast$};
\node at (38,80) {$O$}; \node at (739,64) {$P$};
\draw[ray] (48,50)--(469,446) (696,65)--(320,451);
\draw (255,523)--(320,451)--(329,459)--(264,531)--cycle
 (312,448)--(324,443)--(333,452)--(329,462)--cycle
 (255,523)--(253,530)--(258,534)--(264,531)
 (469,446)--(541,511)--(533,521)--(461,455)--cycle
 (464,441)--(474,444)--(477,453)--(468,462)--(459,452)--cycle
 (541,511)--(545,518)--(540,524)--(533,521);
\node at (216,497) {$M$}; \node at (583,501) {$N$};
\node[caption] at (405,165) {Fig. 7.};
\node at (82,584) {$\ast$}; \node at (710,563) {$\ast$};
\node at (138,582) {$O$}; \node at (654,568) {$P$};
\draw[ray] (92,594)--(481,975) (701,575)--(315,970);
\draw (244,1045)--(315,970)--(325,979)--(254,1053)--cycle
 (309,970)--(319,965)--(329,974)--(322,984)--cycle
 (244,1045)--(242,1050)--(247,1056)--(254,1053)
 (481,975)--(552,1045)--(543,1054)--(472,984)--cycle
 (476,970)--(486,975)--(490,983)--(480,990)--(469,981)--cycle
 (552,1045)--(556,1051)--(550,1057)--(543,1054);
\node at (195,1044) {$M$}; \node at (607,1036) {$N$};
\node[caption] at (394,743) {Fig. 8.};
\end{scope}
\begin{scope}[shift={(1380,1820)}]
\node at (47,250) {$\ast$}; \draw[ray] (84,249)--(459,250);
\draw (459,245)--(475,245)--(475,269)--(459,269)--cycle
 (470,243)--(711,242)--(711,270)--(470,268)
 (477,249)--(705,248) (477,262)--(705,263)
 (707,237)--(718,238)--(718,275)--(707,274)--cycle
 (718,228)--(752,231)--(752,280)--(716,280)--cycle
 (725,235)--(747,236)--(747,274)--(725,274)--cycle
 (736,237)--(736,272) (720,245)--(741,245)--(741,260)--(720,260)--cycle
 (736,215)--(736,229) (728,222)--(743,222)
 (736,280)--(736,304) (728,287)--(744,287) (731,296)--(741,296);
\draw (568,272)--(577,286)--(602,287)--(612,273)
 (579,290)--(579,422) (602,290)--(602,422)
 (573,422)--(605,422)--(605,452)--(698,475)--(693,484)--(592,458)--(484,482)--(487,472)--(574,453)--cycle
 (487,477)--(592,451)--(693,478)
 (487,460)--(487,483) (479,464)--(495,464)
 (688,458)--(688,484) (680,463)--(696,463);
\draw (829,232)--(842,232)--(842,248)--(829,248)--cycle
 (841,233)--(1088,231)--(1088,247)--(841,247)
 (1088,231)--(1097,235)--(1097,244)--(1088,247)
 (1097,236)--(1115,236)--(1115,244)--(1097,244)
 (1115,229)--(1115,251) (1119,229)--(1119,251)
 (961,265)--(978,249)--(956,249)--(943,259);
\draw (945,273) circle[radius=2.5pt] (945,273) circle[radius=.65pt];
\draw (938,287)--(938,389)--(935,391)--(935,423)--(852,461)--(848,466)--(859,469)--(947,432)--(1035,468)--(1040,463)--(958,424)--(958,391)--(952,389)--(952,287)
 (935,391)--(958,391) (938,423)--(947,428)--(958,424);
\node[caption] at (763,76) {Fig. 9.};
\end{scope}
\begin{scope}[shift={(55,2710)}]
\node at (40,98) {$\ast$};
\draw[ray] (50,110)--(332,511) (336,505)--(393,434);
\draw (390,430)--(505,255)--(514,261)--(399,436)--cycle
 (499,254)--(503,249)--(517,258)--(514,264)--cycle
 (386,430)--(390,424)--(403,433)--(400,440)--cycle;
\draw (308,501)--(360,504)--(360,531)--(308,528)--cycle
 (313,505)--(324,505)--(324,525)--(313,525)--cycle
 (327,505)--(340,505)--(340,527)--(327,526)--cycle
 (344,507)--(355,507)--(355,528)--(344,528)--cycle
 (327,508)--(339,524) (339,508)--(327,523)
 (309,519)--(360,522)
 (298,518)--(298,541)--(366,542)--(367,518)
 (303,536)--(361,538) (308,547)--(359,548)--(359,555)--(308,554)--cycle
 (317,557)--(350,558)--(350,563)--(317,563)--cycle
 (325,563)--(325,765) (345,563)--(345,764);
\draw (325,665)--(222,664)--(222,674)--(325,676)
 (347,651)--(390,583)--(399,590)--(347,668)
 (347,695)--(384,766)--(393,763)--(347,680);
\draw (214,669) circle[radius=1.8pt] (395,573) circle[radius=2.5pt];
\draw (377,770)..controls (377,765) and (397,765)..(397,770)--(397,780)..controls (389,786) and (380,785)..(377,779)--cycle
 (322,766)--(348,766)--(348,777)--(322,777)--cycle
 (311,779)--(357,779)--(357,789)--(311,789)--cycle
 (322,792)--(347,792)--(347,800)--(322,800)--cycle
 (330,806)--(345,806)--(345,815)--(330,815)--cycle;
\node[caption] at (330,278) {Fig. 10.};
\end{scope}
\begin{scope}[shift={(790,2630)}]
\draw (125,164)--(403,49) (202,107)--(318,111);
\node at (82,192) {$A$}; \node at (448,44) {$B$};
\node at (202,80) {$a$}; \node at (347,112) {$b$};
\draw[ray] (262,112)--(263,229) (264,333)--(264,915);
\node[caption] at (246,280) {Fig. 11.};
\node[rotate=90] at (238,647) {Fernrohrachse};
\draw (799,161)--(1080,45) (899,141)--(981,64);
\node at (778,196) {$A$}; \node at (1118,33) {$B$};
\node at (891,170) {$a$}; \node at (998,38) {$b$};
\draw[ray] (944,108)--(943,220) (943,330)--(940,915);
\node[caption] at (951,282) {Fig. 12.};
\node[rotate=90] at (916,664) {Fernrohrachse};
\end{scope}
\begin{scope}[shift={(2000,2490)}]
\draw[ray] (385,137)--(80,795) (438,157)--(471,231) (480,254)--(497,292);
\node at (80,796) {$\ast$};
\draw (370,82)--(370,100)--(438,100)--(438,82)
 (379,67)--(430,68)--(430,94)--(379,94)--cycle
 (383,70)--(392,70)--(392,91)--(383,91)--cycle
 (397,70)--(410,70)--(410,92)--(397,92)--cycle
 (397,81)--(410,82)
 (416,71)--(425,72)--(425,93)--(416,92)--cycle
 (382,104)--(426,104)--(426,115)--(382,115)--cycle
 (389,117)--(421,117)--(421,125)--(389,125)--cycle
 (399,125)--(399,323) (415,125)--(415,323)
 (399,200)--(358,120)--(366,116)--(399,181)
 (415,234)--(523,241)--(523,251)--(415,244)
 (399,246)--(342,317)--(350,324)--(399,265);
\draw (355,113) circle[radius=1.9pt] (533,245) circle[radius=2.1pt]
 (335,326) circle[radius=2.5pt];
\draw (388,326)--(425,326)--(425,338)--(388,338)--cycle
 (381,340)--(428,340)--(428,350)--(381,350)--cycle
 (398,354)--(415,354)--(415,367)--(398,367)--cycle
 (500,298)--(588,515)--(600,510)--(512,293)--cycle
 (495,293)--(498,285)--(513,289)--(518,298)--(507,303)--cycle
 (586,513)--(589,520)--(603,515)--(600,508);
\node[caption] at (410,502) {Fig. 13.};
\end{scope}
\end{tikzpicture}
\end{center}

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 478}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par
\vspace*{32mm}
\begin{center}
{\Large\bfseries NACHLASS.}\par\vspace{15mm}
[1.]\par\medskip
\textbf{Einfluss einer unvollkommenen Justierung am ersten Heliotrop.}
\end{center}
Der größeren Einfachheit halber nehmen wir an, dass die Achse horizontal
ist und in Richtung des Azimuts 0 zeigt, der leuchtende Punkt aber ebenfalls
am Horizont im Azimut $A$ liegt. Die Fehler sind nun doppelter Art:

\noindent I. Hinsichtlich des Azimuts.
\begin{list}{}{\setlength{\leftmargin}{9mm}\setlength{\labelwidth}{6mm}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}\setlength{\topsep}{3pt}}
\item[1.] Wenn das Fadennetz um $\alpha$ zu weit rechts steht,
wird das Licht nicht ins Azimut 0, sondern ins Azimut
$-\alpha$ reflektiert. Also die Wirkung $=-\alpha$
\item[2.] Ist der Spiegel aus der zur Führungsstange
senkrechten Lage um $\beta$ nach vorn gedreht, so
ergibt sich daraus die Wirkung\hfill $=+2\beta$
\item[3.] Ist die Achse der Hülse zu weit von der Fernrohrachse
entfernt, im Verhältnis $(1+\gamma):1$, so ist die
Wirkung\hfill $=+206265.\gamma.\operatorname{tg}\frac12 A$
\end{list}
\noindent II. Hinsichtlich der Höhe.
\begin{list}{}{\setlength{\leftmargin}{9mm}\setlength{\labelwidth}{6mm}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}\setlength{\topsep}{3pt}}
\item[4.] Ist der Spiegel um $\delta$ nach oben gerichtet
(die Schraube zu stark angezogen):\hfill $+2\delta\cos\frac12 A$
\item[5.] Die Spiegelachse ist unten um $\varepsilon$ zu weit
nach vorn geneigt:\hfill $+2\varepsilon\cos\frac12 A^2$
\item[6.] Die Spiegelachse steht unten um $\zeta$ zu weit rechts:\hfill $+\zeta\sin A$
\end{list}

\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 479}\par\medskip
\begin{list}{}{\setlength{\leftmargin}{9mm}\setlength{\labelwidth}{6mm}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[7.] Die Fernrohrachse steht unten um $\eta$ zu weit nach vorn,
wobei die optische Achse dennoch zur Hauptachse
parallel werden kann:\hfill $+2\eta\sin\frac12 A^2$
\item[8.] Das Fadennetz steht um $\theta$ zu hoch:\hfill $+\theta$
\end{list}
\noindent Für das Azimut ist noch nachzutragen\par
\hspace*{9mm}Wirkung der Parallaxe $\pi$:\hfill $-\pi\sin A.$
\begin{center}\textbf{Für den zweiten Heliotrop.}\end{center}
Für das Azimut kommt nur die Neigung der beiden Spiegel zueinander in
Betracht. Ist der kleine Spiegel um $\alpha$ zu weit nach vorn gedreht, so
wird das Bild in Richtung $-2\alpha$ reflektiert.
\begin{center}
[2.]\par\medskip
\textbf{Zur Justierung des Heliotrops.}
\end{center}
1. Für die Justierung des Heliotrops braucht man vor allem zwei Stative,
von denen wenigstens eines höhenverstellbar ist und die sich mit Leichtigkeit
und Genauigkeit auf jeden erforderlichen Höhenunterschied einstellen lassen.\ .\ .\ .\ .\ .\ .

2. Der geometrische Ort des Spiegelbildes eines ruhenden Gegenstands lässt
sich, während sich der an einer Achse befestigte Spiegel um diese dreht,
am einfachsten folgendermaßen bestimmen:

Es sei $A$ der Schnittpunkt der Spiegel\textls[120]{fläche} mit der Drehachse, $B$ ein
Punkt auf der Normalen zur Spiegelfläche, und zwar auf der Rückseite des
Spiegels, und $AB$ sei beliebig gewählt. Also ist $B$ relativ zum Spiegel
fest und beschreibt bei dessen Drehung im Raum einen Kreis, und zwar im
gleichen Sinn wie irgendein anderer relativ zum Spiegel fester Punkt, z.\,B.
die Mitte einer der vier Seiten seines rechteckigen Umrisses. Zugleich liegt
der Mittelpunkt $C$ jenes Kreises auf der Drehachse, und $AC=AB\cos\theta$,
wenn $90^\circ-\theta$ die Neigung des Spiegels zur Drehachse bezeichnet.
Das Spiegelbild $P$ eines im Raum festen Punkts $D$ findet man nun, indem
man durch $D$ eine Parallele zu $AB$ zieht und sie nötigenfalls so weit
verlängert, bis $AP=AD$. Das bisher beliebige $AB$ kann man so groß wählen,
dass $AC=AE$ wird, wenn $DE$ senkrecht zur Drehachse $AE$ gezogen wird.

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 480}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par
\begin{center}
\begin{tikzpicture}[x=12mm,y=12mm,line width=.45pt,every node/.style={font=\small,inner sep=1pt}]
\draw (0,0)--(0,5)--(4.8,4)--(0,3)--cycle;
\draw (0,4)--(4.8,4)--(4.8,.7)--(0,.7);
\draw (0,1.4)--(3.3,.7)--(0,0);
\draw (1.9,4.604)--(1.9,.297);
\draw (.7,3.146) .. controls (1.05,3.55) and (1.48,3.83) .. (1.9,4) .. controls (2.40,4.23) and (2.95,4.40) .. (3.38,4.296);
\draw[dashed] (3.38,4.296) .. controls (3.9,4.32) and (4.4,4.16) .. (4.8,4);
\draw[densely dashed] (3.10,.32)--(3.50,1.08) (3.10,1.08)--(3.50,.32) (3.3,.32)--(3.3,1.08);
\foreach \q in {(0,5),(0,3),(0,1.4),(0,0)} \draw[fill=white] \q circle (.045);
\node[left] at (0,5) {$b$}; \node[left] at (0,4) {$c$};
\node[left] at (0,3) {$b'$}; \node[left] at (0,1.4) {$B$};
\node[left] at (0,.7) {$C$}; \node[left] at (0,0) {$B'$};
\node[above] at (1.9,4.604) {$b$}; \node[above left] at (1.9,4) {$c$};
\node[below left] at (1.9,3.396) {$b'$};
\node[above left] at (1.9,.997) {$B$}; \node[left] at (1.9,.7) {$C$};
\node[below] at (1.9,.297) {$B'$};
\node[above] at (3.38,4.296) {$P$}; \node[below] at (.7,3.146) {$P'$};
\node[right] at (4.8,4) {$D$}; \node[right] at (4.8,.7) {$E$};
\node[right] at (3.45,.7) {$A$};
\node[above left] at (3.12,1.08) {$n'$}; \node[above right] at (3.5,1.08) {$m$};
\node[below left] at (3.12,.32) {$n$}; \node[below right] at (3.5,.32) {$m'$};
\node[left] at (-.5,.7) {\textit{vorher}};
\node[below] at (1.9,-.14) {\textit{jetzt}};
\end{tikzpicture}
\end{center}
Zieht man dann $Dc$ parallel zu $AC$ und $Cc$ parallel zu $ED$, so ist
$Dc=2AC$, $Ac=AD$, und $c$ liegt damit auf der Oberfläche einer Kugel mit
Radius $AD$ um $A$. Legt man durch $c$ eine zu $Dc$ senkrechte Ebene und
beschreibt darin mit Radius $cb=2CB$ um $c$ einen Kreis $bb'$, so liegt
$PP'$ auf der Oberfläche des geraden Kegels mit Spitze $D$, Achse $Dc$, Seiten
$Db$, $Db'$ und Öffnungswinkel $bDb'=BAB'=2\theta$. Auf der Kugelfläche
selbst ist der Weg von $P$ zwar keine sphärische Ellipse\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Unter einer sphärischen Ellipse verstehe ich eine Kurve auf der Kugelfläche, von der jede Zentralprojektion eine Ellipse ist; die hier betrachtete Kurve hingegen ist eine, von der eine stereographische Projektion eine Ellipse ist.}\endgroup,\ .
unterscheidet sich aber nur sehr wenig davon. Der Durchmesser, in dessen
Verlängerung $D$ liegt, ist genau $=4\theta$; der dazu senkrechte sehr nahe
$2\theta.\frac{cD}{Ac}=4\theta.\frac{AE}{AD}$. Dieses Bild dreht sich um seinen
Mittelpunkt im gleichen Sinn wie $b$ um seinen Mittelpunkt $c$ für einen
Betrachter innerhalb des Raums $DcC$ oder wie ein Punkt $m$ oder $n$ für einen
Betrachter vor dem Spiegel. Diese Übereinstimmung des Drehsinns gilt, ob man
das Bild mit bloßem Auge oder durch ein umkehrendes Fernrohr sieht.

3. Mithilfe dieser Sätze lässt sich der kleine Spiegel nun leicht senkrecht
zur Drehachse einstellen, ob dies für die vom Fernrohr abgewandte oder für
die ihm zugewandte Lage verlangt wird.

Eine ganz grobe Annäherung, z.\,B. auf 5--10 Grad, erreicht man ohne Weiteres
nach Augenmaß. Man stelle dann das Fernrohr so ein, dass die

\clearpage
\noindent\null\hfill{\small\textbf{HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 481}\par\medskip
\noindent Spiegelachse nach Augenmaß senkrecht steht, und betrachte mit bloßem
Auge das Bild eines geeigneten Gegenstands. Wenn das Bild bei einer Drehung
des Fernrohrs nicht ruhig bleibt, muss man die senkrechte Seitenwand des
Spiegels von sich \textls[120]{abdrehen}, die sich im gleichen Sinn wie das
Bild bewegt, d.\,h. die steigende Seite, wenn das Bild steigt, die sinkende,
wenn es sinkt. Man wiederholt dies, jedes Mal von der nahezu senkrechten
Lage der Spiegelwand ausgehend, bis das bloße Auge keine Bewegung des Bildes
mehr erkennt.

Man wiederholt nun diesen Vorgang mit einem Fernrohr, das dem Spiegel
gegenüber aufgestellt wird. Ist der Fehler noch so groß, dass das Bild bei
der Drehung das Gesichtsfeld verlassen würde, muss zugleich das Fernrohr
gedreht und nötigenfalls mit seinem Stativ verschoben werden. Um im Voraus
zu beurteilen, ungefähr um wie viel und in welchem Sinn das Hilfsfernrohr
gedreht und verschoben werden muss, ist es vor allem nötig, den Sinn der
beiden möglichen Drehungen ein für alle Mal zweckmäßig zu unterscheiden.

Eine Drehung nenne ich positiv, wenn sich die Gewinde einer auf gewöhnliche
Art geschnittenen Schraube von dem auf der Schraubenachse gedachten
Betrachter entfernen. Durch eine solche Drehung schraubt man also eine
Schraube in die Mutter oder zieht die Mutter an. Bei einer Drehung um eine
senkrechte Achse, wenn der Betrachter oberhalb des gedrehten Körpers gedacht
wird, verläuft die positive Bewegung also im Sinn der täglichen Sonnenbewegung
auf der nördlichen Hemisphäre; bei einer Drehung um eine waagerechte Achse
verläuft die Bewegung in der Reihenfolge Links, Oben, Rechts, Unten: L.O.R.U,
O.R.U.L, R.U.L.O, U.L.O.R; negativ wäre L.U.R.O, U.R.O.L, R.O.L.U,
O.L.U.R.

Die allgemeine Regel ist nun folgende.

Es sei $e$ die Neigung der zum Gegenstand führenden Geraden zur Spiegelebene
und $p$ eine kleine Drehung des Fernrohrs um seine Achse (wobei der positive
Sinn von der Stellung des Betrachters vor dem Spiegel aus zu beurteilen ist,
also an der Okularseite des Heliotropfernrohrs, wenn der Spiegel dem Fernrohr
zugewandt bleiben soll, und umgekehrt im entgegengesetzten Fall). Wenn das
Bild bei dieser Drehung für das bloße Auge um $h$ \textls[120]{steigt} oder
beim Blick durch das Hilfsfernrohr um ebenso viel sinkt, muss man zur
Justierung um folgende Größe drehen
\vfill\noindent IX.\hfill61

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 482}\hfill{\small\textbf{NACHLASS.\quad HELIOTROP.}}\hfill\null\par
\[
\frac{h}{\sin e\sin p}
\]
\[
\left.\begin{aligned}
&\text{1) der Spiegel um die Spiegelachse}\\
&\text{2) das Hilfsfernrohr ebenso weit um diese}
\end{aligned}\right\}\ \text{von oben her betrachtet.}
\]
Die letztere Bewegung erfolgt durch Drehung der Alhidade des Fernrohrs
um die Vertikalachse des Theodoliten (wenn das Hilfsfernrohr auf einem
solchen sitzt) und außerdem durch Verschiebung um
\[
\frac{h}{4\sin e\sin p}\times\delta,
\]
wenn $\delta$ den Abstand der Spiegelachse von der Theodolitenachse bezeichnet.

$h$ ist übrigens leicht zu schätzen, wenn der Radius des Gesichtsfelds
bekannt ist; beim kleinen Theodoliten ist der Durchmesser $=58'$.
In der Praxis wird eine Rechnung aber nie nötig sein; es genügt, nur den
Sinn der erforderlichen Drehungen im Voraus zu bestimmen.

4. Von den übrigen bei der Justierung des Heliotrops anfallenden Vorgängen
braucht hier nur noch derjenige erwähnt zu werden, durch den Heliotropfernrohr
und Hilfsfernrohr in eine parallele Lage mit entgegengesetzter Ausrichtung
gebracht werden. Der Abstand der Parallelen soll dem halben Abstand der
Mittelpunkte der großen Spiegel entsprechen. Früher richtete man dazu
zuerst das Heliotropfernrohr auf einen Gegenstand und legte es umgekehrt
wieder in die Lagerpfannen. Vor dem Wiedereinlegen richtete man aber das
Hilfsfernrohr in geeigneter Höhe auf denselben Gegenstand.

Jetzt ändere ich das Verfahren so ab, dass ich zuerst das Hilfsfernrohr auf
einen Gegenstand richte, dann das Heliotropfernrohr genau gegenüber, was man
daran erkennt, dass sich die Fadenkreuze mit den Bildern im jeweils anderen
Fernrohr decken. Schließlich hebe ich das Hilfsfernrohr, das auf einem
beweglichen Stativ stehen muss, um den vorgegebenen Abstand der Parallelen
an und richte es nötigenfalls, indem ich über das Heliotropfernrohr hinweg
visiere, erneut genau auf denselben Gegenstand. Ist der Gegenstand nahe, so
muss er zwei Zielpunkte bieten, deren Höhenunterschied dem vorgegebenen
Abstand entspricht; mit dem Hilfsfernrohr zielt man auf den unteren oder
den oberen Punkt, je nachdem, ob es sich in der tieferen oder höheren
Stellung befindet.
\begin{center}\rule{30mm}{.4pt}\end{center}

\clearpage
\noindent\null\hfill{\small\textbf{BEMERKUNGEN.\quad HELIOTROP.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 483}\par
\vspace*{28mm}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
Die Notiz [1], S.~478, zur Justierung des Heliotrops ist einem Handbuch entnommen, die Notiz [2], S.~479,
die auf den 2.~Mai 1843 datiert ist, mehreren losen Blättern. Zum Heliotrop sind außer den vorstehenden Abdrucken aus den
Göttinger gelehrten Anzeigen, dem Astronomischen Jahrbuch, den Astronomischen Nachrichten und den
hier wiedergegebenen Briefen an \textsc{Olbers} und \textsc{Schumacher} auch die bereits früher abgedruckten Briefe an
\textsc{Bessel} vom 26.~Dezember 1821 und vom 15.~November 1822, an \textsc{Gerling} vom 7.~November 1822,
vom 11.~August, 1.~und 5.~September 1823 sowie die beiden Veröffentlichungen zur hannoverschen Triangulation
in den Astronomischen Nachrichten und der Bericht an das hannoversche Kabinettsministerium für 1821
(S.~349/351, 355, 381, 382/389, 397, 400 und 407/409) heranzuziehen.

Anfang Oktober 1818 hatte \textsc{Gauss} in Lüneburg gemeinsam mit \textsc{Schumacher} Anschlussbeobachtungen
an dessen südliche Dreieckspunkte durchgeführt (vgl. S.~396). Seine Beobachtungen sind in ein Tagebuch
der Sternwarte eingetragen. Bei den Messergebnissen für den Winkel Hamburg-Hohenhorn bemerkte er:

\glqq Hamburg schlecht zu sehen; das westliche, von der Sonne beleuchtete Fenster störte das Anvisieren.\grqq

Später hat \textsc{Gauss} hinzugesetzt:

\glqq N.B. Diese Erfahrung gab den ersten Anlass zur Erfindung des Heliotrops im Herbst 1820.\grqq

Von den beiden Konstruktionen des Heliotrops gab \textsc{Gauss} nach einem Brief an \textsc{Schumacher} vom
30.~März 1823 (vgl. auch den Anfang des Briefs an \textsc{Bohnenberger}, S.~364) der zweiten den Vorzug, \glqq da
ihr Gebrauch bequemer, die Justierung etwas einfacher und die größere Spiegelfläche (die sich nötigenfalls
leicht durch Abdecken verkleinern lässt) in manchen Fällen angenehm ist; auch ist der zweite Heliotrop
etwas preiswerter.\grqq\ (Letzterer kostete 125, der Heliotrop nach der ersten Bauweise 145 Taler Conv.
Münze.) Der Heliotrop der zweiten Konstruktion ist auf der Tafel S.~477 abgebildet. Eine Beschreibung
des Heliotrops der ersten und älteren Konstruktion gaben \textsc{Poggendorff} in seinen Annalen der Physik
und Chemie, Band XVII 1829, S.~83, und \textsc{Helmert} in dem Bericht über die wissenschaftlichen Apparate
auf der Londoner internationalen Ausstellung 1876, S.~169/170. Eine um ihren horizontalen Durchmesser
$AB$ drehbare Kreisscheibe trägt in ihrem Mittelpunkt $C$ eine senkrechte Achse, um die das Fernrohr
$HD$ drehbar ist. Dieses Fernrohr nimmt in einer Hülse $E$ zwischen $C$ und dem Okularende $H$ im Abstand
$CE=CA$ den Stiel $AG$ eines Spiegels $F$ auf. Der Spiegel steht senkrecht zum Stiel und dreht sich um
eine in $A$ zur Scheibe senkrechte Achse, wenn sich das Fernrohr um die Achse in $C$ dreht.
Da der Winkel $CAE=\frac12 DCA$ ist,
\par\endgroup
\begin{center}
\begin{tikzpicture}[x=14mm,y=14mm,line width=.45pt,every node/.style={font=\small,inner sep=1pt}]
\draw (0,0) circle (1);
\draw (-1,0)--(1,0);
\draw[<-] (-1.25,.83)--(1.18,-.79);
\draw (-1,0)--(1.21,-.65);
\draw[line width=.8pt] (-1.08,-.29)--(-.92,.23);
\draw[densely dashed,->] (-1,0)--(-2.18,0);
\draw[densely dashed] (-2,.67)--(-1,0);
\draw[->] (-1.62,.42)--(-1.37,.25);
\node[above right] at (-1.25,.83) {$D$};
\node[above right] at (-1,0) {$A$};
\node[above] at (0,0) {$C$}; \node[right] at (1,0) {$B$};
\node[above left] at (.83,-.55) {$E$};
\node[below left] at (-1.08,-.20) {$F$};
\node[above right] at (1.21,-.65) {$G$};
\node[below] at (1.18,-.79) {$H$};
\end{tikzpicture}
\end{center}
\vfill\noindent\hfill61*

\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 484}\hfill{\small\textbf{BEMERKUNGEN.\quad HELIOTROP.}}\hfill\null\par\medskip
\begingroup\small
\noindent wird folglich, wenn das Fernrohr $HD$ auf die Sonne gerichtet ist, der Spiegel $F$ das Licht in
Richtung $CA$ reflektieren. Um den Gegenstand, dem das Licht zugesandt werden soll, in diese Richtung zu bringen,
wird das Instrument, dessen Horizontalachse $AB$ von einer Säule getragen wird, die sich auf einem Dreifuß erhebt,
so aufgestellt, dass der Gegenstand im Fernrohr $HD$ erscheint, wenn dieses zur Achse $BA$ parallel ist.
Damit der Spiegel diese Beobachtung nicht störte, war er an einem Ring befestigt.

Im Jahr 1821 hatte \textsc{Gauss} nur einen Heliotrop (vgl. S.~349 und 390), 1822 und 1823 je 3 (vgl.
S.~355 und 470), 1824 und 1825 (nach den Arbeitsberichten) je 4 Heliotrope im Gebrauch. Zu ihrer Bedienung
standen ihm neben den drei ständigen Gehilfen bei der Gradmessung (\textsc{Müller}, \textsc{Hartmann} und
\textsc{J.~Gauss}) 1824 noch zwei andere (der Student \textsc{Klüver}, den die Stadt Bremen gestellt hatte, und der Student
\textsc{Baumann}), 1825 nur ein Gehilfe (\textsc{Klüver}) zur Verfügung.
\par\hfill\textsc{Krüger.}\par\endgroup
\vspace{20mm}
\begin{center}\rule{40mm}{.4pt}\end{center}

\clearpage
\vspace*{40mm}
\begin{center}{\Large\bfseries MESSUNGSFEHLER.}\end{center}
\clearpage\null\clearpage
\vspace*{14mm}
\begin{center}
{\Large\bfseries NACHLASS UND BRIEFWECHSEL.}\par\vspace{10mm}
[Über die bei der Landestriangulation erforderlichen Instrumente.]
\end{center}
.\ .\ .\ .\ .\ .\ Bei einer ausgedehnten trigonometrischen Vermessung sind allerdings
Winkelmessinstrumente unterschiedlichen Ranges für die einzelnen Arbeiten
einzusetzen. Der Rang richtet sich nach der größeren oder geringeren
Genauigkeit, die mit dem jeweiligen Instrument zu erreichen ist. Er hängt
weniger vom Grad der Vollkommenheit der Ausarbeitung als von den Abmessungen
des Instruments ab. Dabei ließen sich viele Abstufungen vornehmen; ich
beschränke mich aber auf eine Einteilung in 3 Klassen.

Die in München gefertigten Theodoliten von 12 Zoll Durchmesser können
für die feinsten Winkelmessungen auf der Erde verwendet werden. Zum zweiten
Rang zähle ich die Repetitionstheodoliten von 8 Zoll Durchmesser aus der
\textsc{Reichenbach-Ertel}schen Werkstatt; sie dienen für sekundäre Messungen.
Für noch mehr untergeordnete Messungen sowie für Erkundungsarbeiten genügen
noch kleinere Theodoliten dritten Ranges, wobei gegebenenfalls das Repetieren
entfallen kann.

Ein Theodolit ersten Ranges \textls[120]{könnte} allerdings für \textls[120]{alle} Arbeiten
verwendet werden, auch für untergeordnete. Im Allgemeinen tut man das nicht,
teils um die größeren Instrumente zu schonen, teils weil diese von Natur aus
schwerer zu transportieren sind und ihre Aufstellung viel mehr Vorbereitungen
erfordert.

Bei den eigentlichen Gradmessungsarbeiten, die zunächst nur einen wissenschaftlichen
Zweck hatten, habe ich nur einen Theodoliten ersten und ein

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 488}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\noindent paar dritten Ranges für die Erkundungen gebraucht. Die Messungen mit dem erstgenannten habe ich alle allein übernommen.

\par\noindent\hspace*{\parindent}Bei der neuen Aufgabe, die unmittelbarer die Geografie des Landes betrifft und bei der viele sekundäre und tertiäre Messungen vorgenommen werden müssen, werden daher auch mehrere Theodolite zweiten und dritten Ranges ständig gebraucht. Einen Theodoliten zweiten Ranges (den die Sternwarte seit 1813 besitzt) hat Herr Hauptmann \textsc{Müller} im vergangenen Sommer benutzt, eigentlich um damit seine ersten Übungen zu machen. Einen anderen (allerdings nicht ganz zufriedenstellenden) besitzt Herr Leutnant \textsc{Hartmann} selbst, der damit im vergangenen Jahr seine Messungen vorgenommen hat. Einen englischen Theodoliten dritten Ranges, der ebenfalls nicht besonders gut ist und häufig aus der Justierung gerät, benutzte mein Sohn. Wäre noch einer zweiten Ranges vorhanden gewesen, hätte er diesen mit Vorteil nutzen können.

\par\noindent\hspace*{\parindent}Einen zweckmäßigeren Theodoliten dritten Ranges hatte ich bereits im Frühjahr 1828 in München bestellt. Er ist im Herbst angekommen, kostet nur eine sehr geringe Summe und wird doch bei untergeordneten Arbeiten und für die Erkundung viel brauchbarer sein als der zuvor erwähnte englische. Einen ähnlichen hat Herr Hauptmann \textsc{Müller} zur selben Zeit durch meine Vermittlung erworben. Für die Erkundungsarbeiten ist daher ausreichend gesorgt, sofern das Personal nicht vergrößert wird.

\par\noindent\hspace*{\parindent}Für die Messungen zweiten Ranges sind aber bisher viel zu wenige Hilfsmittel vorhanden. Ich habe daher schon im Herbst noch einen 8-zölligen Theodoliten bestellt, dessen Lieferung für April dieses Jahres zumindest zugesagt ist.

\par\noindent\hspace*{\parindent}Was nun die Messungen ersten Ranges betrifft, die ich bisher allein übernommen habe, so hoffe ich, dass es später möglich sein wird, auch die anderen Offiziere nach und nach in solchen feineren Arbeiten zu schulen. Dann wird es höchst wünschenswert und für die Arbeiten förderlich sein, wenn dafür wenigstens zwei geeignete Instrumente eingesetzt werden können. Ich hätte daher im vergangenen Herbst neben dem 8-zölligen Theodoliten zugleich noch einen 12-zölligen bestellt, wenn ich nicht schon damals die Aussicht gehabt hätte, einen solchen 12-zölligen Theodoliten auf anderem Wege zu beschaffen,

\par\clearpage
\noindent\null\hfill{\small\textbf{MESSUNGSFEHLER.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 489}\par\medskip
\noindent ohne den Fonds für die Vermessung in Anspruch zu nehmen. Ich wusste nämlich, dass man für die Generalstabsakademie ein solches Instrument anschaffen wollte. Nach mehreren diesbezüglichen Anfragen bei Herrn \textsc{Ertel} in München habe ich dann auf Ersuchen von Herrn Oberstleutnant \textsc{Prott} tatsächlich einen solchen 12-zölligen Theodoliten in München bestellt. Er wird hoffentlich im Laufe des Sommers fertig und wird dann in den Händen von Herrn Hauptmann \textsc{Müller} nützliche Dienste leisten, sobald dieser die nötige Übung erworben hat.

\par\noindent\hspace*{\parindent}Die Münchner Preise für Instrumente dieser Art sind übrigens äußerst mäßig. Der 12-zöllige Theodolit, den ich seit 1822 für alle Winkelmessungen bei der Gradmessung verwendet habe, kostete nur 800 Gulden (leicht Gold). Der oben erwähnte 8-zöllige (in den 16 Jahren freilich \textls[120]{etwas} abgenutzt, aber noch immer sehr brauchbar) kostete damals 400 Gulden. Die beiden von ähnlichen Abmessungen, die jetzt für die Generalstabsakademie beziehungsweise die trigonometrische Vermessung bestellt sind, werden jeweils noch erheblich weniger kosten, da ich in mehreren Punkten eine einfachere Ausführung angeordnet habe (ohne Beeinträchtigung der \textls[120]{Hauptsache}).

\par\noindent\hspace*{\parindent}Bei einem sehr groß angelegten Vorhaben ist es allerdings für den schnelleren Fortschritt und das angemessene Zusammenspiel und damit sogar im Hinblick auf die Gesamtkosten sehr zweckmäßig, eine beträchtliche Anzahl von Theodoliten einsetzen zu können. Einer privaten Mitteilung zufolge werden im nächsten Sommer in Frankreich 160 Theodolite im Einsatz sein. Bei unserem kleinen Land und dem begrenzten Personal, das sich für die trigonometrischen Messungen einsetzen lässt und schon eine gewisse Übung hat, glaube ich jedoch, dass wir uns wenigstens vorerst mit den vorhandenen und den in Arbeit befindlichen Instrumenten begnügen können. Dazu kommt, dass, wie ich Ihnen bereits mündlich sagen durfte, auch im Herzogtum Braunschweig eine trigonometrische Messung beabsichtigt ist, für die ich ebenfalls schon einen 12-zölligen Theodoliten bestellt habe. Wahrscheinlich wird es sich so einrichten lassen, dass diese Messungen zu beiderseitigem Vorteil ineinandergreifen und einander ergänzen.
\begin{center}\rule{3.5cm}{.4pt}\end{center}
\noindent\makebox[0pt][l]{\small IX.}\makebox[.86\linewidth][r]{62}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 490}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\bigskip
\begin{center}{\large [Über Messungsfehler.]}\par\bigskip
{\large\textsc{Gauss} an \textsc{Olbers}.\quad Gnarrenburg, Juli 1825.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Ich blicke nicht ohne Missmut auf meine 5-jährigen Messungen zurück. Gegen deren Ende sehe ich mich etwa in derselben Lage und mit denselben Gefühlen, die wohl viele, vielleicht die meisten Menschen in Bezug auf das Leben auf Erden haben, wenn sie sich seinem Ende nähern. Es ist das Gefühl, dass ich weit zufriedener hätte sein können, wenn ich mit den gesammelten und erst spät zu Reife und Klarheit gelangten Erfahrungen, mit frischer Kraft und mit dem erworbenen Verständnis für so manches von vorn hätte anfangen können. Was die Messungen angeht, bin ich jetzt vom Folgenden überzeugt.

\par\noindent\hspace*{\parindent}1) Ein so wie der meine gebauter Theodolit gibt alle Winkel zu klein an, im Durchschnitt um einen zwar sehr kleinen Betrag, der sich aber dank der sonstigen Güte des Instruments sehr genau angeben lässt, wenn man \textls[120]{nur unter günstigen} Umständen beobachtet. Dieser Betrag ist von der Größe der Winkel fast unabhängig. Es scheint fast, dass ihn die \textls[120]{erste} Drehung hauptsächlich hervorbringt, bei der der Zapfen doch immer bis zu einem gewissen Grad wie festgesaugt war. Mit zunehmender Abnutzung des Instruments mag der Betrag freilich größer werden. Meine Messungen in Jever, die ex professo darauf angelegt waren, diesen Betrag mitzubestimmen, ergeben $0\overset{\prime\prime}{,}4$, und ich glaube nicht, dass er um $0\overset{\prime\prime}{,}1$ unrichtig ist. Leider bieten meine früheren Messungen keine so eindeutigen Mittel zur Bestimmung. Obwohl ich das Vorhandensein dieser Fehlerquelle von Anfang an vermutete, glaubte ich doch, sie sei so klein, dass man sie als $=0$ betrachten müsse. Hätte ich statt einer Gradmessung eine Landesvermessung vorgenommen und damit häufiger Gelegenheit zu einem Gyrus horizontis gehabt, wäre ich zweifellos früher von dieser Ansicht abgekommen. Im kommenden Winter will ich versuchen, den Betrag für jedes Jahr so gut wie möglich zu bestimmen. Ich bin jetzt überzeugt, dass die Messungen auf Heliotroplicht eine fast unglaubliche Feinheit erreichen können, wenn man erstens diesen Betrag immer berücksichtigt, zweitens bei ungünstigen Umständen ganz auf Messungen verzichtet und drittens die beiden anderen noch zu erwähnenden Umstände beachtet. Es ist eine Feinheit, von der ich

\par\clearpage
\noindent\null\hfill{\small\textbf{MESSUNGSFEHLER.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 491}\par\medskip
\noindent nun leider noch viel weiter entfernt bleibe. Eine Auswertung der 1823 in Göttingen vorgenommenen Messungen ergibt für mich den obigen Betrag $=0\overset{\prime\prime}{,}140$, aber nur mit einem Gewicht von 47 Wiederholungen. Dabei beträgt der wahrscheinliche Fehler doch nur fast genau $\pm0\overset{\prime\prime}{,}140$, sodass man 1 gegen 1 wetten kann, dass der Betrag zwischen den Grenzen $0$ und $+0\overset{\prime\prime}{,}28$ liegt. Die Messungen auf dem Timpenberg 1823 ergaben den Betrag $+0\overset{\prime\prime}{,}070$ mit dem Gewicht 28. Darf man sie zusammenfassen, so wäre der Wert für 1823
\[
+0\overset{\prime\prime}{,}114\ \text{mit dem Gewicht }75.
\]
\par\noindent\hspace*{\parindent}Ich werde nach und nach alle Stationen durchrechnen und dann den Einfluss in die Rechnung einbeziehen.

\par\noindent\hspace*{\parindent}2) Man sollte nur unter günstigen Umständen beobachten, wenn die Luft nicht flimmert, kein Wind das Instrument erschüttert und es ganz fest aufgestellt ist. Freilich wird man dann in mancher Woche gar nicht beobachten und selten an einem Tag länger als 1--2 Stunden, abgesehen vielleicht von hohen Bergstationen. Dafür sind aber 50 solcher Messungen mehr wert als 500 unter ungünstigen Umständen. \textls[120]{Unsere} Instrumente sind eigentlich, wenn ihre Güte \textls[120]{ganz} genutzt wird, für den gewöhnlichen Zustand der Atmosphäre zu gut. Die durch das Flimmern der Luft verursachten Fehler sind zehnmal so groß wie die unvermeidlichen Fehler des Instruments. Dasselbe gilt wohl auch für astronomische Beobachtungen.

\par\noindent\hspace*{\parindent}3) Wenn es irgend möglich ist, sollen die Heliotroplichter ganz frei erscheinen. Wo das nicht möglich ist, soll \textls[120]{nie zwischen den Fäden}, sondern stets auf einem Faden anvisiert werden. Die Voreingenommenheit bei der Bisektion kann sonst einen stets in derselben Richtung wirkenden Fehler verursachen, der vielleicht auf $1\frac12$ bis $2''$ anwächst. Dass ein solcher Fehler entstehen kann, habe ich immer vermutet, aber ohne die Erfahrungen in Langwarden hätte ich nie geglaubt, dass er so groß sein könnte. Ich habe früher öfter \textls[120]{auf} dem Faden anvisiert, allerdings fast nur, wenn das Licht frei erschien, und dann nie einen deutlichen Unterschied gefunden. Ich habe diese Beobachtungsart daher aufgegeben --- was ich \textls[120]{jetzt} bedaure ---, weil sie mir viel beschwerlicher ist und ich, im \textls[120]{Allgemeinen} gewiss zu Recht, glaubte, dass ich auf den Fäden nicht so genau anvisieren könne wie dazwischen.

\par\noindent\hspace*{\parindent}4) Bei alldem bin ich aber überzeugt, dass Lateralrefraktionen
\par\medskip\noindent\makebox[.86\linewidth][r]{62\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 492}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip
\noindent vorkommen und zu der für die Beobachtung geeigneten Tageszeit stets in derselben Richtung wirken, wenn das Licht dicht an Bäumen usw. vorbeistreicht. Die oben unter 1) bis 3) genannten Umstände wirken in mehreren Dreiecken doch nicht stark genug, um die großen Abweichungen der Winkelsumme zu erklären. Von der Fehlersumme im Dreieck Garlste-Lehe-Varel etwa, wo sie $4\overset{\prime\prime}{,}9$ beträgt, könnten sie schwerlich mehr als $1\frac12$ bis $2''$ erklären. Der Rest ist dann immer noch viel zu groß, um ihn den unregelmäßigen Messungsfehlern zuzuschreiben. Zu meinem großen Missvergnügen findet eine solche seitliche Refraktion gewiss auch auf der Seite Brillit-Lehe statt, und zwar so, dass auch hier die Winkel zu klein werden. Die sehr kostspielige Schneise verlief zunächst zu weit links. Sie wurde noch etwas verbreitert, sodass Lehe hier sichtbar wurde, aber so dicht an der rechten Wand, dass gewiss eine Lateralrefraktion stattfindet. Ich werde versuchen, einige vorstehende Zweige mit dichtem Laub ausfindig machen und entfernen zu lassen. Es ist aber ungewiss, ob sie gefunden werden, und selbst dann verläuft die Sichtlinie noch sehr knapp an der rechten Wand. Leider ist der Winkel in Lehe davon in jedem Fall höchstwahrscheinlich schon stark beeinflusst, und ich würde ungern noch einmal dorthin zurückkehren, es sei denn, man könnte Bremervörde, das in Lehe sichtbar sein soll, auch in Brillit und in Zeven sichtbar machen. Leider scheint aber außer Obstbäumen auch ein Bauernhaus in der Richtung Brillit-Bremervörde zu stehen. Ich weiß das noch nicht sicher, da ich noch keine Mittel habe, das Azimut mit einiger Sicherheit anzugeben. Sonst würde diese neue Verbindung, dessen bin ich gewiss, sehr viel neues Licht verbreiten. Der Winkel in Brillit zwischen Zeven und Bremen scheint sich um $2''$ zu verbessern, d.~h. zu vergrößern, wodurch die Fehlersumme von $4\frac12{}''$ auf
\begin{center}
\begin{tikzpicture}[x=.0055cm,y=-.0055cm,line width=.55pt,line cap=round,line join=round,
 every node/.style={font=\small\itshape,inner sep=1pt}]
\path[use as bounding box] (0,0) rectangle (930,700);
\coordinate (Lehe) at (168,78); \coordinate (Voerde) at (541,136);
\coordinate (Brillit) at (452,239); \coordinate (Zeven) at (658,364);
\coordinate (Garlste) at (267,416); \coordinate (Bremen) at (340,626);
\draw (Lehe)--(Voerde)--(Zeven)--(Bremen)--(Garlste)--(Lehe)
 (Lehe)--(Brillit)--(Zeven) (Voerde)--(Brillit)--(Garlste) (Brillit)--(Bremen);
\foreach \v in {Lehe,Voerde,Brillit,Zeven,Garlste,Bremen}
 \draw[fill=white] (\v) circle[radius=1.4pt];
\node[anchor=south west] at (178,70) {Bremerlehe};
\node[anchor=south west] at (558,148) {Bremervörde.};
\node[anchor=east] at (434,240) {Brillit};
\node[anchor=west] at (676,354) {Zeven};
\node[anchor=east] at (246,439) {Garlste};
\node[anchor=north west] at (330,638) {Bremen};
\end{tikzpicture}
\end{center}
\noindent $2\frac12{}''$ sinkt. Aber auch dieser Rest kann gewiss nicht ganz den Mes-

\par\clearpage
\noindent\null\hfill{\small\textbf{MESSUNGSFEHLER.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 493}\par\medskip
\noindent sungsfehlern zugeschrieben werden. Namentlich ist in Bremen der obige Fehler 1) durch das Vorwärts- und Rückwärtsmessen fast ganz beseitigt. Auch die Art des Anvisierens kann wenig Einfluss haben, da die Lichter bei der beträchtlichen Entfernung und der gewöhnlichen Unsichtbarkeit der Türme so gut wie frei erschienen.\par
\noindent .\ .\ .\ .\ .\ .
\begin{center}{\large\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 14. August 1825.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Beträchtliche Abweichungen bei meinen Messungen haben mich diesen Sommer sehr geplagt. Ich bin jetzt zwar überzeugt, dass in flachen Gegenden starke Lateralrefraktionen auftreten können, wenn das Licht dicht über oder neben Gehölz vorbeistreicht, und dass sie in den zum Messen geeigneten Stunden stets in derselben Richtung wirken. Ebenso gewiss ist aber, dass andere Fehlerquellen hinzukamen, denen ich inzwischen ziemlich auf die Spur gekommen bin. Besonders den folgenden beiden.\quad 1) Das Anvisieren von Heliotroplicht \textls[120]{zwischen} den Fäden eignet sich, zumal bei schwachem Licht, nicht, wenn das Licht nicht frei liegt, sondern sich zum Beispiel außermittig in der Laterne eines Turms befindet, die selbst ziemlich gut sichtbar ist. Dadurch können konstante Fehler von mehr als $2''$ entstehen. Seit ich mich davon überzeugt habe, habe ich in solchen Fällen immer \textls[120]{auf} einem Faden anvisiert und dadurch die Abweichungen zum Teil erheblich vermindert.\quad 2) Der Theodolit gibt, wenn er so gebaut ist wie die unseren, eindeutig alle Winkel zu klein an. Der Durchschnittswert des Fehlers (der von der Größe des Winkels wenig abzuhängen scheint) lässt sich sehr genau bestimmen, mag aber mit fortschreitender Abnutzung des Instruments immer weiter zunehmen. In Brillit fand ich $0\overset{\prime\prime}{,}723$, wobei der wahrscheinliche Fehler unter $0\overset{\prime\prime}{,}1$ liegen dürfte. In Jever hatte ich nur etwa $0\overset{\prime\prime}{,}5$. Ich weiß noch nicht sicher, ob die Hauptquelle des Fehlers in der Klemmung des Limbuskreises (besonders in der Kugel), in der Hülse, die das untere Fernrohr trägt, oder in der Schraube liegt, die diese Hülse gegen den Fuß des Instruments hält. Letztere ist an meinem Instrument ziemlich abgenutzt. Für Versuche lasse ich jetzt die Klemmung des Limbuskreises unmittelbar am Fuß des Instruments anbringen, wobei ich das untere Fernrohr ganz entfernen werde. Ich halte es bei einer festen Aufstellung für unnütz und sogar für nachteilig, insofern seine Hülse als Zwischenstück zur Befestigung des

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 494}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip
\noindent Limbuskreises am Fuß die Gefahr vervielfacht, dass sich der Limbuskreis bewegt, während man voraussetzt, dass er feststeht. Ich hätte sehr gerne einmal ausführlich mit Ihnen über diese Dinge gesprochen und meine Erfahrungen und Ansichten mit Ihren ausgetauscht.
\par\bigskip
\begin{center}{\large\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 29. Oktober 1843.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Es geht um eine Erfahrung, die mich oft geplagt hat, nämlich dass Theodolite nach der Konstruktion von \textsc{Reichenbach} dazu neigen, alle Winkel zu klein anzugeben. Vielleicht haben Sie ähnliche Erfahrungen gemacht, die ich gerne mit meinen austauschen würde.

\par\noindent\hspace*{\parindent}Bei meinen Winkelmessungen für die Gradmessung von 1821 bis 1823 und bei der anschließenden Erweiterung meiner Dreiecke 1824 und 1825 habe ich zwei verschiedene 12-zöllige Theodolite gebraucht (Nonien mit einer Ablesung auf $4''$, Vergrößerung etwa 35-fach). Den einen, den mir \textsc{Schumacher} geliehen hatte und der von \textsc{Reichenbach} selbst stammte, verwendete ich nur im Jahr 1821. Den anderen von \textsc{Ertel}, der dem ersten ganz gleicht und der Sternwarte gehört, verwendete ich von 1822 bis 1825. Beim ersten habe ich die Erscheinung überhaupt nicht bemerkt, beim anderen in den ersten drei Jahren und zu Beginn von 1825 ebenfalls nicht. Erst in der letzten Hälfte der Messungen bemerkte ich sie, zwar nur in geringem Ausmaß, aber so deutlich, dass daran kein Zweifel bestand. Eine Erklärung zumindest für die Hauptquelle liegt allerdings nahe. Der Kürze halber nenne ich die beiden Objekte $A$, $B$ und setze voraus, dass $B$ rechts von $A$ liegt und dass die erste Anvisierung immer $A$ und die zweite $B$ gilt. Nachdem man abgelesen und auf $A$ eingestellt hat, löst und bewegt man die Alhidade, um $B$ zu erreichen. Die Annahme, dass der Kreis selbst während dieser Bewegung \textls[120]{absolut} feststeht, ist allerdings unsicher. Besteht das geringste, für sich genommen nicht erkennbare Spiel, so wird die Drehung der Alhidade den Kreis ein wenig in derselben Richtung (von links nach rechts) mitdrehen. Die Differenz der Ablesungen gibt den Winkel also zu klein an. Auch bei noch so vielen Wiederholungen bleibt das Endergebnis immer zu klein.

\par\noindent\hspace*{\parindent}Als ich dies erkannt hatte, griff ich (in Jever) zu dem Mittel, zu einer Anzahl von Wiederholungen auf gewöhnliche Art

\par\clearpage
\noindent\null\hfill{\small\textbf{MESSUNGSFEHLER.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 495}\par\medskip
\noindent stets ebenso viele hinzuzufügen, bei denen ich\ \raisebox{1.5ex}{\scriptsize.}\ die Alhidade von rechts nach links durch den Ergänzungswinkel zu $360^\circ$ bewegte. Dabei wurden nun alle Winkel immer größer als zuvor, und der Unterschied von durchschnittlich etwa 2 Bogensekunden schien überhaupt nicht oder wenigstens nicht merklich von der Größe der Winkel abzuhängen. Der Mittelwert der beiden Ergebnisse konnte also als wahrer Wert des Winkels gelten, und tatsächlich waren alle auf diese Weise gewonnenen Ergebnisse sowohl an dieser als auch an den übrigen Stationen vollkommen zufriedenstellend. Es schien also, dass dieser Theodolit in seinem damaligen Zustand alle auf gewöhnliche Art gemessenen Winkel um etwa eine Bogensekunde zu klein angab.

\par\noindent\hspace*{\parindent}Der ganze Kreis wurde von der ersten Ablesung bis zum ersten\linebreak
Anvisieren und später vom \begin{tabular}[c]{@{}c@{}}2.\\4.\\6.\end{tabular}\ usw. zum \begin{tabular}[c]{@{}c@{}}3.\\5.\\7.\end{tabular}\ usw. Anvisieren stets von\linebreak
rechts nach links bewegt (durch den Winkel $<180^\circ$). Es ist zumindest denkbar, dass sich auch hier eine stets in derselben Richtung wirkende Beeinflussung bemerkbar machen kann. Liegt das Spiel nämlich zum Teil in den Stellschrauben, Muttern oder Kugeln, so kann die Reibung des Alhidadenzapfens auf den ihn von unten stützenden Federn auch bei der Drehung des ganzen Kreises zu einer kleinen Verschiebung der Ablesung führen. Sie hätte dann gerade die umgekehrte Wirkung und würde die Winkel vergrößern. Ich habe jedoch vorausgesetzt, dass dieser Einfluss nicht wahrnehmbar ist. Es würde sehr viel Zeit kosten, darüber a posteriori Aufschluss zu erhalten. Ich brauche nicht daran zu erinnern, dass ich \textls[120]{stets} darauf geachtet habe, dass die Stellschrauben nicht zu leichtgängig waren.

\par\noindent\hspace*{\parindent}Zweifellos muss es irgendwo ein Spiel geben, aber es ist schwer festzustellen, \textls[120]{wo} es hauptsächlich auftritt. Ich habe später diesen Theodoliten ändern lassen, um das Spiel zu beseitigen, das bei der Drehung auftreten könnte, mit der man das Versicherungsfernrohr bewegt. Ich habe nämlich das bei fester Aufstellung ganz unnütze Versicherungsfernrohr ganz entfernt und den Arm, an dem sich die Kreisklemmung befindet, durch kräftige Winkelstücke unmittelbar mit dem Fuß verbinden lassen. Allerdings sind \textls[120]{nach} dieser Änderung zu wenige Messungen mit dem Instrument vorgenommen worden, um die Wirkung sicher beurteilen zu können.

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 496}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}Bei den späteren Messungen von 1828 bis 1843 haben meine Offiziere drei andere Theodolite benutzt.
\par\noindent\hspace*{\parindent}1) \textsc{Hartmann} benutzte einen 8-zölligen Theodoliten von \textsc{Reichenbach}, den die Sternwarte schon seit 1813 besaß.
\par\noindent\hspace*{\parindent}2) \textsc{Müller} benutzte einen 12-zölligen Theodoliten von \textsc{Ertel}, der dem hannoverschen Generalstab gehörte (ich hatte ihn besorgt). Er war dem oben genannten ganz ähnlich, aber ohne Höhenkreis und Versicherungsfernrohr.
\par\noindent\hspace*{\parindent}3) Mein Sohn benutzte einen 8-zölligen Theodoliten von \textsc{Ertel}, ebenfalls ohne Höhenkreis und Versicherungsfernrohr, aber mit einem Fernrohr von genau derselben Stärke wie bei Nr. 2. Der Nonius erlaubt hier eine Ablesung auf $10''$.

\par\noindent\hspace*{\parindent}Bei Nr. 1 machte sich das Phänomen nicht bemerkbar. Das Instrument wurde übrigens nur ein paar Jahre benutzt und die Ergebnisse der Winkelmessungen fielen immer sehr gut aus. Das Fernrohr hat eine geringere optische Leistung, aber \textsc{Hartmann} hatte immer ein anderes, stärkeres Fernrohr eingesetzt, das ihm selbst gehörte. Ich erwähne diesen Umstand nur, um zu erklären, warum \textls[120]{dieser} Theodolit später nicht mehr benutzt wurde.

\par\noindent\hspace*{\parindent}Über Nr. 2 schreibe ich jetzt allein aus dem Gedächtnis und kann im Augenblick nicht genau sagen, \textls[120]{wann} das Phänomen erstmals auftrat. Wenn ich mich nicht irre, zeigte sich in den ersten Jahren keine besondere Spur davon. In den späteren Jahren war es aber unverkennbar und wenigstens doppelt so groß wie bei dem von mir benutzten Instrument. Jenes wurde oft zerlegt und gereinigt und, wenn ich mich recht erinnere, auch von \textsc{Hohnbaum} in Hannover mit neuen Stellschrauben versehen, ohne den Fehler zu beseitigen. Ich habe dem verstorbenen \textsc{Müller} stets das oben erwähnte Mittel dringend empfohlen, glaube aber nicht, dass er es immer konsequent angewandt hat.

\par\noindent\hspace*{\parindent}Mit Nr. 3 führte mein Sohn in den Jahren 1829, 1830, 1831, 1833 \textls[120]{sehr} ausgedehnte Messungen aus. Die Winkel (nebenbei bemerkt, an jeder Station werden in der Regel \textls[120]{alle} Kombinationen zwischen allen Hauptrichtungen gemessen, wie Sie auch aus den Arbeiten von \textsc{Gerling} ersehen können) stimmten immer zu meiner vollen Zufriedenheit, mindestens ebenso gut oder fast noch besser als die von \textsc{Müller} mit Nr. 2. Der Fehler zeigte sich jedenfalls nicht in erheblichem Ausmaß.

\par\noindent\hspace*{\parindent}Von 1834 an wurde dieser Theodolit etwa 5 oder 6 Jahre im magnetischen Observatorium benutzt und später zeitweise von \textsc{Goldschmidt} bei Winkelmessungen ge-

\par\clearpage
\noindent\null\hfill{\small\textbf{MESSUNGSFEHLER.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 497}\par\medskip
\noindent braucht, die aber zu unbedeutend waren, als dass dabei der oben genannte Fehler hätte in Frage kommen können.

\par\noindent\hspace*{\parindent}Denselben Theodoliten Nr. 3 hat mein Sohn nun im vergangenen Sommer wieder für Hauptwinkel benutzt. An den Standpunkten, an denen die meisten Winkel gemessen wurden (auf Türmen in Hamburg und Stade), waren die Umstände in vielerlei Hinsicht äußerst ungünstig. Trotzdem trat das jetzige Vorhandensein jenes Minusfehlers, der wohl 3 bis $4''$ betrug, ganz eindeutig hervor. Der Theodolit war vor der Absendung hier gereinigt und überprüft worden, ohne dass irgendein Spiel bemerkt worden wäre. Mein Sohn fand jedoch das Ende der Stellschraube des Kreises ziemlich abgeschliffen. Die Beobachtungen der ersten Tage, an denen dies nicht beachtet worden war, wurden deshalb verworfen. Später wurde der Gebrauch dieses Teils der Schraube sorgfältig vermieden, und es ließ sich daran kein Spiel erkennen. Ich werde den Theodoliten nun wieder hierherkommen lassen und prüfen, ob ich durch Änderungen den Fehler oder wenigstens seine Wirkung beheben kann. Ich werde neue Klemmbacken anfertigen lassen. Ich bin noch unschlüssig, ob ich ganz neue Schrauben samt Zubehör anfertigen lasse, aus Sorge, vom Regen in die Traufe zu kommen. Da Sie selbst einen kleinen Theodoliten von \textsc{Meyerstein} erhalten haben, bitte ich Sie, gerade \textls[120]{diesen} Teil der Arbeit sehr sorgfältig zu prüfen und mir den Befund vertraulich mitzuteilen. Ich habe noch eine Idee für ein Mittel, das den Fehler (ein verborgenes Spiel) zwar nicht beseitigen, ihn aber hoffentlich unschädlich machen kann.

\par\noindent\hspace*{\parindent}Bekanntlich sind der Alhidadenzapfen und die Buchse dieses Zapfens, die ihrerseits den Zapfen des Limbuskreises bildet, von unten jeweils auf eigenen Federn abgestützt. Diese Federn will ich so ändern lassen, dass man ihre Spannung nach Belieben leicht und augenblicklich verstärken oder abschwächen kann. Die Spannungen sollen während der Messungen planmäßig gewechselt werden. Beim Drehen der Alhidade sind die Federn, auf denen ihr Zapfen ruht, stark gespannt, die Federn, die die Buchse stützen, fast gar nicht, und beim Drehen des ganzen Kreises ist es umgekehrt. \textsc{Meyerstein} glaubt, eine solche Änderung zweckmäßig einrichten zu können, und ich verspreche mir davon viel Erfolg. Nur schade,
\par\medskip\noindent\makebox[0pt][l]{\small IX.}\makebox[.86\linewidth][r]{63}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 498}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par\medskip
\noindent dass ich in meiner Sternwarte für solche Probemessungen keine recht geeignete Aufstellung finden kann, dass auch nur wenige geeignete Objekte sichtbar sind und dass schließlich die Winterzeit für meinen sehr empfindlichen Körper ungünstig ist. Ich will aber wenigstens versuchen, was in meinen Kräften steht.

\par\noindent\hspace*{\parindent}Sollten Sie vielleicht selbst ähnliche Erfahrungen gemacht und aus diesem Anlass verschiedene einschlägige Versuche angestellt haben, so würden Sie mich durch eine Mitteilung sehr verpflichten. Es ist tatsächlich eine Lebensfrage bei Theodoliten dieser Bauart. Bei \textsc{Borda}schen Kreisen kann der Fehler aufgrund des Konstruktionsprinzips gar nicht auftreten. Es gibt keinen Grund dafür, dass die Bewegung der Alhidade die Lage des unteren Fernrohrs \textls[120]{gegenüber dem Limbus}kreis verschiebt, und ebenso wenig verschiebt die Bewegung des ganzen Kreises die Lage der Alhidade gegenüber dem Limbuskreis. Man kann Theodoliten nach demselben Prinzip bauen, doch sind es dann ganz andere Instrumente als die \textsc{Reichenbach}schen. Wenn ich mich nicht irre, hat \textsc{Schumacher} einen solchen von \textsc{Gambey} (bei dem das untere Fernrohr dann eine ganz andere Rolle spielt). Ich kenne aber die Einrichtung im Einzelnen nicht.\enspace .\ .\ .\ .\ .\ .

\par\noindent\hspace*{\parindent}Es ist auffallend, wie Dinge zu Papier gebracht einen anderen Eindruck machen, als wenn man sie nur im Kopf durchdenkt. Wenn ich die obigen Zeilen noch einmal flüchtig überfliege, scheint mir, dass einem unbefangenen Leser, der selbst keinerlei eigene Erfahrungen gemacht hat, ein Umstand wichtiger erscheinen muss, als ich ihn bisher eingeschätzt habe. Es ist der Umstand, dass alle Theodoliten \textls[120]{zu Anfang} diese Erscheinung gar nicht oder nicht merklich gezeigt haben. Irgendeine \textls[120]{Abnutzung} muss also im Spiel sein, und ich werde deshalb wohl doch jedenfalls neue Schrauben, Muttern und Kugeln anfertigen lassen, obwohl sich, wie gesagt, an diesen Teilen einzeln kein Spiel erkennen lässt. Ich will aber versuchen, ob sich mit einem \textls[120]{viel stärkeren} Fernrohr nicht vielleicht schon an einem einzelnen Teil ein solches Spiel erkennen lässt.

\par\bigskip
\begin{center}{\large\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 15. August 1844.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Der Gegenstand, über den ich zuletzt mit Ihnen korrespondiert habe, nämlich die Neigung der Repetitions\textls[120]{theodoliten}, zu kleine Winkel anzu-

\par\clearpage
\noindent\null\hfill{\small\textbf{MESSUNGSFEHLER.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 499}\par\medskip
\noindent geben, hat mich im vergangenen Winter noch sehr geplagt. Die Ursache kann keine andere sein, als dass der Kreis während derjenigen Bewegungen der Alhidade, bei denen er als fest vorausgesetzt wird, nicht absolut fest bleibt. Die Änderungen aber, die ich habe vornehmen lassen, haben sich als sehr wirksam erwiesen, sowohl bei den äußerst zahlreichen Probemessungen, die ich selbst von Januar bis März vorgenommen habe, als auch beim tatsächlichen Gebrauch, den mein Sohn weiterhin von diesem Instrument macht. Die Ergebnisse des Vorjahres waren zum Teil so schlecht, dass sie ganz verworfen werden mussten, während sie dieses Jahr sämtlich so gut sind, wie man es von einem Instrument dieser Größe nur erwarten kann. Die wichtigste Änderung besteht darin, dass der Alhidadenzapfen und seine Büchse (die ihrerseits den Limbuskreiszapfen bildet) jeweils von einer Tragfeder gestützt werden, sodass sich jede dieser Tragfedern unabhängig von der anderen nach Belieben und sofort spannen oder entspannen lässt (ganz oder teilweise). Im Gebrauch findet dann ein beständiger \textls[120]{planmäßiger} Wechsel zwischen den Zuständen dieser Federn statt, sodass insgesamt für jede Wiederholung 19 Handgriffe nötig sind (die Ablesung mitgerechnet). Man gewöhnt sich die Reihenfolge dieser Handgriffe jedoch so an, dass man fast ebenso schnell arbeiten kann wie mit der gewöhnlichen Einrichtung.
\par\bigskip
\begin{center}\rule{2.6cm}{.4pt}\end{center}
\vspace{1.2cm}
{\small
\begin{center}BEMERKUNGEN.\end{center}
\par\noindent\hspace*{\parindent}Die Notiz über die bei der hannoverschen Gradmessung und Landesvermessung benutzten und die für die letztere noch erforderlichen Instrumente ist einem im Gauss-Archiv befindlichen Bericht von \textsc{Gauss} vom 21. März 1829 an den Geheimen Kabinettsrat \textsc{Hoppenstedt} entnommen.
\par\noindent\hspace*{\parindent}Zu den vorstehenden Briefen an \textsc{Olbers}, \textsc{Schumacher} und \textsc{Bessel}, die nach den Originalen abgedruckt sind, sind die Stationsausgleichung für Brillit, S. 265/267, sowie eine Bemerkung von Professor \textsc{Goldschmidt}, S. 289, zu vergleichen.
\par\noindent\hfill\textsc{Krüger.}\hspace*{1em}\par}
\vspace{1cm}
\begin{center}\rule{3.5cm}{.4pt}\end{center}
\par\medskip\noindent\makebox[.86\linewidth][r]{63\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 500}\hfill{\small\textbf{BRIEFWECHSEL.}}\hfill\null\par
\vspace*{3.2cm}
\begin{center}
{\LARGE BRIEFWECHSEL UND NACHLASS.}\par
\vspace{1.5cm}
{\large [Berechnung des mittleren Ablesefehlers einschließlich des Teilungsfehlers\par am Theodoliten.]}\par
\bigskip\bigskip
{\large [1.]}\par\medskip
{\large\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 17. April 1844.}
\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Über eine andere Kontrollrechnung an Theodolitenbeobachtungen (die den mittleren Fehler der \textls[120]{Ablesungen} einschließlich des Teilungsfehlers bestimmen soll) muss ich Ihnen ein anderes Mal schreiben. Ich habe diese Rechnungen schon vor 19 Jahren ausgeführt, und sie haben mir viel Vergnügen gemacht. Ich habe nämlich für \textls[120]{jede} vorgekommene vollständige Ablesung $a-b+c-d=l$ berechnet, wobei (unter Weglassung der Grade) $a$, $b$, $c$, $d$ die 4 Ablesungen bezeichnen. Dieses $l$ sollte (\textls[120]{trotz} der Exzentrizität, ja trotz einer möglicherweise veränderlichen Exzentrizität) \textls[120]{konstant} sein. Es ist nur infolge der Ablese- und Teilungsfehler veränderlich. Setzt man den Mittelwert aus sehr vielen, $n$, Ablesungen $=\lambda$ (der sich bei einem gegebenen Theodoliten aus vielen Beobachtungen sehr genau bestimmen lässt und unveränderlich sein sollte) und $\frac{\Sigma(l-\lambda)^2}{n-1}=kk$, so ist $\frac12k$ der mittlere Fehler, mit dem man bei der Ablesung eines Index, und $\frac14k$ der mittlere Fehler, mit dem man beim Mittelwert aus allen 4 Indizes rechnen muss. Ich finde nun den letzteren oder $\frac14k$ aus vollständigen Ablesungen:

\par\clearpage
\noindent\null\hfill{\small\textbf{MESSUNGSFEHLER.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 501}\par\medskip
\begin{center}
\begingroup\GaussNewcommand{\arraystretch}{1.3}\setlength{\tabcolsep}{11pt}
\begin{tabular}{@{\vrule width .8pt\hspace{11pt}}c|c|c@{\hspace{11pt}\vrule width .8pt}}
\noalign{\hrule height .8pt}
[Im Jahr & Anzahl der Ables. & Mittl. Fehler]\\[4pt]
\hline
1821 & \makebox[2.4em][r]{410} & \makebox[3em][r]{$1\overset{\prime\prime}{,}25$}\\[7pt]
1822 & \makebox[2.4em][r]{717} & \makebox[3em][r]{$1{,}57$}\\
1823 & \makebox[2.4em][r]{449} & \makebox[3em][r]{$1{,}61$}\\
1824 & \makebox[2.4em][r]{843} & \makebox[3em][r]{$1{,}60$}\\
1825 & \makebox[2.4em][r]{609} & \makebox[3em][r]{$1{,}55$}\\
\hline
1822---1825 & \makebox[2.4em][r]{2618} & \makebox[3em][r]{$1{,}58$}\\
\end{tabular}
\endgroup
\end{center}
\par\noindent\hspace*{\parindent}Aus der so engen Übereinstimmung der Jahre 1822---1825 lässt sich bereits schließen, dass der abweichende Wert von 1821 nicht zufällig ist. Tatsächlich waren die Teilstriche an \textsc{Schumacher}s Theodoliten noch etwas schöner als an meinem eigenen. Jener stammte noch aus der Zeit, als \textsc{Reichenbach} selbst die Werkstatt hatte. Meiner war bei \textsc{Reichenbach} bestellt, wurde aber von \textsc{Ertel} unter seiner Aufsicht angefertigt. Auch an meinem 8-zölligen Theodoliten (von 1829) ist die Teilung merklich weniger schön als an dem 8-zölligen von \textsc{Reichenbach}, den ich 1813 erworben habe. Jener hat aber ein \textls[120]{viel} besseres .Fernrohr.

\par\noindent\hspace*{\parindent}Ich sehe, dass ich Ihnen nun doch das Wesentlichste über diesen Gegenstand geschrieben habe, und erwähne daher nur noch der Vollständigkeit halber eine wesentliche Abkürzung jener Rechnung. Es ist nämlich $\Sigma l=n\lambda$, also
\[
\Sigma(l-\lambda)^2=\Sigma ll-2n\lambda\lambda+n\lambda\lambda=\Sigma ll-n\lambda\lambda
\left[=\Sigma ll-\frac{(\Sigma l)^2}{n}\right],
\]
\noindent also
\[
k=\frac{\Sigma ll}{n-1}-\frac{n}{n-1}\lambda\lambda
\left[=\frac{\Sigma ll}{n-1}-\frac{(\Sigma l)^2}{n(n-1)}\right].
\]
\par\bigskip\bigskip
\begin{center}{\large [2.]}\end{center}
\par\noindent\hspace*{\parindent}Zur Ermittlung der Fehler, die sich aus der Teilung und dem Ablesen ergeben, wurden alle vollständigen Ablesungen am Theodoliten, 449 an der Zahl [aus dem Jahr 1823], auf folgende Weise ausgewertet.

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 502}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\par\noindent\hspace*{\parindent}Summe der Ablesungen am ersten und dritten Index minus Summe der Ablesungen am zweiten und vierten $=l$.
\[
\begin{aligned}
\Sigma l&=+133\\
\Sigma ll&=\phantom{+}18521,
\end{aligned}
\]
\noindent also der Mittelwert von $l=\left[\frac{133}{449}=\right]+0\overset{\prime\prime}{,}30=\lambda$;
\[
\text{Mittelwert von }(l-\lambda)^2=
\left[\frac{1}{448}\left(18521-\frac{133^2}{449}\right)=\right]41{,}254.
\]
\par\noindent\hspace*{\parindent}Also der mittlere Fehler bei einem Nonius einschließlich des Teilungsfehlers:
\[
\left[\frac{\sqrt{41{,}254}}{2}=\right]\pm3\overset{\prime\prime}{,}211.
\]
\par\noindent\hspace*{\parindent}An \textsc{Schumacher}s Theodoliten ergaben 410 Ablesungen aus dem Jahr 1821
\[
\begin{aligned}
\Sigma l&=-1896\\
\Sigma ll&=\phantom{-}18982.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mittelwert von $l=-4\overset{\prime\prime}{,}62=\lambda$.
\par\noindent\hspace*{\parindent}Mittelwert von $(l-\lambda)^2=24{,}97$.
\par\noindent\hspace*{\parindent}Mittlerer Ablesefehler eines Nonius einschließlich des Teilungsfehlers $=\pm2\overset{\prime\prime}{,}499$.
\par\bigskip\bigskip
\par\noindent\hspace*{\parindent}Der Theodolit ergab 1822 aus 717 Ablesungen
\[
\begin{aligned}
\Sigma l&=+212\\
\Sigma ll&=\phantom{+}28433.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mittelwert von $l=+0\overset{\prime\prime}{,}30=\lambda$.
\par\noindent\hspace*{\parindent}Mittelwert von $(l-\lambda)^2=39{,}623$.
\par\noindent\hspace*{\parindent}Mittlerer Ablesefehler bei einem Nonius einschließlich des Teilungsfehlers $=\pm3\overset{\prime\prime}{,}147$.
\par\bigskip\bigskip
\par\noindent\hspace*{\parindent}Dieses Ergebnis stimmt so eng mit dem von 1823 überein, dass wir beide zusammenfassen können. Wir erhalten also aus 1166 Ablesungen:

\par\clearpage
\noindent\null\hfill{\small\textbf{MESSUNGSFEHLER.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 503}\par\medskip
\[
\begin{aligned}
\Sigma l&=+345\\
\Sigma ll&=\phantom{+}46954\\
\lambda&=+0\overset{\prime\prime}{,}296.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mittelwert von $(l-\lambda)^2=40{,}216$.
\par\noindent\hspace*{\parindent}Mittlerer Fehler bei einem Nonius $=\pm3\overset{\prime\prime}{,}1708$.
\par\noindent\hspace*{\parindent}Die Häufigkeiten der einzelnen Werte von $l$ ohne Rücksicht auf das Vorzeichen waren:
\begin{center}
\begingroup\GaussNewcommand{\arraystretch}{1.15}\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{\vrule width .8pt\hspace{10pt}}c|c@{\hspace{10pt}\vrule width .8pt\hspace{10pt}}c|c@{\hspace{10pt}\vrule width .8pt\hspace{10pt}}c|c@{\hspace{10pt}\vrule width .8pt}}
\noalign{\hrule height .8pt}
\makebox[0pt][l]{$[$}\makebox[2em]{$l$} & Anzahl & \makebox[2em]{$l$} & Anzahl & \makebox[2em]{$l$} & Anzahl $]$\\[4pt]
\hline
\makebox[.6em][r]{0}\rlap{$''$} & \makebox[1.8em][r]{45} & \makebox[1.2em][r]{6}\rlap{$''$} & \makebox[1.8em][r]{133} & \makebox[1.2em][r]{11}\rlap{$''$} & \makebox[1.2em][r]{38}\\
\makebox[.6em][r]{1} & \makebox[1.8em][r]{106} & \makebox[1.2em][r]{7} & \makebox[1.8em][r]{104} & \makebox[1.2em][r]{12} & \makebox[1.2em][r]{24}\\
\makebox[.6em][r]{2} & \makebox[1.8em][r]{108} & \makebox[1.2em][r]{8} & \makebox[1.8em][r]{82} & \makebox[1.2em][r]{13} & \makebox[1.2em][r]{15}\\
\makebox[.6em][r]{3} & \makebox[1.8em][r]{123} & \makebox[1.2em][r]{9} & \makebox[1.8em][r]{84} & \makebox[1.2em][r]{14} & \makebox[1.2em][r]{9}\\
\makebox[.6em][r]{4} & \makebox[1.8em][r]{113} & \makebox[1.2em][r]{10} & \makebox[1.8em][r]{52} & \makebox[1.2em][r]{15} & \makebox[1.2em][r]{4}\\
\makebox[.6em][r]{5} & \makebox[1.8em][r]{126} &  &  &  & \\
\end{tabular}
\endgroup
\end{center}
\par\noindent\hspace*{\parindent}Im Jahr 1824 ergab der Theodolit aus 843 Ablesungen
\[
\begin{aligned}
\Sigma l&=+104\\
\Sigma ll&=\phantom{+}34506\\
\lambda&=+0\overset{\prime\prime}{,}12.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mittelwert von $(l-\lambda)^2=40{,}966$.
\par\noindent\hspace*{\parindent}Mittlerer Fehler bei einem Nonius einschließlich des Teilungsfehlers $=\pm3\overset{\prime\prime}{,}200$.
\par\noindent\hspace*{\parindent}Also aus allen 3 Jahren [1822---1824] mit 2009 Ablesungen
\[
\begin{aligned}
\Sigma l&=+449\\
\Sigma ll&=\phantom{+}81460\\
\lambda&=+0\overset{\prime\prime}{,}2235.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mittelwert von $(l-\lambda)^2=40{,}518$.
\par\noindent\hspace*{\parindent}Mittlerer Fehler eines Nonius $=\pm3\overset{\prime\prime}{,}1827$. Die Häufigkeiten der einzelnen Werte von $l$ ohne Rücksicht auf das Vorzeichen waren:

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 504}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\begin{center}
\begingroup\GaussNewcommand{\arraystretch}{1.15}\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{\vrule width .8pt\hspace{10pt}}c|c@{\hspace{10pt}\vrule width .8pt\hspace{10pt}}c|c@{\hspace{10pt}\vrule width .8pt\hspace{10pt}}c|c@{\hspace{10pt}\vrule width .8pt}}
\noalign{\hrule height .8pt}
\makebox[0pt][l]{$[$}\makebox[2em]{$l$} & Anzahl & \makebox[2em]{$l$} & Anzahl & \makebox[2em]{$l$} & Anzahl $]$\\[4pt]
\hline
\makebox[.6em][r]{0}\rlap{$''$} & \makebox[1.8em][r]{80} & \makebox[1.2em][r]{7}\rlap{$''$} & \makebox[1.8em][r]{191} & \makebox[1.2em][r]{14}\rlap{$''$} & \makebox[1.2em][r]{13}\\
\makebox[.6em][r]{1} & \makebox[1.8em][r]{182} & \makebox[1.2em][r]{8} & \makebox[1.8em][r]{155} & \makebox[1.2em][r]{15} & \makebox[1.2em][r]{6}\\
\makebox[.6em][r]{2} & \makebox[1.8em][r]{185} & \makebox[1.2em][r]{9} & \makebox[1.8em][r]{138} & \makebox[1.2em][r]{16} & \makebox[1.2em][r]{1}\\
\makebox[.6em][r]{3} & \makebox[1.8em][r]{195} & \makebox[1.2em][r]{10} & \makebox[1.8em][r]{101} & \makebox[1.2em][r]{17} & \makebox[1.2em][r]{1}\\
\makebox[.6em][r]{4} & \makebox[1.8em][r]{205} & \makebox[1.2em][r]{11} & \makebox[1.8em][r]{63} & \makebox[1.2em][r]{18} & \makebox[1.2em][r]{---}\\
\makebox[.6em][r]{5} & \makebox[1.8em][r]{217} & \makebox[1.2em][r]{12} & \makebox[1.8em][r]{38} & \makebox[1.2em][r]{19} & \makebox[1.2em][r]{1}\\
\makebox[.6em][r]{6} & \makebox[1.8em][r]{214} & \makebox[1.2em][r]{13} & \makebox[1.8em][r]{23} &  & \\
\end{tabular}
\endgroup
\end{center}
\begin{center}\rule{3.5cm}{.4pt}\end{center}
\par\bigskip
\par\noindent\hspace*{\parindent}Am [\textsc{Borda}schen] Kreis wurden [1823] 46 vollständige Ablesungen vorgenommen. Es ergab sich
\[
\begin{aligned}
\Sigma l&=-174\\
\Sigma ll&=\phantom{-}1534\\
\lambda&=-3\overset{\prime\prime}{,}78.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mittelwert von $(l-\lambda)^2=19{,}46$.
\par\noindent\hspace*{\parindent}Mittlerer Ablesefehler eines Nonius einschließlich des Teilungsfehlers $=\pm2\overset{\prime\prime}{,}206$.
\par\noindent\hspace*{\parindent}Der Kreis ergab 1821 aus 92 Ablesungen
\[
\begin{aligned}
\Sigma l&=-650\\
\Sigma ll&=\phantom{-}11578\\
\lambda&=-7\overset{\prime\prime}{,}07.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mittelwert von $(l-\lambda)^2=76{,}767$.
\par\noindent\hspace*{\parindent}Mittlerer Ablesefehler eines Nonius einschließlich des Teilungsfehlers $=\pm4\overset{\prime\prime}{,}381$.
\par\noindent\hspace*{\parindent}Am Kreis wurden 1822 insgesamt 137 Ablesungen vorgenommen. Diese ergaben
\[
\begin{aligned}
\Sigma l&=-543\\
\Sigma ll&=\phantom{-}6155\\
\lambda&=-3\overset{\prime\prime}{,}96.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mittelwert von $(l-\lambda)^2=29{,}432$.

\par\clearpage
\noindent\null\hfill{\small\textbf{MESSUNGSFEHLER.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 505}\par\medskip
\par\noindent\hspace*{\parindent}Mittlerer Ablesefehler bei einem Nonius einschließlich des Teilungsfehlers $=\pm2\overset{\prime\prime}{,}713$.
\par\noindent\hspace*{\parindent}Fasst man die Messungen von 1822 und 1823 zusammen, so ergibt sich [bei 183 Ablesungen]
\[
\begin{aligned}
\Sigma l&=-717\\
\Sigma ll&=\phantom{-}7689\\
\lambda&=-3\overset{\prime\prime}{,}92.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Mittelwert von $(l-\lambda)^2=\left[26{,}812.\right.$
\par\noindent\hspace*{\parindent}Mittlerer Ablesefehler bei einem Nonius einschließlich des Teilungsfehlers $=\pm2\overset{\prime\prime}{,}589.]$
\par\bigskip\bigskip
\begin{center}\rule{2.6cm}{.4pt}\end{center}
\vspace{1.5cm}
{\small
\begin{center}BEMERKUNGEN.\end{center}
\par\noindent\hspace*{\parindent}Der vorstehende Brief an \textsc{Gerling}, Art. [1], wurde nach dem Original abgedruckt. Art. [2] wurde einem Beobachtungsheft für die hannoversche Gradmessung entnommen.
\par\noindent\hfill\textsc{Krüger.}\hspace*{1em}\par}
\vspace{2cm}
\begin{center}\rule{3.5cm}{.4pt}\end{center}

\vfill
\noindent IX.\hfill 64\hspace*{1cm}\par

\par\clearpage
\null

\par\clearpage
\vspace*{4cm}
\begin{center}
{\fontsize{22}{30}\selectfont
REDUKTION SCHIEFER WINKEL\par
AUF DEN HORIZONT.\par
REPETITIONSBEOBACHTUNGEN.\par}
\end{center}
\vspace{8.2cm}
\noindent\makebox[.86\linewidth][r]{64\textsuperscript{*}}\par

\par\clearpage\null\clearpage
\begin{center}
{\Large\textbf{N A C H L A S S.}}\par\bigskip
{\large [Reduktion schiefer Winkel auf den Horizont.]}\par\bigskip
{[}1.]\par\medskip
{\large Reduktion auf den Horizont.}
\end{center}
\[
\begin{array}{ll}
{[}A\ .\ .\ .\ .\ .\ .\ .&\text{schiefer Winkel}\\
A+x\ .\ .\ .\ .&\text{horizontaler Winkel}\\
h,\,h'\ .\ .\ .\ .\ .&\text{Höhen.}
\end{array}
\]
\noindent Man setze]
\[
\begin{gathered}
\tfrac12(A+h+h')=s\\
\tfrac12(h+h')=\sigma,\qquad\tfrac12(h-h')=\delta;
\end{gathered}
\]
\noindent [dann ist]
\[
\begin{aligned}
\operatorname{tang}\tfrac12(A+x)
&=\sqrt{\frac{\sin(\frac12A+\delta)\sin(\frac12A-\delta)}{\cos(\frac12A+\sigma)\cos(\frac12A-\sigma)}}\\
&=\sqrt{\frac{\sin(s-h)\sin(s-h')}{\cos s\cos(A-s)}}.
\end{aligned}
\]
\begin{center}[2.]\par\medskip
{\large Reduktion schiefer Winkel auf den Horizont.}\end{center}
\[
\begin{array}{ll}
A\ .\ .\ .\ .\ .\ .&\text{schiefer Winkel}\\
x\ .\ .\ .\ .\ .\ .&\text{Korrektur}\\
h,\,h'\ .\ .\ .\ .&\text{Höhen}
\end{array}
\]
\[
\frac{\operatorname{tang}\frac12A}{4\,.\,206265}(h+h')^2=M,\qquad
\frac{\operatorname{cotang}\frac12A}{4\,.\,206265}(h-h')^2=N.
\]
\noindent Näherungswert $x=M-N$.

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 510}\hfill{\small\textbf{NACHLASS.}}\hfill\null\par\medskip
\[
\begin{aligned}
\sec\tfrac12x^{\frac13}\,.\,\frac{\sin(A+x)}{\sin(A+\frac12x)}&=\alpha\\[4pt]
\frac{\operatorname{tang}\frac12(A+x)}{\operatorname{tang}\frac12A}&=\beta\\[4pt]
\left(\sec\frac{h+h'}2\right)^{\frac23}&=\mu\\[4pt]
\left(\sec\frac{h-h'}2\right)^{\frac23}&=\nu.
\end{aligned}
\]
\noindent Berichtigter Wert: $\displaystyle x=\frac{\alpha\beta M}{\mu}-\frac{\alpha N}{\beta\nu}$.
\begin{center}Beispiel.\end{center}
\noindent Zwischen Clausberg und Geismar gemessener schiefer Winkel
\[
A=105^\circ27'0\overset{\prime\prime}{,}78,\qquad
\tfrac12A=52^\circ43'30\overset{\prime\prime}{,}39;
\]
\[
\begin{array}{r@{\;}c@{\;}r@{\;}r@{\;}r@{\;}c@{\;}r}
h&=&2^\circ&19'&39\overset{\prime\prime}{,}75&=&8379\overset{\prime\prime}{,}75\\
h'&=&1&4&3{,}17&=&3843{,}17.
\end{array}
\]
\noindent\begin{minipage}[t]{.31\linewidth}\centering
$\begin{array}{r@{\ }r}
h+h'\ .\ .\ .\ .\ .&\underline{4{,}087175}\\
{[}(h+h')^2\ .\ .\ .&8{,}174350\\
\frac{\operatorname{tang}\frac12A}{4\,.\,206265}]\ .\ .\ .&\underline{4{,}202072}\\
M\ .\ .\ .\ .\ .\ .\ .&2{,}376422\\[3pt]
\beta\ .\ .\ .\ .\ .\ .\ .\ .&+477\\
1:\mu\ .\ .\ .\ .\ .\ .&-127\\
\alpha\ .\ .\ .\ .\ .\ .\ .\ .&\underline{-\phantom{1}64}\\
&2{,}376708\\[3pt]
&238\overset{\prime\prime}{,}07
\end{array}$
\end{minipage}\hfill
\begin{minipage}[t]{.31\linewidth}\centering
$\begin{array}{r@{\ }r}
h-h'\ .\ .\ .\ .\ .&\underline{3{,}656728}\\
{[}(h-h')^2\ .\ .\ .&7{,}313456\\
\frac{\operatorname{cotang}\frac12A}{4\,.\,206265}]\ .\ .\ .&\underline{3{,}964958}\\
N\ .\ .\ .\ .\ .\ .\ .&1{,}278414\\[3pt]
1:\beta\ .\ .\ .\ .\ .\ .&-477\\
\makebox[0pt][r]{$-$\qquad}1:\nu\ .\ .\ .\ .\ .\ .&-\phantom{1}17\\
\alpha\ .\ .\ .\ .\ .\ .\ .\ .&\underline{-\phantom{1}64}\\
&1{,}277856\\[3pt]
&18\overset{\prime\prime}{,}96
\end{array}$
\end{minipage}\hfill
\begin{minipage}[t]{.34\linewidth}\centering
$\begin{array}{r@{\ }r}
{[}1:4\,.\,206265]\ .\ .\ .&4{,}083515\\
\operatorname{tang}\tfrac12A\ .\ .\ .\ .\ .\ .\ .&0{,}118557\\
\operatorname{tang}\tfrac12(A+x)\ .\ .\ .&\underline{0{,}119034}\\
{[}\sqrt[3]{\sec\tfrac12x}\ .\ .\ .\ .\ .\ .\ .&0{,}000000\\
\sin(A+x)\ .\ .\ .\ .\ .&9{,}983887\\
\sin(A+\tfrac12x)\ .\ .&\underline{9{,}983951]}\\
M=&237\overset{\prime\prime}{,}91\\
N=&\underline{18{,}99}\\
M-N=&218{,}92
\end{array}$
\end{minipage}
\[
x=+219\overset{\prime\prime}{,}11.\hspace*{.36\linewidth}
\]
\noindent Horizontaler Winkel $=105^\circ30'39\overset{\prime\prime}{,}89$.

\par\clearpage
\noindent\null\hfill{\small\textbf{REDUKTION SCHIEFER WINKEL AUF DEN HORIZONT.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 511}\par\bigskip
\begin{center}[3].\par\medskip
{\large Reduktion eines schiefen Winkels auf den Horizont.}\end{center}
\noindent [Es seien]
\[
\begin{array}{ll}
\alpha\ \text{und}\ \beta\ .\ .\ .\ .\ .\ .&\text{Höhen, in Bogensekunden ausgedrückt}\\
A\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .&\text{[gemessene] Distanz}\\
A'=A+r\ .\ .\ .\ .&\text{Horizontaldistanz.}
\end{array}
\]
\noindent [Dann ist]
\[
2\sin\tfrac12r=\frac{\sin\frac12(\alpha+\beta)^2\operatorname{tang}\frac12A-\sin\frac12(\alpha-\beta)^2\operatorname{cotang}\frac12A}{\cos\alpha\cos\beta}\,.\,\frac{\sin A}{\sin(A+\frac12r)}.
\]
\noindent [Da angenähert
\[
\sin\tfrac12u=\frac{u''}{2\,.\,206265}\sqrt[3]{\cos\tfrac12u}
\]
\noindent gilt, ergibt sich für die Berechnung von $r$ das folgende Schema:]
\[
\begin{array}{r@{\ }l}
\mathrm C\log\cos\alpha=&\\
\mathrm C\log\cos\beta=&\\
\log\mathrm{const}=[\log\frac1{4\,.\,206265}=&\underline{4{,}083\,5149-10]}\\
{[}\log c=]&
\end{array}
\]
\noindent\begin{minipage}[t]{.49\linewidth}\centering
$\begin{array}{r@{\ }l}
\log\operatorname{tang}\tfrac12A=&\\
2\log(\alpha+\beta)=&\\
\tfrac23\log\cos\tfrac12(\alpha+\beta)=&\underline{\hspace{2.7cm}}\\
\log a=&\\
a=&
\end{array}$
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}\centering
$\begin{array}{r@{\ }l}
\log\operatorname{cotang}\tfrac12A=&\\
2\log(\alpha-\beta)=&\\
\tfrac23\log\cos\tfrac12(\alpha-\beta)=&\underline{\hspace{2.2cm}}\\
\log b=&\\
b=&
\end{array}$
\end{minipage}
\par\bigskip
\noindent\begin{minipage}[t]{.34\linewidth}\centering $a-b=$\end{minipage}\hfill
\begin{minipage}[t]{.65\linewidth}\raggedleft
$\begin{array}{r@{\ }l}
\log(a-b)=&\\
{[}\log c=]&\\
\mathrm{Korr.}=\left[\log\left\{\sec\tfrac12r^{\frac13}\,.\,\frac{\sin A}{\sin(A+\frac12r)}\right\}=\right]&\underline{\hspace{1.8cm}}\\
\log r=&\\
r=&
\end{array}$
\end{minipage}
\begin{center}\vspace{1cm}\rule{2.7cm}{.4pt}\end{center}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 512}\hfill{\small\textbf{BEMERKUNGEN.}}\hfill\null\par\bigskip
\begingroup\small
\begin{center}\vspace{2cm}\textbf{BEMERKUNGEN.}\end{center}
\par\noindent\hspace*{\parindent}Die Notiz [1] findet sich in einem Tagebuch der Sternwarte, II 1813--1817, die Notiz [2] auf der letzten Seite einer Logarithmentafel und die Notiz [3] auf der letzten Seite von \textsc{Gauss}' Exemplar von »G. F. \textsc{Röslers} Handbuch der praktischen Astronomie für Anfänger und Liebhaber, Erster Theil. Tübingen 1788.«
\par\noindent\hspace*{\parindent}Bei [2] lautet im Original der Ausdruck für $\alpha$:
\[
\alpha=\sec x^{\frac13}\,.\,\frac{\sin(A+x)}{\sin(A+\frac12x)},
\]
\noindent während es heißen muss, wie oben angegeben ist. Im Zahlenbeispiel sind einige kleine Rechenfehler verbessert worden.
\par\noindent\hspace*{\parindent}Die der Notiz [2] zugrunde liegende Formel lässt sich wie folgt ableiten. Ist $A$ der schiefe Winkel, $A+x$ der zugehörige Horizontalwinkel, und sind ferner $h$ und $h'$ die Höhenwinkel, also $90^\circ-h$ und $90^\circ-h'$ die Zenitdistanzen, so gilt:
\[
\begin{aligned}
\text{1)}\quad\cos A&=\sin h\sin h'+\cos h\cos h'\cos(A+x)\\
&=\sin h\sin h'\{\cos\tfrac12(A+x)^2+\sin\tfrac12(A+x)^2\}\\
&\qquad+\cos h\cos h'\{\cos\tfrac12(A+x)^2-\sin\tfrac12(A+x)^2\}\\
&=\cos\tfrac12(A+x)^2\cos(h-h')-\sin\tfrac12(A+x)^2\cos(h+h');
\end{aligned}
\]
\noindent subtrahiert man davon
\[
\cos(A+x)=\cos\tfrac12(A+x)^2-\sin\tfrac12(A+x)^2,
\]
\noindent so erhält man die Gleichung
\[
\sin\tfrac12x\sin(A+\tfrac12x)=-\cos\tfrac12(A+x)^2\sin\tfrac12(h-h')^2+\sin\tfrac12(A+x)^2\sin\tfrac12(h+h')^2
\]
\noindent oder
\[
\text{2)}\quad\sin\tfrac12x\,.\,\frac{\sin(A+\frac12x)}{\sin(A+x)}
=\tfrac12\operatorname{tang}\tfrac12(A+x)\sin\tfrac12(h+h')^2-\tfrac12\operatorname{cotang}\tfrac12(A+x)\sin\tfrac12(h-h')^2.
\]
\par\noindent\hspace*{\parindent}In erster Näherung gilt also, wenn $x$, $h$ und $h'$ in Bogensekunden ausgedrückt werden und $\rho=\frac1{206265}$ gesetzt wird:
\[
\begin{aligned}
x&=\tfrac14\rho(h+h')^2\operatorname{tang}\tfrac12A-\tfrac14\rho(h-h')^2\operatorname{cotang}\tfrac12A\\
\text{3)}\qquad&=M-N.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Da für kleine Winkel näherungsweise
\[
\sin u=\rho\,.\,u''\cos u^{\frac13}
\]
\par\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{REDUKTION SCHIEFER WINKEL AUF DEN HORIZONT.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 513}\par\medskip
\begingroup\small
\noindent gilt, folgt aus Gleichung (2) der genauere Näherungswert
\[
\text{4)}\quad x=\left(\sec\frac x2\right)^{\frac13}\,.\,\frac{\sin(A+x)}{\sin(A+\frac12x)}
\GaussOldenburgBracePair{\tfrac14\rho\frac{(h+h')^2}{\left(\sec\frac{h+h'}2\right)^{\frac23}}\operatorname{tang}\tfrac12(A+x)
-\tfrac14\rho\frac{(h-h')^2}{\left(\sec\frac{h-h'}2\right)^{\frac23}}\operatorname{cotang}\tfrac12(A+x)}
\]
\noindent oder mit den Bezeichnungen oben auf S. 510:
\[
x=\alpha\left\{\frac{\beta M}{\mu}-\frac N{\beta\nu}\right\}.
\]
\par\bigskip\noindent\hspace*{\parindent}Die Formel der Notiz [3] ist für die Anwendung noch etwas bequemer, da sie weniger indirektes Rechnen erfordert. Sie lässt sich wie folgt ableiten. Nach Gleichung (1) gilt
\[
\cos(A+x)=\frac{\cos A-\sin h\sin h'}{\cos h\cos h'};
\]
\noindent daher ergibt sich
\[
\begin{aligned}
\cos(A+x)-\cos A=\frac1{\cos h\cos h'}\bigl\{&(\cos\tfrac12A^2-\sin\tfrac12A^2)(1-\cos h\cos h')\\
&-(\cos\tfrac12A^2+\sin\tfrac12A^2)\sin h\sin h'\bigr\}
\end{aligned}
\]
\noindent oder
\[
-\sin(A+\tfrac12x)\sin\tfrac12x=\frac1{\cos h\cos h'}\{\cos\tfrac12A^2\sin\tfrac12(h-h')^2-\sin\tfrac12A^2\sin\tfrac12(h+h')^2\}
\]
\noindent oder
\[
\text{5)}\quad\sin\tfrac12x\frac{\sin(A+\frac12x)}{\sin A}
=\frac1{2\cos h\cos h'}\{\operatorname{tang}\tfrac12A\sin\tfrac12(h+h')^2-\operatorname{cotang}\tfrac12A\sin\tfrac12(h-h')^2\}.
\]
\par\noindent\hspace*{\parindent}Setzt man wieder $\sin u=\rho\,.\,u''\cos u^{\frac13}$, so ergibt sich daraus:
\[
\text{6)}\quad x=\frac{\rho\left(\sec\frac x2\right)^{\frac13}}{4\cos h\cos h'}\,.\,\frac{\sin A}{\sin(A+\frac12x)}
\GaussOldenburgBracePair{\frac{(h+h')^2}{\left(\sec\frac{h+h'}2\right)^{\frac23}}\operatorname{tang}\tfrac12A
-\frac{(h-h')^2}{\left(\sec\frac{h-h'}2\right)^{\frac23}}\operatorname{cotang}\tfrac12A}
\]
\noindent oder, wenn man noch
\[
\text{7)}\qquad\alpha'=\left(\sec\frac x2\right)^{\frac13}\,.\,\frac{\sin A}{\sin(A+\frac12x)}
\]
\noindent und wie vorher
\[
\begin{gathered}
M=\rho\left(\frac{h+h'}2\right)^2\operatorname{tang}\tfrac12A,\qquad N=\rho\left(\frac{h-h'}2\right)^2\operatorname{cotang}\tfrac12A\\
\mu=]\sqrt[3]{\left(\sec\frac{h+h'}2\right)^2},\qquad\nu=\sqrt[3]{\left(\sec\frac{h-h'}2\right)^2}
\end{gathered}
\]
\noindent so erhält man:
\[
\text{8)}\qquad x=\frac{\alpha'}{\cos h\cos h'}\left\{\frac M\mu-\frac N\nu\right\}.
\]
\begin{flushright}\textsc{Krüger.}\end{flushright}
\par\endgroup
\begin{center}\rule{3.5cm}{.4pt}\end{center}
\noindent\makebox[0pt][l]{\small IX.}\makebox[.86\linewidth][r]{65}\par

\par\clearpage
\begin{center}
{\Large NACHLASS UND BRIEFWECHSEL.}\par\vspace{1cm}
{\large [Repetitionsbeobachtungen.]}\par\bigskip
{[}1.]
\end{center}
\[
\frac{\text{Wahrscheinlicher Fehler des Ablesens}}{\text{Wahrscheinlicher Fehler des Anzielens}}=\frac1k.
\]
\noindent [$A$, $B$, $C$,\ .\ .\ .\ seien die gleichmäßig verteilten Ablesungen.]
\begin{center}Wahrscheinlichstes Resultat\end{center}
\noindent aus Beobachtungen
\[
\begin{array}{c@{\qquad\qquad}l}
3&\dfrac{(kk+3)(D-A)+(C-B)}{3kk+10}\\[10pt]
4&\dfrac{(kk+2)(E-A)+(D-B)}{4kk+10}\\[10pt]
5&\dfrac{(k^4+5kk+5)(F-A)+(kk+3)(E-B)+(D-C)}{5k^4+28kk+35}\\[10pt]
6&\dfrac{(k^4+4kk+3)(G-A)+(kk+2)(F-B)+(E-C)}{6k^4+28kk+28}.
\end{array}
\]
\par\noindent\hspace*{\parindent}Die Koeffizienten bilden eine rekurrente Folge mit den Rekursionskoeffizienten $kk+2$, $-1$.
\par\bigskip\noindent\hspace*{\parindent}Wird nur zu Beginn sowie nach der ersten, $(n-1)^{\text{ten}}$ und $n^{\text{ten}}$ Beobachtung abgelesen [und sind diese Ablesungen $A$, $B$, $Y$, $Z$], so ist das wahrscheinlichste Resultat
\[
=\frac{((n-2)kk+n)(Z-A)+(n-2)(Y-B)}{n(n-2)kk+nn+(n-2)^2}.
\]
\par\noindent\hspace*{\parindent}Wahrscheinlicher Fehler
\[
=\sqrt{\frac{(n-2)k^4+(2n-2)kk+2}{(nn-2n)k^4+(2nn-4n+4)kk}}.
\]

\par\clearpage
\noindent\null\hfill{\small\textbf{NACHLASS UND BRIEFWECHSEL.\quad REPETITIONSBEOBACHTUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 515}\par\medskip
\par\noindent\hspace*{\parindent}Der wahrscheinliche .Fehler, wenn \textls[120]{nur} zu Beginn und am Ende abgelesen wird:
\[
\sqrt{\frac{nkk+2}{nnkk}};
\]
\noindent nach \textsc{Svanberg}s Methode:
\[
\frac{60+6(n(n+2)+2)kk}{5n(n+1)(n+2)kk}.
\]
\begin{center}\vspace{.7cm}[2.]\par\bigskip
{\large\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 27. Januar 1819.}\end{center}
\par\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\enspace Ich überlege gerade, meiner Theorie der kleinsten Quadrate noch einige Zusätze zu geben. Ein Punkt ist die Behandlung der Beobachtungen mit Repetitionsinstrumenten. \textsc{Laplace} hat darüber kürzlich eine Abhandlung veröffentlicht und unter anderem \textsc{Svanberg}s Verfahren getadelt. Man könnte aber, was \textsc{Laplace} über \textsc{Svanberg} sagt, »c’est un nouvel exemple des illusions auxquelles on est exposé dans ces recherches délicates«, gewissermaßen auf jenen großen Geometer selbst anwenden. Das Verfahren, den ganzen durchlaufenen Bogen lediglich durch $n$ zu teilen (das \textsc{Laplace} in Schutz nimmt), entspricht nur dann der Wahrscheinlichkeitstheorie, wenn die Ablesefehler (und die Teilungsfehler) gegenüber den Anzielfehlern vernachlässigbar sind, besonders wenn die Anzahl der Beobachtungen nicht sehr groß ist. \textls[120]{Jene} Fehler hat \textsc{Laplace} ganz ignoriert. Es ist sehr bemerkenswert, dass umgekehrt, wenn die Anzielfehler gegenüber den Ablese- und Teilungsfehlern vernachlässigbar sind, das der Wahrscheinlichkeitstheorie entsprechende Verfahren ganz mit dem \textsc{Svanberg}schen übereinstimmt. Auch scheint \textsc{Svanberg} nur die letzteren Fehler im Sinn gehabt zu haben (die bei französischen Instrumenten die Anzielfehler wohl auch erheblich überwiegen). Betrachtet man beide Fehler als zugleich vorhanden, so erscheint das Problem sehr schwierig. Geht man es jedoch auf die rechte Art an, ist es äußerst einfach und elementar, wie Sie ohne Zweifel ebenfalls gleich finden werden. Indessen dürfte sich diese Vorgehensweise, wie das Ei des Kolumbus, wohl nicht jedem gleich darbieten, zumal ich allgemein bemerke, dass manche Astronomen, z. B. \textsc{Lindenau} und \textsc{Littrow}, die Methode
\par\medskip\noindent\makebox[.86\linewidth][r]{65\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 516}\hfill{\small\textbf{BRIEFWECHSEL.\quad REPETITIONSBEOBACHTUNGEN.}}\hfill\null\par\medskip
\noindent der kleinsten Quadrate nicht immer in ihrem wahren Geist anwenden. Aus diesem Grund scheint es mir nicht ganz unverdienstlich, mehrere Punkte dieser Theorie noch eigens auszuarbeiten. Bei 12 Beobachtungen ist, wenn die Teilungsfehler 3-mal so groß sind wie die Anzielfehler, das Gewicht des Resultats
\[
\begin{array}{l@{\;}c@{\;}l}
\text{nach \textsc{Laplace}s Methode}&=&4{,}80\\
\text{nach \textsc{Svanberg}s Methode}&=&7{,}00\\
\text{nach der strengen Methode}&=&7{,}08,
\end{array}
\]
\noindent wobei das Gewicht aus einer Beobachtung \textls[120]{ohne} Ablesefehler $=1$ gesetzt ist.
\par\noindent\hspace*{\parindent}Schon durch Hinzunahme der ersten und elften Ablesung würde das Gewicht nach der richtigen Methode auf 6,26 erhöht.\ .\ .\ .\ .\ .\ .
\begin{center}\rule{2.7cm}{.4pt}\end{center}
\begingroup\small
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\par\noindent\hspace*{\parindent}Die Notiz über Repetitionsbeobachtungen ist auf dem letzten Blatt von \textsc{Gauss}' Exemplar von \textsc{Laplace}s »Deuxième supplément à la théorie analytique des probabilités, Février 1818« eingetragen. Auf diese Abhandlung bezieht sich auch der unter [2] im Auszug mitgeteilte Brief an \textsc{Bessel}, der nach dem Original abgedruckt wurde. Eine Theorie der Repetitionsbeobachtungen sowohl für gleichmäßig als auch für ungleichmäßig verteilte Ablesungen wurde 1834 von \textsc{Bessel} veröffentlicht (Astronomische Nachrichten, Band XI, Nr. 256, S. 269 ff.).
\par\noindent\hspace*{\parindent}Das Gewicht eines Ablesefehlers sei 1, das Gewicht eines einzelnen Visurfehlers sei $p$. Erfolgen die Ablesungen in regelmäßigen Abständen von je $r$ Repetitionen, so beträgt das Gewicht des Fehlers, der gleich der Summe der Visurfehler zwischen 2 aufeinanderfolgenden Ablesungen ist, mithin $\frac{p}{2r}$. \textsc{Gauss} setzt $\dfrac{p}{2r}=\dfrac1{kk}$.
\par\noindent\hspace*{\parindent}Es bezeichne $x$ den gesuchten Winkelwert, sodass $rx$ aus je 2 aufeinanderfolgenden Ablesungen erhalten wird. Die Ablesungen selbst seien $l_0$, $l_1$,\ldots, $l_n$. Ferner sei $\mu_1$, $\mu_2$, $\mu_3$,\ldots\ eine Folge von Zahlen, die aus der Rekursionsformel
\[
-\mu_{i-1}+g\mu_i-\mu_{i+1}=0,\qquad g=\frac{2r}p+2=kk+2
\]
\noindent unter der Bedingung $\mu_0=0$ und $\mu_1=1$ hergeleitet werden. Es ist also
\[
\begin{array}{r@{\;}c@{\;}l@{\;}c@{\;}l}
\mu_1&=&1&&\\
\mu_2&=&g&=&kk+2\\
\mu_3&=&gg-1&=&k^4+4kk+3\\
\mu_4&=&g^3-2g&=&k^6+6k^4+10kk+4\\
\multicolumn{5}{c}{\text{usw.}}
\end{array}
\]
\par\noindent\hspace*{\parindent}Zur direkten Berechnung der $\mu$ dient die Formel:
\[
k\sqrt{kk+4}\,.\,\mu_i=u^i-u^{-i};\qquad u=\tfrac12(kk+2+k\sqrt{kk+4}).
\]
\par\endgroup

\par\clearpage
\noindent\null\hfill{\small\textbf{BEMERKUNGEN.\quad REPETITIONSBEOBACHTUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 517}\par\medskip
\begingroup\small
\par\noindent\hspace*{\parindent}Ist nun die Anzahl der Ablesungen $n=2m$, so ergibt sich allgemein (nach \textsc{Andrae} und \textsc{Zachariae}, Den danske Gradmaaling, Band II, 1872, S. 296 ff.)
\[
x=\frac2p\,.\,\frac{\displaystyle\sum_{\lambda=0}^{m-1}\mu_{m-\lambda}(l_{n-\lambda}-l_\lambda)}{n\mu_{m+1}-(n+2)\mu_m}
\]
\noindent oder auch
\[
rx=\frac{\displaystyle\sum_{\lambda=0}^{m-1}\mu_{m-\lambda}(l_{n-\lambda}-l_\lambda)}{\dfrac1{kk}\{(nkk+n-2)\mu_m-n\mu_{m-1}\}}.
\]
\par\noindent\hspace*{\parindent}Das reziproke Gewicht von $x$ ist:
\[
\frac1P=\frac2{pr}\,.\,\frac{\mu_{m+1}-\mu_m}{n\mu_{m+1}-(n+2)\mu_m}
=\frac{kk}{rr}\left(\frac1n+\frac1n\,.\,\frac{2\mu_{\frac n2}}{(nkk+n-2)\mu_{\frac n2}-n\mu_{\frac n2-1}}\right).
\]
\par\noindent\hspace*{\parindent}Setzt man also
\[
(nkk+n-2)\mu_m-n\mu_{m-1}=kkM,
\]
\noindent so wird
\[
\frac1P=\frac{kk}{rr}\left(\frac1n+\frac{2\mu_m}{nkkM}\right)
=\frac1{rrM}((kk+1)\mu_m-\mu_{m-1})=\frac1{rrM}(\mu_{m+1}-\mu_m).
\]
\par\noindent\hspace*{\parindent}Und ist die Anzahl der Ablesungen $n=2m+1$, so ist
\[
x=\frac2p\,.\,\frac{\displaystyle\sum_{\lambda=0}^{m}(\mu_{m-\lambda+1}+\mu_{m-\lambda})(l_{n-\lambda}-l_\lambda)}{n\mu_{m+2}-2\mu_{m+1}-(n+2)\mu_m}
\]
\noindent oder
\[
rx=\frac{\displaystyle\sum_{\lambda=0}^{m}(\mu_{m-\lambda+1}+\mu_{m-\lambda})(l_{n-\lambda}-l_\lambda)}{\dfrac1{kk}\{(nkk+2n-2)\mu_{m+1}-2(n+1)\mu_m\}}.
\]
\par\noindent\hspace*{\parindent}Hierbei ist das reziproke Gewicht von $x$
\[
\begin{aligned}
\frac1P&=\frac2{pr}\,.\,\frac{\mu_{m+2}-\mu_m}{n\mu_{m+2}-2\mu_{m+1}-(n+2)\mu_m}\\
&=\frac{kk}{rr}\left(\frac1n+\frac1n\,.\,\frac{2(\mu_{\frac{n+1}2}+\mu_{\frac{n-1}2})}{(nkk+2n-2)\mu_{\frac{n+1}2}-2(n+1)\mu_{\frac{n-1}2}}\right).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Wird mithin
\[
(nkk+2n-2)\mu_{m+1}-2(n+1)\mu_m=kkN
\]
\noindent gesetzt, so ist
\[
\frac1P=\frac{kk}{rr}\left(\frac1n+\frac{2(\mu_{m+1}+\mu_m)}{nkkN}\right)
=\frac1{rrN}((kk+2)\mu_{m+1}-2\mu_m)=\frac1{rrN}(\mu_{m+2}-\mu_m).
\]
\par\noindent\hspace*{\parindent}Schreibt man $A$, $B$, $C$,\ldots\ statt $l_0$, $l_1$, $l_2$,\ldots, so ergeben sich für $n=4$ bzw. 6 und für $n=3$ bzw. 5 die auf S. 514 aufgeführten Resultate, die also für den $r$-fachen Winkel gelten. Die $\mu$ und damit auch die Koeffizienten im Zähler des Ausdrucks für den $r$-fachen Winkel bei geradem $n$ sind die Koeffizienten der Entwicklung des Bruchs $\dfrac1{1-(kk+2)y+yy}$ in eine Reihe nach aufsteigenden Potenzen von $y$. Ist dagegen $n$ ungerade, so sind die Koeffizienten im Zähler des Bruchs für den $r$-fachen Winkel gleich den Koeffizienten der Reihe aus der Entwicklung des Bruchs $\dfrac{1+y}{1-(kk+2)y+yy}$.
\par\endgroup

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 518}\hfill{\small\textbf{BEMERKUNGEN.}}\hfill\null\par\medskip

Für die reziproken Gewichte erhält man aus den obigen Formeln
\[
\begin{alignedat}{3}
 \text{bei }n&=4\quad&
 \frac{1}{P}&=\frac{1}{rr}\left(\tfrac14g-\tfrac14\frac{3g+2}{2g+1}\right)&
 &=\frac{kk}{rr}\left(\tfrac14+\tfrac14\frac{kk+2}{kk(2kk+5)}\right)\\
 n&=6&
 \frac{1}{P}&=\frac{1}{rr}\left(\tfrac16g-\tfrac16\frac{5gg+4g-3}{3gg+2g-2}\right)&
 &=\frac{kk}{rr}\left(\tfrac16+\tfrac16\frac{k^4+4kk+3}{kk(3k^4+14kk+14)}\right)\\
 n&=3&
 \frac{1}{P}&=\frac{1}{rr}\left(\tfrac13g-\tfrac23\frac{2g+3}{3g+4}\right)&
 &=\frac{kk}{rr}\left(\tfrac13+\tfrac23\frac{kk+3}{kk(3kk+10)}\right)\\
 n&=5&
 \frac{1}{P}&=\frac{1}{rr}\left(\tfrac15g-\tfrac25\frac{4gg+7g}{5gg+8g-1}\right)&
 &=\frac{kk}{rr}\left(\tfrac15+\tfrac25\frac{k^4+5kk+5}{kk(5k^4+28kk+35)}\right).
\end{alignedat}
\]
\textsc{Gauss} gibt dagegen in der vorstehenden Notiz an: »Wahrscheinlicher Fehler des Resultats, den des Ablesens $=1$ gesetzt:
\[
 \surd\bigl((kk+1)c^{(n)}-c^{(n-1)}\bigr)
 =k\left\delimiter"270370\relax\vphantom{\frac{1}{n}}\right.\!
 \left(\frac{1}{n}+\frac{2c^{(n)}}{nkk}\right).
\]
\indent Auch gilt, wenn die Koeffizienten mit $c^{(n)}$, $c^{(n-1)}$ usw. bezeichnet werden,
\[
 (nkk+(n-2))c^{(n)}-nc^{(n-1)}=kk.\text{«}
\]

Für den Fall, dass am Anfang und nach der $1^{\text{ten}}$, $(n-1)^{\text{ten}}$ und $n^{\text{ten}}$ Beobachtung abgelesen wurde, folgt hier eine Herleitung des Winkelwerts und seines reziproken Gewichts.

Es seien\par
\noindent
\begin{tabular}{@{}c@{\quad}p{.80\linewidth}@{}}
 $v_0$, $v_1$, $v_{n-1}$, $v_n$ & die Fehler der Ablesungen $A$, $B$, $Y$, $Z$;\\
 $\delta_1$, $\delta_{n-1}$, $\delta_n$ & die Summe der Fehler beim Anvisieren zwischen den Ablesungen $A$ und $B$, $B$ und $Y$, $Y$ und $Z$;\\
 $x$ & der gesuchte Winkelwert.
\end{tabular}\par

Das Gewicht eines Ablesefehlers sei wie zuvor $1$, das Gewicht eines einzelnen Visierfehlers sei $p$. Die Gewichte von $\delta_1$, $\delta_{n-1}$, $\delta_n$ sind demnach $\dfrac{p}{2}$, $\dfrac{p}{2(n-2)}$, $\dfrac{p}{2}$, da sich $\delta_1$ und $\delta_n$ aus je $2$ Einstellungen, $\delta_{n-1}$ aber aus $n-2$ Einstellungen zusammensetzen. Man setze jetzt $\dfrac{p}{2}=\dfrac{1}{kk}$.

Für die Fehler gelten die Gleichungen
\[
\makebox[\linewidth]{\hspace*{\parindent}\makebox[0pt][l]{\small 1)}\hfill
\(\displaystyle
 \begin{aligned}
  \delta_1 &= -A+B-x-v_0+v_1\\
  \delta_{n-1} &= -B+Y-(n-2)x-v_1+v_{n-1}\\
  \delta_n &= -Y+Z-x-v_{n-1}+v_n.
 \end{aligned}
\)\hfill\hspace*{\parindent}}
\]
\indent Es muss
\[
\makebox[\linewidth]{\hspace*{\parindent}\makebox[0pt][l]{\small 2)}\hfill
\(\displaystyle
 v_0v_0+v_1v_1+v_{n-1}v_{n-1}+v_nv_n+
 \frac{1}{kk}\left(\delta_1\delta_1+
 \frac{1}{n-2}\delta_{n-1}\delta_{n-1}+\delta_n\delta_n\right)=\min.
\)\hfill\hspace*{\parindent}}
\]
werden.

Setzt man für den Augenblick
\[
 -A+B=L_1,\qquad -B+Y=L_2,\qquad -Y+Z=L_3,
\]
so lauten die Normalgleichungen, wenn man zugleich mit $kk$ multipliziert:
{\small
\[
\begin{array}{@{}l@{\;}r@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{}}
 & L_1+L_2+L_3 &=& nx & +v_0 & * & * & -v_n\\
 & \multicolumn{1}{l@{\;}}{L_1} &=& +x & +(kk+1)v_0 & -v_1 & * & *\\
 \text{3)} & -L_1+\dfrac{1}{n-2}L_2 &=& * & -v_0 &
  +\left(kk+1+\dfrac{1}{n-2}\right)v_1 & -\dfrac{1}{n-2}v_{n-1} & *\\[3pt]
 & -\dfrac{1}{n-2}L_2+L_3 &=& * & * &
  -\dfrac{1}{n-2}v_1 & +\left(kk+1+\dfrac{1}{n-2}\right)v_{n-1} & -v_n\\[3pt]
 & -L_3 &=& -x & * & * & -v_{n-1} & +(kk+1)v_n.
\end{array}
\]
}

\par\clearpage
\noindent\null\hfill{\small\textbf{REPETITIONSBEOBACHTUNGEN.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 519}\par\medskip

Addiert man die letzten $4$ Gleichungen, so folgt
\[
 v_0+v_1+v_{n-1}+v_n=0;
\]
aus der zweiten und fünften Gleichung ergibt sich somit
\[
 L_1-L_3=(kk+2)(v_0+v_n)=-(kk+2)(v_1+v_{n-1}).
\]

Die erste Normalgleichung gibt
\[
 \delta_1+\delta_{n-1}+\delta_n=0.
\]

Subtrahiert man die fünfte Gleichung von der zweiten und die vierte von der dritten, erhält man
\[
\begin{array}{@{}l@{\;}r@{\;}r@{\;}c@{\;}c@{\;}r@{\;}l@{}}
 L_1 && +L_3 &=& 2x & +(1+kk)(v_0-v_n) & -\hphantom{\dfrac{kk(n-2)+n}{n-2}}(v_1-v_{n-1})\\
 -L_1 & +\dfrac{2}{n-2}L_2 & -L_3 &=& * & -(v_0-v_n) & +\dfrac{kk(n-2)+n}{n-2}(v_1-v_{n-1}),
\end{array}
\]
woraus sich ergibt:
\[
 (kk(n-2)+2)(L_1+L_3)+2L_2=2(kk(n-2)+n)x+
 (k^2(n-2)+2kk(n-1)+2)(v_0-v_n).
\]

Eliminiert man nun mithilfe dieser Gleichung $v_0-v_n$ aus der ersten der Gleichungen 3) und setzt zugleich die Werte für die $L$ ein, folgt
\[
 x=\frac{((n-2)kk+n)(Z-A)+(n-2)(Y-B)}{n(n-2)kk+2nn-4n+4}.
\]

Um das reziproke Gewicht von $x$ zu erhalten, setzt man an die Stelle der Konstanten der Gleichungen 3) (weil die ursprünglichen Normalgleichungen mit $kk$ multipliziert wurden) der Reihe nach $kk$, $0$, $0$, $0$, $0$. Der so erhaltene Wert von $x$ gibt das reziproke Gewicht an. Man erhält
\[
 \frac{1}{P}=\frac{(n-2)k^4+2(n-1)kk+2}{n(n-2)kk+2nn-4n+4}.
\]

Setzt man dagegen, wie es \textsc{Gauss} in der letzten Formel auf S.~514 und in den beiden folgenden Formeln auf S.~515 getan hat, das Gewicht der zu einer Beobachtung gehörigen Visierfehler $=1$ und das Gewicht eines Ablesefehlers $=kk$, so ist im Nenner des vorstehenden Ausdrucks noch $kk$ als Faktor hinzuzufügen.

Für $n=12$ und $kk=\frac19$ ergibt sich dann z.~B. als Gewicht des Winkelwerts
\[
 P=\frac{\frac19\left\{12.10.\frac19+2.144-4.12+4\right\}}{10.\frac{1}{81}+2.11.\frac19+2}
 =6{,}26.
\]

Wäre aber nach jeder Beobachtung abgelesen worden, ergäbe sich nach S.~516/517 für $kk=\frac19$ zunächst
\[
 \mu_1=1,\qquad \mu_2=2{,}111,\qquad \mu_3=3{,}457,\qquad
 \mu_4=5{,}187,\qquad \mu_5=7{,}493,\qquad \mu_6=10{,}631;
\]
und weiter mit $n=12$:
\[
 (nkk+n-2)\mu_m-n\mu_{m-1}=30{,}574=kkM.
\]

Da in diesem Fall der Ausdruck für das reziproke Gewicht noch durch $kk$ zu teilen und außerdem $r=1$ ist, ergibt sich
\[
 \frac{1}{P}=\frac{1}{n}+\frac{2\mu_m}{nkkM}
\]
oder

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 520}\hfill{\small\textbf{BEMERKUNGEN.\quad REPETITIONSBEOBACHTUNGEN.}}\hfill\null\par\medskip
\[
 P=\frac{12kkM}{kkM+2\mu_6}=\frac{12.30{,}574}{51{,}836}=7{,}08.
\]
\indent Vgl. dazu den Schluss des Briefes an \textsc{Bessel}, S.~516.

Wurde nur am Anfang und nach der $n^{\text{ten}}$ Beobachtung abgelesen, so findet man entweder direkt wie zuvor oder indem man in der allgemeinen Formel auf S.~517 $n=2m+1=1$ setzt, für das reziproke Gewicht von $x=\dfrac{Z-A}{n}$:
\[
 \frac{1}{P}=\frac{nkk+2}{nn}.
\]

Dabei ist das Gewicht eines Ablesefehlers $=1$ und das Gewicht des gesamten Zielfehlers $=\dfrac{1}{nkk}$ gesetzt.

Das Verfahren von \textsc{Svanberg} (Exposition des opérations faites en Laponie, pour la détermination d'un arc du méridien, en 1801, 1802 et 1803, Stockholm 1805, p.~29/33) besteht darin, zur Herleitung des Winkelwerts $x$ aus $(n+1)$ Ablesungen $l_0$, $l_1$, \ldots, $l_n$ alle möglichen Differenzen $l_i-l_k=(i-k)x$, $i>k$, zu bilden. Aus ihrer Summe erhält man
\[
 \frac{n(n+1)(n+2)}{1.2.3}x=\sum_{i=0}^{n}(2i-n)l_i.
\]

Wie \textsc{Gauss} im vorstehenden Brief an \textsc{Bessel} bemerkt, findet man dasselbe Resultat, wenn man die Zielfehler, $\delta$, gleich null setzt. Tatsächlich ergibt sich dieser Wert von $x$ auch mithilfe der Fehlergleichungen:
\[
 l_0+v_0=u,\quad l_1+v_1=u+x,\quad l_2+v_2=u+2x,\quad \ldots,\quad l_n+v_n=u+nx,
\]
wobei $u$ den Abstand des Anfangspunkts der Teilung von der ersten Ablesestelle bezeichnet.\par
\hfill\textsc{Krüger.}\hspace*{\parindent}\par

\vspace{2.5cm}
\begin{center}\rule{4cm}{.4pt}\end{center}

\par\clearpage
\vspace*{.11\textheight}
\begin{center}
 {\Large BEMERKUNGEN ZUM NEUNTEN BAND.}\par
 \vspace{1em}
 \rule{1.5cm}{.4pt}
\end{center}
\vspace{1em}

Der vorliegende neunte Band von \textsc{Gauss}' Werken wurde von Herrn L.~\textsc{Krüger} in Potsdam bearbeitet, den Herr A.~\textsc{Börsch} bei der Sichtung des Materials unterstützte. Er enthält zum einen den Abdruck der von \textsc{Gauss} veröffentlichten geodätischen Schriften, die in Band IV keinen Platz gefunden haben, zum anderen eine Bearbeitung des geodätischen Nachlasses.

Die von \textsc{Gauss} hinterlassenen geodätischen Notizen beziehen sich fast ausschließlich auf die \textit{hannoversche Gradmessung} und auf Fragen, die sich aus ihr und aus ihrer Vorgängerin, der dänischen Gradmessung, ergaben. Herr L.~\textsc{Krüger} hat die mühsame Arbeit auf sich genommen, den Inhalt der unzusammenhängenden Blätter im Nachlass, auf denen \textsc{Gauss} die \textit{Projektionsmethode der hannoverschen Gradmessung} entwickelt hat, ebenso wie die Aufzeichnungen zur \textit{Triangulation} selbst zu einem geordneten Ganzen zusammenzusetzen. Der \textit{Fortgang der Arbeiten zur Gradmessung und zur anschließenden Landesvermessung} ist durch eine Zusammenstellung aller wichtigen einschlägigen Veröffentlichungen, amtlichen Berichte und Briefstellen ausführlich dargestellt. Einzelheiten finden sich in den Bemerkungen des Bearbeiters zu den verschiedenen Notizen. Eine Übersicht der wichtigsten Teile dieses Bandes enthält auch der vom Unterzeichneten im April 1902 erstattete »Bericht über den Stand der Herausgabe von \textsc{Gauss}' Werken« (Nachrichten der K.~Gesellschaft der Wissenschaften zu Göttingen. Geschäftliche Mittheilungen 1902, Heft 1).

Die allgemeine Redaktion lag wie bei Band VIII in den Händen von Herrn M.~\textsc{Brendel}. Der Abdruck der Nachlassstellen hält sich so eng wie möglich an die Originale. Für die Rechtschreibung wurde wie in den früheren Bänden die Schreibweise gewählt, die \textsc{Gauss} am häufigsten verwendet zu haben schien. Sie wurde im ganzen Band beibehalten. Wie zuvor sind Einschübe des Bearbeiters in den Originaltext durch eckige Klammern [] gekennzeichnet oder in den Bemerkungen eigens erwähnt. Abgedruckte Notizen und Briefstellen, die nicht von \textsc{Gauss} stammen, stehen in geschweiften Klammern \{\}.

Die Briefstellen wurden nach den Originalen abgedruckt, soweit diese vorliegen. Die Herkunft der aus dem Nachlass abgedruckten Notizen ist wie andere redaktionelle Hinweise in den Bemerkungen zu den einzelnen Abschnitten angegeben.\par
\hfill F.~\textsc{Klein.}\hspace*{\parindent}\par

\begin{center}\rule{4cm}{.4pt}\end{center}
\noindent\makebox[0pt][l]{\small IX.}\makebox[.86\linewidth][r]{66}\par

\par\clearpage
\begingroup
\small
\newcount\IXContentsDot
\ifdefined\IXContentsLabel\else\newsavebox{\IXContentsLabel}\fi
\ifdefined\IXContentsAvailable\else\newlength\IXContentsAvailable\fi
\ifdefined\IXContentsPeriod\else\newlength\IXContentsPeriod\fi
\settowidth{\IXContentsPeriod}{.}
\GaussNewcommand{\IXContentsFit}[2]{%
  \sbox{\IXContentsLabel}{#2}%
  \ifdim\wd\IXContentsLabel>#1\relax
    \resizebox{#1}{!}{\usebox{\IXContentsLabel}}%
  \else
    \usebox{\IXContentsLabel}%
  \fi
}
\GaussNewcommand{\IXContentsEntry}[5]{%
  \par\noindent\hbox to \linewidth{%
    \setlength{\IXContentsAvailable}{\dimexpr\linewidth-#1-4.15em\relax}%
    \ifnum#3>0\relax
      \addtolength{\IXContentsAvailable}{\dimexpr-.9em-\IXContentsPeriod*#3\relax}%
    \fi
    \hspace*{#1}\strut\IXContentsFit{\IXContentsAvailable}{#2}%
    \ifnum#3>0\relax
      \hskip.35em
      \IXContentsDot=0\relax
      \loop\ifnum\IXContentsDot<#3\relax
        \hfil.\advance\IXContentsDot by 1\relax
      \repeat
      \hskip.55em
    \fi
    \hfil\makebox[2.35em][c]{#4}\makebox[1.8em][r]{#5}%
  }\par
}
\GaussNewcommand{\IXContentsText}[2]{%
  \par\noindent\hspace*{#1}\strut\IXContentsFit{\dimexpr\linewidth-#1\relax}{#2}\par
}
\GaussNewcommand{\IXContentsHeading}[1]{%
  \par\medskip\noindent\makebox[\linewidth][c]{\IXContentsFit{\linewidth}{#1}}\par\smallskip
}

\vspace*{.11\textheight}
\begin{center}
 {\Large\textls[200]{INHALT.}}\par
 \vspace{1em}
 {\large GAUSS WERKE BAND IX.\\
 GEODÄSIE.\quad FORTSETZUNG VON BAND IV.}\par
 \vspace{1em}
 \rule{1.5cm}{.4pt}
\end{center}
\vspace{1em}
\begin{center}
 BESTIMMUNG DES BREITENUNTERSCHIEDS ZWISCHEN DEN STERNWARTEN\\
 VON GÖTTINGEN UND ALTONA DURCH BEOBACHTUNGEN\\
 AM RAMSDENSCHEN ZENITSEKTOR.
\end{center}
\IXContentsEntry{1.8em}{Einleitung}{29}{Seite}{5}
\IXContentsEntry{1.8em}{Die beobachteten Sterne}{24}{—}{8}
\IXContentsEntry{1.8em}{Die Beobachtungen}{26}{—}{10}
\IXContentsText{1.8em}{Resultate}
\IXContentsText{3.6em}{Einfachste Kombination der Beobachtungen zur Bestimmung des Breitenunterschieds,}
\IXContentsEntry{5.4em}{Art.~1}{28}{—}{29}
\IXContentsEntry{3.6em}{Genauigkeit der Beobachtungen, Art.~2}{17}{—}{30}
\IXContentsEntry{3.6em}{Kollimationsfehler, Art.~3}{23}{—}{31}
\IXContentsEntry{3.6em}{Absolut vorteilhafteste Kombination der Beobachtungen, Art.~4—7}{7}{—}{32}
\IXContentsEntry{3.6em}{Berücksichtigung der unregelmäßigen Teilungsfehler, Art.~8—11}{8}{—}{36}
\IXContentsEntry{3.6em}{Lage der Beobachtungsplätze, Art.~12}{18}{—}{40}
\IXContentsText{3.6em}{Bestimmung der absoluten Polhöhe der Göttinger Sternwarte aus Beobachtungen des}
\IXContentsEntry{5.4em}{Nordsterns am \textsc{Reichenbach}schen Meridiankreis, Art.~13—17}{7}{—}{40}
\IXContentsEntry{3.6em}{Endresultat der hannoverschen Gradmessung, Art.~18—20}{11}{—}{47}
\IXContentsText{3.6em}{Vergleich der Deklinationen der beobachteten Zenitsterne mit \textsc{Bradley}s und}
\IXContentsEntry{5.4em}{\textsc{Piazzi}s Bestimmungen, Art.~21}{19}{—}{50}
\IXContentsEntry{1.8em}{Breitenbestimmung der Sternwarte Seeberg}{18}{—}{52}
\IXContentsEntry{1.8em}{Zusatz zu Art.~20, S.~48}{24}{—}{56}
\IXContentsText{0pt}{\textit{Anzeige.}}
\IXContentsText{1.8em}{Bestimmung des Breitenunterschiedes zwischen den Sternwarten von Göttingen und Altona}
\IXContentsEntry{3.6em}{durch Beobachtungen am \textsc{Ramsden}schen Zenitsektor}{12}{—}{59}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{63}

\par\clearpage
\noindent\null\hfill{\small\textbf{INHALT.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 523}\par\medskip

\IXContentsHeading{ERDELLIPSOID UND GEODÄTISCHE LINIE.}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Das Erdellipsoid}{27}{Seite}{67}
\IXContentsEntry{1.8em}{Gleichung der Vertikalebene des Rotationsellipsoids}{15}{—}{70}
\IXContentsEntry{1.8em}{Gleichung des Rotationsellipsoids in Bezug auf eine Tangentialebene}{6}{—}{70}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{71}
\IXContentsEntry{1.8em}{Begründung meiner Theorie der geodätischen Linie}{15}{—}{72}
\IXContentsEntry{1.8em}{Kürzeste Linie auf dem Sphäroid}{21}{—}{74}
\IXContentsEntry{1.8em}{Geodätische Linie}{26}{—}{78}
\IXContentsEntry{1.8em}{Geodätische Übertragung von Breite, Länge und Azimut}{12}{—}{80}
\IXContentsEntry{1.8em}{Geodätische Übertragung auf der Kugel}{19}{—}{88}
\IXContentsText{1.8em}{Berechnung der linearen Länge der geodätischen Linie und ihrer Azimute aus den}
\IXContentsEntry{3.6em}{geografischen Koordinaten}{23}{—}{89}
\IXContentsEntry{1.8em}{Vollkommen genaue Formeln für ein Dreieck auf dem elliptischen Sphäroid}{6}{—}{92}
\IXContentsText{1.8em}{Übertragung der geografischen Lage mithilfe der Sehne und des Azimuts des}
\IXContentsEntry{3.6em}{Vertikalschnitts}{28}{—}{93}
\IXContentsEntry{1.8em}{Der Unterschied zwischen dem geodätischen und dem beobachteten Azimut}{6}{—}{94}
\IXContentsEntry{1.8em}{Reduktion des astronomischen Azimuts auf das geodätische Azimut}{11}{—}{95}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{96}
\IXContentsText{0pt}{\textit{Briefwechsel.}}
\IXContentsEntry{1.8em}{Änderung der Polhöhe mit der Höhe: \textsc{Gauss} an J.~J. \textsc{Baeyer} 1853 Juni 22}{6}{—}{99}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{102}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Reduktion der sphärischen Dreieckswinkel $A$, $B$, $C$ auf die Sehnenwinkel $\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{C}$}{3}{—}{103}
\IXContentsText{1.8em}{Bedingung dafür, dass 3 Punkte auf der Oberfläche einer Kugel auf einem Großkreis}
\IXContentsEntry{3.6em}{liegen}{29}{—}{103}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{104}

\IXContentsHeading{KONFORME DOPPELPROJEKTION DES SPHÄROIDS AUF DIE KUGEL UND DIE EBENE.}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Das elliptische Sphäroid auf die Kugel übertragen}{15}{—}{107}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{115}
\IXContentsEntry{1.8em}{Stereografische Projektion der Kugel auf die Ebene}{14}{—}{117}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{121}
\IXContentsEntry{1.8em}{Übertragung der Kugel auf die Ebene durch \textsc{Mercator}s Projektion}{8}{—}{123}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{132}
\medskip
\IXContentsEntry{1.8em}{Stereografische Darstellung des Sphäroids in der Ebene}{12}{—}{133}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{134}

\vspace{1.7cm}
\noindent\makebox[.86\linewidth][r]{66\textsuperscript{*}}\par

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 524}\hfill{\small\textbf{INHALT.}}\hfill\null\par\medskip

\IXContentsHeading{KONFORME ÜBERTRAGUNG DES SPHÄROIDS AUF DEN KEGELMANTEL.}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Zur zweiten Darstellungsart des Sphäroids, auf einen Parallelkreis bezogen}{6}{Seite}{137}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{140}

\IXContentsHeading{KONFORME ABBILDUNG DES SPHÄROIDS IN DER EBENE}
\noindent\makebox[\linewidth][c]{(PROJEKTIONSMETHODE DER HANNOVERSCHEN LANDESVERMESSUNG).}\par\smallskip
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Berechnung der geografischen Breite und Länge aus den ebenen rechtwinkligen Koordinaten}{0}{—}{143}
\IXContentsEntry{1.8em}{Berechnung der Meridiankonvergenz aus den ebenen rechtwinkligen Koordinaten}{4}{—}{146}
\IXContentsEntry{1.8em}{Formeln zur numerischen Berechnung der Länge, Breite und Meridiankonvergenz}{4}{—}{148}
\IXContentsEntry{1.8em}{Berechnung des Vergrößerungsverhältnisses $n$}{17}{—}{152}
\IXContentsEntry{1.8em}{Beziehungen zwischen $x$, $y$ und $\xi$, $\lambda$}{20}{—}{155}
\IXContentsEntry{1.8em}{Berechnung der ebenen rechtwinkligen Koordinaten aus der geografischen Breite und Länge}{0}{—}{156}
\IXContentsEntry{1.8em}{Berechnung der Meridiankonvergenz aus den geografischen Koordinaten}{7}{—}{158}
\IXContentsEntry{1.8em}{Die Reduktion des Azimuts auf dem Sphäroid auf das Azimut in plano}{6}{—}{159}
\IXContentsText{1.8em}{Der Unterschied zwischen der Projektion der geodätischen Linie und der Geraden,}
\IXContentsText{3.6em}{die ihre Endpunkte verbindet, bei der konformen Darstellung einer gekrümmten Fläche in der}
\IXContentsEntry{3.6em}{Ebene}{29}{—}{162}
\IXContentsEntry{1.8em}{Zur Transformation der Koordinaten}{20}{—}{168}
\IXContentsEntry{1.8em}{Reihen zwischen $\varphi$, $\psi$ und $\omega$}{22}{—}{171}
\IXContentsEntry{1.8em}{Zur Berechnung von $\log\cos\varphi$}{22}{—}{180}
\IXContentsEntry{1.8em}{Berechnung von $\log(1-ee\sin\varphi^2)$, $\log\frac{(1-ee\sin\varphi^2)^2}{aa(1-ee)}$ und $\frac{a\cos\varphi}{\surd(1-ee\sin\varphi^2)}$}{7}{—}{181}
\IXContentsEntry{1.8em}{Numerische Werte der Koeffizienten in den Reihen zwischen $\varphi$, $\psi$ und $\omega$}{6}{—}{182}
\IXContentsText{1.8em}{Berechnung der ebenen rechtwinkligen Koordinaten aus den geografischen Koordinaten}
\IXContentsEntry{3.6em}{mithilfe der Reihen zwischen $\varphi$, $\psi$ und $\omega$}{17}{—}{185}
\IXContentsEntry{1.8em}{Berechnung der Länge und Breite aus den ebenen Koordinaten}{10}{—}{191}
\IXContentsEntry{1.8em}{Die Darstellung der Oberfläche des Sphäroids in der Ebene}{11}{—}{193}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{195}
\IXContentsText{0pt}{\textit{Briefwechsel.}}
\IXContentsText{1.8em}{Über die Formeln für die hannoversche Landesvermessung:}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} an \textsc{Schumacher} 1830 April 18}{7}{—}{205}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} an \textsc{Schumacher} 1830 April 30}{7}{—}{212}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} an \textsc{Schumacher} 1831 Mai 17}{7}{—}{213}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} an \textsc{Schumacher} 1831 Juni 25}{7}{—}{215}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} an \textsc{Schumacher} 1838 Dez.~9}{7}{—}{217}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{218}

\IXContentsHeading{TRIGONOMETRISCHE PUNKTBESTIMMUNG.}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsText{1.8em}{Endresultat für den Ort eines Punkts in einer Ebene, der von drei bekannten Punkten aus}
\IXContentsEntry{3.6em}{angeschnitten wird}{27}{—}{221}

\par\clearpage
\noindent\null\hfill{\small\textbf{INHALT.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 525}\par\medskip

\IXContentsText{1.8em}{Bestimmung der Lage eines Punkts $P^\circ$ aus der Lage dreier anderer Punkte $P$, $P'$, $P''$, an denen er}
\IXContentsEntry{3.6em}{beobachtet wird}{27}{Seite}{223}
\IXContentsEntry{1.8em}{Ausgleichung dreier Schnitte}{23}{—}{224}
\IXContentsEntry{1.8em}{Zur Ausgleichung dreier Schnitte}{21}{—}{226}
\IXContentsText{1.8em}{Bestimmung eines Nebenpunkts (Scheessel) aus den Beobachtungen auf Hauptdreieckspunkten}
\IXContentsEntry{3.6em}{(Litberg, Wilsede, Bottel, Bullerberg und Brüttendorf)}{12}{—}{228}
\IXContentsText{0pt}{\textit{Abhandlung.}}
\IXContentsEntry{1.8em}{Anwendung der Wahrscheinlichkeitsrechnung auf eine Aufgabe der praktischen Geometrie}{1}{—}{231}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsText{1.8em}{Bestimmung der Lage des Punktes $X$ durch Beobachtung der Winkel $\alpha$ und $\beta$ zwischen}
\IXContentsEntry{3.6em}{3 gegebenen Punkten $A$, $B$, $C$}{21}{—}{238}
\IXContentsEntry{1.8em}{Orientierung des Messtisches}{23}{—}{239}
\IXContentsEntry{1.8em}{Aufgabe der praktischen Geometrie}{20}{—}{239}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{240}

\IXContentsHeading{AUSGLEICHUNG EINFACHER FIGUREN.}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Ausgleichung eines Vierecks}{23}{—}{245}
\IXContentsEntry{1.8em}{Gleichung zwischen den Seiten und Diagonalen eines Vierecks}{10}{—}{248}
\IXContentsText{0pt}{\textit{Briefwechsel.}}
\IXContentsText{1.8em}{Über die Wahl der Bedingungsgleichung aus den Seitenverhältnissen:}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} an \textsc{Gerling} 1824 Febr.~11}{8}{—}{249}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} an \textsc{Gerling} 1840 Jan.~19}{9}{—}{250}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Zur Ausgleichung der Winkel im Viereck}{18}{—}{254}
\IXContentsEntry{1.8em}{Viereck zwischen 4 Punkten 1.~2.~3.~4}{19}{—}{257}
\IXContentsEntry{1.8em}{Ausgleichung eines Polygons}{23}{—}{257}
\IXContentsEntry{1.8em}{Gewicht von Höhenbestimmungen}{21}{—}{258}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{259}

\IXContentsHeading{STATIONSAUSGLEICHUNGEN.}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsText{1.8em}{Stationsausgleichung für Zeven aus sämtlichen Messungen von 1824 und 1825 (ohne die}
\IXContentsEntry{3.6em}{vom 4. und 5. August)}{23}{—}{263}
\IXContentsEntry{1.8em}{Stationsausgleichung für Brillit}{22}{—}{265}
\IXContentsEntry{1.8em}{Wilsede aus sämtlichen Messungen von 1822 und 1824}{12}{—}{267}
\IXContentsEntry{1.8em}{Ausgleichung der auf dem Windberg gemessenen Winkel}{12}{—}{271}
\IXContentsEntry{1.8em}{Beobachtungen auf Breithorn 1822}{20}{—}{274}
\IXContentsText{0pt}{\textit{Briefwechsel.}}
\IXContentsEntry{1.8em}{\rlap{Über Stationsausgleichungen:}\hspace{.32\linewidth}\textsc{Gauss} an \textsc{Gerling} 1823 Dez.~26}{10}{—}{278}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} an \textsc{Schumacher} 1827 Dez.~22}{8}{—}{281}
\IXContentsEntry{.36\linewidth}{\textsc{Gauss} an \textsc{Schumacher} 1828 Jan.~7}{9}{—}{285}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{287}

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 526}\hfill{\small\textbf{INHALT.}}\hfill\null\par\medskip

\IXContentsHeading{ZUR NETZAUSGLEICHUNG.}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Anzahl der Bedingungsgleichungen in einem Dreieckssystem}{11}{Seite}{297}
\IXContentsEntry{1.8em}{Die 33 Hauptdreieckspunkte und ihre Verbindungen}{14}{—}{297}
\IXContentsEntry{1.8em}{Zusammenstellung der beobachteten Dreiecke und ihrer Widersprüche}{8}{—}{300}
\IXContentsEntry{1.8em}{Normalgleichungen, die den Winkelgleichungen entsprechen}{11}{—}{302}
\IXContentsEntry{1.8em}{Bedingungsgleichungen der zweiten Art}{19}{—}{304}
\IXContentsEntry{1.8em}{Normalgleichungen, die den Seitengleichungen entsprechen}{12}{—}{311}
\IXContentsEntry{1.8em}{Die Verbesserungen}{26}{—}{312}
\IXContentsEntry{1.8em}{Ausgleichungswerte}{26}{—}{314}
\IXContentsEntry{1.8em}{Die Azimute der Seiten des sphäroidischen und des ebenen Dreieckssystems}{5}{—}{317}
\IXContentsText{0pt}{\textit{Briefwechsel.}}
\IXContentsEntry{1.8em}{\textsc{Gauss} an \textsc{Olbers} 1823 Nov.~2}{22}{—}{319}
\IXContentsEntry{1.8em}{\textsc{Gauss} an \textsc{Olbers} 1824 Juli 6}{22}{—}{320}
\IXContentsEntry{1.8em}{\textsc{Gauss} an \textsc{Olbers} 1826 Mai 14}{22}{—}{320}
\IXContentsEntry{1.8em}{\textsc{Gauss} an \textsc{Gerling} 1837 Mai 2}{22}{—}{323}
\IXContentsEntry{1.8em}{\textsc{Gauss} an \textsc{Gerling} 1838 Juni 5}{21}{—}{323}
\IXContentsEntry{1.8em}{\textsc{Gauss} an \textsc{Gerling} 1838 Nov.~14}{21}{—}{326}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{327}

\IXContentsHeading{DREIECKSKRANZ UM OLDENBURG.}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Zur Ausgleichung des Dreieckskranzes, der das Oldenburgsche umgibt}{8}{—}{331}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{340}

\IXContentsHeading{ZUR HANNOVERSCHEN TRIANGULATION.}
\IXContentsText{0pt}{\textit{Briefwechsel.}}
\IXContentsText{1.8em}{\textsc{Gauss} an \textsc{Schumacher}: 1816 Juli 5, 1818 Sept.~10, 1820 Mai 20, 1821 März 4, 1822 Sept.~18,}
\IXContentsEntry{3.6em}{1825 Januar, 1825 Juni 20, 1829 Jan.~14}{17}{—}{345}
\IXContentsText{1.8em}{\textsc{Gauss} an \textsc{Bessel}: 1821 Dez.~26, 1822 Nov.~15, 1823 Nov.~5, 1824 Nov.~20, 1826 März 12,}
\IXContentsEntry{3.6em}{1826 Nov.~20, 1827 April 1, 1830 April 9}{16}{—}{349}
\IXContentsEntry{1.8em}{\textsc{Gauss} an \textsc{Bohnenberger}: 1823 Nov.~16}{18}{—}{364}
\IXContentsText{1.8em}{\textsc{Gauss} an \textsc{Olbers}: 1821 Jan.~13, 1822 April 18, 1824 Juli 4, 1824 Juli 8, 1825 Febr.~19,}
\IXContentsText{3.6em}{1825 Febr.~25, 1825 Okt.~9, 1826 April 2, 1827 Jan.~14, 1827 März 1, 1830 Juni 14,}
\IXContentsEntry{3.6em}{1837 Sept.~2}{27}{—}{367}
\IXContentsText{1.8em}{\textsc{Gauss} an \textsc{Gerling}: 1821 Okt.~5, 1822 Febr.~21, 1822 Nov.~7, 1823 Juli 27, 1823 Aug.~11,}
\IXContentsEntry{3.6em}{1823 Sept.~1, 1823 Sept.~5, 1823 Okt.~3, 1827 Juli 19, 1838 Sept.~12, 1838 Nov.~14}{2}{—}{380}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{395}
\IXContentsText{0pt}{\textit{Veröffentlichungen.}}
\IXContentsEntry{1.8em}{Auszug aus einem Brief des Herrn Hofrat und Ritter \textsc{Gauss}}{10}{—}{396}
\IXContentsEntry{1.8em}{Auszug. aus einem Schreiben des Herrn Hofrat \textsc{Gauss}}{13}{—}{397}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{400}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsText{1.8em}{Plan und Anfang zum Werke über die trigonometrischen Messungen in Hannover.}
\IXContentsEntry{3.6em}{Plan des Werkes}{25}{—}{401}

\par\clearpage
\noindent\null\hfill{\small\textbf{INHALT.}}\hfill\makebox[0pt][r]{\fontsize{13}{16}\selectfont 527}\par\medskip

\IXContentsEntry{3.6em}{Einleitung}{28}{Seite}{402}
\IXContentsEntry{3.6em}{Erster Abschnitt.\quad Anordnung der Messungen im allgemeinen}{9}{—}{405}
\IXContentsText{1.8em}{Auszüge aus Berichten über die Triangulation an das hannoversche Kabinettsministerium.}
\IXContentsEntry{3.6em}{Aus einem Bericht vom 7. Januar 1822 über die Arbeiten im Jahre 1821}{5}{—}{406}
\IXContentsText{3.6em}{Aus einem Bericht vom 31. Januar 1823 über die Arbeiten der Gradmessung im Jahre}
\IXContentsEntry{5.4em}{1822}{28}{—}{409}
\IXContentsText{3.6em}{Aus dem Bericht vom 16. Februar 1825 über die im Jahre 1824 ausgeführten}
\IXContentsEntry{5.4em}{trigonometrischen Arbeiten}{23}{—}{412}
\IXContentsText{3.6em}{Aus dem Bericht vom 21. November 1827 über die weitere Ausdehnung der}
\IXContentsEntry{5.4em}{Gradmessungsarbeiten}{24}{—}{413}
\IXContentsEntry{3.6em}{Aus dem Bericht vom 26. Juni 1828 über die Fortsetzung der Gradmessungsarbeiten}{0}{—}{416}
\IXContentsText{3.6em}{Historischer Bericht über die von Hofrat \textsc{Gauss} teils ausgeführten, teils}
\IXContentsEntry{5.4em}{geleiteten Messungen im Königreich Hannover}{14}{—}{418}
\IXContentsText{3.6em}{Aus dem Bericht vom 5. Juli 1840 über die trigonometrischen Vermessungen im Jahre}
\IXContentsEntry{5.4em}{1839}{28}{—}{425}
\IXContentsText{3.6em}{Aus einem Bericht vom Dezember 1844 über die im Jahre 1844 ausgeführten}
\IXContentsEntry{5.4em}{trigonometrischen Messungen}{22}{—}{425}
\IXContentsEntry{1.8em}{Geografische Koordinaten der Hauptdreieckspunkte der hannoverschen Messungen}{3}{—}{427}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{429}

\bigskip
\IXContentsHeading{HÖHENMESSUNGEN.}
\IXContentsText{0pt}{\textit{Veröffentlichung und Briefwechsel.}}
\IXContentsText{1.8em}{Der Refraktionskoeffizient aus den Höhenmessungen bei der hannoverschen Gradmessung.}
\IXContentsText{3.6em}{Beobachtete und berechnete Triangulation im Hannoverschen, Braunschweigschen und}
\IXContentsEntry{5.4em}{Lüneburgschen}{24}{—}{437}
\IXContentsText{3.6em}{Der aus den Höhenmessungen von 1824 abgeleitete Refraktionskoeffizient: \textsc{Gauss} an}
\IXContentsEntry{5.4em}{\textsc{Schumacher} 1824 Nov.~28}{20}{—}{440}
\IXContentsText{3.6em}{Der Refraktionskoeffizient aus den Höhenmessungen bei der Gradmessung und ihrer}
\IXContentsEntry{5.4em}{Fortsetzung bis Jever: \textsc{Gauss} an \textsc{Schumacher} 1846 Dez.~27}{8}{—}{443}
\IXContentsEntry{3.6em}{Bemerkungen}{26}{—}{444}
\IXContentsText{0pt}{\textit{Nachlass.}}
\IXContentsEntry{1.8em}{Terrestrische Refraktion}{25}{—}{445}
\IXContentsEntry{1.8em}{Formel zur Höhenberechnung}{22}{—}{448}
\IXContentsEntry{1.8em}{Ausgleichung der Höhen der Hauptdreieckspunkte}{15}{—}{449}
\IXContentsEntry{1.8em}{Bemerkungen}{28}{—}{454}
\IXContentsText{0pt}{\textit{Veröffentlichung.}}
\IXContentsEntry{1.8em}{Tafel für barometrische Höhenmessungen}{19}{—}{456}

\bigskip
\IXContentsHeading{HELIOTROP.}
\IXContentsText{0pt}{\textit{Veröffentlichungen.}}
\IXContentsEntry{1.8em}{Über den Heliotrop}{26}{—}{461}
\IXContentsEntry{1.8em}{Erfindung eines Heliotrops}{23}{—}{466}
\endgroup

\par\clearpage
\noindent\makebox[0pt][l]{\fontsize{13}{16}\selectfont 528}\hfill{\small\textbf{INHALT.}}\hfill\null\par\medskip
\begingroup
\fontsize{8.5}{11.5}\selectfont
\setlength{\parindent}{0pt}
\noindent\textit{Briefwechsel.}\par
\noindent\hbox to\linewidth{\hspace*{2em}Uber den Heliotrop: \textsc{Gauss} an \textsc{Olbers} {\fontsize{7.5}{9}\selectfont\textls[60]{1821}} Juli {\fontsize{7.5}{9}\selectfont\textls[60]{1}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{Seite}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{467}}}}\par
\noindent\hbox to\linewidth{\hspace*{13em}\textsc{Gauss} an \textsc{Schumacher} {\fontsize{7.5}{9}\selectfont\textls[60]{1821}} Juli {\fontsize{7.5}{9}\selectfont\textls[60]{11}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{470}}}}\par
\noindent\hbox to\linewidth{\hspace*{13em}\textsc{Gauss} an \textsc{Schumacher} {\fontsize{7.5}{9}\selectfont\textls[60]{1821}} Nov. {\fontsize{7.5}{9}\selectfont\textls[60]{8}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{470}}}}\par
\noindent\hbox to\linewidth{\hspace*{13em}\textsc{Gauss} an \textsc{Schumacher} {\fontsize{7.5}{9}\selectfont\textls[60]{1822}} Juli {\fontsize{7.5}{9}\selectfont\textls[60]{10}}\hfill.\rlap{\hspace{.25em}.}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{470}}}}\par
\noindent\hbox to\linewidth{\hspace*{13em}\textsc{Gauss} an \textsc{Schumacher} {\fontsize{7.5}{9}\selectfont\textls[60]{1827}} Jan. {\fontsize{7.5}{9}\selectfont\textls[60]{15}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{471}}}}\par
\noindent\textit{Veröffentlichung.}\par
\noindent\hbox to\linewidth{\hspace*{2em}Die Berichtigung des Heliotrops\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{472}}}}\par
\noindent\textit{Nachlass.}\par
\noindent\hbox to\linewidth{\hspace*{2em}Einfluss unvollkommener Berichtigung am ersten Heliotrop\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{478}}}}\par
\noindent\hbox to\linewidth{\hspace*{21.5em}für den zweiten Heliotrop\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{479}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Zur Berichtigung des Heliotrops\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{479}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Bemerkungen\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{483}}}}\par
\par\bigskip\begin{center}MESSUNGSFEHLER.\end{center}
\noindent\textit{Nachlass und Briefwechsel.}\par
\noindent\hbox to\linewidth{\hspace*{2em}Über die bei der Landestriangulierung erforderlichen Instrumente\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{487}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Uber Messungsfehler\enspace \textsc{Gauss} an \textsc{Olbers} {\fontsize{7.5}{9}\selectfont\textls[60]{1825}} Juli\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{490}}}}\par
\noindent\hbox to\linewidth{\hspace*{13.5em}\textsc{Gauss} an \textsc{Schumacher} {\fontsize{7.5}{9}\selectfont\textls[60]{1825}} August {\fontsize{7.5}{9}\selectfont\textls[60]{14}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{493}}}}\par
\noindent\hbox to\linewidth{\hspace*{13.5em}\textsc{Gauss} an \textsc{Bessel} {\fontsize{7.5}{9}\selectfont\textls[60]{1843}} Okt. {\fontsize{7.5}{9}\selectfont\textls[60]{29}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{494}}}}\par
\noindent\hbox to\linewidth{\hspace*{13.5em}\textsc{Gauss} an \textsc{Bessel} {\fontsize{7.5}{9}\selectfont\textls[60]{1844}} August {\fontsize{7.5}{9}\selectfont\textls[60]{15}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{498}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Bemerkungen\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{499}}}}\par
\noindent\textit{Briefwechsel.}\par
\noindent\hspace*{2em}Berechnung des mittleren Ablesungsfehlers einschließlich des Teilungsfehlers am Theodo-\par
\noindent\hbox to\linewidth{\hspace*{4.5em}liten: \textsc{Gauss} an \textsc{Gerling} {\fontsize{7.5}{9}\selectfont\textls[60]{1844}} April {\fontsize{7.5}{9}\selectfont\textls[60]{17}}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{500}}}}\par
\noindent\textit{Nachlass.}\par
\noindent\hbox to\linewidth{\hspace*{2em}Berechnung des mittleren Ablesungsfehlers am Theodoliten und \textsc{Borda}schen Kreis {\fontsize{7.5}{9}\selectfont\textls[60]{1821---1824}}\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{501}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Bemerkungen\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{505}}}}\par
\par\bigskip\begin{center}REDUKTION SCHIEFER WINKEL AUF DEN HORIZONT.\quad REPETITIONSBEOBACHTUNGEN.\end{center}
\noindent\textit{Nachlass.}\par
\noindent\hbox to\linewidth{\hspace*{2em}Reduktion schiefer Winkel auf den Horizont\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{509}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Bemerkungen\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{512}}}}\par
\noindent\textit{Nachlass und Briefwechsel.}\par
\noindent\hbox to\linewidth{\hspace*{2em}Repetitionsbeobachtungen\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{514}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Über die Fehler bei Repetitionsbeobachtungen\enspace \textsc{Gauss} an \textsc{Bessel} {\fontsize{7.5}{9}\selectfont\textls[60]{1819}} Jan. {\fontsize{7.5}{9}\selectfont\textls[60]{27}}\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{515}}}}\par
\noindent\hbox to\linewidth{\hspace*{2em}Bemerkungen\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{516}}}}\par
\begin{center}\rule{2cm}{.3pt}\end{center}
\noindent\hbox to\linewidth{\hspace*{0pt}\textit{Bemerkungen zum neunten Band}\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill\makebox[2.7em][c]{---}\makebox[1.8em][r]{{\fontsize{7.5}{9}\selectfont\textls[60]{521}}}}\par
\vspace{1.3cm}
\begin{center}
\rule{4cm}{.4pt}\par\bigskip
{\fontsize{7.5}{9}\selectfont Göttingen, Druck der Dieterichschen Univ.-Buchdruckerei (W. Fr. Kaestner).}
\end{center}
\endgroup

\par\clearpage
\thispagestyle{empty}\null

\par\clearpage
\thispagestyle{empty}
\begin{tikzpicture}[remember picture,overlay]
\draw[line width=.7pt] ([xshift=8mm,yshift=-9mm]current page.north west) rectangle ([xshift=-8mm,yshift=9mm]current page.south east);
\draw[line width=.35pt] ([xshift=16mm,yshift=-17mm]current page.north west) rectangle ([xshift=-16mm,yshift=17mm]current page.south east);
\end{tikzpicture}
\begingroup
\fontsize{9}{12}\selectfont
\vspace*{1.3cm}
\begin{center}
{\fontsize{18}{22}\selectfont\textls[90]{C. F. GAUSS WERKE}}\par\bigskip
{\fontsize{11}{14}\selectfont HERAUSGEGEBEN VON DER KGL. GESELLSCHAFT DER WISSENSCHAFTEN\par
ZU GÖTTINGEN.}\par\medskip
{\fontsize{10}{13}\selectfont IN KOMMISSION BEI B. G. TEUBNER IN LEIPZIG.}\par\medskip
\rule{3cm}{.3pt}\par\bigskip
{\fontsize{13}{16}\selectfont A.\quad AUSGABE AUF DRUCKPAPIER.}
\end{center}
\noindent
\begin{tabular}{@{}l@{\hspace{1em}}r@{\hspace{.8em}}p{.83\linewidth}@{}}
Band & I. & DISQUISITIONES ARITHMETICAE. Zweiter Abdruck. {\fontsize{8}{10}\selectfont 1870.} Preis Mk. {\fontsize{8}{10}\selectfont 20.---.}\\
& II. & HÖHERE ARITHMETIK. Zweiter Abdruck. {\fontsize{8}{10}\selectfont 1876.} Preis Mk. {\fontsize{8}{10}\selectfont 20.---.}\\
& & Nachträge zum ersten Abdruck des zweiten Bandes. {\fontsize{8}{10}\selectfont 1876.} Preis Mk. {\fontsize{8}{10}\selectfont 2.---.}\\
& III. & ANALYSIS. Zweiter Abdruck. {\fontsize{8}{10}\selectfont 1876.} Preis Mk. {\fontsize{8}{10}\selectfont 20.---.}\\
& IV. & WAHRSCHEINLICHKEITSRECHNUNG UND GEOMETRIE. Zweiter Abdruck. {\fontsize{8}{10}\selectfont 1880.}\newline Preis Mk. {\fontsize{8}{10}\selectfont 25.---.}\\
& V. & MATHEMATISCHE PHYSIK. Zweiter Abdruck. {\fontsize{8}{10}\selectfont 1877.} Preis Mk. {\fontsize{8}{10}\selectfont 25.---.}\\
& VI. & ASTRONOMISCHE ABHANDLUNGEN UND AUFSÄTZE. {\fontsize{8}{10}\selectfont 1874.} Preis Mk. {\fontsize{8}{10}\selectfont 33.---.}\\
& VIII. & ARITHMETIK, ANALYSIS, WAHRSCHEINLICHKEITSRECHNUNG, GEOMETRIE.\newline (Nachträge zu Band I---IV.) {\fontsize{8}{10}\selectfont 1900.} Preis Mk. {\fontsize{8}{10}\selectfont 24.---.}\\
& IX. & GEODÄSIE. (Fortsetzung von Band IV.) {\fontsize{8}{10}\selectfont 1903.} Preis Mk. {\fontsize{8}{10}\selectfont 26.---.}
\end{tabular}
\par\medskip\noindent Die Bände VII und X nebst einem Generalregister befinden sich in Vorbereitung.
\begin{center}
{\fontsize{13}{16}\selectfont\mbox{\llap{\raisebox{.4ex}{\fontsize{5}{6}\selectfont,}\hspace{2.5em}}B.\quad AUSGABE AUF SCHREIBPAPIER.}}
\end{center}
\noindent Band I---VI (nur vollständig abzugeben). Preis Mk. {\fontsize{8}{10}\selectfont 180.---.}\par
\noindent Band VIII. Preis Mk. {\fontsize{8}{10}\selectfont 30.---.}\par
\noindent Band IX. Preis Mk. {\fontsize{8}{10}\selectfont 32.---.}\par
\begin{center}\rule{3cm}{.3pt}\end{center}
\par\noindent\hspace*{\parindent}{\fontsize{11}{14}\selectfont Berichte über den Stand der Herausgabe von \textsc{Gauss}' Werken werden, von 1898 beginnend, alljährlich in den Nachrichten der Kgl. Gesellschaft der Wissenschaften zu Göttingen (geschäftliche Mitteilungen) veröffentlicht.\par}
\vfill
\begin{center}
\rule{8cm}{.3pt}\par\bigskip
{\fontsize{14}{18}\selectfont\textls[400]{GÖTTINGEN}}\par\bigskip
{\fontsize{8}{11}\selectfont\textbf{GEDRUCKT IN DER DIETERICHSCHEN UNIVERSITÄTS-BUCHDRUCKEREI}}\par\medskip
{\fontsize{8}{11}\selectfont\textbf{W. FR. KAESTNER.}}\par\bigskip
\rule{8cm}{.3pt}
\end{center}
\endgroup

\clearpage
\hypertarget{gaussix-sources}{}
\section*{Quellen und Textanmerkungen}

\subsection*{Historische Ausgabe und Mitwirkende}

Der Übersetzung liegt die originalsprachliche KI-Transkription von Band IX vom 11. November 2026 zugrunde, \texttt{gauss-werke-ix-1-528-latex.zip}. Die Revision 106 vom selben Tag wurde ebenfalls herangezogen.

\noindent Carl Friedrich Gauss, \textit{Werke. Neunter Band}. Herausgegeben von der Königlichen Gesellschaft der Wissenschaften zu Göttingen. In Kommission bei B. G. Teubner, Leipzig, 1903. Felix Klein war Mitherausgeber der Werkausgabe und zeichnete die abschließenden \textit{Bemerkungen zum neunten Bande} als F. Klein. \href{https://gdz.sub.uni-goettingen.de/id/PPN23601515X}{Katalog des Göttinger Digitalisierungszentrums}. \href{https://lbezone.hkust.edu.hk/rse/?p=13258}{Katalog der HKUST Library}.

Carl Friedrich Gauss’ mathematische Schriften, Manuskripte und Briefe bilden den Hauptteil des Bandes. Klein nennt auf S.~521 L. Krüger als Bearbeiter des neunten Bandes und A. Börsch als seinen Mitarbeiter bei der Sichtung des Materials. M. Brendel leitete die allgemeine Redaktion wie schon bei Band VIII. Die historischen Bemerkungen tragen ihre ursprünglichen Unterschriften, darunter die von Krüger und die gemeinsamen Unterschriften von Krüger und Börsch. Bei den Stationsbeobachtungen ist Hartmann genannt. Die Einleitung zum ersten veröffentlichten Bericht über die hannoversche Triangulation stammt von H. C. Schumacher. Die Bemerkungen zu den Stationsausgleichungen zitieren aus Goldschmidts \textit{Geodätischer Calcül nach Gauss}. Leutnant J. Gauss entwarf die hannoversche Dreieckskarte. Krügers begleitende historische Anmerkung bezeichnet die redaktionellen Berichtigungen an der Karte.

Die historischen Herausgeber kennzeichnen ihre Einschübe mit eckigen Klammern oder in den Bemerkungen und setzen Auszüge aus Notizen und Briefen anderer Verfasser in geschweifte Klammern. Klein erläutert diese Konventionen auf S.~521.

Schrift und Anordnung des Titelblatts folgen dem Göttinger Exemplar von 1903. Die unsignierte Vignette ist bereits auf dem \href{https://gdz.sub.uni-goettingen.de/id/PPN235993352}{Titelblatt von \textit{Werke} I (1863)} nachgewiesen. Die hier abgebildete Vignette stammt aus dem zweiten Abdruck von \textit{Werke} I (1870), \href{https://commons.wikimedia.org/wiki/File:Gauss,_Carl_Friedrich_-_Vignette_-_von_Werke_(1870)_(page_9_crop).jpg}{Wikimedia Commons, Version 1179960952}. \href{https://creativecommons.org/publicdomain/mark/1.0/}{Public Domain Mark 1.0}. Der historische Text, die Formeln, Tabellen und mathematischen Zeichnungen liegen in editierbarem LaTeX mit modernen Schriften und Abständen vor. Die Zeichnungen folgen den gedruckten Beschriftungen und Verbindungen mit den unten angegebenen Annäherungen der Geometrie. Der historische Vorspann umfasst seine drei leeren Rückseiten. Der moderne Digitalisierungsumschlag, Bibliotheksstempel und handschriftliche Zugangsvermerke gehören zu einzelnen Exemplaren.

\subsection*{Inhalt des neunten Bandes}

\noindent Die Seitenzahlen beziehen sich auf die Ausgabe von 1903 und schließen die nach ihrer Stellung mitgezählten unnummerierten Seiten ein. Auf S.~528 folgen das letzte unnummerierte Leerblatt und die Verlagsanzeige. Das historische Inhaltsverzeichnis behält seine ursprünglichen Seitenverweise.

\paragraph{Bestimmung des Breitenunterschiedes zwischen Göttingen und Altona (S.~1--64).}
Die \textit{Bestimmung des Breitenunterschiedes zwischen den Sternwarten von Göttingen und Altona durch Beobachtungen am Ramsdenschen Zenithsector} enthält Titel, Inhaltsverzeichnis und Einleitung, das Verzeichnis von 43 Sternen und die Beobachtungsreihen. Die Resultate umfassen Gewichtsformeln, Kollimationsfehler, Residuen, statistische Reduktionen, direkte und reflektierte Beobachtungen und Sternvergleiche. Die Beobachtungen auf dem Seeberg umfassen sechzig Ergebnisse. Der \textit{Zusatz} nennt fünfundzwanzig Vermessungsorte, die \textit{Anzeige} enthält historische Bemerkungen.

\paragraph{Erdellipsoid und geodätische Linie (S.~65--98).}
Auf das Titelblatt mit seiner leeren Rückseite folgen drei Nachlassartikel über das Ellipsoid mit ihren numerischen Rechnungen und Bemerkungen sowie die Artikel [1]--[13] zur geodätischen Linie. Sie enthalten Hilfstafeln, zwei Tabellen mit je 61 Zeilen, ausgeführte Rechnungen, mathematische Zeichnungen und die historischen Bemerkungen auf S.~96--98.

\paragraph{Polhöhe und sphärische Trigonometrie (S.~99--104).}
Der Brief an J. J. Baeyer über die Änderung der Polhöhe mit der Höhe steht auf S.~99--102 mit Zeichnung und historischen Bemerkungen. Zwei weitere Nachlassnotizen behandeln die Winkel sphärischer Dreiecke und Punkte auf einem Großkreis. Dazu kommen eine Zeichnung und die von Krüger und Börsch gezeichneten Bemerkungen.

\paragraph{Konforme Doppelprojektion (S.~105--122).}
Die \textit{Conforme Doppelprojection des Sphäroids auf die Kugel und die Ebene} beginnt mit Titelblatt und leerer Rückseite. Die Artikel [1]--[10] zur Abbildung des Ellipsoids auf die Kugel enthalten eine Zahlentafel und historische Bemerkungen. Darauf folgen die stereografische Projektion der Kugel auf die Ebene und die zugehörigen Bemerkungen.

\paragraph{Mercator-Projektion und stereografische Darstellung des Sphäroids (S.~123--134).}
Zu den Artikeln [1]--[8] über die Mercator-Projektion gehören eine Zahlentafel und die von Krüger und Börsch gezeichneten Bemerkungen. Die stereografische Darstellung des Sphäroids in der Ebene umfasst die Formeln und historischen Bemerkungen auf S.~133--134.

\paragraph{Konforme Abbildung des Sphäroids auf den Kegelmantel (S.~135--140).}
Auf Titelblatt und leere Rückseite folgen der Nachlasstext mit Formeln und zwei Zahlentafeln und die historischen Bemerkungen.

\paragraph{Konforme Abbildung des Sphäroids in der Ebene (S.~141--204).}
Auf Titelblatt und leere Rückseite folgen die Artikel [1]--[32] aus dem Nachlass und die historischen Bemerkungen. Dazu gehören Koordinatentransformationen, logarithmische und Krümmungsformeln, Zahlentafeln und die ausgeführte Rechnung für Varel.

\paragraph{Über die Formeln für die hannoversche Landesvermessung (S.~205--218).}
Die Briefe an Schumacher sind auf den 18. April 1830, 30. April 1830, 17. Mai 1831, 25. Juni 1831 und 9. Dezember 1838 datiert. Sie enthalten Hilfstafeln und Rechnungen für Neuwerk. Die historischen Bemerkungen sind von Krüger und Börsch gezeichnet.

\paragraph{Trigonometrische Punktbestimmung (S.~219--242).}
Auf Titelblatt und leere Rückseite folgen die Artikel [1]--[9] und die historischen Bemerkungen mit Zeichnungen, Tabellen, dem Zitat aus Goldschmidt und der Nennung Krügers.

\paragraph{Ausgleichung einfacher Figuren (S.~243--260).}
Auf Titelblatt und leere Rückseite folgen die Artikel [1]--[7], die Briefe vom 11. Februar 1824 und 19. Januar 1840 und die von Krüger gezeichneten Bemerkungen. Die Artikel enthalten Zeichnungen, Formeln und Tabellen.

\paragraph{Stationsausgleichungen (S.~261--293).}
Auf Titelblatt und leere Rückseite folgen die Beobachtungen und Normalgleichungen für Zeven, Brillit, Wilsede und Windberg mit der historischen Nennung Hartmanns. Darauf folgen die Beobachtungen am Breithorn vom 13.--16. September 1822, der Brief an Gerling vom 26. Dezember 1823 und die Briefe an Schumacher vom 22. Dezember 1827 und 7. Januar 1828. Auf die Tabellen, die Dreieckszeichnung und die historischen Anmerkungen folgen Krügers Bemerkungen, die aus Goldschmidts \textit{Geodätischer Calcül nach Gauss} zitieren.

\paragraph{Zur Netzausgleichung (S.~294--328).}
Auf Titelblatt und angrenzende Leerseiten folgen die Formeln für die Anzahl der Bedingungsgleichungen [1], die 33 Einträge des Verbindungsverzeichnisses und das Netz mit 75 Kanten [2] sowie die 51 Gruppen beobachteter Dreiecke mit ihren abschließenden Relationen [3]. Artikel [4] enthält 51 nummerierte Gleichungen. Artikel [5] umfasst die Einleitung und die zwölf ausgeführten Fälle I--XII. Artikel [6] enthält die Relationstabelle, die Korrekturausdrücke und zwölf Normalgleichungen. Artikel [7] enthält die 150 Richtungskorrekturen und den Schlusstext. Artikel [8] enthält 51 Dreiecksgruppen und die Verbindungstabelle Hamburg--Hohenhorn. Artikel [9] enthält 150 Zeilen mit Azimuten und Reduktionen. Artikel [10] umfasst Auszüge aus Gauss' Briefen an Olbers vom 2. November 1823, 6. Juli 1824 und 14. Mai 1826 sowie an Gerling vom 2. Mai 1837, 5. Juni 1838 und 14. November 1838. Dazu gehören die historischen Fußnoten, die Triangulationszeichnung mit sechs Punkten, die Zeichnung des Viereckskranzes und Krügers historische Bemerkungen.

\paragraph{Dreieckskranz um Oldenburg (S.~329--342).}
Auf Titelblatt, leere Rückseite und einleitenden Absatz folgen 84 vorbereitende Tabellenzeilen in 21 Stationsgruppen, ein Triangulationsnetz mit 21 nummerierten Knoten und 42 Kanten, die 22 Winkelsummenfehler, Beispiele zu den Bedingungen, 22 Normalgleichungen und Korrelaten und die Erörterung der Korrekturen. Die Dreiecksübersicht enthält 63 Zeilen mit Winkeln und Seitenlogarithmen. Die Koordinatentabelle umfasst 23 Koordinatenzeilen und zwei Differenzzeilen. Die zweite Ausgleichung enthält die Formeln mit sechs Richtungsrelationen, die 77 Koeffizientenpaare und deren Erläuterung. Krügers historische Bemerkungen zitieren Gauss' Brief an v.~Schrenck vom 3. August 1835. Die historische Ausgleichung selbst ist unvollendet.

\paragraph{Zur hannoverschen Triangulation (S.~343--434 und Faltkarte).}
Auf Titelblatt und leere Rückseite folgt der Briefwechsel. Abschnitt [1] umfasst acht Auszüge aus Briefen an Schumacher vom 5. Juli 1816 bis zum 14. Januar 1829 und drei historische Fußnoten. Abschnitt [2] umfasst acht Auszüge aus Briefen an Bessel vom 26. Dezember 1821, 15. November 1822, 5. November 1823, 20. November 1824, 12. März 1826, 20. November 1826, 1. April 1827 und 9. April 1830 mit drei historischen Fußnoten. Abschnitt [3] enthält den Brief an Bohnenberger vom 16. November 1823 mit seinen drei historischen Fußnoten. Abschnitt [4] enthält zwölf Auszüge aus Briefen an Olbers vom 13. Januar 1821, 18. April 1822, 4. Juli 1824, 8. Juli 1824, 19. Februar 1825, 25. Februar 1825, 9. Oktober 1825, 2. April 1826, 14. Januar 1827, 1. März 1827, 14. Juni 1830 und 2. September 1837. Dazu gehören drei historische Fußnoten, die Dreieckszeichnung Bremen--W.--Brüttendorf--Bottel und die 57-zeilige Tabelle \textit{Relative Höhen}. Abschnitt [5] enthält elf Auszüge aus Briefen an Gerling vom 5. Oktober 1821, 21. Februar 1822, 7. November 1822, 27. Juli 1823, 11. August 1823, 1. September 1823, 5. September 1823, 3. Oktober 1823, 19. Juli 1827, 12. September 1838 und 14. November 1838. Dazu gehören vier Zeichnungen zur Signalgebung mit Heliotropen, drei optische Zeichnungen, eine Koordinatentabelle, eine historische Fußnote und die von Krüger gezeichneten Bemerkungen.

Abschnitt [II.] enthält die veröffentlichten Berichte von 1821 und 1822, Schumachers Einleitung, die Koordinatentabelle und die historischen Bemerkungen. Abschnitt [III.1] enthält den Plan der Arbeit, seine Einleitung und den Anfang seines ersten Abschnitts. Abschnitt [III.2] enthält Auszüge aus den Berichten vom 7. Januar 1822, 31. Januar 1823, 16. Februar 1825, 21. November 1827 und 26. Juni 1828, den historischen Bericht vom 8. Februar 1838 und die Auszüge vom 5. Juli 1840 und Dezember 1844. Abschnitt [III.3] enthält die vollständige 33-zeilige Koordinatentabelle und Krügers historische Bemerkungen. Die editierbare Faltkarte zeigt die Dreiecksnetze, geografische Umrisse, die Legenden und den Maßstab.

\paragraph{Höhenmessungen (S.~435--458).}
Auf Titelblatt und leere Rückseite folgen die drei Texte zur Refraktion [1]--[3], darunter die Briefe an Schumacher vom 28. November 1824 und 27. Dezember 1846 und die historische redaktionelle Anmerkung. Der Nachlass zur terrestrischen Refraktion und Höhenausgleichung enthält 71 Fehlergleichungen, 31 Normalgleichungen, Stationskorrekturen und die Bemerkungen Krügers. Drei Tabellen begleiten die Anleitung zur barometrischen Höhenmessung.

\paragraph{Heliotrop (S.~459--484).}
Auf Titelblatt und leere Rückseite folgen der Artikel in den \textit{Göttingischen gelehrten Anzeigen} vom 9. August 1821 mit einer optischen Zeichnung und der am 26. Dezember 1821 eingereichte Beitrag für das \textit{Astronomische Jahrbuch}. Der Brief an Olbers ist auf den 1. Juli 1821 datiert. Die vier Briefe an Schumacher stammen vom 11. Juli 1821, 8. November 1821, 10. Juli 1822 und 15. Januar 1827, mit Anmerkungen und Zeichnung. Der Artikel über die Justierung des Heliotrops enthält eine Tafel mit dreizehn Figuren. Zwei Nachlassnotizen enthalten Formeln und eine geometrische Zeichnung. Krügers historische Bemerkungen enthalten eine Zeichnung der ersten Konstruktion.

\paragraph{Messungsfehler (S.~485--506).}
Auf Titelblatt und leere Rückseite folgen der Text über Vermessungsinstrumente, die Briefe über Messungsfehler an Olbers (Juli 1825), Schumacher (14. August 1825), Bessel (29. Oktober 1843 und 15. August 1844) und Gerling (17. April 1844) und die Rechnungen aus den Beobachtungen. Die historischen Bemerkungen sind von Krüger gezeichnet.

\paragraph{Reduktion schiefer Winkel auf den Horizont. Repetitionsbeobachtungen. (S.~507--520).}
Auf Titelblatt und leere Rückseite folgen die drei Notizen über die Reduktion schiefer Winkel auf den Horizont, ein ausgeführtes Beispiel, das Rechnungsschema und die historischen Bemerkungen. Zu den Repetitionsbeobachtungen gehören der Brief an Bessel vom 27. Januar 1819, die Rekursions- und Fehlerformeln sowie die von Krüger gezeichneten historischen Bemerkungen.

\paragraph{Bemerkungen zum neunten Band und Inhalt (S.~521--528).}
F. Klein zeichnete die historischen Bemerkungen zum neunten Band. Das historische Inhaltsverzeichnis, das letzte Leerblatt und die Verlagsanzeige schließen den Band ab.

\subsection*{Druckexemplare und Karte}

Textgrundlage ist der vom Göttinger Digitalisierungszentrum digitalisierte
historische Druck von Carl Friedrich Gauss’ \emph{Werken}, Band IX
(PPN23601515X). \href{https://gdz.sub.uni-goettingen.de/download/pdf/PPN23601515X/PPN23601515X.pdf}{Digitalisat des Göttinger Digitalisierungszentrums}.

Der historische Umfang umfasst die gedruckten Seiten 1--528 mit der
unpaginierten Faltkarte zur hannoverschen Triangulation. Dazu gehören die
Titelblätter zu \emph{Conforme Doppelprojection des Sphäroids auf die Kugel
und die Ebene}, \emph{Conforme Übertragung des Sphäroids auf den
Kegelmantel}, \emph{Conforme Abbildung des Sphäroids in der Ebene},
\emph{Trigonometrische Punktbestimmung}, \emph{Ausgleichung einfacher
Figuren}, \emph{Stationsausgleichungen}, \emph{Zur Netzausgleichung},
\emph{Dreieckskranz um Oldenburg}, \emph{Zur Hannoverschen Triangulation}, \emph{Höhenmessungen}, \emph{Heliotrop},
\emph{Messungsfehler} und \emph{Reduction schiefer Winkel}. Zum Band
gehören ferner der historische Vorspann mit drei leeren Rückseiten, die
Leerseiten an den Positionen 2, 4, 66, 106, 136, 142, 220, 244, 262, 294,
296, 330, 344, 436, 460, 486, 506 und 508 sowie das unpaginierte leere
Schlussblatt und die Verlagsanzeige.

Das \href{https://archive.org/details/carlfriedrichga01gausgoog}{Digitalisat von Google Books im Internet Archive} dient als Vergleichsexemplar.

Das Exemplar der HKUST Library macht schwach gedruckte Klammern,
kleine Schriftzeichen und weitere Einzelheiten auf S.~53--54, 57--58,
60, 64, 69--72, 76--77, 80, 82, 86, 98, 102, 109--112, 119, 125, 129,
132, 138, 144, 152--162, 171, 195--199, 201--202 und 212 deutlicher
lesbar. Es stützt die Lesung der Verbindungsliste und des Netzes auf
S.~298--299 sowie der beiden Tabellenüberschriften
\(\tfrac13\,\text{Excess}\) auf S.~304--305. Auf S.~441 klärt es den
beschädigten Buchstaben in \emph{20-maliger}.
\href{https://lbezone.hkust.edu.hk/rse/?p=13258}{Vergleichsexemplar der HKUST Library}.
\href{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v9/pg00220.jpg}{S.~212},
\href{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v9/pg00312.jpg}{S.~304},
\href{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v9/pg00313.jpg}{S.~305}
und
\href{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v9/pg00451.jpg}{S.~441
im Exemplar der HKUST Library}.

Die auseinandergefaltete Karte \textit{Übersicht der gemessenen Dreieckssysteme} folgt
dem gesonderten Digitalisat der SUB Göttingen. Im Göttinger
Banddigitalisat fehlt die Karte. Das Google-Digitalisat zeigt nur
gefaltete Streifen. Geometrie, Strichstärken und der Versatz der
Farbbänder geben die historische Zeichnung näherungsweise wieder.
Bei Pugelatz und Fuhrenberg sowie am Strahl zum Inselsberg lassen sich
die Mittellinien überdruckter Konturen stellenweise nicht voneinander
unterscheiden. Die verdeckten Verläufe bleiben offen.
\href{https://webdoc.sub.gwdg.de/ebook/e/2005/gausscd/html/kapitel_landv_karte.htm}{Karte der hannoverschen Triangulation, SUB Göttingen}.

Der zitierte Brief von Gauss an v.~Schrenck vom 3.~August 1835
erschien auch im \emph{General-Bericht über die mitteleuropäische
Gradmessung für das Jahr 1865}, Berlin, Georg Reimer, 1866, S.~23--24.
\href{https://books.google.com/books?id=VBNDAAAAcAAJ\&pg=PA24}{Früherer Druck des Briefes, Google Books}.

\subsection*{Lesarten der Druckexemplare}

Die zitierten Schreibweisen stammen aus den historischen Exemplaren. Die Anmerkungen erläutern auch die Wiedergabe der mathematischen Zeichen und Zeichnungen in dieser Ausgabe.

Die beiden tief stehenden Zeichen im Kolumnentitel auf S.~6 und das
Zeichen nach 54,24 in der Beobachtungstabelle auf S.~18 folgen dem
Göttinger Exemplar. Ihre Funktion ist unklar. Die Sternbezeichnung
auf S.~9 verwendet dieselbe Kappa-Variante wie auf S.~51. Der
Doppelpunkt bei \emph{Altona} auf S.~12 und \emph{Jun} ohne Punkt
auf S.~15 folgen dem Göttinger Exemplar.

In der Gewichtsformel auf S.~30 steht nach \(\beta'\) ein einzelner
Punkt, dessen Funktion unklar ist. Die abweichenden Breitenwerte auf
S.~38 und 39 stehen so im Druck. Die Bogensignatur auf S.~35 ist im
Google-Digitalisat und im Exemplar der HKUST Library lesbar.

Der einzelne Punkt vor \emph{den} auf S.~51 folgt dem Göttinger
Exemplar. Seine Funktion ist unklar. Die Bogensignatur auf dieser
Seite folgt dem Google-Digitalisat. Das gedrungene kreuzförmige
griechische Zeichen in Sternzeile 8 wird mit der Kappa-Variante
wiedergegeben. Die genaue historische Zeichenform bleibt unsicher.
Die Zahlen und Ortsnamenschreibungen in den Seeberger Tabellen und
den Vermessungstabellen folgen dem Druck, einschließlich der
unreduzierten Sekundenangaben.

Schwach gedruckte Begrenzungszeichen von Zitaten auf S.~64 und 71,
kleine Ziffern auf S.~69, Klammern und die äußere Quadrierung auf
S.~70 sowie eine schwach gedruckte Klammer auf S.~72 folgen dem
deutlicheren Exemplar der HKUST Library. Der einzelne Punkt vor dem
letzten Logarithmus auf S.~69 folgt dem Göttinger Exemplar. Seine
Funktion ist unklar. Die Hilfstabelle auf S.~77 enthält die leeren
Zellen und abgekürzten Werte des Drucks. Die Zeichnungen auf S.~73
und 75 geben die beschrifteten Verbindungen mit näherungsweiser
Geometrie wieder.

Die im Göttinger Digitalisat abgeschnittene rechte Tabellenspalte
auf S.~82 folgt dem Exemplar der HKUST Library. Die Abplattungswerte
auf S.~82 und 84 weichen schon im Druck von den Werten auf S.~83
und 87 ab. Die einzelnen Punkte auf S.~84, 88, 93 und 94 und der
hoch stehende Punkt am Formelende auf S.~91 bleiben ohne zusätzliche
mathematische Deutung erhalten. Eine schwach gedruckte schließende
Klammer auf S.~86 und die vierte Potenz auf S.~98 folgen dem
deutlicheren Exemplar der HKUST Library. Die Zeichnungen auf S.~100
und 103 geben die Verbindungen, Beschriftungen und Kreuzungen des
Drucks mit näherungsweiser Geometrie wieder.

Die auf S.~102 zitierte Seitenspanne 30--32 und kleine
Schriftzeichen auf S.~109--112 folgen dem deutlicheren Exemplar der
HKUST Library. Der einzelne Punkt vor dem Nenner auf S.~113 folgt
dem Göttinger Exemplar. Seine Funktion ist unklar. Der senkrechte
Strich nach \emph{cos} auf S.~119 ist im Göttinger, im Google- und
im HKUST-Exemplar vorhanden. Seine Funktion bleibt unklar. Nicht
eindeutig als Schriftzeichen erkennbare Spuren am Rand auf S.~112,
117--118 und 120--121 sind im Satz ausgespart.

Der tief stehende Punkt unter \mbox{2345.09} auf S.~126 ist getrennt
von den Ziffern wiedergegeben. Seine Funktion ist unklar. Der kurze
Strich bei \mbox{8504.24} lässt sich nicht eindeutig einordnen.
Eine schwach gedruckte schließende Klammer auf S.~129 folgt dem
deutlicheren Exemplar der HKUST Library. Dieses klärt auch den Nenner
45360 und die Klammern auf S.~132 sowie die Reihenentwicklung auf
S.~138. Die Zwischenräume in \mbox{6,709 8436 473} und
\mbox{1180 553} auf S.~139 folgen dem Göttinger Exemplar. Das
Google-Digitalisat zeigt an diesen Stellen Punkte. Der einzelne
Punkt vor 860 in der unteren Tabelle folgt dem Göttinger Exemplar
und fehlt im Google-Digitalisat. Die Funktion der einzelnen Punkte
auf S.~138--140 ist unklar. Nicht eindeutig als Schriftzeichen
erkennbare Spuren am Rand auf S.~132, 137 und 140 bleiben außerhalb
der mathematischen Notation.

Die schwach gedruckten schließenden Klammern auf S.~144 folgen dem
deutlicheren Exemplar der HKUST Library. Die Klammern in der ersten
Formel mit \emph{log hyp D} auf S.~147 folgen dem Google-Digitalisat.
Der Punkt nach 89,437 auf S.~160 folgt dem Göttinger Exemplar und
fehlt in den Vergleichsexemplaren. Die beiden Zeichen vor 109 auf
S.~161 und das hoch stehende, an ein Anführungszeichen erinnernde
Zeichen vor 89 auf S.~162 haben eine unklare Funktion. Der Tabellenwert
788 auf S.~162 und der Nenner 5040 auf S.~171 folgen den deutlicheren
Vergleichsexemplaren. Die einzelnen Punkte auf S.~163, 167 und
169--171 folgen dem Göttinger Exemplar. Ihre Funktion ist unklar.
Nicht eindeutig als Schriftzeichen erkennbare Spuren am Rand auf
S.~144, 147--150 und 166 bleiben außerhalb der mathematischen
Notation.

Auf S.~195 steht nach \emph{zugefügt worden} im Göttinger Exemplar
ein Komma, in den Google- und HKUST-Exemplaren ein Semikolon. Nach
der ersten abgesetzten Angabe \mbox{3,418 9411.803} auf S.~197 steht
im Göttinger Exemplar ein Punkt und in den Vergleichsexemplaren ein
Komma. Der klein gedruckte Koeffizient auf S.~195 und die eng gesetzten
Zeichen auf S.~196--199 und 201--202 sind im Exemplar der HKUST
Library deutlicher zu erkennen. Die vereinzelten Spuren auf S.~192
und 198 sowie im ansonsten leeren Gradfeld der Tabelle auf
S.~210 lassen sich nicht als Schriftzeichen einordnen. Die einzelnen
Punkte im Rechenfeld auf S.~203, nach \emph{Es} und neben der ersten
Längengleichung auf S.~208 sowie über dem Minuszeichen in Formel 6)
auf S.~209 folgen dem Göttinger Exemplar. Ihre Funktion ist unklar.

Auf S.~212 folgt der Exponent 2 im Nenner von \(F\) dem deutlicheren
Exemplar der HKUST Library. Die beiden Zeichen zwischen 434 und
2945 in \(k\), eines oberhalb und eines unterhalb, folgen dem
Göttinger Exemplar. Ihre Funktion bleibt unklar. Der einzelne kurze
Strich nach dem auf \emph{gebrauchen} folgenden Komma auf S.~225
folgt dem Göttinger Exemplar und fehlt im Google-Digitalisat. Ob
der Strich zum Text gehört, ist unklar.

Auf S.~233 folgt auf \emph{scheint} im Göttinger Exemplar ein
Semikolon, im Vergleichsexemplar ein Komma. Die Funktion des hoch
stehenden kommaähnlichen Zeichens beim Titel auf S.~239 ist
unklar. Auf S.~242 folgt auf \emph{sein} im Göttinger Exemplar ein
Punkt, im Vergleichsexemplar ein Doppelpunkt. Der Punkt vor
\emph{Rechnungen} und der hoch stehende Punkt vor \emph{eine} auf
S.~249 bleiben ohne Deutung erhalten. Auf S.~250 folgt der im
Google-Digitalisat verdeckte Text dem Göttinger Exemplar. Auf
S.~270 ist der rechte Teil des Systems im Göttinger Digitalisat
abgeschnitten. Das vollständige Google-Digitalisat zeigt diesen
Teil und seine Anordnung im Querformat. Die im Google-Digitalisat
unleserlichen Stellen auf S.~254 folgen dem Göttinger Exemplar.
Die einzelnen Zeichen auf S.~254--257, 260, 263--264 und 268--269
folgen dem Göttinger Exemplar. Ihre Funktion bleibt unklar. Die
wiederholten \(e\)-Überschriften auf S.~265 stehen so im Druck.

Die einzelnen Zeichen neben den Formeln auf S.~272--273, bei den
Seitenzahlen auf S.~274 und 276, beim Wert 253 auf S.~276, bei der
Fußnote auf S.~278 sowie an zwei Stellen im Fließtext und im
Formelsatz auf S.~281 folgen dem Göttinger Exemplar. Ihre Funktion
und ihr materieller Ursprung sind unklar. Der Schlussstrich auf
S.~277 ist im Google-Digitalisat sichtbar. Die Wiedergabe folgt hier
dem Göttinger Exemplar, in dem der Strich fehlt.

Im ersten Eintrag auf S.~286 steht nach \emph{I} im Göttinger
Exemplar ein Komma, im Vergleichsexemplar ein Punkt. Die tief
stehenden logarithmischen Zeichen auf S.~287 werden mit \(n\)
wiedergegeben. Ihre genaue gedruckte Form ist unsicher. Die einzelnen
Zeichen auf S.~292 und 297 sowie in der Wilsede-Zeile auf S.~298
folgen dem Göttinger Exemplar. Ihre Funktion ist unklar. Das erste
Füllzeichen in der Wilsede-Zeile ist im Göttinger Exemplar
kommaförmig, im HKUST-Exemplar punktförmig. Auf S.~300 steht in der
Summe für Dreieck 20 im Göttinger Exemplar \mbox{0.545}, im
Google-Digitalisat eine Zahl mit Komma. Der einzelne Punkt bei
Dreieck 8 und der Strich unter der mittleren Tabelle folgen ihrer
Position im Göttinger Exemplar. Auch der obere Punkt über dem
Komma bei Dreieck 48 auf S.~301 folgt diesem Exemplar. Einzelne
Zeichen auf S.~283, 293 und 301 sind nur in Vergleichsexemplaren
sichtbar. Die Wiedergabe folgt an diesen Stellen dem Göttinger
Exemplar. Spuren am Rand auf S.~282--285 lassen sich nicht als
zusätzliche Schriftzeichen einordnen. Das Netz auf S.~299 gibt die
Verbindungen und Beschriftungen des Drucks mit näherungsweiser
Geometrie wieder.

Auf S.~444 liest das Göttinger Exemplar \emph{Nach diesem}, bezogen auf das Handbuch. Der folgende Verweis auf dieses Handbuch steht in runden Klammern.

Die Bogensignatur auf S.~465 und der Schlussstrich auf S.~466 folgen
dem Google-Digitalisat. Beide fehlen im Göttinger Digitalisat.
Die einzelnen Punkte auf S.~473, 474 und 480 folgen dem Göttinger
Exemplar. Ihre Funktion ist unklar. Die Tafel auf S.~477 trägt die
gedruckten Bezeichnungen \emph{J} und \emph{c}, während der
Fließtext auf \emph{I} und \emph{CC} verweist.

Im Göttinger Exemplar steht auf S.~489 ein Semikolon nach \emph{Müller}, im Google-Digitalisat ein Komma. Der hoch stehende Punkt auf S.~495 folgt dem Göttinger Exemplar und fehlt im Google-Digitalisat. Der abschließende Punkt nach \emph{Bremervörde} in der
Zeichnung auf S.~492 ist im Göttinger Exemplar undeutlich und im
Google-Digitalisat punktförmig. Die unregelmäßige Druckspur am
lesbaren Wort \emph{Ich} auf S.~495 lässt sich nicht als
zusätzliches Zeichen einordnen.

Die einzelnen Punkte vor \emph{Fernrohr} auf S.~501 und vor
\emph{Fehler} auf S.~515 folgen dem Göttinger Exemplar. Im
Google-Digitalisat fehlen sie. Ihre Funktion ist unklar. Die
Bogensignatur \emph{IX. / 64} auf S.~505 folgt dem Google-Digitalisat
und fehlt im Göttinger Digitalisat. Schwach gedruckte Klammern auf
S.~512 folgen dem besser lesbaren Vergleichsexemplar. Das
klammerartige Zeichen zwischen dem Gleichheitszeichen und der
Kubikwurzel in der Definition von \(\mu\) auf S.~513 wird als
schließende eckige Klammer \texttt{]} wiedergegeben. Seine Funktion ist
unklar. Unregelmäßige Spuren bei \emph{Aus} und beim letzten
Exponenten auf S.~516 lassen sich nicht als zusätzliche
Schriftzeichen einordnen.

Der Exponent 2 in der Eliminationsgleichung auf S.~519 und der
Exponent 4 im Zähler des reziproken Gewichts folgen dem Göttinger
Exemplar. Im Google-Digitalisat sind beide Hochziffern kaum zu
entziffern. Das Datum 18.~September 1822 auf S.~526 folgt
dem Göttinger Exemplar. Im Google-Digitalisat scheint der Tag als
19 gedruckt zu sein. Der einzelne Punkt nach \emph{Auszug} auf
S.~526 ist wiedergegeben. Spuren bei der Überschrift auf S.~521,
bei \emph{Azimuth} auf S.~524 und bei \emph{an Olbers} auf S.~526
lassen sich nicht als zusätzliche Schriftzeichen einordnen.

Auf S.~528 steht im Göttinger Exemplar \emph{Uber Messungsfehler} ohne Umlaut in \emph{Uber}. Nach \emph{Messungsfehler} und \emph{Repetitionsbeobachtungen} steht dort kein Doppelpunkt. Der zusätzliche Punkt in der Punktreihe bei
\emph{1822 Juli 10} und das kommaförmige Zeichen vor der
Überschrift \emph{B.} in der Verlagsanzeige sind wiedergegeben.
Ihre Funktion bleibt unklar. Die Verlagsanzeige folgt dem
Schlussblatt des Göttinger Exemplars und fehlt im Google-Digitalisat.

\clearpage
\endgroup
\end{document}